%% file: main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,top=1in,bottom=1.05in,left=1.02in,right=1.02in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,longtable,booktabs,microtype,xcolor,enumitem,tikz,graphicx,array,float}
\usepackage[unicode,bookmarksnumbered,bookmarksopen=false,pdfdisplaydoctitle,linktoc=all]{hyperref}

\definecolor{ink}{HTML}{161A20}
\definecolor{ocean}{HTML}{163B59}
\definecolor{dim}{HTML}{364750}
\definecolor{mist}{HTML}{B7C3CD}
\definecolor{rust}{HTML}{8D3B22}
\definecolor{linkblue}{HTML}{183E84}
\definecolor{citered}{HTML}{80251D}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=citered,urlcolor=linkblue,
pdftitle={Subexponential Algorithms and Kernels for Graph Deletion},
pdfsubject={Subexponential algorithms, polynomial kernels and hardness}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\R}{\mathcal{R}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\vin}{v_{\mathrm{in}}}
\newcommand{\vout}{v_{\mathrm{out}}}
\newcommand{\step}[1]{\par\smallskip\noindent{\bfseries #1.}\ }

\newcommand{\size}[1]{\lvert #1\rvert}

\newcommand{\Perm}{\mathcal P}
\newcommand{\pvd}{\textnormal{\textsc{Permutation Vertex Deletion}}}
\newcommand{\core}{K}
\newcommand{\pad}{K^+}
\newcommand{\nb}{\mathcal D}
\newcommand{\Lft}{c_1}
\newcommand{\Rgt}{c_2}
\setlist{leftmargin=1.5em,topsep=4pt,itemsep=3pt}
\newcommand{\base}{\mathcal{G}}
\newcommand{\obs}{\mathcal{A}}
\newcommand{\longcl}{\mathcal{D}}
\newcommand{\compbar}{\mathsf{NP}=\mathsf{coNP}}
\newcommand{\fastbar}{\mathsf{FPT}=\mathsf{W[1]}}
\newcommand{\bigO}{O^*}
\ifdefined\pdftexversion
  \microtypesetup{expansion=false}
\fi
\colorlet{teal}{ocean}\colorlet{sea}{ocean}
\colorlet{deep}{ink}\colorlet{quiet}{dim}\colorlet{muted}{dim}\colorlet{slate}{dim}
\colorlet{oxide}{rust}\colorlet{coral}{rust}\colorlet{warn}{rust}\colorlet{rulegray}{mist}
\definecolor{soft}{HTML}{F2F4F7}\definecolor{blue}{HTML}{1C4372}
\definecolor{tint}{HTML}{F3F5F8}\definecolor{sand}{HTML}{F8F6F1}
\colorlet{light}{soft}\colorlet{pale}{soft}
\newcolumntype{Z}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}[1]{>{\raggedright\arraybackslash}p{#1}}
\setlist[enumerate]{leftmargin=1.85em,topsep=4pt,itemsep=2pt}
\setlist[itemize]{leftmargin=1.5em,topsep=4pt,itemsep=2pt}
\newcounter{chno}
\newcommand{\bookpart}{\arabic{chno}}
\newcommand{\partkey}{}
\newcommand{\keyname}{}
\newcommand{\chapname}{}

\newcommand{\displaytitle}[1]{\par\noindent{\raggedright\Large\bfseries #1\par}\nobreak\medskip}

\newcommand{\lab}[1]{{\bfseries #1}}

\newcommand{\panel}[2][soft]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{7pt}%
  \colorbox{#1}{\parbox{\dimexpr\linewidth-14pt\relax}{#2}}\endgroup\par\medskip}
\newcommand{\keybox}[1]{\panel{#1}}
\newcommand{\boxnote}[1]{\panel{#1}}
\newcommand{\boxtext}[1]{\panel{#1}}
\newcommand{\figcap}[1]{\noindent{\small #1\par}\medskip}

\newcommand{\chap}[2]{\hyperref[chap:#1]{#2}}

\newcommand{\pageof}[1]{\hyperref[chap:#1]{\pageref*{chap:#1}}}

\newcommand{\smallnote}[1]{\par\smallskip\noindent{\small #1\par}\smallskip}

\newcommand{\eps}{\varepsilon}
\newcommand{\opt}{\mathrm{OPT}}\newcommand{\wk}{\mathsf{WK[1]}}

\newcommand{\np}{\mathsf{NP}}\newcommand{\cnp}{\mathsf{coNP}}
\newcommand{\Tpred}{\mathsf{T}}\newcommand{\Dpred}{\mathsf{D}}

\newcommand{\insideproof}[2]{\hyperref[#1]{#2}\nobreak\,(\S\ref{#1})}

\newenvironment{flowproof}{\begingroup\setlength{\parskip}{2.5pt plus .3pt minus .3pt}\setlength{\parindent}{0pt}}{\par\endgroup}

\newcommand{\bpoint}[2]{\par\noindent\hangindent=1.65em\hangafter=1\makebox[1.65em][l]{#1}#2\par}
\newcommand{\bstep}[3]{\par\addvspace{10pt}\phantomsection\label{step:#1:#2}%
 \noindent{\normalsize\bfseries\raggedright Step #2.\enspace #3\par}\nobreak\smallskip}
\newcommand{\bsub}[1]{\par\addvspace{7pt}\noindent{\bfseries\raggedright #1\par}\nobreak\smallskip}
\newenvironment{prooftext}[1]{\begingroup\setlength{\parskip}{2pt plus .35pt minus .2pt}\setlength{\parindent}{1.1em}}{\par\endgroup}
\newcommand{\mref}[1]{Section~\ref{module:#1}}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}
\newcommand{\C}{\mathcal C}
\newcommand{\WC}{\mathrm{WC}}

\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\colorlet{ruleblue}{mist}\colorlet{ochre}{rust}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\dfscredit}{a traversal argument for ordinary Odd Cycle Transversal which we give in full}
\newcommand{\closingpiece}[1]{\par\ifdim\pagetotal>260pt\relax\ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\newpage\fi\fi}
\newcommand{\prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\polytime}{N^{O(1)}}
\newcommand{\rateK}{2^{o(k)}N^{O(1)}}

\newcommand{\algref}[2]{\hyperref[#1]{#2}}
\newcommand{\articlegroup}[2]{\clearpage\def\partkey{#1}\phantomsection\label{part:#1}\pdfbookmark[0]{#2}{part#1}}
\newcommand{\unit}[2]{%
 \renewcommand{\keyname}{#1}\renewcommand{\chapname}{#2}%
 \setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}%
 \setcounter{table}{0}\setcounter{figure}{0}%
 \refstepcounter{chno}\label{chap:#1}\pdfbookmark[1]{\bookpart. #2}{unit#1}%
 \par\noindent{\Large\bfseries\raggedright\hangindent=2.0em\hangafter=1\relax\bookpart\quad #2\par}%
 \nobreak\vskip 1.1ex plus .2ex\relax}
\newcommand{\ctgroup}[1]{\par\addvspace{9pt}\noindent{\bfseries #1\par}\nobreak\smallskip}
\newcommand{\ctline}[3]{\par\noindent\makebox[2.3em][l]{#1}\hyperref[#2]{#3}\nobreak
  \leaders\hbox to .65em{\hss.\hss}\hfill\nobreak\makebox[2.4em][r]{\pageref{#2}}\par}
\makeatletter
\newcommand{\applabel}[2]{\begingroup\def\@currentlabel{#2}\label{#1}\endgroup}
\definecolor{urlblue}{HTML}{143D74}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.1ex plus -1ex minus -.2ex}{1.4ex plus .3ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.5ex plus -.6ex minus -.2ex}{1.2ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2ex plus -.3ex minus -.1ex}{.6ex plus .1ex}{\normalfont\normalsize\itshape\raggedright}}
\renewcommand{\toclevel@section}{2}\renewcommand{\toclevel@subsection}{3}\renewcommand{\toclevel@subsubsection}{4}
\makeatother

\renewcommand{\thetable}{\bookpart.\arabic{table}}

\renewcommand{\theHtable}{\thetable}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,calc,positioning}
\newcommand{\paperauthors}{Anikait Mundhra\\[2pt]
{\small\href{mailto:anikait@mundhra.com}{anikait@mundhra.com}}}
\newcommand{\paperdate}{December 2026}
\hypersetup{pdfauthor={Anikait Mundhra}}
\hypersetup{
 pdftitle={Subexponential Parameterized Algorithms and Polynomial Kernels for Graph Deletion Problems},
 pdfsubject={Parameterized algorithms, kernels and lower bounds}}
\begin{document}
\pagenumbering{arabic}
\pdfbookmark[0]{Title and abstract}{titlepage}
\thispagestyle{empty}
\begin{center}
\vspace*{4pt}
{\fontsize{16.6}{20.5}\selectfont\bfseries
Subexponential Parameterized Algorithms\\[2pt]
and Polynomial Kernels for Graph Deletion Problems\par}

\medskip
\ifx\paperauthors\empty\else
{\large\begin{tabular}[t]{c}\paperauthors\end{tabular}\par}\smallskip
\fi
{\normalsize\paperdate\par}
\end{center}
\vspace{2pt}
\begin{abstract}
Which graph deletion problems admit algorithms subexponential
in the deletion budget $k$? Which admit polynomial kernels?

On arbitrary graphs we give deterministic $2^{o(k)}N^{O(1)}$-time
algorithms for deleting at most $k$ vertices to obtain a chordal,
comparability, cocomparability, permutation, planar,
distance-hereditary, chordal bipartite or strongly chordal graph.
Here $N$ is the input length. The same time bound holds for
Odd Cycle Transversal, Edge Bipartization, Subset Feedback Vertex
Set, Subset Feedback Edge Set, Subset Odd Cycle Transversal,
Subset Group Feedback Vertex Set over any fixed finite group,
and both Edge and Vertex Multiway Cut with arbitrarily many
terminals. For Vertex Multiway Cut we give a deterministic
polynomial kernel when the protected terminals have bounded degree.

For each of the $256$ subsets of the eight adjacency patterns on
three ordered vertices, we give a subexponential algorithm and
a polynomial kernel for deletion to graphs admitting an order
that avoids those patterns. We also obtain subexponential
algorithms for vertex, edge and mixed deletion to every fixed
minor-closed class, with arbitrary protected objects. For fixed targets
of bounded treewidth definable in counting monadic second-order
logic, we give polynomial kernels for decision and count deletion
sets of each size up to $k$ in subexponential time.

A common step is to construct lists of $O_\epsilon(k+1)$
candidates in total time $2^{\epsilon k}N^{O(1)}$ for every
fixed $\epsilon>0$. Exchanges move an optimum onto a list
while preserving the decisions visible to other constraints.
In Odd Cycle Transversal, each coloring of a boundary
defines a cut problem. We construct the lists before choosing
the coloring. For every coloring that extends within budget,
some list contains a minimum cut for that coloring.
Across the different problems we test each list in time
subexponential in its length using satisfiability algorithms
or tensor contraction. For kernelization
we use related exchanges to find one list and compress the graph
outside it. For Subset Odd Cycle Transversal and fixed-group
Subset Group Feedback Vertex Set we obtain deterministic
polynomial kernels that preserve the budget bound and lift
solutions.

For Boolean Min Ones, parameterized by the number of variables
allowed to be true, we obtain a subexponential-time dichotomy
matching the polynomial-kernel classification of Kratsch and
Wahlstr\"om.

The effect of requiring independence depends on which cycles
must be hit. Independent Feedback Vertex Set admits
subexponential search and a polynomial kernel. For Independent
Odd Cycle Transversal, an effective deterministic
$2^{o(k)}N^{O(1)}$ algorithm would put Clique in
FPT, and a deterministic polynomial kernel would imply
$\mathrm{NP}=\mathrm{coNP}$.
\end{abstract}

\vfill
\begin{center}
\begin{minipage}{.93\linewidth}
\small
\noindent\textbf{Main results}\enspace
\hyperref[tbl:main]{Table~\ref*{tbl:main}, page~\pageref*{tbl:main}}
\hfill
\textbf{Prior work}\enspace \hyperref[first:literature]{Section~\ref*{first:literature}}
\hfill
\textbf{Index}\enspace \hyperref[result:index]{pp.~\pageref*{result:index}}--\pageref{map:R}\par
\smallskip
\noindent\textbf{Proof maps}\enspace
\hyperref[road:results]{pp.~\pageref*{road:results}--\pageref*{road:rules}}
\hfill
\textbf{Open questions}\enspace \hyperref[first:questions]{\S\ref*{first:questions}, page~\pageref*{first:questions}}
\hfill
\textbf{Use of AI}\enspace \hyperref[disclosure]{page~\pageref*{disclosure}}\par
\smallskip
\noindent\textbf{Contents}\enspace \hyperref[contents]{page~\pageref*{contents}}
\hfill
\textbf{Technical overview}\enspace \hyperref[chap:overview]{page~\pageref*{chap:overview}}
\hfill
\textbf{References}\enspace \hyperref[references]{page~\pageref*{references}}
\end{minipage}
\end{center}
\clearpage
\thispagestyle{plain}
\phantomsection\label{disclosure}
\pdfbookmark[0]{AI Disclosure}{aidisclosure}
\begingroup
\hypersetup{urlcolor=linkblue,linkcolor=linkblue}
\setlength{\parskip}{0pt plus .4pt}
\fontsize{10pt}{11.9pt}\selectfont
\newcommand{\disclosureheading}[1]{%
  \par\addvspace{2.1ex plus .3ex minus .2ex}%
  \noindent{\normalfont\large\bfseries\raggedright #1\par}%
  \nobreak\vskip 0.85ex plus .2ex\relax\noindent\ignorespaces}
\displaytitle{AI Disclosure}
\noindent \textbf{The results in this monograph were obtained as part of a joint project with Ajaykrishnan~E~S. The views below are mine alone, even where I write `we'. In the proofs, ``we'' means the two of us working with AI.}\par
\medskip

\noindent
We got these results using AI and do not take credit for any of them.
Anyone who wants to learn the proofs, clean them up and publish their
own account in any venue is welcome to do so. We plan to do this
ourselves for some of the results presented here.

\disclosureheading{How we got here}
AI worked out all the proofs as presented here and wrote this
``giant paper'' (monograph). Many of the proofs share the same ideas,
so we kept them together. We used GPT-5.6 in July, GPT-6 in
October, GPT-6.2 in November and GPT-6.3 in December. We also used Claude for the Lean work and editing.

In July we gave the models our earlier work on \prob{Chordal Bipartite
Vertex Deletion}~\cite{prior:cbvd}. By October we had an FPT algorithm
for \prob{Permutation Vertex Deletion}. The idea of marking vertices
and replacing a separator carried over from our earlier work.

For \prob{Chordal Vertex Deletion} we suggested adapting an argument
for \prob{Feedback Vertex Set} to clique trees. In October this gave
a $(\log n)^{O(k)}n^{O(1)}$ algorithm. We kept iterating. By November~18 we had a single-exponential algorithm for
\prob{Permutation Vertex Deletion}, and by November~20 a subexponential
algorithm for \prob{Chordal Vertex Deletion}. By November~27 we also
had a subexponential algorithm for \prob{Odd Cycle Transversal}.

Over the past month we have obtained new results much faster than
we can digest them. We believe the results are correct. We formalized
a few in Lean and had frontier models check the rest.

\disclosureheading{Why we are sharing this}
Theory feels like a rat race right now, and we got caught up in it too.
If we held on to a result, we worried about getting ``scooped''. If we
shared it, we worried that someone would use it to get to the next one
before us. So we kept prompting, and got results faster than we could
understand them. This was overwhelming, and it defeated the purpose of
doing research.

Part of the reason seems to be that our community gives credit for
discovery, and in particular for being first. This has been discussed a
lot recently. In their
\href{https://ethdiscussion.blog/2026/10/26/eth-refutation-examination-and-discussion/}{post on the ETH claim},
Impagliazzo, Paturi and Williams warn that recognition may go mainly to
those who publish first or have the most powerful tools, and less to
those who check, explain and build on the results. With AI results,
being first often just means that one model got there before another. We do not think that should earn much credit by itself. Changing this would hopefully slow the race down and encourage people to publish results instead of hoarding them (like we were).

It is also unclear right now whether it is okay to publish results
without understanding them. The
\href{https://agmai.org/general-sep29/}{Advisory Group on Mathematics and Artificial Intelligence}
says that authors should understand their own papers. But it asks AI labs
to release significant results as soon as possible, even if nobody
understands them yet, as long as they make sure that human understanding
follows. We do not see why this should be any different for researchers.
Recently, prominent researchers have started posting AI results without
claiming to fully understand or vouch for them (e.g.,
\href{https://people.csail.mit.edu/rrw/ai-findings.html}{Williams},
\href{https://odonnell-cmu.github.io/drafts/}{O'Donnell}).

We believe there is value in posting AI-generated proofs if it is done
properly, meaning they are clearly labelled and checked as well as
possible. Even if nobody fully understands a proof yet, someone else can
simplify it, find a mistake in it or use it. Having the results out also
helps with finding meta-theorems and proofs from \emph{the Book}. So we think it is best to treat AI results like open-source code, and
give credit for understanding and simplifying them rather than for the
results themselves. And once a proof is out, we can finally take our
time understanding it.

Furthermore, not everyone has access to frontier models. When the results
are public, people without access can still learn from them, build on them
and come up with their own theories. 

We do not expect anyone to read this
monograph from cover to cover, especially without AI. If you would like a
shorter write-up of something, send us the problem name or theorem number
and we will do our best to provide it. We would also love to hear what you think, so please feel free to email us.
\par\endgroup
\clearpage
\input{part01.tex}
\input{part02.tex}
\input{part03.tex}
\input{part04.tex}
\input{part05.tex}
\input{part06.tex}
\input{part07.tex}
\input{part08.tex}
\input{part09.tex}
\input{part10.tex}\clearpage
\phantomsection\label{references}\pdfbookmark[0]{References}{refs}

\end{document}

%% file: part01.tex
\articlegroup{A}{The replacement problem}
\unit{intro}{Introduction}
\noindent
For a first proof, \hyperref[first:exchange]{start with the paths on page~\pageref*{first:exchange}} and \hyperref[ov:network]{follow OCT from page~\pageref*{ov:network}}.

\smallskip
\phantomsection\label{reader:route}
\refstepcounter{table}\label{tbl:main}
\pdfbookmark[2]{Table 1.1. Main results}{headline}
\noindent{\large\bfseries Table~\thetable\quad Main results\par}
\smallskip
\noindent
Inputs are unrestricted. We omit factors polynomial in $N$. Citations credit prior work.
\par\smallskip
\begingroup
\fontsize{9.5}{11.14}\selectfont\setlength{\tabcolsep}{3.7pt}
\renewcommand{\arraystretch}{.967}
\newcommand{\hrow}[5]{\hyperref[#1]{\textcolor{ink}{#2}} & #3 & #4 & #5\\}
\newcommand{\hsub}[1]{\multicolumn{4}{@{}l}{\textcolor{ocean}{\textbf{#1}}}\\[1pt]}
\newcommand{\hfast}{$2^{o(k)}$}
\noindent\begin{tabular}{@{}Z{.328\linewidth}Z{.126\linewidth}Z{.193\linewidth}Z{.297\linewidth}@{}}
\toprule
\textbf{Problem} & \textbf{Algorithm} & \textbf{Kernel} & \textbf{In this paper}\\
\midrule
\hsub{Vertex deletion to graph classes}
\hrow{B:thm:main}{Chordal}{\hfast}{Polynomial~\cite{JP}}{Search, \S\ref{chap:chordal}}
\hrow{ori:search}{Comparability and cocomparability}{\hfast}{Polynomial}{Search and kernel, \S\S\ref{chap:orientation}, \ref{chap:ordkernel}}
\hrow{ori:consequences}{Permutation}{\hfast}{Polynomial}{Search and kernel, \S\S\ref{chap:orientation}, \ref{chap:pvdkernel}}
\hrow{dh:main}{Distance-hereditary}{\hfast}{Polynomial~\cite{prior:dh}}{Search, \S\ref{chap:distance}}
\hrow{mc:cor:planar}{Planar}{\hfast}{Polynomial~\cite{mc:planarkernel}}{Corollary, \S\ref{chap:minorclosed}}
\hrow{tu:both}{Chordal bipartite}{\hfast}{Polynomial}{Matrix proof, \S\ref{chap:tinterval}. Kernel, \S\ref{chap:cbkernel}}
\hrow{tu:both}{Strongly chordal}{\hfast}{Polynomial}{Matrix proof, \S\ref{chap:tinterval}. Kernel, \S\ref{chap:orbits}}
\hrow{dt:main}{Chordal comparability}{\hfast}{Polynomial}{Joint deletion, \S\ref{chap:ordboth}}
\hrow{ori:256}{Interval, proper interval and bipartite permutation}{\hfast}{Polynomial~\cite{cbkernel:ivd,prior:bpvd,prior:unit}}{Corollaries, \S\ref{chap:orientation}}
\midrule
\hsub{Parity, separation and satisfiability}
\hrow{A:thm:main}{Odd Cycle Transversal}{\hfast}{Polynomial~\cite{cover}}{Search and local rules, \S\ref{chap:parity}}
\hrow{A:thm:main}{Edge Bipartization}{\hfast}{Poly.\ via OCT~\cite{cover}}{Parity reduction, \S\ref{chap:parity}}
\hrow{multi:exact}{Edge Multiway Cut}{\hfast}{Polynomial~\cite{em:kernel}}{Exact search, \S\ref{chap:multiway}}
\hrow{multi:exact}{Vertex Multiway Cut}{\hfast}{Quasipoly.~\cite{mc:9}}{Search, \S\ref{chap:multiway}}
\hrow{tdet:th:protected}{Vertex Multiway Cut, fixed $d$}{\hfast}{Polynomial}{Kernel, \S\ref{chap:terminaldegree}}
\hrow{t:root}{Almost 2-SAT, clause deletion}{\hfast}{Polynomial~\cite{cover}}{Search, \S\ref{chap:tuples}}
\hrow{bo:main}{Boolean Min Ones\newline (zero-valid, Horn or mergeable)}{\hfast}{Polynomial~\cite{labels:1}}{Time dichotomy, \S\ref{chap:boolean}\newline P if zero-valid or Horn}
\hrow{bo:main}{Boolean Min Ones\newline (all other fixed languages)}{$2^{o(k)}\Rightarrow{}$\newline $\fastbar$}{Polynomial $\Rightarrow$\newline $\mathsf{NP}{\subseteq}\mathsf{coNP/poly}$~\cite{labels:1}}{Clique reduction, \S\ref{chap:boolean}}
\hrow{tuple:LP}{Vertex Cover above LP}{$2^{o(h)}$}{Rand.\ poly.~\cite{kratschLP}}{Search in excess $h$, \S\ref{tuple:above}}
\hrow{sf:main}{Subset Feedback Vertex Set}{\hfast}{Polynomial~\cite{prior:bx}}{Search, \S\ref{chap:subsetforest}}
\hrow{me:time}{Subset Feedback Edge Set}{\hfast}{Polynomial}{Search and kernel, \S\ref{chap:subsetforest}}
\hrow{dk:th:main}{Subset OCT}{\hfast}{Polynomial}{Search and kernel, $k'\le k$, \S\ref{chap:blockchoice}}
\hrow{dk:th:main}{Subset Group Feedback Vertex Set}{\hfast}{Polynomial}{Search and kernel, $k'\le k$, \S\ref{chap:blockchoice}}
\hrow{grp:fixed}{Group Feedback Vertex Set}{\hfast}{Polynomial~\cite{cover}}{Search, \S\ref{grp:setup}}
\hrow{me:main}{Group Feedback Edge Set}{\hfast}{Polynomial}{Search and kernel, \S\S\ref{grp:setup}, \ref{me:setup}}
\midrule
\hsub{General results for families of target classes}
\hrow{ori:256}{All 256 ordered-triple rules}{\hfast}{Polynomial}{Search and kernel, \S\ref{chap:orientation}}
\hrow{mc:mixed}{Any fixed minor-closed class}{\hfast}{Polynomial}{Mixed search, vertex kernel, \S\ref{chap:minorclosed}}
\hrow{hw:allprices}{Fixed CMSO$_2$, bounded treewidth}{\hfast}{Poly.\ for decision}{Search and counts through $k$, \S\ref{chap:hereditary}}
\midrule
\hsub{Constraints on demands, budgets and deletion sets}
\hrow{mc:fixed-cover}{Edge and Vertex Multicut, demand graph covered by $r$ bicliques}{\hfast}{Polynomial}{Fixed $r$, $k'\le k$, \S\ref{mc:biclique}}
\hrow{B:cor:blocks}{Chordal or strongly chordal, $b$ per original block}{$2^{o(b)}$}{Poly.\ Turing}{Block reduction, \S\ref{B:sec:blocks}}
\hrow{fvsside:main}{Independent Feedback Vertex Set}{\hfast}{Polynomial~\cite{fvsside:3}}{Search, \S\ref{chap:fvsside}}
\hrow{main:ind}{Independent OCT}{$2^{o(k)}\Rightarrow{}$\newline $\fastbar$}{Polynomial $\Rightarrow$\newline $\compbar$}{Clique reduction, \S\ref{A:sec:independent}}
\bottomrule
\end{tabular}
\endgroup
\par\smallskip
\begingroup\fontsize{9.4}{11.1}\selectfont
\noindent
Bounds are deterministic unless marked.
Time arrows require computable rate thresholds. Languages and groups are fixed.
Multiway Cut allows any number of protected terminals. Only the fixed-$d$ row
bounds terminal degree. Deletable terminals admit a polynomial vertex kernel~\cite{prior:bx}.
For Vertex Cover, $h=b-2\lambda+\nu\le b-\lambda$ for budget $b$, LP value
$\lambda$ and matching number $\nu$.
\endgroup
\clearpage
\section{Principal theorems}\label{first:orders}

For a graph $G$ and a budget $k$, we want to find a set $X$ of
at most $k$ vertices such that $G-X$ belongs to a specified class,
or determine that none exists. We call this task \emph{search}.
For edge deletion all vertices stay. A \emph{polynomial kernel}
produces in polynomial time an equivalent instance of the same
problem with bit length and parameter polynomial in $k+1$.
Write $N$ for the input length in bits.

\paragraph{What remains after we find the candidate vertices?}
Suppose we know that some optimum lies among $k^3$ candidates.
Even specifying an arbitrary $k$-subset can take
\[
             \log_2\binom{k^3}{k}=\Theta(k\log k)
             \quad\text{bits}.
\]
A SAT algorithm subexponential in this length need not give
$\rateK$ time. We will construct several \emph{lists} of
candidates, each of size linear in $k+1$, and test one list at
a time. Vertices outside the list must stay. Even for a list of
size one, the rest of the graph can be arbitrarily large.
For a kernel we have to summarize its effect in a single instance.

\paragraph{Can two lists be combined?}
An orientation is transitive if $x\to y$ and $y\to z$ imply
$x\to z$, including the existence of the edge. A graph admitting
one is a \emph{comparability graph}. A permutation graph is the
intersection graph of segments between two parallel lines, with
distinct endpoints on each line. Equivalently, $G$ and its
complement must both admit transitive orientations~\cite{PLE}.

For the graph in Proposition~\ref{g:badunion} the rows below give
all vertices whose deletion makes the indicated graph transitively
orientable. Each separate optimum has size one.
\begin{center}
\begin{tikzpicture}[x=1cm,y=.61cm,inner sep=1.5pt]
 \fill[tint,rounded corners=3pt] (-.2,-.53) rectangle (11.58,1.57);
 \node[anchor=west] at (0,1) {Delete one vertex of $G$};
 \node[anchor=west] at (0,0) {Delete one vertex of $\overline G$};
 \foreach \x/\a/\b in {5/1/0,6/2/5,7/7/7}{
   \node at (\x,1) {$\a$}; \node at (\x,0) {$\b$};}
 \foreach \y in {0,1}\draw[ocean,line width=1pt] (7,\y) circle[radius=7pt];
 \draw[dim,line width=.45pt] (7.65,-.28)--(7.65,1.28);
 \node[text=ocean,font=\small\bfseries] at (9.53,.5) {Only common choice};
\end{tikzpicture}
\end{center}
Picking $1$ for $G$ and $0$ for $\overline G$ misses $7$.
Even if we offer the same list $\{0,1\}$ to both tests,
each test accepts and no single deletion works. We must
locate a common repair and test the same choice in both graphs.

\begin{theorem}[Transitive orientations]\label{intro:unrestricted}
\label{main:pvd}
Given a graph $G$, an integer $k$ and a nonempty subfamily
of $\{G,\overline G\}$, we can find a set $X$ of at most $k$
vertices whose removal makes every specified graph transitively
orientable, or determine that none exists, in deterministic
time $\rateK$. In particular this bound holds for
\prob{Comparability Vertex Deletion}, \prob{Cocomparability
Vertex Deletion} and \prob{Permutation Vertex Deletion}.
It also holds for deleting elements of a poset to obtain
dimension at most two.
\end{theorem}
\noindent
Theorem~\ref{ori:search} and Corollary~\ref{ori:consequences}
require no initial solution or order. For permutation deletion
we also recover a diagram.

\begin{theorem}[Kernels for transitive orientations]\label{intro:kernel}
\prob{Comparability}, \prob{Cocomparability} and
\prob{Permutation Vertex Deletion} admit deterministic
polynomial kernels. For the permutation target the
output budget satisfies $k'\le k$.
\end{theorem}
\noindent
See Theorems~\ref{ck:kernel} and~\ref{pvdkernel:thm:kernel}.
For the poset problem we obtain a polynomial compression to a graph.

\smallskip
\noindent
\textcolor{ocean}{\bfseries First proof.}
\hyperref[first:exchange]{For the exchange on paths turn to
page~\pageref*{first:exchange}.}
\hyperref[ov:network]{The OCT algorithm starts on page~\pageref*{ov:network}.}

\clearpage
\paragraph{A separator that also gives an approximation.}
Bo\.zyk et al.~\cite[Problems~6 and~8]{BPVD} ask about permutation
and cocomparability deletion and deleting elements to obtain a
poset of dimension at most two. Dimension is the minimum number
of linear extensions whose intersection is the given partial order.

For permutation deletion the polynomial kernel starts with a
useful exchange. If $G$ fails recognition, in polynomial time we
can find a constant-size set $D$ meeting \emph{some} minimum
deletion set (Theorem~\ref{C:hit}). If an optimum misses the
marked ends of a long obstruction, we move part of it to a
computed minimum separator. One vertex of this separator
suffices alongside the marks. Writing $\tau_{\rm P}$ for the
optimum, heredity gives
\[
              \tau_{\rm P}(G-D)\le\tau_{\rm P}(G)-1 .
\]
Indeed, delete $D$ and retain the rest of the optimum meeting $D$.
The algorithm need never identify that optimum. Iteration gives
a constant-factor approximation and, at budget $k$, either a
deletion set of size $O(k)$ or a correct rejection
(Corollary~\ref{C:approx}).

\paragraph{Chordality.}
A graph is chordal if every cycle of length at least four has a chord.
\begin{theorem}[Chordal deletion]\label{intro:chordal}
\prob{Chordal Vertex Deletion} admits deterministic search
in time $2^{o(k)}N^{O(1)}$.
\end{theorem}
\noindent
Theorem~\ref{B:thm:main} gives the quantitative bound.

\paragraph{Two copies of the same vertex.}
A chordal bipartite graph is bipartite with no induced cycle of
length at least six. A strongly chordal graph is chordal with
no induced sun~\cite{ex:Farber}. An $r$-sun consists of a clique
$c_1,\ldots,c_r$ and independent vertices $s_1,\ldots,s_r$,
where $r\ge3$ and $s_i$ sees exactly $c_i,c_{i+1}$, cyclically.

\begin{theorem}[Two diagonal choices]\label{intro:incidence}
\prob{Chordal Bipartite Vertex Deletion} and
\prob{Strongly Chordal Vertex Deletion} both admit
deterministic $\rateK$ search and polynomial kernels.
\end{theorem}
\noindent
Give a binary matrix $M$ one vertex per row and one per column,
joining row $u$ to column $v$ when $M_{uv}=1$.
The matrix is \emph{totally balanced} if this incidence graph
has no induced cycle of length at least six. For the adjacency
matrix $A$ of $G$, Corollary~\ref{tu:both} gives
\[
 \begin{aligned}
     A\text{ is totally balanced} &\iff G\text{ is chordal bipartite},\\
   A+I\text{ is totally balanced} &\iff G\text{ is strongly chordal}.
 \end{aligned}
\]
Deleting $v$ removes both row $v$ and column $v$ for one unit.
Two cycles may disappear at once, each using a different copy of
$v$. Theorem~\ref{tu:main} allows any prescribed diagonal.
The bipartite kernel keeps $k'\le k$ (Theorem~\ref{bp:budget}).
For the strongly chordal target the budget may grow polynomially
(Theorem~\ref{orb:strong}).

\clearpage
\paragraph{All forbidden ordered triples.}
Write $[P]$ for the indicator of a statement $P$. Given a linear
order and $a<b<c$, define the type of this triple to be
\[
            [ab\in E]+2[ac\in E]+4[bc\in E].
\]
A mask $M\subseteq\{0,\ldots,7\}$ specifies the forbidden
types. We must find a deletion set after which some order
avoids them. For example, forbidding type $3$ requires the
later neighbors of each vertex to form a clique. Such an order
is a \emph{perfect elimination order} and exists precisely for
chordal graphs. Forbidding type $5$ makes the orientation from
earlier to later transitive. Type $2$ plays the same role in
the complement. Forbidding both gives permutation graphs.
Distinct masks can describe the same graph class.

\begin{theorem}[Deletion for ordered triples]\label{intro:masks}
For every one of the $256$ masks, vertex deletion to the
corresponding graph class admits deterministic $\rateK$
search and a deterministic polynomial kernel for the same mask.
\end{theorem}
\noindent
The point of the classification is the coverage of all
masks. For $65$ the class is universal or has bounded order.
Another $158$ have bounded forbidden induced subgraphs, so
the known fixed-rank Hitting Set algorithms apply directly
\cite[Corollary~6.17]{after}. Among the remaining $33$,
there are $24$ single-orientation masks, the permutation
mask, and four masks each for chordal graphs and forests
in the two polarities. The orientation cases may have
additional bounded obstructions. The dictionary on
page~\pageref{ori:codes} and Corollary~\ref{ori:256}
include the interval, proper interval and bipartite
permutation consequences. For the kernel return to a
fixed target see Theorem~\ref{ori:maskrule}.

\paragraph{A different ordering test.}
A graph is distance-hereditary if distances are preserved in
every connected induced subgraph. Theorem~\ref{dh:main} gives
deterministic $\rateK$ search. For a set $P$ of $p$ vertices
eligible for deletion, Theorem~\ref{dh:point} constructs in polynomial
time a graph $G'$ of order $O((p+1)^5)$ with $G'[P]=G[P]$.
For \emph{every} $X\subseteq P$, $G-X$ is distance-hereditary
if and only if $G'-X$ is. The reduction can therefore be used
before a second test chooses $X$.

\paragraph{Several orders on one graph.}
A chordal comparability graph needs both a perfect elimination
order and a transitive orientation. These may use different
orders of the same surviving vertices.

\begin{theorem}[Intersections]\label{intro:intersection}
For any fixed family of ordered-triple masks,
deletion to the intersection of their graph
classes admits deterministic $\rateK$ search
and a polynomial kernel.
\end{theorem}
\noindent
See Theorem~\ref{dt:main} and Corollary~\ref{dt:intersection}.
If a single order is required, forbid the union of the masks.

\paragraph{One budget for different graphs.}
An input object has a \emph{name}. Deleting it, also called
\emph{buying} it, costs one and removes every occurrence.
If test $i$ may delete the names $V_i$, a fixed allowance $a\ge0$
gives the overlap parameter
\begin{equation}\label{intro:surplus}
 s_a=\max_I\left(\sum_{i\in I}|V_i|-
       \left|\bigcup_{i\in I}V_i\right|-a|I|\right).
\end{equation}
We include the empty subfamily. Each repetition matters because
an exchange has to keep the same decision in every graph that
reads it. With two tests $s_0=|V_1\cap V_2|$. For arbitrary
mixtures of masks we obtain deterministic $2^{o(k+s_a)}N^{O(1)}$
search and a polynomial kernel in $k+s_a$
(Theorems~\ref{ori:batch} and~\ref{ori:batchkernel}).

\clearpage
\subsection{When the number of shared vertices is unrestricted}
\label{intro:sharing}
Any number of interval and chordal inputs can share an arbitrarily
large clique, with different private neighborhoods in every graph.
We can still use $k$ alone. What about other shared graphs?

A vertex is shared in a test if its deletable name occurs in
another test. For each allowed mask fix a hereditary family
$\mathcal A$ for the graph induced by the shared vertices in
the \emph{input}. The private part is unrestricted. The cut rank
is the rank over $\mathbb F_2$ of the adjacency matrix between
the two parts.

\begin{theorem}[A boundary for shared orders]\label{intro:boundary}
In either column of the table, if every allowed
mask meets its stated condition, the simultaneous
deletion problem has deterministic $\rateK$ search
and a deterministic polynomial kernel in $k$.
Failure of any required condition makes the
problem $\mathsf{W[2]}$-hard parameterized by $k$.
\end{theorem}

\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}rZ{.39\linewidth}Z{.225\linewidth}Z{.266\linewidth}@{}}
\toprule
Masks & Target & Arbitrary crossings & Cut rank at most fixed $r\ge1$\\
\midrule
$223$ & Universal, bounded order or finite obstructions
       & None & None\\
$15$ & Chordal, interval, proper interval, bipartite,
bipartite permutation, forest, caterpillar forest or linear forest
       & Bounded $\alpha$ & Bounded induced paths\\
$15$ & Complements of these classes & Bounded $\omega$
       & Bounded induced paths in the complement\\
$3$ & Comparability, cocomparability or permutation
       & Bounded order & Bounded induced paths in both polarities\\
\bottomrule
\end{tabular}
\end{center}

The first row combines the $65$ and $158$ masks of
Theorem~\ref{intro:masks}. The other rows divide the remaining
$33$ by the required promise. Bounds on independence number
$\alpha$, clique number $\omega$ and induced path length refer
to $\mathcal A$ (Theorems~\ref{si:classification} and~\ref{ori:maskfamily}).
In the interval and chordal kernel, Theorem~\ref{si:kernel}
even permits the independence bound to be imposed on the
\emph{surviving} shared vertices. Section~\ref{first:cross}
explains the path condition.

\subsection{Fixed targets defined by minors or logic}\label{intro:families}
We next impose a structural condition on the graph left after
deletion. In both results the input may have unbounded treewidth.

\begin{theorem}[Fixed minor-closed targets]\label{intro:minor}
For every fixed minor-closed class $\mathcal C$, we can delete
vertices, edges or both to reach $\mathcal C$ in deterministic
$\rateK$ time. We find a minimum set through budget $k$ among
the eligible vertices and edges of an arbitrary input graph.
\end{theorem}
\noindent
The excluded minors may be disconnected. For example,
forbidding $K_3$ gives Feedback Vertex Set, and forbidding
$K_5$ and $K_{3,3}$ gives Vertex or Edge Planarization~\cite{mc:graph}
according to the permitted purchases. Theorem~\ref{mc:mixed}
charges one per deleted object. For unit-cost vertex
deletion with every vertex eligible, Theorem~\ref{mk:thm:main}
gives a polynomial kernel.

\paragraph{Counting at bounded treewidth.}
Fix any class of bounded treewidth
defined by a counting monadic second-order sentence with
edge-set quantification. This class need not be hereditary.
For instance, the graph left after deletion may have to be a
single tree. We give a polynomial kernel for decision and
compute the number of deletion sets of every size
$0,\ldots,k$ in deterministic $\rateK$ time
(Corollary~\ref{hw:poly} and Theorem~\ref{hw:allprices}).
\clearpage
\section{Cuts, parity and the deletion budget}\label{first:cuts}

An \emph{odd cycle transversal} (OCT) is a set of vertices
whose deletion makes the graph bipartite. Edge Bipartization
deletes edges instead. Multiway Cut separates every pair of
distinct terminals. For a star with $r\ge2$ protected leaves,
one deletion at the center suffices, but we need $r-1$ edges.
Thus a bound on the terminal count in terms of the edge
optimum need not carry over to the vertex optimum.

\begin{theorem}[Bipartization and separation]\label{intro:parity}
Each of \prob{Odd Cycle Transversal}, \prob{Edge Bipartization},
\prob{Edge Multiway Cut} and \prob{Vertex Multiway Cut}
admits deterministic $\rateK$ search. The Multiway Cut
algorithms allow an arbitrary number of protected terminals.
\end{theorem}
\noindent
These bounds address questions in \cite[Section~13]{after}.
See Theorems~\ref{A:thm:main}, \ref{A:thm:quant}
and~\ref{multi:exact}. We work out ordinary OCT in
Section~\ref{ov:network}. For each affordable boundary coloring
we need one minimum cut. Which of its vertices may we exchange
if another constraint inspects the deletion set?

\paragraph{Exactly one or at most one?}
A deletion bit is one when its object is deleted. Fix a finite
language $\Gamma$ of Boolean relations on these bits.
The constraints may overlap, repeat variables, use constants
and pin bits to prescribed values. Each object is charged once.

Identify an allowed tuple with its set of one-positions.
A position is \emph{free} if it can be added to any allowed
row while keeping the row allowed. A relation passes the
\emph{increase test} if for every two allowed rows $U\subseteq V$
all positions of $V\setminus U$ are free. A language passes
if all its relations do. Thus any increase witnessed between
two nested rows is safe in every row. Section~\ref{ov:rules}
explains when we can also drop an old deletion.

For exactly-one the only allowed rows are $\{1\}$ and $\{2\}$.
The test holds because neither contains the other. Relaxing the
rule to at-most-one adds $\varnothing$. Now
$\varnothing\subset\{1\}$, yet adding position $1$ to
$\{2\}$ is forbidden.

\begin{theorem}[Local constraints]\label{main:cuts}
Consider OCT, Edge Bipartization, or edge or vertex
separation of two protected terminals, with constraints
from $\Gamma$. If every relation passes the increase test,
the problem admits a deterministic polynomial kernel
with $k'\le k$ and deterministic $\rateK$ search.
Otherwise $t$-Clique on an $n$-vertex graph reduces
in polynomial time to the problem with budget
$O(t^2\log(n+2))$.
\end{theorem}
\noindent
The classification is due to Theorem~\ref{A:thm:main}
and Corollary~\ref{R:cor:graphs}. Unconstrained two-terminal
separation is polynomial by flow. For the $33$ masks with
long obstructions the same test applies. For the $158$ finite
cases the criterion is Boolean mergeability
(Theorem~\ref{ori:maskrule}).

\paragraph{When the pairs must be edges.}
In Independent OCT an at-most-one constraint is imposed on
the ends of each input edge. A reduction for arbitrary pairs
could use nonedges. The following reduction respects adjacency.

\begin{theorem}[Independent deletions]\label{main:ind}
For \prob{Independent Odd Cycle Transversal} and separation
of two protected terminals by an independent vertex set
there is a polynomial-time reduction from $t$-Clique on
$n$ vertices with budget $O(t\log(n+2))$.
For Independent OCT we may supply an independent
solution of size $k+1$ and an ordinary OCT of size
at most $\min(k,4t)$. For the separator problem the
input may be bipartite with both terminals on the
same side.
\end{theorem}

\clearpage
\paragraph{Why a logarithmic budget matters.}
Independent OCT is already known to be FPT~\cite{marx}.
What Theorems~\ref{main:cuts} and~\ref{main:ind} constrain is
the running time. In both reductions from $t$-Clique we have
$K\le f(t)\log_2(n+2)$ for a polynomial $f\ge1$.
A running time $2^{g(K)}N^{O(1)}$ with effective
$g(K)=o(K)$ gives a computable threshold for rate $1/f(t)$.
Above it,
\[
                 2^{g(K)}\le 2^{K/f(t)}\le n+2 .
\]
Below it the exponential factor is bounded by a computable
function of $t$. This would put Clique in FPT. The dependence
of $K$ on $n$ precludes reading the reduction itself as a
parameterized hardness proof. The implication from a deterministic
polynomial compression to $\compbar$ uses a separate argument
(Lemma~\ref{hard:lemma}). For the reductions on actual input edges
see Section~\ref{A:sec:independent}.

\section{What may the deleted vertices induce?}\label{first:sides}
Take $F=K_2$ and forbid $F$ on the deleted vertices.
If the deletion must hit every cycle, we obtain Independent
Feedback Vertex Set, with deterministic subexponential search
and a polynomial kernel. If it need hit only odd cycles, we
obtain Independent OCT, with the implications above.
The next theorem specifies how far this distinction extends.

\begin{theorem}[The deleted side]\label{front:sides}
Require $G[X]\in\mathcal D$ for the deleted set $X$,
where $\mathcal D$ is a fixed hereditary class.
\begin{enumerate}
\item For OCT let $\mathcal D$ be proper, hereditary and recognizable
in polynomial time. If it excludes some edgeless graph, all feasible
sets can be enumerated in polynomial time. If it includes every
edgeless graph, there is a reduction from $t$-Clique on $n$ vertices
with output budget $O_{\mathcal D}(t\log(n+2))$.
\item For Feedback Vertex Set let $\mathcal D$ consist of the
graphs excluding a fixed nonempty graph $F$ as an
induced subgraph. The positive patterns are edgeless graphs,
cliques, $P_3$, and an edge or a $P_3$ together with one
isolated vertex. For ordinary subgraph exclusion the positive
patterns are all disjoint unions of cliques and stars. In the positive cases the constructions
give deterministic polynomial kernels and deterministic $\rateK$
search. The other cases admit Clique reductions with logarithmic
dependence on $n$ in the budget.
\end{enumerate}
\end{theorem}
\noindent
For $F=2K_2$ even the choice between induced and ordinary
containment matters. The proofs are in
Sections~\ref{chap:octside} and~\ref{chap:fvsside}.

\paragraph{What makes an instance small enough?}
For OCT we will test a list of $p$ candidates using $O(p+1)$
Boolean variables. Even a large component outside the list
adds no variables. For orientations, writing down an arbitrary
order of $p$ vertices can already take $\Theta(p\log p)$ bits.
There we test short descriptions of parts of the order together
by Boolean contraction. Section~\ref{hyp:catalogue} states the
numerical inputs. We start with the part common to these
arguments. Which optimum must the list contain?
\clearpage
\unit{overview}{Technical overview}
\section{Which deletions may we move?}\label{first:exchange}

Take $k$ internally disjoint paths $s,a_i,b_i,c_i,t$ and no other
edges. The terminals $s,t$ must stay. A minimum vertex cut has
size $k$ and chooses one internal vertex on each path.
We could find one such cut by always choosing $b_i$.
Suppose, however, that a second test will inspect which vertices
of $A=\{a_1,\ldots,a_k\}$ we delete.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,inner sep=1.6pt]
 \fill[tint,rounded corners=3pt] (1.02,-1.34) rectangle (3.95,1.34);
 \foreach \i/\y/\pos in {1/.72/above,2/-.72/below}{
   \draw[ink,semithick] (0,0)--(1.65,\y)--(3.35,\y)--(5.05,\y)--(6.7,0);
   \fill[ocean] (1.65,\y) circle (3pt);
   \fill[ink] (3.35,\y) circle (2.65pt);
   \draw[dim,fill=white] (5.05,\y) circle (2.75pt);
   \node[\pos=3pt,text=ocean] at (1.65,\y) {$a_{\i}$};
   \node[\pos=3pt] at (3.35,\y) {$b_{\i}$};
   \node[\pos=3pt] at (5.05,\y) {$c_{\i}$};
 }
 \fill[ink] (0,0) circle(2.7pt) (6.7,0) circle(2.7pt);
 \node[left=4pt] at (0,0) {$s$};
 \node[right=4pt] at (6.7,0) {$t$};
 \draw[mist] (7.65,-1.25)--(7.65,1.25);
 \node[anchor=west,font=\small\bfseries] at (7.97,1.03) {Eligible per path};
 \node[anchor=east,font=\small\bfseries] at (14.34,1.03) {Minima};
 \foreach \y/\z/\q in {.42/{a_i,b_i,c_i}/{3^k},-.22/{a_i,b_i}/{2^k},-.87/{b_i}/{1}}{
  \node[anchor=west] at (7.97,\y) {$\z$};
  \node[anchor=east] at (14.34,\y) {$\q$};
 }
\end{tikzpicture}
\par\smallskip
\parbox{.94\linewidth}{\small\color{dim}
Two paths are shown. The counts on the right are for $k$ paths
before imposing an outside rule. The shaded list keeps every
possible decision on $A$. The last row keeps only the cut value.}
\end{center}

For $k=2$ require exactly one of $a_1,a_2$ to be deleted.
Try moving each deletion to the middle of its path.
\[
   \{a_1,c_2\}
    \ \xrightarrow{\text{move }c_2}\
   \{a_1,b_2\}
    \ \xrightarrow{\text{move }a_1}\
   \{b_1,b_2\}.
\]
All three sets separate $s$ from $t$. The first move also keeps the
outside rule true. The second leaves both observed vertices in the
graph and violates the rule.

\paragraph{Locate.}\label{lpe:example}
Without knowing the rule, take $L=A\cup\{b_1,\ldots,b_k\}$.
Only vertices in $L$ are eligible for deletion. The $c_i$ still
belong to the graph. Actually removing them would already
disconnect $s$ and $t$, at no cost.

\paragraph{Preserve.}
For a minimum cut $X$, let $U=X\cap A$ be its \emph{trace} on $A$.
Since $X$ chooses one vertex per path, replacing each $c_i\in X$
by $b_i$ gives the representative
\[
          X_U=U\cup\{b_i:a_i\notin U\}\subseteq L,
          \qquad |X_U|=k,\qquad X_U\cap A=U .
\]
Thus the same list works for every rule on $A$, even one that
chooses a single trace and disallows all others.

\paragraph{Evaluate.}
If a trace $U$ incurs a cost $g(U)$, possibly infinite, the best
total cost among cuts of size at most $k$ is
$k+\min_{U\subseteq A}g(U)$. There are still $2^k$ terms.
A fast test will need some structure in $g$.

For counting, one representative per trace loses information.
Every path missed by $U$ allowed two choices, $b_i$ and $c_i$,
so $X_U$ stands for $2^{k-|U|}$ minimum cuts. Summing over
all traces gives $3^k$. A reduction that uses each representative
once would give $2^k$.

\medskip
\noindent
These are the three questions of \emph{Locate, Preserve, Evaluate}
(LPE). In the example we answered them by first asking what
the other test can see. That question determines which exchanges
are safe.

\clearpage
\subsection{One family chosen before the query}\label{ov:family}

Let $\mathcal R$ be the feasible repairs of cost at most $k$
and let $\sigma(X)$ be the information about a repair $X$
available to the outside test. In the example $\sigma(X)=X\cap A$.
With $c(X)$ denoting the cost, put
\[
 p(u)=\min_{\substack{X\in\mathcal R\\\sigma(X)=u}}c(X),
 \qquad
 p_L(u)=\min_{\substack{X\in\mathcal R,\;X\subseteq L\\\sigma(X)=u}}c(X).
\]
The minimum of an empty family is $\infty$. Both minima use the
original budget. On the paths $p_L(U)=p(U)=k$ for every $U$.

\begin{proposition}[Preserving an outside choice]\label{front:outside}
For a family $\mathcal L$ of lists the following are equivalent.
\begin{enumerate}
\item For every observation $u$ of finite price there is a list
$L\in\mathcal L$ with $p_L(u)=p(u)$.
\item For every outside cost $g$ on the observations, taking
nonnegative integer values or $\infty$, the optimum of
$c(X)+g(\sigma(X))$ over $\mathcal R$ is the same when we
require $X\subseteq L$ for some $L\in\mathcal L$.
\end{enumerate}
\end{proposition}
\begin{proof}
The unrestricted and restricted values, respectively, are
\[
       \min_u\bigl(p(u)+g(u)\bigr)
       \quad\text{and}\quad
       \min_u\bigl(\min_{L\in\mathcal L}p_L(u)+g(u)\bigr).
\]
Always $p_L(u)\ge p(u)$. Condition~(1) gives equality after
minimizing over $L$, including when $p(u)=\infty$. Conversely
set $g$ to zero at one specified $u$ and to infinity elsewhere.
Equality of the two values forces some list to attain $p(u)$
whenever $p(u)$ is finite.
\end{proof}

The construction receives the instance and the budget.
The proof may then fix a cheapest repair for $u$ and move it to
a list of the family. The algorithm never needs to identify
the successful list. Different observations may use different lists.

\paragraph{When the question itself changes.}
In OCT a boundary coloring will choose the sources and sinks
of a network. It changes the feasible family $\mathcal R_q$ of
cuts. For each query $q$, let $\lambda(q)$ be its minimum price.
The order of the quantifiers is
\[
 \underbrace{\exists\,\mathcal L}_{\text{construct once}}\quad
 \underbrace{\forall q\text{ with }\lambda(q)\le k}_{\text{choose the query}}\quad
 \underbrace{\exists L\in\mathcal L\ \exists C\in\mathcal R_q:
        C\subseteq L,\quad |C|=\lambda(q)}_{\text{certify coverage}} .
\]
In Proposition~\ref{front:outside} the feasible family stays fixed
and only $g$ varies. Here we compare prices separately for each $q$.

\paragraph{How short is short?}
A family of \emph{linear lists at every fixed rate} has a deterministic
construction, for each fixed $\epsilon>0$, taking
$O_\epsilon(2^{\epsilon k}N^c)$ time in total. Each list has
at most $C_\epsilon(k+1)$ members. The input exponent $c$ is
independent of $\epsilon$. We may pay a large constant $C_\epsilon$
to make the coefficient of $k$ in the time exponent small.

The proposition explains what to preserve. It gives no list
construction. Theorems~\ref{lc:theorem} and~\ref{A:thm:exchange}
give sufficient conditions for such constructions.
Theorem~\ref{g:common} concerns their composition.
We now use a cut-list theorem as a black box, solve OCT with it,
and then open the box.
\clearpage
\section{One network for all boundary colorings}\label{ov:network}

Insert the vertices one at a time, as in iterative compression~\cite{reed}.
An odd cycle transversal of size at most $k$ on the preceding prefix
together with the new vertex gives a transversal $M$ of size at most
$k+1$ on the current graph $G$. Can we find one of size at most $k$?
If we fail, the full graph has no solution, since every OCT restricts
to one on the prefix.

\paragraph{Requests for a flip.}
Write $A$ for any vertices whose deletion bits a later test will
inspect. Take $A=\varnothing$ throughout ordinary OCT. Put
\[
                  T=M\cup A,\qquad H=G-T .
\]
Fix a proper two-coloring $b$ of $H$. After deleting some vertices
of $H$, the coloring on each remaining component must be either $b$
or its reversal. Call the bit distinguishing the two choices its
\emph{flip}. If $u\in T$ survives with color $i$, an edge to a
surviving $v\in H$ prescribes the flip
\[
                 f(u,i,v)=1\oplus i\oplus b(v).
\]
We must separate the vertices requesting zero from those requesting
one. If a vertex receives both requests, it must be deleted.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.05cm,y=1cm,every node/.style={font=\small}]
\draw[thick] (1.4,0)--(2.7,.78)--(4,0)--(2.7,-.78)--cycle;
\draw[thick] (4,0)--(5.3,.78)--(6.6,0)--(5.3,-.78)--cycle;
\foreach \x/\y in {1.4/0,6.6/0,4/0}
 \draw[fill=white] (\x,\y) circle(3pt);
\foreach \x/\y in {2.7/.78,2.7/-.78,5.3/.78,5.3/-.78}
 \fill[ink] (\x,\y) circle(3pt);
\draw[citered,line width=1pt] (3.855,-.145)--(4.145,.145) (3.855,.145)--(4.145,-.145);
\node[above=5pt] at (4,0) {$c$};
\node[below=3pt] at (1.4,0) {$a$};
\node[below=3pt] at (6.6,0) {$e$};
\draw[linkblue,->,thick] (.10,0)--(1.25,0);
\draw[linkblue,->,thick] (6.75,0)--(7.90,0);
\node[left] at (.1,0) {flip $0$};
\node[right] at (7.90,0) {flip $1$};
\end{tikzpicture}
\caption{One query on a bipartite remainder. The light and dark vertices
give the baseline coloring. Every undirected edge stands for two
opposite arcs. Deleting $c$ lets the components containing $a$ and $e$
choose their flips independently.}\label{fig:request}
\end{figure}

\paragraph{The algorithm builds one network.}
Direct each edge of $H$ both ways. For each $u\in T$ and each
$i\in\{0,1\}$ introduce a protected source and a protected sink.
For each neighbor $v$ of $u$ in $H$, add an arc from this source
to $v$ if $f(u,i,v)=0$, and from $v$ to this sink if $f(u,i,v)=1$.
All $4|T|$ ports and all arcs are now fixed.

\paragraph{The proof chooses a query.}
Delete $D_q\subseteq T$ and properly color $G[T-D_q]$. Activate
the two ports of the chosen color at each survivor and no ports
at deleted vertices. A set $C\subseteq V(H)$ separates the active
sources from the active sinks exactly when the coloring extends
over $H-C$. Indeed, a path from source to sink witnesses conflicting
requests in a component. In their absence use the requested flip
in each component, choosing either flip if there is no request.

Put $K=k+1$. In ordinary OCT, $T=M$, so there are at most
$4K$ ports. Theorem~\ref{A:thm:cut} therefore gives linear lists
at every fixed rate \emph{before} we choose $q$.
Let $\lambda(q)$ be the minimum cut size. For every $q$ with
$|D_q|+\lambda(q)\le k$, some list $L\subseteq V(H)$ contains
a cut $C$ of size $\lambda(q)$. Thus
\[
            D_q\cup C\ \subseteq\ \underbrace{T\cup L}_{P} .
\]
Each $P$ is a list of eligible deletions in $G$. We have yet to test
one without trying all $3^{|T|}$ boundary assignments.

\clearpage
\section{From a cut list to an algorithm and a kernel}\label{ov:first}
Why does it suffice to test the lists $P=T\cup L$? Fix any OCT
$X$ of size at most $k$ and a coloring of $G-X$. They induce
a query $q$ with $D_q=X\cap T$ and $\lambda(q)\le |X-T|$.
Replacing $X-T$ by a listed minimum cut gives an OCT of no
greater size. Conversely any OCT we find on a list works in $G$.
We can now fix one $P$ of size $p$ and forget the query.

\paragraph{Eliminating the protected graph.}\label{ov:ocost}
Every component $B$ of $G-P$ must stay. It is bipartite because
$M\subseteq P$. For $u\in P$ let $x_u$ say whether we delete
$u$, and let $z_u$ give its color if it stays.
For two edges $uv,u'v'$ from $P$ into $B$, the two requests for
the flip of $B$ must agree if both endpoints in $P$ survive.
Equating the requests gives
\[
  x_u\ \lor\ x_{u'}\ \lor\
              [\,z_u\oplus z_{u'}=b(v)\oplus b(v')\,] .
\]
This includes $u=u'$. A vertex seeing both colors in $B$ must
go. Keep also the inequality of colors on each surviving edge of
$G[P]$. These conditions suffice. In each component all requests
agree, so the same extension argument as before colors the rest.

\begin{center}
\begin{minipage}[c]{.30\linewidth}\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \draw[thick,ocean] (0,0)--(1.43,.75)--(2.86,0);
 \draw[thick,ink] (0,0)--(.91,-.75)--(1.95,-.75)--(2.86,0);
 \foreach \x/\y in {1.43/.75,.91/-.75,1.95/-.75}
  \draw[dim,fill=white] (\x,\y) circle (2.8pt);
 \fill[ocean] (0,0) circle (3pt) (2.86,0) circle (3pt);
 \node[left=2pt] at (0,0) {$u$};
 \node[right=2pt] at (2.86,0) {$u'$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.66\linewidth}
\small\color{dim}
Only $u,u'$ are on the list. The upper path requires equal colors
and the lower path requires opposite colors. Each path by itself
allows both endpoints to stay. Together they force $x_u\lor x_{u'}$.
\end{minipage}
\end{center}

\paragraph{Search.}
Use three indicators per listed vertex for the states deleted,
retained in color zero and retained in color one. Require exactly
one. Each parity condition forbids two state pairs, each by one
binary clause. A balanced tree of binary adders checks the budget
using $O(p+1)$ more variables (\S\ref{A:sec:search}). The resulting
3-CNF has $O(p+1)$ variables. \emph{No component outside the list
needs a variable.}

Theorem~\ref{hyp:sat} tests the formula in $2^{o(p)}N^{O(1)}$ time.
Fixing variables one at a time recovers the OCT for the next prefix.
With $p\le C_\epsilon(k+1)$ we spend, over all lists and prefixes,
\[
                     2^{\epsilon k+o_\epsilon(k)}N^{O(1)} .
\]
Proposition~\ref{g:three} combines these algorithms into one
subexponential algorithm. A list of size $k^{10}$ would
give only an $o(k^{10})$ exponent from the same test.

\paragraph{Polynomial preprocessing.}
The prefix algorithm gives no polynomial time bound. A
polynomial-time routine~\cite{kmrs,cover} rejects or gives an
ordinary OCT $M$ of size $O((k+1)^2)$. Use the same network with
Lemma~\ref{A:lem:cover}, which gives \emph{one} polynomial-size
list containing a minimum cut for every affordable query.
Again adjoin $T$ and eliminate $G-P$.

This time represent inequality by an edge and equality by a path
of length two with a protected middle vertex. Enforce inconsistent
self-pairs by forcing the corresponding deletion. There are at
most two relations per pair. A protected middle vertex can be
simulated by $k+1$ independent copies with the same neighbors,
since at least one survives. This yields a graph of polynomial
order (\S\ref{A:sec:kernel}).
\clearpage
\section{How can we find a cut without its query?}\label{ov:batch}

Here is the part we used as a black box. The polynomial cover
of Lemma~\ref{A:lem:cover} first reduces the set of possible
deletions to $K^{O(1)}$ vertices. We can bypass the rest, keeping
reachability through them. Our goal is to reduce this set further,
to $O_\epsilon(K)$ vertices on each branch. Throughout, $K=k+1$
and we may assume $k\ge 1$.

\paragraph{The invariant.}
A branch keeps two sets of pins $P^+,P^-$ requiring and forbidding
deletions, respectively. Write $U$ for the unpinned vertices.
Fix an affordable query \emph{for the proof}. A branch is viable if
some minimum cut for this query respects its pins. We need each
viable branch that we expand to have a viable child. At the end
we output $P^+\cup U$. Different queries may follow different branches.

Let $\mathcal C$ be the minimum cuts still available on a viable
branch. How many vertices of a batch $D\subseteq U$ must we keep
eligible? The answer is
\[
       f(D)=\min_{C\in\mathcal C}|C\cap D|,\qquad
       I=\{v\in U:f(\{v\})=1\}.
\]
The vertices in $I$ are compulsory. Even outside $I$ we cannot
simply forbid every vertex that can individually be spared.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,inner sep=1pt]
 \draw[ink,semithick] (0,0)--(5.1,0);
 \foreach \x/\t in {0/s,5.1/t} {
   \draw[fill=white,ink] (\x,0) circle(3pt);
   \node[below=5pt] at (\x,0) {$\t$};
 }
 \foreach \x/\t in {1.7/u,3.4/v} {
   \fill[ocean] (\x,0) circle(3pt);
   \node[below=5pt] at (\x,0) {$\t$};
 }
 \node[above=6pt,font=\small,text=dim] at (2.55,0) {Only $u,v$ are eligible};
 \node[anchor=west] at (6.2,.27) {$f(\{u\})=f(\{v\})=0,$};
 \node[anchor=west] at (6.2,-.35) {$f(\{u,v\})=1.$};
\end{tikzpicture}
\end{center}

\paragraph{An exchange at a minimum cut.}
Remove the required vertices and bypass the forbidden ones.
Residual minima are exactly the remaining parts of the cuts in
$\mathcal C$. Split each ordinary vertex into an input and an output
joined by a unit arc. Connect a common source and sink to the
active ports in the appropriate directions. Give all other arcs,
including these connections, capacity $K+1$.

A source shore contains the source and excludes the sink. Its cost
is the capacity leaving it. By submodularity minimum shores are
closed under union and intersection. Write $W(Z)$ for the vertices
whose unit arcs leave a minimum shore $Z$. Let $Z_0$ be the
smallest minimum shore and put $W=W(Z_0)$. Every minimum shore
contains all inputs of $W$.

For each optional $w\in W$, some minimum cut avoids $w$.
Its shore must contain the output of $w$ as well. Take the
smallest minimum shore $Z_w$ containing that output. The exchange
from $Z_0$ to $Z_w$ loses and gains equally many vertices,
\[
               L_w=W\setminus W(Z_w),\qquad
               G_w=W(Z_w)\setminus W .
\]
Every minimum avoiding $w$ also avoids \emph{all} of $L_w$,
since its shore contains $Z_w$ and hence their outputs.
Thus requiring any $u\in L_w$ forces $w$. This implication
pays for the case of many overlapping exchanges.

\clearpage
\subsection{From a pair bound to deterministic lists}\label{ov:discard}
At scale $a=\lfloor\log_2(|U|/K)\rfloor$ use the threshold
$h=(a+1)^3$. If some $u$ belongs to at least $h$
sets $L_w$, pinning $u$ into the cut keeps $W$ available and
makes at least $h$ optional vertices compulsory. The new compulsory members stay compulsory or
pinned, so at most $K/h$ such steps fit at this scale.
Otherwise
\[
                   \sum_w |G_w|=\sum_w |L_w|\le hK .
\]
For every $v\in G_w$, charge one unit to the pair $\{w,v\}$.
Denote the resulting pair weights by $a_{uv}$.

Take any $D\subseteq U\setminus I$. The union
$Z_D=Z_0\cup\bigcup_{w\in W\cap D} Z_w$ is a minimum shore.
It loses every vertex in $W\cap D$. For $v\in D$ still cut by
$Z_D$, its input belongs to a constituent shore but its output
belongs to none. Since $v\notin W$, some $w\in W\cap D$ has
$v\in G_w$. Thus
\[
          f(D)\le |D\cap W(Z_D)|
          \le \sum_{\{u,v\}\subseteq D}a_{uv}.
\]

\paragraph{What does the algorithm know?}
It has the network and its current pins. It knows neither the
active ports nor $I$, the shores, the weights or $f$. It tries
short sequences of pins, including the empty sequence. The
preceding argument guarantees a branch reaching the pair bound
or the next smaller scale. In the first case proceed as follows.

\begin{enumerate}[label=\textnormal{(\roman*)}]
\item \emph{Cover the compulsory vertices.}
Write $x=|U|$. While $x$ is a sufficiently large multiple of $K$,
try sets $B\subseteq U$ of size at most $x/2$ from a family
guaranteed to contain some $B\supseteq I$.
Section~\ref{A:sec:cuts} gives a family of polynomial systems.
In one system, polynomials of degree at most four in $O(K)$
common variables have nonzero support $I$ at some setting.
For each system apply Lemma~\ref{S:lem:basis}, which needs no
such setting as input. Section~\ref{ov:support} illustrates why.

\item \emph{Enumerate samples.}
Outside each $B$, enumerate a polynomial-size pairwise independent
sample space of density $\rho$. For the choice $B\supseteq I$,
\[
 \mathbb E|D|\ge\rho x/2,\qquad
 \operatorname{Var}(|D|)\le\rho x,\qquad
 \mathbb E f(D)\le \rho^2hK .
\]
Each charge needs both endpoints. This extra factor of $\rho$
is the saving. For $\rho x$ large enough, Chebyshev's and Markov's
inequalities give a sample with $|D|\ge\rho x/4$ and
$f(D)\le4\rho^2hK$.

\item \emph{Guess the exceptions.}
Try each $J\subseteq D$ of size at most $4\rho^2hK$.
Forbid $D\setminus J$ and leave $J$ unpinned.
For a cut $C$ attaining $f(D)$, the branch $J=C\cap D$ keeps
$C$ available. Only the proof chooses $C$.
\end{enumerate}

\noindent
Take $\rho=\Theta(h^{-2})$. Each successful sampling round discards a
fraction $\Omega(\rho)$ of $U$. In $O(1/\rho)$ rounds we spend
$O(K/h)$ pins and exceptions. Theorem~\ref{A:thm:exchange}
bounds all choices, including those of $B$. Stopping at a
sufficiently large constant multiple of $K$ makes the total
exponent at most $\epsilon K$ up to polynomial factors.
\clearpage
\section{Which extra decisions must a list preserve?}\label{ov:rules}

Return to OCT. Suppose a Boolean formula from Theorem~\ref{main:cuts}
can test the deletion bits. The paths on page~\pageref{first:exchange}
suggest keeping every bit the formula reads. But it might read
the entire graph. We will find a small set $A$ on which to insist
that the replacement $X'$ of a feasible $X$ satisfies
\begin{equation}\label{ov:trace}
                    X'\cap A=X\cap A .
\end{equation}
What lets us forget the other bits?

\paragraph{Reducing the observation to positive clauses.}
Assume the language passes the increase test. Replace each relation
by its upward closure, the rows containing some allowed row.
It is expressible by positive clauses of bounded width. For instance, exactly-one on $u,v$ gives $u\lor v$.
Every original solution hits every clause.

Suppose $Y\subseteq X$ still hits every clause. On each scope
the new row lies between an allowed row and the old allowed row.
The increase test says that all positions in the difference
of the two allowed rows are free. Starting from the lower row
we may thus add the positions needed to get the row of $Y$.
In particular $Y$ satisfies the original formula and agrees
with $X$ at all nonfree positions (Lemma~\ref{R:lem:core}).
We can also add any vertices having only free occurrences.

\paragraph{What the algorithm gets.}
Given just the clauses of width at most $b$ and the budget $k\ge1$,
Lemma~\ref{S:lem:positive} constructs a family of sets $A$ such that
\[
 \forall X\text{ hitting the clauses with } |X|\le k\quad
 \exists A\text{ in the family such that }X\cap A\text{ still hits every clause}.
\]
For any $1\le j\le k$ the bounds are
\[
       |A|=O_b\bigl(k(k/j)^{b-1}\bigr),\qquad
       \text{total time }2^{O_b(j\log(2k/j))}\poly(N+k).
\]
At $j=1$ one polynomial-size set suffices in polynomial time.
At $j=\lceil\delta k\rceil$ each set has size $O_{b,\delta}(k)$
and the coefficient of $k$ in the exponent tends to zero with $\delta$.
Neither construction takes $X$ as input.

\paragraph{Using $A$.}
For each offered $A$ protect every vertex outside $A$ having
a nonfree occurrence. Put $T=M\cup A$ and run the network
construction from Section~\ref{ov:network}, bypassing protected
interior vertices. For the proof fix a feasible $X$, take a
successful $A$ and set $Y=X\cap A$. The protections respect $X$
because $Y$ agrees with $X$ at nonfree positions. Fix the query
of $X$ on $T$ and replace the interior deletions by a minimum cut
on a list. The resulting $X'$ has size at most $|X|$ and satisfies
\eqref{ov:trace}. It adds to $Y$ only vertices whose occurrences
are free. This proves feasibility for the original formula.

We evaluate the original rules on $P=T\cup L$ with all bits
outside $P$ set to zero. In the search algorithm only the last
call uses the rules. A prefix can violate them even if the
full graph admits a solution. In particular we never enumerate
the possible traces on $A$. The Boolean formula tests them
together.

\clearpage
\subsection{Locating the unknown hits}\label{ov:support}
For every unknown hitting set $X$ of size at most $k$, some list
must contain a minimal hitting set $S\subseteq X$. As on
page~\pageref{ov:discard}, we cover all small supports at once.

\paragraph{From hits to a polynomial support.}
Give the $m$ vertices distinct names $t_v\in\{1,\ldots,m\}$.
Write $Q$ for a polynomial of degree at most $k$ with $k+1$
unknown coefficients. For each vertex $v$ and clause $D$ containing
it, form the polynomial in these coefficients
\[
                       \prod_{u\in D-\{v\}}Q(t_u).
\]
Its degree is at most $b-1$. For the proof take a minimal hitting
set $S\subseteq X$ and set $Q(z)=\prod_{u\in S}(z-t_u)$.
The displayed product is nonzero exactly when $v$ is the sole
hit of $D$ in $S$. Every $v\in S$ has such a clause by minimality.

For clause $i$ weight its product by $B^i$, where
$B=2+(m+1)^{k(b-1)}$, and sum at each vertex to get $p_v$.
The products at this evaluation are integers of magnitude less
than $B$. Divide by the weight of the first nonzero term, if any,
and reduce modulo $B$ to rule out cancellation. Thus $\{v:p_v\ne0\}=S$ at this evaluation. We can construct the $p_v$ without knowing $S$.

\paragraph{Which subsets of a support need we consider?}
Lemma~\ref{S:lem:basis} retains a downward-closed family
$\mathcal F$ containing every possible support of size at most $k$.
Give vertex $v$ the column $w_v=(1,t_v,\ldots,t_v^{k-1})^\top$.
For each $i$-set $R$, form the row
\[
     \left(\bigwedge_{v\in R} w_v\right)\otimes
     \operatorname{coeff}\left(\prod_{v\in R}p_v\right).
\]
Take a greedy basis in an additive order. At an evaluation with
support $S$, only the row of $S$ survives at level $|S|$, since
any $k$ or fewer Vandermonde columns are independent. Thus a basis
must contain it. Extending by $v$ acts linearly up to sign, kills
rows already containing $v$ and preserves the order of the rest.
Hence discarded rows need never be extended.

\medskip\noindent\textbf{How large is a level?}\enspace
Let $\mathcal F_j$ be the retained $j$-sets. The exterior
product has $\binom{k}{j}$ coordinates. For the polynomial factor
there is one coordinate per monomial of degree at most $(b-1)j$
in $k+1$ variables. This gives, for a constant $C_b$,
\[
   |\mathcal F_j|\ \le\
     \binom{k}{j}\binom{k+1+(b-1)j}{(b-1)j}
     \ \le\ (C_b k/j)^{bj}.
\]
We generate only the levels through $j$. At $j=1$ the
retained singletons form one list of size $O_b(k^b)$.

\paragraph{From retained sets to lists.}
For $j>1$ take $D_0=\lceil 2(C_b k/j)^b\rceil$, so
$|\mathcal F_j|<D_0^j$.
For each retained $R$ of size below $j$ list $R$ and
all elements in at least a $1/D_0$ fraction of its retained
$j$-extensions. If there are none, list $R$ alone. Counting
incidences gives at most $|R|+jD_0=O_b(k(k/j)^{b-1})$ entries.

For the proof, if $|S|<j$ use $R=S$. Otherwise start at
$R=\varnothing$. Add a missed element of $S$ to $R$ whenever possible.
The number of extensions drops by a factor greater than $D_0$
but stays positive by downward closure. This cannot happen $j$
times. Trying all retained $R$ therefore covers $S$
(Lemma~\ref{lc:containers}). At $j=\lceil\delta k\rceil$ the
lists have linear size for fixed $0<\delta\le1$.
\clearpage
\section{When even the terminal pairs can change}\label{ov:terminals}

For OCT one network served all choices of sources and sinks.
What if the outside test can request an arbitrary set of pairs
to separate? In undirected Edge Multicut we can still construct
the lists before learning the requests. The relevant number
here is $t$, the number of available endpoints. Compare the
cut budget alone in the Multicut algorithm of Marx and
Razgon~\cite{mc:4} and the additional dependence on the number
of requests in the Edge Multicut kernel of Sheng and
Xiao~\cite{em:kernel}.

\begin{theorem}[An edge cut with later demands]\label{first:nested}
Given an undirected unit multigraph, $t$ specified vertices and
a budget $k$, put $s=k+t+1$. For every $1\le j\le s$ one can
offer lists of $O(s(s/j)^{16})$ edges each in deterministic time
$2^{O(j\log(2s/j))}N^{O(1)}$. For every set of requests
between specified vertices admitting a cut of size at most $k$,
one minimum cut occurs as a subset of an offered list at every
level $j$.
\end{theorem}

At $j=1$ we have polynomial time and polynomial list size.
At $j=\lceil\delta s\rceil$ the lists have $O_\delta(s)$ edges
and the exponent is $O(\delta\log(2/\delta)s)$ for fixed
$0<\delta\le1$ and large $s$. Theorem~\ref{edge:nested} gives
a nested construction. Although the proof may replace the minimum
several times, its final choice lies in every list along one
root-to-leaf path.

\paragraph{Why count the endpoints?}
Specify all vertices of a path and take $k=1$. A request
between the ends of one edge forces exactly that edge. One
list serving all possible requests must include the entire path.

For Multiway Cut we request all pairs. A component containing
$a\ge2$ terminals needs at least $a-1$ edge deletions. Summing
over such components bounds the number of relevant terminals
by $2k$ on a yes-instance. For vertex deletions the star on
page~\pageref{main:cuts} rules out this argument.
Section~\ref{module:M07} constructs the vertex lists differently.

\paragraph{One test for both lists.}
For a surviving graph $H$, let $H^+$ add a new vertex adjacent
to all terminals. Writing $\kappa$ for the number of components,
we have
\[
 \#\{\text{components of }H\text{ meeting a terminal}\}
       =\kappa(H)-\kappa(H^+)+1 .
\]
The new vertex merges exactly the components on the left.
For one fixed deletion, checking that the expression equals the
number of terminals is easy. We must find a choice among $p$
listed objects within budget making the equality true, in
$2^{o(p)}N^{O(1)}$ time.

In the edge case contract every unlisted edge. In the vertex
case a component outside the list can join every pair of its
neighbors on the list. This may produce quadratically many
edges, but their presence is controlled by just $p$ deletion bits.
Theorem~\ref{active:thm} reduces such component tests to sparse
ones. Corollary~\ref{num:sparse} evaluates them by contraction.
This gives the exact algorithms of Theorem~\ref{multi:exact}.

With constantly many terminals, fixed-width SAT suffices since
each vertex can specify a terminal class with constantly many
bits. For unboundedly many terminals the separate edge algorithm
using decision SAT in Section~\ref{em:cut6} either rejects
correctly or returns a cut of size at most $k+o(k)$. A cut of
size $k+1$ can meet this guarantee and still leave the decision
question unanswered.
\clearpage
\section{One deletion set for two transitive orientations}\label{ov:joint}

Recall the singleton repairs on page~\pageref{intro:unrestricted}.
The only common choice was vertex $7$. To see why finding
a common repair takes more than two separate exchanges,
start with a constraint on just three surviving vertices.

\paragraph{A direction forced by a missing edge.}
On an induced path $a,b,c$ both arrows must point to $b$ or both
away from it. Otherwise transitivity demands the missing edge $ac$.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,inner sep=1pt]
 \foreach \l in {0,6.6}{
   \foreach \x/\v in {0/a,1.65/b,3.3/c}{
    \fill[ink] (\x+\l,0) circle (2.7pt);
    \node[below=5pt] at (\x+\l,0) {$\v$};
   }
 }
 \draw[->,thick,ocean] (.14,0)--(1.47,0);
 \draw[->,thick,ocean] (3.16,0)--(1.83,0);
 \draw[->,thick,ocean] (8.11,0)--(6.78,0);
 \draw[->,thick,ocean] (8.39,0)--(9.72,0);
 \node[font=\small,text=dim] at (4.95,0) {or};
\end{tikzpicture}
\end{center}
Along an induced path the first direction therefore forces the
rest. In particular the parity of the path decides whether the
two end edges, each viewed from its endpoint, point the same way.
This is one reason to remember paths when moving deletions.

\paragraph{Which graph contains the path?}
Write $X$ for the old deletion set and $Y$ for its replacement.
Consider the four-cycle below, with opposite terminals $s,t$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,inner sep=1.5pt]
 \foreach \l/\z in {0/{X=\{u\}},5.05/{Y=\{v\}},10.1/{X\cup Y=\{u,v\}}}{
  \begin{scope}[xshift=\l cm]
  \draw[dim,thin,densely dashed] (0,0)--(1.31,.75)--(2.62,0)--(1.31,-.75)--cycle;
  \ifdim\l pt=0pt
    \draw[ocean,very thick] (0,0)--(1.31,-.75)--(2.62,0);
  \fi
  \ifdim\l pt=5.05pt
    \draw[ocean,very thick] (0,0)--(1.31,.75)--(2.62,0);
  \fi
  \foreach \x/\y in {0/0,1.31/.75,2.62/0,1.31/-.75}
    \fill[ink] (\x,\y) circle(2.6pt);
  \node[left=4pt] at (0,0) {$s$};
  \node[right=4pt] at (2.62,0) {$t$};
  \node[above=4pt] at (1.31,.75) {$u$};
  \node[below=4pt] at (1.31,-.75) {$v$};
  \node at (1.31,-1.73) {$\z$};
  \end{scope}
 }
 \foreach \x/\y in {1.31/.75,6.36/-.75,11.41/.75,11.41/-.75}{
   \draw[white,line width=3.2pt] (\x-.13,\y-.13)--(\x+.13,\y+.13);
   \draw[rust,very thick] (\x-.13,\y-.13)--(\x+.13,\y+.13)
                           (\x-.13,\y+.13)--(\x+.13,\y-.13);
 }
\end{tikzpicture}
\end{center}

The two survivors induce the same partition of $\{s,t\}$.
On their common vertices even connectivity fails. In particular,
an argument transferring a direction along the old path $s,v,t$
can no longer use $v$. In the auxiliary graphs where we need
such transfers, Theorem~\ref{ori:price} keeps \emph{every} old
induced path between surviving terminals in the common graph.

\paragraph{How do such paths arise?}
For a graph $F$ under test, switching at a set toggles adjacency
across its cut. A positive \emph{view} is a switch of $F$.
A negative view also complements the result. For instance,
switching at $b$ in the three-vertex path above removes both
edges. Its negative view is a triangle. Each original vertex
keeps one deletion bit throughout.

We use these changes of coordinates on a graph with an added
protected isolate. By Lemma~\ref{ori:reroot}, asking whether this
augmented graph can be switched to a comparability graph is
equivalent to asking whether the original graph is comparable.
By Lemma~\ref{ori:long} every minimal obstruction to this switching
test on more than $16$ vertices has a positive view that is an
odd hole or a negative view that is a hole with an isolated vertex.
For permutation deletion we do this for both $G$ and $\overline G$,
adding the isolate separately to each.

\clearpage
\subsection{How one bit prevents mergers}\label{ov:marks}

The exchange works on auxiliary graphs of requests. A surviving
component must take a common bit, called its \emph{sign}.
An enabled request prescribes this sign when its small
connected \emph{support} and all its \emph{guards} survive.
Call the request effective in that case. Effective requests
for opposite signs must lie in different components.

Suppose the first edge of an induced path points out of
its first vertex. Then the last edge points out of the last
vertex at length two and into it at length three. We must
express this constraint before knowing the surviving path.

\paragraph{Representing connections.}
In a graph $H$ used to record paths, represent each vertex
by a subtree of a tree. An \emph{item} is one vertex or one
edge. Its \emph{carrier} is the smallest subtree containing the
subtrees of its vertices. We use the following property.
\[
  \text{If two carriers meet, the vertices of the two items
  induce a connected graph in }H.
\]
This holds on a clique tree of a chordal graph. It also holds
when vertices are points on a line and every vertex between
the ends of an edge sees at least one end. The latter orders
occur in the orientation proof. In either case the carriers of
surviving items in one component cover a subtree, its \emph{hull}.
Different components have disjoint hulls (Lemma~\ref{ori:hulls}).

A \emph{mark} is a point of the tree, for example a point in a
terminal subtree. It is \emph{occupied} if it lies in a surviving
hull. Marks covered by the same component form one class. Track
terminal survival separately, since another vertex may still
cover a deleted terminal's mark. Each request has a specified
point in the hull of its support and in the subtree spanned by
the marks.

\paragraph{A temporary color.}
Suppose for now that we have all the marks, including the
stopping positions of Section~\ref{ov:restore}. Include the
branchpoints of their span and join consecutive marks to
form the \emph{skeleton}. Remove unoccupied marks and contract
each old occupied class. Each class induces a connected subtree,
so the result is a forest. Two-color it.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,inner sep=2pt]
 \draw[dim,semithick] (0,0)--(12,0);
 \foreach \a/\b/\z/\hue in {0/3.1/0/ocean,4.3/7.7/1/rust,8.9/12/0/ocean}{
   \draw[\hue,line width=2pt] (\a,0)--(\b,0);
   \foreach \x in {\a,\b} {\fill[\hue] (\x,0) circle(3pt);}
   \node[above=5pt,text=\hue] at ({(\a+\b)/2},0) {color $\z$};
 }
 \node[below=5pt,font=\small,text=dim] at (6,0)
 {A component reaching both outer classes must cross the middle one.};
\end{tikzpicture}
\end{center}

Keep old empty marks empty. At each occupied mark request
its color on every surviving item covering it. A new component
reaching two classes would cross an empty mark or consecutive
classes of different colors. This is why the two outer classes
in the drawing can reuse color zero.

\medskip\noindent\textbf{What if we mark only the ends?}\enspace
On the path below let the initial marks be $s,t$, with requests
for sign zero at $s$ and one at $b$. The old deletion $X=\{a\}$
separates them. The tentative replacement $Y=\{c\}$ keeps the
endpoints apart but joins $s$ to $b$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,inner sep=1pt]
 \foreach \offset/\gone/\labx in {0/1/{X=\{a\}},7.8/3/{Y=\{c\}}}{
  \begin{scope}[xshift=\offset cm]
  \foreach \i in {0,...,4}{
   \pgfmathtruncatemacro{\righti}{\i+1}
   \ifnum\i=\gone
      \draw[dim,densely dashed] (\i,0)--(\righti,0);
   \else
     \ifnum\righti=\gone
       \draw[dim,densely dashed] (\i,0)--(\righti,0);
     \else
       \draw[ink,semithick] (\i,0)--(\righti,0);
     \fi
   \fi
  }
  \foreach \i/\z in {0/s,1/a,2/b,3/c,4/d,5/t}{
    \ifnum\i=\gone
     \draw[rust,very thick] (\i-.095,-.095)--(\i+.095,.095)
                            (\i-.095,.095)--(\i+.095,-.095);
    \else\fill[ink] (\i,0) circle (2.7pt);\fi
    \node[below=5pt] at (\i,0) {$\z$};
  }
  \foreach \i in {0,5}\draw[ocean,line width=.8pt] (\i,0) circle (5.5pt);
  \node[above=7pt,text=ocean,font=\small] at (0,0) {$0$};
  \node[above=7pt,text=rust,font=\small] at (2,0) {$1$};
  \node[above=6pt,font=\small] at (4.2,0) {$\labx$};
  \end{scope}
 }
\end{tikzpicture}
\end{center}
In path order on a line, the old surviving items covering the
circled marks are $s,t$ and $dt$.
Under $Y$ their neighborhood requests allow one color on
$\{s,a,b\}$ and the other on $\{d,t\}$. The sign conflict remains.

\clearpage
\subsection{How to prevent splits and recover directions}\label{ov:restore}

A \emph{corridor} is the tree path between any two consecutive
skeleton marks. It is \emph{joined} if its ends belong
to the same old occupied class. The path from $s$ to $t$ in
the example is initially a corridor, but it is not joined.

\medskip\noindent\textbf{Before assigning temporary colors.}\enspace
To the terminal and observation marks add one point per site
of the \emph{panel} in Lemma~\ref{ori:two-panel}. Retain its old
deletions. In the example we may take $\{s\}$ as panel.
Close under branching to obtain the initial marks.
For each initial corridor, start at each occupied end $m$ in turn,
including when the corridor crosses a gap between classes.
Order the requests whose specified points lie in its open
interior by distance from $m$, breaking ties arbitrarily.

The stopping position is the point of the first request that
was effective in the old survivor and asked for the sign opposite
to that at $m$. If none exists, use a dummy beyond the list.
Without knowing the old solution,
Corollary~\ref{val:first} gives offers, one containing all its
real stops. On each branch add \emph{every real position in the
offer} as a mark, close under branching again, and only then
assign the colors of Section~\ref{ov:marks}. In the example the
scan from $s$ stops at $b$. The enlarged classes are $\{s\}$
and $\{b,t\}$. Merging $s$ with $b$ is now forbidden.

\paragraph{Restoring a connection.}
In this enlarged skeleton set aside every old surviving item
whose carrier meets an occupied mark or a joined corridor.
Request its old temporary color at every surviving vertex of
its closed neighborhood, including the item itself. Restore
the vertices of the items set aside by removing them from the
tentative deletion set. Adjacent restored vertices agree by the
old coloring. A neighbor already present agrees by the
neighborhood requests. Retained old hits keep empty marks empty.

On a joined corridor, the old items give a finite cover by
closed intervals, the intersections of their carriers with the
corridor. Their intersection graph is connected, since otherwise
the corridor would be the union of two disjoint nonempty closed
sets. Intersecting carriers connect their items, so the class
stays connected even on the common vertices.

\paragraph{Why the old path itself survives.}
Remove an internal vertex $v$ from an old induced path between
surviving terminals. The two remaining pieces are anticomplete
and have disjoint hulls. Between these hulls there is a gap
on the tree path joining the terminal marks. The old path items
cover that route, so an item containing $v$ covers a point of
the gap. This item was set aside. Thus $v$ survives as well
(Lemma~\ref{ori:restore-tree}).

\paragraph{Recovering the original signs.}
Before coloring, hit the support or guards of every enabled
contrary request at each occupied initial mark. On each scan
do the same at all positions strictly before the selected stop.
For a dummy this covers the whole open corridor.
Give a component meeting an initial mark its old sign there.
On the route to any effective contrary request take the last
initial mark $m$. The route must cover the real stop, even
in a tie. That stop and $m$ had opposite old signs, so this
would merge distinct classes. The panel handles components
missing the initial marks (Lemma~\ref{ori:recover-sign}).

\paragraph{Where the target enters.}
Clique separators use the same tree argument
(\S\ref{shore:symmetric}). For orientations we still need
alternation on new paths in positive views (\S\ref{ori:pins}).
In negative views the isolated vertex must miss the cycle.
Section~\ref{ori:winding} recovers an induced cycle from the
signed displacement of a walk that may repeat vertices.

\clearpage
\subsection{Locating and testing a common deletion set}\label{ov:onechoice}

Let $M$ be a set such that $G-M$ and $\overline G-M$ admit
transitive orientations, and put $t=k+|M|+1$.
At each fixed rate $\epsilon>0$, Theorem~\ref{ori:lists}
constructs lists of $O_\epsilon(t)$ original vertices in total
time $O_\epsilon(2^{\epsilon t}N^c)$. If a joint repair of cost at most $k$ exists,
one list contains a \emph{joint} minimum repair. Vertices of $M$
may be kept or deleted.

\medskip\noindent\textbf{Which views matter?}\enspace
Fix a large constant $d$. By Theorem~\ref{ori:prepare}, for
each affordable repair $X$ some offered boundary $P_0\supseteq M$
of size $O_\epsilon(t)$ has this property. For $U\subseteq P_0-X$
of size at most $d$, both graphs restricted to the whole
interior together with $U$ admit transitive orientations.
Fix the decisions on $P_0$. For each failing replacement,
minimize first the number of boundary vertices in an obstruction
and then its order. The first number exceeds $d$. Projecting
these obstructions onto the boundary leaves $O(t)$ private
view types (Lemmas~\ref{ori:rimtorso} and~\ref{ori:cataloguebound}).

\medskip\noindent\textbf{Where can a vertex be charged?}\enspace
A vertex may appear in several views. In view $i$ of $H=G+o$
with protected isolate $o$, the adjacency bit on a private pair is
\[
   J_i(v,u)=H(v,u)\oplus e_i\oplus s_i(v)\oplus s_i(u),
\]
where $e_i$ selects complementation and $s_i$ describes the switch.
Switching at $o$ after complementation lets both tests use $H$ (\S\ref{ori:root}).

Give each private vertex the row $a(v)=(1,(s_i(v))_i)$ over
$\mathbb F_2$. Its length is $O(t)$. Lemma~\ref{edge:rank-sample}
offers pairs $R\subseteq D$ of linear size. For this $X$ one pair
has $R\cap X=\varnothing$ and the rows on $R$ span those outside $D$.
Include $o$ in both sets, protect $R$ and add $D-R$ to the boundary.

Suppose $v\notin D$ misses $R$ in views $i$ and $j$. Comparing
the two zero adjacency bits gives, for every $u\in R$,
\[
 s_i(u)\oplus s_j(u)=c,\qquad
 c=e_i\oplus e_j\oplus s_i(v)\oplus s_j(v).
\]
The leading $1$ makes the first equality linear in $a(u)$.
By spanning it holds outside $D$, in particular at $v$. Hence $e_i=e_j$.
The switches differ by a constant on the remaining interior,
so the private views coincide. Merge them, retaining both roles.

Section~\ref{ori:banks} enlarges $R$ to $K_i$ in view $i$.
On the final private set $F$, the regions $Q_i=F\setminus N_i[K_i]$
are disjoint since a vertex in $Q_i$ misses $R$. Theorem~\ref{ori:price}
thus charges each private deletion at most once, even if several
views read its bit.

\paragraph{Testing the same bits.}
Let $T_0(X),T_1(X)$ test $G-X,\overline G-X$, respectively.
For subsets of the list of size at most $k$ we need the left
formula. The right accepts $\{0,1\}$ at $k=1$ on page~\pageref{intro:unrestricted}.
\[
 \exists X\,[T_0(X)\land T_1(X)]
 \qquad\qquad [\exists X\,T_0(X)]\land[\exists Y\,T_1(Y)].
\]

Equation~\eqref{ori:allx} holds at every deletion vector. Share those bits
before testing for existence. The orientations can differ.

\paragraph{What replaces an order?}
An order on $p$ listed vertices can take $\Theta(p\log p)$ bits.
Modular decomposition leaves $n=O_\epsilon(p+1)$ potential vertices
per instance. For a fixed orientation a sample of
$O(n/\log^3(n+16)+1)$ vertices hits all long intervals and
all large sets distinguishing a pair by adjacency. We try all
samples and linear extensions using $o(n)$ bits per guess (\S\ref{ori:slots}).
Theorem~\ref{ori:prescribed} gives tests of scale $O_\epsilon(p+1)$.
Letters from polylogarithmic alphabets determine adjacency.
Each active component has polylogarithmic size. Boolean
contraction evaluates the tests in time subexponential in
their scale (Lemma~\ref{ori:eval}). Theorem~\ref{ori:btsearch}
gives $2^{o(p)}N^{O(1)}$ time.

\clearpage
\subsection{Two other ways to control a shared decision}\label{ov:shared}

\paragraph{What changes for the permutation kernel?}
The preceding search can spend exponential time at an arbitrarily
small fixed rate. To locate candidates in polynomial time we
return to the separator on page~\pageref{intro:chordal}.
Theorem~\ref{C:thm:cut} replaces the part of a solution separating
two ends of a path by a specific minimum separator. We can include
one member of that separator in the constant-size set meeting
some optimum (Theorem~\ref{C:hit}). Repeating this gives the
modulator of Corollary~\ref{C:approx}. With it,
Lemma~\ref{pvdkernel:lem:redundant} lets us put back a bounded
number of vertices, subject to explicit sets we must hit.

\paragraph{Compressing a prescribed set.}
Let $A$ be a set of possible deletions in a graph $H$, and
put $F=H-A$. If $F$ is permutation, fix a diagram of $F$.
It might be tempting to test each surviving exterior vertex
by inserting its segment into this diagram. The difficulty is
that $F$ may admit several diagrams and the chosen inserts must
work together. We instead mark a small set of vertices required
to witness comparisons on the two lines. The local redrawing
test in Lemma~\ref{pvdkernel:lem:redraw} determines when several
prescribed comparisons can be realized in a single diagram.

The final reduction needs more than a test for any one choice.
Theorem~\ref{protected:main} constructs a graph $H'$ containing
$A$ such that $H-D$ and $H'-D$ agree on permutation membership
for every $D\subseteq A$. An optional vertex can close a long induced path
into a hole of length at least five. The hole fails the test,
but every proper induced subgraph passes. Merely keeping a
smaller induced subgraph cannot preserve both answers. We shorten suitably isolated protected
intervals and prove equivalence in both polarities. After the shortening a bounded number of named
vertices on or near an obstruction can control each of its
remaining pieces.

\paragraph{What if we have many graphs?}
Suppose a vertex $v$ occurs in three graphs. If we make three
separate copies, deleting $v$ now costs three. Include its
decision among the observations. If we fix the decisions on
all repeated names, the surcharge is the same before and after
the exchange. Hence a replacement paying for no more copies
deletes no more distinct names. Lemma~\ref{ori:seen} allows
these observations. The parameter in Corollary~\ref{ori:overlap}
is exactly $k+s_0$ in~\eqref{intro:surplus}. The three copies
of $v$ contribute two to $s_0$.

Applying this bound directly to $G$ and $\overline G$ would
charge a repeated name for \emph{every} vertex. The joint proof
avoids this cost. For Theorem~\ref{intro:boundary} we need
a different way to deal with a large shared set. We ask how
many of its surviving vertices a private test needs to see.
\clearpage
\subsection{What a private graph sees of a shared set}
\label{first:cross}

In one graph split the vertices into a shared set $A$ and a
private set $F$. Here we are choosing representatives of
\emph{survivors}. The lists in the OCT example specified which
vertices we could \emph{delete}.
Suppose that its surviving vertices are $U\subseteq A$. Must
the private test keep all of $U$, or can we name a bounded
subset $B\subseteq U$ that gives precisely the same answers
for every later choice of surviving vertices in $F$?

More precisely, the requirement for a fixed target $\mathcal H$ is
\[
  \exists B\subseteq U,\quad |B|\le d,\quad
  \forall W\subseteq F,\qquad
  G[W\cup U]\in\mathcal H\ \Longleftrightarrow\
  G[W\cup B]\in\mathcal H .
\]
Here $d$ is independent of the input size. The order matters.
We choose $B$ after seeing $U$ and before learning $W$.

\begin{center}
\begin{minipage}[c]{.39\linewidth}
\centering\begin{tikzpicture}[x=1cm,y=1cm,inner sep=1pt]
 \draw[thick,ocean] (0,0)--(4.38,0);
 \draw[thick] (0,0)--(2.19,1.12)--(4.38,0);
 \fill[ink] (2.19,1.12) circle (2.8pt);
 \node[above=4pt] at (2.19,1.12) {$v$};
 \foreach \x/\i in {0/1,1.46/2,2.92/3,4.38/4} {
   \fill[ocean] (\x,0) circle(3pt);
   \node[below=4pt] at (\x,0) {$u_{\i}$};
 }
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.57\linewidth}\small\color{dim}
A private vertex $v$ closes a shared induced path into a hole.
The cut matrix has just one nonzero column. With $W=\{v\}$
and $U$ the entire path, omitting any $u_i$ loses the hole.
Lengthening the path preserves this obstruction to bounded
$B$ for chordality, even at rank one.
\end{minipage}
\end{center}

Fix a positive bound on
the rank over $\mathbb F_2$ of the adjacency matrix between $A$ and $F$. Allow an arbitrary graph on $F$ and a
hereditary family of possible graphs on $A$.
Theorem~\ref{trace:criterion} gives a necessary and sufficient
condition. For the chordal target the graphs on $A$ must exclude
some fixed induced path. For comparability and permutation
graphs the same exclusion is required on both $A$ and its
complement. A cograph
on $A$ suffices for all three targets, since it has no induced
four-vertex path and this path is self-complementary.
There is no bound on the order of either part.

On an induced path, the edges going from $A$ to $F$ in
path order give a triangular submatrix, so the rank bounds
the number of passages. The path condition bounds the length
of each segment inside $A$. Large minimal obstructions are
paths with a bounded number of extra vertices in one of the
two polarities. Keeping one occurrence of each possible
pattern on $A$, including its neighborhoods in $F$, suffices.

Take any number of graphs with shared names and disjoint
private sets. The graphs may disagree on shared edges. One
unit deletes a shared name everywhere. Under the cut and path
conditions, Corollary~\ref{trace:explicit} gives a polynomial
kernel and a deterministic subexponential algorithm for mixtures
of chordal, co-chordal and permutation targets. The arbitrary-overlap
result of Theorem~\ref{ori:batch} has a different parameter.

Why impose a path condition even at rank one? A single private
vertex can close a shared path into an odd hole. This gives
$\mathsf{W[2]}$-hardness when the relevant paths are unbounded
(Theorem~\ref{trace:pathhard}). Yet if each graph instead asks
to separate two private terminals, rank one gives a polynomial
algorithm. A shortest terminal path using two shared sites
already forces rank at least two. Theorem~\ref{trace:cutclass}
proves the resulting classification.
\clearpage
\section{One deletion in two positions}\label{ov:incidence}

In the permutation problem two tests read the same bit. In
the incidence graph on page~\pageref{intro:incidence}, two
\emph{vertices of the same test} read it. Take the matrix $M$ to be either the adjacency
matrix of $G$ or the same matrix with ones on its diagonal.
We want to delete indices of $M$ until its incidence graph has no induced cycle of length at least six.
Each index pays once to delete its row and its column.

In Theorem~\ref{tu:compression} we are given a set $S$ of
\emph{indices} whose removal already achieves this. For the
coverage proof fix an affordable solution $X$. We must keep
the decisions on $S$ unchanged while moving the remaining
deletions onto a list, without increasing the number of indices
paid for. A single index may occur on many paths that we need
to cut. How can we avoid paying once per occurrence?

\paragraph{One connection we may use for free.}
A fractional cover can give all occurrences of an index the
same length. Rounding poses a problem. Even for intervals of
one chordal bipartite graph the ratio of integral to fractional
optimum can be arbitrarily large (Section~\ref{ti:heavy}).

We use the existence of $X$ twice. The first calculation
produces sets $B_1$. For a suitable $B_1$ we have the following
guarantee from Lemma~\ref{jump:first}. If terminals $A,C$
survive $X$ and a path joins them with all internal vertices
outside $B_1$, they are connected after deleting $X$.
The path witnessing this premise need not avoid $X$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small,inner sep=2pt}]
\draw[dim,line width=.8pt] (0,0)--(11.4,0);
\draw[ocean,line width=1.5pt] (0,0)--(2.3,0)
  (9.1,0)--(11.4,0);
\draw[thick,ocean] (2.3,0)--(2.85,.75)--(3.4,1.5)
    (9.1,0)--(8.55,.75)--(8,1.5);
\draw[rust,thick,dashed] (3.4,1.5)--(8,1.5);
\foreach \x in {0,1.15,2.3,3.65,5.0,6.4,7.75,9.1,10.25,11.4}
   \fill[ink] (\x,0) circle (2.2pt);
\foreach \x in {2.85,8.55}\fill[ink] (\x,.75) circle (2.1pt);
\foreach \x/\a in {3.4/A,8/C}{
  \fill[ocean] (\x,1.5) circle (3pt);
  \node[above] at (\x,1.59) {$\a$};}
\node[above,rust] at (5.7,1.53) {connected off $X$};
\node[below] at (0,-.06) {$s$};
\node[below] at (11.4,-.06) {$t$};
\node[below] at (2.3,-.06) {first mark};
\node[below] at (9.1,-.06) {last mark};
\node[below,dim] at (5.7,-.06) {middle of the path};
\end{tikzpicture}
\caption{The one jump of Theorem~\ref{jump:panel}. The path in the
drawing certifies that a connection between $A$ and $C$ survives.
The dashed line stands for that connection. The middle of the
drawn path may itself meet $X$.}\label{fig:ovjump}
\end{figure}

In the second calculation consider a path whose first and
last marked points have short approaches to such terminals.
The two approaches and the intervening path certify the premise.
We may charge only the outer pieces and the approaches, using
the guaranteed connection once. This explains why a long
middle segment need not contribute to the new length.

For the orientation problem the approaches use protected
components in a graph with two copies of each site
(Section~\ref{ori:sheet}). For total balance, a priority order
and two prefix trees reach a terminal within two steps
(Lemma~\ref{ti:center}). The length argument is the same.

\paragraph{Returning to the matrix.}
The detour argument of Theorem~\ref{tf:detour} excludes new
long induced cycles after the exchange. Theorem~\ref{ib:main}
then tests a list using one deletion bit for both copies of
each index. Inserting indices one by one supplies $S$ at each
step (\S\ref{tu:assemble}). Both diagonal choices use this
search. Their polynomial kernels have separate proofs
(Theorems~\ref{bp:budget} and~\ref{orb:strong}).
\clearpage
\section{When an exchange loses a count}\label{ov:multiplicity}

Return to the paths in Section~\ref{first:exchange}. There we
exchanged $c_i$ for $b_i$ because they had the same effect on
the trace. The representative of $U$ stood for $2^{k-|U|}$
minimum cuts. We can make much the same exchange between entire
connected pieces. Suppose the target has bounded treewidth $w$
and is defined by a fixed sentence of counting monadic
second-order logic. The input may have arbitrarily large width.

Lemma~\ref{hw:lem:boundary} locates a boundary $B$ so that,
for a repair $X$ covered by this choice, every component of
$G-B$ sees at most $3w+2$ vertices of $B-X$. Fix the decisions
on $B$. A piece has a finite description of its effect on the
target when attached along its surviving boundary. Consider
two pieces with the same named boundary and the same initial
description $\sigma$. If the first has been changed to type
$\tau$ and the second is untouched, we may exchange the outcomes
\[
               (\tau,\sigma)\longmapsto(\sigma,\tau)
\]
whenever the second can realize $\tau$ at no greater price.
An exterior sees the same multiset of descriptions. This works
even if deleting one more vertex could spoil the target.

For the cheapest repair we can therefore prefer earlier pieces
in order of price (Lemma~\ref{hw:lem:menu}). For a count, the
two sides of the display can represent different sets of
deleted vertices. We retain the whole distribution of prices
of each outcome. Independent choices in disjoint interiors
multiply, and alternatives contributing to the same outcome
add. Lemma~\ref{hw:product} implements this calculation without
a separate variable for every piece. The result is the
polynomial of Theorem~\ref{hw:allprices}, whose coefficient
of $Z^j$ counts the original repairs of price $j$ at a given
trace.

\section{What if the survivor contains a large grid?}
\label{ov:minor}

A planar graph can have unbounded treewidth. For instance, a
square grid of side $m$ has treewidth at least $m-1$. All
unions of a row with a column are connected and pairwise
intersect. Their traces in any tree decomposition have a
common bag, and a bag with fewer than $m$ vertices misses
both a row and a column. Thus the calculation for a fixed
width bound cannot by itself handle Vertex Planarization.

\paragraph{A part of the graph that must stay.}
Suppose that $k+1$ disjoint annuli in a drawing surround a
disk. A solution of size $k$ leaves at least one annulus
untouched. Within such an annulus we can try to reduce the
number of disjoint paths between the rims. Simply cutting
every path would let us destroy a forbidden minor. We need
a change that keeps every minor on our fixed list that any
exterior could complete, even if the exterior later deletes
some rim vertices.

Theorem~\ref{mc:thm:band} achieves this in a graph consisting
of successive connected rows. It uses two temporary cuts
to bring the number of relevant exterior tests down to a
constant. A single change in the middle then serves all
these tests. Only the middle change is made permanent.
The annulus is protected throughout. Where payments may
still be made, Lemma~\ref{mc:lem:wall} instead fixes a vertex
in the middle of $r+2$ disjoint rings. After at most $r$
further payments, an untouched ring lets us reroute the
connections of a minor model around that vertex.

\clearpage
\paragraph{Paying for a choice only once.}
Consider a piece with a private budget $r$ and an unknown
exterior. A description of a local option may specify that
we pay for a set $F$ immediately and allow further payments
only on a list $L$. Taking a union of all the options can
make the list too large. Instead we may enumerate more
options when $|F|$ is large, provided that each chosen
vertex in $F$ is charged permanently. If the logarithm of
the number of choices has a term $\theta|F|$ for each such
decision, these terms sum to at most $\theta k$ over all
scales. Theorem~\ref{mc:thm:transfer} bounds the remaining
terms. Theorem~\ref{mc:thm:local} supplies the local options
using disks, surfaces and their attachments.

\paragraph{A separator in the selected graph.}
When only $p$ vertices may be deleted we can describe the
remaining problem on a graph with $O(p+1)$ vertices and edges
controlled by bits. We guess a small separator in a successful
induced graph. It can have order $O(\sqrt{p+1})$, so we need
a different way of recording how its pieces attach. A piece
meeting the separator at $b$ labels has a representative
on $O(b+1)$ vertices by Lemma~\ref{mc:lem:wall} at budget zero. The descriptions at this
larger boundary cost $O((b+1)\log(b+2))$ bits apiece. We
can afford this for a fixed number of pieces. In the communication protocol of
Section~\ref{hw:sec:send} we assign the vertices to the receivers and
check the proposed representative against every small exterior
test. This gives Theorem~\ref{mc:thm:verifier}. The
\hyperref[road:minor]{minor-deletion map} shows where these
two arguments meet.

\section{Where the reductions stop}\label{ov:limits}
Losing a path in a particular exchange shows only that we need
a stronger invariant or a different exchange. To obtain a lower
bound for the problem itself we must force \emph{every} feasible
solution to convey information.
The lower bounds exploit a different use of a separator. A full
binary tree padded to $2^{\lceil\log n\rceil}$ leaves has height
$\lceil\log n\rceil$. Deleting one sibling gate at each step can
leave just one specified leaf reachable. With appropriate conflict
edges the solution must leave at least one such leaf reachable in
each of several trees. The locations of the deleted vertices then
encode a choice from a large domain. Edges between the trees can compare
two choices without charging for the size of the domain. This is why
the budget of the Clique reduction can depend logarithmically on the
order of the input graph.

\paragraph{A solution one unit over budget.}
In Matching Cut and Minimum Bisection the reduction can even
supply a cut of size $k+1$ and promise that the optimum is
$k$ or $k+1$. With this information, effective deterministic
$\rateK$ time would still imply $\fastbar$
(Theorems~\ref{hard:matching} and~\ref{hard:bisection}).
For OCT this was precisely the information that let us start
the compression step.

\paragraph{One output or several queries?}
Several small questions may suffice
even though one small output would encode an OR or an AND of an
arbitrary number of inputs. For a budget on each block, an
articulation can report its two possible statuses to the adjacent
block. For paths and cycles the relevant unit is a biconnected
piece with specified endpoints. A Turing kernel bounds the size of
each query. The sum of their lengths can depend on the original
input size. Sections~\ref{B:sec:blocks} and~\ref{path:queries}
give the constructions.

\clearpage
\section{Further results by parameter and output}\label{first:more}

A change of parameter can change what we have to locate.
A change of output can make a previously safe exchange lose
solutions. We collect several such distinctions here.
Table~\ref{tbl:all} gives the parameters and input restrictions.

\paragraph{Vertex Cover above LP.}
Let $b$ be the budget, $\lambda$ the fractional vertex cover
optimum and $\nu$ the maximum matching size. Our search bound
is $2^{o(h)}N^{O(1)}$ for the smaller excess
\[
          h=b-(2\lambda-\nu)\le b-\lambda ,
\]
since $\lambda\ge\nu$. A negative $h$ certifies infeasibility
(Theorem~\ref{tuple:LP}). On $r$ disjoint triangles with
$b=2r$, the excess above the LP is $r/2$ and $h=0$.

Even at $h=0$ the cover itself can be arbitrarily large.
On the triangles we must spend two units in every component.
More generally, a matching decomposition assigns a lower bound
to each of a family of disjoint components. At most $h$ components
can exceed their bounds. We locate these \emph{components}
(Corollary~\ref{tuple:name-list}). For the rest, 2-SAT tests
whether the lower bounds can be attained under the chosen
boundary decisions.

\paragraph{How many instances are returned?}
A polynomial kernel for Chordal Vertex Deletion takes
one global budget. If each original block instead has
its own bound $b$, deletions of a cut vertex count in
every incident block. A polynomial Turing kernel for
decision asks at most two questions per block, each of
size polynomial in $b+1$. Both chordal and strongly
chordal deletion also admit deterministic $2^{o(b)}N^{O(1)}$
search with these block budgets. A single deterministic
polynomial compression in $b$ would imply $\compbar$
(Corollary~\ref{B:cor:blocks}). For Long Path and Long
Cycle the number of queries likewise depends on which
parameter is used. Section~\ref{chap:paths} treats
length, feedback vertex number and distance to a class.

\paragraph{Counting solutions.}
For two protected terminals, let $m$ be the size of a
minimum vertex separator. Theorem~\ref{minsep:main}
gives deterministic $2^{o(m)}N^{O(1)}$ time for the sum
of the weights of all minimum separators, including signed
integer activities. For odd cycle transversals we count
minimum sets in $2^{O(\tau)}N^{O(1)}$ time, where $\tau$
is the optimum, and sets of a prescribed size $k$ in
$2^{O(k^3)}N^{O(1)}$ time
(Theorems~\ref{ca:minoct} and~\ref{ca:oct}).
A $\rateK$ algorithm for the second count would give
a subexponential algorithm for the binary permanent
in the matrix order (Theorem~\ref{count:per}).
This implication concerns prescribed size. \hyperref[map:j]{Table~\ref*{tbl:all}(j)}
separates the counting problems.

\paragraph{Graph order versus deletion budget.}
For Directed Feedback Vertex Set, effective deterministic
$\rateK$ time implies $\fastbar$ by earlier
reductions~\cite{logclique,dfvs,after}. With $n$ denoting graph
order, Corollary~\ref{gain:dfvs} gives $2^{o(n)}N^{O(1)}$ time.
The distinction matters when $n$ is large compared with $k$.

\paragraph{A width bound on the output.}
For every fixed $\epsilon>0$, Theorem~\ref{tw:result}
returns a decomposition of width at most
$\lfloor(3/2+\epsilon)k\rfloor$ or correctly reports
$\operatorname{tw}(G)>k$ in deterministic
$2^{o(k)}N^{O_\epsilon(1)}$ time. Here $k$ is the requested
width. The proof uses the decision version of fixed-width
SAT. It locates separators that balance a known vertex set
together with an unknown separator.

\clearpage
\subsection{Changing the requests or the objects we may delete}\label{ov:variants}

\paragraph{Separating all terminals or just certain pairs.}
In Vertex Multiway Cut, suppose every protected terminal
has degree at most $d$. Theorem~\ref{tdet:th:protected} gives a
deterministic polynomial-time reduction to at most
$(k+2)^{16}2^{O(\log^2(d+2))}$ vertices, without increasing
the budget. There is no bound on the number of terminals
or on nonterminal degrees.

In Multicut the requested pairs form a demand graph.
For arbitrary demands Edge and Vertex Multicut are
$\mathsf{WK[1]}$-complete under the transformations of
Section~\ref{chap:multicut}. If a fixed number of bicliques
cover exactly the demands, both problems admit deterministic
$\rateK$ search and polynomial kernels with $k'\le k$
(Theorem~\ref{mc:fixed-cover}). Each biclique contributes
one bit to the color of a surviving component.

\paragraph{Which cycles must be hit?}
Subset Feedback Vertex Set hits every cycle meeting a marked
vertex or edge (Theorem~\ref{sf:main}). Subset OCT restricts
this requirement to odd cycles. In the group version, traverse
a cycle multiplying the edge labels in order, inverting a label
when traversing its edge backwards. A marked cycle must be hit
if this product is not the identity. For every fixed finite
group, both problems admit deterministic polynomial kernels
with $k'\le k$ and solution lifting (Theorem~\ref{dk:th:main}).
For deterministic $\rateK$ search apply Theorem~\ref{md:thm:main}
to the reduced graph.

\paragraph{Clauses and cuts.}
The same deletion budget can count unsatisfied clauses
instead of graph vertices. Theorem~\ref{t:root} gives
deterministic $\rateK$ search for deleting at most $k$ soft
clauses of a 2-CNF formula to make it satisfiable. Hard clauses
must remain. The same bound holds for rooted \prob{Directed
$d$-Tuple Cut} for fixed $d$. Given a protected root and tuples
of at most $d$ vertices, delete at most $k$ vertices so that
each tuple has a member unreachable from the root. A deleted
member counts as unreachable.

\paragraph{Boolean Min Ones.}
For a fixed finite Boolean constraint language, can we satisfy
all constraints with at most $k$ variables set to one?
Constants are available only when the language supplies them.
Theorem~\ref{bo:main} gives a time dichotomy matching the kernel
classification of Kratsch and Wahlstr\"om~\cite{labels:1}.
The zero-valid and Horn cases are polynomial. In the remaining
cases we obtain deterministic $\rateK$ search when all relations
are mergeable. Otherwise an effective deterministic algorithm
with that bound would put Clique in FPT.

\paragraph{Other constraints on a common deletion.}
The increase test of Theorem~\ref{main:cuts} also governs
local rules for total balance and its two graph applications
(Theorem~\ref{tu:language} and Corollary~\ref{tu:rule-targets}).
Corollary~\ref{dh:rules} treats distance-hereditary graphs.
For separate orders on one input, Corollary~\ref{ws:intersect}
also keeps the decisions on designated vertices. For positive
integer prices see Theorem~\ref{wp:main}.

We can require $G-X$ to be permutation and the surviving matrix
to be totally balanced for each of a fixed number of prescribed
diagonals in deterministic $\rateK$ time (Theorem~\ref{diag:main}).
In contrast, imposing the permutation and chordal bipartite tests
on two arbitrary graphs with the same vertex names gives
$\mathsf{W[1]}$-hardness (Theorem~\ref{mx:hard}).

\paragraph{Numerical ingredients.}
We use algorithms for explicit formulas
\cite[Theorem~1.1]{tensor} and~\cite[Theorem~1]{hw:claude},
and for Boolean tensor contraction~\cite[Theorem~D.1]{tensor}.
The estimates needed in the different reductions, including
the use of exact counts, are given in Section~\ref{hyp:catalogue}.
The assumptions separating complexity classes enter the
lower bounds.
\clearpage
\section{Prior work and scope of the contributions}
\label{first:literature}

The parameter in a running time matters. In particular,
a bound in the graph order need not give the same bound
in the deletion budget. We cite public preprints by
the versions in the bibliography.

\paragraph{Deletion to ordered graph classes.}
The characterization of permutation graphs by two transitive
orientations is due to Pnueli, Lempel and Even~\cite{PLE}.
Feuilloley and Habib~\cite{triples} classified the graph
classes specified by sets of forbidden patterns on three
ordered vertices. We study deletion to those classes.
The number $256$ counts descriptions, several of
which can specify the same class.

Bo\.zyk et al.~\cite{BPVD} gave an FPT algorithm for
\emph{bipartite} permutation graphs and posed the questions
discussed above. Derbisz~\cite{prior:bpvd} gave a polynomial
kernel for that target. Theorems~\ref{intro:unrestricted}
and~\ref{intro:kernel} concern general permutation graphs.
The poset statement follows by taking the comparability
graph of the order (Corollary~\ref{C:cor:poset}).

For Interval Vertex Deletion, Cao and Marx~\cite{prior:interval}
proved fixed-parameter tractability and Agrawal et al.\
\cite{cbkernel:ivd} proved polynomial kernelization. For
proper interval graphs, equivalently unit interval graphs,
see the polynomial kernel of Ke et al.~\cite{prior:unit}.
The kernel entries in Table~\ref{tbl:main} for these
classes are from those papers. Our subexponential search
bounds for interval, proper interval and bipartite permutation
deletion are corollaries of the one-orientation algorithm
with additional bounded positive requirements.

\paragraph{Three chordal targets.}
Marx~\cite{ex:Marx} proved fixed-parameter tractability
of Chordal Vertex Deletion. Jansen and Pilipczuk~\cite{JP}
and Agrawal et al.~\cite{prior:cvd} gave polynomial
kernels. Koana and Kumabe~\cite[Theorem~1]{kkchordal}
gave single-exponential search with protected vertices
and an algorithm for counting minimum repairs.
Our contribution for ordinary chordality is the
subexponential search bound in
Theorem~\ref{B:thm:main}. We use the kernel of Jansen and
Pilipczuk. Lemma~\ref{ori:markedch} checks a stronger
property of their reductions needed when choices are
shared between graphs.

For Chordal Bipartite Vertex Deletion, Agrawal et
al.~\cite{prior:cvd} asked whether the problem is fixed-parameter
tractable. In earlier work~\cite[Theorem~1.1]{prior:cbvd}
we gave a $k^{O(k)}n^{O(1)}$ algorithm on arbitrary graphs.
Section~8 of that paper announced an adaptation to Strongly
Chordal Vertex Deletion and left the polynomial kernel question
open for the bipartite target. Here Theorem~\ref{intro:incidence}
gives subexponential search and polynomial kernels for both
targets. The shared search uses paired row and column deletions
in a symmetric matrix. For strong chordality we use Farber's
characterization by the closed neighborhood matrix~\cite{ex:Farber}.

For the joint problem with permutation membership
we use the characterization of total balance for graphs
with possible loops by Hell et al.~\cite{diag:hell}.
Lemma~\ref{diag:shapes} reduces their obstruction list
to bounded tests and one family of paths. Preserving
the path condition when moving the purchases is the
additional step in Theorem~\ref{diag:main}.
For the kernel of the bipartite target we need two
different reductions. Theorem~\ref{cbkernel:thm:main}
finds a polynomial set of possible purchases.
Theorem~\ref{bp:point} shrinks the rest of the
graph simultaneously for every decision on that set.
The latter step is needed to return a graph without
increasing the budget.

The general exchange argument in
Section~\ref{chap:localexchange} gives some known FPT
results along with its other applications. In particular,
Distance-Hereditary Vertex Deletion already has a
single-exponential algorithm~\cite{ex:EibenEtAl} and
a polynomial kernel~\cite{prior:dh}. In
Section~\ref{chap:distance} we give a subexponential
algorithm for this problem using a split decomposition.

\clearpage
\paragraph{Odd cycles and terminal cuts.}
Our OCT algorithm uses iterative compression~\cite{reed}.
For the LP approach see Lokshtanov et al.~\cite{lp}.
Kratsch and Wahlstr\"om~\cite{kw} introduced representative
sets for cut covering and kernelization. Koana and
Kumabe~\cite[Theorems~1.1 and~1.2]{cover} gave deterministic
cut covering and a deterministic polynomial kernel for OCT.
They explain the consequences for Almost 2-SAT, Group Feedback
Vertex Set for fixed groups and Vertex Multiway Cut for a fixed
number of terminals. Razgon and O'Sullivan~\cite{prior:almost}
had shown Almost 2-SAT to be FPT.

One polynomial-size candidate set can leave us with
$\Theta(k\log k)$ bits just to name a solution. We construct
the whole family in $O_\epsilon(2^{\epsilon k}N^c)$ time for each
fixed $\epsilon>0$. Each list has at most $C_\epsilon(k+1)$
candidates, which saves the logarithm (\S\ref{ov:first}).
For the kernel with local rules see Section~\ref{A:sec:kernel}.
The Edge Bipartization compression already follows by reducing to
OCT with protected vertices (\S\ref{A:sec:main}), using $k+1$
independent twins for each protected vertex and applying~\cite{cover}.

For Edge Multiway Cut the polynomial kernel is due to
Sheng and Xiao~\cite[Theorem~1.2]{em:kernel}.
We use their contraction lemma for multicut-mimicking
networks~\cite[Lemma~2.2]{em:kernel}.
Their Edge Multicut kernel also counts the number of
requests~\cite[Theorem~1.3]{em:kernel}. For Vertex
Multiway Cut with arbitrarily many terminals, the
preprocessing bound depends on whether we may delete them.
Bai and Xiao~\cite[Theorem~1.1]{prior:bx} give a deterministic
polynomial kernel for deletable terminals. For protected
terminals we use the quasipolynomial kernel of Eiben, Sharma
and Wahlstr\"om~\cite{mc:9} to construct linear lists.
Theorem~\ref{multi:exact} allows arbitrarily many protected
terminals. For bounded terminal degree we adapt the regional
decomposition of Bai and Xiao~\cite{prior:bx} using a bound on
savings under merges (Theorem~\ref{tdet:th:set}).

\paragraph{Above guarantees and independent deletions.}
Lokshtanov et al.~\cite{lp} studied Vertex Cover above the
LP bound. Garg and Philip~\cite{excess:gp} gave a
$3^hN^{O(1)}$ algorithm for the stronger Lov\'asz--Plummer
bound. Kratsch~\cite{kratschLP} gave a randomized polynomial
kernel in $h$. Theorem~\ref{tuple:LP} gives deterministic
subexponential search in $h$. For Independent Feedback Vertex
Set the cubic kernel is due to Misra et al.~\cite{fvsside:3}.
Our search algorithm is the case $F=K_2$ of
Theorem~\ref{fvsside:main}.

\paragraph{Overlap with other subexponential algorithms.}
Kundu et al.~\cite{after} give algorithms for fixed-rank
Hitting Set and many of its consequences. Their
Theorem~1.6 states a randomized algorithm for Feedback
Vertex Set and the accompanying discussion announces a
deterministic treatment. Tsur~\cite{prior:tsur} treats
deletion to forests with finitely many forbidden induced
subgraphs, including the caterpillar-forest case. Our
bounded-width argument also gives the numbers of
deletion sets at each price, with observations on
specified vertices. It includes a target such as a
single tree, which need not survive further deletions.
Jansen and van der Steenhoven~\cite{hw:JS} give
polynomial preprocessing for the number of minimum
feedback vertex sets. We use their convention permitting
a direct answer. Theorem~\ref{hw:minimum} gives such preprocessing for a
family of targets. It returns either the count itself or a polynomial-size
instance of the same counting problem with exactly the same
answer. With unit prices and no protection the theorem assumes
closure under disjoint union.

The subexponential bounds for fixed-rank Set Packing
and Edge Dominating Set are due to Kundu, Panolan,
Saurabh and Zehavi~\cite{packing}. Their quantitative
bounds for those problems are stronger than the
qualitative conclusions we use. Packing fixed copies of
a graph on vertices or edges follows by forming one
bounded-size set per copy. The independent argument
in Section~\ref{trace:section} concerns the common problem
in which available sets and demands need not be the same.

\clearpage
\paragraph{Directed cycles and logarithmic parameters.}
Koana and Kumabe~\cite{prior:kkdf} and Kundu et al.\
\cite{dfvs} established compression lower bounds for
Directed Feedback Vertex Set. The implication for
subexponential time in Section~\ref{hard:directed} is a
direct composition of the Clique-to-Set-Cover construction
in~\cite{logclique,after} with the parameter map
of~\cite[Section~5]{dfvs}. Marking every vertex gives
the subset version. We include the calculation to
distinguish the running-time implication from the
compression lower bound. Neither is claimed as a new
result here. For the deletion parameter see Lokshtanov,
Ramanujan and Saurabh~\cite{prior:dfalg}. Corollary~\ref{gain:dfvs}
uses graph order instead.

By comparison, for Matching Cut and Minimum Bisection we
give explicit small-budget reductions in
Section~\ref{chap:barriers}. Single-exponential algorithms
for these problems are known~\cite{prior:bisection,prior:balance}.
The distinction between a single compression and a polynomial
number of queries is important throughout. For the former
we use the cross-composition theorem of Fomin and
Golovach~\cite{fg}. We state the assumptions concerning
Turing kernels separately where they are needed.

\paragraph{Marked cycles.}
Subset Feedback Vertex Set requires us to hit every cycle
containing a mark. Hols and Kratsch~\cite{mark:hols} gave a
randomized polynomial kernel. Bai and Xiao~\cite[Theorem~1.1]{prior:bx}
give deterministic polynomial kernels for both deletable and
protected marked vertices. We give deterministic subexponential
search on arbitrary graphs (Theorem~\ref{sf:main}).
Proposition~\ref{sf:plain} gives a short quasipolynomial
kernel proof via vertex cuts~\cite{mc:9,mark:hols}.
Theorem~\ref{sf:quasi} gives the same bound in $k$ with positive
integer prices, protection and rules passing the increase test.
For a general fixed-arity formula $\Phi$, the bound is
$t^{O(\log t)}$ bits for $t=k+a(\Phi)+2$, where $a(\Phi)$
is the minimum number of objects meeting every violation
(\S\ref{R:exceptions}). For $m$ disjoint equality pairs,
$a(\Phi)=m$ even when $k=1$.

For Subset OCT only odd marked cycles must be hit. Subset
Group Feedback Vertex Set instead tests whether the product
of the labels around a marked cycle is the identity.
Marx et al.~\cite{block:MMNT} studied the planar case.
Bandyapadhyay et al.~\cite{block:minor} gave subexponential
algorithms on graphs excluding a fixed minor. We use the
block characterization from~\cite[Lemma~3.6]{block:MMNT}.
On arbitrary graphs Theorem~\ref{dk:th:main} gives deterministic
polynomial kernels for both problems with the group fixed.
We locate the edges that can change type and the sites where
two types must meet. The resulting graph suffices for the
deterministic search of Theorem~\ref{md:thm:main}.
For a general fixed menu of block rules the search and kernel
in Theorem~\ref{bl:main} use randomness.

\paragraph{Group labels and edge purchases.}\label{prior:groups}
For a group supplied by its multiplication table,
Eiben, Sharma and Wahlstr\"om~\cite[Theorem~1.5]{mc:9}
give a deterministic kernel of size
$|\Gamma|^{O(1)}k^{O(\log k)}$ for Group Feedback
Vertex Set. For Group Feedback Edge Set and Subset
Feedback Edge Set with protected edges,
Wahlstr\"om~\cite[Corollary~4]{me:wahl} obtained
randomized quasipolynomial kernels. We use the
edge selection and contraction of Sheng and
Xiao~\cite[Lemmas~2.1 and~2.2]{em:kernel} in this
approach. Lemma~\ref{me:restricted} leaves a specified
set of internal edges uncontracted. This gives the
direct return to marked graphs in Section~\ref{me:marked}.
For the listed version of the fixed-group problem
see Section~\ref{grp:lists}.

\paragraph{Two other uses of earlier structure.}
Gallai's list in~\cite{JK} identifies which signs to
preserve when chordality and comparability are required
together. For a fixed tree host we use the intersection
model of Chaplick et al.~\cite{host:recognition} and
allow one deletion to affect several segments.

\clearpage
\paragraph{Kernels for several graphs.}
Changing the identity of a shared vertex can invalidate
the reduction in the next graph. Section~\ref{chap:sharedgraphs}
first locates the shared vertices essential to an affordable
solution. For interval graphs we use the redundancy lemma of
Agrawal et al.~\cite{cbkernel:ivd}. For chordal graphs we use
the approximation of Jansen and Pilipczuk~\cite{JP}.
For the interval search we use Cao's factor-eight
approximation~\cite[Theorem~7.4]{si:cao} only on the
private graphs. In Section~\ref{si:mark} it supplies
the first marked cliques. Lemma~\ref{si:witness}
then explains why a split at one representative of
a marked clique suffices.

\paragraph{Separation on a supplied layout.}
Misra, Panolan, Rai, Saurabh and Sharma~\cite{rc:mprs}
gave polynomial kernels for Multiway Cut and Multicut
on chordal graphs. For Multicut the number of requests
also enters their parameter. We use the layout notion
of Kang et al.~\cite{rc:kang}, in which extra edges
inside either side of a cut can prevent a matching
from being induced. In Section~\ref{rc:cuts} this
gives a torso that works for all demands on a
terminal set at once. A second reduction uses a
low-rank representation of one demand relation to
remove the terminal count from the parameter.
The number of terminals can be unbounded already
at rank two.

\paragraph{Vertex Planarization and minor deletion.}
Jansen, Lokshtanov and Saurabh~\cite{mc:jls} give a
$2^{O(k\log(k+2))}n$ algorithm for Vertex Planarization.
Koana and Kumabe~\cite{mc:planarkernel} give a deterministic
polynomial kernel. For a fixed minor-closed target, see
Morelle et al.~\cite{mc:msst} and Gorsky, Seweryn and
Wiederrecht~\cite[Corollary~1.3]{mc:price} for general
algorithms with a polynomial in $k$ in the exponent.

In Theorem~\ref{intro:minor} the exponent is sublinear in the
deletion budget. A distant part of the graph can still supply
the last path needed to complete a forbidden minor. We must
simplify that part while preserving whether the exterior can
complete each forbidden minor after its own deletions.
Section~\ref{mc:wallmove} reroutes paths in a single drawing,
following Golovach, Stamoulis and Thilikos~\cite{mc:gst}.
In the decomposition of Hajiaghayi and
JafariRaviz~\cite{mc:gmst} we retain the attachment locations
before completing the torso (\S\ref{mc:sec:structure}).

The kernel in Theorem~\ref{mk:thm:main} uses the
geometric search of Koana and Kumabe~\cite[Section~6]{mc:planarkernel}.
For a general target we must account for payments inside
attachments and for the order of a vortex along a disk.
Theorem~\ref{mc:thm:onepool} handles a prescribed set of
candidates independently of that search.

\paragraph{Treewidth.}
For the $(3/2+\epsilon)$ approximation in Theorem~\ref{tw:result},
we use the improvement criterion of Korhonen and
Lokshtanov~\cite[Lemma~5.6]{tw:kl}. A smaller decomposition
of a torso covering a largest bag improves the current
decomposition. We find one in subexponential time by making
compatible choices at successive separators. In the subexponential
factor-two approximation of Theorem~\ref{tw:factor}, one successful
split suffices per local improvement. Korhonen~\cite{korhonen} gave a
single-exponential algorithm for that factor.

\paragraph{Long paths and cycles.}
Jansen~\cite{prior:paths} gave polynomial Turing kernels
on restricted graph classes. We use the kernel of Koana
and Kumabe~\cite{freepath} for undirected $k$-Path with
free endpoints on general graphs. Section~\ref{chap:paths}
treats specified endpoints, cycles and single-output
reductions with further structural parameters.
For subexponential algorithms in the requested length
see Ajaykrishnan, Lokshtanov, Saurabh and Xue~\cite{pathsafter}.
\clearpage
\clearpage
\section{Open questions}\label{first:questions}

\noindent
A family of short lists can suffice to find one optimum.
A kernel must encode the entire decision in one small instance.
Counting requires us to distinguish solutions even when several
of them can be exchanged for the same representative.

\subsection{Kernelization}\label{open:kernels}
\begin{enumerate}[leftmargin=1.7em,itemsep=5pt,series=openquestions]
\item\label{open:minor}
\emph{Does vertex deletion to every fixed minor-closed class admit a
polynomial kernel in $k$ with arbitrarily many protected vertices?}
Theorem~\ref{mk:thm:main} allows every vertex to be deleted.
Taking the protected set as $B$ in Proposition~\ref{mk:lpe:all}
gives a list bound in $k+|B|$. For example, the reduction from
Edge Planarization in Section~\ref{mc:edge-planar} subdivides
each edge once and protects every original vertex.

\item\label{open:protected}
\emph{Does Vertex Multiway Cut admit a polynomial kernel in $k$ for
arbitrarily many protected terminals?}
Bai and Xiao~\cite{prior:bx} give one for deletable terminals.
For protected terminals the general bound is
quasipolynomial~\cite{mc:9}. Corollary~\ref{tdet:local} gives
a deterministic polynomial kernel for bounded local
isolating prices. Can we dispense with this bound?

\item\label{open:queries}
\emph{Does Multicut with arbitrary requests admit a polynomial
Turing kernel in the cut budget?}
Theorem~\ref{mc:classification} makes this question equivalent,
for both edge and vertex deletion, to the same question for
$q$-Clique on $n$ vertices with parameter $q\lceil\log(n+2)\rceil$.
A lower bound for a single compression still permits many small queries.
\end{enumerate}

\subsection{Block rules and minimum solutions}\label{open:search}
\begin{enumerate}[resume*=openquestions]
\item\label{open:ranking}
\emph{Does deletion to a fixed menu of block rules admit a
deterministic polynomial kernel for every menu?}
Theorem~\ref{bl:main} gives a randomized kernel.
Theorem~\ref{dk:th:main} treats the two marked-cycle problems
deterministically. Can the exchange at a switch be extended
to three or more types when a site may join several names?

\item\label{open:count}
\emph{Can we count all minimum odd cycle transversals in
$2^{o(\tau)}N^{O(1)}$ time, where $\tau$ is their common size?}
We can find one in this time. The $2^{O(\tau)}$ count in
Theorem~\ref{ca:minoct} starts from
a transversal $Z$. One component of $G-X$ meeting $Z-X$ admits
two colorings for the same minimum deletion $X$. With $c$ such
components $X$ occurs in $2^c$ branches.
Can we apply the correction $2^{-c}$ from~\eqref{ca:multiplicity}
when counting minimum separators (Theorem~\ref{minsep:main})
without storing which vertices of $Z-X$ lie in the same component?
\end{enumerate}

\subsection{Constructing and checking candidate lists}\label{open:structure}
\begin{enumerate}[resume*=openquestions]
\item\label{open:lists}
\emph{Can we construct candidate lists directly for deletion to
chordal bipartite or strongly chordal graphs?}
Theorem~\ref{tu:compression} starts with a modulator, a set whose
removal leaves the target class. Theorem~\ref{tu:main} obtains one
by checking lists on earlier prefixes. Given only $G,k$, can we
construct lists of $O_\epsilon(k+1)$ vertices in
$2^{\epsilon k}N^{O(1)}$ time for every fixed $\epsilon>0$,
without invoking fast SAT or tensor contraction? One list must contain
an optimum whenever the budget suffices.
Compare Theorems~\ref{ws:lists} and~\ref{init:mod}.

\item\label{open:sat}
\emph{Does fixed-width decision SAT suffice to check a list for
transitive orientation?}
The two proofs use Boolean tensor contraction, one on ordered
paths and one on component tours (Theorem~\ref{ori:btsearch}
and Lemma~\ref{ori:eval}). For a list of length $p$ and each
fixed $\epsilon>0$, can we encode the feasible deletion choices
in $2^{\epsilon p}N^{O(1)}$ time without calling a fast SAT or tensor contraction algorithm?
We seek a disjunction of fixed-width CNF formulas with
$O_\epsilon(p+1)$ variables each.
\end{enumerate}
\clearpage
\section{A guide to the proofs}\label{first:routes}

\noindent
For a first reading, start with the \hyperref[first:exchange]{two paths
on page~\pageref*{first:exchange}}. Ask which deletion can move and which
bit the outside rule reads. Then follow either of the two comparisons
below. Each box links to the corresponding argument.

\begingroup
\tikzset{
 guide/.style={align=center,inner sep=3.5pt,rounded corners=2pt,
 text width=3.98cm,minimum height=1.04cm,font=\small,draw=dim!60},
 source/.style={guide,draw=ocean!75,fill=tint},
 relay/.style={guide,draw=ink!70,fill=mist!36},
 sink/.style={guide,draw=rust!70,fill=rust!4},
 via/.style={thick,draw=dim,->,>=stealth}}
\newcommand{\rdlink}[3]{\hyperref[#1]{\textbf{#2}}\\[-1pt]\hyperref[#1]{#3}}
\paragraph{One exchange, two outputs.}
Start with the query in Section~\ref{ov:network}. Take the
simultaneous cut lists of Section~\ref{A:sec:cuts} as given and
read Section~\ref{A:sec:repair}. A bipartite component contributes
only parity constraints on the vertices where we may still delete.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[source] (a) at (0,0) {\rdlink{A:lem:net}{One network}{All boundary colorings}};
 \node[relay] (b) at (5.15,0) {\rdlink{A:sec:repair}{Protected components}{Pairwise parities}};
 \node[sink] (c) at (10.30,.68) {\rdlink{A:sec:search}{Many short lists}{A formula for each}};
 \node[sink] (d) at (10.30,-.68) {\rdlink{A:sec:kernel}{One larger list}{A smaller graph}};
 \draw[via] (a)--(b);
 \draw[via] (b.east)--++(.4,0)|-(c.west);
 \draw[via] (b.east)--++(.4,0)|-(d.west);
\end{tikzpicture}
\end{center}

To derive the lists, return to the
\hyperref[ov:batch]{pair bound on page~\pageref*{ov:batch}}.
Section~\ref{A:sec:exchange} gives the cost of the branching.
For the role of the polynomial support, work through
Section~\ref{ov:support} before Lemma~\ref{S:lem:basis}.

\paragraph{Two exchanges, one test.}
For Multiway Cut, first compare the two ways of paying for the
star on page~\pageref{main:cuts}. It explains why the vertex proof
cannot start by bounding the number of terminals. Both proofs
end with the same question about connected components.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[source] (a) at (0,.68) {\rdlink{em:lists}{Edge list}{Few relevant terminals}};
 \node[source] (b) at (0,-.68) {\rdlink{mv:lists}{Vertex list}{Many protected terminals}};
 \node[relay] (c) at (5.15,0) {\rdlink{multi:star}{Add one vertex}{Compare two counts}};
 \node[sink] (d) at (10.30,0) {\rdlink{multi:exact}{Exact search}{Impose the budget}};
 \draw[via] (a.east)--++(.4,0)|-(c.west);
 \draw[via] (b.east)--++(.4,0)|-(c.west);
 \draw[via] (c)--(d);
\end{tikzpicture}
\end{center}
\endgroup

\paragraph{When does the observation have to change?}
For a common deletion in $G$ and $\overline G$, compare the
\hyperref[ov:joint]{four-cycle} with the
\hyperref[ori:restore-tree]{restoration lemma}. For two copies of
one matrix index, follow the \hyperref[ov:incidence]{jump} to
Theorem~\ref{tu:compression}. To see why preserving an optimum
can lose a count, follow Section~\ref{ov:multiplicity} to
\hyperref[road:count]{the counting map}.

\paragraph{Finding a particular result.}
The \hyperref[contents]{contents} list the chapters by graph family.
The \hyperref[road:results]{proof maps on
pages~\pageref*{road:results}--\pageref*{road:rules}} track shared
steps across families. \hyperref[result:index]{Appendix~A} on
pages~\pageref{result:index}--\pageref{map:R} compares input restrictions and
parameters. Table~\ref{tbl:reductions} gives selected lower bounds.
\clearpage
\phantomsection\label{contents}\pdfbookmark[1]{Contents}{contents-top}
\displaytitle{Contents}
\begingroup\small\setlength{\parskip}{1.1pt}
\ctgroup{The replacement problem}
\ctline{\ref*{chap:intro}}{chap:intro}{Introduction}
\ctline{}{reader:route}{\hspace{.95em}\textit{Main results}}
\ctline{\ref*{chap:overview}}{chap:overview}{Technical overview}
\ctline{}{ov:network}{\hspace{.95em}\textit{Odd Cycle Transversal, from a coloring to a cut}}
\ctline{}{ov:joint}{\hspace{.95em}\textit{One deletion set for two transitive orientations}}
\ctline{}{first:more}{\hspace{.95em}\textit{Further results by parameter and output}}
\ctline{}{first:literature}{\hspace{.95em}\textit{Prior work and scope}}
\ctline{}{first:questions}{\hspace{.95em}\textit{Open questions}}
\ctline{}{first:routes}{\hspace{.95em}\textit{Reading guide}}
\ctline{}{road:results}{\hspace{.95em}\textit{Locate, Preserve, Evaluate and the proof maps}}
\ctline{\ref*{chap:guide}}{chap:guide}{Preliminaries and composition of deletion problems}
\ctline{\ref*{chap:rules}}{chap:rules}{Boolean constraints on a deletion set}
\ctline{\ref*{chap:support}}{chap:support}{Representative families and lists of candidates}
\ctgroup{Cuts and odd cycles}
\ctline{\ref*{chap:parity}}{chap:parity}{Odd Cycle Transversal, Edge Bipartization and two-terminal cuts}
\ctline{\ref*{chap:tuples}}{chap:tuples}{Directed Tuple Cut, Almost 2-SAT and Vertex Cover above a bound}
\ctline{\ref*{chap:multiway}}{chap:multiway}{Multiway Cut with arbitrarily many terminals}
\ctline{\ref*{chap:terminaldegree}}{chap:terminaldegree}{Kernels for Vertex Multiway Cut under local restrictions}
\ctline{\ref*{chap:edgesat}}{chap:edgesat}{Edge Multiway Cut from decision SAT}
\ctline{\ref*{chap:multicut}}{chap:multicut}{Multicut and polynomial Turing kernels}
\ctline{\ref*{chap:width}}{chap:width}{Marked separators and approximation of Treewidth}
\ctline{\ref*{chap:barriers}}{chap:barriers}{Lower bounds for cuts, bisection and feedback problems}
\ctgroup{Deleting to an ordered graph}
\ctline{\ref*{chap:dictionary}}{chap:dictionary}{The classification of forbidden ordered triples}
\ctline{\ref*{chap:orientation}}{chap:orientation}{Deletion to one or two transitive orientations}
\ctline{\ref*{chap:ordnumeric}}{chap:ordnumeric}{Evaluating paths, components and the 256 masks}
\ctline{\ref*{chap:chordal}}{chap:chordal}{Chordal Vertex Deletion and a bound on each block}
\ctline{\ref*{chap:permutation}}{chap:permutation}{Permutation Vertex Deletion}
\ctline{\ref*{chap:pvdkernel}}{chap:pvdkernel}{A polynomial kernel for Permutation Vertex Deletion}
\ctline{\ref*{chap:ordercheck}}{chap:ordercheck}{Verifying a prescribed set of possible deletions}
\ctline{\ref*{chap:switches}}{chap:switches}{Two obstruction families and their geometry}
\ctline{\ref*{chap:ordprep}}{chap:ordprep}{Making every small extension feasible}
\ctline{\ref*{chap:ordprice}}{chap:ordprice}{A joint exchange for connected requests and paths}
\ctline{\ref*{chap:ordviews}}{chap:ordviews}{Bounding the number of relevant views}
\ctline{\ref*{chap:ordsigns}}{chap:ordsigns}{Preserving a transitive orientation at the ends of a path}
\ctline{\ref*{chap:ordnegative}}{chap:ordnegative}{Keeping a cycle away from its top}
\ctline{\ref*{chap:ordkernel}}{chap:ordkernel}{A polynomial kernel for one transitive orientation}
\ctline{\ref*{chap:ordbundle}}{chap:ordbundle}{One deletion budget for many graphs}
\ctline{\ref*{chap:ordboth}}{chap:ordboth}{Chordality and comparability on the same survivor}
\ctline{\ref*{chap:ordhosts}}{chap:ordhosts}{Intervals with shared labels and fixed tree hosts}
\ctline{\ref*{chap:ordgroups}}{chap:ordgroups}{Transitive orientations with prescribed crossing directions}
\clearpage
\displaytitle{Contents \textnormal{\normalsize (continued)}}
\ctgroup{Long obstructions and symmetry}
\ctline{\ref*{chap:localexchange}}{chap:localexchange}{A separator theorem for deletion to hereditary classes}
\ctline{\ref*{chap:attachment}}{chap:attachment}{Verification of the path conditions for six graph classes}
\ctline{\ref*{chap:limits}}{chap:limits}{Weak chordality, induced cycles and suns in split graphs}
\ctline{\ref*{chap:cbkernel}}{chap:cbkernel}{Chordal Bipartite Vertex Deletion}
\ctline{\ref*{chap:cborder}}{chap:cborder}{Verifying purchases on both shores}
\ctline{\ref*{chap:cbshore}}{chap:cbshore}{Finding a repair on one shore}
\ctline{\ref*{chap:cbvalues}}{chap:cbvalues}{Pricing component colors with ordered requirements}
\ctline{\ref*{chap:linkchain}}{chap:linkchain}{A chain of unsafe neighborhoods}
\ctline{\ref*{chap:linkdist}}{chap:linkdist}{Shortest paths and guarded stars}
\ctline{\ref*{chap:linkall}}{chap:linkall}{Arbitrary interactions among unsafe vertices}
\ctline{\ref*{chap:regions}}{chap:regions}{One repair across separated regions}
\ctline{\ref*{chap:orbits}}{chap:orbits}{Symmetry and Strongly Chordal Vertex Deletion}
\ctline{\ref*{chap:distance}}{chap:distance}{Distance-hereditary graphs}
\ctline{\ref*{chap:paired}}{chap:paired}{Hardness for prescribed pairs of deletions}
\ctgroup{Long cycles in a binary matrix}
\ctline{\ref*{chap:tinterval}}{chap:tinterval}{Chordal bipartite and strongly chordal deletion}
\ctline{\ref*{chap:tpanel}}{chap:tpanel}{One panel for arbitrarily many connectivity demands}
\ctline{\ref*{chap:tframes}}{chap:tframes}{Recognizing both sets of caps on a long cycle}
\ctline{\ref*{chap:taddress}}{chap:taddress}{Finding a nearby representative without an elimination order}
\ctline{\ref*{chap:tprice}}{chap:tprice}{A common price for total balance and permutation graphs}
\ctline{\ref*{chap:onesite}}{chap:onesite}{One extra vertex, a supplied order or a small frontier}
\ctgroup{Additional constraints on paths, cycles and orders}
\ctline{\ref*{chap:transport}}{chap:transport}{Terminal paths, short lists and compatibility of bounded rank}
\ctline{\ref*{chap:subsetforest}}{chap:subsetforest}{Hitting marked cycles by vertices or edges}
\ctline{\ref*{chap:observations}}{chap:observations}{First differences and terminal connections}
\ctline{\ref*{chap:records}}{chap:records}{One purchase for an order and several sets of records}
\ctline{\ref*{chap:extremes}}{chap:extremes}{Elimination orders, listed integers and shared chordality}
\ctline{\ref*{chap:landmarks}}{chap:landmarks}{Preserving every minimal repair with path landmarks}
\ctline{\ref*{chap:landsearch}}{chap:landsearch}{Testing many orientations on the same purchases}
\ctline{\ref*{chap:sharedgraphs}}{chap:sharedgraphs}{Sharing a price across interval and chordal graphs}
\clearpage
\displaytitle{Contents \textnormal{\normalsize (continued)}}
\ctgroup{Connectivity and marked cycles}
\ctline{\ref*{chap:active}}{chap:active}{Connectivity constraints with many potential edges}
\ctline{\ref*{chap:terminal}}{chap:terminal}{Terminal partitions and Node Multiway Cut-Uncut}
\ctline{\ref*{chap:blockmenu}}{chap:blockmenu}{A choice of group constraint in each block}
\ctline{\ref*{chap:blockowners}}{chap:blockowners}{Selecting the contacts of a passing block}
\ctline{\ref*{chap:blockrank}}{chap:blockrank}{One rank calculation for many block choices}
\ctline{\ref*{chap:blockchoice}}{chap:blockchoice}{Block rules and deterministic kernels for marked cycles}
\ctline{}{md:start}{\hspace{.95em}\textit{Deterministic search with two types}}
\ctline{}{dk:sec:result}{\hspace{.95em}\textit{Subset OCT and Subset Group Feedback Vertex Set}}
\ctgroup{Bounded treewidth and excluded minors}
\ctline{\ref*{chap:hereditary}}{chap:hereditary}{Deletion to classes of bounded treewidth and their flips}
\ctline{\ref*{chap:minorclosed}}{chap:minorclosed}{Vertex Planarization and fixed excluded minors}
\ctline{}{mc:sec:onepool}{\hspace{.95em}\textit{A polynomial encoding for a prescribed set}}
\ctline{}{mk:sec:road}{\hspace{.95em}\textit{Polynomial kernel for unit-cost vertex deletion}}
\ctline{}{mk:sec:how}{\hspace{.95em}\textit{Proof guide and the two geometric cases}}
\ctgroup{Restrictions on deletions and counting}
\ctline{\ref*{chap:actions}}{chap:actions}{Feedback Vertex Set with actions and local rules}
\ctline{\ref*{chap:octside}}{chap:octside}{Hereditary restrictions on an odd cycle transversal}
\ctline{\ref*{chap:fvsside}}{chap:fvsside}{A forbidden pattern in a feedback vertex set}
\ctline{\ref*{chap:restoration}}{chap:restoration}{Restoring vertices to a prescribed induced subgraph}
\ctline{\ref*{chap:evaluation}}{chap:evaluation}{The cost of evaluating a family of partial solutions}
\ctline{\ref*{chap:count}}{chap:count}{Counting minimum separators and prescribed-size deletions}
\ctline{\ref*{chap:countall}}{chap:countall}{Counting deletions of a prescribed size}
\ctline{\ref*{chap:countopt}}{chap:countopt}{Counting minimum sets with many certificates}
\ctgroup{Rules, objectives and parameters}
\ctline{\ref*{chap:boolean}}{chap:boolean}{A dichotomy for Boolean Min Ones}
\ctline{\ref*{chap:labels}}{chap:labels}{Minimum support over a finite alphabet}
\ctline{\ref*{chap:degreeside}}{chap:degreeside}{Feedback vertex sets of bounded induced degree}
\ctline{\ref*{chap:paths}}{chap:paths}{Long Path and Long Cycle under three parameterizations}
\ctline{\ref*{chap:tournaments}}{chap:tournaments}{Subset Feedback Arc Set in Tournaments}
\ctline{\ref*{chap:spanning}}{chap:spanning}{Degree-constrained spanning trees and forests}
\ctline{\ref*{chap:gain}}{chap:gain}{Edge deletion measured by the gain above a guarantee}
\ctline{\ref*{chap:arrangements}}{chap:arrangements}{The effect of summing all prefix cuts}
\ctline{}{result:index}{Selected results and lower bounds}
\ctline{}{references}{References}
\endgroup
\clearpage
\begingroup
\definecolor{mapink}{HTML}{163B59}
\definecolor{mapgreen}{HTML}{115B52}
\definecolor{maprust}{HTML}{883916}
\definecolor{maptint}{HTML}{EDF4F8}
\definecolor{maplight}{HTML}{EFF7F3}
\definecolor{mapwarm}{HTML}{FCF1E9}
\tikzset{
 mapnode/.style={rectangle,rounded corners=2pt,draw=mapink!60,
    line width=.5pt,fill=maptint,align=center,text width=133pt,
    minimum height=39pt,inner xsep=4pt,inner ysep=3pt,
    font=\small},
 mapresult/.style={mapnode,draw=mapgreen!85,fill=maplight,line width=.8pt},
 mapinput/.style={mapnode,draw=maprust!80,fill=mapwarm,densely dashed},
 mapline/.style={color=mapink!83,line width=.76pt,->,>=stealth,shorten >=1pt,rounded corners=3pt},
 maplane/.style={anchor=west,inner sep=0pt,text=mapink,font=\small\bfseries}
}
\newcommand{\mapbox}[7][mapnode]{%
 \node[#1] (#2) at (#3,#4) {%
  \hyperref[#5]{\textcolor{ink}{\textbf{#6}}}\\[-1pt]%
  {\footnotesize\hyperref[#5]{#7}}};}
\newcommand{\maplinks}[7][mapnode]{%
 \node[#1] (#2) at (#3,#4) {%
  \hyperref[#5]{\textcolor{ink}{\textbf{#6}}}\\[-1pt]%
  {\footnotesize#7}};}
\newcommand{\mapbar}[3]{%
 \node[maplane] (lane#1) at (0,#1) {#2};
 \draw[mist,line width=.55pt] ([xshift=8pt]lane#1.east)--(463,#1);}
\newcommand{\maplegend}{%
 \begin{center}\footnotesize
 \textcolor{mapink}{\rule{9pt}{5pt}}\enspace Structural argument
 \quad\textcolor{mapgreen}{\rule{9pt}{5pt}}\enspace Consequence
 \quad\textcolor{maprust}{\rule{9pt}{5pt}}\enspace Evaluation algorithm
 \end{center}}

\phantomsection\label{road:results}\label{road:lpe}
\pdfbookmark[2]{Locate, Preserve, Evaluate. Six comparisons}{maplpe}
\noindent{\large\bfseries Locate, Preserve, Evaluate\par}
\smallskip
\noindent Follow a row from left to right. A join marks an argument
shared by the rows. A fork marks a change in what the proof
must do. Select a box to open its statement or construction.
\par\medskip
\begingroup
\tikzset{
 lpe/.style={align=center,inner xsep=2pt,inner ysep=2pt,
   minimum height=33pt,rounded corners=1.6pt,line width=.52pt,
   font=\fontsize{9.4}{10.9}\selectfont},
 q/.style={lpe,text width=83pt,align=left,inner xsep=0pt},
 loc/.style={lpe,draw=mapgreen!82,fill=maplight,text width=107pt},
 keep/.style={lpe,draw=mapink!80,fill=maptint,text width=111pt},
 calc/.style={lpe,draw=maprust!78,fill=mapwarm,text width=104pt},
 joinpath/.style={line width=.78pt,color=dim!84},
 top/.style={inner sep=0pt,font=\small\bfseries,text=ink}}
\newcommand{\lpeQ}[4]{\node[q] (#1) at (41.5,#2)
  {\hyperref[#3]{\textcolor{ink}{\bfseries #4}}};}
\newcommand{\lpeL}[5]{\node[loc] (#1) at (155,#2)
  {\hyperref[#3]{\textcolor{ink}{#4}}\\\hyperref[#3]{#5}};}
\newcommand{\lpeP}[5]{\node[keep] (#1) at (285,#2)
  {\hyperref[#3]{\textcolor{ink}{#4}}\\\hyperref[#3]{#5}};}
\newcommand{\lpeE}[5]{\node[calc] (#1) at (409,#2)
  {\hyperref[#3]{\textcolor{ink}{#4}}\\\hyperref[#3]{#5}};}
\newcommand{\flow}[2]{\draw[joinpath] (#1.east) .. controls
  +(8pt,0pt) and +(-8pt,0pt) .. (#2.west);}
\newcommand{\stripe}[2]{\node[maplane,font=\fontsize{9.6}{11}\selectfont\bfseries]
  (band#1) at (0,#1) {#2};
  \draw[mist,line width=.45pt] ([xshift=8pt]band#1.east)--(463,#1);}
\noindent\begin{tikzpicture}[x=1pt,y=-.941pt]
\node[top,anchor=west] at (0,0) {Problem or goal};
\node[top,text=mapgreen] at (155,0) {Locate};
\node[top,text=mapink] at (285,0) {Preserve};
\node[top,text=maprust] at (409,0) {Evaluate};
\stripe{21}{Multiway Cut \enspace Different candidates, one test}
\lpeQ{qe}{46}{em:lists}{Edge cut}
\lpeQ{qv}{84}{mv:lists}{Vertex cut}
\lpeL{le}{46}{em:lists}{Forests of low load}{Thm.~\ref*{em:lists}}
\lpeL{lv}{84}{mv:lists}{Boundaries in an order}{Thm.~\ref*{mv:lists}}
\lpeP{psep}{65}{multi:exact}{One minimum}{separating all pairs}
\lpeE{esep}{65}{multi:star}{Count components}{with and without a hub}
\flow{qe}{le}\flow{qv}{lv}\flow{le}{psep}\flow{lv}{psep}\flow{psep}{esep}
\stripe{116}{Odd Cycle Transversal \enspace One network, two output sizes}
\lpeQ{qs}{141}{A:sec:search}{Search}
\lpeQ{qk}{179}{A:sec:kernel}{Kernel}
\lpeL{ls}{160}{A:lem:net}{Cuts for all boundary}{colorings, Lem.~\ref*{A:lem:net}}
\lpeP{ps}{160}{A:sec:repair}{A cheapest extension}{per feasible assignment}
\lpeE{es}{141}{A:sec:search}{Short lists}{Bounded-width SAT}
\lpeE{ek}{179}{A:sec:kernel}{One larger list}{Realize parity by paths}
\flow{qs}{ls}\flow{qk}{ls}\flow{ls}{ps}\flow{ps}{es}\flow{ps}{ek}
\stripe{211}{Orders \enspace Which paths can the exchange use?}
\lpeQ{qh}{236}{B:thm:main}{Chordal}
\lpeQ{qc}{274}{ori:search}{Comparability}
\lpeQ{qp}{312}{ori:consequences}{Permutation}
\lpeL{lh}{236}{B:thm:geometry}{Cliques on a tree}{Thm.~\ref*{B:thm:geometry}}
\lpeL{lc}{293}{ori:lists}{Lists from a modulator}{Thm.~\ref*{ori:lists}}
\lpeP{ph}{236}{B:thm:geometry}{Terminal deletions}{and chordality}
\lpeP{pc}{293}{ori:price}{Induced terminal paths}{on common vertices}
\lpeE{eh}{236}{B:sec:words}{Encode an}{elimination order}
\lpeE{ec}{274}{ori:prescribed}{One orientation}{Component tests}
\lpeE{ep}{312}{ori:btsearch}{Two orientations}{Identify deletion bits}
\flow{qh}{lh}\flow{lh}{ph}\flow{ph}{eh}
\flow{qc}{lc}\flow{qp}{lc}\flow{lc}{pc}\flow{pc}{ec}\flow{pc}{ep}
\stripe{344}{Total balance \enspace The diagonal changes, the price stays the same}
\lpeQ{qb}{369}{tu:both}{Chordal\newline bipartite, $A$}
\lpeQ{qt}{407}{tu:both}{Strongly\newline chordal, $A+I$}
\lpeL{lb}{388}{tu:compression}{Lists of indices}{Thm.~\ref*{tu:compression}}
\lpeP{pt}{388}{tm:main}{Decisions on $S$}{One price per index}
\lpeE{et}{388}{ib:main}{Test both shores}{One bit per index}
\flow{qb}{lb}\flow{qt}{lb}\flow{lb}{pt}\flow{pt}{et}
\stripe{439}{Fixed targets of bounded treewidth \enspace Prices and multiplicities}
\lpeQ{qd}{464}{hw:poly}{Decision}
\lpeQ{qn}{502}{hw:allprices}{Count by price}
\lpeL{ld}{483}{hw:lem:boundary}{A small boundary}{and private pieces}
\lpeP{pd}{464}{hw:thm:struct}{Minimum price}{at each trace}
\lpeP{pn}{502}{hw:product}{Multiplicity of}{each contribution}
\lpeE{ed}{464}{hw:poly}{Return a kernel}{for the target}
\lpeE{en}{502}{hw:thm:host}{Sum weights}{on a sparse graph}
\flow{qd}{ld}\flow{qn}{ld}\flow{ld}{pd}\flow{ld}{pn}\flow{pd}{ed}\flow{pn}{en}
\stripe{534}{Fixed excluded minors \enspace No bound on the width of the survivor}
\lpeQ{qm}{559}{mc:thm:target}{Including\newline planarization}
\lpeL{lm}{559}{mc:thm:transfer}{Local options}{to linear lists}
\lpeP{pm}{559}{mc:thm:band}{Minor tests across}{an intact band}
\lpeE{em}{559}{mc:lem:receiver}{Check representatives}{at a separator}
\flow{qm}{lm}\flow{lm}{pm}\flow{pm}{em}
\end{tikzpicture}
\endgroup
\par\smallskip
\noindent\small
Here $A$ is the adjacency matrix and $S$ the supplied modulator in Theorem~\ref{tu:compression}.
For the minor argument see the
\hyperref[road:minor]{map on page~\pageref*{road:minor}}.
For all dependencies see
\hyperref[road:toolkit]{pp.~\pageref*{road:toolkit}--\pageref*{road:rules}}.
\par\normalsize
\clearpage
\phantomsection\label{road:toolkit}
\pdfbookmark[2]{Proof map. Structural arguments and consequences}{mapwhole}
\noindent{\large\bfseries What the main arguments give\par}
\smallskip
\noindent An arrow points from an input to a result that uses it.
We show selected dependencies. The names and numbers open the
relevant statements. Each running time omits a polynomial factor.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.872pt]
\mapbar{5}{Cuts, parity and elimination orders}{177}
\mapbox{pack}{71}{39}{A:thm:exchange}{Exchange of sets}{Theorem~\ref*{A:thm:exchange}}
\mapbox{basis}{231}{39}{S:lem:basis}{Sparse supports}{Lemma~\ref*{S:lem:basis}}
\mapbox{chords}{392}{39}{B:thm:geometry}{Clique-tree geometry}{Theorem~\ref*{B:thm:geometry}}
\mapbox{cut}{71}{100}{A:thm:cut}{Simultaneous cut lists}{Theorem~\ref*{A:thm:cut}}
\mapbox{hits}{231}{100}{S:lem:positive}{Bounded positive hits}{Lemma~\ref*{S:lem:positive}}
\maplinks{chcheck}{392}{100}{B:sec:words}{Checking a chordal list}{Sections~\ref{B:sec:order}--\ref{B:sec:words}}
\mapbox[mapresult,font=\fontsize{9.3}{11}\selectfont]{oct}{71}{161}{A:thm:main}{OCT and Edge Bipartization}{Kernel and $2^{o(k)}$ search, \ref*{A:thm:main}}
\mapbox[mapinput]{sat}{231}{161}{hyp:sat}{Decision 3-SAT}{Search only, Thm.~\ref*{hyp:sat}}
\mapbox[mapresult]{chord}{392}{161}{B:thm:main}{Chordal deletion}{$2^{O_\gamma(k/\log^\gamma k)}$, \ref*{B:thm:main}}
\mapbox[mapinput]{tensor}{392}{220}{ori:btc}{Boolean contraction}{Theorem~\ref*{ori:btc}}
\draw[mapline] (pack)--(cut);
\draw[mapline] (basis)--(hits);
\draw[mapline] (cut)--(oct);
\draw[mapline] (hits.south) -- (231,130) -| (108,137);
\draw[mapline] (chords)--(chcheck);
\draw[mapline] (hits)--(chcheck);
\draw[mapline] (chcheck)--(chord);
\draw[mapline,maprust,densely dashed] (tensor)--(chord);
\draw[mapline,maprust,densely dashed] (sat)--(oct);
\node[anchor=west,inner sep=0pt,align=left,text width=297pt,font=\small] at (0,220)
 {For independent conflicts the cut argument changes.
  The reduction in Section~\ref{A:sec:independent} gives the
  opposite inference from a fast algorithm to Clique in FPT.};

\mapbar{261}{Terminal partitions and several observers}{209}
\mapbox{vertices}{71}{294}{module:M07}{Vertex cut lists}{Unbounded terminals, \S\ref*{module:M07}}
\mapbox{value}{231}{294}{val:main}{Closest cuts}{Activated ports, \ref*{val:main}}
\mapbox{first}{392}{294}{val:first}{First active entries}{Corollary~\ref*{val:first}}
\mapbox[mapresult]{many}{71}{355}{multi:exact}{Exact Multiway Cut}{Component counts, \ref*{multi:exact}}
\mapbox{requests}{231}{355}{pts:main}{Point requests}{Theorem~\ref*{pts:main}}
\mapbox[mapresult]{uncut}{392}{355}{uncut:time}{Cut-Uncut}{Search, \ref*{uncut:time}}
\mapbox[mapinput]{sparse}{71}{416}{num:sparse}{Sparse connectivity}{Corollary~\ref*{num:sparse}}
\mapbox{common}{231}{416}{old:charge}{Common surviving paths}{Theorem~\ref*{old:charge}}
\mapbox[mapresult]{fixed}{392}{416}{grp:fixed}{Fixed-group feedback}{Decision SAT, \ref*{grp:fixed}}
\draw[mapline] (vertices)--(many);
\draw[mapline] (vertices.east) -- (151,294) -- (151,324) -| (197,331);
\draw[mapline] (value)--(requests);
\draw[mapline] (first)--(uncut);
\draw[mapline] (requests)--(common);
\draw[mapline] (common.north east) -- (311,384) |- (uncut.west);
\draw[mapline,maprust,densely dashed] (sparse)--(many);
\draw[mapline] (151,320) -- (151,446) -- (392,446) -- (fixed.south);

\mapbar{457}{Permutation graphs and shared vertices}{199}
\mapbox{sep}{71}{493}{C:thm:cut}{Separator exchange}{Theorem~\ref*{C:thm:cut}}
\mapbox[mapresult]{kernel}{231}{493}{pvdkernel:thm:kernel}{Permutation kernel}{Theorem~\ref*{pvdkernel:thm:kernel}}
\mapbox[mapresult]{joint}{392}{493}{trace:explicit}{Joint kernel}{Corollary~\ref*{trace:explicit}}
\mapbox[mapresult,font=\fontsize{9.3}{11}\selectfont]{apx}{71}{553}{C:approx}{Constant-factor approximation}{Linear modulator, \ref*{C:approx}}
\mapbox{inside}{231}{553}{protected:main}{Protected vertices}{Replacement, \ref*{protected:main}}
\mapbox{bound}{392}{553}{trace:criterion}{Shared path criterion}{Theorem~\ref*{trace:criterion}}
\draw[mapline] (sep)--(apx);
\draw[mapline] (apx.east)--(151,553)|-(kernel.west);
\draw[mapline] (inside)--(kernel);
\draw[mapline] (bound)--(joint);
\draw[mapline] (kernel)--(joint);
\end{tikzpicture}
\clearpage

\phantomsection\label{road:orders}
\pdfbookmark[2]{Proof map. The two transitive orientations}{maporder}
\noindent{\large\bfseries The two inputs to subexponential orientation search\par}
\smallskip
\noindent The left argument follows one affordable optimum.
The right argument must be correct on every subset of a
specified list. The two tests share their deletion bits. A path calculation
checks the choices in the proposed list.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.872pt]
\node[maplane] at (0,5) {Finding a list};
\node[maplane] at (247,5) {Checking a list};
\draw[mist] (77,5)--(215,5) (333,5)--(463,5);
\begin{scope}[every node/.append style={text width=199pt,minimum height=42pt}]
\mapbox[mapnode,text width=199pt]{m}{108}{38}{init:mod}{Find the first modulator}{Local signs, or solve smaller prefixes}
\mapbox[mapnode,text width=199pt]{r}{108}{101}{ori:long}{Two long obstructions}{Positive odd rim or negative rim with a top}
\mapbox[mapnode,text width=199pt]{l}{108}{164}{ori:tidy}{Prepare bounded extensions}{Expose sites at which a change matters}
\mapbox[mapnode,text width=199pt]{v}{108}{227}{ori:catalogue}{Choose the relevant views}{One cost for each original vertex}
\mapbox[mapnode,text width=199pt]{h}{355}{38}{ori:homes}{Fold the protected graph}{A location in its modular decomposition}
\mapbox[mapnode,text width=199pt]{j}{355}{101}{ori:series}{Compress the complete joins}{Few positions and actual witnesses}
\mapbox[mapnode,text width=199pt]{s}{355}{164}{ori:small}{Sample the unknown orientation}{Short menus of possible slots}
\mapbox[mapnode,text width=199pt]{c}{355}{227}{ori:shortcheck}{Check small components}{Internal orders and external comparisons}
\end{scope}
\mapbox[mapnode,text width=89pt,minimum height=45pt]{pos}{50}{296}{ori:alternate}{Positive views}{Alternating signs}
\mapbox[mapnode,text width=89pt,minimum height=45pt]{neg}{166}{296}{ori:lift}{Negative views}{Common paths}
\mapbox[mapnode,text width=199pt]{both}{355}{296}{ori:prescribed}{Exact test in each polarity}{For each $X\subseteq E$, accept exactly when valid}
\mapbox[mapnode,text width=199pt]{price}{108}{363}{ori:onebit}{One bit for all the marks}{Keep paths, then recover the signs}
\mapbox[mapnode,text width=199pt]{join}{355}{363}{ori:joint}{Couple the two tests}{Use the same $X$ and one budget counter}
\mapbox[mapresult,text width=199pt]{solution}{108}{429}{ori:lists}{One list contains a joint optimum}{Linear size at each fixed rate, \ref*{ori:lists}}
\maplinks[mapinput,text width=199pt]{ord}{355}{429}{ori:btc}{Boolean tensor contraction}{Theorem~\ref{ori:btc} with the path test of Lemma~\ref{ori:wordtest}}
\maplinks[mapresult,text width=273pt]{jointsolve}{231.5}{499}{ori:search}{Search in the original deletion budget}{Theorems~\ref{ori:search} and~\ref{ori:btsearch}\qquad $2^{o(k)}N^{O(1)}$}
\mapbox[mapresult,text width=199pt]{single}{108}{565}{ori:consequences}{One polarity}{Comparability or cocomparability deletion}
\mapbox[mapresult,text width=199pt]{double}{355}{565}{ori:consequences}{Both polarities}{Permutation deletion and poset dimension}
\foreach \a/\b in {m/r,r/l,l/v,h/j,j/s,s/c,c/both,both/join,price/solution}
  \draw[mapline] (\a)--(\b);
\draw[mapline] (v.south)--(108,260)-|(pos.north);
\draw[mapline] (v.south)--(108,260)-|(neg.north);
\draw[mapline] (pos.south)--(50,339);
\draw[mapline] (neg.south)--(166,339);
\draw[mapline] (solution.south)--(108,475);
\draw[mapline] (join.west)--(233,363)--(233,475);
\draw[mapline,maprust,densely dashed] (ord.south)--(355,475);
\draw[mapline] (jointsolve.south)--(231.5,532)-|(single.north);
\draw[mapline] (jointsolve.south)--(231.5,532)-|(double.north);
\end{tikzpicture}
\clearpage
\phantomsection\label{road:before}
\pdfbookmark[2]{Proof map. Candidate lists before evaluation}{mapbefore}
\noindent{\large\bfseries Finding candidates before numerical evaluation\par}
\smallskip
\noindent We can afford a coarse repair while locating candidates.
We restore the whole graph before asking for a list containing
an optimum. This distinction matters already for two orientations.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{A first modulator for one orientation}{186}
\mapbox{bank}{231}{46}{init:bank}{An empty query}{A protected bank of sites}
\mapbox{local}{71}{46}{init:balls}{Positive views}{Orient overlapping balls}
\mapbox{neg}{392}{46}{init:turn}{Negative views}{Compare two crossings}
\draw[mapline] (bank)--(local);
\draw[mapline] (bank)--(neg);
\mapbox{excess}{231}{121}{lp:batch}{Above the cover LP}{Approximate just the excess}
\mapbox{signed}{71}{121}{init:repair}{One signed problem}{Use disjoint free sites}
\mapbox{sign}{392}{121}{init:boundary}{Bank contacts}{A bit per component}
\draw[mapline] (local)--(signed);
\draw[mapline] (neg.south)--(392,83)-|(110,97);
\draw[mapline] (excess)--(signed);
\draw[mapline] (signed.south)--(71,158)--(385,158)--(385,145);
\mapbox[mapresult,text width=201pt]{first}{354}{203}{init:mod}{Verify the first modulator}{Keep a verified set of linear size}
\draw[mapline] (sign.south east)--(434,154)--(434,179);
\node[anchor=west,text width=216pt,inner sep=0pt,font=\small] at (0,204)
 {The modulator may contain vertices left untouched by every optimum.
 Use it only to start the exact exchange.};

\mapbar{245}{One bit preserves a partition of any size}{178}
\draw[mapink!70,line width=.85pt] (31,289)--(430,289);
\draw[line width=3pt,mapgreen] (31,289)--(85,289) (163,289)--(217,289) (295,289)--(349,289);
\foreach \x/\n in {31/0,85/0,295/0,349/0}{
 \node[circle,fill=mapink,text=white,inner sep=0pt,minimum size=15pt,font=\small\bfseries] at (\x,289) {\n};}
\foreach \x in {163,217,430}{
 \node[circle,draw=mapink,fill=white,text=mapink,line width=1pt,inner sep=0pt,minimum size=15pt,font=\small\bfseries] at (\x,289) {1};}
\node[font=\scriptsize,text=mapgreen] at (58,267) {Class $A$};
\node[font=\scriptsize,text=mapgreen] at (190,267) {Class $B$};
\node[font=\scriptsize,text=mapgreen] at (322,267) {Class $C$};
\node[font=\scriptsize,text=mapgreen] at (430,267) {Class $D$};
\node[anchor=north west,text width=457pt,font=\small,inner sep=0pt] at (1,311)
 {Even with equal bits, $A$ and $C$ cannot merge.
 Their joining route would meet $B$.
 The thick segments are the old connections to preserve.
 On a tree, first mark the branchpoints and remove empty marks.};
\mapbox{names}{71}{396}{ori:hulls}{A four-site criterion}{Clique trees and lines}
\mapbox{save}{231}{396}{ori:restore-tree}{Keep the paths}{Restore old live items}
\mapbox{opp}{392}{396}{ori:recover-sign}{Recover the signs}{First opposing requests}
\draw[mapline] (names)--(save);
\mapbox[mapresult,text width=196pt]{price}{355}{466}{ori:price}{The joint exchange}{One payment per original site}
\draw[mapline] (save.south)--(231,432)-|(310,442);
\draw[mapline] (opp.south)--(392,442);
\mapbox[mapnode,text width=196pt]{restore}{108}{466}{init:idea}{Restore the original input}{Combine the preliminary modulators}
\mapbox[mapresult,text width=196pt]{joint}{108}{540}{init:raw}{One list for both polarities}{Keep the designated decisions}
\mapbox[mapresult,text width=196pt]{all}{355}{540}{side:rawlsts}{All 256 masks}{Use the dictionary and chordal lists}
\draw[mapline] (restore)--(joint);
\draw[mapline] (price.south)--(355,504)-|(187,516);
\draw[mapline] (joint)--(all);
\node[anchor=north west,text width=459pt,inner sep=0pt,font=\footnotesize] at (0,585)
 {The alternative \hyperref[ws:lists]{chordal start} uses weighted splits.
 The \hyperref[ori:prescribed]{numerical verifier} is a later step.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:masks}
\pdfbookmark[2]{Proof map. The 256 ordered-triple masks}{mapmasks}
\noindent{\large\bfseries One calculation for all the ordering masks\par}
\smallskip
\noindent The dictionary in Theorem~\ref{ord:dict} groups the
$256$ masks by graph property. The count on each green box
includes complementary masks. Lists can be found before
numerical evaluation by Theorem~\ref{side:rawlsts}.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.88pt]
\mapbar{5}{The calculation on a prescribed domain}{198}
\mapbox[mapinput]{contract}{71}{40}{ori:btc}{Boolean contraction}{Theorem~\ref*{ori:btc}}
\mapbox{wires}{231}{40}{ori:markwires}{Encoding the marks}{Section~\ref*{ori:markwires}}
\mapbox{probe}{392}{40}{ori:probe}{Signed failure tests}{Lemma~\ref*{ori:probe}}
\draw[mapline,maprust,densely dashed] (contract)--(wires);
\draw[mapline] (probe)--(wires);
\mapbox{hit}{71}{111}{S:lem:positive}{Bounded hits}{Lemma~\ref*{S:lem:positive}}
\mapbox{cnf}{231}{111}{ori:dense}{CNF with a side test}{Lemma~\ref*{ori:dense}}
\mapbox{implicit}{392}{111}{B:sec:tensor}{Implicit comparisons}{Section~\ref*{B:sec:tensor}}
\draw[mapline] (wires)--(cnf);
\draw[mapline] (wires.south)--(231,75)-|(implicit.north);
\mapbox[mapresult]{finite}{71}{184}{ori:256}{158 finite cases}{Obstructions of order $\le5$}
\mapbox{path}{231}{184}{ori:wordtest}{Path certificates}{Lemma~\ref*{ori:wordtest}}
\mapbox[mapresult]{ch}{392}{184}{B:thm:main}{4 chordal cases}{Theorem~\ref*{B:thm:main}}
\draw[mapline] (hit)--(finite);
\draw[mapline] (cnf.south)--(231,148)-|(109,160);
\draw[mapline] (cnf)--(path);
\draw[mapline] (implicit)--(ch);
\mapbox[mapresult]{direct}{71}{260}{ord:dict}{65 direct cases}{All graphs or bounded order}
\maplinks[mapresult]{set}{231}{260}{ori:codes}{25 orientation cases}{24 single and 1 joint, \ref{ori:btsearch}}
\mapbox[mapresult]{fvs}{392}{260}{ori:sparseforest}{4 forest cases}{Traversal test, \ref*{ori:sparseforest}}
\draw[mapline] (path)--(set);
\draw[mapline] (path.south)--(231,221)-|(fvs.north);
\mapbox[mapresult,text width=274pt]{entire}{231}{335}{ori:allbtc}{All 256 masks on a single graph}{Deterministic $2^{o(k)}N^{O(1)}$ search, \ref*{ori:allbtc}}
\draw[mapline] (set)--(entire);
\draw[mapline] (finite.south east)--(151,215)--(151,311);
\draw[mapline,preaction={draw=white,line width=3pt,-}] (ch.south west)--(311,215)--(311,311);
\draw[mapline] (direct.south)--(71,296)-|(116,311);
\draw[mapline] (fvs.south)--(392,296)-|(347,311);

\mapbar{389}{What changes for many graphs}{163}
\mapbox{private}{71}{427}{ori:maskfamily}{Private tests}{Protect the shared names}
\mapbox{prices}{231}{427}{trace:combine}{Combine the prices}{Theorem~\ref*{trace:combine}}
\mapbox{pathbound}{392}{427}{trace:criterion}{Path bounds}{Theorem~\ref*{trace:criterion}}
\draw[mapline,preaction={draw=white,line width=3pt,-}] (entire.south)--(231,369)--(191,369)--(191,398)--(71,398)--(private.north);
\draw[mapline] (private)--(prices);
\draw[mapline] (pathbound)--(prices);
\mapbox[mapresult,text width=202pt]{high}{107}{504}{ori:maskfamily}{Shared names at bounded cut rank}{Search and kernel, Theorem~\ref*{ori:maskfamily}}
\maplinks[mapresult,text width=202pt]{low}{356}{504}{trace:pathhard}{When the path bound fails}{A Hitting Set reduction at rank one, Theorems~\ref{trace:pathhard} and~\ref{ori:maskfamily}}
\draw[mapline] (prices.south)--(231,463)-|(high.north);
\draw[mapline] (pathbound.south)--(392,463)-|(low.north);
\node[anchor=north west,inner sep=0pt,text width=459pt,font=\small] at (0,548)
 {The second classification counts masks differently.
 The $223$ direct or finite cases need no path bound.
 For $15$ masks the bound is on the shared graph, for $15$
 on its complement and for $3$ on both.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:budget}
\pdfbookmark[2]{Proof map. One budget for many graphs}{mapbudget}
\noindent{\large\bfseries Which repeated vertices cost extra?\par}
\smallskip
\noindent Four tests $G_1,\ldots,G_4$ share the names $p,q,r,s$
shown below. Each name occurs twice. Any private vertices of
a graph may be assigned to that graph.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{A matching with one extra occurrence per test}{224}
\begin{scope}[every node/.style={font=\small}]
\foreach \i/\n/\x in {1/p/23,2/q/86,3/r/149,4/s/212}{
  \node[draw=mapink,fill=maptint,rounded corners=2pt,minimum height=21pt,minimum width=42pt] (t\i) at (\x,41) {$G_{\i}$};
  \node[circle,draw=mapink,fill=maptint,minimum size=19pt] (u\i) at (\x,104) {$\n$};
}
\foreach \i in {1,...,4}
  \draw[mapgreen,line width=1.6pt] (t\i)--(u\i);
\foreach \i/\j in {1/2,2/3,3/4}
  \draw[mapink!65,dashed,line width=.83pt] (u\i)--(t\j);
\draw[mapink!65,dashed,line width=.83pt,rounded corners=4pt] (u4.east)--(239,104)--(239,20)--(23,20)--(t1.north);
\node[align=center,text width=225pt] at (118,143) {Solid edges assign the four names.\\
Dashed edges use the allowance.};
\node[anchor=west,text width=204pt,align=left] at (255,84)
 {Each graph uses two shared names.
 Its solid edge gives it one of them.
 Every subfamily has at most as many internal repetitions
 as tests. Thus $s_0=4$ and $s_1=0$.\\[4pt]
 \hyperref[ori:matching]{Matching lemma, \ref*{ori:deficiency}}};
\end{scope}
\mapbar{184}{The two uses of bounded positive clauses}{205}
\mapbox[mapnode,text width=228pt]{guard}{231.5}{222}{ori:token}{Test the unassigned names}{One extra token for a private payment, (\ref*{ori:token})}
\mapbox[mapnode,text width=200pt]{active}{108}{295}{ori:active}{Search}{Keep linearly many relevant occurrences}
\mapbox[mapnode,text width=200pt]{reduced}{355}{295}{ori:screenkernel}{Kernel}{Keep polynomially many tests for every choice}
\draw[mapline] (guard.south)--(231.5,258)-|(active.north);
\draw[mapline] (guard.south)--(231.5,258)-|(reduced.north);
\mapbox[mapnode,text width=200pt]{unions}{108}{358}{ori:threegraphs}{Three disjoint unions}{One orientation, two orientations, chordality}
\mapbox[mapnode,text width=200pt]{marked}{355}{427}{ori:marked}{Preserve designated decisions}{Chordal and orientation reductions}
\draw[mapline] (active)--(unions);

\mapbox[mapnode,text width=200pt]{ports}{108}{427}{ori:ports}{Expose the common bits}{Keep separate private costs}
\mapbox[mapnode,text width=200pt]{restore}{355}{358}{ori:subdivision}{Forests by subdivision}{Protect each subdivision site by a clique}
\draw[mapline] (unions)--(ports);
\draw[mapline] (reduced)--(restore);
\draw[mapline] (restore)--(marked);
\draw[mapline] (marked)--(ports);
\maplinks[mapinput,text width=200pt]{calc}{108}{496}{ori:product}{Product and Boolean contraction}{Lemma~\ref{ori:product} and Theorem~\ref{ori:btc}}
\mapbox[mapresult,text width=200pt]{kernels}{355}{496}{ori:batchkernel}{Kernel for all 256 masks}{$k'\le k$ for 232, \ref*{ori:batchkernel}}
\draw[mapline,maprust,densely dashed] (ports)--(calc);
\draw[mapline] (marked)--(kernels);
\mapbox[mapresult,text width=200pt]{allgraphs}{108}{565}{ori:batch}{Search for all 256 masks}{$2^{o(k+s_a+u)}N^{O(1)}$, \ref*{ori:batch}}
\draw[mapline,maprust,densely dashed] (calc)--(allgraphs);
\node[anchor=west,text width=207pt,align=left,inner sep=0pt,font=\small] at (250,565)
 {The parameter also counts the $u$ names on which additional
 signed constraints are allowed. With just graph tests, $u=0$.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:common}
\pdfbookmark[2]{Proof map. Kernels and intersections}{mapcommon}
\noindent{\large\bfseries Which orders can we impose together?\par}
\smallskip
\noindent The top argument preserves prices through a prescribed budget.
The lower one imposes chordality and transitivity on the same survivor.
The two algorithms may use different orders of these vertices.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{A polynomial kernel for a single orientation}{220}
\mapbox{cover}{71}{44}{ck:mod}{Weighted failures}{A polynomial boundary}
\mapbox{regions}{231}{44}{ck:packing}{Private regions}{Compare path samples}
\mapbox{record}{392}{44}{ck:pointwise}{The torso test}{Parity and quadratic rows}
\draw[mapline] (cover)--(regions);
\mapbox{positive}{71}{123}{ck:tworows}{Positive views}{Two rows per fill}
\mapbox{negative}{231}{123}{ck:band}{Negative views}{Paths and a common top}
\mapbox{palette}{71}{191}{ck:palette}{Two possible colors}{Representatives at one price}
\mapbox[mapresult,text width=205pt]{output}{279}{191}{ck:kernel}{Comparability and its complement}{One domain for all designated traces, \ref*{ck:kernel}}
\draw[mapline] (regions.south)--(231,83)-|(positive.north);
\draw[mapline] (regions)--(negative);
\draw[mapline] (positive)--(palette);
\draw[mapline] (negative.south)--(negative.south |- output.north);
\draw[mapline] (palette)--(output);
\draw[mapline] (record.south)--(392,121)--(343,121) coordinate (lowerright)--(lowerright |- output.north);
\maplinks[mapresult,text width=199pt]{single}{108}{262}{ori:maskrule}{Return to the same mask}{All 256 descriptions, Theorem~\ref{ori:maskrule}}
\maplinks[mapresult,text width=199pt]{mixed}{355}{262}{ori:batchkernel}{One record for a mixture}{Overlap parameter, Theorem~\ref{ori:batchkernel}}
\draw[mapline] (output.south)--(279,226)-|(single.north);
\draw[mapline] (output.south)--(279,226)-|(mixed.north);
\mapbar{313}{A common repair on a single graph}{175}
\mapbox{trace}{71}{352}{dt:prepare}{Small public traces}{Mark clique-tree bags}
\mapbox{reduce}{231}{352}{dt:short}{Retain public witnesses}{Keep the possible failures}
\mapbox[mapinput]{test}{392}{352}{dt:verify}{Test a proposed list}{At most 16 eligible sites per sign table}
\draw[mapline] (trace)--(reduce);
\mapbox{gates}{71}{425}{dt:gate}{Keep broken paths apart}{Exclude a first new hole}
\mapbox{sign}{231}{425}{dt:chains}{Compare exposed signs}{Exclude a parity conflict}
\draw[mapline] (reduce.south)--(231,389)-|(gates.north);
\draw[mapline] (reduce)--(sign);
\mapbox[mapnode,text width=191pt]{price}{151}{493}{dt:local}{Price each clique-tree region}{Hold both kinds of information}
\draw[mapline] (gates.south)--(gates.south |- price.north);
\draw[mapline] (sign.south)--(sign.south |- price.north);
\mapbox[mapresult,text width=168pt]{both}{372}{493}{dt:main}{Chordal comparability}{Time and kernel, Theorem~\ref*{dt:main}}
\draw[mapline] (price)--(both);
\draw[mapline] (test.south)--(test.south |- both.north);
\mapbox[mapnode,text width=191pt]{classes}{151}{564}{ord:dict}{Simplify the remaining conditions}{Complementation and bounded hits}
\mapbox[mapresult,text width=168pt]{inter}{372}{564}{dt:intersection}{Intersections of masks}{Corollary~\ref*{dt:intersection}}
\draw[mapline] (classes)--(inter);
\draw[mapline] (both)--(inter);
\end{tikzpicture}
\clearpage
\phantomsection\label{road:further}
\pdfbookmark[2]{Proof map. Finding a list and checking it}{mapfurther}
\noindent{\large\bfseries What survives a change of deletion set?\par}
\smallskip
\noindent In each row the left input concerns the choice of vertices.
The middle input checks the resulting possibilities. Pay attention to
the parameter in the last column.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{A rank calculation and two kinds of tree}{206}
\mapbox{labels}{71}{52}{sf:many}{Point requests}{Differences of potentials}
\mapbox{ranks}{231}{52}{sf:eq}{Two component ranks}{Test every marked edge}
\mapbox[mapresult]{sfvs}{392}{52}{sf:main}{Subset FVS}{$2^{o(k)}$, Theorem~\ref*{sf:main}}
\mapbox{splits}{71}{122}{dh:offer}{Split decomposition}{Two traces on each part}
\mapbox{sq}{231}{122}{dh:square}{Order the square}{A torso and short witnesses}
\mapbox[mapresult]{distance}{392}{122}{dh:main}{Distance-hereditary}{$2^{o(k)}$, Theorem~\ref*{dh:main}}
\mapbox{bags}{71}{192}{trees:host}{Name the junctions}{Common clique witnesses}
\mapbox{interval}{231}{192}{trees:interval}{Test the segments}{One price for many copies}
\mapbox[mapresult]{host}{392}{192}{trees:fixed}{Fixed tree host}{$2^{o(k+\alpha(G))}$, \ref*{trees:fixed}}
\foreach \a/\b/\c in {labels/ranks/sfvs,splits/sq/distance,bags/interval/host}{
  \draw[mapline] (\a)--(\b);
  \draw[mapline] (\b)--(\c);}
\mapbar{250}{Two ways to restrict chordal bipartite deletion}{231}
\mapbox{shore}{71}{301}{shore:overlap}{One buyable shore}{Overlapping chordal tests}
\mapbox{safe}{71}{376}{link:eliminate}{Safe vertex links}{Signed square sums}
\mapbox[mapinput]{check}{231}{338}{ib:main}{One prescribed list}{Both shores, $2^{o(p)}$}
\mapbox[mapresult]{onerow}{392}{301}{shore:one}{One-shore deletion}{$2^{o(k)}$, Theorem~\ref*{shore:one}}
\mapbox[mapresult]{alllinks}{392}{376}{link:local}{All links safe}{$2^{o(k)}$, Theorem~\ref*{link:local}}
\draw[mapline] (shore.east)--(check.west);
\draw[mapline] (safe.east)--(check.west);
\draw[mapline] (check.east)--(onerow.west);
\draw[mapline] (check.east)--(alllinks.west);
\mapbar{430}{Questions about terminal connectivity}{205}
\mapbox{cost}{71}{480}{old:charge}{Common paths}{Preserve terminal groups}
\mapbox{out}{231}{480}{term:questions}{Small pieces}{Check the exact partition}
\mapbox[mapresult]{questions}{392}{480}{term:answers}{Terminal formulas}{$2^{o(k+t+m)}$, \ref*{term:answers}}
\draw[mapline] (cost)--(out);
\draw[mapline] (out)--(questions);
\node[anchor=north west,text width=460pt,font=\small,inner sep=0pt] at (0,527)
 {A prescribed domain has $p$ names. To obtain the budget bound from
 this test each branch must offer only $O_\epsilon(k+1)$ names.
 For terminal formulas $t$ counts terminals and $m$ counts auxiliary
 choices. For \hyperref[uncut:time]{prescribed groups on a chordal
 bipartite graph} the exponent only counts the budget.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:total}
\pdfbookmark[2]{Proof map. Total balance and the two graph targets}{maptotal}
\noindent{\large\bfseries Why the two graph targets have the same search bound\par}
\smallskip
\noindent Deleting vertex $v$ erases both its row and its column.
An obstruction may use different sets of row and column indices.
The two incidence graphs below differ only at the diagonal.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{From a supplied modulator to a list on the original names}{226}
\mapbox{cuts}{71}{54}{jump:panel}{One jump per path}{Also used for signs}
\mapbox{panel}{231}{54}{ti:all}{Break all bad paths}{No charge per mask}
\mapbox{public}{392}{54}{tp:rounds}{Two shortenings}{Make small extensions valid}
\draw[mapline] (cuts)--(panel);
\draw[mapline] (panel)--(public);
\mapbox{whole}{71}{131}{tf:represent}{Representatives}{One pair of cap sets}
\mapbox{medium}{231}{131}{tf:detour}{One arc suffices}{Transfer a closed walk}
\mapbox[mapresult]{list}{392}{131}{tu:compression}{Linear lists}{Keep both copies together}
\draw[mapline] (whole)--(medium);
\draw[mapline] (medium)--(list);
\draw[mapline] (public)--(list);
\mapbox{joint}{71}{207}{tm:main}{Shared price}{See the next map}
\mapbox[mapinput]{test}{231}{207}{ib:main}{Domain verifier}{Test $p$ indices in $2^{o(p)}$}
\mapbox[mapresult]{search}{392}{207}{tu:main}{Total balance}{$2^{o(k+r)}$, Theorem~\ref*{tu:main}}
\draw[mapline] (joint.north east)--([xshift=-39pt]medium.south);
\draw[mapline] (list)--(search);
\draw[mapline,maprust,densely dashed] (test)--(search);
\mapbar{267}{One symmetric matrix gives $r=0$}{164}
\mapbox{zero}{71}{320}{tu:both}{Open neighborhood}{$A(G)$}
\mapbox[mapresult]{cb}{231}{320}{tu:both}{Chordal bipartite}{$2^{o(k)}$ search}
\mapbox[mapresult]{sparse}{392}{320}{bp:budget}{Polynomial kernel}{$k'\le k$}
\mapbox{ones}{71}{395}{tu:both}{Closed neighborhood}{$I+A(G)$}
\mapbox[mapresult]{sc}{231}{395}{tu:both}{Strongly chordal}{$2^{o(k)}$ search}
\mapbox[mapresult]{orbit}{392}{395}{orb:strong}{Strongly chordal kernel}{$k'\le (k+2)^{O(1)}$}
\draw[mapline] (zero)--(cb);
\draw[mapline] (ones)--(sc);
\draw[mist] (311,290)--(311,426);
\mapbar{452}{Two ways to change the problem}{176}
\mapbox{equal}{71}{504}{tu:main}{Several matrices}{A common symmetric part}
\mapbox[mapresult]{two}{231}{504}{tu:assemble}{One set of deletions}{Charge $r$ exceptional indices}
\mapbox[mapresult]{apart}{392}{504}{B:cor:blocks}{A cap per block}{Strongly chordal, $2^{o(b)}$}
\draw[mapline] (equal)--(two);
\node[anchor=north west,text width=459pt,font=\small,inner sep=0pt] at (0,556)
 {The two kernels use separate reductions. Their output budgets
  do not enter the search proof. A fixed-rate list and direct
  enumeration already give
  \hyperref[tu:elementary]{single-exponential search}
  without fast numerical evaluation.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:price}
\pdfbookmark[2]{Proof map. One price and many detours}{mapdetours}
\noindent{\large\bfseries What must survive when one payment affects many paths?\par}
\smallskip
\noindent A private interval is shared by all tests with the same
private exclusions. Each test keeps its own full exclusion and its
own metric. Follow the two comparisons separately.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{Getting a code at the needed sites}{181}
\mapbox{test}{71}{51}{tr:bits}{Interval membership}{The order is unknown}
\mapbox{linear}{231}{51}{tr:near}{Addresses}{Linear total over all masks}
\mapbox{read}{392}{51}{tr:five}{A reading}{At most five old steps}
\draw[mapline] (test)--(linear);
\draw[mapline] (linear)--(read);
\mapbox{bits}{71}{126}{tf:both}{Preserve witnesses}{Including negative answers}
\mapbox{approach}{231}{126}{tr:two}{Two-step approaches}{A middle may be restored}
\mapbox{measure}{392}{126}{tm:metric}{Distance codes}{Compare within one test}
\draw[mapline] (bits)--(approach);
\draw[mapline] (approach.north east)--(read.south west);
\draw[mapline] (read)--(measure);
\mapbar{181}{Comparing the partitions on the same probes}{185}
\mapbox{local}{71}{238}{ti:passes}{Local changes}{Hold the observed statuses}
\mapbox{drop}{231}{224}{ti:location}{Drop occurrences}{Locate the unique price}
\mapbox{add}{231}{289}{tm:approaches}{Restore middles}{Use the original intervals}
\mapbox{proof}{392}{254}{tm:lift}{No new merger}{Compare old identifiers}
\draw[mapline] (local.east)--(drop.west);
\draw[mapline] (local.east)--(add.west);
\draw[mapline] (drop.east)--(proof.west);
\draw[mapline] (add.east)--(proof.west);
\mapbar{348}{Assigning colors and lifting the purchase}{193}
\mapbox{layout}{71}{400}{chain:layout}{Held junctions}{Two neighboring borders}
\mapbox{three}{231}{400}{tm:local}{Three colors}{Test only available readings}
\mapbox{pairs}{392}{400}{tm:paired}{Either diagonal}{One pair of colors per site}
\draw[mapline] (layout)--(three);
\draw[mapline] (three)--(pairs);
\mapbox{fixed}{392}{481}{tm:contract}{A fixed palette}{One price per part}
\mapbox[mapresult]{detour}{231}{481}{tm:main}{Old detours}{At most $241$ marks per run}
\mapbox[mapresult]{transfer}{71}{481}{tf:detour}{No new hole}{One common exclusion}
\draw[mapline] (pairs)--(fixed);
\draw[mapline] (fixed)--(detour);
\draw[mapline] (detour)--(transfer);
\node[anchor=north west,text width=459pt,font=\small,inner sep=0pt] at (0,533)
 {Dropping an occurrence leaves its physical price unchanged.
 The temporary restoration uses no drops. With these two
 comparisons the first omitted occurrence on a path can be
 charged to its old component
 (\hyperref[tm:prefix]{Section~\ref*{tm:lift}}).
 The final \hyperref[tu:assemble]{verification} checks the original
 incidences.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:diagonal}
\pdfbookmark[2]{Proof map. Permutation and total balance together}{mapdiagonal}
\noindent{\large\bfseries A permutation graph with prescribed diagonals\par}
\smallskip
\noindent A loop marks a diagonal one. After the small tests,
the remaining obstruction is a path between nonadjacent looped
vertices with unlooped interior. Follow one diagonal
through a purchase that must serve all of them.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{Prepare the same public set for the two tests}{175}
\mapbox{orient}{71}{55}{ori:prepare}{Two orientations}{Include the isolate}
\mapbox{incidence}{392}{55}{tp:small}{Total balance}{Use both copies}
\mapbox{common}{231}{55}{diag:setup}{Public vertices}{Promote the union}
\draw[mapline] (orient)--(common);
\draw[mapline] (incidence)--(common);
\mapbox{witness}{71}{134}{arms:union}{Short connections}{Keep both answers}
\mapbox{word}{231}{134}{diag:column}{One switch per site}{Its looped neighbors}
\mapbox{bank}{392}{134}{ori:banks}{Held basis}{Separate the free lines}
\draw[mapline] (common)--(word);
\draw[mapline] (word)--(bank);
\mapbox{lift}{71}{212}{diag:paths}{An unlooped passage}{An old private path}
\mapbox{signal}{231}{212}{diag:signals}{A signal on a line}{No nearby old end}
\mapbox{buy}{392}{212}{ori:more}{One price}{Keep names and signals}
\draw[mapline] (witness)--(lift);
\draw[mapline] (bank)--(buy);
\draw[mapline] (buy)--(signal);
\draw[mapline] (signal)--(lift);
\mapbar{265}{If a new forbidden path survived}{242}
\mapbox{shape}{71}{318}{diag:shapes}{The obstruction}{Nine names or a path}
\mapbox{high}{231}{318}{diag:high}{Interior checkpoints}{One common switch}
\mapbox{walk}{392}{318}{diag:walk}{An old walk}{Four marks per piece}
\draw[mapline] (shape)--(high);
\draw[mapline] (high)--(walk);
\draw[mapline] (lift.south)--(71,243)--(456,243)--(456,293);
\mapbox{forbid}{392}{395}{diag:end}{A contradiction}{Use two looped visits}
\mapbox{face}{231}{395}{tf:face}{A short interval}{Also used for holes}
\mapbox[mapinput]{check}{71}{395}{ori:eval}{Check the original bits}{One component test}
\draw[mapline] (walk)--(forbid);
\draw[mapline] (face)--(forbid);
\mapbox[mapresult,text width=202pt]{both}{108}{478}{diag:main}{One shared deletion set}{Permutation and total balance in $2^{o(k)}$}
\mapbox[mapresult,text width=202pt]{switch}{355}{478}{diag:family}{Several related graphs}{Pay for the exceptions, $2^{o(k+r)}$}
\draw[mapline,maprust,densely dashed] (check.south)--(71,454);
\draw[mapline] (forbid.south)--(392,434)-|(164,454);
\draw[mapline] (both)--(switch);
\node[anchor=north west,text width=459pt,font=\small,inner sep=0pt] at (0,533)
  {For many inputs, \hyperref[mx:five]{five states} describe
   the effect of a matrix module. This gives
   \hyperref[mx:main]{a kernel and a joint search algorithm}
   when each layer has a bounded number of such modules
   and the eligible cores are disjoint.
   \hyperref[mx:hard]{Two unrelated inputs} already give
   $\mathsf{W[1]}$-hardness.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:links}
\pdfbookmark[2]{Proof map. The earlier link arguments}{maplinkswide}
\noindent{\large\bfseries Which links can force a long cycle?\par}
\smallskip
\noindent A link is unsafe when it fails the chordal bipartite
test. Write $u$ for the number of vertices with unsafe links.
These alternative arguments lead to the \hyperref[road:total]{general matrix theorem}.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{Keeping a linear list of possible purchases}{202}
\mapbox{cut}{71}{52}{lv:cut}{Valued cuts}{Normalize a leading term}
\mapbox{palette}{231}{52}{lv:palette}{Component colors}{An ordered veto}
\mapbox{suffix}{392}{52}{chain:common}{Full label or suffix}{One sequence of requests}
\mapbox{safe}{71}{127}{link:eliminate}{Safe links}{Signed sums on squares}
\mapbox[mapinput]{domain}{231}{127}{ib:main}{Both shores}{Check $p$ names in $2^{o(p)}$}
\mapbox[mapresult]{chain}{392}{127}{chain:main}{Nested neighborhoods}{$2^{o(k)}$, Theorem~\ref*{chain:main}}
\draw[mapline] (cut)--(palette);
\draw[mapline] (palette)--(suffix);
\draw[mapline] (suffix)--(chain);
\draw[mapline,maprust,densely dashed] (domain)--(chain);
\draw[mapline] (safe.south)--(71,164)-|(chain.south);
\mapbar{194}{Arbitrary intersections of unsafe neighborhoods}{216}
\mapbox{pack}{71}{240}{arms:union}{Short witnesses}{One answer for each pair}
\mapbox{res}{231}{240}{arms:distance}{Distances}{Both signs of a path test}
\mapbox{star}{71}{311}{arms:star}{Guarded stars}{A center may be bought}
\mapbox{two}{231}{311}{arms:price}{Competing vetoes}{Completely joined borders}
\mapbox[mapresult]{all}{392}{276}{raw:main}{All interactions}{$2^{o(k+u)}$, Theorem~\ref*{raw:main}}
\draw[mapline] (pack)--(res);
\draw[mapline] (res.east)--(all.west);
\draw[mapline] (two.east)--(all.west);
\draw[mapline] (star.south)--(71,350)-|([xshift=-29pt]all.south);
\draw[mapline,maprust,densely dashed] (domain.south east)--(311,150)--(311,183)--(448,183)--(448,251);
\mapbar{382}{Replacing the count of unsafe vertices}{200}
\mapbox{reserve}{71}{434}{window:reserve}{Bounded gaps}{Preserve a set of purchases}
\mapbox[mapresult]{witness}{231}{434}{window:main}{Two witnesses}{$2^{o(k+r)}$, \ref*{window:main}}
\mapbox[mapresult]{fans}{231}{511}{window:fan}{Induced fans}{$2^{o(k+p_d)}$, \ref*{window:fan}}
\mapbox[mapresult]{reg}{392}{472}{reg:many}{Separate regions}{$2^{o(t+b_t)}$, \ref*{reg:many}}
\draw[mapline] (reserve)--(witness);
\draw[mapline] (reserve.south)--(71,511)--(fans.west);
\draw[mapline] ([xshift=32pt]all.south)--([xshift=32pt]reg.north);
\draw[mapline] (all.south)--(392,365)--(311,365)--(311,434)--(witness.east);
\draw[mapline] (311,434)--(311,511)--(fans.east);
\node[anchor=north west,text width=460pt,font=\small,inner sep=0pt] at (0,553)
 {Here $r$ and $p_d$ count disjoint charges of the indicated kind.
 The \hyperref[tu:both]{general search bound} uses $k$ alone.
 For the unrestricted kernel see \hyperref[bp:budget]{Theorem~\ref*{bp:budget}}.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:short}
\pdfbookmark[2]{Proof map. A common color for each component}{mapshort}
\noindent{\large\bfseries A common color for each component\par}
\smallskip
\noindent Each list has at most $s$ colors. The palette is arbitrary.
A requirement on a connected set vanishes if we delete any of its
vertices. Put $t=k+m+16$ for budget $k$ and $m$ Boolean controls.
\maplegend
\noindent\hspace*{-7pt}\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{Find a first set of possible deletions}{158}
\mapbox{support}{71}{57}{sl:project}{Connected sets}{Send rows to points}
\mapbox{common}{231}{57}{sl:mark}{One color variable}{Rank at all colors}
\mapbox{first}{392}{57}{sl:initial}{A first set}{Transmit unmarked lists}
\draw[mapline] (support)--(common);
\draw[mapline] (common)--(first);
\mapbox{hold}{392}{139}{sl:domain}{Keep the first set}{Hold all other vertices}
\mapbox[mapresult]{kernel}{231}{139}{sl:main}{A kernel in $t$}{Quasipolynomial size}
\mapbox[mapresult]{dense}{71}{139}{sl:transmit}{Polynomial size}{Lists meet all long paths}
\draw[mapline] (first)--(hold);
\draw[mapline] (hold)--(kernel);
\draw[mapline] (kernel)--(dense);
\mapbar{192}{Shrink further for search}{120}
\mapbox{panel}{71}{244}{col:panel}{A small set $T$}{Consistent off $T$}
\mapbox{core}{231}{244}{mv:deferred}{Divide the graph}{Keep $T$ on the core}
\mapbox{outside}{392}{244}{sl:coreprice}{Pay on the core}{Few pieces still cost}
\draw[mapline] (hold.south)--(392,177)--(-10,177)--(-10,244)--(panel.west);
\draw[mapline] (panel)--(core);
\draw[mapline] (core)--(outside);
\mapbox{local}{392}{323}{tc:all}{Many local cuts}{One set of controls}
\mapbox{colors}{231}{323}{tc:alternative}{Two losses}{Keep a second optimum}
\mapbox{loop}{71}{323}{cr:contact}{Repeat the reduction}{A linear list of sites}
\draw[mapline] (outside)--(local);
\draw[mapline] (local)--(colors);
\draw[mapline] (colors)--(loop);
\mapbar{378}{Check on the original records}{148}
\mapbox{choose}{71}{430}{sl:check}{First active list}{Choose one color}
\mapbox{join}{231}{430}{multi:star}{Connect color nodes}{Count components}
\mapbox[mapinput]{eval}{392}{430}{active:thm}{Evaluate the count}{One bit per choice}
\draw[mapline] (loop.west)--(-10,323)--(-10,430)--(choose.west);
\draw[mapline] (choose)--(join);
\draw[mapline,maprust,densely dashed] (join)--(eval);
\mapbox[mapresult,text width=202pt]{search}{355}{509}{sl:main}{Short lists in $2^{o(t)}$ time}{Arbitrary graphs and integer prices}
\mapbox[mapresult,text width=202pt]{owner}{108}{509}{sl:outside}{An outside owner}{Two cuts and the same final test}
\draw[mapline,maprust,densely dashed] (eval.south)--(392,485);
\draw[mapline] (search)--(owner);
\node[anchor=north west,text width=459pt,font=\small,inner sep=0pt] at (0,551)
  {The kernel uses the first set directly. The proof for
   \hyperref[sl:owners]{a request controlled by a distant vertex}
   gives the search bound. In both arguments the strengthening
   used to find the set is discarded before checking a solution.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:colors}
\pdfbookmark[2]{Proof map. Compatibility of bounded rank}{mapcolors}
\noindent{\large\bfseries One compatibility matrix, many components\par}
\smallskip
\noindent An active record permits a color at an intact support
exactly when the corresponding entry is zero. The rational rank
is fixed. The graph is arbitrary and $m$ counts the control bits.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{Why two rows may agree on a color}{171}
\node[anchor=west,inner sep=0pt] at (3,68) {$\begin{array}{c|rrr}
     & z_1&z_2&z_3\\ \hline
  p_1&0&0&2\\
  p_2&3&0&0\\
  p_3&3&0&2
\end{array}$};
\node[anchor=west,text width=302pt,font=\small,inner sep=0pt] at (150,67)
 {The third row is the sum of the first two. A component
 containing the first two records can use $z_2$. The third
 record imposes no new restriction there. In general a basis
 determines all common colors.};
\mapbar{130}{Locate the possible purchases}{150}
\mapbox{span}{71}{182}{cr:guard}{A linear boundary}{Use constant spans}
\mapbox{one}{231}{182}{cr:query}{One first set}{A common interior color}
\mapbox{terms}{392}{182}{tv:cover}{Terminal cuts}{Include interior vetoes}
\draw[mapline] (span)--(one);
\draw[mapline] (terms)--(one);
\mapbox{repeat}{71}{263}{cr:offers}{One payment per site}{Sum the local inequalities}
\mapbox{core}{231}{263}{mv:deferred}{A core and pieces}{Few contacts per piece}
\mapbox{small}{392}{263}{tc:all}{Simultaneous cuts}{Share the parameters}
\draw[mapline] (one)--(core);
\draw[mapline] (terms)--(small);
\draw[mapline] (core)--(small);
\draw[mapline] (small.south)--(392,301)-|([xshift=32pt]repeat.south);
\node[maplane] (lane333) at (84,333) {Check one label per surviving component};
\draw[mist,line width=.55pt] ([xshift=8pt]lane333.east)--(463,333);
\mapbox[mapinput]{times}{392}{389}{eg:times}{Integer lists}{Allow ties and gaps}
\mapbox[mapinput]{join}{231}{389}{eg:joins}{Join of active facts}{One index along each edge}
\mapbox[mapresult]{finish}{71}{389}{cr:main}{Fixed matrix}{Search in $2^{o(k+m)}$}
\draw[mapline,maprust,densely dashed] (times)--(join);
\draw[mapline,maprust,densely dashed] (join)--(finish);
\draw[mapline] ([xshift=-26pt]repeat.south)--([xshift=-26pt]finish.north);
\mapbox[mapresult]{vectors}{71}{471}{cr:vectors}{Vector records}{Bound rank per component}
\mapbox[mapresult]{cut}{231}{471}{cr:demands}{Vertex Multicut}{Bound rank of the demands}
\mapbox[mapresult]{sinks}{392}{471}{cr:sinks}{Adding sinks}{One price for all inputs}
\draw[mapline] (finish)--(vectors);
\draw[mapline] (vectors)--(cut);
\draw[mapline] (vectors.south)--(71,512)-|(sinks.south);
\node[anchor=north west,inner sep=0pt,text width=458pt,font=\small] at (1,544)
 {With \hyperref[cr:later]{later erasures}, one can
 retain the first set and obtain a quasipolynomial kernel.
 For the search result with erasures see the
 \hyperref[road:records]{record proof} and its graph hypotheses.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:records}
\pdfbookmark[2]{Proof map. A vertex and its coordinates}{maprecords}
\noindent{\large\bfseries Why one vertex can be the only common answer\par}
\smallskip
\noindent A purchase can remove a graph vertex and a coordinate
in many matrices. The graph, the records and their activation rules
share one decision. The example opens Section~\ref{rc:model}.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{One deletion on a four-cycle}{147}
\draw[mapink,line width=1.05pt] (79,38)--(79,101)--(23,101);
\draw[maprust,line width=.82pt,densely dashed] (23,101)--(23,38)--(79,38);
\foreach \a/\b/\t in {79/38/b,79/101/c,23/101/d}
  \node[circle,fill=maptint,draw=mapink,font=\small,minimum size=17pt,inner sep=0pt] at (\a,\b) {$\t$};
\node[circle,fill=mapwarm,draw=maprust,minimum size=17pt,font=\small,inner sep=0pt,text=maprust] at (23,38) {$a$};
\draw[mapline,densely dashed,maprust] (33,32) to[out=15,in=165] (145,38);
\fill[mapwarm,rounded corners=2pt] (145,28) rectangle (168,112);
\foreach \x/\v/\i/\j in {156/a/1/0,183/b/1/1,210/c/1/1,237/d/0/0}{
 \node[font=\small] at (\x,40) {$\v$};
 \node[font=\small] at (\x,71) {$\i$};
 \node[font=\small] at (\x,99) {$\j$};}
\draw[mapink!66] (139,54)--(252,54);
\node[font=\small,anchor=west,align=left,text width=186pt,inner sep=0pt] at (275,72)
 {Deleting any vertex breaks the cycle. Only erasing $a$
 makes the two rows span nested spaces. The one common
 answer is $\{a\}$.};
\mapbar{145}{What a component must remember}{175}
\mapbox{spaces}{71}{189}{rc:spaces}{Projected spaces}{Small minors show a failure}
\mapbox{hier}{231}{189}{rc:more}{Hierarchies}{Locate the deepest request}
\mapbox{rank}{392}{189}{rc:rank}{Rational vector rank}{Scale erased columns to zero}
\mapbox{items}{71}{263}{rc:distinct}{Distinct values}{One scalar per active value}
\mapbox{lookup}{231}{263}{rc:lookup}{Share descriptions}{Use old connections to a mark}
\mapbox{certificate}{392}{263}{rc:pay}{A local test}{A record may veto a color}
\draw[mapline] (spaces)--(items);
\draw[mapline] (items.south)--(71,297)-|(certificate.south);
\draw[mapline] (hier)--(lookup);
\draw[mapline] (lookup)--(certificate);
\draw[mapline] (rank)--(certificate);
\mapbar{316}{Paying for each graph with the later choices held fixed}{260}
\mapbox[mapnode,text width=200pt]{tree}{108}{363}{rc:colors}{Bounded width on price names}{Allow a bounded number of sites per price}
\mapbox[mapnode,text width=200pt]{cb}{355}{363}{lv:palette}{Chordal bipartite graphs}{Use retained junctions and three colors}
\mapbox[mapresult,text width=260pt]{same}{231}{435}{rc:all}{An earlier graph has been settled}{Reserve enough later purchases to preserve its answer}
\draw[mapline] (tree.south)--(108,398)-|(170,411);
\draw[mapline] (cb.south)--(355,398)-|(292,411);
\mapbox[mapinput]{sat}{71}{513}{hyp:sat}{Fixed-width SAT}{For the records alone}
\mapbox[mapresult]{last}{231}{513}{rc:matrices}{One final purchase set}{Include the ordered graph}
\mapbox[mapinput]{product}{392}{513}{ori:multiply}{Shared Boolean bits}{Add the order tests}
\draw[mapline] (same)--(last);
\draw[mapline,densely dashed,maprust] (sat.north)--(71,436)--(same.west);
\draw[mapline,densely dashed,maprust] (product)--(last);
\node[anchor=north west,text width=459pt,inner sep=0pt,font=\small] at (0,565)
 {A \hyperref[rc:layout]{supplied tree layout}
 gives a third case. There the colors also
 \hyperref[rc:layread]{check connections}.
 For one instance preserving all later choices see
 \hyperref[rc:kernel]{the kernel proof}.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:landmarks}
\pdfbookmark[2]{Proof map. Path landmarks and shared names}{maplandmarks}
\noindent{\large\bfseries Keeping every minimal repair with path landmarks\par}
\smallskip
\noindent Mark every induced path with at least $\ell$ eligible sites,
also in the complement for an orientation test. Count the marked
occurrences in $h$. The number of layers is unrestricted.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{One price on the original names}{165}
\draw[maprust,dashed,line width=.9pt] (97,28)--(97,105);
\foreach \yy/\xa/\xb in {36/26/162,66/60/193,96/26/131}{
  \draw[mapink,line width=1pt] (26,\yy)--(193,\yy);
  \foreach \xx in {26,60,97,131,162,193}
    \node[draw=mapink,circle,fill=white,minimum size=8pt,inner sep=0pt] at (\xx,\yy) {};
  \foreach \xx in {\xa,\xb}
    \node[circle,fill=mapgreen,minimum size=10pt,inner sep=0pt] at (\xx,\yy) {};
  \node[draw=maprust,fill=mapwarm,circle,minimum size=15pt,inner sep=0pt,
        text=maprust,font=\small\bfseries] at (97,\yy) {$x$};
}
\node[anchor=west,text width=231pt,inner sep=0pt,font=\small] at (228,65)
 {All vertices here are eligible. For $\ell=4$ the six green marks
 meet every required subpath of these three paths. Only $x$ is
 shared. One payment removes it from all three paths.};
\mapbar{134}{The common obstruction test}{153}
\mapbox{windows}{71}{177}{lm:reading}{Read two sets}{A sign fixes the difference}
\mapbox{obstruction}{231}{177}{lm:converse}{Join short windows}{A sum around a cycle}
\mapbox{chords}{392}{177}{lm:turn}{Two kinds of turns}{Forbid an early interior mark}
\draw[mapline] (windows)--(obstruction);
\mapbox[mapnode,text width=197pt]{normalize}{107}{260}{lm:normalize}{A single normalization vector}{Recover every active sign and row}
\mapbox[mapnode,text width=197pt]{prime}{355}{260}{ls:links}{A sample of surviving names}{One reference per relevant prime node}
\draw[mapline] (obstruction.south)--(231,218)-|(normalize.north);
\draw[mapline] (obstruction.south)--(231,218)-|(prime.north);
\mapbox[mapnode,text width=197pt]{cols}{107}{334}{lm:two}{Which columns can be restored?}{First take a span, then test the guards}
\mapbox[mapnode,text width=197pt]{project}{355}{334}{ls:separate}{One column per physical name}{Separate the occurrences after reducing the rows}
\draw[mapline] (normalize)--(cols);
\draw[mapline] (prime)--(project);
\mapbox[mapresult,text width=197pt]{lists}{107}{414}{lm:main}{Lists and polynomial kernel}{One list keeps the whole minimal repair}
\mapbox[mapresult,text width=197pt]{records}{355}{414}{ls:rowtest}{Differences of complete rows}{A component test on shared purchase bits}
\draw[mapline] (cols)--(lists);
\draw[mapline] (project)--(records);
\mapbox[mapresult,text width=199pt]{both}{231}{502}{lm:fast}{Joint search in $2^{o(k+h)}N^{O(1)}$ time}{Integer prices on shared names}
\draw[mapline] (lists.south)--(107,456)-|(176,478);
\draw[mapline] (records.south)--(355,456)-|(286,478);
\mapbox[mapinput,text width=101pt]{extreme}{55}{502}{eg:main}{Order tests}{First and last}
\mapbox[mapinput,text width=101pt]{components}{407}{502}{ori:eval}{Components}{Short tours}
\draw[mapline] (chords.south)--(392,210)--(464,210)--(464,540)-|(extreme.south);
\draw[mapline,maprust,densely dashed] (extreme)--(both);
\draw[mapline,maprust,densely dashed] (components)--(both);
\node[anchor=north west,text width=461pt,inner sep=0pt,font=\small] at (0,559)
 {The left branch keeps all inclusion-minimal solutions across its lists.
 For one graph at budget $k$ alone,
 \hyperref[side:rawlsts]{the unrestricted lists} need only
 retain one optimum. Disjoint odd holes explain why the two
 guarantees differ.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:sharedgraphs}
\pdfbookmark[2]{Proof map. Interval and chordal layers}{mapsharedgraphs}
\noindent{\large\bfseries Which graphs need a decision at this vertex?\par}
\smallskip
\noindent A public vertex may occur in arbitrarily many graphs.
Bound the independence number of the surviving public set
in each graph. The edges to private vertices are unrestricted.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{Preprocessing all affordable repairs}{173}
\mapbox[mapnode,text width=205pt]{frame}{108}{57}{si:witness}{One reference at a time}{Split a public clique at a marked site}
\mapbox[mapnode,text width=205pt]{gates}{355}{57}{sc:rect}{Connections in a clique tree}{Associate a cut with each pair}
\mapbox[mapresult,text width=205pt]{ipool}{108}{130}{si:pool}{Interval layers}{Keep all essential public purchases}
\mapbox[mapresult,text width=205pt]{cpool}{355}{130}{sc:pool}{Chordal layers}{Restore the other public vertices}
\draw[mapline] (frame)--(ipool);
\draw[mapline] (gates)--(cpool);
\mapbox[mapresult,text width=294pt]{kernel}{231}{204}{si:sharing}{A polynomial kernel}{Bound the repetitions before reducing the family}
\draw[mapline] (ipool.south)--(108,181);
\draw[mapline] (cpool.south)--(355,181);
\mapbar{257}{Searching with one bit per physical name}{201}
\mapbox{private}{71}{313}{si:marking}{Private cliques}{Mark the long failures}
\mapbox{cover}{231}{313}{si:unique}{Find the contacts}{A unique first tuple}
\mapbox{cases}{392}{313}{si:cases}{The interval cases}{Linear total occurrences}
\draw[mapline] (private)--(cover);
\draw[mapline] (cover)--(cases);
\mapbox{both}{71}{398}{shore:public}{Two price bounds}{Include the old decisions}
\mapbox[mapinput]{order}{231}{398}{eg:main}{Elimination orders}{Verify the same bits}
\mapbox[mapresult]{joint}{392}{398}{sc:overlay}{Chordal layers}{Add them to the family}
\draw[mapline] (cases)--(joint);
\draw[mapline,maprust,densely dashed] (order)--(joint);
\draw[mapline] (both.south)--(71,435)--(360,435)--(360,421);
\mapbox[mapresult,text width=205pt]{time}{355}{485}{si:kernel}{One shared purchase}{Interval and chordal layers in $2^{o(k)}$}
\mapbox[mapresult,text width=205pt]{all}{108}{485}{si:classification}{All masks without cut rank}{A boundary for arbitrary crossings}
\draw[mapline] (joint.south)--(392,462);
\draw[mapline] (time)--(all);
\node[anchor=north west,text width=459pt,inner sep=0pt,font=\small] at (0,532)
 {The two parts of the map use the same
 \hyperref[si:witness]{interval lemma}. For a kernel, a polynomial
 set per retained graph suffices. For search, the
 \hyperref[si:identity]{disjoint cases} limit how many
 times the different graphs have to agree on a purchase.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:blocks}
\pdfbookmark[2]{Proof map. Marked cycles and block rules}{mapblockmenus}
\noindent{\large\bfseries From the type of one edge to a rule for each block\par}
\smallskip
\noindent Each block chooses one of a fixed number of rules for its edge gains.
With two types we can track the vertices where they meet.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.892pt]
\mapbar{5}{Two uses of the incidence forest}{170}
\mapbox{names}{71}{52}{bl:count}{Component names}{One forest for all types}
\mapbox{glue}{231}{52}{bl:restore}{Restoration}{Test paths at the boundary}
\mapbox{loc}{392}{52}{bl:localize}{Select blocks}{Separate private interiors}
\mapbox[mapinput]{small}{71}{123}{bl:verify}{Prescribed domain}{Deterministic $2^{o(p)}$}
\mapbox{reps}{231}{123}{bl:reach}{Reachable terminals}{Two distinct owners}
\mapbox{base}{392}{123}{bl:base}{Base purchases}{Restore omitted contacts}
\draw[mapline] (names)--(glue);
\draw[mapline] (glue)--(loc);
\draw[mapline] (names)--(small);
\draw[mapline] (glue.south west)--(small.north east);
\draw[mapline] (reps)--(base);
\draw[mapline] (loc)--(base);
\mapbar{178}{One exchange, two questions}{142}
\mapbox{excess}{71}{224}{bl:excess}{Class sizes}{Pay only the excess}
\mapbox{rank}{231}{224}{bl:price}{Saving cut positions}{Simultaneous rank bounds}
\mapbox{planes}{392}{224}{bl:planes}{Two linear forms}{A common projection}
\mapbox{edge}{71}{301}{bl:two}{Exceptional edges}{Paths between their ends}
\mapbox{star}{231}{301}{bl:recognize}{Closed neighborhoods}{Essential vertices}
\mapbox{conflict}{392}{301}{bl:terminal}{Separate conflicts}{One per component}
\draw[mapline] (excess)--(rank);
\draw[mapline] (rank)--(planes);
\draw[mapline] (planes.south)--(392,263)--(71,263)--(edge.north);
\draw[mapline] (231,263)--(star.north);
\draw[mapline] (conflict)--(star);
\mapbar{350}{Any fixed menu}{169}
\mapbox{sample}{71}{397}{bl:round}{Search round}{Use a smaller menu}
\mapbox[mapresult]{menu}{231}{397}{bl:main}{One-sided search}{Linear candidate lists}
\mapbox[mapresult]{kernel}{392}{397}{bl:set}{Polynomial kernel}{One-sided error}
\draw[mapline] (sample)--(menu);
\draw[mapline] ([xshift=62pt]edge.south)--([xshift=62pt]sample.north);
\draw[mapline] (star)--(menu);
\draw[mapline] (conflict)--(kernel);

\mapbar{444}{Two types on arbitrary graphs}{172}
\mapbox{red}{71}{487}{dk:sec:branch}{Exceptional edges}{Test both ends of a route}
\mapbox{restart}{231}{487}{dk:le:light}{Purchases and switches}{Restart paths in a piece}
\mapbox[mapresult]{marked}{392}{487}{dk:th:main}{Marked-cycle kernel}{Polynomial, $k'\le k$}
\draw[mapline] (red)--(restart);
\draw[mapline] (restart)--(marked);
\mapbox{path}{71}{551}{md:lem:local}{Arbitrary lists}{Reduce to polynomial order}
\mapbox{thin}{231}{551}{md:sec:small}{Shorten the lists}{Move switches at fixed cost}
\mapbox[mapresult]{det}{392}{551}{md:thm:main}{Deterministic search}{Two fixed types}
\draw[mapline] (path)--(thin);
\draw[mapline] (marked.south)--(392,519)--(231,519)--(thin.north);
\draw[mapline] (thin)--(det);
\end{tikzpicture}
\par\smallskip
\noindent\small
For Subset OCT and fixed-group Subset Group FVS, first use the
\hyperref[dk:sec:return]{deterministic kernel}. For arbitrary two-type lists the
\hyperref[md:sec:finish]{separate reduction} can take quasipolynomial time in $k+2$.
Both routes use the \hyperref[bl:verify]{same verifier}.
\par\normalsize\clearpage
\phantomsection\label{road:width}
\pdfbookmark[2]{Proof map. Deletion to a fixed target and exact counts}{mapwidth}
\noindent{\large\bfseries What is left after a deletion\par}
\smallskip
\noindent The graph to be tested has bounded treewidth.
If the survivor is dense, we first select a flip that makes it sparse.
The lower rows distinguish counting all prices from returning
one smaller graph for a minimum count.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{Find the pieces}{95}
\mapbox{flip}{71}{53}{hw:recover}{An unknown flip}{One case per deletion}
\mapbox{bd}{231}{53}{hw:lem:boundary}{Choose the boundary}{Pierce connected sets}
\mapbox{dict}{384}{53}{hw:lem:dict}{All live subsets}{Bound by a sparse minor}
\mapbox{mono}{71}{127}{hw:lem:saturation}{Repeated pieces}{A period after a threshold}
\mapbox{eq}{231}{127}{hw:lem:exact}{One live layout}{An alternating sum}
\mapbox{cost}{384}{127}{hw:lem:menu}{Price of an outcome}{Move to an earlier piece}
\draw[mapline] (flip)--(bd);
\draw[mapline] (bd)--(dict);
\draw[mapline] (dict.south west)--(eq.north east);
\draw[mapline] (eq)--(cost);
\mapbar{182}{Price or count}{85}
\mapbox{group}{71}{229}{hw:product}{Group product}{Keep the multiplicities}
\mapbox{heavy}{231}{229}{hw:large}{Many inputs}{Interpolate large groups}
\mapbox[mapresult]{short}{384}{229}{hw:thm:struct}{Minimum at each trace}{One domain or many lists}
\mapbox{replay}{71}{304}{hw:protocol}{One separator}{Check every competitor}
\mapbox[mapinput]{count}{231}{304}{hw:thm:host}{Sum on the host}{Count one assignment once}
\mapbox[mapinput]{integer}{384}{304}{hw:lem:open}{Signed contractions}{Preserve the free indices}
\draw[mapline] ([xshift=43pt]mono.south)--([xshift=43pt]group.north);
\draw[mapline] (eq.south west)--(group.north east);
\draw[mapline] (cost)--(short);
\draw[mapline] (group)--(heavy);
\draw[mapline] (heavy)--(count);
\draw[mapline] (replay)--(count);
\draw[mapline] (integer)--(count);
\mapbar{358}{Which output?}{86}
\mapbox[mapresult]{all}{71}{405}{hw:allprices}{Every price through $k$}{$2^{o(k)}N^{O(1)}$}
\mapbox[mapresult]{search}{231}{405}{hw:thm:rules}{Search with rules}{Parameter $k+a(\Phi)$}
\mapbox[mapresult]{kernel}{384}{405}{hw:poly}{Decision kernel}{Polynomial size}
\mapbox{circuit}{71}{492}{hw:counters}{One circuit}{Represent every count}
\mapbox{profiles}{231}{492}{hw:template}{Missing patterns}{Exclude unintended ties}
\mapbox[mapresult]{return}{384}{492}{hw:minimum}{Minimum count}{A direct answer or a kernel}
\draw[mapline] (count.south)--(231,340)--(108,340)--([xshift=37pt]all.north);
\draw[mapline] (231,340)--(search.north);
\draw[mapline] (short.east)--(462,229)|-(kernel.east);
\mapbar{450}{Preserve the minimum count}{152}
\draw[mapline] (circuit)--(profiles);
\draw[mapline] (profiles)--(return);
\node[anchor=north west,text width=456pt,font=\small,inner sep=0pt] at (0,545)
 {For minimum counts the return permits protection or integer prices.
  For unit prices without protection it applies to targets closed under
  disjoint union. The two graph reductions need no fast contraction.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:minor}
\pdfbookmark[2]{Proof map. Planarization and fixed excluded minors}{mapminor}
\noindent{\large\bfseries From a prescribed set to the deletion budget\par}
\smallskip
\noindent A list has $p$ eligible vertices. The budget permits
$k$ deletions. The list construction and the prescribed-set test
combine when $p=O_\eta(k+1)$.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.942pt]
\mapbar{6}{The common reduction on protected vertices}{184}
\mapbox{wall}{71}{44}{mc:lem:wall}{One disk drawing}{Masks and later payments}
\mapbox{remainder}{231}{44}{mc:lem:protected}{Protected remainder}{Few marks, bounded width}
\mapbox{samples}{392}{44}{mc:lem:lopsided}{Sampling guards}{Few missing names}
\draw[mapline] (wall)--(remainder);
\draw[mapline] (samples)--(remainder);
\mapbar{90}{Locating a list of original vertices}{164}
\mapbox{band}{71}{134}{mc:thm:band}{Intact bands}{Temporary outer cuts}
\mapbox{plane}{231}{134}{mc:thm:planetables}{Plane pieces}{Rims and disk tables}
\mapbox{surfaces}{392}{134}{mc:prop:surface}{Surface pieces}{Vortices and repeated labels}
\mapbox{selection}{392}{200}{mc:thm:local}{Local selection}{Weighted structural split}
\mapbox{transfer}{231}{200}{mc:thm:transfer}{Changing scale}{Settle payments once}
\mapbox[mapresult]{list}{71}{200}{mc:cor:lists}{Linear lists}{At every fixed rate}
\draw[mapline] (band)--(plane);
\draw[mapline] (plane)--(surfaces);
\draw[mapline] (surfaces)--(selection);
\draw[mapline] (selection)--(transfer);
\draw[mapline] (transfer)--(list);
\mapbar{247}{Evaluating a prescribed list}{153}
\mapbox{host}{71}{293}{mc:lem:host}{Sparse host}{Keep empty contacts}
\mapbox{bins}{231}{293}{mc:sec:receivers}{Separator and bins}{Guess small representatives}
\mapbox{receive}{392}{293}{mc:lem:receiver}{Check the exteriors}{Substitute one bin at a time}
\draw[mapline] (host)--(bins);
\draw[mapline] (bins)--(receive);
\mapbox{clip}{71}{362}{hw:lem:clip}{Clipped multiplicities}{Integral indicator rows}
\mapbox{route}{231}{362}{hw:lem:send}{Transmit the pieces}{Total message length $O(p)$}
\mapbox[mapinput]{free}{392}{362}{hw:lem:open}{Free indices}{Two exact contractions}
\draw[mapline] (clip)--(host);
\draw[mapline] (route)--(bins);
\draw[mapline,maprust,densely dashed] (free)--(receive);
\mapbar{414}{From vertex deletion to mixed deletion}{166}
\mapbox{left}{71}{457}{mc:cor:lists}{From the budget}{One list covers an optimum}
\mapbox[mapinput]{right}{392}{457}{mc:thm:verifier}{From a list}{$2^{o(p+1)}$ search}
\mapbox[mapresult]{whole}{231}{457}{mc:thm:target}{Fixed excluded minors}{$2^{o(k)}$ search}
\mapbox[mapresult]{plan}{71}{523}{mc:cor:planar}{Vertex Planarization}{Exclude $K_5$ and $K_{3,3}$}
\mapbox{elig}{231}{523}{mc:sec:mixed}{Protect vertices}{Start with legal purchases}
\mapbox[mapresult]{edge}{392}{523}{mc:mixed}{Mixed deletion}{Includes Edge Planarization}
\draw[mapline] (left)--(whole);
\draw[mapline,maprust,densely dashed] (right)--(whole);
\draw[mapline] (whole.south west)--(plan.north east);
\draw[mapline] (whole)--(elig);
\draw[mapline] (elig)--(edge);
\end{tikzpicture}
\par\smallskip
\noindent\small
The wall argument also \hyperref[mc:sec:onepool]{encodes a prescribed set}.
The search bounds are independent of the \hyperref[mk:sec:how]{vertex-deletion kernel}
and its \hyperref[mk:lpe:all]{conditional extension to all traces}.
For the planar kernel see~\cite{mc:planarkernel}.
\par\normalsize\clearpage
\phantomsection\label{road:count}
\pdfbookmark[2]{Proof map. Counting distinct repairs}{mapcountsets}
\noindent{\large\bfseries Counting a set once, even with many certificates\par}
\smallskip
\noindent A search can discard all but one optimum. To count
we keep track of the masks represented by several choices.
Here $\tau$ is the optimum, $k$ the requested size and $h$
the number of signal bits.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.87pt]
\mapbar{5}{At the optimum}{114}
\mapbox{tracks}{71}{53}{sch:1}{Disjoint paths}{One purchase per track}
\mapbox{states}{231}{53}{ca:minsec}{A partition of anchors}{Correct repeated colorings}
\mapbox[mapresult]{countoct}{392}{53}{ca:minoct}{Minimum OCT}{$2^{O(\tau)}$, Theorem~\ref*{ca:minoct}}
\mapbox{body}{71}{130}{ca:leaves}{A directed body}{Common implications}
\mapbox{agree}{231}{130}{ca:align}{Path alignment}{Intersect the descriptions}
\mapbox[mapresult]{bool}{392}{130}{ca:boolmin}{Almost 2-SAT}{$2^{2^{O(\tau)}}$, \ref*{ca:boolmin}}
\mapbox{projection}{231}{208}{ca:single}{Projected parity}{Count the free signals}
\mapbox[mapresult]{signal}{392}{208}{ca:leastcount}{Parity comparisons}{$2^{O(\tau+h)}$, \ref*{ca:leastcount}}
\draw[mapline] (tracks)--(states);
\draw[mapline] (states)--(countoct);
\draw[mapline] (body)--(agree);
\draw[mapline] (agree)--(bool);
\draw[mapline] (body.south)|-(projection.west);
\draw[mapline] (states.south east)--(311,86)--(311,171)--(277,171)--([xshift=46pt]projection.north);
\draw[mapline] (projection)--(signal);
\mapbar{265}{At a prescribed size}{112}
\mapbox{second}{71}{313}{ca:second}{Conditional contacts}{List the second sites}
\mapbox{joint}{231}{313}{ca:all}{One common torso}{All minimal separators}
\mapbox{few}{71}{387}{ca:reached}{Terminal records}{Count the reachable states}
\mapbox[mapinput]{eval}{231}{387}{ca:scale}{One table per bag}{Take the union of the cases}
\mapbox[mapresult]{all}{392}{344}{ca:oct}{Size-$k$ OCT}{$2^{O(k^3)}$, Theorem~\ref*{ca:oct}}
\mapbox[mapresult]{triangle}{392}{428}{ca:triangle}{Comparability}{Given a triangle transversal}
\draw[mapline] (second)--(joint);
\draw[mapline] (joint)--(eval);
\draw[mapline] (few)--(eval);
\draw[mapline] (eval.east)--(all.west);
\draw[mapline] (eval.east)--(triangle.west);
\mapbar{473}{With path landmarks}{117}
\mapbox{cancellation}{71}{517}{ch:cover}{Alternating sum}{Cover by minimal hitters}
\mapbox{ordr}{231}{517}{ch:count}{Elimination orders}{Count each purchase once}
\mapbox[mapresult]{many}{392}{517}{lc:allcounts}{All masks and matrices}{One price, two forests}
\draw[mapline] (cancellation)--(ordr);
\draw[mapline] (ordr)--(many);
\node[anchor=north west,text width=223pt,font=\small,inner sep=0pt] at (0,558)
  {\hyperref[count:per]{The Permanent implication}
   uses a prescribed size. Its instances may have a known
   optimum of size one.};
\node[anchor=north west,text width=222pt,font=\small,inner sep=0pt] at (241,558)
  {At $k$ alone the \hyperref[ca:transfer]{comparability transfer}
   needs exact reports on every mask. The landmark argument
   uses a different parameter.};
\end{tikzpicture}
\clearpage
\phantomsection\label{road:rules}
\pdfbookmark[2]{Proof map. Boolean constraints and lower bounds}{maprules}
\noindent{\large\bfseries What a local constraint can change\par}
\smallskip
\noindent The same Boolean relation can have different consequences
for different graph classes. Here $t$ is the requested clique size
and $n$ is the order of the source graph.
\maplegend
\noindent\begin{tikzpicture}[x=1pt,y=-.872pt]
\mapbar{5}{Three uses of the graph constraint}{181}
\maplinks{free}{71}{40}{R:eq:test}{Passes the increase test}{Free and rigid positions, \S\ref{R:sec:rules}}
\mapbox{badmerge}{231}{40}{module:F03}{Fails mergeability}{A forbidden intersection}
\mapbox{badinc}{392}{40}{R:thm:barriers}{Fails the increase test}{Two distinct selector cases}
\mapbox{saved}{71}{107}{R:lem:core}{Reserve a positive hit}{Rigid decisions persist, \ref*{R:lem:core}}
\mapbox{twoway}{231}{107}{ori:maskrule}{Binary choices}{One graph component per pair}
\mapbox{longway}{392}{107}{R:cor:graphs}{Long choices}{Paths or odd cycles with pins}
\draw[mapline] (free)--(saved);
\draw[mapline] (badmerge)--(twoway);
\draw[mapline] (badinc)--(longway);
\maplinks[mapresult]{observed}{71}{175}{ori:compose-rules}{Passing rules transfer}{Cuts, \ref{A:thm:main}, and orders, \ref{ori:compose-rules}}
\mapbox[mapresult]{fin}{231}{175}{ori:maskrule}{158 finite masks}{Clique reduction, \ref*{ori:maskrule}}
\maplinks[mapresult]{inf}{392}{175}{R:thm:barriers}{Cuts and 33 long masks}{Clique reductions, \ref{R:thm:barriers} and \ref{ori:maskrule}}
\draw[mapline] (saved)--(observed);
\draw[mapline] (twoway)--(fin);
\draw[mapline] (longway)--(inf);
\node[anchor=north west,inner sep=0pt,text width=459pt,font=\small] at (0,212)
 {For instance, equality of two deletion bits is mergeable
 but fails the increase test. The 158 finite cases admit a
 fast algorithm for equality by fixed-width SAT. A permutation
 target already gives the reduction in the last column.};

\mapbar{276}{Deterministic consequences of a logarithmic budget}{201}
\mapbox{edge}{71}{312}{main:ind}{Independent OCT}{Conflicts on edges, \ref*{main:ind}}
\mapbox{bis}{231}{312}{hard:bisection}{Minimum Bisection}{One unit of slack, \ref*{hard:bisection}}
\mapbox{mtg}{392}{312}{hard:matching}{Matching Cut}{Maximum degree four, \ref*{hard:matching}}
\mapbox[mapnode,text width=284pt]{logk}{231.5}{380}{hard:lemma}{A reduction from $t$-Clique with a small budget}{$K\le f(t)\log(n+2)$ for polynomial $f$, Lemma~\ref*{hard:lemma}}
\draw[mapline] (edge.south)--(71,346)-|(115,356);
\draw[mapline] (bis)--(logk);
\draw[mapline] (mtg.south)--(392,346)-|(348,356);
\mapbox[mapresult,text width=202pt]{fpt}{107}{449}{hard:lemma}{An effective $2^{o(K)}$ algorithm}{Would put Clique in FPT}
\mapbox[mapresult,text width=202pt]{cmp}{356}{449}{hard:lemma}{A polynomial compression}{Would imply $\compbar$}
\draw[mapline] (logk.south)--(231.5,415)-|(fpt.north);
\draw[mapline] (logk.south)--(231.5,415)-|(cmp.north);
\mapbar{498}{Why the output matters}{127}
\mapbox{art}{71}{536}{B:thm:blocks}{Articulation decisions}{Two possible statuses, \ref*{B:thm:blocks}}
\mapbox{block}{231}{536}{B:cor:blocks}{A budget in each block}{Chordal targets, \ref*{B:cor:blocks}}
\mapbox[mapresult]{tk}{392}{536}{B:cor:blocks}{Turing kernels}{Two queries per block suffice}
\draw[mapline] (art)--(block);
\draw[mapline] (block)--(tk);
\node[anchor=north west,inner sep=0pt,text width=461pt,font=\small] at (0,574)
 {A compression has one output. The barrier leaves room
 for a polynomial number of small oracle queries, as in this last example.};
\end{tikzpicture}
\clearpage
\endgroup
\clearpage
\unit{guide}{Preliminaries and composition of deletion problems}
\noindent
An exchange argument has two kinds of input. The construction
sees the graph and the budget. The proof may fix a solution
and ask which member of the constructed family can represent
it. Confusing these inputs would, for example, let us locate
a separator \emph{after} we had learned the boundary coloring.

We make the LPE questions of Section~\ref{first:exchange} precise
by separating the guarantee for a list (\S\ref{conv:list}),
the hypotheses under which such guarantees compose
(\S\ref{g:composition}), and the cost of using the lists
(Proposition~\ref{g:three}). The structural results later in
this section concern a different resource, the number of shared
vertices needed to represent an outside choice.

\noindent
Unless specified otherwise, a graph is finite, simple and undirected.
We write $G[S]$ for an induced subgraph and $G-X$ for
$G[V(G)\setminus X]$. A class is hereditary if it is closed under
induced subgraphs. A hole is an induced cycle of length at least four.
A modulator to a class is a vertex set whose deletion puts the graph
in that class. A block is a maximal biconnected subgraph, with a
bridge and an isolated vertex counted as blocks when needed.
All logarithms are binary. Write $N$ for the bit length of the full
input and $n$ for the number of vertices, except when the objects
being counted are specified separately. We can cap a unit deletion
budget at the number of deletable objects.

\section{Algorithmic conventions}\label{conv:outputs}
Our default task is to decide whether there is a solution of cost at
most $k$ and to recover one when the answer is positive. Repeating
for smaller budgets recovers a minimum solution through the given
threshold. A one-sided randomized search reports only solutions that
pass a deterministic check. The success probability on a positive
instance is at least $2/3$ unless a different constant is specified.

A polynomial compression maps an instance, in polynomial time, to
a string of length polynomial in $k+1$ whose membership in a fixed
language gives the answer. For a polynomial kernel the output must
be an instance of the same parameterized problem and the output
parameter must also be polynomial in $k+1$. We specify when the
budget does not increase. In a polynomial Turing kernel a polynomial-time
procedure may ask polynomially many questions to an oracle for the
problem, each with bit length and parameter polynomial in $k+1$.
In a nonadaptive procedure all queries can be formed before any
answers arrive. A small set of eligible vertices by itself meets
none of these output requirements.

We write $2^{o(k)}N^{O(1)}$ for a uniform running time whose
polynomial exponent does not depend on the desired saving. In a
reduction from Clique an \emph{effective} bound additionally gives
computable thresholds for the little-oh estimate. We do not infer
a lower bound on randomized algorithms from a deterministic
hypothesis. Whenever the use of a randomized subroutine is adaptive,
we bound its conditional failure probability given success up to
the current call.

\paragraph{Objects and occurrences.}\label{conv:names}
A \emph{site} carries one local decision. A \emph{name} identifies
the input object to which a site refers. To \emph{buy} a name is
to delete that object in all its occurrences. A held name
survives. For a set $E$ of names with positive prices $w_e$,
our conventions are
\[
 x_e=[e\in X],\qquad c(X)=\sum_{e\in E} w_e x_e,\qquad
 w_e=1\ \text{unless specified otherwise}.
\]
A name is charged once regardless of how many sites read its
bit. An auxiliary construction that first charges copies separately
must account for the extra cost. A protected name has $x_e=0$.
A \emph{pin} fixes a bit to a prescribed value. A pin $x_e=1$
uses budget. A \emph{guard} is a predicate specifying when
a requirement applies.

\paragraph{What the algorithm knows.}
In a decomposition we call the names available to other tests
\emph{public}. A component \emph{private} to a test lies outside
its specified interface. The input graph on that component
may be fully known. By contrast, a \emph{reference solution}
or \emph{hidden solution} is fixed only for the proof of
coverage. The algorithm cannot inspect it. For example, the
algorithm may know which vertices form a boundary $A$ and
construct lists for every possible choice on $A$, while the
proof uses the particular choice $X\cap A$ of a hidden solution.
Local step numbers in a proof refer to the current argument
unless a section is also specified.

\section{Algorithms used for evaluation}\label{hyp:catalogue}

We use two kinds of numerical algorithms.
The input to a SAT algorithm is an explicit formula in
conjunctive normal form (CNF). Its width is the maximum
number of literals in a clause. The
input to the contraction algorithm in Section~\ref{ori:numerical}
can contain an algorithm for evaluating a table entry.
Expanding such a table into clauses can lose the running
time. We state the bounds we use, including the dependence
on width and on the number of clauses. The theorem numbers
in the citations refer to the versions in the bibliography.

\begin{theorem}[Counting and deciding CNF formulas
{\cite[Theorem~1.1]{tensor}, \cite[Theorem~1]{hw:claude}}]
\label{hyp:sat}
Let $F$ have $v$ occurring variables, $m$ distinct clauses
and width at most $w$. Its satisfying assignments can be
counted deterministically in the following bounds, apart
from a polynomial in the input length.
\begin{enumerate}
\item For fixed $w$, OpenAI gives an exponent
$O_w(v\log\log(v+4)/\sqrt{\log(v+2)})$ in base two.
For $m\le Dv$ with $D$ fixed the exponent is
$O_{w,D}(v/\sqrt{\log(v+2)})$.
\item Uniformly in $w$, the algorithm of Claude gives time
\begin{equation}\label{num:width}
  2^{O\left(\min\left\{
       \frac{w^2v\log\log(v+4)}{\sqrt{\log(v+2)}},
       \frac{wm}{\sqrt{\log(m+2)}}
               \right\}\right)}
\end{equation}
with an absolute constant in the exponent.
\end{enumerate}
In particular we have deterministic $2^{o(v)}|F|^{O(1)}$
decision and recovery for each fixed width, including
width three.
\end{theorem}

The two bounds are stated for ordinary unweighted counts.
We remove duplicate clauses, repeated literals and tautologies.
For a count on a declared ground, multiply by two for each
variable no longer occurring. An empty clause is a direct
rejection. Bounded small parameters are dealt with directly.
For decision we test for a nonzero count. For recovery we
fix one variable at a time, each time preserving satisfiability.
In particular a cost circuit of linear size can be used with
a fixed-width formula by giving one variable to each gate
and enforcing its truth table. The extension is unique,
as is needed when a count is required.

\begin{center}
\small\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}Z{.31\linewidth}Z{.365\linewidth}Z{.27\linewidth}@{}}
\toprule
Calculation & Sufficient algorithm & Use in this paper\\
\midrule
A fixed-width test on a list & Part 1 or 2 of
Theorem~\ref{hyp:sat}, using decision & Cuts and parity,
Sections~\ref{chap:parity}--\ref{chap:tuples}\\
Growing width or a clause count & Part 2 of
Theorem~\ref{hyp:sat} & Sections~\ref{A:sec:quant}
and~\ref{chap:edgesat}\\
Exact counts on disjoint cases & Theorem~\ref{hyp:sat}
with unique auxiliary values & Finite labels,
Section~\ref{labels:digits}\\
Signed marks and implicit bits & Boolean contraction,
Theorem~\ref{ori:btc} & Orientations, chordality and
connectivity, Sections~\ref{chap:ordnumeric},
\ref{chap:chordal} and~\ref{active:setup}\\
Signed sums with external bits & The identity proved in
Lemma~\ref{hw:lem:open} & Sections~\ref{hw:sec:verify},
\ref{chap:count} and~\ref{chap:gain}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{What the reductions establish.}
The SAT bounds in Theorem~\ref{hyp:sat} supply the decision,
quantitative and counting inputs separated in
Kundu et al.~\cite[Section~4 and Appendix~A.2]{after}.
Theorem~\ref{ori:btc} is the Boolean contraction theorem
of OpenAI~\cite[Theorem~D.1]{tensor}. The degree, precision
and entry costs must still be checked at the point of use.
For example, Section~\ref{ori:markwires} counts marked
incidences, whereas Section~\ref{B:sec:tensor} also charges
for reconstructing parts of an implicit forest.
The paper uses the written contraction proof in the cited
preprint. We make no claim about the extent of its
formalization.

\paragraph{Orders and connectivity.}
For verification on a prescribed deletion set we give
a reduction through short path descriptions
(Theorems~\ref{ori:btsearch} and~\ref{ori:prescribed}).
For checking linear-size systems with many possible edges
we reduce to reading selected bits of component names in
Section~\ref{active:setup}. The order needed to optimize
a score in Section~\ref{chap:gain} is a linear extension
of chosen strict precedences. Section~\ref{num:precedence}
gives the calculation for this test.

\paragraph{Lower bounds.}
When a reduction shows that a fast algorithm would put
Clique in FPT, the implication is the result. A time
exclusion uses $\mathsf{FPT}\ne\mathsf{W[1]}$ and the
specified uniformity. Exclusions of compression and of
some types of Turing kernel have their own premises.
None of these separation assumptions is used to run
the positive algorithms.

\section{What a list preserves}\label{conv:list}
A \emph{repair} is a set of objects whose deletion makes an instance
satisfy a predicate. It is \emph{affordable} when $c(X)\le k$.
A \emph{candidate set} or \emph{list} restricts where a repair
may spend its budget. An unlisted graph vertex still occurs in
the graph and can be part of an obstruction.

\medskip
\noindent{\color{ocean}\textbf{Why a false decision matters}}\par
\smallskip\noindent
\begin{minipage}[c]{.306\linewidth}
\centering
\begin{tikzpicture}[x=1.05cm,y=1.05cm,thick]
\coordinate (a) at (0,1);
\coordinate (x) at (0,-1);
\coordinate (b) at (1.52,0);
\coordinate (c) at (3.04,1);
\coordinate (y) at (3.04,-1);
\draw[dim] (a)--(x)--(b)--(a) (b)--(c)--(y)--(b);
\foreach \v in {a,c}
 \filldraw[draw=ocean,fill=ocean] (\v) circle(3.1pt);
\foreach \v in {x,b,y}
 \filldraw[draw=ink,fill=white] (\v) circle(2.9pt);
\node[above=2pt,text=ocean] at (a) {$a$};
\node[above=2pt,text=ocean] at (c) {$c$};
\node[below=2pt,text=ink] at (x) {$x$};
\node[below=2pt,text=ink] at (y) {$y$};
\node[above=2pt,text=ink] at (b) {$b$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.66\linewidth}\small
To restore bipartiteness, delete exactly one of $a,b$ and
use at most two deletions overall. The filled vertices
$X=\{a,c\}$ give a solution. Fix the observed choice $a$ deleted
and $b$ kept. The set $\{a\}$ remembers the rule but leaves the
right triangle. We may replace $c$ by $y$. Replacing $c$ by
$b$ also breaks both triangles at the same cost, yet violates
the rule. Preserving just the selected object $a$ would miss this.
\end{minipage}\par
\medskip

In the terminology of Proposition~\ref{front:outside}, take the
observation $\sigma(X)=X\cap A$, called the \emph{trace} of $X$
on $A$. Both values of each observed bit matter. Write
$\mathcal R$ for the family of affordable repairs and define
the response to $U\subseteq A$ by
\[
     p_A(U)=\min\{\,c(X):X\in\mathcal R,\ X\cap A=U\,\}.
\]
The minimum of an empty family is infinity. A list $L$ preserves
this response at $U$ when the same minimum is obtained with
$X\subseteq L$. Three distinct statements are useful.
\begin{enumerate}
\item \emph{One optimum.} Some list contains a cheapest affordable repair
whenever one exists.
\item \emph{Every observation.} For each $U$ of finite price, some
list preserves the response at $U$. The list may depend on $U$.
\item \emph{A prescribed deletion set.} Once a list $L$ has been
fixed, a test for each $X\subseteq L$ says precisely whether $X$
repairs the original instance.
\end{enumerate}
The second implies the first by choosing the trace of a minimum repair. The third
can be useful with either. Even the second can discard most optimal
solutions. For a graph consisting of $k$ disjoint odd cycles, a list of
size at most $Ck$ contains at most $C^k$ minimum solutions. Indeed,
if it takes $a_i$ names from cycle $i$, it covers $\prod_i a_i$
choices and $\sum_i a_i\le Ck$, so the arithmetic--geometric
mean inequality gives the bound. The number of odd cycle
transversals of minimum size is the product of the cycle lengths,
which can be arbitrarily large for fixed $k\ge1$.

\subsection{An eight-vertex example}
Let $\Tpred(G)$ mean that $G$ admits a transitive orientation.
The edges of a permutation graph are exactly the pairs appearing in
opposite orders in two linear orders. Equivalently, $\Tpred(G)$
and $\Tpred(\overline G)$ both hold~\cite{PLE}. Thus one might
try to locate candidates independently in the two graphs.
The following example shows why the two resulting lists need not
suffice, even if we take their union.

\begin{proposition}\label{g:badunion}
There is an eight-vertex graph for which each of the two orientation
problems has optimum one. Each has a singleton list containing an
optimum such that the union of these lists contains no permutation
repair of size one. The original graph has exactly one such repair.
\end{proposition}
\begin{proof}
On $0,\ldots,6$ take the two orders shown below. Add vertex $7$
with neighbors precisely $1,2,6$.
\begin{center}
\begin{tikzpicture}[x=.96cm,y=.9cm]
 \draw[mist] (-.36,0)--(6.36,0) (-.36,2)--(6.36,2);
 \foreach \v/\a in {0/4,1/1,2/5,3/0,4/6,5/3,6/2}{
  \draw[ocean,line width=.9pt] (\v,2)--(\a,0);
  \fill[ink] (\v,2) circle(2pt) (\a,0) circle(2pt);
  \node[above=2pt] at (\v,2) {$\v$};
  \node[below=2pt] at (\a,0) {$\v$};
 }
 \draw[mist] (7,-.35)--(7,2.35);
 \foreach \v/\b in {1/2,2/1,6/0}{
  \draw[dim,thick] (8.3,1)--(10.15,\b);
  \fill[ink] (10.15,\b) circle(2.6pt);
  \node[right=3pt] at (10.15,\b) {$\v$};
 }
 \fill[rust] (8.3,1) circle(3pt);
 \node[left=3pt,text=rust] at (8.3,1) {$7$};
 \node[text=dim,font=\small] at (3,-1.02) {The two orders on $G-7$};
 \node[text=dim,font=\small] at (9.33,-1.02) {The extra incidences};
\end{tikzpicture}
\end{center}
The diagram proves that deleting $7$ works. The original graph
contains the chordless cycle $0,1,7,2,5,0$. Neither it nor its
complement is transitively orientable. For the positive witnesses
in each polarity, orient every edge from earlier to later in the
indicated order.
\[
\begin{array}{c|c|l}
\text{graph}&\text{delete}&\text{order}\\ \hline
G&1&0,2,3,4,5,7,6\\
G&2&0,3,4,5,7,1,6\\
\overline G&0&1,2,3,6,7,4,5\\
\overline G&5&0,1,2,3,6,7,4\\
G,\ \overline G&7&0,1,2,3,4,5,6
\end{array}
\]
In each row no induced path of length two has its center between
the ends. This verifies transitivity.

For the converse write $ab$ for the assertion $a\to b$. Two
consecutive assertions in each row below have a common tail or a
common head, and their other endpoints are nonadjacent in the
indicated graph. Transitivity forces their truth values to agree.
But the last assertion reverses the first.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Graph & Forced equalities & Vertices used\\
\midrule
$G$ & $01=05=25=27=17=10$ & $01257$\\
$G$ & $62=64=67=17=27=23=26$ & $123467$\\
$\overline G$ & $07=37=36=35=15=75=70$ & $013567$\\
$\overline G$ & $40=43=63=73=70=75=74=24=34=04$ & $0234567$\\
$\overline G$ & $02=07=57=51=21=20$ & $01257$\\
\bottomrule
\end{tabular}
\end{center}
A singleton deletion for $G$ must meet the first two rows.
Their intersection is $\{1,2,7\}$. The last three rows have
intersection $\{0,5,7\}$ for the complement. The preceding orders
show that all these choices work in their respective graphs. A
singleton joint repair must be $7$. In particular $\{1\}\cup\{0\}$ misses the unique
affordable joint repair.
\end{proof}

The example allows the two preliminary solutions to supply a
\emph{modulator}, a set whose removal leaves a graph in a tractable
class. It rules out using their union as the only permitted purchases.
In the permutation problem we can start with a modulator and
still allow purchases outside it, as in Section~\ref{chap:pvdkernel}.

\section{A composition theorem}\label{g:composition}
We first isolate the easy way to make a repair serve several tests.
It applies when few names are shared. It also states exactly why a
different idea is needed when both polarities of a large graph are
tested.

Fix a constant number $a\ge1$ of unit-cost problems on ground sets $V_1,\ldots,V_a$,
and let $V$ be their union. A single variable $x_v$ pays once for
$v$ in every ground where it occurs. Let $J$ consist of all names
with at least two occurrences. Extra Boolean conditions may observe
names in a specified set $A$. There can be arbitrarily many such
conditions, provided they can be checked on the observed decisions.

\begin{theorem}[A shared decision on a small overlap]\label{g:common}
For each problem suppose we can protect arbitrary objects and,
with $P$ specified, obtain lists preserving every response on $P$.
For the conjunction, including any condition on $A$, set
$t=k+|J\cup A|+1$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item A single list of size polynomial in $k+|P|+1$, computable in
polynomial time for each problem, yields one such list of size
polynomial in $t$ for the conjunction.
\item Lists of size $O_\delta(k+|P|+1)$ constructed in total time
$O_\delta(2^{\delta(k+|P|+1)}N^c)$ at every fixed $\delta>0$
yield lists of size $O_\epsilon(t)$ in total time
$O_\epsilon(2^{\epsilon t}N^{c'})$ for every fixed $\epsilon>0$.
The new input exponent is independent of $\epsilon$.
\end{enumerate}
In either case we may also preserve the responses on $A$.
\end{theorem}
\begin{proof}
\step{Construction}
Use $P_i=V_i\cap(J\cup A)$ in problem $i$ and retain all original
protections. Let $\mathcal L_i$ be its family of lists. Output
\[
 \left\{\bigcup_{i=1}^a(L_i\cup P_i):
                     (L_1,\ldots,L_a)\in\prod_{i=1}^a\mathcal L_i\right\}.
\]
No test of the additional conditions on $A$ is needed to form
these unions.

\step{Agreement and cost}
Fix a feasible $X$. In problem $i$ choose a covering list and a
cheapest replacement $Y_i$ for the status $X\cap P_i$. Because
every shared name is observed in each occurrence,
$Y=\bigcup_iY_i$ satisfies $Y\cap V_i=Y_i$ and $Y\cap A=X\cap A$.
If $m(v)$ denotes the number of occurrences, then
\[
 |Y|=\sum_i |Y_i|-\sum_{v\in X\cap J}(m(v)-1)
 \ \le\ \sum_i |X\cap V_i|-\sum_{v\in X\cap J}(m(v)-1)=|X|.
\]
The correction term is identical on both sides. Apply this to
a cheapest $X$ at each required observation.

\step{Size and time}
Each input scale $k+|P_i|+1$ is at most $t$. Part~(i)
follows by adding $a$ polynomial bounds. For part~(ii) take
$\delta=\epsilon/(2a)$. Each union has size $O_\epsilon(t)$,
and the number of tuples is at most
$O_\epsilon(2^{a\delta t}N^{ac})$. Computing the lists and
writing the unions fits the asserted time since $a$ is fixed.
\end{proof}

\step{Where the theorem helps}
Two deletion problems sharing $q$ names have a useful parameter
$k+q$. The theorem also handles a fixed number of arbitrary graphs
with the same $q$ shared vertices and different private vertices.
For $G$ and its complement the entire ground is shared.
Theorem~\ref{ori:search} will take the product of the
tests on a prescribed set, after the list construction
has preserved a common repair. The approximation in Corollary~\ref{C:approx} instead
locates a constant-size set meeting some joint optimum
by working with one obstruction at a time.

\section{From a list to an algorithm}\label{conv:evaluate}
A class is said here to have \emph{linear lists at every fixed rate}
if for each $\epsilon>0$ it has the list construction of
Theorem~\ref{g:common}(ii), at the stated scale. The list-size
constant may depend on $\epsilon$. Nothing requires a single list
of size $O(k)$ computed in polynomial time.

\begin{proposition}[Three different conclusions]\label{g:three}
At scale $k+1$, suppose linear lists at every fixed rate contain
one optimum whenever affordable.
\begin{enumerate}
\item With polynomial recognition of a proposed repair, we obtain
a deterministic $c^k N^{O(1)}$ algorithm for some fixed $c$, if
the lists are deterministic.
\item With a deterministic test for an affordable repair in a
prescribed list of length $p$ taking $2^{o(p)}N^{O(1)}$ time,
we obtain deterministic $2^{o(k)}N^{O(1)}$ search provided the
lists are deterministic, the procedures are uniform as described
below, and the test permits witness recovery.
\item Separately, one polynomial-time list of polynomial size and
a polynomial compression of the prescribed-list question give
a polynomial compression of the original problem. To conclude
a kernel one must return to the required target problem.
\end{enumerate}
\end{proposition}
\begin{proof}
\step{Enumeration}
Set the rate to one and enumerate every subset of every list. If its length is at most $C(k+1)$, time
$2^{k+C(k+1)}N^{O(1)}$ suffices.

\step{Uniform search}
Write $2^{g(p)}N^d$ for the cost of a prescribed-list test,
where $g(p)=o(p)$. At fixed rate $\epsilon$ the total time is
\[
 O_\epsilon\!\left(2^{\epsilon k+
    \max_{0\le p\le C_\epsilon(k+1)}g(p)}N^{c+d}\right).
\]
The maximum is $o_\epsilon(k)$. Indeed, for every $\eta>0$
we have $g(p)\le\eta p$ except at finitely many lengths,
whose costs are bounded independently of $k$.
Enumerate an effective sequence of correct settings whose
leading coefficients tend to zero. Simulate the
first $k+1$ in round-robin order, charging their initialization
inside the simulation, and take the first answer. Each fixed
setting participates eventually. A common polynomial input
factor and polynomial simulation overhead preserve the limit.

\step{Compression}
Run the compressor on the single restricted instance.
For a fixed NP-complete target, a polynomial-time many-one
reduction back from an NP encoding suffices if the resulting
parameter is also polynomially bounded. Several sections instead
give a direct construction.
\end{proof}

A decision test that accepts pins on the actual purchases allows
witness recovery by fixing bits one at a time. To find a minimum
rather than a feasible set, use budgets through $k$. These extra
calls are polynomial since the original unit-cost budget can be
capped by the ground size.

\paragraph{When there are many shared decisions.}
Theorem~\ref{g:common} charges every shared name. A different
possibility is to represent the effect of the surviving shared
vertices on the private graph by a bounded subset. The subset
may depend on the survivors, but must work for every subsequent
choice in the private graph. This reverses the question in
Section~\ref{conv:list}. There we fixed a public choice and
sought one inexpensive private response.

\section{When a bounded set represents one side of a graph}
\label{trace:graphs}

Theorem~\ref{g:common} pays for every name in an overlap.
Can one summarize a large overlap by constantly many vertices?
We ask for a summary valid for \emph{every} later choice inside
the private part of a graph. This gives a structural criterion that applies to
the three main ordering targets. It also gives a way to combine
different targets on the same set of shared vertices.

Let $\mathcal H$ be hereditary and partition $V(G)$ into $A,F$.
The vertices of $A$ are shared with other tests. The set $F$ is
private to this graph. Given the surviving set $U\subseteq A$,
we may replace $U$ by a subset $B\subseteq U$ if
\begin{equation}\label{trace:all}
 \forall W\subseteq F,\qquad
 G[W\cup U]\in\mathcal H
       \quad\Longleftrightarrow\quad G[W\cup B]\in\mathcal H .
\end{equation}
One must choose $B$ \emph{before} seeing $W$. The removed
members of $U$ are only omitted from this test. They have not
been deleted from the input and incur no cost.

Write $B\sim_F U$ for~\eqref{trace:all}. The worst minimum
representative size is
\[
 c(G,A)=\max_{U\subseteq A}\ \min_{B\subseteq U,\ B\sim_F U}|B| .
\] Let $b(G,A)$ be the maximum number of vertices
of $A$ in any \emph{minimal obstruction}, an induced subgraph
outside $\mathcal H$ whose proper induced subgraphs all belong
to $\mathcal H$. Take $b(G,A)=0$ if there is no obstruction. The cut rank $r$ is
the rank over $\mathbb F_2$ of the adjacency matrix from $A$ to $F$.

\begin{lemma}[Representing a surviving side]\label{trace:bound}
For $b=b(G,A)$ we have
\[
        b\le c(G,A)\le
        \sum_{j=1}^b j\, 2^{rj+\binom j2}.
\]
Given constant upper bounds on $r$ and $b$, one can find a
representative of the indicated size in polynomial time.
\end{lemma}
\begin{proof}
Choose a minimal obstruction $Q$ meeting $A$ in $b$ vertices.
For $U=Q\cap A$ and $W=Q\cap F$ deleting any vertex from $U$
changes the answer. This proves the lower bound when $b>0$.

Color each vertex of $A$ by its entire neighborhood in $F$.
There are at most $2^r$ distinct rows. In a fixed ordering,
the type of a $j$-element subset records the $j$ colors and all
adjacencies among the $j$ positions. For each realized type
on at most $b$ vertices of $U$ keep one realization. Let $B$
be their union. If $G[W\cup U]$ fails, take a minimal obstruction
there. Replace its shared vertices by the chosen realization
of their type. The private vertices of the obstruction see precisely
the same incidences. An obstruction entirely in $W$ needs no
replacement. This proves the nontrivial direction of
\eqref{trace:all}, while heredity gives the other direction.
For size $j$ there are at most $(2^r)^j$ color sequences
and $2^{\binom j2}$ adjacency patterns. Keeping $j$ vertices per
type gives the sum. Sorting subsets of $U$ of size at most $b$
by these data takes $|V(G)|^{O(b+1)}$ time, without an oracle
for the occurrence of an obstruction.
\end{proof}

Let $\mathcal A$ be a hereditary class of allowed graphs on $A$.
Allow every private graph and every crossing matrix of rank at
most a fixed $r\ge1$. Define the private price at $U$ by
\[
 q(U)=\min\{\lvert Y\rvert:Y\subseteq F,\ 
                 G[(F\setminus Y)\cup U]\in\mathcal H\},
\]
with value $\infty$ in case of infeasibility. We allow a common
cutoff, replacing all values above the cutoff by one excess symbol.
For the converse below any cutoff at least one suffices.

\begin{theorem}[Which shared sides admit bounded representatives?]
\label{trace:criterion}
For each row below the following conditions are equivalent.
\begin{enumerate}
\item Some fixed $p\ge4$ gives the indicated path exclusion on
every graph in $\mathcal A$.
\item There is a uniform constant upper bound on $c(G,A)$.
\item There is a constant $d$ such that on every allowed input and
for every $U\subseteq A$,
\[
            q(U)=\max_{\substack{J\subseteq U\\ |J|\le d}}q(J).
\]
\end{enumerate}
Here $P_p$ denotes the induced path on $p$ vertices. The last
column is a sufficient bound on $b(G,A)$ under the first condition.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}Z{.28\linewidth}Z{.32\linewidth}Z{.315\linewidth}@{}}
\toprule
Target $\mathcal H$ & Exclude $P_p$ in & Bound\\
\midrule
Chordal & $G[A]$ & $1+(r+1)(p-1)$\\
Co-chordal & $\overline G[A]$ & $1+(r+2)(p-1)$\\
Comparability or cocomparability & Both polarities on $A$ &
$\max\{7,4+(r+2)(p-1)\}$\\
Permutation & Both polarities on $A$ &
$\max\{7,4+(r+2)(p-1)\}$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
\step{Bounding the shared part of an obstruction}
Consider an induced path in $G$ with $\ell$ nonempty maximal
intervals in $A$. For each interval except the last, take its
last vertex and the vertex of $F$ immediately following it.
In path order the resulting $(\ell-1)$-square submatrix has
diagonal ones and zeros above the diagonal. Indeed each of the
latter pairs consists of nonconsecutive path vertices.
Thus $\ell\le r+1$. For a path in the complement the bound is
$r+2$, since complementing the crossing matrix adds the all-ones
matrix over $\mathbb F_2$. Each interval contributes at most $p-1$
vertices under the appropriate exclusion.

A hole becomes a path on removing one vertex. This proves the
first two bounds. For clarity we recall precisely what is used
from the obstruction lists in~\cite[Definitions~4.8 and~4.16,
Theorems~4.9 and~4.15--4.18]{JK}. A minimal obstruction to
transitive orientability either has order at most seven, or
leaves a path in one polarity on removing at most four vertices.
Indeed, in the presence of an asteroidal triple in the complement
use a minimal witness there. The unbounded witnesses are cycles
or a base path with at most two centers and a top. In the other
case the list consists of odd holes and the three additional
Gallai families. In the notation of Definition~4.16 of~\cite{JK},
remove respectively $\{a_0,b_1,c_1\}$,
$\{a_0,b_1,b_2,c_1\}$ and $\{a_0,a_1,b_1,c_1\}$ from the three
families. What remains is an induced path. Minimality permits
using the exhibited obstruction as the entire graph. Complementation
gives the cocomparability case. A minimal obstruction to an
intersection of hereditary classes is minimal for at least one
of the failed conditions. Apply this to permutation graphs
using~\cite{PLE}. The interval count now proves the table.
Lemma~\ref{trace:bound} gives (1) implies (2).

\step{From representatives to prices}
Assume (2) and take a representative $B$ of size at most $d$
for $U$.
The same private deletions work on both sides by
\eqref{trace:all}, so $q(B)=q(U)$. Monotonicity under enlarging
the surviving set gives the maximum formula.

\step{A private vertex detects every shared position}
For (3) implies (1) suppose no such path bound exists. On the
offending side, heredity permits paths of arbitrarily large
even order $m$, or their complements for the reversed polarity.
In the path case add one private vertex adjacent just to the
two ends. This gives an odd hole of order $m+1$ and a crossing
matrix of rank one. For the other polarity complement the whole
construction. For chordality and co-chordality use the prescribed
polarity.

An odd hole of length at least five has no transitive orientation
since the edge directions would have to alternate. Its complement
also has none. In a transitive orientation every directed path
is a clique. Coloring vertices by the maximum number of vertices
in a directed path ending there would thus color the complement
with at most $m/2$ colors, although each color class has size at
most two. On deleting any one vertex from the hole we obtain a
path. A linear forest is transitively orientable by its bipartition.
Its complement is transitively orientable by ordering each path
consecutively and orienting forward. Thus every proper induced
subgraph passes the respective test. We have $q(A)=1$ and
$q(J)=0$ for all proper subsets $J\subsetneq A$. No fixed
$d$ suffices.
\end{proof}

The two path exclusions coincide for $p=4$ because $P_4$ is
self-complementary. Thus a shared cograph is allowed for all
rows, with no bound on its order. The rank assumption matters.
Taking an independent set of $m$ alternating vertices on the
odd hole of length $2m+1$ as $A$ gives the same price jump
with unbounded cut rank.

\begin{corollary}[All ordered triples]\label{trace:allmasks}
Bounded cut rank and exclusion of $P_p$ in both polarities of
the shared side suffice for \eqref{trace:all} with a constant
number of representatives for every ordered-triple mask.
\end{corollary}
\begin{proof}
Use the classification of Theorem~\ref{ord:dict}. An additional
finite family of forbidden induced graphs only raises the bound
on $b$ to the maximum of the old bound and their largest order.
A target permitting at most five vertices has obstructions of
order at most six. The unrestricted target needs no representatives.
This proves the sufficiency claim. We assert no converse for
arbitrary finite refinements.
\end{proof}
\subsection{Combining different targets at one price}
\label{trace:costs}

Consider an arbitrary number of graphs $G_i$ on $A_i\cup F_i$,
where $A_i\subseteq A$ and the $F_i$ are disjoint from $A$ and
pairwise disjoint. Graphs need not agree on edges inside $A$.
Each graph has its own target in a fixed finite collection of
polynomial-time recognizable hereditary classes. One deletion of
a shared vertex erases it in every graph in which it occurs.
All costs are one. Permit protected vertices and, optionally,
positive requirements of fixed rank on deletions from $A$.
Assume the cut ranks and the bounds in Lemma~\ref{trace:bound}
are constant on the input graphs. All tests below have the
same original budget $k$. These conditions hold, for example,
for the graphs of Corollary~\ref{trace:allmasks}.

\begin{theorem}[Combining private costs]\label{trace:combine}
Under these assumptions, the following transfers hold.
\begin{enumerate}
\item If each single target with protection admits deterministic
$2^{o(k)}N^{O(1)}$ threshold decision and recovery, the same
holds jointly.
\item If each single target with protection has a deterministic
polynomial kernel, the joint problem has a deterministic polynomial
compression to an NP language. There is an ordinary polynomial
kernel if public two-element requirements are allowed, or if one
permitted unrestricted private target has NP-complete deletion.
\end{enumerate}
The second construction does not call the threshold decision
algorithms in the first assertion.
\end{theorem}
\begin{proof}
Write $d$ for the common bound on the representatives, increasing
it to one if necessary. In $G_i$ use the private price $q_i(U)$
from Theorem~\ref{trace:criterion}, forbidding private deletions
of protected vertices and capping prices at $k+1$. Protection
does not affect \eqref{trace:all}. We have, through the budget,
\begin{align}
 q_i(U)&=\max_{\substack{J\subseteq U\\|J|\le d}}q_i(J),
       \label{trace:price}\\
 \operatorname{OPT}&=\min_{X\subseteq A}
        \left\{\lvert X\rvert+\sum_i q_i(A_i\setminus X)\right\},
       \label{trace:add}
\end{align}
where $X$ must respect public protection and requirements.
The first equality uses one representative working for every
choice of private vertices. The second uses disjointness of
the private sets. A value above $k$ means infeasibility.

\paragraph{Using threshold decisions.}
Compute all $q_i(J)$ for $|J|\le d$ by the individual procedures
on $G_i[F_i\cup J]$, protecting $J$. This requires only
polynomially many calls. Cap $k$ by the number of original names.
For each $i$ introduce $k$ unit-cost tokens $z_{i,1},\ldots,z_{i,k}$.
For each $J$, require a hit in $J$ if $q_i(J)=k+1$, and otherwise
a hit in each set
\[
                J\cup\{z_{i,h}\},\qquad 1\le h\le q_i(J).
\]
Remove protected names from the sets to be hit, rejecting an empty
obligation. In particular, $J=\varnothing$ can force private
payments even after all public names have been bought. Include the public requirements. For fixed public
deletions $X$, the sets $J$ avoiding $X$ force initial segments
of the \emph{same} token list for $i$. Their union has cost the
maximum in~\eqref{trace:price}. For example, requirements of
prices two and three for two surviving subsets of the same test
force precisely the first three tokens. In general the minimum
additional payment for test $i$ is
\[
 \left|\bigcup_{\substack{J\subseteq A_i\setminus X\\|J|\le d}}
       \{z_{i,h}:1\le h\le q_i(J)\}\right|=q_i(A_i\setminus X)
\]
once all rows of price $k+1$ have been hit. Token sets of distinct
tests are disjoint. This reduces the problem to bounded-rank
Hitting Set at the same budget. Apply Lemma~\ref{S:lem:positive}
and decision SAT with a cardinality circuit as in
Section~\ref{A:sec:search}. Recover private witnesses by solving
the individual problems with $A_i\setminus X$ held, using the
allocated prices. This establishes the first assertion. The
possible extra tokens in a feasible hitter are a reason this
construction alone does not preserve counts.

\paragraph{Preserving decisions in polynomial time.}
The kernel cannot afford the threshold queries used above.
We first record how to restrict the ground of a bounded-width
family of positive rows $\mathcal R$. In polynomial time we can
find a set $P$ of size polynomial in $k+1$ such that
\begin{equation}\label{trace:hitter}
 |X|\le k,\quad X\text{ hits }\mathcal R
       \ \Longrightarrow\ X\cap P\text{ hits }\mathcal R.
\end{equation}
Delete protected choices from each row before applying this rule.
For completeness, let $w$ bound the row size. Process the rows
in order, retaining a row unless it contains a set $C$ already
contained in $(k+1)^{w-|C|}$ retained rows.
A hitter of size at most $k$ for the retained rows must meet
every such $C$. Indeed, for $|C|<w$ any one element outside $C$
occurs with it in at most $(k+1)^{w-|C|-1}$ retained rows.
For $|C|=w$ the row $C$ itself was retained. These count
bounds hold inductively by the discard rule.
The count for $C=\varnothing$ bounds the number of retained
rows by $(k+1)^w$. Their union gives $P$. This procedure
also works for an empty row, when~\eqref{trace:hitter} is
vacuous.

\paragraph{Which tests need a private payment?}
Give test $i$ a temporary token $y_i$. For each
$J\subseteq A_i$ of size at most $d$ for which $G_i[F_i\cup J]$
fails, take the row $J\cup\{y_i\}$. This takes only
recognition. Include the original public requirements.
A repair gives a hitter of size at most $k$ by taking
its public deletions and one token per test with a private
deletion. Here we use disjointness of the private sets.

Apply~\eqref{trace:hitter} and retain only tests with $y_i\in P$.
For the other tests require a hit on each failing $J$ using
$P\cap A$, and restrict the original public requirements
to this same ground. A solution still supplies these hits.
Conversely, the hits allow all private vertices of a discarded
test to stay, by~\eqref{trace:price}. An empty required hit
rejects the instance.

\paragraph{Which types survive?}
In each retained test, classify the subsets of $A_i$ of
size at most $d$ by the ordered types of Lemma~\ref{trace:bound},
including the empty type. There are constantly many types.
Two occurrences of a type give the same private price,
since the corresponding vertices agree on their neighborhoods
in $F_i$ and on their mutual adjacencies. For each realized
type and each budget $0,\ldots,k$, kernelize one representative
with its public vertices protected. Keep the resulting
instances without solving them.

For each type $\tau$ of test $i$ apply~\eqref{trace:hitter}
to the family $\mathcal J_{i,\tau}$ of its occurrences.
Let $P^*$ consist of $P\cap A$ and the public names selected
in all these calls. This has polynomial size since the number
of retained tests does. Store the distinct rows $J\cap P^*$
for $J\in\mathcal J_{i,\tau}$, omitting protected choices.
For a proposed public deletion $X\subseteq P^*$,
\[
 \tau\text{ is absent after }X
   \quad\Longleftrightarrow\quad
   X\cap(J\cap P^*)\ne\varnothing
                      \quad\text{for every }J\in\mathcal J_{i,\tau}.
\]
An empty projected row forces presence, in particular for
the empty type. There is no preliminary decision about whether
all the rows can be hit. Only the proposed $X$ is tested.
Projecting an affordable repair onto $P^*$ preserves absence
by~\eqref{trace:hitter} and presence by inclusion. Thus
all retained private prices are unchanged.

\paragraph{The compressed instance.}
All row families, including the public requirements and rows
for discarded tests, have bounded width on a polynomial ground.
Deduplicate each family. The verifier guesses the eligible
public names $X\subseteq P^*$ and a private budget $\ell_i$
for each retained test with $|X|+\sum_i\ell_i\le k$.
It checks the required public hits and, for each present
type of test $i$, an accepting certificate of the corresponding
kernel at $\ell_i$. The certificates can use different private
repairs. Equation~\eqref{trace:price} ensures a single repair
of that price or less works for the entire surviving side.
Conversely, projection of the public purchases and the
original private budgets give a certificate for every
feasible instance. This is the claimed compression into NP.

If two-element public requirements are allowed, a polynomial
many-one reduction of the record to Vertex Cover returns to the
joint language using only those requirements. Alternatively use
an NP-complete allowed target on a single entirely private graph.
The new instance has polynomial bit length. Cap its deletion
parameter by the new ground size.
\end{proof}

\closingpiece{144pt}

\begin{corollary}\label{trace:explicit}
Fix $r$ and $p$. Consider joint deletion to chordal, co-chordal
and permutation graphs under the corresponding cut and path
conditions of Theorem~\ref{trace:criterion}. With pairwise
disjoint private sets the joint problem has a deterministic
polynomial kernel parameterized by $k$ alone. Its output
budget may be larger. It has a
deterministic $c^k N^{O(1)}$ algorithm for a constant $c$.
The joint problem also
admits deterministic $\rateK$ search.
\end{corollary}
\begin{proof}
Complement the co-chordal inputs. To protect an individual
vertex use $k+1$ adjacent true twins. Adding a true twin
preserves chordality since an induced cycle of length at least
four cannot use both twins. It preserves permutation membership
by substituting a clique for the old point. An affordable repair
leaves a representative of every protected vertex. Thus the
ordinary kernels~\cite{JP} and Theorem~\ref{pvdkernel:thm:kernel}
apply. Ordinary deletion is NP-complete for each of the
unrestricted private targets~\cite{hw:ly}. For the
single-exponential bound use the same token argument, the
ordinary algorithms~\cite{kkchordal} and Corollary~\ref{C:thm:main},
and branch on a remaining bounded-size demand. For the last
assertion combine Theorem~\ref{trace:combine} with
Theorem~\ref{B:thm:main} and Corollary~\ref{ori:consequences}.
The true-twin construction above permits protection in both
algorithms.
\end{proof}

An example shows why the same cost formula cannot simply be used
on two arbitrary graphs with common private vertices. Two copies
of a four-cycle on the same four vertices each have chordal
deletion price one. With shared deletions their joint price is
one, while the sum of the two private prices would be two.
Moving those vertices to the shared side restores the accounting.
It can also change which path and rank conditions one has to prove.
Theorem~\ref{ori:maskfamily} gives the extensions to comparability
and cocomparability and the path conditions for the other masks.
\subsection{Where a path gives a lower bound}
\label{trace:pathbarrier}

Consider the joint problem of Corollary~\ref{trace:explicit}
with just one target, and let the allowed shared graphs form
a fixed nonempty hereditary family $\mathcal A$. We may require
that a shared name occur in at least two tests. In the following
comparisons the number of tests is part of the input. Edges inside
the shared set can differ across the tests.

\begin{theorem}[Shared paths and ordering targets]\label{trace:pathhard}
Fix a positive bound on the cut rank. For chordal, co-chordal
or permutation targets the path condition in
Theorem~\ref{trace:criterion} gives a polynomial kernel and
deterministic $\rateK$ search. If that condition
fails, the joint problem is $\mathsf{W[2]}$-hard in the common
deletion budget. The lower bound uses rank one, unit costs
and no protected sites. The same lower bound applies to
comparability and cocomparability when their path condition
fails.
\end{theorem}
\begin{proof}
The positive assertion is Corollary~\ref{trace:explicit}.
For the other direction reduce from \prob{Hitting Set}
parameterized by solution size~\cite[p.~55:4]{hits:lower}.
We can ignore unused elements and cap the budget at the
universe size. Handle a family with no rows directly.
An empty row is a fixed negative instance, for which we
can use a private obstruction at budget zero.

If there is no path bound in the required polarity, heredity
gives paths of every order in that polarity. For each element
$u$ create four shared names $(u,1),\ldots,(u,4)$. For each
nonempty row $e$ arrange the $4|e|$ associated names on a
path. Add one private vertex adjacent only to the two ends.
Make $k+2$ copies with the same shared names and fresh private
vertices. If the failure is in the complementary polarity,
complement each entire test. Its crossing matrix still has
rank one. The graph and all its proper induced subgraphs
are precisely of the form analyzed at the end of the proof
of Theorem~\ref{trace:criterion}.

A hitter buys one name of each chosen element. Every resulting
test passes. Conversely, leaving all names of a row would
require buying the private vertex of every copy. This costs
more than $k$. The elements having any bought name therefore
hit all rows and number at most the price paid. This is the
required parameter-preserving reduction.
\end{proof}

\subsection{When many terminal cuts share a deletion}
\label{trace:cutsetup}

We can ask exactly the same question for a different failure.
Each test now has two distinct private protected terminals
$s_i,t_i$ which must be separated in that test. Each other
vertex has a name. Names shared across tests are bought once,
and the other names are private to a single test. A name has
at most one occurrence per test. Additional protection is
permitted. There is no path from one test to another through
a common name. The shared decision only determines whether
that name survives in each of the tests.

\begin{theorem}[Shared terminal cuts]\label{trace:cutclass}
Let $A_i$ be the shared side of test $i$, and $F_i$ its
private side. Assume $G_i[A_i]\in\mathcal A$ for a fixed
nonempty hereditary family $\mathcal A$.
\begin{enumerate}
\item At cut rank at most one, the minimum can be found in
polynomial time for every $\mathcal A$.
\item At cut rank at most a fixed $r\ge2$, bounded induced
path length in $\mathcal A$ gives a polynomial kernel. If
induced path lengths are unbounded, the problem is
$\mathsf{W[2]}$-hard.
\item With no cut-rank bound, bounded independence number
in $\mathcal A$ gives a polynomial kernel. If independence
numbers are unbounded, the problem is $\mathsf{W[2]}$-hard.
\end{enumerate}
In both kernel cases we also have deterministic
$\rateK$ search. The constants may depend on the
fixed bounds. In both negative cases each individual test
can be a path.
\end{theorem}

\begin{proof}
If two terminals remain connected, a shortest path between
them in the surviving graph is induced. Conversely an induced
path between the terminals certifies failure, and deleting any
one of its internal vertices separates them in the subgraph
induced by that path.

\paragraph{Rank one.}
If a shortest path uses two or more shared vertices, take the
first and last such vertices, together with the private predecessor
of the first and the private successor of the last. The crossing
matrix on these two pairs is an identity matrix, since the
other two adjacencies would be chords. This is impossible at
rank one. Moreover all nonzero shared rows of a binary matrix
of rank one are identical. With the private deletions fixed,
a path using exactly one shared vertex can equally use any
other surviving vertex having nonzero row.

Write $L_i$ for the names with nonzero row in test $i$.
Compute by minimum vertex cuts the private price $c_i$ with
none of $L_i$ present, and $c_i+d_i$ with just one representative
present and protected. If $L_i$ is empty set $d_i=0$.
Use a value one above the total number of purchasable names
for infeasibility, rejecting an infeasible baseline. Monotonicity
gives $d_i\ge0$. Vertices with zero row never affect these tests.
The full objective for public deletions $X$ is therefore
\[
       \sum_i c_i+ |X|+\sum_{i:L_i\not\subseteq X} d_i .
\]
Use one additional directed cut with source $s$, sink $t$
and one vertex $u_i$ per test. The complete arc list is
\[
 \begin{array}{ccl}
   \text{arc}&\text{capacity}&\text{condition}\\ \hline
   s\to v&1 &v\text{ a deletable shared name}\\
   s\to v&M &v\text{ a protected shared name}\\
   v\to u_i&M &v\in L_i\\
   u_i\to t&d_i &\text{all }i .
 \end{array}
\]
Choose $M$ larger than the sum of all other capacities of
types $1$ and $d_i$. Represent $X$ by putting precisely the
names outside $X$ on the source side. For a fixed such choice
respecting protection, $u_i$ must be on the source side if
$L_i\not\subseteq X$ and may be on the sink side otherwise.
The minimum cut value for that choice is therefore the displayed
objective minus the constant $\sum_i c_i$.
An optimum above the total number of purchasable names means
infeasibility. The component cuts recover witnesses.

\paragraph{Bounded rank and short paths.}
Suppose $\mathcal A$ excludes $P_p$. The interval argument
of Theorem~\ref{trace:criterion} bounds the number of shared
positions on a shortest path by $b=(r+1)(p-1)$. An ordered
pattern of at most $b$ shared vertices records their induced
edges and their neighborhoods in $F_i$. Keeping one occurrence
of each realized pattern suffices for every subsequent private
deletion. Indeed a surviving terminal path can have its shared
vertices replaced using this one occurrence of its pattern.
The private endpoints are unchanged. The reverse implication
holds by inclusion. Thus Lemma~\ref{trace:bound} and the
maximum formula~\eqref{trace:price} apply to this failure
as well, with a constant representative bound.

Each private price is computable by a minimum vertex cut,
protecting the specified shared vertices. The token construction
of Theorem~\ref{trace:combine} is now a polynomial-time
reduction to bounded-rank Hitting Set at the original budget.
Branch on an unhit row for the single-exponential algorithm.
Use the positive list lemma and decision SAT for the subexponential
algorithm. For compression keep the singleton
pool of Lemma~\ref{S:lem:positive}, intersect the rows with
that pool, and deduplicate. The number of possible rows
is polynomial in $k+1$. We give the return to the original
problem below.

\paragraph{Unbounded rank and small independent sets.}
Suppose instead that $\alpha(G_i[A_i])\le a$ for fixed $a$.
A shortest terminal path uses at most $2a$ shared vertices.
Indeed every other one in their order along the path forms
an independent set. There may be arbitrarily many different
neighborhoods across the cut. We use two successive selections,
first of the tests where private purchases may be necessary
and then of a few surviving sites whose colors will suffice.

To certify separation, give every surviving vertex a side
in $\{0,1\}$, use opposite sides at the two terminals and require
equality across each surviving edge. Such a labeling exists
exactly when the terminals are separated, by coloring components.
The only decision shared by two tests is deletion.

We describe the linear-list and polynomial-time versions
together. In the former, each stage costs an arbitrarily
small fixed rate and has linear output size per branch.
In the latter there is just one polynomial-size output.
The parameters of a stage are bounded by $k$ plus the numbers
of objects kept earlier. All numbers of stages depend only
on $a$.

\emph{Which tests need a private purchase?}
Let $X$ be the shared part of a feasible repair. For each test
enumerate all $J\subseteq A_i$ of size at most $2a$ such that
$G_i[F_i\cup J]$ has a terminal path. This is polynomial for
fixed $a$. Give the shared names distinct integer identifiers
$\alpha_v$ and consider the polynomial
$P(z)=\prod_{u\in X}(z-\alpha_u)$ with its $k+1$ unknown
coefficients, allowing leading zeros. At test $i$ use
\[
                 \sum_J\ \prod_{v\in J}P(\alpha_v)^2 .
\]
This has degree at most $4a$ in the coefficients. The empty
product is one. It is nonzero exactly when some terminal
path remains if we buy just $X$. Each such test needs a
private purchase, so at most $k$ polynomials are nonzero.
Lemma~\ref{S:lem:basis} keeps every such test on some list.
For the polynomial version take the union of its singleton
level as in Theorem~\ref{trace:combine}. For every unlisted
test impose all its rows $J$ as positive requirements on
shared deletions. We may then restore all its private sites.

\emph{Which shared sites determine the colors?}
For a listed test, greedily take a maximal independent set
of the surviving shared graph, in a fixed order. It has
size at most $a$ and dominates every surviving shared site.
Find candidates for its successive choices in $a$ rounds.
Pad with a dummy when the set is complete. With the previous
rounds represented by one-hot flags $z_{ihx}$ for the choice
of $x$ in slot $h$, the activation at a real site $v$ for
the next round $j$ is
\[
      P(\alpha_v)
         \prod_{h<j}\left(1-\sum_{x\in N_{G_i[A_i]}[v]}
                                      z_{ihx}\right).
\]
Absent flags stand for zero. Use the first active entry,
with the dummy always active at the end of the list.
Corollary~\ref{val:first} gives linear total menu length
per round on some branch. In the polynomial version, for
each possible earlier sequence inspect only the first $k+1$
sites not yet dominated and the dummy. At most $k$ sites
can be bought. The depth $a$ is fixed, so this is polynomial
in $k+1$ per listed test.

Give each real selected site a bit for its side of the cut
in this test. The same shared name may have different bits
in different tests. A site equal or adjacent to a selected
site must, if surviving, have its bit. Require one chosen
entry per slot, survival of the chosen real sites, and
domination of all surviving shared sites. For soundness
domination suffices. The greedy order and independence are
needed only to find a covering choice. Let $D_i(u)$ be the selected sites in the closed shared
neighborhood of $u$, and $\chi_i(x)$ the side of a selected
site. For a surviving $u$ the set
\[
             \{\chi_i(x):x\in D_i(u)\}
\]
must be a singleton. Thus an undominated site or one receiving
opposite instructions must be deleted. Adjacent shared sites
receiving opposite instructions cannot both survive either.

\emph{Selecting private vertices.}
In the disjoint union of the listed private graphs, pin
the two terminals of each graph to opposite sides.
For each possible chosen site $x$ in slot $h$, each shared
site $u$ that it dominates and every private neighbor $v$
of $u$, require its side at $v$ if $v$ survives, provided
$x$ is selected and $u$ survives. Such a pin is an active
source or sink port. Its activation is the product of
$P(\alpha_u)$, the flag for $x$ and the indicator of the
chosen side. The private edges are bidirected. Theorem~\ref{val:main}
gives a list containing a minimum private cut, or a single
polynomial-size set in the polynomial version. The actual
old private solution is feasible for the activation arising
from its side labels. The cut may therefore be changed
without increasing the price or altering $X$. This is one
calculation on the union, so the private budgets need not
be guessed individually.

\emph{Removing the unused decisions.}
Keep bits for the menu choices, the deletion statuses of
all names occurring as candidates in the menus, the chosen
side bits, and the deletion and side bits on the private list.
These are the controls. There are linearly many per branch,
or polynomially many in the polynomial version. Use the
actual survival bits for checking. We do not have to compute
the coefficients of $P$.

Each private component off the list sees a collection of
instructions. These consist of terminal pins, colors of
surviving listed neighbors, and the transmissions through
surviving shared neighbors. Forbid any pair of contradictory
instructions. A component with no conflict can be filled.
Also check edges within the list and contacts with listed
sites. For shared domination enumerate the tuple of chosen
entries of the at most $a$ slots in the test. If none
dominates a particular site, require that site's deletion.
For conflicts across or within the shared graph use the
chosen-site flags and their colors. Every condition is
therefore either on the controls alone or a positive demand
on a bounded number of other shared deletions, activated by
a bounded conjunction of control literals. For example, if the chosen occupants
$x,y$ force opposite sides at adjacent shared sites $u,v$,
the resulting condition is
\[
 (\text{$x,y$ chosen with opposite sides})\
                   \Longrightarrow\ u\in X\ \lor\ v\in X .
\]
Expanding the two possible choices of opposite sides gives
two bounded guards. Requests through the same shared site in
many tests all read the same deletion bit.

Apply the activated-row argument of Section~\ref{multi:defaults}
to the latter demands, with a minimal hitting subset of the
remaining old shared purchases. Its nonzero tests have bounded
degree in the controls and $k+1$ root coefficients. Thus one
further linear list, or one polynomial pool, suffices. Keep
every other site. The controls are unchanged and the active
demands remain hit. All conditions are now exact on the retained
bits. Use linear-size counters for the budget and the one-hot
conditions. In the polynomial version deduplicate bounded-width
clauses on these bits, obtaining a polynomial-size NP description.
In the fixed-rate version we may either enumerate the bits at
one fixed rate, or use Theorem~\ref{hyp:sat} and
Proposition~\ref{g:three}. The constants in each later rate
are chosen after the earlier list bounds are fixed. Actual
terminal separation verifies a recovered repair.

\paragraph{Returning to the graph problem.}
For either compression reduce the resulting NP instance to
Vertex Cover, capping its budget $k'$ by the order. If
$\mathcal A$ contains an edge on two vertices, represent each
edge $uv$ of this cover instance by the path $s,u,v,t$ with
fresh private terminals, using two copies per edge. Otherwise,
if $\mathcal A$ contains an independent pair, use $s,u,x,v,t$
with $x$ private, repeating $k'+2$ times with fresh private
vertices. Missing both $u,v$ is then too expensive. Every
shared name occurs more than once and the crossing rank is
at most two. The instance and its parameter are polynomially
bounded. When $\mathcal A$ contains neither two-vertex graph,
each test has at most one shared vertex and we can solve
the problem by the first part, returning a constant instance.

\paragraph{The two lower bounds.}
Start again with Hitting Set. If induced path orders are
unbounded, make each nonempty row a path on its shared
names with one private terminal leaf at each end. Make two
copies using fresh terminals. The rank is at most two,
and separating the terminals means hitting the row. If
independence numbers are unbounded, subdivide every edge
between consecutive shared names by a private vertex. Now
the shared graphs are edgeless. Repeat each row $k+2$ times
with fresh private vertices. Without a shared hit, every
copy requires a private payment or has no possible deletion.
In either reduction a singleton row uses two leaves on the
same shared vertex. An empty row uses adjacent private
terminals. Heredity gives the required shared graphs in both
cases. The budget is unchanged.
\end{proof}

The difference between Theorems~\ref{trace:pathhard}
and~\ref{trace:cutclass} is already visible in the smallest
possible crossing matrices. A single private vertex can close
a long shared path into an odd hole. To force a terminal path
through two distinct shared positions, its two private ends
have to approach the shared side in distinguishable ways.
\clearpage
\unit{rules}{Boolean constraints on a deletion set}
\section{Keeping the right decisions}\label{R:sec:rules}
Which changes to a deletion set can a local rule detect? For example,
requiring exactly one of $x,y$ to be deleted looks rather close to
requiring at most one. Yet a single distinction matters. Under the
first rule any subset of a legal solution that meets $x\lor y$
has already made its choice. Under the second, the empty set meets
every positive demand, and either possible addition can obstruct
the other.

In the terminology of Section~\ref{first:exchange}, the task
here is to determine what the exchange must preserve. We first
identify the decisions which a local rule can still read.
The list construction of Section~\ref{chap:support} then has
a precise set of obligations, independent of the graph target.

\step{Model}
Let $E$ be the set of deletable objects, including objects that may
be protected by a pin. A solution $X\subseteq E$ has cost $|X|$
and must satisfy a global predicate $\base(X)$. A local formula
$\Phi$ is a conjunction of relations from a fixed finite Boolean
language $\Gamma$ on the bits $x_e=[e\in X]$. Scopes may overlap
arbitrarily. We allow constants, repeated arguments and unary keep
or delete pins. There are no auxiliary input bits. We charge each
one once, including forced ones. The budget is $k$, the input length
is $N$, and $\bigO$ suppresses a polynomial in $N$. Logarithms are
binary. Cap $k$ at $|E|$ throughout.

\step{The increase test}
View each row of a relation $R$ as its set of ones. A position $i$
is \emph{free} if $W\cup\{i\}\in R$ for all $W\in R$. All other
positions are \emph{rigid}. The test asks that
\begin{equation}\label{R:eq:test}
 U,V\in R,\quad U\subseteq V
 \qquad\Longrightarrow\qquad
 \text{every position of }V\setminus U\text{ is free}.
\end{equation}
It is enough to project the allowed rows onto the rigid positions
and check that the distinct projections form an antichain.
Indeed, filling all free positions with ones lifts a pair of strictly
comparable projections to strictly comparable allowed rows. The
reverse implication follows by projecting a violating pair.

\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lll@{}}
\toprule
Rule & Test & Reason\\
\midrule
At least $a$ of $b$ & Pass & Every position is free.\\
Exactly $a$ of $b$ & Pass & All rows have the same size.\\
$x\ne y$ & Pass & The rows $01,10$ are incomparable.\\
$x=y$ & Fail & $00\subset 11$, but $10$ is missing.\\
At most one of $x,y$ & Fail & $00\to10$ works and $01\to11$ fails.\\
\bottomrule
\end{tabular}
\end{center}

Substitute constants and identify repeated arguments. Passing
survives this operation. A changed variable between comparable
rows changes all its corresponding positions. They are free in
the original relation, so we may add them one by one to any row.
Reject an empty relation. The two pin relations pass.

\step{Positive clauses}
For the resulting relation $R$ on a scope $D$, define its
upward closure and the associated positive clauses by
\[
 \begin{aligned}
 R^\uparrow &= \{T\subseteq D:\exists U\in R,\ U\subseteq T\},\\
 \mathcal H_R &= \{D\setminus T:T\subseteq D,\ T\notin R^\uparrow\}.
 \end{aligned}
\]
A set hits a clause when it contains at least one member.
If $Z\cap D\notin R^\uparrow$, then $Z$ misses the clause for
$T=Z\cap D$. Conversely, missing $D\setminus T$ forces
$Z\cap D\subseteq T$ and hence $Z\cap D\notin R^\uparrow$.
Thus the clauses express $R^\uparrow$ exactly. They are computed
in constant time per occurrence for fixed $\Gamma$. Write $\longcl$ for the union of the clauses and $B$ for
the set of objects with at least one rigid occurrence. Let $r\ge1$
be an upper bound on the clause width. One can take the larger of one and
the maximum relation arity.

\begin{lemma}[What a positive requirement remembers]\label{R:lem:core}
Suppose all relations pass, $X\models\Phi$, and $Y\subseteq X$
hits $\longcl$. Then $Y\models\Phi$ and $Y\cap B=X\cap B$.
Conversely, any extension of a satisfying $Y$ by objects outside
$B$ still satisfies $\Phi$. For a single relation the first assertion,
including the equality on $B$, characterizes the increase test.
\end{lemma}
\begin{proof}
On each scope $D$ there is an allowed $U$ with
$U\subseteq Y\cap D\subseteq X\cap D$. The two ends of this
chain are allowed. Every change is free, so every intermediate
row is allowed and all three agree on the rigid positions.
The extension claim follows by adding one object at a time.
For necessity take $Y=U$ and $X=V$ in~\eqref{R:eq:test}.
\end{proof}

\step{An exact identity}
Suppose a family $\obs$ of sets has the following property. For
each hitting set $X$ of size at most $k$ there is an $A\in\obs$
for which $X\cap A$ still hits $\longcl$. For every $|X|\le k$,
\begin{equation}\label{R:eq:identity}
 X\models\Phi \quad\Longleftrightarrow\quad
 \exists A\in\obs\ \ \bigl[(X\cap A)\models\Phi
         \ \text{ and }\ X\cap(B\setminus A)=\varnothing\bigr].
\end{equation}
Apply Lemma~\ref{R:lem:core} in the two directions. To evaluate
$\Phi$ on $X\cap A$, temporarily set all outside bits to zero.
For the graph problem, only the rigid objects outside $A$ are
forbidden. A free object outside $A$ may still have to be deleted
to repair the graph. Intersecting the two sides with \emph{any}
predicate $\base(X)$ preserves the identity. Different choices of
$A$ can describe the same solution.

\subsection{When the increase test fails in a few places}\label{R:exceptions}

We give a version of~\eqref{R:eq:identity} for
individual instances. For each occurrence use the
relation on its distinct unfixed objects, after
substituting constants and identifying repetitions.
Call a position rigid or free in this relation.
Keep $B$ for the union of the rigid positions.
Form the following family of sets of objects, using
each occurrence separately.
\begin{equation}\label{R:viol}
  \mathcal V(\Phi)=
   \bigcup_R\{V\setminus U: U,V\in R,\ U\subsetneq V,\
     V\setminus U\text{ contains a rigid position of }R\}.
\end{equation}
Let $a(\Phi)$ be the minimum number of objects meeting
every member of $\mathcal V(\Phi)$, zero for an empty
family. Thus $a(\Phi)=0$ precisely when all the
occurrences pass. Equalities on the edges of a graph
give the edges themselves in~\eqref{R:viol}. Then
$a(\Phi)$ is the vertex cover number. For the rule
$x+y\le1$ each endpoint gives a singleton, so we
must take all objects incident with such rules.
The two parameters can be very different on a star.

\begin{lemma}[Hitting the violations]\label{R:hit}
Let $W$ meet every set in~\eqref{R:viol}, and let
$r$ bound the arity. In time $2^{O(r)}N^{O(1)}$
we can form positive clauses of width at most $r$
on the objects outside $W$ and two new symbols per
object of $W$. Suppose that for every hitter of
these clauses of size at most $k+|W|$, some offer
retains a hitting subset. From each offer keep just
the original objects in it and add all of $W$ to
get $A$. Then~\eqref{R:eq:identity} holds with
these sets $A$ and the original $B$, without any
language restriction.
\end{lemma}
\begin{proof}
For each $w\in W$ use symbols $(w,0),(w,1)$.
For an occurrence on $D$ consider each assignment
$\sigma$ on $D\cap W$. Restrict the relation to
$\sigma$ and take the positive clauses of its
upward closure on $D-W$. For every such clause $H$
include
\[
              H\ \cup\
              \{(w,1-\sigma(w)): w\in D\cap W\}.
\]
In particular an empty restricted relation gives
a clause consisting only of the added symbols.
For a purchase $X$ choose exactly one symbol
$(w,[w\in X])$ per $w\in W$ and the objects of
$X-W$. The symbols hit the clauses for all local
assignments other than the actual one. Thus if
$X\models\Phi$ these choices form a hitter of
size at most $k+|W|$. The auxiliary symbols are
used only to produce the offers.

Take a covering offer and let $Y=X\cap A$. Since
all symbols used by $X$ are still available, $Y$
satisfies the positive clauses for the actual
restrictions. On each scope $D$ there is an allowed
row $U$ agreeing with $X$ on $D\cap W$ such that
\[
                   U\subseteq Y\cap D\subseteq X\cap D .
\]
The two outside rows are allowed and their difference
misses $W$. By~\eqref{R:viol} every differing position
is free in the original occurrence. Hence the middle
row is allowed and all rigid decisions agree. The
reverse implication of~\eqref{R:eq:identity} follows
by adding only free positions, independently of $W$.
\end{proof}

For fixed $r$ put $t=k+a(\Phi)+1$. We need not
compute a minimum $W$. The union of a maximal
pairwise disjoint subfamily of~\eqref{R:viol}
is a hitting set of size at most $r a(\Phi)$.
Lemma~\ref{S:lem:positive} now gives linear offers
at every fixed rate in $t$, or a single polynomial
offer in polynomial time. The proof keeps the two
signs of the bits in $W$ during selection. Simply
deleting their occurrences from a positive clause
could impose an obligation even when the bit in
$W$ already satisfies it.

\section{Three ways to use the same lemma}\label{R:sec:transfer}
\begin{theorem}[Branching with a remaining budget]\label{R:thm:branch}
Suppose a solver for $\base$ with a prescribed set $Y$ of deletions
and arbitrary protections costs $\bigO(c^{k-|Y|})$ for $|Y|\le k$,
where $c\ge1$. Adding any passing language gives a solver in
$\bigO(\max\{r,c\}^k)$. Witness recovery transfers as well.
\end{theorem}
\begin{proof}
Start at $Y=\varnothing$. While a clause of $\longcl$ is missed,
branch on adding one of its members. Prune at the budget if a
clause is still missed. At a leaf test $Y\models\Phi$. If so, force
$Y$ and protect $B\setminus Y$ in the base solver. Every extension
returned is legal by Lemma~\ref{R:lem:core}. Given a solution $X$,
always choose a member of $X$ in the missed clause. At the resulting
leaf $Y\subseteq X$, the same lemma shows that $Y$ passes and
$X$ respects the protections. There are at most $r^i$ nodes at
depth $i$. Charging a base call even at each internal node bounds
the cost up to polynomial factors by
\[
              \sum_{i=0}^k r^i c^{k-i}
                  \le (k+1)\max\{r,c\}^k .
\]
\end{proof}

For ordinary vertex or edge deletion, remove $Y$ first and
subtract its size from the budget. An input rule can have many
occurrences even when $r$ is small. In particular the search
tree never branches once per occurrence.

\begin{proposition}[Preserving observed decisions]\label{R:prop:observe}
For a set $A$ of observed objects and any protections, suppose
the base problem supplies a family of sets $P\supseteq A$ with the
following guarantee. For each affordable feasible $X$ respecting
the protections, some $P$ contains a feasible $X'$ respecting them,
with $|X'|\le |X|$ and $X'\cap A=X\cap A$.
Use each $A$ in~\eqref{R:eq:identity}, obtained for
passing languages as above or from Lemma~\ref{R:hit},
and protect $B\setminus A$. Among the resulting sets $P$, some
one contains an optimum whenever the combined instance is feasible.
\end{proposition}
\begin{proof}
Take an optimum $X$ and a witnessing $A$ from~\eqref{R:eq:identity}.
The same $A$ witnesses the formula for its replacement $X'$, since
both the true and false decisions there are unchanged. The cost
cannot increase.
\end{proof}

This gives two further uses. For a kernel, obtain a \emph{single}
polynomial set at each step and encode the restricted problem in
polynomial size. For fast search, generate families of linear sets
at arbitrarily small fixed exponential rates and check the restricted
problem on each set. Both uses require an additional graph argument.
For instance, an algorithm that only preserves selected objects
might replace $10$ by $11$ on a disequality constraint, destroying
feasibility. The possibility of deleting objects outside $A$ is why
we need protections as well.
\section{Two ways a failed rule enforces consistency}\label{R:sec:barriers}
Consider a global problem able to realize disjoint positive clauses of
arbitrary lengths. This means that, in polynomial time, one can
supply one distinct object per bit, protect all other objects, and
make global feasibility equivalent to hitting every clause. The
rule scopes can still cross between the clauses.

\begin{theorem}[Consequences of failure]\label{R:thm:barriers}
For any such problem, a single failing relation gives a polynomial
reduction from $t$-Clique on an $n$-vertex graph to budget
$K=O(t^2\log(n+2))$. Consequently an effective deterministic
$2^{o(K)}\poly(N)$ algorithm implies $\fastbar$, and a deterministic
polynomial compression to a fixed language implies $\compbar$.
\end{theorem}
\begin{proof}
Take allowed rows $U\subset V$ and $W$ with $i\in V\setminus U$
and $W+i\notin R$, writing $W+i=W\cup\{i\}$. Thus $i\notin W$.
Assume $2\le t\le n$ and assign distinct binary labels of
length $h=\lceil\log n\rceil$ to the vertices. Index the clique
positions by $1,\ldots,t$. For $p<q$ an edge option is an
ordered pair $(v,w)$ with $vw\in E(G)$, proposing $v$ at $p$
and $w$ at $q$. Both orientations are available. An empty
option list can be sent to a fixed no-instance.

\step{Case 1. The row $U+i$ is forbidden}
On $i$ place a bit $x$, on the rest of $V\setminus U$ a common
bit $y$, and fix the other positions as in $U$. This accepts $00,11$
and rejects $10$. Conjoining the reverse constraint enforces equality.

Make one list of vertex options per position and one list of oriented
edges per unordered pair of positions. In each list demand a selected
option. Fix an incidence of a position with a pair and fix a label
bit. Write $V_b$ for the options of the position with bit $b$,
and $E_b$ for the options of the pair whose corresponding
endpoint has bit $b$. Add the two demands
\[
                    V_0\cup E_1,\qquad V_1\cup E_0 .
\]
If one option of each list is selected, unequal bits miss
one demand, whereas equal bits hit both.
Use a fresh object at every occurrence and equate all copies of one
option by a chain. The demands are now disjoint. Each vertex option
has $1+(t-1)h$ copies and each edge option has $1+2h$, as an option
appears once per comparison. Put
\[
 K=t(1+(t-1)h)+\binom t2(1+2h).
\]
The primary demands use the whole budget, forcing one option per
list. The comparisons say precisely that the two labels agree at
every incidence. The graph is simple, so the choices give a clique.
A clique selects the corresponding copies at cost $K$.

\closingpiece{172pt}
\step{Case 2. The row $U+i$ is allowed}
For each bit at each position demand one of two controls $b_0,b_1$.
For each pair of positions demand one oriented edge. Use
$K=th+\binom t2$, so exactly one member of each demand is selected.
To test whether an edge option $y$ has the required endpoint bit,
place $y$ at $i$. If the option requires bit $\beta$, write $U_j=[j\in U]$
and $W_j=[j\in W]$. Choose the input at
another position $j$ to be $U_j$ when $U_j=W_j$, $b_\beta$
when $(U_j,W_j)=(1,0)$, and $b_{1-\beta}$ otherwise. As
exactly one control is selected, the rows tested are
\[
 \begin{array}{c|cc}
            &y=0&y=1\\ \hline
 b_\beta=1  & U & U+i\\
 b_\beta=0  & W & W+i .
 \end{array}
\]
Only the bottom right entry is forbidden. This implements
$y\Rightarrow b_\beta$ with a single use of $R$.
Apply this to every endpoint bit of every option. The selected edges
certify consistent labels. Every position belongs to a pair, excluding
unused binary labels. A clique supplies consistent choices in return.

\step{Two distinct implications}
An effective bound means that a threshold for any requested positive
exponent coefficient is computable, with a fixed polynomial input
factor. If $K\le Ct^2\log(n+2)$, request coefficient $1/(Ct^2)$.
Above the threshold the exponential factor is at most $n+2$, and
below it the factor is bounded by a computable function of $t$.
This is an FPT algorithm for Clique~\cite[Lemma~3.1]{logclique}.

For compression, group valid Clique inputs by $t$, handling invalid
or trivial inputs separately. This is a polynomial equivalence
relation since $2\le t\le n$ on nontrivial instances. Take the
disjoint union of $q$ input graphs in one class and \emph{then}
perform the reduction. A clique lies in one component, and the
parameter is polynomial in the largest input length plus $\log q$.
This is a deterministic OR-cross-composition in the sense of
Bodlaender et al.~\cite{bjk}. Apply Fomin and
Golovach~\cite[Theorem~3]{fg}. Their preprint gives the stated
$\compbar$ consequence. The classical conclusion for a kernel
is $\mathsf{NP}\subseteq\mathsf{coNP/poly}$~\cite{bjk}.
Neither implication uses a SAT speedup.
\end{proof}

\closingpiece{245pt}
\section{How the graph enters}\label{R:sec:graphs}
\begin{corollary}[Common applications]\label{R:cor:graphs}
Theorem~\ref{R:thm:barriers} applies to vertex and edge
$s$--$t$ separation, Odd Cycle Transversal, Edge Bipartization,
Chordal Vertex Deletion, Permutation Vertex Deletion, and deletion
of poset elements to dimension at most two, all with the specified
local constraints. For passing languages the chordal bound from
Theorem~\ref{R:thm:branch} is $\bigO(\max\{80,r\}^k)$.
For permutation and poset deletion the same argument gives
a single-exponential bound by Corollary~\ref{C:thm:main}.
For the stronger subexponential conclusion with passing rules
use Proposition~\ref{ori:compose-rules} on one graph. The poset
reduction preserves the individual deletion bits.
\end{corollary}
\begin{proof}
For separation make a path per demand, sharing just the protected
terminals. Put its bits on internal vertices or edges, as appropriate,
padding with protected objects to length at least two. For
bipartiteness make one disjoint odd cycle per demand, padding to
length at least five. Hitting every cycle leaves a union of paths.

The same odd cycles work for chordal and permutation deletion.
A chordal graph has no induced cycle of length at least four.
A permutation graph represents its edges as the pairs reversed
between two total orders. Orient edges by the first order to get
a transitive orientation. On a chordless cycle of length at least
five, directions would have to alternate, excluding odd lengths.
Every path is permutation. In the natural path order, swap pairs
$(1,2),(3,4),\ldots$ for the first order and $(2,3),(4,5),\ldots$
for the second. Concatenate the orders for disjoint components.

For posets take even chordless cycles of length at least six and
orient edges from one bipartition class to the other. This gives a
height-two poset. Such a cycle is not permutation. Three vertices
spaced at least two steps apart cyclically form an asteroidal triple.
Each pair is joined by a path avoiding the closed neighborhood of
the third. In a permutation drawing, join each vertex across two
parallel lines at its two positions. The middle of three disjoint
segments separates the other two among segments avoiding it.
For a poset, dimension at most two is equivalent to its comparability
graph being permutation~\cite{PLE}. Indeed, two realizing orders
orient incomparable pairs oppositely. Conversely, orient the
incomparability graph transitively and combine each of its two
directions with the poset. A directed triangle in either tournament would have two
consecutive arcs of the same relation. Transitivity of that
relation would orient the third pair in the opposite direction
to the triangle. Hence both tournaments give linear orders,
and they realize the poset since every incomparable pair is
reversed between them. Comparability
graphs restrict by induced subgraphs.

For the positive bounds use the protected chordal algorithm of
Koana and Kumabe~\cite[Theorem~1]{kkchordal}. To protect a vertex
in permutation deletion, replace it by $k+1$ adjacent true twins
with the same outside neighbors. At least one survives. All copies
can be restored by placing them as a consecutive block in each
order, reversed between the two. Project back to original names
before testing the rules. Posets use their comparability graphs
with the same deletion bits. Apply Theorem~\ref{R:thm:branch}.
\end{proof}

\step{Beyond these examples}
The cycle proof works for any hereditary target containing every
disjoint union of paths, provided a forbidden induced cycle of
length at least $m$ can be constructed in time polynomial in $m$.
This includes forests, interval graphs and chordal bipartite graphs,
using even cycles of length at least six for the last class.
Complementing the entire input gives the corresponding complementary
targets. The reduction uses arbitrary rule scopes. It gives no
general conclusion for adjacency-only constraints or ordinary FPT
membership.

\section{The simplest long-demand application}

Consider a family $\mathcal D$ of pairwise disjoint positive
demands of unbounded length, together with a local formula
$\Phi$ on the same deletion bits. The demands need not be
disjoint from the scopes of $\Phi$.

\closingpiece{406pt}

\begin{corollary}[Disjoint demands]\label{R:cor:demands}
For passing languages the problem has a polynomial kernel
with no increase in $k$ and deterministic $\rateK$ search.
For every failing language the two implications in
Theorem~\ref{R:thm:barriers} apply.
\end{corollary}
\begin{proof}
An empty demand or more than $k$ demands implies infeasibility.
Handle $k=0$ directly. Apply Lemma~\ref{S:lem:positive} to the
bounded clauses of $\Phi$ and take one of its lists $A$. Protect
the rigid objects in $B\setminus A$. For each $D\in\mathcal D$
choose one representative $r_D\in D\setminus(A\cup B)$ if this
set is nonempty. Keep the ground
\[
      L=A\cup\{r_D:D\in\mathcal D,\ r_D\text{ exists}\},
                     \qquad |L|\le |A|+k .
\]
Set all other bits to zero and intersect each demand with $L$.

Fix a feasible $X$ and take the list $A$ witnessing
\eqref{R:eq:identity}. Any $D$ missed by $X\cap A$ has
a hit outside $A\cup B$, so its representative exists.
Adjoin just those representatives to $X\cap A$. These
demands are disjoint, so there are at most $|X\setminus A|$
additions. They are free in every occurrence. Conversely,
a satisfying assignment on $L$ extends by zeros.

At $j=1$ the single list gives a polynomial instance after
renumbering and deduplicating the bounded constraints. Zero
substitutions are allowed constants in the input language.
In linear mode use one OR circuit for each remaining demand.
The total length of those demands is linear since they are disjoint.
Fixed-width SAT and the counter of Section~\ref{A:sec:search}
give the subexponential time bound by Proposition~\ref{g:three}.
For failure the base problem itself realizes the disjoint
positive demands in Theorem~\ref{R:thm:barriers}.
\end{proof}
\clearpage
\unit{support}{Representative families and lists of candidates}
\section{From an exchange to a list of candidates}\label{lc:problem}

The path example in Section~\ref{first:exchange} had a single
list because the same vertex $b_i$ could replace $c_i$ at
every trace. We now allow the replacement to depend on the
trace. Our input to the list construction is an enumerable family of
small subsets, with bounds on the size of each level. No cut or ordering
structure is assumed here.

Let $U$ be a finite set of possible deletions. Suppose a witness
specifies a family $\mathcal X$ of subsets of $U$, of size at most $K$
each. By a witness here we mean data known only in the analysis.
For example, it can be the partition of a marked set induced by an
unknown minimum separator. The members of $\mathcal X$ can then be the
minimum separators compatible with that partition. A candidate list
$R\subseteq U$ is \emph{viable} if it contains a member of $\mathcal X$.
At a viable $R$ write
\[
     I(R)=\bigcap\{X\in\mathcal X:X\subseteq R\}.
\]
Deleting a single element of $R\setminus I(R)$ from the list preserves
viability. Deleting two such elements together need not do so. For
instance, if the only choices are $\{a\}$ and $\{b\}$, neither element
is necessary, yet one must be retained. This is the distinction between
the two parts of the next theorem.

Let a \emph{small-level description} at $R$ mean a downward-closed
family $\mathcal F_R\subseteq2^R$ with the following properties for fixed
$C\ge2$ and integer $d\ge1$. The description is computed without the
witness. For each $1\le j\le K$ one can enumerate the sets of size at
most $j$ in $\mathcal F_R$ in
$2^{O(j\log(2K/j))}N^{O(1)}$ time, and
\begin{equation}\label{lc:levels}
   |\{A\in\mathcal F_R:|A|\le j\}|
       \le (CK/j)^{(d+1)j}.
\end{equation}
In particular the right hand side has no factor depending on the
unparameterized input size. We assume $1\le K\le N^{O(1)}$ and
$|U|\le N^{O(1)}$. These conventions allow lists to be written
explicitly.

\begin{theorem}[Candidate lists]\label{lc:theorem}
The following assertions hold for all witnesses covered by the same
construction.
\begin{enumerate}
\item\label{lc:direct}
If $\mathcal F_U$ contains at least one member of each nonempty
$\mathcal X$, one can compute a single viable list of $O(K^{d+1})$
elements in polynomial time. At any fixed rate $\eta>0$, in
$O_\eta(2^{\eta K}N^c)$ time one can instead produce lists of
$O_\eta(K)$ elements each, so that each witness with nonempty
$\mathcal X$ has a viable list.
\item\label{lc:indirect}
Suppose that for every viable restriction $R$ we have
$I(R)\in\mathcal F_R$. The single polynomial-size list still exists
and can be computed in polynomial time. A randomized construction
gives the same bound on the time and individual lengths in the
second assertion of part~\ref{lc:direct}. For each fixed witness with
nonempty $\mathcal X$, some output list is viable with probability
at least $2/3$.
\end{enumerate}
The input exponent $c$ is independent of $\eta$. For exact
small-level descriptions the first part and both polynomial-time
constructions are deterministic. When descriptions can fail, their
failure probabilities must be included separately.
\end{theorem}

We prove the theorem because both the quantifier over witnesses and
the absence of an input-size factor in~\eqref{lc:levels} matter for
our applications. The direct case is a form of the container argument
of Koana, Kumabe and Nederlof~\cite[Lemma~3.1]{containers}.

\begin{lemma}[Covering a downward-closed family]\label{lc:containers}
Given the levels through $j$ of a family satisfying~\eqref{lc:levels},
we can cover all its members by at most $2^{O(j\log(2K/j))}$ lists
of size at most $AK(K/j)^d$, where $A$ depends only on $C,d$.
The time has the same bound up to a polynomial in $N$. At $j=1$
one list suffices.
\end{lemma}
\begin{proof}
At $j=1$ take the union of the retained singletons.
Otherwise put $D=\lceil 2(CK/j)^{d+1}\rceil$ and write
$\mathcal F$ for the given family. For every $P\in\mathcal F$
of size less than $j$ compute
\[
 \begin{aligned}
 \mathcal T(P)&=\{T\in\mathcal F:|T|=j,\ P\subseteq T\},\\
 L(P)&=P\cup\{v\notin P:
            D\,|\{T\in\mathcal T(P):v\in T\}|\ge|\mathcal T(P)|\}.
 \end{aligned}
\]
Set $L(P)=P$ when $\mathcal T(P)$ is empty. Output these lists.
Counting incidences outside $P$ gives
$|L(P)|\le |P|+(j-|P|)D=O_{C,d}(K(K/j)^d)$.

A member $S$ of size less than $j$ is covered at $P=S$. For a
larger member, start at the empty prefix. If $v\in S\setminus L(P)$, advance to
$P'=P\cup\{v\}$. Extending $P'$ to a $j$-subset of $S$ and
using downward closure gives
$1\le|\mathcal T(P')|<|\mathcal T(P)|/D$. Since the initial size is less than
$D^j$, this cannot happen $j$ times. Scanning all pairs of
enumerated sets gives the stated time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lc:theorem}]
For part~\ref{lc:direct} take $j=1$ or
$j=\lceil\delta K\rceil$ in Lemma~\ref{lc:containers}, choosing
$\delta>0$ small enough for the desired rate. For polynomial
preprocessing in part~\ref{lc:indirect}, discard one element
outside the union of the singletons and recompute. This preserves
viability for every witness still having a solution. There are at
most $|U|$ iterations.

\step{Randomized construction for part~\ref{lc:indirect}}
Fix $0<\rho<1/8$ and choose a constant
$B\ge\max\{2A,4,2/\rho\}$, to be specified below. At a node with
list $R$ of size $m>BK$, take
\[
          j=\left\lceil K(2AK/m)^{1/d}\right\rceil .
\]
Each list supplied by the lemma has size at most $m/2$. For every
such list $L$ make one child. Remove $\lfloor\rho m\rfloor$ elements
of $R\setminus L$ uniformly without replacement and recurse on
the remaining elements of $R$. Output the list at every leaf.

\step{Success probability for a fixed witness}
At a viable node follow a designated list $L$ containing $I(R)$.
There is no need to recognize that list in the algorithm. Compare
the actual draws with an ideal experiment in which only currently
avoidable elements outside $L$ can be removed. Each ideal step
preserves viability. Let $u=|R\setminus L|$, $a=\lfloor\rho m\rfloor$,
and let $q$ count the elements outside $L$ that become unavoidable
during this round. Unavoidability persists under viable restriction.
Let $q_i$ be the number of unavoidable elements outside $L$
after $i$ successful draws. Then $q_0=0$ and $q_i\le q\le K$,
so $u-i-q_i>0$ throughout. The two experiments select a
particular admissible next element with respective probabilities
$1/(u-i)$ and $1/(u-i-q_i)$. For an ideal ordered transcript
the ratio of its actual probability to its ideal probability is
$\prod_{i=0}^{a-1}(1-q_i/(u-i))$, at least
\[
     \prod_{i=0}^{a-1}\left(1-\frac q{u-i}\right)
        =\prod_{i=0}^{q-1}\left(1-\frac a{u-i}\right)
        \ge (1-4\rho)^q .
\]
Here $u\ge m/2$ and $q\le K\le m/4$. An element charged in this
round stays unavoidable along the ideal path. Every later designated
list contains it. The sum of all charges is therefore at most $K$.
Summing over ideal transcripts proves success probability at least
$(1-4\rho)^K$ for one tree.

\step{Time and amplification}
Each round reduces $m$ by a fraction at least $\rho/2$.
For $x=m/K$ the logarithm of the branching bound is
$O(Kx^{-1/d}\log(2x))$ whenever $j>1$, and is zero at $j=1$.
There are $O(1/\rho)$ rounds in each range
$[2^iB,2^{i+1}B)$ of $x$. Summing over the ranges bounds the
logarithm of the number of leaves by
\[
              O\!\left(KB^{-1/d}\log(2B)/\rho\right).
\]
The maximum cost at a node has the same exponent up to a change of
constant and a polynomial factor. The depth is polynomial.
For success probability at least $5/6$ before truncating
the draws it suffices to take
$\lceil (1-4\rho)^{-K}\ln 6\rceil=2^{O(\rho K)}$ independent
trees, by $(1-p)^h\le e^{-hp}$. First choose $\rho$ small and then
$B$ large. Uniform draws can be truncated with a separate small
failure allowance by using a logarithmic number of extra random
bits per draw, measured in the bound on the total number of draws.
For example, with at most $H$ draws for $H\ge1$, rejection sampling with
$\lceil\log(6H)\rceil$ trials per draw fails with probability
at most $1/6$ in all. A trial uses the least number of bits whose
range covers the current choices, so acceptance is at least
$1/2$. The success probability remains at least $2/3$.
\end{proof}

We next construct the required levels from low-degree polynomials.
The construction explains why a witness that describes which vertices
are unavoidable can be useful even when we cannot compute the witness.
\section{A list for each small support}\label{S:sec:support}
With Theorem~\ref{R:thm:branch} we could afford to choose a single
object whenever a demand was missed. For smaller exponents we need
the freedom to postpone the choice. A list will mean a subset of
the original ground. Different witnesses can use different lists.

\begin{lemma}[Sparse polynomial supports]\label{S:lem:basis}
Let $C\ge1$ and $d\ge1$ be fixed. For $K\ge1$, let
$(p_v)_{v\in U}$ be explicit rational polynomials of degree at
most $d$ in at most $CK$ common variables. For $1\le j\le K$
one can deterministically produce lists of size $O(K(K/j)^d)$
in time $2^{O(j\log(2K/j))}\poly(N+K)$, where $N$ measures the
explicit input. For \emph{every} real evaluation with at most
$CK$ nonzero polynomials, some list contains its entire support.
\end{lemma}
\begin{proof}
\step{Rows and their ordering}
Put $B=\lceil CK\rceil$. Assign distinct integers
$t_v\in\{1,\ldots,|U|\}$ and write
$w_v=(1,t_v,\ldots,t_v^{B-1})^{\mathsf T}$.
Any at most $B$ columns are linearly independent, by the
Vandermonde determinant. For each $i$-set $A$, $i\le B$, take the
row vector
\[
   r_A=\left(\bigwedge_{v\in A}w_v\right)\otimes
         \left(\prod_{v\in A}p_v\right).
\]
In coordinates the first factor lists the order-$i$ minors of
the matrix with columns $w_v$, $v\in A$, in fixed order. The
second lists the coefficients of the product in the monomial
basis through degree $di$. Thus the tensor product is an explicit
rational row. The algorithm never evaluates at the unknown setting. At each level retain a greedy linear basis in increasing
order of a unique additive key, such as the sum of distinct binary
powers assigned to the elements. Include the empty set.

\step{Closure and coverage}
Suppose $A$ is discarded and $v\notin A$. Apply the linear map
\[
              u\otimes f\longmapsto (u\wedge w_v)\otimes(fp_v)
\]
to the dependence expressing $r_A$ in terms of earlier rows.
A term already containing $v$ vanishes. Each other row $r_T$
becomes $\pm r_{T\cup\{v\}}$, still earlier than
$r_{A\cup\{v\}}$ by additivity of the key. Thus no extension
of $A$ is retained. The retained family $\F$ is downward closed.

Conversely, let $S=\{v:p_v(x)\ne0\}$ for a setting $x$ with
$|S|\le B$. Evaluation at $x$ in the polynomial factor
annihilates every row of size $|S|$ other than $r_S$, since
every other such set uses an element outside $S$. The wedge for
$S$ is nonzero, so $r_S$ cannot depend on earlier rows. It is
retained even when the algorithm only generates the lower levels
of this conceptual family.

\step{Constructing the required levels}
Let $\F_i$ consist of the retained sets of size $i$.
For $1\le i\le K$ and a constant $A_0$ depending only on $C,d$,
\[
  |\F_i|\le \binom Bi\binom{B+di}{di}
               \le (A_0 K/i)^{(d+1)i}.
\]
Generate a level by extending only retained sets of the preceding
level. The dependence argument shows that all omitted rows would
be redundant. There are at most $|U|\,|\F_{i-1}|$ candidates at level $i$.
The sum of the dimension bounds through $j$ is at most
$2^{O(j\log(2K/j))}$, by increasing $A_0$ so that the displayed
bound is increasing for $i\le K$. This also bounds the work up
to polynomial factors in the explicit input length and $K$.
Clear denominators per input polynomial and use exact elimination.
Products and minors have bit length polynomial in the dimensions
and input coefficient lengths by the determinant bound.

The retained family therefore satisfies the hypotheses of
Lemma~\ref{lc:containers}, including the bound on all levels through
$j$ after enlarging the constant. Applying that lemma gives
\begin{equation}\label{S:eq:container}
         O_{C,d}(K(K/j)^d)\text{ elements per list in time }
              2^{O_{C,d}(j\log(2K/j))}\poly(N+K).
\end{equation}
The construction uses neither the unknown evaluation nor its support.
\end{proof}

\section{Small positive clauses at two scales}\label{S:sec:positive}
\begin{lemma}[Bounded positive clauses]\label{S:lem:positive}
Let $\longcl$ be an explicit family of sets of size at most a
fixed $b\ge1$ on an arbitrary ground. For $1\le j\le K$ we can
generate lists of size $O_b(K(K/j)^{b-1})$ in total time
$2^{O_b(j\log(2K/j))}\poly(N+K)$. For every hitting set $Y$
of size at most $K$ some list $A$ has $Y\cap A$ still hitting
$\longcl$. In particular this list retains every sole hit of
a clause by $Y$.
\end{lemma}
\begin{proof}
If there is an empty clause, return no lists. For $b=1$ collect
the forced elements in one list, returning no lists if they
exceed the budget. 
\step{Construction}
For $b\ge2$ let the $m$ elements
have names $t_v$ in $\{1,\ldots,m\}$, all distinct. Number the demands
from zero, and set $M=2+(m+1)^{K(b-1)}$. Take a univariate polynomial
$Q$ of degree at most $K$ with formal coefficients. For every $v$ form
\[
 p_v=\sum_{D\in\longcl:\ v\in D}M^{\mathrm{index}(D)}
                          \prod_{u\in D-\{v\}} Q(t_u).
\]
The degree in the $K+1$ coefficients is at most $b-1$. The powers
of $M$ allow signed products without cancellation and use only
polynomially many bits in $N+K$.

\step{Why the support is small}
Choose any inclusion-minimal hitting set $S\subseteq Y$ and evaluate
at $Q(z)=\prod_{u\in S}(z-t_u)$. For $v\notin S$ every incident
demand is hit by another object, so $p_v=0$. For $v\in S$ some demand
has sole hit $v$ in $S$, hence a nonzero product. Each product is
an integer of magnitude less than $M$. Divide the sum by the smallest
power of $M$ with nonzero coefficient and reduce modulo $M$. The
result is nonzero. Thus the support is precisely $S$.
Apply Lemma~\ref{S:lem:basis}. Any object that was a sole hit in $Y$
belongs to every hitting subset of $Y$.
\end{proof}

\step{Polynomial preprocessing}
At $j=1$ the construction needs only the empty prefix and the set
of retained singletons. There are $O_b(K^b)$ such singletons, so
we may take their union as a single list. This set even contains
\emph{every} inclusion-minimal hitting set of size at most $K$.

\step{Fast search}
With $j=\lceil\delta K\rceil$ and $0<\delta\le1$ fixed, the size
is $O_{b,\delta}(K)$. The coefficient of $K$ in the logarithm of
the running time tends to zero with $\delta$. This is a family of
lists, each of linear size. A single polynomial-time list of linear
size would be a stronger conclusion.

\step{What still needs proving}
For a Boolean rule the retained hits justify
\eqref{R:eq:identity}. For clauses describing an auxiliary choice,
one must prove separately that restoring the other deletions keeps
the required choices valid. For example, in
Corollary~\ref{s:cor:lists} restoring an early record can change
the winner even though the old winner remains available.

\subsection{A sparse graph of possible edges}\label{S:sec:edges}

The same clause construction serves three order tests below.
The graph we want to inspect depends on unknown purchases.
We can afford a few choices of a public graph in which to
look for its edges.

\begin{lemma}[A graph specified by local conditions]\label{S:edges}
Let $s\ge1$, $L=\lceil\log(s+16)\rceil$, and $c$ be a fixed
positive integer. On at most $sL^c$ vertices give a list of
pairs $(uv,T)$, with $|T|$ bounded by a constant. For a set of
tokens $U$ put
\[
      E_U=\{uv:\text{some }(uv,T)\text{ has }U\cap T=\emptyset\}.
\]
In deterministic time
$2^{O(s\log L/L^2+L^{O(1)})}\poly(N)$ one can list graphs $W$
of maximum degree $L^{O(1)}$. For every $U$ with $|U|\le sL^c$
and $\Delta(E_U)\le L^c$, some $W$ contains every edge of
$E_U$. The list and its degree bound are independent of $U$.
\end{lemma}
\begin{proof}
Give each potential edge one new token $p_{uv}$. Use
Lemma~\ref{S:lem:positive} on
\[
       T\cup\{p_{uv}\}\quad\text{for every pair }(uv,T),
       \qquad K=2sL^{2c},\qquad
       j=\max\{1,\lfloor s/L^2\rfloor\}.
\]
The set $U\cup\{p_{uv}:uv\in E_U\}$ is a hitter through $K$.
Each of its edge tokens is the sole hit of some clause.
Thus the graph of offered tokens contains $E_U$ on a covering
choice. There are at most $sL^a$ offered edges for a fixed
$a$ after increasing constants. The exponent for obtaining
the list is $O(j\log(2K/j))$.

At every vertex of offered degree greater than $L^{a+c+4}$
guess at most $L^c$ actual neighbors and discard the other
incident edges. At most $2s/L^{c+4}$ vertices need this
operation, costing $O(s/L^3)$ bits in total. The correct
guesses preserve $E_U$, giving the claimed graphs.
\end{proof}

A test using $W$ may forbid all $T$ with $uv\notin E(W)$
from being disjoint from $U$. This enforces containment
by the same bounded tests even on a wrong guess. An edge of
$W$ alone is never evidence for an edge of $E_U$.

\begin{corollary}[Representing the component partition]\label{S:partition}
Suppose in addition that each component of $E_U$ has at most
$B\le L^c$ vertices. On a covering graph $W$, assign a color
from $1,\ldots,1+B\Delta(W)$ to each vertex. Some assignment
makes
\[
    J=\{uv\in E(W):\operatorname{col}(u)=\operatorname{col}(v)\}
\]
have exactly the components of $E_U$. One can further restrict
$J$ to pairs passing any given test that retains all of $E_U$.
\end{corollary}
\begin{proof}
Contract the actual components in $W$, ignoring loops and
multiplicities. The degree is at most $B\Delta(W)$, so color
greedily and give each contracted component its color.
Every actual edge is present inside a color and no edge of
$W$ between distinct components has matching colors. Any
allowed further restriction preserves both properties.
\end{proof}

For a tuple of fields, include a token $[x\ne a]$ in $U$
for each value $a$ different from the chosen value of $x$.
Thus any bounded conjunction of field equalities and survival
conditions has exactly the form $U\cap T=\emptyset$, after
including purchases in $U$. A disjunction uses several pairs
for the same edge. The cap charges the different false
equalities and purchases, regardless of how often they are
used.

Section~\ref{chap:chordal} uses Lemma~\ref{S:lem:positive} for bounded-width clauses
on records and permissions with a different choice of $j$. The
argument for growing width is separate.
\section{When the number of clauses also matters}\label{s:sec:positive}
The support lemma bounds the number of distinct names in a list.
Sometimes each remaining clause has to be represented by an entire
gadget. The relevant bound is then the number of clauses. The
following calculation applies at fixed width in the search
transfers, online during discovery of orientations, and at
growing width in the quantitative chordal proof. The proof uses the maximum frequency in the
current family. A threshold on the frequencies we hope to obtain
at the end would not justify pruning a branch now.

\begin{lemma}[Budgeted positive sparsification]\label{s:lem:positive}

Let $\mathcal D$ be a family of positive clauses of width at most
$r\ge1$, let $K\ge1$ be the budget and let $\alpha\ge2$ be an
integer. We can enumerate families $\mathcal D'$ such that
\begin{enumerate}
\item every hitter of $\mathcal D$ of size at most $K$ hits at
least one output family,
\item for each output family and each $D\in\mathcal D$, some
$D'\in\mathcal D'$ satisfies $D'\subseteq D$, and
\item each output family has at most $K(4r\alpha)^{O(r)}$
clauses and as many distinct names up to the same bound.
\end{enumerate}
The total running time is
$2^{O(r+r^2 K\log(2r\alpha)/\alpha)}$ times a polynomial in
the explicit input length and the bit lengths of $K,\alpha$.
\end{lemma}

\begin{proof}
Remove duplicates and all clauses properly containing another
clause. Repeat this operation after every insertion and reject
an empty clause. Width one is immediate. For $r\ge2$ put
\[
             B_0=4r\alpha,\qquad
             \theta_j=\alpha B_0^{j-1}\quad (j\ge1).
\]

\step{Branching rule}
Let $\mathcal D_i$ be the current $i$-sets, and let
$\Delta_i$ be the maximum number of them containing one name,
or zero if there are none. Prune if $|\mathcal D_i|>K\Delta_i$
for some $i$. Each purchase hits at most $\Delta_i$ of these
clauses. Otherwise find the lexicographically least $(i,j)$,
$1\le j<i$, for which $\theta_j$ distinct members of $\mathcal D_i$
contain a common set $H$ of size $i-j$. Write them as
$H\cup P_1,\ldots,H\cup P_{\theta_j}$. The $P_\ell$ are
distinct $j$-sets and need not be disjoint.

Make two children. In the first add the single clause $H$.
In the second add all the clauses $P_\ell$. Indeed, for every $X$,
\[
  \bigwedge_\ell \bigl(X\cap(H\cup P_\ell)\ne\varnothing\bigr)
  \quad\Longleftrightarrow\quad
  (X\cap H\ne\varnothing)\ \lor\
  \bigwedge_\ell (X\cap P_\ell\ne\varnothing).
\]
Every newly inserted clause is a proper subset of an old one
and is fresh, since the old family is an antichain. All other
old clauses remain or contain a new one. This proves the two
coverage assertions inductively. If there is no such pair,
output the family. It contains at most $K$ singleton clauses
and fewer than $K\theta_{i-1}$ clauses of size $i\ge2$,
since $\Delta_i<\theta_{i-1}$. This proves the leaf bound.

\step{Cumulative insertions}
For $1\le h<i$, a fixed $h$-set occurs in at most
$2\theta_{i-h}$ currently live \emph{inserted} $i$-sets.
To see this, consider a step inserting $i$-sets from a larger
size $s$. Just before the step the full degree of the $h$-set
at size $i$ is below $\theta_{i-h}$ by priority of the smaller
size. Inserting one heart adds at most one. If we insert
$i$-element petals, fewer than $\theta_{i-h}$ of them contain
the $h$-set. Otherwise adjoining the $h$-set to the parent
heart would have permitted $(s,i-h)$ before $(s,i)$.
Between insertions degrees can only decrease.

Let $A_i$ count all inserted $i$-sets on a path through
nonpruned nodes. After the first insertion at size $i$ the
preceding argument also bounds the full singleton degree by
$2\theta_{i-1}$. Hence at most $2K\theta_{i-1}$ such clauses
are still live. Charge each removed one to a new proper subset
that subsumes it. The degree bound for inserted sets gives
\[
 \begin{aligned}
 A_1&\le K,\\
 A_i&\le 2K\theta_{i-1}+
             \sum_{h=1}^{i-1}2\theta_{i-h}A_h\\
    &\le (2+4(i-1))\alpha K B_0^{i-2}
      \le 2K B_0^{i-1}\qquad (2\le i<r).
 \end{aligned}
\]
The second inequality is induction on $i$.

\step{Counting paths}
A step inserting petals of size $j$ adds $\theta_j$ fresh
clauses, so the number of these steps over all sizes is at most
$\sum_{j<r} A_j/\theta_j\le 2rK/\alpha$. The path length is
at most $\sum_{j<r}A_j=O(KB_0^{r-2})$. Let $L$ be an integer upper bound of this order and let
$q=\lfloor 2rK/\alpha\rfloor$, increasing $L$ if necessary so
that $L\ge q$. Consider the tree restricted to nonpruned nodes.
Its leaf words are prefix free. Padding each to length $L$
with heart steps gives distinct words. Thus it has at most
\[
 \sum_{h=0}^q\binom Lh
     \ \le\ (eL/q)^q
     \ =\ 2^{O(r^2 K\log(2r\alpha)/\alpha)}
\]
leaves for $q\ge1$ and at most one for $q=0$.

Every inserted clause is a subset of an original one and
can never be inserted twice along a path, since if it is
removed some proper subset of it remains enforced. Thus depth
is also at most $2^r|\mathcal D|$. Charging each node to a
descendant leaf and allowing two pruned children per node
now bounds the work. Enumerating subsets of the current
clauses to locate the next branch costs only $2^{O(r)}$
times a polynomial per node.

\end{proof}

\begin{corollary}[Disjoint sparse cases]\label{sr:positive}
For fixed width $r$, the outputs of
Lemma~\ref{s:lem:positive} can be given extra
pins forbidding purchases so that each original
hitter through $K$ passes \emph{exactly one} case.
Each case has at most $2r^2K/\alpha$ such pins
and every token occurs in at most
\[
                   \Delta=1+\sum_{j=1}^{r-1}\theta_j
\]
remaining clauses. The literal subset property
in that lemma still holds, independently of
the pins. For $\alpha>2rK$ there is at most
one case and it has polynomial size in $K$.
\end{corollary}
\begin{proof}
Use deterministic tie rules. In the petal child
forbid every member of the common core. The other
child requires a hit on it. Every hitter therefore
has just one continuation. Keep the pins separate,
so the antichain operations are unchanged. The
bound on petal steps gives the pin count, and
the stopping criterion on singleton cores gives
the degree bound. If $\alpha>2rK$, run the procedure
with threshold $2rK+1$ instead. No surviving path takes
a petal step, so there are no pins. The degree bound
only improves, and the leaf size is polynomial in $K$.
Cap $K$ first at the number of names, handling an empty
ground set directly. The work at this threshold is then
polynomial for fixed $r$.
\end{proof}

For a positive hit conditional on a bounded Boolean
pattern, as in~\eqref{sr:conditional}, a field can
be encoded by two tokens, of which exactly its
true value is selected. Include in the clause
the token disagreeing with each bit of the
pattern. Take $K$ to be the physical budget
plus the number of such fields. When a field
reports a physical purchase use equality with
the actual bit. The extra tokens are only a
way to run the reduction. They are determined
by the word and are never paid for in the
physical budget. With $K=O(t)$ and a fixed
width, choosing $\alpha$ sufficiently large
and fixed gives arbitrary fixed rate in $t$,
linear total size and constant degree. The time
exponent on the original input can be taken
independent of the width, by the subset
enumeration at the end of the preceding proof.

\begin{corollary}[Adaptive insertions]\label{s:online}
Start empty. Each time the family is stable, one may insert any
clause of size at most $r$ that contains no live clause. Resume
the branching rule of Lemma~\ref{s:lem:positive}, with the same
budget and thresholds. On each nonpruned history, counting
external insertions as well as those by the rule, we have
\[
       A_i\le 2K B_0^{i-1}\quad(1\le i\le r),\qquad
       \#\{\text{petal steps}\}\le 2rK/\alpha .
\]
\end{corollary}
\begin{proof}
Immediately before an external insertion at size $i$ every
$h$-set, $1\le h<i$, occurs fewer than $\theta_{i-h}$ times
in that class. The insertion raises this by at most one.
All clauses now count as inserted, including those of size
$r$. The same live degree bound and charge to the subsuming
clause give the recurrence in the proof of
Lemma~\ref{s:lem:positive} through $i=r$. Sum
$A_j/\theta_j$ over $j<r$ to bound the petal steps. The
history need not have been specified in advance.
\end{proof}

Two cautions are useful. The high-degree center of a star can
hit many two-element clauses. Bounding the number of clauses by a
future degree threshold \emph{before} reaching that threshold can
therefore reject a feasible instance. And a bound on the number
of variables alone allows quadratically many different pairs.

\step{Polynomial mode without branching}
For fixed width $r$ the single list $A$ in
Lemma~\ref{S:lem:positive} at $j=1$ suffices. Replace every clause
$D$ by $D\cap A$, rejecting an empty result. A hitting set of
size at most $K$ in the original system still hits each new clause
since it retains a hitting subset in $A$. The reverse implication
holds without a budget restriction. After removing duplicates,
there are at most $\sum_{i=1}^r\binom{|A|}{i}$ clauses. This
observes the original identities and does not delete any vertex
from an underlying graph.
\section{The first surviving record}\label{s:sec:first}
The wedge used for sparse supports has a second use. A list may
have many active records and yet only its \emph{first} active record
is relevant. If we make the copies of the same list parallel in a
linear representation, the order used to select a basis resolves
that choice.

\begin{lemma}[Simultaneous first records]\label{s:lem:first}
There are $m$ ordered lists of records. At a real setting of at most
$Ct$ parameters, a record is active precisely when its public rational
polynomial is nonzero. Assume $m\le Ct$ and fixed degree at most $d$,
and append a last record of constant value one to every list.
For every $1\le j\le t$ we can deterministically offer sets
of record occurrences with the bounds
\begin{equation}\label{s:eq:first}
       \text{size } O_{C,d}\bigl(t(t/j)^d\bigr),\qquad
       \text{time }2^{O_{C,d}(j\log(2t/j))}\poly(N+t).
\end{equation}
For every setting some offer contains the first active
occurrence of \emph{every} list. In particular we have linear
lists at every fixed rate in $t$, with a uniform input exponent.
\end{lemma}
\begin{proof}
When $d=0$ evaluate the constant tests and return the first
active records, so assume $d\ge1$. Use the rows of
Lemma~\ref{S:lem:basis}, replacing the Vandermonde
column of each occurrence in list $i$ by the $i$th unit vector.
Use a unique additive key increasing strictly within each list.
Powers of two, assigned after concatenating the lists, suffice.
The same wedge argument makes the retained family downward closed.
At a fixed setting, let $F$ contain the first active occurrence
from each list. Its row evaluates to a nonzero vector. Any other
$m$-set of smaller key either repeats a list, so its wedge is zero,
or uses an earlier occurrence in some list, so its product vanishes.
Thus $F$ is retained. This reasoning does not require that every
other active set have zero evaluation.

At level $i\le t$ the dimension is bounded by
\[
       \binom mi\binom{\lceil Ct\rceil+di}{di}
                \le (A t/i)^{(d+1)i}
\]
for a constant $A$ depending only on $C,d$, taking $d\ge1$.
The generation and bit bounds of Lemma~\ref{S:lem:basis}
therefore apply with $t$ in place of $K$. For $j\le m$ use
Lemma~\ref{lc:containers}. When $m<j$ there are no retained
sets of size greater than $m$, since a repeated list makes
the wedge zero. Return the retained sets through level $m$
themselves, or their singleton union at $j=1$. This also
covers $m=0$ with the empty offer. For linear size set
$j=\lceil\delta t\rceil$ and take $\delta>0$ sufficiently
small for the desired rate.
\end{proof}

\subsection{A first record in each of many possible lists}
\label{sr:first}

We need a version in which the total number of lists
is unbounded in the parameter. What is small is the
number of lists with at least one active record.
We will also keep track of uniqueness, since in
Section~\ref{si:slots} two descriptions of one
purchase would give an incorrect count.

\begin{lemma}[Disjoint descriptions of the first records]\label{sr:winners}
In Lemma~\ref{s:lem:first} omit the last default,
allow arbitrarily many explicit lists, and require
coverage when at most $K$ lists have an active record.
Take $t\ge K+1$ bounding also the number of controls.
At every fixed rate in $t$ we can give pairs of sets
of occurrences
\[
                        A\subseteq B,\qquad
                         |B|=O_\epsilon(t).
\]
For the set $Y$ of first active occurrences, exactly
one pair satisfies $A\subseteq Y\subseteq B$ on every
setting to be covered. For any $Y$ at most one such
pair can work. A single pair with $A=\emptyset$ and
polynomial-size $B$ suffices in polynomial time.
\end{lemma}
\begin{proof}
For $K=0$ take two empty sets. Otherwise give each
list a different integer and use its Vandermonde
column of height $K$ in place of the unit column in
Lemma~\ref{s:lem:first}. For a setting with at most
$K$ active lists, the wedge for $Y$ is nonzero.
Any other set of the same size with nonzero
specialization uses distinct active lists and
therefore exactly the same lists. Its additive
key is strictly larger. Hence $Y$ is retained.
The proof of Lemma~\ref{s:lem:first} gives the
same downward closure and bounds~\eqref{lc:levels}
through level $j\le t$ for this construction, with
levels above $K$ empty.

Here is a disjoint version of the scan in
Lemma~\ref{lc:containers}. Take $\mathcal F$ to be
the retained sets of size at most $j$, including
the empty set. Put $M=|\mathcal F|$ and
$D=\lfloor M^{1/j}\rfloor+1$. For $j=1$ use
the singleton union directly. Otherwise start
with all candidates and no queries. While their
union contains more than $jD$ unqueried elements,
ask whether a least frequent such element belongs
to $Y$, using fixed ties. Branch on both answers
and keep only candidates consistent with the answers
so far. Discard an empty family. Each positive answer
keeps less than a $1/D$ fraction of the candidates
by counting incidences. Thus there are fewer than
$j$ positive answers. At a leaf use the positive
answers as $A$ and the union of its candidates as
$B$. A negative answer excludes the queried element
from $B$.

On the true path, every subset of $Y$ through size
$j$ containing the positive answers is still a
candidate. In particular a further positive answer
is possible whenever needed, and every unqueried
member of $Y$ is still in the union. This proves
coverage. The first point of divergence between
two leaves requires a member of one lower set
that is absent from the other upper set. Thus
the intervals are disjoint even on sets not
covered by the guarantee.

The leaves partition the candidates, and the
scan costs polynomial time in $M$ and the input
length. We have $|B|\le j(1+D)$. Use
\eqref{lc:levels} and take $j=\lceil\delta t\rceil$
for sufficiently small fixed $\delta$. This
proves the rate and size bounds.
\end{proof}

\paragraph{Checking the chosen interval.}
Suppose a record is active when a bounded pattern
on earlier Boolean fields holds and a bounded set
of physical names survives. With at most $k\le t$
purchases, test activation by the literal product
times the product of evaluations of~\eqref{pts:roots}.
Here the roots are the purchased names. We will
keep a visible bit for each offered winner. Require
every member of $A$ to win and at most one winner
per list. Require its pattern and the survival of
its names. If a winner is indicated, require every
earlier entry inactive. If none is indicated, require
every entry inactive. This last requirement also
applies to lists having no occurrence in $B$.

Each inactivity requirement is of the form
\begin{equation}\label{sr:conditional}
       [\text{a specified bounded Boolean pattern}]
                        \quad\Longrightarrow\quad
                        X\cap E\ne\emptyset ,
\end{equation}
with $E$ a bounded set of original names. When
$E=\emptyset$ it forbids the pattern. Use forced
prefix OR gates for each nonempty offered list to
check uniqueness and compute absence. There are
$O(|B|)$ gates and indicators. These tests force
the exact set of winners at every accepted word.
In particular only one extension of a word can
pass, and all words with the claimed bound on
active lists are covered.

\begin{corollary}[Ordered alternatives with conflicts]\label{s:cor:lists}
A record has at most $d$ blocking resources, for fixed $d$.
Disabling any blocker makes the record unavailable. There are
$m$ lists with a permanent last option and a list of forbidden
pairs of winners. Finding at most $k$ resources to disable
so that the first available records violate no forbidden pair
takes deterministic $2^{o(k+m)}N^{O(1)}$ time.
\end{corollary}
\begin{proof}
As in Lemma~\ref{S:lem:positive}, let $Q$ have degree at most $k$
and use the disabled resource names as its roots. A record with
blocker set $D$ uses $\prod_{x\in D}Q(t_x)$. Its polynomial
has degree at most $d$ in the coefficients. By
Lemma~\ref{s:lem:first} at $t=k+m+1$ we obtain a set $A$ of
possible winners covering a valid assignment on some branch.

\step{Which earlier records must stay blocked?}
Give each listed record $a$ a Boolean winner bit $w_a$. Write
$D_a$ for its blockers, $z_x$ for disabling resource $x$, and
$b\prec a$ for a record preceding $a$ in the same list.
In addition to one winner per list and the forbidden pairs,
the required clauses are
\[
  w_a\ \Longrightarrow\
  \left(\bigwedge_{x\in D_a}\neg z_x\right)
    \land \left(\bigwedge_{b\prec a}\ \bigvee_{x\in D_b} z_x\right).
\]
An empty disjunction is false.
For each earlier record in the \emph{full} list with blocker set
$D$, the choice of $a$ implies a hit on $D$. Express this as
the positive clause $D\cup\{\bar w_a\}$, temporarily regarding
$\bar w_a$ as a new name. There are at most $k+|A|$ true names
on the witnessing setting. Apply Lemma~\ref{S:lem:positive}
at this allowance. Keep every winner bit and only the offered
resource names. Restore all other resources and interpret
$\bar w_a$ as the negative literal. The retained hits still
block all earlier records. A chosen winner stays available
since restoring resources cannot block it.

\step{Verification}
Conversely, set each unlisted resource bit to zero and check
the displayed implications on every listed winner. These tests
enforce the original first-choice convention even if almost all
earlier records were left off the list. A linear chain of binary
OR gates per list, pairwise exclusions and a binary budget counter
use $O_\epsilon(k+m+1)$ variables in total. All remaining clauses
have bounded width. Allocate rates in sequence and apply the
decision and recovery argument of Section~\ref{A:sec:search}.
\end{proof}

\closingpiece{185pt}
\subsection{Reading the right rows after a replacement}
Here is why the second application of the support lemma is
needed. An entry $a[x]$ is available when $x$ has not been
disabled, and a dash denotes a permanent option.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lccc@{}}
\toprule
List & First & Second & Last\\
\midrule
One & $a[x]$ & $\mathbf{b}[y]$ & $c[-]$\\
Two & $d[z]$ & $e[x]$ & $\mathbf{f}[-]$\\
\bottomrule
\end{tabular}
\end{center}
Suppose the forbidden pairs permit only $(b,f)$. Disabling
$\{x,z\}$ works. The two winning entries mention just $y$.
Even if a candidate set already contains the identities of both
winners, retaining only resources mentioned by the winners would
undo both decisions. With the two winner bits fixed, the positive
rows for earlier records reduce to
\[
                       x,\qquad z,\qquad x .
\]
Thus both purchases are sole hits and both are kept, although
neither one is mentioned by a winning entry. If the winner
bits are still unknown, the additional negative-winner names
in the proof impose precisely these requirements when needed.

\step{Plurality}
For $v$ voters with strict rankings, keep a candidate $p$ protected
and allow deletion of at most $k$ others. A voter reads one list
whose record is blocked by deletion of that candidate. The protected
candidate makes the permanent sentinel unnecessary. Guess the score
of $p$ from $0$ to $v$. Count each candidate's winning records,
requiring its score to be at most that of $p$, or strictly smaller
for every rival in the unique-winner version. Each winner indicator
enters just one sum. A threshold larger than the number of entries
in a sum is automatic. Hence even the comparisons cost only linearly
many gates in the total number of listed records. For $v>0$ a
winning $p$ must have positive score, so absent or deleted rivals of
score zero need no test. For $v=0$ handle ties directly, requiring
deletion of all rivals for uniqueness. The resulting bound is
$2^{o(k+v)}N^{O(1)}$. The number of voters is part of this scale.

\section{Restricting a family of active requests}\label{filt:method}

The support construction bounds the \emph{number} of active
items. Sometimes the active items are numerous but have
bounded rank, or the paths they request have a small common
hitting set. We give one selection lemma for these two uses.
At a trial family $I$, the algorithm may either accept it
or produce a distribution on it. To reject $I$, this distribution
must give little weight to the active part of \emph{every}
assignment still under consideration. The construction will
reduce $I$ without having to recognize the active items.

\paragraph{A weighted subspace calculation.}
We use the following consequence of the maximum shrunk subspace
algorithm of Ivanyos, Qiao and Subrahmanyam~\cite[Theorem~1.5]{IQS}.
For linear maps $M_i$ on a common domain $E$ over a sufficiently
large finite field and nonnegative integer weights $L,w_i$, we
can find a subspace $D\subseteq E$ maximizing
\begin{equation}\label{pts:defect}
                  L\dim D-\sum_i w_i\dim M_iD
\end{equation}
in time polynomial in the expanded dimensions and field bit length.
To see this, use $L$ copies of $E$ as domain and $w_i$ copies of
the codomain of $M_i$ as range. The matrix space has a generator
placing $M_i$ in each individual compatible block and zero elsewhere.
For an input subspace, let $D$ be the span of its projections to
the $L$ factors. The span of its images is the direct sum of the
corresponding copies of $M_iD$. Replacing the subspace by $D^{\oplus L}$
can only improve the defect. Pad the matrix space to a square one
with zero rows or columns. Extra zero input columns contribute a
constant to the maximum. Compute a maximum shrunk subspace and
project away the added coordinates. This proves the assertion.

For example, if $M_iD$ is zero on most of the weight, the
space $D$ can have positive objective even when the full
domain does not. We will choose the integer weights so that
every maximizing space contains the evaluation vectors that
matter to us.

\begin{lemma}[Filtering a packing]\label{ori:filter}
Let $m=O(t)$ and let polynomially many items have activations given by
nonvanishing of bounded-degree polynomials in $m$ common
rational parameters. Assume polynomial bit bounds for the
witnesses and the input coefficients. Suppose that for every
sufficiently large fixed $H$ the following algorithm is
available, with a common polynomial input exponent. On a set
$I$ of items it either accepts $I$ or returns nonnegative
rational weights $(\alpha_i)_{i\in I}$ with
\[
  \sum_{i\in I}\alpha_i=1,\qquad
  \sum_{\substack{i\in I\\f_i(x)\ne0}}\alpha_i\le 1/H
                \quad\text{for every intended assignment }x .
\]
Here $f_i$ is the activation polynomial of item $i$. Then at every fixed rate in $t$ we can offer
accepted sets of items in deterministic $O_\epsilon(2^{\epsilon t}N^c)$ time. For every intended
assignment, some offered set includes all its active items.
If the assignments are Boolean with bounded products of
literals as guards, a branch can forbid activation of every
omitted item by bounded-width clauses.
\end{lemma}

\begin{proof}
Fix a sufficiently small $\delta>0$, and use the following
dimension and threshold parameters.
Let $d\ge1$ bound the activation degree. Put
\[
       j=\max\{1,\lfloor\delta t\rfloor\},\qquad
                         D_0=\binom{m+dj}{dj}.
\]
For fixed $\delta$ and $m=O(t)$ the binomial bound gives
$D_0^{1/j}=O_d((1+1/\delta)^d)$. Choose a fixed dyadic
$0<\rho<1/4$ small enough that $D_0\rho^j<1$, uniformly
in $t$. Choose a fixed $H\ge\lceil8/\rho\rceil$ for which
the procedure is available. First work over a sufficiently large prime
field in which the intended activation pattern is realized.

\step{The maintained space}
Let $\mathcal P_r$ be the polynomials of degree at most $r$
in $m$ variables over the field. Initially $r=dj$ and
$E=\mathcal P_r^*$, the dual space. At each node we have
$E\subseteq\mathcal P_r^*$, with $r$ possibly smaller.
On a successful branch $E$ contains a nonzero multiple of evaluation
at the intended point. At a node put $q=\dim E$ and, for each
item, form the map
\[
              (M_i u)(g)=u(f_i g),\qquad \deg g\le r-d .
\]
The identity
$M_i\operatorname{ev}_x=f_i(x)\operatorname{ev}_x$,
with the evaluation on the right acting on $\mathcal P_{r-d}$,
explains the two kinds of reduction.

\step{A low-rank map}
Ignore zero-rank maps. If a map has positive rank at most $\rho q$,
branch to its kernel and to its image. In the image branch lower $r$
by $d$. Inactive points follow the kernel, active points follow the
image. Child dimensions add to $q$. There are fewer than $j$
image steps on any nonzero branch, since each multiplies the
dimension by at most $\rho$.

\step{All remaining ranks are large}
Pass $I=\{i:M_i|_E\ne0\}$ to the procedure when each map
in $I$ has rank greater than $\rho q$. Every active item of
every evaluation still represented in $E$ belongs to $I$,
by testing the image on the constant polynomial one. On
acceptance output $I$ and stop this branch. Otherwise take
the returned weights $\alpha_i$. If there are $a$ positive weights, take
\[
        M=\lceil4(a+1)/\rho\rceil,\qquad
        w_i=\lfloor M\alpha_i\rfloor,\qquad L=\lfloor M/H\rfloor+1.
\]
Compute a maximizer $D$ of~\eqref{pts:defect}. Any intended
evaluation line missing from $D$ could be added for a gain of
$L$ and a loss of at most $\lfloor M/H\rfloor$. Hence $D$
contains all those lines. It is proper, since the zero subspace
has defect zero, whereas at $E$ we have
\[
              \sum_i w_i\dim M_i E
                    \ge (M-a)\rho q > Lq .
\]
Continue with this one subspace and discard zero-dimensional nodes.

The initial dimension is $D_0$. The sum of dimensions of the
frontier never increases. Each unary step uses at least one
unit, leaving at least one per nonzero leaf. The branching
nodes have two nonzero children, so there are at most $D_0-1$
of them. Thus the number of nodes is $O(D_0)$, and the work is polynomial
in $D_0,N,1/\rho$ on each field.

\step{Returning to rational activations}
A single prime field need not work for all assignments. For any intended assignment consider the product of
the nonzero numerators and denominators of the evaluated guards,
their coefficients and the assigned coordinates. Its bit length has
a uniform polynomial bound $B_0$ in the input and the prescribed
witness length. Try $B_0+1$ distinct primes, all above the field-size
requirement of the matrix algorithm, skipping primes dividing public
denominators. Count the skipped primes among the $B_0+1$ trials.
At least one trial preserves every nonzero evaluation, and zero
evaluations remain zero. The primes can be found in time polynomial
in the dimension bound and $B_0$. For example
$\binom{2u}u\ge 4^u/(2u+1)$, and each prime contributes a factor
at most $2u$ to this binomial by the factorial valuation formula.
This supplies polynomially many primes below a polynomial bound.
The acceptance and weighting procedure itself always runs on
the public items with its original arithmetic.
Finally $\log D_0=O_d(\delta\log(2/\delta)t)$ up to constants
for bounded $t$. Choosing $\delta$ small gives the asserted
rate. For literal products, forbid each omitted item's
conjunction with a single bounded-width clause.
\end{proof}

\begin{corollary}[One accepted set for preprocessing]\label{filt:pre}
Let $D_0=\binom{m+d}{d}$ in Lemma~\ref{ori:filter}.
If the procedure runs in polynomial time for
$H=16D_0$, one can find in deterministic polynomial
time a single accepted set containing every item
active at any intended assignment. More generally
any such $H>D_0$ suffices. There is no need for
a prime common to the assignments.
\end{corollary}
\begin{proof}
Use the coefficient rows of the activation polynomials
in the monomials through degree $d$. These rows are
rational. Evaluation at any fixed point is a linear
functional. Discard identically zero rows.

Start with all remaining items. If the procedure
returns weights, take a basis of the rows of positive
weight and subtract the smallest basis weight from
each member. Repeat until all weights vanish.
At each step a positive weight becomes zero. There
are at most as many steps as items and one common
denominator, the product of the input denominators,
suffices. Writing $B_i$ for the successive bases
and $\delta_i$ for their subtractions, we have
\[
             1=\sum_i |B_i|\delta_i
                         \le D_0\sum_i\delta_i .
\]
Every row in the last basis lies in the span of
every earlier one. If an intended assignment
activated such a row, it would activate some
row of each basis. Its original active weight
would be at least $\sum_i\delta_i\ge1/D_0>1/H$.
Discard the indices in the last basis and repeat
the procedure on the remaining items. This loses
no possible activation. At least one item is
discarded on each repetition, and the empty set
must be accepted since it carries no distribution
of total weight one.
\end{proof}

One polynomial-size cover can thus use a mass
allowance proportional to the coefficient dimension.
The fixed-rate construction needs an allowance
independent of the number of controls.

\begin{corollary}[Selecting columns of small active rank]\label{filt:rank}
Suppose the items are columns of a matrix. If the active
columns have rank at most $R$ for each intended assignment,
then at each fixed rate we can offer column sets of rank
$O_\epsilon(R)$, some set containing every active column
of a given intended assignment. The rank computation may
use a field different from that of the activations.
\end{corollary}
\begin{proof}
Accept a set of rank at most $HR$. Otherwise give uniform
weight to an independent subset of more than $HR$ columns.
At most $R$ members of that subset are active. Use
Lemma~\ref{ori:filter}. A row basis on an accepted column
set continues to span on every further column restriction.
\end{proof}

\subsection{A common length for all copies of a vertex}

A graph algorithm may use two copies of a site, or auxiliary
graphs on overlapping vertex sets. The following form of
Lemma~\ref{ori:filter} pays for a name once across all its copies.
The path inequalities count every visit with multiplicity.

\begin{lemma}[Paths with shared charges]\label{filt:paths}
Use the activations and parameters of Lemma~\ref{ori:filter}.
Item $i$ consists of source--sink paths in a polynomial list
of directed graphs, each with specified ends. Arcs have lists
of names, possibly empty. Write $a_{Pv}$ for the multiplicity
of name $v$ along path $P$. Assume the total graph and list
description has polynomial length. For each intended assignment
suppose there are at most $k\le t$ names meeting every path of
every active item. At each fixed rate in $t$ we can offer
pairs $(I,x)$, where $x$ is nonnegative and
\[
        \sum_v x_v=O_\epsilon(t),\qquad
        \sum_v a_{Pv}x_v\ge1
                 \quad(i\in I,\ P\text{ a path of }i).
\]
For each intended assignment one pair includes all its active
items in $I$.
\end{lemma}
\begin{proof}
Use the following acceptance procedure on $I$. A path of
zero multiplicity on every name can be found by reachability
on the unlabeled arcs. Its item is inactive at every intended
assignment, so return weight one on it. Otherwise solve the
dual pair
\[
\begin{alignedat}{3}
   &\min_{x\ge0} \ \sum_v x_v
     &\qquad &\max_{y\ge0} \ \sum_{i\in I}\sum_{P\in i} y_{iP}\\
   &\sum_v a_{Pv}x_v\ge1\quad(i\in I,\ P\in i)
     &&\sum_{i\in I}\sum_{P\in i} a_{Pv}y_{iP}\le1\quad(\text{all }v).
\end{alignedat}
\]
Here $P\in i$ denotes a path of item $i$. For the right side use
one flow per graph with one common capacity inequality per name,
counting its multiplicity on each arc. Discard flow cycles and
decompose the flows into paths. For the left side one can use
shortest-path potential inequalities, requiring the difference
of sink and source potentials to be at least one in every graph.
Both programs thus have polynomial implementations.

If the common optimum $W$ is at most $Ht$, accept and keep the
lengths $x$. Otherwise put $\alpha_i=\sum_{P\in i}y_{iP}/W$.
For an intended assignment let $X$ be its hitting set. Then
\[
     \sum_{i\text{ active}}\alpha_i
      \le \frac1W\sum_{v\in X}\sum_{i\in I}\sum_{P\in i}a_{Pv}y_{iP}
      \le k/W\le1/H ,
\]
where weights off $I$ are zero. Lemma~\ref{ori:filter} applies.
\end{proof}

Since the two path programs work for $H=16D_0$,
Corollary~\ref{filt:pre} yields in polynomial time
one length assignment of total at most $16D_0t$
covering every path active at any intended setting.

For inclusive vertex lengths split each vertex into an input
and an output joined by a charged arc. An undeletable vertex
uses an empty list. For a charge on the whole path, add a
mandatory arc in series. For a choice of one path in each of
a fixed sequence of graphs, join those graphs in series as
well. Nonnegative lengths extend all inequalities to walks.

\subsection{Rows that must remain available after deletions}

The next observation is used with adjacency profiles, tests
for a missing neighbor, and counts of repeated pieces. Rows
are indexed by occurrences, so equal vectors at different
vertices still have distinct indices.

\begin{lemma}[Disjoint row bases]\label{filt:copies}
Let $(r_i)_{i\in I}$ be a finite family of vectors of rank $d$
over a field. For an integer $a\ge0$, in each of $a$ rounds take a basis of the remaining
rows and remove its indices, stopping if no indices remain.
Let $R$ be the union of the chosen indices. Then $|R|\le ad$
and the following statements hold.
\begin{enumerate}
\item For $|D|<a$, every omitted row lies in the span of the
rows indexed by $R\setminus D$, even after applying the same
linear map to all rows.
\item For every linear functional $\lambda$ put
$T=\{i:\lambda(r_i)\ne0\}$. Then
$\min(a,|T|)=\min(a,|R\cap T|)$.
\end{enumerate}
\end{lemma}
\begin{proof}
An omitted row was available at the start of each of the
$a$ rounds and lies in the span of every chosen basis.
One of the disjoint bases avoids $D$ entirely. Linear maps
preserve the spanning relation. If a row of $T$ was omitted,
every basis must include an index of $T$, giving at least $a$
such indices. If none was omitted then $T=R\cap T$.
\end{proof}

\subsection{When a basis contains every distinct row}

Taking a basis usually preserves a span. Sometimes we need
an actual row with a specified pattern of bits. The following
observation gives that stronger guarantee for the profile
matrices of Sections~\ref{chap:pvdkernel},
\ref{chap:ordercheck} and~\ref{ori:quadratic}.

\begin{lemma}[Missing patterns]\label{filt:profiles}
Let $\mathcal A\subseteq\{0,1\}^m$ and $b\ge0$.
Suppose every set of $b+1$ coordinates misses at least one
binary pattern among the rows of $\mathcal A$. For any
field $\mathbb K$, every function $\mathcal A\to\mathbb K$ is represented
by a multilinear polynomial of degree at most $b$. In
particular the rows
\[
          v_b(x)=\left(\prod_{i\in I}x_i:
                       I\subseteq[m],\ |I|\le b\right)
                  \qquad(x\in\mathcal A)
\]
are linearly independent.
\end{lemma}
\begin{proof}
For $I$ of size $b+1$ and an absent pattern $a$ on $I$,
\[
             \prod_{i\in I:a_i=1}x_i
             \prod_{i\in I:a_i=0}(1-x_i)=0
                              \qquad (x\in\mathcal A).
\]
Its unique monomial of degree $b+1$ is $\prod_{i\in I}x_i$
with coefficient $1$ or $-1$, nonzero in any field.
Replacing that factor in any squarefree monomial of larger
degree reduces the degree. Every function is a linear combination of point
indicators, each the analogous product over all coordinates.
Reduce each of these polynomials to degree at most $b$.
The resulting point indicators are linear functionals
separating the rows individually.
\end{proof}

Thus a row basis in these coordinates must include at least
one occurrence of each distinct input pattern. More generally
one can first restrict the coordinate set. If the retained
columns include all products on the remaining coordinates
through degree $b$, a basis chosen before restriction still
spans after restriction, and the same argument applies to
the projected patterns.
\section{Breaking paths in graphs that share vertices}
\label{jump:setup}

Two constructions will require the same intermediate
operation. In Section~\ref{ori:sheet}, a vertex occurs
on two sheets in each of several signed graphs. In
Section~\ref{ti:panel}, a row or column occurs in
many different restrictions of an incidence graph.
For now we can afford to set aside more than $k$ names.
The difficulty is to keep their number linear when
a single payment may break paths in many graphs.

We first recall a way of cutting a graph whose induced
cycles have bounded length. Lengths are nonnegative
vertex lengths. They count both endpoints of a path,
and a one-vertex path counts that vertex once.

\begin{lemma}[Small diameter at bounded chordality]\label{pts:bands}
On a graph of maximum induced-cycle length $h$, from nonnegative
vertex lengths $x_v$ one can find in polynomial time a set of
$O_h(\sum_v x_v)$ vertices whose deletion leaves every two vertices
of a common component at inclusive distance less than one in the
original weighted graph. Only vertices of positive length
are removed.
\end{lemma}
\begin{proof}
Increase $h$ to at least four. Set $\eta=1/(4h+40)$ and remove
the vertices of length at least $\eta$. In each remaining component
root the graph arbitrarily and let $D(v)$ be inclusive distance
from the root. Remove every $v$ for which $[D(v)-x_v,D(v)]$ meets
a shifted grid of mesh $\eta$. A shift avoiding endpoints can be
chosen by a sweep to remove at most $\sum_v x_v/\eta$ further
vertices, by averaging. Adjacent vertices have intersecting
intervals. Thus each component left lies in a single open band
$(b,b+\eta)$.

If $b\le3\eta$, paths through the root suffice. Otherwise in the
light graph let $A$ consist of vertices with $D<b-2\eta$. This set
is connected by shortest paths, and its closed neighborhood has
$D<b-\eta$. Let $U$ be the component outside $N[A]$ containing
the surviving piece, and put $S=N(U)$. Every member of $S$ sees
both $A$ and $U$. Between two nonadjacent members of $S$ take
shortest joining paths with interiors in $A$ and in $U$, respectively.
These paths form an induced cycle since $A$ and $U$ are anticomplete.
Consequently these two members are within $h$ edges in the light
graph. Adjacent or identical members satisfy the same bound.

A shortest root path to a point in the band last enters $U$ from
some vertex of $S$. That vertex has $D\ge b-2\eta$, so the suffix
including it has length less than $4\eta$. The two suffixes and
a path between their boundary vertices give inclusive distance
at most $(h+9)\eta<1$. We only require distance in the graph
before the grid deletions.
\end{proof}

\subsection{What a breadth-first layer records}\label{jump:layer}

We will use the same separation argument at unit
lengths in two other applications. It gives small
parts when the degree is bounded, and short names
for approximate distances even without a degree bound.

\begin{lemma}[A tree of breadth-first layers]\label{jump:groups}
Let $h\ge3$ and suppose that the graph has no induced
cycle longer than $h$. Root each component and let $V_i$
be the vertices of distance $i$ from its root. Group
the vertices of $V_i$ according to their component
in the graph induced by the levels at least $i$.
These groups form a rooted forest. Each edge of the
graph stays within a group or joins a group to its
parent. A group has diameter at most $h$ in the
original graph.
\end{lemma}
\begin{proof}
Each group at level $i>0$ has a neighbor in the
preceding level. All such neighbors are connected
through levels at least $i$, hence belong to one
parent group. This proves the forest and edge
assertions.

For $i\ge2$ any two nonadjacent such neighbors
have a shortest joining path with interior at
levels at least $i$, and another with interior at
levels at most $i-2$. The latter exists by taking
root paths. The interiors are anticomplete, so
the two paths form an induced cycle. Each has at
most $h-2$ edges. This bounds the distance between
any two preceding neighbors, also in the adjacent
case. Adding one edge at each end gives $h$ for
the group. At levels zero and one use the root.
\end{proof}

\begin{corollary}[Two coordinates for short paths]\label{jump:codes}
For every integer $s\ge1$ the vertices admit pairs
of integer names $\gamma(v)=(\gamma_0(v),\gamma_1(v))$
such that
\[
  d(u,v)\le s
    \ \Longrightarrow\
       \bigl[\gamma_0(u)=\gamma_0(v)\ \lor\
             \gamma_1(u)=\gamma_1(v)\bigr]
    \ \Longrightarrow\
  d(u,v)\le4s+h-2 .
\]
The names can be chosen in $[|V|]$ separately for
each coordinate. A connected set spanning at most
$s+1$ consecutive levels has a common name in one
coordinate.
\end{corollary}
\begin{proof}
For coordinate zero partition the integer levels
into blocks $[2js,2js+2s-1]$. Shift the blocks by
$s$ for coordinate one. In each partition name the
connected components inside the individual blocks,
giving distinct names across blocks and trees.
A span of at most $s+1$ levels fits a block in
one of the two shifts. This applies in particular
to a shortest path of length at most $s$.

Two points with the same name can each descend at
most $2s-1$ steps along a shortest root path to
the bottom nonnegative level of their block.
These two ancestors are in one group of that
level because the points are connected within the
block. Apply Lemma~\ref{jump:groups} to get the
bound $2(2s-1)+h$.
\end{proof}

\subsection{A set that breaks all the active demands}
\label{jump:input}

Let $\mathcal G$ be a list of undirected graphs.
Each vertex has a \emph{name}. A name may occur more
than once, even within a graph. Removing a name deletes
every occurrence. Some names are protected. For a set
of names $B$ we use $G-B$ in this sense.

A \emph{leg} asks for a path between specified vertices of
one graph, requiring both vertices to be present. A
singleton asks for the survival of a specified name.
A demand prohibits the conjunction of at most $d$ such
tests, possibly in different graphs. We also allow the
empty conjunction, which is always true. A demand
has an activation as in Lemma~\ref{ori:filter}, on $a$
common parameters. An intended assignment comprises a
setting of these parameters and a reference $X$ of at
most $k$ eligible names meeting every active demand.
Here \emph{meeting} the demand means making at least
one of its tests false. A \emph{panel} is a set of
eligible names whose whole removal meets those demands.

Specify $u$ terminals in total. Each belongs to a
particular graph and is either a single vertex or a
nonempty connected set of protected vertices. A terminal
is held if all its vertices survive $X$. A terminal need
not be an endpoint of a demand. Its role is to let a
path return to a known part of the graph.

Fix a preliminary set $B_0$ of eligible names. Assume
that for \emph{every} enlargement $B\supseteq B_0$ by
eligible names we have the following polynomial procedure.
It marks some nonisolated vertices of every $G-B$,
using only the input and $B$. On the intended assignments
the following two conditions hold.
\begin{enumerate}
\item Each marked vertex can reach a held terminal in
its graph in at most two steps. Any internal vertex
of this approach is outside $B$. The terminal itself
may meet $B$. A trivial approach is allowed.
\item The graphs induced by the unmarked nonisolated
vertices have no induced cycle longer than $h$. Each
eligible name occurs there at most $g$ times in total.
\end{enumerate}
The terminal list is fixed before choosing $B$. The
approaches may depend on $X$ and need not survive $X$.

\begin{theorem}[One jump per path]\label{jump:panel}
For fixed $d,g,h$ put $t=k+a+u+|B_0|+2$. At every
fixed rate in $t$ one can deterministically offer sets
of $O_\epsilon(t)$ eligible names. For each intended
assignment some offer is a panel containing $B_0$.
\end{theorem}

We give the construction in two parts. The first part
finds pairs of terminals that may safely be joined for
free, provided both are held. The second uses at most
one such join per leg. Crucially the second part can
change every mark made in the first.

\paragraph{Rounding a length assignment.}
Fix $0<\eta\le 1/(100(d+1))$ constant. Given a nonnegative
length $x_v$ per name, zero on protected names, and a
current set containing $B_0$, include all names of length
at least $\eta$. Call the enlargement $B$. Mark on $G-B$
as above. On the graphs in condition~(2) apply
Lemma~\ref{pts:bands} to lengths $x_v/\eta$ and add the
names of the resulting cuts. In total we add at most
\[
                 O_h\!\left(\frac{g+1}{\eta}\sum_v x_v\right)
\]
names. A surviving stretch of unmarked vertices has a
replacement of inclusive length less than $\eta$ in
its graph \emph{before} the band cuts. This includes a
single isolated vertex, which is light by construction.

\begin{lemma}[Permitted jumps]\label{jump:first}
At every fixed rate in $t$ one can offer sets $B_1$
of $O_\epsilon(t)$ names containing $B_0$ with the
following guarantee. On a covering offer, if two held
terminals in a graph are joined by a path with all internal
vertices outside $B_1$, they are connected in $G-X$.
\end{lemma}
\begin{proof}
For the analysis, give a held terminal $A$ the integer
$z_A$ naming its component in $G-X$. Give an arbitrary
value to a missing terminal. Let $s_A$ be its survival
bit. Take one pair of hidden scalars per terminal and
activate all paths between terminals $A,C$ of one graph
by
\[
                         s_A s_C(z_A-z_C)\ne 0 .
\]
Omit the two terminal visits from the charges, using
zero for a trivial path. Every active path must meet
$X$ internally. Apply Lemma~\ref{filt:paths} on the
\emph{original} graphs, before the preliminary removals.
For each choice of endpoints, exemption of the terminal
visits uses uncharged arcs there. We obtain lengths of
linear sum for which every active path has internal
length at least one. Round starting with $B_0$ and
call the result $B_1$.

Consider a path as in the statement. Record its two
end terminals and, at each marked internal vertex,
a held terminal supplied by condition~(1). Consecutive
terms of this sequence are joined by a walk of internal
length less than
\[
                       2\eta+\eta+2\eta=5\eta .
\]
Indeed take both approaches, counting at most the
marked vertex and one light middle on each side,
and replace the intervening unmarked stretch by
the band bound. An empty stretch uses just the
original edge. Shortening the walk cannot increase
the internal length. Thus consecutive terms cannot
have different component names. The first and last
are connected at $X$.
\end{proof}

For each graph store \emph{all} terminal pairs passing
the path test of Lemma~\ref{jump:first}, including a
terminal paired with itself. Compute them by connectivity
searches allowing the specified ends back. Call such a
pair a \emph{jump}. Its only activation in the next
calculation is $s_A s_C\ne0$. We will not need an
activation for equality of unknown component names.

\begin{lemma}[Replacing the middle of a path]\label{jump:second}
Fix a preparation $B_1$ as above. For any new lengths,
round starting at $B_1$. A leg surviving this rounding
has a realization of charged length less than $6\eta$
using at most one active jump. A realization is an
ordinary path or a path to a terminal, a jump and a
path from the other terminal. Omit only the two
terminal visits at the jump.
\end{lemma}
\begin{proof}
Use the marks of this second rounding. A path with
no mark has a replacement of length less than $\eta$.
Otherwise take the first and last marked vertices.
From them follow their approaches to held terminals
$A,C$. The original middle of the path with these
two approaches supplies a walk between the terminals
with all internal vertices off $B_1$. This certifies
a jump even if the two marked vertices coincide.
Replace the two outer unmarked stretches using the
band bound. Each side now costs less than $3\eta$,
including the mark and any intermediate site of
the approach. A trivial path at a jump contributes
zero. The replacements need only exist in the original
graph used for the length inequalities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{jump:panel}]
Prepare $B_1$. In each demand allow each leg an
ordinary path or one specified jump between two
paths. Enumerate the jump choices and endpoints,
adding the jump activations to the original guard.
Use the original graphs. Count all visits with
multiplicity except the visits omitted at jumps.
For a singleton charge its name once. Every active
system of paths meets $X$ at a counted name. Otherwise
replace each jump by an old connection, which exists
by Lemma~\ref{jump:first}. For terminal sets, protected
connectivity allows any of their members as endpoints.
We would realize all tests of an active demand off $X$.

Use Lemma~\ref{filt:paths} again, joining the path
graphs and the singleton arcs in series. The new
lengths have linear sum and give each active
realization total charge at least one. Round starting
at $B_1$. A surviving singleton has length below
$\eta$. By Lemma~\ref{jump:second}, a surviving
active demand would have a realization of charge
less than $6(d+1)\eta<1$. This proves the result.
The two rounds use $O(t)$ controls. The number of
choices per demand is polynomial with exponent
depending only on $d$.
\end{proof}

\paragraph{A polynomial version.}
By Corollary~\ref{filt:pre} both length assignments can instead
be obtained in polynomial time with polynomial total
length and for all intended assignments at once.
For the extra guards take the characteristic larger
than the number of terminals, using distinct integers
in $[u]$ for distinct components that meet them. The
first rounding then gives one common list of jumps
and the second gives one polynomial-size panel.
This assertion assumes that the terminal supply,
$B_0$ and the marking procedure are already given.
\section{Packing and domination from the same list calculation}
\label{trace:section}
A demand in a hitting problem is met by selecting one of its elements.
In Edge Dominating Set the objects we can select are themselves edges.
A selected edge can meet a large number of demands. We give a reduction
in which the number of Boolean variables depends on the solution budget
even when the number of incidences is unbounded.

For fixed $s,d\ge1$, let $\mathcal A$ be an explicit family of subsets of a
ground set $U$ of size at most $s$ each. Let $\mathcal D$ be another such
family with bound $d$. We ask for at most $k$ members of $\mathcal A$
whose union meets every member of $\mathcal D$. We call this the
\emph{bounded-set domination problem}. In the application to graphs both
families consist of the endpoint pairs of edges.

\begin{theorem}\label{trace:main}
For fixed $s,d$ the bounded-set domination problem admits a deterministic
polynomial kernel and
deterministic $2^{o(k)}N^{O(1)}$ decision and recovery.
\end{theorem}

The point of the proof is the order of the two reductions. We first
reduce the universe in which a hit has to be witnessed. We then reduce
the number of ways of paying for those hits. Restricting an available
set to this universe need not leave another available set in the
original instance. We therefore remember the original set from which
each trace was obtained.

\begin{lemma}[Disjoint traces]\label{trace:partition}
Let $A$ have at most $Ck$ elements, $k\ge1$, and let $\mathcal T$ be
a family of nonempty subsets of $A$ of size at most $s$. At any fixed
rate $\eta>0$ one can construct, in time $O_{\eta,C,s}(2^{\eta k}N^c)$,
lists of $O_{\eta,C,s}(k)$ members of $\mathcal T$ with the following
property. For \emph{every} $Y\subseteq A$ admitting a partition into
at most $k$ traces from $\mathcal T$, one list contains a partition of
$Y$ of minimum cardinality. The input exponent $c$ is independent of
the rate.
\end{lemma}
\begin{proof}
Number the traces. Among all partitions of $Y$ choose the minimum of
the ordered pairs
\[
        \left(|\mathcal P|,\ \sum_{T\in\mathcal P}2^{\mathrm{id}(T)}\right)
\]
in lexicographic order. Every subfamily is the chosen partition of its
own union. A better partition of that union would be disjoint from
the untouched traces and improve the original pair.

Consequently the chosen partitions form a downward-closed family
of sets of trace identifiers. At level $i$ there are at most
$\sum_{a=0}^{si}\binom{|A|}{a}$ members. For $1\le i\le k$ this is
at most $(C_1 k/i)^{si}$ for a constant $C_1$ depending only on
$C,s$. For example, evaluate the binomial expansion at $i/k$ and
multiply by $(k/i)^{si}$. Generate a level by adding one disjoint
trace to each retained partition at the preceding level. For each
union discard candidates beaten by a previous level, and keep the
least key among the rest. Every canonical partition is generated
because its one-trace deletions are canonical.

Apply Lemma~\ref{lc:containers} to this
downward-closed family through level $j=\lceil\delta k\rceil$.
Use $D_0=\lceil 2(C_1 k/j)^s\rceil$. The same shrinking argument
covers every member in a list of at most $j+jD_0$ trace identifiers.
If level $j$ is empty, all relevant partitions have already been
listed. The cost of the levels and lists is
$2^{O_{C,s}(j\log(2k/j))}N^{O(1)}$. Choose a sufficiently small fixed
$\delta>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{trace:main}]
Empty demands and zero budgets can be handled directly. Cap $k$ at the
number of available sets. If $\mathcal B\subseteq\mathcal A$ is a
solution, its union $Z$ has size at most $sk$. Apply
Lemma~\ref{S:lem:positive} to $\mathcal D$ with budget $sk$. For some
output $A$, $Z\cap A$ still hits all demands.

\emph{Polynomial preprocessing.}
Use the single polynomial-size set $A$ for the first level of that
lemma. Replace every demand and available set by its intersection with
$A$ and remove duplicates. The number of distinct sets is polynomial
in $|A|$ since $s,d$ are fixed. Relabel $A$ consecutively. The forward
implication follows from the choice of $A$. Lifting one original set
for each chosen trace proves the reverse implication. We return one
instance of the same set problem. In particular this argument alone
does not assert that the reduced family still consists of paths in a
graph.

\emph{Search.}
Use the linear-size lists $A$ at a first fixed small rate. For each $A$
form all nonempty subsets of $A\cap B$ for $B\in\mathcal A$, retaining
one witness $B$ for each distinct trace. Assign each element of
$Z\cap A$ to a single chosen set containing it. The resulting nonempty
parts form a partition into at most $k$ traces. Apply
Lemma~\ref{trace:partition} at a second small rate chosen \emph{after}
the bound on $|A|$ is fixed.

For each resulting list $L$ introduce one bit $z_T$ per trace
$T\in L$ and one bit $y_u$ per $u\in A$. Check
\[
 y_u\ \longleftrightarrow\ \bigvee_{\substack{T\in L\\u\in T}} z_T,
 \qquad \bigvee_{u\in D\cap A} y_u\quad(D\in\mathcal D),
 \qquad \sum_{T\in L} z_T\le k .
\]
An empty OR has value zero. The total number of inputs to the
first set of ORs is $\sum_{T\in L}|T|\le s|L|$. The ORs and the counter use $O(|A|+k)$
gates with rate-dependent constants. The demand clauses have width
at most $d$. Theorem~\ref{hyp:sat} therefore suffices. There is no need to impose disjointness
in the formula. Any accepting assignment lifts to at most $k$ original
sets, and a partition is available for completeness. Pins recover an
assignment. Proposition~\ref{g:three} gives the time bound.
\end{proof}

\begin{corollary}\label{trace:dom}
Edge Dominating
Set, Hyperedge Dominating Set of any fixed rank and $t$-Path Edge
Dominating Set for any fixed $t$ admit deterministic
$2^{o(k)}N^{O(1)}$ decision and recovery.
\end{corollary}
\begin{proof}
In the hypergraph take both families to consist of the hyperedges.
Ordinary edges are the rank-two case. For the last problem take the
edge endpoints as demands and the vertex sets of paths on at most
$t$ vertices as available sets, using the convention of~\cite{aute}.
There are $n^{O(t)}$ such paths. The budget counts paths.
\end{proof}

\closingpiece{310pt}
\subsection{When the chosen objects must be disjoint}
The preceding argument changes only at the construction of a
downward-closed family if the objective is to pack sets. We include
the argument to explain the relationship with canonical sparsification.
Kundu, Panolan, Saurabh and Zehavi~\cite{packing} give algorithms for
$d$-Set Packing and Edge Dominating Set, including quantitative results.
We use the following qualitative consequences for comparison.

\begin{proposition}\label{trace:pack}
$d$-Set Packing has deterministic
$2^{o(k)}N^{O(1)}$ search for fixed $d$. This applies to vertex-disjoint
and edge-disjoint copies of any fixed graph $H$ with at least one edge.
\end{proposition}
\begin{proof}
Pad each item privately to size $d$. Give every ground element a
distinct rational Vandermonde column of height $dk$. For an $i$-set
of items take the wedge of its $di$ columns. For $i\le k$ this wedge
is nonzero precisely for packings. The greedy bases in order of the
sums of distinct binary powers form a downward-closed family by
the extension argument of Lemma~\ref{S:lem:basis}. At level $i$ the
dimension is $\binom{dk}{di}$, and the first feasible $k$-packing,
if any, is retained. Generating just the first $\lceil\delta k\rceil$
levels and applying the container argument gives linear-size lists
at arbitrarily small fixed rates. On each list the incompatibility
clauses have width two, and a linear counter enforces the desired
cardinality. For copies of $H$ enumerate each copy and take its
vertices or its edges as the corresponding set of resources.
\end{proof}

%% file: part02.tex
\articlegroup{B}{Cuts and odd cycles}
\unit{parity}{Odd Cycle Transversal, Edge Bipartization and two-terminal cuts}
\section{Four problems, one choice of colors}\label{A:sec:main}
For Odd Cycle Transversal (OCT) delete vertices to leave a bipartite
graph. Edge Bipartization deletes edges instead. For an undirected
$s$--$t$ cut delete vertices or edges to disconnect two distinct
protected terminals. Impose the Boolean constraints of Section~\ref{chap:rules} on the objects
being deleted. The graph is finite and simple, and deletion is
unweighted. A kernel below is a polynomial-time reduction to an
equivalent instance of the \emph{same} problem of length polynomial
in $k+1$.

\begin{theorem}[Local rules for cuts and parity]\label{A:thm:main}
For each of the four problems with a fixed language $\Gamma$,
the following statements hold.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item If all rules pass~\eqref{R:eq:test}, there is a deterministic
polynomial kernel with budget at most $k$. There is also a deterministic $2^{o(k)}\poly(N)$ algorithm
returning a witness or reporting infeasibility.
\item If a rule fails, an effective deterministic
$2^{o(k)}\poly(N)$ algorithm implies $\fastbar$. A deterministic
polynomial compression to any fixed language implies $\compbar$.
\end{enumerate}
The latter two implications also hold for Independent OCT, in
which one requires the deleted vertices to form an independent set
and no additional rules are supplied.
\end{theorem}

There is also a faster quantitative route in
Section~\ref{A:sec:quant}. Using~\eqref{num:width} the exponent is
$O_\Gamma((k+1)(\log\log(k+16))^4/\sqrt{\log(k+2)})$.
Its extra ingredient is a short traversal certificate, independent
of the numerical solver.

Part (ii) is Corollary~\ref{R:cor:graphs}. The case $\Gamma=\varnothing$
in (i) includes ordinary OCT and Edge Bipartization, two of the questions
in Kundu et al.~\cite[Section~13]{after}. For comparison,
Lokshtanov et al.~\cite{lp} give an unconditional $\bigO(2.3146^k)$
algorithm for OCT. Bounds for a supplied decomposition~\cite{molter}
use another parameter. Search uses fixed-width SAT from Theorem~\ref{hyp:sat}.
The kernel does not call a SAT algorithm.
Plain OCT already has a deterministic polynomial
kernel~\cite{cover}. Here we must respect arbitrary local rules.

\paragraph{The exchange behind the two upper bounds.}
Once the local rules have specified which decisions must be
kept, Lemma~\ref{A:lem:net} makes the same network serve all
settings of those decisions. The two bounds part company
twice. To locate candidates we use a polynomial cut cover
for the kernel and the exchange of Theorem~\ref{A:thm:exchange}
for short lists. To use the candidates we realize parity
relations by paths in Section~\ref{A:sec:kernel} and by clauses
in Section~\ref{A:sec:search}.

\step{A common encoding}
Let $\lambda=0$ for separation and $\lambda=1$ for bipartization.
Choose a color in $\{0,1\}$ at each surviving vertex so that
\[
                     z_u\oplus z_v=\lambda
                  \quad\text{on every surviving edge }uv.
\]
When $\lambda=0$, prescribe $z_s=0$ and $z_t=1$. A feasible coloring
then exists precisely when no component contains both terminals.
When $\lambda=1$, a coloring is a bipartition.

For an edge problem, replace every edge by a private path of
length three, with the same $\lambda$ on all three edges. Give the
first internal vertex the original edge's deletion bit and protect
all other vertices, including the original ones. An intact path
has the required endpoint relation, and a broken path leaves pieces
with at most one attached endpoint each. Thus the correspondence is
exact even for deletion bits appearing in many rules. We work in
this vertex model until we construct the output.

\step{Two ingredients}
A small set of observed objects suffices for the Boolean rules by
Section~\ref{chap:support}. We must now preserve the decisions on that set while replacing
other deletions. For this we need the minimum cuts of many different
terminal choices. The proof of the positive assertion has three stages.
\begin{enumerate}
\item Build a family of lists for all choices of the terminals
in one network. Theorem~\ref{A:thm:exchange} gives the sufficient
condition, verified in Theorem~\ref{A:thm:cut}.
\item Choose the observed names by Lemma~\ref{S:lem:positive}.
For all assignments on the resulting boundary, use one network
to preserve a cheapest extension (Lemma~\ref{A:lem:net}).
\item Eliminate each component outside a list by parity equations
on pairs of its neighbors. We realize those equations by graph
gadgets for the kernel and by bounded-width clauses for search
(Sections~\ref{A:sec:kernel} and~\ref{A:sec:search}).
\end{enumerate}
Section~\ref{A:sec:independent} gives the separate construction
for independent deletions. The closest-cut results starting in
Section~\ref{val:setup} strengthen the first stage when the
identity of the minimum cut matters.
\section{A sufficient condition for short lists}\label{A:sec:exchange}
Let $K\ge 2$. A public ground $E$ has size $K^{O(1)}$. Each hidden
index determines a nonempty family $\R$ of acceptable sets of size at
most $K$. A pin requires one element to be included or excluded.
A restriction is viable when some acceptable set respects its pins.
Write $U$ for the unpinned elements. In a viable restriction let
\[
 f(D)=\min_{R\in\R\text{ respecting the pins}}\abs{D\cap R},
 \qquad I=\{v\in U:f(\{v\})=1\}.
\]
Thus $I$ consists of the unpinned elements in every acceptable
set still available. The adjective \emph{compulsory} always
refers to the current pins. A list covers an index if it contains
some acceptable set for that index.

An algorithm discarding one optional element at a time would
have to maintain viability for an index it cannot read.
Our sufficient condition has two parts. First, a short list can
cover the compulsory elements. Second, when we set aside a batch
of other elements, only a few of them need to be kept. A pin
that creates many new compulsory elements pays for the exceptional
case in which we cannot yet discard a batch.

\begin{theorem}[Exchange]\label{A:thm:exchange}
Assume the following for every viable restriction, with fixed constants
$C,d\ge1$ and a fixed nonnegative integer $\beta$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item From the public data and pins, construct a menu of rational
polynomial systems. In one system, polynomials $(p_v)_{v\in U}$ of
degree at most $d$ in at most $CK$ common variables have, at some
real evaluation, a nonzero support containing $I$ of size at most $CK$.
The evaluation and the working system may depend on the index.
\item For each integer $H\ge2$, either $j\ge1$ additional pins can
keep viability and make at least $Hj$ new elements common to all
remaining sets, or there are nonnegative pair weights on $U-I$ with
\begin{equation}\label{A:eq:charge}
  \sum_{\{u,v\}} a_{uv}\le CKH^\beta,\qquad
  f(D)\le \sum_{\{u,v\}\subseteq D}a_{uv}\quad(D\subseteq U-I).
\end{equation}
\end{enumerate}
Allow $2^{\poly(\log K)}$ systems, with construction time and bit
length at most $2^{\poly(\log K)}\poly(N)$, also on invalid branches.
For every fixed $\varepsilon>0$ one can deterministically produce lists
of size $O_\varepsilon(K)$ in total time
$O_\varepsilon(2^{\varepsilon K}N^c)$ for a common constant $c$.
For every index at least one list covers it. No index or pair weights
are given to the algorithm.
\end{theorem}

\begin{proof}
Represent a node by two disjoint sets $P^+,P^-\subseteq E$
of required and forbidden elements. Initially both are empty.
The unpinned set is $U=E\setminus(P^+\cup P^-)$. The invariant
for each index is that at least one node being explored satisfies
\[
        \exists R\in\R\qquad P^+\subseteq R\subseteq E\setminus P^- .
\]
We need only prove that such a node has a viable descendant.
The algorithm branches without access to $\R$, $f$ or $I$.

Apply Lemma~\ref{S:lem:basis} to each system. The calculation
\eqref{S:eq:container} gives a family of candidates, one containing
the compulsory elements of the current restriction. Trying the menu
adds at most the permitted quasipolynomial factor per round.
The following argument explains why we can afford to repeat this.

\subsection{Removing a batch}
Fix an index for the analysis. Stop and output $P^+\cup U$
if $|U|<2^{a_0}K$, where $a_0$ is a sufficiently large constant. Otherwise let
$a=\lfloor\log(|U|/K)\rfloor$ be the current scale and put
\[
 H=(a+1)^3,\qquad (128 C H^{\beta+1})^{-1}\le\rho
                            \le(64 C H^{\beta+1})^{-1}
\]
with $\rho$ a negative power of two.
Increase $C$ to an integer if necessary.
\step{Guessing pins}
Branch on a set of additional pins with their values, allowing
the empty set, subject to a cumulative limit of $\lfloor K/H\rfloor$
over this scale. Update $P^+,P^-$ and recompute $U$. Start the
next scale immediately if the size has dropped below $2^aK$.

For coverage, apply the pin alternative of~(ii) repeatedly
until the scale drops or~\eqref{A:eq:charge} holds. The union of
these choices is one branch of the preceding instruction. Indeed,
a member newly common to the feasible sets stays common, even
if later pinned, and there are at most $K$ such members along
the entire viable path. Thus each $j$ additional pins can be
charged to at least $Hj$ distinct members.

\step{Protecting compulsory elements from the sample}
If still at this scale, let $x=|U|$. In \eqref{S:eq:container} choose
$j=\lceil A_2 K2^{-a/d}\rceil$ for a sufficiently large fixed $A_2$.
Taking $a_0$ large makes $j\le K$ and gives a container of size at most
$x/2$ covering $I$. Try all such small containers. Outside the chosen
one draw a pairwise independent sample $D$ of density $\rho$.
Enumerate the entire sample space using random affine functions on
a binary field of size a power of two at least $\max(x,1/\rho)$.
Use distinct inputs and a fixed fraction $\rho$ of the field as
accepted outputs. The smallest such field suffices. Its construction
by trial of irreducible polynomials and its enumeration cost only
$K^{O(1)}$ here.

\step{Forbidding a batch}
Follow a container $L$ containing $I$. Since $D\subseteq U\setminus L$,
pairwise independence and~\eqref{A:eq:charge} give
\[
 \begin{aligned}
 \mathbb E|D|&=\rho(x-|L|)\ge \rho x/2,
   &\operatorname{Var}(|D|)&\le\rho x,\\
 \mathbb E f(D)&\le\rho^2\sum_{\{u,v\}\subseteq U\setminus L}a_{uv}
                   \le CKH^\beta\rho^2 .
 \end{aligned}
\]
Chebyshev's and Markov's inequalities yield a sample
with
\[
 \rho x/4\le |D|\le 2\rho x,\qquad f(D)\le 4CKH^\beta\rho^2 .
\]
Indeed the two failure probabilities sum to at most
$16/(\rho x)+1/4<1$ for large $a_0$. Enumerate possible exceptions
$J\subseteq D$ up to the displayed bound and update
\[
               P^-\ \gets\ P^-\cup(D\setminus J).
\]
The elements of $J$ remain unpinned. For a set $R$ attaining
$f(D)$, the choice $J=D\cap R$ preserves the invariant.
The exception bound is at most $\rho x/8$, so we can insist on
discarding at least $\rho x/8$ elements. This numerical filter is
public. It does not require computing $f$.

\subsection{Accounting for every branch}
Allow $\lceil16/\rho\rceil$ rounds per scale. Each sampling round removes
at least $\rho 2^a K/8$ elements, and a pins-only round ends the scale.
Total exceptions are at most $O(K/H)$ by the choice of $\rho$.
Enforce both cumulative quotas and the round cap on every branch,
dropping any branch with more than $K$ required members. Round
fractional quotas down when they bound integral counts.

For pins and exceptions use a padded array of round and position
pairs, with positions read in the current public order. There are
$O(2^a K/\rho)$ slots. Specifying $O(K/H)$ slots and the pin values
costs $O((K/H)(a+\log H))$ bits up to additive polylogarithmic terms.
This also bounds sequential enumeration by padding prefixes and
recording their length. By \eqref{S:eq:container} the container choices
cost $O(KH^{\beta+1}(a+1)2^{-a/d})$ bits at this scale up to the same
additive convention. The number of rounds in all scales is polynomial
in $\log K$. The logarithms of the menu sizes and sample choices, and
all ceiling costs, therefore contribute only $\poly(\log K)$ overall.

In particular the logarithm of the number of histories is at most
\[
 O\!\left(K\sum_{a\ge a_0}\left(
    \frac{a+\log H_a}{H_a}+
    H_a^{\beta+1}(a+1)2^{-a/d}\right)\right)
       +\poly(\log K),\qquad H_a=(a+1)^3 .
\]
The first series is bounded by a constant times
$\sum_{a\ge a_0} (a+1)^{-2}$. The second has a geometric factor
times a fixed polynomial. We can make both tails arbitrarily
small by increasing $a_0$. Work at each node is bounded by the same enumeration
estimates times a fixed polynomial in $N$. This polynomial counts work,
never a repeated choice of branches. At a stopping node
$|P^+\cup U|\le(2^{a_0}+1)K$, and viability along one history
per index proves coverage.
\end{proof}
\section{One collection of lists for all terminal choices}\label{A:sec:cuts}
A directed network has ordinary vertices of unit deletion cost,
protected source ports of indegree zero, and protected sink ports of
outdegree zero. A query activates subsets of the two port sets.
Its cuts separate all active sources from all active sinks.
A query for which no such cut exists has infinite value.

\begin{theorem}[Simultaneous cut lists]\label{A:thm:cut}
Given a network of arbitrary order with $O(K)$ ports, one can
deterministically construct lists of $O_\varepsilon(K)$ ordinary
vertices in time $O_\varepsilon(2^{\varepsilon K}N^c)$ for every
fixed $\varepsilon>0$. For every query of value at most $K$, some
list contains a minimum cut for this query. The input exponent $c$
is independent of $\varepsilon$.
\end{theorem}

\begin{lemma}[Polynomial cut cover]\label{A:lem:cover}
With $p$ ports there is a deterministic polynomial-time construction
of one set of $O(((p+1)(K+1))^3)$ ordinary vertices containing one
minimum cut for every query of value at most $K$.
\end{lemma}
\begin{proof}
Cap $K$ by the ordinary vertex count in this construction.
Replicate each port $K+1$ times with the same incidences, using
all pairs of copies for a direct arc between ports. Apply the
deterministic cut-covering theorem~\cite[Theorem~1.2]{cover} with
all source copies and all sink copies as the two disjoint terminal
sets. It returns a set of size $O(((p+1)(K+1))^3)$ containing the
terminals and a minimum cut for every subquery, where that theorem
allows removal of terminals. Activate copies in whole groups.
An affordable minimum cannot remove a whole group, and a partial
removal is redundant. Thus every affordable query has a minimum
on the retained ordinary vertices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A:thm:cut}]
We may take $K\ge2$ since smaller budgets can be handled at
scale two. We will apply Theorem~\ref{A:thm:exchange} with an
affordable query as the hidden index. The candidate ground
must first have size polynomial in $K$. Apply
Lemma~\ref{A:lem:cover}, keeping all original ports.

Bypass all omitted ordinary vertices. Bypassing a vertex replaces it
by arcs from its predecessors to its successors. For any deletion
of retained vertices, a surviving path between retained vertices
exists before bypassing exactly when it exists afterwards. Expand
shortcuts to walks for one direction and suppress the omitted
vertices for the other. Keep each surviving port protected. We now have
a polynomial-size network, and its affordable minimum cuts are also
minimum in the original network.

On this smaller ground take as records all minimum cuts of a fixed
affordable query. A required deletion removes the vertex and pays
for it. A forbidden deletion bypasses the vertex. Under viable pins
the residual minima are exactly the remaining parts of the original
minima respecting all pins. A cheaper residual cut would contradict
minimality after reinserting the required deletions. This observation
allows us to work afresh on each residual network.

\subsection{An exchange inequality from minimum shores}
Split each ordinary vertex $v$ into $\vin,\vout$ with a unit arc
between them. Give all other arcs capacity $K+1$. Join a new source
to active source ports and active sink ports to a new sink with that
same capacity. A source shore contains the new source and excludes
the new sink. Minimum shores are closed under intersection and union
by submodularity. For a minimum shore $Z$ write $W(Z)$ for the
vertices whose unit arcs leave it. These are precisely the minimum
vertex cuts as $Z$ varies. Indeed deleting any minimum cut's unit arcs
and taking the reachable vertices gives a shore of no greater cost.

Let $Z$ now be the smallest minimum shore and $W=W(Z)$.
Every minimum shore contains the inputs of $W$. For any noncompulsory
$w\in W$, let $Z_w$ be the smallest minimum shore containing its
output. This shore exists since some minimum omits $w$.
Write
\[
    L_w=W-W(Z_w), \qquad G_w=W(Z_w)-W .
\]
Any minimum omitting $w$ omits all of $L_w$. Its shore contains
$Z_w$, hence the outputs of those vertices. If some $u$ lies in at
least $H$ of the sets $L_w$, pinning $u$ in the cut is viable via
$W$ and makes those $H$ previously optional vertices compulsory.
Otherwise
\[
           \sum_w |G_w|=\sum_w |L_w|\le HK.
\]
Charge one to each pair $\{w,v\}$ with $v\in G_w$. To forbid a batch
$D$ of noncompulsory vertices, take the union of $Z$ with all $Z_w$
for $w\in W\cap D$. The resulting minimum shore
$Z_D=Z\cup\bigcup_{w\in W\cap D}Z_w$ loses every member of
$W\cap D$. If $v\in D\cap W(Z_D)$, its input lies in some
constituent shore but its output belongs to none. Since $v\notin W$,
it must lie in $G_w$ for some $w\in W\cap D$. Hence
\[
 f(D)\le |D\cap W(Z_D)|
       \le \sum_{w\in W\cap D}|D\cap G_w|
       =\sum_{\{u,v\}\subseteq D}a_{uv}.
\]
Together with the bound on the total charge this gives
\eqref{A:eq:charge} with $\beta=1$.

\step{Why single vertices do not suffice}
Take two disjoint layers of $r$ ordinary vertices. From the source
enter every vertex of the first layer, join it to the second layer
by all forward arcs, and connect every vertex of the second to the
sink. Exactly the two whole layers are minimum cuts. No vertex is
compulsory. Forbidding one vertex in each layer loses both cuts.
Here every $L_w$ is the whole first layer. Requiring one of its
vertices forces the whole layer, which is precisely the high-gain
case of the theorem.

\subsection{Representing the compulsory vertices}
We spell out the linkage argument since the hidden choices must be
represented with only $O(K)$ parameters. We use the closest-cut
method of Kratsch and Wahlstr\"om~\cite{kw}. A gammoid represents
the sets reachable by vertex-disjoint paths from a fixed source set.
For $m=K^{O(1)}$ vertices we use the exact rational representation
of Gurjar et al.~\cite[Theorem~2]{gammoid}. The scalar construction
after Lemma~\ref{val:ranks} gives the $m^{O(\log m)}$ time and bit bounds.

\step{Testing a gate input}
In the unsplit residual network again make $K+1$ copies of each port.
For every ordinary $v$ add a private sink-only vertex $v^-$ with
the same incoming neighbors as $v$. This tests paths to the input
of $v$ even if $v$ is deleted. Compute the gammoid from all source
copies, including these sources among the represented elements.
Normalize their basis to the identity. Give each source port a
hidden activation bit and multiply each corresponding row by this
bit. For any fixed query the resulting ordinary and test columns
represent linkage from just the active sources. Indeed, contracting
the inactive sources deletes their rows, and any linkage using
these sources as targets must reach each by a trivial path.
Use a separate reversed construction from the sink ports.

For the fixed query let $s=|W|$. For this proof write
$\operatorname{rank}(S)$ for the column rank of the activated
forward representation restricted to $S$, equivalently the
maximum number of vertex-disjoint paths from distinct active
source copies to distinct members of $S$.
The forward columns of $W$ are
independent. Any separator of the active sources from $W$ separates
the sinks, and $W$ itself has size $s$. Vertex Menger's theorem
applies with endpoints allowed in the separator, since no set of
at most $K$ vertices can usefully remove source copies.
We claim
\begin{equation}\label{A:eq:input}
    \operatorname{rank}(W\cup\{v^-\})>s
                    \quad\Longleftrightarrow\quad \vin\in Z.
\end{equation}
If $\vin\notin Z$, deleting $W$ blocks every path to $v^-$.
If rank stays $s$, a separator of size $s$ blocks both $W$ and $v^-$.
It cannot pay for the test vertex, as separating $W$ alone costs
$s$. It therefore gives an ordinary minimum cut for the original
query. Its reachable shore contains $Z$. If $\vin$ were in $Z$,
the path to that input would reach $v^-$ as well, a contradiction.
This proves \eqref{A:eq:input}.

The reverse construction uses the cut of the smallest reverse shore.
By reversing arcs and complementing shores, its extension test detects
$\vout$ outside the largest minimum source shore. Thus for the smallest and largest minimum source shores
$Z_{\min},Z_{\max}$ we have
\[
    v\in I
       \quad\Longleftrightarrow\quad
       \vin\in Z_{\min}\ \text{ and }\ \vout\notin Z_{\max}.
\]
The input and output tests use different cut bases. We only
need the intersection of their positive answers.

\step{Reducing the number of parameters}
The normalized matrices can have more than $K$ rows. For a column
$c=(c_0,\ldots,c_{m'-1})$ put $P_c(z)=\sum_i c_i z^i$.
After multiplying the rows by the hidden bits, project each
column by the linear map
\[
       c\longmapsto \bigl(P_c(z),P_c'(z),\ldots,P_c^{(K)}(z)\bigr)
\]
at a common integer $z$.
For any $r\le K+1$ independent specialized columns, the determinant
of the first $r$ derivative rows is a nonzero polynomial of degree
at most $rm'$. To see this, change their basis to polynomials of
distinct degrees. Up to the nonzero leading coefficients, the leading
determinant is Vandermonde in the degrees since falling factorials
are monic. For the fixed query, preserve the forward and reverse
cut bases and every independent extension by one test column.
The sum of their degree bounds is polynomial in $K$. Trying the
integers from zero through this bound includes a common good value.
The two bases need never be found by the algorithm.

Choose a linear functional in each projected space vanishing on
its cut span but nonzero on every test column outside it. Such a
functional exists over $\Q$ since a finite union of proper subspaces
cannot exhaust a vector space over an infinite field. When there
are no such test columns, use zero. Write $F_v(\alpha)$ and
$B_v(\alpha)$ for the forward and reverse projected test columns
at activation vector $\alpha$, and introduce two vectors of
unknown coefficients $a,b\in\mathbb R^{K+1}$. The public
polynomial for $v$ is
\[
              p_v(\alpha,a,b)=
              (a^{\mathsf T}F_v(\alpha))(b^{\mathsf T}B_v(\alpha)).
\]
Each projected column is linear in $\alpha$. Thus the degree is
at most four in the activation bits and $2(K+1)$ functional
coefficients. At suitable hidden values their support is exactly
the compulsory set $I$, of size at most $K$. The menu consists of
the integer projections. All matrix computations and coefficient
lengths meet the bounds in Theorem~\ref{A:thm:exchange}.
We have verified both hypotheses of the exchange theorem
without identifying an active query. Its lists cover all the
affordable queries, and bypassing gives the same cuts in the
original network.
\end{proof}

\begin{corollary}[Polynomially activated ports]\label{A:cor:ports}
The same conclusion holds for $K^{O(1)}$ ports when their activations
are nonvanishing tests of given rational polynomials of constant
degree in $O(K)$ common real parameters.
\end{corollary}
\begin{proof}
The initial cover remains polynomial in $K$. Multiplying a group
of rows by its activation polynomial has the same rank effect as
its zero or nonzero status. Choose the functionals over the reals.
For activation degree $b$, the two evaluations have product degree
at most $2(b+1)$. Integer projection and the support calculation
still act on public rational coefficient arrays.
\end{proof}
\section{Replacing deletions while preserving every observed bit}\label{A:sec:repair}
Let $A$ be the vertices whose deletion bits are observed in the
model of Section~\ref{A:sec:main}. Keep all protections,
including those in~\eqref{R:eq:identity}. For separation take
$\lambda=0$ and $T=A\cup\{s,t\}$. For bipartization take
$\lambda=1$ and $T=A\cup M$ for any OCT $M$, possibly containing
protected vertices. Fix a coloring $b$ of $H=G-T$ satisfying the
edge equations, using zero throughout for separation.

\begin{lemma}[One network for all observed decisions]\label{A:lem:net}
One network with at most $4|T|$ ports gives the families of
Proposition~\ref{R:prop:observe}. We obtain one set of size
polynomial in $k+|T|+1$, or, if $|T|=O(k+1)$, linear lists at
every fixed rate. For each affordable assignment on $T$, some
set contains the deletion set of a cheapest extension.
\end{lemma}
\begin{proof}
Direct each edge of $H$ both ways. For each $u\in T$ and
$i\in\{0,1\}$ add a source and a sink. For each neighbor $v\in V(H)$
put an arc from the source to $v$ for $f=0$, or from $v$ to
the sink for $f=1$, where
\begin{equation}\label{A:eq:flip}
               f=\lambda\oplus i\oplus b(v).
\end{equation}
Bypass protected vertices as in Section~\ref{A:sec:cuts}.

For the analysis fix an assignment on $T$ respecting protections,
terminal colors and surviving internal edges. Activate a port pair
exactly when $u$ survives with color $i$. On each surviving component of $H$, the edge equations
force the difference from $b$ to be constant. Thus its
colors have the form $b(v)\oplus f$ for a single bit $f$.
Its boundary edges prescribe that flip by~\eqref{A:eq:flip}.
With $D\subseteq V(H)$ deleted, let $F(C)$ be the set
of flips prescribed at a component $C$ of $H-D$. Then
\[
 \begin{aligned}
 \text{the assignment extends over }H-D
 &\ \Longleftrightarrow\ |F(C)|\le 1\text{ for every }C\\
 &\ \Longleftrightarrow\ D\text{ separates the active ports}.
 \end{aligned}
\]
Indeed two different prescriptions in $C$ give a directed path
between active ports, even when they occur at a single vertex.
Without a conflict we use the prescribed flip or choose zero
in an unconstrained component. A direct active arc precludes
extension.

Apply Lemma~\ref{A:lem:cover} or Theorem~\ref{A:thm:cut} with
$K=\max\{2,k+1\}$ and adjoin $T$ to each output. The minimum cut
minimizes the additional cost. The construction never enumerates
assignments on $T$.
\end{proof}

\step{From the rule to a final set}
For $k=0$ test the empty deletion directly. Otherwise apply
Lemma~\ref{S:lem:positive} to the bounded positive clauses
$\longcl$ of the local rules, with $K=k$. For each resulting
$A$, protect every rigid object outside $A$. Use
Lemma~\ref{A:lem:net} and Proposition~\ref{R:prop:observe} to obtain
the final sets $P$. In particular, \emph{some} $P$ contains a combined
optimum when one is affordable. Below we can test the original
formula with all bits outside $P$ set to zero. We may keep the extra
protections. Fix a particular $P$ for the next step.

\subsection{Eliminating a component once}
Each connected component $C$ of $G-P$ must survive. It has a known
coloring $b$ since $P\supseteq T$. For two incident edges
$uv,u'v'$ with $u,u'\in P$ and $v,v'\in C$, impose
\begin{equation}\label{A:eq:pair}
        z_u\oplus z_{u'}=b(v)\oplus b(v')
            \quad\text{if both outside endpoints survive}.
\end{equation}
Keep the original equations on $P$. The pair test follows by
equating the two demands in~\eqref{A:eq:flip}. Conversely, it makes
all demands within $C$ identical, so we may extend by that flip
or by either flip in the absence of demands. This argument holds
for \emph{every} fixed assignment on $P$. There are at most two
distinct requirements per pair after deduplication.

\begin{center}
\begin{minipage}[c]{.28\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick]
\draw[dim] (0,0)--(2,0);
\draw[ocean] (0,0)--(1,1.24)--(2,0);
\fill[ink] (0,0) circle (2.8pt);
\draw[ink,fill=white] (2,0) circle (2.8pt);
\fill[ocean] (1,1.24) circle (3pt);
\node[above,text=ocean] at (1,1.25) {$u$};
\node[below] at (0,0) {$0$};
\node[below] at (2,0) {$1$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.67\linewidth}
\small\color{dim}
\textbf{One outside vertex can already be inconsistent.}
In OCT a retained $u$ sees both colors of the component below it.
Equation~\eqref{A:eq:pair} reads $z_u\oplus z_u=1$. Omitting
the case $u=u'$ would lose the entire triangle.
\end{minipage}
\end{center}

\section{A kernel in the original problem}\label{A:sec:kernel}
In the polynomial construction obtain one $A$ at $j=1$ of size
$O((k+1)^r)$. For bipartization use the deterministic polynomial-time
algorithm of Kolay et al.~\cite{kmrs}, as applied in
\cite[Section~6]{cover}, on the \emph{ordinary} vertex instance.
It correctly rejects or gives an OCT $M$ of size $O((k+1)^2)$.
A combined solution would be an ordinary OCT, so rejection is safe.
No such step is needed for separation.

Use the single-set alternative of Lemma~\ref{A:lem:net}. With
$d=\max\{r,2\}$ this gives $p=|P|=O((k+1)^{3(d+1)})$. This is
a convenient size estimate, with no attempt to optimize the degree.
Retain the rules on the original objects represented in $P$,
substituting zero elsewhere. With the fixed language and constants,
deduplicating these constraints leaves only polynomially many in $p$.

\step{Vertex problems}
Keep $P$, the original edges there and all applicable pins.
For separation, the required equalities in~\eqref{A:eq:pair} are
ordinary edges. For OCT, use an edge for inequality and a path of
length two with a fresh protected internal vertex for equality.
An inconsistent self-pair forces deletion by a pin. A tautological self-pair needs nothing. Opposite constraints
on distinct vertices can coexist. They prevent both from surviving.
All gadgets admit any assignment of a lone surviving endpoint.
Thus the graph has size $O((p+1)^2)$ and realizes exactly the
restricted problem.

\step{Edge problems}
Return to the original graph and let $Q$ be the edges whose
designated deletion vertices belong to $P$. Retain each edge of $Q$
with its original endpoints, protection and rules. Keep $s,t$ as
well for separation. The graph $G_{\rm orig}-Q$ is permanent.
For bipartization reject if it is not bipartite. Color its components
legally, using zero everywhere for separation. In each component
with retained vertices choose one of them as representative. Require
every other retained vertex of the component to have its original
color difference from that representative. Use a private path of
protected edges of length two for equality and three for inequality.
For separation all differences are zero.

Here the representative always survives because only edges can
be deleted. Its relative color tests characterize extension by a
component flip. The output is simple, has $O(p+1)$ vertices and
edges, and still charges each allowed original edge once.
For vertex deletion a representative could disappear, explaining
the pair tests above.

In both cases a solution of the output lifts by keeping the same
original deletions. Conversely a feasible original admits a
replacement represented in $P$. Use a fixed instance of budget
zero for trivial decisions, including contradictions on protected
objects. The kernel never increases $k$.

\section{Search with a linear number of variables}\label{A:sec:search}
Assume now that $|T|=O(k+1)$. Use the list alternative in
Lemma~\ref{A:lem:net}. For each $P$, give each vertex of $P$ three
indicators for deletion, retained zero and retained one. Require
exactly one, respect protections and prescribed colors, and forbid
incompatible pairs on original edges and in~\eqref{A:eq:pair}.
For example, writing $s_{u,i}$ for the indicator that $u$
survives with color $i$, an equation with right-hand side
$\gamma$ contributes precisely the clauses
\[
            \neg s_{u,i}\lor\neg s_{v,j}
                 \qquad(i,j\in\{0,1\},\ i\oplus j\ne\gamma).
\]
They impose nothing when an endpoint is deleted. An original
rule contributes one clause for each rejected pattern of its
remaining deletion bits. The width is bounded by a constant
depending only on the fixed language. No variable is used for a
component of $G-P$.

\step{A linear-size budget constraint}\label{A:counter}
Pad the deletion bits with zeros to a power of two and sum
them by a balanced tree of binary additions. Level $i\ge1$
has $O((|P|+1)/2^i)$ additions of $i$-bit integers. Ripple
carries suffice, so the total number of gates is
\[
      O\!\left((|P|+1)\sum_{i\ge1} i\,2^{-i}\right)=O(|P|+1).
\]
Compare with $k$ and encode each
fan-in-two gate by clauses of width at most three. This gives a
fixed-width CNF on $O(|P|+1)$ variables, even if the number of
contacts was large. A satisfying assignment directly yields the
deletion set. With no rules of arity above three the result is
already a 3-CNF.

\step{Obtaining the initial transversal}
For bipartization we need an ordinary $M$ of size at most $k$.
First ignore \emph{all} pins and rules. On each successive vertex
prefix, the previous ordinary repair and the new vertex form a set
$T$ of size at most $k+1$ with bipartite remainder. This is iterative
compression~\cite{reed}. Use the preceding list and 3-CNF procedure
without local rules. A failed prefix rules out a solution to the full
instance by restriction. Obtain a repair for the next step by fixing
variables in the decision formula one at a time. This stage invokes
only the supplied-$T$ procedure. Restore all pins and rules before
the final call. For separation the two terminals suffice initially.

\step{Rates and uniformity}
Fix $\epsilon>0$. First use Lemma~\ref{S:lem:positive} at
rate $\epsilon/3$. This fixes a bound on $|T|/(k+1)$.
Choose the cut-list rate in Theorem~\ref{A:thm:cut} so that
the two enumerations together take at most
$O_\epsilon(2^{2\epsilon k/3}N^c)$ time. Each resulting formula
has $m\le C_\epsilon(k+1)$ variables at fixed width. Applying
Theorem~\ref{hyp:sat} to these formulas adds $o_\epsilon(k)$
to the exponent. Pins recover a solution. Proposition~\ref{g:three}
then gives the uniform subexponential bound.

The proof can also use just decision for sparse 3-CNF.
Apply the sparsification lemma~\cite{ipz} at a rate
$\delta\le\epsilon/(3C_\epsilon)$. It produces at most $2^{\delta m}$
sparse formulas for each fixed $\delta>0$. Converting a sparse
formula to 3-CNF costs only $O_\delta(m+1)$ variables for fixed
width. Decision and self-reduction take $2^{o(k)}\poly(N)$ per
sparse formula at those fixed settings. Polynomially many prefix
calls add their costs. For $k=0$ test the fixed assignment directly.

For either route the choices in Sections~\ref{S:sec:support}
and~\ref{A:sec:exchange} have effective constants. The enumeration
of settings in Proposition~\ref{g:three} can use rational rates
and integer cutoffs. Duplicate fixed-width clauses may be
removed before sparsification, so any rate-dependent polynomial in
the smaller formula size costs $2^{o(k)}$ at fixed settings. All
work on the original input has a common polynomial degree.
This proves part (i) of Theorem~\ref{A:thm:main}.

\step{A shared budget for vertices and equations}
The same search proof allows deletion of variables and removal of
equations $z_u\oplus z_v=b_{uv}$ on distinct vertices, with both kinds of deletion charged
one in a common budget. Use a private path of length two for zero
and three for one with ordinary bipartite coloring. Designate one
internal vertex per equation as its deletion bit and protect the
other internal vertices. If an endpoint disappears, the remaining
pieces impose no relation on another endpoint. The designated bit
can still be chosen when a local rule requires it.
\section{A quantitative bound from the same exchange}\label{A:sec:quant}
The qualitative search proof used linear lists and three indicators
per site. At a faster enumeration rate the lists can be larger by a
power of a logarithm. We show how to check them by recording
\emph{changes} of state in one fixed traversal. In this section the
list of locations is large, but a certificate has only $O(k+1)$
records. The traversal argument adapts \dfscredit. The
combination below gives a separate quantitative version of
Theorem~\ref{A:thm:main}.

\step{The width in the SAT call}
For $v$ occurring variables, width $w$ and input formula
$F$, the variable-count part of Theorem~\ref{hyp:sat}
gives deterministic decision time
\begin{equation}\label{A:eq:Q}
   2^{O(w^2 v\log\log(v+4)/\sqrt{\log(v+2)})}|F|^{O(1)} .
\end{equation}
The absolute constant in~\eqref{num:width} matters here,
since $w=O(\log\log(k+16))$ can grow. This is the input
called Assumption~4.2 in~\cite{after}. We use
\cite[Theorem~1]{hw:claude} directly. The last corollary
gives a separate route using only a fixed clause width.

\begin{theorem}[Quantitative search]\label{A:thm:quant}
For each fixed language passing the increase test, vertex and
edge two-terminal separation, Odd Cycle Transversal and Edge
Bipartization admit deterministic decision and witness recovery
in time
\[
      2^{O_\Gamma((k+1)(\log\log(k+16))^4/
                        \sqrt{\log(k+2)})}\,N^{O_\Gamma(1)}.
\]
The same assertion holds for the unit-cost mixed parity model
of Section~\ref{A:sec:search}. In particular this includes the
ordinary graph problems with no side constraints.
\end{theorem}

\begin{lemma}[Changing the stopping scale]\label{A:lem:scale}
In Theorem~\ref{A:thm:exchange} set
$L=\lceil\log(K+2)\rceil$. For each fixed integer $s\ge1$
we may construct lists of size $O_s(K L^{D_s})$ in total time
$2^{O_s(K/L^s)}N^{O(1)}$ with the same coverage. Here $D_s$ is
a constant. The conclusion applies to the simultaneous cut lists
of Theorem~\ref{A:thm:cut} with $O(K)$ ports.
\end{lemma}
\begin{proof}
Use the symbols $C,d,\beta$ of the exchange theorem. At every
scale take $H=L^{s+3}$, and choose the same dyadic density range
as before, so $1/\rho=O(H^{\beta+1})$. Stop below scale
\[
       a_0=8+\left\lceil d\big((\beta+1)(s+3)+s+4\big)\log L\right\rceil .
\]
Increase the cutoff by an absolute constant if necessary, and
handle bounded $K$ directly. The step removing a batch uses
only $H\ge2$, the stated relation to $\rho$, a container of size
at most half the ground, and $\rho |U|$ sufficiently large.
These all hold whenever the current scale is at least $a_0$.
If there is no such scale, the ground itself meets the size bound.

There are $O(L)$ scales since the initial reduced ground is
polynomial in $K$. The same limits on pins and exceptions apply
at each scale. Their total encoding length is at most
\[
       O\!\left(\frac K H \sum_{a\le O(L)}(a+\log H)\right)
                         +L^{O_s(1)}
       =O_s(K/L^{s+1})+L^{O_s(1)} .
\]
The analogous sum for container choices is at most
\[
   O\!\left(KH^{\beta+1}
       \sum_{a\ge a_0}(a+1)2^{-a/d}\right)+L^{O_s(1)}
   =O_s\!\left(K(1+\log L)/L^{s+4}\right)+L^{O_s(1)} .
\]
There are only polynomially many rounds in $L$. Menu choices,
ceiling effects and sample-space descriptions therefore still
cost $L^{O_s(1)}$ bits in total. For fixed $s$ this is
$O_s(K/L^s)$. The work on the original input is a polynomial
factor outside the branching bound. The final list has length at
most $(2^{a_0}+1)K$. For cuts the initial deterministic cut cover
is unchanged, so the required polynomial ground bound holds.
\end{proof}

\begin{lemma}[A larger list in the original budget]\label{A:lem:qpool}
Let $t=k+2$, $L=\lceil\log(t+2)\rceil$. Supply a boundary $M$
of size at most $k+2$ leaving a legally colored remainder.
Include both terminals in $M$ for separation. One can produce
lists $P\supseteq M$ of size $O_\Gamma(tL^{C_0})$ in total time
$2^{O_\Gamma(t/L)}N^{O_\Gamma(1)}$, where $C_0$ is a constant
and one list supports a solution whenever one is affordable.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{S:lem:positive} with allowance $t$ and
$j=\lceil t/L^2\rceil$. At fixed rule width $r$ the cost exponent
is $O_r(t\log L/L^2+\log(t+2))$ and $|A|=O_r(tL^{2(r-1)})$.
Protect the rigid sites outside $A$ as before. In
Lemma~\ref{A:lem:net} use $T=A\cup M$ and set
$K=\max\{t,|T|\}$. This changes the list construction's scale,
not the actual deletion budget. We have $O(K)$ ports and
$K=O_r(tL^{2r})$. In Lemma~\ref{A:lem:scale} choose $s=2r+2$.
Since $\log(K+2)\ge\log(t+2)$, the resulting exponent is
$O_r(t/L^2)$, and the resulting size is $O_r(tL^{C_0})$ after
enlarging $C_0$. Add the boundary $T$ to the cut lists.
The same minimum-extension argument supplies coverage.
\end{proof}

\subsection{A depth-first search with four states}
Here the boundary used for \emph{verification} is the original
$M$, even if the set $T$ used in discovery was much larger.
Work in the vertex model of Section~\ref{A:sec:main}. Fix one
$P$ given by Lemma~\ref{A:lem:qpool}. Use the parity equations
on $P$ obtained by eliminating $G-P$ as in
\eqref{A:eq:pair}. Keep the original side constraints with
unlisted deletion bits set to zero. Let $b$ be the baseline
coloring of $G-M$.

On $P-M$ switch each color by $b(v)$. Every constraint between
two such surviving vertices now requires equality. For a direct
edge this follows from the baseline coloring. For a projected
equation the baseline extends through the eliminated component
itself, so it satisfies that equation too. In particular a
contradictory self-pair cannot occur wholly inside $P-M$.
Keep the switched signed constraints incident with $M$.
The side rules still test only deletion bits.

Compute a depth-first search forest of the undirected equality
graph on $P-M$, and add a virtual root over its roots. The virtual
edges impose no constraints. Every equality edge has comparable
ends in this rooted tree. Use the preorder. Call the vertices of $P\setminus M$ ordinary sites.
A \emph{run} is a consecutive interval in preorder bearing a
common state. A description partitions the preorder into runs,
called records, with the following four possible states,
\[
 \mathsf D\ \text{(deleted)},\qquad
 0,\ 1\ \text{(fixed flip)},\qquad
 \mathsf F\ \text{(free subtree)} .
\]
The boundary retains its ordinary deletion or color choices.

\begin{lemma}[Few runs]\label{A:lem:runs}
Every solution with $b_0$ ordinary deletions admits such a description
with at most $7b_0+1$ consecutive records in preorder, taking each
$\mathsf D$ record to have length one. Whether an arbitrary
description extends to a solution, apart from the total price,
can be tested by polynomially many predicates on constantly
many predetermined positions.
\end{lemma}
\begin{proof}
Remove the deleted sites and the virtual root from the tree.
Each remaining tree component has a common actual flip. A
component containing a parent of a deleted site is given that
fixed flip. Every other component is an entire descendant
subtree and may be marked $\mathsf F$. At most $b_0$ components
receive fixed flips, by charging each one to a distinct deleted
child. There can be arbitrarily many free components.

Initially paint the whole preorder $\mathsf F$. Visit the fixed
component roots and the deleted vertices together in order of
increasing depth. At a fixed root paint its descendant interval
with its flip. At a deletion reset its descendant interval to
$\mathsf F$ and then paint its singleton $\mathsf D$. The last
write at a surviving vertex therefore comes from its own fixed
component root, the deleted parent of a free subtree, or the
initialization. There are at most $b_0+2b_0$ interval writes
after initialization. Each creates at most two run boundaries,
and splitting consecutive deletions into singletons adds at
most $b_0$ records. The final count is at most
$1+2(3b_0)+b_0=7b_0+1$.

For an arbitrary description require downward closure of free
states on every tree edge. Treat the virtual root as nonfree.
Check all constraints between retained fixed states or boundary
vertices directly. Each incidence from a retained fixed or boundary
vertex into a free site requires a particular flip at the free end.
For any two such potential incidences with free ends $u,v$, require
agreement of the demanded flips when their lowest common ancestor
is free. Include the case $u=v$. The ancestor is computed from the
fixed tree, so the predicate reads at most five positions.

Two free sites are in the same maximal free subtree exactly when
their lowest common ancestor is free. No equality edge joins
different maximal free subtrees by depth-first search. Choose the
required common flip in each subtree, or either flip when there
is no requirement. This satisfies every equation. The original
side rules and protection tests each have bounded scope and read
the state $\mathsf D$ as one. Conversely the construction from a
true solution satisfies these tests. No assumption of a canonical
coloring of the free subtrees is used.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=.75cm,y=.60cm]
 \foreach \a/\b/\txt/\clr in {0/3/0/ink,3/4/D/rust,4/9/F/ocean,9/10/D/rust,10/12/1/ink,12/16/F/ocean}{
  \fill[\clr!9] (\a,0) rectangle (\b,1.35);
  \draw[\clr] (\a,0) rectangle (\b,1.35);
  \node[text=\clr] at ({.5*(\a+\b)},.67){$\mathsf{\txt}$};
 }
 \foreach \x in {0,5,10,15,16}{\draw[dim,dashed] (\x,-.45)--(\x,1.87);}
 \node[text=dim,font=\small] at (8,-1.0){Preorder positions grouped into blocks};
\end{tikzpicture}
\end{center}
\figcap{One free run can include many subtrees whose colors are
chosen independently. The ancestor test distinguishes them. A block
boundary may split a run but cannot invalidate a position test.}

\subsection{A short formula for the record endpoints}
\begin{proof}[Proof of Theorem~\ref{A:thm:quant}]
Let $m=|P-M|$. Split the preorder into blocks of length
$B=\lceil L^{C_0+4}\rceil$, shortening the last block. There are
$q=O(1+t/L^4)$ blocks. Guess the number of records in each nonempty
block, between one and its length, with sum at most $7k+1+q$.
The preceding lemma gives a covering choice. The exponent of
this enumeration is $O(q\log(B+1))=O_\Gamma(t/L)$, with bounded
parameters handled directly.

For a block of length $\ell$ with $a$ records, store a binary
endpoint $e_j$ and a two-bit state $\sigma_j$ for each record.
With the convention $e_0=0$, require
\[
 0=e_0<e_1<\cdots<e_a=\ell,\qquad
           \sigma_j=\mathsf D\ \Longrightarrow\ e_j=e_{j-1}+1 .
\]
A position $p$ belongs to the unique record $j$ with
$e_{j-1}<p\le e_j$. To check a predicate, enumerate
one potential owner in the known block of each participating
position. Read its state, its endpoint and the preceding endpoint.
Forbid exactly those patterns in which each chosen owner really
owns its specified position and the predicate fails. If an owner
or a field is repeated use the same bits. The number of positions
per predicate is fixed. Every tested word therefore has
$O_\Gamma(\log L)$ bits, and grounding these tests and all invalid
field values takes a fixed polynomial. No bit is allocated per
query or per site of the long preorder.

Include the $O(t)$ boundary fields and a linear number of adder
gates to count singleton $\mathsf D$ records and deleted boundary
vertices. The resulting formula has $O_\Gamma(t\log L)$ variables
and width $O_\Gamma(\log L)$. In~\eqref{A:eq:Q}, the width,
variable count and logarithmic numerator contribute respectively
\[
       O_\Gamma((\log L)^2)\cdot O_\Gamma(t\log L)
         \cdot O_\Gamma(\log L)=O_\Gamma(t(\log L)^4).
\]
The denominator has order $\sqrt L$ at the padded variable count.
One can pad the variable count to its stated bound with fixed
variables. Detection of an accepting assignment by pinning, and the
list and block enumerations, fit this bound.

For initialization use the same compression on successive
vertex prefixes of the ordinary bipartization instance with all
side conditions temporarily dropped. The previous repair plus
the next vertex gives $M$. A failed prefix excludes the final
instance. For separation take $M=\{s,t\}$. Restore the actual
protections and rules in the final call. For edge or mixed inputs
use exactly one designated deletion vertex per soft equation and
the paths already described in Section~\ref{A:sec:search}.
The selected bits determine the original purchases with no cost
increase. This completes the proof.
\end{proof}

\begin{corollary}[Keeping the SAT width fixed]\label{A:cor:fixedwidth}
Using only the fixed-width algorithm of
\cite[Theorem~1.1]{tensor}, for every
fixed $0<\gamma<1/2$ the same search problems admit time
$2^{O_{\Gamma,\gamma}((k+1)/\log^\gamma(k+2))}N^{O_{\Gamma,\gamma}(1)}$.
\end{corollary}
\begin{proof}
Choose a fixed $0<\eta<1/2-\gamma$. Express each endpoint using
a constant number of digits in radix $\lceil L^\eta\rceil$.
Give each digit a one-hot encoding with pairwise exclusions
and a linear-size OR chain for existence. A forbidden pattern
now lists one chosen value per digit, so every clause has fixed
width. There are $O_{\Gamma,\eta}(tL^\eta)$ variables. The resulting
exponent is $O_{\Gamma,\eta}(tL^{\eta-1/2}\log L)$, as required.
\end{proof}

Thus the linear-list argument needs only decision at fixed
width. The sharper exponent in Theorem~\ref{A:thm:quant}
uses the uniform width dependence, while the last calculation
avoids that dependence.
\section{Independent deletions encode a clique}\label{A:sec:independent}
The lower bound in Theorem~\ref{R:thm:barriers} allowed arbitrary
scopes. Independence only permits a conflict on endpoints of a graph
edge. This restriction needs its own reduction.

Independent OCT is fixed-parameter tractable~\cite{marx}. We give a
reduction addressing its finer dependence on $k$. For a graph $J$ on
$n\ge2$ vertices and $2\le q\le n$, put $h=\lceil\log n\rceil$.
Use left and right variables $L_i,R_i$ for $1\le i\le q$ with domain
$V(J)$. Between $L_i,R_i$ forbid unequal values. Between $L_i,R_j$
for $i<j$ forbid every ordered pair of nonadjacent values, including
equality. Satisfying choices are exactly ordered $q$-cliques in $J$.

\begin{theorem}[Independent separators and transversals]\label{ind:reduction}
From $(J,q)$ we can construct in polynomial time equivalent
instances of independent vertex separation and Independent OCT
with budget $k=2q(h+1)$. The separator instance can be bipartite
with the two terminals on the same side and no other protections.
The OCT instance comes with an independent solution of size
$k+1$ and an ordinary solution of size $4q\le k$.
\end{theorem}

\begin{proof}
\step{A separator with independent choices}
Build a graph with protected vertices $s,t$. Each of the $2q$ variables
gets a full binary tree of height $h$ rooted at $s$. Only the root
is shared. All tree vertices are protected. Label its leaves with
the $n$ possible values, padding by repetitions. Insert a deletable
gate on each tree edge. Join the two sibling gates at each parent.
For each leaf $u$ add a fresh deletable output $o_u$ and the path
$u,o_u,t$. Join outputs for every forbidden pair of labels between
the relevant trees, including every padded occurrence. Set
\[
                            k=2q(h+1).
\]

A satisfying assignment chooses a leaf in each tree. Let $P$ be the root-to-leaf path to its chosen leaf $u$.
If $g$ is a gate, denote the other gate at its parent by
$\bar g$. In this tree delete
\[
                 \{o_u\}\ \cup\
                 \{\bar g:g\text{ is a gate of }P\}.
\]
This costs $h+1$ per tree. No sibling pair is selected and the
chosen outputs correspond to compatible labels, so the union
is independent and has cost $k$. Until a first
output is reached, the only reachable leaf of each tree is the
chosen one. Its output has been deleted. Hence no path reaches $t$,
even with the edges between outputs.

Conversely, from every reachable internal tree vertex at least one of
its two gates survives by independence. Thus a leaf is reachable in
each tree and its output must be deleted by any independent separator.
Choose such a leaf in each tree. Their deleted outputs are independent,
so the labels violate no forbidden pair.

\closingpiece{292pt}
\step{Making the separator graph bipartite}
Color the two gates of each sibling pair oppositely and give outputs
the color of their variable's side. Color every protected vertex zero.
Subdivide every monochromatic edge once by a fresh protected vertex
of the other color. All edges between deletable vertices already join
different colors and remain direct. Thus connectivity between surviving
old vertices and independence of any deletion set are preserved.
The new graph is bipartite with $s,t$ on the same side.

For the separator problem one can also dispense with all protections
other than the two terminals. Give each other protected vertex $k+1$
independent twins with identical external neighborhoods and make the
adjacencies between groups complete whenever the originals were adjacent.
The graph remains bipartite. Every feasible deletion leaves a
representative of each group. Restricting to these representatives
gives a protected solution and expanding the groups preserves separation.
For the next reduction we keep the protected version.

\step{Turning separation into bipartization}
Add the edge $st$. A surviving path from $s$ to $t$ had even length
and now closes an odd cycle. If there was no such path, flip the
component of $t$ to color the added edge. Finally replace each
protected vertex by $k+1$ independent twins, replacing each edge by
the complete join of its endpoint groups. A protected-instance
solution extends by copying colors. Conversely at least one twin
per group survives any $k$ deletions. Restrict to one representative
per group and the surviving unprotected vertices. The deleted singletons
are independent and solve the protected instance.

\paragraph{Two supplied solutions.}\label{ind:supplied}
The $k+1$ twins of $s$ form an independent OCT on
every output. Removing that group deletes all copies
of the added edge, leaving a blow-up of a bipartite
graph. There is also an ordinary OCT of size at most
$4q\le k$. In every selector delete both gates
immediately below the root. Before adding $st$ this
separates the terminals, and the same coloring argument
applies after blowing up the protected groups. The
sibling gates are adjacent, so this second choice
would violate independence. A clique gives an
independent solution disjoint from the supplied twins
of $s$, using just gates and outputs. Thus both
witnesses can be provided to the algorithm. In
particular, if the budget is part of the input but
the parameter is only the size of a supplied ordinary
OCT, Independent OCT is $\mathsf{W[1]}$-hard since
that size is bounded by $4q$.

All steps have polynomial size and construction time, and
$k=O(q\log(n+2))$. An effective subexponential algorithm in this
budget would solve Clique in $f(q)n^{O(1)}$ time by the logarithmic
parameter argument of Koana and Kumabe~\cite[Lemma~3.1]{logclique}.
Indeed beyond a computable threshold depending on $q$, take the
exponent coefficient small enough that the exponential factor is
at most $n+2$. Below it the factor is bounded in terms of $q$.
Applying the disjoint-union argument of Theorem~\ref{R:thm:barriers}
to the \emph{Clique inputs} also gives the stated compression
implication. This proves the final claim of Theorem~\ref{A:thm:main}
and the reduction in Theorem~\ref{main:ind} (there $t=q$).
\end{proof}
\section{Preserving the source-closest minimum cut}\label{val:setup}
A path of $n$ deletable vertices between two protected terminals
has $n$ minimum cuts and no compulsory vertex for $n>1$. In some
applications the replacement must be a \emph{particular} one of
these cuts. We now give a stronger version of the list result for
which we can always take the first cut. This will also allow the
ports to be specified by algebraic conditions. The construction in
this section is independent of the SAT algorithm.

We use the directed network of Section~\ref{A:sec:cuts}. An ordinary
vertex of unit cost will be called a gate. The source ports have
indegree zero and the sink ports have outdegree zero. They are
protected. We may shortcut through protected internal vertices,
and we set aside queries having an active direct source-to-sink
arc. These queries have no finite solution. Split each gate $v$
into an input $v^-$ and output $v^+$ joined by a unit arc.
All other arcs have capacity larger than the number of gates.
Add a supersource and supersink attached to the active ports.
For a fixed query the inclusionwise smallest minimum source shore
$R$ exists by submodularity. Put
\[
         U=\{v:v^-\in R\},\qquad W=\{v\in U:v^+\notin R\}.
\]
This defines the source-closest minimum cut $W$. The shore $R$
is precisely the set reachable after its outgoing unit arcs have
been deleted. Otherwise the reachable part would be a smaller
minimum shore.

\closingpiece{175pt}
\begin{theorem}[Closest cuts under polynomial activation]\label{val:main}
For each port give a rational polynomial of degree at most a fixed
$d$ in $m$ common variables. Activate a port when its polynomial
is nonzero. Let $t=k+m+2$. There are deterministic algorithms
with the following guarantees, simultaneously over all real
assignments with minimum cut value at most $k$.
\begin{enumerate}
\item In polynomial time one can find a set of at most
\[
                H=(k+1)^2\binom{m+2d}{2d}
\]
gates containing the entire closest cut of every such assignment.
\item At every fixed rate $\epsilon>0$ one can construct lists of
$O_{\epsilon,d}(t)$ gates each in total time
$O_{\epsilon,d}(2^{\epsilon t}N^c)$. For every such assignment
some list contains its entire closest cut. The exponent $c$ is
independent of the rate.
\end{enumerate}
\end{theorem}

The first part will be used before the second. It reduces the order
of the network to a polynomial in $t$, so quasipolynomial arithmetic
on the network can be charged to the exponential rate. In the second
part an undirected edge can be represented by the two opposite
arcs.

\paragraph{How to recognize the closest cut.}
There are three sets of gates to distinguish. A forward
linkage computation detects the inputs reachable up to the cut.
A reverse calculation distinguishes the last reachable gates
from those strictly before them. For the latter distinction we
give each reverse step a factor of a formal variable $z$. The
construction below has the following effect at a fixed activation.
\[
 \begin{array}{lll}
 \text{gate}&\text{forward test}&\text{reverse contribution}\\ \hline
 v\notin U&\text{zero}&\text{irrelevant}\\
 v\in U\setminus W&\text{nonzero}&
              \text{in the span of the cut with a factor }z\\
 v\in W&\text{nonzero}&\text{independent at leading order}
 \end{array}
\]
We first formalize the last column, then construct the linkage
representations. The polynomial-size construction uses blocks
of columns with an explicit allowance for rank loss. The
linear-list construction uses the exact scalar version on the
smaller ground.

\subsection{Distinguishing a column by its order of vanishing}
Let $F$ be a field of characteristic zero, $L=F(z)$, and let
$\mathcal O$ be the rational functions in $z$ that are regular at
zero, that is, those admitting a denominator nonzero at $0$.
The order of a nonzero rational function is the multiplicity
of zero in the numerator minus its multiplicity in the denominator.
For a column matrix $D=(v_i)$ over $L$ write
\[
  \Lambda(D)=\sum_i\mathcal O v_i,\qquad
  \overline\Lambda(D)=\Lambda(D)/z\Lambda(D).
\]
The second space is over $F$ since $\mathcal O/(z)=F$.
We omit the argument when the matrix is clear. Say that $i$ is exposed if its image
is outside the span of the other images. This quotient records
relative orders of vanishing. For example, the columns
$z^2,z^3,\ldots,z^{n+1}$ generate $z^2\mathcal O$, and only the
first has a nonzero image in $z^2\mathcal O/z^3\mathcal O$.
Evaluating every column at zero would lose this information.

\begin{lemma}[Choosing a basis regular at zero]\label{val:pivot}
From a matrix $D$ of such columns one can select
$\operatorname{rank}_L D$ original columns forming an
$\mathcal O$-basis of $\Lambda$. In these coordinates reduction
is evaluation at zero. For rational functions over $\mathbb Q$
in a fixed number of public indeterminates the algorithm takes
polynomial bit time in the dimensions, degrees and coefficient
bit lengths.
\end{lemma}
\begin{proof}
Pivot at a nonzero entry of smallest order at zero. Subtract
multiples of the pivot column to clear the pivot row. All the
multipliers are regular at zero. Continue on the remaining
matrix. The chosen original columns generate the module, by
induction, and are independent over $L$. In particular the reduced
space has dimension equal to the rank over $L$.

A common denominator can first be cleared. Multiplying every
column by the same nonzero rational function is an isomorphism
onto the new module and induces an isomorphism on reductions.
At each elimination step the residual entries are ratios of
bordered minors to a pivot minor. These can be recalculated
directly. The degrees and coefficient bit lengths of the minors
are polynomially bounded by the determinant formula. For a fixed
number of public variables, interpolation on a product grid
computes all required coefficients in polynomial time. The final
coordinates have the same bounds by Cramer's rule.
\end{proof}

We will sometimes select an index if \emph{one} of its
columns passes a test. Write $F'((z))$ for the field of
formal Laurent series over an extension $F'$ of $F$.
A series is regular when it has no terms of negative
degree. Write $[z^0]$ for its constant coefficient.

\begin{lemma}[Algebraic selection]\label{val:select}
Let $r,m=O(t)$. Each index $i$ has a finite list of columns
$v_{ia}(z,x)$ of height $r$. Their entries are polynomials
in $m$ hidden variables $x$, of total degree at most a fixed
$D\ge1$, with coefficients in $L=F(z)$. A set $A$ qualifies
if at some substitution $x=\alpha$ in $F'((z))$ there are
linear forms $\lambda_i$ over this field for $i\in A$ with
the following properties.
\begin{enumerate}
\item Every $\lambda_i(v_{ja}(z,\alpha))$ is regular.
\item Its constant coefficient vanishes for $j\ne i$.
For $j=i$ at least one choice of $a$ gives a nonzero
constant coefficient.
\end{enumerate}
For $1\le q\le t$ we can deterministically cover every
qualifying set by lists of size $O(t(t/q)^D)$ in time
$2^{O(q\log(2t/q))}\poly(N+t)$, in the bit model of
Lemma~\ref{val:pivot}. A single polynomial-time list of
size at most $r\binom{m+D}{D}$ also suffices.

In particular, for one column per index and an ordinary
substitution independent of $z$, the exposed indices of
the specialized module qualify together.
\end{lemma}
\begin{proof}
For the last assertion choose a functional on the reduced
space which takes value one at the exposed column and
zero at all others. In the basis of Lemma~\ref{val:pivot}
lift its coordinates to constants and extend it off the
span. Its values on all columns are regular with the
specified constant coefficients.

\step{Generate bases before forgetting the column choices}
Start with the empty product at level zero. At level $j$
consider the coefficient arrays in $x$ of
\[
     v_{i_1a_1}\wedge\cdots\wedge v_{i_ja_j}.
\]
Retain an $\mathcal O$-basis of the generated module by
Lemma~\ref{val:pivot}. It suffices to extend each retained
product of level $j-1$ by every input column. Exterior
multiplication by that column is $\mathcal O$-linear on
coefficient arrays, so these extensions span all products.
Allow repetitions of an index in this calculation, even
if the column choices differ. The procedure avoids a
separate enumeration of all choices for a large set of
indices.

\step{Which sets are covered}
Record the underlying $j$-sets of distinct indices of
retained products. For a qualifying $A$ and any $I\subseteq A$
of size $j$ apply the following map after substitution.
\[
       v_{i_1a_1}\wedge\cdots\wedge v_{i_ja_j}
        \longmapsto
        \det\bigl(\lambda_i(v_{i_ha_h}(z,\alpha))\bigr)_{
                    i\in I,\,1\le h\le j}.
\]
The determinant is regular. Its constant coefficient vanishes
unless the indices are precisely $I$, since a missing index
gives a zero row after reduction. For some product on $I$
the reduced determinant is diagonal up to permutation and
nonzero. The expansion of that product in the retained basis
uses coefficients in $\mathcal O$, so one retained product
also has nonzero reduced determinant. Thus every such $I$
is recorded. This argument takes constant terms only after
applying the forms. Individual hidden values may have poles.

\step{Size and time}
Keep the computed bases for extension. In a separate family
of recorded sets discard any set missing a retained immediate
predecessor, working upwards. This gives downward closure
without losing a subset of a qualifying set. At level $j$
the number of basis products is at most
\[
        \binom rj\binom{m+Dj}{Dj}
              \le (C t/j)^{(D+1)j}.
\]
The empty set starts the family. Through level $q$ the
dimension bounds, successive exterior products and exact
elimination cost $2^{O(q\log(2t/q))}\poly(N+t)$ as in
Lemma~\ref{S:lem:basis}. Each retained product uses
original columns, so its public degrees and coefficient
lengths are bounded by the product expansion and the
minor bounds of Lemma~\ref{val:pivot}. Apply
Lemma~\ref{lc:containers}, or take just the indices at
level one for the single list. For linear lists at any
fixed rate take $q=\lceil\delta t\rceil$ with $\delta$
sufficiently small.
\end{proof}

\begin{corollary}[First active entries]\label{val:first}
Suppose $O(t)$ ordered lists have altogether polynomially many
entries. Whether an entry is active is the nonvanishing of a given
polynomial of bounded degree in $O(t)$ common hidden scalars.
At every fixed rate in $t$ one can construct linear-size sets
of entries such that, for each assignment, one set contains the
first active entry of every nonempty active list.
A single set of size $t^{O(1)}$ with this property
can be found in deterministic polynomial time.
\end{corollary}
\begin{proof}
For the $j$th entry of list $i$, with activation polynomial $p_{ij}$,
use the column $e_i z^j p_{ij}(x)$. After specializing the scalars
the first nonzero column on each coordinate generates the entire
module on that coordinate. All later columns vanish in its reduction.
Use the two list bounds of Lemma~\ref{val:select}.
Apply Lemma~\ref{val:select}. The same proof with a matrix in place
of the unit vectors exposes its greedy basis if the distinct exponents
increase in the prescribed column order. Each skipped column is then
a combination of earlier pivots with coefficients divisible by $z$.
\end{proof}

\subsection{A reachability test and a transfer toward the sinks}
Write $\lambda=|W|$. Use $k+1$ copies of each port as in
Lemma~\ref{A:lem:cover}. In the forward unsplit network add a
sink-only copy $v^*$ of each gate with the incoming neighbors
of $v$. Denote by $r_f(X)$ the maximum number of disjoint paths
from active source copies to $X$. We have
\begin{align}
 r_f\bigl(W\cup\{v^*:v\notin U\}\bigr)&=\lambda,\label{val:outside}\\
 r_f\bigl(W\cup\{v^*\}\bigr)&=\lambda+1\quad(v\in U).\label{val:inside}
\end{align}
Indeed $W$ blocks all the first targets, and $\lambda$ disjoint
paths reach $W$. The second equality is the input test
of~\eqref{A:eq:input}. A separator of size $\lambda$ to the enlarged
target cannot spend a unit on $v^*$, and a minimum separating $W$
must have a source shore containing $R$. Hence it cannot block the
extra target at a reached input.

A reverse representation will have columns $B_v(z)$, one for
each gate. In the scalar case a column is a vector. In the block
case it is a matrix with $b$ columns. The rows are grouped by
sink copies, each with its own unit block. Inactive sink rows
are set to zero. We require the recurrence
\begin{equation}\label{val:recurrence}
               B_v(z)=z\sum_{v\to u} B_u(z)C_{vu}
\end{equation}
for constant $b\times b$ matrices $C_{vu}$. Ports on the right
hand side are sinks. Since the coefficient matrix on gates is
the identity at zero, the system has a unique rational solution.
For $v\in U\setminus W$ every ordinary successor belongs to $U$
and every sink successor is inactive. Solving on $U\setminus W$
therefore gives
\begin{equation}\label{val:drop}
       \Lambda(B_v)\ \subseteq\
                  z\sum_{w\in W}\Lambda(B_w) \qquad (v\in U\setminus W).
\end{equation}
The inverse on this subsystem is regular at zero. Every contribution
from $W$ uses at least one factor of $z$. Cycles cause no difficulty.

For intuition take exact scalar linkage representations, with a
forward representation independent of $z$. By~\eqref{val:outside}
and~\eqref{val:inside} there is a functional $\ell$ on its columns
that vanishes on $W$ and the copies outside $U$ and is nonzero
on each copy in $U$. Write $F_{v^*}$ for the forward copy column.
The columns
\[
                      \ell(F_{v^*}) B_v(z)
\]
expose precisely $W$. Columns outside $U$ vanish. Those of $W$
are independent by a linkage from $W$ to active sinks. All other
columns vanish in the quotient by~\eqref{val:drop}. In particular
the functional must be independent of the variable $z$ used for
the reverse representation.

\subsection{Representations with a prescribed zero pattern}\label{val:matrix}
We give the details of the polynomial-time construction. This uses
the multiplicity method of Koana and Kumabe~\cite[Section~4.2]{cover},
with a square truncation over the rationals. For a network with
terminal sinks take one row group per nonterminal $v$ and one column
group per vertex. Allow an entry at $(v,u)$ exactly when $u=v$ or
$v\to u$. All other entries are zero. Let $n_0$ bound the total
number of row and column groups.

\begin{lemma}[Rank loss on a matched block submatrix]\label{val:blocks}
For any positive polynomially bounded $b$, the allowed positions
can be filled in polynomial time with invertible rational $b\times b$
blocks so that a square group submatrix admitting a perfect matching
has rank at least its scalar order minus $e=2n_0^2$.
\end{lemma}
\begin{proof}
Assign pairwise distinct points $\alpha_u,\beta_v$ in
$\{1,\ldots,n_0\}$ to the columns and rows. Put $H_0=n_0(b+n_0)+1$.
At an allowed position use as columns the first $b$ Taylor
coefficients at $\beta_v$ of the polynomials
\[
                 (x-\alpha_u)^{H_0} x^j,\quad 0\le j<b .
\]
Translation on polynomials of degree less than $b$ is invertible.
So is multiplication by $(x-\alpha_u)^{H_0}$ modulo
$(x-\beta_v)^b$, proving block invertibility.

First keep $b+2n_0$ Taylor coefficients per row. Suppose a
dependence has $s$ nonzero column groups in the matched submatrix.
Each such group defines a nonzero polynomial
$P_u=(x-\alpha_u)^{H_0}Q_u$ with $\deg Q_u<b$.
The Wronskian of $a$ independent polynomials of degree at most
$H_0+b-1$ is nonzero and of degree at most $a(H_0+b-1)$.
For nonvanishing, choose a basis with distinct leading degrees
and use the Vandermonde determinant of the falling factorials of
those degrees. If their span contains a nonzero polynomial
vanishing to order $j$ at a point, use it in a basis. The Wronskian
then vanishes to order at least $j-a+1$ at that point.

If the $P_u$ span dimension $a<s$, apply the last observation
at $a+1$ distinct column points. It would give
$(a+1)(H_0-a+1)\le a(H_0+b-1)$, contrary to the choice of $H_0$.
Thus the $s$ polynomials are independent. In each of the $s$
matched rows the sum of polynomials for the incident remaining
columns is nonempty and hence nonzero. It vanishes to order
at least $b+2n_0$ at the row point. Counting at the row and
column points gives
\[
     s(H_0-s+1)+s(b+2n_0-s+1)\le s(H_0+b-1),
\]
which is impossible. Discarding the last $2n_0$ scalar rows per
group loses at most $2n_0^2$ in rank. The entries have polynomial
bit length.
\end{proof}

Multiply each off-diagonal block by $z$. Solve for the nonterminal
columns in a matrix of right-kernel vectors normalized to the
identity on the terminal coordinates, transposing the resulting
array. This is possible since the diagonal blocks at zero are
invertible. Solving one row equation for its diagonal block gives
exactly~\eqref{val:recurrence}. Multiplying the block rows indexed by
sink copies by their respective activation scalars implements the
active subset, with any nonzero row multipliers allowed. The forward
network uses the analogous construction with arcs reversed, the
test copies included and a separate indeterminate $y$.

\begin{lemma}[Rank bounds from paths and separators]\label{val:ranks}
The concatenated blocks of a set $A$ of vertices linkable to
distinct active terminal sinks have rank at least $b|A|-e$. If a
set of $\lambda$ vertices separates $A$ from the active sinks,
their rank is at most $b\lambda$. In the second assertion either
endpoint can belong to the separator.
\end{lemma}
\begin{proof}
First take $A$ to consist of nonterminals. If there are $q$ terminal
sinks in all, extend the paths to a collection of $q$ disjoint
paths by adding unused terminals as trivial paths. Write $J$
for the set of starting vertices, including the inactive terminals.
Match each nonterminal row to the next vertex on its path, or to
itself if unused. The matched columns are precisely the complement
of $J$. At $z=1$, Lemma~\ref{val:blocks} gives rank deficiency at
most $e$ in the resulting square submatrix, and hence the same
bound over the rational function field. The kernel has dimension
$bq$, of which at most $e$ vanishes on restriction to $J$.
Dropping the unused active terminals can lose at most $b$ dimensions
per terminal. Quotienting by the unit blocks of the inactive
terminals therefore leaves at least $b|A|-e$ dimensions.
Terminals in $A$ themselves use trivial paths and are retained
in this argument.

For the upper bound keep the columns of the separator. All
nonterminal vertices reachable from $A$ before hitting it have no
access to an active terminal except through the separator. Solve
the recurrence on this set. Its columns are in the span of the
separator columns, proving the bound.
\end{proof}

\step{Exact scalar representations}
On a reduced network we can afford to make every matched minor
nonsingular. We give the specialization bound for the interpolation
of Gurjar et al.~\cite[Lemmas~21 and~23]{gammoid}. Let $n$ bound both
dimensions. On $n+n$ labels use the $T=n^{O(\log n)}$ weight functions
of Fenner, Gurjar and Thierauf (see~\cite[Proposition~14]{gammoid}), with
nonnegative integer weights at most $n^{O(\log n)}$. For each matchable
square subpattern some function isolates a unique minimum-weight
perfect matching. Indeed, complete the unused labels by a forced
matching with no cross edges and apply isolation to this graph.

For each $w$ put $2^{w_{ij}}$ in allowed positions and zero elsewhere.
If the minimum matching weight $h$ is attained once, the determinant
divided by $2^h$ is odd. Interpolate the $T$ matrices entrywise
at $1,\ldots,T$ and multiply by $(T-1)!$. This clears the Lagrange
denominators $\pm(i-1)!(T-i)!$. The resulting integer polynomials
have degree below $T$ and quasipolynomial coefficient bit length.
Each matched minor is nonzero at some interpolation point.

Let $\gamma$ be the maximum of one and all absolute entry coefficients. The sum
$\|p\|_1$ of absolute coefficients is submultiplicative by convolution.
Thus for every minor $D$ of order $r$ the Leibniz expansion gives
\[
     \|D\|_1\le r!(T\gamma)^r\le n!(T\gamma)^n.
\]
Set $a=2+n!(T\gamma)^n$. For a nonzero minor of degree $d$ the
leading term at $a$ has magnitude at least $a^d$, while the others
sum in magnitude to at most $(a-2)a^{d-1}$. Evaluating just the
entries at $a$ thus works for all minors in quasipolynomial bit time.

Every principal subsystem on nonterminals is invertible by its
diagonal matching. The proof of Lemma~\ref{val:ranks} with $b=1,e=0$
now gives a rational linkage representation. Normalization preserves
quasipolynomial bit lengths by Cramer's rule. For paths from sources,
reverse arcs and stop at the first source reached. For the transfer,
scaling off-diagonal entries by $z$ preserves all matched minors
by specialization at one.

\subsection{Limiting the number of rows}\label{val:projection}
For a matrix with rows numbered from zero, left multiplication by
the matrix
\[
             P_{ij}=(j+1)^i w^j,\qquad 0\le i<r,
\]
with a fresh public indeterminate $w$, preserves the rank of every
column set up to $r$. Indeed take $a\le r$ independent columns and
use the first $a$ rows of $P$. In the Cauchy--Binet expansion the
greedy basis of input rows has uniquely minimum sum of indices.
Scanning the rows in order picks as many rows as possible in every
prefix. Its sorted indices are therefore coordinatewise at most
those of any other basis. The coefficient at that smallest power
of $w$ is nonzero by the Vandermonde determinant. Sets of larger
rank retain at least $r$ independent columns. This argument applies
after any fixed real choice of activation scalars. Projection also
commutes with the recurrence, whose coefficient blocks act on the
right.

\begin{proof}[Proof of Theorem~\ref{val:main}]
Cap $k$ at the number of ordinary gates. Choose a common $n_0$
for the two networks after port replication and inclusion of the
test copies. Use $b>4e(H+1)$ in the block construction, with
$e=2n_0^2$. Use the forward transfer variable $y$, the reverse
variable $z$ and independent projection variables. Each projection
has $(k+1)b$ rows. In all reductions at zero the variable is $z$.
The other public indeterminates belong to the coefficient field.

\emph{One polynomial set.}
Apply the activation polynomials to the rows of the two
representations. For each gate $v$ form $D_v$ by taking the
$b^2$ columns of the tensor product of the projected forward test
block $F_{v^*}$ and the projected reverse block $B_v$. Expand
each column into its coefficient vector in the $m$ hidden variables.
Its degree in those variables is at most $2d$. The public matrix
has $b^2H$ rows. In the module $\Lambda$ of its columns compute
\[
       \Delta_v=\dim_F
          \frac{\Lambda}
           {z\Lambda+\sum_{u\ne v}\Lambda(D_u)}.
\]
This uses one common reduced space, computed by
Lemma~\ref{val:pivot}. A basis chosen from all the generators
after reduction must include at least $\Delta_v$ columns from
each $D_v$. Hence $\sum_v\Delta_v\le b^2H$. Keep all $v$ with
$\Delta_v\ge(b-e)^2$. Since $b^2H/(b-e)^2<H+1$, there are at most
$H$ of them.

We show that none of the required gates is lost. Fix the hidden
assignment and its $U,W$, and evaluate the hidden coefficients.
In the forward space quotient by the span of the blocks of $W$
and all test blocks outside $U$. Call the quotient $A$. By
\eqref{val:outside} and Lemma~\ref{val:ranks} the discarded span
has dimension at most $b\lambda$. By~\eqref{val:inside}, each
$v\in W$ retains at least $b-e$ forward dimensions. This quotient
is independent of $z$.

On the reverse side use the specialized module
$M=\sum_{w\in W}\Lambda(B_w)$. The cut is linkable to the active
sinks, so $\dim_F M/zM\ge b\lambda-e$ by Lemmas~\ref{val:ranks}
and~\ref{val:pivot}. Modulo the images of the other cut blocks,
$B_v$ contributes at least $b-e$ dimensions for every $v\in W$.
Let $M_{-v}=\sum_{w\in W\setminus\{v\}}\Lambda(B_w)$.
Evaluation and the forward quotient map the public module into
$A\otimes_F M$. Gates outside $U$ vanish, and those in
$U\setminus W$ map into $A\otimes_F zM$ by~\eqref{val:drop}.
After reduction there is consequently an induced map
\[
  \frac{\Lambda}{z\Lambda+\sum_{u\ne v}\Lambda(D_u)}
        \longrightarrow
     A\otimes_F\frac{M}{zM+M_{-v}} .
\]
Only $D_v$ contributes to the image. All $b^2$ pairs of its
forward and reverse columns occur. Its image is therefore the
tensor product of two spaces of dimension at least $b-e$.
This proves $\Delta_v\ge(b-e)^2$. This argument maps out of the
public module. It never assumes that an arbitrarily chosen pivot
basis survives specialization.

\emph{Lists at every fixed rate.}
Restrict deletion to the polynomial cover and shortcut paths through
all discarded gates. Coalesce source ports reaching the same first
retained gate by taking the sum of the squares of their activation
polynomials, and similarly at the sinks. A port reaching several
first gates contributes to each corresponding polynomial. Direct
port-to-port impossibilities can be checked separately. Over the
reals the new activation predicates express exactly the corresponding
disjunctions. Their degrees are still bounded by a constant.

A cut on the retained ground is feasible exactly when it was
feasible before shortcutting. Reachability of retained surviving
gates is preserved. The old closest cut $W$ remains available,
and its reachable surviving gates are contained in those of any
other available minimum. These reachable gates determine the
closest cut. In fact every unreachable initial gate and every
unreachable out-neighbor of a reachable gate must be deleted.
All other deletions would be redundant. This also shows that
shortcutting has retained the same closest cut for each query.

The new network has size polynomial in $t$. Use the exact scalar
representations and project to $k+1$ rows. Introduce $k+1$ additional
hidden coefficients for the forward functional $\ell$. The public
columns $\ell(F_{v^*})B_v(z)$ have bounded degree in the hidden
variables. For a fixed choice of the original activation variables
the forward functional can be chosen over a field containing the
forward and projection indeterminates, independently of $z$.
By~\eqref{val:drop} the whole closest cut is exposed.
Lemma~\ref{val:select} now gives the desired lists. The extra
quasipolynomial dependence on $t$ is $2^{o(t)}$. Fix the list
rate slightly smaller than $\epsilon$ to absorb it.
\end{proof}

\closingpiece{358pt}
\subsection{A consequence for deletable terminals}\label{val:terminals}
He, Li and Wahlstr\"om~\cite{DAGcuts} studied vertex cut sparsifiers
in directed acyclic graphs. The recurrence~\eqref{val:recurrence}
uses an order of vanishing instead of a topological order. We
apply it to the model in which all original
vertices, even terminals, are deletable at unit cost. In this
model no replication is needed for nonterminal coverage.

\begin{corollary}\label{val:st}
Let $S,T$ be vertex sets in a directed graph with unit vertex
capacities. For every $A\subseteq S$ and $B\subseteq T$ take the
source-closest minimum $A,B$ vertex cut, allowing its endpoints
to be deleted. The union of these cuts contains at most $|S||T|$
vertices outside $S\cup T$. In deterministic polynomial time we
can construct a containing set of this size outside the terminals.
\end{corollary}
\begin{proof}
An empty terminal side is immediate. Add one source port entering
each original source vertex and one sink port following each original
sink vertex. Keep the original vertices as ordinary gates. For any
query a packing of disjoint original paths uses distinct terminals
at both ends. Thus the two linkages of the closest cut use one
copy per terminal. For the forward test at $v\in W\setminus(S\cup T)$
a separator using a source port can replace it by its original
source gate. The only possible bypass of that initial gate would
be a test copy of the gate itself, and $v\notin S$. Consequently
\eqref{val:inside} still holds for every nonterminal requiring
selection.

Use the two block matrices with all ports present, without projection
and with no hidden coefficients. For the analysis of a fixed query
restrict the block rows to the active ports. The preceding dimension
argument now has ambient dimension $b^2|S||T|$. Select nonterminal
groups by the same threshold, with $H=|S||T|$. An original vertex
in both active terminal sets has a trivial path to itself, as required.
\end{proof}

Keeping the terminals and the selected vertices and adding shortcuts
through the rest preserves the minimum cut values of all these
queries. The distinction from protected terminals is essential.
One protected source and one protected sink can have arbitrarily
many internally disjoint paths of length two.
\subsection{When internal arcs can change}\label{switch:sec}

Here is a useful consequence of the port formulation. A controller
may enable or disable many arcs at a single vertex. It could be
expensive to guess the statuses of all controllers. We show that
the linear-list conclusion survives if we charge the number of
vertices needed to meet the variable arcs.

\begin{theorem}[Switches at marked gates]\label{switch:main}
In the setting of Theorem~\ref{val:main}, allow conditional
internal arcs, each incident with a gate of a specified set $H$.
Marked gates may be deleted. For each arc or attachment
the \emph{complete} enabling condition, including any port guard,
is nonvanishing of a polynomial of degree at most $d$ in $m$
common scalar controls. Let $h=|H|$ and $t=k+m+h+2$.
In deterministic polynomial time one can keep a set of at most
\[
          h+(k+1)^2\binom{m+2h+2d+2}{2d+2}
\]
gates containing the source-closest minimum of every assignment
of value at most $k$. At each fixed rate in $t$ there are
deterministic linear lists, one containing that entire minimum
for each such assignment.
\end{theorem}
\begin{proof}
Remove $H$ temporarily. Keep two formal variables $a_v,b_v$
for each $v\in H$. In the proof, fix any assignment of the
original controls with affordable closest cut $X$. Take
$(a_v,b_v)=(0,0)$ on $X$, $(1,0)$ on the surviving gates
reachable from the source, and $(0,1)$ on the other surviving
gates in $H$.

Retain the original attachments outside $H$. For each crossing
arc with marked end $v$, unmarked end $w$ and activation
polynomial $f$, use the following substitution, taking $f=1$
on fixed arcs.
\[
 \begin{array}{c|cc}
    \text{arc}&\text{new port}&\text{activation polynomial}\\ \hline
    v\to w&\text{source entering }w&a_v f\\
    w\to v&\text{sink following }w&b_v f
 \end{array}
\]
Parallel ports cause no problem.
All remaining internal arcs are fixed. Arcs between marked gates
are unnecessary in this network.

The restriction $X\setminus H$ separates its active ports.
A surviving path between them would either reach a sink in
the original graph or reach a surviving gate marked unreachable.
Conversely any separating set $Y$ in the reduced network gives
an original separator $Y\cup(X\cap H)$. Indeed a purported path
from the source to a sink must at some point pass from a
reachable marked gate, or the source, to an unreachable marked
gate, or a sink, with no intervening mark. A direct arc of this
kind is impossible for the fixed assignment and the actual
labels of $X$. A longer segment contradicts separation in
the reduced network. Thus $X\setminus H$ is minimum there.

For the closest assertion replace $X\setminus H$ by the
source-closest reduced minimum $Y$. The reachable split vertices
in the reduced network can only decrease. Every unmarked split
vertex reachable in the new original graph is reached from the
source or from the last reachable marked gate of a path. It
therefore belongs to this smaller reduced shore and was reachable
before. A marked gate labeled unreachable cannot become reachable
by the preceding segment argument. A deleted marked gate can
only be reached at its entrance, already reachable under $X$
by minimality. The new original source shore is consequently
contained in the original closest shore. Both cuts are minimum,
so the shores coincide. In particular $Y=X\setminus H$.

Apply Theorem~\ref{val:main} with $m+2h$ scalars and degree
$d+1$, and include $H$ in every returned set. This proves both
claims without guessing the three statuses at a mark.
\end{proof}

\closingpiece{218pt}
\begin{corollary}\label{switch:bits}
If the controls are Boolean and each activation reads boundedly
many bits, arbitrary bounded-width clauses on the controls are
allowed. Deciding whether some
setting permits a cut of price at most $k$, minimizing up to
that budget and recovering a witness take deterministic
$2^{o(t)}N^{O(1)}$ time.
\end{corollary}
\begin{proof}
Encode activations by their multilinear polynomials and use the
lists in Theorem~\ref{switch:main}. In a given list leave all
unlisted gates intact. Shortcut through them by enumerating
reachability via fixed arcs. Every segment between consecutive
listed gates, or between a port and a listed gate, has at most
two conditional arcs, at its ends. This is because every
conditional internal arc meets $H$ and the whole of $H$ is listed.
A segment with no listed gate between the two external ports
has the analogous property. Keep a separate implication for
each choice of first and last arc.

Give listed gate $v$ a reachability bit $r_v$ and a survival
bit $s_v$. At the protected endpoints fix survival to one,
reachability to one at the source and zero at the sink. For a
segment from $u$ to $v$ let $g$ be the conjunction of its end
conditions. Impose
\[
       r_u\land g\land s_v\ \Longrightarrow\ r_v,\qquad
       r_v\ \Longrightarrow\ s_v .
\]
The second condition is imposed at every listed gate. The actual reachable set satisfies
these conditions for a cut. Conversely a surviving source-to-sink
path would propagate truth to the sink. Cycles cause no difficulty
since only forward implications are needed. There are $O_\epsilon(t)$
bits including the cardinality check and the input controls.
The clauses have bounded width. Apply the fixed-rate argument
of Section~\ref{chap:guide}.
\end{proof}

\paragraph{An example with two switches.}
In the network below, squares denote the marked gates and circles
the ordinary gates. The source and sink are protected. The dashed
arcs are present when their respective control bits equal one.

\begin{center}
\begin{tikzpicture}[x=1.18cm,y=.70cm,thick,
 ordinary/.style={draw=ink,circle,minimum size=17pt,inner sep=0pt},
 marked/.style={draw=ocean,fill=tint,rectangle,minimum size=17pt,inner sep=0pt}]
 \node (s) at (0,0) {$s$};
 \node[marked] (a) at (1,1) {$a$};
 \node[ordinary] (p) at (1,-1) {$p$};
 \node[ordinary] (x) at (2.3,0) {$x$};
 \node[ordinary] (y) at (3.6,0) {$y$};
 \node[marked] (b) at (4.9,1) {$b$};
 \node[ordinary] (q) at (4.9,-1) {$q$};
 \node (t) at (5.9,0) {$t$};
 \foreach \u/\v in {s/a,s/p,p/x,x/y,y/q,b/t,q/t}
   \draw[->] (\u) -- (\v);
 \draw[->,dashed,ocean] (a) -- node[above right] {$\alpha$} (x);
 \draw[->,dashed,ocean] (y) -- node[above left] {$\beta$} (b);
\end{tikzpicture}
\end{center}
With both bits one, either $x$ or $y$ is a minimum cut, and
$x$ is the closest one. In the proof $a$ is reachable and $b$
is unreachable. Removing the marks puts a source attachment at
$x$ and a sink attachment at $y$. In the residual graph $p$
alone no longer separates and neither does $q$. If $\alpha=0$
the new source attachment disappears. The closest cut changes
to $p$. Simply dropping both marks without transferring their
attachments would have returned $p$ even in the first case.

The two formal variables per mark serve only to guarantee
coverage over assignments. The search algorithm uses the Boolean
input model of Corollary~\ref{switch:bits}.
\clearpage
\unit{tuples}{Directed Tuple Cut, Almost 2-SAT and Vertex Cover above a bound}
\noindent A source-to-sink cut says that no sink is reachable. A tuple
cut permits many reachable endpoints but insists that each forbidden
tuple has at least one unreachable member. This distinction lets a
single source test a violated clause. The graph can have far more
clauses than the budget.

\begin{theorem}[Search at the deletion budget]\label{t:root}
The constructions below give deterministic $2^{o(k)}N^{O(1)}$
search for rooted directed $d$-Tuple Cut at every fixed $d$ and
for clause-deletion Almost 2-SAT. The latter permits hard clauses.
\end{theorem}
\noindent
The proof begins in \mref{Q02}. In Lemma~\ref{ori:tuples}
we use a small network to determine which tuples matter
and how to test their endpoints. We then find the cuts
in the original network. This order of operations ensures
that the lists contain actual purchases. It also lets us
use the same lemma for Boolean guards here and for the
polynomial activations of Section~\ref{ori:payment}.
Proposition~\ref{tuple:cnf} checks a list. For Almost 2-SAT
we give a prefix algorithm and then a direct construction
of lists in the original coordinates in \mref{Q03}.
The last application uses the excess above a lower bound
on the vertex cover number.

\section{A directed tuple can forbid a joint reachability pattern}\label{module:Q02}

\begin{prooftext}{Q02}

\bstep{Q02}{1}{The network and the controls}

A gate is a unit-cost vertex in a digraph $D$. A source port
has arcs to specified gates and cannot be bought. A demand is
a nonempty tuple of at most $d$ gates, where $d$ is fixed.
For a choice $x$ of controls, let $R_x(Y)$ be the set of gates
reachable from the active source ports after deleting $Y$.
A deleted gate is unreachable. Write $\mathcal T_x$ for the
active demands. The condition on $Y$ is
\begin{equation}\label{tuple:target}
       T\not\subseteq R_x(Y)\quad \text{for every }T\in\mathcal T_x .
\end{equation}
Here and below inclusion ignores repetitions in a tuple.

For the algorithmic problem, take $p$ Boolean controls subject
to fixed-width clauses. A port or demand is active when its
guard, a conjunction of at most $a$ literals for fixed $a$, is
true. An empty demand forbids its guard. We optionally select
at most one literal per control to incur unit cost when true.
If $C(x)$ is the sum of these charges, the budget condition is
$|Y|+C(x)\le k$. Put $K=k+p+2$. The unguarded rooted problem
has no controls. Delete arcs entering the protected root,
make its outneighbors initial gates, and remove the root
from demands.

The next lemma constructs the lists before $x$ is known. It
allows a more general form of activation needed for the
orientation arguments in Section~\ref{ori:payment}. Steps~2--4
prove it, and Step~5 gives the algorithm for Boolean guards.

\begin{lemma}[Lists of actual purchases for directed tuples]
\label{ori:tuples}
In a directed graph on unit-cost gates take polynomially many
source ports and nonempty tuples of gates of size at most a
fixed $d$. A port or tuple is active when its given rational-coefficient
polynomial of bounded degree in $m$ common real scalar variables
is nonzero. From the active sources no active tuple may be
entirely reachable after deletion. At scale $t=k+m+2$ one can
deterministically offer linear lists at every fixed rate.
For every assignment admitting a solution of price at most
$k$, a list contains an actual minimum on the original gates.
\end{lemma}
\begin{proof}
Fix the controls in the analysis. Give each source port $k+1$
source-only copies and let $M$ be the linkage matroid from the
active copies to the gates. We may cap $k$ by the number of
gates. Up to rank $k$ the rank of a set $A$ is the minimum
number of gates whose deletion makes all of $A$ unreachable,
allowing the gates in $A$ themselves. This is vertex Menger
with endpoints deletable. A cut of this size cannot cost
all the copies of any one active source. Partial payments
on copies never help.

Write $r_M$ for rank and set
\[
 \operatorname{cl}_M(A)=\{v:r_M(A\cup\{v\})=r_M(A)\}.
\]
For $r_M(A)\le k$, the gates unreachable after the
source-closest minimum separator of $A$ are precisely
$\operatorname{cl}_M(A)$. Each unreachable gate can be
added to the target without extra cost. Conversely, if adding
$v$ leaves the value unchanged, a minimum source shore
for the enlarged targets is also minimum for $A$. The
smallest source shore for $A$ lies in it. Thus the output
of $v$ is unreachable at this smallest shore. In particular the unreachable set of the closest
minimum is a flat. Here a \emph{flat} is a set $H$ containing
every gate whose addition leaves its rank unchanged. We use
this observation twice, to locate potential targets for a cut
and to certify that the final cut satisfies all demands.

\bstep{Q02}{2}{Retaining tuples for every low-rank flat}
We first keep polynomially many tuples in $t$ so that
\begin{equation}\label{ori:allflats}
 \begin{gathered}
 \text{every flat of rank at most $k$ meeting all retained
 active tuples}\\
 \text{also meets all original active tuples.}
 \end{gathered}
\end{equation}
The construction is simultaneous over the controls.

\step{General polynomial activations}
Use the forward blocks of Lemma~\ref{val:ranks} after scaling
the port rows by their activation polynomials. With $b$ columns
per block project to $(k+1)b$ rows as in
Section~\ref{val:projection}. Denote the block of gate $v$
by $D_v$. Its entries have bounded degree in the hidden
controls. For clarity, $n_0$ bounds the total number of row and column
groups after replication, as in Section~\ref{val:matrix}. Take
$b>2de$ for the deficiency $e=2n_0^2$. Bernoulli's inequality
gives $(b-e)^d>b^d/2$.

At a flat $H$ of rank $h\le k$, quotient the projected space
by the span of the blocks on $H$. This kills its members.
Each other block has image rank at least $b-e$, since the
blocks of a basis of $H$ and one outside element have rank
at least $(h+1)b-e$ and the span on $H$ has dimension at
most $hb$. This applies to all gates at once. The quotient
is only an argument for coverage.

Pad each tuple $T$ by repetitions to length $d$ and form
the block
\[
             p_T \bigotimes_{i=1}^d D_{T_i} ,
\]
where $p_T$ is its activation. Stack the coefficient matrices
in the scalar controls, treating the public indeterminates of
the representation as in Section~\ref{val:projection}.
For activation degree at most $c$, this block has $b^d$ columns
and at most
\[
          ((k+1)b)^d\binom{m+(d+1)c}{(d+1)c}
             = t^{O(1)}b^d
\]
rows. Scan in fixed order. Retain a tuple exactly when adding
its block to the previously retained blocks increases rank by
at least $b^d/2$.
There are $t^{O(1)}$ retained tuples. If an active tuple
misses $H$ whereas every retained active tuple hits it,
evaluate the controls and take the tensor of the quotient
maps. The retained blocks vanish and the missed one has
image rank at least $(b-e)^d$. Thus even modulo all retained blocks its rank
exceeds $b^d/2$. Its rank increase at the time it was scanned
was at least as large, a contradiction.
This proves~\eqref{ori:allflats}. The tensor power is fixed.
The public matrix operations are polynomial by the degree
and bit bounds of Sections~\ref{val:matrix}--\ref{val:projection},
or by clearing their denominators and testing ranks on
a polynomial grid in the fixed number of public indeterminates.

\step{Simpler selection for conjunctions of literals}
We record an alternative for the Boolean guards in Step~1.
It will also explain the selection of named components in
Lemma~\ref{tuple:names}. Merge source ports with the same guard,
using the union of their outgoing arcs. The $k+1$ copies of each
resulting port form, together, a set $S$ of size
$r=O_a((k+1)(p+1)^a)$. If there are no ports, the empty cut
suffices. Otherwise take the linkage matroid from all copies,
including $S$ in its ground. Let $J$ be the copies with inactive
guards at a fixed assignment. Contracting $J$ and restricting
to the gates gives exactly $M$, since paths ending in $J$ must
be trivial.

For each distinct demand guard pad the tuples to length $d$.
Use $d$ copies of the same almost multilinear representation of
the all-source matroid from~\cite[Corollary~1.4 and Theorem~1.5]{cover},
with error at most $1/(4d(r^{d-1}+1))$. The copies have the
same scale and field. The deterministic representative-family
theorem retains at most $2r^d$ tuples per guard. Its extension
guarantee is exact. If some tuple extends given independent
sets in their respective summands, a retained tuple does too.

Take a basis $B$ of a flat $H$ of $M$. In each summand prescribe
the independent set $J\cup B$. A gate extends this set exactly
when it lies outside $H$. Thus an active tuple missing $H$
implies a retained active tuple missing $H$, proving
\eqref{ori:allflats} by this route as well. The construction
uses none of $J,B,H$.

\step{Why preserving flats requires care}
On a path $s\to u\to v$ from a protected source, consider
the singleton demands $\{u\}$ and $\{v\}$. Retaining just
$\{v\}$ suffices for flats, since the closure of $\{v\}$
contains $u$. Deleting $v$ solves the retained instance and
fails on the original one. The source-closest cut deletes $u$,
which solves both. The remaining steps build lists containing
actual purchases in the original network.

\bstep{Q02}{3}{Constructing rank tests for the retained endpoints}
Let $D_0$ be the union of the retained tuples. Use the polynomial mode
of Theorem~\ref{val:main} with one independent sink flag
just behind each gate of $D_0$. Add $D_0$ itself to the cover.
This leaves a set $L_0$ of polynomial size in $t$, containing
a minimum separator for every affordable target subset of
$D_0$ for every source choice. Bypass the other gates and
coalesce source activations by sums of squares as in the
proof of that theorem. On all sets of $D_0$ this preserves
rank truncated at $k+1$, for each activation of the sources.
Indeed the minimum cost of separating $A\subseteq D_0$,
capped at $k+1$, is the corresponding truncated rank. An affordable separator can be
chosen on the cover, and a solution on it lifts exactly
by shortening and expansion of paths.

Use the exact scalar forward representation on this small
graph, projected to $k+1$ rows. Given any affordable flat
$H$ of the original matroid, $D_0\cap H$ is a flat on $D_0$
and remains so after the truncation. A hidden functional
on the projected columns vanishes precisely on $D_0\cap H$.
Indeed choose it in the annihilator of that span avoiding
the finitely many hyperplanes for the outside columns.
We have therefore obtained tests
\[
                 \ell_v\ne0\quad\Longleftrightarrow\quad
                          v\notin H\qquad (v\in D_0)
\]
of bounded degree in the source controls and $k+1$ more
scalars. The exact representation is used only at order
polynomial in $t$. To remove the public indeterminates,
take a nonzero minor for a basis of $D_0\cap H$ and for
each of its one-element extensions. Their product is
nonzero. Enumerating a grid through the sum of the degree
bounds in each of the constantly many public indeterminates
supplies a simultaneous good choice, also avoiding all
denominator zeros. This costs $2^{\log^{O(1)}(t+2)}$ using
the scalar construction following Lemma~\ref{val:ranks}.
The algorithm needs only the degree bounds. We try the
resulting polynomial tests for each grid point. Their number
has logarithm $o(t)$, and some trial works simultaneously for
all gates in $D_0$ at this choice of the hidden flat.

\bstep{Q02}{4}{Obtaining the actual purchases by ordinary cuts}

We return to the original network. For the proof fix any
activation of optimum $s\le k$. Take $H$ to be the closure
of all gates unreachable after a minimum tuple cut. Its
rank is at most $s$. It meets every active demand, so a
separator of $H$ is a feasible tuple cut. Hence $r_M(H)=s$.

Begin with $Y=L=\varnothing$. At the start of round $j$,
for $j=d-1,d-2,\ldots,0$, maintain
\begin{equation}\label{tuple:invariant}
 \begin{gathered}
   Y\subseteq L\cap H,\qquad |Y|\le s,\\
   T\text{ retained, active and wholly reachable after }Y
                       \quad\Longrightarrow\quad |T\setminus H|\le j .
 \end{gathered}
\end{equation}
The count here uses distinct gates. The initial bound follows
since $H$ hits every active tuple. Only $L$ is known to the
algorithm. We describe how to build the next collection of lists
and how to choose one of them in the analysis.

\step{Reachability polynomials}
For each $g\in L$ introduce hidden bits $y_g$ and $r_g$ for
membership in $Y$ and reachability after $Y$, respectively.
For $u\in L$ put $q_u=r_u$. For $u\notin L$ let $S(u)$ consist
of source ports with paths to $u$ avoiding $L$, and let $B(u)$
consist of gates of $L$ with paths to $u$ avoiding $L$ after
their first vertex. With $p_i$ the activation of port $i$, set
\[
       q_u=\sum_{i\in S(u)}p_i^2+\sum_{g\in B(u)} r_g^2 .
\]
By considering the last listed gate on a path, $q_u\ne0$
is precisely reachability at the witnessing setting. The sets
$S(u),B(u)$ are computable by searches in a fixed graph.

\step{Targets in round $j$}
Attach a sink to each $g\in L$ with activation $y_g$. For
each retained tuple $T$ and each $j$-subset $A$ of its distinct
gates, attach a sink to each member of $T\setminus A$ with
activation
\[
             p_T\prod_{u\in T}q_u\prod_{v\in A}\ell_v .
\]
At the witnessing setting, nonzero activation implies that $T$
is active and wholly reachable and that $A\subseteq T\setminus H$.
By~\eqref{tuple:invariant}, equality holds. The new targets
therefore lie in $H$, and $T\setminus A$ is nonempty because
$H$ hits $T$. Every violation with exactly $j$ outsiders
generates such targets.

\step{Updating the list}
Apply Theorem~\ref{val:main} to these ports on the original
gates. For every offered list $L'$ continue with $L\cup L'$.
Some $L'$ contains the closest minimum $Y'$ for the stated
targets. Their rank is at most $s$, and their closure lies in
$H$. Thus $|Y'|\le s$ and $Y'\subseteq H$. Further,
\[
                       R_x(Y')\subseteq R_x(Y),
\]
where $x$ denotes the fixed activation. Indeed every gate of
$Y$ is a target, so no surviving path from the sources after
$Y'$ passes through $Y$. No new violation appears. All old
violations with exactly $j$ outsiders disappear. This proves
the invariant for the next round.

After round zero the unreachable gates form a flat of rank
at most $s$, since the final cut is source-closest. It meets
all retained active tuples, so~\eqref{ori:allflats} proves
feasibility on the full input. The last separator alone is
paid for. Its size is at most $s$ and therefore equals $s$.

Each call uses $O(t+|L|)$ controls and polynomials of bounded
degree. There are $d$ rounds. Choose their rates successively,
after fixing the bound on $|L|/t$ from the preceding rounds,
spending at most $\epsilon t/(2d)$ in the exponent per round.
The grid trials cost $2^{o(t)}$ and all remaining work is
polynomial per node with a common input exponent. This gives
the claimed linear lists at every fixed rate.
\end{proof}

A permanently protected gate can be replaced by $k+1$
independent copies with the same incidences, expanding demands
over choices of copies. No affordable deletion removes all
copies, and restoring a proper subset cannot help reach new
gate types. Thus a minimum in this graph buys no copy.
Equivalently, one may project using one survivor at every
protected gate. For fixed $d$ this is a polynomial construction
after capping $k$ by the original number of gates when solving
a cut instance at fixed controls.

\bstep{Q02}{5}{Checking a final list by fixed-width SAT}

\begin{proposition}[Guarded tuple cut]\label{tuple:cnf}
In the Boolean model of Step~1, for every fixed $\epsilon>0$
we can deterministically produce bounded-width formulas on
$O_\epsilon(K)$ variables in total time
$O_\epsilon(2^{\epsilon K}N^{O_{a,d}(1)})$. Some formula is
satisfiable exactly when a solution exists, and a satisfying
assignment yields a solution in polynomial time. In particular
there is deterministic $2^{o(K)}N^{O_{a,d}(1)}$ search.
\end{proposition}
\begin{proof}
Write a guard as the product of its literals, using $1-x_i$
for a negation. Apply Lemma~\ref{ori:tuples} with $m=p$.
At fixed controls the cheapest gate deletion is enough,
since the other charge $C(x)$ does not depend on the cut.
For one listed set $L$ keep all other gates intact. Give
$u\in L$ a deletion bit $y_u$ and a bit $r_u$ indicating
membership in a set closed under surviving reachability.
Impose $r_u\Rightarrow\neg y_u$.

Join two listed gates by a directed shortcut if there is a
path between them with interior outside $L$. Treat links from
a source port to its first listed gate in the same way.
For port guard $g_i(x)$ impose
\[
 \begin{aligned}
 g_i(x)\land\neg y_v &\ \Longrightarrow\ r_v
                        &&\text{for each link }i\to v,\\
 r_u\land\neg y_v &\ \Longrightarrow\ r_v
                        &&\text{for each shortcut }u\to v .
 \end{aligned}
\]
For an endpoint $v$ of a demand, take the following family
of possible witnesses to reachability.
\[
 \mathcal W_v=
 \begin{cases}
   \{r_v\}, & v\in L,\\
   \{g_i(x):i\in S(v)\}\cup\{r_g:g\in B(v)\}, & v\notin L .
 \end{cases}
\]
For every tuple $T$ with guard $g_T(x)$ and every choice of
one witness $w_v\in\mathcal W_v$ per endpoint forbid
$g_T(x)\land\bigwedge_{v\in T}w_v$. Since $a,d$ are fixed,
each forbidden conjunction gives one bounded-width clause,
and all choices can be enumerated in polynomial time.
Include the original control clauses and enforce
$\sum_{u\in L}y_u+C(x)\le k$ by the linear counter of
Section~\ref{A:sec:search}.

A listed repair supplies its actual reachability bits.
Conversely, the implications force $r_u=1$ at each actually
reachable listed gate by induction along a path. An active
tuple wholly reachable would have a true witness for every
member by the last-visit argument. This contradicts its clause.
We never need equality between the guessed reachable set and
the actual one. The size and time conclusions now follow from
Theorem~\ref{hyp:sat} and Proposition~\ref{g:three}. In the
rooted case $p=0$, proving the first part of Theorem~\ref{t:root}.
\end{proof}

\bstep{Q02}{6}{Almost 2-SAT by successive prefixes}

A soft occurrence costs one if false, even if the same clause
occurs elsewhere. A hard clause must hold. Pay for empty soft
clauses in advance, reject an empty hard clause or negative
remaining budget, and discard tautologies. Repeat a literal in
a unit clause. Cap the remaining budget $k$ by the number of
soft occurrences and replace each hard clause by $k+1$ soft
copies. An assignment of cost at most $k$ on the resulting
multiset satisfies every original hard clause.

Process the expanded multiset in any order. At the start of a
step we have an assignment missing at most $k$ clauses of the
previous prefix. For the empty prefix use all false. After
adding one occurrence this assignment misses at most $k+1$.
Flip variable coordinates so that the assignment is all false.
In these coordinates the missed clauses are precisely the
all-positive occurrences. Write $p$ for their number within
this step, so $p\le k+1$.

Use the following elementary reduction, related to Kratsch and
Wahlstr\"om~\cite[Section~6]{kw}. Variables are protected vertices. All
additional sites are distinct per clause occurrence. A variable is true when
reachable from the root.

\par\begingroup\setlength{\tabcolsep}{4pt}\small\renewcommand{\arraystretch}{1.22}\begin{longtable}{@{}Z{0.270\linewidth}Z{0.310\linewidth}Z{0.340\linewidth}@{}}\toprule
\bfseries Clause & \bfseries Directed arcs & \bfseries Forbidden simultaneously reachable pair\\\midrule\endhead
\(\neg u\vee v\) & \(u\to c\to v\) & none\\
\(\neg u\vee\neg v\) & \(u\to c\) & \(c,v\)\\
\(u\vee v\) & \(s\to a\to u,\ s\to b\to v\) & \(a,b\)\\
\bottomrule\end{longtable}\endgroup

The number of purchases allowed is \(k+p\le2k+1\). Apply Proposition~\ref{tuple:cnf}
with no controls and $d=2$. We claim that for the current prefix
\[
       \min\{|Y|:Y\text{ repairs the network}\}
       = p+\min_\sigma\#\{\text{occurrences false under }\sigma\}.
\]
For the upper bound take any assignment and buy the site of
each violated mixed or negative clause. At each positive clause
buy one of the two sites, retaining a true literal if possible, and buy both
for a violation. Starting at the retained sources, reachability stays inside
the true variables. This repairs the instance at price \(p\) plus the number
of violations.

Conversely each positive pair requires at least one purchase. Set the
variables by actual reachability after a cut. A missed positive clause has
both sites bought. A missed mixed or negative clause has its site bought.
These charges are on different sites, so the number of misses is at most the
cost minus \(p\). Undo the variable flips. This gives the next prefix
witness, and infeasibility on a prefix rules out the entire formula. There
are polynomially many stages and the scale never exceeds \(2k+1\) apart from
the additive constant in Step~1. This proves the second part
of Theorem~\ref{t:root}.

\textbf{Variable deletion.} Represent a Boolean variable by two positive
tokens for its literals. Translate every original clause to a hard
disjunction of its tokens. Require at least one token true, and charge one
for violating the clause saying at most one is true. Both true corresponds
exactly to deleting that variable and satisfying every clause incident with
it. Replicate hard clauses \(k+1\) times. This gives the same search
consequence for variable deletion.

\textbf{Requests with two alternatives.}
Let each request specify one or two possible records, with a
positive integer charge if neither is chosen. Assume a choice
of records is realizable exactly when it avoids the specified
unary and pairwise incompatibilities, with a polynomial-time
realization procedure. Use a bit per record, hard negative
clauses for incompatibilities and one positive soft clause per
request. Make as many copies as its charge capped at $k+1$.
The expansion has size $O((k+1)N)$ even with binary prices,
so polynomial overhead in $k+1$ is absorbed by $2^{o(k)}$.
Every realizable collection of loss at most $k$ yields an
assignment at its loss,
and any feasible assignment specifies a realizable collection.
This is the only property needed for this application. For
example, to select named vertices lying on one source-to-sink
path in an acyclic digraph, first reject if no such path
exists. Forbid vertices on no such path and declare
incomparable vertices incompatible under reachability. A chain
extends to a path by concatenating witnesses in order. This
argument does not assume a polynomial test for constraints on
arbitrary orders.

\bstep{Q02}{7}{How to reserve named purchases}

The lists of Lemma~\ref{ori:tuples} contain a minimum for each
activation. An additional constraint may require a different
set of purchases. In the Boolean model, remove the observed
gates $A$, $|A|=O(K)$, before Step~2. For each $v\in A$
introduce a paid bit $b_v$ and an uncharged reachability bit $r_v$
and impose $\neg b_v\lor\neg r_v$. Here is the complete
translation for the affected arcs, with $u,v\in A$ and
$w\notin A$ an ordinary gate.
\[
 \begin{array}{ll}
  \text{arc}&\text{condition in the reduced instance}\\ \hline
  i\to v\text{ from a source}&g_i(x)\Rightarrow b_v\lor r_v\\
  u\to v&r_u\Rightarrow b_v\lor r_v\\
  v\to w&\text{activate a source at }w\text{ if }r_v=1\\
  w\to v&\text{forbid reachability of }w\text{ if }b_v=r_v=0 .
 \end{array}
\]
Replace a tuple $T$ by $T\setminus A$ with guard
$g_T(x)\land\bigwedge_{v\in T\cap A}r_v$. An empty remainder
forbids this guard.

A real solution gives these states by actual reachability. Conversely, after
solving the modified instance on the remaining graph, actual reachability at
observed sites lies within the guessed reachability bits. Follow any path
from a source, segment by segment between observed sites. An ordinary segment
can start at an original source or a declared reachable observed site, and it
cannot first reach an unbought observed site labeled unreachable. Thus the
lifted solution is correct, and its observed purchases are unchanged.

This also permits polynomially many bounded positive purchase requirements on
arbitrary ordinary sites. First take the bounded-rank sparsification of
Lemma~\ref{s:lem:positive} at a small fixed rate and observe the union of the
surviving clauses in that case. Require those clauses on the observation
bits. Every original success hits one such case and every success on a case
hits the original clauses. A fixed number of initially bounded control
literals can also be used in a row by encoding each public assignment with a
pair of opposite literal tokens, exactly one paid for this preliminary
hitting calculation. The preliminary cap is then \(k+p\), with the tokens
tied to the real public flags in the verifier. The actual objective is
unchanged.

\step{Different networks} One cannot replace an arbitrary number of
copies of an observed vertex by one shared reachability bit if those copies
lie in different networks. Each needs its own reachability information unless
a further structural argument identifies it.

\end{prooftext}
\section{Obtaining a reference assignment from Vertex Cover}
\label{lp:init}
In the next application a preliminary solution is needed only to
identify a manageable set of variables. It need not agree with the
eventual optimum. We give the approximation argument since using a
fast exact algorithm for the same problem at this point would
make the reasoning circular.

Let $\tau(G)$ denote the minimum vertex cover size and let
$\lambda(G)$ be the optimum of the relaxation with a variable
$x_v\in[0,1]$ for each vertex and a constraint $x_u+x_v\ge1$ for
each edge. We measure the excess over this relaxation, as in
\cite{lp}. Put $\mu(G)=2(\tau(G)-\lambda(G))$.

\begin{theorem}[Approximation of the excess]\label{lp:batch}
For every fixed $\epsilon>0$ there is an integer $a\ge2$ and
a deterministic algorithm which, given $G$ and an integer $k\ge0$,
either returns a cover of size at most $\lambda(G)+ak$ or correctly
certifies $\tau(G)>\lambda(G)+k$. Its running time is
$O_\epsilon(2^{\epsilon k}N^c)$, with $c$ independent of $\epsilon$.
\end{theorem}
In particular the factor $a$ multiplies only the excess over the LP.

\subsection{Half-integral solutions}
The LP has a half-integral optimum. In the bipartite double cover
take two copies of every vertex and both cross edges of every
original edge. The fractional solution lifts at twice its cost.
Averaging an integral bipartite cover on the two copies gives a
half-integral solution at half the cost. Hence bipartite
integrality proves the assertion and gives a matching algorithm
to compute $\lambda$.

Write $*$ for $1/2$, and call a coordinate specified if it is zero
or one. For feasible half-integral vectors $x,y$ let $x\sqcap y$
keep equal coordinates and write $*$ on all others. Let $x\sqcup y$
keep equal coordinates, take a specified coordinate against a star
and write $*$ on a conflict between zero and one. Both are feasible.
A zero of the first has only neighbors assigned one in both vectors.
For a zero of the second, the vector supplying that zero gives all
its neighbors value one, and the other vector cannot give those
neighbors zero. The two output costs sum to the two input costs.
Thus, for $e(x)=\sum_v x_v-\lambda(G)$,
\[
               e(x\sqcup y)\le e(x)+e(y).
\]
Applying this twice gives an overwrite operation
\[
  (x\sqcup(x\sqcup y))_v=
  \begin{cases} x_v&x_v\in\{0,1\},\\ y_v&x_v=* .\end{cases}
  \qquad
  e(x\sqcup(x\sqcup y))\le 2e(x)+e(y).
\]
Its specified set is the union of the two specified sets.
In particular an optimal half-integral solution can be imposed
on an optimal integral cover without loss.

A vertex $v$ can receive value one at optimum exactly when
$\lambda(G-v)=\lambda(G)-1$. Set such a coordinate to one and
recurse on $G-v$. Overwriting proves that we can retain every
coordinate that was specified in some optimum. Once no such $v$
remains, remove isolates at zero. No other optimum coordinate can
be zero, since a neighbor would then be one. The resulting
half-integral solution has all possible specified coordinates.
The corresponding reduction drops $\tau$ and $\lambda$ by the
same number, namely the number of vertices set to one.

In a reduced graph on $n$ vertices we have
$\lambda(G)=n/2$ and $\lambda(G-v)=(n-1)/2$ for every vertex $v$.
The all-half assignment gives the upper bound and a drop by one
was excluded. Thus after reducing, an exact search can branch on
including either endpoint of an edge. The doubled excess budget
drops by one in either branch. A known upper bound $h$ on $\mu$
therefore suffices for exact optimization in $2^{O(h)}N^{O(1)}$
time, by trying the attainable half-integral bounds or retaining
the best successful branch.

\subsection{A set of choices whose LP cost is fixed}
In a reduced graph grow a matching of size $q$ such that
\begin{equation}\label{lp:robust}
         \lambda(G-S)=(n-q)/2
       \quad\text{for every selection of one endpoint per edge.}
\end{equation}
Here $S$ denotes the set selected. Start with the empty matching.
Test every disjoint edge for preserving the invariant and add
the first successful one. For a fixed upper bound $b$ on the
matching size this takes $2^{O(b)}N^{O(1)}$ time.

\begin{lemma}\label{lp:stalled}
If growth stops at $q<b$, then $\mu(G)\le2q2^q$.
\end{lemma}
\begin{proof}
For each choice $S$ in~\eqref{lp:robust} take an optimal
half-integral cover of $G-S$ with maximum specified set and lift
it by ones on $S$. The lift has excess $q/2$. Each matched
vertex is specified in some lift. For an edge disjoint from
the matching, failure of the extension test gives a choice $S$
and one endpoint $v$ with
$\lambda(G-S-v)<\lambda(G-S)-1/2$. The drop must equal one
by half-integrality and the option of lifting by one. Thus $v$
is specified in the lift for that $S$.

Starting with the all-half optimum, overwrite successively with
these $2^q$ lifts. The excess increases by at most $q$ per lift.
Every edge now has a specified endpoint. The remaining stars
form an independent set and all their neighbors have value one.
Setting those stars to zero gives an integral cover with excess
at most $q2^q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lp:batch}]
Fix integers $b,r$ with $0\le 2r<b$ and put $d=b-2r$.
A binary covering code of length $b$ and radius $r$ of size at most
\[
      1+(1+b\ln 2)\,\frac{2^b}{\sum_{i=0}^r\binom bi}
\]
can be constructed greedily. At each iteration some word covers
at least the average fraction of the remaining words, namely the
volume of a ball divided by $2^b$.

Reduce as above and grow the matching. At a stalled matching solve
exactly using Lemma~\ref{lp:stalled}. For a full matching order its
endpoints and branch on the codewords, choosing and removing the
corresponding $b$ vertices. An optimum cover specifies one word
by choosing a covered endpoint on every matched edge. Some codeword
agrees in at least $b-r$ positions, so in that child
\[
      \tau'\le\tau-(b-r),\qquad
      \lambda'=\lambda-b/2,\qquad
      \mu'\le\mu-d .
\]
Allow at most $\lfloor2k/d\rfloor$ full steps on a branch.
Thus if
$\mu(G)\le2k$, a sequence of good children reaches an exact leaf.
In detail, a full matching at any node forces every cover to
include one selected endpoint per edge, and by~\eqref{lp:robust}
at least $(n-b)/2$ more vertices. This gives
$2(\tau-n/2)\ge b$. After $\lfloor2k/d\rfloor$ good steps
the residual doubled excess is less than $d\le b$, ruling out
another full matching.
After $j$ full steps the number of vertices chosen plus the
residual LP equals $\lambda(G)+jb/2$, and the recovered cover has
size at most
\[
       \lambda(G)+jb/2+(\mu(G)-jd)/2
               \le \lambda(G)+(b/d)k .
\]
Check each answer and reject only if no sufficiently small cover
is found.

Choose $a$ a large integer and $b$ a sufficiently large multiple
of $2a$, with $d=b/a$. The logarithm of the code size is bounded
by $b(1-H_2(r/b))+O(\log b)$, using the term at $r$ in the binomial
sum. Here $H_2$ denotes binary entropy. Since
$r/b=(1-1/a)/2$, its deficit from one is $O(1/a^2)$ by Taylor
expansion at $1/2$. Multiplying by $2k/d$ makes the exponent
at most $\epsilon k$ by choosing $a$ and then $b$. The exact
fallback depends only on these fixed choices. The input degree
is uniform.
\end{proof}
\section{An initial assignment in the original coordinates}\label{module:Q03}

\bstep{Q03}{1}{What the lists contain}

The gate lists of Lemma~\ref{ori:tuples} concern a fixed
network. For Almost 2-SAT we need a list of \emph{original}
variables or clause occurrences, before an optimum is known. An unlisted variable must
stay, and an unlisted clause cannot be charged.

\begin{theorem}[Direct lists for Boolean constraints]\label{t:origin}
For each fixed $\epsilon>0$ one can deterministically construct
lists of $O_\epsilon(k+1)$ original names in
$O_\epsilon(2^{\epsilon k}N^c)$ total time, with $c$
independent of $\epsilon$, in the following problems.
\begin{enumerate}
\item Almost 2-SAT with soft clause occurrences and hard clauses.
\item Boolean unary and binary relations with one budget for
deleting variables and paying for unsatisfied constraints.
Variables may be protected and relations may be hard.
\end{enumerate}
Whenever an optimum is affordable, one list contains all
its purchases, for some choice of the optimum. This includes
signed parity with vertex and edge deletions, in particular OCT
and Edge Bipartization.
\end{theorem}

Pay in advance for compulsory deletions, including empty
soft clauses, and include them on every list. Reject an
empty hard clause. There are two steps in finding the lists.
Theorem~\ref{lp:batch} supplies a reference assignment.
Lemma~\ref{ori:tuples} supplies lists containing an actual
minimum cut of the network constructed below. Both ingredients
are independent of the Boolean verifier of
Proposition~\ref{tuple:cnf}. Neither step needs a fast numerical
solver.

\bstep{Q03}{2}{A reference in the original coordinates}

For a graph of binary constraints on Boolean variables in which variables can
be deleted, first suppose all constraints are hard, between distinct
variables. Fix an integer $a$ large enough for the desired rate in
Theorem~\ref{lp:batch}. Give each protected variable $ak+1$ copies and each
ordinary variable one copy. Join the two states of each copy by a matched
edge. Across each pair of blocks for a constraint, for every copy pair, join
forbidden state pairs. For $m$ copies the fractional optimum is $m$ by the
matching and all halves. A repair at cost $k$ gives an independent set of
size at least $m-k$, hence a cover at most $m+k$.

The batch algorithm gives a cover at most $m+ak$ or certifies that no such
original repair at $k$ exists. In the complementary independent set at most
$ak$ copies have no selected state. Take one represented copy of each
protected variable and keep the state of each represented ordinary variable.
All combinations were enforced, so this is a consistent partial assignment.
Delete the unrepresented ordinary names. No agreement with the optimum is
needed. This proves the reference assertion for arbitrary signed edges and
binary prohibitions. A signed loop of parity one forces deletion and parity
zero is vacuous.

For a 2-CNF protect the original variables. Replace each soft occurrence $A\vee B$ by the hard constraints

\[
(A\vee y_i),\qquad (\neg y_i\vee B)
\]

with a fresh deletable $y_i$. Deleting it cancels precisely those
constraints. For a hard clause protect its $y_i$. Repeat the literal for a
unit and handle empty clauses directly. Satisfying the two clauses with $y_i$
present is possible exactly if the old disjunction holds. Thus the computed
assignment of original variables satisfies all hard clauses and misses at
most $ak$ soft clauses whenever the promise holds. This step creates no
same-variable constraints, even on a repeated literal.

\bstep{Q03}{3}{Projecting a minimum cut onto clause occurrences}

Flip the variables so that the reference assignment is all
false. Replicate each hard clause $k+1$ times and allow a
separate payment for each copy. All $p$ positive clauses
in these coordinates are soft, and $p\le ak$.

We construct a graph whose only deletable vertices are
\emph{gates}. A gate may produce a variable or be triggered
by one. Draw an arc from every producer of $u$ to every gate
triggered by $u$, omitting self-loops. A single protected
source feeds the seed gates. These are all the arcs.
For a clause occurrence introduce the following private
gates and pairs forbidden to be simultaneously reachable.

\begin{center}
\small
\begin{tabular}{@{}Z{.17\linewidth}Z{.37\linewidth}Z{.38\linewidth}@{}}
\toprule
Clause & Gates & Forbidden pairs\\
\midrule
$\neg u\vee v$ & One gate triggered by $u$, producing $v$ & None\\
$\neg u\vee\neg v$ & One gate $c$ triggered by $u$, with no output
 & $c$ paired with each producer of $v$\\
$u\vee v$ & Two seeds, producing $u$ and $v$ respectively
 & The two seeds\\
\bottomrule
\end{tabular}
\end{center}

Use distinct positive seeds even for a repeated literal.
For an assignment satisfying all hard clauses, delete the gate
of each violated nonpositive clause. At a positive clause keep
one seed producing a true variable if possible, and delete
all remaining seeds of that clause. By induction along paths
every reached producer outputs a true variable. No forbidden
pair is reached. If the assignment violates $h$ soft clauses,
its deletion costs $p+h$.

Conversely, given a feasible gate deletion $Z$, set a variable
true if a surviving producer is reachable. A violated mixed
clause forces deletion of its gate, since otherwise the true
antecedent would produce its consequent. For a violated
negative clause, its gate would be reachable together with a
producer of the other variable. Thus this gate too is deleted.
At a positive clause at least one seed must be deleted and a
violation requires both. Every charge belongs to a distinct
occurrence. Hence there are at most $|Z|-p$ violations.
When $|Z|\le k+p$ this also proves that all hard clauses hold.

\paragraph{Why the projection is exact at the minimum.}
For an affordable formula optimum $\mathrm{OPT}$, the
minimum gate cost is $p+\mathrm{OPT}$ by the two directions.
At equality every payment beyond the compulsory one per
positive occurrence accounts for a violation in the reached
assignment. Otherwise we would have fewer than $\mathrm{OPT}$
violations.

Apply Lemma~\ref{ori:tuples} with $d=2$, no scalar controls,
all activations equal to one, and cap $k+p$. For each gate
list $L$ output precisely the soft occurrences $C$ for which
\[
                   \{\text{gates of }C\}\subseteq L .
\]
This tests the unique gate of a nonpositive occurrence
and \emph{both} gates of a positive one. If $L$ contains
a minimum gate deletion, the output contains the violations
of the corresponding optimum. Since $k+p\le(1+a)k$ and
each gate belongs to one occurrence, choosing the rate of
the lemma after fixing $a$ gives the desired bounds.

\bstep{Q03}{4}{Buying a variable or a relation}

Give each variable $x$ two tokens $x_0,x_1$. The value $i$
is encoded by setting just $x_i$ true, and buying $x$ sets both
true. Use the clauses
\[
 \begin{array}{ll}
 x_0\vee x_1&\text{hard},\\
 \neg x_0\vee\neg x_1&\text{soft if $x$ is editable, hard otherwise},\\
 u_{1-i}\vee v_{1-j}&\text{for each forbidden pair }(i,j)
                              \text{ of a relation on }u,v .
 \end{array}
\]
The last clauses inherit the status of the relation. A paid incident variable makes it true. Otherwise
exactly one clause fails on a violation, no matter how many pairs the
relation forbids. Treat unary constraints by the same rule with one token,
and repeated variables by restriction to the diagonal. Mapping each soft
occurrence to its owner therefore gives the exact objective, both for a
reference and for a covered optimum. This proves Theorem~\ref{t:origin}.

Positive integral prices can be capped at $k+1$ and encoded by that many
copies of each soft occurrence of a name. The construction time can then
acquire a polynomial in $k$, absorbed with a smaller fixed rate. For an
approximate reference instead use cap $ak+1$ when necessary, so a purchase it
actually makes has its true cost. On signed edges with both endpoints
editable these are joint vertex and edge lists under one objective.

\bstep{Q03}{5}{The excess coordinates of a cover}

The result can also be applied to its own starting problem. A matching has zero LP gap even when its minimum cover
is large. We can instead list the positions contributing
to the excess.

Reduce by integral LP coordinates as in Section~\ref{lp:init}. On the $n$
remaining vertices the bipartite double cover has a perfect matching. Write
its directed assignments as $v\mapsto\pi(v)$. Put a hard clause $x_u\vee x_v$
on every graph edge and a soft clause $\neg x_v\vee\neg x_{\pi(v)}$ on each
directed assignment, with multiplicity. For a cover $X$ the number of
violations is

\[
\sum_v\bigl(1_X(v)+1_X(\pi(v))-1\bigr)=2|X|-n.
\]

Every summand is zero or one because the assigned endpoints are adjacent.
Thus at doubled excess budget $2k$ obtain linear lists of the directed
assignments with \textbf{both} endpoints bought, covering an optimum for the
original graph after restoring the fixed choices. This characterization is
relative to the chosen reduction and permutation. The ordinary clauses
outside the list remain hard at verification. Combining with
\insideproof{module:Q02}{the bounded-width verifier} recovers the exact
search statement at the LP gap.

\section{A smaller parameter for Vertex Cover}\label{tuple:above}
The parameter in a hitting problem need not be the number of
selected vertices. A cover of a large matching has many unavoidable
purchases. We can instead name only the components where we pay
above a lower bound. We use the simultaneous tuple calculation above. We give
a direct way of compressing component names before computing their
rational representation.

Let $\tau,\lambda,\nu$ denote the vertex cover number, fractional
vertex cover optimum and matching number. For a target $b$ put
\[
                      h=b-(2\lambda-\nu).
\]
On $r$ disjoint triangles and budget $2r$, this parameter is zero,
whereas the excess above the LP is $r/2$ and above matching is $r$.

\begin{lemma}[Keeping the names of active families]\label{tuple:names}
In a directed graph let $M$ be the linkage matroid on ordinary
vertices from a single start with $h+1$ copies. Let
$\mathcal D_i$ be explicit families of sets of size at most a fixed
$d$, indexed by names $i$. At a flat $F$ of rank at most $h$, call
$i$ active if some $D\in\mathcal D_i$ misses $F$. In deterministic
polynomial time one may keep $O_d((h+1)^{d+1})$ named sets so that
at every such flat with at most $h$ active names, \emph{all}
active names occur on a retained set missing that flat.
\end{lemma}
\begin{proof}
Take a disjoint union with a network for the uniform matroid of
rank at most $h+1$ on the indices, using $h+1$ source vertices
complete to the indices. Thus both ground types are represented
in one gammoid of rank at most $2(h+1)$. At each arity $j$
encode a set as the tuple of its $j$ members in fixed order,
followed by its name. Use $j+1$ copies of this same gammoid in
the constant-arity representative theorem~\cite[Corollary~1.4
and Theorem~1.5]{cover}, as in \mref{Q02}. The same representation
is used in every layer. Empty sets need just the name layer.

Fix an active $i$ and a witnessing set at its arity. In every
ordinary layer query a basis of $F$. In the name layer query all
\emph{other} active names. These indices are independent. A
retained extension must be disjoint from $F$, so its name is
active, and cannot be one of the other active names. Hence the
retained witness is for $i$. Taking subsets of the families
cannot introduce an active name.
\end{proof}

\closingpiece{145pt}
\begin{corollary}[A list of the active names]\label{tuple:name-list}
At every fixed small rate we can generate linear lists in $h+1$,
some list containing every active name at any given flat satisfying
Lemma~\ref{tuple:names}, in deterministic
$O_\epsilon(2^{\epsilon h}N^c)$ time, for fixed $d$.
\end{corollary}
\begin{proof}
Let $P$ be the set of ordinary endpoints in the retained tuples.
The directed cut cover~\cite[Theorem~1.2]{cover}, with all source
copies on one side and $P$ on the other, keeps a polynomial set in
$h+1$. Bypass omitted vertices. For each $T\subseteq P$, a
minimum cut from the sources to $T$ is retained, and bypassing
preserves paths after deleting retained vertices. Thus all ranks
on $P$ are unchanged, including for cuts using endpoints. In
particular $F\cap P$ is a flat of the restriction. Compute a
rational linkage representation on this graph as in the scalar
construction following Lemma~\ref{val:ranks}. Reduce to at most $h+1$
rows and write $a_v$ for the resulting
columns. At an appropriate rational vector $u$,
$a_v^{\mathsf T}u=0$ precisely on $F\cap P$, by avoiding the
finitely many proper hyperplanes in the annihilator of its span.
Apply Lemma~\ref{S:lem:basis} to
\[
      p_i(u)=\sum_{\substack{D\text{ retained}\\\text{with name }i}}
                          \ \prod_{v\in D}(a_v^{\mathsf T}u)^2 .
\]
The support is exactly the active names. The empty product is one.
The rational representation takes only quasipolynomial time in
$h+2$, absorbed in the fixed rate. There is no attempt to find
the witnessing flat.
\end{proof}

\begin{theorem}[Above the Lov\'asz--Plummer bound]\label{tuple:LP}
Vertex Cover with budget $b$ has deterministic
decision and recovery in $2^{o(h)}N^{O(1)}$ time for $h\ge0$.
A negative $h$ rejects.
\end{theorem}
\begin{proof}
First remove the one and zero sets $P,Z$ of a half-integral LP
optimum, paying $|P|$. For $S\subseteq P$ there are at least
$|S|$ neighbors in $Z$. Otherwise lowering the coordinates on $S$
to $1/2$ and raising those on $N(S)\cap Z$ to $1/2$ improves
the fractional optimum. By Hall's theorem there is a matching
from $P$ into $Z$. Every integral cover therefore pays at least
$|P|$ in $P\cup Z$, and replacing its choices there by $P$ covers
all edges incident with these vertices, since $N(Z)\subseteq P$.
The matching extends any residual matching, so the residual
matching number is at most $\nu-|P|$. Writing primes for the reduced quantities, we obtain
\[
 b'=b-|P|,\qquad \lambda'=\lambda-|P|,\qquad
 h'=b'-2\lambda'+\nu'=h+|P|+\nu'-\nu\le h .
\]
The equality for $\lambda'$ follows by restricting the optimum
and extending any better residual solution by the original zero
and one values. Use the reduced quantities below.

By the nice Gallai--Edmonds decomposition~\cite[Lemma~9]{kratschLP},
write the graph as $A,B,D$ with a perfect matching on $B$, no edges
between $B$ and $D$, and factor-critical components in $D$. Here factor-critical means that deleting any one vertex
leaves a graph with a perfect matching. A maximum matching
uses a near-perfect matching in each such component
and matches each $a\in A$ to a distinct component. Each singleton
component $d_a$ is matched to some $a\in A_1$. Put $A_3=A-A_1$
and let $C$ range over the nonsingleton components. Write
$t_C=(|C|+1)/2$. A cover needs at least $t_C$ vertices in $C$,
since removing any selected vertex leaves a perfect matching there.
Consequently the following sum is a lower bound,
\[
                 L=|V|-\nu=|A_1|+|B|/2+\sum_C t_C .
\]
On this ground the LP optimum is $|V|/2$, proving also the
original lower bound after undoing the initial reductions.

\step{Normalize the uncovered positions}
On $A$ draw arcs from a root to $A_3$ and arcs
$x\to a$ for each $a\in A_1$ and $x\in N(d_a)-\{a\}$.
For an affordable optimum $W$, delete in this network
\[
   Y=(A_3\cap W)\ \cup\ \{a\in A_1:a,d_a\in W\}.
\]
Each reachable $a$ is outside $W$, by induction along a path.
Close the unreachable set in the source matroid with $h+1$ root
copies. Its flat $F$ has rank at most $|Y|\le h$. A minimum cut to
$F$ leaves exactly $R=A-F$ reachable, since separating any
additional vertex would contradict flatness. A minimum of size at
most $h$ cannot usefully pay for interchangeable root copies.
Select $A-R$ and precisely the singletons having a neighbor in $R$.
This costs at most $|A_1|+r(F)$. A selected $A_3$ must be cut,
and paying both ends of a singleton pair requires the cut of its
$a$ by the incoming arc. Indeed if $a,d_a$ are both selected, some $x\in R$ sees
$d_a$ and the arc $x\to a$ forces $a$ into the cut. Each
additional payment is charged to a distinct gate. Since
$R\subseteq A\setminus W$, every vertex newly left uncovered
on the singleton side has all its neighbors covered in $A$,
and the original choices in $B$ and the nonsingleton
components still suffice.

\step{Locate the exceptional components}
In $\mathcal D_C$ put every $Q\subseteq A$ of size at most three
for which no size-$t_C$ cover of $C$ contains $N(Q)\cap C$.
Test this in polynomial time by guessing one selected vertex,
asking for exactly one endpoint on each remaining matched edge,
and imposing the ordinary cover and forcing clauses in 2-SAT.
More explicitly, for each proposed $z\in C$ in the cover,
compute a perfect matching of $C-z$. Set $c_z=1$, impose
$c_u\lor c_v$ on every edge and $\neg c_u\lor\neg c_v$ on
each matching edge, and pin $c_v=1$ for $v\in N(Q)\cap C$.
There are precisely $1+(|C|-1)/2=t_C$ selected vertices in
any satisfying assignment. Conversely each tight cover has
some selected $z$ and then takes exactly one endpoint of each
edge of this perfect matching.
The critical-set lemma~\cite[Lemma~1]{kratschLP} gives at most
three forced vertices in a minimal obstruction to a tight cover.
Choose one witnessing neighbor per vertex. Thus $C$ costs extra
at $R$ precisely when some $Q\in\mathcal D_C$ is contained in $R$.
At most $h$ components have this property. Obtain lists $U$ of
components by Corollary~\ref{tuple:name-list}. On a covering
branch every component outside $U$ can be made tight, independently.

\step{Charge the correct excess}
Let $H$ be induced by $B$ and the components in $U$. Its internal
matching $M_H$ leaves one vertex uncovered per chosen component.
Require the edge-cover clauses $c_u\vee c_v$ on every edge, and
charge for selecting both ends of a matched edge or an uncovered
vertex. Write $f_H$ for the soft failures of a cover $C_H$.
The matching edges each contribute a baseline of one, so
\[
 f_H=\sum_{uv\in M_H}(c_u+c_v-1)
       +\sum_{v\in V(H)\setminus V(M_H)}c_v
     =|C_H|-|M_H|.
\]
Its contribution to the original lower bound was $|M_H|+|U|$,
so we have soft budget $\ell=h+|U|$. First solve this instance on $H$ alone
by Almost 2-SAT from \mref{Q02}. Reject this branch on failure.
Flip the coordinates of that cover to zero. The hard clauses now
hold at zero, with at most $\ell$ positive soft clauses.

For each $a\in A$ let the wire $u_a$ assert that $a$ is unselected.
In one rooted tuple network impose the following requirements.
\begin{itemize}
\item A soft positive unit at each $a\in A_3$ charges its selection.
At each $a\in A_1$ use a single deletable gate from every
$u_x$ with $x\in N(d_a)$ to $u_a$.
\item Edges inside $A$ forbid two true wires. An edge from $a$
to $v\in H$ requires $u_a\Rightarrow c_v$, an implication or
a negative pair after the flips.
\item For each component outside $U$, forbid every tuple in
$\mathcal D_C$ from being entirely true. An empty tuple rejects
the current list. Use the original families at this step.
\end{itemize}
A true wire means a reachable protected vertex. A soft
positive unit is a path from the root through a deletable
gate to its wire. A soft negative unit forbids reachability
of a deletable gate fed by its wire. Thus either unit costs
one on violation with no fixed offset. For a soft positive
pair use the two seeds in Step~6 of \mref{Q02}, and for a hard
implication or negative pair use a direct arc or forbidden
tuple. The cap is $\ell+p\le2\ell$, where $p$ counts the
positive binary soft clauses.

\step{Correspondence of costs}
Let $R$ denote the unselected vertices in $A$ and put
\[
  e_A=|A_3\setminus R|+
       |\{a\in A_1\setminus R:N(d_a)\cap R\ne\varnothing\}|.
\]
Select exactly the singletons having a neighbor in $R$.
For a cover tight on every component outside $U$, its total
cost and the corresponding network price are, respectively,
\[
             L+e_A+f_H-|U|,\qquad p+e_A+f_H .
\]
For the forward direction, use the normalized cover on a
covering list. Pay for each soft violation, the compulsory
seed per positive pair, and the gate at $a\in A_1$ exactly
when both $a,d_a$ are selected. Reachability then stays
within the designated true wires. This is sufficient for
all tuple prohibitions. The two prices show that budget
$L+h$ gives network cost at most $p+\ell$.

Conversely take $R$ from actual reachability, and unflip the
bits on $H$. Hard edges are covered. At a selected $a\in A_1$
with $N(d_a)\cap R\ne\varnothing$ the gate feeding its wire
must have been bought. These payments and those for $A_3$
are distinct from the soft payments on $H$. Thus
$p+e_A+f_H$ is at most the network price. The tuple tests
give a tight extension on each component outside $U$, recovered
by the 2-SAT procedure above. The cover costs at most $L+h$.

At fixed list rate the final cap is $O_\epsilon(h+1)$. The
subexponential tuple solver, direct recovery and uniform simulation
give the claim. No call to Vertex Cover at the same parameter
was used to start the argument.
\end{proof}

\closingpiece{278pt}
\subsection{Consequences using the same excess}
Since $\nu\le\lambda$, the bound also applies with the excess above
$\nu$ or $\lambda$ as parameter. The simpler above-matching encoding
just uses a maximum matching, with the same soft clauses as on $H$.

A graph is K\"onig if $\tau=\nu$. Given a set $P$ whose removal
makes it K\"onig, a cover of $G-P$ at its matching bound together
with $P$ suffices whenever the budget reaches $\nu(G-P)+|P|$.
Otherwise the excess over $\nu(G)$ is at most $|P|$. This includes
a supplied transversal to bipartiteness or to a forest.
With a perfect matching the fewest vertices that must be removed
to become K\"onig is $2(\tau-\nu)$. Indeed deleting $j$ vertices
to a K\"onig graph gives $\tau\le j+(n-j)/2$. Conversely keep a
maximum independent set and its distinct partners in the perfect
matching. The partners form a cover of the resulting graph and have
the same size as its matching.

For edge deletion disjoint from a specified maximum matching, require
exactly one selected endpoint per matched edge and no selected
unmatched vertex. Charge one for each uncovered edge. This is
Almost 2-SAT, and the matching remains as an equality certificate.
For deletion to renamable Horn, use one flip bit per variable.
Forbid every pair of literals of a clause from being simultaneously
positive after the flips. Erasing a variable removes exactly its
pairs. This is the occurrence-erasure convention for deletion
backdoors. The clauses involving a deleted variable disappear, exactly as in the variable-deletion construction of Section~\ref{module:Q03}.
\clearpage
\unit{multiway}{Multiway Cut with arbitrarily many terminals}
\section{From a list to an exact cut by counting components}
\label{multi:bridge}

In a two-terminal cut we can name the sides by one bit.
With $t$ terminals one might expect to name a surviving
component by $\lceil\log t\rceil$ bits. This can be too
expensive on a linear list. Instead we use just two counts
of connected components. This lets us treat the two versions
of Multiway Cut together. We start with evaluation because it
specifies exactly what the two list theorems must preserve.
Theorems~\ref{em:lists} and~\ref{mv:lists} can choose different
representatives as long as one minimum survives. Even a dense
graph on the eligible vertices admits the sparse test below.

\begin{lemma}[The extra vertex]\label{multi:star}
Let $J$ have a set $T$ of terminals and write $\kappa(J)$
for its number of connected components. Form $J^+$ by adding
one new vertex adjacent exactly to $T$. Then $J$ separates
all the terminals from one another if and only if
\[
            \kappa(J)+1-\kappa(J^+)=|T|.
\]
\end{lemma}
\begin{proof}
The new vertex and the components meeting $T$ form a single
component. All other components are unchanged. Thus the left
side counts the components containing a terminal. It equals
$|T|$ precisely when every such component contains just one.
This also proves the formula when $T$ is empty.
\end{proof}

\begin{theorem}[Exact search with many terminals]\label{multi:exact}
Undirected unit Edge Multiway Cut
and Vertex Multiway Cut admit deterministic
$2^{o(k)}N^{O(1)}$ decision and recovery for arbitrarily many
protected terminals. Additional protected vertices are permitted
in the vertex problem.
\end{theorem}
\begin{proof}
For each fixed rate Theorems~\ref{em:lists}
and~\ref{mv:lists} give families of lists of $O_\epsilon(k+1)$
original objects each. Some list contains a minimum if the
instance is affordable. We show how to search one list of $p$
objects at scale $p+1$.

\paragraph{Deleting edges.}
Contract every unlisted edge. If two terminals have merged,
no solution on this list exists. Drop loops and isolated vertices,
including isolated terminals, retaining distinct parallel edges.
Every path projects to a walk, and every surviving quotient walk
lifts through the contracted connected sets. This graph has
at most $p$ edges and at most $2p$ incident vertices. Use one
survival bit per edge, the two copies of the graph in
Lemma~\ref{multi:star}, and a linear-size budget circuit.
The added star has only linearly many edges. All vertices,
including isolated vertices created by a decision, are counted.

\paragraph{Deleting vertices.}
First discard any protected site from the list. Let $L$
be the remaining list. In $G-L$, whose vertices are now
permanently present, reject a
component containing two terminals. Complete the listed
neighbors of each such component to a clique. Retain the
original edges between listed vertices. A permanent component
with a terminal also imposes its label on its surviving listed
neighbors. For $v\in L$ write
\[
 \Lambda(v)=\{t\in T:\text{the component of $t$ in $G-L$
                                  has a neighbor of $v$}\}.
\]
If $|\Lambda(v)|\ge2$, then two terminals are joined through
$v$ and permanent components unless $v$ is deleted. Make these
payments, remove the vertices and reject above budget. Each remaining listed vertex now
has at most one prescribed label. There are at most $p$ labels
that still occur.

Introduce one protected terminal per occurring label and join it
to all the corresponding vertices. This auxiliary graph agrees on
terminal separation for \emph{every} allowed deletion. An original
path contracts its passages through permanent components. In the
other direction a clique edge represents a path through the
corresponding component. Each introduced terminal connects only
neighbors of the same permanent component. Components with no
remaining incident label can be ignored as terminal constraints,
but the clique edges of a terminal-free component can still be
necessary.

Give each listed vertex one deletion bit. Keep its site in the
two graphs of Lemma~\ref{multi:star} and deactivate all its
incident edges when deleted. The isolated copy contributes one
to both counts and cancels. An edge reads at most two deletion
bits. The two graphs therefore have $O(p+1)$ sites and variables,
even when the cliques introduce quadratically many possible
edges. Apply Theorem~\ref{active:thm} to this dense description,
using a comparison of two counts and the budget as the output
circuit. Corollary~\ref{num:sparse} applies to
\emph{sparse} descriptions. The reduction of the number of
active edges is part of the proof.

Apply Proposition~\ref{g:three} with the list size and verification
cost just established. All original identities have been retained
for lifting. For fewer than two terminals the answers are immediate.
\end{proof}

\begin{corollary}[Deletable terminals and arbitrary hyperedges]
\label{multi:cor}
The vertex result gives the same time bound for
deletable terminals, with obligations only among surviving
terminals, and for arbitrary-rank Hyperedge Multiway Cut by
number of hyperedge deletions.
\end{corollary}
\begin{proof}
Replace a deletable terminal's designation by a protected terminal
leaf at that vertex. Deleting the old vertex isolates its leaf.
For a hypergraph take the incidence graph and protect all point
vertices. A hyperedge is one deletable vertex regardless of its
size. Distinct copies of a hyperedge have different vertices.
Incidence paths express exactly the required connections.
\end{proof}

\paragraph{What remains structural.}
The next arguments construct the lists without an accelerated
numerical solver. For edges, a single family can serve all
partitions at a cost measured by total terminal degree.
Requiring all terminals to be different lets us reduce this degree
to at most twice the optimum. In the vertex problem one deleted
site can meet arbitrarily many colors. The reduction there has to
account for such a site only once.
\section{Locating a small set of candidate edges}\label{module:M01}

\begin{prooftext}{M01}

\bstep{M01}{1}{Result and scope}

Let $G$ be an undirected unit multigraph, with parallel edges individually
named. A partition of its terminals $T$ asks to disconnect terminals in
different parts. Additional separations are permitted. Equivalently give the
parts distinct labels, assign these labels to their terminals, and minimize
the number of edges with differently labeled endpoints. A cut can be colored
component by component. Conversely the bichromatic edges of any valid
labeling form a cut.

\begin{theorem}[Two parameters for edge lists]\label{em:lists}
For every fixed $\eta>0$ the following lists of $O_\eta(K)$
original edges can be constructed deterministically in total
time $O_\eta(2^{\eta K}N^c)$, with $c$ absolute.
\begin{enumerate}
\item For $K=\max\{1,\sum_{v\in T}\deg v\}$, one family serves
all partitions of $T$. For each partition, some list contains
a minimum cut separating its different parts.
\item For Edge Multiway Cut take $K=k+1$. Some list contains
a minimum cut whenever the optimum is at most $k$, without
a bound on the number or degrees of terminals.
\end{enumerate}
\end{theorem}
Neither construction uses a numerical solver. Contracting the
complement of a list forces all its omitted edges to survive.
The optimum of that restriction can only increase. Taking the
minimum over the lists recovers the original optimum in the
stated range. The union of all lists can be large.

\step{Plan of the proof}
For part~1 let $m$ be the current number of edges. We repeatedly
reduce the ratio $m/K$ at the original price. First contract
a large terminal-free region whenever its boundary is too
small. We then construct forests routing the representatives
of small edge blocks to the terminals. For any one optimum,
some forest has few edges of that optimum. Guessing just those
edges gives each vertex a proposed label expressed by one of
$O(K)$ symbols. Three rank computations turn the low total
degree of the incorrect proposals into a smaller list.
Step~6 sums the costs, and Step~7 deduces part~2 by contracting
isolating cuts.

\bstep{M01}{2}{Starting graph and a local reduction}

Drop loops and components with at most one terminal. Isolated terminals need
no decisions and can be restored. Work with $K$ at least the terminal volume
and at least one. Then \(|T|\le K\) and every query has price at most $K$ by
cutting the terminal incidences. Keep all terminal-incident edges available
in every subsequent pool. Contractions are only between nonterminals. Drop
loops when created.

\bsub{One initial bound}

Set aside the edges directly joining terminals. These have
a fixed cost for each partition and are kept on every list.
Let $D$ be the remaining number of terminal incidences.
When $D=0$ the rest is immaterial. Otherwise apply Sheng and
Xiao~\cite[Lemma~2.2]{em:kernel} with threshold $K$.
They contract internal edges in deterministic polynomial time,
leaving at most $KD^5+D$ edges while preserving the value for
each partition up to the threshold. Every value here is at
most $D\le K$, by buying all contacts. Restoring the direct
edges leaves $m\le K^6+K$ original edge identities since each
direct edge used two terminal incidences. Every cut lifts
through the contractions.

\bsub{A local size-versus-boundary property}

Fix an integer \(g\ge2\). There is an effective increasing integer bound

\[
L=L(g)=g^6+g+1
\]

with \(L\ge2\) such that we can enforce

\begin{equation}\label{em:local}
\boxed{\quad A\cap T=\varnothing,\quad G[A]\text{ connected},\quad
|\partial A|<g\quad\Longrightarrow\quad |E(G[A])|<L.\quad}
\end{equation}

Here $\partial A$ is the physical edge boundary with
multiplicities. Apply the same simultaneous reduction locally.

Enumerate sets of fewer than $g$ edges and components after
their removal. Every connected set in \eqref{em:local} occurs by removing
its boundary. For a violation form the graph inside $A$,
giving each outgoing edge a separate pendant terminal stub
at its inner endpoint. There are fewer than $g$ stubs.
Use the simultaneous reduction with threshold $g$, covering
every partition since all stub edges together cost less than
$g$. It leaves fewer than $L$ edges. Some internal edge
is contracted, so for each partition some minimum avoids
that edge. When there is no stub we can contract the whole
component.

For lifting, fix any global minimum labeling. Give the stubs the labels of
their outside endpoints, also on formerly bought edges. The old internal and
boundary price is feasible. An equally good or better local completion
avoiding the selected edge can be pasted back while keeping every outside
label unchanged. Thus the chosen contraction preserves some optimum for each
global query. Every solution after contraction lifts by using one common
label on each contracted set. Repeat until \eqref{em:local} holds. With $m$
the initial order in edges of this step, the time is

\[
(m+g+2)^{O(g)}.
\]

We will use \(g=\log^{O(1)}(K+2)\), so this is \(2^{\log^{O(1)}(K+2)}\) after the initial reduction.

\bstep{M01}{3}{A family of forests of small edge load}

\begin{lemma}[Routing the blocks]\label{em:forest}
Suppose~\eqref{em:local} holds. Discard components without
terminals, also in the hypergraph application. Put $b=2gL$. Partition the edges into
connected blocks of fewer than \(2b\) edges. For each of a polynomial number
of offers give every block a representative vertex of that block and a forest
containing the representatives and rooted at $T$, with exactly one terminal
in each tree. Isolated terminal roots are allowed. Representatives may change
between offers. For every edge set $X$ some offer has

\begin{equation}\label{em:load}
|X\cap P|\le 7|X|/g,
\end{equation}

where $P$ is the set of physical forest edges. The blocks
are fixed across the offers.
\end{lemma}

\begin{proof}
The case of no edges is immediate. Assume $m>0$.

\bsub{Blocks}

In each component root a spanning tree at a terminal. Process vertices bottom
up. Assign every nontree edge to one of its endpoints. At a vertex take each
assigned edge as an item and each child's residual edges together with its
parent edge as an item. Each item is connected, touches the current vertex
and has at most $b$ edges. Accumulate items to size at least $b$, output that
block, and restart. Pass fewer than $b$ residual edges to the parent. A final
nonempty residual at the root takes that terminal as representative. All
other blocks have sizes in \([b,2b)\). Applying this construction inside any
such block at threshold $L$ gives at least $g$ edge-disjoint connected
subblocks of at least $L$ edges. Indeed fewer than $g$ full subblocks and a
residual of fewer than $L$ edges could not reach \(2gL\).

\bsub{For any edge weights find a cheap forest}\label{edge:steiner}

Give edges arbitrary positive rational costs \(w_e\), of total $W$. In every
full block choose a cheapest one of its $g$ subblocks and fix any vertex
there as representative. The union $J$ of chosen subblocks has cost at most
\(W/g\). Temporarily identify all terminals to a root $o$ for routing.
Require a Steiner tree through $o$ and the representatives. On the remaining physical edges use fractional capacities

\[
x_e=1/g+\mathbf 1[e\in J].
\]

Every cut separating a required vertex from $o$ has capacity at least one.
Indeed for a root-free side take the connected component $A$ there containing
that representative. If its boundary has at least $g$ edges this follows
immediately. Otherwise the chosen connected subblock must leave $A$ by
\eqref{em:local}, so a boundary edge has the extra unit. No subblock is
needed for a representative at $o$. Hence the fractional cost is at most
\(2W/g\).

For completeness, the following primal--dual argument rounds
this fractional solution at cost at most $4W/g$. Use a dual
variable $y_S\ge0$ for each cut separating required vertices.
The dual constraints are
\[
                 \sum_{S:e\in\partial S}y_S\le w_e
                     \qquad(e\in E).
\]
Start with the singleton components and zero duals. While
required vertices lie in distinct components, call a component
active when it contains a required vertex. Raise the duals of
all active components at unit speed up to the first tight
edge joining different components. Add this edge and merge its
components, processing ties one at a time. No internal edge
receives further load. All dual constraints remain feasible.

Prune to a minimal subtree $T'$ containing the required vertices.
Every retained edge is tight. At an earlier growth step, contract
the then current components in $T'$. Each intersection with $T'$
is connected when nonempty, since the selected edges always
formed a forest. Every inactive node of the contracted tree has
degree at least two, by pruning. If there are $a$ active nodes,
their degree sum is therefore at most $2a$. This bounds the
rate of increase of $\sum_S y_S|\partial S\cap E(T')|$ by twice
that of $\sum_S y_S$. Integrating and using the fractional cut
inequalities gives
\[
   w(T')=\sum_S y_S|\partial S\cap E(T')|
       \le 2\sum_S y_S\le 2\sum_e w_e x_e\le 4W/g .
\]
This is the usual
\href{https://courses.cs.duke.edu/fall19/compsci638/fall19_notes/lecture13.pdf}{Steiner forest primal--dual analysis}.
When $o$ is the only required vertex, the empty tree suffices.

Undo the identification of $o$. Each branch of the tree attaches to exactly
one physical terminal and branches at the same terminal can share that root.
We obtain the asserted forest. The selected subblocks were used to price the
fractional solution. Their edges need not be included in the output forest.

\bsub{Multiplicative weights}

Start all $m$ weights at one. Repeat \(t=g\lceil\log_2(m+2)\rceil\) times,
recording the representatives and forest $P$ just constructed and doubling
the weight of every forest edge. Total weight grows by a factor at most
\(1+4/g\) per step. An edge used $h$ times has weight \(2^h\), so

\[
h\le\log_2 m+t\log_2(1+4/g)\le 7t/g.
\]

Consequently the recorded forests $P_1,\ldots,P_t$ satisfy
\[
    \frac1t\sum_{i=1}^t |X\cap P_i|
      =\frac1t\sum_{e\in X}|\{i:e\in P_i\}|\le \frac{7|X|}{g}
\]
for every $X$. Some member of this public family therefore
satisfies~\eqref{em:load} for the specified $X$. All weights have polynomial
bit length. The tree growth uses only polynomially many rational operations
with polynomial bit length, for example each positive time increment divides
a residual cost by one or two.
\end{proof}

\bstep{M01}{4}{Guess just the forest changes}

Fix a query and an optimal labeling \(\sigma\) with crossing set $X$ of size
at most $K$. For each forest enumerate every subset of at most
\(\lfloor7K/g\rfloor\) forest edges as changed. By \eqref{em:load} one branch
guesses exactly \(P\cap X\). The remaining forest has at most \(|T|+7K/g\)
components. Give each of these components one symbol for its common hidden
label. This does not require naming a terminal or even testing which two
symbols have equal values. Give every edge its block representative's symbol
as a proposal.

To work on original vertices choose one incident edge per vertex and use its
proposal as \(d_v\). The choice is coordinated by a single parameter
\(u\in[0,1)\). At $v$ of degree $d$ take position \(1+\lfloor du\rfloor\) in
its list of incident edges. Try one $u$ per interval cut out by all
breakpoints, only \(O(m+1)\) trials. There are no isolated vertices of
interest. The parameter $u$
is shared across vertices. Independence between vertices is
unnecessary since the analysis only uses the sum of the
marginal error probabilities.

On the correct forest guess, any block disjoint from $X$ is monochromatic,
including its representative. At most $K$ blocks meet $X$, containing fewer
than \(2bK\) edges in total. For uniform $u$, the expected sum of degrees of
wrong vertices equals the number of incidences with a wrong proposal, at most
\(4bK\). Thus on one of these deterministic trials there is an assignment of
\(O(K)\) symbols with

\begin{equation}\label{em:volume}
\sum_{v:d_v\ne\sigma(v)}\deg v\le 4bK.
\end{equation}

In~\eqref{em:volume} we write $d_v$ also for the value of the
symbol under that assignment. The algorithm stores only the
symbol. In particular the degree-weighted bound uses no hidden
variable per incidence, even at a high-degree junction.

\bstep{M01}{5}{Three rank computations shrink the domain}

Using the vertex proposals \eqref{em:volume} makes both exposure tests
linear. Every vertex stays present, so no activation products
are needed in this step.

\begin{lemma}[Sampling a matroid away from a small set]
\label{edge:rank-sample}
Let $M$ be a matroid of rank $r$ on $E$ with a polynomial-time
rank oracle. Given integers $a\ge0$ and $H\ge2$, put
$f=\lfloor a/H\rfloor$. We can generate pairs $(R,Q)$ satisfying
\[
          R\subseteq Q\subseteq E,\qquad
          E\setminus Q\subseteq\operatorname{cl}_M(R),
                   \qquad |Q|\le Hr+a .
\]
For each $D\subseteq E$ with $|D|\le a$ some pair satisfies
$R\cap D=\varnothing$. Apart from polynomial factors, the
logarithm of the running time is
\begin{equation}\label{em:sampler}
 O\!\left((f+1)\log H+f\log(2+r/\max\{1,f\})\right).
\end{equation}
\end{lemma}
\begin{proof}
Initialize $R=Q=\varnothing$. At each round use $M/R$ on the
unprocessed ground $E\setminus Q$. Its rank oracle evaluates
$r_M(R\cup S)-r_M(R)$ on a set $S$. Perform the following steps.
\begin{enumerate}
\item Extract $H$ successive disjoint bases, each a basis of
the ground remaining after extracting the preceding ones,
and add them all to $Q$. If the remaining rank becomes zero,
stop early and output $(R,Q)$.
\item Otherwise choose one of these bases $B$ and guess a
subset $D_B\subseteq B$. Put $R\gets R\cup(B\setminus D_B)$.
Continue on the unprocessed ground. Allow at most $f$ guessed
elements in total.
\end{enumerate}
The algorithm branches over all choices in the second step.
A basis obtained partway through the first step still spans
the final unprocessed ground of the round.

For coverage, at each round choose a basis minimizing $|B\cap D|$
and take $D_B=B\cap D$. The disjoint bases together contain
at least $H|D_B|$ distinct members of $D$, all of which are now
processed. The cumulative cap therefore holds. Moreover, if
$r_i$ is the rank at the start of round $i$, spanning gives
$r_{i+1}\le |D_B|$. This last inequality holds for every branch,
so
\[
            \sum_i r_i\le r+f,\qquad
            |Q|\le H\sum_i r_i\le Hr+a .
\]
At termination every remaining element has rank zero modulo
$R$, proving the closure assertion.

A zero guess ends the recursion. Encode at most $f+1$ basis
choices and at most $f$ positions among the concatenated chosen
bases, of total length at most $r+f$. The choices are recoverable
in order since the bases are constructed deterministically from
earlier choices. The binomial bound on
$\sum_{i\le f}\binom{r+f}{i}$ gives~\eqref{em:sampler}, also
for prefixes. When $f=0$ no marked position is needed.
\end{proof}

For a list of public homogeneous linear equations with $r$ coordinates and at
most $a$ violations at a hidden assignment, use the row matroid and avoid the
violated rows. Their indices all belong to $Q$ on a covering offer, since
every row in the span of satisfied equations is satisfied. The coordinates
may be actual labels encoded by distinct integers. In the applications below
the rows are simply equalities of two symbols.

\bsub{One exchange for cuts and lists of colors}

In an undirected graph $J$ on unit-cost sites, a solution deletes
a set $X$ and colors the survivors. Adjacent survivors must
agree. At each site $v$ let $A_v$ be an arbitrary set of
allowed colors when $v$ survives. It may be empty. A prescribed
color, or \emph{pin}, restricts $A_v$ to this color, and several
requirements act by intersection. Fix one default color $d(v)$
on each component of $J$ before deletion. Let $S$ contain
$\{v:d(v)\notin A_v\}$. It may contain other sites as well. We want to restrict the
purchases on a specified set $C\subseteq V(J)$. We will know
$J,S,C$, but the defaults, lists and solution can all be hidden.

For $v\in V(J)$ split the site into $v^-,v^+$, joined by a
unit arc from input to output and an unlimited reverse arc.
For each adjacency $uv$ include unlimited arcs $u^+\to v^-$
and $v^+\to u^-$. Capacity $|V(J)|+1$ suffices for an unlimited
arc. The sources are $S^-=\{v^-:v\in S\}$. For $R\subseteq C$
let $r(R)$ be the minimum cut value to $R^+=\{v^+:v\in R\}$.
This is a gammoid rank on $C$, by vertex Menger with deletable
endpoints and trivial paths allowed. The reverse arcs do not
change paths, as a simple path never returns to an input it
has just visited. Use flow as the rank oracle.

\begin{lemma}[Restoring the default color]\label{em:default}
Suppose at most $a$ surviving sites of $C$ have a nondefault
color in a solution. Apply Lemma~\ref{edge:rank-sample} to $r$
with allowance $a$ and parameter $H$. For each pair $(R,Q)$
let $V$ be the smallest minimum source shore for $R^+$ and
let $\delta(V)$ denote the sites whose unit arc leaves $V$.
For some pair, there is a solution of no greater cost in which
every site of $C$ outside
\[
                    Q\cup(C\cap\delta(V))
\]
survives at its default. This set of exceptions has size at most
$(H+1)r(C)+a$. The conclusion is simultaneous over all choices
of hidden data satisfying the assumptions.
\end{lemma}
\begin{proof}
Every output $v^+\in V$ with $v\in C$ has $v\in Q$.
Otherwise $r(R\cup\{v\})=r(R)$, giving a minimum shore for $R^+$
that excludes $v^+$. By submodularity the smallest minimum shore
is contained in every such shore. Also $|\delta(V)|\le r(C)$,
proving the size bound.

Let $D$ be all surviving sites colored differently from their
default, including those outside $C$. Choose $(R,Q)$ with
$R\cap(D\cap C)=\varnothing$. Put
\[
           U=\{v^-,v^+:v\in D\}\cup\{v^-:v\in X\}.
\]
Every surviving neighbor of a member of $D$ also belongs to
$D$. Hence no unlimited arc leaves $U$ and
$\operatorname{cap}(U)=|X|$. The set $U$ can miss sources
but avoids $R^+$. Thus $U\cup V$ is a feasible shore for $R^+$.
Submodularity and minimality give
\begin{equation}\label{em:shore}
 \begin{aligned}
    \operatorname{cap}(U\cap V)
       &\le \operatorname{cap}(U)+\operatorname{cap}(V)
                         -\operatorname{cap}(U\cup V)\\
       &\le \operatorname{cap}(U)=|X|.
 \end{aligned}
\end{equation}

Delete $\delta(U\cap V)$. Retain the old color at each site
with output in $U\cap V$ and give every other survivor its
default. An inside output forces every neighboring input inside.
Thus each surviving neighbor also keeps its old color, and all
other surviving adjacencies agree by the component default.
If $d(v)\notin A_v$, the input $v^-$ belongs to $V$
because it is a source. It also belongs to $U$, since $v$
was bought or survived at a different color. Thus $v$ is bought
again or keeps its old allowed color. At every other site the
default is allowed, even on a restored vertex. This proves the
claim for arbitrary lists, including conflicting pins. Finally each new purchase in $C$ either has its output
in $V$ or its gate leaving $V$. The same containment holds
for each surviving nondefault site of $C$, proving the claim.
\end{proof}

\bsub{Two systems of equalities}

Use $a=5bK$, $H=b^3$ in all three calls to
Lemma~\ref{edge:rank-sample}. By~\eqref{em:volume},
the first system
\[
                       d_u=d_v\qquad(uv\in E)
\]
has at most $K+4bK\le a$ failures. A failure lies in $X$ or
has an endpoint with a wrong proposal. Call the offered
set $Q$ of the first call $Z$, and put $A=T\cup V(Z)$,
where $V(Z)$ denotes all endpoints. On the covering offer
every component of $G-A$ has a common proposed value, its
\emph{default}. Give each $u\in A$ a fresh symbol $s_u$ whose
hidden value is its actual label $\sigma(u)$.

The second system has one row for every edge incident to $A$,
with all parallel edges retained.
\[
       s_u=s_v\quad (u,v\in A),\qquad
       s_u=d_v\quad (u\in A,\ v\notin A).
\]
Again at most $a$ rows fail. An internal row fails exactly
on a purchased edge. A crossing row can fail only on a
purchased edge or at an incorrect proposal outside $A$.
On a covering offer the second set $Q$, now called $B$,
therefore contains every purchased internal edge and every
boundary edge prescribing a nondefault value. Keeping all
edges within $A$ would be too costly in the presence of
parallel edges.

\bsub{Third exposure and exchange}

Use one site per edge with at least one endpoint outside $A$.
Let $C$ be all these sites. Two sites are adjacent in $J$ when
their edges have a common endpoint outside $A$. Each edge
crossing into $A$ receives a pin equal to the old color of
its endpoint in $A$. The outside endpoints of every site
have one common default in their component of $G-A$. These
defaults are constant on components of $J$.

Delete the sites of $X$ and give each surviving site the
common label of its endpoints. This respects all adjacencies
and pins. Each surviving nondefault site has a wrong outside
endpoint, so~\eqref{em:volume} bounds their number by $4bK$.
The boundary sites of $B$ include every nondefault pin and
serve as $S$ in Lemma~\ref{em:default}. The third rank call
uses $a=5bK$ and $H=b^3$ as before. With $E_T$ the
terminal-incident edges, offer the original edges in
\begin{equation}\label{em:offer}
                     Z\cup B\cup Q\cup\delta(V)\cup E_T .
\end{equation}

Keep the old labels on $A$ and its internal purchases, all
available in $B$. By Lemma~\ref{em:default} a covering offer
repairs the remaining sites at no extra cost. Outside $A$
give each vertex the common color of its incident surviving
sites, choosing arbitrarily if there are none. Boundary
pins enforce agreement with $A$. All unpurchased edges now
have equal labels at their ends. This lifts the exchange at
cost at most $|X|$ for the same terminal partition. Contracting
the unlisted edges therefore preserves an optimum, with no
need to determine the labels.

\bsub{Quantitative bounds}

The first rank counts proposed symbols, the second also
counts symbols for the marked endpoints, and the third is
at most the number of source sites. By the bound $Hr+a$
from Lemma~\ref{edge:rank-sample}, with $H=b^3$ and $a=5bK$,
\[
 \begin{array}{lcc}
     \text{system}&\text{rank bound}&\text{list size}\\ \hline
     \text{proposals}&O(K)& |Z|=O(Kb^3)\\
     \text{actual boundary labels}&O(K+|Z|)& |B|=O(Kb^6)\\
     \text{gate linkages}&|B|& |Q|=O(Kb^9).
 \end{array}
\]
Since $|\delta(V)|\le|B|$ and $|E_T|\le K$, the child
in~\eqref{em:offer} has $O(Kb^9)$ edges. With
$f=\lfloor5K/b^2\rfloor$, the three uses of~\eqref{em:sampler}
together cost
\[
                    O((1+K/b^2)\log(2b))
\]

bits apart from polynomial overhead. When \(f\ge1\), one has \(K/f=O(b^2)\),
so the ratio term in \eqref{em:sampler} costs only \(O(\log b)\) per guessed
element. If \(f=0\) it vanishes.

\bstep{M01}{6}{Iterate at a summable cost}

At each node let $m$ count its current edges before the local reduction and use the original $K$ throughout. If $m=0$, output the empty list. Otherwise put

\[
h=\lceil\log_2(m/K)\rceil,\qquad g=h^4
\]

when $h$ exceeds a sufficiently large constant cutoff \(h_0\). Otherwise
offer all current edges and stop. At a large node apply Step~2 locally, with
this $g$. The number of edges can only decrease. If none remain we finish.
Apply Steps~3--5 on the reduced graph. For this scale

\[
b=2gL(g)=2^{O(\log^2(h+2))}.
\]

Every child has at most \(O(K b^9)\) edges. By taking \(h_0\) sufficiently
large, its next $h$ is at most \(h/2\). This holds also on unsuccessful
guesses. All surviving IDs are original. Contract from the current graph,
keeping only the child offer, and forget its proposals, symbols and cuts.

The forest-edge guesses cost at most

\[
\log_2\!\sum_{j\le\lfloor7K/g\rfloor}\binom{m}{j}
=O\!\left(\frac K g(1+h+\log g)\right)=O(K/h^3).
\]

For a zero upper index the log count is zero. For a positive index use the
binomial estimate and monotonicity of \(x\log(1+m/x)\). The three rank calls
add \(O(K/h^3+\log(2b))\) bits since \(b\ge g\). The forest trials, interval
trials, and remaining computation, including the local reductions, are all
bounded by \(2^{\log^{O(1)}(K+2)}\) per node apart from branching. This uses
the initial size bound. Original input polynomials occur only in
preprocessing and reading or writing the IDs. One may number the compressed
edges locally and keep the map back to the original input separately.

Along any path the $h$ values at least halve, so the sum of \(1/h^3\) is
\(O(1/h_0^3)\) by summing backwards from the last large node. The depth is
\(O(1+\log\log(K+2))\). A bound on the maximum product of child counts along
a path bounds the leaf count by induction. With the above overhead, total
time after preprocessing is at most

\[
2^{\,O(K/h_0^3)+\log^{O(1)}(K+2)}.
\]

Choose \(h_0\) after fixing the desired rate. The second term in the exponent
is \(o(K)\) and can be absorbed for large $K$. Every final pool has at most
\(2^{h_0}K\) edges. For each query, follow an optimal labeling and a covering
child at every step, allowing the optimum to change. This proves part~1 of Theorem~\ref{em:lists}.

\textbf{Dependence on the rate.} One can improve the final coefficient at the
same time bound. For \(0<\eta\le1/4\) use instead \(g=\lceil C_1
h^4/\eta\rceil\). Then \(\log b=O((\log(h+2)+\log(2/\eta))^2)\). A cutoff
\(h_0=C_2\lceil\log_2(2/\eta)\rceil^2\) for sufficiently large absolute
constants ensures the same halving and \(\log g=O(h)\) above the cutoff.
Forest guesses cost \(O(\eta K/(C_1 h^3))\) and the rank charges fit the same
bound, apart from \(O(\log(2b))\). This gives

\[
K\,2^{O(\log^2(2/\eta))}
\]

edges per pool. The sublinear overhead in the exponent for this variant is for each fixed \(\eta\).

\bstep{M01}{7}{Return to the budget and other consequences}

Discard components with at most one terminal and handle $k=0$
by connectivity. For each terminal $t$ in turn choose a set
$R$ with $R\cap T=\{t\}$ minimizing $|\partial R|$. An ordinary
minimum cut separating $t$ from $T\setminus\{t\}$ supplies
such a shore. Keep its component at $t$ to ensure connectivity.
Contract it into $t$. If $A$ is the color class of $t$ in an
optimum labeling, $A\cap R$ also isolates $t$. Consequently
\[
  |\partial(A\cup R)|-|\partial A|
       \le|\partial R|-|\partial(A\cap R)|\le0 .
\]
Recoloring all of $R$ to $t$ adds only the crossings newly
counted on the left boundary and removes every crossing
dropped from that boundary. The new solution has no higher
cost. Conversely a contracted labeling lifts by giving $R$
one color. Thus we preserve an optimum.

For another terminal let $W$ be a minimum isolating shore
before this contraction. Posimodularity of the undirected cut
and the fact that $R\setminus W$ isolates $t$ give
\[
       |\partial(W\setminus R)|\le
       |\partial W|+|\partial R|-|\partial(R\setminus W)|
                \le|\partial W|.
\]
This shore survives the contraction. Each terminal's degree
just after its own contraction is its current isolating value,
and later contractions do not increase that degree. Writing
$\lambda_t$ for the initial isolating value, we therefore have
\[
           \sum_{t\in T}\deg_{\rm final} t
             \ \le\ \sum_{t\in T}\lambda_t\ \le\ 2\,\mathrm{OPT}.
\]
The last bound sums the boundaries of the color classes of
one optimal labeling. Reject if the final degree sum exceeds
$2k$. Otherwise apply part~1 at a correspondingly smaller
rate and lift the edge identities. This proves part~2 of
Theorem~\ref{em:lists}.

For prescribed terminal groups first identify the terminals
within each group. Any valid labeling survives the identification
because these terminals already have equal labels. A labeling
of the identified graph lifts by copying the common label.

For arbitrary demand pairs on $T$, with parameter terminal \textbf{volume},
use the component partition of $T$ induced by an optimum demand cut. Any
minimum for that partition is demand-feasible and costs no more. Thus the
same terminal list family covers every demand graph on $T$. This consequence
uses no budget-only normalization for general Multicut.

Part~2 of Theorem~\ref{em:lists} supplies the edge lists needed in
Theorem~\ref{multi:exact}. The numerical step there uses
component counts. The forest and rank argument alone does
not supply a decision-3-SAT verifier for an arbitrary number
of terminals.

\textbf{Positive integral weights.} In part~2, replace an edge of
weight $w$ by \(\min(w,k+1)\) parallel unit copies. Every affordable optimum
pays for all copies of a bought edge and none of a kept one. Keep a physical
edge on an offer only when all copies are present and \(w\le k\). Some offer
covers an original optimum and each offered pool has \textbf{total weight}
\(O_\eta(k+1)\). Polynomial factors in the expanded order are absorbed by
reserving part of the rate. Permanently protected edges can instead be
contracted at the start. The \insideproof{module:M19}{bounded-rank extension}
handles a different situation in which several links share one purchase.

\end{prooftext}
\section{One optimum through a nested family of edge lists}
\label{edge:scales}

The previous construction suffices for a qualitative running
time. We need a bound on the length of a list as a function of
the time spent constructing the family to obtain a quantitative
one. Here we can also count terminal names in place of their
total degree. We give this version separately because it uses
two ranks and changes the labels at vertices. The argument for
a purchase shared by several links will use the three tests
of Section~\ref{module:M01}.

\begin{theorem}[Lists at every scale]\label{edge:nested}
Let a unit multigraph have $t$ named vertices. Put $s=k+t+1$.
For each integer $1\le j\le s$ we can deterministically offer
lists of original edges of size $O(s(s/j)^{16})$ in time
\[
                     2^{O(j\log(2s/j))}N^{O(1)}.
\]
For each partition of the names of cut value at most $k$,
there is a \emph{single} minimum cut contained in a list at
every level. Different levels can use different lists.
All the families can be constructed without the partition.
The same assertion holds for arbitrary Multicut demands on
the names, and for ordinary Edge Multiway Cut we can use
$s=O(k+1)$.
\end{theorem}
\begin{proof}
Keep the identities of parallel edges distinct, discard loops
and cap $k$ by the edge count. The case $k=0$ needs only
connectivity and the empty list. With at most one name we need no
purchases. We first describe a polynomial reduction and then
a step that at least halves the edge count.

\paragraph{Two uses of a simultaneous contraction.}
For each name attach a new terminal at its vertex by $k+1$
parallel edges. Only the new vertices are designated terminals.
Use Sheng and Xiao~\cite[Lemma~2.2]{em:kernel} at threshold
$k$ with $D=t(k+1)$ contacts. After contraction at most
$kD^5$ internal edges remain. An affordable minimum deletes
no edge of a bundle, since buying the whole bundle is too
costly and buying part of one cannot help. Discard the
auxiliary terminals and retain the original names at their
current locations. This preserves each minimum up to the
threshold and only original edge identities remain. Names
that coincide must get the same label on any possible
extension. Keep all such coincidences, even at an isolated
location. The new edge count is $O(s^{11})$.

For the local application take any side with no names and
boundary $b$. Give each boundary edge its own terminal stub
outside. Apply the same lemma with threshold $b$, retaining
at most $b^6$ internal edges. For $b=0$ discard the interior.
The pasting argument of Section~\ref{module:M01}, Step~2,
allows a new optimum at each use, even when several stubs
represent the same outside endpoint.

\paragraph{Checking only the blocks used for routing.}
For an integer $g\ge2$ put $L=g^6$ and $B=2gL$.
Use the edge partition of Section~\ref{module:M01}, Step~3,
with thresholds $B$ and $L$, using named locations for the
roots. Discard the edges of components with at most one
location. For every full subblock, check by flow whether
there are $g$ edge-disjoint paths from its vertex set to
the named locations. Endpoints may be shared and subblocks
meeting a name pass immediately. If a test fails, a side
without names contains the whole subblock and has boundary
$b<g$. Reduce it as above. It had at least $g^6>b^6$ internal
edges, so the edge count drops. Rebuild the blocks and repeat.
Only polynomially many restarts are needed, even for growing $g$.

The routing proof of Lemma~\ref{em:forest} now applies. A side containing
a representative and missing the roots either splits the
chosen connected subblock or contains that entire subblock.
In the latter case it has boundary at least $g$ by the test.
These are exactly the two cases needed for the fractional
cut bound. For each affordable hidden minimum some trial has
at most $7k/g$ changed forest edges. Guess them and run the
common-quantile trials of Step~4, using each named location's
own forest symbol there. This override makes every named
location correct. We have $O(s)$ public symbols. For some trial
and some assignment of values $c_v$ to the proposed symbols at
the vertices, with $\sigma_v$ their true labels,
\[
 W=\{v:c_v\ne\sigma_v\},\qquad W\text{ contains no name},
 \qquad \sum_{v\in W}\deg v\le4Bk .
\]

\paragraph{Two rank computations.}
Use Lemma~\ref{edge:rank-sample}
with $a=5Bs$ and $H=Bg$ in both calls. Its construction
gives $R\subseteq Q$, $|Q|\le H r+a$ at rank $r$, and
$E\setminus Q\subseteq\operatorname{cl}(R)$. In the first
call use the graphic matroid of edges between the proposed
symbols at their endpoints. At most $k+4Bk$ equalities fail.
Avoid those edges in $R$. Write $Z=Q$ and $J=G-Z$. On a
covering offer every edge of $J$ has equal default values
at its ends. The first rank is $O(s)$, so $|Z|=O(sBg)$.

For a set $Y$ of vertices, let $I_J(Y)$ be the set of
edges of $J$ with at least one endpoint in $Y$ and put
$p(Y)=\sum_{v\in Y}\deg_Z(v)$. Use on the edges of $J$
the rank
\[
 r(A)=\min_{Y\subseteq V}
   \left(|\partial_JY|+p(V\setminus Y)+|A\cap I_J(Y)|\right).
\]
This is increasing, integral and at most $\min(|A|,2|Z|)$
by the two extreme shores. For submodularity take minimizers
$Y_1,Y_2$ for $A_1,A_2$. Use $Y_1\cap Y_2$ for $A_1\cup A_2$
and $Y_1\cup Y_2$ for $A_1\cap A_2$. Boundary size is submodular
and $p$ is modular. An edge of both samples pays on the union
if it touches either shore and on the intersection only if
it touches both. An edge in just one sample can pay on the
intersection only if it paid before. These inequalities give
the matroid rank axioms.

To compute the rank, bidirect the edges of $J$ with unit
capacities and add a source arc to $v$ of capacity $\deg_Z(v)$.
For every $e\in A$ put arcs of capacity $2|Z|+1$ from both
endpoints to a private node having a unit arc to the sink.
The original vertices reachable from the source in a maximum
flow residual graph form the smallest minimizing shore $Y_A$.
If $e\notin A$ touches $Y_A$, then $r(A+e)>r(A)$. Equality
would give a minimizing shore for $A$ avoiding both endpoints,
contradicting smallestness.

In this second call avoid $I_J(W)$, which has size at most
$4Bk$. On an offer put $Y=Y_R$. Then $I_J(Y)\subseteq Q$,
by the strict rank increase for edges outside $R$ and
$R\subseteq Q$. Offer the child list
\[
                  Z\cup I_J(Y).
\]
It has size at most $CsB^2 g^2/4=Cs g^{16}$ for a suitable
absolute $C$, since the second rank is at most $2|Z|$.

\paragraph{Resetting the other vertices.}
On a covering offer $R$ avoids $I_J(W)$. In the rank formula
the competitor $Y\cup W$ therefore pays the same sample
term as $Y$. It follows that
\[
 |\partial_JY|+p(W\setminus Y)\le |\partial_J(Y\cup W)|,
 \qquad
 |\partial_J(W\cap Y)|+p(W\setminus Y)\le|\partial_JW|,
\]
where the second inequality uses submodularity. Keep true
labels on $W\cap Y$ and put defaults everywhere else.
Names keep their required labels. In $J$ the original cut
consists of the boundary of $W$ and the crossings internal
to $W$, since defaults agree on each edge. Writing $c_J(S)$ for the number of crossings of $J$ when
only $S\subseteq W$ keeps the true labels, we have
\[
 c_J(S)=|\partial_JS|+
                |\{uv\in E(J[S]):\sigma_u\ne\sigma_v\}|.
\]
The second summand can only decrease on passing from $W$ to
$W\cap Y$. Thus the saving in $J$ is at least $p(W\setminus Y)$. In $Z$ any new crossing meets
a changed vertex, so the increase there is at most this
amount. The new labeling is again optimal and all its
crossings lie in the child list. Contracting its entire
complement preserves that optimum. Every labeling on any
child lifts, even on an incorrect guess.

\paragraph{The same tree at all levels.}
At a node with $m$ edges before local reductions put $x=m/s$.
Above a sufficiently large fixed constant $A_0$ choose
$g=\lfloor(x/(2C))^{1/16}\rfloor$. This gives $g\ge2$ and
$g=\Theta(x^{1/16})$. Each child has at most $m/2$ edges.
Fix all public tie choices independently of $j$. At level $j$
stop along each branch as soon as
$m\le A_0s(s/j)^{16}$ and output the remaining original
edge identities. Empty branches need no further work.

There are at most $7k/g$ positions guessed among $m$ edges.
The two rank calls have $\lfloor a/H\rfloor=\lfloor5s/g\rfloor$,
$H=2g^8$ and ranks $O(sg^8)$. The binomial estimate and the
rank sampler give a log cost including all children of
\[
            O\big(sx^{-1/16}\log(2x)\big)+O(\log(s+2)).
\]
Here the second term pays for the polynomial work on the
reduced graph. Use local numbering and a separate identity
map to the input. Put $u=s/j$. At most one expanded node
along a path has its ratio in each interval
$(2^i A_0u^{16},2^{i+1}A_0u^{16}]$ for $i\ge0$. Summing the
first term costs $O(j\log(2u))$ because
$\sum_{i\ge0}(1+i)2^{-i/16}$ converges. The second term sums
to $O(\log^2(s+2))$. If there was any expansion then
$A_0s u^{16}\le C_0s^{11}$ for an absolute $C_0$ and $j=\Omega(s^{3/8})$, which
absorbs this overhead. Otherwise the initial polynomial work
suffices. The maximum product of the child bounds along a
path bounds the number of leaves, and the depth is polynomial.

For any fixed affordable query, follow a covering choice
down to the last frontier, at $j=s$. The final optimum
lifted there is contained in every ancestor list. Each
earlier frontier stops on the same path weakly earlier.
This proves the simultaneous assertion, even though the
local comparisons may have changed the optimum repeatedly.

For arbitrary requests take the partition of the names
induced by a minimum demand cut. Any cut separating that
partition satisfies every demand, so the minima agree.
For all-distinct Multiway Cut, after discarding components
with at most one terminal, a component with $a$ terminals
needs at least $a-1$ deletions. Thus $t\le2k$ or we can reject.
\end{proof}
\section{Locating a small set of candidate vertices}\label{module:M07}

\begin{prooftext}{M07}

\bstep{M07}{1}{Conclusion and scope}

A \emph{name} in this proof is a designated vertex. In a
\emph{partition query} we are given names $D$ that must be
deleted, and a partition of the remaining names. We pay for
$D$ and may delete further vertices, even names. Any two
surviving names from different parts must be disconnected.

\begin{theorem}[Lists of original vertices]\label{mv:lists}
For each fixed $\eta>0$ one can deterministically construct
sets of $O_\eta(K)$ original vertices in total time
$O_\eta(2^{\eta K}N^c)$, for an absolute $c$, with these
guarantees.
\begin{enumerate}
\item For Vertex Multiway Cut with protected terminals,
unit costs and $K=k+1$, some list contains an optimum
whenever its cost is at most $k$. There is no bound
on terminal degrees or on the number of terminals.
\item In an all-deletable graph with $p$ names and $K=p+1$,
a single family serves every partition query. For each
query some list contains a minimum cut including the
prescribed deletions.
\end{enumerate}
\end{theorem}
All unlisted vertices must stay. The construction is
independent of numerical evaluation. It also gives lists
of hyperedges of arbitrary rank via the incidence graph
of Corollary~\ref{multi:cor}. Bypass protected nonterminal
points before reducing and translate the surviving identities
back to hyperedges.

\step{The reduction in one round}
We build a path recording an order of most vertices. It need
not be a path in the input graph. Its purpose is to make an
unknown optimum change color infrequently. Three operations
use this order.
\begin{enumerate}
\item Identify positions in the order so that every side of
small link boundary has few independent adjacencies crossing
it in the input (Step~3).
\item Route representatives in the resulting graph, propose
colors, and translate small boundaries in the order to small
boundaries in the input (Steps~4 and~5).
\item Use the proposals to localize exceptional vertices and
apply Lemma~\ref{em:default} to limit the purchases. This
produces a smaller set of original vertices (Step~6).
\end{enumerate}
Step~7 bounds the cost of iterating this procedure. The
last two steps explain what stronger preprocessing would
give at polynomial scale.

\bstep{M07}{2}{The interface and a path with few changes}

\bsub{Keeping the original vertices}

Give each part of a partition query a distinct color. Color
the surviving components using the prescribed colors at their
remaining names. Components with no name may use any color,
with a dummy color available if necessary. Such a coloring
exists precisely when the query is feasible, since colors
must agree across every surviving edge. Charge each prescribed
deletion once and keep it deleted.

Buying all names is always feasible.

\closingpiece{87pt}
\begin{lemma}[Original vertices]\label{multi:initial}
In deterministic polynomial time, given a graph with $p$ names,
one can select a set of at most
$M_{\rm loc}(p)=(p+2)^{O(\log(p+2))}$ of its vertices, including the names,
that contains a minimum for each predeletion of names and
partition of the others.
\end{lemma}
\begin{proof}
Use the construction of Eiben, Sharma and Wahlstr\"om
\cite[Corollary~1.1 and Sections~4--5]{mc:9} at full budget $p$.
We need to track vertex identities in that construction.
Equality of optimum values by itself would give no information
about which original vertices to keep.

Every vertex left by the construction has an original identity.
We claim that for \emph{every} subset $X$ of the remaining
identities, two names connected before the transformation
after deleting $X$ are connected afterwards after deleting
the same $X$. Edge addition, bypass of a vertex by completing
its neighborhood, and removal of a component without names
all have this property.

Consider the edge removal of~\cite[Lemma~4.3]{mc:9}. It removes
$uw$, where $w$ is an unnamed neighbor of $u$ outside a set
$C\subseteq N(u)$. In the graph without $u$, $C$ separates
its unnamed neighbors from the names other than $u$. We only
need to consider the case where $u,w$ survive but the removal
disconnects them. Every surviving member of $C$ is still
adjacent to $u$. Thus the new component of $w$ avoids $u$ and
$C$ and contains no name. Adding $uw$ back cannot join two
components both containing names.

In a recursive replacement the exterior boundary of the
unnamed interior is the set of names of the child. Apply the
claim inductively to each traversal between two surviving
boundary vertices. With at most one boundary vertex the
traversal can be omitted. This gives the claim through the
recursion. Now let $X$ consist of the predeletions together
with an optimum in the final graph. The same $X$ works in
the input graph. The value guarantee of the cited construction
proves optimality. Its remaining identities give the desired set.
\end{proof}

\paragraph{Protected terminals.}
Bypass additional protected nonterminals first. This completes
the neighborhood of each connected set bypassed to a clique.
Reject adjacent terminals. Let $\mathcal P$ be all paths
between distinct terminals. With lengths zero at terminals solve
\[
  \min \sum_{v\notin T} x_v\qquad
  \text{subject to }\quad x\ge0,\quad
  \sum_{v\in V(P)\setminus T} x_v\ge1\quad(P\in\mathcal P).
\]
Shortest paths give a separation oracle. The indicator of
any vertex cut is feasible, so reject above $k$. By Cygan et al.\
\cite[Lemmas~2.2--2.3]{mc:10} we may contract each terminal's
zero-distance region into that terminal, preserving an optimum
that avoids all these regions. The regions are disjoint. There
is an optimal length assignment giving every vertex just outside
their union adjacent to it length at least $1/2$. Thus the
contracted terminals together have at most $2k$ distinct
nonterminal neighbors.

Pay for vertices seeing two different terminals, rejecting if
necessary, and record their identities. Remove the terminals.
Use each remaining former neighbor as a name with the color
of its unique terminal. A surviving component may meet only
one color. Restoring the terminals joins only components of
their respective colors. We have reduced to the named problem
with at most $2K$ names, and the hidden solution, including
the payments, costs at most $K$ for $K=k+1$. In the simultaneous
problem $K=p+1$ already suffices. From here on, both applications
have at most $2K$ names and a reference solution costing at
most $K$. The names are the original sites in the second case
and the remaining terminal neighbors in the first.

\paragraph{Torsos.}
Use Lemma~\ref{multi:initial} once at the start. Take a
\emph{torso} on the selected vertices by keeping their induced
graph and completing the neighborhood of each omitted component
to a clique. All omitted vertices are left unbought. A path
with surviving endpoints shortens to a path or walk in the
torso and a torso path expands through omitted vertices.
For extension of colors, an omitted component sees at most
one surviving neighbor color. We always keep the remaining
names. Consequently all future graphs have a direct lifting
rule, even though the proof of the lemma used a one-way
path implication.

We use the same operation locally. For a nameless interior $I$
with outside neighborhood $B$, use the lemma in the graph
on $I\cup B$ with $B$ named and edges within $B$ omitted.
At most $M_{\rm loc}(|B|)$ interior vertices need remain. In the
comparison with the hidden solution, predelete its purchases
in $B$ and group the survivors of $B$ by color. The additional
price of a local optimum is at most the old price in $I$.
It may buy further members of $B$. Keep the old colors of
surviving exterior sites. For disjoint, pairwise nonadjacent
interiors use the original boundary conditions in each query
and pay the union of the purchases. This works even for
overlapping boundaries, since an extra removal can only relax
the constraints. All old purchases required at names persist.
Whenever an entire interior was unbought with a compatible
coloring, leave it unbought.

At a large node of the shrinking tree write \(n\) for its current number of eligible sites and

\[
u=\lceil\log_2(n/K)\rceil,\qquad f=u^6 .
\]

The initial reduction gives
$\log(n+2)\le\log^{O(1)}(K+2)$. In Steps~2--7 we call
a factor \emph{small} when it is at most
\[
                      2^{(\log(u+2))^{O(1)}} .
\]
This convention is local to this proof. Fixed products,
powers and quasipolynomials of small factors remain small.
In particular $K$ times a small factor is less than $K2^{u/2}$
for all sufficiently large $u$. This is why the round can
shrink the instance even when some intermediate lists have
length greater than a constant times $K$. Offer the whole
ground immediately at bounded ratios.

\step{A public sample family} For at most \(n\) objects, give them distinct
binary words of length \(b=\lceil\log_2(n+2)\rceil\). Let \(a\) be a positive integer
number of trials and \(w=\lceil\log_2(fa)\rceil\). In one trial take the
inverse image of zero under an affine map from \(b\) bits to \(w\) bits. Take
the union of \(a\) trials. Enumerate all seeds of length \(aw(b+1)\),
including the translations. For a uniform seed, distinct inputs have pairwise
independent uniform images within a trial, since their difference has a
nonzero coordinate. The trials are independent.

For any object the marginal inclusion probability is at most
$a2^{-w}\le1/f$. In a fixed set of \(z\) objects, the number selected in one
trial has mean \(z2^{-w}\) and variance at most its mean. Chebyshev's
inequality and independence between trials bound the probability that the
union misses that set by

\begin{equation}\label{mv:miss}
\Pr[\text{the sample misses all $z$ objects}]
       \le\min\{1,2fa/z\}^a.
\end{equation}

When there are at most \(K\) bad objects, the expected number selected is at
most \(K/f\). For each seed enumerate the subsets of at most
\(\lfloor4K/f\rfloor\) of the selected objects to remove from the sample.
These removals apply only to the sample. In contrast, a
\emph{prepayment} below permanently deletes a site from the
current graph, records its original identity and counts it
against the same total budget. A branch exceeding that budget
is discarded. For a fixed hidden solution a seed selecting at most \(4K/f\)
bad objects can therefore be cleaned exactly. We apply \eqref{mv:miss}
directly to subsets of good objects, so no independence after conditioning on
avoidance is needed.

\bsub{Paying for excess contacts}

We will use the following rule twice. A collection of sets
is public. For the solution that we wish to preserve,
each set has at most $a_0$ surviving members. In a fixed order
process each set once. If it has $z>a_0 f$ members still
undecided, guess at most $a_0$ of them as surviving and
prepay all the rest. Record both sorts of decisions throughout
this batch. Reject guesses exceeding the budget or declaring more
than $a_0$ survivors in a set. Afterwards each set has at most
$a_0(f+1)$ unpaid members. Forget the declarations of survival.
The correct guesses at this stage merely agree with the current
solution.

When $a_0=0$ the choice is forced. Otherwise, since
$a_0<z/f$, the number of choices at a nontrivial step is at most
\[
        \sum_{j=0}^{a_0}\binom zj
              \le (ez/a_0)^{a_0}
              =2^{O(z\log(f+1)/f)} .
\]
The step spends at least $z-a_0\ge z(1-1/f)$. We may skip guesses that necessarily exceed
the remaining budget before enumerating. Thus the log of
the number of leaves is $O(K\log(f+1)/f)$, for instance
by induction on the remaining budget.

\bsub{Putting the core in order}

Discard components without names. They can be restored for free.
Run depth-first search from a name in each remaining component.
At every vertex having children choose a child with largest
descendant subtree as heavy. The other children are light.
In an undirected graph every neighbor outside a descendant
subtree is an ancestor of its root. Incomparable subtrees are
pairwise nonadjacent. For every light child form the neighborhood
outside its subtree. Each such neighborhood may be large.

\paragraph{Sampling.}
Use the affine samples with $a=4u$ and put $L_0=u^{10}$.
If a neighborhood has more than $L_0$ surviving members,
\eqref{mv:miss} bounds the probability of missing all its survivors by
$2^{-4u}$ for large $u$. There are at most $n\le K2^u$ sets.
The expected number of misses of this kind is below $K/(4f)$.
Together with the expected number of selected purchases this
gives a seed with at most $K/f$ such misses and at most
$4K/f$ selected purchases. Enumerate the cleaning choices and
guess up to $\lfloor K/f\rfloor$ exceptional indices. Set
these neighborhoods aside. Apply the batch rule with threshold
$L_0$ to every other neighborhood missed by the cleaned sample.

\paragraph{The pieces.}
Take the maximal light child subtrees satisfying all three
conditions below.
\begin{enumerate}
\item There is no name and no prepayment inside the subtree.
\item Its outside neighborhood has no sampled or declared
survivor.
\item Its index was not set aside.
\end{enumerate}
They are disjoint and nonadjacent and each has at most
$L_0(f+1)$ unpaid outside neighbors. Make the prepayments
permanent and apply the local reduction to these subtrees.
Call the other unpaid vertices the \emph{core} $W$. It
contains the remaining names. The components outside the
core will be called peripheral pieces. Both their sizes
and their numbers of core neighbors are bounded by
\[
        d=\max\{2,L_0(f+1), M_{\rm loc}(L_0(f+1))\},
\]
using an increasing integer bound for $M_{\rm loc}$. In particular
$d$ is small in the convention of this proof.

\paragraph{The path.}
Temporarily include the prepaid core positions. Retain heavy
parent edges. For a remaining light child keep its original
parent edge if its subtree contains a name or prepayment or
if its index was set aside. Otherwise attach it to a sampled
or declared surviving outside neighbor of its subtree. Such
an ancestor exists by the maximal removal rule. Every link
goes upward. Take the order of first visits in a tour of
these trees, concatenate the orders, and omit prepaid sites.
This is an order of the sites in $W$. Consecutive positions
need not be adjacent in the graph.

To count changes use the colors before local replacement,
assigning arbitrary colors to purchases. At most $2K$ heavy
edges change color because each changing edge meets a purchase
and each vertex meets at most two heavy edges. A light subtree
containing no name or purchase has one color, agreeing with
any surviving outside neighbor. To count the remaining light
edges, group light subtrees by size in $[2^i,2^{i+1})$.
Each light step at least halves size, so within a group
the subtrees are disjoint. The total number containing a
name or purchase is at most
\[
       \sum_{i\ge0}\min\{3K,n/2^i\}
       \le 3K(u+1)+n2^{-u}=O(K(u+1)).
\]
Charge the ignored indices separately. A tour at most doubles
the number of changes, joining the orders costs at most $2K$
more, and taking a subsequence cannot increase that number.

The local reductions kept the colors on surviving core sites.
Give newly purchased core sites their old colors for this
count. We obtain at most $O(K(u+1))$ changes on the path
for some extension of the new solution. From now on it
is this new solution that determines the purchases in the
analysis.

\bstep{M07}{3}{Deterministic simultaneous identifications}

Keep the path links distinct, including parallel copies
after identifications. A binary side of link boundary at
most $g$ can be listed by choosing its first bit and at
most $g$ transitions on the original path. Filter the sides
by any identifications required. This costs $(n+2)^{O(g)}$.
Identifications describe only the layout. They never require
unbought sites to have equal colors in the physical graph.

A peripheral is dirty if it contains a purchase. The core sites in their
public path order and the peripheral indices form an object set. A crossing
witness consists of two core sites on different sides with a direct edge, or
two such sites sharing a peripheral, together with its index. Witnesses have
two or three distinct objects. Both endpoints and the peripheral index, when
present, count for disjointness. For the proof only, let $X$ be the current
purchases and define the set of \emph{tainted} objects by
\[
   (X\cap W)\ \cup\
   \bigcup_{\text{dirty pieces }C}
      \bigl(\{\mathrm{index}(C)\}\cup(N(C)\cap W)\bigr).
\]
Each dirty piece contains a purchase. A crossing witness
avoiding these objects joins held sites of one color, either
by an edge or by a path in a piece with no purchase.

Let \(d\) be the bound on peripheral order and number of core neighbors,
\(D=d+u+20\), \(g=\lceil 10^4Df\rceil\). There are at most \(K(d+2)\le KD\)
tainted objects. Set

\begin{equation}\label{mv:parameters}
q=D f,\qquad b_0=\lceil K/(gf)\rceil,\qquad
L=1024\, g f D q^3,\qquad M=\lfloor b_0L/8\rfloor.
\end{equation}

Round the bounds upward to integers. In particular \(L\) is small and \(M\ge128KDq^3\). The special list is initially empty. We will add batches
of disjoint witnesses, each batch having $L$ members,
and show that fewer than $b_0$ batches suffice.

\step{A public family of witness packings} Enumerate every binary side of the
original path with at most \(b_0 g\) transitions. The first bit and the
transition indices determine it. For each side greedily pack disjoint
crossing witnesses in a fixed order. Whenever the packing reaches \(M\),
store its first \(M\) members. A side with at least \(b_0L/2\) disjoint
crossing witnesses necessarily gets a stored packing. Indeed a maximal greedy
packing hits each member of a disjoint family, and each greedy witness hits
at most three of them.

Since \(g f=2^{(\log(u+2))^{O(1)}}=K^{o(1)}\) uniformly after the initial
reduction, \(b_0g\le K/f+g\le2K/f\) for sufficiently large \(K\).
Consequently the log of the total number of sides is at most

\begin{equation}\label{mv:sides}
O(1+(K/f)(u+\log(2f)))=O(1+K/u^5).
\end{equation}

One can also keep the extra \(O(g\log(n+2))\) overhead for rounding. Every stored packing is independent of the hidden coloring and taints.

\step{One public coloring} Color the objects with \(q\) colors. For each
stored packing \(C\) and color \(i\), write \(N_{C,i}\) for the number of its
witnesses entirely of color \(i\). Consider

\[
\Psi=\sum_{C,i}2^{KD-N_{C,i}} .
\]

For independent uniform colors, within one packing the events are independent and each has probability at least \(q^{-3}\). Therefore

\[
\mathbb E\Psi\le \#\{\text{sides}\}\,q\,2^{KD}
\exp(-M/(2q^3))<1 .
\]

Here \(M/(2q^3)\ge64KD\), \eqref{mv:sides} is \(o(K)\) for growing ratios and
its leading constant can be made arbitrarily small by increasing the fixed
stopping ratio. Also \(\log q=K^{o(1)}\). If there are no stored packings
take any coloring.

Fix one object's color at a time minimizing the conditional expectation. For
a particular \(C,i\) the exact contribution is \(2^{KD}\prod_{W\in
C}(1-p_{W,i}/2)\), where \(p_{W,i}=0\) on a fixed conflicting color and
otherwise \(q^{-j}\) with \(j\) the number of uncolored objects in \(W\). The
denominator divides \((2q^3)^M\). For nonempty stored data \(M\) is at most
the number of objects. The bit lengths and work are polynomial in the public
input plus the explicit packing list. The resulting coloring satisfies
\(N_{C,i}>KD\) for \textbf{every} stored packing and every color.

\step{Choosing a color with few taints} Try each color class, enumerating the
deletion of at most \(\lfloor K/f\rfloor\) objects from that sample. By
averaging some class has at most \(KD/q=K/f\) taints. Removing just those
taints leaves a sample of good objects. In fact any deletion of at most
\(KD\) objects from one color still leaves a whole witness of each stored
packing, by disjointness. Identify the two core ends of every witness wholly
in the cleaned sample, irrespective of its membership in a packing. These
identifications are for the layout only. On the covering branch they respect
true labels and no tainted object was used.

\step{Bounding the number of batches} A binary side respecting the
identifications with at most \(b_0g\) transitions cannot have \(b_0L/2\)
disjoint crossing witnesses. Otherwise its stored packing contains a
surviving monochromatic witness, whose ends were identified. Now start with
an empty special list and scan the quotient sides of boundary at most \(g\).
Each time the greedy packing avoiding the special list reaches \(L\), add all
its objects. If there are \(b_0\) additions, the recorded \(b_0L\) witnesses
are globally disjoint. Group path positions by their membership vectors in
the \(b_0\) sides. Assign an independent fair bit to each vector. The
resulting side respects every identification and changes on at most \(b_0g\)
links. Every recorded witness has two different vectors at its ends, so some
assignment cuts at least \(b_0L/2\) witnesses. This contradicts the public
guarantee. Hence the list remains below the cap even though the stopping
threshold is earlier.

There are at most \(3b_0L\) special objects. Let $P$ be the union of the special core sites and all core
neighbors of special peripheral pieces. Its size is at most \(O(K(1+dL))\).
On each side of boundary at most \(g\), the remaining crossing witnesses have
a hitting set of at most \(3L\) objects, by maximality of the last greedy
packing. Later additions only remove witnesses. No product of the number of
possible binary assignments to membership vectors enters the algorithm.

\bsub{Counting the sets of visible names}

We need to control all small cuts around a position without
paying for the number of possible sides. The following argument
uses the idea of witnessing important separators by few sinks
from the all-subsets method of Anand et al.~\cite{cuts:subsets}.
We give the undirected link argument we need.

\begin{lemma}[Contacts around a vertex]\label{multi:contacts}
Give vertices of a multigraph arbitrary sets of names, with
repetitions allowed across vertices. Fix a vertex $v$. Among
connected sides containing $v$ with at most $g$ boundary edges,
the number of different unions of exactly $z\ge1$ names is at most
\[
                  4\cdot 4^g(z+1)^{2g}.
\]
\end{lemma}
\begin{proof}
For a set of sinks, call a connected side containing $v$
and no sink \emph{important} if its boundary is a minimal
separator and no proper connected enlargement avoiding the
sinks has at most the same boundary. For fixed sinks there
are at most $4^g$ such sides of cost at most $g$.

Here is a proof of this last bound. Work in the component
of $v$. Let $\lambda$ be the minimum and let $A$ be the
largest minimum source side. It exists by submodularity,
and has no disconnected island. Every important side $R$
contains $A$, since intersecting $R$ with $A$ costs at least
$\lambda$ and taking their union would otherwise dominate $R$.
For $\lambda=0$ only the whole component is possible.
For $\lambda>g$ there are no choices. Otherwise choose a
boundary edge of $A$. Either delete that edge and decrease
the budget by one, or contract $A$ together with the other
end of the edge, discarding a branch that identifies a sink
with the source. Important sides using the edge in their
boundary stay important in the first branch. Any dominating
extension there would lift at extra cost at most one. In the
second branch importance is preserved by expansion. In both
branches a failure of minimality would allow absorbing a
sink-free neighboring component. The new minimum drops by
at most one in the first branch and increases by at least
one in the second by the choice of $A$. Hence $2g-\lambda$
decreases by at least one per step. The two children together
contribute at most
\[
      2^{\,2(g-1)-(\lambda-1)}+2^{\,2g-(\lambda+1)}
        =2^{\,2g-\lambda}
\]
by induction, with a child whose minimum exceeds its budget
contributing zero. In particular there are at most $4^g$
important sides.

An important side $R$ of cost $b$ stays important with
at most $2b$ suitably chosen sinks and also with any larger
set of sinks outside $R$ containing these. For $b=0$ this
is immediate. Otherwise contract $R$ to the source and
connect the sinks to one supersink by arcs of capacity
larger than the number of edges. The singleton source is
the farthest minimum source side of value $b$. A cheaper
or equally cheap enlargement, after discarding disconnected
islands, would contradict importance. Keep the at most $b$
sinks used by an integral maximum flow. Each outside neighbor
of the source has a residual path to the supersink. Indeed,
the vertices from which the supersink cannot be reached
form the largest minimum source side, by closure under
residual arcs. For each such neighbor keep one sink at
the end of such a path. Removing the other supersink arcs
keeps both the flow and all these residual paths, so no
outside neighbor can enter a minimum source side. Every
source edge has a flow continuation to a retained sink.
Restoring that single edge reconnects $v$ to a sink, using
connectivity inside $R$. This proves the assertion, including
minimality.

Fix a union of $z$ names. Forbid vertices carrying any
other name. Enlarge a witnessing side to a farthest cheapest
connected superset avoiding the forbidden vertices. It realizes
exactly that union and is important for those forbidden sinks.
At each of the at most $2g$ witness sinks mark one name
outside the union. Select names independently with probability
$1/(z+1)$ and take all vertices carrying a selected name
as sinks. The probability of selecting all marked names and
none of the $z$ names is at least
$(z+1)^{-2g}/4$. Whenever this happens the side remains
important. Different unions have different witnessing sides.
Writing $N_z$ for the number of distinct unions of size $z$
and $I$ for the random number of their chosen sides that
remain important, we obtain
\[
          \frac{N_z}{4(z+1)^{2g}}\le \mathbb E I\le 4^g .
\]
This proves the lemma.
\end{proof}

\bsub{Rooting the path quotient}

Call a peripheral piece regular if its index was not added
to the special list. Complete $P$ by adding all remaining
names and one arbitrary position if necessary. If the core
is empty all remaining vertices can be left unbought.
Write $J$ for the quotient of the path after the first
identifications. For a core position outside $P$, a contact
in $P$ means a neighbor there or a position there sharing
a regular peripheral neighbor. In the analysis give each
vertex of $J$ the union of these contacts over its positions,
restricted to the surviving members of $P$. A trace is
the union on a connected side of $J$. We apply
Lemma~\ref{multi:contacts} before making any more
identifications.

Apply \eqref{mv:miss} on \(P\) with \(a=8(g+u+2)\) and put
\(L'=\lceil10^4(g+u+2)^4 f^2\rceil\). For \(z>L'\) we have \(2fa/z\le
z^{-1/2}\). Thus the probability of any missed trace larger than \(L'\) at
this vertex is at most

\[
\sum_{z>L'} 4\cdot4^g(z+1)^{2g} z^{-a/2}
\le 4\cdot16^g\sum_{z>L'} z^{-2g-4u-8}
<2^{-u}/(4f).
\]

The last estimate follows by integrating the decreasing power from \(L'\).
There are at most \(n\) quotient vertices. Again choose a seed via
enumeration, remove its at most \(4K/f\) selected purchases on the intended
branch and guess the at most \(K/f\) exceptional vertices, namely those lying
in a missed side with more than \(L'\) surviving contacts.

The two seed lengths are at most a small factor times \(\log^{O(1)}(n+2)\).
Guessing \(O(K/f)\) positions among \(O(n)\) costs \(O((K/f)(u+\log(2f)))\)
bits by the binomial estimate. If the cap rounds to zero use only the empty
guess.
For each position outside $P$ seeing a cleaned sampled contact,
identify it with one such contact for the layout, using
contacts as they stood before this step. An untainted position
already has the color of that sampled contact. A tainted
position had no first identification and receives at most
one suggestion. Change its layout value if needed. Members
of $P$ keep their values. Each edit affects at most two links.
For an explicit bound, there were at most $2K$ changed
heavy edges, $3K(u+1)+K$ light edges charged to a name
or purchase, and at most $K/f$ ignored indices. Doubling
for the tour and adding $2K$ for concatenation, then
charging two more links per tainted position, gives at most
\[
                    B_0=100 KD
\]
changes, since $D=d+u+20$. A tainted surviving site may disagree with its
assigned value. It will be charged as an exception.

In the new quotient mark as roots the vertices containing
a position in $P$ or an exceptional vertex of $J$. There
are at most $|P|+\lfloor K/f\rfloor$ roots. Every connected
side missing the roots and of boundary at most $g$ still
appears in $J$, since each newly merged vertex contains
a position in $P$. It sees no sampled contact and contains
no exceptional vertex. Thus it has at most $L'$ surviving
contacts to $P$ on the branch under consideration.
\bstep{M07}{4}{A small boundary in the order}

Let $H$ be the final path quotient without loops, still keeping
parallel links. It is connected and has at least one root.
Put $\ell=\lfloor g/4\rfloor$. The next elementary argument
in the spirit of lean decompositions~\cite{cuts:lean} separates
the task of controlling regions from that of controlling their
number.

\begin{lemma}[Selected links]\label{multi:links}
In $(n+2)^{O(\ell)}$ time we can select a set of links $E_0$
containing all links incident to roots such that
\begin{enumerate}
\item every component of $H-E_0$ containing a link has fewer
than $\ell$ boundary links in $H$, and
\item every root-free set of boundary less than $\ell$
contains fewer than $\ell$ internal links of $E_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the line graph $Q$ of $H$ let $A$ be the vertices
corresponding to root links. Start with $E_0=V(Q)$ and
maintain $A\subseteq E_0$ and fewer than $\ell$ neighbors
in $E_0$ for each component of $Q-E_0$. Enumerate sets of
$\ell$ vertices in $E_0\setminus A$ and test by vertex flow
whether some such set $U$ can be separated from $A$ by fewer
than $\ell$ vertices of $Q$. Endpoints are deletable.
For a positive test take a minimum such separator $Z$ and
sides $L_1,R_1$ with $U\subseteq L_1\cup Z$ and
$A\subseteq R_1\cup Z$ and no edge from $L_1$ to $R_1$.
Replace $E_0$ by $(E_0\cap R_1)\cup Z$. At least $\ell$
old elements lie outside $R_1$, so the size decreases.

A new outside component on the left sees only $Z$. On the
right it lies in an old outside component $C$. Its neighbors
new to the selected set belong to $C\cap Z$. Take $|Z|$
vertex-disjoint paths from $U$ to $A$, each of which meets
$Z$ exactly once. From each $z\in C\cap Z$ follow its path
toward $U$ as far as the first old member of $E_0$. This
vertex exists, belongs to $L_1$, and was adjacent to $C$.
These vertices are distinct lost neighbors. Thus the invariant
holds throughout. This argument includes minimum separators
meeting either endpoint set.

At termination the invariant gives the first property by
the definition of the line graph. A violation of the second
would let us separate $\ell$ selected internal links from
$A$ by deleting the boundary links. This contradicts termination.
\end{proof}

Take as regions the components of $H-E_0$ containing a link
and the isolated nonroots of degree less than $3\ell$ in $H$.
Each region is root-free, connected and has boundary at most
$g$. Call the remaining nonroots high vertices. They have
degree at least $3\ell$ and all incident links are selected.
No root-free set of boundary less than $\ell$ contains such
a vertex, by the second property of the lemma.

In each region choose one endpoint inside it of a boundary
link as its representative. Such a link exists because $H$
is connected and has a root, and is selected. Every root-free
set of boundary less than $\ell$ contains fewer than $3\ell$
representatives. Charge at most two to each internal selected
link and one to each boundary link. Choose an original position
of each representative and add the path through them in this
order as separately named routing links. Taking a subsequence
adds at most $B_0$ color changes. In the augmented graph at
most $2B_0$ links have different layout values at their ends.
The added path can be empty.

\bsub{Routing high vertices and representatives}

Break this path into full blocks of $4\ell^2$ consecutive
representatives and one shorter remainder. For positive link
weights of total $W_*$ divide each full block into $\ell$
chunks of $4\ell$ consecutive representatives. Choose in each
block a chunk of smallest total internal path weight and
designate one vertex of that chunk. The union $F_*$ of the
chosen internal path links weighs at most $W_*/\ell$.

Identify the roots to a single root temporarily. Require
a tree through that root, the high vertices and the designated
vertices. Give each augmented link capacity $1/\ell$ plus
one if it lies in $F_*$. Any root-free side containing a
required vertex has capacity at least one. Indeed if it
has fewer than $\ell$ original boundary links it contains
no high vertex and fewer than $3\ell$ representatives.
The chosen chunk of a designated vertex inside it must leave
the side. Its path supplies the extra unit. Thus the fractional
cost is at most $2W_*/\ell$. The tree argument in
the proof of Lemma~\ref{em:forest} gives a forest of weight at most
$4W_*/\ell$ after we undo the identification and keep every
root, even an isolated one.

Repeat for $\ell\lceil\log_2(m'+2)\rceil$ trials with unit
initial weights, doubling the weights of used links, where
$m'$ is the number of augmented links. By the calculation
in Lemma~\ref{em:forest}, each link occurs in at most
a $7/\ell$ fraction of the forests. Some forest meets the
changed links in at most $14B_0/\ell$ places. Try every trial
and every guess of at most $\lfloor14B_0/\ell\rfloor$ forest
links to remove. This is $O(K/f)$ choices of positions among
$O(n)$ links. Give every remaining forest component a fresh
symbol. There are at most the number of roots plus the number
of removed links. On the correct guess every component has
a common layout value.

Assign each root and high vertex its component symbol. Give
all regions in a full block the symbol of its designated vertex.
For the remainder use any root symbol. Under the intended
assignment of values to symbols, the following regions may
cause errors.
\begin{itemize}
\item At most $4\ell^2(B_0+1)$ regions lie in the remainder
or in a block with a change on the added path.
\item At most $B_0$ regions have nonconstant layout in $H$,
since each contains a changed original link.
\item At most $K(d+2)$ regions contain any tainted position.
\end{itemize}
Call the union of these regions bad. Elsewhere within regions
every position is a survivor having the assigned color.
At roots and high vertices the symbol is correct except
possibly at tainted positions, however many original positions
one quotient vertex represents. A single bad region could
still contain far too many vertices.

\bstep{M07}{5}{A small boundary in the input graph}

The boundary controlled so far is in the path quotient $H$.
We now need a set of actual graph vertices with few neighbors
outside it. For each region $R$ take the contacts to $P$ of
all its positions. At most $L'$ of them survive. Apply the batch
rule now, paying some sites of $P$, to leave at most $L'(f+1)$
unpaid contacts per region. Only previously hidden payments
have been made explicit on the intended branch. The quotient
and all charges above still refer to the earlier layout.

\paragraph{Simultaneous separation.}
Make one object for each core vertex outside $P$ and one for
each regular peripheral touching such a vertex. Each core
object has a private marker. For each direct core edge outside
$P$ put a shared token on its two objects. For each incidence
of a core object with a regular peripheral put a shared token
on those two objects. The tokens of each object, including
its marker if present, form a hyperedge. This construction is
used only to compute the boundaries.

Let $\mathcal E$ be this hyperedge family, let $m_v$
denote the marker of core site $v$, and identify a region
with the union of its original positions. For a token set
$U$ put
\[
         \phi(U)=|\{e\in\mathcal E:
          e\cap U\ne\varnothing,\ e\setminus U\ne\varnothing\}|.
\]
Minimize $\phi(U)$ subject to
$m_v\in U\Longleftrightarrow v\in R$ for each marker.
The minimum is at most $3L$. Indeed remove the objects hitting all
crossing witnesses given in Step~3. No path of remaining
hyperedges joins opposite markers. Otherwise two consecutive
core objects along that path would witness a crossing,
directly or through a regular peripheral. Markers of removed
objects are isolated. Take the union of components meeting
a required marker, which can split only removed objects.

This minimum is computable by a directed cut. Use one
unit-capacity arc per hyperedge, unlimited arcs from each of
its tokens to the tail and from its head to each of its tokens,
and force the prescribed marker memberships. One plus the
number of hyperedges suffices for the unlimited capacity.
Take the inclusion-smallest minimizing token set $V_R$.
For distinct regions $R,S$ we have
\[
       \phi(V_R\setminus V_S)+\phi(V_S\setminus V_R)
                   \le \phi(V_R)+\phi(V_S).
\]
This is posimodularity of the symmetric submodular split
count. The two differences preserve the respective marker
prescriptions, so both are optimal. Minimality under inclusion
therefore forces $V_R\cap V_S=\varnothing$. Also, a peripheral having a token in $V_R$
has a core neighbor in $R$. Otherwise moving all its inside
tokens outside cannot increase the split count, since all
incident core markers are outside.

\paragraph{Returning to vertices.}
Take as $I_R$ all core objects wholly in $V_R$ and the
vertices of every peripheral wholly in $V_R$. The shared
tokens imply that these interiors are disjoint and pairwise
nonadjacent. They have no names. A neighbor outside $I_R$
must belong to a split core or peripheral object, or be
one of the unpaid contacts to $P$. A special peripheral
has neighbors only in $P$. Consequently, in the graph
\emph{after} the payments in $P$,
\[
                |N(I_R)|\le 3L(1+d)+L'(f+1)=:b_* .
\]
Apply the local reduction of Step~2 simultaneously on all
these interiors.

Form the new core from the old core positions still present,
the retained interiors, the split peripherals and the special
peripherals. Every remaining component outside it is still
small. Indeed any peripheral meeting an interior but lying
outside it was split, so bypass edges touch only the new
core. Give every special peripheral site an individual
symbol. Use the region symbol for its retained interior.
Assign a split peripheral to one $R$ for which $V_R$ splits
its object. Such an $R$ has a core neighbor of the peripheral,
and this split is counted in $\phi(V_R)$. Other core sites
keep their symbols.

A region accounts for at most $M_{\rm loc}(b_*)+3L(1+d)$ sites, including
its split core sites. In a good region the old core vertices
survived with their assigned color and every incident
peripheral was clean. Keep the zero-price uniform solution
in that interior, even if all exterior neighbors have been
paid for. Split peripheral sites assigned to that region
also have the correct color. Purchases by other local
replacements can only remove constraints. It follows that
if $b_{\rm bad}$ denotes the number of bad regions,
the surviving core exceptions number at most
\[
   b_{\rm bad}\bigl(M_{\rm loc}(b_*)+3L(1+d)\bigr)+K(d+2).
\]
Here $b_{\rm bad}\le4\ell^2(B_0+1)+B_0+K(d+2)$, and the
last term outside the parentheses accounts for the tainted
positions at roots and high vertices. Thus the result is $K$
times a small factor. The same bound holds
for the number of symbols, since the number of special
peripherals is at most $3b_0L$. The local comparison may
have paid additional boundary sites, which are still eligible
for later purchase. They are not declared prepaid.
\bstep{M07}{6}{From proposed colors to one smaller domain}
\label{multi:defaults}

We now forget the order. Write $W$ for the new core, $d$ for
the bound on the orders of the components outside it, and $m_0$
for the number of symbols. Let $d_v$ denote the symbol at a core
site $v$, interpreted as a variable for its value. There is an
assignment of integers to the symbols and a solution of price
at most $K$ with at most $s$ surviving core exceptions.
The positions of these exceptions and the symbol values are
unknown. We know bounds on $s$ and $m_0$ of the form $K$ times
a small quantity. No bound on the number of neighbors of a
piece is needed in this step.

\paragraph{A list for activated rows.}
A site can have a polynomial-size menu of tests of bounded
degree in shared real coordinates. Use the sum of their squares
in Lemma~\ref{S:lem:basis}. It is nonzero exactly when some
test is nonzero. We also need to hit bounded-size sets $e$
whose activation is $p_e\ne0$ for a given polynomial $p_e$.
If the active sets have a hitting set of size at most $t$,
take a minimal such set $Y_0$. Give every object a distinct
integer $\alpha_v$. Introduce the coefficients of one polynomial
$F$ of degree at most $t$. At object $v$ use the tests
\[
          p_e \prod_{w\in e\setminus\{v\}} F(\alpha_w),
          \qquad e\ni v .
\]
These tests have bounded degree in the shared coordinates,
including the coefficients of $F$. At the polynomial with
roots precisely the identifiers of $Y_0$ their support is
exactly $Y_0$. Indeed a nonzero test singles out the only
hit in its row and minimality supplies such a row for each
hit. Thus some list hits every active row even though the
algorithm does not know which rows are active.

\paragraph{Two applications.}
Write $X$ for the current purchases and $D_0$ for the surviving
core exceptions. Call a piece dirty when it meets $X$.
For every core edge $uv$ use the row $\{u,v\}$ with activation
$d_u-d_v$. For every pair of distinct core neighbors $u,v$
of a piece $C$ use the row $\{u,v,C\}$ with this activation.
Core purchases, $D_0$ and dirty piece indices together hit
all active rows. Apply the preceding test. Let $A$ consist
of the offered core sites, every vertex of each offered piece
and all remaining names. Hold the old purchase or color state
of each site of $A$ for this part of the analysis.

On a covering choice each component of $G-A$ has a common
default value at all its core sites. Two consecutive core
sites of a path are related by one of the rows avoiding
the offer. Choose any such core symbol as the component
default $z$, or use one fallback symbol if there is no core.
For $a\in A$ let $b_a$ be its hidden survival bit and $c_a$
its old color when surviving. The request of $a$ to a
neighbor in this component differs from the default exactly
when $b_a(c_a-z)\ne0$. Use this polynomial to activate
the following rows.
\begin{itemize}
\item For a request to a core vertex $v$ use the row $\{v\}$.
\item For a request to a site in an unheld piece $C$ use
$\{v,C\}$ for each residual core neighbor $v$ of $C$.
\end{itemize}
The same hitting bound applies. If the piece is intact a
live nondefault request forces every surviving core neighbor
to be nondefault. Apply the test again. Let $Y$ be the
offered residual core sites and $Z$ the offered pieces.
Let $B$ contain $Y$, all vertices of pieces of $Z$, and
all vertices of every other piece whose residual core
neighbors all belong to $Y$, including pieces with none.
Every active nondefault request is made at a site in $B$,
since for each requested piece outside $Z$ all corresponding
neighbors had to be offered.

\paragraph{A cut of small rank.}
Apply Lemma~\ref{em:default} in the residual graph $J_0=G-A$.
Use $E_1=W\setminus A$ for the set $C$ of sites to be
controlled, and $B$ for the source sites. Each request from a
surviving site of $A$ pins its neighbor to the old color there.
The preceding construction placed all nondefault pins in $B$.
Importantly, $B$ may be large. The full rank of the linkage
matroid on $E_1$ nevertheless satisfies
\[
                       r\le |Y|+d|Z|.
\]
Indeed deleting $Y$ and all vertices of the pieces of $Z$
separates the other source pieces from $E_1$, since all their
core neighbors in $J_0$ lie in $Y$.

There are at most $s$ surviving nondefault core sites. Use the
lemma with allowance $s$ and parameter $H_0$ specified below.
For each returned pair $(R,Q)$ and its shore $V$ put
\[
       L_1=(A\cap W)\cup Q\cup(E_1\cap\delta(V)),\qquad
       |L_1|\le |A\cap W|+(H_0+1)r+s .
\]
On a covering choice, restore $A$ in its old states. The pins
guarantee agreement across the boundary. The price has not
increased and \emph{every core site outside $L_1$ survives
at its proposed default}. In this argument only the exceptions
in $E_1$ count toward $s$. The shore $U$ in the proof of
Lemma~\ref{em:default} also includes the nondefault peripheral
survivors.

\paragraph{Paying for the remaining pieces.}
Use fresh hidden survival and color coordinates $b_v,c_v$
for the sites of $L_1$. Elsewhere in the core put $b_v=1$
and $c_v=d_v$. At each piece $C$ test
\[
        b_v b_w(c_v-c_w),\qquad v,w\in N(C)\cap W .
\]
A nonzero entry forces a purchase in that connected piece.
At most $K$ pieces have a nonzero entry. Use the support
test and offer all vertices of the listed pieces together
with $L_1$. Any piece with no nonzero entry can be restored
entirely at the common color of its surviving neighbors or
arbitrarily if it has none. Pieces contain no names and
are pairwise nonadjacent. The earlier temporary states of
peripheral sites held in $A$ have served their purpose.
The named states are preserved in this step.

\paragraph{Sizes.}
For each support call let $t$ be a public upper bound on
both its number of coordinates and its target support, at
least $K$. Use the lemma with parameter $t$ and
$j=\max(1,\lfloor K/u^8\rfloor)$. If $t/K$ is small,
so is $t/j$, and the output has $K$ times a small number
of sites. Its log cost apart from polynomial work is
$O(j\log(2t/j))=O(K/u^4)+\log^{O(1)}(K+2)$ for large $u$.
Expanding a piece costs a factor of at most $d$.
For the rank call take
\[
     H_0=\left\lceil u^8\big(2+(s+r)/K\big)^2\right\rceil .
\]
Then $\lfloor s/H_0\rfloor\le K/u^8$. In the log bound
of the rank sampler use monotonicity of $x\log(2+r/x)$
and the fact that $\log H_0$ and $\log(2+r/K)$ are at most
fixed powers of $\log(u+2)$. This gives the same log cost,
including an additive $O(\log H_0)$ for a zero quotient.
Induction over the fixed number of calls gives $K$ times
a small bound throughout. The menus all have polynomial
size and the degrees of the tests are absolute constants.

\bstep{M07}{7}{Iteration and total work}

The construction preserves an optimum on at least one branch
for every simultaneous query, with all required predeletions
included in the payment record.

The order of all three choices is important. For each current hidden solution
choose a good light-subtree branch in the proof. After its local replacements
recompute the taints on the resulting witness. At the next selection use the
sparse color for these taints. For the contacts to \(P\), the active contact
sets are those of this covering history. Every public enumeration is
independent of the hidden data. No single seed has to be good for all
queries. The full deterministic tree contains every required history.

With the preceding constants the new seed and side searches cost at most

\[
2^{O(K/u^4)+2^{(\log(u+2))^{O(1)}}\log^{O(1)}(n+2)}
\]

per large node, including the trials on discarded branches. The second
exponent is \(o(K/u^4)\) uniformly because \(u\le\log^{O(1)}(K+2)\). The side
enumeration, batches and gate exchange fit the same bound. Cap the number of
children and the new order using the public estimates. Each child has at most
\(K\,2^{(\log(u+2))^{O(1)}}\) remaining sites. Take a torso on the offered
sites, carry forward the named vertices and prepayments, and forget the
temporary layout.

Above a fixed cutoff \(u_0\) each child's new \(u\) is at most \(u/2\). Along
any path the sum of \(K/u^4\) is \(O(K/u_0^4)\), by summing backwards from
the last large node. Charging the maximum product of child counts bounds the
whole enumeration. The depth and local work outside that product contribute
\(2^{o(K)}\). The original input polynomial occurs in initialization and
translating IDs. The list size is at most \((1+2^{u_0})K\), including the
ledger. Choose the fixed cutoff after fixing the desired rate. This proves
Theorem~\ref{mv:lists}. No probability amplification is necessary.

\bstep{M07}{8}{Where the polynomial kernel question remains}

The distinction is quantitative. At a fixed positive rate we can afford
\eqref{mv:sides} in the exponent. We also tolerate the quasipolynomial size
of a local cover when its boundary is small in \(u\). For a polynomial kernel
the outer enumeration would have to be polynomial in the input, and the
initial graph may itself have \(K^{\Theta(\log K)}\) sites. We cannot simply
set the rate to \(1/K\). The proof gives no absolute polynomial bound on the
union of its offers.

\bstep{M07}{9}{A conditional equivalence at polynomial size}

\begin{proposition}[Polynomial covers and a list tradeoff]\label{mv:equiv}
In the all-deletable model with $p$ named sites, the
following deterministic requirements are equivalent.

\begin{enumerate}
\item In polynomial input time find \((p+1)^{O(1)}\) original sites
containing one minimum for each predeletion and partition query. Include
every name. This can equivalently be a mimicking network obtained by
bypasses.

\item For $K=p+1$ and $1\le j\le K$, produce at most
$2^{O(j\log(2K/j))}$ lists, each with $O(K(K/j)^A)$
vertices for a fixed $A$. The construction takes time
$2^{O(j\log(2K/j))}N^{O(1)}$. For each query some list
contains a minimum including its predeletions.
\end{enumerate}
\end{proposition}
\begin{proof}
For (2) implies (1), take the union at $j=1$ and add every
name. The number of lists and their lengths are polynomial
in $K$ alone. Only the time bound has an additional polynomial
factor in $N$. This is why (2) specifies the number of lists.

For the forward direction assume the size bound in (1) is \(O((p+1)^c)\) with \(c\ge1\). Use it at the
start and in place of every local $M_{\rm loc}(b)$ on a boundary of size
\(b\). For a large node put \(x=n/K\) and choose

\[
f=\lfloor x^{1/A}\rfloor
\]

with \(A\) a sufficiently large constant fixed last. Keep \(u=\lceil\log_2
x\rceil\). Use \(L_0=f^3\) for the light-subtree test. This satisfies the
estimate in \eqref{mv:miss} for \(a=4u\) above a fixed cutoff, since \(f^2\)
eventually dominates \(u\). Other occurrences of \(f,g,D,L,L'\) and \(b_0\)
retain their definitions with this \(f\).

Here are details of the dependency on \(A\). Above a cutoff depending on it,
\(u\le f\). Thus \(d=O(f^{4c})\), \(D,g,q,L,L'\) are bounded by fixed powers
of \(f\), and so are the new physical boundary \(3L(1+d)+L'(f+1)\) and the
replacement bound on that boundary. All exception, root and symbol counts are
\(K f^{O_c(1)}\). There are a fixed number of direct support calls at scales
\(U\) between \(K\) and \(K f^{O_c(1)}\). Use level \(\max(1,\lfloor
K/f\rfloor)\) in each support call, so their outputs and all expanded pieces
remain \(K f^{O_c(1)}\). In the core rank sampler use \(H=\lceil
f(1+s'/K)\rceil\), where \(s'\) bounds the number of avoided exceptions in
that sampler. Its guesses number at most \(K/f\), and the rank and output
size remain \(K f^{O_c(1)}\). These statements use only products and fixed
powers of previous bounds. In particular there is a constant \(C=C(c)\)
independent of \(A\) bounding \(gf\), all auxiliary powers, and the child
order divided by \(K\), by \(O_c(f^C)\).

Take \(A>\max(2C,4c(C+2))\). From \(n=O(K^c)\) it follows that
$f^{C+1}\le O(K^{(c-1)(C+1)/A})$ and hence
$f^C\log^{O(1)}(n+2)=o(K/f)$, increasing \(C\) first to account for all
seed lengths and side enumerations. This pays for the \(n^{O(g)}\) separator
work in the layout. In \eqref{mv:sides} the log number of aggregate sides is
now \(O((K/f)\log(2x))\). For sufficiently large cutoff this remains less
than \(KD\) even after converting logarithm bases, as required for the
coloring. All guesses, including the changes in the routing forest, fit this
same bound. The child ratio is at most \(O_c(f^C)\le x/2\). All resource
tests are capped publicly.

Stop at $n\le C_0 K(K/j)^A$. To sum the per-node charges
$O(Kx^{-1/A}\log(2x))$, put $x_0=C_0(K/j)^A$.
A root-to-leaf path has at most one processed ratio in
each $[2^i x_0,2^{i+1}x_0)$ for $i\ge0$. Its total log charge
is bounded by a constant times
\[
   K x_0^{-1/A}\sum_{i\ge0}2^{-i/A}
                  \big(\log(2x_0)+i+1\big)
       =O_A(j\log(2K/j)).
\]
Bounding the number of children by the corresponding exponential
bounds the leaf count by the maximum product along a path.
After the initial reduction, all branching is on a graph
of order $O(K^c)$, with one leaf per output list. Thus the
number of lists is at most $2^{O_A(j\log(2K/j))}$, independent
of the original graph order. The depth is polynomial.
Carry the permanent payments into
each final list. They were always made inside the parent
domain. A minimum lifted from a covering leaf belongs to
all its ancestor lists, even if the optimum changed on the way.
This gives the second requirement.
\end{proof}

The equivalence is for the simultaneous original-site interface. A single
yes/no kernel for the protected problem with arbitrary replacements would
need its own reduction to this stronger interface. The unconditional
fixed-rate proof above uses the available quasipolynomial cover and makes no
such reduction.

\end{prooftext}

\section{A hyperedge bought once}\label{module:M19}

\begin{prooftext}{M19}

\bstep{M19}{1}{Result}

Fix $d\ge2$. A hyperedge joins at most $d$ points and costs
one unit to delete, regardless of its size. Parallel copies
are distinct. A path between points may use any chain of
consecutive intersecting hyperedges.

\begin{theorem}[Hyperedges of bounded rank]\label{em:hyper}
For each fixed $\eta>0$ one can deterministically construct
lists of $O_{d,\eta}(K)$ original hyperedges in total time
$O_{d,\eta}(2^{\eta K}N^c)$ with $c$ absolute.
\begin{enumerate}
\item For $K=\max\{1,\sum_{v\in T}\deg v\}$, where $\deg v$
counts incident hyperedges, one family covers a minimum for
each partition of the terminal points $T$.
\item For pairwise separation of all terminals, one can take
$K=k+1$. Some list contains an optimum whenever one is affordable.
\end{enumerate}
\end{theorem}

The point of the bounded rank here is the transfer for
\emph{every partition} at terminal volume. For a single
all-distinct query the incidence reduction in
Corollary~\ref{multi:cor} already permits unbounded rank.
We prove the theorem using tree edges to route colors, then
return to the hyperedges for all budget comparisons.

\bstep{M19}{2}{Preprocessing}

Use Lemma~\ref{multi:initial} with the terminal-incident
hyperedges as names. It is important here that each retained
site represents one original purchase even after the reduction.

Apply this to the intersection graph of hyperedges, naming the
terminal-incident IDs. A hyperedge touching terminals of different labels
must be bought, so predelete that name for the analysis, paying it in the
global solution. Partition the remaining names by required label. A surviving
chain of intersecting hyperedges represents exactly a hypergraph walk. Thus
after appending all names to the cover, it contains a minimum for every
terminal query. Contract unlisted hyperedges by identifying their points.
Their rank never increases. Discard trivial hyperedges. Only unnamed
hyperedges are contracted and all solutions lift. We have a quasipolynomial
number of original IDs.

For the budget version first use the isolating contraction argument. The
number of hyperedges meeting both shores is a symmetric submodular cut
function. If a minimum isolating shore $R$ is recolored to the terminal's
color with old class $A$, the boundary of \(A\cup R\) is at most that of $A$.
Newly nonmonochromatic hyperedges contribute to the increase, and every
dropped boundary hyperedge becomes monochromatic. Thus the price cannot rise.
As in Section~\ref{module:M01}, posimodularity ensures that later minimum
isolating values cannot increase. Drop hyperedges of size at most one
after each contraction, before counting degrees. The terminal degrees
sum to at most \(d\,\mathrm{OPT}\), since each paid hyperedge
meets at most $d$ color classes. Reject above $dk$ and run the terminal
algorithm at a correspondingly smaller rate.

\bstep{M19}{3}{Routing with links}

Replace each nontrivial hyperedge by an arbitrary tree on its points to
obtain a routing multigraph $J$. Each link belongs to a unique hyperedge. Use
the same ratio $h$ and threshold $g$ as in the edge proof, measuring $m$ in
links. The following facts support the local reduction.

\bpoint{$\circ$}{For any point set $A$ each crossing hyperedge has at least
one crossing link. Thus fewer than $g$ crossing links give fewer than $g$
crossing IDs.}

\bpoint{$\circ$}{Treat the crossing IDs as named vertices in the local
intersection graph, using their incidences \textbf{inside $A$} and all
hyperedges contained in $A$. Use Lemma~\ref{multi:initial}. In an old
labeling predelete every crossing ID already bought. Partition surviving
crossing IDs by their old color. The old interior purchases are feasible. The
replacement may buy additional crossing IDs at their single price. Keep old
outside purchases and predeletions. Surviving pieces agree with all surviving
attachments, so this replacement lifts at no higher total cost. It follows
that every interior ID outside the cover can be contracted simultaneously.}

\bpoint{$\circ$}{If $A$ contains $s$ internal links, at least \(s/(d-1)-g\)
hyperedges are entirely inside. Therefore a bound \(L=2^{O_d(\log^2(g+2))}\)
suffices for property~\eqref{em:local} in $J$. For example take \((d-1)\)
times the local cover bound plus \((d-1)(g+1)\). Detect violations by
enumerating small link boundaries. Rebuild $J$ after each strict
contraction.}

Now apply the forest construction of Lemma~\ref{em:forest} on $J$. For an
optimum of price at most $K$ the number of links with differently colored
endpoints is at most \((d-1)K\). On some forest at most \(7(d-1)K/g\) links
change color. Guess those links as before and try the common quantile
proposals \(d_v\). The number of hidden symbols is \(O_d(K)\) and some
proposal satisfies

\[
\sum_{v:d_v\ne\sigma(v)}\deg_{\rm hyper}(v)
\le \sum_{v:d_v\ne\sigma(v)}\deg_J(v)
\le 4b(d-1)K .
\]

The first inequality uses that every incident nontrivial hyperedge contributes at least one link at $v$. No charge for buying a link has entered this argument.

\bstep{M19}{4}{Exposure and lifting at the physical price}

Apply Lemma~\ref{edge:rank-sample} with allowance \(a=(d-1)(1+4b(d-1))K\) and
\(H=b^3\). For the first system, test equality of the proposals at the two
ends of every tree link. A failed row belongs to an originally bought
hyperedge or one meeting a wrong point. The allowance counts at most \(d-1\)
rows per such ID. Lift the offered rows to hyperedge IDs $Z$. Mark all points
on these IDs, together with $T$, in a set $A$.

Give each marked point one symbol for its actual label. For the second system
use its actual symbol at a marked point and its proposed symbol everywhere
else. Again test equality along every link. The same bound covers all failed
rows. Lift this second offer to a set $B$ of hyperedge IDs. Every
nonmonochromatic hyperedge lying wholly in $A$ is in $B$. Freeze the old
choices on such hyperedges in the proof.

Make one residual site per hyperedge meeting the complement of $A$. Two sites
are adjacent if they meet outside $A$. Each residual hyperedge has a common
proposal on all its outside points, since any failure of the first equality
system puts \textbf{all} of its points into A. Thus a residual component has
one common default. Each marked point of a residual hyperedge requests its
actual color if that site survives. If any request differs from the default,
the tree of that hyperedge has a failed second test, so this one site is in
$B$. Several conflicting pins on the same site force its purchase.

Apply Lemma~\ref{em:default} to the residual sites, charging
one unit per hyperedge. Use all sites as $C$ and the residual
members of $B$ as $S$. Every nondefault pin is at a site of
$S$, and the volume bound gives at most $4b(d-1)K$ surviving
nondefault sites. The lemma preserves every pin or deletes
its site, including a site with several conflicting pins.
All surviving sites agree at each unmarked point by adjacency
and at each marked point by the pins. Thus one paid hyperedge
is still charged just once even when it met $d$ colors.

For fixed $d$ the rank and pool estimates change by constant factors only.
If $Q,V$ are the pair output and shore of
Lemma~\ref{em:default}, keep $Z\cup B\cup Q\cup\delta(V)$
and every terminal-incident hyperedge. The child has
$O_d(Kb^9)$ links after contracting unlisted hyperedges and
regenerating their trees, since a hyperedge uses at most $d-1$
links. The halving and cost sum of Step~6 of \mref{M01}
apply. This proves Theorem~\ref{em:hyper}.

\bstep{M19}{5}{Transfer to ordinary vertex deletion}

Suppose each deletable vertex belongs to at most $d$ cliques
of a supplied edge clique cover. Protected vertices may occur
in any number of cliques. Use one point per clique. For every
original vertex $v$ form one hyperedge on its incident clique points. Include
a private terminal point in the hyperedge of each terminal. Contract the
hyperedges of all protected vertices. A merger of different required
terminals proves infeasibility. Every remaining hyperedge corresponds to the
single original vertex whose deletion disables all of its incidences. Discard
edges of size at most one. These identifications preserve terminal
connectivity under each choice of purchases. Choosing each graph edge as its
own clique proves the bounded deletable-degree case. For a deletable terminal
allow one additional point in the rank bound. Before contracting
protected hyperedges, two distinct vertices are adjacent precisely
when their incident clique sets meet. Thus a path projects to a walk of intersecting
hyperedges, and each identification made for a protected
vertex expands into a walk through that vertex. A purchased
terminal leaves its own private point isolated.

\end{prooftext}
\section{A constant number of terminals and a fixed group}
\label{grp:setup}

For boundedly many terminal colors a direct SAT
calculation suffices in Theorem~\ref{multi:exact}.
This also gives a transfer from parity to equations over a
fixed group. In this application the number of equations and
the degrees of the vertices can both be arbitrarily large.

\begin{lemma}[Fixed colors]\label{grp:fixedcuts}
For every fixed $b$, Vertex Multiway Cut with at most $b$
protected terminals admits deterministic $2^{o(k)}N^{O(1)}$
decision and recovery using Theorem~\ref{hyp:sat}.
\end{lemma}
\begin{proof}
The list construction of Theorem~\ref{mv:lists} is purely structural. On a list of $p$ vertices, make the
torso and impose the pins of the vertex case of
Theorem~\ref{multi:exact}. Each site now has at most $b+1$
states, one for deletion and one for each terminal color.
We can settle instances with fewer than two terminals directly.
Forbid disagreeing colors across every surviving edge and
forbid surviving states inconsistent with a pin. These are
constant-width clauses on $O_b(p)$ bits. An edge of a large
clique needs a clause but no extra variable. A linear-size
adder and comparison bound the number of deletions. The
fixed-width consequence of Theorem~\ref{hyp:sat} applies.
Every valid assignment extends to the permanent components,
and the original deletion identities are known. Use
Proposition~\ref{g:three} to combine the rates.
\end{proof}

\begin{lemma}[Choosing the boundary states]\label{grp:states}
Ordinary vertices have a palette of $q$ colors. Each ordinary
vertex can be deleted for one unit, and adjacent survivors
must have equal colors. A site may have prescribed colors
if retained. In addition there are $p$ distinguished objects,
each with $r$ states and the option of omission at unit cost.
A state can prescribe colors at any number of ordinary sites,
conditionally on their survival. One may forbid arbitrary pairs
of states at different objects. For fixed positive $q,r$ this
problem reduces to unweighted Vertex Multiway Cut with at most
$q+r+2$ protected terminals. The new optimum is the old optimum
plus a known constant of order $O_{q,r}(p)$.
\end{lemma}
\begin{proof}
Use one terminal for each ordinary color and additional terminals
$c_1,\ldots,c_r,c_0,c_*$, all distinct. A pin joins a deletable
vertex to the terminal of its prescribed color. Distinct pins
then cannot occur in one surviving component.

Put $M=r(q+1)$ and $B=M+q+1$. For each distinguished object
make $r$ groups of $B$ vertices, one group per state. Group
$a$ has $M$ principal vertices pinned to $c_a$, a vertex
pinned to $c_*$, and one port pinned to each ordinary color.
Join each port to every ordinary site at which that state
requests its color. Include unused ports. Join every principal
vertex to all vertices of every other state of the same object.
Add $B-1$ omission vertices pinned to $c_0$, adjacent to every
state vertex of that object. For each forbidden pair of states
at different objects, in a fixed order of the objects, join
the $c_*$ vertex of the first state to one principal vertex
of the second. The endpoints of each incompatibility edge
have distinct pins.

At most $B$ vertices of an object can survive. A surviving
omission vertex excludes every state vertex. A surviving
principal vertex excludes all other states. If neither
kind survives, at most $r(q+1)<B$ state vertices remain.
Equality at $B$ therefore requires one complete state.
The minimum charge at each object is
\[
                      rB+(B-1)-B=rB-1 .
\]
Decode a complete state as chosen and every other case as
omission. Each omission was paid for by at least one deletion
above that charge. Complete states have all their ports and
no two violate a forbidden pair. Give every ordinary survivor
component the color of its incident ordinary terminal, directly
or through its surviving ports, or an arbitrary ordinary
color if there is none. Dropping the instructions of an
incomplete state can only remove constraints.

Conversely, for each choice keep the complete group of its
chosen state or the whole omission group. Extend the colors
of the ordinary solution by the pins. All surviving edges
respect the colors. The total additional price is exactly
$p(rB-1)$. The two maps prove the claim.
\end{proof}

\begin{theorem}[A fixed finite group]\label{grp:fixed}
For each fixed finite group $\Gamma$, \prob{Group Feedback
Vertex Set} and \prob{Group Feedback Edge Set} admit
deterministic $2^{o(k)}N^{O(1)}$ decision and recovery using
Theorem~\ref{hyp:sat}.
\end{theorem}
\begin{proof}
Give each edge a direction and a gain $g_{uv}\in\Gamma$,
with $g_{vu}=g_{uv}^{-1}$. We must satisfy
$\pi(v)=\pi(u)g_{uv}$ on all surviving edges. This is equivalent
to the product being the identity around each surviving cycle,
by propagation on a spanning forest. Units of cost are deleted
vertices for the first problem and deleted edges for the second.
Parallel edges impose separate equations. A loop with
nonidentity gain forces the corresponding deletion.

Process the vertices in any order. For a new prefix, let $A$
be the old solution together with the added vertex, so
$|A|\le k+1$. Find a potential $\beta$ on $G-A$ by propagation.
For an ordinary survivor $u$ outside $A$ put
$h(u)=\pi(u)\beta(u)^{-1}$. Along an ordinary surviving edge,
\[
 h(v)=\pi(u)g_{uv}(\beta(u)g_{uv})^{-1}
      =\pi(u)\beta(u)^{-1}=h(u).
\]
Conversely a common value of $h$ on each ordinary component
restores $\pi(u)=h(u)\beta(u)$. A vertex $x\in A$ has one
state for each $\pi(x)=a$ and may be omitted for one unit.
Its edge to $u$ prescribes $h(u)=a g_{xu}\beta(u)^{-1}$
if $u$ survives. For each edge internal to $A$ forbid precisely
the inconsistent pairs of states.

Apply Lemma~\ref{grp:states} with $q=r=|\Gamma|$ and $p=|A|$.
With $B$ as in that lemma the parameters are
\[
           k'=k+|A|(rB-1)=O_\Gamma(k+1),\qquad
                 |T|\le 2|\Gamma|+2 .
\] Lemma~\ref{grp:fixedcuts} gives the
desired running time. A failed prefix precludes a solution
of the full instance. Otherwise decode its solution and proceed.
The number of prefixes is polynomial. The multiplication order
in the displayed calculation does not require commutativity.

For the edge problem replace each edge by two successive gains
$g_{uv},1$ through a private subdivision vertex. Give each
original vertex $k+1$ independent copies and impose the
corresponding equation at every copy of the endpoint. Removing
a subdivision vertex pays for one edge. Conversely at least
one copy of every original vertex survives, so choosing one
such copy at each vertex recovers all equations whose subdivision
vertices survive. Deletions of individual copies need no charge
in the decoded edge set. Replicating the original potential
proves the reverse implication at the same budget.
\end{proof}

For the group of order two with every gain nonidentity the
equations require a bipartition. This gives another proof of
the qualitative unconstrained odd-cycle result. The argument
in Section~\ref{chap:parity} also handles additional rules on
the deletions. With input permutations the group can grow
and the terminal bound here disappears. Section~\ref{chap:barriers}
gives the logarithmic-budget reduction in that setting.
\section{Making the remaining color requirements consistent}
\label{col:metric}

We give a second consequence of the cut machinery. At a vertex
we may prescribe one unknown label or give a short list
of allowed colors. In either case the total number of
labels can be large. We want a small
set $P$ whose removal leaves consistent requirements on every
component, \emph{before} any other vertices are bought.
The purpose of $P$ is to name the sites at which subsequent
exchanges take place. We need not pay for $P$.

An instruction $i$ has a site $z_i$ in an undirected graph
$G$, a support $S_i$ containing $z_i$ with $|S_i|\le a$,
and an activation test. It acts on its site if active and
its entire support survives. The support need not be connected.
The tests are polynomial nonvanishings on $m$ common rational
controls as in Lemma~\ref{ori:filter}, of fixed degree with
polynomial bit bounds. There are polynomially many explicit
instructions. Consider two models.
\begin{enumerate}
\item Each instruction prescribes a label. On active
instructions, inequality of labels has a polynomial
nonvanishing test of the same kind. The number of labels is
arbitrary. Equality has to be an equivalence relation on the
active instructions.
\item Each instruction gives a public list of at most $s$
permitted colors from an arbitrary nonempty finite palette.
Here $s$ is fixed. For instance a veto of one color in
a fixed palette is the list of all the other colors.
\end{enumerate}
A purchase $X$ is feasible if every component of $G-X$
has a common color satisfying its acting instructions.
In the first model a component with no instructions can
use a dummy color.

\begin{theorem}[A common color outside a small set]\label{col:panel}
In either model, for fixed support and list bounds, there are deterministic
linear lists $P$ at every fixed rate in $t=k+m+2$.
For every control setting with a solution of at most $k$ sites,
some $P$ has the following property. In each component
of $G-P$, all active instructions with site in the component
and support disjoint from $P$ admit a common color.
The property persists upon enlarging $P$.
\end{theorem}
\begin{proof}
Fix a feasible reference $X$ with $|X|\le k$. In the first model a
conflict is a pair of active instructions with different
labels. In the second take active lists of empty
intersection. It suffices to take one list and at most
one other list excluding each of its colors. Thus we
may use tuples of length $w=2$ or $w=s+1$, respectively,
allowing repetitions.

\step{A metric independent of the final purchases}
For each possible conflict $(i_1,\ldots,i_w)$ and each
vertex $v$, take paths $\pi_j$ from $v$ to $z_{i_j}$.
Include the endpoints in a path's length, using $x_v$
for a path of one vertex. Seek common nonnegative
lengths with
\begin{equation}\label{col:metric-bound}
       \sum_{j=1}^w \bigl(x(S_{i_j})+x(\pi_j)\bigr)\ge1 .
\end{equation}
The activation of this system for the tuple is the
product of its tests, including inequality in the first
model. For Lemma~\ref{filt:paths} put $w$ copies of the
path problem in series, charging each support on an
additional arc. This counts repeated charges with
multiplicity. Every active concatenation meets $X$,
since otherwise all the instructions would act within
one surviving component. Hence on a covering offer
\eqref{col:metric-bound} holds with
$M=\sum_v x_v=O_\epsilon(t)$.

Set $\delta=1/(64w)$ and $\eta=\delta/(8a)$. Include
all vertices of length at least $\eta$ in $P$ and
ignore instructions meeting this set in their supports.
In the remaining graph use inclusive shortest length
$D(v,y)$, with $D(v,v)=x_v$ and infinite distance across
components. A component of diameter at most $4\delta$
is already consistent. Otherwise a conflict there and
paths from any one vertex violate~\eqref{col:metric-bound},
since $w(4\delta+a\eta)<1$. In the first model,
even a single pair of differently labeled sites has
distance greater than $1/2$. In~\eqref{col:metric-bound}
start at one of the two sites, using a trivial first path.

\step{Centers and cuts}
In each remaining large-diameter component take a
maximal set of centers at pairwise distances greater
than $\delta$. Assign each vertex to a center at distance
at most $\delta$. The closed balls of radius $\delta/2$
are disjoint. From each center a shortest path reaches
distance greater than $2\delta$, by the triangle inequality.
Immediately before first exceeding $\delta/2$ its prefix
has mass at least $\delta/2-\eta$, all in the ball.
Thus the total number of centers is at most $4M/\delta$.

We use the following cut bound in a collection of copies
of these components. For one copy let $D_*(v)$ be the
distance from the set of starts, infinite if unreachable.
If all starts have distance below $r_0$ and every target
has distance above $r_1>r_0$, then at any radius
$\rho\in[r_0,r_1]$ the sites
\[
            D_*(v)<\infty,\qquad
                   D_*(v)-x_v\le\rho\le D_*(v)
\]
separate starts from targets, by the first crossing along
a path. For uniform $\rho$ the expected size is at most
\begin{equation}\label{col:radius}
           \frac{1}{r_1-r_0}
                 \sum_{v:D_*(v)\le r_1+\eta}x_v .
\end{equation}
We only use this expectation to bound cut prices. In both
models run Theorem~\ref{val:main} once on the disjoint union
of the copies, with a port for each activation, using the
sum bound on the cut values. Add to $P$ the original sites
of every gate on the offered list. On a covering choice this
removes a separator in each copy.

\step{Short lists, with no bound on the palette}
Call a center occupied if some active list is assigned
to it by its site. Give the center a color belonging
to every active list whose site is within $4\delta$.
This is possible by~\eqref{col:metric-bound}, since a
conflicting tuple within this ball would have total
charge at most $w(4\delta+a\eta)<1$. To supply the
choice, order the assigned lists at each center and
use Lemma~\ref{s:lem:first} to offer the first active
one, with a dummy for absence. The offers contain
only linearly many colors counted with multiplicity.
Use one flag per offered entry and color, selecting
one color of the true first list at each occupied
center and none at unoccupied centers. This choice
may depend on the nearby lists at other centers.

For each color $c$ use a copy of the graph. The
starts in that copy are the sites of active lists
assigned to centers choosing $c$. The targets
are the sites of active lists excluding $c$. The
distance between starts and targets is greater
than $3\delta$ in that copy.

Use~\eqref{col:radius} with $r_0=\delta/2$ and
$r_1=\delta$. A vertex $v$ contributes to the
sum for at most $s$ colors. Indeed, if it contributes
at all, fix one contributing start within
$\delta+\eta$ and one active list there. The
center of every other contributing start has
distance at most
\[
                    \delta+2(\delta+\eta)<4\delta
\]
from this list. All contributing colors belong to
it. Thus the sum of minimum cut values is at most
$2sM/\delta$, regardless of palette size. A
remaining component with an active instruction
whose support avoids $P$ contains a start in its
center's color. There is no target of that color
in the component, giving the required agreement.

\step{An unbounded number of prescribed labels}
Here one copy per label could charge a vertex too often,
and the labels may be unknown. Call a center occupied if
it has an assigned site with an active instruction. For
$h$ centers and a small fixed $0<\alpha<1/8$ enumerate
subsets of at most $4\alpha h$ centers. Join selected
centers within $20\delta$ of one another and take the
connected components as groups. Assign any other center
to the group of a selected center within $8\delta$ if
possible, breaking ties by input order. Give it a group
of its own otherwise. Each instruction uses its site's
group.

For coverage select only occupied centers. The active
instructions in any one group have a common label.
Representatives of two joined centers are at distance
at most $22\delta<1/2$, and a center assigned to a
selected group uses distance at most $10\delta$ between
representatives. Use transitivity along the joins.
Different groups may have equal labels.

For a vertex $v$ let $b_v$ count the groups with an
active site at distance at most $\delta+\eta$ from $v$.
Independently select occupied centers with probability
$\alpha$. If $l$ centers contribute these nearby sites,
their mutual distances are at most $4\delta+2\eta$.
When one is selected all $l$ use its group, since even
a different selected center to which one is assigned
lies within $8\delta+4\delta+2\eta<20\delta$ of it.
Therefore
\[
       \mathbb E b_v\le 1+l(1-\alpha)^l\le 1+1/\alpha .
\]
By Markov's inequality some enumerated choice satisfies
\[
         \sum_v x_v b_v\le4(1+1/\alpha)M .
\]
Indeed exceeding either this bound or the sample size
bound has probability at most $1/4$.

Use one copy per group. Its starts are the active sites
in that group. Its targets are sites of active instructions
differing in label from some active instruction of the
group. Give each witnessing pair its own target port.
Every target has distance greater than $1/2$ from every
start in its copy. Summing~\eqref{col:radius} on
$[\delta/2,\delta]$ gives total cut value at most
$8(1+1/\alpha)M/\delta$. A residual connection between
different active labels would avoid a cut in the copy
of the first label's group, which is impossible.

Use the public length bounds, rounded up, for the cut
budgets. The log cost for the center subsets is
$O(\alpha\log(2/\alpha)h+1)$. Choose the packing rate,
then $\alpha$, then the rate for the cut lists. Every
component after enlarging $P$ has only a subset of the
previously applicable instructions, proving the last
assertion.
\end{proof}

\begin{corollary}[One simultaneous set]\label{col:single}
In Theorem~\ref{col:panel}, deterministic polynomial
time suffices to select a single set $P$ of polynomial
size in $k+m+2$ that works at every feasible setting
through $k$.
\end{corollary}
\begin{proof}
Use Corollary~\ref{filt:pre} in the common path
program. There is a single length assignment of
polynomial mass in $k+m+2$. Thus the number of
heavy sites and centers is also polynomial in that
quantity. For prescribed labels put every center
in its own group. In the proof for a fixed setting,
the number of relevant groups at any vertex is
at most the total number of centers. Summing the
cut bound over these groups still gives a polynomial.

For short lists use the level-one form of
Corollary~\ref{val:first} for the first active list
at each center. The number of color flags is now
polynomial. The estimate on the sum of the cuts
is unchanged. For both constructions apply the
first part of Theorem~\ref{val:main} with the
polynomial cap and the current polynomial number
of controls. Include all original sites of the
result in $P$. For each feasible setting we may
supply the needed hidden flags in the proof, since
the set covers all choices simultaneously.
\end{proof}

\subsection{The cost of restoring one side of a cut}\label{col:exchange}

The set supplied by Theorem~\ref{col:panel} may be
larger than the budget. To pay for a separation in a
component outside this set we use a minimum cut and
change the solution on just one side. The following
elementary argument works also for words or other
unbounded sets of labels.

\begin{lemma}[Restoring one side]\label{col:restore}
In an undirected graph on unit-cost sites, adjacent
survivors must agree on a color from their respective
allowed sets. Let $S,T$ be sets of sites. A color $d$
is permitted everywhere outside $S$ and required on
surviving members of $T$. Take a minimum $S,T$ vertex
separator $W$, allowing payment for either endpoint
and trivial paths. Let $R,W,Q$ partition the vertices,
with
\[
                S\subseteq R\cup W,\qquad T\subseteq Q\cup W,
                    \qquad E(R,Q)=\emptyset .
\]
Given a feasible purchase $X$ and coloring $c$, put
\[
        J=\{v\in W\setminus X:c(v)\ne d\},\qquad
        X'=(X\setminus Q)\cup J .
\]
Then $|X'|\le |X|$. We may give all of $Q$ color $d$
and keep every other surviving color.

Moreover, once the resulting states on $W$ are retained,
the prescriptions of $d$ on $T\cap Q$ can be omitted
in subsequent choices, provided $d$ stays permitted
throughout $Q$. These prescriptions can be recovered
by recoloring the surviving part of $Q$.
\end{lemma}
\begin{proof}
There are $|W|$ vertex-disjoint paths from $S$ to $T$.
Each meets $W$ exactly once and each site of $W$ is used.
For $v\in J$ the part of its path strictly after $v$
is nonempty and lies in $Q$. Otherwise $v$ is a target,
or the path would have to cross the separator a second
time. This suffix contains a member of $X$. If not,
$v$ already had a surviving path to a target and its
color was $d$. The suffixes are disjoint, so
\[
                 |X'|-|X|=|J|-|X\cap Q|\le0 .
\]
Every survivor on $W$ now has color $d$, and $Q$
has no edge to $R$. The proposed coloring is therefore
feasible. The same two facts justify the final
recoloring claim.
\end{proof}
The same proof permits protected sites. Use capacity
$|V|+1$ at each such site and suppose a separator
avoiding them exists. In the integral path packing
the paths may share protected sites, but all old
payments and all sites of $W$ have unit capacity.
The injection of payments is unchanged.

The condition on allowed sets includes any colors
transmitted across a fixed exterior. Additional
purchase requirements must be dealt with before
using this lemma. In particular, if an old hit is to
remain paid, it cannot simply be restored inside $Q$.
\clearpage
\unit{terminaldegree}{Kernels for Vertex Multiway Cut under local restrictions}
\section{Local rank and the promise on a solution}
A list containing one minimum at each fixed rate can leave a
large graph of noncandidates. To obtain one polynomial kernel for Vertex
Multiway Cut, the following arguments control a rank in terms of how
the solution meets a boundary. We distinguish conditions on the graph from conditions on a minimum.

In every row, terminals are protected and the number $k$ of
nonterminal deletions is the budget. A \emph{witness} consists
of a cut and a label on each surviving component. Terminals
have distinct prescribed labels. A component without a terminal
can use any allowed label. The \emph{contact colors} at a
deleted vertex are the distinct labels of its surviving
neighbors. In the \emph{contact graph} two labels are adjacent
when they occur together at some deleted vertex. A coloring of
this graph is an additional coloring of the labels themselves.

\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}Z{.285\linewidth}Z{.32\linewidth}Z{.31\linewidth}@{}}
\toprule
Condition & Output size in vertices & Guarantee\\
\midrule
Maximum terminal degree $d$ &
 $(k+2)^{16}2^{O(\log^2(d+2))}$ &
 Deterministic, with lifting\\
Fixed terminal degree bound $d\ge1$ &
 $O_d((k+1)^{3d}\log^{d-1}(k+2))$ &
 Randomized, with lifting and one-sided error\\
Some affordable optimum admits at most two contact colors at
every purchase & $O((k+1)^6)$ & Deterministic under this promise\\
Claw-free after removing $a$ nonterminals from the nonterminal graph &
$O((k+1)^6(a+1)^5)$ & Deterministic, with no supplied deletion set\\
Some minimum has a $c$-colorable contact graph &
$O_c((k+1)^{2c+1})$ & Deterministic for fixed $c$ under this promise\\
\bottomrule
\end{tabular}
\end{center}
Theorem~\ref{tdet:th:protected} gives the first row. For fixed $d$
both degree bounds are polynomial in $k+1$. The randomized route
starts with Theorem~\ref{td:degree} and uses a single exterior
product in Theorem~\ref{td:combined}. The deterministic route in
Section~\ref{tdet:start} instead bounds the saving from merging
terminal parts. Both routes also apply under a bound on the
local isolating prices.

Theorem~\ref{td:binary} treats two contact colors.
When no deletable vertex has three pairwise nonadjacent neighbors,
three different component labels at a purchase are impossible.
If only the nonterminal graph is claw-free, use the boundary
reduction in Step~5 of \mref{M14}. A star with three protected
terminal leaves illustrates the distinction between the conditions.
Every terminal has degree one, yet the unique minimum buys the
center and sees all three colors. Theorem~\ref{palette:main}
uses a separate rank test for each auxiliary color in the last row.
No hidden coloring is supplied.

Even where this degree or contact information is unavailable
globally, some useful Turing reductions count exceptional sites
in individual blocks. Section~\ref{chap:multicut} spells out the
host and query guarantees.
\clearpage
\section{A kernel when each terminal has bounded degree}\label{module:M12}

\begin{prooftext}{M12}

\bstep{M12}{1}{Scope}

\begin{theorem}[Bounded terminal degree]\label{td:degree}
Fix a positive integer $d$. Undirected Vertex Multiway Cut
with protected terminals of degree at most $d$ and unrestricted
nonterminal degrees has a randomized polynomial kernel with
\[
                   O_d((k+1)^{(d^2+7d+2)/2})
\]
vertices. The output still has terminal degree at most $d$.
Every solution lifts, and an affordable instance remains
affordable with probability at least $2/3$.
\end{theorem}

This addresses the bounded-degree question under Problem~2
in Jansen~\cite{surveykernels}. The exponent depends on $d$.
We prove a simultaneous statement in the model of
Theorem~\ref{mv:lists}. Here $T$ is a set of $p$ named
vertices and \emph{all} vertices are deletable. A query
prescribes a set $T_0\subseteq T$ to remove and partitions
$T\setminus T_0$ into classes of size at most $d$. Measure
only the additional price after removing $T_0$. This differs
from the convention of Section~\ref{module:M07} by the fixed
summand $|T_0|$ in a given query.

In randomized polynomial time we can select a set of
$O_d((p+1)^{(d^2+7d+2)/2})$ original vertices containing $T$
and, with probability at least $2/3$, an optimum for every
query simultaneously. The reduced graph preserves the minimum
values on this event. The reverse lift on the original vertices
works for every random outcome.

For \(d=2\) and \(d=3\) the basic proof gives exponents 10 and 16. The
combined proof gives \(O((k+1)^6\log(k+2))\) and \(O((k+1)^9\log^2(k+2))\),
respectively. No distance to a line graph is used. For example, attach an
ordinary leaf at each internal vertex of a long path between two protected
terminals. The optimum is one and the terminals have degree one. Disjoint
induced claws with centers every third position force the nonterminal
deletion distance to line graphs to grow with the path length.

The proof combines the centrality principle of Kratsch and
Wahlstr\"om~\cite{kw}, as used in~\cite[Section~7]{mc:9}, the degree
reduction of that paper, and ordinary linear representative families. The new
step is to test nested \textbf{sets of positions}. A rank bound on an
interval containing an essential purchase improves the threshold for all
intervals inside it.

\bstep{M12}{2}{Rank after an optimum has been fixed}

At a given iteration use a public gammoid on the graph with both arc
directions on every edge. Its sources are \(T\), and its ground elements are
all the vertices. A set is independent if it can be linked from distinct
sources by pairwise vertex-disjoint directed paths. Length-zero paths are
allowed. Let \(M\) be any correct linear representation over a field
\(\mathbb F\), with \(p\) rows and column \(m_v\) at vertex \(v\).

Fix a query for the proof. Let $X$ be a minimum after its
predeletions and call a non-name $x$ \emph{essential} when
every minimum for this query contains it. Write
\[
     F=T_0\cup X,\qquad
     Q=\mathbb F^p/\langle m_f:f\in F\rangle ,
\]
and let $\bar m_v$ denote the image of $m_v$ in $Q$. For
$I\subseteq V(G)$ and a component $C$ of $G-F$ define
\[
 \begin{aligned}
 W(I)&=\langle\bar m_u:u\in N[I]\rangle,&
     r(I)&=\dim W(I),\\
 U_C&=T\cap C,& H_C&=\langle\bar m_t:t\in U_C\rangle .
 \end{aligned}
\]
Here $N[I]$ is the union of closed neighborhoods. We abbreviate
$W(\{x\})$ to $W(x)$. The algorithm uses the public columns
and the neighborhoods. The quotient and all the spaces
displayed above depend on the witness.

\begin{lemma}[The span of an essential vertex]\label{td:essential}
With this notation the following hold.
\begin{enumerate}
\item $F$ is independent and $|F|\le p$.
\item For $I\subseteq C$, $W(I)\subseteq H_C$ and
$\dim H_C\le d$.
\item For every essential $x$ and every component $C$,
$W(x)\nsubseteq H_C$. In particular $r(\{x\})\ge2$.
\end{enumerate}
\end{lemma}
\begin{proof}

In \(G-T_0\) a separator from the names to \(X\) is a feasible multiway cut.
Every forbidden path meets \(X\), so a path from one end to its first hit
meets the separator. Hence the minimum separator size is \(|X|\). Link \(X\)
by Menger's theorem and reserve the predeleted names by trivial paths. This
proves independence in part~1. Buying all remaining names gives the size
bound.

For part~2, \(F\cup U_C\) separates \(T\) from \(F\cup U_C\cup C\). Thus the
rank of the bigger set is at most the \textbf{size} of \(F\cup U_C\).
Independence of the smaller set follows from the next argument. Consequently
every column in \(C\) belongs to the span of \(F\cup U_C\). Outside neighbors
of \(C\) lie in \(F\).

To prove the required independence and part~3, work in \(G-(T_0\cup U_C)\)
with the remaining names as sources. Any separator from them to \(X\) is a
feasible cut of the original query. On a forbidden path take the end outside
\(C\), using the other end if necessary. Its segment to the first hit of
\(X\) avoids \(U_C\). Therefore \(X\) is linkable from the remaining names,
proving independence of \(F\cup U_C\) on restoring the trivial paths.

There is also a linkage from these same sources to \(X\) and one additional
member of \(N(x)\) outside \(F\cup U_C\). Indeed a separator of size at most
\(|X|\) from the remaining sources to \(X\cup (N(x)\setminus (T_0\cup U_C))\)
would, after dropping \(x\) from the separator if present, still give a
feasible cut of the query avoiding \(x\). For a first hit at \(x\), the
predecessor belongs to the target and the path to that predecessor avoids
\(x\). At all other first hits the prefix avoids \(x\). This contradicts
essentiality. Augment the independent set \(X\) within the larger target set
and restore the trivial paths. Thus a neighbor column is outside the span of
\(F\cup U_C\), giving 3.

Finally a nonzero generator of \(W(x)\) is the image of a neighbor in some
component \(C'\), and belongs to \(H_{C'}\) by 2. If \(r(\{x\})=1\) that
generator would put all of \(W(x)\) in \(H_{C'}\), contradicting 3. A minimum
cannot contain an internal essential vertex with no surviving components.
\end{proof}

\step{An early reduction} Before taking the quotient, \(N[x]\) must have rank
at least three. Indeed \(m_x\) is nonzero by independence of \(F\), is in
this neighborhood span and vanishes in the quotient, which still has at least
two neighborhood directions. A vertex flow from \(T\) to \(N[x]\) tests this
necessary condition without a matrix or query. One can bypass an internal
site failing it and recompute.

\bstep{M12}{3}{A small number of mixed intervals}

Use the degree reduction of~\cite[Lemma~4.1]{mc:9} to give the
\textbf{deletable graph} maximum degree at most \(2p\), with all query values
preserved. Drop components without names. Apply this preprocessing again
after each bypass. It addresses high degree among the deletable sites. It is
independent of the bound \(d\) on a class of names, which comes from the
degree of an original protected terminal.

Give the current \(n\) vertices the preorder of a rooted spanning forest,
concatenating the trees. Use a binary tree of intervals by splitting at
midpoints down to singleton leaves, of height at most \(\lceil\log_2
n\rceil\). For the fixed proof witness, call an interval pure if all its
vertices belong to a single component of \(G-F\). Every other interval is
mixed. At each depth there are \(O((p+1)^2)\) mixed intervals.

To check this bound, delete \(F\) from the forest. In its full traversal,
there are at most \(2\sum_{v\in F}\deg(v)\le4p^2\) traversals of edges with
an endpoint in \(F\). Consecutive entries between these events stay within
one component whenever they avoid \(F\). There are at most $p$ trees, since
each contains a name. Passing to the first occurrences cannot increase the
number of changes if a position in \(F\) gets a distinct symbol for each such
vertex. At most \(|F|\) disjoint intervals contain a member of \(F\), and
every other mixed interval accounts for a change strictly inside the
interval. Therefore

\[
L=(4p^2+2p+2)(1+\lceil\log_2(n+1)\rceil)
\]

bounds the number of mixed intervals in the whole tree. This is a public bound. The intervals deemed mixed depend on the hidden optimum.

\bstep{M12}{4}{Selecting the intervals of high rank}

\begin{lemma}[Selecting large projected spans]\label{td:select}
Given a public list $\mathcal I$ of tree nodes and a fixed
$s\ge2$, we can select at most $L\binom ps$ nodes in polynomial
time. For every quotient as above with
\[
              |\{I\in\mathcal I:r(I)\ge s\}|\le L ,
\]
the selection contains every node of rank at least $s$.
\end{lemma}
\begin{proof}

For each \(I\) consider all \(s\)-subsets of \(N[I]\) and form the exterior
products of their columns in \(M\). Compute a column basis of the union, mark
each supplying node, and discard the entire lists of the newly marked nodes.
Repeat up to \(L\) times, stopping at an empty basis. The work is polynomial
for fixed \(s\). In fact it suffices to take \(s\)-subsets of a column basis
for each \(N[I]\).

To verify the guarantee, project onto \(\bigwedge^s Q\) in the proof. The
block of a node has a nonzero projected column if and only if \(r(I)\ge s\).
As long as such a node remains, every column basis takes a nonzero projected
column from some such node. Thus all of them have been selected after \(L\)
rounds. No query or quotient is used by the algorithm.
Each basis has size at most $\dim\bigwedge^s\mathbb F^p=\binom ps$,
giving the asserted count.
\end{proof}

\bstep{M12}{5}{Descending to essential purchases}

Start with the root as the single offered interval. For \(s=d+1,d,\ldots,2\) perform the following on each offered interval \(B\).

\bpoint{$\circ$}{Apply Step~4 at threshold \(s\) to \textbf{all} tree nodes contained in \(B\), including \(B\).}

\bpoint{$\circ$}{Mark vertices of selected singleton nodes. Offer \(B\)
itself and both children of every selected nonsingleton node for the next
threshold. Unused last offers can be discarded.}

For an essential $x$ the initial offer contains it. At the start
of every later stage $s$ the invariant is
\[
   x\text{ is marked}\quad\text{or}\quad
       \exists B\text{ offered with }x\in B\text{ and }r(B)\le s .
\]
The root need not have rank at most $d+1$, which is why the
first stage has a separate justification.

At the first stage, any node of rank at least \(d+1\) must be mixed by
Lemma~\ref{td:essential}(2). At each later stage take the offered \(B\) of
the invariant. If \(I\subseteq B\) has \(r(I)\ge s\), then

\[
W(x)\subseteq W(B)=W(I).
\]

Indeed \(W(I)\subseteq W(B)\) and \(\dim W(B)\le s\). Such an \(I\) cannot be
pure, by Lemma~\ref{td:essential}(2)--(3). Therefore the guarantee of Step~4
applies on the required branch at \textbf{every} stage. Other branches can be
processed without any assumption on the numbers of high-rank intervals in
them.

If \(r(B)<s\), the unchanged offer \(B\) satisfies the next invariant.
Otherwise go down the tree toward \(x\) to the last node on its path of rank
at least \(s\). This node is selected. If it is a singleton we have marked
\(x\). If it has children, the one containing \(x\) has rank at most \(s-1\)
and is offered. At \(s=2\) the singleton of \(x\) has rank at least two, so
the process has to mark it.

In one iteration the number of marked vertices and all intermediate offers is at most

\[
O_d\left(\prod_{s=2}^{d+1}\big(1+2L\binom{p}{s}\big)\right)
=O_d\left((p+1)^{(d^2+7d)/2}\log^d(n+2)\right).
\]

Every internal site essential for at least one query is marked using the same
public lists. The proof can choose a different optimum and a different
sequence of offers for each essential site.

\bstep{M12}{6}{Output, lifting and implementation}

While some internal vertex is unmarked, bypass one such vertex by turning its
neighborhood into a clique and deleting it. Recompute on the new graph. For
every query some minimum leaves the bypassed site alive, and connectivity
with that site held is exactly represented by the clique. On the other hand
every reduced solution lifts through the bypass on the same IDs. For the
degree reduction, additions of edges only strengthen connectivity. At the
edge-removal step of \cite[Lemma~4.3]{mc:9}, the separator defining the
redundant neighbors lies in the neighborhood of the center. If a removed edge
has surviving endpoints now in different components, the component away from
the center avoids this separator and contains no surviving name. Restoring
the edges cannot create a conflict between surviving names. Reverse the steps
in order. These operations preserve values on the stated queries, and the
final answers lift to original IDs. If only an ID set is wanted one may take
its torso in the original graph.

At termination, \(n\le p+O_d((p+1)^{(d^2+7d)/2}\log^d(n+2))\). For fixed
\(d\), this first gives \(n=(p+1)^{O_d(1)}\) using \(\log^d(n+2)=O_d(\sqrt
n)\). Substitution gives the displayed bound in Step~1 since
\(\log^d(p+2)=O_d(p+1)\). The case \(p=0\) is empty.

Use the randomized gammoid representation in \cite[Section~3.1]{cover}, with
all current ground elements represented correctly at once. Only one such
representation is needed per iteration. Use fresh randomness and error at
most \(1/(3(n_0+1))\) per iteration for initial order \(n_0\). A conditional
union bound suffices. An unsuccessful random choice can cause an unsafe
bypass but never spoil lifting from a reduced graph. A failure to construct
the field or representation within the trial cap can be handled by retaining
just the names and bypassing all other vertices in that round. There are at
most \(n_0+1\) iterations. Polynomial work and the stated size bound apply
even on unsuccessful random branches. The exterior powers in Step~4 use
multiple elements of the \textbf{same} gammoid. A deterministic
representative-family algorithm for one element per summand alone is
insufficient for this implementation.

For the protected problem use the terminal-path LP of
Cygan et al.~\cite[Lemmas~2.2--2.3]{mc:10}. Reject adjacent
terminals and a fractional optimum above $k$. For any optimal LP
solution, take the vertices reachable at cost zero from each
terminal as its zero area. Some integral minimum avoids all
these areas simultaneously. The associated optimal half-integral
assignment places value one at every site adjacent to at least
two areas and $1/2$ at a site adjacent to just one area.

Prepay every site touching at least two areas. A minimum avoiding
the areas must pay for these sites, since each would connect two
terminals through zero areas. Drop components with at most one
terminal. Each remaining terminal still has a neighbor of its
area on a path to another terminal. This neighbor has value
$1/2$ and is private to that area. There are consequently at
most $2k$ terminals. We have not contracted the areas, so the
degree bound still holds. Deleting the protected terminals temporarily leaves
at most \(2dk\) distinct named neighbors, with classes of size at most \(d\).
Restore protected terminals at the retained neighbors. Lifting preserves the
residual price and prepayments are added back. This proves
Theorem~\ref{td:degree}.

\bstep{M12}{7}{Terminal degrees can be replaced by smaller isolating prices}

We can replace the degree bound by a condition testable
with vertex cuts. Remove the protected terminals temporarily. For each
connected component \(C\) of the remaining graph, put back a
\textbf{separate} copy of each terminal with a neighbor in \(C\), adjacent to
just its old neighbors there. Let \(\lambda_{i,C}\) be the minimum number of
deletable vertices isolating copy \(i\) from the other copies in this graph.
It suffices that \(\lambda_{i,C}\le d\) for every incidence. The original
degrees and even the original whole-graph isolating prices can be arbitrarily
large.

Indeed the optimum is the sum over the components. Every forbidden path
contains a segment joining two consecutive distinct terminals with no
internal terminal, hence a violation inside one component. The converse
follows by replacing copies by the original terminals. Reject adjacent
protected terminals before doing this.

For one copy \(i\) find a minimum isolating cut \(Z\) by vertex flow, and let
\(U\) be the component of \(i\) after deleting \(Z\). Contract all of \(U\)
into \(i\). It contains no other terminal. Its outside neighborhood is
exactly \(Z\), by minimality. This contraction preserves the multiway optimum
and \textbf{every} minimum isolating price, as follows.

Fix either a multiway solution \(X\) or an isolating solution for any one
terminal. Restore the sites of \(U\cap X\). Pay instead for each \(z\in
Z\setminus X\) that could not be reached from \(i\) within \((U\cup\{z\})-X\)
before restoration. There are at most \(|U\cap X|\) such sites. A maximum
packing of paths from \(i\) to the other terminals, disjoint at deletable
sites, hits the minimum cut in distinct single vertices covering \(Z\).
Truncate the paths at these hits. Each newly paid \(z\) uses at least one
distinct old payment inside \(U\) on its truncated path.

After the exchange, every surviving boundary vertex was already connected to
\(i\) in the old solution. All new paths through \(U\) therefore give
connections that were possible before, by replacing each traversal with the
old walks through \(i\). No forbidden pair becomes connected. This proves the
forward direction for all the stated optima. Conversely, an answer after
contracting \(U\) lifts by keeping it all. The result holds also for
\(Z=\varnothing\).

Process the copies successively. Earlier isolating prices are preserved, and
later contractions cannot increase an earlier terminal's degree because no
other terminal has a neighbor in the contracted area. Now all degrees are at
most \(d\). Apply Step~6 to the disjoint union, with the single original
budget. A solution lifts on original nonterminal IDs. This does not use
contraction of an ordinary edge whose endpoints might themselves be paid.

\bstep{M12}{8}{Extensions and limitation}

\bpoint{$\circ$}{Suppose some minimum of an arbitrary query has at most \(d\)
surviving names in \textbf{each component}, even if a class has many names.
In the proof predelete the purchased names too, and refine each class
according to the surviving components. This stronger partition query, with
those payments already made, has the same residual optimum. A cheaper answer
would lift by adding the prepayments. Thus the simultaneous set also contains
an optimum for the original query. This reasoning uses only the original
witness and avoids any need for this property to persist through bypasses.}

\bpoint{$\circ$}{If there are also \(b\) exceptional classes of arbitrary
size, for fixed \(b\), append to each interval block one ordinary linear
factor for each exceptional class. Use as its options all columns in
\(N[I]\). In the proof project each such factor modulo \(F\) and all
surviving names of its own exceptional class. The argument of Step~2 applies
to the union of components of one class, so an interval containing \(x\) has
a nonzero option in every such factor. Every pure interval of an exceptional
class vanishes in its corresponding factor. Apply Step~4 to the tensor
columns with these factors. Only intervals with a nonzero projected product
need to be sparse. Along the path of \(x\), the product is nonzero whenever
the rank meets the threshold. This costs a factor \(p^b\) per stage. For the
protected version contract only zero areas of exceptional terminals after
prepayment. The exceptional terminals then have at most $2k$ neighbors in
total, all of LP value $1/2$. The other terminals still have degree at most
$d$ and number at most $2k$. Thus the total number of named neighbors is at
most $2(d+1)k$.}

\bpoint{$\circ$}{The obstruction for large \(d\) is quantitative. One may
have to distinguish a succession of nested spans of decreasing dimension. The
proof pays for all thresholds through \(d+1\), with a new selection inside
each offered interval. The next argument combines the thresholds without
assuming
that their number is bounded independently of $d$.}

\end{prooftext}
\section{A single exterior product for nested rank tests}\label{module:M13}

\begin{prooftext}{M13}

\begin{theorem}[One exterior product for all thresholds]
\label{td:combined}
For fixed $d\ge1$ the randomized kernel of
Theorem~\ref{td:degree} can be constructed with
$O_d((k+1)^{3d}\log^{d-1}(k+2))$ vertices. In the simultaneous
problem with $p$ names one can keep
$O_d((p+1)^{3d}\log^{d-1}(p+2))$ original vertices.
The error and lifting guarantees are unchanged.
\end{theorem}

The previous proof selected high-rank intervals inside every
offered interval at every threshold. We will instead choose
one nested sequence of intervals and witness all its ranks by
a \emph{single} sequence of independent directions. The order
of the intervals carries the information needed to rule out
spurious sequences.

\bstep{M13}{1}{Abstract marking problem}

Use the ordered binary tree of intervals, the public columns \(m_v\in\mathbb
F^p\) and the closed neighborhood of a block from
\insideproof{module:M12}{Steps~2 and~3}. For each tree node \(I\) let \(V_I\)
be the public span of the columns of \(N[I]\). Containment of intervals
implies containment of spans. Write \(W(I)=\pi(V_I)\) and \(r(I)=\dim W(I)\)
for a hidden linear projection \(\pi\). In the application the projection
takes the quotient by a minimum plus the free predeletions. Fix an essential
leaf \(x\). Three facts are sufficient.

\bpoint{1.}{\(r(\{x\})\ge2\).}

\bpoint{2.}{There are at most \(L\) mixed nodes in the tree and at most \(p\)
mixed leaves. Every other node is pure and has rank at most \(d\). In the
application a singleton is mixed only at a paid or predeleted vertex.}

\bpoint{3.}{For every pure node \(I\), \(W(\{x\})\nsubseteq W(I)\).}

Here \(L=O((p+1)^2\log(n+2))\), where \(n\) is the current order. The
algorithm knows \(L\), the tree and the public columns. The projection, mixed
nodes and target are hidden. They may differ for every leaf that must be
found.

\bstep{M13}{2}{Public columns for paths}

The cases $p=0,1$ have no essential non-name by
Lemma~\ref{td:essential}. Otherwise try each
$m=2,\ldots,\min(d+1,p)$. For each leaf \(v\), take every weakly nested sequence of ancestors

\[
I_2=\{v\}\subseteq I_3\subseteq\cdots\subseteq I_m.
\]

Equality is allowed. Try all choices of \(a_1,a_2\) among the columns of a
basis for \(V_{I_2}\) and \(a_j\) among a basis for \(V_{I_j}\) for \(3\le
j\le m\). For each \(2\le j<m\) use one of three directions \(\sigma_j\),
specifying whether \(I_j=I_{j+1}\), or \(I_j\) lies in its left child, or in
its right child. The direction is determined by the sequence.

Give each tree node its own field point $t_I$. Use a field
large enough for both this assignment and the representation
error bound of Step~6 of \mref{M12}. Put \(v_h(t)=(1,t,\ldots,t^{h-1})\), \(L_2=p\) and \(L_j=L\) for \(j\ge3\). Form the public column

\begin{equation}\label{td:column}
(a_1\wedge\cdots\wedge a_m)
\ \otimes\ \bigotimes_{j=2}^{m}v_{L_j}(t_{I_j})
\ \otimes\ \bigotimes_{j=2}^{m-1} e_{\sigma_j},
\end{equation}

where \(e_\sigma\) is a standard basis vector in a three-space. Take a column
basis for each \(m\), marking the supplying leaves. There is no recursion on
the supplies of earlier bases.

\bstep{M13}{3}{Separating the desired sequence}

Fix the hidden data of Step~1. Choose \(m=\min(d+1,r(\mathrm{root}))\). On
the path to \(x\) let \(J_j\) be the deepest node with \(r(J_j)\ge j\),
\(2\le j\le m\). These nodes are nested and \(J_2=\{x\}\). Each is mixed by
fact 3. Choose the directions from this path.

There is a column of this sequence whose first factor is nonzero under
\(\bigwedge^m\pi\). Indeed two independent images can be chosen in
\(W(J_2)\). After choosing \(j-1\) independent images they lie in \(W(J_j)\),
whose dimension is at least \(j\), so one more can be chosen from the public
basis images. Equivalently the nested sequence permits the induction
\[
 \dim\langle\pi(a_1),\ldots,\pi(a_j)\rangle=j,
         \qquad \pi(a_i)\in W(J_j)\quad(i\le j).
\]
Thus the first factor of~\eqref{td:column} certifies all the
thresholds at once.

Project the direction factors to their indicated coordinates. For each level \(j\) apply on its Vandermonde factor the linear form given by the coefficients of

\[
\prod_{\substack{I\in\mathcal M_j\\I\ne J_j}}
(t-t_I).
\]

Here \(\mathcal M_2\) consists of the mixed leaves, and \(\mathcal M_j\) for
\(j\ge3\) consists of all mixed nodes. The degree is at most \(L_j-1\), since
\(J_j\) itself belongs to that set. The form retains \(J_j\) and kills all
other eligible mixed nodes. Pure nodes may still pass the form.

Suppose a competing column survives all projections. Nonvanishing of its
exterior factor implies \(r(I_j)\ge j\) for all \(j\), since the first \(j\)
images are independent and contained in \(W(I_j)\). We show \(I_j=J_j\) by
descending induction.

\bpoint{$\circ$}{If \(m=d+1\), then \(I_m\) is mixed by its rank. If \(m\le
d\), its span after projection must equal the root span, which contains
\(W(\{x\})\), so it is mixed by fact 3. In either case the last Vandermonde
form forces \(I_m=J_m\).}

\bpoint{$\circ$}{Given \(I_{j+1}=J_{j+1}\), an equality direction forces
\(I_j=J_j\) immediately. Otherwise both \(I_j\) and \(J_j\) lie in the same
child \(B\) of \(J_{j+1}\) toward \(x\). By the deepest-node choice
\(r(B)<j+1\). Since \(r(I_j)\ge j\), we have \(W(I_j)=W(B)\supseteq
W(\{x\})\). Thus \(I_j\) is mixed and the form forces \(I_j=J_j\).}

In particular every surviving column belongs to $x$. The
direction projections, wedge projection and Vandermonde forms
together define one linear map. Some column has nonzero image,
so any spanning basis must contain such a column and mark $x$. This argument uses neither a public test of purity nor knowledge of the projection.

\bstep{M13}{4}{Size and consequences}

The number of supplying leaves is at most

\[
\sum_{m=2}^{\min(d+1,p)}
\binom pm p L^{m-2}3^{m-2}
=O_d((p+1)^{3d}\log^{d-1}(n+2)).
\]

For fixed \(d\) all tuples of ancestors and columns can be enumerated in
polynomial time. Bypass one unmarked internal vertex and repeat as in
\insideproof{module:M12}{Step~6}. At termination the bound on \(n\) first
gives a polynomial using \(\log^d(n+2)=O_d(\sqrt n)\), then gives the claimed
finer bound by substitution. The isolating-price reduction of Step~7 in
Section~\ref{module:M12} is unchanged. After each bypass recompute the public
columns and interval
tree in the current graph with the original terminal names.
The projection is used only for analysis. Lemma~\ref{td:essential} and the mixed-interval bound there
supply all three hypotheses. This proves
Theorem~\ref{td:combined}.

The improvement pays for each new independent direction only once. It still uses up to \(d+1\) directions. The three abstract hypotheses alone can require
$p^{\Omega(d)}$ leaves. We include the example since it explains
which extra information an improvement would have to exploit.

Take the $a^m$ words of length $m\ge2$ over $[a]$, $a\ge2$,
as the leaves of a balanced binary interval tree in lexicographic
order. Put $d=2m+1$, $p=ma(2m+1)$ and work in a subspace
$\mathbb Q^{m+1}\oplus\mathbb Q^{m+1}\oplus\langle z\rangle$
of $\mathbb Q^p$. Give leaf $s$ the span of
$u_s=(1,s_1,\ldots,s_m)$ in the first summand, its copy $v_s$
in the second, and $z$. At a node take the sum of its leaf spans.

Choose \emph{any} target $x$ and quotient by $\langle u_x\rangle$.
The target has image dimension two. Partition the other words
according to the first coordinate $j$ where they differ from
$x$ and their value $b$ there. Each part is one interval.
Call nodes lying in a part pure and all others mixed. A pure
node is contained in
\[
      D_{j,b}\oplus D_{j,b}\oplus\langle z\rangle,\qquad
      D_{j,b}=\{y:y_j=b y_0\}.
\]
Its rank is at most $2m+1$ and its image misses $v_x$, even
after quotienting in the first summand. Only the target leaf
is mixed. There are at most $m(a-1)+2$ mixed nodes per level
by counting boundaries between parts. The public tree and
spaces are the same for every target, so a universal selection
using only the three properties must keep all
$(p/(m(2m+1)))^m$ leaves. For example, taking
$a\ge m(2m+1)$ gives at least $p^{m/2}=p^{(d-1)/4}$ leaves.
This is an abstract linear example.
It gives no lower bound for vertex cuts themselves.

\bstep{M13}{5}{Large classes only need a test at the top}

Allow up to \(b\) exceptional classes of arbitrary size. The following bound is useful if the degrees vary widely. For fixed \(d,b\) we obtain

\[
O_{d,b}((p+1)^{3d+b}\log^{d-1}(p+2)).
\]

The same bound with $k$ in place of $p$ holds in
the protected setting of Steps~7--8 of \mref{M12}. The exceptions can be different in each component after removing the protected terminals.

Use an additional \(b\) tensor factors, with independent column choices from
\(V_{I_m}\) in every factor. In the proof, for each exceptional class
quotient one factor by \(F\) and all the surviving names of that class. For
unused factors quotient only by \(F\). The first-hit argument of
Lemma~\ref{td:essential} applies
to the union of the components of an exceptional class. A path
between different classes still has an endpoint outside that
union, and its prefix until the first purchase avoids the
surviving names of this class. Consequently the target \(J_m\) has a nonzero
option in each factor. A pure node of any exceptional class fails at the
corresponding factor. A pure node without surviving names has rank zero. This
suffices at the first step of the descending induction. At every lower step
the proof already excludes \textbf{all} pure nodes by containing
\(W(\{x\})\), regardless of their class size. The extra cost is only \(p^b\)
overall.

For the protected version split the graph as in Step~7 of
Section~\ref{module:M12} and process all isolating cuts. In each resulting
component use the bounded-class procedure with its own \(b\) exceptions. To
bound the total size, remove adjacent-terminal obstructions, compute the LP
and make the prepayments of Step~6 in that section. The untouched
nonexceptional terminals have degree at most \(d\). For the exceptional
terminals contract their zero areas so their total number of remaining
neighbors is at most \(2k\). There are at most \(2k\) remaining terminals
altogether, hence \(O_d(k+1)\) names in total. If a component splits further,
keep the instance for that component together, with its original exception
count. The sum of the displayed size bounds is bounded by the same expression
on the sum of the name counts. If a single simultaneous query on the disjoint
union is needed, construct the spaces separately and concatenate, since no
path crosses the components.

\bstep{M13}{6}{Uniform polynomial preprocessing}

There is a uniform randomized algorithm with polynomial running time even
when the bounds \(d,b\) are provided as part of the input. Its size bound is
\((p+1)^{O(d+b)}\), which is polynomial in \(p\) for bounded \(d+b\). In
particular it improves the growth rate of the known quasipolynomial bound
when \(d+b=o(\log(p+2))\). The deterministic quasipolynomial reduction can be
run first if it gives a smaller bound.

Handle \(p\le1\) directly. Cap \(b\) at \(p\), and put \(s=\min(d+1,p)\). At order \(n\) compute the public upper bound

\[
D=p^{b+1}\sum_{j=2}^{s}\binom pj(3L)^{j-2}.
\]

If \(n\le p+D\), stop before constructing the products. Otherwise the number
of rows in every basis calculation is below \(n\). For each leaf and length
\(j\) there are at most \((1+\lceil\log_2 n\rceil)^{j-2}\) sequences and at
most \(p^{j+b}\) choices of columns on the different factors. Their product
is at most \(pD\), since \(3L\ge p(1+\lceil\log_2 n\rceil)\) and \(\binom
pj\ge1\). Compute wedges by their minors. Even forming all coordinates
explicitly therefore costs polynomial time with an absolute exponent.
Computing \(D\) takes polynomial bit complexity since \(s,b\le p\). This
early stopping test is needed for uniform polynomial
time. Directly enumerating all columns before the test could
have input exponent depending on $d+b$. At a stop we have

\[
\log(n+2)\le O((s+b)\log(p+2)) + O(s)\log\log(n+2).
\]

This gives \(\log(n+2)=O((s+b)\log(p+2))\). For example divide by \(s+b\), use \(s+b\le2p\) and absorb the logarithm of the remaining ratio.

In the protected problem, reject any local isolating price greater than the
budget. The threshold \(d\) can then be taken at most \(\max(1,k)\) and the
number of active names after normalization is \(O((k+1)^2)\). One can try
different thresholds, counting for each the number of larger local prices,
and keep the smallest certified size bound. Choose success probabilities to
cover all calls, including different components and bypasses. This gives the
analogous \((k+1)^{O(d+b)}\) guarantee in absolute polynomial time. If
\(d+b\) grows, no uniform polynomial size in the budget follows.

\end{prooftext}
\section{Two colors at each bought vertex}\label{module:M14}

\begin{prooftext}{M14}

\bstep{M14}{1}{The guarantee}

A witness has \emph{binary contacts} if at each deleted
vertex the surviving neighbors show at most two distinct
labels. Count directly adjacent terminals as well. The pairs
of labels can differ arbitrarily from one purchase to the
next. Neither the degrees nor the total number of labels
are bounded.

\begin{theorem}[Two contact colors per deletion]\label{td:binary}
There is a deterministic polynomial-time procedure producing
an ordinary Vertex Multiway Cut instance with $O((k+1)^6)$
vertices and budget at most $k$, with the following guarantees.
\begin{enumerate}
\item Every solution lifts to an original solution within budget.
\item If some affordable minimum has binary contacts, the
output has a minimum with binary contacts whose cost plus
the prepayments equals the original optimum.
\end{enumerate}
\end{theorem}

The promise concerns a minimum on positive inputs. The
algorithm receives no witness. Step~5 gives a way to set
aside some vertices with more contact colors. Step~6 shows
why the implication~\eqref{td:zero} used in the proof can fail
without the promise.

We follow the rank and rounding method of Sheng and
Xiao~\cite[Sections~4--7]{em:kernel}. Our objective has
one summand per deletable vertex and weighted summands at the
terminals. First we prove that a vertex in every qualifying
minimum has zero lower space in every minimizing extension.
An identity relates the cost of that extension to matrix rank.
This lets us select all compulsory vertices without knowing
any of the extensions.

\bsub{Normalization}

Handle adjacent terminals, zero budget, and components with at most one
terminal directly. For each remaining terminal \(i\), compute the minimum
number \(\lambda_i\) of nonterminals separating it from the other terminals
by vertex splitting and max flow. Each is positive. In a witness with binary
contacts, those members of the cut adjacent to the component of \(i\)
suffice. Each member is counted at most twice. Hence \(\sum_i\lambda_i\le
2k\) on every promised yes-instance. Above this bound return a constant
no-instance for the promise problem. On unrestricted inputs this test cannot
certify a no-answer.

Give terminal \(i\) weight \(w_i=\lambda_i+1\), and put \(D=\sum_i
w_i\le4k\). Allow terminal purchases in the analysis at these weights. If a
solution buys terminals, restore each and also pay for its minimum isolating
separator. This is feasible. A forbidden path involving a restored endpoint
meets its isolating separator, and a path between two other terminals that
traverses a restored terminal contains a forbidden subpath from it. The
replacement strictly improves the price. Thus every weighted minimum leaves
the terminals intact. The actual output always has ordinary protected
terminals. No LP persistence claim for the binary-contact condition is
needed.

\bstep{M14}{2}{A subspace interval at each vertex}

Choose distinct rationals $t_i$ for the labels and put
$L_i=\langle (1,t_i,t_i^2,t_i^3,t_i^4)\rangle$.
Any five or fewer generators are independent. A component
without a terminal can use a terminal label, since merging
an additional label into an existing one cannot increase
the number of contacts. Trivial instances have already
been handled. Write $V$ for the nonterminals and put
$w_v=1$ for $v\in V$.

A prescription $P$ gives a lower subspace $P_v\subseteq
\mathbb Q^5$ at each nonterminal. At each terminal $i$ put
$P_i=L_i$ and require $A_i=L_i$. For any extension
$P_v\subseteq A_v\subseteq\mathbb Q^5$ at the nonterminals,
define
\begin{equation}\label{td:energy}
 \begin{aligned}
    B_v&=\sum_{u\in N[v]} A_u,\qquad
    \delta_v=\dim B_v-\dim A_v,\\
    \Phi(P)&=\min_A\sum_{v\in V\cup T}w_v\delta_v .
 \end{aligned}
\end{equation}
The interval $[A_v,B_v]$ consists of all subspaces between
these two spaces under inclusion. Using closed neighborhoods
also at terminals ensures that the intervals at adjacent
$u,v$ both contain $A_u+A_v$.

Fix an optimum with deletion set \(X\) and component coloring \(f\).
Prescribe \(P_v=L_{f(v)}\) on survivors and \(P_v=0\) on \(X\). Every member
of \(X\) has neighbors in at least two components with distinct terminals,
since otherwise it could be restored. In particular \(B_v\) always contains
two independent label lines for \(v\in X\), even if \(A_v=0\). At \(A=P\) the
energy is zero on survivors and \(\min(5,r_v)\) on a deleted site with
\(r_v\) different surviving neighbor colors. In the binary case this is
exactly \(2|X|\) in total.

\bsub{Rounding all nonzero spaces}

We describe one random map $\chi$ on all nonzero spaces.
Randomness here is solely a proof device. Use a common random permutation of
the labels, a common uniform threshold \(\theta\in\{0,1/4,1/2,3/4\}\) and an
arbitrary fixed fallback label. For a space containing label lines use the
distribution in~\cite[Lemma~4.1]{em:kernel}. Writing $a$ for the number of
label lines in a space $U$,
the activation probabilities are
\[
 \begin{array}{c|ccccc}
   \dim U &1&2&3&4&5\\ \hline
   p(U)&1&(a+2)/4&a/4&1/2&0
 \end{array}
\]
for $a\ge1$. When $\theta<p(U)$, take the first label in the permutation
whose line lies in $U$. Otherwise use the fallback. For two such nested spaces differing by one dimension the probability of disagreement is at most \(1/2\).

For a nonzero space containing \textbf{no} label line use the following additional rules.

\bpoint{1.}{A line inside a plane spanned by two label lines copies the color
of that plane. Such a plane is unique. Two different pairs span planes
meeting at most in their common listed line.}

\bpoint{2.}{A plane inside a space spanned by three label lines copies the
color of that triple space. This triple space is unique. In fact if the plane
is \(U\) inside a triple space \(V_0\), any three-space \(V\) containing
\(U\) and two label lines is \(V_0\). The span of that pair must meet \(U\)
in at least a line. A pair disjoint from the triple cannot do so by
independence of five generators. For a pair sharing just one label the
intersection would force that label line into \(U\). The pair must lie in the
triple, and together with \(U\) it spans \(V_0\).}

\bpoint{3.}{In every other case use the fallback.}

\textbf{Unit gaps.} For \(\delta_v=1\), \(A_v\ne0\). The only new cases are
when \(A_v\) contains no label line. Then \(v\in X\) and \(B_v\) contains at
least two label lines. For the dimension pair $(\dim A_v,\dim B_v)=(1,2)$,
rule~1 applies. In dimensions \(2,3\) rule 2 applies if the larger space
contains three labels. With exactly two labels, the smaller space must use
the fallback by the same uniqueness argument, while the larger space
activates with probability \(1/2\). In dimensions \(3,4\) the smaller space
uses the fallback and the larger activates with probability \(1/2\). In
dimensions \(4,5\) both use the fallback.

\textbf{Synchronization.} For any given \(A\ne0\) there is a positive
probability event, for a suitable fixed fallback, on which \textbf{every}
space containing \(A\) has one common color. At \(\theta=3/4\), the only
active listed spaces are label lines and planes spanned by pairs of labels.
If \(A\) is a label line, put its label first and use it as fallback. A line
without a label lies in at most one active pair plane, and copies it if
present. A plane can only have itself as an active superspace. In either case
choose the fallback and permutation to agree with that pair if it exists.
Rule 2 is inactive at this threshold. Spaces of dimension at least three and
their superspaces all take the fallback.

\bsub{Rounding a witness and keeping the hypothesis}

Buy \(v\), including a terminal at its stated weight, if \(A_v=0\) or if the
nonzero spaces in its interval do not all receive the same color. Otherwise
keep it at the common color. Kept ends of an edge agree by the common space
\(A_v+A_w\). A kept terminal receives its own label since its interval
contains its line. The payment probability is at most $\delta_v/2$.
At zero gap the interval is one nonzero space. At unit gap
it has only its two endpoints, which disagree with probability
at most $1/2$. The bound is automatic at larger gaps. If $Y$
is the rounded purchase, then for every extension $A$
\[
   \mathrm{OPT}\le\mathbb E\, w(Y)
        =\sum_v w_v\Pr[v\in Y]
        \le\tfrac12\sum_v w_v\delta_v .
\]
Minimizing over $A$ gives $2\,\mathrm{OPT}\le\Phi(P)$.

For binary contacts the extension $A=P$ gives the reverse
inequality, so equality holds throughout at a minimizer. On any minimizing
extension and for \textbf{each fixed fallback}, every outcome has optimum
price and each individual probability bound is tight. No terminal is bought,
so its gap is zero. Consequently \(\delta_v\le2\) everywhere. If
\(\delta_v=2\), synchronization precludes \(A_v\ne0\). Therefore \(A_v=0\)
and \(B_v\) is exactly the span of two old neighbor labels.

Every resulting optimum still has binary contacts. For a purchased vertex of
gap one, each kept neighbor's color is the color of an endpoint of its
two-element interval, by the shared space. A direct terminal gives its label
at the contained line. At gap two, every kept neighbor uses a nonzero
subspace of the two-label plane. All such spaces receive one of those same
two labels by rule 1 and the activation table. These arguments also cover
direct terminal neighbors. No gap-zero vertex is bought.

Call a site compulsory if it appears in every minimum with binary contacts. We have proved

\begin{equation}\label{td:zero}
v\text{ compulsory}\quad\Longrightarrow\quad
A_v=0\text{ in every minimizer for }P.
\end{equation}

Indeed synchronization at a nonzero \(A_v\) would give another optimum with
binary contacts keeping \(v\). This last quantifier is needed when the
reduction is iterated.

\bstep{M14}{3}{A vertex rank identity}

We specify the directed graph used in the rank calculation
of~\cite[Section~6]{em:kernel}. It has a gate $g_v$ per
nonterminal and $w_i$ roots per terminal $i$. For each
nonterminal $v$ add a set $T_v$ of new vertices, called twins,
of size
\[
        m_v=|N[v]\cap V|+\sum_{i\in N(v)\cap T}w_i .
\]
The following table gives all arcs, by endpoint type, and the
space $C_b$ prescribed at each node $b$. A sum over no neighbors
denotes the zero space.
\[
 \begin{array}{lll}
   b & \text{out-neighbors} & C_b\\ \hline
   b\in T_v & \{g_v\} & P_v\\
   g_v & \bigcup_{u\in N[v]\cap V}T_u
                              & \sum_{i\in N(v)\cap T}L_i\\
   \text{root of }i & \bigcup_{u\in N(i)}T_u & L_i .
 \end{array}
\]
Only $C_b$ depends on the witness. The graph is public.

Use one distinct noncommuting indeterminate over $\mathbb Q$
per arc and per diagonal entry. Let $Z$ be the diagonal matrix
of diagonal indeterminates, let $X_{\rm arc}$ be the adjacency
matrix of the arc indeterminates and put $H=(Z-X_{\rm arc})^{-1}$
over the free skew field. Write $a_b$ for column $b$ restricted
to the $D$ root rows. From each basis vector $n$ of $C_b$
take the column $n\otimes a_b$ of a matrix $M(P)$ with $5D$ rows.

\begin{lemma}[The cost of a prescription]\label{td:rank-lemma}
For the public graph above and prescriptions of~\eqref{td:energy},
\begin{equation}\label{td:rank}
                \operatorname{rank}M(P)=D+\Phi(P).
\end{equation}
\end{lemma}
\begin{proof}

Use \cite[Lemma~6.1]{em:kernel} on this digraph. Its proof uses only the
independent variables, the root rows and the prescriptions. More explicitly,
a left-null vector gives one vector per node in \(C_b^\perp\) after
multiplying the five extended root rows by \(H\). The nonroot equations
equate the diagonal multiple to the sum of the incoming arc multiples. In the
shrunk-subspace formula each coefficient map reads just one node and writes
just one equation block. One can therefore take the direct sum of the node
projections. This expresses the left nullity as the maximum, for
\(S_b\subseteq C_b^\perp\), of

\[
\sum_{r\text{ root}}\dim S_r
-\sum_{b\text{ nonroot}}\left(\dim(S_b+\sum_{a\to b}S_a)-\dim S_b\right).
\]

For fixed twin spaces put \(Q_v\) equal to their sum at \(v\), and \(Y_v\)
equal to the sum of all gate and root spaces entering those twins. Replace
all twins at \(v\) by \(Q_v\) and intersect each gate or root space with
\textbf{every} \(Q_v\) at which it points. The old cost at each twin of \(v\)
is at least

\[
\epsilon_v=\dim Y_v-\dim(Y_v\cap Q_v).
\]

The new cost is zero. Each incoming space loses at most \(\epsilon_v\) at the
intersection with \(Q_v\), since it was a subspace of \(Y_v\). For a gate,
its incoming sum is unchanged and its cost increases by at most its total
dimension loss. Root rewards drop by at most their corresponding losses. In total there are $m_v$ incoming spaces, counting root
copies separately. The saving of at least $m_v\epsilon_v$ at the
twins therefore pays for every intersection imposed by $v$. All
prescriptions are respected.

For fixed \(Q_v\subseteq P_v^\perp\) choose the largest allowed gate and root
spaces after normalization. Write \(Q_i=L_i^\perp\) at the terminals. The
gate space is \(\bigcap_{u\in N[v]}Q_u\), because the terminal terms are
supplied by \(C_{g_v}\). Its incoming sum is \(Q_v\), so its cost is \(\dim
Q_v-\dim\bigcap_{u\in N[v]}Q_u\). Each root of \(i\) contributes the
dimension of \(\bigcap_{u\in N[i]}Q_u\). These choices attain the bound
simultaneously. Taking $A_v=Q_v^\perp$ gives
\[
 \begin{aligned}
  \dim Q_v-\dim\bigcap_{u\in N[v]}Q_u
       &=\dim B_v-\dim A_v=\delta_v,\\
  \dim\bigcap_{u\in N[i]}Q_u
       &= 5-\dim B_i=4-\delta_i .
 \end{aligned}
\]
Conversely each extension gives these choices of spaces.
The maximum left nullity is therefore $4D-\Phi(P)$.
Subtracting from $5D$ proves~\eqref{td:rank}.
\end{proof}

\bstep{M14}{4}{Select, bypass and repeat}

For \(v\in V\), let \(\mathcal A_v\) be the list of columns \(a_b\) of its
twins alone. Enlarging \(P_v\) by a rational direction \(n\) appends
precisely \(n\otimes a\) for \(a\in\mathcal A_v\), up to span. A surviving
\(v\) has a nonzero direction causing no rank change, its prescribed label.
Let $P^{v,n}$ denote this enlarged prescription. If $v$ is
compulsory, every nonzero rational $n$ gives
\[
  \operatorname{rank} M(P^{v,n})-\operatorname{rank}M(P)
      =\Phi(P^{v,n})-\Phi(P)>0 .
\]
Indeed equality would give a minimizing extension with
$n\in A_v$, contradicting~\eqref{td:zero}. This explains why
the next calculation tests every direction at a compulsory
site while a single vanishing direction suffices at a survivor.

Apply \cite[Sections~5.2--5.4 and~7]{em:kernel} with these lists. To spell
out the dependence, a row annihilating \(M(P)\) reshapes into a \(5\times D\)
matrix \(B\). The rational coefficient vectors obtained by expanding the five
entries of \(Ba\) in a rational basis of their span, over all such rows and
\(a\in\mathcal A_v\), span the whole five-space at a compulsory site.
Otherwise a nonzero rational normal would give an enlargement without rank
increase. At each survivor those vectors lie in a common proper hyperplane.

Use five independent copies of the free variables, commuting across copies,
to form a public block at \(v\) of all fivefold tensor columns of \(\mathcal
A_v\), with repetitions. For a compulsory site choose five independent
coefficient vectors and their corresponding rows. Alternating the five rows
over the five coordinates produces a separating row. Its expansion has the
chosen nonzero determinant on a column of the compulsory site. On all
survivor columns every coefficient determinant vanishes. In more detail, if $R_i$ are the five annihilating rows
in matrix form and $a_i$ are the five chosen twin columns,
the alternating test is
\[
     \sum_{\sigma\in S_5}\operatorname{sgn}(\sigma)
                  \prod_{i=1}^5(R_i a_i)_{\sigma(i)} .
\]
Factor $i$ belongs to copy $i$. Expanding in the separate
coefficient bases makes each tensor coefficient a determinant.
The tensor embedding and order of products are those
of~\cite[Lemma~5.3]{em:kernel}. The inverse-matrix linearization and deterministic rank test apply since the
auxiliary graph has polynomial order and five is fixed. The hidden
prescriptions are never supplied to this algorithm.

A column basis of the blocks of an available set of sites uses at most
\(D^5\) sites. If any available site is compulsory, the basis has to use a
site of the fixed optimum \(X\). Peel up to \(k\) successive bases, excluding
their entire supplying sites from consideration while leaving the graph
intact. If a compulsory vertex remained unmarked then \(X\) would contain it
and at least one distinct marked vertex from each round. This exceeds \(k\).
An empty basis also rules out a remaining compulsory site.

If more than \(kD^5\) nonterminals remain, bypass \textbf{one} unmarked site.
Complete its neighborhood to a clique and remove it. Every cut of the new
graph lifts on the same IDs by holding the bypassed site. On a promised
yes-instance some minimum with binary contacts holds that site. All surviving
neighbors of the site have its label, so the clique creates no conflict. At a
deleted neighbor any new visible label was already visible at the held site
itself. The binary condition therefore persists.

Keep the \textbf{initial} weights throughout. Every solution, even one buying
terminals, lifts through every bypass at exactly its current price. Thus an
affordable original protected optimum retained in the current graph certifies
the weighted optimum there. No weighted optimum can buy a terminal, since it
would lift to an original weighted optimum buying that terminal. No
preservation of the initial isolating cuts is required. If terminal adjacency
is created there cannot have been a promised yes-instance, so return a fixed
no-instance. Recompute after each bypass. At most \(k(4k)^5\) nonterminals
and $2k$ terminals remain. Relabeling gives a polynomial bit
bound. This proves Theorem~\ref{td:binary}.

\bstep{M14}{5}{Buying the boundary and a claw-free consequence}

Let $Z$ be a boundary of $p$ vertices, all deletable. A query
removes some boundary vertices for free, assigns prescribed
labels to the rest and permits buying more vertices at unit
cost, including boundary vertices. Call vertices outside $Z$
internal. Only purchases in addition to the prescribed removals
are charged.

\begin{lemma}[A boundary with optional deletions]\label{td:boundary}
One can deterministically select $Z$ and at most $kp^5$ internal
vertices in polynomial time and take their torso. For every
query of minimum price at most $k$ admitting a minimum with
binary contacts at all deleted internal vertices, the torso
preserves such a minimum. The selection is independent of the
query. No restriction applies to the number of colors visible
at a deleted boundary vertex.
\end{lemma}
\begin{proof}

In the coverage proof fix one witnessing optimum, provisionally remove the
predeleted and paid boundary sites, and give every other boundary site its
required line with weight one. Ignore edges between the remaining boundary
sites in the energy. Adjacent surviving boundary sites already agree, and
buying additional ones only relaxes this constraint. Take the active sites as
terminals in \eqref{td:energy}--\eqref{td:rank}, \textbf{permitting} terminal
purchases at weight one. The residual optimum equals the original price minus
the boundary payments already made. Otherwise a cheaper residual solution
would improve the original. In particular each deleted internal site still
has two surviving neighbor labels by minimality. All outcomes at equality
give residual optima, possibly with extra boundary purchases. The proof for
the internal binary condition only uses its own interval and the colors
actually kept by neighbors, so remains valid. Compulsory now means in every
minimum witnessing the internal binary condition for the original query.

The public graph uses one root per member of \(Z\), even for the
provisionally removed sites. Set \(C_r=\mathbb Q^5\) at an inactive root, so
\(S_r=0\), and omit that site's line from all gate prescriptions. If \(a\)
roots are active, the rank is \(5p-4a+\Phi(P)\). This constant shift has no
effect on the direction test. The graph, the inverse matrix and the blocks of
twin columns used to select sites are independent of \(a\), the colors and
the prepayments. After each individual bypass the same argument can be
repeated for every query. A new boundary edge joins surviving endpoints only
if their colors agree. Conversely every torso solution lifts
by keeping the bypassed vertex and giving it the common color
of any surviving neighbors, or an arbitrary label if isolated.
This proves the simultaneous assertion.
\end{proof}

\bsub{What remains to be located}

In the all-deletable graph with named set \(T\), call a purchase a junction
in a colored optimum if its surviving neighbors have at least three different
colors. Count the assigned colors on components without names as well. A
sufficient next step is to find a polynomial-size set containing \textbf{the
junctions alone} of one colored minimum. Include \(T\) to form \(Z\),
predelete the bought members of \(Z\) in the analysis, and give its survivors
their true colors. An improvement would lift to a cheaper original solution
by adding the prepayments. The simultaneous result therefore recovers a whole
optimum. The algorithm does not know the prepayments or colors.

In particular, for the universal original-site problem on \(p\) names, the
existence of a deterministic polynomial-size whole cover is equivalent to the
existence of a deterministic polynomial-size junction cover, with the same
quantifier over queries and allowing the polynomial exponent to change.
Necessity is immediate because all junctions are purchases. For sufficiency
use the preceding argument for every query with \(k=p\). The equivalence
concerns an algorithm that produces the set without reading the query. For
the ordinary protected problem it suffices to do this for the one known
normalized query. No equivalence with arbitrary kernelizations introducing
new decision gadgets is implied.

\textbf{A computable sufficient test.} In the normalized graph take each
vertex \(v\) outside \(T\) in turn. On \(N(v)\) join \(u,w\) if they can be
separated in \(G-v\) by at most \(k-1\) vertices other than the two
endpoints. Compute these adjacencies by vertex flow, using the residual
budget for \(k\). A surviving pair with different colors in a solution buying
\(v\) has to be joined in this auxiliary graph. Put \(v\) into \(Z\) if the
auxiliary graph contains a triangle. Every affordable junction is included.
The kernel applies whenever the resulting \(Z\), including the names, has
polynomial size in \(k\). The test uses no line graph representation. It can
be iterated after adding edges between vertices inseparable by \(k\) other
deletions, since that addition changes no affordable surviving component.

The triangle test can include arbitrarily many vertices even after LP
normalization. On a long cycle attach three protected leaves at distinct,
well-spaced cycle vertices, and one ordinary pendant at every other cycle
vertex. Take \(k=2\). The three paths along consecutive arcs give an LP lower
bound of \(3/2\), attained by half-weights on the three terminal neighbors.
Equality forces those half-weights since every other position lies on at most
one of the paths. Buying two terminal neighbors suffices. At any other cycle
vertex its ordinary pendant is separated from both remaining neighbors when
the vertex is bought, and the two cycle neighbors can be separated by one
further deletion. Thus every such vertex passes the triangle test. A
leaf-pruning rule easily handles this particular family. It illustrates the
need for additional structural information.

\bsub{Claw-free nonterminals}

If the graph induced by the nonterminals is claw-free, there is a
deterministic \(O((k+1)^6)\)-vertex kernel. First use the usual zero-area LP
reduction~\cite[Lemmas~2.2--2.3]{mc:10} and pay sites seeing multiple
protected terminals. Only an induced subgraph remains on the nonterminals,
which is still claw-free. Remove the protected terminals temporarily and take
their at most \(2k\) distinct remaining neighbors as the deletable boundary
\(Z\), coloring each by its protected terminal. Every deleted internal vertex
has at most two surviving neighbor colors. Three neighbors showing distinct
colors would be pairwise nonadjacent and would induce a claw with the deleted
site. Apply Lemma~\ref{td:boundary} and reattach the protected terminals to
their original retained neighbors. This proof needs only the usual optimum
persistence of the LP step. It does not require that step to preserve a
particular coloring.

The torso of a claw-free graph remains claw-free. For one bypass at \(v\),
write \(S=N(v)\) for its new clique. Any newly created claw would have its
center and exactly one leaf in \(S\). Replacing that leaf by \(v\) gives a
claw before the bypass. Thus the output retains the nonterminal graph
restriction.

\bsub{Distance to a claw-free graph}
\phantomsection\label{nearclaw}

Write \(a\) for the fewest nonterminals whose removal leaves
a claw-free nonterminal graph. We claim a deterministic kernel
with \(O((k+1)^6(a+1)^5)\) vertices. This also bounds the size
in terms of distance to a line graph, including a line graph
of a multigraph. The neighbors of an edge in the root graph lie
in two cliques in the line graph.

Use the same normalization as above. To recall the size guarantee,
the half-integral optimum in~\cite[Lemmas~2.2--2.3]{mc:10} charges
at least \(1/2\) at every vertex adjacent to a zero region of a
terminal. Some integral minimum avoids all zero regions. Contract
these regions and pay the common neighbors. With the terminals
temporarily removed, at most \(2k\) nonterminals have prescribed
labels conditional on survival. Denote them by \(T_0\). All other
remaining nonterminals still induce their original graph. A maximal
packing of disjoint induced claws gives a set \(H\) of at most
\(4a\) vertices whose removal leaves a claw-free graph.

We explain the use of the degree reduction in~\cite[Lemma~4.1]{mc:9} because
applying it also at ordinary vertices could destroy the property
just obtained. While some \(u\in H\) has degree above \(2|T_0|\),
take a minimum separator \(C\) of \(N(u)\setminus T_0\) from
\(T_0\setminus\{u\}\) in the graph without \(u\), with both sides
deletable. Add all edges from \(u\) to \(C\), then remove edges
from \(u\) to vertices outside \(T_0\cup C\). By
\cite[Lemmas~4.1--4.3]{mc:9}, this preserves every optimum price
for partitioning the surviving names, even if \(u\) is named.
Only edges at \(u\) change. Its new degree is at most \(2|T_0|\),
so the total edge count decreases. The same solution lifts in
reverse. When an edge \(uw\) is restored between surviving
components, the component of \(w\) avoids \(C\) and \(u\), so
contains no surviving name.

Take \(Z=T_0\cup H\cup N(H)\) in this modified graph.
Then \(|Z|\le |T_0|+4a(1+2|T_0|)\). Every vertex outside \(Z\)
has all its neighbors in the unchanged claw-free part. In a fixed
minimum, remove its deleted members of \(Z\) and prescribe the
surviving labels on the rest. A cheaper solution to this query,
even one paying for more boundary sites, would improve the minimum.
Each internal purchase has binary contacts. Apply Lemma~\ref{td:boundary} to retain the required minimum on \(Z\) and at most
\(k|Z|^5\) other vertices. Lift it through the degree reductions.
Take the torso on these vertices in the normalized graph \emph{before}
degree reduction, and reattach the protected terminals. This proves
the claim. The distance of the output is at most its order.

\bsub{Why this improves on distance to a line graph}

In a wheel with a rim of length five, the center has a five-cycle as its
neighborhood. It cannot be an edge in a line graph, where each neighborhood
is covered by two cliques. The wheel is claw-free. Arbitrarily many disjoint
induced copies thus force arbitrarily large line-graph deletion distance even
in the class just treated. One can keep the example connected at fixed
budget. Start with a long path from terminal \(s\) to terminal \(t\). At
pairwise nonadjacent path positions attach disjoint wheels by one bridge each
and use the binary-witness statement, since the two terminal colors suffice.
For a connected claw-free nonterminal example instead take one terminal \(s\)
adjacent to one vertex of each otherwise separate wheel and to the first
vertex of a private path ending at \(t\). The nonterminal graph is claw-free
and the optimum is one.

\bstep{M14}{6}{A concrete failure beyond binary contacts}

For \(q\ge 11\), attach each protected terminal \(i\) to a private vertex
\(p_i\), and join every \(p_i\) to all \(q-2\) members of an independent set
\(X\). Put \(k=q-2\). The \textbf{unique} affordable cut is \(X\), since
keeping even one of its vertices requires buying at least \(q-1\) of the
private vertices. Every purchase sees \(q\) different colors. The isolating
sum is \(q\le 2k\), so the simple initial size test passes.

The rank calculation shows precisely what fails. At the optimum
prescriptions, every \(B_x\) for \(x\in X\) is the full space. Write
\(S=\sum_{x\in X}A_x\) and \(d=\dim S\). A terminal of weight two contributes
\(2(\dim A_{p_i}-1)\). Together with its private vertex it costs at least
\(d-\mathbf 1[L_i\subseteq S]\), with equality for \(A_{p_i}=L_i\). The cost
at the purchased sites is at least \((q-2)(5-d)\), attained by \(A_x=S\) for
every \(x\). Thus for fixed \(S\) the exact minimum is

\[
5(q-2)+2d-|\{i:L_i\subseteq S\}|.
\]

For a proper \(S\) this is at least \(5(q-2)\). For the full space it is
\(4q<5(q-2)\). All minimizers therefore have \(A_x=\mathbb Q^5\) at every
compulsory purchase. Every nonzero direction can be added there without
raising the rank. The rank detector by itself misses all of them.

Thus~\eqref{td:zero} fails for unrestricted optima.
The example concerns this rank test alone. The example itself is small and
the compulsory sites happen to be adjacent to all the named sites. A
successful unrestricted proof could still mark such sites by a separate rule
or replace the rank test.

\end{prooftext}
\subsection{Exact boundary states for a family of cut queries}
\label{interval:fixed}

The previous selection allowed a named vertex to be deleted
at unit cost. To combine solutions from different blocks we will
need to prescribe its deletion status exactly.

\begin{lemma}[Prescribed boundary statuses]\label{interval:exact}
Let $Z$ be a set of $z$ boundary vertices of an undirected graph.
A state specifies which of them have already been removed and
gives a fixed label to every surviving member. Internal vertices
may be deleted at cost one. Each surviving component must have
a single label agreeing with its surviving boundary vertices.
One can in deterministic polynomial time retain all of $Z$ and
at most $k((k+1)z)^5$ internal vertices with these properties.
\begin{enumerate}
\item Every feasible solution of the resulting torso lifts to
the same state at the same price.
\item For every state of minimum internal price at most $k$,
if some such minimum has binary contacts at all of its internal
payments, the torso preserves a minimum with that property.
\end{enumerate}
The algorithm needs no state as input.
\end{lemma}
\begin{proof}
Use Lemma~\ref{td:boundary} with one change. Take $k+1$ identical
root copies for \emph{each} member of $Z$, with the same
outgoing arcs, and count all copies in the twin multiplicities
of Step~3 of \mref{M14}. This graph is independent of the state. If $z=0$,
retaining no internal vertex suffices.

For the proof fix a state in the second assertion and a witnessing
minimum $X$. Give all copies of a removed vertex the full
prescription, so the orthogonal space at each such root is zero.
At all copies of a surviving boundary vertex use its label line.
Only surviving labels contribute to gate prescriptions. Ignore
edges with both ends in $Z$ while computing the rank. A conflict
on such an edge already excludes the state. Permit purchases of
surviving boundary vertices at weight $k+1$ in the calculation.
The optimum has price at most $k$, so every minimum respects all
the prescribed statuses. In particular its boundary expenditure
is zero. The interval rounding in Step~2 applies with these
weights. At equality none of the resulting optima can remove
a surviving boundary vertex, since that alone would exceed $k$.

There are $D=(k+1)z$ roots in all. If $a$ counts the active
copies, the rank formula is $5D-4a+\Phi(P)$ by the same
nullity calculation, with $\Phi$ using the new weights.
The constant term is independent of the additional prescription
at an internal vertex, so the separating determinant in Step~4
is unchanged. Peeling $k$ bases of at most $D^5$ columns each
marks every vertex compulsory among qualifying minima, for
every state. The matrices used to select the bases do not read
which copies are active.

Bypass one unmarked internal vertex and repeat. A witnessing
minimum retaining that vertex has the same price afterwards.
Surviving neighbors newly joined by the bypass already had its
label, so no new contact label is introduced at a purchase.
Conversely a solution of the new instance lifts by holding the
bypassed vertex, giving it the common label of any surviving
neighbors, or an arbitrary label if none survives. This works for
every state and proves both assertions by induction.
\end{proof}
\section{A common coloring for many contacts}\label{palette:sec}

The condition in Section~\ref{module:M14} was local to each
deleted vertex. Here the labels at many different deleted vertices
can be related. Consider a minimum deletion set $X$ with a label
on each surviving component. Distinct terminals have distinct
labels. Additional labels are allowed on components without a
terminal. The \emph{contact graph} has the labels as its vertices.
Two different labels are adjacent if a vertex of $X$ has surviving
neighbors of both labels. In particular the labels seen by any
one deleted vertex form a clique.

\begin{theorem}[A bounded palette on the contact graph]\label{palette:main}
Fix an integer $c\ge 2$. For protected-terminal Vertex Multiway
Cut, suppose that some affordable minimum on each positive input
admits a labeling whose contact graph is $c$-colorable. There is
a deterministic polynomial-time reduction to an ordinary instance
with $O_c((k+1)^{2c+1})$ vertices and budget at most $k$.
The algorithm needs neither a minimum nor either of the colorings.
\end{theorem}

For example, if every purchase separates one red and one blue
label, the bound is fifth degree regardless of the number of labels.
Allowing three auxiliary colors permits purchases seeing three
labels. A bound on the number seen at a single vertex would only
bound the sizes of the individual cliques added to the contact
graph. Even two labels per purchase allow a complete contact graph,
as is seen by subdividing every edge of a clique on the terminals.

\begin{proof}
Fix a witnessing minimum $X$, its labels and a proper auxiliary
coloring. Use the normalization of Step~1 of Section~\ref{module:M14}.
Each member of $X$ touches at most $c$ terminal labels, so the
sum of isolating prices is at most $ck$. Reject above this bound.
With $w_i=\lambda_i+1$ for each remaining terminal and unit
weight elsewhere, the total terminal weight is $D\le 2ck$.
Keep these initial weights throughout. A weighted minimum buys
no terminal.

\paragraph{Activating one auxiliary color.}
Call just the labels of this color active. A member of $X$ sees
at most one active label. Let $X_1$ be the vertices of $X$ that
see one, and $X_0=X\setminus X_1$. Use a different rational line
in $\mathbb Q^2$ for each active label. Inactive labels receive
the zero space. Fix the terminal spaces accordingly. Prescribe
these spaces as lower bounds $P_v$ at old survivors and prescribe
zero at $X$. Use the same intervals as before,
\[
       P_v\subseteq A_v,\qquad B_v=\sum_{u\in N[v]} A_u,
       \qquad \delta_v=\dim B_v-\dim A_v .
\]
At $A=P$ the weighted sum of the gaps is $|X_1|$.

We show this value is minimum. Label nonzero spaces by the
corresponding active labels on the designated lines. Use one
common fallback active label for every other nonzero space,
introducing a new label of this color if necessary. Round as follows.
\begin{itemize}
\item If $A_v\ne 0$, retain $v$ precisely when every space
in its interval has the same label, and use that label.
\item If $A_v=0$ and $B_v\ne0$, delete $v$.
\item If $B_v=0$, keep the original status of $v$, including
its old label if it survived.
\end{itemize}
Adjacent nonzero intervals contain $A_u+A_v$ in common. A vertex
with zero upper space has no neighbor with nonzero lower space.
Adjacent survivors using the last rule agreed before rounding.
Thus the result is feasible, allowing weighted terminal deletion.
Every deletion of zero gap is in $X_0$, since the old active
prescriptions cannot disappear. Consequently
\[
 |X|\ \le\ \text{rounded price}\ \le\
 |X_0|+\sum_v w_v\delta_v .
\]
This proves the minimum claim.

\paragraph{Equality preserves the promise.}
At a minimizer equality holds for every choice of fallback.
Each member of $X_0$ is therefore still deleted at zero gap.
Each positive gap is one, is charged to a deletion, and occurs
at a nonterminal. If a unit gap had a nonzero lower space, its
interval would consist of a line and the plane. Choosing the
fallback to label them alike would save its price. Hence every
positive gap is of the form $0\subset L$ for a line $L$.

At such a purchase all kept active neighbors have that same
line. Every kept inactive neighbor is an old survivor with its
old label. If the purchase was in $X$, these neighbors already
had at most one label per other auxiliary color. If it was an
old survivor they all shared its previous label. A zero-gap
purchase sees only unchanged inactive survivors. The auxiliary
coloring therefore still works. In particular, if $v$ belongs
to every minimum admitting such a coloring, $A_v=0$ in
\emph{every} minimizing extension for this layer. On the other
hand each old survivor has a nonzero prescription in at least
one layer, the one for its own auxiliary color.

\paragraph{A single choice of vertices.}
Use the public gates, twins and roots of
Step~3 of Section~\ref{module:M14}. The root of a terminal has the space
just assigned to it, possibly zero. A gate gets the sum of its
terminal neighbors' spaces. In dimension two the rank formula
is
\[
  \operatorname{rank}M(P)=\sum_{i\text{ terminal}}w_i\dim P_i
                           +\min_A\sum_v w_v\delta_v .
\]
Indeed each root contributes $2-\dim P_i-\delta_i$
to the left nullity, and the calculation at a gate in
Lemma~\ref{td:rank-lemma} is unchanged. The first term
cancels on comparing two prescriptions at a nonterminal. The
inverse columns at twins are independent of all prescriptions.

Apply the alternating product in Step~4 of Section~\ref{module:M14} in
dimension two for each layer and take the tensor product over
all $c$ layers, using independent variable classes. At a compulsory
vertex every layer has a nonzero test on some pair of columns,
since every nonzero direction increases the minimum energy.
Choose these pairs independently. At any old survivor the test
vanishes on all pairs in at least one layer, so the product
vanishes on all its columns. The deterministic rank procedure
of~\cite[Section~7]{em:kernel} applies to the fixed number $2c$
of variable classes. The public blocks have $D^{2c}$ rows.

Each basis that is selected while a compulsory site remains
uses a site of $X$. Peeling $k$ bases as before thus marks all
compulsory sites and uses at most $kD^{2c}$ sites. Bypass one
unmarked vertex. Some qualifying minimum keeps it. A surviving
neighbor of a deleted vertex that becomes visible in the new
clique has the label already visible at the bypassed vertex.
Thus the contact graph gains no edge for this witness. Every
new solution lifts. Recompute the bases on the smaller graph,
retaining the original weights as in Step~4 of Section~\ref{module:M14}.
This proves the bound.
\end{proof}

\closingpiece{281pt}

\paragraph{An input condition.}\phantomsection\label{palette:minor}
The promise is automatic on graphs excluding a fixed minor $H$
when every deletable vertex has degree at most a fixed $b$.
To see this, give distinct labels to the components. Contract
each component and keep only its incidences with deleted vertices.
For any set $S$ of component labels, process the deleted vertices
in arbitrary order. Assign each an unassigned pair of its
neighbors in $S$ whenever possible. The assigned pairs form
a simple minor on $S$, by keeping just the selected two-edge paths
and suppressing their middle vertices. There are at most
$C_H |S|$ pairs by the linear edge bound for a fixed excluded
minor~\cite{exclminor}. A skipped vertex had all its pairs
already assigned. Every other pair belongs to the
neighborhood of a vertex that received a pair.
If $J$ denotes the contact graph this gives
\[
         |E(J[S])|\le \binom b2 C_H|S|,
         \qquad
         \chi(J)\le 1+\left\lfloor 2C_H\binom b2\right\rfloor.
\]
Indeed the first bound holds on every subset.
Remove a vertex of at most the indicated degree
and repeat. Greedy coloring in reverse order proves
the second inequality. The output may
lose the original degree and minor restrictions.
\section{A deterministic kernel from the cost of merging parts}
\label{tdet:start}

In Theorem~\ref{td:combined} the exponent on the budget depends
on the maximum terminal degree. The proof selects several elements
in a single linkage matroid. We now use a different consequence
of the degree bound. If we merge a few parts of a terminal partition,
the optimum can fall by only a limited amount. This gives a separate
capacity for each part in a flow to the purchased vertices.
We use it to select whole connected pieces before testing individual
vertices.

\begin{theorem}[Protected terminals of bounded degree]\label{tdet:th:protected}
In undirected \prob{Vertex Multiway Cut} with protected
terminals of maximum degree $d$ and budget $k$, there is a
deterministic polynomial-time reduction to the same problem
on at most
\[
                    (k+2)^{16}\,2^{O(\log^2(d+2))}
\]
vertices. The terminal degree bound is preserved, the budget does not
increase, and solutions lift in polynomial time. In particular this
gives a polynomial kernel for every fixed \(d\), and also for
\(d\le 2^{O(\sqrt{\log(k+2)})}\).
\end{theorem}

The estimate is in vertices. The bit size of the simple graph
is polynomial in that number. At small $d$ the randomized
kernel can still be smaller. For $d=2$ its bound is
$O((k+1)^6\log(k+2))$. The dependence on $d$ here does
not give a polynomial kernel in $k$ alone.

\step{Why degree matters}
A deleted vertex in a star can be the only payment separating two
protected terminals. There need not be three different surviving
terminal components next to it. This is the failure of the expansion
argument for deletable terminals pointed out by Bai and Xiao~\cite[\S7]{prior:bx}.
We separate the two uses of expansion in their recursion. To detect
a piece containing many payments, it is enough to route several
paths in each surviving component. To remove a vertex from a large
piece that resists splitting, it is enough to detect vertices present
in \emph{every} minimum. A separate cut argument does this without
any expansion assumption.

We first isolate the simultaneous cut problem and derive
Theorem~\ref{tdet:th:protected} from it. The remaining argument
proves the simultaneous statement.

\subsection{Queries with limited savings from merging}\label{tdet:se:queries}
In a \emph{terminal network} \((G,T)\), the \(p\) vertices of \(T\)
are now deletable. A query removes \(T_0\subseteq T\) for free and
partitions \(T-T_0\). Surviving terminals in different parts must be
disconnected. Members of a single part need not be connected. Write
\(\lambda\) for the minimum additional price. Write \(\lambda_J\)
for this price after merging the parts in a set \(J\) into one part,
with no change for \(J=\varnothing\).

\begin{theorem}[A bound on the saving from a merge]\label{tdet:th:set}
For every integer \(a\ge1\), one can deterministically find a set
\(P\supseteq T\) of at most
\[
                       (p+2)^{16}\,2^{O(\log^2(a+2))}
\]
original vertices in polynomial time. For every query satisfying
\begin{equation}\label{tdet:eq:promise}
                   \lambda-\lambda_J\le a|J|\qquad\text{for all }J,
\end{equation}
some minimum is contained in \(P\). The algorithm needs only $G,T,a$. Its input
exponent is absolute.
\end{theorem}

We can cap \(a\) at \(p+1\). If each part has size at most \(a\),
paying all its terminals in the merged parts proves~\eqref{tdet:eq:promise}.
More generally, if one minimum leaves at most \(a\) surviving terminals
in any one connected component, predelete its purchased terminals as
well and refine the parts according to the remaining components.
The interior of that minimum solves the refined query optimally, since
any cheaper answer would extend to the old query. The set supplied by
Theorem~\ref{tdet:th:set} therefore covers this case too.

\step{Returning a graph}
The torso on \(P\) retains all original edges there and completes the
boundary of each component off \(P\) to a clique. For any deletions
within \(P\), connectivity among its survivors is exactly the old one.
Shorten traversals of omitted components to edges, or expand these
edges back to walks. Thus the torso preserves the indicated optima
and every torso solution lifts on the same vertex identifiers.

\step{From protected terminals to a query}
Reject adjacent protected terminals. Use the terminal-path
linear program of Step~6 in \mref{M12} and reject
an optimum above $k$. Let $U_i$ be the zero area of terminal
$i$, including $i$. The areas are connected, disjoint and
pairwise nonadjacent. By Cygan et al.~\cite[Lemmas~2.2--2.3]{mc:10}
some integral minimum avoids their union. The optimal
half-integral solution associated with the same areas pays
one on the vertices $H$ touching at least two areas, one half
on the other outside neighbors of the areas, and zero elsewhere.
The indicated integral minimum contains $H$. Pay $H$ now.
The residual half assignment remains optimal in $G-H$, since
an improvement extends by putting ones back on $H$.

\begin{lemma}[The zero areas have small boundary]\label{tdet:le:degree}
Contracting the $U_i$ into their terminals after these payments
preserves the optimum and gives disjoint terminal neighborhoods
of total size at most \(2(k-|H|)\), each of size at most \(d\).
\end{lemma}
\begin{proof}
The joint avoidance property gives a surviving minimum. A cut after
contraction lifts by keeping every area. The remaining neighborhoods
are disjoint by the definition of \(H\), and their total size follows
from the half assignment.

For the last assertion replace just \(U_i\) by \(\{i\}\) in the
description of that assignment in \(G-H\). A neighbor of \(i\) inside
the old \(U_i\) touches no other area. A neighbor outside it was already
private to \(U_i\). The new neighborhoods remain disjoint, and assigning
one half on their union still gives a feasible solution. Every terminal
path must visit a point of the first neighborhood and a different point
of the last one. Optimality therefore gives
\[
                    |N_{G-H}(U_i)|\le \deg_{G-H}(i)\le d .
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tdet:th:protected} assuming Theorem~\ref{tdet:th:set}]
Apply Lemma~\ref{tdet:le:degree} and drop isolated protected terminals.
Temporarily remove all remaining
protected terminals, name their distinct neighbors, and put the
neighbors of each terminal in one part. There are at most \(2k\) names.
A forbidden connection gives a path between two parts by taking
consecutive distinct terminals. The converse uses the two incident
terminal edges. Theorem~\ref{tdet:th:set} with \(a=\max(1,d)\), followed
by the torso and reattachment at the same named sites, now proves
Theorem~\ref{tdet:th:protected}. Add back \(H\) in the lift. If a degree
bound is defined as a function of the budget, the original budget can
be retained by adding \(|H|\) disjoint two-edge paths between new
protected leaves. Each forces one payment. Isolated terminals impose no constraints. For a direct
rejection we can return two adjacent protected terminals
at budget zero. If $d=0$, return the empty graph.
\end{proof}

\begin{corollary}[Local isolating prices]\label{tdet:local}
The same size and lifting guarantees hold if, in each component
off the terminals, every incident terminal can be isolated from the
other incident terminals by at most $d$ ordinary deletions in that
piece. Neither the original degrees nor the global isolating prices
need be bounded.
\end{corollary}
\begin{proof}
Reject adjacent terminals before splitting into pieces.
Use the separate terminal copies and the minimum isolating-cut
contractions of \insideproof{module:M12}{Step~7}. These preserve
the optimum and all other isolating prices, and leave degree at
most $d$ at every copy. Apply Theorem~\ref{tdet:th:protected}
to the disjoint union with the one original budget. The lift
keeps each contracted area and reads the original nonterminal
identifiers.
\end{proof}

\subsection{Disjoint paths with a bound per component}\label{tdet:se:routes}
We turn to Theorem~\ref{tdet:th:set}. Fix any query satisfying~\eqref{tdet:eq:promise},
any minimum \(S\) of additional payments, and put \(X=S-T\).
Until the construction is specified these choices are for analysis only.

\begin{lemma}[Routing with several paths per component]\label{tdet:le:route}
In \(G-(T_0\cup(S\cap T))\) there are \(|X|\) vertex-disjoint
paths from surviving terminals to \(X\), using at most \(a\) starting
terminals from each part. Before the last vertex, at most \(a\)
paths use any single component of \(G-(T_0\cup S)\).
\end{lemma}
\begin{proof}
Put a gate of capacity \(a\) before the terminals of each surviving
part. Connect a supersource to the gates and the gates to the terminals
of their parts. Use unit capacities on physical vertices, both directions
of every edge, and sufficiently large capacities on arcs to a sink
from \(X\) and on all other arcs. A cut below \(|X|\) would pay for a
set \(J\) of gates and physical vertices \(Y\), with
\[
                           a|J|+|Y|<|X|.
\]
Keep the previous terminal payments and buy \(Y\) in place of \(X\).
Every component reached from a surviving terminal outside \(J\) avoids
\(X\), so it still respects the original partition. All remaining
components have terminals only in \(J\). This saves more than \(a|J|\)
for the merged query. Integral flow therefore saturates all targets.
No path can pass through any other target. Its prefix stays within
one component off the old payments and that component has terminals
from only one part.
\end{proof}

A \emph{region} has interior \(I\) disjoint from \(T\) and boundary
\(B\) with \(N_G(I)\subseteq B\subseteq V(G)-I\).
Use the induced graph \(R=G[I\cup B]\) and put \(b=|B|\).
The old predeletions there are \(P_0=B\cap(T_0\cup S)\) and the
interior payments are \(Y=I\cap S\).
Truncate each route ending in \(Y\) at its last visit to \(B\).
Their starts form a set \(U\subseteq B-P_0\) with \(|U|=|Y|\le b\).
No other boundary site occurs. Each component of \(R-(P_0\cup Y)\)
still sees at most \(a\) path prefixes.

\step{Local replacement}
Partition \(B-P_0\) by connectivity in \(R-(P_0\cup Y)\).
The set \(Y\) is minimum for this local query, even when further
boundary purchases are allowed. Indeed any solution can replace \(Y\)
while keeping all exterior payments. Each new traversal between
surviving boundary sites can be replaced by an old walk. This also
shows that every minimum replacement is a global minimum.

\subsection{Selecting connected pieces by rank}\label{tdet:se:pieces}
We use vertex linkage rank, the largest number of vertex-disjoint
paths from distinct sources to distinct members of a target set.
Trivial paths are allowed. This is gammoid rank. The following
strengthening of the argument of Bai and Xiao~\cite[Lemma 3.4]{prior:bx}
allows several paths of the linkage to use one surviving component.

\begin{lemma}[Marking pieces with many purchases]\label{tdet:le:piece}
Let \(D_1,\ldots,D_l\) be disjoint nonempty connected subsets of \(I\).
For \(j=1,2\), put \(s_j=\lceil 8(a+1)b^{j/4}\rceil\), with \(b\ge1\).
A deterministic polynomial-time algorithm marks at most \(32b^{5-j}\)
pieces such that \(|D_i\cap Y|<s_j\) for every unmarked piece and
every minimum under consideration.
\end{lemma}
\begin{proof}
If \(s_j>b\), no marks are necessary. First fix a bucket of pieces
among which \(D_i\) alone meets \(Y\). In an auxiliary directed graph
replace each bucket piece \(D_f\) by \(a\) gates and a bundle \(Z_f\)
of \(b\) new sinks. Bidirect the old edges. An arc entering a replaced
piece can reach any gate or sink there. An arc exiting it can start
at any gate. Apply both rules between replaced pieces. Omit internal
arcs of replaced pieces. Let \(r\) be linkage rank from \(B\).
The graph is public and independent of \(i\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\small\sffamily]
\draw[fill=ocean!6,draw=mist,rounded corners=6pt] (2.18,-1.15) rectangle (7.2,1.18);
\foreach \y in {-.55,.55}{
  \draw[draw=dim,fill=white] (0,\y) circle(.105);
  \draw[draw=dim,fill=white] (9.4,\y) circle(.105);
  \draw[->,draw=dim] (.15,\y)--(1.74,0);
  \draw[->,draw=dim] (7.72,0)--(9.22,\y);
}
\foreach \y in {-.74,0,.74}{
  \draw[draw=sea,fill=white] (4.82,\y) circle(.13);
  \draw[->,draw=sea] (1.78,0)--(4.62,\y);
  \draw[->,draw=sea] (5.01,\y)--(7.65,0);
}
\foreach \x in {2.72,3.18,3.64}{
  \draw[fill=ochre,draw=ochre] (\x,-1.61) rectangle +(.15,.15);
  \draw[->,draw=ochre] (1.78,0)--(\x+.075,-1.4);
}
\node[above,sea] at (4.82,1.15) {pass through any of \(a\) gates};
\node[right,ochre] at (4.08,-1.53) {or stop at any of \(b\) sinks};
\node[above,dim] at (.33,.78) {entry};
\node[above,dim] at (9.1,.78) {exit};
\end{tikzpicture}
\par{\small\color{dim}The forks denote choices of arcs. They add no shared vertices.}
\end{center}

For the intended piece take the hidden set
\[
     A=(B-U)\cup(Y-D_i)\cup\{\text{all gates at }D_i\}.
\]
Terminate each truncated path of Lemma~\ref{tdet:le:route} entering \(D_i\)
at a distinct sink on first entry. At each other visited bucket piece
assign one distinct gate per visiting path. At most \(a\) paths visit
it, since it lies in one surviving component. Map every visit of a path
to its assigned gate, then erase loops in the resulting walk.
Add the trivial paths at \(B-U\). This gives \(b\) paths to
\(A\cup Z_i\), whence
\[
                  r(A\cup Z_i)-r(A)\ge |Y\cap D_i|-a .
\]
For the other bucket pieces group their sinks according to the
components of \(R-(P_0\cup Y)\) containing their original pieces.
An approach to a group avoiding \(A\) cannot traverse \(D_i\). Expand
the other gates to walks inside their intact pieces. The approach
must start at a member of \(U\) in that component. Thus each group
gains at most \(a\) in rank over \(A\), by truncating paths at \(A\)
or those starts. Only \(b\) groups can have any starts. Combine the
remaining groups into one of gain zero.

\step{Computing the marks}
Use Koana and Kumabe~\cite[Corollary 1.4]{cover} with error \(1/100\).
For a public scale \(m\), the sum \(V(F)\) of the spaces representing
any set \(F\) has dimension within \(m/100\) of \(m r(F)\).
Restrict the ambient space to the full span, of dimension at most
\((b+1)m\). In any order mark a piece if \(V(Z_f)^{\otimes4}\)
adds at least \(8 b^j m^4\) dimensions beyond the sum of the previously
marked fourth powers. There are at most \(2b^{4-j}\) marks in the bucket, since
$((b+1)m)^4/(8b^jm^4)\le 2b^{4-j}$.

Project modulo \(V(A)\) in all factors. Projected dimensions before
taking powers, divided by \(m\), differ from rank gains by at most
\(0.02\). If \(|D_i\cap Y|\ge s_j\), the target fourth power adds
at least
\[
 m^4\left[(s_j-a-0.02)^4-(b+1)(a+0.02)^4\right]
                  >8b^j m^4
\]
even beyond the sum of all the other projected powers.
Here every group of sinks contributes at most the fourth power
of the dimension of its projected joint span. The comparison
therefore counts at most $b+1$ groups, irrespective of the
number of pieces. For the strict inequality use
\(s_j-a-0.02\ge7(a+1)b^{j/4}\) and $b+1\le 2b^j$. A linear projection cannot increase
the dimension increment. Thus \(i\) is marked.

Hash to the least power of two \(q\ge4b\) using all affine maps on
a binary field of order the least power of two at least \(\max(l,q)\),
followed by projection onto \(\log_2 q\) coordinates. Each pair
collides in a \(1/q\) fraction of maps. Since at most \(b\) pieces meet
\(Y\), at least three quarters isolate a given required piece from all
others meeting \(Y\). Run the test in every bucket and retain indices
selected on at least half the maps. Double counting gives fewer than
\(2\cdot8b\cdot2b^{4-j}=32b^{5-j}\) retentions. The field enumeration
and the fixed tensor power take polynomial bit time.
\end{proof}

\subsection{A test using compulsory vertices}\label{tdet:se:comp}
Call a vertex compulsory for a query if every minimum buys it. The
large-component step of Bai and Xiao~\cite[Lemma 5.1]{prior:bx} excludes one
whole surviving component and asks for an extra route. We obtain it
by a local exchange.

\begin{lemma}[A compulsory vertex has an extra route]\label{tdet:le:comp}
Let $C_0\subseteq I$ and $e\ge0$. Consider global queries for which some
minimum has a component \(J\) of \(R-(P_0\cup Y)\) with
\(|C_0-J|\le e\). A deterministic polynomial-time algorithm keeps
at most \(2b(e+1)\) sites of \(C_0\), including all compulsory sites
in \(C_0\) of all those queries.
\end{lemma}
\begin{proof}
Fix such a minimum. Let \(x\in C_0\) be compulsory, so \(x\in Y\).
In \(R-P_0\) bidirect the edges and take the boundary vertices
outside \(J\) as sources. Make a unit sink \(x^*\) receiving arcs
from all members of the closed neighborhood of \(x\). We claim
there are \(|Y|+1\) disjoint paths to \(Y\cup\{x^*\}\).

A physical separator blocking \(Y\) costs at least \(|Y|\).
Here and below, endpoints may belong to a separator.
Indeed paying it instead of \(Y\) leaves all components reached
from the sources disjoint from \(Y\). The unreached components
can meet the surviving boundary only in \(J\). This satisfies
the local query of Section~\ref{tdet:se:routes}. If a separator of
size at most \(|Y|\) also blocks the shadow, it cannot buy the
shadow, by that lower bound. It cannot buy \(x\) either. Releasing
\(x\) would require a first entry from a reachable neighbor, which
already reaches the shadow. Releasing it therefore leaves a cheaper
separator to \(Y\). So the supposed separator gives a minimum local
replacement keeping \(x\), a contradiction.

The public gammoid uses all of \(R\), a private source \(b'\to b_0\)
at each \(b_0\in B\), and the sink copies at all candidates. In the
hidden query take \(Y\), the physical positions \(P_0\), and the
private sources of \(B\cap J\). A linkage to this query and \(x^*\)
uses the preceding paths, one private arc at each position of \(P_0\),
and trivial paths at the specified private sources. Conversely a
route to the shadow of a site in \(C_0\cap J\) in any such extension
would avoid \(Y\cup P_0\). Its last original site belongs to \(J\),
so it must start at a private source of \(B\cap J\), which is occupied.

Use a uniform matroid of rank \(\min(e+1,|C_0|)\) with one element
per candidate in a second layer. In this layer block all the sites of
\(C_0-J\) other than \(x\). The pair for \(x\) uniquely extends the
two queries. Use the representative-family theorem in its product
form~\cite[Lemma 2.3 with one gammoid, and p.~33]{prior:bx},
discarding pairs dependent on their own. The bound is twice the
product of the ranks, as needed even when \(e\) is large.
\end{proof}

\subsection{Reducing one region}\label{tdet:se:step}
Start at \(I=V(G)-T\), \(B=T\). We preserve the prices of all queries
that initially satisfied~\eqref{tdet:eq:promise}. No query price may
decrease. Thus each required query still satisfies~\eqref{tdet:eq:promise},
since the merged prices cannot go down. All operations lift solutions
on the original identifiers.

\step{Local degree and bypasses}
Reduce the degree within the current induced region to \(2b\)
by Eiben, Sharma and Wahlstr\"om~\cite[Lemmas 4.1--4.3]{mc:9}.
Keep the changes, including new edges within the boundary,
in the full graph. Every local price is preserved. In the reverse direction an added edge can only impose
a restriction. When restoring a removed edge with surviving ends in
different components, the component away from the center contains
no surviving boundary site. Indeed the separator used by the rule
is now adjacent to the center and cannot be crossed in that
component. Thus no new boundary connection arises on lifting.
In the forward direction preserve the partition of surviving
boundary vertices induced by the old local minimum. The
replacement may buy additional boundary sites, exactly as allowed
in Section~\ref{tdet:se:routes}. This gives the global invariant.
Remove components missing the boundary. To bypass a nonterminal,
complete its neighborhood to a clique and remove it. For every
required query it suffices that some current minimum avoids this
site. Restart at the root after any vertex removal.

\step{Obtaining many components}
Below we assume \(b\) is above the stopping threshold of
Section~\ref{tdet:se:bounds}. In particular \(1\le s_1\le s_2\le b\).
Set
\[
\begin{aligned}
 l_0&=128 b^4,\qquad K=(l_0+1)b,\qquad
 L(d)=8b(2bd+1),\\
 F&=K(2b+1)+32 b^3 L(b)+l_0 L(s_2),\qquad
 u=\lfloor |I|/F\rfloor .
\end{aligned}
\]
If \(u=0\) we already have a size bound. Otherwise start with
\(B'=B\). Components off \(B'\) having at least \(u\) sites are large.
While fewer than \(l_0\) components are large, apply
Lemma~\ref{tdet:le:piece} at \(j=2\) to all the large components, in the
unchanged region with sources \(B\). Give the marked ones the bound
\(d=b\) and the others \(d=s_2\) on their intersection with \(Y\).
Some large component \(C_0\) has order at least \(L(d)u\)
for its own value of $d$. Indeed
\(|B'|\le K\) throughout, there are at most \(2bK\) components off
\(B'\), and otherwise counting the sites of \(B'\), the small
components and both kinds of large components gives \(|I|<Fu\).

Remove subtrees from the bottom of a rooted spanning tree of
\(C_0\), each time at a deepest vertex with a remaining subtree of
order at least \(u\). These chunks have orders between \(u\) and
\(2bu\), with fewer than \(u\) sites left over. Test every pair of
chunks for a separator of size at most \(d\) in \(C_0\) avoiding
both chunks. A successful test adds the separator to \(B'\).
The pieces on the two sides remain large, so there are at most
\(l_0\) splits, justifying \(|B'|\le K\).

If there is no such separator, fix any required query and a minimum.
At most \(d\) chunks meet \(Y\). All other chunks are in one
component \(J\) of \(R-(P_0\cup Y)\), since otherwise \(Y\cap C_0\)
would give the missing separator. At most \(e=(2bd+1)u\) sites of
\(C_0\) are outside \(J\). Apply Lemma~\ref{tdet:le:comp}.
It keeps at most \(2b(e+1)<8be\le |C_0|\) sites. Bypass one
unselected site and restart.

\step{Choosing a light component}
Once there are \(l_0\) large components, apply Lemma~\ref{tdet:le:piece}
at \(j=1\). At least \(l_0-32b^4\) large components are unmarked.
Choose one, \(D\), minimizing the number of outgoing edges.
At most \(2bK\) such edges leave all the large components together.
Consequently \(D\) has \(O(b^2)\) outgoing edges and \(|D|\ge u\).
Every relevant minimum pays fewer than \(s_1\) sites in \(D\).

Put \(P=N_G(D)\subseteq B'\), \(L'=G[D\cup P]\), and
\(Q=N_{L'}[P]\). In particular \(|Q|=O(b^2)\), by counting both
ends of the outgoing edges. Use the cut cover
\(M=\operatorname{CutCover}(L',Q,s_1)\) of
Bai and Xiao~\cite[Lemmas 5.2--5.3]{prior:bx}. It has size at most
\(|Q|+2|Q|^2s_1\). For clarity we give their exact implication here.
For any predeleted \(P_0'\subseteq P\) and partition of the remaining
boundary, let \(Y'\) be a minimum additional cut minimizing
\(|Y'-M|\). If it avoids \(P\) and has size at most \(s_1\), then
every component of \(L'-M\) meeting \(Y'\) has a separator to
\(P\) of size at most \(3|Y'|\), with deletable endpoints. Using
\(Q=N_{L'}[P]\) removes any charge for \(P_0'\).

For each required global query choose a minimum minimizing the
payments in \(D-M\). Use \(P_0'=P\cap(T_0\cup S)\) and the partition
of the surviving boundary by connectivity in \(L'-(T_0\cup S)\).
By local replacement \(Y'=D\cap S\) has exactly the two minimality
properties above, including among replacements buying additional
boundary vertices, since \(P\subseteq M\).

If \(L'-M\) is nonempty, choose a largest component \(D'\)
without reference to any query. Find a minimum separator \(W\)
from \(D'\) to \(P\) in \(L'\). If \(|W|>3s_1\), the chosen minimum
of every required query misses \(D'\). Bypass any one site of \(D'\).
Otherwise take \(I'\) to be the sites reachable from \(D'-W\)
in \(L'-W\), with \(B'=N_G(I')\) as the new boundary. We have
\(I'\subseteq D\), \(B'\subseteq W\), and
\(|D'|\le |I'|+3s_1\). Descend if \(I'\) is nonempty. For an empty
interior or an empty graph off \(M\), take \(|I'|=0\) in the
size calculation.

\subsection{Size and running time}\label{tdet:se:bounds}
Write \(A=a+1\). The preceding argument uses just one descending
chain before either a restart or a bound on the order. The table
records where the powers in the recurrence enter. Each estimate
applies above the stopping threshold.

\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Quantity} & \textbf{Bound} & \textbf{Reason}\\
\midrule
\(F\) & \(O(A b^{13/2})\) & \(l_0 L(s_2)=O(b^6s_2)\)\\
\(|Q|\) & \(O(b^2)\) & Minimum outgoing edge count\\
\(|M|\) & \(O(A b^{17/4})\) & \(|Q|+2|Q|^2 s_1\)\\
Components off \(M\) & \(O(A b^{21/4})\) & \(L'\) connected, degree at most \(2b\)\\
Child boundary \(b'\) & \(\le 27 A b^{1/4}\) & Separator of size at most \(3s_1\)\\
\bottomrule
\end{tabular}
\end{center}

\noindent
In the absence of a bypass, \(|I|<F(|D|+1)\) whenever \(u\ge1\).
Counting \(M\) and the other components and using
\(|D'|\le |I'|+3s_1\) gives an absolute \(C\) with
\begin{equation}\label{tdet:eq:rec}
  |I|\le C A^3 b^{12}+ C A^2 b^{47/4}|I'| .
\end{equation}
This includes the stopping cases. All these are cardinality
comparisons, so a later degree reduction inside a child leaves
the bounds for its ancestors unchanged.

\closingpiece{247pt}
Stop at \(b\le b_*=C_*(a+2)^{80}\) for a sufficiently large absolute
constant \(C_*\). There use the deterministic
\(b^{O(\log b)}\)-vertex construction of Eiben, Sharma and
Wahlstr\"om~\cite[Corollary 1.1 and proof of Theorem 1.1]{mc:9} for all
local queries. For \(b\le1\) keep just the boundary. The construction
can retain original identifiers. Its reductions are degree changes,
removals of components missing the boundary, bypasses and recursive
uses of those same operations. Inductively the solution on a
replacement region lifts on its retained identifiers with no new
boundary connection. Equivalently, for a surviving boundary mask take
the connectivity partition after the given cut in the replacement.
That very cut remains feasible for this partition on restoring the
old region. The exterior graph on the boundary can keep its edges.
Thus the operations can be used inside the current graph. If vertices
are removed, restart. Otherwise the current region has at most
\(2^{O(\log^2(a+2))}\) vertices.

For \(b>b_*\), \(b'<b\). The term multiplying an inductive bound
\(K_a(b')^{16}\) for the child in~\eqref{tdet:eq:rec} is at most
\[
       C 27^{16} A^{18} b^{63/4}\,K_a
                   \le \tfrac12 b^{16}K_a
\]
by the choice of \(b_*\). The first term is also absorbed.
Taking \(K_a=2^{O(\log^2(a+2))}\) large enough for the base case
proves the claimed bound at the root. Empty boundary is immediate.
Each step is polynomial in the explicit input size, with absolute
exponents. At a restart, neither the current terminal set nor the
promised prices change. No discarded vertex is needed to lift a
solution on the retained identifiers. There are at most the initial order many vertex-removal
restarts. Return the surviving identifiers and take their torso in
the original graph. The price invariant supplies a minimum
on these identifiers for each required query, and the torso
keeps precisely its original connectivity test. This proves Theorem~\ref{tdet:th:set}.

\step{Why a parameter besides the budget appears}
Take $r$ independent paths of length two. Put all first ends in
one part and all last ends in another. Merging just these two parts
saves $r$. This example is easy to split, but it shows why the
merging hypothesis is an actual restriction on the local queries.
\clearpage
\unit{edgesat}{Edge Multiway Cut from decision SAT}
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.94cm,y=1cm,every node/.style={font=\small}]
 \draw[thick,ink] (0,0)--(12,0);
 \draw[thick,linkblue] (0,0)--(3,0);
 \draw[thick,citered] (9,0)--(12,0);
 \foreach \i in {0,...,12}{\fill[ink] (\i,0) circle(2pt);}
 \foreach \i in {0,...,3}{
  \node[below=4pt] at (\i,0) {$\i$};
  \node[below=4pt] at ({12-\i},0) {$\i$};}
 \draw[linkblue,densely dashed] (.5,-.2)--(.5,.37) (2.5,-.2)--(2.5,.37);
 \draw[linkblue,very thick] (1.5,-.2)--(1.5,.53);
 \foreach \i in {9.5,10.5,11.5}{\draw[citered,densely dashed] (\i,-.2)--(\i,.37);}
 \fill[linkblue] (0,0) circle(2.85pt);
 \fill[citered] (12,0) circle(2.85pt);
 \node[text=linkblue] at (1.5,.89) {Distance from $s$};
 \node[text=citered] at (10.5,.89) {Distance from $t$};
 \node at (6,.41) {No short conflict};
\end{tikzpicture}
\caption{The numbers give distances from two pinned vertices.
A long path can avoid every short conflict test. The boundaries
in the indicated range are disjoint. Deleting one cheap boundary
at each pin except one restores the required separation.}
\label{fig:layers}
\end{figure}
\section{Which guarantees follow from decision SAT?}\label{em:cut1}

We continue with undirected unit-cost Edge Multiway Cut, with
distinct protected terminals and separately charged parallel
edges. Theorem~\ref{multi:exact} gives exact search using a
connectivity calculation. Here we ask how far one can go
using only decision for 3-CNF formulas after list generation.
The short-path test in Figure~\ref{fig:layers} gives an additive
guarantee. Additional conditions on the surviving distances
or the linkage of the terminals suffice for exact search.

\begin{theorem}[Decision SAT with additive loss]\label{em:gap}
With deterministic subexponential decision for 3-CNF in the
number of variables there is a deterministic
$2^{o(k)}N^{O(1)}$ algorithm that either correctly reports
$\mathrm{OPT}>k$ or returns a verified cut of size at most
$k+o(k)$. Using the clause bound of~\eqref{num:width} and
writing $L=\log(k+16)$, one can achieve
\[
       \text{cut size }\le k+O(k/L^{1/68}),\qquad
       \text{time }2^{O(k\log(2L)/L^{1/68})}N^{O(1)}
\]
with the same rejection guarantee.
\end{theorem}

We use two scales. Write $m$ for the number of candidate
edges after contracting all edges required to stay. Reject
an identification of distinct terminals and drop loops and
isolates. First we work at scale $m$, then convert to the
original budget $k$ by Theorems~\ref{em:lists}
and~\ref{edge:nested}.

\begin{lemma}[Short paths and repair]\label{em:short}
For each integer radius $r\ge1$, one can obtain a checked cut
of cost at most $\mathrm{OPT}+O(m/r)$ using decision queries
on 3-CNF formulas with $O(mr)$ variables and clauses. For
bounded degree the loss is at most $m/r$ and the preparation
takes $2^{O(r)}N^{O(1)}$ time. In general the degree reduction
adds a factor $2^{O(\sqrt m\log(m+2))}$ to the running time.
\end{lemma}
Sections~\ref{em:cut2}--\ref{em:cut4} prove the lemma. A
fixed radius suffices for each fixed additive fraction.
The quantitative version will use $r$ growing with the
parameter.

\closingpiece{108pt}
\section{Bounded degree and pinned occurrences}\label{em:cut2}

It is convenient to have a set of pinned vertices with prescribed names. The
same name may recur. A valid cut separates vertices of different names. A
labeling by names extending the pins has cost equal to the number of
bichromatic edges. This optimum equals the cut optimum, by assigning one name
to each surviving component. An unused default name is harmless. If there are
no pins the answer is immediate.

For the sparse theorem, an instance of maximum degree \(\Delta=O(1)\) with
\(m\) edges needs no preparation. To obtain such instances from a general
graph, fix the high-degree nonterminals of degree more than \(\lceil\sqrt
m\rceil\) by trying their names. The number of guesses is \(2^{O(\sqrt
m\log(m+2))}\) since there are \(O(m)\) names. Replace every terminal and
every fixed high-degree vertex by one pinned occurrence per incident edge,
all of its own name. These copies impose exactly the chosen label, regardless
of their connectivity. One guess agrees with an optimal labeling.

At each other vertex of degree \(d\), create \(d\) ports, one per edge, and
an unweighted multigraph on the ports with maximum degree at most 64 such
that every port set of size \(s\le d/2\) has at least \(2s\) edges to the
complement. Each port now has one old incidence, so maximum degree is at most
65. The new number of vertices and edges is \(O(m)\).

Here is an elementary construction with sufficient running time. Use 32
independent permutations on the ports, make an undirected edge for each
directed image, keep multiplicities and drop loops. For a fixed set of size
\(s\), if fewer than \(2s\) edges leave, at least \(30s\) of its \(32s\)
directed images stay in the set. For specified images, sampling without
replacement for each permutation gives probability at most \((s/d)^{30s}\). A
union bound over choices of the set and the positions is at most
\[
 \binom ds\binom{32s}{2s}(s/d)^{30s}
                 \le [\mathrm e(16\mathrm e)^2(s/d)^{29}]^s .
\]
The sum over the permitted positive \(s\) is less than one. Enumerate
permutation tuples and test all subsets. This costs \(2^{O(\sqrt
m\log(m+2))}\) including all vertex sizes. For \(d=1\) use a single port.

A constant labeling of a port group costs nothing internally. Conversely
round any labeling to a largest class in each group. If this class contains
at least half the group, the complementary set alone supplies enough internal
cut edges to pay for all changed old incidences. Otherwise sum the expansion
bound over all classes and divide by two. The internal cut has size at least
\(d\). More explicitly, if $s_v$ ports change at $v$ and
$e_v$ internal edges were cut there, the two cases give
$e_v\ge s_v$. An old edge newly cut has at least one
changed endpoint. Hence
\[
  \operatorname{cost}(\text{rounded labeling})
   \le\operatorname{cost}(\text{port labeling})
              +\sum_v(s_v-e_v)
   \le\operatorname{cost}(\text{port labeling}).
\]
The construction preserves an optimum on the covering guess and every
recovered solution gives a labeling of the original graph of no greater cost.
The expansion is used for this last guarantee, including during
approximation. Merely marking the edges of a long port path protected would
not justify cutting a cheap distance layer inside that path.

\section{Enforcing exact short-path separation with few clauses}\label{em:cut3}

Write \(J\) for the bounded-degree graph, \(n=|V(J)|\), \(m'=|E(J)|\), and
\(L=2r+1\). Drop isolated vertices with no relevant constraints. We demand
that no kept path of length at most \(L\) have endpoints with different
pinned names. This is a relaxation of full separation.

For a fixed \(D\ge\max(2,\Delta)\), there are at most \(nD^{L+1}\) ordered
walks of length at most \(L\), summed over all starting vertices. Give each
pin name a binary tag of length
\[
       h=\lceil (L+1)\log_2 D\rceil+2 .
\]
Use one tag per name, not per occurrence. We can choose the tags so that at
most \(n\) paths or walks with distinct names at the ends have the same tag.
Indeed this is the expectation bound under independent uniform tags. For a
deterministic choice process the names in order, assigning a tag that
minimizes the number of newly colliding walks to earlier names. This number
is at most a \(2^{-h}\) fraction of the relevant walks to earlier names.
Every different-name walk is considered once. Enumeration is allowed during
preparation.

Give every edge $e$ a deletion bit $x_e$ and every vertex
$u$ an $h$-bit word $z_u$. Fix prescribed words at the pins.
For each edge $e=uv$ and bit $i$ impose
\[
     x_e\lor\neg z_{u,i}\lor z_{v,i},\qquad
     x_e\lor z_{u,i}\lor\neg z_{v,i}.
\]
For every walk $P$ of length at most $L$ whose different
endpoint names have the same tag, add
$\bigvee_{e\in E(P)}x_e$. A chain of at most \(O(L)\) variables and clauses
of width at most three encodes this disjunction. Add a cardinality bound on
the deletion bits. A balanced tree of adders on unit bits costs \(O(m')\)
gates, since at level \(i\) at most \(O(m'/2^i)\) additions of width
\(O(i+1)\) are needed. Pad to a power of two. Use ordinary Boolean gate
equivalences and a final comparison with the threshold. Thus the size in
variables and clauses is \(O((n+m')r)\). Formula construction takes
\(2^{O(r)}\operatorname{poly}(N)\) for fixed degree.

Every fully valid cut has a satisfying extension by giving each component a
compatible tag. Conversely every satisfying assignment excludes all short
terminal conflicts. A path would force its endpoint tags to agree, and the
corresponding collision clause would fail. If $\mathcal S$ is the set of fully separating cuts and
$\mathcal S_L$ the cuts with no short conflict, the family
$\mathcal F$ admitted by the formula satisfies
\[
                    \mathcal S\subseteq\mathcal F\subseteq\mathcal S_L .
\]
The second inclusion can be strict, since the formula also
prevents long connections between different tags.

\section{Repair and the sparse bound}\label{em:cut4}

For each prescribed name \(a\), take distances in the kept graph from
\textbf{all} its pinned occurrences. The balls of radius \(r\) for different
names are disjoint by the previous test. For every \(i=0,\ldots,r-1\), the
boundary of the distance-\(i\) ball consists of edges from layer \(i\) to
layer \(i+1\). An edge is in at most one of these boundaries over all names
and levels, since both endpoints lie within the name's radius-\(r\) ball. Let
$B_i(a)$ be this ball at name $a$, with the boundary
taken in the kept graph. The disjointness just proved gives
\[
  \sum_a\min_{0\le i<r}|\partial B_i(a)|
    \ \le\ \frac1r\sum_a\sum_{i=0}^{r-1}|\partial B_i(a)|
    \ \le\ \frac{m'}r .
\]
Find a cheapest boundary for each name and cut all chosen
boundaries except the most expensive one. Every pair of different names has
at least one endpoint group isolated, so all conflicts are gone. Skip the
repair entirely if the cut is already valid.

Choose the smallest satisfiable budget by binary search and recover the
deletion bits by trying literals. All queries are decision queries. The least
satisfiable budget is at most the true optimum on the covering
degree-reduction guess. Repair, assign names to components, round, lift and
check the answer. Return the least recovered cost over the guesses. Since
\(m'=O(m)\), the additive loss is \(O(m/r)\). For bounded degree without
expansion the sharper loss is
$m/r$. This proves Lemma~\ref{em:short}.

Under the clause-based bound the time, up to input polynomials, is
\[
 2^{O(\sqrt m\log(m+2)+r+mr/\sqrt{\log(m+2)})}.
\]
A fixed radius uses only qualitative subexponential decision 3-SAT. For
example a growing radius of order \(\sqrt{\log m}/\log\log m\) gives loss
\(O(m\log\log m/\sqrt{\log m})\) and time \(2^{O(m/\log\log m)}\)
by~\eqref{num:width}. To certify a budget one must check the size of the
recovered cut. Satisfiability before repair is not a positive certificate at
that budget.

\section{When the short test becomes exact}\label{em:cut5}

Here is a more general local certificate. It charges the number of bits
needed to name additional markers, estimated by their \textbf{public} balls.
It can be applied to the bounded-degree instances of Section~\ref{em:cut2}.

For a vertex $v$ let $B_J(v,L)$ be its radius-$L$ ball
in the entire bounded-degree host $J$, before any deletions.
Write $D_v=|B_J(v,L)|$. Put
\[
          b_v=2\lceil\log_2(D_v+1)\rceil+
                          4\lceil\log_2(r+1)\rceil+2,\qquad
          b_*=\max_v b_v=O(r).
\]
Start with all pinned occurrences as markers. Suppose that on a yes-instance
at least one affordable solution admits a set \(S\) of extra markers, with
\begin{equation}\label{em:cover-promise}
\sum_{v\in S} b_v\le B,
       \qquad \text{each vertex is within kept distance }r
                  \text{ of a marker}.
\end{equation} The bound $B$ is a supplied parameter. We may discard original
components without pins before the test. No restriction on the number of
terminals is imposed.

\begin{proposition}[Exact search from a covering by markers]\label{em:marker}
For bounded degree, $r\to\infty$, $r=o(\sqrt{\log n})$
and a supplied bound $B=o(n)$, assume that every positive
input admits a solution satisfying~\eqref{em:cover-promise}.
There is then deterministic $2^{o(n)}N^{O(1)}$ decision and
recovery using~\eqref{num:width}. A returned cut is valid
even without the promise. Rejection rules out only solutions
with the stated covering.
\end{proposition}

\subsection{Enumeration and equality constraints}\label{em:cutsec6}

Guess \(S\) of cost at most \(B\) and a tag prefix of length \(b_v\) for each
\(v\in S\). These choices need \(o(n)\) bits: there are at most \(B\) chosen
vertices, the subset count is at most \(\sum_{i\le B}\binom ni\), and the
words cost at most \(B\) further bits. The \textbf{full names at the extra
markers need not be guessed}.

Give the original names distinct binary identifiers of length
\(O(\log(n+2))\), allowing a default name. Try all binary linear maps from
the identifier space to \(b_*\) bits. The cost is \(O(r\log(n+2))\) bits of
choices. At each original marker prescribe the first \(b_v\) bits of the
image of its name. On a covering guess the extra marker prefixes are taken
from the same map on their true names in a fixed witnessing labeling. Two
prefixes are compatible when they coincide on their common length.

Form the public pairs of markers at distance at most \(L\) in \(J\), and keep
only the compatible pairs. Guess a subset \(P\) of exceptions with
\begin{equation}\label{em:exceptions}
\sum_{\{u,v\}\in P}\min(D_u,D_v)\le
                            n/(r+1)^4.
\end{equation} Identify the marker names along all compatible nonexceptional
pairs. Discard a guess if a resulting class contains two distinct original
prescribed names. Give each other class its prescribed name if present,
otherwise the default. The names at this stage are for decoding the cut. We
impose no false requirement that an arbitrary extra prefix must be the hash
of its reconstructed default name.

Why can \eqref{em:exceptions} cover all necessary exceptions? Give every
marker its true name in the fixed witness. For a random binary linear map,
two distinct identifiers coincide in the first \(b\) image bits with
probability \(2^{-b}\). Charge a pair to the endpoint \(v\) with smaller
public ball, breaking ties consistently. There are at most \(D_v\) partners
and each collision carries cost \(D_v\). Hence the expected total cost of
compatible pairs of different true names is at most
\[
                       \sum_v D_v^2\,2^{-b_v}
                                \le n/(4(r+1)^4).
\]
Some map satisfies \eqref{em:exceptions} with all these pairs as exceptions.
Every remaining identification is then correct. The number of possible pairs
is at most \(nD^{L+1}\), so enumerating up to \(\lfloor n/(r+1)^4\rfloor\) of
them costs \(O(n(r+\log(r+1))/(r+1)^4)=o(n)\) bits by the binomial bound,
with zero cost if that floor is zero.

\subsection{The formula}\label{em:cutsec7}

Use the deletion bits and the equality rule on \(b_*\) bits at every vertex.
Prescribe only the chosen prefixes. For each exceptional pair use a
bounded-depth reachability circuit to forbid a kept connection of length at
most \(L\). Start at its charged endpoint $v$ and work on its
public $L$-ball. 
With $R_0(u)=[u=v]$ update the indicators of reaching $u$
in at most $i$ steps by
\[
    R_{i+1}(u)=R_i(u)\lor
       \bigvee_{e=uw}\bigl(R_i(w)\land\neg x_e\bigr).
\]
The OR uses only edges of this ball. Require $R_L$ to
be false at the other endpoint.

This uses \(O(rD_v)\) gates per exception, including all incidences at
bounded degree. By \eqref{em:exceptions} the total is \(O(n)\). A second
reachability circuit, starting simultaneously at all markers, requires that
every vertex be reached by step \(r\). This costs \(O(nr)\) gates. The total
including the cardinality bound is \(O(nr)\) variables and clauses in 3-CNF.
Full gate equivalences guarantee soundness on every assignment.

If \eqref{em:cover-promise} holds, the guessed true prefixes extend over
components, all exceptional pairs are disconnected in the solution, and the
coverage test passes. Conversely choose for each vertex a reachable marker
within kept distance \(r\), choosing a marker itself at a marked vertex. The
two choices at an uncut edge are joined by a kept walk of length at most
\(2r+1\). They have compatible prefixes and cannot be an exceptional pair.
Thus they have one reconstructed name. This gives a valid labeling of the
entire kept graph. This direction never uses the truth of the guessed
prefixes. The clause bound contributes
$O(nr/\sqrt{\log(n+2)})=o(n)$ to the exponent, as do the
marker and map choices. This proves Proposition~\ref{em:marker}.

\subsection{Consequences and exact limitation}\label{em:cutsec8}

\begin{itemize}

\item
  \textbf{Polynomial growth in the public host.} If every public \(L\)-ball
has size at most \(r^{O(1)}\), take a maximal set of vertices at kept
distance greater than \(r\) from the original markers and one another. Every
component of a minimal solution contains a pin. Each selected vertex has at
least \(\lfloor r/2\rfloor+1\) vertices in its kept radius-\(\lfloor
r/2\rfloor\) ball, and these balls are disjoint. Thus there are \(O(n/r)\)
additional markers of cost \(O(\log(r+1))\) each.
\item
  \textbf{Growth inside the solution.} Suppose that except for \(o(n)\)
vertices, every vertex at kept distance greater than \(r\) from the original
markers has a kept ball of radius \(\lfloor r/2\rfloor\) with at least \(r
f(n)\) vertices, \(f(n)\to\infty\). Take a maximal packing of centers from
these good vertices with pairwise kept distances above \(r\). They number at
most \(n/(rf(n))\). Every vertex still farther than \(r\) from all markers is
exceptional. To avoid paying \(O(r)\) separately at every such vertex, take
the connected components they induce in the kept graph. In a component of
order at most \(r\) every vertex is within \(2r\) of an existing marker via a
neighboring vertex already within distance \(r\) of a marker. In a larger
component add a maximal \(r\)-separated set using internal distances. This
costs \(O(1/r)\) markers per exceptional vertex in those components. Use the
theorem at radius \(2r\). The total prefix cost is \(o(n)\). This deduction
requires a corresponding public bound on the exceptional mass and \(f\), or
can be used as a family-level existence estimate with the appropriate uniform
promise.
\item
  \textbf{The first missing case.} A thin kept path can need \(\Theta(n/r)\)
additional markers. If their public \(L\)-balls have exponential growth, the
prefix bound charges \(\Theta(r)\) per marker. Their product is linear.
Section~\ref{em:cut8} gives a unique-optimum example for this charge. No
lower bound against other SAT encodings follows.
\end{itemize}

\section{Transfer to the budget and what remains}\label{em:cut6}

Use Theorem~\ref{em:lists}(2). For each fixed positive rate it outputs lists
of \(O_{\eta}(k+1)\) original edges in time \(2^{\eta
k}\operatorname{poly}(N)\), preserving one affordable optimum. Contract every
edge outside an offer and skip a branch if this coalesces two terminals. A
cut of the resulting graph lifts. Already forced edges, if any, are charged
once. The gap is measured relative to the original budget.

For any fixed integer \(d\ge2\) use list rate \(1/d^2\) with fixed slack for
overhead. On a list with \(m\) edges, choose \(r\ge1\) large enough that the
expanded size bound in Section~\ref{em:cut2} divided by \(r\) is at most
\(k/d\), for example \(r=\max(1,\lceil65md/k\rceil)\). For fixed \(d\) this
radius is bounded on the entire family of lists. By Section~\ref{em:cut4} the
verifier now only needs qualitative subexponential decision 3-SAT. Return a
checked cut of size at most \(k+k/d\) if discovered. If there is none, the
original instance has optimum above \(k\), by the one covering list and one
covering degree-reduction guess. Test \(k=0\) directly. The running time is
\(2^{k/d^2+o_d(k)}N^{O(1)}\) with the uniform polynomial overhead of the list
theorem.

For a single effective shrinking gap, try
\(d=\lfloor\log_2(k+2)\rfloor,\ldots,2\) in decreasing order, stopping the
\(d\)-th algorithm after \(2^{\lceil k/d\rceil}N^c\) steps with a common
sufficiently large input exponent. Accept only a completed answer. A fixed
\(d\) eventually finishes within its cap and failed trials took no more than
the final bound times a polynomial. Thus the first successful \(d\to\infty\).
One can instead first apply the public identity-preserving edge
kernel~\cite{em:kernel} so the timed calls have parameters and input lengths
bounded polynomially in \(k\), with forced payments deducted and the old
budget retained as the outer scale. Exhaustive fallback handles the finitely
many small exceptions. This proves the qualitative assertion of
Theorem~\ref{em:gap}.

The exact covering result of Section~\ref{em:cut5} transfers only when
\textbf{a covering list and degree-reduction guess} admit the stated
affordable covering bound after contraction. It is insufficient to show that
the original uncontracted graph has some such covering. The exact algorithm
in Theorem~\ref{multi:exact} avoids this restriction by checking the
component counts directly.

\section{An explicit rate from the nested lists}\label{em:cut7}

Use Theorem~\ref{edge:nested} at $s=k+t+1=O(k+1)$ after
dropping irrelevant components and checking the number of
terminals. At each integer $1\le j\le s$ the lists have
$O(s(s/j)^{16})$ edges and can be found in
$2^{O(j\log(2s/j))}N^{O(1)}$ time. We use threshold queries on the offers, contracting nonoffered edges and charging forced payments once as before.

Set \(L=\log_2(k+16)\), take \(j=\lceil s/L^\alpha\rceil\) and radius
\(r=\lceil L^\rho\rceil\). With \(0<16\alpha<\rho\) and
\(16\alpha+\rho<1/2\), the algorithm either certifies that the optimum
exceeds \(k\) or returns a checked cut of size at most
\[
              k+O\!\left(\frac{k}{L^{\rho-16\alpha}}\right).
\]
By~\eqref{num:width} its total time is
\[
          2^{O(k\log(2L)/L^\alpha+k/L^{1/2-16\alpha-\rho})}
                       N^{O(1)} .
\]
Indeed \(m=O(kL^{16\alpha})\), and the \(O(mr)\) clauses give the second
term. The increasing upper envelope \(t/\sqrt{\log_2(t+2)}\) permits
substituting the full clause bound when an individual instance is smaller.
Degree reduction and walk generation are below these costs. The repair bound
is \(65m/r\) at most. In particular
\[
                 \alpha=1/68,\qquad \rho=1/4
\]
give additive loss \(O(k/L^{1/68})\) with time
\(2^{O(k\log(2L)/L^{1/68})}N^{O(1)}\). At the expense of a weaker
running-time saving the loss may instead be
\(O_\epsilon(k/L^{1/2-\epsilon})\) for any fixed \(0<\epsilon<1/2\), by
taking \(\alpha=\epsilon/64\), \(\rho=1/2-3\epsilon/4\).

These exponents are not claimed optimal. They use the quantitative list theorem and Theorem~\ref{hyp:sat}. This proves the quantitative assertion of
Theorem~\ref{em:gap}. The qualitative gap in Section~\ref{em:cut6} needs neither the exponent 16 nor a quantitative SAT rate.

\section{A graph requiring linear marker cost before preprocessing}\label{em:cut8}

The charge in \eqref{em:cover-promise} can be linear even for the
\textbf{only optimum}, on simple graphs of maximum degree five. The example
is a lower bound on that charge before alternative reductions. It gives no
lower bound against decision SAT as a whole.

Let \(N=q^2\), and take two sides of \(q\) vertex-disjoint paths of \(q\)
vertices each. Give every path its own terminal joined to its two ends.
Choose a bijection between the \(N\) path vertices on the two sides. For each
matched pair \(u,v\), add a distinct vertex \(z\) adjacent to both. Give it
its own terminal joined to \(z\) by three internally disjoint two-edge paths,
each with a fresh middle vertex. The order and edge count are \(\Theta(N)\).

Every optimal labeling gives each \(z\) its own terminal's label.
Disagreement costs at least three on the three paths, and changing \(z\) and
its three middle vertices loses at most two agreements at its other
neighbors. All three middle vertices are then forced. On one original path
the neighboring \(z\)-labels are all distinct and different from its own
name. Relative to labeling the entire path by its name, consider a nonempty
change. Break the changed positions into \(b\) intervals and into \(c\)
constant runs inside those intervals. The change saves at most \(c\)
incidences at the vertices \(z\), but cuts \(c+b\) path edges, including the
end-terminal edges when necessary. Thus the uniform path labeling is uniquely
optimal. It cuts exactly the \(2N\) links from paths to vertices \(z\). Each
kept path together with its terminal forms a cycle.

One can choose the bijection so almost every public ball around a path vertex
grows exponentially up to a radius \(R=\lceil 4\sqrt{\log_2 N}\rceil\). To
check this first treat a matching link through \(z\) as a single edge.
Explore each radius-\(R\) neighborhood in the resulting cubic network of
paths with a uniform random matching between sides. At most \(O(2^R)\) fresh
links are exposed. For the initial site discard the \(O(qR)\) positions near
path ends. At each new link, conditionally on earlier exposures, the other
endpoint is uniform among at least \(N-O(2^R)\) remaining sites of its side.
Declare failure if it is within path distance \(2R+2\) of an earlier
discovered site or a path end. The excluded set has size \(O(R(2^R+q))\).
Already exposed links, including reverse explorations of a tree edge, need no
new draw. On success the newly opened path intervals cannot meet the earlier
intervals within the radius, so the neighborhood contains a binary tree
through depth \(R\). A union bound and averaging give a bijection with at
most
\[
             O(qR+R2^R(2^R+q))=N^{1/2+o(1)}
\]
exceptional starting positions. Replacing each link by its two edges at most
doubles distances. The extra terminal paths can be ignored when taking a
lower bound on public ball size.

It follows for every \(1\ll r=o(\sqrt{\log n})\) on this family that all but
\(o(N/r)\) path vertices have \(D_v\ge 2^r\). A kept radius-\(r\) ball on a
path cycle covers at most \(2r+1\) of its vertices. The original path
terminals account for only \(O(qr)\) vertices. Hence any covering of the
unique optimal kept graph needs \(\Omega(N/r)\) nonexceptional additional
path markers. Their cost is \(\Omega(N)=\Omega(n)\).

A local contraction or elimination of the forced \(z\)-labels would dismantle
this example, so it is a useful test of the scope of
\eqref{em:cover-promise}. A stronger approach could measure public balls
after proving that certain vertices have fixed labels, or build a different
short certificate for paths crossing such regions.

\smallnote{The next section gives an exact decision-SAT algorithm
under a linkage condition. Its
special-case kernel is included to explain the decomposition. An
unrestricted edge kernel is available independently~\cite{em:kernel}.
The additional terminal condition is what permits the decision-SAT
route in the argument below.}
\section{Exact search with a restriction on terminal linkage}\label{module:M06}

\begin{prooftext}{M06}

\bstep{M06}{1}{Two conclusions}

For disjoint sets $A$ and $B$ of the same size $\ell$, let \(\kappa(A,B)\) be
the maximum number of vertex-disjoint paths joining $A$ to $B$. The pairing
is free and endpoints count toward disjointness. Call a set $R$
\textbf{half-linked} here if every such pair of subsets of $R$ satisfies
\(\kappa(A,B)\ge \ell/2\). Write \(\lambda(s,t)\) for the edge connectivity
of a pair in the whole input.

Fix integers $w\ge2$ and $d\ge1$. We use two conditions.
The \emph{vertex condition} excludes a half-linked subset of
$w+1$ terminals. The \emph{joint condition} excludes a subset
$R\subseteq T$ of size $w+1$ that is half-linked and also
satisfies $\lambda(s,t)>d$ for every two distinct $s,t\in R$.
Both requirements in this obstruction concern the same set.

\begin{theorem}[Search using small terminal interfaces]
\label{edge:linkage}
Under the vertex condition there is a deterministic
$2^{o(k)}N^{O(1)}$ algorithm for Edge Multiway Cut using
only decision 3-SAT after list generation. There is also a
deterministic polynomial kernel with $O_w((k+1)^{w+2})$
edges. Every answer lifts.
\end{theorem}

We give the special-case kernel to record how the degree
of the polynomial depends on $w$. A polynomial kernel
without any restriction is already known~\cite{em:kernel}.
For search we need lists containing one optimum, computed
without guessing the labels of the interface vertices.
Theorem~\ref{edge:nested} supplies such lists deterministically.
Steps~4 and~5 show how the underlying graph decomposition
extends under the joint condition and a further condition on
mixed cuts. Their conclusion concerns list construction.

For example, replace every edge of a tree by $M$ parallel edges and choose
any number of its vertices as terminals. All terminal pairs have edge
connectivity $M$. A weighted centroid of the tree separates any eight marked
vertices into branches of at most four marks. One can put at least three
marks on each of two sides of this centroid. If some branch has three or
four, take that branch, and otherwise accumulate to three or four. Any
three-to-three linkage across the sides has value at most one. Thus $w$ equal
to seven suffices independently of $M$. One can join large such regions by
cheap cuts and also allow a low-degree part with unbounded terminal linkage.

Discard components with fewer than two terminals. Reject when \(\sum_C
(|T\cap C|-1)>k\) over the remaining components, so \(r=|T|\le2k\). Zero
budget is settled by connectivity. All arguments below are applied after this
simple preprocessing.

\bstep{M06}{2}{A constructive alternative on any marked graph}

\begin{lemma}[A marked decomposition or a linkage]\label{edge:split}
Given a graph $H$ with distinct marks $D$, in
$2^{O(w)}N^{O(1)}$ time we can find one of the following.
\begin{enumerate}
\item A binary tree splitting $H$ into edge-disjoint pieces.
At a split, at most $w$ vertices appear in both children.
All copies are marked, and other marks are retained on their
side. At any node at most $w$ of its vertices were copied at
ancestors. A leaf has at most $w$ marks and there are at most
$\max\{1,|D|\}$ leaves.
\item A half-linked $(w+1)$-subset of $D$ in $H$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use a small set of marks at a time, as in the proof in
Section~\ref{tw:marked}. No treewidth promise is needed.

\textbf{Invariant.} At a node with graph $J$ and marks $W$, all $W$ have
vertex-disjoint paths in $H$ to distinct original marks in $D$. Each path
meets \(V(J)\) only at its starting point. Allow length zero. Initially use
all trivial paths. Maintain also a set $M$ of inherited copies, initially
empty, with \(M\subseteq W\), \(|M|\le w\).

If \(|W|\le w\), finish this leaf. Otherwise choose any \(w+1\) marks $U$
containing $M$. For each pair of disjoint equally large subsets $A$ and $B$
of $U$ test for a full vertex linkage in $J$. Vertex splitting with unit
vertex capacities allows endpoints in the minimum separator. This takes at
most \(3^{w+1}\) flow tests.

\textbf{Full linkages.} If every test passes, take the original ends of the
invariant paths for $U$. For arbitrary two $l$-subsets of these ends which
are disjoint, concatenate their invariant paths with the corresponding $l$
disjoint paths in $J$. Every vertex occurs on at most two resulting walks,
once per family. Any vertex separator of the two sets must therefore have
size at least \(l/2\). By vertex Menger this is the required half-linked
subset in $H$. In particular its half-linkage persists in every supergraph.

\textbf{Failed linkage.} Take a failed pair with \(|A|=|B|=a\) and a minimum
vertex separator $Z$ of size \(s<a\). Partition the components of \(J-Z\)
between sides $L$ and $R$ so that $L$ contains \(A-Z\) and $R$ contains
\(B-Z\). Each side is nonempty. The children have vertex sets \(L\cup Z\),
\(R\cup Z\). Assign each edge to its containing child, breaking ties inside
$Z$ arbitrarily. Use

\[
W_L=(W\cap L)\cup Z,\qquad M_L=(M\cap L)\cup Z
\]

and the symmetric formulas on $R$.

To check the invariant on the left, take $s$ disjoint $A$-to-$B$ paths in
$J$. Each contains exactly one vertex of $Z$ and every vertex of $Z$ occurs
on one path. Follow those paths from $Z$ toward $B$, possibly for zero edges.
After $Z$ they stay in $R$. Append the invariant paths from their distinct
$B$ ends to $D$. Keep the old invariant paths from \(W\cap L\). All paths
remain disjoint and outside the left child except at their starts. This
includes the case where a separator itself contains marks. Use the reverse
directions for the other child. When $s$ is zero the old paths simply
restrict.

\textbf{Size accounting.} The left child loses all $a$ original $B$ marks before appending the $s$ members of $Z$. Hence

\[
|W_L|\le |W|-a+s\le |W|-1,\quad
|(U\cap L)\cup Z|\le w+1-a+s\le w.
\]

The second bound gives \(|M_L|\le w\), since all inherited marks were chosen in $U$. Both bounds hold on the right too. Furthermore

\[
|W_L|+|W_R|\le |W|+2s\le |W|+w-1.
\]

Use potential \(\phi(t)=\max(1,t-w+1)\). If both child counts are at least
$w$ use the sum bound. If only one is at least $w$ use strict progress on
that child. If neither is, use \(\phi(|W|)\ge2\). In all cases the sum of
child potentials is at most the parent's. This proves the leaf bound and also
bounds work before a failed decomposition. There are at most twice as many
nodes as leaves in the
completed full binary tree. The potential bounds the work
on a partial tree as well.
\end{proof}

\bstep{M06}{3}{Lists, a kernel and a verifier under the vertex condition}

Apply Lemma~\ref{edge:split} to $G$ with marks $T$. The
vertex condition rules out the second outcome. Each original
edge occurs in exactly one leaf. Every terminal and every
vertex shared with another leaf is marked wherever it occurs.

\step{Lifting local solutions}
Fix an optimum labeling. Within each leaf identify the labels
on its marks with distinct integers in $[w]$, reusing an
integer exactly when the labels agree. A local solution need
only disconnect marks with distinct integers. Give each
component with a mark the global label it represents. Other
components can use any label. The copies of every shared
vertex agree, so the sum of the leaf optima for these
partitions equals the global optimum.

\step{A deterministic family of lists}
Take the disjoint union of all leaf graphs, with one name per
mark occurrence. There are at most $wr=O_w(k)$ names. For the
proof take the partition given by the fixed labeling, using
separate names for colors in different leaves. At most $k$
edge deletions suffice whenever the original optimum is
affordable. Apply Theorem~\ref{edge:nested} with
$s=k+\#\{\text{mark occurrences}\}+1\le k+wr+1$ and
$j=\lceil\delta s\rceil$ for a sufficiently small fixed
$\delta>0$.
The lists are linear in $k+1$ at every fixed rate. One of
them contains a minimum for this partition, which lifts
edge for edge by the preceding argument. Neither the
partition nor any label is used to form the lists.
Equivalently, for just the global search one can start
with Theorem~\ref{em:lists}(2) on the original graph.

\step{Polynomial kernel with an exponent depending on $w$}
For the kernel use a separate construction. In each leaf
protect all vertices and subdivide each edge once with a
deletable site representing that edge. For each leaf separately try the at
most \(w^w\) assignments of pins to marks. These are now fixed prohibitions.
For each assignment use Theorem~\ref{palette:pool}
with $q=w$ and $m=0$. It gives at most $k(k+1)^w$
edge sites containing one minimum whenever affordable.
By Lemma~\ref{edge:split} there are at most $r\le2k$
leaves. The union of the pools over all leaves and
assignments therefore contains at most
\[
                    r\, w^w\, k(k+1)^w = O_w((k+1)^{w+2})
\]
edge sites. Contract every original edge outside
this union. Keep the remaining edge identities, discard
loops and isolated nonterminals, and reject if two
terminals merge. The lifting argument above gives an
optimum inside the union whenever one is affordable.
Conversely any answer on the contracted graph lifts
by the original edge identities.

Vertex-disjoint paths between surviving terminals lift through disjoint
branch sets. Thus contraction also preserves the absence of a half-linked
terminal subset. This is a deterministic kernel for the same problem. Its exponent
depends on fixed $w$.

\step{Computing the leaf tables}
On a deterministic list contract the unlisted edges separately inside each
leaf, retaining the locations of all its marks. Each leaf has at most $w$
marks. For each partition of these marks compute the minimum number of listed
edges needed to keep different blocks disconnected, capped at \(k+1\). A
contracted vertex carrying conflicting pins is infeasible. Use one allowed
color per block, or one arbitrary color for no marks. Any unmarked survivor
component can use one of these colors. The contracted leaf has \(O(m_i+w)\)
relevant vertices for \(m_i\) remaining eligible edges, after ignoring
isolates without marks. Equality of endpoint colors on kept edges, the fixed
pins and a carry-save price counter use 3-CNF on \(O_w(m_i+1)\) variables.
This computes each entry by decision calls and bit fixing.

\step{Combining the tables}
Treat labels as arbitrary names, with distinct terminals
required to have distinct names. Designate a single owner leaf for each
terminal, even if copies occur elsewhere. At a node $u$ the interface is its
inherited set $M$.
Use a table
\[
     F_u(\pi,A)=\min\{\text{cost of a labeling in the subtree
                           with state }(\pi,A)\}.
\]
Here $\pi$ partitions $M$ by equality of labels. The set
$A$ consists of the blocks whose labels occur at an owned
terminal in the subtree. In every state require at most one
owned terminal per label, including labels absent from $M$.
Use $+\infty$ for infeasibility. A leaf table on all marks supplies its state
table by discarding partitions violating terminal distinctness and
restricting to $M$. Use only owned terminals for this test.

At an internal node enumerate the partition on \(M\cup Z\), of size at most
\(2w\). Match its restrictions to the child states. Reject any class flagged
by both children. Union their flags, restrict to $M$ and take the minimum
sum. Indeed each child's visible names can be renamed according to the
proposed partition. Names invisible at its interface can be made fresh and
disjoint from everything else without affecting any edge price. A visible
name from the other child that is absent here can also be avoided when making
these fresh choices. Conversely a coloring induces these states and cannot
incur a double flag. In particular, if $\mathcal C_u(\pi,A)$ denotes the
pairs
of child states passing these tests, we compute
\[
 F_u(\pi,A)=
  \min_{(s_L,s_R)\in\mathcal C_u(\pi,A)}
        \bigl(F_{\rm left}(s_L)+F_{\rm right}(s_R)\bigr).
\]
At the root no names are visible. Every owned terminal has been counted once,
and one can restore the actual terminal names. The tables have bounded size
per node, and no price is paid twice.

At a fixed list rate the pool is linear and the number of leaf calls
polynomial, giving the required restricted solver by Theorem~\ref{hyp:sat}.
Apply Proposition~\ref{g:three} and check the lifted cut. This proves
Theorem~\ref{edge:linkage}. The verifier uses
the bound on inherited marks at every node. For the joint
condition below we assert the list result only.

\bstep{M06}{4}{The joint condition}

\begin{proposition}[Bounded colors in the residual pieces]\label{edge:zones}
Assume the joint condition. At every fixed rate in $k+1$
one can deterministically enumerate choices of $O_{w,d,\eta}(k+1)$
edges to put aside and a splitting of the remaining edges into
pieces, copying vertices. Mark all shared copies, terminals and
endpoints of edges put aside. There are $O_{w,d,\eta}(k+1)$
mark occurrences. For some choice, an affordable optimum, if
one exists, uses at most $w$ labels in each piece. The
resulting family of linear edge lists covers an optimum.
\end{proposition}

The structural information is the point of this proposition.
Theorem~\ref{em:lists} already gives unrestricted edge lists.
Here we keep the interfaces that explain the distribution
of labels. The bound on labels alone does not give the
bounded-state recursion of Step~3, whose parent interfaces
had constant size.

\bsub{Choosing the public boundaries}

Recall the important source sides in the proof of
Lemma~\ref{multi:contacts}. A side of boundary at most $L$
can be sought by the two branches of that proof. Compute
a farthest minimum side by flow, branch on its boundary edge
and expand the answer after contractions. Check minimality
and importance in the original instance by testing whether
any neighboring vertex can be absorbed at no greater cost
while keeping the entire side. This lists all important
sides within the budget in $4^L N^{O(1)}$ time.

For each terminal put into $P_L$ the boundaries of all its
important isolating sides of cost at most $L$. Thus
$|P_L|\le rL4^L$. In an optimum in a connected component
with terminals every surviving component contains a terminal,
since a terminal-free component could be joined to a neighbor
at a saving. Take the boundary sizes $b_t$ of these terminal
regions and put $S_L=\{t:b_t>L\}$. We claim that in one
optimum, simultaneously for all $L$, each purchased edge
outside $P_L$ has both endpoint labels in $S_L$.

Process the terminals in decreasing order of their
\emph{original} boundary sizes. For terminal $t$ with current
region $A$, take a farthest cheapest connected superset $R$
avoiding the other terminals and give it color $t$. Recoloring
saves all old cut edges inside $R$ and leaves at most
$|\partial R|$ cuts incident with $R$, in place of at least
$|\partial A|$ cuts. Hence optimality persists. For each
other region $V$ posimodularity gives
\[
 |\partial(V\setminus R)|+|\partial(R\setminus V)|
                      \le |\partial V|+|\partial R|.
\]
The second term on the left is at least $|\partial R|$,
by taking the component containing $A$ if necessary. Thus
other boundaries never grow. The new boundary is important
by the choice of $R$. For any final crossing edge consider
the later of its two final owners' turns. At this turn
both endpoints already have their final owners, since a
terminal can gain vertices only at its own turn. If either
original boundary was at most $L$ this edge was recorded
in $P_L$. This proves the claim.

Try the levels $L=2^i$ for $0\le i<J_0$ with $J_0$ a
constant to be chosen. We have
\[
    \sum_L L|S_L|\le 2\sum_t b_t\le4k.
\]
At some level $|S_L|\le h=\lfloor4k/(J_0 L)\rfloor$.
At each level guess every terminal subset $S$ of size
at most $h$. These are the high labels in the argument
below.

\bsub{Exposing an exceptional boundary}

\begin{lemma}[Isolating exceptional colors]\label{multi:little}
Consider a multigraph with $p$ ports at which colors are
prescribed. The colors need not be given to the algorithm.
In each connected component distinguish at most $q$ colors
as regular, with $q\ge1$. Suppose some minimum-cost extension
has at most $e$ crossing edges with at least one nonregular
endpoint color, counted over all components. In time
\[
              2^{O(e+e\log(1+p/e))} N^{O(1)}
\]
one can offer sets of at most $e$ edges so that, for one
offer and one minimum extension, each component after their
removal uses at most $q$ colors. At $e=0$ use just the empty
set.
\end{lemma}
\begin{proof}
Work in the current residual graph. A part is a connected
component of a single color. Every part with positive
boundary contains a port. Initially this follows by recoloring
a port-free part to a neighbor's color. Later, edges to
removed parts are already cut, so the same argument applies.

Among nonregular parts with positive boundary take the first
port $a$ in a fixed public order. Let $A$ be its part and
enlarge $A$ to a farthest cheapest connected superset $R$
avoiding all ports outside $A$. Its boundary of size $b$
is important for $a$ with the outside ports as sinks.
Its price is positive because an adjacent different part
contains another port, and $b\le|\partial A|$. Recolor $R$
to the color of $A$, record its boundary and remove $R$
from the residual graph. This replaces at least
$|\partial A|$ old crossing edges by at most $b$. No port
changes color. Edges to earlier removed parts could only be
saved. By optimality all the inequalities are equalities,
so the earlier recorded edges and all the new ones are cut.
The remaining labels are unchanged. The old boundaries
charged in different steps are disjoint subsets of the
initial exceptional edges. Thus $\sum b\le e$. The selected
ports occur in increasing order. A part with no boundary
already fills a connected component. At termination each
remaining connected component has either a single color or
only regular colors.

To find these boundaries, guess one subset $S_0$ of at most
$3e$ ports, marking at most $e$ of them as successive roots
in increasing order. On the covering branch they are the
roots just chosen, and $S_0$ also contains all the witness
sinks of the proof of Lemma~\ref{multi:contacts}, at most
$2b$ per step. At a step reject a missing root. Try all
sink sets among the remaining $S_0$ other than the root.
List important regions of positive cost up to the remaining
budget, discarding duplicates. Record the boundary and
remove the region. Each desired region is found against
its own witness sinks. The algorithm needs no allocation
of sinks to steps.

For the running time, a candidate of boundary $b$ containing
$s$ remaining marked or unmarked ports of $S_0$ is important
against all remaining $S_0$ outside it. A uniform random
subset of the remaining $S_0$ includes its at most $2b$
witness sinks and avoids its $s$ inside ports with probability
at least $2^{-2b-s}$. For every sink choice there are at most
$4^b$ important sides. Thus at most $2^{4b+s}$ distinct
children have these two parameters. Each child consumes
$b+s$ units of the sum of remaining budget and remaining
size of $S_0$. There are initially at most $4e$ units,
and at most $j16^j$ children consuming $j$ units. With
$T(h)$ the maximum number of nodes from $h$ units, this gives
\[
       T(h)\le1+\sum_{j=1}^h j16^j T(h-j),\qquad T(0)=1 .
\]
Since $\sum_{j\ge1}j(16/64)^j=4/9$, induction gives
$T(h)\le 2\cdot64^h$. In particular there are $2^{O(e)}$ nodes. The work at a node is also
$2^{O(e)}N^{O(1)}$. The initial subset guesses cost
$2^{O(e+e\log(1+p/e))}$, proving the bound.
\end{proof}

There is a covered level and guess with \(|S|\le4k/(J_0L)\) such that in the
pushed optimum every cut edge outside \(P_L\) joins two labels of $S$.
The vertices of other labels may still impose many constraints. We retain
their interfaces.

\bsub{Obtain the pieces}

Start with no public separating edges, \(Z_E=\varnothing\). In each zone, a
connected component of \(G-Z_E\), try Step~2 with initial marks the terminals
of $S$ in that zone. If successful, retain its pieces. Otherwise it supplies
\(w+1\) terminals half-linked in that zone, hence half-linked in $G$. The
joint condition supplies a pair among them with \(\lambda\le d\). Take a
corresponding original minimum edge cut and add to \(Z_E\) only its edges
still present \textbf{in this zone}. Retry on the new zones. This increases
the number of zones meeting $S$. Thus

\[
|Z_E|\le d\max(0,|S|-1).
\]

One can skip a branch lacking the cheap pair, or report the witness of the
failed promise. Pair tests are public. The proof needs only the correct guess
and never assumes that low edge connectivity is transitive.

At the end take the disjoint union of the leaf graphs. Mark all copies of the
vertex separators as well as the $S$ terminals. The total number of marked
occurrences is \(O_w(|S|)\), since zones without an $S$ terminal need no
marks. Every leaf has at most $w$. Original terminals outside $S$ are
retained as ports in the next step. Each edge outside \(Z_E\) occurs in just
one leaf.

\bsub{Bound foreign conflicts inside leaves}

In each leaf $J$ the regular labels are the \textbf{true labels on its
marks}, at most $w$. This includes any labels arriving through copied
separator vertices. Let $B$ consist of all vertices in $J$ whose true label
is in $S$ but is absent from its regular labels. No member of $B$ is a copied
vertex or a terminal. In particular every member has only one occurrence in
the disjoint union.

For each regular high label $i$ recolor all of $B$ to $i$ in $G$ from the
original pushed optimum, one experiment per $i$. This is feasible because $B$
has no terminal. Inside $J$ no edge becomes newly cut, since every occurrence
there of a label of $B$ belongs to $B$. The saved edges include all cuts
inside $B$ and all edges from $B$ to label $i$. An increase is possible only
on incident edges of \(Z_E\), because no vertex in $B$ occurs in any other
leaf. Let \(z_J\) count such incidences, with one per endpoint in $B$.
Let $c_J$ count old crossings within $B$ and let $c_{J,i}$
count edges of $J$ joining $B$ to regular high label $i$.
Optimality for this recoloring gives
\[
                c_J+c_{J,i}\le z_J .
\]
If at least one regular high label occurs, summing over these
labels bounds $c_J+\sum_i c_{J,i}$ by $wz_J$. If there is no regular high label, merge the labels of $B$ to any one
when $B$ is nonempty. This gives the same bound for internal cuts in $B$.
Summing uses \(\sum_J z_J\le2|Z_E|\), irrespective of how many separator
vertices were copied.

Remove \(P_L\) from all leaves, in addition to \(Z_E\). The remaining cut
edges all join high labels. Hence at most \(2w|Z_E|\) of them touch labels
outside their leaf's regular set. This is the step that permits an unbounded
number of terminals in one zone.

\bsub{Expose and lift}

On the disjoint union of residual leaves take as ports all marks, all
terminal occurrences and all occurrences of endpoints of \(P_L\cup Z_E\). A
vertex repeated across leaves was already marked in every copy. Thus the port
count is \(O_w(r+|S|+|P_L|+|Z_E|)\). The residual optimum with these fixed
hidden port labels is minimum, since any improvement could be substituted
while fixing every shared vertex and the endpoint labels of public edges.

Apply Lemma~\ref{multi:little} with \(e=\min(k,2w|Z_E|)\) and $q$ equal to
$w$. Every positive-boundary monochromatic part has a port, since changing a
port-free part to the label of a neighbor would save an edge. No push changes
any port. Treat a component with no marks and a single label as already
finished. The selected additional edges $Y$ bring each remaining connected
component down to at most $w$ labels.

Split each leaf along the connected components remaining
after also removing $Y$. Keep every vertex of such a component,
including any isolated port. Give the endpoints of $Y$ new
ports when necessary. The set of edges put aside is
$P_L\cup Z_E\cup Y$. Its size and the total number of ports
are linear for fixed choices of the constants below. On a
covering branch we have an optimum using at most $w$ labels
in each resulting piece.

Apply Theorem~\ref{edge:nested} to the disjoint union with all
port occurrences named, as in Step~3. For coverage, take the
partition of the ports by the optimum labels within each
piece. Any cheaper completion with these pins would extend to
a cheaper global solution. Indeed, restore the labels at
each port, identify the copies and keep the old decisions on
the edges put aside. The price is the sum of the new internal
prices and the old price on these edges. Thus some list, with
$P_L\cup Z_E\cup Y$ appended, contains a global optimum.

\bsub{Total work}

The log cost of guessing $S$ is $O(h+h\log(1+r/h))$.
The port count is $p=O_w(k(1+d+L4^L))$ and the exceptional
budget satisfies $e\le 8wdk/(J_0 L)$. By monotonicity of
$x\log(1+p/x)$, Lemma~\ref{multi:little} costs, apart
from polynomial factors, an exponent
\[
 O_{w,d}\left(\frac{k}{J_0L}\big(1+\log(J_0+2)
                 +\log(L+2)+L\big)\right)
     =O_{w,d}\left(k\,\frac{\log(J_0+2)}{J_0}\right).
\]
Use the zero convention if $e$ or $h$ vanishes. This also
bounds the guesses of $S$. First take $J_0$ to be a large
constant for the desired rate. The public pool and all ports

then have a fixed linear bound in $k+1$. Only now choose
the level $j=\lceil\delta s\rceil$ in Theorem~\ref{edge:nested}
for the resulting scale $s=k+\#\{\text{ports}\}+1$. This
proves Proposition~\ref{edge:zones}. A failed decomposition
can instead exhibit $w+1$ half-linked terminals for which
every pair has edge connectivity greater than $d$.

\bstep{M06}{5}{A stronger test using mixed cuts}

We can require still more of the obstruction. Fix an integer \(D\ge1\). At a
set $U$ of vertices consider the following property for every two disjoint
$a$-subsets $A$ and $B$ of $U$. There must be \(Da\) paths from $A$ to $B$,
allowing each vertex on at most $D$ paths including endpoints and each
physical edge on at most one. Parallel edges are distinct. We call this the
\textbf{capacity test}. It suffices to exclude a configuration with all three
features.

\bpoint{1.}{A set $U$ of \(w+1\) vertices passes the capacity test in $G$.}

\bpoint{2.}{There are vertex-disjoint paths from $U$ to a set $R$ of \(w+1\) terminals, allowing paths of length zero.}

\bpoint{3.}{Every pair of terminals in $R$ has edge connectivity greater than $d$ in $G$.}

Under this exclusion the conclusion of
Proposition~\ref{edge:zones} holds with constants also
depending on $D$. Indeed the capacity test implies ordinary
full vertex linkage on $U$. Divide the flow by $D$ and use integrality for
unit vertex capacities. Concatenating with the paths to $R$ as in Step~2
proves that $R$ is half-linked. Thus exclusion of the earlier joint
obstruction implies exclusion of this stronger one.

\bsub{Split or certify}

In Step~2 replace the full linkage tests on a probe $U$ by the capacity test
in the current graph $J$. Split vertices into input and output with forward
capacity $D$ and unlimited reverse capacity. Use both directions of each
physical edge from output to input with unit capacity. Attach an unlimited
source to inputs of $A$ and outputs of $B$ to an unlimited sink. A capacity
above the sum of all finite capacities suffices for unlimited arcs. An
integral maximum flow gives the stated paths after cancelling cycles.
Opposite uses of the same undirected edge can be cancelled with one unit from
each endpoint's forward gate, so physical capacity is respected. Conversely
such paths supply a flow.

If a test fails, a minimum cut gives a partition \(L,Z,R'\) of the current vertices, with $A$ in \(L\cup Z\) and $B$ in \(R'\cup Z\), and

\[
D|Z|+|E_J(L,R')|<Da.
\]

The unlimited back arcs prohibit a vertex output on the source side with its
input on the sink side. The split gates are $Z$. Place the crossing edges
\(E_J(L,R')\) in the public pool and then do the vertex split on $Z$. Both
sides have a probe mark and \(|Z|<a\). All mark counts and potentials in
Step~2 continue to hold.

For the linkage invariant, take the maximum flow witnessing the minimum cut.
Every forward cut arc is saturated and no flow goes backwards across it. In
particular $D$ units leave each vertex of $Z$ toward $B$, staying on the sink
side after crossing its gate. A vertex in $B$ can supply a trivial suffix.
Divide these suffix flows by $D$. They give a fractional linkage of value
\(|Z|\) from $Z$ to $B$ in \(R'\cup Z\) with vertex capacities one, including
endpoints. Integral flow gives that many disjoint paths. As every source is
used, none passes through another vertex of $Z$. These are precisely the
paths needed for the left child. Reverse the prefixes for the other child. At
a successful probe the inherited linkage therefore provides the terminal set
required in item 2.

\bsub{Accounting when the edge and vertex cuts interact}

In each zone of Step~4 try this mixed decomposition. If it produces a probe
and terminal set, check \textbf{those terminals} for a cheap pair in the
original graph. If there is none, we have the displayed configuration.
Otherwise discard all tentative mixed splits in that zone, separate the cheap
pair in the unsplit zone and retry on the resulting components.

Keep just the mixed crossing edges of completed decompositions. There are at
most \(|S|\) final internal split nodes by the leaf bound and at most
\(D\lfloor(w+1)/2\rfloor\) such edges per split. Including the permanent
cheap cuts, the public edges used for the splitting now satisfy

\[
|Z_E|\le (d+D\lfloor(w+1)/2\rfloor)|S|.
\]

The leaf recoloring argument in Step~4 only needs that every unmarked vertex
occurs once and every unassigned edge lies in \(Z_E\). These properties
persist. Each new public edge contributes at most two endpoints to the
foreign-conflict charge, and repeated endpoints are already marks. The same
sparse boundary and rate proofs apply. Tentative failed attempts add
polynomial work.

\closingpiece{254pt}
\bsub{An example beyond both earlier tests}

Suppose removing some $b$ vertices leaves maximum degree at most \(\Delta\),
counting multiplicities. Fix \(w\ge\max(2,3b+1)\) and \(D>(b+1)\Delta\). From
any \(w+1\) vertices choose disjoint $A$ and $B$ of size \(b+1\) outside those
$b$ vertices. Separate them by taking the $b$ vertices and every remaining
edge incident to $A$. Its mixed price is at most \(bD+(b+1)\Delta<D(b+1)\).
Thus item 1 already fails. The algorithm needs only the bounds. The $b$
vertices need not be supplied.

For a strict distinction take an $n$-by-$n$ grid with the top row as
terminals and add a common hub with $M$ parallel edges to each terminal.
Every terminal pair has edge connectivity at least $M$. The entire top row is
half-linked. For any two disjoint equal subsets pair the selected columns
arbitrarily, send each pair vertically to its own grid row, across, and back
up. Every vertex is used by at most one vertical and one horizontal route.
Thus any vertex separator has at least half the number of routes. Both $n$
and $M$ may grow without bound. Removing the hub leaves maximum degree four,
so the mixed construction applies with \(w=4,D=9\). Subdividing every parallel edge once also works. After
removing the hub, a terminal then has $M$ new pendant neighbors,
so the degree argument alone no longer applies. If a probe of five vertices contains a subdivision vertex,
its two incident edges violate the capacity test for $a=1$.
Otherwise choose two disjoint pairs of probe vertices outside
the hub. Delete the hub and cut all grid edges incident
to the first pair. The remaining subdivision vertices are
leaves and cannot reconnect the pairs. The mixed price is at
most $9+8<18$.

\end{prooftext}
\clearpage
\unit{multicut}{Multicut and polynomial Turing kernels}
\begin{flowproof}

The \emph{supply graph} is undirected. A request is a pair
of vertices to disconnect. Requests do not create supply edges.
Edge Multicut pays for deleted edges and Vertex Multicut pays
for vertices from a specified eligible set. All prices are one,
and deleting an endpoint satisfies its requests. Throughout this
section $k$ bounds the total price.

A polynomial parameter transformation is a polynomial-time
many-one reduction with output parameter polynomial in the old
parameter. We use the characterization of $\wk$ by reductions
to Clique parameterized by $q\lceil\log(n+2)\rceil$, where
$q$ is the clique order and $n$ the number of input vertices
\cite{mc:1}. Recall the oracle convention of
Section~\ref{conv:outputs}. A polynomial Turing kernel has
polynomial host time and query length and parameter polynomial
in $k+1$.

\begin{theorem}[Arbitrary requests]\label{mc:classification}
Edge Multicut and Vertex Multicut parameterized by the
cut budget are $\wk$-complete under polynomial parameter
transformations. Each has a polynomial Turing kernel if and
only if Clique has one for the parameter $q\lceil\log(n+2)\rceil$.
An effective deterministic $2^{o(k)}N^{O(1)}$ algorithm for
either problem implies $\fastbar$.
\end{theorem}
The edge hardness holds even for a simple bipartite graph of
internally disjoint paths between two hubs, with a perfect
matching of requests on the internal vertices. Cutting a
reference path selects a row of a table. Two further paths
per bit allow comparisons between selections. The budget is
$O(q^2\log(n+2))$. For the reverse reduction we describe the
surviving components by intervals of a preorder. In the vertex
case one interval may contain many detached subtrees.

\begin{theorem}[A supplied cycle of pieces]\label{mc:cycle}
Fix $c\ge1$. Replace each edge of a cycle of $m\ge3$ distinct
vertices by a connected two-terminal graph, with disjoint
interiors. Suppose this decomposition is supplied and each
piece contains at most $c$ internal vertices occurring in
requests. Edge Multicut on these graphs has a nonadaptive
polynomial Turing kernel in $k$, with
$O_c((m+1)(k+1)^3)$ queries. A deterministic polynomial
compression would imply $\compbar$, already for $c=1$.
\end{theorem}
Sections~\ref{mc:sec:8} and~\ref{mc:sec:9} give the algorithm
and the query count. Section~\ref{mc:sec:10} proves the
compression implication. The distinction between the request count and
the deletion budget matters here. Counting the number $r$ of
requests as a parameter gives an ordinary Edge Multicut kernel
with $O(r^5 k^6)$ vertices and edges~\cite{em:kernel} for
positive $r,k$.

Theorem~\ref{mc:classification} uses arbitrary requests. For
Protected Vertex Multiway Cut all pairs of terminals must be
separated. Sections~\ref{mc:sec:10}--\ref{mc:sec:12} treat
this case separately.

\section{One cut chooses a row}\label{mc:sec:1}
Use common hubs \(L,R\) and request their separation. All paths have disjoint
interiors. Take a table with \(m\ge2\) rows and \(w\ge1\) bits per row.
Repeat a row if necessary. A reference path \(q_0=R,\ldots,q_m=L\) selects
row \(s\) when its sole cut is at step \(s\), between positions \(s-1\) and
\(s\).

For each column and each value \(h\in\{0,1\}\) add the path
\[
               L,\ p_{h,0},\ p_{h,1},\ldots,\ p_{h,m},\ R.
\]
Keep step \(j\) between consecutive \(p\)'s exactly when that row has value
\(h\). Otherwise identify its two positions. Always keep the two attachment
edges. Make requests \(p_{h,j}q_j\) for \(0\le j\le m\), and compare the two
first positions to each other and the two last positions to each other.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\def\cut#1#2{\draw[coral,line width=1.35pt] (#1-.067,#2-.116)--(#1+.067,#2+.116);}
\def\point#1#2#3{\fill[#3](#1,#2) circle (3.4pt);}
\node[anchor=west,font=\small\bfseries,text=ink] at (0,3.44) {Row 3 selected};
\foreach \x/\j in {4/0,5.75/1,7.5/2,9.25/3,11/4}{
  \node[text=slate] at (\x,3.44) {\(\j\)};
  \draw[densely dashed,mist] (\x,2.93)--(\x,.1);
}
\node[anchor=west,text=slate] at (0,2.68) {Reference};
\node[anchor=west,text=slate] at (0,1.52) {Value 1};
\node[anchor=west,text=slate] at (0,.36) {Value 0};
\draw[blue,line width=1.1pt] (4,2.68)--(8.25,2.68);
\draw[sea,line width=1.1pt] (8.5,2.68)--(11,2.68);
\foreach \x in {4,5.75,7.5}{\point{\x}{2.68}{blue}}
\foreach \x in {9.25,11}{\point{\x}{2.68}{sea}}
\cut{8.375}{2.68}
\node[blue,left] at (3.88,2.68){\(R\)};
\node[sea,right] at (11.12,2.68){\(L\)};
\draw[sea,line width=1.1pt] (3,1.52)--(8.25,1.52);
\draw[blue,line width=1.1pt] (8.5,1.52)--(12,1.52);
\draw[sea,line cap=round,line width=6.8pt] (4,1.52)--(5.75,1.52);
\draw[blue,line cap=round,line width=6.8pt] (9.25,1.52)--(11,1.52);
\point{7.5}{1.52}{sea}
\cut{8.375}{1.52}
\node[sea,left] at (3,1.52) {\(L\)};
\node[blue,right] at (12,1.52){\(R\)};
\draw[slate,line width=1.05pt] (3,.36)--(3.39,.36) (3.61,.36)--(11.39,.36) (11.61,.36)--(12,.36);
\draw[slate,line cap=round,line width=6.8pt] (5.75,.36)--(9.25,.36);
\point{4}{.36}{slate}\point{11}{.36}{slate}
\cut{3.5}{.36}\cut{11.5}{.36}
\node[sea,left] at (3,.36) {\(L\)};
\node[blue,right] at (12,.36){\(R\)};
\end{tikzpicture}
\caption{A column with entries $0,1,1,0$. A thick stroke
represents one vertex shared by several positions. Slashes
mark deletions and the dashed guides align requests with
the reference. The two hub components are labeled $L$ and
$R$. The detached third path is private.}\label{mc:table-figure}
\end{figure}

\begin{lemma}[The price of one row]\label{mc:table-price}
Every table costs at least $1+3w$. At equality there is a
unique cut step $s$ on the reference path. In each column
exactly one bit path has its first position connected to $L$,
and its value is the bit of row $s$. Every row can be realized
at this cost.
\end{lemma}
\begin{proof}

Every path must be cut. A bit path cut once must retain both attachments, by
the requests at \(0,m\). Both bit paths cannot pay only one, as their first
positions would meet at \(L\). At price three one is cut internally and both
attachments of the other must be lost, by the first and last comparisons. If
the internal cut is at \(s'\ne s\), position \(\min(s,s')\) meets its
reference at the same hub. Thus \(s'=s\), a step present only for the correct
value. Conversely these cuts realize any row. The detached path is private
even for a constant column.
\end{proof}

\section{From Clique to a cut with a unit gap}\label{mc:sec:2}

To equate two displayed bits, request separation of the first position for
value zero in one pair from the first for value one in the other, and
conversely. At the tight price these two requests forbid exactly unequal
bits. Only the selected first positions meet at \(L\). The others lie in
distinct private components.

\lab{Construction.} Take a simple \(n\)-vertex graph and \(2\le q\le n\),
handling trivial inputs separately. Let \(\ell=\lceil\log_2 n\rceil\) and
assign distinct \(\ell\)-bit vertex codes. For each pair of clique positions
\(i<j\) make a table of width \(2\ell+1\).
\begin{itemize}
\item For each ordered orientation \((u,v)\) of an edge, list their two codes followed by a zero flag.
\item Add an all-zero pair of codes with a one flag as a fallback. Duplicate it if it is the only row.
\end{itemize}
Equate consecutive occurrences of each position bit and of the common flag
across the tables. In the first table request separation of \(L\) from the
first position for flag value one. Set
\[
                       K=\binom q2(1+3(2\ell+1)).
\]

\lab{Correctness.} At budget \(K\), every local lower bound is tight. All
flags are zero, and the tables agree on the code at each position. Each pair
certifies an edge. Absence of loops enforces distinct vertices. A clique
conversely gives all the rows and a cut of size \(K\).

Choose all fallback rows instead. In just the first table, detach both ends
of the previously active flag path in place of its single internal cut. Its
interior contains no request to itself. This removes the violation at \(L\)
without introducing a conflict. The explicit cut has size \(K+1\), even on
no-instances. The graph has \(O(q^2(1+|E|)(1+\log n))\) vertices, edges and
requests.

\lab{Turing kernels.} Clique with parameter \(q\lceil\log_2(n+2)\rceil\) is \(\wk\)-complete \cite{mc:1}. The construction gives the hard direction for edges.
For Vertex Multicut subdivide every supply edge once and allow
only the subdivision vertices to be deleted. Paths contract
and expand exactly under the corresponding choices, so the
budget does not change. Sections~\ref{mc:sec:3} and~\ref{mc:sec:4} give the reverse. To transfer a Turing kernel, first reduce the input to the
problem with a kernel. Translate each of its short oracle queries
back with the reverse transformation. The first transformation
bounds the kernel parameter by a polynomial in the original
parameter. Each reverse transformation has polynomial running
time in the short query length, so all translated queries
remain short. The same reasoning works in the opposite direction.

\lab{Time.} Write \(K\le h(q)\log_2(n+2)\) for computable \(h\). Requesting
rate \(1/h(q)\) of an effective subexponential algorithm would solve Clique
in \(f(q)n^{O(1)}\) time. The effective threshold is absorbed into \(f(q)\),
as in \cite{logclique}. The analogous randomized implication yields
randomized FPT.

\section{Encoding an edge cut by intervals}\label{mc:sec:3}

Discard requests between components. Join components by a path through one
representative of each. No new simple path joins two vertices of an old
component. Reject self-requests. Cap the budget by the edge count.

\lab{A short description.} For a feasible cut of size at most \(k\), color
each component left after the cut with its own color in \([k+1]\). Only
deleted edges can have ends of different colors. A full traversal of a
spanning tree changes color at most \(2k\) times, as each tree edge is used
twice. Preorder is a subsequence.

Thus $2k+1$ consecutive intervals suffice. Conversely, for a
coloring $\chi$ we need only check
\[
       \chi(u)\ne\chi(v)\quad(uv\text{ requested}),\qquad
       \sum_{uv\in E}[\chi(u)\ne\chi(v)]\le k .
\]
Deleting the bichromatic supply edges then separates every
request. A color class need not be connected.

\lab{Local tables.} Use \(2k+1\) interval variables. Each value specifies the
two boundaries and a color. Allow empty padding. Consecutive comparisons and
end conditions require an ordered partition. Forbid any request within one
interval. For each pair of intervals in a fixed order perform a check.
\begin{itemize}
\item At equal colors forbid requests between the intervals. The price increment is zero.
\item At different colors add the number of edges between the intervals, counting multiplicity.
\end{itemize}
Use running totals from zero through \(k\), starting at zero. Each check uses
at most four variables, two intervals and two totals. Its allowed tuples can
be tabulated in polynomial time by scanning the graph and demands. There are
\(O((k+1)^2)\) tables on domains of size polynomial in \(N\).

\lab{Clique.} Make one part per table with one vertex per allowed tuple. Join
vertices of different parts if their tuples agree on every common variable. A
clique of order the number of parts is exactly a compatible choice of rows,
hence a solution. The Clique parameter is \(O((k+1)^2\log(N+2))\).

\lab{Removing the input length.} When \(k^3\le\log_2(N+2)\), solve directly
by the \(2^{O(k^3)}N^{O(1)}\) algorithm of Marx and Razgon \cite{mc:4} and
emit a fixed yes or no instance. This branch is polynomial in \(N\). In the
other branch the target parameter is \(O((k+1)^5)\). All polynomial exponents
are absolute.

\smallnote{The restricted parallel-path language is also an admissible oracle
target. A reduction on every short query goes back through the Clique
construction. It can include the promised cut of size \(K+1\).}

\section{Grouping whole subtrees}\label{mc:sec:4}

A vertex cut of size one can leave arbitrarily many components. To encode
arbitrary demand pairs, fix an undirected DFS tree on the connected instance,
joining components as in Section~\ref{mc:sec:3}. Each edge has
ancestor-comparable ends. A subtree is one preorder interval. Pay for
self-requests if permitted, rejecting otherwise.

\lab{Description of a solution.} Delete \(X\) with \(|X|\le k\) from the
tree. Call a tree component active if it contains the root or a surviving
parent of a deleted vertex. There are at most \(k+1\) such components. Each
consists of a subtree with holes at the first deleted vertices below its top.
There are at most \(k\) holes in total. Use at most \(2k+1\) active intervals
and color them by the actual surviving graph components that meet them.

Every remaining tree component is the full subtree at a child of a deleted
vertex. At each deleted parent group consecutive such children. There are at
most \(2k\) groups. Each parent contributes at most one plus the number of
child subtrees containing deletions. Charge each such subtree to a first
deleted descendant whose closest deleted ancestor is this parent. The charges
are distinct. With the \(k\) singleton payments this gives at most \(5k+1\)
slots.

\lab{Verification.} Guess an ordered partition by slots of these three types.
A group is specified by one parent and a consecutive range of children. Check
eligibility and running costs. Call the full subtrees in groups private. They
are disjoint and incomparable, so no supply edge joins two of them. A private
subtree touches an active interval if there is an edge between them.
\begin{enumerate}
\item Force equal colors across adjacent active intervals and on all active intervals touched by a common private subtree.
\item Reject requests inside one private subtree or between equal-colored active intervals, including within one interval.
\item If a request joins an active interval to a private subtree, forbid that subtree from touching any active interval of the first color.
\item For requests between two different private subtrees, forbid them from
touching respective active intervals of equal color. Allow the two subtrees
to belong to the same group.
\end{enumerate}
Each predicate takes at most four slots. A whole group can be scanned to
tabulate each tuple. A touched subtree inherits one color and an untouched
one gets a fresh distinct color. All surviving edges agree and all surviving
requests disagree. The true solution supplied the converse.

There are $O((k+1)^4)$ tables. The reduction to Clique
uses the same cutoff as Section~\ref{mc:sec:3} and in the
large-budget case has parameter
\[
           O((k+1)^4\log(N+2))=O((k+1)^7).
\] For that cutoff replace protected vertices by \(k+1\) copies, use complete
adjacencies between copies and request all pairs of endpoint copies. Some
copy always survives. Thus a solution of the expanded
instance gives one in the original by keeping one surviving
copy of each protected vertex. Conversely copying a protected
vertex cannot join two old components. This completes the
proof of Theorem~\ref{mc:classification}.
\section{A matching on the internal vertices}\label{mc:sec:5}

We can keep the parallel supply paths while making the requests a perfect
matching on their internal vertices. Let \(A\) count tables and \(D\) their
column occurrences. In addition to \(K_0=A+3D\), budget one cut for each of
\(g=K_0+2\) guards. Write \(K=K_0+g\) in this construction.

\lab{Guards.} Each guard is an \(L,R\) path with a request between two
consecutive internal vertices \(u,v\). Insert fresh left copies between
\(L,u\) and right copies between \(v,R\) as needed. With one cut the copies
stay at the indicated hubs. If the hubs meet, every guard must pay at least
two, and \(2g>K+1\). Give every column two private guards. One supplies right
copies for both initial comparisons and one left copies for both final
comparisons. A further guard supplies a left copy for the flag prohibition.

\lab{Distinct comparisons.} On the reference path from \(R\) to \(L\),
replace each internal logical position \(j\) by one group containing two
vertices per bit path, all the early vertices followed by all the late ones.
Each bit path has a separate vertex for each of its reference comparisons,
paired by a request, plus the guard comparisons at \(0,m\).

For value \(h\), group the comparison vertices by the number of entries equal
to \(h\) through row \(j\). Along the bit path from \(L\) to \(R\) use
increasing group order and \emph{decreasing reference order within a group}.
The logical zero comparison comes last in its group and the final comparison
first in its group. Prepend a first vertex, then one signal vertex per
consistency or flag incidence. Append a last vertex. Compare first vertices
across the two paths, and last vertices likewise. All requests now have
separate endpoints.

\lab{Budget.} Each pair and its two guards cost at least five. If both bit
paths cost one, the first comparison puts one entire interior at \(R\), and
the last comparison puts the other entirely at \(L\). Each of the two private
guards must now cost at least two. This would cost six. Hence at equality all
guards and references pay one. The active bit path's initial and final
comparisons force its prefix at \(L\) and its last vertex at \(R\). Both
attachments of its companion must be cut.

\lab{Synchronization.} On one group of the active path the required opposite
states, read in reverse reference order, have form \(R^*L^*\). The path
itself has form \(L^*R^*\). Thus the group is constant. For each logical
position the active early-late pairs span a common point of the reference
group, so all see the same state. For each logical position $j$, let $a_j$ be
the hub
seen from the active comparison copies in its reference
group. The common sequence is
\[
        (a_0,\ldots,a_m)
          =(\underbrace{R,\ldots,R}_{s},
              \underbrace{L,\ldots,L}_{m+1-s})
\]
for a unique $s\in\{1,\ldots,m\}$. On an active bit path
the hub at each position must be the opposite one. A
change between positions $s-1$ and $s$ is possible only
between two different groups, exactly when the row has
the indicated value. Conversely cuts between the corresponding groups realize any row. The same fallback construction gives \(K+1\).

\section{Planarity and small degrees}\label{mc:sec:6}

\lab{Bipartite paths.} Orient each path from \(L\) to \(R\) for the
description. Replace every internal vertex in Section~\ref{mc:sec:5} by two
consecutive copies. Replace each request by the two corresponding pairs. All
paths now have odd length, the matching covers all internal vertices and no
requested pair is adjacent. Old cuts lift between groups. Conversely select
first copies as representatives. Cut an old edge if the segment between its
representatives contains a cut. The segments are edge-disjoint, and an old
violation would lift. The graph loses all cycles on deleting one hub.

\lab{Subcubic Edge Multicut.} As a separate restriction, start before
doubling. Replace each hub of degree \(r\) by an \(r\times r\) grid with one
attachment atop each column. Split every cell into adjacent vertices carrying
the north and west connections at one, the south and east at the other. Each
row and column uses the joining edge. Use opposite attachment orders at the
two grids to keep planarity.

If \(j<r\) grid edges are cut, some row and at least \(r-j\) columns are
intact. All intact columns thus meet one common component. Pay in the old
graph for the attachments of damaged columns. If \(j\ge r\), pay for every
attachment. An old path through a hub now routes through the retained
columns, proving soundness. Old cuts lift on their original edges. Subdivide
edges once for bipartiteness. The grids add \(O(K^2)\) vertices.

\lab{Subcubic Vertex Multicut.} In the last edge instance each requested
point has degree two. Split each into two consecutive copies on its corridor,
requesting the corresponding pairs. Subdivide every edge once more. Make one
deletable site per edge, joining incident sites, and one demand vertex per
requested copy adjacent to its two incident sites. Request the corresponding
demand pairs. The graph is planar by drawing triangles locally at
degree-three vertices and second two-edge routes alongside the links at
requested copies. The extra subdivision gives maximum degree three.

A cut of old edges gives a vertex cut at the corresponding sites. Conversely,
for each old pair select a common index for which both demand vertices
survived. When neither index works, two demand vertices of that pair were
bought. Reserve these units to isolate one old degree-two endpoint. Use the
selected copies as representatives, choosing arbitrarily for reserved pairs.
The segments realizing the old edges are edge-disjoint.
If $p$ old pairs were reserved and $s$ edge sites were
deleted, the projected edge cut costs at most $2p+s$.
This fits the budget since requests form a matching and
each reserved pair used two distinct deleted demand vertices. Remaining
violations would lift via incident sites between surviving demand vertices.
This also proves correctness with protected demand vertices. Subdivide the
final supply edges for bipartiteness. A payment on a subdivision can move to
an eligible end since every edge has one.

\section{Two vertices away from disjoint paths}\label{mc:sec:7}

We give a separate restriction with all vertices eligible. The supply graph
is planar and bipartite, has a matching of requests, and deleting the same
two hubs leaves a disjoint union of paths. The high-degree hubs require a
proof that a solution cannot simply delete them.

Start with the undoubled paths of Section~\ref{mc:sec:5}. For each old
internal vertex use three consecutive copies. For every old request \(xy\)
use the three requests \(x_i y_i\), \(i=1,2,3\). Give each old edge a fresh
subdivision vertex, called a gate. On each path oriented from \(L\) to \(R\),
let \(l,r\) be its first and last gates.
\begin{enumerate}
\item On each reference and guard path request separation of \(l,r\).
\item On each bit path insert a fresh vertex \(d\) immediately after \(l\) and request separation of \(d,r\).
\item For the two bit paths of each occurrence link their first gates \(l_0,l_1\) through one new vertex on a two-edge path. Request separation of \(l_0,l_1\).
\end{enumerate}

\boxnote{The indicated paths for the extra requests are vertex-disjoint. They number
\[
                           A+g+2D+D=K.
\]
An affordable solution must hit each exactly once. Neither hub can be
deleted. The two-edge path in item 3 must lose one first gate since its ends
still have the common neighbor \(L\).}

At most one copy of any old internal vertex is lost. Each old pair therefore
has a common index with both copies present. Choosing this index yields
representatives consistently because the old requests were a matching.
Project to an old edge cut by charging segments between representatives that
lost a vertex. The segment interiors are disjoint. Any old violation would
lift along the original corridors.

Conversely delete the gates of a canonical edge solution. On active bit paths
the internal step meets the added request, and on a detached path the last
gate is gone. Every pair loses a first gate, so no added path can create a
new connection. The reference and guard paths each pay once. This also
realizes the supplied cut at \(K+1\).

Arrange paired paths consecutively to give the extra links a planar drawing
near \(L\). Add one padding vertex within the mandatory portion of a path if
needed to make every \(L,R\) path even. All extra links have length two
between neighbors of \(L\). Deleting \(L,R\) leaves individual paths and
pairs joined at their ends. All nonhubs have degree at most three.

\smallnote{For protected endpoints one can instead add the redundant hub
request in Section~\ref{mc:sec:5} and subdivide each edge once. Every
original vertex is a request endpoint. Deleting subdivision sites implements
the original edge cuts.}
\section{Edge Multicut on a cycle of pieces}\label{mc:sec:8}

We prove Theorem~\ref{mc:cycle}. Call the $m$ vertices
of the supplied cycle \emph{ports} and order its pieces
clockwise. Each piece meets the others only at its two
ports. At most $c$ of its internal vertices are request
endpoints. Requests across the cycle are unrestricted.
Treat $k+1$ as infinity, saturating all sums at that value.
We may cap $k$ at the number of edges and reject self-requests.

\lab{One common vertex.} First consider pieces meeting only at \(z\). An
endpoint is exposed if connected to \(z\). If a private endpoint has requests
into more than \(k\) other pieces, require its separation from \(z\) and
remove those cross requests. Otherwise exposing it would force payment in
more than \(k\) pieces. This rule preserves all answers up to \(k\).

At most \(k\) pieces can have local requests, including requirements to \(z\). Make a simple graph on pieces, joining two when a cross
request between them remains. Its degree is at most $ck$.
In each adjacent pair at least one piece must pay, since
otherwise both endpoints reach $z$. Thus the paying pieces
are a vertex cover of size at most $k$. Take a maximal
matching $M$ and reject if $|M|>k$. Its endpoints touch
every edge, so the number of nonisolated pieces is at most
\[
           \sum_{v\in V(M)}(1+\deg v)\le 2k(1+ck).
\] Omit all pieces without local or cross requests. The number of distinct
endpoints left is polynomial in \(k+1\). Apply the polynomial kernel by
budget plus request count \cite{em:kernel} before asking the price
thresholds.

\lab{States on the cycle.} A piece is split when its two ports are in
different surviving components. There are either no splits or at least two.
In the latter case the connected port classes are exactly the consecutive
runs between split pieces. For a split piece allow each of its named private
vertices to attach to the left port, the right port or neither. To price a
state, keep private demands, separate the ports and forbid each disallowed
attachment. At most \(3^c\) states require queries on a piece. A permission
need not be used.

\lab{Run price.} Given consecutive splits and their states, identify all
intervening ports to a common vertex \(z\). Keep intervening pieces. An
outside endpoint allowed to attach at either incident boundary port now
stands for \(z\). Keep all requests whose two ends are represented here,
rejecting a self-request at \(z\). Use the common-vertex procedure. With no
splits identify every port in one call.

\step{Combining the prices}
Let $\sigma$ specify the attachment permissions of a split
piece $i$ and let $c_i(\sigma)$ denote its price. For successive
splits $(i,\sigma)$ and $(j,\tau)$, write
$h(i,\sigma;j,\tau)$ for the price of the intervening run.
The pieces $i,j$ themselves are excluded from this run. An
optimum with at least two splits witnesses all these local
conditions by using its actual attachments. Conversely split
cuts prevent passage between runs, and actual attachments
are subsets of the permissions. Any forbidden connection
would lie in a split piece or project to one identified run.
Both are excluded.

Try each first split and its state. Unroll the cycle once
from there, with the same split and state at the far end.
For later positions set
\[
     F(j,\tau)=\min_{i<j,\sigma}
       \bigl(F(i,\sigma)+c_i(\sigma)+h(i,\sigma;j,\tau)\bigr).
\]
Start at zero at the chosen split and allow no direct move
from that copy to its final copy. Each split price is charged
on departure, hence once. Compare the least complete tour
price with the no-split price. Even though a dynamic program
uses the answers, all $O_c((m+1)^2(k+1))$ local threshold
queries can be prepared in advance. We next reduce their
number by reusing most run prices.

\section{Reusing prefix prices}\label{mc:sec:9}

The cycle kernel can be made nonadaptive with only \(O_c((m+1)(k+1)^3)\) queries. The time spent outside the oracle may still be quadratic in \(m\).

\lab{Scan from one endpoint.} Fix a first split and its state. Number the
other pieces \(1,\ldots,m-1\) in forward order. A full prefix \(P_j\)
identifies all ports through piece \(j\), starting with the first split's
right port and its allowed right attachments. Include pieces 1 through \(j\)
as nonsplit pieces and all requests whose endpoints have appeared.

Stop before the first self-request at the identified hub, more than \(k\)
pieces with local requests, or a greedy matching of more than \(k\) cross
requests on disjoint pieces. These are persistent obstructions. Let \(P_t\)
be the last prefix before failure. If the initial prefix fails there is no
transition. Only the possible next split \(t+1\) needs an additional test
beyond \(t\).

\lab{One set for all shorter prefixes.} In \(P_t\), put all pieces with local
requests and the endpoints of a maximal matching into \(C\), so \(|C|\le3k\).
Every cross request meets \(C\). For each private endpoint in \(C\), add the
first \(k+1\) distinct outside pieces with a partner of that endpoint, or all
if there are fewer. Call the resulting set \(D\). Then
\[
                      |D|\le3k+3kc(k+1).
\]
In every shorter prefix an omitted demand can be ignored. If its end in \(C\)
were exposed, there would already be \(k+1\) earlier retained pieces each
requiring payment. Leave omitted pieces uncut.

\boxnote{For a next split \(j\le t\) outside \(D\), every state gives the
same intervening run price as \(P_{j-1}\). Any newly attached endpoint in
\(j\) only meets partners in \(C\) already forced away from the hub by their
earlier partners. Piece \(j\) has no local conflict in \(P_t\).}

Test directly at the special indices in \(D\). A reduced full prefix changes
only when a member of \(D\) enters or an endpoint in \(C\) first acquires a
request to an identified port. The latter happens at most \(3kc\) times after
duplicate removal. There are \(O_c((k+1)^2)\) different prices needed per
starting position and state. Scan all thresholds, giving the claimed bound.
Selection of these questions requires no answers. In total
there are $O_c(m+1)$ starting positions and states, at most
$O_c((k+1)^2)$ distinct instances for each, and at most
$k+1$ thresholds per instance. This proves the query bound
in Theorem~\ref{mc:cycle}.

\section{Query counts and all-different cuts}\label{mc:sec:10}

\lab{Why many questions may be essential.} An ordinary deterministic
polynomial compression of the cycle class would give \(\np=\cnp\). In the
OR-composition of Cygan et al.\ \cite{mc:5}, each three-terminal instance is
a two-port piece. Its third terminal is its only internal request endpoint.
Connecting bundles are further pieces with none. Thus the construction
already lies in the class of Section~\ref{mc:sec:8} at \(c=1\). Apply the
deterministic compression theorem \cite[Theorem~3]{fg}. This class is
NP-complete by repeating a single source a constant number of times, so small
queries can also be reduced back to the restricted language.

For the unrestricted hardness of Sections~\ref{mc:sec:2}
and~\ref{mc:sec:5}--\ref{mc:sec:7}, take \(t\) Clique inputs of maximum
length \(s\). Pad targets to a common order by adding universal vertices
within each input. Their disjoint union is a yes-instance exactly when one
input is. The tables list only actual edges, and hence the output length is
\(t\,\mathrm{poly}(s+1,\log(t+2))\), with \(K=\mathrm{poly}(s+1,\log(t+2))\).
The same estimates hold in the cycle construction \cite{mc:5} after grouping
by budget and terminal degree into polynomially many groups.

A polynomial Turing kernel with \(O(N^{1-\eps}(k+1)^{O(1)})\) queries would
therefore give an oracle OR-distillation of total length
\(O(t^{1-\eps/2}\mathrm{poly}(s+1))\). By \cite{mc:7}, this implies
\(\np\subseteq\cnp/\mathrm{poly}\). This separate lower bound is compatible
with the polynomial query counts in Sections~\ref{mc:sec:8}
and~\ref{mc:sec:9}.

\lab{Protected Vertex Multiway Cut.} Here all pairs of protected terminals
must be separated. Arbitrary comparisons between paths are unavailable.
Membership in \(\wk\) is known \cite{mc:8} and a deterministic
quasipolynomial kernel is known \cite{mc:9}. Neither gives the reverse
reduction needed for the same hardness statement.

\paragraph{Few exceptional deletions.}
A \emph{junction} is a deleted vertex whose surviving neighbors
have at least three distinct component labels. Assign to each
component containing a terminal the label of that terminal.
Other components may be given any one label. Suppose some colored
minimum has at most $b$ junctions in total, for fixed $b$.
Try all sets of at most $b$ deletions. Remove the guessed set,
deduct its price and apply the binary-contact kernel of
Theorem~\ref{td:binary}. Guessing precisely the junctions leaves
a binary minimum, since any improvement of the residual optimum
would lift to an improvement before the guess. For every other
guess positive answers still lift. This gives a nonadaptive
polynomial Turing kernel with $O((k+1)^6)$ vertices per query.

\section{A promise on individual blocks}\label{mc:sec:11}

We now permit arbitrarily many junctions over the graph.

\begin{theorem}[Few junctions per block]\label{interval:block}
Fix $b$. Protected Vertex Multiway Cut admits a deterministic
polynomial Turing kernel under the following promise on positive
inputs. Some colored minimum of price at most $k$ has at most
$b$ junctions in each biconnected block of the nonterminal graph.
Count an articulation in each block containing it.
\end{theorem}
\begin{proof}
We use Lemma~\ref{interval:exact} to avoid making the set of
queries depend exponentially on the number of blocks.

\paragraph{Limiting labels.}
The half-integral path relaxation~\cite{mc:10} gives a cut $S$
of size at most $2k$ or rejects. Delete irrelevant components.
If $s\in S$ touches $k+2$ different terminal components of $G-S$,
there are disjoint routes from $s$ to these terminals except at
$s$. Every affordable solution contains $s$. Pay for it and
repeat. This preserves the promise. The surviving graph of the
witnessing optimum does not change, and every new block of
nonterminals lies in an old one. Otherwise at most $2k(k+1)$
terminals remain, since each relevant terminal component touches
$S$. Include one extra label for terminal-free components. Merging
all unused labels into this label cannot create a junction.

\paragraph{Messages at an articulation.}
Root the block-cut forest of nonterminals. A child block with
parent articulation $v$ reports a cost for each label of $v$
and one for deletion of $v$. Never charge $v$ in that message.
Cap values above $k$ at $k+1$. A child subtree excluding $v$
is connected before any deletions. Count the distinct terminals
adjacent to that interior. Edges at $v$ itself are dealt with
at its highest block.

If there are no such terminals the contribution is zero. For
one label $i$ the contribution is zero if $v$ is absent or has
label $i$. Otherwise it is the minimum price $h$ of separating
$v$ from the contacts of $i$ inside the child. Compute it by flow.
Writing $\bot$ for deletion and $\ell$ for the parent
state, the message is
\[
 m(\ell)=
 \begin{cases}
       0 & \ell\in\{\bot,i\},\\
       \min\{h,k+1\} &\text{otherwise}.
 \end{cases}
\]
Use $\min(h,k+1)$ new degree-two vertices, each adjacent to
$v$ and the terminal for $i$. If the endpoints disagree the
new vertices must all be bought, and otherwise none need be
bought. This realizes the truncated cost function. At a deleted $v$ in a global minimum this child
had no internal payment, since the child can then be kept intact.
Its contribution to the labels seen at $v$ is precisely $i$.

Every remaining child has at least two labels and needs at least
one payment in its own interior, regardless of the status of $v$.
At a block there are therefore at most $k$ such children on a
positive instance. Reject above this bound.

\paragraph{The local query.}
In the current block, include the degree-two vertices above.
As boundary keep all terminals, the parent articulation if
present, every articulation receiving a remaining child message,
and a guessed set of at most $b$ junctions of the block. There
are polynomially many guesses and the boundary size is polynomial
in $k+1$. Apply Lemma~\ref{interval:exact} once per guess, with
this boundary. The lemma does not require guessing a labeling.
The artificial degree-two vertices cannot be junctions.

For each prescribed parent state, ask for the minimum cost through
$k$ by threshold queries. A certificate assigns statuses to the
retained vertices, respects terminal labels, checks equality
across surviving edges and adds the indicated entries of the
child tables. Charge each articulation only at its highest
block. This is a polynomial-length NP question in $k+1$, including
the tables. Reduce it to Vertex Cover and then to the same protected
cut problem by attaching a different protected terminal leaf to
each vertex. Every edge whose ends remain would connect two such
terminals. Conversely a vertex cover separates all leaves. Both
the query length and its parameter are polynomial in $k+1$.

\paragraph{Correctness of truncated messages.}
For all guesses a reported feasible price lifts. The torso
solutions lift at their exact boundary states, and child solutions
using that same status can be attached. Thus an overestimate or
an impossible state cannot create a false positive. To prove
coverage follow one promised global optimum. At each block choose
its actual junctions and fix its actual boundary states in the
analysis. Internal payments now have at most two neighbor labels.
The one-label substitutions above introduce no additional label
at a deleted vertex. An improvement inside this fixed boundary
would improve the global solution, so the local price is minimum.
Lemma~\ref{interval:exact} preserves that price. Inductively the
child entries used by the optimum are also exact. At each root
take the least price, and add the prices over the trees. Distinct
nonterminal components share only fixed terminal labels, so their
choices combine. This proves the result.
\end{proof}

\closingpiece{108pt}
\section{Enumerating terminal boundaries}\label{mc:sec:12}

Here is a different nonadaptive reduction for protected
Vertex Multiway Cut. In one minimum $X$, let $V_t$ be the
surviving component of terminal $t$ and $S_t=N(V_t)$ its
open boundary, of size $b_t$. Join two terminals in an
auxiliary graph if their boundaries intersect.
Put $L=\lceil\log(k+2)\rceil$.

\begin{theorem}[A cover of intersecting boundaries]\label{mc:intersect}
Suppose on every positive input some minimum has a vertex
cover $A$ of this auxiliary graph satisfying
\[
                 \sum_{t\in A:\ b_t>L}b_t\le C\log(N+2)
\]
for fixed $C$. There is a nonadaptive polynomial Turing
kernel with $O((k+2)^4\log(k+2))$ vertices per query.
Neither $A$ nor the minimum is supplied.
\end{theorem}
\begin{proof}
Use the forced payments from Section~\ref{mc:sec:11} to
leave at most $2k(k+1)$ relevant terminals. The covering
minimum contains these payments. Its surviving graph is
unchanged, except for irrelevant components that can be
dropped. The boundaries can only shrink, so the condition
holds with the original thresholds.

\lab{One push.} Choose an important isolating separator of \(s\) with
reachable region \(R\supseteq V_s\) and \(|N(R)|\le b_s\). Here importance
means inclusion-minimality and no strictly larger reachable region at equal
or lower price. Choose a maximal reach among eligible separators containing
\(V_s\) on the source side, then discard redundant payments. Replace \(X\) by
\((X\setminus R)\cup N(R)\). This isolates \(R\), and outside it only further
deletions are made. Since \(S_s\setminus N(R)\subseteq X\cap R\), the price
cannot grow. Optimality implies \(|N(R)|=b_s\), and no allowed superset of
\(V_s\) can have a smaller boundary.

For another terminal \(t\), use the inequality
\[
 |N(P\setminus N[Q])|+|N(Q\setminus N[P])|\le |N(P)|+|N(Q)|.
\]
Here brackets mean closed neighborhood. The first term counts a subset of
\((N(P)\setminus Q)\cup(P\cap N(Q))\), and the other term has the symmetric
bound. Set \(P=V_t\), \(Q=R\). The second term is at least \(b_s\), since its
region contains \(V_s\). The new \(t\)-region is a component of \(P\setminus
N[Q]\), so its boundary cannot grow.

\lab{Coverage.} Push the members of \(A\) once each. A final payment touching
a pushed region belongs to its chosen boundary or was bought again at a later
push. A payment outside all chosen boundaries was paid originally. It must
touch two actual terminal regions by minimality. These could only be unpushed
regions, which shrank, contradicting the cover.

\lab{Queries.} Keep all terminals and all important separators of order at
most \(L\) per terminal. There are at most \(4^L\) per terminal \cite{mc:4}.
Enumerate the remaining terminal indices, bounds \(b_t>L\) and choices of
separators. These cost \(O_C(\log(N+2))\) bits in total, since an index costs
\(O(\log(k+2))\) and a separator choice at most \(2b_t\) bits. For each trial
bypass all other sites by making their neighborhoods cliques and deleting
them. The resulting OR has polynomially many questions on
\(O((k+2)^4\log(k+2))\) vertices. Every positive answer lifts. Indeed each of
the
$O((k+1)^2)$ terminals contributes at most $L4^L$ sites
from small separators and at most $k$ for its guessed
large separator. This gives the stated order bound even
if $\log N$ is much larger than $k$.
\end{proof}
\end{flowproof}
\section{Small isolating excess and ordinary kernels}\label{exit:section}

In Section~\ref{mc:sec:12} a logarithmic amount of information
about expensive boundaries could be guessed. When no two expensive
regions touch we can dispense with the guesses. There is a further
saving. A large boundary can be cheap to describe if its size is
close to the minimum for its terminal. We give one argument for
edges and vertices. The last step, which counts the terminals
that matter, differs between them.

Keep the terminals protected. Drop components with fewer than two
terminals. In the vertex case reject adjacent terminals. For a
minimum multiway cut write $V_t$ for the surviving component of
terminal $t$. Its boundary is $\delta(V_t)$ in the edge problem
and $N(V_t)$ in the vertex problem. Write $b_t$ for the boundary
size, $\lambda_t$ for the minimum price of isolating $t$ from the
other terminals, and $e_t=b_t-\lambda_t$ for the \emph{excess}.
Two regions touch when their boundaries have a common deleted
object. For edges this means that an edge joins the regions.
For vertices it means they have a common neighbor in the cut.
All three numbers refer to the input, before paying for forced
deletions.

\begin{theorem}[No contact between large excesses]\label{exit:main}
Let $L\ge0$ be an integer. Suppose that, on a positive input,
some minimum has no two touching regions with $e_t>L$ at both
ends. In time $(L+1)!\,N^{O(1)}$ one can reduce to an ordinary
instance with budget at most $k$ and
\[
 \begin{array}{ll}
 O((k+1)(L+1)!) & \text{edges for Edge Multiway Cut},\\
 O((k+1)^3(L+1)!) & \text{vertices for Vertex Multiway Cut}.
 \end{array}
\]
Every solution of the output lifts. For fixed $c>0$ and
$L=\lfloor c\log k/\log\log k\rfloor$ at sufficiently large $k$,
these are deterministic polynomial kernels on the indicated inputs.
The bounds are $k^{1+c+o(1)}$ and $k^{3+c+o(1)}$, respectively.
\end{theorem}

There is no bound on the number of terminals in the second input.
Nor does the algorithm know which terminals have large excess.
For the edge problem there is already an unrestricted polynomial
kernel~\cite{em:kernel}. The purpose here is the dependence on
excess and the transfer to vertex deletions.

\subsection{How many first exits can a path have?}\label{exit:pool}

Use a directed network with source $s$, sink $z$, unit arcs and
arcs of prohibitive capacity. An infinite capacity means one more
than the total number of unit arcs. Assume there is a finite cut
and each vertex can reach $z$ in the underlying directed network.
An $s$-shore contains $s$, excludes $z$ and is reachable from
$s$ inside itself. Write $f(R)$ for the capacity leaving $R$
and $\lambda$ for the minimum. Call a finite shore $R$ important
if every strictly larger shore has larger capacity.

\begin{lemma}[First exits]\label{exit:lemma}
For $\lambda\ge1$ there is a set of at most $3\lambda(L+1)!$
unit arcs containing every outgoing boundary of an important
shore of capacity at most $\lambda+L$. It can be found in
$(L+1)!\,N^{O(1)}$ time.
\end{lemma}
\begin{proof}
For a reachable set $B$ containing $s$ choose the largest reachable
minimum shore $M(B)$ constrained to contain $B$, whenever a finite
one exists. Force $B$ to the source side, take a largest minimum
cut side by maximum flow, and trim it to its reachable part.
Trimming does not increase capacity, and retains $B$ and every
reachable minimum side. Cut submodularity gives the following
useful implication
\begin{equation}\label{exit:forced}
B\subseteq R,\ R\text{ important}\quad\Longrightarrow\quad
                         M(B)\subseteq R.
\end{equation}
Indeed $M(B)\cap R$ has capacity at least $f(M(B))$, by trimming
if needed. Thus their union has capacity at most $f(R)$.
It is reachable, so importance forces the inclusion.
Every $M(B)$ itself is important by maximality.

Start a directed path at a vertex of $B$ and end it at $z$.
For each prefix excluding $z$, force both $B$ and that prefix.
Keep the distinct answers $M$ of capacity at most $\lambda+L$.
They form an increasing chain by \eqref{exit:forced} with strictly increasing
capacities. If an important $R$ in the range contains $B$, use
the prefix just before the first arc leaving $R$. The corresponding
$M$ exists, lies inside $R$, and has precisely the same first exit.
In particular, at most $L+1$ different first exits occur on a
fixed path when $B=\{s\}$.

Fix $\lambda$ paths of an integral maximum flow. They can share
infinite arcs but no unit arc. Any finite shore of capacity
$\lambda+j$ has $\lambda$ distinct first exits on these paths and
exactly $j$ other outgoing arcs. Begin with one chain as above on
each flow path, using $B=\{s\}$. At a generated shore $M$ of
excess $j$, for each of its $j$ other outgoing arcs $ab$ with
$b\ne z$ generate a new chain with $B=M\cup\{b\}$ on any path
from $b$ to $z$. Each new shore properly contains $M$, so its
excess is greater than $j$.

\step{Coverage}
For any important $R$ of excess at most $L$, put
\[
 K=\bigcup\{M:M\text{ generated and }M\subseteq R\}.
\] It contains the initial
prefix of each flow path through its last vertex before leaving $R$.
If $K\ne R$, reachability gives an arc $ab$ inside $R$ leaving $K$.
Take a generated $M\subseteq R$ containing $a$. If $ab$ were a
flow path's first exit from $M$, that path would remain in $R$
through $b$ and the initial chain would have included $b$ in $K$.
Thus $ab$ is one of the other outgoing arcs. Its child chain has
a member containing $b$ inside $R$, by applying \eqref{exit:forced} at the first
exit from $R$ on the new path. This too contradicts $b\notin K$.
Consequently $K=R$, and every boundary arc of $R$ occurs on some
generated boundary.

\step{Counting chains and boundary arcs}
Let $A_j$ bound the number of nodes from a chain starting
at excess at least $j$, including all its descendants.
A first node of excess $j$ generates at most $j$ new chains.
Both these and the remainder of its own chain start at
excess at least $j+1$. If there is no node of excess $j$,
$A_{j+1}$ already suffices. We may therefore take
\[
     A_{L+1}=0,\qquad A_j=1+(j+1)A_{j+1},\qquad
     A_0=\sum_{i=0}^L i! .
\] Across all nodes the
distinct flow path exits number at most $\lambda(L+1)$ and the
other arcs at most $\lambda L A_0$. Their sum is at most
$3\lambda(L+1)!$, using $\sum_{i=0}^L i!\le 2L!$.
Each chain uses polynomially many flow computations.
\end{proof}

To apply the lemma at $t$, work in its original connected component
and identify all other terminals with the sink. In the edge case
replace each edge by two opposite unit arcs. In the vertex case
split each nonterminal into an entrance and an exit joined by
one unit arc. Each original adjacency gives infinite arcs from
either exit to the other entrance, with terminals unsplit.
A reachable finite shore includes the entrances of all neighbors
of its surviving region. The outgoing unit arcs are precisely the
boundary payments. Conversely, a connected terminal region with
a legal finite boundary gives that shore by including both copies
of its vertices and the entrances on its boundary. Thus the lemma
selects original edges or original vertices. No orientation or
cut of the input is supplied to the algorithm.

\subsection{Moving regions without changing the optimum}

\begin{proof}[Proof of Theorem~\ref{exit:main}]
First consider an edge minimum. All remaining components contain
a terminal. Otherwise one can restore an edge to a neighboring
component. Push a terminal $t$ by taking the largest reachable
minimum isolating shore $R$ containing its current region $V_t$.
Give all of $R$ to $t$, subtracting it from the other regions.
Only edges in $\delta(R)$ and old cut edges outside
$\delta(V_t)$ can now be cut. The price cannot increase, so
this is again a minimum. Every class is connected since a
terminal-free piece could be recolored to save an edge.
For any other region $P$ the inequality
\[
 |\delta(P\setminus R)|+|\delta(R\setminus P)|
 \le |\delta(P)|+|\delta(R)|
\]
implies that its boundary cannot grow. Indeed $R\setminus P$
still contains $V_t$ and excludes the other terminals.
For vertex deletions use exactly the push in
Section~\ref{mc:sec:12}. Take the farthest minimum shore
containing the split version of $V_t$ and its boundary entrances.
The same price and monotonicity conclusions hold there. Hence
the boundary selected at a push of $t$ lies in the set from
Lemma~\ref{exit:lemma} if the \emph{initial} $e_t\le L$.

Push each such terminal once. A final boundary object next to a
pushed region belongs to some chosen boundary. Indeed that region
only shrinks after its push. A neighbor that was inside it then
and is separated later must be paid for at a later push. This
argument applies also to an edge with both ends initially inside.
A final payment outside all chosen boundaries was paid originally
and touches at least two terminal regions by minimality. They
must both be unpushed. These regions only shrank and hence touched
originally, a contradiction.

In the edge case $\sum_t\lambda_t\le\sum_t b_t\le 2k$ on
positive inputs. Reject above this bound. Compute the lemma's
set for every terminal and contract the edges outside the union.
These contractions preserve one minimum under the promise.
They cannot create a solution. Loops can be dropped.

\paragraph{Many protected terminals.}
For vertices, a deletion can lie on arbitrarily many boundaries.
We first determine a set $F$ of forced payments using the
half-integral rounding in Section~\ref{mc:sec:11}. On the current
instance obtain a cut of size at most twice the remaining budget
$r$ or reject. If a cut vertex sees $r+2$ different surviving
terminal components, deleting it is necessary. Indeed the routes
to those terminals are disjoint off that vertex. Add it to $F$,
decrement $r$ and repeat, dropping components with fewer than
two terminals. At termination the remaining terminal set $W$
has size at most $2k(k+1)$, since each such terminal component
touches the current cut.

Compute the sets of Lemma~\ref{exit:lemma} for $t\in W$ in
the \emph{original} graph. Using the reduced graph here could
change $\lambda_t$. Reject if any original $\lambda_t>k$.
In the existence proof push just those $t\in W$ of original
excess at most $L$, again in the original graph. Every intermediate
minimum contains $F$. Each final payment outside $F$ lies in
a remaining component and touches two regions of terminals in
$W$. Otherwise that payment could be omitted. The same coverage
argument therefore applies to every payment outside $F$.
Pay $F$, drop the irrelevant components, and take the torso on
$W$ and the retained candidates still present. Omitted vertices
are held, so the torso preserves exactly the connections through
them. The number of retained vertices is at most
$|W|(1+3k(L+1)!)$. This also proves lifting. Small or exhausted
budgets are decided directly. The stated exponents follow from
$\log((L+1)!)=L\log L+O(L+1)$.
\end{proof}

\paragraph{Absolute boundaries.}\phantomsection\label{exit:absolute}
If the condition instead forbids contact between two regions with
$b_t>L$, use the usual at most $4^L$ important separators of
size at most $L$ per terminal~\cite{mc:4}. The same proof gives
at most $2kL4^L$ candidate edges or $2k(k+1)L4^L$ candidate
vertices in addition to the retained terminals. This gives
ordinary polynomial kernels for $L=O(\log(k+2))$. The vertex
bound uses the forced-payment argument to avoid assuming a
linear terminal count.

\subsection{Allowing a fixed number of expensive regions}

\begin{corollary}[A bounded number of large excesses]\label{exit:few}
For Edge Multiway Cut fix $s\ge2$ and $c>0$. Use the logarithmic
excess threshold of Theorem~\ref{exit:main}. If some affordable
minimum has at most $s$ regions above the threshold, a randomized
polynomial-time algorithm obtains a kernel with
$k^{(1+c)(s+1)+o(1)}$ edges. Regions above the threshold may
touch. The error is one-sided.
\end{corollary}
\begin{proof}
Take the union $P$ of the first-exit sets for every terminal.
As before, reject if $\sum_t\lambda_t>2k$. Thus
$|P|\le6k(L+1)!$. In the coverage proof push every cheap
terminal. Every cut edge incident with a pushed region lies
in $P$. Therefore each component of $G-P$ is monochromatic
or has at most $s$ terminal colors, all expensive.

We may also suppose that each component containing a terminal
is monochromatic. For each $t$, let $R_t$ be its farthest minimum
isolating shore. Its entire boundary is in $P$, so the component
of $G-P$ containing $t$ is contained in $R_t$. Give $R_t$ the
color of $t$, retaining that color also on the current $V_t$.
By submodularity,
\[
 |\delta(R_t\cup V_t)|\le|\delta(V_t)|+
               |\delta(R_t)|-|\delta(R_t\cap V_t)|
             \le|\delta(V_t)|.
\]
This preserves optimality. Each recoloring changes whole components
of $G-P$, and no later recoloring can take a component containing
another terminal. Components with more than one color still have
at most $s$ colors.

Keep $P$. In each terminal-free component $B$ use the induced graph
$G[B]$, including any internal edges of $P$. Attach a new leaf
edge, called a stub, at the local end of every edge leaving $B$.
Let $D_B$ count these edges. On the line graph take the stubs as
the named vertices. By Kratsch and Wahlstr\"om~\cite[Theorem~4]{kw}
one can retain $O_s(D_B^{s+1})$ sites covering a minimum vertex
multiway cut for every partition of a subset of the names into
at most $s$ parts. This is a randomized construction. A deletion
of a line-graph vertex corresponds to deleting the represented
edge, including a possible stub.

For the fixed optimum, group the stubs of \emph{uncut} crossing
edges by the old color of the local endpoint. The old internal
cut separates these groups. Use a covered minimum instead and,
if it buys a stub, delete the corresponding original crossing edge.
A purchase made at both ends costs only once. The remaining
crossing edges retain their old common color at both ends.
Within $B$ each new component incident with a retained crossing
edge has a consistent color from its stubs. A component without
such an edge has no terminal. We have thus preserved feasibility
without increasing the price. A monochromatic component needs
no internal cut.

The algorithm retains all selected internal edges and the original
$P$, then contracts every other edge. Since $\sum_B D_B\le2|P|$,
the total before amplification is $O_s((|P|+1)^{s+1})$.
The simultaneous cover can be amplified by taking unions of
independent trials, with failure probability summable over the
$O(|P|+1)$ relevant components. An extra logarithmic factor for
this amplification is absorbed by the displayed exponent.
Even on failure, solutions after contraction still lift.
\end{proof}

\closingpiece{220pt}
\section{When demands have a constant biclique cover}\label{mc:biclique}
The \emph{demand graph} has one edge per requested pair.
A biclique cover expresses these edges as a union of
complete bipartite graphs. A vertex can occur on either
shore in different bicliques, and the cover need not be
edge-disjoint.

\begin{theorem}[A fixed biclique cover]\label{mc:fixed-cover}
Fix $b\ge1$ and put $q=2^b$. For a demand graph covered
by at most $b$ bicliques, both Vertex Multicut and Edge
Multicut have deterministic $\rateK$ search and deterministic
polynomial kernels with no budget increase. The output
demand graph still has a cover by at most $b$ bicliques.
The vertex kernel has $O(k(k+1)^q+1)$ vertices and the
edge kernel has $O(k(k+1)^q+1)$ edges.
\end{theorem}
\begin{proof}
\step{Encode the demands} We may
find a representation by observing that a vertex has three possible
roles in each biclique, namely left, right or absent. Vertices with
identical role vectors have identical open neighborhoods. Reject
the \emph{representation} if there are more than $3^b$ distinct open
neighborhoods. Otherwise merge equal-neighborhood vertices and try
all assignments of the role vectors on the resulting constant-size
quotient. Equal-neighborhood vertices are independent and can copy
their representative's vector.

For a representation with shores $(A_i,B_i)$, $1\le i\le b$,
give every component a color $c\in\{0,1\}^b$. Each surviving endpoint must
have bit zero on every left incidence and one on every right
incidence. Thus for a surviving component $C$ a color exists
exactly when
\[
       C\cap A_i=\varnothing\ \text{ or }\ C\cap B_i=\varnothing
                              \qquad(1\le i\le b).
\]

Thus a color exists precisely when $C$ contains no
entire demand edge. For vertex purchases take the
specified eligible set. For edge purchases subdivide
each edge once and make only the new sites eligible.
In either instance use the fixed vetoes corresponding
to the allowed bit vectors. Apply
Lemma~\ref{palette:fixed-time} below for search. For
preprocessing, Theorem~\ref{palette:pool} with $m=0$
gives a set $L$ of at most $k(k+1)^q$ possible
purchases containing an optimum whenever affordable.

\step{Return to vertex purchases}
In the original supply graph complete the neighborhood
in $L$ of every component of $G-L$ into a clique.
If a component itself contains a demanded pair,
reject. For each $v\in L$ put
\[
              U_v=\{v\}\cup
                   \bigcup_{\substack{C\in\operatorname{cc}(G-L)\\
                                                v\in N(C)}} V(C).
\]
Transfer membership of $U_v$ in each shore to $v$.
That is, $v\in A'_i$ if $U_v\cap A_i\ne\emptyset$
and likewise for $B'_i$. If it acquires both roles
for one bit, prepay $v$ and remove it. Indeed $U_v$
would be connected if $v$ survived. Reject a budget
overrun. Among the remaining vertices use the demands
$\bigcup_i A'_i\times B'_i$ with the removed vertices
omitted.

For any decision confined to $L$, the components of
the remaining torso correspond exactly to original
surviving components meeting $L$. Their roles are
precisely the unions of the transferred roles. A
component disjoint from $L$ was checked at the start.
Thus this is an equivalence at the residual budget.
If request endpoints must themselves be protected,
put each retained vertex's roles instead on its own
protected pendant leaf. The leaf of a bought vertex
becomes an isolated vertex with consistent roles.

\step{Return to edge purchases}
Contract the components of the original graph using
all edges outside $L$. A demanded pair inside one
component rules out a repair confined to $L$. Otherwise
give each contracted vertex the union of the roles
of its constituents. The two sides of each coordinate
remain disjoint, and the demands of the quotient are
exactly the projected demands. Keep the remaining
edges with multiplicity. Discard loops and isolated
vertices with their incident requests, since a demand
to a distinct isolated vertex is already satisfied.
Connectivity under every remaining purchase is exact.
For a simple output subdivide each remaining edge by
a fresh vertex. Cutting either half costs one and an
optimum need not cut both. The order of the resulting
graph is linear in $|L|$. At rejection use one requested
edge at budget zero. These constructions also lift the
chosen purchases to their original identities.
\end{proof}

One biclique is an ordinary separation between its
two shores. The theorem allows any fixed number,
including a fixed demand count and demand graphs of
bounded vertex cover number, using one star per cover
vertex. A matching of unbounded size has unbounded
biclique cover number. This includes the pattern of
requests in the hard instances of
Theorem~\ref{mc:classification}.

\subsection{A bounded palette with conditional lists}\label{palette:fixed}

Fix $q\ge1$. Each site of an undirected graph can
prohibit any of the $q$ colors. A prohibition, also
called a veto, is a pair $(v,i)$ with an activation
condition. A solution buys vertices at unit cost and
assigns a common color to every surviving component.
No surviving vertex may have an active veto of its
color. Some vertices may be protected. The word
\emph{list} below refers to a list of possible
purchases. The allowed colors are specified by the
vetoes.

For preprocessing let the activations be nonvanishings
of rational polynomials of degree at most a fixed $d$
in $m$ controls. In the application to Multicut all
vetoes are fixed. For each setting, we want to keep
one minimum if the price is at most $k$. We first
bound the number of sites individually necessary for
any setting, and then remove permissions one by one.

\begin{lemma}[Testing a compulsory purchase]\label{palette:link}
Fix the active vetoes and a current set of eligible
sites admitting a solution. Let $X$ be a minimum
purchase of size $\ell\le k$ and fix a valid coloring.
There are $q$ directed linkage problems with test
copies $v^*$ of all eligible sites. Write $r_i$ for
linkage rank from the active sources in problem $i$
and put
\[
 R_i=X\cup\{v^*:v\notin X\text{ is an eligible site
                                      of color }i\}.
\]
Then $r_i(X)=r_i(R_i)=\ell$ for every $i$. If $v$
is bought by every minimum at this restriction then
$r_i(X\cup\{v^*\})=\ell+1$ for every $i$.
\end{lemma}
\begin{proof}
\step{The linkage graph}
Complete the eligible neighborhood of every component
of ineligible sites to a clique. Transfer its vetoes
to every such neighbor, retaining the original guards.
On a feasible setting the component itself has some
allowed color. It can be restored at any surviving
neighbor's color, or at any allowed color if it has no
surviving neighbor. Thus the problem on the torso
has the same feasible purchases on this setting.

Bidirect the torso. For every possible veto of $i$
add $k+1$ source leaves directed to its site, using
the veto guard at every leaf. Give $v^*$ all incoming
arcs of $v$, including arcs from leaves, and no
outgoing arc. Rank is the maximum number of
vertex-disjoint paths with both ends counted.

\step{Rank on the old solution}
Deleting $X$ blocks the sources from $R_i$. Indeed
a path avoiding $X$ to the copy of a survivor of
color $i$ would place a veto of $i$ in its surviving
component. Conversely, a cut of size at most $\ell$
to $X$ can be taken on the ordinary sites. Copies
are sinks, and deleting some but not all of a group
of source leaves is redundant. For any such cut $Y$,
color each component meeting a restored vertex of
$X$ by $i$. It has no active veto of $i$, and
components disjoint from $X$ can keep their old
colors. Thus $Y$ is feasible. Minimality and Menger's
theorem prove both rank equalities.

\step{The extra column}
If a cut of size $\ell$ to $X\cup\{v^*\}$ existed,
it would spend all $\ell$ units on ordinary sites,
since $X$ alone requires them. By the preceding
argument it would be a minimum purchase and hence
contain the compulsory $v$. It would also be a
minimal cut to $X$. Thus there is a path from a
source to $X$ meeting the cut only at $v$. Replace
the final arc of its prefix ending at $v$ by the arc
to $v^*$. This contradicts separation.
\end{proof}

\begin{theorem}[A simultaneous polynomial pool]\label{palette:pool}
In deterministic polynomial time we can retain at most
\begin{equation}\label{palette:dimension}
       H=k(k+1)^q\binom{m+qd}{qd}
\end{equation}
eligible vertices such that, for every setting with
minimum at most $k$, some minimum uses only retained
vertices. No bound on the order, degrees or induced
cycles of the input graph is required.
\end{theorem}
\begin{proof}
For $k=0$ retain nothing. Otherwise cap $k$ by the
number of eligible sites. At a fixed restriction use
Lemma~\ref{palette:link} with all the guards still
symbolic. In the reverse of each network apply
Lemma~\ref{val:ranks} with block order $b$ and loss
at most $e$, taking a common order bound for the
networks. Choose
\[
                       b>q e(H+1).
\]
Thus $b$ has polynomial magnitude for fixed $q,d$.
Scale each source row block by its activation
polynomial and project to $(k+1)b$ rows as in
Section~\ref{val:projection}. Write $A_{iv}$ for
the resulting block of $v^*$. Every block has $b$
columns of degree at most $d$ in the controls.

\step{Separate one compulsory purchase}
Give each eligible site a distinct integer $\alpha_v$
and put $w_v=(1,\alpha_v,\ldots,\alpha_v^{k-1})^{\mathsf T}$.
Form
\[
                  D_v=w_v\otimes
                         \bigotimes_{i=1}^q A_{iv}
\]
and expand the entries in the monomials of the
controls through degree $qd$. The resulting matrix
has $b^q$ columns and $b^qH$ rows. Let $\Delta_v$
be the rank lost on removing this entire block from
the concatenation of all the expanded blocks.

Fix an intended setting and $X$ as in
Lemma~\ref{palette:link}. Evaluate the coefficients
at this setting and, in factor $i$, quotient by the
projected span of the blocks of $R_i$. That span has
dimension at most $b\ell$. For a compulsory $v$,
adding its block has rank at least
$b(\ell+1)-e$ by the extra linkage and the projection
bound. Hence at least $b-e$ dimensions of its block
survive this quotient. Every unbought site's block
vanishes in the factor of its own color. On the
Vandermonde factor use the coefficients of
\[
                        \prod_{u\in X\setminus\{v\}}(y-\alpha_u).
\]
This kills all other purchases and does not kill $v$.
The resulting linear image kills every other expanded
block while the block at $v$ still has rank at least
$(b-e)^q$. Therefore $\Delta_v\ge(b-e)^q$.
The computation of $\Delta_v$ itself uses no setting.

\step{Count and repeat}
A column basis contains at least $\Delta_v$ columns
of each block $v$. Thus the number of sites meeting
the threshold is at most
\[
       \frac{b^q H}{(b-e)^q}< H+1,
\]
using $(1-e/b)^q\ge1-qe/b$. While more than $H$
eligible sites remain, make one site below the
threshold ineligible and repeat. For every viable
setting some minimum avoids that site. Recompute
the torso and all ranks before making another
choice. The rational-function calculations have
polynomial bit cost by Lemma~\ref{val:pivot}, with
a fixed number of public indeterminates. There
are at most as many iterations as original sites.
\end{proof}

\subsection{Removing one color at a time}\label{lv:general}

In a component $C$ let $A(C)$ be the intersection of the
allowed color sets at its vertices. Even when $A(C)=\{1\}$,
no single vertex of $C$ need be pinned to color $1$.
For example, $\{1,2\}$ and $\{1,3\}$ at the ends of an
edge force this color only when both ends survive.

Fix the controls. Among minimum purchases choose $X$
minimizing $|R(X)|$, where
\[
 R(X)=\bigcup_{\substack{C\in\operatorname{cc}(G-X)\\
                                     A(C)=\{1\}}} V(C),
 \qquad B=N_G(R(X))\setminus R(X).
\]
The graph here is on the current eligible sites after
bypassing the others. By definition $B\subseteq X$.
Use color $1$ precisely in $R(X)$, choosing any allowed
color other than $1$ on each other component. We call
this a preferred solution.

\begin{lemma}[Detecting the boundary of a color]\label{palette:boundary}
Let $q\ge2$ and take a preferred solution $X$. In the
linkage graphs of Lemma~\ref{palette:link}, for every
$v\in B$ we have
\[
                  r_i(X\cup\{v^*\})=|X|+1
                            \qquad (2\le i\le q).
\]
Moreover in the graph for color $1$ there is no active
veto of $1$ in $R(X)$, and every exit from $R(X)$
in the underlying graph goes through $X$.
\end{lemma}
\begin{proof}
The last assertion is immediate. Suppose the rank
equality fails for $i>1$. As in the proof of
Lemma~\ref{palette:link}, a minimum cut $Y$ of size
$|X|$ to the enlarged target is a minimum purchase.
It avoids $v$, since otherwise a path witnessing
minimality to $X$ could be redirected to $v^*$.

Every component of $G-Y$ meeting $X$ admits color $i$.
A component disjoint from $X$ lies inside an old
component, so it retains every color allowed on the
old component. Consequently $R(Y)\subseteq R(X)$.
The inclusion is strict. A neighbor of $v$ in $R(X)$
is either lost or is now in a component meeting $X$
at $v$. This contradicts the choice of $X$.
\end{proof}

\begin{lemma}[Offering the boundary]\label{palette:offer}
For ordinary activations and a graph of order polynomial
in $k+m+2$, at every fixed rate in this parameter we can
offer linear lists $L$ of sites. For every setting with
an affordable preferred solution some $L$ contains
its whole boundary $B$.
\end{lemma}
\begin{proof}
Combine veto guards at each site and color by a sum
of squares, so only polynomially many ports in $k+m+2$
are needed. Use the exact scalar transfers of
Section~\ref{val:matrix} projected to $k+1$ rows.
The transfer variable for the color-$1$ graph is
$z$. Use independent indeterminates for the other
transfers and for the projections.

\step{The forward factors}
For $i>1$ let $F^i_{v^*}$ be the projected column of
$v^*$, using the network with the source leaves.
The columns of $R_i$ in Lemma~\ref{palette:link}
have rank $|X|$. Each $v\in B$ increases that rank
by Lemma~\ref{palette:boundary}. Choose a functional
$\ell_i$ killing the span of $R_i$ and nonzero on
all these increasing columns. Finitely many proper
subspaces cannot cover the coefficient space over
an infinite field. These functionals are independent
of $z$. Use their entries as further hidden controls.

\step{The reverse factor}
In the first graph reverse the arcs, using the source
leaves as terminal sinks. We need no test copies here.
Let $A_v$ be the reverse transfer column of the site
itself. On the intended setting put
\[
       M=\sum_{x\in X}\mathcal O A_x ,
\]
where $\mathcal O$ is the ring of functions regular
at zero in $z$ from Lemma~\ref{val:pivot}.
The $X$ columns are independent by the rank equality
for color $1$. For $v\in R(X)$ we have $A_v\in zM$.
Indeed all the active exits in the recurrence
\eqref{val:recurrence} pass through $X$. Solving
inside $R(X)$ uses an inverse regular at zero,
and the first exit supplies a factor $z$.

\step{Take the product}
For each site supply the column
\begin{equation}\label{palette:product}
            D_v=A_v\prod_{i=2}^q\ell_i(F^i_{v^*}).
\end{equation}
At the intended specialization a survivor outside
$R(X)$ is killed in the factor of its own color.
A survivor in $R(X)$ maps into $zM$. For $v\in B$
the product is a nonzero constant in $z$ times $A_v$.
Use the coordinate form of $A_v$ on the independent
$X$ columns. Its value on every $D_u$ is regular,
with nonzero constant coefficient only at $u=v$.
Lemma~\ref{val:select} applies with $k+1$ rows,
$m+(q-1)(k+1)$ controls and bounded degree. It gives
one list containing all of $B$ without finding any
of the controls. The exact representation has
quasipolynomial cost in $k+m+2$, absorbed in the
chosen rate, times polynomial input work.
\end{proof}

\begin{lemma}[Releasing a color]\label{palette:drop}
Let $L$ contain $B$ and fix the purchase and color
states of $L$ at the preferred solution. Call a
component $C$ of $G-L$ active if
\begin{enumerate}
\item some vertex of $C$ has an active veto of $1$, or
\item $C$ touches a surviving vertex of $L$ with
color different from $1$.
\end{enumerate}
On the active components drop color $1$, keeping
the other vetoes and imposing at each neighbor of
a surviving site of $L$ the color of that site.
On the inactive components impose no constraints.
The residual minimum in colors $2,\ldots,q$ is
$|X|-|X\cap L|$. A residual solution lifts by
including $X\cap L$ and coloring the inactive
components $1$.
\end{lemma}
\begin{proof}
Every component meeting $R(X)$ is contained in
$R(X)$ because $B\subseteq L$. A component touching
a surviving color-$1$ site of $L$ is also contained
in $R(X)$, since a neighbor outside that region
would be in $B$. Neither kind of component is
active. Thus on the active components all old
survivors and their held neighbors in $L$ use
colors other than $1$. The old choices there
give a residual solution at the stated cost
or less. Conversely, an inactive component permits
color $1$ everywhere and has no contact with
a surviving different color in $L$. Color it
uniformly and retain the prescribed states on
$L$. This lifts every residual solution, proving
the price equality by minimality.
\end{proof}

\begin{theorem}[Allowed colors on arbitrary graphs]\label{lv:ordinary}
Fix $q\ge1$. Give the vertices of an arbitrary undirected
graph individual vetoes activated by polynomial
nonvanishings of bounded degree on $m$ common rational
controls. Allow protection, active bounded positive
clauses of the same kind and observations of status
and surviving color at $a$ specified vertices. Put
$t=k+m+a+16$. For every fixed $\epsilon>0$, in
deterministic $O_\epsilon(2^{\epsilon t}N^c)$ time we
can offer lists of $O_\epsilon(t)$ original sites.
For each setting and each feasible reference through
$k$, one list contains a feasible purchase of no
greater price with the same observations. This holds
also for positive integer prices. The input exponent
is independent of the rate.
\end{theorem}
\begin{proof}
\step{Remove the observations first}
Offer a minimal subhitter of the active positive
clauses contained in the reference as in
Section~\ref{multi:defaults}. Observe all sites on
the offer in addition to the given observations.
Include them in the output list and take them out
of the graph. Use a constant number of hidden bits
for the paid or surviving color state of each.
A surviving observation transmits its color to
each neighbor by vetoing all other colors. Conditions
within the observed set already hold at the reference.
Every positive clause has a retained purchase there.
It now suffices to find a minimum of the remaining
veto problem. Neither the transmitted colors nor
the observed purchases are guessed by enumeration.

\step{One polynomial reduction}
For unit prices apply Theorem~\ref{palette:pool}
and bypass the sites outside its pool. Feasibility
and the minimum for each setting of interest are
preserved, by the torso argument of
Lemma~\ref{palette:link}. The ground is polynomial
in the scale and all its sites are eligible.

\step{Induct on the palette}
With one color the active vetoes force precisely
the required sites. Use Lemma~\ref{S:lem:basis}
on one sum of squared guards per site. Otherwise
use Lemma~\ref{palette:offer}. For each $L$ use
hidden bits for its statuses and colors and form
the residual instance of Lemma~\ref{palette:drop}.
Concretely, write $d_{v,i}$ for the bit that $v\in L$
survives with color $i$. For each component $C$ of
$G-L$ use the polynomial
\[
 \begin{aligned}
 p_C={}&\sum_{\substack{\text{vetoes of }1\\\text{in }C}} f^2
          +\sum_{v\in N(C)\cap L}\sum_{i=2}^q d_{v,i}^2 ,
 \end{aligned}
\]
where $f$ is the activation of the indicated veto.
Multiply every retained or transmitted veto in $C$
by $p_C$. This implements the active and inactive
cases without adding a control per component.

Apply the construction recursively to the disjoint
union with $q-1$ colors and include the whole $L$
on each returned list. The cap can remain $k$.
On the intended choice the residual minimum is at
most the cap, and Lemma~\ref{palette:drop} accounts
for the exact prepaid amount. The recursion has
constant depth. The degree increases by a constant
factor per step, and the number of controls stays
linear at each fixed rate. Choose each rate after
the preceding list constants. This proves coverage
and the asserted running time.

\step{Integer prices}
Work on original names for the initial subhitter
and observations. A price-$k$ solution uses at most
$k$ names. For every remaining site of price $c$
use a clique of $\min(c,k+1)$ identical copies,
expanding each edge to a complete join and giving
each copy the old vetoes. Use $k+1$ copies for
protection. Partly bought classes can be restored
at the color of a surviving copy. Project a solution
to fully bought classes and a list to the names of
its members. Polynomial overhead in $k$ is absorbed
at a smaller fixed rate for binary prices.
\end{proof}

\begin{lemma}[A constant palette with guarded prohibitions]\label{palette:fixed-time}
Suppose the $p$ controls are Boolean, with activations
on bounded tuples of controls. Allow bounded-width
clauses and a linear-size cost circuit on the controls.
At budget $k$, including any control charges, there
is a deterministic polynomial kernel in $k+p+1$
and deterministic $2^{o(k+p)}N^{O(1)}$ search.
\end{lemma}
\begin{proof}
For the kernel apply Theorem~\ref{palette:pool},
expanding each truth table into conjunctions of
literals. Use the torso of its eligible pool.
Transfer all vetoes from each omitted component
to each of its neighbors. To handle an isolated
component, or one left without neighbors, forbid
simultaneous activation of every tuple of one
of its vetoes per color. This takes care of the
feasibility condition used for bypassing in
Lemma~\ref{palette:link}. Duplicate vetoes and
clauses can be discarded. The number of distinct
scopes and tables is polynomial in $k+p+1$. Use
the original budget and controls.

For search use Theorem~\ref{lv:ordinary} to obtain
linear lists at every fixed rate.
For a given list, label each listed vertex by a color or deletion.
Check its prohibitions and equality across surviving listed edges.
For a component outside the list, a color is impossible if a
prohibition there is active or a surviving listed neighbor has a
different color. Each reason involves boundedly many bits.
For each component $C$ and color $i$, let $\mathcal R_i(C)$
be this family of reasons, expressed as conjunctions of bounded
width. For every choice of $R_i\in\mathcal R_i(C)$ for all
$i\in[q]$ impose
\[
                      \neg\bigl(R_1\land\cdots\land R_q\bigr).
\]
If one family is empty, its color is always available and
no clause is needed. Otherwise a violation is equivalent to
every color being ruled out. Since $q$ is fixed this uses
polynomially many bounded-width clauses and no new variables. Include the external clauses and the cost circuit.
The resulting fixed-width formula uses $O_\epsilon(k+p+1)$
variables. Recover and check a solution in the original graph
and interleave the rates as in Proposition~\ref{g:three}.
\end{proof}

For positive integer prices the same time bound holds.
On each linear offer guess which sites of price above
a large fixed $B$ are bought. There are at most $k/B$
such sites. If the offer has size $Ct$, the log cost
is $O(1+(t/B)\log(2+CB))$. Choose $B$ after $C$.
Repeat each remaining site at most $B$ times in the
counter, using the same bit each time. Bounded positive
clauses with Boolean activation are checked directly
on the original names. A designated site may be kept
on the list even if protected, with its purchase bit
fixed to zero, so its surviving color can be read.
\section{Vertex lists and gains in a fixed group}\label{grp:lists}

We return to the equations $\pi(v)=\pi(u)g_{uv}$ of
Section~\ref{grp:setup}. Suppose each vertex $v$ also
has a list $L_v\subseteq\Gamma$ of permitted values
of $\pi(v)$ when it survives. A list can allow several values.
The equations may force distinct values at different
vertices of the same component.

\begin{theorem}[Listed potentials]\label{grp:listed}
Fix a finite group $\Gamma$. Delete vertices, or delete
edges, so that the surviving equations admit a potential
respecting all vertex lists. The problem admits deterministic
$\rateK$ search and a deterministic polynomial kernel with
no budget increase. Allow positive integer prices, protection
and fixed-width positive purchase clauses. In the model of
Section~\ref{R:sec:rules} the same conclusions hold with
any language passing the increase test. If $\Gamma$ is
nontrivial, a failing relation gives the implications of
Theorem~\ref{R:thm:barriers} already with full lists
and unit prices.
\end{theorem}

For ordinary Group Feedback Vertex Set with a fixed
group, deterministic polynomial kernelization follows
from Koana and Kumabe~\cite{cover}. We give the extra
argument because taking a list into account after a
reduction can change the answer.

\begin{lemma}[A polynomial boundary for the equations]\label{grp:boundary}
For an unlisted graph with fixed group $\Gamma$,
one can in polynomial time reject correctly or
find $O((k+1)^2)$ vertices whose removal leaves
consistent equations, provided some $k$ vertices
suffice. Ignore prices and protection in this lemma.
\end{lemma}
\begin{proof}
An inconsistent loop forces its vertex. Put these
vertices aside, rejecting more than $k$ of them,
and discard the other loops. Handle zero budget by
propagation. Write $n$ for the remaining order.
If $k\le\lceil\log_2(n+2)\rceil$ we can solve the
problem exactly in polynomial time. In the proof of
Theorem~\ref{grp:fixed}, take one fixed rate in
Theorem~\ref{mv:lists} and enumerate every subset
of the resulting linear lists. The cost
$2^{O_\Gamma(k+1)}N^{O(1)}$ suffices here.

Otherwise use vertex lengths $x_v\ge0$ of sum
at most $k$ giving every inconsistent cycle length
at least one. For each root $r$ use the graph on
$(v,a)$, $a\in\Gamma$, with the edge of gain
$g_{uv}$ joining $(u,a)$ to $(v,ag_{uv})$ at
length $(x_u+x_v)/2$. Require the distance from
$(r,1)$ to every $(r,a)$, $a\ne1$, to be at least
one. These are polynomial linear constraints using
distance variables in $[0,1]$ with source zero,
targets one and the difference on an edge bounded
by its length. Truncated distances witness the
converse. A closed walk with nonidentity product
contains an inconsistent simple cycle, by splitting
at repetitions. The half charges count every
vertex once on a simple cycle. Hence a feasible
deletion supplies such lengths and infeasibility
permits rejection.

Set aside all vertices of length at least $1/8$.
Use inclusive distance $D(c,v)$ on what remains,
charging both endpoints and taking $D(v,v)=x_v$.
Choose a common radius $\rho$ uniformly in
$[1/8,1/4]$ and a uniform order of the vertices as
centers. Assign $v$ to the first $c$ with
$D(c,v)-x_v\le\rho$. Remove $v$ if $D(c,v)>\rho$.
A center that fully covers one endpoint of an edge
also reaches the other up to its last charge.
Thus adjacent survivors have the same center.
Use gains on fixed shortest paths from that center
as the potential. Two such paths and the joining
edge form a closed walk of length at most $2\rho$
in the half-charge metric. Its product is one.
The paths may use vertices removed by the rounding.

To bound the probability of losing $v$, sort the
centers reaching it by $D(c,v)-x_v$. Center $j$
can cause its removal only at radii in an interval
of length $x_v$, and only if earliest among the
first $j$ centers. Thus the probability is at most
$8x_v\sum_{j=1}^n1/j$. Try one radius in each
open interval of constant comparisons. For that
radius fix centers successively by conditional
expectation. At an unassigned vertex the fraction
of qualifying centers that do not fully cover it
is its conditional deletion probability. One
choice therefore loses $O(k\log(n+2))=O((k+1)^2)$
vertices, including those already set aside.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{grp:listed}]
\step{Expose one multiplier per private component}
We first treat vertex purchases. Fix $A$ such that
$G-A$ has a potential $\beta$ for the equations
alone. A public vertex $x\in A$ has a deletion bit
and, if held, a value $a_x$. As in
Theorem~\ref{grp:fixed}, every private survivor $v$
in component $C$ has value $h_C\beta(v)$. Its
list permits exactly the colors
\[
               \{a\beta(v)^{-1}:a\in L_v\}
\]
for $h_C$. An incidence from a held $x$ prescribes
$h_C=a_x g_{xv}\beta(v)^{-1}$. Use one Boolean
indicator per public state for the vetoes transmitting
these prescriptions. Edges and lists on $A$ are
checked directly. A positive clause transmits to its
private members when all its public members survive.

For search insert vertices as in the proof of
Theorem~\ref{grp:fixed}. Take the previous solution
and the new vertex as $A$ and activate clauses when
complete. Use Theorem~\ref{lv:ordinary} at each step,
retaining all public sites on each list. For verification
use the following exact reduction of the graph outside
the list.

\step{Verify or compress a prescribed domain}
Let $P$ be the possible buyers, including $A$.
Compute a potential $\beta$ off $P$ and, in each
component $C$ of $G-P$, intersect all the translated
lists to obtain $H_C$. An empty intersection rejects.
For each edge $xv$ with $x\in P$, $v\in C$, put
$b_{xv}=g_{xv}\beta(v)^{-1}$. On survival of $x$
require $\pi(x)b_{xv}\in H_C$. For two contacts
$xv,yw$ to $C$, on survival of both require
\[
                 \pi(y)=\pi(x)b_{xv}b_{yw}^{-1}.
\]
These are list restrictions and group equations,
also for $x=y$. They say exactly that a common
$h_C$ can be chosen. With no surviving contact use
any member of $H_C$. Keep the old equations and
lists on $P$ and intersect each vertex's list
restrictions. Retain only distinct equations per
pair. There are $O_\Gamma((|P|+1)^2)$ data.
An inconsistent loop forces deletion of its
vertex. It can be represented by an empty list.
If simple graphs are desired, represent each equation
by a two-edge path with protected private middle
vertex, gains $g,1$ and a full list there.

For a linear $P$ encode the states on $P$ by a
constant number of bits each. All conditions are
bounded-width clauses, with a linear counter at
unit prices. For integer prices use the heavy choices
and bounded repetition after Lemma~\ref{palette:fixed-time}.
This proves deterministic search by
Theorem~\ref{hyp:sat} and Proposition~\ref{g:three}.

\step{Find one domain for a kernel}
First saturate the positive clauses as in
Lemma~\ref{ori:screenkernel}. Include all names in
the retained clauses in $A$, together with a
modulator from Lemma~\ref{grp:boundary}. Then all
clauses are public. With unit prices take the
polynomial pool of Theorem~\ref{palette:pool} in
the private color problem. Together with $A$
this is a polynomial $P$. For each public assignment
the pool preserves a minimum whenever affordable.
For prices in binary, return the input if it is
shorter than $k$. Otherwise use cliques of identical
copies for the private color problem as in
Theorem~\ref{lv:ordinary} and project the pool to
original names. Apply the preceding exact graph
reduction on the original instance with that $P$.
Keep prices through $k$, recording larger ones as
$k+1$. No budget increase is needed.

\step{Additional rules and edge purchases}
For a passing language use~\eqref{R:eq:identity}.
For the kernel include the single polynomial offer
of that identity in $A$. Protect rigid names outside
the offer, substitute zeros outside it in the formula
and keep the distinct resulting constraints on $A$.
For search first obtain a modulator of size at most
$k$ by solving the instance with the formula omitted.
Use the same argument with each linear offer in
place of the one polynomial offer. Each extra rule
uses a fixed number of public bits and all choices on
the offer are retained.

For edge purchases subdivide each equation with gains
$g,1$, protecting all original sites and keeping
their lists. The new subdivision vertex has full list
and the price and decision of the old edge. To return
to the edge problem in the kernel, the prescribed
domain argument has the following variant. Keep
the offered \emph{edges} as possible purchases and
treat the rest of the original equations as protected.
Check consistency and compute a potential and
the intersection of translated lists in each component
of this protected graph. Reject inconsistent equations
or an empty intersection.
Contract that component to a vertex with this list
of possible left multipliers. A retained equation
$uv$ becomes an equation of gain
$\beta(u)g_{uv}\beta(v)^{-1}$ between its two
component vertices. Discard isolated components
after testing their lists. Keep the identity of every
offered edge. These operations give exactly the
same answers on the domain. Loops or parallel edges
can again use fresh private paths, allowing payment
only on the original edge's representative segment.
The edge count and bit length are polynomial.

For a failing language and $\Gamma\ne\{1\}$, realize
each disjoint demand of Theorem~\ref{R:thm:barriers}
on a cycle with one nonidentity gain and all other
gains one. Give all vertices full lists and use
protected padding. In either purchase model the
equations hold precisely when every cycle is hit.
\end{proof}
\clearpage
\unit{width}{Marked separators and approximation of Treewidth}
\section{A marked separator and an application to Treewidth}
\label{tw:marked}

Ordinary Multiway Cut prescribes which terminals have to be separated.
In the application below, even the partition of the terminals is unknown.
We need upper bounds on the number of marks in each part. Guessing the
part of every mark individually would cost an exponential factor in
the parameter.

\paragraph{Two approximation guarantees.}
For the factor-two approximation we mark the vertices of
a largest bag. The lists of Theorem~\ref{mv:lists} serve
every partition of the marks. This lets us look for one
balanced split by a Boolean test on a list
(Section~\ref{tw:width}).

For the factor $3/2+\epsilon$ in Theorem~\ref{tw:result}
we need compatible choices at successive separators.
The component colors of Section~\ref{palette:fixed}
let us impose the same decisions in several split problems
(Lemma~\ref{tw:pins}). We use them to search for a walk
through separations. Both algorithms are deterministic and
use the requested width as parameter. The kernel below is
for the intermediate separation problem.

\paragraph{Marked Split.}
Fix $q\ge2$. Given a graph $G$, a set $W$ of marks, a budget $b$ and
caps $d_1,\ldots,d_q$, find a partition
$(X,C_1,\ldots,C_q)$ of $V(G)$ with
\[
    |X|\le b,\qquad |C_i\cap W|\le d_i,\qquad
    E(C_i,C_j)=\varnothing\quad(i\ne j).
\]
The parts may be empty, and marks may be deleted. Put $w=|W|$
and $K=b+w+1$. We may cap the integers at the number of vertices
and handle $w=0$ directly.

\begin{theorem}[Separating marks under upper bounds]\label{tw:split}
For fixed $q$, Marked Split admits deterministic
$2^{o(K)}N^{O(1)}$ search and a deterministic kernel on at most
\[
                                 w+bw^q
\]
vertices. A separate randomized kernel uses at most
\[
                       w+b\binom{w+q-1}{q}
\]
vertices. Every solution lifts, and on a positive instance
a solution survives the randomized reduction with probability
at least $2/3$.
\end{theorem}

The algorithms use different features of the same
coloring. For search it suffices to view each feasible coloring
of the marks as one partition query. For the kernel we can
exploit the fixed palette. We first give the search and the
two explicit size bounds. Corollary~\ref{tw:pin-kernel}
below also gives a reduction by direct use of the
conditional pin problem.

\subsection{Preserving one minimum compatible with the marks}
\label{tw:columns}
Fix a feasible split. Label a mark by zero if deleted, and by
$i$ if it belongs to $C_i$. These labels are used only in the
analysis. Consider the following auxiliary problem. A zero must be
deleted. A nonzero mark may be deleted, but if retained it must have
its indicated color. All retained edges require equal colors at
their endpoints. Any minimum deletion for this labeling costs at
most $b$ and meets the original caps. Deleting additional marked
vertices cannot increase a color count.

For this hidden labeling let $\mathcal X$ consist of the unmarked
parts of all its minimum deletion sets. At a restriction $R$ of the
unmarked vertices use the torso on $W\cup R$. That is, keep the
induced edges and complete to a clique the neighborhood in $W\cup R$
of every component of $G-(W\cup R)$. A split using only the retained
sites for deletion is equivalent to a split of the torso. Each
omitted component has a common color on its surviving neighbors and
can be assigned that color, or any color if there are no such neighbors.
Thus at a viable restriction the minimum value is unchanged and the
unmarked parts of its minima are precisely the records still in $R$.

\paragraph{Deterministic search.}
Apply Theorem~\ref{mv:lists}(2) with $W$ as the names.
For the analysis predelete all marks labeled zero and partition
the others by their labels. One offered list contains a minimum
for this query, including the predeletions. Its cost is at most
$b$. Any further purchase of a name only decreases the count
of its specified color. Each surviving component with a mark
can be given the prescribed color of that mark. The components
without marks affect no cap. Thus the lists preserve a solution
without guessing any of the labels.

Include $W$ on each list and take its torso. Give each listed
vertex $v$ a state $s_v\in\{0,1,\ldots,q\}$ and require
\[
 \begin{aligned}
   s_u=0\ \lor\ s_v=0\ \lor\ s_u=s_v
        &\qquad(uv\text{ a torso edge}),\\
   \sum_v [s_v=0]\le b,\qquad
   \sum_{v\in W}[s_v=i]\le d_i
        &\qquad (1\le i\le q).
 \end{aligned}
\]
One indicator per state, pairwise exclusions and a
constant-size OR per site suffice. Each edge forbids a
constant number of pairs. Use the counters of
Section~\ref{A:sec:search}. Thus the entire test needs
$O_q(|W|+|R|+1)$ variables at bounded width, where $R$
is the unmarked part of the list. A satisfying assignment
extends through the omitted components. Theorem~\ref{hyp:sat}
and Proposition~\ref{g:three} give the deterministic bound
since the list scale $w+1$ is at most $K$.

\paragraph{The rank test for both kernels.}

We give the linear-algebra argument, following the use of linkage
representations in cut kernelization by Kratsch and Wahlstr\"om~\cite{kw}.
Bidirect the torso. For each unmarked vertex $v$, add a sink-only
copy $v'$ with an arc from each predecessor of $v$. Use a path matrix
with source rows $W$ and columns for originals and copies. For any
set $S$ of rows, independence of a set of columns restricted to $S$
means that the targets can be reached by vertex-disjoint directed
paths from distinct vertices of $S$. Trivial paths are allowed, and
unused marks can be internal vertices.

\begin{lemma}[Detecting unavoidable unmarked vertices]\label{tw:support}
Let $a_v$ be the column of $v'$. The polynomials
\[
        P_v(y_1,\ldots,y_q)=\prod_{i=1}^q
                        \langle y_i,a_v\rangle,\qquad
               y_i\in\mathbb Q^w ,
\]
are independent of the hidden labeling. For each viable labeling
there is one evaluation whose support contains $I(R)$ and is
contained in the unmarked part of a minimum solution.
\end{lemma}
\begin{proof}
Fix a minimum deletion set $X$ on the torso and a feasible coloring
of its complement. Write $r=|X|$. For a color $i$, let $S_i$ be the
marks labeled zero or labeled by a color different from $i$.
A minimum $S_i,X$ vertex cut, allowing endpoints, has size $r$.
Indeed $X$ is a cut. Conversely, a cut $Y$ necessarily contains all
zero marks. Every surviving component meeting $X$ has no mark
forbidding $i$ and can be colored $i$. A component missing $X$
inherits a color from the old solution. Therefore $Y$ is feasible
for the hidden labeling and $|Y|\ge r$.

In the rows $S_i$, test whether the column of $v'$ is outside the
span of the original columns of $X$. These original columns are
independent by the cut equality and Menger's theorem.

Suppose first that $v$ belongs to every affordable minimum at this
restriction. If the test failed, an $S_i,X\cup\{v'\}$ cut $Y$ of size
$r$ would exist. Such a cut spends nothing on sink copies since $X$
alone requires $r$ original vertices. By the preceding recoloring it
is a minimum for the labeling and contains $v$. Minimality as a cut
to $X$ supplies a path meeting $Y$ only at $v$. Since $v$ is unmarked,
its prefix into $v$ has a final arc. Redirect that arc to $v'$.
The resulting path misses $Y$, a contradiction.

If $v\notin X$, let $i$ be its surviving color. A linkage to $X$ and
$v'$ from $S_i$ would include a path to $v'$ avoiding $X$. Redirect
its last arc into $v$. The component of $v$ would contain a mark
forbidding $i$, again a contradiction.

For each $i$ take a linear functional on the $S_i$ rows vanishing
on the indicated span and nonzero on every tested column outside it.
Such a functional exists over the rationals by avoidance of finitely
many proper subspaces. Extend by zeros on the remaining rows. Their
product has exactly the required support.
\end{proof}

\begin{proof}[Deterministic kernel in Theorem~\ref{tw:split}]
The two linkage assertions of Lemma~\ref{tw:support}
suffice for a block representation.
For $b=0$ take the torso on the marks. Set $D=bw^q$.
Add one private source leaf entering each mark in the
bidirected torso. A linkage from a subset of these leaves
to ordinary targets or unmarked test copies is exactly
a linkage from the corresponding marks. Distinct paths
use distinct initial marks, and an unused mark may still
be internal to a path.

Reverse the arcs and use Lemma~\ref{val:ranks} with all
$w$ terminal rows, block size $s>qe(D+1)$ and its
polynomially bounded rank loss $e$. Here a terminal row
means a group of $s$ scalar rows. Let $A_v$ be the block
of the test copy of unmarked $v$. For distinct integer
identifiers $\alpha_v$ put
\[
        L_v=(1,\alpha_v,\ldots,\alpha_v^{b-1})^{\mathsf T}
                                   \otimes A_v^{\otimes q}.
\]
The height is $b(ws)^q=Ds^q$. For a fixed viable labeling
and minimum $X$, restrict factor $i$ to the rows of $S_i$
from the proof of Lemma~\ref{tw:support}. Quotient that
factor by the span of the blocks of $X$ restricted to
these rows. Each unbought vertex vanishes in the factor
of its surviving color. If $v$ is unavoidable, the cut
to $X$ has value $|X|$ and $X\cup\{v'\}$ is linkable
in each factor. Thus $A_v$ retains at least
$s(|X|+1)-e-s|X|=s-e$ dimensions there.

As in Theorem~\ref{palette:pool}, use the first factor
to kill all other unmarked purchases by a polynomial
of degree less than $b$. Omitting $L_v$ therefore
lowers the public rank by at least $(s-e)^q$. The
number of such blocks is at most
\[
                       Ds^q/(s-e)^q<D+1.
\]
While there are more than $D$ unmarked sites bypass
one below this threshold and recompute. Each step
preserves a minimum for every still viable labeling.
The final torso has at most $w+D$ vertices and keeps
the budget and caps. The same torso lifting as above
works for every solution.
\end{proof}

\paragraph{An exact scalar matrix for the smaller randomized bound.}
For clarity, put independent indeterminates on the arcs of the directed
network and let $A$ be the resulting adjacency matrix. Use the rows
$W$ of $(I-A)^{-1}$. By the complementary minor identity, the minor
on equally many specified sources and targets is, up to sign, the
determinant deleting the target rows and source columns of $I-A$,
divided by $\det(I-A)$. The selected off-diagonal arcs in a nonzero
determinant term form vertex-disjoint paths from the sources to the
targets and possibly disjoint cycles. Common endpoints are trivial
paths. Conversely a linkage with diagonal entries elsewhere has a
monomial that cannot cancel, since each arc has its own variable.
The denominator has constant term one.

Evaluate the indeterminates at independent random integers. For an
$n'$-vertex network the degrees are at most $n'$ and the number
of minors is at most $4^{n'}$. The polynomial identity bound and a
union bound give simultaneous correctness except with probability
$\xi$ using $O(n'+\log(1/\xi))$ random bits per entry. A singular
matrix is treated as failure. Rational elimination takes polynomial
bit complexity by the determinant bound. Use fresh randomness on
adaptive restrictions and divide the error allowance by an upper
bound on the number of calls.

\begin{proof}[Proof of the randomized kernel bound in Theorem~\ref{tw:split}]
The coefficient rows of the $P_v$ live in dimension at most
$D=\binom{w+q-1}{q}$. Indeed each is a symmetric tensor
$a_v^{\otimes q}$ with equal coordinates on permutations
of the indices. Repeatedly take a basis of the remaining
rows and set aside its supplying sites, for at most $b$
rounds. A remaining row nonzero at some evaluation would
force a nonzero member in every removed basis. Such a row
cannot belong to a support of size at most $b$. If more
than $bD$ unmarked vertices remain, bypass one unmarked
vertex outside the bases and recompute. By Lemma~\ref{tw:support}
each such step preserves viability for the fixed labeling
whenever the representation is correct.

Take the torso on the final set and $W$ with the original
budget and caps. For $b=0$ the torso on $W$ suffices. On
a detected matrix failure one can also return this smaller
torso. The reverse lift is valid for every trial. Error at
most $1/(3(n+1))$ per call suffices by the union bound over
at most $n+1$ iterations.
\end{proof}

\section{Returning a tree decomposition of width at most twice the threshold}
\label{tw:width}

\begin{theorem}[The factor-two case]\label{tw:factor}
Given $G$ and $k\ge0$, in deterministic $2^{o(k)}N^{O(1)}$
time we can return a decomposition of width at most $2k$ or
correctly conclude that $\operatorname{tw}(G)>k$.
\end{theorem}

The parameter is the requested width. We include this
shorter proof because it shows what can be done with one split
of a largest bag. Theorem~\ref{tw:result} will give a smaller
width by constructing a sequence of separations. We use the decomposition improvement of
Korhonen~\cite[Section~3]{korhonen}. The differences are the
threshold for the bag to be split, the number of sides and how the
split is found and improved.

\begin{lemma}[Two kinds of split of a largest bag]\label{tw:bags}
Let $k\ge1$, $|W|=2k+2$ and $\operatorname{tw}(G)\le k$.
At least one of the following marked splits exists.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Case & Sides & Deletion cap $b$ & Cap per side\\
\midrule
Tree edge & $2$ & $k$ & $k+1$\\
Bag & $4$ & $k+1$ & $k$\\
\bottomrule
\end{tabular}
\end{center}
In each case $|X|+|W\cap C_i|<|W|$ for every side $i$.
\end{lemma}
\begin{proof}
Consider a width-$k$ decomposition, used only for existence, and
contract tree edges with one endpoint bag contained in the other.
Assign each mark to a bag containing it. If an edge separates the
assigned mass into two equal halves, its endpoint intersection has
size at most $k$. Remove this intersection. The vertices left lie
on one side or the other and no edge goes between the two sides.

Otherwise take a weighted centroid bag. Each branch has mass at
most $k$, since mass $k+1$ would have given the first case. Removing
this bag leaves components each contained in a branch. While there
are at least five groups of components, merge the two with the least
total mass. Their sum is at most $2(2k+2)/5<k+1$. Thus four groups
suffice and no surviving group has more than $k$ marks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tw:factor}]
Recall that the bags of a tree decomposition cover every edge,
and the bags containing any given vertex form a nonempty connected
subtree. Contracting nested adjacent bags preserves both conditions.
After such contractions a nonempty graph on $n$ vertices has a
decomposition with at most $n$ bags whenever we have a decomposition
at all. Indeed, in a reduced rooted tree each nonroot bag contains a
vertex absent at its parent. These vertices have different highest
occurrences, and the root is nonempty.

Start with one empty bag and insert vertices one at a time into
every bag. Just after an insertion the maximum bag size is at most
$2k+2$. Root the tree at a bag $W$ of this size and use
Theorem~\ref{tw:split} for the two rows of Lemma~\ref{tw:bags}
until a split is found. If neither succeeds, the prefix
already has treewidth greater than $k$ by Lemma~\ref{tw:bags}.
The next step converts any returned split to one that can be used
to shrink the tree.

\emph{Normalizing the split.}
The home of a vertex is its highest occurrence. For a node $t$
with bag $B_t$, let $D_t$ be the set of vertices with homes strictly
below $t$, and put $Z_t=X\cap D_t$. Then $D_t$ misses $B_t$ and
$W$, and all neighbors of $D_t$ outside $D_t$ belong to $B_t$.
Whenever some $t,i$ satisfy
\[
      Z_t\ne\varnothing,\qquad
      |B_t\setminus(X\cup C_i)|\le |Z_t|,
\]
restore $Z_t$, assign all of $D_t$ to color $i$, and add
$B_t\setminus(X\cup C_i)$ to $X$. Every surviving boundary vertex
has color $i$. No cap increases, since the recolored interior has no
marks. The sum of the home depths of $X$ decreases strictly, as
each newly deleted vertex has home at or above $t$ and every restored
one has home strictly below $t$. There are polynomially many steps.
The root itself never triggers a step, since
$|W\setminus(X\cup C_i)|>|X\setminus W|$ by the strict inequality
in Lemma~\ref{tw:bags}.

\emph{Copying the tree.}
Make one copy per side and replace the bag at $t$ in copy $i$ by
\[
                   (B_t\cap(C_i\cup X))\cup Z_t.
\]
Join their roots to a new bag $X$. Each vertex outside $X$ keeps
its subtree in its own copy. Each vertex in $X$ is present in all
copies of its old subtree, on the paths from its home to the roots,
and in the new central bag. Edges are covered since no edge crosses
between different sides.

If $Z_t$ is nonempty, normalization makes every copy strictly smaller
than $B_t$. Otherwise no copy grows. A bag larger than $X$ can
retain its old size in at most one copy since all its vertices
outside $X$ would have to lie in that side. Every copy of $W$ shrinks,
and the new center is smaller than $W$. Thus the number of bags of
size $2k+2$ decreases strictly. Contract nested adjacent bags and
repeat before the next insertion.

There are at most $n$ improvements per insertion. Each improvement
uses at most two Marked Split calls at scale $O(k+1)$.
Every prefix of a graph of treewidth at most $k$ also has
treewidth at most $k$, so a valid split exists independently of
earlier choices. All calls are deterministic. Check the final
decomposition.
For $k=0$ it suffices to check for an edgeless graph, and a threshold
at least the graph order permits one bag.
\end{proof}

\section{Conditional color pins and disjoint budgets}\label{twa:sec:oracle}

The stronger approximation couples several separators
through common decisions at the marks. We give the
precise interface, including which sums may share a
variable. A pin asks for a specified color. In a
fixed palette this is a veto of each other color,
so the shared choices in the approximation fit the
more general list problem of Section~\ref{palette:fixed}.

Fix a palette $[q]$ and $m$ common Boolean controls.
The graph is undirected. Each pin prescribes a particular
color at one site and is activated by a Boolean function of
at most a fixed number of controls. A site may have many
pins. After deleting sites at unit cost, adjacent survivors
must agree in color and every surviving site must satisfy
all its active pins. Thus a component with no active pin can
take any color. A component seeing two different active pin
colors is infeasible.

\begin{lemma}[One minimum for every setting of the pins]
\label{tw:pin-lists}
Let $K$ bound the number of deletions and put $t=m+K+2$.
In deterministic polynomial time one can find a set of
$t^{O_q(1)}$ sites containing a minimum for every control
setting whose minimum is at most $K$. At every fixed rate in
$t$, one can deterministically give linear-size lists such
that for every such setting some list contains a minimum.
The constants may depend on the fixed activation arity.
\end{lemma}

\begin{proof}
For each activating assignment to the bounded tuple of
a pin use the corresponding conjunction of literals.
For every other color make a veto with this activation.
The states of a surviving vertex are thus exactly the
colors permitted by all its pins. At most $d$ literals
for fixed $d$ give a multilinear polynomial of degree
at most $d$. Theorem~\ref{palette:pool} retains at most
\[
                      K(K+1)^q\binom{m+qd}{qd}
\]
sites. For the linear lists use Theorem~\ref{lv:ordinary}
with no additional observations. Both constructions
serve all Boolean settings, including those that will
be selected only after the local budgets are imposed.
\end{proof}

\begin{corollary}[A deterministic kernel for Marked Split]
\label{tw:pin-kernel}
For fixed $q$ one can reduce Marked Split to a torso on
$(b+w+1)^{O_q(1)}$ vertices in deterministic polynomial time.
\end{corollary}
\begin{proof}
Give each mark a status in $\{0,1,\ldots,q\}$, encoded by a
constant number of control bits. Remove all marks temporarily.
When a mark has positive status, pin each of its unmarked
neighbors to that color. Apply the polynomial construction of
Lemma~\ref{tw:pin-lists} on $G-W$ with $K=b$ and add all of
$W$ to the resulting set.

Fix the mark statuses of an affordable split. These already
satisfy the caps and all edges within $W$. A cheapest extension
on $G-W$ costs no more than the original unmarked deletions,
so the torso on the selected set retains a solution at the
same statuses. Conversely any solution of the torso lifts by
coloring the omitted components from their surviving neighbors.
Keep the original marks, caps and budget. The
direct construction in Theorem~\ref{tw:split} gives
the smaller deterministic bound $w+bw^q$.
\end{proof}

\begin{lemma}[Several systems of local budgets]\label{tw:pins}
Let $p\ge1$ bound the total number of controls and allowed
purchases up to a constant factor. Allow a fixed number of
disjoint copies of the pinned problem with shared controls.
We can find a solution or certify infeasibility in deterministic
$2^{o(p)}N^{O(1)}$ time under the following additional constraints.
\begin{enumerate}
\item The controls may satisfy a fixed-width CNF. A constant
number of counters may bound sums of bounded nonnegative
integer weights on control literals.
\item Each copy may have individual upper bounds on the
number of purchases per component, and an upper bound on
its total number of purchases plus such a sum on controls.
\item Allow a constant number of systems of upper bounds.
Within each system a bound charges the purchases in a union
of components plus such a sum on controls. The unions within
a system are disjoint. Each system, and each global counter,
has $O(p)$ control terms in total.
\end{enumerate}
\end{lemma}
\begin{proof}
Pad the palettes to a common constant size if necessary.
A color absent from a copy need never be used, since a
component taking it would have no active pins and can be
given any color of that copy. At fixed controls, a minimum
on the disjoint union is minimum separately in every component.
All purchase bounds are upper bounds. Hence whenever a
solution exists at a setting, a minimum for that setting
also works. Apply Lemma~\ref{tw:pin-lists} once on the union.

On a list, give each site a status of deletion or one of
the fixed colors. Check agreement and all active pins
there. Use the verification from Lemma~\ref{palette:fixed-time}
for an unlisted component. For each color record each reason
excluding it, either an active conflicting pin or a surviving
listed neighbor of a different color. Forbid each tuple
of one reason per color. Bounded-arity activation functions
can be expanded by their truth tables, so this has fixed
width and needs no extra variables per omitted component.

Within a system each listed vertex enters at most one sum.
Use the linear counters of Section~\ref{A:sec:search}, repeating
literals for bounded integer weights. Check constant-only
conditions directly. The total number of variables is
$O_\eta(p)$ on each list at fixed rate $\eta$. Apply
Theorem~\ref{hyp:sat}, recover a witness by fixing bits,
and use Proposition~\ref{g:three}. Only decision at fixed
clause width is needed.
\end{proof}

\section{Balancing a largest bag}\label{twa:start}

\begin{theorem}[Approximating Treewidth]\label{tw:result}
For every fixed $\epsilon>0$ there is a deterministic
$2^{o(k)}N^{O_\epsilon(1)}$ algorithm which, given $G$ and
$k\ge0$, returns a tree decomposition of width at most
$\lfloor(3/2+\epsilon)k\rfloor$ or correctly reports that
$\operatorname{tw}(G)>k$.
\end{theorem}

The algorithm need only use the decision part of
Theorem~\ref{hyp:sat} at fixed clause width. When it returns a
decomposition, we check its width, edge coverage and the subtree
condition for each vertex. The output can be a decomposition
even if the optimum exceeds the requested threshold. Trying
the thresholds in increasing order gives the corresponding
approximation algorithm.

\paragraph{The local problem.}
Call the maximum bag size the \emph{capacity}, so that capacity
$K=k+1$ means width at most $k$. Given $W\subseteq V(G)$,
a \emph{local solution} is a tree decomposition of the torso
on some $X\supseteq W$. Recall that to form the torso we
complete the neighborhood of each component of $G-X$ to a
clique in $X$.

We use an equivalent description on a host tree. Assign each
vertex a nonempty connected subtree so that adjacent vertices
have intersecting subtrees. Every vertex in $W$ and every
vertex assigned more than one node must be paid for, at unit
cost in each of its bags. A vertex outside $W$ assigned just
one node may be omitted for free. The capacity counts only
the paid vertices. A component of omitted vertices then lies
at one common node, which contains every neighbor in $X$.
Conversely, in a torso decomposition its neighborhood is a
clique, hence contained in a bag by the Helly property for
subtrees. Place the omitted component there.

Choose rational constants $q,\sigma$ with
\[
       \frac12<q<\frac35,\qquad 0<100\sigma<q-\frac12,\qquad
                      1+q+3\sigma<\frac32+\epsilon .
\]
Here $q$ is a fraction of the capacity, independent of the
palette size in Lemma~\ref{tw:pins}. Write
$B=\lfloor(1+q+2\sigma)K\rfloor$. We can assume $K\ge2/\sigma$,
using exact Treewidth at smaller fixed thresholds~\cite{tw:kl}.
In particular
\[
 \begin{aligned}
     (1+q+\sigma)K&\le B,&
     B+1&\le(1+q+3\sigma)K<3qK,\\
     B-1&\le(3/2+\epsilon)k .
 \end{aligned}
\]
Our local input is a decomposition of capacity $B+1$ and one
of its largest bags $W$, of size $B+1$. When the treewidth is
at most $k$, we must find a local solution covering $W$ of
capacity at most $B$.

\paragraph{Why this suffices.}
Use the local improvement lemma of Korhonen and
Lokshtanov~\cite[Lemma~5.6]{tw:kl} with their current width
equal to $B$. The torso solution has width at most $B-1$.
In polynomial time the lemma decreases the number of bags of
size $B+1$ without increasing the width. As in the proof of
Theorem~\ref{tw:factor}, insert vertices one at a time in every
bag, contracting adjacent nested bags. Each prefix then needs
at most $n$ improvements, so we make at most $n^2$ local calls.
An unsuccessful call certifies that this prefix, hence $G$,
has treewidth greater than $k$.

\paragraph{What the algorithm has to guess.}
A side with at most $qK$ required vertices fits alongside
a bag of size $K$. Since $|W|<3qK$, all larger branches
can be handled on one path of a width-$k$ decomposition.
The decomposition is unknown. Our algorithm instead computes
a polynomial-size family of separators $D$ of size at most $K$.
For \emph{each} unknown separator $F_*$ of size at most $K$,
one $D$ in the family must satisfy the following tests for
every component $C$ of $G-D$. Put
\[
                s=|F_*\cap C|,\quad z=|F_*\cap D|,\quad
                 w_C=|W\cap C|.
\]
The tests are
\begin{equation}\label{twa:choose-target}
 \begin{aligned}
          2s+z+w_C&\le(1+2q)K,\\
           s\le qK\quad&\text{or}\quad s+w_C\le2qK .
 \end{aligned}
\end{equation}
We first prove that these tests let $D$ represent a position
on the unknown path. Next we find the family by balancing
fractional vertex weights. Finally we search a directed graph
of the possible positions, using a three-node host to test
a transition.

\newcommand{\sepTW}[1]{S_{#1}}
\newcommand{\ordTW}[1]{\operatorname{ord}(#1)}

\section{Walks with mandatory vertices}\label{twa:sec:walk}

A \emph{position} is a separation given by a map
$A:V(G)\to\{0,1,2\}$ with $|A(u)-A(v)|\le1$ on every
edge $uv$. The labels $2,1,0$ designate the exclusive left,
separator and exclusive right, respectively.
Write $L_A,\sepTW A,R_A$ for the three sets in that order,
$I_A=L_A\cup\sepTW A$, and $\ordTW A=|\sepTW A|$.
The order of positions is coordinatewise. Meet and join
are minimum and maximum, preserving feasibility. Write
$\bot,\top$ for the all-0 and all-2 positions.

An \emph{upward step} $A\le B'$ at capacity $b$ is admissible
if
\begin{align}
 |\sepTW A\cup\sepTW{B'}| &\le b, \label{twa:eq:union}\\
 |N(H)|+|W\cap H| &\le b
    \quad\text{for each component $H$ of $G[R_A\cap L_{B'}]$.}
                                                              \label{twa:eq:jump}
\end{align}
Here $N(H)$ is the open neighborhood in the entire graph.
It lies in the union in \eqref{twa:eq:union}. The step uses this
union as a bag and attaches, for each such $H$, the bag
$N(H)\cup(W\cap H)$ there. The other vertices of $H$ can
be omitted. A \emph{downward step} to any smaller position
is free. We require the visited positions to have order at
most $b$.

\begin{lemma}[From a walk to a torso decomposition]\label{twa:lem:walk}
An admissible walk from $\bot$ to $\top$ at capacity $b$
gives a local solution for $W$ of capacity $b$, constructible
in polynomial time in the graph and walk lengths.
\end{lemma}
\begin{proof}
For ordered $A\le D$ put
$V[A,D]=(R_A\cup\sepTW A)\cap I_D$ and consider
$G[V[A,D]]$. The
positions between them restrict to separations of this
graph having $\sepTW A$ in the inclusive left and $\sepTW D$
in the inclusive right. Conversely restore the fixed
outside labels. Hence a minimum order in the interval is
a minimum vertex cut between these sets, with terminal
deletion and paths of one vertex allowed.

A solved prefix at $D$ is a local solution in $G[I_D]$
for $(W\cap I_D)\cup\sepTW D$ with a bag containing $\sepTW D$.
We use the linkage projection of \cite[Lemma~4.9]{tw:kl}.
If $M\le D$ is minimum on $[M,D]$, a solved prefix at
$D$ projects to one at $M$. Indeed link $\sepTW M$ by
vertex-disjoint paths to $\sepTW D$ in the interval. Keep
the exclusive left occurrences at $M$. For each $x\in\sepTW M$
use all the bags met by its path as the new occurrences
of $x$, including the homes of omitted vertices. This
trace is connected, contains the old contacts of $x$
and meets the designated end bag. Each new occurrence
has a distinct paid vertex to pay for it. A run of
omitted vertices lies at one node, met also by a paid
path neighbor because the final terminal is paid. No
exclusive left occurrence is used to pay for a path.

\step{Maintaining a solved prefix}
At the current position $A$ maintain a solved prefix of
capacity at most $b$ at some $D$ satisfying
\[
      A\le D,\qquad
      \ordTW D=\min\{\ordTW P:A\le P\le D\}.
\]
This permits the solved prefix to extend past the current
position. Start at $\bot$.
After a downward step to $E$, project to a minimum on
$[E,D]$. On an upward step to $B'$ we first append
$Z=D\vee B'$. The union fits since
\[
       |\sepTW D\cup\sepTW Z|=\ordTW D+|\sepTW{B'}\setminus I_D|
                \le\ordTW A+|\sepTW{B'}\setminus\sepTW A|\le b .
\]
It is important to check the skipped components as well.
A component $H'$ of $G[R_D\cap L_Z]$ lies inside one
component $H$ of $G[R_A\cap L_{B'}]$. We claim
\begin{equation}\label{twa:neighbors}
|N(H')|\le |N(H)| .
\end{equation}
Every new contact in $N(H')\setminus N(H)$ lies in
$H\cap\sepTW D$. Use the disjoint paths from $\sepTW D$
to $\sepTW A$ inside $[A,D]$, available by the invariant.
Charge a new contact to the first vertex outside $H$
on its path. This is a member of $N(H)$, lies in $I_D$
and is outside $\sepTW D$ since all paths avoid the other
starts. Thus it has label 2 at $D$ and cannot touch $H'$
where the label is 0. The charges are distinct and none
is in $N(H')$, proving \eqref{twa:neighbors}. Now \eqref{twa:eq:jump} is
preserved because $H'\subseteq H$. Append the indicated
bags at the old end and project to a minimum of $[B',Z]$.
This gives the invariant at $B'$.

At $\top$ the maintained position must equal $\top$.
Projection does not add nodes and each append uses at most
$n+1$ new nodes, so the construction is polynomial.
The construction specifies all linkage and projection
operations by ordinary minimum vertex cuts.
\end{proof}

\begin{lemma}[A chain in a decomposition of capacity $K$]\label{twa:lem:true}
If $\operatorname{tw}(G)\le k$, there is an increasing chain
$\bot=F_0\le\cdots\le F_m=\top$ with
\begin{equation}\label{twa:truechain}
|\sepTW{F_i}\cup\sepTW{F_{i+1}}|\le K,\qquad
    |W\cap R_{F_i}\cap L_{F_{i+1}}|\le qK .
\end{equation}
\end{lemma}
\begin{proof}
Attach one fresh leaf to a home of each member of $W$
in a true decomposition of capacity $K$. Give these leaves
weight one. The edges with more than $qK$ leaves on either
side form a path when nonempty. Indeed all intervening
edges have the property, and three disjoint heavy arms
would contradict $|W|<3qK$. If there are no such edges,
take a weighted centroid as a one-node path. A branch
there with more than $qK$ leaves would have a complement
at least as heavy, giving one of the excluded edges.
Every branch off the chosen path has at most $qK$ leaves. At the end
nodes of a nontrivial path this follows because the
opposite path side is already heavy.

Traverse this path. At a path node keep its entire true
bag as separator. Assign vertices missing the node to the
side of their occurrence subtree, turning the off-path
branches from right to left one by one. Such a step skips
only vertices confined to one branch, hence at most
$qK$ required vertices. Between adjacent nodes insert
the separation of their common tree edge. The unions
next to this edge fit the corresponding node bags, and
these steps skip no vertices. Start at $\bot$ and end
at $\top$, introducing the first bag before its branches
and removing the last bag after them. This gives \eqref{twa:truechain}.
\end{proof}

\section{Representing a position by a separator}\label{twa:sec:represent}

Let $D$ be any set of at most $K$ vertices. Its orientations
put $D$ in the separator and assign each component of $G-D$
wholly to one side. A component $C$ is large if $|W\cap C|>qK$.
There are at most two large components. A state specifies
a side for each large component. Keep just two orientations
per state, one sending all small components left and the
other sending all of them right. They interconvert by
admissible steps at capacity $(1+q)K$. For the increasing
direction use the common bag $D$ and attach the small
components individually by \eqref{twa:eq:jump}.

Consider a position $F$ of order at most $K$. For a fixed
orientation $A$ of $D$ write
\[
   d_L=|D\cap L_F|,\quad d_R=|D\cap R_F|,\quad
   d_0=|D\cap\sepTW F|,\quad
   s_L=|\sepTW F\cap L_A|,\quad s_R=|\sepTW F\cap R_A|.
\]
For each component $C$ of $G-D$ put
\[
 s_C=|\sepTW F\cap C|,\qquad
 l_C=|W\cap C\cap L_F|,\qquad r_C=|W\cap C\cap R_F|.
\]
We specify sufficient tests for a directed connection $F$ to
$A$ or $A$ to $F$. Require in either direction
\begin{equation}
 \max(d_L,s_L)\le qK\qquad\text{or}\qquad\max(d_R,s_R)\le qK .
 \label{twa:eq:choose}
\end{equation}
For the indicated direction also require
\begin{align}
 F\longrightarrow A:\qquad
     s_C+r_C+d_R+d_0&\le (1+q)K
                    &&\text{for every $C\subseteq L_A$},\label{twa:eq:fa}\\
 A\longrightarrow F:\qquad
     s_C+l_C+d_L+d_0&\le (1+q)K
                    &&\text{for every $C\subseteq R_A$}.\label{twa:eq:af}
\end{align}
Here and below $C$ in such a test ranges over whole
components of $G-D$.

\begin{lemma}[Two steps through a meet or join]\label{twa:lem:connect}
Each directed connection passing its tests gives an admissible
walk of at most two steps at capacity $(1+q)K$.
\end{lemma}
\begin{proof}
If the first alternative in \eqref{twa:eq:choose} holds, go
via $F\wedge A$. Relative to $\sepTW F$ its separator adds
only members of $D\cap L_F$, and relative to $D$ only members
of $\sepTW F\cap L_A$. Otherwise go via $F\vee A$, using the
right sides instead.

In either route from $F$ to $A$, the upward step skips
exactly the set $R_F\cap L_A$. Each of its components $H$
lies in some $C\subseteq L_A$ and has
\[
         N(H)\subseteq (\sepTW F\cap C)\cup(D\setminus L_F).
\]
Indeed it can leave $C$ only through $D$ and cannot touch
$L_F$. Thus \eqref{twa:eq:fa} gives \eqref{twa:eq:jump}. In the
reverse direction the skipped set is $R_A\cap L_F$, and
\eqref{twa:eq:af} gives the same conclusion.
\end{proof}

Call $F$ \emph{interior} if $|W\cap L_F|,|W\cap R_F|>qK$.

\begin{lemma}[Representing an interior position]\label{twa:lem:represent}
Suppose $F$ is interior and $D$ satisfies \eqref{twa:choose-target} with
$F_*=\sepTW F$ for every component $C$ of $G-D$.
Then some state of $D$ has a kept orientation reachable from
$F$ and a kept orientation from which $F$ is reachable,
both by the preceding tests.
\end{lemma}
\begin{proof}
For each component the sum of the two left sides of
\eqref{twa:eq:fa} and \eqref{twa:eq:af} is at most
\[
   2s_C+|W\cap C|+d_0+|D|\le 2(1+q)K
\]
by the first part of \eqref{twa:choose-target}. Thus we can assign it left if
\eqref{twa:eq:fa} holds, and right otherwise, in which case
\eqref{twa:eq:af} holds.

First suppose $d_L,d_R\le qK$. Every orientation
satisfies \eqref{twa:eq:choose} since $s_L+s_R\le K$.
Make the indicated choices on the large components.
For the incoming walk from $F$ use all small components
on the right, so none requires a test in \eqref{twa:eq:fa}.
For the outgoing walk to $F$ put them on the left.
These two orientations are in the same state.

Suppose next that $d_L>qK$. Apply the indicated rule
to \emph{all} components. Each component forced right
has
\[
                   s_C+r_C>2qK,
\]
since $d_R+d_0<(1-q)K$. By the second part of \eqref{twa:choose-target} it
has $s_C\le qK$, and hence $r_C>qK$. In particular
it is large. There is at most one such component.
Indeed two would give
\[
   4qK < \ordTW F+|W\cap R_F|
                   < K+|W|-qK\le(2+3\sigma)K ,
\]
contrary to the choice of constants. This is where
the interior condition is needed. The resulting orientation
therefore has $s_R\le qK$, passes the right alternative
of \eqref{twa:eq:choose} and is kept since every small component
is on the left. Use it in both directions. For $d_R>qK$
exchange left and right, assigning a component right
whenever \eqref{twa:eq:af} holds.
\end{proof}

Outside this range it suffices to use the endpoints.
If $|W\cap L_F|\le qK$, the test $\bot\to F$ passes
with $D=\varnothing$ and the all-right orientation.
Similarly if $|W\cap R_F|\le qK$, the test $F\to\top$
passes with $D=\varnothing$ and the all-left orientation.

\section{Balancing all possible hidden separators}\label{twa:sec:balance}

For a nonnegative vertex measure $\mu$ of total mass $K$
with each atom at most one, say $D$ passes at level $a$ if for
every component $C$ of $G-D$,
\begin{equation}\label{twa:balanced}
 \begin{aligned}
  2\mu(C)+\mu(D)+w_C &\le (1+2a)K ,\\
  \mu(C)\le aK\quad &\text{or}\quad \mu(C)+w_C\le2aK ,
 \end{aligned}
 \qquad w_C=|W\cap C| .
\end{equation}
These conditions make sense for a union of components too.
Put $a=q-8\sigma$. In particular $a>1/2$ and
$5a-1-2/K>1+q+3\sigma$.

\begin{lemma}[Balancing fractional mass in one bag]\label{twa:lem:centroid}
If $\operatorname{tw}(G)\le k$, some set $D$ of at most $K$ vertices
passes at $a$.
\end{lemma}
\begin{proof}
Take a decomposition of capacity $K$ and subdivide edges so that
consecutive bags differ by at most one vertex, forgetting
before introducing. Suppose every bag fails. At each bag
choose a failing component and point toward the branch
containing it. The union of the occurrence subtrees of
its vertices is connected and misses the bag. A finite
tree with one such arrow per node has two adjacent nodes
pointing at one another.

Write $D_i,C_i$ for these two bags and their witnesses,
$s_i=\mu(C_i)$, $z_i=\mu(D_i)$ and $w_i=|W\cap C_i|$,
for $i=1,2$. The $C_i$ have all their occurrences on
opposite sides of the edge. Thus $s_1+s_2\le K$,
$w_1+w_2\le |W|$ and
\[
       s_1+s_2+z_i\le K+1 \quad (i=1,2).
\]
For the last inequality the common bag intersection
misses both components, and the one extra vertex has
mass at most one.

If both fail the first line in \eqref{twa:balanced}, addition gives
$w_1+w_2>4aK-2>|W|$. If both fail the second, each
has $s_i>aK$, impossible. In the mixed case suppose
$C_1$ fails the first and $C_2$ the second. Then
\begin{align*}
 w_1+w_2 &>(1+4a)K-(2s_1+s_2+z_1)\\
         &\ge 4aK-1-s_1 > (5a-1)K-1>|W|,
\end{align*}
using $s_2>aK$. These contradictions prove the lemma.
\end{proof}

\begin{lemma}[A common list for every unknown separator]\label{twa:lem:balance}
If $\operatorname{tw}(G)\le k$ we can construct a polynomial-size list of
sets $D$ of size at most $K$ such that for \emph{every}
$F_*\subseteq V(G)$ of size at most $K$, some entry
satisfies \eqref{twa:choose-target} for every component of $G-D$.
The algorithm uses polynomially many requests of the following
form. Given $\mu$, find some $D$ of size at most $K$ passing
at $q-4\sigma$. Failure of any request permits the algorithm
to report $\operatorname{tw}(G)>k$. The implementation in
Section~\ref{twa:sec:det} either finds such a set or certifies
that none passes at $a=q-8\sigma$.
\end{lemma}
\begin{proof}
It suffices to cover sets of size exactly $K$ by extension,
since $n\ge |W|>K$ and the conditions are monotone.
Maintain a probability distribution $\pi$ with atoms at
most $1/K$, starting with the uniform distribution.
Request a $D$ of size at most $K$ passing at $q-4\sigma$
for $\mu=K\pi$, and record it. For each component with
$w_C>(2q-1)K$ branch with each of the two gain vectors
\[
       g={\mathbf 1}_C+\tfrac12{\mathbf 1}_D
                  \qquad\text{and}\qquad g={\mathbf 1}_C .
\]
There are at most $2|W|/((2q-1)K)$ choices, a constant
for fixed accuracy. Update by setting
$y_v=\pi_v(1+\sigma g_v)$ and
$\pi'_v=\min(1/K,c y_v)$ where $c$ makes the total one.
One finds $c$ by sorting. Recurse to depth
$\lceil 2\sigma^{-2}\log(n+1)\rceil$.

If a fixed target $F_*$ is missed, let $u$ be uniform on it.
A violation of \eqref{twa:choose-target} always has $w_C>(2q-1)K$, since
$|F_*\cap C|+|F_*\cap D|\le K$. On a first-line violation
use the first gain vector. On a second-line violation use
the second. In either case
\[
                         (u-\pi)\cdot g> 4\sigma .
\]
Indeed the first gain is the measure-dependent part of
the first test divided by $2K$, and in the second case the
target violates both alternatives while the measure satisfies
at least one with a margin.

For clarity let $p_v=y_v/\sum_j y_j$. Replacing $p$ by
$\pi'$ can only increase $\sum_v u_v\ln p_v$. To see this,
the log ratios $\ln(\pi'_v/p_v)$ equal a common value on
uncapped entries and are at most that value on capped ones,
where $u_v\le\pi'_v$. Their average under $u$ is therefore
at least their average under $\pi'$, which is nonnegative
by relative entropy. Before capping the increase from $\pi$
is already at least
\[
 \sum_v u_v\ln(1+\sigma g_v)-\ln(1+\sigma\pi\cdot g)
             \ge \sigma(u-\pi)\cdot g-\sigma^2/2
             > \sigma^2 .
\]
The potential $\sum_v u_v\ln\pi_v$ starts at $-\ln n$ and cannot be positive.
Following a violation at every step is impossible.
This proves simultaneous coverage. The recursion tree is
polynomial for fixed $\sigma$. Rational updates can use a
common integer denominator. After multiplying by fixed integer
factors for the gains, normalize the uncapped weights by their
sum and the available mass. Bit lengths grow by
$O_\sigma(\log(n+1))$ per level.

\end{proof}

To see how much precision is needed in these requests, suppose
$\mu$ is given and an unknown separator passes at $a=q-8\sigma$.
We want a separator passing at $q-4\sigma$, allowing slack
$8\sigma K$ in the first line of~\eqref{twa:balanced} and
at least $4\sigma K$ in the second. The next section shows how
to use this slack with a linear number of Boolean variables.

\section{Deterministic balance requests}\label{twa:sec:det}

Fix one request of Lemma~\ref{twa:lem:balance}. Write
$\mu=K\pi$, where $\pi$ is a probability distribution.
We need estimates of deleted mass and of the mass of each
surviving component. There may be far more vertices than $K$.
We first show how to estimate sums of Boolean disjunctions
on just $O(K)$ bits. We then choose a small set of marks
and encode the required estimates on their states.
Throughout this section, the degree of each input polynomial
is independent of the chosen exponential rate.

\subsection{Approximating many disjunctions}

\begin{lemma}[Approximating a weighted sum of disjunctions]\label{twa:lem:or}
Let $b$ and $\xi>0$ be fixed. On $m\le bK$ bits let $P$
be a sum of nonnegative rational weights times disjunctions
of subsets of the bits. Total weight is at most one.
For every fixed rate $\eta>0$ one can offer cases, each
fixing some bits and giving a linear-size bounded fan-in
circuit for a numerator with denominator $cK$ for a fixed
integer $c$. Every input belongs to some case. On every
input consistent with a case, its estimate differs from
$P$ by at most $\xi$. List construction and enumeration
take $O_{\eta,b,\xi}(2^{\eta K}\poly(\mathrm{input}))$ time.
\end{lemma}
\begin{proof}
First reduce the arity on a covering case. Choose a large
integer $A$. Enumerate each subset $T$ of at most $K/A$
bits. Require its bits true, remove all disjunctions they hit,
and record their contribution as a constant. Then force false
every other bit whose total residual incident weight exceeds
$A/K$. Every input belongs to some such case. Indeed, for
analysis, keep picking any true bit whose still uncovered
weight exceeds $A/K$. Each step covers that much fresh weight,
so the resulting set is among our guesses. Upon stopping all
the bits that we force false really are false.

The binomial bound makes the enumeration cost at most
$2^{\eta K/3}$ up to constant and polynomial factors for
large enough $A$. After simplification, the sum of weights
times residual arities is at most $bA$. Drop disjunctions
of arity more than $d=\lceil 3bA/\xi\rceil$ at error at
most $\xi/3$ for \emph{every} consistent input, even on
a case produced by a guess with no greedy interpretation.

\paragraph{A deterministic small sample for bounded arity.}
Include the constant as a true test and pad the weight to
one by a false test. Let $p(x)$ be the mean of the resulting
random Boolean test. Use its multilinear polynomial on
Boolean inputs. Its degree is at most $d$. Take $M=cK$
independent tests and let $\widehat p(x)$ be the sample
average. Put $l=\lceil\lambda K\rceil$ for a sufficiently
small constant $\lambda>0$, chosen after $d$. For any fixed
$x$, integrating the tail bound $2\exp(-2M t^2)$ gives
\[
  \mathbb E\big[(\widehat p(x)-p(x))^{2l}\big]
      \le 2(l!)/(2M)^l \le 2(l/M)^l .
\]
Choose $c$ large enough that $2^{bK+1}(l/M)^l<(\xi/2)^{2l}$.
Sequentially fix tests minimizing the conditional expected
sum of these moments over all $2^m$ assignments. At the end
every error is less than $\xi/2$.

Here this minimization is effective without enumerating
all inputs. If a fixed prefix of $i$ tests has sum $h(x)$,
the remaining sum at $x$ is binomial with parameters
$M-i,p(x)$. Expand $(h(x)+Z-Mp(x))^{2l}$ and use that
the $j$th moment of $Z$ is a polynomial in $p$ of degree
at most $j$, by factorial moments. The conditional
moment is therefore a polynomial of degree at most $2dl$
in the bits. Reduce $x_v^2=x_v$ throughout. Specifically, the falling factorial
$(Z)_j=Z(Z-1)\cdots(Z-j+1)$ satisfies
$\mathbb E[(Z)_j]=(M-i)_j p^j$. A square-free monomial
of degree $s$ sums to $2^{m-s}$ over the cube. Thus the
conditional expectation can be obtained directly from
the coefficient array.
The coefficient arrays have length at most
\[
  \sum_{j=0}^{2dl}\binom mj
       \le 2^{O_{b,d}(\lambda\log(2/\lambda)K)}
\]
for all sufficiently large $K$. Direct polynomial products,
sums, and trying each possible next test take polynomial
time in this length and the input size. Use common
denominators raised to powers $O(l)$, with polynomial
bit lengths. Choose $\lambda$ small enough for the remaining
rate. Bounded $K$ is handled separately. Each sampled test
needs at most $O(d)$ gates, and linear addition circuits
give the required numerator. This proves the lemma.
\end{proof}

\subsection{Representing component mass by marked colors}

The estimates we need are asymmetric. For completeness an
upper bound on each color class suffices. For soundness we
need to account for each component individually, even if
many components have the same color.

\begin{lemma}[Estimating one component at a time]\label{twa:mass}
For fixed $\xi>0$ one can construct in polynomial time
a set $M$ of $O_\xi(K)$ marks
containing $W$. For a deletion set $D$ of size at most $K$
and any coloring of $G-D$ in which adjacent survivors agree,
use the Boolean flags on $M$ for deletion and surviving colors.
We construct disjunction sums $P_0$ and $P_i$ for each
color $i$, each sum of total weight at most one. They have
the following properties.
\begin{enumerate}
\item $|P_0-\pi(D)|\le\xi$.
\item $P_i\le\pi(\text{all vertices of color }i)+\xi$.
\item For every component $C$ of color $i$, either
$\pi(C)\le P_i+\xi$ or $C\cap W=\varnothing$ and
$\pi(C)\le\xi$.
\end{enumerate}
The same marks and expressions work for every coloring
and every deletion within the cap.
\end{lemma}
\begin{proof}
Round $\pi$ to a distribution $\omega$ with a common polynomial
denominator and total variation at most $\xi/10$. Fix an integer
$J>20/\xi$. Use thresholds $T=4,8,\ldots,4\cdot 2^{J-1}$,
with largest value $T_{\max}$. Set
\[
               \tau=\frac{\xi}{100T_{\max}K}.
\]
Initially mark and remove $W$ and every vertex of mass at
least $\tau$. Their set is $H$ and its size is $O_\xi(K)$.
For each component of $G-H$ of mass below $\tau$ reserve
the whole component for the disjunction rule below.

\paragraph{A partition of the remaining components.}
Start with the other components as connected parts of mass
at least $\tau$. Keep this lower bound and a spanning tree
in each part. Apply any of the refinements below, restarting
the inspection after a change. Every change either increases
the number of parts or preserves it and strictly decreases
the sum of squares of their masses. There are polynomially
many changes by the common denominator. The operations
needed to detect each change are detailed here.

For each choice of $T$, call a part large if its mass is
at least $T\tau$. In each large part choose a weighted
centroid of its spanning tree. Each branch has mass below
$\tau$, since otherwise it can be split off, leaving
at least half the mass behind. Make that split if possible.
Consider the induced graph on the union $U$ of all large
parts minus their centroids. Its components consist of
whole tree branches. Each has mass below $\tau$ in a
stable partition. Indeed if some component has mass at
least $\tau$, gather adjacent whole branches in a connected
order until their mass reaches $\tau$. It is then below
$2\tau$. Split them off together as one new connected part.
Every donating part remains connected through its centroid
and retains at least $\tau$.

Call a component $C$ of $G[U]$ bad if it touches a part of
mass below $T\tau$ in the partition. For any such neighboring
part of mass $y$ try moving all of $C$ to it. All affected
parts stay connected and retain the lower bound. Write $x_j$
for donor masses, $p_j$ for how much each contributes,
and $p=\sum_j p_j=\omega(C)<\tau$. In the absence of a
decreasing move the square-sum comparison gives
\[
             \sum_j p_j(x_j-y)\le(p^2+\sum_jp_j^2)/2
                                      \le p^2 .
\]
All terms on the left are nonnegative. A donor of size
at least $2T\tau$ has $x_j-y\ge T\tau$, so such donors
contribute at most $p/T$ in total. Hence the mass of all
bad components is at most twice the mass of the parts
in $[T\tau,2T\tau)$. These ranges are disjoint over the
$J$ thresholds. Use a threshold with total bad mass at
most $2/J$, which exists by averaging in the stable
partition. This completes the partition algorithm.

\paragraph{Counting the mass.}
Mark the centroids of all large parts and one representative
per nonlarge part of the partition. The number of parts
is at most $1/\tau$, since each has mass at least $\tau$. Form $P_0$ from the individual deletion
flags of $H$ and of the large-part centroids, with their
own masses. Every remaining vertex has mass below $\tau$,
so at most $K\tau$ deleted mass is missed.

For $P_i$ use these rules.
\begin{enumerate}
\item Use the own mass of each vertex of $H$ or large-part
centroid times its surviving color-$i$ flag.
\item Use the entire mass of a nonlarge part times the
surviving color-$i$ flag of its representative.
\item Ignore bad components. Each other component of $G[U]$
and each reserved component of $G-H$ has mass below $\tau$
and all its external neighbors in $H$ or among the
large-part centroids. Use its mass times the disjunction
of the surviving color-$i$ flags on these neighbors.
\end{enumerate}
The last assertion on the neighbors follows from the
definition of bad and the reservation of \emph{whole}
initial components. The counted sets are disjoint.
The nonlarge parts hit by $D$ weigh at most $KT\tau$
altogether. The pieces in the last rule hit by $D$ weigh
at most $K\tau$. All other nonlarge parts are connected
and correctly charged. All other pieces in the last rule
are connected and charged to their actual color if they
have any surviving neighbor. Without such a neighbor they
are isolated components of mass below $\tau$, disjoint
from $W$. Thus the three properties follow from
\[
             \xi/10+2/J+K(T+1)\tau<\xi .
\]
In particular mass of isolated, uncharged pieces need
not be small in aggregate. The upper bound needed for
soundness concerns one actual component at a time.

\end{proof}

\subsection{Implementing a balance request}
\begin{lemma}[Finding a balanced separator]\label{twa:request}
There is a deterministic $2^{o(K)}N^{O_\epsilon(1)}$ procedure
which returns a set $D$ with $|D|\le K$ passing at $q-4\sigma$,
or correctly reports that no such set passes at $a=q-8\sigma$.
\end{lemma}
\begin{proof}
Suppose a set passes at $a$. Its surviving components can
be grouped into 16 color classes, each meeting the same two
tests~\eqref{twa:balanced}. Indeed a group $U$ of combined
mass $\mu(U)+|W\cap U|\le aK$ passes automatically, since
$\mu(D)\le K$. Keep each heavier component alone. Merge
smaller groups while their combined mass stays at most $aK$.
At most one final group has combined mass at most $aK/2$,
and the total is at most $K+|W|<3K$. Since $a>1/2$,
16 colors suffice.

Take $\xi=\sigma/10$ in Lemmas~\ref{twa:mass}
and~\ref{twa:lem:or}. Represent the deletion or color of each
mark by a constant number of control bits. Enforce equality
across surviving marked edges. A surviving mark pins all its
unmarked neighbors to its color. On the unmarked graph use
Lemma~\ref{tw:pins}, counting all marked and unmarked
deletions together against $K$.

Use the disjunction estimates for the deleted set and each
of the 16 colors. For each color $i$, let $\widehat\mu_i$
be its estimate multiplied by $K$, $\widehat\mu_0$ the
analogous estimate of the deleted mass, and $w_i$ the
exact number of surviving marks of $W$ with color $i$.
Impose
\[
 \begin{aligned}
     2\widehat\mu_i+\widehat\mu_0+w_i
                      &\le (1+2a)K+3\sigma K,\\
     \widehat\mu_i\le aK+3\sigma K\quad &\text{or}\quad
            \widehat\mu_i+w_i\le 2aK+3\sigma K .
 \end{aligned}
\]
After multiplication by $K$ the sample averages have a
fixed denominator. Linear-size addition and comparison
circuits suffice. Include their gate bits among the controls
and encode the gates by bounded-width clauses.

The true grouping has a covering choice of all disjunction
cases. Each estimated mass exceeds the corresponding true
mass by at most $2\xi K$, so the displayed tests pass.
Conversely $\mu(D)\le\widehat\mu_0+2\xi K$. Every actual
component $C$ of color $i$ satisfies
$\mu(C)\le\widehat\mu_i+2\xi K$ and $w_C\le w_i$,
including the isolated exception in Lemma~\ref{twa:mass}.
The additional error in the first line is at most $6\xi K$
and in the second at most $2\xi K$. Since
$3\sigma+6\xi<4\sigma$, both tests of~\eqref{twa:balanced}
hold at $q-4\sigma$.

Try all joint cases at a sufficiently small fixed rate.
There are constantly many sums. Once this rate is fixed
there are $O_{\epsilon,\eta}(K)$ control and gate bits and
the remaining search is subexponential in $K$. Verify the
separator with the original weights. The rate simulation
of Proposition~\ref{g:three} proves the stated time.
\end{proof}

\section{A bounded host with exact interface constraints}\label{twa:sec:host}

It remains to check whether two choices of a separator can
be joined through intermediate positions that we have not
enumerated. For this purpose we solve a problem on a fixed
host tree. We give the proof at scale $p$ and use it with
$p=K$ on a path of three nodes.
Recall the labels of Section~\ref{twa:sec:walk}. At each
vertex the meet and join merely reorder the two labels, so
separator size is modular,
\[
       \ordTW{C\wedge D}+\ordTW{C\vee D}=\ordTW C+\ordTW D .
\]
An oriented host edge induces a separation by the locations of the
subtrees, with the tail on the left. Its separator is the adhesion,
the intersection of the two paid bags. Reversing orientation replaces
a label $i$ by $2-i$.

\begin{lemma}[Subdividing a fixed host without changing the marked interfaces]\label{twa:lem:host}
Fix a finite tree $H$ and a constant $\delta>0$. A decomposition
of $G$ of capacity $O(p)$ is supplied. Suppose a local solution
for $W$ is sought on $H$, with individual node bounds $b_t=O(p)$
and adhesion bounds $a_e=O(p)$. A prescribed $O(p)$ vertices
including $W$ are marked. There can be additional constraints
on their subtrees and payment flags expressible by the controls
of Lemma~\ref{tw:pins}. At a given edge we also
allow upper bounds on the adhesion size in disjoint groups
of components outside a prescribed subset of the marks,
including a linear total number of control terms. A constant
number of such systems can be imposed.

In deterministic $2^{o(p)}N^{O_{H,\delta}(1)}$ time
we can either rule out the required solution on $H$ or
find a local solution on a subdivision of $H$ with the
following guarantees. Each original edge has
a designated central bag equal to an adhesion satisfying its
bound. Traces of marks on the original nodes, payment flags, and
their three labels at each designated interface satisfy all the
constraints. The original node $t$ and all subdivision nodes on
its side up to, but excluding, a central bag have capacity at most
$b_t+\lfloor\delta p\rfloor$.
\end{lemma}

Here a central bag can be read as a cut on either incident edge
of that bag. In particular, we can discard the part beyond it
and retain a decomposition on the inclusive side with that
specified end bag.

\begin{proof}
Write $d=\lfloor\delta p\rfloor$.
For the existence argument fix a witness. It pays for at most
$\sum_t b_t=O_H(p)$ distinct vertices. Give each paid vertex
a home at any one of its bags in the supplied decomposition.
Root that decomposition and work up from its leaves. When more
than $d$ homes have accumulated, select the current bag and reset
the count passed to the parent to zero. The charges for selected
bags are disjoint, so only a constant number are selected. Each
component of the decomposition tree minus these nodes contains
at most $d$ homes. Add the selected bags to the marks, obtaining
a set $M$ of size $O_{H,\delta}(p)$. Every component $D$ of
$G-M$ contains at most $d$ paid vertices, since its occurrence
subtrees together form a connected set avoiding all selected
nodes. Enumerate the choices of bags in polynomial time.

\paragraph{A small system of requests.}
Use controls to assign every mark a subtree of $H$ and a payment
flag, requiring payment on $W$ and on all nonsingletons. Check
intersection on edges within $M$. Write $m_t$ for the number of
paying marks at $t$ and $m_e$ for the number crossing $e$.
Use the following independent requests in each $D$.
\begin{enumerate}
\item For $e=tu$ oriented from $t$ to $u$, choose a minimum-order
separation $S_e$ of $D$. A neighbor of a mark wholly on the $t$
side must have label at least 1, and a neighbor of a mark wholly
on the $u$ side at most 1. This is a two-color request with
deletions. Bound the order in $D$ by $d$. Include the grouped upper bounds on the order, adding the appropriate marked counts. For the sum $s_e$ of
orders over all $D$ require
\[
     s_e+m_e\le a_e,\qquad
     s_e+m_t\le b_t,\qquad s_e+m_u\le b_u .
\]
\item At $t$, buy a set $T_t$ of vertices of $D$, and color the
remaining vertices by an edge incident with $t$ or the extra
color $*$. Adjacent survivors agree. A mark missing $t$ pins
its neighbors to its direction from $t$. An omitted mark at $t$
pins its neighbors to $*$. Paying marks at $t$ give no pins
in this request. Minimize $|T_t|$, require $|T_t|\le d$ in $D$,
and bound the sum over $D$ by $b_t-m_t$.
\end{enumerate}
For the edge request the witness pays exactly the unmarked
vertices crossing that edge. These are among the paying vertices
at each incident node. For the node request at $t$ buy all paying
unmarked vertices there and use $*$ for unmarked vertices
omitted at $t$. Every other unmarked subtree misses $t$ and
determines a unique incident direction. Intersecting subtrees
that miss $t$ have the same direction. An omitted mark occurs
only at $t$, so each of its surviving neighbors in the node
request must also occur just at $t$. Replacing any request by a minimum preserves
all the bounds. The number of requests per graph vertex is
bounded in terms of $H$. The pin activations are tests on single
marks. These are precisely instances of Lemma~\ref{tw:pins}.

\paragraph{Nesting the interfaces.}
After fixing the controls recompute the minimum separations in
the full graph of each $D$, using ordinary vertex cuts. Root $H$
and, in the orientation away from the root, always take the
coordinatewise largest minimum. Such an extremum exists by
modularity and can also be found by testing stronger lower
bounds successively. For an earlier and a later edge on an
oriented path the allowed lower and upper label bounds are
nondecreasing. Thus the meet is feasible for the first and the
join for the second, and both are minimum. Either the first
choice was smallest in the path orientation, or the second
was largest, so the two are ordered. In particular, when read
outwards at $t$, any two distinct incident edges satisfy
\begin{equation}\label{twa:nesting}
S_e(v)+S_f(v)\ge2.
\end{equation}

\paragraph{Fitting a node to all its interfaces.}
For an edge $e$ directed out of $t$, let $L_e$ be 1 on $T_t$,
0 on survivors colored $e$, and 2 on other survivors, including
color $*$. These are separations. We can arrange $L_e\le S_e$
simultaneously. Replace $L_e$ by $L_e\wedge S_e$. The join
is feasible for the edge request, since a neighbor of a mark
wholly in direction $e$ already has $L_e\le1$. The meet therefore
has order at most $|T_t|$. A change to 1 buys the vertex and a
change to 0 makes it a survivor colored $e$. A new survivor
cannot have a conflicting pin, by the lower bounds on $S_e$.
It cannot border a survivor of any other color, by the separation
property of the meet. All other surviving edges and pins still
agree. Previously imposed inequalities $L_f\le S_f$ for $f\ne e$
persist. Indeed a change to 1 has $S_e=1$, hence $S_f\ge1$
by~\eqref{twa:nesting}, and the new $L_f$ equals 1. A change
to 0 has $S_e=0$, hence $S_f=2$, allowing the new $L_f=2$. This proves the simultaneous claim
by processing each edge once.

\paragraph{Interpolating one side of an edge.}
Create a central bag comprising the crossing marks and the
unmarked vertices of label 1 in $S_e$. In the stretch from $t$
to this bag, carry all paying marks of $t$ up to the last node
before the central bag. For unmarked vertices use successive
cuts from $L_e$ to $S_e$. Change one entire component $D$ at a
time, processing all nonincreases of order before increases.
Between two successive cuts use a bag that pays for the union
of their separators. A vertex jumping directly from 0 to 2
is omitted at that node. The total order throughout is bounded
by the larger of the endpoint totals. Each union costs at most
$d$ extra since the changed component pays at most $d$ at
either end. If $s_t=\sum_D|T_t\cap D|$ denotes the total at the
$t$ end (with the $T_t$ chosen separately in the components),
the capacity needed anywhere on this stretch is at most
\[
            m_t+\max\{s_t,s_e\}+d\le b_t+d .
\] Include a
copy of the last cut even if there are no changes. Treat the
other end symmetrically.

For clarity, on the first edge of the stretch use $L_e$ on
unmarked vertices. On the last edge entering the central bag
use $S_e$. A paying mark at $t$ crosses each cut up to the
last, where precisely the prescribed crossing marks remain.
A mark missing $t$ stays on its prescribed side throughout
this half, as does a mark omitted at $t$. Every cut separates
the graph. For marks missing $t$ this follows from the
direction pins at the first cut and the edge pins at the
last, and for omitted marks from the $*$ pins and the edge
pins. Marks within $M$ retain their original intersections.

These labels indeed describe subtrees. At an original node an
unmarked vertex either pays there, is omitted there, or points
into one unique direction. Along each stretch the labels are
nondecreasing in the direction of traversal, with the two
copies of the central cut agreeing in that orientation. Thus
the places where the vertex appears are connected and nonempty.
Equivalently, the edges labeled 1 form a connected trace when
present, and a vertex with none has a unique node toward which
all cuts point. Any two disjoint subtrees would be separated by
an edge with opposite exclusive labels. This is impossible for
adjacent vertices. This verifies the local solution.
The only guesses from the supplied decomposition are a
constant number of bags. For each trial we invoke
Lemma~\ref{tw:pins} at scale $O_{H,\delta}(p)$ and do
polynomially many ordinary flow and subtree computations.
This proves the running time.
\end{proof}

\section{Testing transitions and completing the search}\label{twa:sec:algorithm}

Make a directed graph on all states of all list entries in
Lemma~\ref{twa:lem:balance}. Include a source with sole orientation
$\bot$ and a sink with sole orientation $\top$, each having
empty separator.

For each ordered pair of states, try each choice of their
kept orientations $A,A'$. Seek two positions $F\le F'$,
both of order at most $K$, that satisfy the directed tests
$A\to F$ and $F'\to A'$ of Section~\ref{twa:sec:represent}.
The search must supply an admissible walk between $F,F'$
at capacity $B$. It suffices to succeed whenever the two
positions can be chosen to satisfy \eqref{twa:truechain}. Include the directed
edge only with such a verified walk, including the directed
tests at both ends.

\begin{lemma}[Testing a transition with two unknown separators]\label{twa:lem:transition}
There is a deterministic $2^{o(K)}N^{O_\epsilon(1)}$
test of an ordered pair of orientations. It returns only
verified walks from the first to the second. It succeeds
whenever some $F\le F'$ satisfying~\eqref{twa:truechain}
pass the two directed connection tests.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{twa:lem:host} with $p=K$ and
$\delta=\sigma$. Use the three-node path with node and
adhesion bounds as follows.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\foreach \x/\capword in {0/{5K},4.35/{\lfloor(1+q)K\rfloor},8.7/{5K}}{
  \node[draw=ocean,rounded corners=2pt,fill=tint,
        minimum height=24pt,minimum width=74pt] at (\x,0) {$\capword$};
}
\draw[thick,ink] (1.31,0)--(3.04,0)
                  (5.66,0)--(7.39,0);
\node[above] at (2.175,0) {$F$};
\node[below] at (2.175,0) {$K$};
\node[above] at (6.525,0) {$F'$};
\node[below] at (6.525,0) {$K$};
\end{tikzpicture}
\end{center} Mark $W$ and both
candidate separators $\sepTW A,\sepTW{A'}$. The two host edges
are read from left to right as $F,F'$. For example, a subtree
consisting only of the middle node gives the pair of labels
$(0,2)$ and jumps over both interfaces. A subtree spanning the
path gives $(1,1)$. The six nonempty subpaths correspond
bijectively to the six pairs $0\le i\le j\le2$.

For completeness, assume the desired positions exist and
satisfy \eqref{twa:truechain}. They define the traces in this host. Pay for
the union of the separators at the middle and for the
members of $W$ strictly between. This fits $(1+q)K$ by
\eqref{twa:truechain}. At the outer nodes pay for the incident separator
and for the required vertices on that side. Other singleton
occurrences, including extra marks, may be omitted.
There are no disjoint adjacent traces, since that would
give opposite exclusive labels at one of the two edges.

We explain all extra constraints in the host request.
Consider one end with candidate separator $D$, orientation
$A$ and unknown edge $F$. The numbers $d_L,d_R,d_0$ are
on marks and can be enumerated and checked. Fix the
alternative of \eqref{twa:eq:choose} being tested. Its
remaining bound on $s_L$ or $s_R$ is an upper bound on
the edge price in a union of components of $G-D$. Each
component bound in \eqref{twa:eq:fa} or \eqref{twa:eq:af}, as
appropriate for the direction, is likewise an upper bound
on the edge price in one component, plus a count on $W$.
Indeed $D$ is marked, so every unmarked component in
Section~\ref{twa:sec:host} is wholly inside one component of
$G-D$. Marked contributions to a separator count are
ordinary control literals. Explicitly, with $M$ the enlarged
set of marks in the host search, the unknown term at a component
$C$ of $G-D$ is
\[
  |S_F\cap C|=
  \sum_{v\in M\cap C}[F(v)=1]+
  \sum_{\substack{U\text{ component of }G-M\\U\subseteq C}}
                                  |S_F\cap U|.
\]
The second summands are the local edge prices. These sums have
disjoint supports at a given end. The other end uses its own edge
copy. Thus they are among the grouped budgets allowed
by Lemma~\ref{twa:lem:host}. Replacing a separation in any unmarked piece
by a minimum can only help. No identity of a purchased
unmarked vertex has to be specified.

\step{Recovering the walk}
For soundness, the host search gives two ordered designated
interfaces of the requested orders, satisfying the tests.
Retain the path between these two interface bags. Every
bag there has size at most $(1+q+\sigma)K\le B$.
Read its edge positions with the designated positions
at its ends. Successive separators fit their intervening
bag. A skipped component there has all its neighbors
in that bag, and all its required vertices are paid in
it as well. This gives \eqref{twa:eq:jump}. More explicitly,
a vertex jumping from 0 to 2 occurs only at the intervening
node, since the host is a path. Its neighbors that do
not make the same jump have to extend across at least
one of the adjacent edges. This proves the claim.
\end{proof}

\closingpiece{268pt}

\begin{proof}[Proof of Theorem~\ref{tw:result}]
On the chain of Lemma~\ref{twa:lem:true} take the last
position with $|W\cap L_F|\le qK$ and the first with
$|W\cap R_F|\le qK$. If the two ranges overlap, one
position satisfies both tests. Use it twice to witness
the edge from the source to the sink. Otherwise use these
two positions for the source and sink, respectively.
All strictly intermediate positions are interior. For
each such position use Lemma~\ref{twa:lem:balance} with its
separator and then Lemma~\ref{twa:lem:represent} to choose
a state. Each consecutive pair in this sequence passes
the joint search by Lemma~\ref{twa:lem:transition} and the
endpoint observations in Section~\ref{twa:sec:represent}.
Consequently the sink is reachable. The algorithm does
not need to enumerate the true chain.

Conversely any found path expands into an admissible
walk at capacity $B$, switching kept orientations inside
states when necessary. Lemma~\ref{twa:lem:walk} yields a
local solution, verified before each improvement.

By Lemmas~\ref{twa:lem:balance} and~\ref{twa:request},
failure to obtain the required list certifies
$\operatorname{tw}(G)>k$. If the list is obtained but the
sink cannot be reached, the chain argument gives the same
conclusion. We may take a simple path in the state graph.
The number of states is polynomial because each list entry
has at most two large components. The tests and host choices
are polynomial in number for fixed $\epsilon$. Each call
takes $2^{o(K)}N^{O_\epsilon(1)}$ time, with integer capacities
rounded down where needed. Since $K=k+1$ and there are at most
$n^2$ local improvements, the claimed bound follows.
\end{proof}
\clearpage
\unit{barriers}{Lower bounds for cuts, bisection and feedback problems}
\section{What follows from a logarithmic budget?}\label{hard:common}
The cut lists of Section~\ref{chap:parity} describe a minimum cut
for each terminal query. Here the \emph{location} of a cut is
itself an assignment. A few further edges can check an arbitrary
compatibility table on that assignment. This permits a small optimum
without giving a short list of interchangeable choices.

\begin{lemma}[Logarithmic budget]\label{hard:lemma}
Suppose a polynomial-time mapping preserves the answer to
$t$-Clique on $n$ vertices and has parameter
$K\le f(t)\log(n+2)$ with $f$ a fixed polynomial. An effective
deterministic $2^{o(K)}N^{O(1)}$ algorithm for the image problem
implies $\fastbar$. A deterministic polynomial compression to a
fixed language implies $\compbar$ under~\cite[Theorem~3]{fg}.
\end{lemma}
\begin{proof}
We spell out which quantifier on the budget is used in
the two applications of Theorem~\ref{R:thm:barriers}.
Increase $f$ so that $f(t)\ge1$. For time, use the effective
threshold at rate $1/f(t)$. Beyond it the exponential factor
is at most $2^{K/f(t)}\le n+2$. Below it, a computable function
of $t$ suffices. For compression, group Clique inputs by $t$.
For $p$ instances of order at most $n$, take their disjoint
union \emph{before} applying the mapping. For $t\ge2$
the union has a $t$-clique exactly when one input does, and
\[
 K\le f(t)\log(pn+2)\le f(t)\bigl(\log(p+1)+\log(n+2)\bigr).
\]
The compression conclusion follows by the same
OR-cross-composition as in Theorem~\ref{R:thm:barriers}. A promise on the
output, such as connectedness or an exhibited solution of cost
$K+1$, is preserved by this order of operations. We use that
consequence for ordinary decision problems on restricted graph
families.
\end{proof}
\begin{corollary}[The parameter in an oracle query]\label{hard:turing}
Under the assumptions of Lemma~\ref{hard:lemma}
the target problem is $\mathrm{WK[1]}$-hard. If
its unparameterized language belongs to
$\mathsf{NP}$, a polynomial Turing kernel for it
gives a polynomial Turing kernel for Clique at
parameter $p=t\lceil\log_2(n+2)\rceil$.
\end{corollary}
\begin{proof}
Clique at this parameter is $\mathrm{WK[1]}$-complete
by Hermelin et al.~\cite[Theorem~3]{mc:1}. The
reduction bounds $K$ by a polynomial in $p$. Run the
assumed Turing kernel on the image. Each oracle
query has length polynomial in $K+1$, so it reduces
to an ordinary Clique instance of length polynomial
in $p+1$ by NP-completeness. Its Clique parameter
too is polynomial in $p+1$ after capping the requested
size by the order. This translates the oracle calls
back to the same problem, including adaptive queries.

The same argument applies to any problem in
$\mathrm{WK[1]}$ whose unparameterized language
is NP-complete, using the reduction to parameterized
Clique first. For an arbitrary member one obtains
a polynomial Turing compression with short Clique
queries.
\end{proof}

A one-unit gap is especially
informative. Even a solution costing just one more than the
budget can leave a hard exact question.

\section{The cost of a matching cut}
A matching cut partitions the vertices into two nonempty shores
so the crossing edges form a matching. Think of each shore as a
color. These colors do not refer to a bipartition used to construct
the graph.

\begin{theorem}[Matching Cut with a supplied cut]\label{hard:matching}
There is a reduction as in Lemma~\ref{hard:lemma} to Matching Cut
on connected simple bipartite graphs of maximum degree four,
with $K=O(t^2\log(n+2))$. We may supply a matching cut of size
$K+1$ and guarantee that the optimum is $K$ or $K+1$.
\end{theorem}
\begin{proof}
\step{Choose one root-to-leaf path}
In a four-cycle put a parent $p$ and a reference $z$ opposite one
another. Call the other two vertices its children. If $p,z$ agree,
both children must agree with them, since a child of the other
color would have two crossings. If they disagree, the children
must also disagree, since otherwise one parent has two crossings.
In this case either choice of the child matching $p$ works and
the price is always two. With $\chi$ the shore bit, the
complete truth table is
\[
  (\chi(x),\chi(y))\in
    \begin{cases}
       \{(\chi(p),\chi(p))\}&\chi(p)=\chi(z),\\
       \{(0,1),(1,0)\}&\chi(p)\ne\chi(z).
    \end{cases}
\]
\begin{center}
\begin{tikzpicture}[x=1.04cm,y=.9cm]
\foreach \offset/\a/\b/\h in {0/ink/ink/ink,4/ink/ocean/ocean,8/ocean/ink/ocean}{
 \begin{scope}[xshift=\offset cm]
 \coordinate (p) at (0,1); \coordinate (z) at (0,-1);
 \coordinate (x) at (-1.1,0);\coordinate (y) at (1.1,0);
 \draw[dim] (p)--(x)--(z)--(y)--cycle;
 \ifnum\offset=4\draw[rust,line width=1.5pt] (p)--(y) (x)--(z);\fi
 \ifnum\offset=8\draw[rust,line width=1.5pt] (p)--(x) (y)--(z);\fi
 \fill[ink] (p) circle(3.25pt); \fill[\h] (z) circle(3.25pt);
 \fill[\a] (x) circle(3.25pt);\fill[\b] (y) circle(3.25pt);
 \node[above=1pt] at (p) {$p$};\node[below=1pt] at (z) {$z$};
 \node[left=2pt] at (x) {$x$};\node[right=2pt] at (y) {$y$};
 \end{scope}
}
\end{tikzpicture}
\end{center}
\figcap{The three possibilities up to interchanging the shores.
The highlighted edges are exactly the crossings. The two choices
on the right transmit a bit at the same price.}

Use this fork at every internal vertex of a full binary tree. Give
every tree the same root value $s$ and the same reference $z$.
Each incidence uses a fresh port in the monochromatic representation
of its variable described below. If $s,z$ agree, the entire graph
has one color. Otherwise exactly one path in each tree has the color
opposite to $z$, called active. A tree of height $h$ chooses one of
$2^h$ codes at cost $2h$.

\step{Check an arbitrary binary table}
Variable $i$ has height $h_i\ge1$ and a surjective decoding of
its leaves to its domain. For each constraint $ij$ form two trees
of height $h_i+h_j$. The first reads a code $a$ followed by $b$,
and the second reads in reverse coordinate order. Put matchings
between the leaves for $i$ and the depth-$h_i$ prefixes of the
first tree, and for $j$ and the corresponding prefixes of the
second. Match each leaf $(a,b)$ of the first tree with $(b,a)$
of the second. Finally join every forbidden leaf of the first
to $z$. All comparison edges use private ports.

Exactly one position in each compared list is active. For two lists of length $m$ with active positions $a,b$,
the crossing cost of their matching is
\[
             \sum_{j=1}^m |[j=a]-[j=b]|=2[a\ne b].
\]
A selected forbidden leaf costs one. Thus for fixed variable codes the minimum
additional cost at this constraint is exactly the indicator of a
violation. Copying the codes faithfully attains that value, and
disagreement cannot improve it. The complete optimum is
\begin{equation}\label{hard:eq:tables}
  2\sum_i h_i+4\sum_{ij}(h_i+h_j)
               +\min_x\#\{\text{constraints violated by }x\}.
\end{equation}

\step{Realize every logical variable}
A $K_{2,3}$ is monochromatic. If the two vertices on the first
side were split, the three common neighbors would force too many
crossings there. Once the first side agrees, no common neighbor
can disagree. Glue a copy with parts $\{a,b\},\{c,d,e\}$ to
a copy with parts $\{c,f\},\{a,g,h\}$ along $ac$. This leaves
degree-two ends $d,g$ on opposite sides of a bipartition. At
either end attach a new $K_{2,3}$ by one vertex of its larger
part. The other two on that part supply a fresh port and the next
end. A port starts at degree two and is used in only one fork
or one comparison edge. Use opposite bipartition sides on the
two pairs of a fork, and on the ends of a comparison edge.
Every gluing vertex has degree at most four. This makes all
the logical uses independent with respect to the crossing-degree
constraint. The graph is simple and connected since all trees
share the logical root and reference.

\step{Ensure the unit gap}
Assume $2\le t\le n$, handling the other Clique instances
directly. Take $t$ variables with the original vertices as values. For each
pair require adjacency. Add a dummy value in each domain. Forbid
mixed real and dummy pairs, and allow two dummies together except
on one selected pair. All dummies give a known assignment with
one violation. The minimum is zero exactly for a $t$-clique.
Use $h=\lceil\log(n+1)\rceil$ for every domain and pad by repeating
values. The fixed part of \eqref{hard:eq:tables} is
$K=2h(t+4\binom t2)$. There are polynomially many explicit leaves
and ports. The all-dummy solution supplies the required cut.
\end{proof}

\begin{corollary}[Independent cutsets and bounded crossing degree]
\label{hard:stable}
The implications also apply to an independent vertex cutset
with unspecified terminals in the line graph of these inputs,
and to every fixed crossing-degree bound $d\ge1$ in place of one.
\end{corollary}
\begin{proof}
The constructed graphs have minimum degree at least two. Removing
a matching leaves every vertex incident with an edge. Thus a
disconnecting matching gives an independent cutset in the line
graph. Conversely, an independent cutset separates at least two
components containing edges, and the boundary of one component
is a subset of the matching.

For $d\ge2$ use $c=\lfloor d/2\rfloor+1$, so $c\le d<2c$.
Replace each port of a fork by $c$ ports, using complete joins for
the four sides of the fork. One opposite group is permitted and
two are impossible. A live fork costs $2c^2$. Comparison edges
stay single. Use a chain of $K_{2d+1,2d+1}$ for each variable,
sharing one vertex between consecutive copies. Each copy is
monochromatic since a pair on one side of different colors has
more than $2d$ common neighbors. The two sides then agree. An
unused vertex of the required bipartition side gives a fresh port.
The fixed cost in~\eqref{hard:eq:tables} is multiplied by $c^2$,
while the gap remains one.
\end{proof}

\section{A bisection with three simultaneous counts}
In Minimum Bisection we instead require two shores of equal order.
The previous construction enforced one active position by local
degrees. Here a single equality controls three global totals.

\begin{theorem}[Minimum Bisection with a supplied bisection]\label{hard:bisection}
The same logarithmic budget and supplied unit gap hold for
Minimum Bisection on connected simple bipartite graphs of even
order.
\end{theorem}
\begin{proof}
Add a disjoint $K_t$ missing one edge to the Clique input, assuming
$2\le t\le n$. This does not change the answer. Use $n$ for the
new order. Put $h=\lceil\log n\rceil$, $m=2^h$, $q=t(t-1)$,
$H=2hq$ and $K=H-q+1$. Make a full binary tree of depth $2h$ with
root $s$. At level $h$ index vertices by $a\in\{0,\ldots,m-1\}$,
and below $a$ index the leaves by $ab$.

Add a vertex $z$ outside the tree and $H$ private leaves adjacent
to $z$. For $a<b$ add a transpose edge between $ab$ and $ba$.
For $a\le b$ join $ab$ to $z$ if $a=b$, an index is outside the
input, or the pair is a nonedge. Test only one orientation of
a nonedge.

\step{Encode the totals}
Use positive integer masses temporarily. On the shore of $s$ let
$I$ count internal tree vertices including $s$, $J$ the level-$h$
vertices, $L$ the tree leaves, and $R$ the private leaves of $z$.
We require $I+R=H$, $J=t$, $L=q$. Put $B=m^2+H+1$, $C=m+1$.
The masses away from the two anchors $s,z$ are
\[
 \begin{array}{lr}
 \text{nonroot internal tree vertex at depth }i&1+B[i=h]\\
 \text{tree leaf}&BC\\
 \text{private leaf at }z&1 .
 \end{array}
\]
Write $W$ for their sum. Define $D=H-1+Bt+BCq$ and give $s,z$ masses $W-D+1,D+1$
respectively. Here $0\le D\le W$. The two anchors exceed half the
total mass together, so a bisection separates them. The balance
equation reads
\[
                (I-1+R)+BJ+BCL=H-1+Bt+BCq .
\]
Since the tree has $m^2-1$ internal vertices and $R\le H$,
the low digit is smaller than $B$. Also $J\le m<C$.
Reducing first modulo $B$, then dividing out $B$ and reducing
modulo $C$, gives exactly the three required equalities.

\step{Read the objective}
Write $c$ for the number of tree components on the shore of $s$.
The tree degree sum there is $3I-1+L$, while its induced forest has
$I+L-c$ edges. Denote the numbers of crossed transpose and
forbidden-pair edges by $e_{\rm tr}$ and $e_{\rm bad}$.
The total crossing count is
\[
 \begin{aligned}
   &(3I-1+L)-2(I+L-c)+R+e_{\rm tr}+e_{\rm bad}\\
   &\qquad =H-q-1+2c+e_{\rm tr}+e_{\rm bad}\\
   &\qquad =K+2(c-1)+e_{\rm tr}+e_{\rm bad}.
 \end{aligned}
\]
At cost at most $K$ the chosen tree vertices form a connected
subtree containing the root. Each chosen leaf has its level-$h$
ancestor, and the transpose of each chosen off-diagonal leaf is
also chosen. All chosen leaves represent allowed pairs. There
are $q$ of them and exactly $t$ middle labels, so every ordered
pair of distinct labels occurs. They form a clique.

Conversely choose all ordered pairs on any $t$ actual labels,
together with their ancestors. This uses at most $H$ internal
vertices. Include $H-I$ private neighbors of $z$ on the shore of
$s$. The cost is $K$ plus the number of missing unordered edges
among those labels. The added near-clique gives a known solution
of cost $K+1$.

\step{Remove the masses}
Replace mass $w$ by a complete bipartite graph with sides of sizes
$K+1$ and $(2w-1)(K+1)$. Any split costs at least $K+1$. Orient
each original edge arbitrarily and join a first-side port of its
tail to a second-side port of its head. This retains bipartiteness
and connectedness. Whole groups multiply all masses by the same
factor $2(K+1)$, so cuts of cost at most $K$ are exactly the
required bisections. A supplied bisection of cost $K+1$ lifts too.
All masses are polynomial since the number of digits is constant.
\end{proof}

\section{Changing the alphabet of cycle labels}
Here we allow the group itself to grow with the input. A group-labelled graph is balanced if every cycle
has identity product, using the inverse when traversing an edge
backwards. Consider group elements supplied by explicit
permutations, whose degree is allowed to grow.

\begin{theorem}[Growing permutation degree]\label{hard:labels}
For both vertex and edge deletion to balance with explicit
permutation labels there is a reduction from $t$-Clique on $n$
vertices with budget $K=O(t\log(n+2))$. The output graph has
$O(K)$ vertices and edges and maximum degree four. The labels
generate a finite $2$-group. The input length counts their full
descriptions.
\end{theorem}
\begin{proof}
Assume $2\le t\le n$. Use $t$ copies of the vertex domain,
requiring every two selected originals to be adjacent. Set $h=\lceil\log n\rceil$ for $n\ge2$
and pad to $m=2^h$ addresses. Padded choices conflict with all
other domains. For each $i<j$ use a disjoint block of points
$(a,b,z)$ with $0\le a,b<m$ and $0\le z<4$. Use
$P=(0\,2)$ and $Q=(0\,1)(2\,3)$ on a four-point register.
Let $A$ act by $P$ at address $(0,0)$ of each block, and $B$
by $Q$ at every incompatible address. They fix other registers.

An assignment $x$ defines the involution $T$ translating the two
addresses in block $ij$ by bitwise XOR with $x_i,x_j$.
Conjugation by $T$ moves the action of $A$ to $(x_i,x_j)$
in block $ij$. At an unselected address $TAT$ is trivial,
and at a selected compatible address $B$ is trivial. Since
both factors are involutions, the word satisfies
\[
        (TATB)^2=1
          \quad\Longleftrightarrow\quad
        (x_i,x_j)\text{ is compatible for every }i<j .
\] At a bad selected address $(PQ)^2$ is
nonidentity, and effects at distinct addresses cannot cancel.
Expand each occurrence of $T$ into $th$ optional bit translations.
For each bit use three extra disjoint pairs of points. The $j$th
pair is transposed by the optional factor for that bit in each of
passes $j$ and $j+1$. Its parity enforces equality of those decisions.
In fact, if $u_1,\ldots,u_4$ are the four choices for one
bit, the three extra pairs see the respective parities
\[
                   u_1\oplus u_2,\quad
                   u_2\oplus u_3,\quad u_3\oplus u_4 .
\]
All vanish exactly when the choices coincide. The four mandatory
factors $A,B,A,B$ fix the check pairs. The
permutations have degree $4\binom t2m^2+6th$. On each block the
register actions form a direct power of a dihedral group of order
eight, extended by an elementary abelian translation group. The
extra transpositions act on disjoint pairs. This gives the stated
$2$-group restriction.

\step{Make the word a cycle}
Give each position two private ends $l,r$ and join consecutive
positions cyclically by identity edges. A mandatory position is
a single edge. For an optional factor $g$ use two internally
disjoint two-edge routes with products $1,g$. All $K=4th$
optional positions contain disjoint nonidentity cycles. An
edge repair at budget $K$ must break one route per position
and cannot buy elsewhere. After pruning leaves the remaining
cycle evaluates the word.

For vertex deletion give an optional position two extra ends
$l',r'$ and two connectors $u,v$, each adjacent to all four
ends. All routes through $u$ have product one. Assign $g$ to
the two left-to-$v$ edges, with identity elsewhere. The cycles
$lurvl$ and $l'ur'vl'$ are both unbalanced and meet only at
$u,v$. The single affordable purchase must therefore be a
connector. Again the residual cycle computes the chosen word.
Conversely each valid word chooses exactly the needed deletions.
A width-two decomposition of the original cycle of ends extends
by a bag $\{l,r,u\}$ per connector in the edge case. In the vertex
case use $\{l,r,u,v\}$ and two leaf bags for the extra ends,
giving width at most three.
\end{proof}

\phantomsection\label{hard:cyclic}\step{A binary modulus}
For an instance of Subset Sum with positive items $a_i$ and target
$b\ge0$, let $M> b+\sum_i a_i$. Use addition modulo $M$. Take
the same cyclic construction with one optional factor $a_i$ per
item and one mandatory factor $-b$. With budget equal to the number
of items, balance says precisely that the selected sum is $b$.
Both connector arguments apply because each $a_i$ is nonzero
modulo $M$. Use an additional identity edge with fresh endpoints
if needed to avoid any repeated edge. This proves a running-time
transfer to binary Subset Sum, without a Clique conclusion for
cyclic groups. It has no implication for an unlabelled marked cycle.

\section{Consequences of earlier reductions}
\phantomsection\label{hard:directed}\step{Directed cycles}
We record a direct implication of the reductions of
Kundu et al.~\cite{dfvs,after}. The first reduction, from
Clique to Set Cover, as used by Koana and
Kumabe~\cite[Proposition~3.2]{logclique}, has universe size
$u=O(t^2\log(n+2))$ and budget $\ell=t+\binom t2$.
The reduction in \cite[Section~5]{dfvs} uses
\[
                     K=5h\ell+u(\ell+1)+2 ,
\]
where $h$ is the ceiling of the logarithm of the number of distinct
sets. After discarding duplicates $h\le u$ in the nontrivial
case. Thus $K=O(t^4\log(n+2))$. Lemma~\ref{hard:lemma} applies
to Directed Feedback Vertex Set and also to its subset version
by marking every vertex. This is a parameter calculation
in the cited constructions. The compression results for
Directed Feedback Vertex Set are due to Koana and
Kumabe~\cite{prior:kkdf} and Kundu et al.~\cite{dfvs}.

\phantomsection\label{hard:connected}\step{Connected deletions}
For a connected-deletion version require the bought vertices
to induce a connected graph. Start from Connected Vertex
Cover~\cite[Theorem~12.1]{after}. Suppose a hereditary target
contains all forests and excludes an induced cycle of fixed length
$\ell\ge3$. Keep each original edge $uv$ and add $k+1$ internally
disjoint private $u,v$-paths of length $\ell-1$. Surviving endpoints
would retain a forbidden cycle. Thus the original deleted vertices
cover all edges. Connectivity projects, since an excursion between
original vertices can use the original edge instead. A connected
cover conversely leaves a forest and suffices. This includes the
known feedback vertex case~\cite{connected} as well as OCT, chordal
deletion and distance-hereditary deletion.

For the pseudoforest target use $k+2$ private triangles along each
edge, leaving two cycles in one component if the edge survives.
For treewidth two use $k+1$ copies of $K_4$ sharing the edge.
Under a cover the remaining pieces in the latter construction
are edges or triangles meeting at individual vertices, and hence
have width at most two. The same projection of connectivity works
in both cases. These reductions preserve the budget and require
the deleted vertices themselves to be connected.

%% file: part03.tex
\articlegroup{C}{Deleting to an ordered graph}
\unit{dictionary}{The classification of forbidden ordered triples}
\section{What the eight bits say}
For three distinct vertices in the order $a<b<c$, record the type
\[
          \tau(a,b,c)=[ab\in E]+2[ac\in E]+4[bc\in E].
\]
A \emph{mask} $M$ forbids some of the eight types. We ask for a
set $X$ of at most $k$ vertices for which $G-X$ admits an order
avoiding $M$. The order is part of the solution. Our convention
for the number of a mask is $\sum_{i\in M}2^i$. In particular
$\{2,5\}$ has number 36. The classification of ordered patterns is
the subject of~\cite{triples}. Our purpose here is to group the
masks by the operations needed to \emph{delete} to their classes.
We include the classification argument to keep track of the
allowed graph operations when vertices are deleted.

Write $\Dpred(G)$ for chordality and $\Tpred(G)$ for transitive
orientability. A \emph{finite refinement} of a class imposes
finitely many extra forbidden induced subgraphs. If $\mathcal B$
is the additional family, we enumerate the sets $U$ inducing a
member of $\mathcal B$ and include one clause per occurrence,
\[
                         \bigvee_{u\in U}x_u .
\]
Here $x_u$ means deletion. Checking the clauses on the original
vertex names suffices because taking an induced subgraph only
removes occurrences.

\begin{theorem}[The ordering dictionary]\label{ord:dict}
For the 256 masks, counting equivalent descriptions separately,
the following table gives an exhaustive assignment. A test in
either polarity means a test on $G-X$ or its complement.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}rZ{.35\linewidth}Z{.50\linewidth}@{}}
\toprule
Masks & Graph test & Additional work\\
\midrule
65 & Universal or at most five survivors & Direct solution or enumeration\\
158 & Bounded obstructions & Positive clauses of width at most five\\
24 & $\Tpred$ in either polarity & Possibly bounded positive clauses\\
8 & $\Dpred$ in either polarity & Possibly triangle hits\\
1 & $\Tpred(G-X)$ and $\Tpred(\overline G-X)$ & The two tests share all deletion bits\\
\bottomrule
\end{tabular}
\end{center}
The last 33 masks have arbitrarily large minimal obstructions.
For the last mask, solving for each polarity independently need
not produce a common affordable solution.
\end{theorem}

\step{Why two relations suffice}
A path on three vertices has a distinguished center. An edge with
an isolated vertex has a distinguished isolate. In each case the
order determines only whether that vertex comes first, in the
middle or last. Let $P,Q\subseteq\{\mathrm F,\mathrm M,\mathrm L\}$
be the \emph{allowed} positions for the center and the isolate.
Reading positions in the order $(\mathrm F,\mathrm M,\mathrm L)$,
the type numbers are $(3,5,6)$ for a path and $(4,2,1)$ for
an edge with an isolate, as shown below. The two remaining bits
of the mask exclude the independent triple (type~0) and the
triangle (type~7), independently of the order. We call them
the two flags.

\begin{center}
\begin{tikzpicture}[x=.86cm,y=.80cm]
\foreach \i/\p/\q in {0/3/4,1/5/2,2/6/1}{
 \begin{scope}[xshift=\i*3.53cm]
  \foreach \y in {0,1.65}{
   \foreach \v in {0,1,2}{\fill[ink] (\v,\y) circle(2.4pt);}
   \fill[rust] (\i,\y) circle(3.1pt);
  }
  \ifnum\i=0
   \draw[ocean,thick] (0,1.65)--(1,1.65) (0,1.65) to[bend left=38] (2,1.65) (1,0)--(2,0);
  \fi
  \ifnum\i=1
   \draw[ocean,thick] (0,1.65)--(1,1.65)--(2,1.65) (0,0) to[bend left=38] (2,0);
  \fi
  \ifnum\i=2
   \draw[ocean,thick] (1,1.65)--(2,1.65) (0,1.65) to[bend left=38] (2,1.65) (0,0)--(1,0);
  \fi
  \node[text=dim] at (2.64,1.65) {$\p$};
  \node[text=dim] at (2.64,0) {$\q$};
 \end{scope}
}
\node[anchor=east,text=ink] at (-.56,1.65) {Center};
\node[anchor=east,text=ink] at (-.56,0) {Isolate};
\node[above,text=ink] at (1,2.35) {First};
\node[above,text=ink] at (5.1,2.35) {Middle};
\node[above,text=ink] at (9.2,2.35) {Last};
\end{tikzpicture}
\end{center}
For example, $M=\{2,6\}$ leaves positions $\mathrm F,\mathrm M$
for the center and $\mathrm F,\mathrm L$ for the isolate.
Reversing the order exchanges F and L in both rules. Complementing
the graph exchanges $P,Q$ and interchanges the flags. When both
flags are forbidden there are at most five survivors. Indeed among
six vertices some vertex has three neighbors or three nonneighbors,
and those three together with that vertex give a triangle or an
independent triple. This handles 64 masks. The empty mask handles
one more.

\section{The unbounded cases}
In the tables and proofs, a string denotes its set of allowed
positions. FML is unrestricted, FL forbids the middle, FM and
ML are one-sided, and M requires the middle. In the first
case below only $P$ is restricted.

\begin{lemma}[Single rules]\label{ord:single}
With unrestricted $Q$ and both flags allowed, the path rules FL,
FM or ML, and M describe the comparability, chordal and proper
interval graphs respectively.
\end{lemma}
\begin{proof}
Orient every edge forward. A directed two-step path has nonadjacent
ends precisely when some path center is in the middle. This proves
the FL statement by taking a linear extension in the other direction.
FM says all earlier neighbors of each vertex form a clique. Reverse
the order to get a perfect elimination order. ML is its mirror.

A proper interval graph admits an interval representation
with no interval properly containing another. To prove the
claim for M, observe that every induced path in an admissible
order is monotone. At an
internal vertex it cannot turn around. Restrict to a connected
component. Consecutive vertices of its order are adjacent, since a
shortest path between them is monotone. If $i<j<k$ and $ik$ is an
edge, the later neighbors of $i$ form a clique, so $i+1$ sees $k$
when $i+1<k$. Repeat to get $jk$. The earlier neighbors of $k$ then
give $ij$. Thus the span of every edge is a clique.

Concatenate the component orders. Let $r_i$ be the last position in
the closed neighborhood of $i$. The span property gives
$r_i\le r_{i+1}$, so the intervals $[i,r_i+i/(n+1)]$ realize
the graph with both endpoint orders increasing strictly. Conversely,
in an interval representation with no proper containment, sorting
by left endpoint sorts the right endpoints too, breaking ties
consistently. Every edge spans a clique.
\end{proof}

\begin{lemma}[Intervals and both polarities]\label{ord:interval}
The mask $\{2,5\}$ specifies permutation graphs.
The masks $\{2,6\}$ and $\{2,3\}$ specify interval graphs.
Interval graphs are precisely the cocomparability graphs without
an induced $C_4$. Among interval graphs, excluding the claw gives
exactly the proper interval graphs.
\end{lemma}
\begin{proof}
For $\{2,5\}$ the order gives a transitive orientation to edges
and another to nonedges. Conversely the union of a transitive
orientation of each polarity is a tournament with no directed
triangle, since two consecutive arcs would have to come from the
same polarity. Reverse the nonedge orientation to get a second
order. The two orders agree on edges and differ on nonedges.
Reversing the second order makes precisely the edges cross.

The rule $\{2,6\}$ says $a<b<c$ and $ac\in E$ imply $ab\in E$.
Use left endpoints for one direction and the intervals $[i,r_i]$
for the other. Reversal gives the second mask.

For the graph characterization~\cite{gilmore}, assume the graph is
cocomparability and $C_4$-free. Orient the complement transitively
to give a strict partial order. Its predecessor sets are nested under
inclusion. Otherwise choose $x< u$, $y<v$ with $x\not< v$ and
$y\not< u$ from incomparable predecessor sets. All other
comparabilities among $x,u,y,v$ are impossible by transitivity,
so the graph contains an induced $C_4$. Index the distinct
predecessor sets by increasing inclusion. Represent $v$ by an
interval starting at the index of its own set and ending half a
unit before the first set containing $v$, or beyond all indices
if none does. Exactly the incomparable pairs intersect. Conversely
disjoint intervals can be ordered from left to right, and interval
graphs have no induced $C_4$.

Finally take a claw-free interval graph with distinct endpoints,
perturbing ties without changing intersections. If $I_x$ contains
$I_y$, neighbors of $x$ disjoint from $y$ cannot occur on both
sides of $y$, since together with $y$ they would be three leaves
of a claw. If none lies on the left, no right endpoint falls
between the two left endpoints, so we can interchange those left
endpoints. In the other case interchange the right endpoints.
Each interchange removes an inversion between the two endpoint orders
and reduces their total number of inversions. When none remain,
the representation is proper. A proper representation forbids
a claw by the span property.
\end{proof}

\begin{center}
\phantomsection\label{ori:codes}
\small\renewcommand{\arraystretch}{1.19}\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccl@{}}
\toprule
Target & Types & Mask & Dual mask & Test on the indicated side\\
\midrule
Comparability & $5$ & $32$ & $4$ & $\Tpred$\\
Chordal & $3,6$ & $8,64$ & $16,2$ & $\Dpred$\\
Interval & $23,26$ & $12,68$ & $48,34$ & co-$\Tpred$ and no $C_4$\\
Proper interval & $36,236$ & $72,76$ & $18,50$ & Interval and no claw\\
Bipartite & $57$ & $160$ & $5$ & $\Tpred$ and no $K_3$\\
Bipartite permutation & $27,257$ & $132,164$ & $33,37$ & co-$\Tpred$ and no $K_3$\\
Forest & $37,67$ & $136,192$ & $17,3$ & $\Dpred$ and no $K_3$\\
Caterpillar forest & $237,267$ & $140,196$ & $49,35$ & Interval and no $K_3$\\
Linear forest & $367,2367$ & $200,204$ & $19,51$ & Proper interval and no $K_3$\\
Permutation & $25$ & $36$ & $36$ & $\Tpred$ and co-$\Tpred$\\
\bottomrule
\end{tabular*}
\end{center}
\noindent
The second column lists alternative sets of forbidden types.
Each string denotes one set. For example $26$ denotes $\{2,6\}$,
with decimal mask $2^2+2^6=68$. The next two columns give
decimal numbers in the same order. For a dual mask apply
the row to the complement, replacing type $i$ by $7-i$.
Within a test co- means a further complementation.
Only the last row is self-dual. This gives $33$ distinct
numbers. See Theorem~\ref{ori:maskrule} for the effect
of Boolean constraints on the deletion set.

\step{Checking the flags}
In a triangle-free comparability graph all vertices are sources or
sinks in a transitive orientation. Conversely a bipartite graph has
such an orientation. In a cocomparability order, if the two outer
vertices of a triple are adjacent, the middle vertex sees one of
them. An \emph{asteroidal triple} is a set of three pairwise nonadjacent
vertices such that each pair is joined by a path avoiding the
closed neighborhood of the third. In the indicated order any
path between the outer two vertices avoiding the middle one
has an edge straddling the middle vertex. At least one endpoint
of that edge sees the middle vertex. Hence the graph has no
asteroidal triple. Induced cycles of
length at least six have such a triple. A five-cycle is excluded
by complementation and the orientation argument. Consequently a
triangle-free cocomparability graph is bipartite and hence is also
permutation. Triangle-free chordal graphs are forests. A caterpillar is
a tree in which the nonleaves form a path, allowing an empty
path or a singleton. In a tree
whose nonleaves fail to form a path, an induced subdivided claw
supplies an asteroidal triple. Conversely the spine of a caterpillar
can be represented by successively overlapping intervals with a private
portion for each spine vertex, accommodating all its leaves. Finally
excluding claws from a forest gives a disjoint union of paths.
Every row above excludes arbitrarily long odd chordless cycles and
contains their proper induced subgraphs, in the indicated polarity.

\section{All remaining obstructions have at most five vertices}
Here is a short reconstruction of the finite table. Use $+$ for
disjoint union, and write $Z=K_3+K_1$. A paw is a triangle with
one pendant vertex. Before applying a flag, the following cases,
their mirrors and their complements suffice.
\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Path rule & Isolate rule & Forbidden induced subgraphs\\
\midrule
$\varnothing$ & FML or FL & $P_3$\\
$\varnothing$ & FM, ML, F or L & $P_3,2K_2$\\
$\varnothing$ & M & $P_3,2K_2,Z$\\
$\varnothing$ & $\varnothing$ & $P_3,K_2+K_1$\\
F & FML or FL & $P_4,C_4$\\
F & FM, ML, F or L & $P_4,C_4,2K_2$\\
F & M & $P_4,C_4,2K_2,Z$\\
F & $\varnothing$ & $K_2+K_1,C_4$\\
FM & FM & $P_4,C_4,2K_2$\\
FM & ML & $2K_2,C_4,C_5$\\
FM & M & $P_4,C_4,2K_2,Z$\\
M & M & $P_4,C_4,2K_2,Z,$ claw, paw, $P_3+K_1$\\
\bottomrule
\end{tabular}
\end{center}

\step{No path}
The components are cliques. Listing them consecutively satisfies
the no-middle rule on an isolate. If an isolate may never be last,
every outside vertex must precede the second member of a nontrivial
clique. This allows at most one such clique. Put the isolates first,
or last in the mirror case. If an isolate must come in the middle,
it cannot be placed between every pair from a triangle. In the
noncomplete case there is at most one edge, and all other vertices
can go between its ends. Forbidding both mixed triples leaves the
complete and the edgeless graphs.

\step{A center required to be first}
The centers of consecutive path triples in a $P_4$ or $C_4$
would each have to precede the other. Conversely, without these
two graphs, adjacent vertices have nested closed neighborhoods.
Indeed two witnesses to incomparability would complete a $P_4$
or a $C_4$. In a connected graph a vertex of largest closed
neighborhood is therefore universal, by following a path from it.
List components consecutively, in each placing a universal vertex
first and then recurring. This also prevents an isolate between
the ends of an edge.

A one-sided isolate rule additionally excludes $2K_2$. Every
induced subgraph then has a universal or isolated vertex. Repeatedly
remove one such vertex, recording which role it played. In removal
order every path center is first and every isolate in an edge-plus-
isolate triple is first. Listing universal removals in order followed
by isolated removals in reverse order keeps the centers first and
makes the isolates last.

For an isolate required to be in the middle, $Z$ is impossible.
Conversely remove all universal vertices at once. Unless the
remainder is empty, it has isolates. Its nonisolated part has a
universal vertex when nonempty and cannot contain a triangle by
the exclusion of $Z$. It is consequently a star. List the removed
clique, the center if present, the isolates and finally the leaves.
This meets both rules. If isolates in these triples are forbidden
altogether, the graph is complete multipartite, and exclusion of
$C_4$ leaves at most one part of size greater than one. Place that
part last.

\step{Two one-sided or middle-only rules}
For FM on both sides, a last vertex has a clique of earlier neighbors
and an independent set of earlier nonneighbors. No vertex of a
$P_4$, $C_4$ or $2K_2$ can play this role. The universal and
isolated removal order proves sufficiency. For FM and ML, the
graph and complement are chordal, excluding $2K_2,C_4,C_5$.
The split graph characterization~\cite{split} gives a clique
followed by an independent set, which works. For FM and M, apply
the FM, FM case and exclude $Z$, then use the F, M construction.

For M on both sides add the complementary exclusions. A paw is
also impossible. Its pendant vertex forces the other two triangle
vertices to the opposite side of its neighbor, so it cannot be
between them. The complementary paw is excluded as well.
Every four vertices left by this list span at most one edge or
at most one nonedge. Two four-sets differing by one vertex must
have the same alternative, by counting edges on their three shared
vertices. All four-sets therefore have the same alternative. The
whole graph has at most one edge or at most one nonedge, since two
would fit on four vertices. Such a graph has the required order.

\step{Finishing the count}
These cases give 48 pairs before flags. With no flag, or exactly
one forbidden, this accounts for $3\cdot48=144$ finite cases.
For both rules unrestricted and exactly one forbidden flag there
are two more. Finally consider the chordal, interval and proper
interval masks with an independent triple forbidden. Each reduces
to forbidding $C_4,C_5,3K_1$. Indeed the complement is triangle-free
and has neither a $C_5$ nor a $2K_2$, so it is bipartite by considering
a shortest odd cycle. Apply Lemma~\ref{ord:interval} and note that
there can be no claw. The six masks and their complements give
the last twelve. Thus the classes with bounded obstructions
account for $144+2+12=158$ masks. The total is
\[
  \underbrace{64+1}_{\text{bounded order or universal}}+
  \underbrace{158}_{\text{bounded obstructions}}+
  \underbrace{24+8+1}_{\text{long obstructions}}=256 .
\]
Together with Proposition~\ref{g:badunion} for the two
orientations, this proves Theorem~\ref{ord:dict}.

\begin{lemma}[Deleting poset elements]\label{ord:poset}
Let $G$ be the comparability graph of a finite poset $P$.
For every set $X$ of its elements,
\[
      \dim(P-X)\le2\quad\Longleftrightarrow\quad
                           G-X\text{ is permutation}.
\]
\end{lemma}
\begin{proof}
Restriction of the order takes the induced comparability graph.
It suffices to show that a poset has dimension at most two
exactly when its incomparable pairs admit a transitive
orientation. For one direction, take two realizing linear
orders, repeating an order if necessary. Orient incomparable
pairs by the first order. If $x\to y\to z$, the two orders
place $x,z$ oppositely as well, giving $x\to z$.

Conversely, add a transitive orientation of the incomparable
pairs to the given order, then repeat with its reversal.
In either tournament a directed triangle would have two
consecutive arcs of one kind, contradicting transitivity of
that relation. The two resulting linear orders agree exactly
on the original comparable pairs. Now use Lemma~\ref{ord:interval}.
\end{proof}

\section{Why the complement is special}
A useful stress test replaces the complement by an unrelated second
graph. Even the conjunction of two transitive-orientation tests then
has a very different parameterized complexity.

\begin{proposition}\label{ord:arbitrary}
Deleting at most $k$ common vertices from two input graphs so
that both become transitively orientable is $\mathsf{W[1]}$-hard
in $k$.
\end{proposition}
\begin{proof}
Start from Simultaneous Odd Cycle Transversal for two graphs,
which is $\mathsf{W[1]}$-hard~\cite[Theorem~5.3]{simult}.
Replace each edge by a path of length three with fresh internal
vertices isolated in the other graph. Each new graph is triangle-free,
so testing comparability on a survivor is testing bipartiteness.
Odd cycles lift and project along intact paths. A deleted internal
vertex can be replaced by an endpoint of the original edge. This
can only help the other graph. The budget is unchanged.
\end{proof}

\phantomsection\label{ord:four}%
Even increasing the size of the forbidden patterns from three to
four would defeat the easy recognition step. Forbid the eight
types on $a<b<c<d$ in which $ab,bc,cd$ are all edges. In a valid
order, assigning each vertex the length in vertices of a longest
increasing path ending there gives a 3-coloring. Conversely list
three independent color classes in sequence. The obstruction
argument below is specific to triples.

\section{Paying for a lower bound in the modular decomposition}
\label{quot:problem}

Consider a disjoint union of $r$ five-cycles. The budget needed
for Comparability Vertex Deletion is at least $r$, even though
a minimum repair is easy to find. We give a reduction that
subtracts an analogous lower bound in an arbitrary graph.
It applies also when the obstructions occur at nested nodes of
the modular decomposition. In that case their vertex sets can
overlap, so a packing argument on those sets would not suffice.

A class $\mathcal H$ is \emph{closed under substitution} if replacing
a vertex of one of its members by another member, making the new
vertices adjacent to precisely the old outside neighbors, preserves
membership. Assume $\mathcal H$ is hereditary, contains the one-vertex
graph and can be recognized in polynomial time. A \emph{module} is a vertex set $M$ such that every vertex
outside $M$ is adjacent to all of $M$ or none of it. Two sets
overlap if their intersection and both differences are nonempty.
A strong module overlaps no module. Fix the canonical modular
decomposition~\cite{spinrad}, the inclusion tree of the nonempty
strong modules, with the singletons as leaves. At a node $v$ the children
induce nonempty graphs $G_i$. Between any two children all edges
are present or all are absent. The quotient $Q_v$ has one vertex
per child and records the complete pairs. Let $b$ count the internal
nodes with $Q_v\notin\mathcal H$.

\begin{theorem}[Excess over the quotient bound]\label{quot:main}
If $\mathcal H$ is closed under substitution, every deletion
to $\mathcal H$ has size at least $b$. There is a polynomial-time
algorithm which either rejects or outputs an equivalent induced
instance with budget at most $2(k-b)$. Consequently an ordinary
polynomial kernel in the solution budget gives a polynomial
kernel in $k-b$.
\end{theorem}
\begin{proof}
Write $c(F)$ for the minimum deletion size of $F$, and $G_v$ for
the graph below a node. Set
\[
 w_i=|V(G_i)|-c(G_i),\qquad
 q_v=\min_{I:\,Q_v-I\in\mathcal H}\sum_{i\in I}w_i.
\]
The weight $w_i$ is the maximum number of vertices that can
survive in child $i$. In particular it is positive. Erasing the
child altogether costs $w_i$ more than repairing it. If a
solution erases precisely the children
in $I$, one surviving vertex per other child induces $Q_v-I$.
Conversely we may substitute independently repaired interiors into
that quotient. Each repaired interior can retain a vertex. Hence
\[
              c(G_v)=\sum_i c(G_i)+q_v .
\]
Summing over the tree gives $c(G)=\sum_v q_v$. Each bad quotient
contributes at least one.

We need only distinguish costs zero, one and at least two. To test
$w_i=1$, ask whether \emph{any} two vertices in $G_i$ induce a
member of $\mathcal H$. A negative answer is equivalent to $w_i=1$
by heredity. For each bad quotient, try erasing a single such child
and recognize the remaining quotient. Let $e$ be the number of
nodes where this succeeds and $h=b-e$. These tests determine whether the local surcharge $q_v$
is zero, one, or at least two. In particular
\[
             k\ge c(G)\ge e+2h=b+h
\]
is necessary. Reject if $e+2h>k$.

At each successful node choose one of the successful children.
Let $A$ be the union of their full vertex sets. There is an optimum
containing $A$. Indeed use the chosen local minimum wherever one
was fixed and an arbitrary local minimum elsewhere. Recurse into
retained children. A child erased by its parent already includes
all required deletions below it. Moreover $|A|\ge e$ even if
chosen children are nested. Within an erased child its full size
is its local weight plus the optimum inside it. The latter pays
the sum of all surcharges below it. Summing over the maximal
chosen children proves the inequality.

Reject if $|A|>k$. Otherwise $c(G-A)=c(G)-|A|$ by the optimum
just constructed and by lifting any solution through $A$.
Output $(G-A,k-|A|)$. Its budget is at most
$k-e=(k-b)+h\le 2(k-b)$. No value of $c(G_i)$ was needed.
\end{proof}

\begin{corollary}\label{quot:classes}
The budget reduction applies to comparability, cocomparability
and permutation deletion. Each of the three problems admits
deterministic $2^{o(k-b)}N^{O(1)}$ search and a deterministic
polynomial kernel in the excess $k-b$.
\end{corollary}
\begin{proof}
A transitive orientation extends through substitution by orienting
complete pairs according to their quotient edge. Complementation
commutes with substitution and both orientation conditions hold
in a permutation graph. Complete and edgeless quotients pass
each test, so the lower bound counts only bad prime quotients.
Apply Theorems~\ref{ori:search}, \ref{ck:kernel}
and~\ref{pvdkernel:thm:kernel} to the residual instance. The
vertices removed by the budget reduction extend a returned
solution to the original graph.
\end{proof}

For these three classes a child of weight one is a singleton.
In particular the equality case never requires recognizing a large
weight. The same argument permits any fixed threshold $d\ge1$.
Test induced sets of size at most $d+1$ to compute
$\min(w_i,d+1)$. Enumerate sets of at most $d$ children in each
quotient. This determines all $q_v\le d$ and identifies the $H$
remaining nodes. Let $T$ be the sum of the determined values and
$L=T+dH$. Reject if $T+(d+1)H>k$. Take the union of the erased
children from minimizing choices at the solved nodes. The argument
for maximal erased children gives $|A|\ge T$ and the same optimum
property. After checking $|A|\le k$, the residual budget is at
most $(k-L)+dH\le (d+1)(k-L)$. The polynomial degree here may
depend on $d$.
\clearpage
\unit{orientation}{Deletion to one or two transitive orientations}
\section{The problem and the two reductions}\label{ori:main}

For $i\in\{0,1\}$ put $G^0=G$ and $G^1=\overline G$.
Fix a nonempty $I\subseteq\{0,1\}$. We ask for one set $X$ of
at most $k$ vertices such that
\begin{equation}\label{ori:target}
             G^i-X\text{ is transitively orientable for every }i\in I .
\end{equation}
We may additionally give a family $\mathcal B$ of sets of at most
$b$ vertices, for a fixed $b$, each of which $X$ must hit.
These sets need not induce a particular graph. For example,
if $I=\{1\}$ and $\mathcal B$ consists of the induced four-cycles
of $G$, the surviving graph must be cocomparability and
$C_4$-free. This is precisely Interval Vertex Deletion by
Lemma~\ref{ord:interval}.

\begin{theorem}[One deletion set for both orientations]\label{ori:search}
For every fixed $b$ and each choice of $I$, the problem
\eqref{ori:target} with these additional requirements admits
deterministic $2^{o(k)}N^{O(1)}$ decision, optimization through
the budget and recovery. The input is the graph, the budget
and the optional sets to be hit. In particular there is no
order, modulator or bound on the size of a prime quotient
in the input.
\end{theorem}

\begin{corollary}\label{ori:consequences}
The following problems on
unrestricted inputs have deterministic $\rateK$ algorithms.
\begin{enumerate}
\item \prob{Comparability Vertex Deletion} and
\prob{Cocomparability Vertex Deletion}.
\item \prob{Permutation Vertex Deletion}, including recovery
of a diagram.
\item Deleting at most $k$ elements from a partially ordered
set to obtain a poset of dimension at most two.
\end{enumerate}
\end{corollary}
\begin{proof}
The singleton choices of $I$ give the first assertion.
For $I=\{0,1\}$ use Lemma~\ref{ord:interval}. After recovering
$X$, orient both graphs transitively on the same survivors.
Their union is a tournament with no directed triangle, since
two edges of such a triangle would belong to the same
transitive orientation. It gives a linear order. Reverse
the edges belonging to $G-X$ and repeat. Precisely the edges
of $G-X$ change order, so these are the two orders of a
diagram. For the poset apply Lemma~\ref{ord:poset}, which
preserves the deleted elements and their number.
\end{proof}

\paragraph{Two quantifiers in the exchange argument.}
The three questions of Section~\ref{first:exchange} have
different quantifiers. To locate
candidates it suffices to follow \emph{one joint} optimum.
While moving it we will preserve induced terminal
paths on the common survivor in the relevant views (Theorem~\ref{ori:price}). Once the list
is fixed, we may evaluate the orientations separately, provided
each test is exact for \emph{every specified} deletion vector.
In symbols, if $Q_i(X)$ means that $G^i-X$ is transitively
orientable, we need
\[
       \exists X\ \bigwedge_{i\in I}Q_i(X)
       \qquad\text{whereas}\qquad
       \bigwedge_{i\in I}\exists X_i\ Q_i(X_i)
\]
allows the two tests to spend the budget on different vertices.
Here all choices are restricted to the list, the budget and the
required hits. The eight vertices in Proposition~\ref{g:badunion}
exhibit the difference when the list consists of the two
incompatible singleton choices.

\begin{theorem}[Lists from a modulator]\label{ori:lists}
Suppose that $M$ is a set for which every $G^i-M$, $i\in I$,
is transitively orientable. Write $t=k+|M|+1$. At every fixed
rate $\epsilon>0$ there is a deterministic algorithm producing
lists of $O_{\epsilon,b}(t)$ original vertices in total time
$O_{\epsilon,b}(2^{\epsilon t}N^{c_b})$. Whenever a feasible
repair of price at most $k$ exists, some list contains a
minimum repair, including all the required hits. Unlisted
vertices remain in the graph. This construction uses no
accelerated numerical solver.
\end{theorem}

The list construction uses a modulator only to organize the
exchange. Its vertices have no prescribed deletion status.
Corollary~\ref{init:raw} removes the requirement to supply
a modulator, even with observations on specified vertices.

The other input is
Theorem~\ref{ori:prescribed}, proved in
Section~\ref{chap:ordercheck}. For every fixed rate in the
size $p$ of a prescribed list $E$, it produces a disjunction
of small tests $V^H_j$ with common bits $x_v$, $v\in E$,
for an arbitrary graph $H$. The disjunction accepts precisely
the characteristic vectors of sets $X\subseteq E$ for which
$H-X$ admits a transitive orientation.

\begin{proof}[Proof of Theorem~\ref{ori:search} from the two inputs]
\step{One list and one deletion vector}
First consider an instance with the supplied $M$ of size
at most $k+1$. Try each list $E$ from Theorem~\ref{ori:lists}.
Put $p=|E|$. Theorem~\ref{ori:btsearch} gives the
required computation on this list. We spell out the
quantifiers here. Generate the tests in
each requested polarity. With both polarities the condition
on this list is
\begin{equation}\label{ori:joint}
 \exists x\in\{0,1\}^E\quad
 C(x)\ \land\
 \big(\exists j,y\ V^G_j(x,y)\big)\
 \land\
 \big(\exists l,z\ V^{\overline G}_l(x,z)\big).
\end{equation}
The auxiliary choices $y,z$ certify orientations and may
differ between the two tests. In contrast the global condition
uses only the shared deletion vector,
\[
      C(x)=
       \left[\sum_{v\in E}x_v\le k\right]
          \ \land\ \bigwedge_{B\in\mathcal B}\ \bigvee_{v\in B\cap E}x_v .
\]
An empty inner disjunction rejects this list. This is the effect
of fixing all unlisted deletion bits to zero. The counter has
$O(p+1)$ gates after capping the budget by $p$. The clauses
have bounded width. We take the product of the two families,
identifying just the $x$ variables, and use
Lemma~\ref{ori:eval} on their disjoint internal data.
If only one orientation is required, omit the other test.
\step{Correctness}
For a feasible input some list contains a common minimum $X$.
Use $x=\mathbf 1_X$ in~\eqref{ori:joint}. The hit and budget
conditions hold, and each disjunction has an extension by
Theorem~\ref{ori:prescribed}. Conversely the support of any
accepted vector hits all required sets and the same survivor
passes every orientation test. This implication holds even
on lists for which no exchange argument was used.

\step{Choice of rates}
For a desired leading coefficient $\delta>0$ in the exponent,
spend at most $\delta(k+1)/3$ on the lists. Once this fixes
$p\le C_\delta(k+1)$, choose each of the at most two verification
rates to cost at most $\delta(k+1)/6$ in the exponent,
up to fixed factors. With these constants fixed the numerical
test costs $2^{o_\delta(k)}N^{O(1)}$ by
Lemma~\ref{ori:eval}. Shorter lists have the same bound by
taking the maximum over all smaller lengths. Use the uniform
simulation of Proposition~\ref{g:three}. All input exponents
are independent of the chosen rate. Pinning the shared bits
recovers the deleted names. Recognize and check the resulting
graphs directly.

\step{Initialization}
Insert $v_1,\ldots,v_n$ in an arbitrary order. Write
$G_j=G[\{v_1,\ldots,v_j\}]$ and begin with $X_0=\varnothing$.
Use
\[
           M_j=X_{j-1}\cup\{v_j\},\qquad
           G_j^i-M_j=G_{j-1}^i-X_{j-1}\quad(i\in I).
\]
The set $M_j$ is a modulator of size at most $k+1$ in every
required polarity, since complementation commutes with
restriction. Compute a repair $X_j$ on $G_j$ or reject. During these
calls impose only the graph predicates. If some prefix has
no repair within the budget, heredity gives a negative answer
to the original problem. Otherwise the last repair is a
modulator on the full graph. If there are additional hits,
make one further call on the whole graph imposing all of
them. In particular a row whose vertices have not yet been
inserted is never shortened artificially at a prefix. Trying
budgets through $k$, capped by the number of vertices, gives
the affordable optimum. All extra calls cost only a polynomial
factor.
\end{proof}

\paragraph{Constructing the family without testing prefixes.}
For the stronger guarantee of Corollary~\ref{init:raw},
Theorem~\ref{init:mod} constructs a preliminary set in each
polarity. Their union is a modulator, though it may contain no
minimum joint solution. Restore the whole graph for the common
exchange. The cost comparison is then with the original
solution and does not charge the modulator. This is useful
when several tests share deletion decisions.

\paragraph{Where chordality enters the same classification.}
Theorem~\ref{ord:dict} now has an algorithmic consequence.
It is useful to distinguish a common structural reduction
from the particular numerical inputs used in its applications.

\begin{corollary}[All ordered triples]\label{ori:256}
For every mask of forbidden ordered triples, deletion to
its graph class admits deterministic subexponential search
in the deletion budget. The following table gives the
principal ingredients of each case.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}rZ{.36\linewidth}Z{.51\linewidth}@{}}
\toprule
Count & Graph condition & Method\\
\midrule
65 & Unrestricted or bounded order & Direct enumeration\\
158 & Bounded obstructions & Positive hits and fixed-width SAT\\
24 & One orientation with possible extra hits &
Theorems~\ref{ori:search} and~\ref{ori:btsearch}\\
8 & Chordality with possible triangle hits &
Theorem~\ref{B:thm:main} and the forest test in
Lemma~\ref{ori:sparseforest}\\
1 & Both orientations & Corollary~\ref{ori:consequences}\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
In the first row enumerate the bounded survivor, or do
nothing. In the second row use a positive clause for every
forbidden occurrence. Apply Lemma~\ref{S:lem:positive}
and test the resulting linear lists by bounded-width SAT
with a cardinality circuit. In the third row similarly
give every bounded obstruction as a positive hit to
Theorem~\ref{ori:search}. This includes interval deletion
by excluding a four-cycle in a cocomparability graph.
In the fourth row use Theorem~\ref{B:thm:main}. A chordal
graph with no triangle is a forest, since a shortest cycle
would be induced. In that case apply the singleton-action
version of Section~\ref{module:H06}. Complement the input
when required. The last case is Corollary~\ref{ori:consequences}.
\end{proof}

Corollary~\ref{ori:allbtc} shows how the contraction
theorem can be used throughout the table. The classification is about
search for one deletion set.
The same mask can have several distinct certificates for
that set. Neither the product in~\eqref{ori:joint} nor the
choice of a minimum on a list counts the sets without
multiplicity.
\closingpiece{423pt}
\section{Reading the orientation proof}\label{ori:guide}

The list proof and the verification proof have different
inputs. It is useful to distinguish three deletion sets.
In the list proof take a feasible set $X$ that we do not
know how to find. We construct a family $\mathcal L$ of
lists using only the input. Writing $\mathcal R$ for the
affordable repairs, the coverage assertion is
\[
    \forall X\in\mathcal R\quad \exists E\in\mathcal L
     \quad\exists Y\in\mathcal R,\qquad
         Y\subseteq E,\quad |Y|\le |X| .
\]
We need this statement for one optimum. We never assume
that $X\subseteq E$. In the checking proof, take an arbitrary
$Z\subseteq E$ and ask whether the tests accept exactly
when $Z$ works. With $V^H_j$ the tests for one graph $H$, the assertion here is
\[
  \forall Z\subseteq E,\quad
  \Tpred(H-Z)\ \Longleftrightarrow\
            \exists j,y\quad V^H_j(\mathbf 1_Z,y).
\]
In~\eqref{ori:joint} this last set is the support of $x$. The algorithms can recover a solution without
knowing which $X$ was used to prove coverage.

\begin{center}
\small\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lZ{.54\linewidth}l@{}}
\toprule
Notation & Role in the proof & Reference\\
\midrule
$M$ & A known set whose removal suffices for the graph tests
& Theorem~\ref{ori:lists}\\
$E$, $p$ & A proposed list and its size. All vertices outside
it must stay during verification & Section~\ref{ori:check}\\
$o$, $\mathcal W$ & A protected isolate and the class obtained by
switching comparability graphs & Lemma~\ref{ori:reroot}\\
$P_0,F_0$ & The public and private sets at the end of
preparation. The private set includes $o$ & Theorem~\ref{ori:prepare}\\
$R,K_i$ & A common set of survivors and its enlargement in
view $i$ & Section~\ref{ori:banks}\\
$P,F,Q_i$ & The later public and private sets and the part
of $F$ in which view $i$ can change a purchase
& Section~\ref{ori:banks}\\
\bottomrule
\end{tabular}
\end{center}
\noindent
A public vertex can be deleted. Its status is kept fixed
when comparing $X$ with $Y$. A protected vertex must survive.
A private vertex can be read in several views. Disjointness
of the sets $Q_i$ is what allows their prices to be added.

Read Section~\ref{chap:ordercheck} for the test on $Z$.
For a direct construction of $M$ without that
test see Section~\ref{init:idea}.
For the list proof start at Section~\ref{chap:switches}.
The last step for $Y$ is a contradiction in one of two
views, by Section~\ref{ori:oddproof} or
Lemma~\ref{ori:negative-lift}. The common budget for
unrelated graphs is treated in Section~\ref{chap:ordbundle}.
\clearpage
\unit{ordnumeric}{Evaluating paths, components and the 256 masks}
\section{Boolean contraction and implicit tests}\label{ori:numerical}

The joint test in Section~\ref{ori:main}
asks that the same vertex be deleted in both graphs. A shared
Boolean wire enforces this equality. An order may require too many such wires if we write
down each comparison separately. We first determine how large
an encoding our evaluation algorithm can afford.

A Boolean wire carries one bit shared by its two ends.
Let $E$ be the multiset of wires, $\delta(v)$ the incidences
at factor $v$, and $f_v$ its table over a commutative ring.
The \emph{contraction} is the ring element
\[
            Z=\sum_{x\in\{0,1\}^E}
                  \prod_v f_v\bigl(x|_{\delta(v)}\bigr).
\]
An entry may be given by an algorithm on its incident bits.
The cost of this algorithm and the number of incident wires
are separate parameters. The following is the numerical
theorem used for orientations, chordality and connectivity. The stated
generality of the ring also explains the application to
counting in Section~\ref{chap:spanning}.

\begin{theorem}[Boolean contraction {\cite[Theorem~D.1]{tensor}}]
\label{ori:btc}
Fix positive constants $A,C,b$. Let $w\ge2$.
A bipartite multigraph has at most $Cw$ Boolean wires,
maximum degree at most $\lceil w^{9/10}\rceil$ and
polynomially many vertices in $w$. For integers
$1\le\nu,\ell\le Cw$, let its entries be in
\[
              (\mathbb Z/2^\nu\mathbb Z)[V]/(V^\ell).
\]
Write $\mathcal L$ for the length of the network and its
table descriptions. Suppose each entry is uniformly computable
in time $(w+\mathcal L)^b2^{A w^{9/10}}$ and space
$(w+\mathcal L)^b$. Then the contraction is computable
deterministically in
\[
              2^{O(w/\sqrt{\log(w+2)})}
                       (w+\mathcal L)^{O(1)}
\]
bit operations and polynomial space in $w+\mathcal L$.
\end{theorem}

In Sections~\ref{chap:ordnumeric} and~\ref{chap:chordal}
we take $\ell=1$, so every entry is just a residue
modulo $2^\nu$. The ring permits signed contributions.
The nonnegative integer we recover must be smaller than
$2^\nu$. Individual summands can be much larger, and
testing individual residues for zero would give an
incorrect decision rule. We will also need adaptive
calls, for which the completed sum from one call determines
the input to the next.

\subsection{From many clauses to few requested bits}
\label{ori:probes}

Let $\mathcal A$ be a finite family of certificates, of
size at most $2^P$, with $P\ge1$. Each determines Boolean
values at a collection of named positions. A value can
be implicit, for example whether two vertices belong to
the same tree. There are $M$ nonempty clauses of width
at most $d$ on these positions. Remove tautologies and
repeated literals. Let $V(x)$ be the set of failed clauses
of $x\in\mathcal A$. Our goal is to evaluate
\[
                   \sum_{x\in\mathcal A}[V(x)=\varnothing] .
\]
The calculation can request a literal to be false but has
no direct access to a whole certificate. A naive
inclusion--exclusion sum could request every clause in
one term. We will arrange that each contributing term requests
only $O(P)$ clauses, even when $M$ is much larger than $P$.

\begin{lemma}[Bounded total number of selected failures]
\label{ori:probe}
Suppose $\log(M+2)=O(P)$. One can count certificates
passing all clauses by polynomially many adaptive signed
sums of the following form. A sum has $O(P)$ ordinary
rows, each containing a subset of the clauses, and one
special row containing all clauses. The total number
of clause occurrences is
$O(M(1+\log(M+2)+\log(2+M/P)))$. Each ordinary row has
$O(1+(M/P)\log(2+M/P))$ occurrences. In a term of the
sum at most $O(P)$ occurrences need be selected. A
selected occurrence requires every literal of its clause
to fail. The precision is $O(P)$ bits and the integer
coefficients depend only on the selection counts by row.
\end{lemma}
\begin{proof}
If $M\le4P$, use inclusion-exclusion on the special row.
Otherwise let $u$ be the largest power of two at most
$P/\log(2+M/P)$, or one if this quantity is smaller than
one. Thus
\[
 \log\binom{M}{u+1}=O(P),\qquad
       M/u=O\big((M/P)\log(2+M/P)\big).
\]
We construct $O(P)$ parity tests so that every certificate
passing them has at most $u$ failed clauses.

\paragraph{One test.}
Give the clauses distinct identifiers in a binary field
of order $Q$, the least power of two at least $M$.
Apply a uniform invertible affine map and keep the
identifiers sent into a fixed set of size $Q/u$.
Each identifier has inclusion probability $1/u$ and
two distinct indicators have nonpositive covariance.
On a set of more than $u$ failures the kept count has
mean $\mu>1$ and second moment at most $\mu+\mu^2$.
It is positive with probability at least $1/2$.

Number the clauses $0,\ldots,M-1$. Further restrict the
selected indices $j$ by $\ell(z^j)=1$, with $z$ uniform
in a binary field of order between $2M$ and $4M$ and
$\ell$ an independent uniform binary linear functional.
For a nonempty set of selected failures the sum of their
distinct powers is a nonzero polynomial of degree below
$M$. It evaluates to a nonzero element with probability
at least $1/2$, and a random functional is one on that
element with probability $1/2$. Thus the new row meets
any set larger than $u$ in odd cardinality with probability
at least $1/8$. Its length is at most $2M/u$. All the
choices can be enumerated in polynomial time.

\paragraph{Choosing rows deterministically.}
After $i$ rows put
\[
 X_i=\sum_{\substack{x\in\mathcal A\\x\ \mathrm{passes}}}
             \binom{|V(x)|}{u+1},\qquad
 X_* =2^P\binom M{u+1},\qquad Y_i=\sum_{j=0}^{M-1}2^{m_j},
\]
where passing means even intersection with every chosen
row, and $m_j$ counts occurrences of clause $j$ so far.
Choose a row minimizing the next value of
\[
       \frac{X_i}{(7/8)^i X_*}
                +\frac{Y_i}{(1+1/u)^i M}.
\]
To see why this is possible, a certificate with at most $u$
failures contributes zero to $X_i$. Every other surviving
contribution is removed with probability at least $1/8$.
Each summand $2^{m_j}$ doubles with probability at most $1/u$.
Thus, conditional on the chosen rows,
\[
       \mathbb E X_{i+1}\le (7/8) X_i,\qquad
       \mathbb E Y_{i+1}\le (1+1/u)Y_i .
\]
Some candidate therefore does not increase the displayed
potential. Its initial value is at most two. For $R=O(P)$ with $2(7/8)^R X_*<1$ we get
$X_R=0$. Also $m_j=O(\log(M+2)+P/u)$, with one extra
occurrence allowed in a candidate row during a trial.
The comparisons use polynomial bit length. The
computation of $X_i$ uses the very next encoding, without
calling another row selection.

\paragraph{Counting with signed marks.}
For each ordinary row allow any subset of its failed
clauses to be marked. The empty subset has weight one,
a nonempty subset of size $a$ has weight $(-1)^a2^{a-1}$.
For $v$ failures in the row their total weight is
\[
               1+\sum_{a=1}^v\binom va(-1)^a2^{a-1}
                       =\frac{1+(-1)^v}{2}.
\]
For a probe $X_i$ select exactly $u+1$ failures in the
special row with weight one. For the final answer select
at most $u$ failures there, with weight $(-1)^a$ at size
$a$. Every certificate passing the ordinary tests now has
at most $u$ failures. Its special-row sum is one if there
are none and zero otherwise.

For the probes use a precision $\nu$ with $2^\nu>X_*$,
and for the final answer take $\nu=P+1$. Both are $O(P)$.
If $a_j$ ordinary failures are marked in row $j$, the
absolute weight from the ordinary rows is
\[
          2^{\sum_j a_j-|\{j:a_j>0\}|}.
\]
With $i$ ordinary rows a term selecting more than $i+\nu$
ordinary occurrences therefore vanishes modulo $2^\nu$. The
special row also has only $O(P)$ selected occurrences.
This proves the lemma, including the exact recovery of
each nonnegative total from its residue. It is essential
to sum the signed contributions before testing the
answer for zero.
\end{proof}

\subsection{The number of wires}\label{ori:markwires}

We specify the encoding used twice below. Let $s\ge2$
be the parameter of the calculation and put
$L=\lceil\log(s+16)\rceil$, $h=\lceil\log(L+2)\rceil$.
Suppose $P\ge s$, $P=sL^{O(1)}$, $d=O(h)$, and the
number of Boolean positions and clauses is at most
$P\,2^{O(h^2)}$. These formulas follow after the respective
sparsifications. We require the certificate procedure to allow pins and
checks at the named positions. We will
specify the cost of these checks in each application.

For every possible pair of a row and a clause in that
row make one mark bit. Its incidences are with the row
and with the owners of the Boolean positions in that
clause. The bit must be sent identically to all those
places. At an owner it requests the failing literal
when the bit is one. Thus there are
\[
              I\le P\,2^{O(h^2)}
\]
potential incidences, and at most $O(dP)$ of them
transmit a one in a contributing selection. The table
of an ordinary row evaluates its weight from its count.
A special row can be split into disjoint groups of
positions since its weight and admissibility depend
only on the total count.

Use $g=\lceil s^{1/4}\rceil$ groups for the mark variables
on one side. On the other side use separate groups
for the ordinary rows, special row and Boolean owners.
Each ordinary row has $s^{o(1)}$ incidences. If any
Boolean position has more than $s^{1/20}$ incidences,
enumerate its value globally, charging
$s^{19/20+o(1)}$ bits in total. Its actual owner must
verify the corresponding pin. Enforce its failing
literal directly at the mark. Balance the remaining
owners as specified in the application, and distribute
the other objects into $O(g)$ groups of each kind with
at most $s^{3/4+o(1)}$ incidences per group. For example,
accumulate objects consecutively up to the mean total
load per group, with at most one extra object at the
end of a group. At a group of $s^{3/4+o(1)}$ Boolean
positions the incidence cost is at most $s^{4/5+o(1)}$
after pinning.

For each ordered pair of groups, one on each shore, let
$q_{ab}$ be the number of possible incidences between them.
Guess the number $j_{ab}$ transmitting one. Use the actual counts at the two kinds
of row groups to impose the total caps and the special
row weight. Discard profiles with more than $O(dP)$
one-incidences, using the explicit cap of
Lemma~\ref{ori:probe} times $d+1$. The number of profiles
has logarithm $O(g^2\log(s+2))$. In a bin of $q$ possible
incidences with $j$ selected, send the index of the selected
subset on $\lceil\log\binom qj\rceil$ shared wires.
Both ends use the same incidence order, rejecting unused
indices. Ranking and unranking use ordinary binomial counts.
A mark group checks agreement of all copies of each mark.
The owners read the requested values and enforce consistency.

If $J=\sum_{a,b}j_{ab}$, the tuple of subsets of the
bins is determined by its union, a $J$-subset of the
$I$ incidences. Therefore
\[
 \sum_{a,b}\left\lceil\log\binom{q_{ab}}{j_{ab}}\right\rceil
       \le O(g^2)+\log\prod_{a,b}\binom{q_{ab}}{j_{ab}}
       \le O(g^2)+\log\binom IJ .
\]
With $J=O(dP)$ the total number of wires is consequently
\begin{equation}\label{ori:wiretotal}
       O\big(g^2+dP\log(2+I/(dP))\big)=O(Ph^3).
\end{equation}
To see the factor $h^3$, note that $d=O(h)$ and
$\log(2+I/P)=O(h^2)$. In the binomial bound use monotonicity of
$x\log(2+I/x)$, or use the trivial $I$ when $I$ is smaller
than the cap. The number of wires seen by any group does
not exceed its uncompressed number of incidences.
The local checks compute products of signed integer
weights modulo $2^\nu$. For every certificate and selection of marks there is exactly
one consistent profile and encoding. Sum over all profiles
and high-incidence pin choices for each probe and for the
final answer. Taking a disjunction over these profiles could
lose cancellation between contributions to the same count. The auxiliary graphs can always
be made bipartite by subdividing wires with equality
tables, at a constant factor in size.

\begin{lemma}[A formula with an attached test]\label{ori:dense}
Let a fixed-width CNF have at most
$sL^{1/8}h^{O(1)}$ primary bits. A further check is given
by a Boolean tensor network with at most $sL^{1/8}h^{O(1)}$
wires, using a bounded number of ports per primary bit.
It has polynomially many factors in $s$ and arity and
log entry cost at most $s^{3/4}L^{O(1)}$, apart from
a fixed input polynomial in the time bound. Entry
computation uses polynomial space. The network checks
a relation with at most one accepting completion per
setting of the primary bits, counting private choices
inside tables. An accepting completion contributes one
and a rejecting completion zero. Joint feasibility and
witness recovery on the primary bits take deterministic
$2^{o(s)}N^{O(1)}$ time.
\end{lemma}
\begin{proof}
Pad with pinned bits so there are $P\ge s$ primary bits.
Replace literals by their satisfying value tokens. An
assignment picks one token per bit. Use
Lemma~\ref{s:lem:positive} at budget $P$, constant width
and parameter $\lceil L\rceil+2$. Interpret the resulting
tokens as literals of the same variables. Every satisfying
assignment is kept at some leaf, and no invalid assignment
is added. For width at most one this step is immediate.
The log cost is $O(P\log(L+2)/L)=o(s)$, and each leaf
has $PL^{O(1)}$ clauses. Solve the leaves disjunctively.

Within a leaf use Lemma~\ref{ori:probe} on the primary
assignments alone. Only at the final count attach the
additional network. Every failed assignment has coefficient
zero before this multiplication and the final count is
at most $2^P$. In Section~\ref{ori:markwires} the owners
are the primary bits themselves. They read their requested
values and supply their external ports. A free bit with
no request or port is summed once. Within a group we can
enumerate the local choices in polynomial space and
$s^{3/4}L^{O(1)}$ exponent, using equality for any
external copies of a bit. The remaining mark computations
are polynomial per table entry. Thus including the
additional network we can take
\[
               s\le w\le s L^{1/8}h^{O(1)}
                       =o(s\sqrt{\log(s+2)}).
\]
All degrees and log entry costs are below the limits in
Theorem~\ref{ori:btc} for sufficiently large $s$.
Profiles, pins, polynomially many adaptive probes and
the contraction bound give the claimed running time.
Pin primary bits successively for recovery.
\end{proof}
\section{Checking local choices along paths}\label{ori:word}

The inputs to a path test are positions $1,\ldots,m$ and
a set of fields, each with a public finite domain. A field
is a variable whose value is chosen during verification.
In particular each position can choose from a short list of
possible successors.
Following one choice per position produces a sequence
on which we may have to inspect many fields at once.
We show how to do so within the wire bound. The same
lemma will also serve for traversals of trees.

\begin{lemma}[Lists of possible successors]\label{ori:wordtest}
Suppose there are $O(s)$ positions and fields, with
$\log^{O(1)}(s+16)$ values per field. Impose polynomially
many fixed-arity restrictions. A position can be inactive
or have a report and a predecessor and successor, each
chosen from its own public list of polylogarithmic size
including an end symbol. The reports can encode arbitrarily
long public names by their indices. A bounded number of
fields specifies all these choices per position.

Require the active positions to form disjoint directed
paths. Either bound the number of positions per path by
a specified polylogarithm and give a polynomial-time test
on the sequence of positions and reports, or allow arbitrary
length with only the path requirement. Feasibility and recovery take
deterministic $2^{o(s)}N^{O(1)}$ time.
\end{lemma}
\begin{proof}
Take $L,h$ as in Section~\ref{ori:markwires}. Use a fixed
number of digits in radix $\lceil L^{1/8}\rceil$ per
field. Each digit has a one-hot representation with
pair exclusions and a linear-size prefix disjunction.
Forbid unused digit combinations. A forbidden tuple of
values gives a clause on a bounded number of chosen digit
bits. There are $O(s L^{1/8})$ bits. Require that active
links have active endpoints and that predecessors and
successors agree. A position needing a field also used
elsewhere can take a copy with an equality constraint.

\paragraph{Segments of bounded length.}
Let $B=L^b$ for a fixed integer $b\ge2$ covering the
prescribed bound, and let $m=O(s)$ be the number of positions. If paths have length at most $B$,
supply each active position with its rank starting at
one and the size of its path in positions. Write $a(v)$ for rank and $n(v)$ for size. More precisely,
on an active link $v\to u$ require
\[
 a(u)=a(v)+1,\qquad n(u)=n(v),\qquad
                     1\le a(v)\le n(v)\le B .
\]
At every active position enforce the same range, no predecessor
exactly at rank one and no successor exactly at rank $n(v)$. These constraints exclude cycles and give
the full path length at every position.

In the unrestricted-length case guess the descriptions
of paths with more than $B$ positions, cutting each into
pieces of $B$ consecutive positions with one possible
shorter final piece. There are at most $2m/B$ pieces
of long paths for $m$ positions. Guess the first and
last positions of each piece, its size and the successive
links between pieces, in their path orders. This costs
$O((1+m/B)\log(m+2))=o(s)$ bits up to fixed constants.
Enforce distinct roles for beginnings and ends, allowing
a singleton to have both roles. Require the external
links and original path endpoints as guessed. Temporarily
cut those links, use the preceding rank and size constraints
and check on each named piece that its actual end and
size are as specified at its beginning. Every other piece
is a complete short path. Thus no incorrect pairing of
the ends can join a cycle. Conversely a system of actual
paths has a covering segmentation.

\paragraph{One read at a bisection.}
It remains to test a whole piece. Bisect each piece
recursively into its first $\lfloor l/2\rfloor$ and last
$\lceil l/2\rceil$ sites for a part of size $l>1$. Store
the word of a part at its first position. Starting from
that position, record the index of the report and the
next-neighbor index at each step, including the final
link or end marker. This uses $O(ah)$ bits at scale
$a\le l<2a$ for $a$ a power of two. Replaying the indices
recovers the actual names. The first position already
owns the left child for each split. It needs to read
only the word of the right child, whose location is
given by the last link of the left child.

At most one part of a given scale starts at one position,
since a nested part at the same start has at most half
the size. A point belongs to at most two parts of the
same scale. Indeed if the larger half of a part of
length less than $2a$ still has size at least $a$, its
own children have size below $a$. Thus there are at
most $2m/a$ parts on the scale. A position begins a
right child at most once in the hierarchy, because the
gap just before it is split only once. The list of
parts starting at a position, and their sizes and
splits, follow from its rank and piece size.

\paragraph{Communicating the words.}
Partition the positions publicly into $\lceil m^{1/4}\rceil$
groups of size $O(m^{3/4}+1)$, treating $m\le1$ directly.
At a group, read its primary fields, enumerate the private
word records starting there, and check all local reads,
leaves and whole-piece predicates. Use a bin for each scale
and ordered pair of distinct groups. Possible addresses
are the ordered pairs of starts for the parent and the
right child, allowing a path of at most $2a$ possible
links between them. If the largest successor list has
size $D$, the total number of possible addresses at the
scale is at most
\[
                 U_a=m\min\{m,(D+1)^{2a}\}.
\]
They can be listed by ordinary bounded-length reachability.

Guess the count of actual reads in each bin, discarding
totals above $2m/a$ at a scale and more than a constant
times $(m^{3/4}+1)\log(2B)$ incident reads at a group.
The true addresses meet these bounds. The profiles use
$O((m^{1/2}+1)\log(m+2)\log(2B))=o(s)$ bits.
Send the index of the chosen subset of addresses in
each bin and one $O(ah)$-bit reply per read, in address
order, with canonical padding and size information.
The reading group verifies that the addresses are exactly
those it requires and concatenates the child words.
The other group checks the replies against its records.
A leaf is checked against the actual local fields.
Induction on size proves that all the words are the
actual ones. Hence for fixed primary choices there is
at most one accepting completion on a given set of
guesses. Unused positions use fixed dummy values.

The reply cost is $O(mh)$ per scale. With $j_a\le2m/a$
reads the address cost is at most the number of bins
plus $\log\binom{U_a}{j_a}$, hence
\[
 O\big(m^{1/2}+1+m\log(D+1)+(m/a)\log(2a)\big).
\]
Indeed $\log U_a\le\log m+2a\log(D+1)$, and
$j\log(eU_a/j)$ is increasing up to $U_a$. For a universe
smaller than the cap use the trivial bound $U_a$. Summing over $O(\log B)$ scales gives
$s h^{O(1)}$ wires, in addition to the primary ports.
The rank index of a bin needs at most $O(\log(m+2))$
bits per read with rounding, and each reply has length
$O(Bh)$. Thus arity and log entry cost per group are
$s^{3/4}L^{O(1)}$, including the enumeration of its own
words. Entries use polynomial space and may count local
choices. Apply Lemma~\ref{ori:dense} separately to every
profile and segmentation. These are existential guesses.
The signed sums within one such calculation have already
been dealt with in that lemma.
\end{proof}

\begin{theorem}[Checking the prescribed decisions]\label{ori:btsearch}
Consider a fixed number of transitive orientation tests.
In each graph deletions are allowed only from a prescribed
list. Write $p$ for the total length of the lists plus
one. We may equate decisions across the lists and impose
bounded-width clauses and a linear-size Boolean circuit
on the decisions. Feasibility and recovery take
deterministic $2^{o(p)}N^{O(1)}$ time.
\end{theorem}
\begin{proof}
Work in the proof of Lemma~\ref{ori:small} after reducing
the maximum degree of the potential graphs $J$ on the
split classes. Impose the local transitivity checks on
all connected induced sets of at most four present
ordinary sites in $J$, using heights and vertex-number
ties as before. By Lemma~\ref{ori:generator} the resulting
order $\rho$ on any connected component orients its
complement transitively. Two consecutive sites of this
order on the component have $J$-distance at most three.
Indeed a $J$-edge crosses the cut between them by
connectivity. Each consecutive site is an endpoint or,
by the between-vertex property, is adjacent to an end
of that edge.

At each ordinary site prescribe as successor the least
later vertex of $\rho$ reachable by a surviving ordinary
$J$-path of length at most three, with a dummy when there
is none. Use the reverse rule for the predecessor.
A field can specify an actual path to the candidate,
since the possible degree is polylogarithmic. Exclude
every earlier competing choice by individual restrictions
on that path and the competitor's at most four sites.
Use only ordinary vertices in these tests. This realizes
the exact consecutive order inside each component.
The successor and predecessor lists are polylogarithmic
and the component size bound of Lemma~\ref{ori:slotbound}
is polylogarithmic too. The word can now check the
common slot, priorities, leader, height order and reach
through tags of the entire component. It needs no
unreported field from outside. All comparisons against
other components and rows are still the bounded tests
of Section~\ref{ori:shortcheck}.

For each prescribed list use Theorem~\ref{ori:prescribed}
at a sufficiently small fixed rate. In each combination
of branches take all their positions together, with
separate path systems and equality constraints on
shared bits. Check the circuit by local gate constraints.
By Lemma~\ref{ori:wordtest} the remaining calculation
costs $2^{o(p)}N^{O(1)}$ at fixed rates. Apply the
uniform simulation of Proposition~\ref{g:three}. This
construction reads an arbitrary specified deletion
decision in each test. It does not require an order
solver as input. Lemma~\ref{ori:eval} gives another
way to evaluate the same tests through component tours.
\end{proof}

\subsection{The same calculation for a forest}
\label{ori:forest}

\begin{lemma}[Checking a sparse forest by traversal]\label{ori:sparseforest}
For a sparse graph on $O(s)$ vertices and edges with
Boolean site statuses, requiring that the surviving graph
be a forest can be added to $O(s)$ Boolean choices and
polynomially many fixed-width clauses and a linear-size
circuit. The resulting
test takes deterministic $2^{o(s)}N^{O(1)}$ time.
\end{lemma}
\begin{proof}
Replace each vertex of positive potential degree by a
path with one position per incidence, attaching each
incidence at its own position. Use the same status over
the entire path. Isolates use one position. This gives
maximum degree three and linear total order. Expansion
of a surviving vertex to a tree preserves components
and increases the numbers of vertices and edges equally,
so it preserves the forest condition.

Orient each surviving edge, requiring outdegree at most
one. Call a vertex with outdegree zero a root. In a
connected component of order $n'$ and size $m'$ this
gives $n'-m'$ roots. Hence any admissible component is
a tree with one root or is unicyclic with no root.

Fix cyclic orders of the incident edges. Make a position
for each directed traversal of each undirected edge,
active in both directions when that edge survives.
At arrival take the next surviving edge after the
incoming edge in cyclic order and leave along it. A
sole incidence is followed by its reverse traversal.
This is a permutation of the active positions.
In every tree with an edge it gives one cycle of all
its traversals. Removing a leaf deletes two consecutive
traversals from this cycle and shortcuts their predecessor
to their successor, proving the assertion by induction.
At each nonisolated root cut just one transition there,
for example at its first surviving incidence. A tree
then gives one path. A unicyclic component has no root
and leaves at least one directed cycle. Thus the
condition on the resulting lists is exactly that they
be disjoint paths. The choices and each local transition
read constantly many fields, and a tree can be oriented
towards any chosen root. Apply the unrestricted-length
case of Lemma~\ref{ori:wordtest}.
\end{proof}

\begin{corollary}[One calculation for all masks]\label{ori:allbtc}
For all $256$ ordered-triple masks, the algorithms in
Corollary~\ref{ori:256} can use Theorem~\ref{ori:btc}
for all subexponential numerical evaluations.
\end{corollary}
\begin{proof}
The direct cases use enumeration. Lemma~\ref{ori:dense}
with no attached test supplies fixed-width decision SAT,
and Theorem~\ref{ori:btsearch} handles the one- and
two-orientation cases, including the additional bounded
hits. The structural reduction of Theorem~\ref{hw:thm:struct}
on forests gives, at each fixed rate, a linear sparse
host with Boolean conditions and a price test. Apply
Lemma~\ref{ori:sparseforest} to this host. The chordal calculation in Section~\ref{B:sec:tensor}
uses the quantitative binary form of the same path
calculation, Lemma~\ref{num:binary-lemma} below. The
fixed-rate simulation applies in each case.
\end{proof}

\subsection{Reading bits of a path description}\label{num:read}

In a test for connectivity we would like to give each
vertex the name of a representative of its component.
Writing the full name at all vertices could use
$\Theta(s\log s)$ bits. Equality of two such names, however,
can fail at a single digit. We show how to inspect just the
digits requested by a term of the signed sum.

\begin{lemma}[Outputs of a path]\label{num:digits}
Use the positions, fields and lists of
Lemma~\ref{ori:wordtest}. In the bounded-length version,
a polynomial-time calculation on each full path may give
each of its positions a string of at most $L^c$ bits,
where $L=\lceil\log(s+16)\rceil$ and $c$ is fixed. In
the arbitrary-length version each position may instead
report the identifier of the first position of its path.
Inactive positions have a fixed output. Allow polynomially
many clauses of width $O(\log L)$ on individual output
bits and on the ordinary bits of the field encoding.
Feasibility and recovery still take deterministic
$2^{o(s)}N^{O(1)}$ time.
\end{lemma}
\begin{proof}
Pad to at least $s$ positions with inactive ones. Assign
additional fields to new isolated positions if necessary.
Use the segmentation of Lemma~\ref{ori:wordtest}, including
its guesses of the ordered endpoints of the pieces of
each long path. At the start of a named piece the required
identifier is given by the first start in that sequence.
A piece outside the named sequences is a complete path.
Use $B=L^{O(1)}$ for the piece length bound and
$h=\lceil\log(L+2)\rceil$.

\paragraph{Which objects are counted.}
For the adaptive probes we must have well-defined paths
even before testing the clauses about their digits.
Count only settings with valid position fields, mutually
consistent links, ranks and lengths, and the required
tests on whole pieces. This can be enforced independently
of the clauses. In the grouping of
Lemma~\ref{ori:wordtest} transmit also the set of actual
cross-group steps. The potential address is a pair of
positions permitted by the public lists. In each ordered
pair of groups send the subset index and the rank and
length information for the selected steps. Both groups
check that the steps are exactly the declared outgoing
and incoming ones, that their endpoints are active, and
that the ranks and lengths agree as required. Check the
cuts of the named sequences against the public guesses.
The same tests inside a group use its own data. An
unneeded field can take a fixed dummy value.

There are $m$ positions and at most $mD$ possible step
addresses, where $D=L^{O(1)}$. At most $m$ are used.
The binomial bound on their ranks gives
$O(m\log(D+2)+g^2)$ wires for $g=\lceil m^{1/4}\rceil$
groups. The payload uses $O(mh)$ further wires.
The $g^2$ counts use $o(s)$ guess bits. The incidence
at a group, including possible incoming steps, is
$O((m^{3/4}+1)L^{O(1)})$ since both direction lists
are short. For the bounded cases $m\le1$ use direct
local tests. The word calculation now reconstructs
actual pieces. In particular an incorrect pairing
of long-piece endpoints is rejected at the start
of the piece.

\paragraph{What is fixed before counting.}
Treat the segmentation, the counts of steps crossing groups
and the counts of word reads as existential guesses. They
rely only on the paths. In particular they do not depend
on which output bits will be requested by a signed term. For each setting
of the primary fields there is at most one valid
description of these words and each output bit has a
definite value. The log of the number of possible
certificates is therefore bounded by
\[
             P=O(sL^{1/8}h^{O(1)}),\qquad P\ge s ,
\]
using the digit encoding of Lemma~\ref{ori:wordtest}.
This includes any auxiliary ordinary bits. We do not
charge the output strings as freely chosen fields.

\paragraph{Which bits have to be read.}
Let $U=sL^{O(1)}$ bound the total number of ordinary
and output coordinates, padded to at least $P$.
For preliminary sparsification only, use one token for
each value of each bit. A consistent setting chooses
exactly $U$ tokens. Apply Lemma~\ref{s:lem:positive}
at budget $U$ with $\alpha=\lceil(2+U/s)L^3\rceil$
and width $r=O(h)$. This takes $2^{o(s)}N^{O(1)}$
time and leaves $s\,2^{O(h^2)}$ clauses per branch.
Indeed $r^2 U\log(2r\alpha)/\alpha=o(s)$.
Hearts may be found by listing the subsets of each
clause, using $2^{O(r)}$ work per clause up to a fixed
polynomial. Equivalently use the growing-width
implementation of Section~\ref{B:sec:capture}.
Every original solution reaches some leaf. Every
consistent setting satisfying a leaf satisfies the
original clauses.

Apply Lemma~\ref{ori:probe} separately at each leaf,
on the certificates with the path test already enforced.
Use the occurrence encoding of Section~\ref{ori:markwires}.
An ordinary bit is read at its owner. For a marked
literal on an output coordinate, its position receives
a request for the indicated digit and the value making
the literal false. High-incidence pins on output bits
produce requests in just the same way. At one position
merge identical requests and reject conflicting ones.

\paragraph{Forwarding the requests.}
At a leaf of the bisection store the sorted list of
requests there. At a concatenation carry both lists
to the parent, translating the offsets of the second
list. A record contains a position offset in the piece,
an output index and one bit, hence uses $O(h)$ bits.
A finished word checks all requests by recomputing
its answers. For a long path this uses the identifier
fixed by the sequence of pieces. Inactive positions
answer locally.

Per scale and ordered group pair guess the total
payload length. Concatenate the lists in the order of
the word reads with one delimiter per read. The number
of extra profile bits is $O(g^2\log(2B)\log(s+2))=o(s)$.
A request travels at most twice at a scale by the
bisection bound in Lemma~\ref{ori:wordtest}. There are $O(Ph)$ selected incidences and
$s^{19/20+o(1)}$ pins. Each request costs $O(h)$ bits
at each of $O(\log B)=O(h)$ scales, giving a total of
\[
       O\!\left((Ph+s^{19/20+o(1)})\,h\log(2B)\right)
                              =O(Ph^3)
\]
additional wires, including the delimiters. A word has at most $B L^c$
different output digits, so the added incidence and
log entry cost at a group are at most
$s^{3/4}L^{O(1)}$, apart from fixed polynomial factors
in the input. Apply the same caps to the proposed
profiles. The ordinary mark groups have the bound
$s^{4/5+o(1)}$ of Section~\ref{ori:markwires}.

\paragraph{What is summed.}
A certificate can satisfy two different clauses inspected by
different markings. We must collect the signed contributions
from both. For a fixed certificate and marking, the truthful
answers, their sorted lists and these additional payload
lengths are unique. Sum over their profiles
and over high-incidence pin choices for each probe
and again for the final answer. Only after completing a signed sum can we use its
value to make a decision for the current existential branch. The common wire and precision scale is
$s L^{1/8}h^{O(1)}$. Theorem~\ref{ori:btc} gives
exponent $O(s h^{O(1)}/L^{3/8})=o(s)$ and all entry
calculations use polynomial space. Pin the primary
bits successively to recover a witness.
\end{proof}

\subsection{A quantitative form with Boolean side conditions}
\label{num:binary}

The cost of storing a field depends on which clauses we
are prepared to evaluate. If a clause may read $O(\log L)$
bits, one can store a field in binary and still test a
bounded tuple of fields without an extra indicator per value.

\begin{lemma}[Binary path records]\label{num:binary-lemma}
Put $L=\lceil\log(s+16)\rceil$ and $h=\lceil\log(L+2)\rceil$.
Use the bounded-length case of Lemma~\ref{num:digits}, with
$O(s)$ positions and fields, $L^{O(1)}$ values per field,
and $L^{O(1)}$ positions per path. Use binary field codes.
As before, each position may receive $L^{O(1)}$ output
bits computed on the path. Allow also $O(s)$ ordinary
Boolean variables. Impose the following requirements.
\begin{enumerate}
 \item Polynomially many clauses of width $O(h)$ may read
       ordinary bits, field bits and output bits.
 \item Additional Boolean predicates on ordinary or field
       bits may have arity $L^{O(1)}$ and total incidence
       $O(s)$. Each is evaluable in polynomial time given
       the values of its arguments.
\end{enumerate}
Feasibility and witness recovery take deterministic time
\[
               2^{O(s h^{O(1)}/\sqrt L)}N^{O(1)} .
\]
In the calculation of any fixed existential branch, the final
signed sum can expose $O(s)$ ordinary bits as ports. Its wire
count and sufficient precision are $O(s h^{O(1)})$.
\end{lemma}
\begin{proof}
Use $O(h)$ bits for a report, a predecessor or successor index,
a rank or a path length. Forbid unused codes. A rejected tuple
of a constant number of fields contributes a clause of width
$O(h)$, by testing its bits, and there are $L^{O(1)}$ possible
tuples for each such test. Assign fields used at several positions
to a fixed owner and use local copies with equality clauses.
The primary description, including the ordinary bits, now uses
$P=O(sh)$ bits, padded to at least $s$.
The counting argument of Lemma~\ref{num:digits} applies without
a change to the path construction. In particular paths and their
outputs are checked in the base description of a certificate
before probing any clause about their values. At a fixed choice
of step counts and word-read counts, there is at most one
completion for those primary bits.

For the extra predicates, give each argument occurrence a
copy with an equality wire to its owner. Equality trees of
bounded degree suffice for multiple uses. Each predicate has
a zero-one table and contributes no private choice. The total
additional wire count is $O(s)$ and each new factor has
polylogarithmic arity. Include these predicates in the base
calculation in every probe. A fixed assignment determines
all copies uniquely.

\step{Sizes of the searches}
Let $U=sL^{O(1)}$ bound all coordinates, including outputs.
Use the literal-token sparsification of Lemma~\ref{num:digits}
with $\alpha=\lceil(2+U/s)L^3\rceil$. In
Lemma~\ref{s:lem:positive} the width is $O(h)$, so the log
cost is $O(h+sh^3/L^3)$ up to the input polynomial.
A leaf has at most $s\,2^{O(h^2)}$ clauses. There are
$g=O(s^{1/4})$ groups and $O(h)$ scales. The base profiles,
later payload counts and high-incidence pin choices together
have log cost at most
\[
           O(g^2 h\log(s+2))+s^{19/20+o(1)}.
\]
Here there are no guesses of endpoints for long paths.

\step{Sizes of the contractions}
Equation~\eqref{ori:wiretotal} and the payload bound in
Lemma~\ref{num:digits} give $O(Ph^3)$ wires. The extra
predicates fit the same bound. As before, the maximum
factor degree is $s^{4/5+o(1)}$ and table entries are
computed in polynomial space with log time at most
$s^{4/5+o(1)}$ apart from an input polynomial. Use
Theorem~\ref{ori:btc} at scale $w=O(sh^4)$, padded to
at least $s$. Its exponent is $O(sh^4/\sqrt L)$ and
dominates the preceding log costs. Polynomially many
adaptive probes and pinning calls fit the same bound.

Finally the signed weight of each complete certificate
is one or zero according as all clauses pass or some fail.
Thus in the final sum we may expose an ordinary value at
its owner, retaining the same identity on each setting
of the exposed bits. The earlier row choices work on the
whole family and remain valid on each restriction. This
adds linear incidence. As usual the profiles used to
encode marked failures are summed inside each existential
branch.
\end{proof}
\begin{lemma}[A name for each component]\label{num:tour}
Let an undirected graph on $O(s)$ positions have a public
list of at most $L^{O(1)}$ possible neighbors per position.
Vertex presence and each possible edge status are determined
by bounded tuples of the fields of
Lemma~\ref{ori:wordtest}, with ordinary Boolean variables
included in the field budget. We may require polynomially
many bounded-width clauses on ordinary literals and
\emph{positive} tests that two present vertices are in
the same component. We may read $O(s)$ specified component
comparisons as ordinary Boolean bits with both signs.
We may also use the component counts of disjoint graphs
and the ordinary variables in a circuit of $O(s)$ gates.
The decision and recovery bound is $2^{o(s)}N^{O(1)}$
deterministically. If every component is required to have
size at most $L^{O(1)}$, one may also impose a polynomial-time
predicate on its members and a bounded tuple of fields
reported by each member.
\end{lemma}
\begin{proof}
Use one disjoint set of positions per graph. Each present
vertex chooses a present neighbor joined by an enabled
edge as parent, or declares itself a root. Give it two
positions, an entry and an exit. The entry carries the
vertex's report. Inactive vertices use neither.
Order the children of a vertex by their public indices.
The desired links are as follows.
\begin{enumerate}
\item From the entry go to the first child's entry,
or to the vertex's own exit if there is no child.
\item From a nonroot exit go to the next sibling's entry,
or to the parent's exit if this was the last child.
A root exit has no successor. A root entry has no predecessor.
\end{enumerate}
A sibling can be found at distance at most two in the
potential graph. The two lists at each position are
therefore polylogarithmic. To certify a first or next child,
check its parent and forbid an intervening choice, one
possible competitor at a time. Certify absence of a child
or a later sibling by the same individual tests. These
conditions involve bounded tuples of fields. The two
link descriptions must agree.

Enforcing the path condition rules out parent cycles.
Indeed a weak component of the parent graph without a
root would give a nonempty finite set of positions with
no ends. A connected component of the parent graph has
at most one root, by counting its parent choices or by
following parents. For a tree with ordered children $c_1,\ldots,c_a$ the
links give the recursive word
\[
        T(v)=\mathrm{in}(v)\,T(c_1)\cdots T(c_a)\,\mathrm{out}(v).
\]
Thus the paths are precisely the entry and exit tours of
rooted trees, one per parent component. Each vertex reads
on entry the identifier of the first entry on its tour,
by Lemma~\ref{num:digits}. If the component size is capped,
cap the tour at twice that size and evaluate the extra
predicate on the entry records.

Require equality of the two identifiers across every
enabled edge between present sites. A chosen tree uses
only enabled edges, while these equalities forbid splitting
a connected component into different trees. Conversely
a spanning tree per component realizes these conditions.
To make the clause expansion explicit, write $r_i(v)$
for digit $i$ of the representative of $v$. On present
vertices a clause containing an ordinary disjunction $C$ and
one positive connectivity test becomes
\[
 \begin{aligned}
 C\lor [u\sim v]\quad\Longleftrightarrow\quad
 \bigwedge_i\big(& (C\lor\neg r_i(u)\lor r_i(v))\\
                 {}\land{}& (C\lor r_i(u)\lor\neg r_i(v))\big).
 \end{aligned}
\]
Here $\sim$ denotes connectivity. With $b$ positive tests
distribute in the same way, choosing one digit and one
direction of disagreement per equality. There are only polynomially
many of them for fixed $b$. For a comparison on possibly
absent vertices, first require both presences as part of
the positive predicate, using ordinary bits.

For each designated pair, a true report similarly
requires equality and both presences. A false report
with both endpoints present names a differing digit
and must exhibit that difference. This uses one further
polylogarithmic field per pair. All bounded-tuple tests
are expanded on the relevant field values using the digit
encoding in Lemma~\ref{ori:wordtest}. In particular no
ordinary variable is used for every potential comparison.
A vertex is a root precisely when it is present and has
no parent. Thus
\[
            \kappa(G)=\sum_v [v\text{ present and parentless}].
\]
Binary adders for all these sums together use $O(s)$
gates. Apply Lemma~\ref{num:digits} to the resulting tests.
The choice of a spanning tree is existential, so this
proof makes no assertion about counting graphs.
\end{proof}

\begin{corollary}[Sparse connectivity]\label{num:sparse}
The sparse problem of Section~\ref{active:setup} has
deterministic $2^{o(s)}N^{O(1)}$ decision and recovery,
where $s$ bounds its total number of vertices, possible
edges, bits and gates.
\end{corollary}
\begin{proof}
Replace a vertex of positive potential degree by a path
of incidences. Each possible edge retains its enabling
bit and attaches at its own incidence. All edges within
an incidence path are permanently present. Leave each
isolated vertex as a singleton. Choose one fixed copy
per vertex for comparisons. Contraction of the paths
preserves the partition and the component count. This
is a linear-size graph of maximum degree three.
Lemma~\ref{num:tour} now applies.
\end{proof}
\section{Several graphs with a common deletion budget}
\label{ori:many}

The question changes when there are many graphs, possibly
with different edge sets on their common vertices. For two
orientations of one permutation graph the relation between
the graphs was complementation. For unrelated graphs we
can instead use the boundary criterion of
Section~\ref{trace:graphs}. The following result identifies
the required path bounds for every mask, including the
cases where only one polarity matters.

Fix a single mask, a positive constant cut-rank bound $r$
and a nonempty hereditary class $\mathcal A$. In each test
the subgraph on shared names belongs to $\mathcal A$.
Each name occurs at most once within a test. A shared name
is one that occurs in more than one graph. Private sets
are disjoint. Orders are independent across tests. We pay
once per deleted name.

\begin{theorem}[Path bounds for simultaneous deletion]
\label{ori:maskfamily}
Use the masks and their complementary classes in
Theorem~\ref{ord:dict}. A path bound means exclusion of
an induced $P_p$ for some fixed $p$ throughout the stated
family. The following conditions suffice for deterministic
$2^{o(k)}N^{O(1)}$ search and a deterministic polynomial
kernel in $k$.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}rZ{.54\linewidth}Z{.33\linewidth}@{}}
\toprule
Masks & Target & Path bound required on\\
\midrule
223 & Universal, bounded order or finite obstructions & Neither family\\
15 & Chordal graphs, forests, interval or proper interval graphs,
linear or caterpillar forests, bipartite or bipartite permutation
graphs & $\mathcal A$\\
15 & Complements of the preceding targets & Complements of members of $\mathcal A$\\
3 & Comparability, cocomparability or permutation graphs & Both families\\
\bottomrule
\end{tabular}
\end{center}
If the corresponding condition fails, the problem is
$\mathsf{W[2]}$-hard, even at rank one. In the positive
direction one may mix the rows of the table across the
input graphs, with the indicated bounds in each test,
and permit protected sites and additional bounded positive
requirements on the shared deletions.
\end{theorem}
\begin{proof}
The first row has bounded prohibitions, using sets of
at most six sites for a bounded-order class. The last
row uses Theorem~\ref{trace:criterion}. Consider the
second row. For chordality the large minimal obstructions
are holes. For the orientation tests in this row the
dictionary also forbids $C_4$ or $K_3$, possibly with
other bounded prohibitions. A minimal obstruction of
order greater than eight cannot contain any of those
short obstructions. But $\overline{P_5}$ contains both
a $C_4$ and a $K_3$, by taking the first and last edges,
and respectively the first, third and fifth vertices
of $P_5$. Consequently deleting at most four vertices
from a large orientation obstruction, as in the proof
of Theorem~\ref{trace:criterion}, must leave an ordinary
path in this polarity. A complementary path of order
at least five is impossible. For the third row apply
this argument to the complement. The counts follow by
expanding the classes of the dictionary with their
multiplicities.

The interval count along an induced path in
Theorem~\ref{trace:criterion}, increasing the rank by
at most one for a complement, gives the common bound
\[
                     \max\{8,\ 4+(r+2)(p-1)\}
\]
on the number of shared sites of a minimal obstruction
in the nonfinite cases. Take the maximum path threshold
needed by the fixed positive cases. Lemma~\ref{trace:bound}
and the first construction of Theorem~\ref{trace:combine}
therefore apply.

We spell out the protected private calls in that
construction. In a bounded positive clause remove the
protected names as possible hits. For a transitive
orientation test, first write every extra finite
prohibition on the original names as a positive hit.
Then give every protected vertex $k+1$ true twins,
making a clique in the graph actually being tested.
An orientation extends to these cliques by substitution,
and one representative of each must remain. Restore
partially deleted cliques by the same argument. The hits
were formed \emph{before} duplication, so no equivalence
of the finite prohibitions under substitution is needed.
For both orientations the second graph sees independent
copies and substitution again works. At a complementary
single target first take the appropriate polarity.
For chordality use the same clique argument as in
Corollary~\ref{trace:explicit}. For forests use the
protected version of Theorem~\ref{hw:thm:struct}.
For a direct single-exponential bound, enumerate subsets
of a linear list from Corollary~\ref{init:raw} at one
fixed rate in the orientation cases. Use the ordinary
chordal algorithm~\cite{kkchordal} and the structural
action lists of Theorem~\ref{act:forest} for forests,
again enumerating subsets at one fixed rate. For the
initial feedback vertex set we can use the singleton
algorithm of Step~5 of \mref{H06}, enumerating subsets
of each list on each prefix.
For the subexponential bounds use Corollary~\ref{ori:allbtc}
and the preceding protection rules. Bounded-rank Hitting
Set in the outer calculation uses Lemma~\ref{ori:dense}
for the subexponential bound and bounded branching otherwise.

\paragraph{Kernelization.}
For each individual private call with protection use
Theorem~\ref{ori:batchkernel} with one test, $a=0$ and
no arbitrary designated constraints. This gives a
polynomial reduction to an NP language at the original
budget scale. In the kernel part of Theorem~\ref{trace:combine}
we can use the resulting NP predicates directly, or
first reduce them back to the private target. For
any proper infinite target the latter is possible
by Lewis and Yannakakis~\cite{hw:ly}, with all output
vertices private. Its shared graph is empty and satisfies
the promises. The same return works for a mixture
containing any such target. For mixtures of bounded
and universal targets alone use the direct positive
clauses on at most six names, discard the universal
tests and keep in each original test the induced graph
on the union of its retained obstruction occurrences by Lemma~\ref{ori:screenkernel}.
The clauses here may be reduced by the saturated-subset
argument at budget $k$ directly, with no overlap charge.
Retain additional positive requirements in the same
way. A retained obstruction still forces its clause,
and hitting all retained clauses suffices for the
original instance. If a formerly shared vertex becomes
private, a crossing cut could gain rank. For each originally
shared name still used, including in a retained positive
requirement, add as many singleton tests with an original
mask containing that name as needed to give two
occurrences. Every mask permits a singleton. The
new tests have cut rank zero, and all retained
shared graphs are induced subgraphs of the original
shared graphs. This preserves the promises.

The lower bound in the last row is Theorem~\ref{trace:pathhard}.
For the second row each of the eight classes contains
every linear forest and excludes every odd hole of order
at least five. Use the construction of that theorem with
a path of $4|e|$ shared vertices per Hitting Set row $e$
and a new private vertex closing it into an odd hole.
Use $k+2$ copies per row, each with a different private
vertex. The four shared names for a fixed element are
reused in every row containing it. From a hitting set
delete the first name of each of its elements. Conversely,
if all shared names of some row survive, we would have
to buy all $k+2$ of its private vertices. Map the shared
deletions back to elements and discard repetitions to
obtain a hitting set. Every proper induced subgraph
of the hole is a linear forest. The third row uses the
complement of each entire test. The crossing matrix in
either construction has rank one. Heredity supplies the
shared paths or their complements whenever the indicated
bound fails.
\end{proof}

For example, unrestricted shared interval deletion allows
the odd-hole construction. At bounded cut rank, a bound
on induced paths of the shared graphs suffices for interval
targets even when their complements contain arbitrarily
long induced paths. The permutation target needs both
bounds. Theorem~\ref{si:classification} gives the
classification when the cut rank is unrestricted. For one graph there are no shared names. Neither
restriction is imposed on the graph in
Corollary~\ref{ori:consequences}.
\clearpage
\unit{chordal}{Chordal Vertex Deletion and a bound on each block}
\section{The decision procedure}
Koana and Kumabe~\cite[Theorem~1]{kkchordal} give a deterministic
$80^k n^{O(1)}$ algorithm that also allows protected vertices.
Here the input is ordinary unweighted Chordal Vertex Deletion.
We obtain a subexponential dependence on $k$ using
Boolean contraction in Section~\ref{B:sec:tensor}. The result concerns finding
one solution. Overlap between successful branches prevents simply
adding their counts.

For the search proof it is useful to distinguish where we
locate deletions from how we describe them. The exchange in
Theorem~\ref{B:thm:geometry} locates deletions in a union of
cliques while keeping the terminal decisions. A clique can
have arbitrarily many vertices. Sections~\ref{B:sec:order}
and~\ref{B:sec:words} explain how to encode the order and
the choices that remain.

A \emph{hole} is an induced cycle of length at least four. A graph is
chordal exactly when it has no hole, or equivalently when it has a perfect
elimination order (PEO). In a PEO the later neighbors of each vertex form
a clique. Clique trees play two roles. The algorithm constructs
trees of known chordal subgraphs. In the coverage proof
a tree of the unknown survivor will show that a short
certificate exists. Write
\[
 T=\log_2(k+16),\qquad L=\log_2 T .
\]
Constants in polynomial bounds are independent of \(k\). The words
\emph{old} and \emph{new} below refer to the graphs surviving before and
after a proposed exchange of deletions.

\begin{theorem}[Subexponential chordal deletion]\label{B:thm:main}
For every fixed $0<\gamma<1/6$ there is a deterministic
algorithm for ordinary Chordal Vertex Deletion that finds
a repair of size at most $k$ or reports infeasibility in time
\[
                    2^{O_\gamma(k/T^\gamma)}n^{O(1)} .
\]
\end{theorem}

Apply the ordinary polynomial kernel of Jansen and
Pilipczuk~\cite[Section~11, Corollary~1]{JP}. The construction
in that section has output budget at most $k$ and order
$(k+2)^{O(1)}$. In particular, a vertex of any subsequent
prefix can be named with $O(T)$ bits. Use the original upper bound \(k\) for all sizes
and the actual reduced budget \(b\le k\) for acceptance. A zero budget is
chordal recognition. On the kernel insert vertices one at a time.
If an affordable repair \(X\) of the preceding prefix stops working upon
insertion of \(v\), then \(A=X\cup\{v\}\) is a modulator, meaning that its
removal leaves a chordal graph. Use it immediately if it fits \(b\).
Otherwise $|A|=b+1$. The following procedure solves this
prefix. A \emph{commitment} deletes a specified vertex,
decreasing the remaining budget by one. A \emph{guard} is
a singleton or pair in which at least one vertex must be
deleted. In this section a \emph{terminal} is a vertex
outside the current chordal body. It is eligible for deletion
unless specifically protected in a test.
\begin{enumerate}
\item Construct the guarded alternatives of Section~\ref{B:sec:layers}.
An alternative commits vertices and has a chordal body \(H\), a terminal
set \(P\) of size \(kT^{O(1)}\), and \(T^{O(1)}\) known chordal
induced graphs \(H+J\), called layers. Each admissible retained pair
and singleton of \(P\) occurs in a layer. The committed vertices are
charged once.
\item In each layer mark terminal tops and the branchpoints of their
hull. Expose the deepest surviving terminal prefixes on its strips.
Project their exit adhesions and the marked bags onto the common body.
Sections~\ref{B:sec:exchange} and~\ref{B:sec:extremal} show that the same
physical body deletions can be moved into a near-linear list of cliques.
Section~\ref{B:sec:capture} reduces each list to candidate vertices.
\item Lift the commitments into the candidate set \(D\). Test the
domain \(D\cup A\) on the \emph{original prefix}, with body \(G-A\)
and budget \(b\), using Sections~\ref{B:sec:order}--\ref{B:sec:tensor}.
Return a verified repair as soon as a test succeeds. Reject a prefix
only after all alternatives fail.
\end{enumerate}
Any global solution restricts to each prefix. Any repair returned on the
last prefix is feasible on the kernel. To obtain original vertex names
from a decision-only kernel, self-reduce on the original graph. On a
positive input try deleting each vertex of a hole with budget one less,
and retain a positive child. At most \(kn\) decision calls suffice.

\section{A common-tree exchange}\label{B:sec:exchange}

Maximal cliques of a chordal graph are bags of a clique tree. Bags
containing a vertex \(x\) form a nonempty subtree \(R_x\), and two distinct
vertices are adjacent exactly when their subtrees meet. Join the trees of
different graph components with empty adhesions. A specified clique has

a containing bag. Choose a \emph{home} for a vertex by choosing
a bag containing it. On rooting the tree, the \emph{top} of
a vertex is its unique highest such bag.

Let $P_{st}$ be the route between two bags $s,t$. For a tree
edge $e=uv$ write $A_e=B_u\cap B_v$ for its \emph{adhesion},
where $B_u,B_v$ are the endpoint bags. Here a \emph{mask} $D$
is a set of body vertices temporarily unavailable for a path
test. It is unrelated to the ordered-triple masks. Define
\[
  \operatorname{pass}_{Y,D}(s,t)
       \quad\Longleftrightarrow\quad
          A_e\setminus(Y\cup D)\ne\varnothing
                   \quad\text{for every }e\in E(P_{st}).
\]
For surviving unmasked vertices with homes $s,t$, this is
equivalent to connectivity in $H-(Y\cup D)$. A connecting
sequence of intersecting subtrees crosses every route edge.
Conversely consecutive chosen adhesion members meet in a bag,
giving a walk, including from and to the two home vertices.
A route of length zero passes automatically.

\begin{lemma}[Two cuts on a strip]\label{B:lem:cuts}
Let \(H\) be chordal and let \(q\le kT^{O(1)}\) physical cliques be given.
Mark containing bags in one clique tree of \(H\), include a root, and add
the branchpoints of the spanned tree. One can enumerate
\(2^{O((1+k/T^2)T)}\poly(n)\) alternatives on a polynomial kernel,
each consisting of \(kT^{O(1)}\) cliques. For every \(\size Y\le k\) some
alternative contains in its union a \(Y'\) with \(\size {Y'}\le\size Y\).
For each marked bag $B$, we have $Y'\cap B=Y\cap B$.
For every pair of marked bags $s,t$ and every mask $D$ contained
in a marked bag, the \emph{same} $Y'$ satisfies
\[
        \operatorname{pass}_{Y',D}(s,t)
                \ \Longrightarrow\ \operatorname{pass}_{Y,D}(s,t).
\]
\end{lemma}
\begin{proof}

\step{Choosing the two cuts for a fixed deletion set}
A \emph{strip} is the path between two consecutive marks in
the spanned tree. Fix a strip $s,\ldots,t$ and index its
edges from $s$ to $t$. A vertex is public if it belongs to
any marked bag and private otherwise. A public vertex
crossing a strip edge reaches $s$ or $t$, by uniqueness of
the path to any other mark. At edge $i$ partition its adhesion
into the following sets of vertices.
\[
 \begin{array}{cl}
    V_i & \text{private vertices},\\
    L_i,\ R_i & \text{vertices reaching only $s$, only $t$, respectively},\\
    Z & \text{vertices reaching both ends}.
 \end{array}
\]
The $L_i$ decrease with $i$, the $R_i$ increase, and $Z$ is
constant. A private vertex crossing an edge here cannot cross
an edge of another strip.

Keep the public decisions of $Y$ unchanged. Define
\[
 \begin{aligned}
 e_L&=\max\{i:V_i\cup R_i\subseteq Y\},&
 e_R&=\min\{i:V_i\cup L_i\subseteq Y\},\\
 i_L&=\max\{i:R_i\subseteq Y,\ |V_i|\le |V_{e_L}|\},&
 i_R&=\min\{i:L_i\subseteq Y,\ |V_i|\le |V_{e_R}|\}.
 \end{aligned}
\]
The first edge qualifies for $e_L$ and the last for $e_R$.
If $i_L<i_R$, buy the union $V_{i_L}\cup V_{i_R}$. Since
$e_L\le i_L<i_R\le e_R$, every vertex in the old intersection
$V_{e_L}\cap V_{e_R}$ occurs in both new adhesions. Thus
\[
        |V_{i_L}\cup V_{i_R}|\le |V_{e_L}\cup V_{e_R}| .
\]
If $i_R\le i_L$, buy just $V_{i_L}$. No left-only label
survives there since none survives at $i_R$, and no right-only
label survives there by the definition of $i_L$. Restore every
other private vertex. The costs add over strips.

\step{Why an old failure persists}

Take the marked bag containing $D$ as its home. Its closest
point on a full strip of the route is one of the two ends.
Suppose this point is $s$ and $D$ used to block edge $f$. All
survivors at \(f\) occur at \(s\), hence \(f\le e_L\). At the new
left cut the surviving prefixes are contained among those at \(f\).
The single-cut case has only through labels. The same proof works from
the right. A failure is therefore retained on each required route.

\step{Finding the cuts without seeing $Y$}
For enumeration order the right-only labels by the first edge reached
and include a final sentinel that is always kept. The first kept label bounds the feasible
range for \(i_L\). Handle all such lists and their reversals together.
For window \(B=\lceil T\rceil^2\) expose the first \(B\) available
names. Enumerate the histories that buy a full window from a list,
at most \(k/B\) events. A covering history repeatedly removes an
all-bought leading window until every true first survivor is exposed.
No kept first entry is removed when other lists are processed.
Round the two private price allowances into blocks of \(B\), retaining
all prices through each resulting upper bound. Their sum before rounding is at most $2k$, since each
of the two old private adhesions on a strip is paid for by
$Y$ and private vertices cannot be shared by strips. Thus at
most $2k/B$ extra block locations must be named.
For each exposed candidate for the first survivor and each
allowed price, compute the farthest feasible edge and include
one of its endpoint bags. With the true first survivor and the
old price, this reconstructs $i_L$ or $i_R$. This uses polynomial work per alternative and
\(O(B(2k+(q+1)(B+1)))\) bags. A bag can still contain
arbitrarily many vertices. The subsequent construction
limits which vertices in the selected bags need individual
decisions. Recording the list and block choices
costs \(O((1+k/B)T)\) bits. The no-cut and empty-adhesion cases are
included.
\end{proof}

\closingpiece{108pt}
\section{First steps on an extremal hole}\label{B:sec:extremal}

Fix one alternative of Section~\ref{B:sec:layers}. Its body
$H$ is chordal. Its terminals $P$ are outside the body and
each layer is a known chordal induced graph $H+J$, $J\subseteq P$.
Here $H+J$ means the graph induced on $V(H)\cup J$ with all
original edges. Every pair of terminals that can be kept
together under the guards appears in a common layer. Throughout
this section the status of every terminal remains unchanged.

\paragraph{The first step of an arm.}
For nonadjacent terminals $p,a$ in a common layer, an arm is
an induced $p$--$a$ path with all internal vertices in $H$.
Let $E(p,a)$ be the possible first body vertices of such
arms before the body deletions. Write $C_a$ for the component
of $a$ in $(H+\{a\})-N_H(p)$, where
$N_H(p)=N_G(p)\cap V(H)$. Then
\[
                   E(p,a)=N_H(p)\cap N_G(C_a).
\]
Indeed, after the first step the arm must avoid every other
neighbor of $p$. Conversely a shortest path from the proposed
first step to $a$ through $C_a$, preceded by $p$, is induced.
This also gives a polynomial-time computation.

In a clique tree of the layer, the route between the tops
of $p,a$ has a unique edge leaving $R_p$ toward $R_a$.
Every member of $E(p,a)$ crosses that edge. The suffix after
the first step avoids $R_p$ and lies on the $R_a$ side, while
the first step meets both sides. Thus $E(p,a)$ is contained
in a body clique, the body part of this exit adhesion.
Call $E(p,a)$ a \emph{gate}, and say it is \emph{housed} if
a marked bag of the common tree of $H$ contains it.

\begin{lemma}[Transfer at housed gates]\label{B:lem:housed}
If \(E(p,a)\) and \(E(a,p)\) are housed at marked common-body bags,
every first step toward \(a\) possible after the exchange of
Lemma~\ref{B:lem:cuts} was possible before it.
\end{lemma}
\begin{proof}
For a first step $u$ of a new arm take the mask
$D=E(p,a)\setminus\{u\}$. An induced arm cannot contain
another member of this gate, since it would give a chord at $p$. A new induced
arm ends at a kept \(w\in E(a,p)\) before reaching \(a\). Its body
walk connects \(u\) to \(w\) outside the mask. Both endpoints keep
their old decisions, and Lemma~\ref{B:lem:cuts} supplies an old
connection under that same mask, including when \(u=w\). Attach
the two terminal edges and shorten. A shortest \(p\)-to-\(a\) path
in the masked graph must begin with \(u\), since any other possible
first step would belong to the masked source gate. Inducedness on
the chosen vertices is unchanged by the mask.
\end{proof}

Root each static layer clique tree. Mark the top (highest bag) of
each of its terminals, the root, and branchpoints of their hull. For
every downward strip ordered from its upper mark to its lower mark,
form a list of the terminals that contain the upper mark and whose
last occurrence on that strip is strictly internal. Order these by
decreasing prefix extent, breaking ties by input order. Entries with
an empty body exit can be omitted. Include the body parts of the
marked layer bags. In each list also include the body adhesion at
the exit of its deepest kept entry. To expose this deepest kept entry use the simultaneous
window enumeration of Lemma~\ref{B:lem:cuts}, again with
window length $B=\lceil T\rceil^2$.
On every alternative include the exits of all the exposed names.
There are \(O(s(m+1))\) marks and strips over \(s\) layers, where \(m=|P|\) counts terminals, so
there are \(O(s(m+1)(1+B))\) physical clique requirements.

For a nonedge pair in a common layer, an exit at a mark is housed.
Every unhoused nonempty exit is downward and internal on a strip.
In this case the other terminal's top is at or below the lower mark.
It cannot be in an interior side branch, since its home would have
created a branchpoint of the marked hull there. The reverse exit
is at the other terminal's top. Thus at most one of the two exits
requires an interior prefix in this layer.

\begin{lemma}[Source substitution]\label{B:lem:source}
Choose an induced hole of minimum length in the new survivor, and
among these maximize the number of terminals. Let
\(p,u,\ldots,a\) be an arm to the next terminal, where \(u\) is a
body vertex and \(p,a\) are nonadjacent. If \(p\) has an internal
downward exit toward \(a\), the new first step \(u\) is possible
from \(p\) toward \(a\) in the old survivor.
\end{lemma}
\begin{proof}
Let \(q\) be the deepest kept listed prefix on that strip, chosen in
this same layer. If its exit equals that of \(p\), use
Lemma~\ref{B:lem:housed} directly. Otherwise \(q\) extends strictly
farther. It is adjacent to \(p\) and to \(u\), because \(u\) crosses
the exit of \(p\). It misses \(a\), whose subtree is below the strip.
Adjacency to both ends of the rim edge \(pu\) excludes \(q\) from the
hole, since a third rim vertex adjacent to both gives a chord.

On a shortest hole of length \(h\ge5\), an outside vertex that is
nonuniversal and sees two consecutive vertices has at most three
consecutive neighbors. With three or more neighbors, any nonempty
gap of \(g\) nonneighbors forms a hole of length \(g+3\), so
\(g\ge h-3\). Two such gaps cannot fit and a single gap leaves at
most three neighbors. With just the two specified neighbors the
claim is immediate. For \(h=4\), nonuniversality gives the same
conclusion about a third neighbor. Here \(q\) misses \(a\), so if
it sees farther along the arm it sees the vertex \(x\) immediately
after \(u\), and its only rim neighbors are \(p,u,x\).
Replacing \(u\) by \(q\) gives an induced hole of the same length
with one more terminal. This contradicts the extremal choice.

Consequently \(q,u,\ldots,a\) is a new induced arm. The gate of
\(q\) toward \(a\) is exposed, and the reverse gate is at the top
of \(a\). Lemma~\ref{B:lem:housed} gives an old induced \(q\)-to-\(a\)
arm beginning with \(u\). All vertices after \(u\), including \(a\),
have subtrees in the far component of the layer tree outside \(R_q\).
This component is beyond the exit of \(q\) and misses \(R_p\).
Replacing the initial \(q\) by \(p\) therefore gives an old induced
arm beginning with the same \(u\).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \off/\flag in {0/0,6.35/1}{
\begin{scope}[xshift=\off cm]
 \ifnum\flag=0
  \node at (2.27,1.90) {No further contact};
  \draw[ink] (0,0)--(1.17,1);
  \draw[linkblue,very thick] (1.17,1)--(1.17,0);
  \draw[ink,thick] (0,0)--(1.17,0)--(2.38,0);
 \else
  \node at (2.27,1.90) {One further contact};
  \draw[dim] (0,0)--(1.17,0)--(2.38,0);
  \draw[dim,densely dashed] (1.17,1)--(1.17,0);
  \draw[linkblue,very thick] (0,0)--(1.17,1)--(2.38,0);
 \fi
 \draw[ink,thick] (2.38,0)--(2.98,0) (3.94,0)--(4.54,0);
 \node at (3.46,0) {$\cdots$};
 \foreach \x/\z in {0/p,4.54/a}{
     \fill[ink] (\x,0) circle(2.4pt);
     \node[below=2pt] at (\x,0) {$\z$};}
 \fill[linkblue] (1.17,1) circle(2.5pt);
 \node[above=1.8pt] at (1.17,1) {$q$};
 \foreach \x/\z in {1.17/u,2.38/x}{
     \draw[fill=white,thick] (\x,0) circle(2.5pt);
     \node[below=2pt] at (\x,0) {$\z$};}
\end{scope}}
\end{tikzpicture}
\caption{The deeper terminal \(q\) is adjacent to the source \(p\)
and the first body vertex \(u\). If it has one further contact \(x\)
on the arm, the blue detour replaces \(u\) on an equally short hole.}
\label{B:fig:switch}
\end{figure}

\begin{lemma}[Destination substitution]\label{B:lem:dest}
If the exit of \(a\) toward \(p\) is internal, every new arm
\(p,u,\ldots,a\) has an old induced \(p\)--\(a\) path starting
with \(pu\). This path may have an internal terminal.
\end{lemma}
\begin{proof}
Use the deepest kept prefix \(q\) on the destination strip. It
misses \(p\) and sees the last body vertex of the new arm. Truncate
at the first body vertex seen by \(q\), appending \(q\). This keeps
the first step \(u\). Both gates of \(p,q\) are housed, so an old
induced arm to \(q\) begins with \(u\). For \(q\ne a\) stop at
the first vertex adjacent to \(a\), possibly \(q\), and append
\(a\). The path is induced and retains \(u\) since \(p\) misses \(a\).
For equal exits use Lemma~\ref{B:lem:housed} directly.
\end{proof}

\begin{theorem}[Unrestricted off-clique exchange]\label{B:thm:geometry}
Let $Y$ be the body deletions and $Z\subseteq P$ the
terminal deletions of a chordal repair satisfying the guards,
with $|Y|+|Z|\le k$. On some alternative of the preceding
enumeration there is a set $Y'$ contained in the union of
the returned body cliques with
\[
          |Y'|\le |Y|,\qquad
          (H-Y')+(P\setminus Z)\text{ chordal}.
\]
Here the displayed graph has all original edges on its
vertex set. The terminal decisions are unchanged.
\end{theorem}
\begin{proof}
Take an alternative exposing all the deepest retained
prefixes and use the replacement $Y'$ of Lemma~\ref{B:lem:cuts}
for the resulting body cliques. Suppose a new hole exists
and choose it as in Lemma~\ref{B:lem:source}.
It has at least three terminals because the body and at most two
kept terminals induce a subgraph of a known chordal layer.
Fix a PEO of the old survivor and let \(p\) be its earliest
terminal on the new hole. In each rim direction let \(a\) be the
next terminal. A direct terminal neighbor is already a later old
neighbor of \(p\). Otherwise the arm has nonadjacent endpoints.
Choose a layer containing them. By the housed-gate, source, or
destination lemma, the arm's first neighbor lies on an old induced
\(p\)-to-\(a\) path with that first step. In a PEO the minimum on
an induced path is an endpoint, since an internal minimum would
have two nonadjacent later neighbors. Hence this first neighbor is
also later than \(p\). The two new rim neighbors of \(p\) would be
nonadjacent later neighbors in the old graph. This is impossible
since the later neighbors of $p$ form a clique. The choice
of hole is used for the source substitution. The proof never
requires replacement of all induced paths at once.
\end{proof}

\section{Obtaining jointly chordal layers}\label{B:sec:layers}

\begin{lemma}[Covering the retained terminal pairs]\label{B:layers}
On a graph of order $(k+2)^{O(1)}$ let $A_0$ be a modulator
of size $kT^{O(1)}$ to chordality. In deterministic time
$2^{O(k/T^2+T^{O(1)})}\poly(n)$ one can generate alternatives
consisting of committed deletions $D$, a partition of $G-D$
into a chordal body $H$ and terminals $P$, and positive
singleton and pair guards on $P$. There are $kT^{O(1)}$
terminals and $T^{O(1)}$ layers $H+J$ with $J\subseteq P$.
Each layer is chordal. Every set of one or two terminals
containing no guard occurs in some layer.

For every chordal repair $X$ with $|X|\le k$, some alternative
has $D\subseteq X$ and every guard meets $X$. Requiring extra
deletions through a guard only restricts that alternative.
\end{lemma}
\begin{proof}
During the construction, \emph{promoting} vertices transfers
them from the current body to the terminals without charging
any cost. This shrinks the body in every earlier layer.
A commitment removes a vertex and charges its
unit price. In the coverage proof fix the repair $X$ and
refer to a vertex outside $X$ as kept.

A protected group \(S\) is tested together with the current chordal
body. Give protected vertices weight larger than \(\rho k\), others
weight one, where \(\rho=O(\log^2(n+2))\) is a certified upper bound
on the deterministic weighted approximation ratio of
Agrawal et al.~\cite[Theorem~2 and Section~4]{approx}. Accept the
test only on a verified private blocker of size at most \(\rho k\).
Here a private blocker means a set of body vertices whose
removal makes $H+S$ chordal. If $S\cap X=\varnothing$,
then $X\cap V(H)$ is a blocker of cost at most $k$.
The approximation thus returns a blocker of cost at most
$\rho k$ and cannot delete a protected vertex.

\step{Covering singletons}
Initially the body is $G-A_0$ and the roots are the vertices
of $A_0$. Set $\ell=\max\{2,\lceil k/T^3\rceil\}$. Scan all
$\ell$-subsets of the unprocessed roots until one succeeds. Promote its blocker to terminals,
record its root group, remove its roots from the scan, and repeat.
When no group succeeds, fewer than $\ell$ unprocessed
roots lie outside $X$. Guess that set, commit the other
unprocessed roots and run the protected test on the guessed
group. Discard the branch on failure, and otherwise promote
the blocker and record the group. Include all private promotions
together as one further group, since they came from the original chordal
body. Write $A$ for the uncommitted roots together with all
these promotions. It has $kT^{O(1)}$ members and
\(T^{O(1)}\) groups cover it, each inducing a chordal extension of
the current body. There are \(O(1+\size{A_0}/\ell)\) successes and
every scan or final guess costs \(2^{O((1+k/T^3)T)}\poly(n)\).
Indeed $|A_0|/\ell=T^{O(1)}$ and each success promotes
at most $\rho k=kT^{O(1)}$ further vertices.

\step{Maintaining the uncovered pairs}
Keep $A$ fixed during the pair phase. It includes all earlier
promotions. Let $E$ contain the pairs of $A$ that lie in no
common recorded layer and contain no current guard. When a
singleton $\{u\}$ is introduced, its vertex is required to
be deleted and we can discard every pair guard containing $u$. Write
\(a=\lceil T\rceil^3,\ Q=a\lceil T\rceil^3\). Maintain a guard family
of degree less than \(a\) on its non-singleton part. At degree at least $a$, branch on requiring the center
or requiring every one of its distinct neighbors. Both branches
use singleton guards. Remove subsumed pairs. At least one
branch is consistent with $X$, since keeping the center forces
all its neighbors in the guard graph to be bought. A stable family with more than \(ka\) pair guards
or more than \(k\) singletons is infeasible.

\step{Testing groups of pairs}
In this paragraph $N$ counts uncovered pairs. Suppose
$N=|E|\ge16Q$, with $t$ distinct endpoints and
\(d=\min(t,\ell)\). Scan all subsets \(S\) of at most \(d\) endpoints
that cover at least
\[
     \left\lceil\frac{N}{16Q}
            \frac{\binom d2}{\binom t2}\right\rceil
\]
pairs. On the first successful protected test promote its blocker,
record \(S\) as another layer and remove its covered pairs. Each such
success removes a fixed inverse-polylogarithmic fraction since
\(t/\ell\le T^{O(1)}\). Earlier layers remain chordal on the smaller
body. If no test succeeds, at most \(e=\lfloor N/(16Q)\rfloor\)
pairs have both endpoints kept in any covering solution. Indeed let $t'$ be the number of kept endpoints and $p'$
the number of pairs between them. If $p'>N/(16Q)$ and
$t'\ge d$, a uniformly sampled $d$-set of kept endpoints
contains in expectation
\[
        p'\frac{\binom d2}{\binom{t'}2}
            > \frac{N}{16Q}\frac{\binom d2}{\binom t2}
\]
pairs. If $t'<d$, take all kept endpoints. Such an all-kept
group would pass the protected test.

\step{Forcing purchases when no group passes}
Put $g=e+1$, so \(N\ge8Qg\). If the maximum degree \(\Delta\) of
\(E\) satisfies \(4Q\Delta\ge aN\), choose a maximum-degree center.
Since $\Delta\ge aN/(4Q)\ge 2ag$, choose $g$
pairwise disjoint groups of $a$ neighbors. Branch on requiring
the center or requiring all members of any one group. If the
center is kept then at most $e$ neighbors are kept, so some
group is wholly bought. Otherwise form \(g\)
edge-disjoint batches of \(Q\) pairs, of maximum degree \(a\) within
a batch. During greedy construction fewer than \(2Q/a\) saturated
vertices block fewer than \(N/2\) edges, and used edges account for at
most \(gQ\le N/8\). Some whole batch is hit by the target. Add its
pairs as new guards and stabilize. When $N<16Q$, guess
the purchases of the $O(Q)$ remaining endpoints, require
singleton guards on the guessed purchases, and test the
kept endpoints as one group. Promote the last blocker and
keep this last layer on success, discarding the branch on
failure. Add the newly promoted body set to every initial layer
as well. This covers its pairs with any initial root, and all its own
pairs, because each enlarged initial layer over the final body is an
induced subgraph of its original chordal extension. In
particular $P$ is the union of $A$ and the promotions in
the pair phase. A kept pair in $A$ was covered by an earlier
layer, by a successful pair test or by the last small test.
If a pair was removed by a guard, it cannot be kept together.

\step{Counting branches}
The expensive choices along a history comprise at most \(k/a\) steps
adding \(a\) or more singletons and \(O(ka/Q)\) inserted pair batches.
Immediately after an insertion the non-singleton degree is at most
\(2a\). On a viable history at most \(2ka\) old pairs disappear by
singleton subsumption, and \(O(ka)\) remain. Insertions are fresh
because the starting edges were unguarded. Ordinary center choices
are deterministic except at the recorded expensive steps. Location
and group IDs have \(O(T)\) bits on the kernel. This bounds the
number of nodes by \(2^{O((1+k/a+ka/Q)T+Q)}\poly(n)\), counting
the children of a last viable node also for pruning. Dense successes
are deterministic and there are only \(T^{O(1)}\) per history.
The guarded preparation therefore costs
$2^{O(k/T^2+T^{O(1)})}\poly(n)$. Only a successful test
introduces a layer. The number of tests that succeed along
a branch is $T^{O(1)}$, so the total number of promoted
vertices is $kT^{O(1)}$. Discard branches exceeding the
budget in commitments or the stated guard limits.
\end{proof}

\section{Small positive formulas on prescribed cliques}\label{B:sec:capture}

A positive witness is a term asserting that a bounded number of physical
names are kept or that named words have specified values. Its false
atoms are purchases or wrong-value names. Disjunctions over a fixed
number of vertex names and local indices are explicitly enumerable in
polynomial kernel size.

\paragraph{Lists for fixed-width requirements.}
The following consequence of Lemma~\ref{S:lem:positive} will be used
three times. Let the names be physical purchases and auxiliary
indicators. For an explicit family of positive clauses of constant
width, suppose a witnessing assignment has at most \(K=kT^{O(1)}\)
true names, with \(K\) a public upper bound padded to at least \(k\).
Use \(j=\max(1,\lceil k/T^2\rceil)\). The ratio \(K/j\) is
\(T^{O(1)}\), so each list has size \(kT^{O(1)}\). The enumeration
time on the kernel is at most
\[
  2^{O((1+k/T^2)\log T)}\poly(n)
       \ \le\ 2^{O(k/T+T^{O(1)})}\poly(n).
\]
On a covering branch the true names on the list still hit every
clause. This retains every uniquely forced permission as well as
enough physical purchases for the clauses. For example, a term $a\land b$ sufficient for a link with
permission $p$ gives the positive row $\{\bar a,\bar b,p\}$,
where $\bar a,\bar b$ denote the corresponding false atoms.
If both assertions hold, the permission is its unique hit.

\paragraph{The number of clauses at growing width.}
Apply Lemma~\ref{s:lem:positive} to the growing-width purchase
clauses in Section~\ref{B:sec:tensor}. For \(r=O(L)\) the
polynomial-in-depth and subset indexing overheads cost
\(2^{T^{O(1)}}\) when \(\alpha=T^{O(1)}\). The actual singleton
frequency must be used when pruning.

\paragraph{Simultaneous first surviving records.}
We will read the first true term in many ordered disjunctions.
Suppose there are $m\le kT^{O(1)}$ lists and each record
survives if none of its at most $r=O(1)$ blocking atoms
is true. At most $K=kT^{O(1)}$ atoms are true. These may
be physical deletions or failed word equalities.
Give the atoms distinct integer identifiers $\alpha_u$
and introduce a formal polynomial $Q$ of degree at most $K$.
The activation polynomial of a record with blocker set $D$ is
\[
                       p_D=\prod_{u\in D}Q(\alpha_u).
\]
At $Q(z)=\prod_{u\text{ true}}(z-\alpha_u)$ this is nonzero
exactly for surviving records. Its degree in the $K+1$
unknown coefficients is at most $r$. Append a permanent last
record to each list.

Use Lemma~\ref{s:lem:first} with $t=k+m+K+1$ and
$j=\lceil k/T^2\rceil$. Since $t/j=T^{O(1)}$,
\eqref{s:eq:first} gives $kT^{O(1)}$ occurrences per offer
in total time $2^{O(k/T+T^{O(1)})}\poly(n)$. On one offer
the first surviving record of every list is present. This
uses only the bounds on the lists and on the number of true
atoms. It does not enumerate their common truth assignment.

\paragraph{Body paths.}
Suppose that all eligible body labels are on \(q\le kT^{O(1)}\)
specified cliques. Give each one a containing marked home and close
the marks in a common clique tree as in Lemma~\ref{B:lem:cuts}.
Call the connected components after removing marked tree
nodes \emph{cells}. A border of a cell is a neighboring marked
node. Three borders would force a marked branchpoint inside
the cell, so there are at most two. Include each edge joining
two consecutive marked bags with no open cell as a separate
segment. A cell with one border is pendant. For any
route fragment in the closure of a cell, the edge intervals
covered by eligible
labels entering from one border all contain that border's projection
onto the fragment whenever they cover edges. Two extreme kept
unmasked labels cover their entire union. To see this, order
the fragment from one end and take an interval attaining the
leftmost covered edge and one attaining the rightmost. Their
vertex intervals meet at the projection, so they cover every
edge between the extremes. Both borders together therefore
need at most four kept names, in addition to the protected labels.
Their selection and the coverage of the fragment are tested by
static scans. This applies also to a fragment in a pendant cell.

Here is a directory for many cells and all masks in one clique.
On a nonempty oriented range starting at bag \(s\), designate its
last edge all of whose surviving adhesion members occur in \(s\).
The first edge qualifies. For any mask whose labels on this range
enter through \(s\), the range passes exactly when that edge passes.
If an edge is blocked it qualifies, and the later qualifying sets
are nested by occurrence connectedness. Storing the cell segment
that contains the designated edge suffices. For a noncanonical choice of segment we have the implication
\[
 \text{every adhesion on the range passes}
   \quad\Longrightarrow\quad
 \text{every adhesion on the selected segment passes}.
\]
For the segment containing the designated edge this is an
equivalence. The distinction will let us check a proposed
deletion without certifying that every selector was canonical.

Form the coarse tree by joining consecutive marks in the
spanned subtree. Its edges represent entire strips. Root it
at the original root. For each node store upward dyadic ranges
up to length \(2d_0\), with \(d_0=\lceil(1+q/k)\lceil T\rceil^4\rceil\).
Choose a least-populated depth residue modulo \(d_0\). On its nodes
also store dyadic ranges in multiples of \(d_0\). An upward path
splits into a short prefix, an aligned middle and a short suffix.
For a part of $j>0$ units use a prefix and suffix each
of length $2^{\lfloor\log j\rfloor}$. Their union covers
the part. The unit is one coarse edge on the short parts and
$d_0$ consecutive edges on the aligned middle. Save the selected
cell edge in both orientations. Long entries above \(2d_0\) number
\(O((q+1)T/d_0)\) and take \(O(T)\) external bits apiece.
Short entries each have a polylogarithmic number of values. If
\(d_0\) exceeds the height, no long entries are required. Split a
physical query path at the projection of the mask's containing bag
and orient away from it. Check its end fragments directly, and its
middle using a constant number of range entries and local fragment
checks. The disjunction has constant-width terms in physical keeps
and word/value equalities. Each full path implies a reported positive
on any valid on-route choices, and there are canonical choices
reporting exactly the true paths. The sum of the sizes of the short
value tables is \(kT^{O(1)}\).

\section{A short terminal-order certificate}\label{B:sec:order}

We use the same logical test for fixed-clique capture and for the final
small domain. Here \(M\) denotes the terminals of that particular call,
\(H=G-M\) is chordal, \(Y\) are the body deletions, and \(Z\subseteq M\)
are terminal deletions. An individual extension \(H+p\) may contain holes.

\paragraph{Local tests with original edges.}
Write $H_U=(H-Y)+U$ for the induced graph on the surviving
body and the terminals of $U\subseteq M\setminus Z$.

\begin{lemma}[Ordering just the terminals]\label{B:components}
The survivor is chordal exactly when it satisfies both conditions.
\begin{enumerate}
\item $H_U$ is chordal for each $U$ with $|U|\le3$.
\item Some linear order $<$ on the retained terminals satisfies
the following implication for each ordered triple of distinct
retained terminals $a,v,b$.
\[
 \begin{gathered}
 H_{\{a,v,b\}}\text{ has an induced $a$--$b$ path through }v\\
                      \Longrightarrow\quad a<v\text{ or }b<v .
 \end{gathered}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Restrict a PEO to the terminals. The earliest vertex of an
induced path is an endpoint, since otherwise its two path
neighbors would be nonadjacent later neighbors. Conversely,
the first condition excludes all holes with at most three
terminals. On any other hole, let $v$ be its earliest terminal
and $a,b$ the two terminals next to it in cyclic order on the
hole. The arc from $a$ through $v$ to $b$ is induced and
has no other terminal. The opposite arc contains a fourth
terminal, so $a,b$ are nonadjacent. Both follow $v$ in the
order, contradicting the implication.
\end{proof}

These tests have positive body witnesses that only use a constant
number of clique-masked connections. A local hole has a rim edge from
a body vertex \(p\) to a terminal \(v\). Choose another neighbor \(t\)
of \(p\) nonadjacent to \(v\), and seek a return \(v\)-to-\(t\) avoiding
\(p\) and its other neighbors. A shortest such return is induced.
For each component $C$ of $H-N_H[p]$ the boundary
$K_C=N_H(C)$ is a clique because two nonadjacent boundary vertices would close a
hole through \(p\) and \(C\). For \(x,y\in C\), connectivity in \(C-Y\)
equals connectivity in \(H-Y-K_C\). Split a return at the two allowed
neighbors of \(p\) and the at most three explicit terminals. An edge
is direct or has a body stretch in one \(C\), tested by choosing its
two body neighbors there. Only constantly many such stretches are
needed in a simple return. All chosen endpoints must survive.

For a triple-path demand the endpoints \(a,b\) must be nonadjacent.
If both see \(v\) the demand is immediate. Otherwise, once the
three-terminal graph is chordal, add a temporary edge \(ab\) in
this test. A hole through \(v\) must use that edge and exactly
corresponds to the specified induced path of length at least three.
At least one rim neighbor of \(v\) is a body vertex, since \(a,b\)
are adjacent in the test. Apply the same body-pivot check to this
edge through \(v\). The temporary edge is offered only between the
two named terminals on that return, with no change to any body mask
or to any other test.

\paragraph{Levels on the surviving clique tree.}
Let \(m=\size M\) and \(B=\lceil(1+m/\max(1,k))\lceil T\rceil^4\rceil\).
In a clique tree of the hypothetical chordal survivor weight each
retained terminal's top by one. Process nodes bottom up, marking a
node when its accumulated weight exceeds \(B\) and passing zero up
at a mark. Include an artificial empty root and hull branchpoints.
There are \(O(1+m/B)\) marks. An open component has at most \(B\)
terminal tops, one upper border and at most one lower border.

Guess the nonempty marked bags in a descendant-before-ancestor order
of indices \(1,2,\ldots\). A bag of a chordal survivor can be named
on the input by \(O(\log(n+2))\) vertices or pairs. In fact each
adjacent adhesion of a maximal bag \(K\) is the common neighborhood
of two nonadjacent labels on opposite sides (one from each incident
bag difference). While an adhesion covers at least half the uncovered
part of \(K\), take it. If their union covers \(K\) this describes
the bag. Otherwise a sample of \(O(\log(n+2))\) of the remaining
labels is contained in no single adjacent adhesion, by the union
bound. Their common closed neighborhood is \(K\), since any outside
neighbor of that whole clique would require another bag containing
the sample. The isolated-clique case uses one label. Evaluate the
descriptions on the unmodified graph. On a covering guess their
intersections with the surviving vertices are exactly the true bags.
Total enumeration costs \(2^{O((1+m/B)T^2)}\poly(n)\).

Call $x$ \emph{crossing} when at least one guessed bag
contains it and put
\[
   j(x)=\max\{i:x\text{ belongs to guessed bag }i\}.
\]
On a true guess this is its highest containing mark since incomparable
marks have a marked least common ancestor. Give all vertices whose
top equals mark \(i\) level \(i\), putting these first in input order
at that level. Give vertices whose top lies in the open region above
mark \(i\) the same level, putting them next by decreasing top depth
and then input order. Give pendant regions level zero and use decreasing
top depth there. These orders respect strict ancestry of tops, so
later neighbors contain the earlier vertex's top and form a clique.
This is a PEO. A crossing vertex's level is \(j(x)\), including when
its top is in the open region above that mark. An open region needs
only \(B\) terminal ranks. For a terminal $x$, write $\ell(x)$ for its assigned level
and let $\operatorname{rk}(x)$ be its rank in the order of
the terminal tops in its open region. The order key is
$(\ell(x),t(x))$ with lexicographic comparison and
\[
    t(x)=\begin{cases}
      (0,0,\mathrm{ID}(x)) &\text{if the top is a mark},\\
      (1,\operatorname{rk}(x),\mathrm{ID}(x)) &\text{otherwise}.
    \end{cases}
\]
The input identifier breaks any remaining ties and need
not be guessed.

\paragraph{Finding local indices.}
In the actual surviving graph, two noncrossing terminals have a
\emph{link} if they are adjacent or can be joined with only
noncrossing body interiors. Each link component lies within one
open region and has at most \(B\) terminals. A \emph{first contact}
of a noncrossing terminal \(x\) is a crossing vertex reached in
the same way. Put \(\beta(x)=\min j(q)\) over these contacts, or
infinity. Its true level is at most \(\beta(x)\). A contact enters
its open region through the lower border or the upper border. A
lower-exclusive contact has exactly the region index and an upper
contact has a larger index. A pendant region has level zero.

Build a second body directory on the chordal induced subgraph with
crossing body names removed. Each static link and first contact has
a positive test by a direct edge or a surviving neighbor pair with
an unmasked body connection. Include survival of both ends. Expand
each short-word predicate over its values. For fixed-clique capture
use the directory of Section~\ref{B:sec:capture} restricted to that
subgraph. For the specified-domain check use the words in
Section~\ref{B:sec:words}. On the true choice these predicates are
exact. Apply Lemma~\ref{S:edges} at $s=\max\{1,k\}$.
For each term witnessing a possible link $uv$ use one
pair $(uv,T')$, where $T'$ consists of the false atoms
of the term as in Section~\ref{B:sec:capture}. There are
$kT^{O(1)}$ such atoms on a true setting, including at
most $k$ physical purchases. Each true link component
has order at most $B=T^{O(1)}$. We obtain a graph $W$
of possible links of maximum degree $\Delta=T^{O(1)}$,
containing all true links on a covering branch. This
costs $2^{O(k/T+T^{O(1)})}\poly(n)$. Containment is
needed only for coverage. The order check below remains
sound for an arbitrary proposed $W$.

For each \(x\), order all first-contact terms by their crossing index.
Append the permanent record $+\infty$. The first-record
construction using~\eqref{s:eq:first} exposes all the true
minima simultaneously. If there are \(d\)
lookup entries in total, fix one value externally in each table
larger than \((1+d/k)T^3\). This costs \(O(k/T^2+T)\) bits and
leaves individual indices of length \(O(L)\). These tables are used
for coverage. Arbitrary guessed fields will be checked for inducing
a consistent order, independently of whether the declared contacts
are genuine.

\begin{lemma}[Comparisons from upper bounds]\label{B:levels}
Sort a set of objects by $(\ell(x),t(x))$ with nonnegative
integer levels and distinct tails. Some levels are given.
Each other object has a bound $\beta(x)\ge\ell(x)$, possibly
infinite. These latter objects are partitioned into groups,
with constant level on each group. We can certify all of the
following comparisons $a<v$ by tests at their two ends and
one consistency check per group.
\begin{enumerate}
\item The objects are in the same group.
\item The level of $v$ is given or equals its bound, and
$a$ either has a given level or has $\beta(a)\le\ell(v)$.
\end{enumerate}
On arbitrary records passing the consistency checks,
all certified comparisons hold in one linear order.
\end{lemma}
\begin{proof}
An object without a given level declares either equality to
its finite bound or strict inequality. Call an object
\emph{visible} if its level is given or it declares equality.
In each group all equality values must agree. Assign their
common value to the group, using zero if there is no equality.
Check that the assigned value lies strictly below every
strict bound in the group. With $\ell'$ denoting the resulting
assignment, certify $a<v$ by any of the following tests.
\begin{equation}\label{B:leveltests}
\begin{aligned}
 &a,v\text{ visible}       &&\text{and }(\ell'(a),t(a))<(\ell'(v),t(v)),\\
 &a\text{ strict},\ v\text{ visible} &&\text{and }\beta(a)\le\ell'(v),\\
 &a,v\text{ in one group}  &&\text{and }t(a)<t(v).
\end{aligned}
\end{equation}
In the second test $\ell'(a)<\beta(a)$ and in the third
$\ell'(a)=\ell'(v)$. Hence every test is sound in the order
of the assigned levels and tails. On true data declare
equality exactly at tight bounds. The third test certifies
the first case of the lemma, and one of the first two tests
certifies the second. A group with no equality can drop to
zero without losing a required comparison. The applications
supply a local way to prove group membership for the pairs
where the third test is used.
\end{proof}

\paragraph{Order comparisons.}
Use Lemma~\ref{B:levels}. The level $j(x)$ of each crossing
terminal is given. Guess also whether its top is at the
mark or above it. For a noncrossing terminal use the short
menu for $\beta(x)$ and the equality or strict declaration.
For the groups guess a forest on the noncrossing terminals
using $W$-edges with at most $B$ vertices per tree. Deleted
terminals may be singletons. Check the group conditions of
the lemma on each tree. For the last test of~\eqref{B:leveltests}
require also $av\in E(W)$ and certify that the two vertices
are in the same tree. The menu indices are decoded at their
owners. These checks give a total order even for an incorrect
geometric guess.

On the true choice use one spanning tree of each actual link
component. Its terminals belong to a single open region,
so their levels agree. To prove coverage,
take an induced path giving a demand at \(v\). Along an induced path
the PEO ranks first increase and then decrease, allowing an empty part.
An internal local minimum would occur at the first increase after a decrease.
At least one arm therefore increases from its endpoint \(a\) to \(v\).
With no crossing vertex this arm gives a true link and the third test.
Otherwise let \(q\) be its last crossing vertex. If \(v\) were strict,
then \(j(q)\le\mathrm{level}(v)<\beta(v)\le j(q)\). Hence \(v\) is
visible. For a noncrossing $a$, the first crossing contact
along its arm has index between $\beta(a)$ and the level
of $v$. Hence the second case of Lemma~\ref{B:levels}
applies.

\begin{corollary}[Capture on specified cliques]\label{B:cor:fixed}
On a polynomial kernel with \(m,q\le kT^{O(1)}\), a domain consisting
of \(M\) and the union of \(q\) specified body cliques has a
\(2^{O(k/T+T^{O(1)})}\poly(n)\) enumeration of \(kT^{O(1)}\)-vertex
pools capturing a cheapest affordable repair in that domain.
In fact for each inclusion-minimal repair of size at most $k$
in the domain, some pool contains the whole repair.
\end{corollary}
\begin{proof}
Use the fixed-clique body paths and order catalogues just constructed.
Forbid each local-hole term and each induced-path demand whose two
definite comparisons fail. For the latter conjoin the relevant
terminal field values and, when necessary, flags for a pair of
different tree records. This gives positive purchase clauses of
constant width when a word/value equality or a same-tree status
is treated as one atom. All terminal fields, short selectors and
virtual edge flags together have \(kT^{O(1)}\) possible false atoms.
The canonical data of a true repair, including its real purchases,
hit all these clauses. Use Lemma~\ref{S:lem:positive} at the scale
specified in Section~\ref{B:sec:capture}. Keep every terminal and
the physical names on the resulting list. On a covering list restore
every unnamed body purchase and use the same synthetic data.
Each clause still has a true atom on the list. Listed physical
purchases have been kept as purchases and all auxiliary fields,
including the forest and the order, are unchanged. Any new actual
forbidden path would still supply a positive term, since the
on-route selectors can overreport but cannot hide actual connectivity.
This contradicts a hit clause. Restoration gives a repair of no
greater cost. In particular every inclusion-minimal repair in the
domain is contained in a suitable pool.
\end{proof}

\begin{corollary}[Candidate family on the kernel]\label{B:cor:pools}
On a graph of order $(k+2)^{O(1)}$ and for a designated set
$D$ of size at most $k$, one can enumerate sets of
$kT^{O(1)}$ vertices each in deterministic time
$2^{O(k/T+T^{O(1)})}\poly(n)$. Each set includes $D$.
For every chordal repair $X$ of size at most $k$ some set
contains a chordal repair $Y$ with
\[
                   Y\cap D=X\cap D,\qquad |Y|\le |X| .
\]
In particular some set contains a minimum solution whenever
one is affordable.
\end{corollary}
\begin{proof}
Use recognition for $k=0$. For a chordal input take $D$
as the only set and use $Y=X\cap D$. Otherwise use the
approximation of~\cite[Theorem~2]{approx} with unit weights
to find a modulator of size $O(kT^2)$ or rule out a repair
through $k$. Add $D$ to the modulator before applying
Lemma~\ref{B:layers}.

Follow $X$ in that lemma. Each committed deletion belongs to
$X$. Every designated site that was not committed remains a
terminal because the only transfers are from body to terminal.
Apply Theorem~\ref{B:thm:geometry} to the residual repair.
This preserves all terminal decisions and does not increase
the body price. In Corollary~\ref{B:cor:fixed} use the
restoration argument in its proof on this repair. It keeps
every terminal decision, even if the repair is minimal only
at its prescribed trace. Add back the committed deletions on
each branch. Thus on a covering branch $D$ is contained in
the resulting pool and its actual deletion status is unchanged.
The running time follows by multiplying the three enumeration
bounds.
\end{proof}

\section{Compact words for the specified domain}\label{B:sec:words}

\begin{theorem}[Specified deletion domain]\label{B:thm:verified}
Let \(G-M\) be chordal, \(\size M\le k+1\), and let at most \(kT^C\)
body vertices be eligible. Given \(0\le b\le k\), Sections~\ref{B:sec:words}
and~\ref{B:sec:tensor} decide and find a repair of size at most \(b\)
in that domain together with \(M\), on polynomial-size kernels in
\(2^{O(kL^{O(1)}/T^{1/6}+T^{O(1)})}\poly(n)\) time.
\end{theorem}
If only a total domain \(D\) is supplied, start with all protected
vertices \(V-D\) and reject if they induce a hole. Insert the eligible
vertices one at a time. A failed previous repair together with the
newly inserted vertex is a modulator contained in \(D\), of size at
most \(b+1\). Applying the theorem on these prefixes keeps the same
time bound and permits exactly the specified purchases.

Return to the original prefix modulator \(M=A\), so \(m\le k+1\),
and let \(p\le kT^C\) be the number of eligible body vertices in
one output domain. Set \(h=\max(2,\lceil T^{1/6}\rceil)\).
We detail how to replace the large physical-name tests used for
candidate generation by short word tests for decision.

Give each potential body purchase one home in a maximal clique
of \(H\). Expand each bag into a chain of identical bags with
separate slots for incident tree edges and homes. This makes a
subcubic tree with at most one home per node. Mark potential homes
bottom up at threshold \(h\max(1,\lceil p/k\rceil)\), as in
Section~\ref{B:sec:order}. Also mark actual purchased homes at
threshold \(h\). Each actual mark charges more than \(h\) distinct
purchases. It is a potential home or a least common ancestor of
potential homes because a single unweighted child can pass no surplus
above the threshold. Thus it has a dictionary of at most \(2p+1\)
locations. Guess at most \(\lfloor k/(h+1)\rfloor\) of them as a
subset. The cost is
\[
 O\bigl((1+k/h)\log(2+ph/k)\bigr)=O((1+k/h)L).
\]
Take both markings together with root and branchpoints. There are
\(O(1+k/h)\) coarse cells, since the tree is subcubic. Both their
potential-home and actual-home loads meet the respective thresholds.
Give marked nodes their own home slot.

Inside each open coarse cell $U$ order its $p_U$ potential
homes by a fixed public ordering, using indices $1,\ldots,p_U$.
Use $h$ slots with a final padding value $p_U+1$. Require
\[
   0=z_0 < z_1 <\cdots< z_j\le p_U,\qquad
                z_{j+1}=\cdots=z_{h+1}=p_U+1
\]
for some $0\le j\le h$, where $z_0,z_{h+1}$ are fixed
sentinels. The $j=0$ case means all slots are padding.
Use the analogous single slot at a marked node with a home.
Since $p_U\le h\max\{1,\lceil p/k\rceil\}=T^{O_C(1)}$,
a slot uses $O_C(L)$ bits. A home of index $i$ is bought
if $z_a=i$ for some $a$. It is kept if
$z_a<i<z_{a+1}$ for some $0\le a\le h$. The disjunctions range over slots in the cell and use
at most two words per test. Count nonpadding slots and terminal
deletion bits in one global sum at budget \(b\). For \(t\) unit
inputs a balanced binary sum uses \(O(t)\) full adders, by summing
\(O((j+1)t/2^j)\) bits at its \(j\)-th level. All its gate conditions
are local.

Inside each coarse cell mark the bought homes individually, close
under branchpoints and include the coarse borders. There are
\(O(h)\) fine marks, with local IDs selected among the potential
homes, their least common ancestors, and the borders. A fine cell
is described by at most two such borders and an incident direction.
Removing the named borders and taking that direction recovers its
open part in the static tree. Include adjacent-border edges as
segments without open interior. A local structural table validates
the fine layout from the sorted purchase words. For each ordered
pair of fine marks store the adjacent fine segment containing a
designated edge of their route as in Section~\ref{B:sec:capture}.
At most \(O(h^2L)\) bits in that coarse cell suffice, and one table
of this arity can check that every selected segment is on its route.
The canonical choices are exact for all one-clique masks entering
at the starting end.

To test a fine-cell fragment, every allowable vertex homed in
its open interior is kept. Other surviving crossing labels enter
through the borders, so four extreme labels suffice together with
the internally homed labels. A route across one coarse cell is
tested by its two end fragments and one designated inner segment
between its first and last fine marks. Enumerate their labels and
the cell-descriptor words, checking positions in the static tree.
Each positive term reads constantly many short words, including
retention tests for the selected outside names. The validated
layout ensures that the end fragments and intervening marks exist.
Use the dyadic path directory on the coarse mark tree with stride
\(\lceil T\rceil^4\). There are \(O((1+k/h)L)\) short ranges with
\(O(L)\)-bit choices and \(O((1+k/h)T/\lceil T\rceil^4)\) long
ones. Guess long selectors externally in \(O(k/T^2+T)\) bits.
Splitting at the mask projection makes the same construction apply
to arbitrary clique masks and arbitrary static query endpoints.
A valid on-route but noncanonical selector only overreports a
positive. The canonical table gives the actual result.

In total the body description has \(O(khL+kL^{O(1)})\) bits.
Structural side tables have total incidence \(O(khL+kL^{O(1)})\),
arity \(O(h^2L+L^{O(1)})\), and can use bounded copies per bit.
Their entries are computable by direct static checks. Use the
second unmasked body index for the link and contact catalogue as
in Section~\ref{B:sec:order}, using a canonical branch for the
same physical deletions. It need only expose the catalogues.
Soundness of the terminal comparison rules holds for any such
catalogue and any consistent forest. The global purchase sum
always uses the original physical copy.

\section{Evaluation by Boolean tensor contraction}\label{B:sec:tensor}

\begin{proof}[Completion of the proof of Theorem~\ref{B:thm:verified}]
We use the same path calculation as for connectivity. The
large family of comparisons consists of bits
\[
        z_{uv}=[u,v\text{ belong to the same chosen tree}]
                       \qquad(uv\in E(W)).
\]
They are \emph{outputs} of the terminal forest description.
Giving each its own independent Boolean variable could exceed
the wire bound. Here the $W$ of Section~\ref{B:sec:order}
is the graph of proposed links, with $\Delta=T^{O(1)}$.

\step{The ordinary part of a certificate}
Fix the guessed coarse marks, long selectors and catalogues.
The part describing body deletions
consists of the sorted lists of purchased homes, the
fine layouts, the short range choices and their budget bits.
The terminal choices include deletion, a visible level or
a strict bound, and a tail key. All variable indices in a
short word have $O(L)$ bits. Actual names, possibly requiring
$O(T)$ bits, are obtained by reading the public table at the
owner of that index. Include one Boolean bit per ordinary
bit, with equality conditions for copies as needed.

By Section~\ref{B:sec:words}, the ordinary length and the
total incidence of the structural side tables are both
$(k+kh+m)L^{O(1)}$. Each such table has arity
$O(h^2L+L^{O(1)})=T^{O(1)}$ and can be checked by a
polynomial-time computation on a supplied entry. Choose
$s=(k+kh+m)L^{O(1)}$ large enough to bound the ordinary
length, the table incidence and the number of tour positions.
The second body index is used only for finding catalogues.
The actual budget counter reads the original purchase words.

\step{Forest records and their outputs}
Give each noncrossing terminal a parent chosen from its
$W$-neighbors or declare it a root. Require a deleted
terminal to be isolated. Use the entry and exit positions
of Lemma~\ref{num:tour}. Every position has $T^{O(1)}$
possible predecessors and successors, since a sibling is
within distance two in $W$. Parent indices, step indices,
and the terminal fields on entry have $O(L)$-bit codes.
Keep the original terminal fields as ordinary bits and
require the reported copies to agree.

Use a bound of $2B$ positions per path, where $B$ is the
tree-size cap of Section~\ref{B:sec:order}. A whole path
test checks that it describes the ordered tour of the
reported rooted tree. It checks the levels and strict
upper bounds on that tree by decoding each field at its
actual terminal. If desired one may require its least
numbered vertex to be the root. With the entries of the
tree available, output at each vertex $u$ a bit for each
$v\in N_W(u)$ recording whether $v$ occurs on the same
tour. There are at most $\Delta$ such bits per position.
Either endpoint can supply $z_{uv}$. The output string is
determined by the path. A query therefore pays only for
the digits actually requested in the signed expansion.

\step{Local failures}
Use the positive terms of Section~\ref{B:sec:order} for
a local hole and for an induced-path demand at which both
definite comparisons fail. Each term tests constantly many
short words and, when necessary, the same-tree bits at
the relevant pairs. Expand a term on its ordinary bit
patterns. Negating the failures gives polynomially many
clauses of width $O(L)$ on ordinary and output bits.
A word predicate with a guessed value is checked on that
actual value. The structural conditions ensuring that a
selector lies on its specified route remain side tables.

These are precisely the inputs to Lemma~\ref{num:binary-lemma}.
The induction on tour positions is internal to the path
calculation. The choice of the forest is existential.
By Lemma~\ref{B:components} and the definite comparisons,
acceptance implies chordality even when a selector reports
extra connections. Conversely a true repair gives canonical
selectors and a spanning tree in each link component for
which all the predicates pass. Use one accepting choice
without adding counts across alternative catalogues.

\step{Cost and recovery}
At $s=(k+kh+m)L^{O(1)}$ the logarithm and iterated
logarithm in Lemma~\ref{num:binary-lemma} have orders
$T$ and $L$, respectively. Thus the wire and precision
bounds are $(k+kh+m)L^{O(1)}$ and the exponent is
\[
        O\!\left(\frac{(k+kh+m)L^{O(1)}}{\sqrt T}\right)
           =O\!\left(\frac{kL^{O(1)}}{T^{1/3}}\right)
                    \qquad(m\le k+1).
\]
Add the cost of guessing the coarse home marks,
$O((1+k/h)L^{O(1)})$ bits, and the earlier enumeration
exponents $O(k/T+T^{O(1)})$. Since $h=\Theta(T^{1/6})$,
the resulting bound is that of Theorem~\ref{B:thm:verified}.
Pin the ordinary deletion fields to recover the chosen
terminal and body vertices. Check chordality directly before
returning them. For later use we may expose the terminal
decisions and the nonpadding flags of the purchase words.
There are $O(k+1)$ such ports, and their sum is the exact
local price.
\end{proof}

\section{Composition and running time}

Guard and candidate branches, front exposures, two-cut prices and
fixed-clique capture cost \(2^{O(k/T+T^{O(1)})}\poly(n)\). The
small-domain home-mark guesses cost \(2^{O((1+k/h)L^{O(1)})}\).
The deterministic contraction time exponent is
\(O((k+kh+m)L^{O(1)}/\sqrt T)\) with \(m\le k+1\).
Their product and the polynomially many compression and witness
recovery calls have total bound
\[
      2^{\,O(kL^{O(1)}/T^{1/6}+T^{O(1)})}\,n^{O(1)}.
\]
For each fixed \(0<\gamma<1/6\) the polylogarithms in \(T\) are
absorbed by \(T^{1/6-\gamma}\). This proves Theorem~\ref{B:thm:main}.
The geometric argument only transfers the arms of an extremal
new hole. Other induced paths may change their first steps when
the separator changes. The extremal choice is essential to the
proof of Theorem~\ref{B:thm:geometry}.

\section{What if the budget is per block?}\label{B:sec:blocks}
Changing where a budget is enforced separates two types of kernel.
Let $\mathcal H$ be a hereditary class. Give every block $D$ of
the \emph{input} graph the same budget $b$. We ask for a set $X$
satisfying
\[
        G-X\in\mathcal H,\qquad
        |X\cap V(D)|\le b\quad\text{for every block }D.
\]
A deleted articulation counts in every incident block. There is no
bound on $|X|$ itself. We include bridges and isolated vertices as
blocks. For example, a chain of $m$ disjoint four-cycles joined by
bridges can require $m$ deletions even when $b=1$.

The reason this version admits small queries is that a block meets
its parent in at most one vertex. We prove the transfer for a
hereditary target before applying it to chordality. The distinction between the
size of a query and the parameter of the call used for search is
important.

\begin{theorem}[A budget in every original block]\label{B:thm:blocks}
Suppose every minimal forbidden induced graph for $\mathcal H$
is 2-connected, and adding a universal vertex or an adjacent
true twin to a member of $\mathcal H$ preserves membership.
Assume polynomial recognition.
\begin{enumerate}
\item A deterministic polynomial kernel for ordinary vertex
deletion to $\mathcal H$ gives a deterministic polynomial
Turing kernel for the block problem, with at most two
same-problem queries per original block for decision.
\item A deterministic $2^{o(k)}N^{O(1)}$ ordinary algorithm gives
$2^{o(b)}N^{O(1)}$ decision and recovery for the block problem
under the same hypotheses.
\item If ordinary deletion is NP-hard, a deterministic polynomial
compression of the block problem into a fixed language implies
$\compbar$ by~\cite[Theorem~3]{fg}, even on connected inputs.
\end{enumerate}
\end{theorem}
\begin{proof}
Every forbidden induced graph that survives lies in one original
block since it is 2-connected. The original blocks are induced, so
it suffices to test each block and agree at every articulation.

\step{Messages about two statuses}
Root the block-cut tree of each component at a block. A child block
reports which statuses of the parent articulation extend to a
solution below it. An articulation intersects the subsets of
$\{\text{keep},\text{delete}\}$ received from its children. An
empty intersection rejects. At a block, force child articulations
whose status is unique. For the parent articulation try each of the
two statuses, or just test feasibility at a root. Choices below
different articulations are independent once their statuses are
fixed. Equivalently, let $F_D(\sigma)$ be the feasible-status
indicator for a block $D$ whose parent articulation is $v$.
For every child articulation $u$, let $A_u$ be the intersection
of the sets sent by all its child blocks. Then
\[
 F_D(\sigma)=1\quad\Longleftrightarrow\quad
 \begin{gathered}
 \exists X_D\subseteq V(D),\quad |X_D|\le b,\quad
                           D-X_D\in\mathcal H,\\
 [v\in X_D]=\sigma,\qquad [u\in X_D]\in A_u
                       \text{ for all child articulations }u .
 \end{gathered}
\]
We encode deletion by one and survival by zero. At a root
omit the constraint at $v$. The formula counts a deleted
articulation in every incident block, exactly as required.

\step{An ordinary instance for each trial}
Remove all forced deletions in this block and subtract their number
from $b$. Reject if the balance $h$ is negative. Replace each
forced survivor by a clique of $h+1$ true twins, copying all
adjacencies between replacement sets. A valid local solution lifts
by the true-twin hypothesis. At least one copy of each protected
vertex remains in any solution within $h$. Taking one surviving
copy and ignoring wasted twin deletions projects the answer by
heredity. We can cap $b$ at $|V(G)|$ before expanding the graph.

For the first conclusion kernelize this ordinary instance. Make the
kernel graph one block by adding two adjacent universal vertices
and retaining its new budget. An empty graph can be handled
directly. Universal extension lifts any ordinary solution and
restriction projects any block solution. The query thus uses
the block problem itself. Its size and parameter are polynomial
in $b+1$.

For the second conclusion use the ordinary algorithm on the
expanded graph, where $h\le b$. A polynomial increase in budget
after compression might lose the rate. Store an accepted local
solution for each reported status. A top-down pass assembles the
witness. A decision-only procedure suffices as well, by trying
pins one vertex at a time before expansion. The number of calls
stays polynomial.

\step{One instance would encode an AND}
Take ordinary instances with common budget $b\ge2$ capped by
their orders. The restriction to $b\ge2$ retains NP-hardness,
since budgets below two can be solved in polynomial time and
mapped to fixed answers. Fixed negative instances at budget two
exist by taking three disjoint copies of a forbidden graph.
Group by capped budget, with invalid inputs handled separately.
This gives only polynomially many groups at each input length.
Add two adjacent universal vertices separately to each input,
then join the resulting graphs in a chain by single bridges.
Each enlarged graph is a block. The bridges spend at most two,
whatever their endpoints do. The connected instance is feasible
exactly when every ordinary input is feasible. This is a deterministic
AND-cross-composition with parameter bounded by the maximum
input length. The cited theorem proves the last assertion.
\end{proof}

\begin{corollary}[Chordal and strongly chordal targets]\label{B:cor:blocks}
Both block problems have polynomial Turing kernels and the
single-output barrier above, using the respective ordinary kernel
results. Both problems also admit deterministic
$2^{o(b)}N^{O(1)}$ decision and recovery.
\end{corollary}
\begin{proof}
For chordality the only obstructions are holes. For strong
chordality add the induced suns~\cite{ex:Farber}. In a sun,
a clique of $r\ge3$ centers has one independent vertex adjacent
just to each consecutive pair of centers in cyclic order.
Removing any vertex leaves the sun connected. Neither holes nor
suns have universal vertices or adjacent true twins, so the two
extensions preserve both classes. The kernels are~\cite{JP}
and Theorem~\ref{orb:strong}.
For the time bound apply part~(2) of Theorem~\ref{B:thm:blocks}
with Theorem~\ref{B:thm:main} for chordality and
Corollary~\ref{tu:both} for strong chordality.
The search calls use the residual block budget before
any kernel is applied.

For NP-hardness start with Vertex Cover, make the original
vertices independent and give each edge two private common
neighbors of its ends. A cover leaves a star forest. For any
deletion to a chordal graph, each original edge with both
ends surviving must lose a private neighbor to destroy its
four-cycle. Replace the private deletions by at most one end
of each such edge to obtain a cover of no greater size. The same
argument works for strong chordality.
\end{proof}
\clearpage
\unit{permutation}{Permutation Vertex Deletion}
\begingroup
\renewcommand{\poly}{n^{O(1)}}

\section{A constant-factor approximation by separator exchange}\label{C:sec:intro}
A permutation diagram assigns to each vertex a segment between two
parallel lines. Its edges are the pairs whose endpoints occur in
opposite orders on the two lines. We write
\[
     \tau_{\rm P}(G)=
       \min\{|X|:G-X\text{ admits a permutation diagram}\}.
\]
Corollary~\ref{ori:consequences} gives subexponential search
in the deletion budget. For the kernel of
Section~\ref{chap:pvdkernel} we need to find a small deletion set
in \emph{polynomial} time, on the input graph alone. The
exchange can aim at a much weaker conclusion here. If a
bounded set meets one optimum, removing the entire set
already makes progress. We need never decide which of
its members that optimum uses.

\begin{theorem}[Meeting an optimum]\label{C:hit}
There is an absolute constant $c$ and a deterministic polynomial-time
algorithm that, on a graph $G$ that is not a permutation graph,
returns a set $D\subseteq V(G)$ of size at most $c$ satisfying
\[
   \exists X\subseteq V(G),\qquad
       |X|=\tau_{\rm P}(G),\quad G-X\text{ permutation},\quad
       X\cap D\ne\varnothing .
\]
\end{theorem}
The algorithm need not identify $X$. It can use a different
optimum each time the theorem is applied. Two structural facts
make this possible. Theorem~\ref{C:thm:selection} finds an
obstruction with a suitable interval of its long path.
Theorem~\ref{C:thm:cut} allows a solution missing the marks
of this interval to be changed so that it contains a specified
minimum separator. It then suffices to put \emph{one} vertex of
the separator in $D$, however large the separator is.

\begin{corollary}[A linear modulator in polynomial time]\label{C:approx}
Permutation Vertex Deletion admits a deterministic polynomial-time
constant-factor approximation. Given $G,k$, one can find $M$ with
$|M|\le ck$ and $G-M$ permutation, or certify that
$\tau_{\rm P}(G)>k$.
\end{corollary}
\begin{proof}
Start with $G_0=G$. While $G_i$ fails recognition, find $D_i$
by Theorem~\ref{C:hit} and put $G_{i+1}=G_i-D_i$. Let $X_i$
be the optimum whose existence is asserted by the theorem.
By heredity $X_i\setminus D_i$ repairs $G_{i+1}$. Hence
\[
         \tau_{\rm P}(G_{i+1})\le |X_i\setminus D_i|
                         \le \tau_{\rm P}(G_i)-1 .
\]
After at most $\tau_{\rm P}(G)$ rounds the union $M$ of the
removed sets is a repair of size at most $c\,\tau_{\rm P}(G)$.
For the budgeted assertion stop after $k$ rounds. If recognition
still fails, the original optimum was larger than $k$.
\end{proof}

The issue is visible even on a chordless cycle of length
$q\ge5$. Every single vertex is an optimum deletion. A set
meeting \emph{every} optimum would need all $q$ vertices,
whereas a set meeting one optimum can be a singleton. We
now explain how to make this choice in the presence of
other obstructions.

\paragraph{From a cycle to a separator.}
Take a path \(s,m_1,m_2,t\) and add vertices \(a,b\), each adjacent
only to \(s,t\) (Figure~\ref{C:fig:cycle-choice}). Mark the four vertices
of the path. If a solution keeps those marks, keeping either \(a\) or
\(b\) would leave an induced five-cycle. The solution must therefore
delete both. In the four-cycle formed by the two short paths,
\(\{a,b\}\) is the minimum \(s\)--\(t\) separator. The terminals
remain connected in the full graph by the marked path.

\begin{figure}[H]
\centering
\begin{minipage}[c]{.39\linewidth}
\centering
\begin{tikzpicture}[x=.9cm,y=.85cm,font=\small]
 \definecolor{localedge}{RGB}{36,83,119}
 \draw[localedge,line width=1.05pt] (0,0)--(2.8,1.05)--(5.6,0)
                                    (0,0)--(2.8,0)--(5.6,0);
 \draw[line width=.8pt] (0,0)--(1.6,-.9)--(4,-.9)--(5.6,0);
 \foreach \x/\y in {0/0,5.6/0,1.6/-.9,4/-.9}
   \fill (\x,\y) circle (2.4pt);
 \foreach \x/\y in {2.8/1.05,2.8/0}
   \draw[localedge,fill=white,line width=.9pt] (\x,\y) circle (2.7pt);
 \node[left] at (-.04,0) {\(s\)};
 \node[right] at (5.64,0) {\(t\)};
 \node[above] at (2.8,1.08) {\(a\)};
 \node[above] at (2.8,.04) {\(b\)};
 \node[below] at (1.6,-.94) {\(m_1\)};
 \node[below] at (4,-.94) {\(m_2\)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.56\linewidth}
\caption{The marked vertices are black. Each white vertex completes
a five-cycle with $s,m_1,m_2,t$. Keeping the marks forces
the separator $\{a,b\}$ in the upper subgraph. Either white
vertex then suffices for the conclusion of Theorem~\ref{C:hit}.}
\label{C:fig:cycle-choice}
\end{minipage}
\end{figure}

\begin{samepage}
A large minimal obstruction \(F\) consists, in \(G\) or its complement,
of an induced path or cycle \(P\) and at most three other vertices.
Call \(P\) its \emph{spine}. Number its vertices along the path or
around the cycle. Set aside a fixed number of positions at each end
of this order and take \emph{all} the positions between them as one
interval \(I\). We mark every vertex of \(F\) outside \(I\) and a
short block at each end inside \(I\). If a solution keeps these marks,
the part of this particular obstruction outside \(I\) survives.
\par\end{samepage}

Other vertices of the input may give alternative paths across \(I\).
When a vertex outside \(P\) has one or more spine neighbors all in
a short block, assign it to the position of the first. Form \(K\)
from the subpath on \(I\) and the vertices assigned to positions in
\(I\). Its terminals \(s,t\) are the ends of the subpath. Suppose \(K\) is
permutation even after adding a short piece of spine at each end.
If a solution \(S\) keeps the marks and \(s,t\) remain connected in
\(K-S\), a surviving path can replace the subpath in \(F\). For a cycle it
closes the marked arc, as in Figure~\ref{C:fig:cycle-choice}. For a
path the two short extensions ensure that the replacement has the
original parity. Either way, a forbidden induced subgraph survives.

Separation alone still leaves a choice among the separators of \(K\).
We compute one minimum separator in the permitted interior. Exchanging
the solution's separator for this one could restore deleted vertices.
We show that any obstruction thereby exposed could use only
one restored vertex. If the computed separator was already
deleted, there is nothing to do. Otherwise any newly deleted
vertex of that separator can take the restored vertex's place
in the obstruction. This would give a copy of the obstruction
already in the original solution's remainder. Thus the exchange preserves feasibility at no extra cost.
If a minimum repair misses all the marks, there is a
minimum repair containing the entire computed separator.

\paragraph{Which obstruction supplies the interval?}
The local graph used for recognition can itself contain an obstruction.
We prove that a failed test reveals an obstruction near a short block
of the spine. Some vertex \(x\) of the block is adjacent to almost all vertices
of this obstruction, while a distant spine vertex \(y\) sees none. We therefore try each ordered pair \(x,y\) and find a smallest
obstruction lying, up to a bounded number of exceptions, in
\(N(x)\setminus N(y)\). Every failed candidate yields another candidate with fewer
local vertices. One of the polynomially many candidates therefore
passes. Only the marks and a separator of that one candidate
are needed.

The separator exchange has a precedent in Interval Deletion. For a
suitably chosen asteroidal witness, Cao and Marx show that some
minimum deletion set contains one of nine specified vertices or a
specified separator~\cite[Lemma~8.7]{CM}. The more general replacement of
Theorem~\ref{ex:thm:main} branches on vertices and separators
for several targets, including chordal bipartite graphs. Section~\ref{C:sec:theta} explains why an exterior
path can distinguish two minimum separators in that problem.

\section{Obstructions and their neighborhoods}\label{C:sec:structure}
All graphs are finite, simple and undirected. We use \(G[X]\) for the
subgraph induced by \(X\), \(G-X\) for \(G[V(G)\setminus X]\), and
\(N_G(v),N_G[v]\) for the open and closed neighborhoods of \(v\).
We omit subscripts when the graph is clear. If \(H\) is an induced
subgraph of \(G\) and \(x\notin V(H)\), write \(H+x=G[V(H)\cup\{x\}]\).
Order counts vertices, and path or cycle length counts edges.

Write \(\Perm\) for the class of permutation graphs. A \emph{minimal
obstruction} is a graph outside \(\Perm\) whose every proper induced
subgraph belongs to \(\Perm\). In a fixed graph we identify an induced
obstruction \(F\) with its vertex set. A \emph{minimum obstruction}
has the fewest vertices among the obstructions under consideration.
Permutation recognition takes polynomial time~\cite{recognition}.

An \(s\)--\(t\) \emph{separator} is a set
\(Y\subseteq V(G)\setminus\{s,t\}\) whose deletion disconnects
\(s\) from \(t\). We use \emph{minimal} for inclusion and
\emph{minimum} for cardinality~\cite[Section~2]{separators}. A
deletion set separating \(s,t\) always contains a minimal separator.
The exchange in Section~\ref{C:sec:cut} is what allows us to use a
minimum separator.

A set \(X\) is a \emph{module} if every vertex outside \(X\) is
adjacent to all of \(X\) or to none of it. Every minimal obstruction
is \emph{prime}, meaning that its only nonempty modules are singletons
and the whole vertex set. To see this, suppose an obstruction has a proper
module \(X\) of size at least two. Both \(G[X]\) and the graph obtained
from the obstruction by keeping just one representative of \(X\) are
permutation. In each order of the latter graph, replace the representative
by the corresponding order of \(G[X]\). The result represents the
obstruction, a contradiction. In particular, every minimal obstruction
is connected, as is its complement.

An \emph{asteroidal triple} (AT) consists of three independent vertices
such that each pair is joined by a path avoiding the closed neighborhood
of the third. Permutation graphs are AT-free. In a segment representation
the middle of three pairwise noncrossing segments separates the other
two among the segments disjoint from it. We also use the characterization
that \(G\) is permutation if and only if both \(G\) and \(\overline G\)
have a transitive orientation~\cite{PLE}. In a transitive orientation
\(u\to v\to w\) implies \(u\to w\). Hence edge directions alternate
along an induced path.

Following the convention for chordal graphs~\cite[Section~2]{JP},
a \emph{hole} is an induced cycle of length at least four. We use
\emph{long hole} for a hole of length at least five. The four-cycle
is permutation. A five-cycle admits no transitive orientation, and
an induced cycle of length at least six has an AT. Deleting any vertex
of a long hole leaves a path, so every long hole is a minimal obstruction.

\subsection{The large minimal obstructions}
In a hole, the cyclic order places every vertex on the spine.
In the other families, after complementing if necessary, removing at
most three vertices leaves an induced path \(P=(v_1,\ldots,v_q)\).
What matters for replacing a subpath is how those extra vertices
attach to its ends and middle.

In Table~\ref{C:tab:templates}, a \emph{center} is adjacent to every
internal vertex of \(P\). A single center misses both ends. If there
are two centers, \(c_1\) misses only \(v_q\) and \(c_2\) misses only
\(v_1\). Here and below a vertex sees or misses another according as
the two are adjacent or nonadjacent. The three asteroidal witnesses
have one further vertex \(z\), the \emph{top vertex}, whose neighborhood
consists of the centers. The ends \(v_1,v_q\) are the base terminals.
We follow the terminology of Jansen and de Kroon~\cite[Definition~4.8]{JK}
for these vertices and use the same center notation for the Gamma
families. In the dagger and double dagger, \(z\) is the shallow
terminal of Cao and Marx~\cite[Section~4.1]{CM}.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Centers & Without a top vertex & With a top vertex\\
\midrule
One center & \(\Gamma_2\), \(q\) even & dagger, \(q\) odd\\
Two nonadjacent centers & \(\Gamma_3\), \(q\) even & diamond, \(q\) odd\\
Two adjacent centers & \(\Gamma_4\), \(q\) odd & double dagger, \(q\) even\\
\bottomrule
\end{tabular}
\caption{The six path families. In each entry \(q\) is the number of
vertices of the spine, including its two ends.}\label{C:tab:templates}\label{ex:tab:templates}
\end{table}

\begin{proposition}[Obstruction characterization]\label{C:prop:templates}
Let \(F\) be a minimal obstruction of order greater than seven. Then
\(F\) or \(\overline F\) is a long hole or one of the graphs in
Table~\ref{C:tab:templates}.
\end{proposition}
\begin{proof}
If \(F\) or \(\overline F\) has an AT, the characterization recorded
by Jansen and de Kroon~\cite[Definition~4.8 and Theorem~4.9]{JK}
gives an induced cycle of length at least six, a large asteroidal
witness, or a forbidden graph of order at most seven. Minimality
makes that induced subgraph the whole obstruction in the chosen
graph. Deleting the top vertex from a witness with the opposite
parity to the one in the table leaves a proper Gamma obstruction.
Otherwise both \(F\) and \(\overline F\) are AT-free and at least one
fails to be a comparability graph. Gallai's characterization in
\cite[Definition~4.16 and Theorems~4.17--4.18]{JK} gives an odd
hole or one of \(\Gamma_2,\Gamma_3,\Gamma_4\).
\end{proof}

\subsection{Attachments to the spine}
The description above concerns only the vertices of the obstruction.
To define an interval in the input graph we also need the neighborhoods
of vertices outside it. For example, on a long hole, two well-separated
consecutive neighbors of an external vertex can close a shorter hole.
This observation also applies to an obstruction found by a restricted
query, provided small extensions cannot yield a smaller obstruction. For \(F\subseteq V(H)\) inducing
a minimal obstruction, say that \(F\) is \emph{minimal under two-vertex
extensions in \(H\)} if, for every \(X\subseteq V(H)\setminus F\)
with \(\abs X\le2\),
\begin{equation}\label{C:eq:extension}
     H[F\cup X]\text{ contains no obstruction of order less than }\abs F .
\end{equation}
Any minimum obstruction in \(H\) satisfies~\eqref{C:eq:extension} there.
The condition is unchanged by complementation. Fix \(J=H\) or
\(J=\overline H\) so that \(J[F]\) has the form in
Proposition~\ref{C:prop:templates}, and order its spine from \(v_1\)
to \(v_q\). For a cycle choose any starting vertex and direction.
Write \(P[i,j]=(v_i,\ldots,v_j)\) for a subpath in this order.

\begin{lemma}[Neighborhoods on the spine]\label{C:lem:attachments}
Suppose \(\abs F>4000\) and \(F\) satisfies~\eqref{C:eq:extension} in
\(H\). For a path spine, every vertex off \(P\) has no neighbor on
\(P\), has a nonempty spine neighborhood whose largest and smallest
indices differ by at most \(h=20\), or is complete to \(P[21,q-20]\).
For a cycle spine, every proper nonempty spine neighborhood is contained
in three consecutive positions of the cycle.
\end{lemma}

Section~\ref{C:app:attachments} proves the lemma. Its numerical
consequence will let us choose an obstruction by two neighborhoods.
For every \(x\in V(H)\), in either \(H\) or its complement,
\begin{equation}\label{C:eq:dichotomy}
   \abs{F\cap N(x)}\le a \quad\text{or}\quad
   \abs{F\setminus N(x)}\le a, \qquad a=50 .
\end{equation}
Off \(F\), a vertex with a nonempty spine neighborhood of span at most
\(20\) sees at most \(21\) spine vertices. A vertex complete to the
middle misses at most \(40\). There are at most three further vertices
in \(F\). For \(x\in F\) the bounds follow directly from the path and
cycle descriptions. Complementation interchanges neighbors and
nonneighbors of \(x\) other than \(x\) itself, within the stated bound.

For the separator argument we keep the position of each short
neighborhood along the spine. Partition \(V(J)\) into three sets. Let \(Z\) be
the vertices off \(P\) with no spine neighbors. Let \(A\) be the
vertices off \(P\) complete to \(P[21,q-20]\), or to all of \(P\)
when \(P\) is a cycle. The remaining vertices form \(L\), the
\emph{local vertices} of \(F\), including \(V(P)\). Put
\(\rho(v_i)=i\). For \(x\in L\setminus V(P)\), let \(\rho(x)\) be the
least index of a spine neighbor. Thus every \(x\in L\) equals or is
adjacent to \(v_{\rho(x)}\). For an interval \(I\) of indices let
\(L(I)=\{x\in L:\rho(x)\in I\}\). We write \(L_F\) and \(L_F(I)\)
when comparing obstructions. A cycle neighborhood crossing the cut
at \(v_1\) has least index at most two.

This partition describes how vertices meet the \emph{spine}. The next
lemma also determines how \(A\) and \(Z\) meet the off-spine vertices
in the middle of \(L\). An obstruction exposed by exchanging separators
will only see those middle vertices through these uniform adjacencies
or through nearby local vertices.

\begin{lemma}[Adjacency in the middle of the spine]\label{C:lem:local}
Under the hypotheses of Lemma~\ref{C:lem:attachments}, put \(d=44\),
\(E=100\), and \(I_{\rm mid}=[E+1,q-E]\). In \(J\), the set \(A\)
is complete and \(Z\) is anticomplete to \(L(I_{\rm mid})\).
If \(uv\in E(J)\) with \(u,v\in L\) and at least one endpoint in
\(L(I_{\rm mid})\), then \(\abs{\rho(u)-\rho(v)}\le d\).
\end{lemma}
\begin{proof}
Let \(x\in L(I_{\rm mid})\setminus V(P)\), and write \(i,j\) for
the first and last indices of its spine neighbors. Put
\(s=v_{i-2}\) and \(t=v_{j+2}\). If \(u\in A\) misses \(x\),
then \(x,s,t\) is an AT. The paths from \(x\) to \(s,t\) go through
\(v_i,v_j\), respectively, and \(s,u,t\) avoids \(N[x]\). If
\(u\in Z\) sees \(x\), extend the first two paths to \(u\) by the
edge \(xu\). The spine subpath between \(s,t\) avoids \(N[u]\), giving
the AT \(u,s,t\). Either witness has at most \(h+7\) vertices, all
in \(F\cup\{x,u\}\), contrary to~\eqref{C:eq:extension}. For a spine
vertex the adjacency to \(A\) and \(Z\) follows from their definitions.

Now suppose adjacent off-spine vertices \(u,v\in L\) have spine
neighborhoods at distance \(j\ge2\) along \(P\). A shortest subpath
between these neighborhoods, closed through \(v,u\), induces a cycle
of length \(j+3\). No internal vertex of the subpath sees either
\(u\) or \(v\). When one endpoint has coordinate in \(I_{\rm mid}\),
the end margin makes this cycle shorter than \(F\) in the path case.
On a cycle use the shorter arc, of length at most \(\lfloor q/2\rfloor\).
In either case~\eqref{C:eq:extension} rules out the cycle. Hence the two
neighborhoods meet or have distance one. Their spans bound the change
of coordinate by \(2h+1\le d\). On a cycle a neighborhood crossing
the cut cannot be this close to a neighborhood in the middle. An
edge with a spine endpoint satisfies the bound directly.
\end{proof}

\section{Finding a set that meets an optimum}\label{C:sec:algorithm}
The input to this procedure is just $G$, after recognition has
failed. Use the fixed threshold $T=10{,}000$. Only a graph with
no obstruction on at most $T$ vertices requires a separator.
We specify the interval for one candidate $F$ before giving
the list on which we test it. The constants have three roles.
\[
 \begin{array}{ll}
  h=20,\ d=44,\ E=100 &\text{neighborhood span, step length, end margin}\\
  R=3000,\ g=800,\ \delta=600 &\text{outer, marked and interior margins}\\
  a=50,\ b=2a+2=102 &\text{exceptions in a neighborhood and a pair query}
 \end{array}
\]
They are absolute constants. No ratio or width parameter is
supplied by the input.

\paragraph{One interval for a given obstruction.}
Fix a minimal obstruction \(F\) of order greater than \(T\) satisfying
\eqref{C:eq:extension} in \(G\). Choose \(J\in\{G,\overline G\}\) so
that \(J[F]\) has a spine \(P=(v_1,\ldots,v_q)\) as in
Proposition~\ref{C:prop:templates}. Trying all sets of at most three
vertices to omit and checking the prescribed adjacencies finds such
a spine. For a cycle, any starting point and direction suffice.
Reserve the first and last \(R=3000\) positions for marks. The
remaining positions form the interval
\[
     I=[\ell,r]=[R+1,q-R],\qquad s=v_\ell,\quad t=v_r .
\]
We mark every vertex of \(F\) outside this subpath and the first and
last \(g=800\) spine vertices inside it. Equivalently, the marked set is
\[
            M_F=F\setminus V(P[\ell+g,r-g]).
\]
The subpath in this expression exists since \(q\ge\abs F-3\).
All marks lie in \(F\), irrespective of the number of vertices
attached to the spine. If a solution keeps \(M_F\), all deletions it
makes \emph{on this obstruction} must therefore occur inside \(I\).

\paragraph{The graph to separate and the graph to test.}
Take \(\core=J[L_F(I)]\). This is where we will separate \(s\) from
\(t\). For recognition we also need to know the parity of paths across
\(\core\). A path starting at \(s\) might use a different first edge
from the spine. To force a common first edge, add a short piece of
bare spine before \(s\), and do the same after \(t\) for the last edge.
Formally, for \(w=d+2=46\), let \(\pad\) be induced in \(J\) by
\[
    V(\core)\ \cup\ V(P[\ell-w,\ell-1])\ \cup\ V(P[r+1,r+w]).
\]
Use this candidate only if \(\pad\in\Perm\). We also write \(K_F^+\)
for \(\pad\) when several candidates are under discussion.

We restrict the separator to vertices whose positions lie well inside
\(I\). For \(\delta=600\), put
\[
       I_0=[\ell+\delta,r-\delta],\qquad
       I_1=[\ell+\delta+d,r-\delta-d].
\]
The allowed vertices are \(L_F(I_1)\). The extra margin of \(d\)
ensures that every local neighbor of an allowed vertex belongs to
\(L_F(I_0)\), by Lemma~\ref{C:lem:local}.
The first allowed spine position is still marked, as shown
in Figure~\ref{C:fig:strip}. A mark constrains the reference
solution. The replacement may delete it.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \definecolor{stripblue}{RGB}{36,83,119}
 \fill[stripblue!16] (-.06,-.07) rectangle (3.95,.28);
 \fill[stripblue!16] (8.05,-.07) rectangle (12.06,.28);
 \node[above] at (1.94,.32) {marked on the spine};
 \node[above] at (10.05,.32) {marked on the spine};
 \draw[black!65,line width=.85pt] (0,0)--(12,0);
 \draw[stripblue,line width=1.65pt] (2.20,0)--(9.80,0);
 \foreach \pos/\lab in {0/v_1,1.16/u,2.20/s,9.80/t,10.84/v,12/v_q}{
    \fill (\pos,0) circle (1.6pt);
    \node[below=2pt] at (\pos,0) {\(\lab\)};}
 \fill[stripblue] (3.55,0) circle (2.15pt);
 \node[above=1pt,text=stripblue] at (3.55,0) {\(p_0\)};
 \draw[stripblue] (2.20,-.52)--(2.20,-.64)--(9.80,-.64)--(9.80,-.52);
 \node[fill=white,inner xsep=4pt] at (6,-.64) {selected interval \(I\)};
 \draw[black!75] (3.55,-1.02)--(3.55,-1.14)--(8.45,-1.14)--(8.45,-1.02);
 \node[fill=white,inner xsep=4pt] at (6,-1.14) {allowed positions \(I_1\)};
\end{tikzpicture}
\caption{The whole spine of the chosen obstruction, drawn schematically.
The shaded positions and all vertices of \(F\) off the spine form \(M_F\).
Flow uses the interval from \(s\) to \(t\). Recognition adds the spine
paths out to \(u=v_{\ell-w}\) and \(v=v_{r+w}\).
The first allowed position $p_0=v_{\ell+\delta+d}$ is marked
since $\delta+d<g$.}
\label{C:fig:strip}
\end{figure}

\paragraph{Finding an obstruction that passes the test.}
Even a hole can have a failed test. To see how, replace one vertex of
a hole by a longer hole \(C\), joining each vertex of \(C\) to both
former neighbors of the replaced vertex. Picking one vertex of \(C\)
recovers a copy of the old hole. If that vertex and both its neighbors
on the old hole lie inside \(I\), all of \(C\) is present in \(\core\).
There is a simple way to specify where this second obstruction lies.
One former neighbor \(x\) sees every vertex of \(C\), while a distant
vertex \(y\) of the old hole misses all of \(C\). Thus \(C\) lies in
\(N_G(x)\setminus N_G(y)\).

In general the two neighborhoods can have exceptions. For each ordered
pair \(x\ne y\), set
\begin{equation}\label{C:eq:domain}
   \nb_G(x,y)=\{x,y\}\cup\bigl(N_G(x)\setminus N_G(y)\bigr).
\end{equation}
The candidate list contains an unrestricted minimum obstruction, and
one obstruction of minimum order subject to
\(\abs{F\setminus\nb_G(x,y)}\le b\) for each feasible pair. We take
\(b=2a+2=102\), with \(a=50\) from~\eqref{C:eq:dichotomy}. The role of
the allowance is proved in Lemma~\ref{C:lem:slack}. Including the probes
\(x,y\) makes adding them to a set free of exceptions, and
\(\nb_{\overline G}(x,y)=\nb_G(y,x)\). Thus the list covers both
graphs. Proposition~\ref{C:prop:oracle} computes each minimum in
polynomial time, with ties broken arbitrarily. The algorithm tests one
interval per candidate. We need only the first successful test.

\paragraph{The polynomial-time procedure.}
\begin{enumerate}[leftmargin=2em]
\item Find a minimum obstruction. If its order is at most $T$,
return all its vertices as $D$.
\item Otherwise try this obstruction and each of the candidates
from~\eqref{C:eq:domain}. Construct $\core$ and $\pad$ for each.
Keep the first candidate with $\pad\in\Perm$ and use its
$I,s,t,M_F$ in Step~3.
\item Find a minimum $s$--$t$ separator $Y$ of $\core$ among
those contained in $L(I_1)$. Return
\[
               D=\begin{cases}
                 M_F\cup\{y\},\quad y\in Y & \text{if such a $Y$ exists},\\
                 M_F & \text{otherwise}.
               \end{cases}
\]
In the first case choose any one $y$ from $Y$.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{C:hit}]
In Step~1 every repair meets the obstruction. Otherwise
Theorem~\ref{C:thm:selection} guarantees success in Step~2.
Every candidate has the extension property by
Lemma~\ref{C:lem:slack}. Take an optimum $X$. If
$X\cap M_F\ne\varnothing$, we already have the required hit.
If $X$ avoids $M_F$, Theorem~\ref{C:thm:cut}(i) implies
that an eligible separator exists. It is nonempty since
$\core$ contains the $s$--$t$ spine path. By part~(ii) of
that theorem we can replace $X$ by a repair $X^*$ containing
$Y$ with $|X^*|\le |X|$. Minimality of the price gives equality.
In particular $y\in X^*\cap D$.

For a large obstruction we have
\[
             |D|\le 2(R+g)+3+1=7604\le T .
\]
Thus $c=T$ suffices in both cases. We make at most $1+n(n-1)$
calls to Proposition~\ref{C:prop:oracle} and polynomially many
recognition tests. For the separator computation split each
vertex of $\core$ into an input and an output. Give the split
arc capacity one on $L(I_1)$ and $n+1$ elsewhere. Replace
each edge by both arcs from output to input of capacity $n+1$.
A minimum $s_{\rm out}$--$t_{\rm in}$ cut of value at most $n$
gives $Y$. A larger value certifies that no allowed separator
exists. All steps take polynomial time.
\end{proof}

\paragraph{An exact search consequence.}
Bo\.zyk et al.~\cite{BPVD} gave an $O(9^k n^9)$ algorithm
for deletion to bipartite permutation graphs and asked about
the unrestricted problem. The polynomial-time procedure also
gives a direct branching proof for the unrestricted case.

\begin{corollary}[Branching on the selected set]\label{C:thm:main}
Given $G,k$, a deterministic algorithm can find a permutation
deletion set of size at most $k$ or correctly report that none
exists in $10{,}000^k n^{O(1)}$ time.
\end{corollary}
\begin{proof}
Accept after successful recognition, and reject at budget zero
if recognition fails. Otherwise compute $D$ by Theorem~\ref{C:hit}.
For each $v\in D$ recurse on $(G-v,k-1)$, adding $v$ to a
returned repair. Every returned repair is valid. Some branch
agrees with a minimum by the theorem. The depth is at most
$k$ and there are at most $c$ choices per node.

Equivalently, in the large-obstruction case branch on single
marks and on deleting the whole separator $Y$ at cost $|Y|$,
omitting that branch when $Y$ is absent or unaffordable. This
form uses the full conclusion of Theorem~\ref{C:thm:cut} and
extends to the weighted case below.
\end{proof}

\begin{corollary}[Deleting elements of a poset]\label{C:cor:poset}
For deletion to dimension at most two, the comparability graph
reduction preserves every feasible deletion set. In particular
the approximation and both search bounds transfer.
\end{corollary}
\begin{proof}

Apply Lemma~\ref{ord:poset}. The ground of the comparability
graph is the set of elements and the equivalence holds for
every deletion. Thus the optimum and the cost of each returned
repair are preserved. Use Corollaries~\ref{C:approx},
\ref{C:thm:main} and~\ref{ori:consequences}.
\end{proof}

\section{Exchanging a separator}\label{C:sec:cut}
Fix the candidate selected in Step~2 of
Section~\ref{C:sec:algorithm}. All marks, coordinates and
terminals in this section come from that choice. We first show that a solution
keeping \(M_F\) must disconnect \(s\) and \(t\) inside \(\core\). The
second part of the argument compares two separators of \(\core\):
one contained in a solution, and the one computed by the algorithm.

\begin{theorem}[Separator exchange]\label{C:thm:cut}
Let \(F\) be a minimal obstruction of order greater than \(T\)
satisfying~\eqref{C:eq:extension} in \(G\), with \(\core,\pad,M_F\)
as in Section~\ref{C:sec:algorithm}. Suppose that \(\pad\in\Perm\).
Let \(S\) be a permutation deletion set with \(S\cap M_F=\varnothing\).
Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item \(S\cap L(I_1)\) contains an \(s\)--\(t\) separator of \(\core\).
\item For every minimum \(s\)--\(t\) separator \(Y\) of \(\core\)
among those contained in \(L(I_1)\), there is a permutation deletion
set \(S^*\) with \(Y\subseteq S^*\) and \(\abs{S^*}\le\abs S\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{C:thm:cut}(i)]
\step{Disconnecting the two ends}
Let \(S\) be a solution that keeps the marks. The part of \(F\)
outside \(I\) survives in \(J-S\), including both short end paths.
Suppose that \(s,t\) remain connected in \(\core-S\). Extending that
connection along the two end paths gives a walk from \(u=v_{\ell-w}\)
to \(v=v_{r+w}\) in \(\pad-S\).
Take a shortest such path \(Q\). It is induced in \(\pad\).
Since \(w>d\), Lemma~\ref{C:lem:local} makes the next spine vertex
the only neighbor of \(u\) in \(\pad\), and the preceding spine
vertex the only neighbor of \(v\). Thus \(Q\) and the original
\(u\)--\(v\) subpath have the same first and last edges. To see the consequence, fix a transitive orientation of the
\emph{original} graph \(\pad\), which contains both paths. Starting
at their common first edge, its arrows alternate along each path.
The direction on the common last edge determines the same parity
for both lengths.

Replace the old subpath by \(Q\) and keep the rest of \(F\). Each
off-spine vertex on \(Q\) has coordinate in \(I\), more than \(d\)
from the retained part of the spine. By Lemma~\ref{C:lem:local} it
creates no chord. In the cycle case the surviving arc closes a long
hole. In the path case all centers see the new internal vertices,
and the top vertex, if present, misses them. The original ends and
their incidences to the centers survive. The result is a path of
the original parity with the adjacencies of the same family in
Table~\ref{C:tab:templates}. In the Gamma cases its end edges force the
contradiction in Lemma~\ref{C:lem:robust}. In the other cases the top
vertex and the two ends still form an AT. Both conclusions contradict
\(J-S\in\Perm\). Therefore \(S\) separates \(s\) and \(t\) in \(\core\).

\step{Locating the separator in the solution}
Choose a minimal \(s\)--\(t\) separator \(Y'\subseteq S\cap V(\core)\).
Every member of \(Y'\) has a neighbor in each of the components of
\(\core-Y'\) containing \(s\) and \(t\). For two nonadjacent members
of \(Y'\), take a shortest path between them through each of those
components. The two paths induce a cycle. Since \(\core\) has no
induced cycle of length at least five, each path has length two.
Thus any two members of \(Y'\) are at distance at most two in \(\core\).

The separator \(Y'\) meets the old \(s\)--\(t\) subpath of \(P\).
Since \(S\) avoids its marked end blocks, such a spine vertex has
coordinate at least \(g\) positions from either end of \(I\).
Each other member of \(Y'\) lies within \(2d\) positions of it.
For a spine vertex $v_i\in Y'$ and any $x\in Y'$ we have
\[
       \min\{\rho(x)-\ell,r-\rho(x)\}
         \ge \min\{i-\ell,r-i\}-2d
         \ge g-2d=712>\delta+d=644 .
\]
Thus $Y'\subseteq S\cap L(I_1)$, as required. In particular
a minimum allowed separator $Y$ exists and $|Y|\le|Y'|$.
\end{proof}

\paragraph{Why the exchange preserves feasibility.}
We now have a separator \(Y'\) contained in the solution and a computed
minimum separator \(Y\) of no greater size. Replacing \(Y'\) by \(Y\)
restores the vertices of \(Y'\setminus Y\), all in \(L(I_1)\). If the
replacement exposes an obstruction, that obstruction must contain a
restored vertex. The next lemma determines how such a vertex can
attach to the rest of the obstruction. We will show that every
newly deleted vertex of $Y$ has exactly the same adjacencies
to that remainder.

\begin{lemma}[Vertices in the interior after separation]\label{C:lem:deep}
In the setting of Theorem~\ref{C:thm:cut}, let
\(Y\subseteq L(I_1)\) be an \(s\)--\(t\) separator in \(\core\),
and let \(B\subseteq V(G)\) avoid the two marked end blocks of \(I\).
Every minimal obstruction \(O\) in \(J-(B\cup Y)\) has at most one
vertex in \(L(I_0)\). If such a vertex exists, it has no neighbor in
\(O\cap L\).
\end{lemma}
\begin{proof}
The coordinates in this proof come from \(F\), but we are examining
a different obstruction \(O\) that survives the deletions. Consider
a component \(C\) of \(J[O\cap L]\) containing a vertex of \(L(I_0)\).
First we show that every such component lies entirely
in $\core$. We can then use primality once for their union.

\smallskip\noindent\emph{A component leaving the interval.}
Suppose \(C\) extends outside \(\core\). To get from \(L(I_0)\) to its first vertex outside \(L(I)\), a path
in \(C\) must change coordinate by more than \(\delta\). Each step up
to that exit changes coordinate by at most \(d\).
This holds for a shortest route from the chosen interior vertex
to the outside as well. Since \(\delta/d>10\), \(C\) has
diameter greater than ten. This rules out obstructions of order at
most seven and also rules out complements of the path and cycle families. In a complemented family, if \(C\)
contains at least five spine vertices, these vertices induce the complement of a
linear forest or cycle, of diameter at most two. Indeed, two
nonadjacent vertices of the complement are consecutive in the
underlying graph and together exclude at most two further choices
of a common complement neighbor. A fifth vertex suffices.
There are at most
three further vertices in $C$. Adding them to that connected
subgraph, when present, increases its diameter by at most
three, since $C$ is connected. With fewer than five spine vertices,
\(C\) itself has at most seven vertices. In a path family in \(J\),
a component containing a center has at most four vertices outside
that center's closed neighborhood, so again has diameter at most
ten. A top vertex with no local center as a neighbor is isolated.

Hence \(C\) consists of vertices on the path or cycle of \(O\) in \(J\).
Choose \(z\in V(C)\cap L(I_0)\). On that path or cycle take the maximal
consecutive subpath \(Q\) through \(z\) in \(L(I)\). Since \(C\)
reaches outside \(I\), coordinate locality gives \(\abs{V(Q)}>5\).
At either end of \(Q\), a next spine vertex cannot be in \(Z\), which
misses \(Q\), or in \(A\), which sees all of \(Q\) and would give a
chord. Nor can an end of \(Q\) be an actual path endpoint of \(O\).
Some center misses that endpoint and sees all but at most two vertices
of \(Q\). A local such center would belong to \(C\). A center outside
\(L\) would have to lie in \(A\), which sees the endpoint as well.

Thus both ends of \(Q\) lead outside \(I\) through local vertices.
Each end has coordinate within \(d\) of the corresponding boundary
and reaches \(s\) or \(t\) via its own spine position and the marked
end block. These boundary paths survive \(B\cup Y\). Exits on opposite
sides would join \(s\) to \(t\) in \(\core-Y\).

\smallskip\noindent\emph{Two exits on the same side.}
Suppose both exits are on the left. Let \(a,b\) be the ends of \(Q\),
as in Figure~\ref{C:fig:return}. Since \(Q\) lies in the component of
\(s\) in \(\core-Y\), it avoids \(N[t]\). From \(z\), go to \(v_{\rho(z)}\) and follow
the original spine to \(t\). This walk avoids \(N[a]\cup N[b]\)
because all its coordinates are at least \(\ell+\delta\), whereas
those of \(a,b\) are at most \(\ell+d\). Since \(Q\) is induced
and \(z\) is at least two edges from either end, its \(a\)--\(z\)
part avoids \(N[b]\) and its \(b\)--\(z\) part avoids \(N[a]\).
Together these walks exhibit the AT \(a,b,t\) in \(\core\).
Here we use that \(\core\) was permutation \emph{before} any
deletions. The path back along the spine is therefore available for
the AT argument even if some of its vertices lie in \(B\cup Y\).
The same proof excludes a return on the right.

\step{All interior contacts form one module}
Let $U$ be the union of the components of $J[O\cap L]$
meeting $L(I_0)$. We have just proved that $U\subseteq V(\core)$.
A local vertex of $O$ outside $U$ misses $U$, by the definition
of these components. Every other vertex of $O$ belongs to
$A\cup Z$ and is uniform on $U$ by Lemma~\ref{C:lem:local},
since $I\subseteq I_{\rm mid}$. Hence $U$ is a module of
$J[O]$. It is proper because $\core$ is permutation and
$J[O]$ is not. By primality $|U|\le1$. A vertex of $O$ in
$L(I_0)$ therefore has no local neighbor in $O$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \definecolor{pathink}{RGB}{43,87,118}
 \draw[gray,densely dotted] (0.3,-.84)--(0.3,1.35);
 \node[above,anchor=south west,font=\footnotesize] at (0.1,1.34) {left end of \(I\)};
 \draw[pathink,thick] (0.9,1.03)--(2.5,1.03)--(4.3,.48)
                    --(2.5,-.16)--(0.9,-.16);
 \node[above,text=pathink] at (3.15,.93) {\(Q\)};
 \draw[thick,dashed] (4.3,.48)--(4.3,-.70)--(8.9,-.70);
 \node[below] at (6.7,-.74) {original spine};
 \foreach \x/\y in {2.5/1.03,2.5/-.16,4.3/.48,4.3/-.70}
   \fill (\x,\y) circle (1.7pt);
 \foreach \x/\y in {.9/1.03,.9/-.16,8.9/-.70}
   \draw[fill=white,thick] (\x,\y) circle (2.5pt);
 \node[left] at (.87,1.03) {\(a\)};
 \node[left] at (.87,-.16) {\(b\)};
 \node[right] at (4.33,.48) {\(z\)};
 \node[below left] at (4.33,-.73) {\(v_{\rho(z)}\)};
 \node[right] at (8.94,-.70) {\(t\)};
\end{tikzpicture}
\caption{A return to the same end of \(I\) would give the AT \(a,b,t\)
in \(\core\). Intermediate vertices are suppressed. The solid path
avoids \(N[t]\). Each end can reach \(t\)
through \(z\) and the dashed path while avoiding the neighborhood of
the other end. Edges unrelated to these three paths are omitted.}
\label{C:fig:return}
\end{figure}

\begin{proof}[Completion of the proof of Theorem~\ref{C:thm:cut}]
Take the inclusion-minimal separator $Y'\subseteq S\cap L(I_1)$
from part~(i) and any minimum allowed separator $Y$. If
$Y\subseteq S$, take $S^*=S$. Otherwise fix any
$p\in Y\setminus S$ and set
\[
        S^*=(S\setminus Y')\cup Y,\qquad
        |S^*|\le |S|-|Y'|+|Y|\le |S| .
\]
It remains to show that $S^*$ repairs the graph. A minimal obstruction $O$
surviving in \(J-S^*\) would have to use a restored vertex
\(z\in Y'\setminus Y\). Lemma~\ref{C:lem:deep}, applied with
\(B=S\setminus Y'\), makes \(z\) the only vertex of \(O\) in \(L(I_0)\).
Every other vertex of $O$ survives in $J-S$. Our chosen
$p$ survives there too, and is absent from $O$ since $p\in Y$.
Every local neighbor of $p$ lies in $L(I_0)$ by
$p\in L(I_1)$ and Lemma~\ref{C:lem:local}. None can lie in
$O\setminus\{z\}$. By the same lemma the vertices $p,z$ see
all of $A$ and none of $Z$. Thus
\[
   N_J(p)\cap(O\setminus\{z\})
       = O\cap A
       = N_J(z)\cap(O\setminus\{z\}).
\]
Consequently
\(J[(O\setminus\{z\})\cup\{p\}]\) is an induced copy of \(J[O]\)
in $J-S$, contradicting the feasibility of $S$. This proves
part~(ii).
\end{proof}

\paragraph{Positive integer costs and undeletable vertices.}
Suppose each vertex has a positive integer deletion cost and some
vertices are undeletable. Use the same obstruction list. Omit
undeletable vertices from the singleton branches and compute a
minimum-cost \(s\)--\(t\) separator using only deletable vertices of
\(L(I_1)\). In the flow network use the deletion costs on the allowed
split arcs and one plus the total vertex cost on all other arcs.
In the exchange proof the original separator \(Y'\) is
eligible, so the replacement costs no more. Each branch consumes at
least one unit of budget. The running time is single-exponential in
the budget and polynomial in the binary input size.

\subsection{Why the same exchange can fail for chordal bipartite deletion}\label{C:sec:theta}
A chordal bipartite graph is a bipartite graph with no induced cycle of
length at least six. Join \(u\) and \(v\) by three internally disjoint
paths \(P_1,P_2,P_3\) of the same even length at least six, and include
no other edges. Any two of the paths form a shortest forbidden induced
cycle. On \(P_1\cup P_2\), choose a subpath through \(u\) with ends
\(s\in V(P_1)\) and \(t\in V(P_2)\), each at least two edges from
\(u\) and distinct from \(v\). This subpath, together with the first
vertex of \(P_3\) after \(u\), induces a tree. Both \(\{u\}\) and
\(\{y\}\), where \(y\) is internal to the \(s\)--\(u\) part of
\(P_1\), are minimum \(s\)--\(t\) separators in this tree. Deleting
\(u\) from the entire graph leaves a tree. Deleting \(y\) leaves the
induced cycle \(P_2\cup P_3\).

The first two edges of each path at \(u\) induce a subdivided claw.
Its three leaves are an AT. This seven-vertex graph is a tree, so
chordal bipartite deletion permits it. For permutation deletion it
already supplies a bounded obstruction, consistent with the
characterization of bipartite permutation graphs as AT-free bipartite
graphs~\cite{HH}. In terms of Lemma~\ref{C:lem:local}, the second vertex
of \(P_3\) after \(u\) misses the cycle and sees the first vertex,
which has a cycle neighbor. That edge is precisely what gives the
exterior access to the subpath.

\section{Why the list contains a suitable obstruction}\label{C:sec:selection}
The algorithm can test any proposed \(F\) by recognition. To prove
that one test succeeds, we need to relate two members of the list.
Starting with a candidate whose test fails, we will identify a pair
\(x,y\) for which the chosen candidate has fewer local vertices.
A candidate with a smallest local set must therefore pass.

There is a preliminary issue. An obstruction minimizing a pair query
is minimum only under a constraint, whereas Lemma~\ref{C:lem:attachments}
needs minimality under two-vertex extensions in all of \(G\).
The two extra exceptions in \(b=2a+2\) are exactly what allow us
to apply the lemma.

\begin{lemma}[Minimality under two-vertex extensions]\label{C:lem:slack}
Every candidate of order greater than \(T\) in the list of
Section~\ref{C:sec:algorithm} satisfies~\eqref{C:eq:extension} in \(G\).
If \(F\) minimizes the query for \(x,y\), then also
\(\abs{F\setminus N_G(x)}\le a\) and \(\abs{F\cap N_G(y)}\le a\).
\end{lemma}
\begin{proof}
An unrestricted minimum satisfies the condition by definition.
For a pair query, first work just in \(G[F\cup\{x,y\}]\). Both probes
are in \(\nb_G(x,y)\), so every subset of this graph is eligible.
Minimum order for the query then gives~\eqref{C:eq:extension} in this
small extension of \(F\).
At least \(\abs F-b-2>a\) vertices of \(F\) are adjacent to \(x\) and
nonadjacent to \(y\). Applying~\eqref{C:eq:dichotomy} to \(x\) and \(y\)
in this induced subgraph gives the two bounds in the statement. Hence
\[
 \abs{F\setminus\nb_G(x,y)}
   \le \abs{F\setminus N_G(x)}+\abs{F\cap N_G(y)}
   \le 2a=b-2.
\]
Now \(F\) together with \emph{any} two vertices of \(G\) still meets the
exception bound. A smaller obstruction in that extension would have
been eligible for the original query, contrary to the choice of \(F\).
\end{proof}

If a test fails, we know that \(\pad\) contains an obstruction.
To select \(x\), we first confine some obstruction to a bounded
number of positions on the old spine. Its vertex set can still be
arbitrarily large.

\begin{lemma}[An obstruction on a short interval]\label{C:lem:window}
Suppose every obstruction in \(G\) has order greater than \(T\).
Let \(F\) be a candidate with spine \(P\) in \(J\) for which
\(\pad\notin\Perm\). There is an interval
\(B\subseteq[\ell-w-d-1,r+w]\) of at most \(4d+1\) spine positions
such that \(J[L(B)]\notin\Perm\).
\end{lemma}
\begin{proof}
Take a minimal obstruction in \(\pad\), and let \(m,M\) be the least
and greatest coordinates of its vertices on \(P\). If \(M-m\le4d\),
take \(B=[m,M]\). Otherwise the obstruction is a hole in \(J\).
Indeed, every other large obstruction has diameter at most four in
\(J\). In a path family each vertex is within distance two of a fixed
center. In its complement, the spine has diameter at most two and
each vertex outside the spine has a spine neighbor. The complement
of a long hole has diameter two. Thus Lemma~\ref{C:lem:local} would give
coordinate span at most \(4d\) in all of these cases.

Let \(u\) be a vertex of the hole of coordinate \(m\). Take the
maximal consecutive subpath \(Q\) through \(u\) whose coordinates
are at most \(m+2d\). It is a proper induced path because \(M>m+4d\).
Each of its ends \(a,b\) has coordinate at least \(m+d+1\), since
the next vertex is beyond \(m+2d\). Both are therefore at least two
edges from \(u\) along \(Q\). Put \(t'=v_{m-d-1}\). The entire path
\(Q\) avoids \(N[t']\). From \(u\) go to \(v_m\) and follow the
spine to \(t'\), avoiding \(N[a]\cup N[b]\) by locality. Concatenating
this walk with the two parts of \(Q\) gives the other two paths of
the AT \(a,b,t'\). All its vertices lie in \(L([m-d-1,m+2d])\).
This interval has \(3d+2\) positions and lies in the stated range.
\end{proof}

\begin{theorem}[Finding a candidate with a permutation extension]\label{C:thm:selection}
If \(G\notin\Perm\) and a minimum obstruction has order greater than
\(T\), the list in Section~\ref{C:sec:algorithm} contains a candidate \(F\)
with \(K_F^+\in\Perm\).
\end{theorem}
\begin{proof}
Choose a candidate \(F\) for which the local vertex set \(L_F=L\)
has minimum cardinality. Suppose that its test fails. We exhibit a
pair for which every minimizer has a strictly smaller local set.

\smallskip\noindent\emph{Choosing the ordered pair.}
Work in \(J\), where \(F\) has spine \(P\). By Lemma~\ref{C:lem:window}
there is a short interval \(B\) such that \(J[L_F(B)]\) contains an
obstruction. Let \(O_B\) be one of minimum order there. Each vertex of
\(O_B\) is a spine vertex of \(B\) or has a spine neighbor in \(B\).
If every \(v_i\) with \(i\in B\) had at most \(a\) neighbors on
\(O_B\), then
\[
      \abs{O_B}\le (a+1)\abs B\le 51\cdot177=9027<T .
\]
Some \(x=v_i\) therefore has more than \(a\) neighbors on \(O_B\).
The minimum obstruction \(O_B\) satisfies~\eqref{C:eq:extension} in
the induced graph \(J[L_F(B)]\), which contains \(x\). By
\eqref{C:eq:dichotomy}, \(x\) misses at most \(a\) vertices of \(O_B\).
Choose \(y=v_{E+1}\). Every coordinate in \(B\) is more than \(d\)
from \(E+1\), so \(y\) misses all of \(O_B\). This makes \(O_B\)
feasible for \(\nb_J(x,y)\). If \(J=\overline G\), the identical set
occurs in the list as \(\nb_G(y,x)\).

\smallskip\noindent\emph{Locating the minimizer.}
The obstruction \(O_B\) proves that the pair has a feasible answer.
The algorithm may have chosen a different minimizer \(F'\). We show
first that \(F'\) itself lies near \(x\), and then that its local
vertices do too. For \(J=\overline G\) the query in \(G\)
reverses the probes. The exception domain is identical, and
permutation membership is invariant under complementation.
Thus the chosen minimizer is also a minimizer for the ordered
pair \((x,y)\) in \(J\). Lemma~\ref{C:lem:slack} in \(J\) now
shows that \(x\) misses at
most \(a\) vertices of \(F'\) and \(y\) sees at most \(a\). Every
vertex of \(Z\) misses \(x\), and every vertex of \(A\) sees \(y\).
It follows that
\[
    U=F'\cap L_F\cap N_J(x)\qquad\text{satisfies}\qquad
    \abs U\ge \abs{F'}-2a .
\]
All vertices in \(U\) are within \(d\) positions of \(x\).
In any component \(C\) of \(J[F'\cap L_F]\) that meets \(U\), a
shortest path to \(U\) has at most \(a\) edges. Every vertex before
its last one misses \(x\). Tracing the path from \(U\) places the
whole component within \((a+1)d\) positions of \(x\). To check that
locality applies at each step, the distance available toward the
nearer end is at least \(R-w-(d+1)-(a+1)d=665>E+d\).

This distance bound puts all of \(C\) in the middle where
Lemma~\ref{C:lem:local} gives uniform adjacency. Hence \(V(C)\) is a
module of \(J[F']\). The other components of
\(J[F'\cap L_F]\) miss it, and every vertex of \(A\cup Z\) is uniform
on it. If all components meeting \(U\) were proper subsets of \(F'\),
each would be a singleton by primality. Any two vertices of \(U\)
would then have the same neighborhood in \(J[F']\) and form a proper
module. Since \(\abs U>1\), one such component equals \(F'\).
Thus \(F'\) lies entirely among the local vertices in this middle
part of \(P\).

To pass from \(F'\) to \(L_{F'}\), take a local vertex outside the
spine of \(F'\). It has both a neighbor and a nonneighbor on that
spine, a property preserved by complementation. That spine lies in the middle of \(F\). Uniformity
there excludes \(A\cup Z\), so each such vertex is in \(L_F\).
An edge in \(J\) to the spine of \(F'\) places it within a further
\(d\) positions. Hence \(v_1\notin L_{F'}\), although \(v_1\in L_F\).
We have proved \(L_{F'}\subsetneq L_F\), contradicting the choice of \(F\).
\end{proof}

\section{Computing a minimum obstruction}\label{C:sec:oracle}
The construction in Section~\ref{C:sec:algorithm} asks for the fewest
vertices inducing an obstruction, with at most \(b\) of those vertices
outside a specified set \(D\). Enumerating every possible long spine
would take too long. Instead, we enumerate a constant number of
vertices at its ends. For an asteroidal witness, the missing part
is a path avoiding a neighborhood. For a Gamma obstruction, we need
a sequence of edges that forces incompatible orientations at the two
ends. Both are shortest-path problems once the end vertices are fixed.

\begin{proposition}[A minimum obstruction with an exception bound]\label{C:prop:oracle}
Given \(G\), a set \(D\subseteq V(G)\), and an integer \(b\ge0\),
one can find a set \(F\) of minimum cardinality subject to
\(G[F]\notin\Perm\) and \(\abs{F\setminus D}\le b\), or correctly
report that no such set exists. The algorithm runs in
\(O((b+1)n^9)\) time in the adjacency-matrix model.
\end{proposition}
\begin{proof}
Feasibility of the cardinality constraint is inherited by subsets,
so any optimum is a minimal obstruction. Enumerate all feasible sets
of at most seven vertices and test them by recognition. For larger
obstructions, Proposition~\ref{C:prop:templates} leaves two kinds of
witnesses to search for in \(J=G\) and in \(J=\overline G\).

\smallskip\noindent\emph{An asteroidal triple with two short paths.}
In the dagger in Figure~\ref{C:fig:dagger}, the top vertex \(z\) can
reach either end of the spine in three edges while avoiding the
closed neighborhood of the other end. Once these two paths have been
chosen, we only need a \(v_1\)--\(v_7\) path avoiding \(N[z]\).
The two short paths already contain \(v_2\) and \(v_6\), so using
those vertices again should add nothing to the size of the witness.

\begin{figure}[H]
\centering
\begin{minipage}[c]{.52\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \definecolor{armblue}{RGB}{36,83,119}
 \foreach \idx in {1,...,7}
    \coordinate (v\idx) at ({1.15*(\idx-1)},0);
 \coordinate (centre) at (3.45,1.23);
 \coordinate (top) at (3.45,2.04);
 \draw[line width=.75pt] (v1)--(v7);
 \foreach \idx in {3,4,5} \draw[gray!80,line width=.7pt] (centre)--(v\idx);
 \draw[armblue,line width=1.2pt] (v1)--(v2)--(centre)--(v6)--(v7)
                                     (centre)--(top);
 \foreach \idx in {2,...,6} \fill (v\idx) circle (1.85pt);
 \fill (centre) circle (2.0pt);
 \foreach \pt in {v1,v7,top} \draw[fill=white,line width=.9pt] (\pt) circle (2.7pt);
 \foreach \idx in {1,...,7} \node[below=2pt] at (v\idx) {\(v_{\idx}\)};
 \node[above right] at (centre) {\(c\)};
 \node[right=3pt] at (top) {\(z\)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.44\linewidth}
\caption{A dagger with seven spine vertices. The highlighted paths
from \(z\) to \(v_1\) and \(v_7\) share the center \(c\). The
horizontal spine gives the third path of the AT.}
\label{C:fig:dagger}
\end{minipage}
\end{figure}

In general, enumerate independent terminals \(t,u,v\), a \(t\)--\(u\)
path of length at most three avoiding \(N[v]\), and a \(t\)--\(v\)
path of length at most three avoiding \(N[u]\). Let \(B\) be their
combined vertex set. Pay for these vertices once and discard the
choice if \(\abs{B\setminus D}>b\). To complete the AT, search
\(J-N[t]\) from \(u\) to \(v\). Entering a vertex of \(B\) costs
zero and each visit outside \(B\) costs one. Keep a second
count for visits outside \(B\cup D\), limited to the remaining
allowance \(b-\abs{B\setminus D}\). Use states $(w,j)$ for the current vertex and the
second count. Each permissible edge $ww'$ of $J-N[t]$
gives the transition
\[
       (w,j)\longrightarrow(w',j+[w'\notin B\cup D])
             \qquad\text{of length }[w'\notin B].
\]
Start at $(u,0)$, disallow counters above the remaining
allowance and use a shortest path to any state at $v$.
All lengths are zero or one. The distinct vertices of the three paths,
their \emph{support}, induce a graph containing the AT.

For a hole of order at least six, take \(u,v\) two positions on
either side of \(t\). The two short paths have length two, and the
other arc connects \(u\) to \(v\) avoiding \(N[t]\). For the three
asteroidal witness families take \(t\) to be the top vertex and
\(u,v\) the base terminals. In a diamond or double dagger the two
short paths have length two. The base path supplies the third
connection in each family.

\smallskip\noindent\emph{An orientation contradiction between two end edges.}
Enumerate one or two centers and distinct ordered end edges
\((s_0,s_1)\) and \((t_1,t_0)\). Require the four endpoints to induce
just those two edges. For \(\Gamma_2\), the single center sees exactly
\(s_1,t_1\) among them. For \(\Gamma_3,\Gamma_4\), the centers see
\(s_0,s_1,t_1\) and \(s_1,t_1,t_0\), respectively. Their mutual
adjacency is given in Table~\ref{C:tab:templates}. Let \(B\) now consist
of these centers and endpoints. Reserve \(\abs{B\setminus D}\) of the
\(b\) exceptions, again discarding an infeasible choice.

Join the prescribed edges by a shortest walk for which every three
consecutive vertices induce a three-vertex path. Require all vertices
appended between \(s_1\) and \(t_1\) to lie outside \(B\). The total
number of vertex occurrences must be even for \(\Gamma_2,\Gamma_3\)
and odd for \(\Gamma_4\). Breadth-first search stores the last ordered
edge, the parity of the number of appended internal vertices, and the
number of such occurrences outside $D$. More explicitly,
for $w\in N_J(v)\setminus(N_J[u]\cup B)$ use
\[
           (u,v,p,j)\longrightarrow(v,w,1-p,j+[w\notin D])
\]
if the counter stays within the remaining allowance. The
initial state is $(s_0,s_1,0,0)$. Finish with \(t_1,t_0\)
when the last two triples and the parity are correct. The four
prescribed endpoints contribute an even number to the total, so the
stored parity is precisely the parity required.

The support of any such walk together with its centers is forbidden.
In a transitive orientation the arrows would alternate along the walk,
even if it repeated a vertex. For instance, in the even-order
\(\Gamma_2\) case orient the first edge \(s_1\to s_0\). The last
edge must then be \(t_0\to t_1\). The nonedges from the center \(c\)
to \(s_0,t_0\) force \(s_1\to c\to t_1\), contradicting the nonedge
\(s_1t_1\). The two-center contradictions in Lemma~\ref{C:lem:robust}
use the same end-edge relation and only the specified incidences.
In the even case \(s_1\to c_2\) and \(c_1\to t_1\) are forced.
The nonedge \(c_1c_2\) forces \(s_1\to c_1\), contradicting
the nonedge \(s_1t_1\). In the odd case \(s_1\to c_2\) and
\(t_1\to c_1\) are forced. Orienting \(c_1\to c_2\) forces
\(c_1\to s_0\), in conflict with \(t_1s_0\) missing. The opposite
orientation forces \(c_2\to t_0\), in conflict with \(s_1t_0\)
missing. This only uses alternation on the walk and the
prescribed four distinct endpoints.

To prove optimality, let \(O\) be any minimum feasible obstruction of
order greater than seven. In the trial corresponding to \(O\), its
actual simple path is a feasible completion. Every new vertex on it is
counted once, so the cost of the computed completion is no greater.
Taking the distinct vertices of a walk can only decrease both its
order and its number of exceptions. The resulting support is forbidden
by the appropriate argument above and has at most \(\abs O\) vertices.
Conversely, every feasible forbidden support has at least \(\abs O\)
vertices. Choosing a smallest one gives the desired optimum.

The two short paths use at most seven vertices in total, giving
\(O(n^7)\) trials with \(O((b+1)n^2)\) transitions per zero-one
shortest-path search. There are \(O(n^6)\) choices of centers and end
edges, with \(O((b+1)n^2)\) states and \(O(n)\) transitions per state
in the breadth-first search. These bounds yield the stated running time.
\end{proof}

\section{Proof of the attachment lemma}\label{C:app:attachments}
We prove Lemma~\ref{C:lem:attachments} by showing what happens when
an external vertex has widely separated neighbors and still misses
the middle of the spine. On a hole of order $q$, a gap of $j$ edges with
$3\le j\le q-3$ gives a shorter long hole. For a path a shortcut can also change the
parity. The next lemma records exactly which endpoint incidences are
needed to recover a Gallai obstruction in those cases.

\begin{lemma}[Orientation of the end edges]\label{C:lem:robust}\label{ex:lem:robust}
Let \(w_1,\ldots,w_j\) induce a path. Each of the following
configurations of distinct additional vertices precludes a transitive
orientation.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item \(j\ge6\) is even, and \(h\) misses \(w_1,w_j\) and sees
\(w_2,w_{j-1}\).
\item \(j\ge6\) is even. Nonadjacent vertices \(a,b\) miss \(w_j,w_1\),
respectively, and \(aw_2,aw_{j-1},bw_2\) are edges.
\item \(j\ge5\) is odd. Adjacent vertices \(a,b\) miss \(w_j,w_1\),
respectively, and \(aw_1,aw_{j-1},bw_2,bw_j\) are edges.
\end{enumerate}
\end{lemma}
\begin{proof}
Reverse the orientation if necessary so that the path edges point
toward its odd-indexed vertices. In (i) the end nonedges force
\(w_2\to h\to w_{j-1}\), although \(w_2w_{j-1}\) is absent. In (ii)
they force \(w_2\to b\) and \(a\to w_{j-1}\). Since \(a,w_2,b\)
induce a path, \(w_2\to a\), giving the same contradiction.
In (iii) the ends force \(w_2\to b\) and \(w_{j-1}\to a\).
If \(a\to b\), the missing edge \(bw_1\) forces \(a\to w_1\), in
conflict with \(w_{j-1}\to a\). If \(b\to a\), the missing edge
\(aw_j\) forces \(b\to w_j\), in conflict with \(w_2\to b\).
\end{proof}

\subsection{Seven path vertices and a vertex outside a hole}
\begin{lemma}[A missing middle contact]\label{C:seven}\label{ex:lem:seven}
Consider the induced path $1,\ldots,7$. If an additional vertex
$x$ sees $3,5$ and misses $4$, a permutation representation
requires $x$ to miss both $1,2$ or both $6,7$.
\end{lemma}
\begin{proof}
Take the path orders
\[
       2,1,4,3,6,5,7\qquad\text{and}\qquad 1,3,2,5,4,7,6 .
\]
The positions of \(3,4,5\) are \((4,2),(3,5),(6,4)\). A segment
crossing \(3,5\) and missing \(4\) has top coordinate below \(3\)
and bottom coordinate between \(4\) and \(5\), or top coordinate
between \(3\) and \(4\) and bottom coordinate above \(5\). In the
first case it misses \(6,7\). In the second it misses \(1,2\).

These two orders suffice for the test. For any path of order at least
four, its consecutive edges force one another's orientations. In its
complement, each edge \(\{i,j\}\) with \(i<j-1\) is linked to
\(\{1,j\}\) by decreasing \(i\) one step at a time. Two successive
edges in this sequence form an induced three-vertex path in the
complement. The edges \(\{1,j\}\) are likewise linked by increasing
\(j\). Hence the path and its complement each have at most two
transitive orientations. A top order orients all pairs of vertices
and determines the bottom order. Exchanging the two lines and
reversing both orders realizes the four choices.
\end{proof}

\begin{lemma}[Neighbors on a long hole]\label{C:hole}\label{ex:lem:hole-attachment}
Suppose a hole $C$ of order $q\ge9$ and one additional vertex
$x$ induce no non-permutation graph of order less than $q$.
Then $x$ is complete to $C$ or all its neighbors on $C$ lie
in three consecutive cyclic positions.
\end{lemma}
\begin{proof}
The cases of zero and one neighbor are immediate. A gap of
$j$ edges between cyclically consecutive neighbors with
$3\le j\le q-3$ yields an induced cycle of length $j+2$,
strictly between four and $q$. Indeed its endpoints are
nonadjacent and the interior misses $x$. We cannot apply
this reasoning at $j=q-1$, when the endpoints are adjacent.
With exactly two neighbors,
their cyclic distance is therefore at most two. With three or more,
a gap of at least \(q-2\) leaves at most two edges for the remaining
gaps and forces three consecutive neighbors. Otherwise every gap has
length at most two. If some position is missed, center a seven-vertex
subpath there. Both neighbors of its center are seen, and there is
a neighbor in each end pair. Lemma~\ref{C:seven} gives
a forbidden subgraph of order at most eight. Thus in this
last case $x$ is adjacent to all of $C$.
\end{proof}

\subsection{One center and no top vertex}
\begin{lemma}[The one-center family]\label{C:gamma2}\label{ex:lem:gamma-two-attachment}
Under the hypotheses of Lemma~\ref{C:lem:attachments},
suppose $J[F]$ has type $\Gamma_2$. If the spine neighbors
of an outside vertex have span at least three, that vertex is
complete to $P[5,q-4]$.
\end{lemma}
\begin{proof}
Let \(c\) be the center of \(F=\Gamma_2\), whose spine \(P\) has even
order \(q\). The assertion of Lemma~\ref{C:lem:attachments} already holds
for \(c\). For any additional vertex \(x\) with a spine neighbor,
let \(\ell,r\) be the extreme indices of its neighbors. A gap of at
least three edges between consecutive neighbors produces a long hole
smaller than \(F\), except when \(x\) sees precisely \(v_1,v_q\).
In this exceptional case \(P+x\) is a hole of order \(\abs F=q+1\).
The vertex \(c\) has a proper neighborhood on this hole extending
beyond three consecutive positions. Lemma~\ref{C:hole} then
gives a smaller obstruction in \(F+x\). Hence there are no two
consecutive nonneighbors of \(x\) between \(\ell\) and \(r\).

Write \(\Delta=r-\ell\) and suppose \(\Delta\ge3\). First assume
\(1<\ell\) and \(r<q\). For odd \(\Delta\), the path
\(P[\ell-1,r+1]\) with \(x\) satisfies Lemma~\ref{C:lem:robust}(i)
on fewer than \(q+1\) vertices unless \(\ell=2,r=q-1\). For even
\(\Delta\), replace \(P[\ell,r]\) by \(v_\ell,x,v_r\). The resulting
induced path has even order at least six and the same end edges as
\(P\). With \(c\) it again satisfies part (i), this time on fewer
than \(q+1\) vertices.

It remains to treat \(\ell=1\), up to reversing \(P\). We claim
\(r\ge q-2\). If \(r\le q-3\), there are four cases.
\begin{itemize}[leftmargin=1.5em]
\item If \(xc\) is an edge and \(r\) is odd, then \(r\ge5\).
Use \(v_1,x,v_r,\ldots,v_q\) with \(c\) in Lemma~\ref{C:lem:robust}(i).
\item If \(xc\) is an edge and \(r\) is even, then \(4\le r\le q-4\).
The path \(P[1,r+1]\) with \(x,c\) satisfies Lemma~\ref{C:lem:robust}(iii).
\item If \(xc\) is absent and \(r\) is even, use \(x,v_r,\ldots,v_q\)
with \(c\) in Lemma~\ref{C:lem:robust}(i).
\item If \(xc\) is absent and \(r\) is odd, then \(r\ge5\).
When \(xv_2\) is absent, the paths \(x,v_1,v_2\), \(x,v_r,v_{r+1}\)
and \(v_2,c,v_{r+1}\) witness the AT \(x,v_2,v_{r+1}\).
When \(xv_2\) is present, orient \(P[1,r+1]\) toward odd positions.
The nonedges \(cv_1,cx,xv_{r+1}\) force \(v_2\to c\), \(v_2\to x\)
and \(x\to v_r\). This contradicts the nonedge \(v_2v_r\).
\end{itemize}
Each construction has fewer than \(\abs F\) vertices. Combining the
endpoint and internal cases, a span of at least three forces
\(\ell\le3\) and \(r\ge q-2\). If \(x\) misses \(v_i\) for
\(5\le i\le q-4\), the seven-vertex subpath centered at \(v_i\)
has both neighbors of its center seen. Each end pair lies between
\(\ell,r\) or contains the corresponding extreme neighbor, so each
contains a neighbor of $x$. Lemma~\ref{C:seven} gives a
contradiction. Thus $x$ is complete to $P[5,q-4]$.
\end{proof}

\subsection{The remaining five families}
Now there are at least two vertices of \(F\) outside \(P\). For a
vertex \(x\) outside \(F\), the induced graph \(P+x\) must be
permutation because it has smaller order than \(F\). In the standard
two orders of the path, obtained by disjoint adjacent swaps, a prefix
of length \(s\) is either \(\{1,\ldots,s\}\) or
\(\{1,\ldots,s-1,s+1\}\). The neighborhood of \(x\) on \(P\) is
the symmetric difference of the two prefixes preceding \(x\) on the
two lines. Prefixes differing in length by at least two are nested,
and prefixes of closer lengths can differ only near their ends.
Consequently a neighborhood of span greater than \(20\) has the form
\begin{equation}\label{C:eq:word}
       0^\alpha\,1\,0^\epsilon\,1^\gamma\,0^\eta\,1\,0^\omega,
       \qquad \epsilon,\eta\in\{0,1\},\qquad \gamma\ge18 ,
\end{equation}
where a \(1\) denotes a neighbor. Only the positions immediately inside
the extreme neighbors can be missing, and the span is
\(1+\epsilon+\gamma+\eta\). If \(x\) misses a vertex of \(P[21,q-20]\),
then \(\alpha\ge19\) or \(\omega\ge19\). Reverse the path, exchanging
the two center labels if necessary, to assume \(\alpha\ge19\).

\begin{proposition}[A smaller obstruction from a long neighborhood]
\label{C:five}\label{ex:prop:five-family}
Let $F$ be a path family in Table~\ref{C:tab:templates}
other than $\Gamma_2$, with the indicated parity. If $x$
has neighborhood~\eqref{C:eq:word} on its spine, of span
greater than 20 with $\alpha\ge19$, then $F+x$ has a
non-permutation induced subgraph of order less than $|F|$.
The incidences of $x$ to the vertices outside the spine
are arbitrary.
\end{proposition}
\begin{proof}
Set \(\ell=\alpha+1\), \(r=q-\omega\), and \(\Delta=r-\ell>20\).
Then \(\ell\ge20\), and the induced path
\[
       Q=(v_1,\ldots,v_\ell,x,v_r,\ldots,v_q)
\]
has \(q-\Delta+2\) vertices. We construct a smaller non-permutation
induced subgraph in each case.

\step{The three asteroidal witnesses}
Let \(z\) be the top vertex and \(f=\abs F-q\). Suppose first that
\(xz\) is absent. Then \(Q\) gives a \(v_1\)--\(v_q\) path avoiding
\(N[z]\). In the dagger the other two AT paths are \(z,c_1,v_2,v_1\)
and \(z,c_1,v_{q-1},v_q\), where \(c_1\) is the center. With two
centers use \(z,\Lft,v_1\) and \(z,\Rgt,v_q\), with \(\Lft\) the
center seeing \(v_1\). Only \(v_{q-1}\) might have to be added to
\(Q\) in addition to the vertices outside \(P\). Thus this AT uses
at most \(\abs{V(Q)}+f+1<\abs F\) vertices.

Suppose now \(xz\) is present. If \(r<q\), the triple
\(z,v_{\ell-1},v_{r+1}\) has avoiding paths
\(z,x,v_\ell,v_{\ell-1}\), \(z,x,v_r,v_{r+1}\) and
\(P[\ell-1,r+1]\), on \(\Delta+5<\abs F\) vertices.
For \(r=q\), put \(s=\ell-1+2\epsilon\). By~\eqref{C:eq:word},
\(x\) misses \(v_s\) and sees every vertex of \(P[s+1,q-2]\).
If \(\eta=1\), use the AT \(z,v_s,v_{q-1}\) with paths
\(z,x,v_{s+1},v_s\), \(z,x,v_{q-2},v_{q-1}\) and \(P[s,q-1]\).
If \(\eta=0\), use \(z,v_s,v_q\) with paths \(z,\Lft,v_s\),
\(z,x,v_q\) and \(P[s,q]\). Here \(\Lft\) denotes the sole center
in the dagger or the left center otherwise, so it misses \(v_q\).
Both supports have order at most \(q-\ell+5<\abs F\).

\step{The two Gallai families with $r<q$}
Write \(\Lft,\Rgt\) for the centers seeing \(v_1,v_q\), respectively.
For odd \(\Delta\), the path \(P[\ell-1,r+1]\) with \(x\) satisfies
Lemma~\ref{C:lem:robust}(i) on \(\Delta+4<q+2\) vertices. For even
\(\Delta\), \(Q\) has the same parity and end edges as \(P\).
Apply part (ii) or (iii) of the lemma to \(Q,\Lft,\Rgt\).

\step{The two Gallai families with $r=q$}
For \(i=1,2\), put \(e_i=1\) if \(xc_i\) is an edge and \(e_i=0\)
otherwise. Define three induced paths by
\[
 U=(v_1,\ldots,v_\ell,x),\qquad U^+=(v_1,\ldots,v_\ell,x,v_q),
 \qquad P_s=P[s,q],\qquad s=\ell-1+2\epsilon .
\]
Write \(\Gamma_i(W;a,b)\) for the indicated graph on the spine \(W\)
with left and right centers \(a,b\). For \(\Gamma_2\) specify just
the single center.

Two short witnesses are used below. In \(\Gamma_3\) with
\((e_1,e_2)=(1,0)\), the sequence \((x,\Lft,v_2,\Rgt,v_q)\)
induces \(C_5\). In \(\Gamma_4\) with \((e_1,e_2)=(0,0)\), let
\begin{equation}\label{ex:eq:walk-one}
                W_1=(v_1,\Lft,\Rgt,v_q,x,v_\ell,\Lft,v_1).
\end{equation}
The six consecutive
triples on this walk induce three-vertex paths. Their outer pairs
are the nonedges
\[
 v_1\Rgt,\quad \Lft v_q,\quad \Rgt x,\quad v_qv_\ell,\quad
 x\Lft,\quad v_\ell v_1 .
\]
After six alternations the orientations on the first and last edges
would agree relative to traversal. They are the same edge traversed
in opposite directions. Thus the vertices of \(W_1\) induce a
non-permutation graph.

\noindent\begin{minipage}{\linewidth}
For \(\eta=0\), the witness in each case is given below.
\begin{center}\small
\begin{tabular}{@{}llcc@{}}
\toprule
Family & \((e_1,e_2)\) & \(\ell\) even & \(\ell\) odd\\
\midrule
\(\Gamma_3\)&\((0,0)\)&\(\Gamma_3(P_s;\Lft,x)\)&\(\Gamma_2(U;\Rgt)\)\\
\(\Gamma_3\)&\((0,1)\)&\(\Gamma_3(P_s;\Lft,x)\)&\(\Gamma_3(U;\Lft,\Rgt)\)\\
\(\Gamma_3\)&\((1,0)\)&\(C_5\)&\(C_5\)\\
\(\Gamma_3\)&\((1,1)\)&\(\Gamma_3(U^+;\Lft,\Rgt)\)&\(\Gamma_4(P_s;\Lft,x)\)\\
\(\Gamma_4\)&\((0,0)\)&\(W_1\)&\(W_1\)\\
\(\Gamma_4\)&\((0,1)\)&\(\Gamma_4(U;\Lft,\Rgt)\)&\(\Gamma_3(P_s;\Lft,x)\)\\
\(\Gamma_4\)&\((1,0)\)&\(\Gamma_4(P_s;\Lft,x)\)&\(\Gamma_2(U;\Rgt)\)\\
\(\Gamma_4\)&\((1,1)\)&\(\Gamma_4(P_s;\Lft,x)\)&\(\Gamma_4(U^+;\Lft,\Rgt)\)\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}\par\smallskip
On \(U\), \(\Rgt\) misses precisely its two ends when \(e_2=0\).
For \((0,1)\), \(\Lft,\Rgt\) are left and right centers on \(U\).
For \((1,1)\) they have those roles on \(U^+\). On \(P_s\), the left
and right centers are \(\Lft,x\), with mutual adjacency \(e_1\).
The orders of \(U,U^+,P_s\) have the parities of \(\ell+1,\ell,q-\ell\),
respectively. These facts check the adjacencies and parities in the table.

Finally take \(\eta=1\). If \(q-\ell\) is odd, \(P[s,q-1]\) has even
order and \(x\) sees exactly its internal vertices, giving \(\Gamma_2\).
Otherwise \(q\equiv\ell\pmod 2\). For \(e_1=0\) use the walk
\begin{equation}\label{ex:eq:walk-two}
              (v_2,\Lft,v_{q-1},v_q,x,v_{q-2},\Lft,v_2).
\end{equation}
The outer pairs of
its consecutive triples are again nonedges,
\[
 v_2v_{q-1},\quad \Lft v_q,\quad v_{q-1}x,\quad v_qv_{q-2},
 \quad x\Lft,\quad v_{q-2}v_2 .
\]
The same alternating-edge contradiction applies. For \((1,1)\) the two
centers on \(U^+\) give the original Gamma family, since \(U^+\)
has \(\ell+2\) vertices and \(\ell+2\equiv q\pmod 2\). For \((1,0)\) in \(\Gamma_3\) use the
five-cycle above. In \(\Gamma_4\), \(\ell\) is odd, so \(U,\Rgt\)
give \(\Gamma_2\).

The path witnesses have at most \(\ell+4\) or \(q-\ell+4\) vertices.
Both bounds are below \(q+2\) because \(\ell\ge20\) and \(q-\ell>20\).
The fixed witnesses have order five or six.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{C:lem:attachments}]
Apply Lemma~\ref{C:hole} to a cycle spine. For $\Gamma_2$
the stronger conclusion of Lemma~\ref{C:gamma2} suffices.
In each remaining family, a vertex outside $F$ with neighborhood
span greater than 20 missing a middle vertex has the word
in~\eqref{C:eq:word}, with $\alpha\ge19$ after a possible
reversal. Proposition~\ref{C:five} contradicts the extension
hypothesis already in $F+x$. The centers and top vertices
themselves have the claimed neighborhoods by definition.
\end{proof}

\clearpage

\endgroup
\clearpage
\unit{pvdkernel}{A polynomial kernel for Permutation Vertex Deletion}
\begingroup
\newcommand{\mob}{\operatorname{mob}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\tr}{\operatorname{tr}}
\section{The result and the proof strategy}

In a permutation diagram each vertex has one endpoint on each of two lines.
Two vertices are adjacent exactly when their relative order differs between
the lines. In \pvd{} we seek at most \(k\) vertices whose removal leaves such
a graph. Reversing one line represents the complement. Replacing the two
endpoints of a vertex by small blocks containing a second diagram proves
closure under substitution of permutation graphs.

\begin{theorem}[A kernel at the original budget]\label{pvdkernel:thm:kernel}
There is a deterministic polynomial-time algorithm mapping \((G,k)\) to an
equivalent ordinary \pvd{} instance with \((k+1)^{O(1)}\) vertices. The
direct final reduction has output budget at most \(k\).
\end{theorem}

The only parameter is the original deletion budget. We obtain
the first modulator by the polynomial-time approximation of
Corollary~\ref{C:approx}, which is itself a consequence of
the separator exchange. We then compute every diagram used
below. The exponents and fixed constants in the kernel
construction are large.

We prove two different statements about restricting the
deletion set. In the first we find a small set $A_0$ such that
some minimum, if affordable, lies inside $A_0$. In the second
we keep the answer for \emph{every} subset of $A_0$. This
is the same change of quantifier as in Section~\ref{ori:main}.
There we could evaluate a fixed deletion vector by two
orientation tests. Here we must encode all the answers in
one graph, with no increase in budget.
\begin{enumerate}
\item Enlarge the approximate solution to a set $M$ such
that adding at most sixteen compatible members of $M$ back
to $G-M$ preserves permutation membership
(Lemma~\ref{pvdkernel:lem:redundant}).
\item Turn a global diagram problem into extension tests on
small parts of the exterior, with the same prescribed
comparisons in all tests (Lemma~\ref{pvdkernel:lem:local}).
\item Work on the modular decomposition of $G-M$. Inside a
prime quotient use Proposition~\ref{pvdkernel:prop:piece}.
At the other pieces we will need either linear dependence
among adjacency rows or the fixed-color optimization
of Lemma~\ref{price:main}. These give $A_0$.
\item Apply Theorem~\ref{protected:main} to compress the graph
outside $A_0$. Finally replace protected vertices by twins
to return to ordinary unweighted deletion.
\end{enumerate}
In the intermediate problems the weight of a vertex is its
positive integral deletion cost. For a set $X$, $\wt(X)$
is the sum of its vertex weights.

\paragraph{Basic diagram facts.}
Call the first order of a diagram the top order, and the second
the bottom order. We use \emph{point} for a vertex specified by
its two ranks. A module is a set seen completely or missed
entirely by each outside vertex. A strong module overlaps no
other module. These modules form the canonical modular decomposition
tree of Section~\ref{quot:problem}. In a permutation graph every strong
module is an interval on each line of every diagram. The children of an
internal node induce a prime, complete or independent quotient. A prime
quotient has a unique labeled diagram up to exchanging the two lines and
reversing both. These operations permit an independent flip of the top
comparisons of its edges and of its nonedges~\cite{pvdkernel:CP}. A subset
consecutive in both orders is called a \emph{common interval}. A \emph{trace}
on a set of terminals is its intersection with those terminals.

\paragraph{Why the strong modules are intervals.}
An outside point of a module $M$ is uniform on $M$.
If its top endpoint is strictly between endpoints of $M$,
its bottom endpoint is also strictly between them, by uniformity.
The converse is symmetric. Suppose some outside point lies inside
both spans. All such interior points have the same adjacency to
$M$. Indeed, the first and last members of $M$ on top are on
different sides of each interior point. Their bottom ordering
would have to agree for a point missing $M$ and disagree for
a point seeing all of $M$. Reverse the bottom line, complementing
the graph, if necessary, so that the interior points miss $M$.

Read the first gap on top between successive members of $M$
containing exterior points. The prefix of $M$ up to this gap,
together with every point in the gap, is a common interval. On
both lines its $M$-vertices must precede every gap point and the
remaining $M$-vertices must follow them. Points in any later
interior gap follow the first gap on both lines, and the other
points are outside both spans. A common interval is a module.
This module overlaps $M$ without containing it or being contained
in it, contradicting strength. Complementation does not change
the modules, which proves the assertion in either polarity.

Fix a source diagram of a permutation graph $H$. Suppose the
vertices of a set $T$ of \emph{terminals} have been given a
target diagram representing $H[T]$. Let $I(a,b)$ be the smallest
common interval of the source containing $a,b$. It exists by
intersection. For a pair in $T$ let
\[
       f(a,b)=[a<_{\rm source} b]\oplus[a<_{\rm target} b],
\]
using the two top orders. The bottom comparison flips by
the same bit, because the adjacency is unchanged.

\begin{lemma}[Terminal redrawing]\label{pvdkernel:lem:redraw}
The target diagram extends to a diagram of $H$ exactly when
for every two terminal pairs $ab,cd$ of the same adjacency
status,
\[
         I(a,b)=I(c,d)\quad\Longrightarrow\quad f(a,b)=f(c,d).
\]
Equivalently, if the flips disagree, some common interval
contains both ends of one pair and omits an end of the other.
\end{lemma}
\begin{proof}
Take the least common ancestor of the ends of a pair in the
modular decomposition. The children are common intervals.
A common interval crossing two children includes the entirety
of each child it meets, by strength. At a prime node the
smallest interval for the pair is therefore the whole node.
At a complete or independent node it is the run of children
between the two endpoint children, inclusive. At distinct
ancestors the two intervals cannot coincide. For nested
ancestors, the upper pair meets different children whereas
the lower interval lies inside just one.

Thus equal smallest intervals mean that the two pairs cross
children of the same prime node or the same two children
of a complete or independent node. In either case, pairs
of equal adjacency status have to flip together, by prime
uniqueness or the ordering of the two child blocks.

Conversely, at each prime the test supplies at most one
required flip on edges and one on nonedges. Choose either
value for an unspecified flip and use the corresponding one
of the four symmetries. At a complete or independent node
each occupied pair of children receives a consistent order.
It is transitive by the target top order, taking one terminal
per occupied child. Insert unoccupied children arbitrarily
and order the bottom blocks according to the quotient.
Assemble recursively. Every prescribed pair of comparisons
is realized at the least common ancestor of its endpoints.
\end{proof}

\section{Locally recognizable instances}

Let $c$ be the approximation factor in Corollary~\ref{C:approx}.
On input $(G,k)$ this procedure supplies a modulator of size at
most $ck$ or certifies $\tau_{\rm P}(G)>k$. We need more than
one such set. In the next construction each call must avoid
a prescribed set $Q$ of at most $r$ vertices. An unsuccessful
call certifies that every repair of size at most $k$ meets
$Q$. We record that requirement explicitly.

\begin{lemma}[Redundant modulator]\label{pvdkernel:lem:redundant}
For fixed \(r\), polynomial time suffices to reject or find \(M\) and a
family \(\mathcal W\) of necessary subsets of \(M\) of size at most \(r\).
Every solution of size at most \(k\) hits \(\mathcal W\). Writing \(F=G-M\),
the raw graph \(F+T=G[V(F)\cup T]\) is permutation for every \(T\subseteq M\)
of size at most \(r\) containing no member of \(\mathcal W\). For \(k\ge1\),
\(\lvert M\rvert\le\sum_{j=1}^{r+1}(ck)^j\).
\end{lemma}
\begin{proof}

Adapt the redundant-solution construction for Interval Vertex
Deletion~\cite{cbkernel:ivd}. Assume $k\ge1$ after recognition
at budget zero. Start with $M=\varnothing$, $\mathcal W=\varnothing$
and a search node labeled $Q=\varnothing$. At a node $Q$, replace
each name of $Q$ by $ck+1$ independent twins having the original
outside adjacencies. Apply Corollary~\ref{C:approx}.
\begin{enumerate}
\item On rejection add $Q$ to $\mathcal W$, rejecting the
instance if $Q=\varnothing$. A repair avoiding $Q$ would have
lifted by substitution, so every affordable repair hits $Q$.
\item Otherwise take the returned deletions outside the twin
sets as $Y_Q$. At least one twin of each protected vertex
survives. Keeping one such twin gives $G-Y_Q$ permutation,
$Y_Q\cap Q=\varnothing$ and $|Y_Q|\le ck$. Add $Y_Q$ to
$M$. If $|Q|<r$, create a child labeled $Q\cup\{y\}$ for
every $y\in Y_Q$.
\end{enumerate}
The labels are subsets of $M$ because child labels use only
vertices already added. At depth $j$ there are at most $(ck)^j$
nodes, each contributing at most $ck$ vertices.

Take an obstruction $O$ containing no member of $\mathcal W$.
Starting at the root, as long as $Q\subseteq O$ the call cannot
reject. The repair $Y_Q$ meets $O$ in a vertex outside $Q$.
Following such a child through depth $r$ and taking one last
hit gives $|M\cap O|\ge r+1$. If $F+T$ in the lemma failed,
an obstruction there would violate this inequality. This
proves the required local property.
\end{proof}

Set $r=16$. In the next two lemmas we work with an exterior
$J$ which may be much larger than $M$. If $B$ is an ordinary
permutation piece and $T\subseteq J$, write $B+T$ for the
induced graph on the two sets, with the exterior edges and
the incidences between them fixed by the input. The word
\emph{original} or \emph{raw} refers here to that graph
before purchases in $B$. Different raw graphs may have
different diagrams. We first identify a few comparisons that
must restrict consistently across those diagrams.

\begin{lemma}[An edge recording a path orientation]\label{pvdkernel:lem:pin}
Let \(s,t\) be specified nonadjacent points in a permutation graph in given
orders. In polynomial time one can name at most \(2(k+1)\) neighbors of the
endpoint that precedes the other on both lines.
After any at most \(k\) deletions, each surviving induced \(s\)-\(t\)
path of at least three edges has all its edge flips determined by
the direction of a surviving named incident edge. The edge witnessing
this may depend on both the path and the deletions.
\end{lemma}
\begin{proof}

Let $s$ be earlier on both lines and denote the top and bottom
orders by $<_1,<_2$. For $(i,j)=(1,2),(2,1)$ put
\[
          A_{ij}=\{u:u<_i s,\ s<_j u<_j t\}.
\]
An element of $A_{ij}$ crosses $s$ and misses $t$. Order
$A_{ij}$ decreasingly on line $j$ and name its first $k+1$
vertices, or all if fewer. The first neighbor $v$ on an induced
path as stated sees $s$ and misses $t$, so belongs to one of
these lists before truncation. The first surviving element $u$
in that list is named, and
$s<_j v\le_j u<_j t$.

The least strong module \(W\) containing \(s,t\) in the survivor contains the
whole path, since a path of order at least four is prime and an intersection
with a module is a module of the path. Each child of \(W\) meets the path in
at most one vertex. Hence the quotient of \(W\) is prime. The point \(u\)
lies in \(W\) by its inward rank, and outside the child of \(s\) since \(v\)
already lies beyond that child's interval. Thus \(su\) and every path edge
cross children of the same prime. Their flips are uniform in any redraw of
this host, also when that redraw is restricted from a larger graph. The same
construction works in the complement by reversing the bottom line.
\end{proof}

\paragraph{The local tests.}
Now fix a retained exterior $J$ and a deletion set $D$ in $B$
of cost at most $k$. Suppose that
\[
     H_T=B+T\in\Perm \quad
                  \text{for all }T\subseteq J,\quad |T|\le16 .
\]
Choose a source diagram of each $H_T$. For $|T|\le4$ apply
Lemma~\ref{pvdkernel:lem:pin} to each pair in $T$ in the
polarity in which it is a nonedge. Reversing one order
gives the source diagram in the other polarity. Let $P$
contain all the named ordinary vertices from these calls and
any additional terminals of $B$. The exterior vertices are
always available for comparisons.

For a diagram $\mathcal D$ let $\mathcal D|_U$ denote the
two orders restricted to $U$. A \emph{local certificate}
consists of the following data. Write $P'=P\setminus D$
and $Z=B\setminus(P\cup D)$.
\begin{enumerate}[leftmargin=*,label=\textup{(\roman*)}]
 \item A common diagram $\mathcal D$ on $J\cup P'$.
 \item For each $z\in Z$, one diagram $\mathcal D_z$ extending
 $\mathcal D$ by $z$.
 \item For every $T\subseteq J$ of size at most 16, an
 extension of $\mathcal D|_{T\cup P'}$ to $H_T-D$ and, for
 each $z\in Z$, an extension of
 $\mathcal D_z|_{T\cup P'\cup\{z\}}$ to $H_T-D$.
\end{enumerate}
The extensions in (iii) may differ. For a given $z$, the
same position relative to $J\cup P'$ must work for every
$T$. There is no prescribed order between two members of $Z$.

\begin{lemma}[Agreement on small exterior sets]\label{pvdkernel:lem:local}
Such a certificate exists exactly when \(J+(B-D)\) is permutation.
\end{lemma}
\begin{proof}
A global diagram restricts to a certificate. For the converse take a minimal
induced obstruction in either polarity as required by the obstruction
classification~\cite{JK} and Proposition~\ref{C:prop:templates}. An
obstruction using at most sixteen exterior names lies in one local host. This
includes every bounded exceptional obstruction. For the remaining cases there
are a long hole or a path spine with at most three frame vertices. The three
asteroidal families and the three Gallai families are considered below.

\step{A long hole}
With more than sixteen exterior names on the hole choose three independent
exterior rim vertices. In the shared diagram one lies between the other two.
The opposite arc connects the outer two avoiding the closed neighborhood of
the middle one. Split the arc at exterior vertices. Every resulting path, its
two ends and the middle point fit a local host. A connected path missing a
segment must lie wholly on one side of it on both lines. The shared
comparison at every stop forces the sides to agree throughout, a
contradiction.

\step{An asteroidal witness}
In a dagger, double dagger or diamond, the shallow vertex \(z\) and the two
base ends \(a,b\) are independent. The short arms from \(z\) to each end
avoid the closed neighborhood of the other end, and the base avoids \(N[z]\).
Use the separate diagram for \(z\) if needed. Put the frame, both arms, and
the end portions of the base through its first and last exterior points in
one host; at most nine exterior names suffice. Neither \(a\) nor \(b\) can be
the middle of the triple there, by the short arms. Hence the two end portions
put the first and last exterior base vertices on opposite sides of \(z\).
Each subpath between consecutive exterior base vertices fits in one host with
\(z\) and avoids its closed neighborhood. The same diagram on the exterior
and \(z\) fixes both comparisons at every such step, a contradiction.

\step{An orientation contradiction}
For a Gallai spine select the first exterior spine vertex and then repeatedly
the first exterior vertex at distance at least three further along the spine.
Each window between selections has at most four exterior names, including its
ends. The left tail has no earlier exterior name and the right tail has at
most two more. If there are fewer than two windows the obstruction fits a
single host. Otherwise fix one window and let $T$ be the
exterior names in it. Its ends are nonadjacent and the
path has length at least three. The edge supplied by
Lemma~\ref{pvdkernel:lem:pin} has both endpoints in
$T\cup P'$, so the prescribed diagram fixes its direction.
The lemma now fixes every edge direction of the window.
Any diagram in a larger test restricts to a diagram of
$H_T-D$ with these same prescribed comparisons. Thus the
directions also agree between overlapping tests. Two
consecutive windows fit a local host, so their directions alternate at the
common vertex. The two tails, the first and last windows, and the frame fit
another host using at most \(4+4+2+2=12\) exterior names, since the Gallai
frame has at most two vertices. It inherits precisely the forbidden end-edge
relation of the full spine. In \(\Gamma_2,\Gamma_3,\Gamma_4\) the end-edge
orientations and the frame incidences already contradict transitivity as in
Lemma~\ref{C:lem:robust}. For example in \(\Gamma_2\) the even-order
spine forces a directed two-edge path from its second to its penultimate
vertex through the center, although these vertices are nonadjacent. All
arguments also apply after complementing.
\end{proof}

\section{Preserving the data for an additional vertex}

A common interval in a diagram certifies that two pairs
may be flipped separately. To carry the certificate through
a change of the deleted set we need to retain its membership
on the terminals and on one additional point. We describe
the information that suffices.

Fix a diagram on $V$, $|V|=n$, terminal set $P$ and positive
integral weights. Write $r_i(v)$ for the rank of $v$ on line
$i=1,2$, and number the gaps before, between and after points
from 0 to $n$. A rectangle $R=(l_1,u_1,l_2,u_2)$ consists
of two intervals of gaps. Put
\[
    b_i(R,v)=[l_i<r_i(v)\le u_i],\qquad i=1,2 .
\]
For a deleted set $S$ the rectangle is \emph{common} when
the two bits agree for every $v\in V\setminus S$. Its trace
is $\{v\in P\setminus S:b_1(R,v)=1\}$. Its membership may
change on vertices that have been deleted. For a labeled
family $\mathcal R$ of common rectangles, the vector of a
surviving vertex is $(b_1(R,v):R\in\mathcal R)$.

On each line split the gaps at every original terminal rank,
so that the gaps immediately before and after a terminal lie
in different \emph{bands}. For a band $g=[a,b]$, the points
\emph{mobile} with respect to this band on line $i$ are
\[
                    \mob_i(g)=\{v:a<r_i(v)\le b\}.
\]
Only at these points can moving a cut within $g$ change
its comparison. Every nonterminal belongs to one such
original band on each line. Keep these original bands even
when some terminals are deleted.

\begin{lemma}[Two rectangles per trace]\label{pvdkernel:lem:pool}
In deterministic polynomial time one can find \(A^*\supseteq P\) with
\(\lvert A^*\rvert=(|P|+k+2)^{O(1)}\).

For every set $S$ of weight at most $k$ and every labeled
family of common rectangles on $V\setminus S$ with nonempty
terminal traces and at most two rectangles per trace, there
are $S^*\subseteq A^*$ and a new family on $V\setminus S^*$
with the following properties.
\begin{enumerate}
\item $\wt(S^*)\le\wt(S)$ and $S^*\cap P=S\cap P$.
\item Each rectangle label has the same terminal trace.
\item For every surviving nonterminal in the new diagram some
old surviving nonterminal in the same pair of original bands
has the same membership vector.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct $A^*$ before $S$ or the rectangle family is
given. The proof uses $S$ only to choose a particular entry
of each precomputed table. We suppress the line index of
$\mob_i$ when the line is understood.

\step{Bands and public names}
A rectangle with nonempty trace has distinct left and right
boundary bands on either line. Its four boundary bands
therefore leave at most one uncertain comparison per line
at any point.

Enumerate all quadruples of these original bands. With fixed boundary bands,
for a point mobile on neither axis, its membership on each line is fixed.
Keep all fixed disagreements if there are at most \(k\), and skip a quadruple
having more. A point mobile on just one axis gives a lower or upper bound on
a single gap if it is kept. For example, if its membership
is fixed at one on the bottom and only the left cut on top
is mobile, then $l_1\le r_1(v)-1$ is necessary. A fixed
bottom bit of zero gives $l_1\ge r_1(v)$ instead. For each of the at most eight lists of such
bounds keep the \(k+1\) strongest names, or all if fewer. Put these names and
\(P\) in a public set \(A\). Split each original band at every possible kept
lower bound and at one more than every possible kept upper bound on its list
of strong bounds. This gives polynomially many refined bands.
A lower bound is stronger when it is larger, and an upper
bound when it is smaller. With at most $k$ deletions the
strongest surviving bound in each list, if any, is among
the $k+1$ selected entries. Every new boundary is next to
the public point providing that bound.
Thus two nonpublic points in the same refined rank class cannot
straddle such a boundary. On any feasible placement the refined band of a
coordinate lies entirely inside the allowable range from all surviving
one-sided bounds, since their tightest one is listed whenever one survives.

Repeat the fixed-disagreement and strongest-bound marking for each refined
quadruple within its original quadruple. Further subdivision is unnecessary.
For either axis add to \(A\) the following sets whenever they have size at
most \(k\): \(\mob(G)\) for a refined band \(G\); those points in \(\mob(G)\)
whose other rank is not mobile in a specified original opposite band \(h\);
and the population of every refined cell of size at most \(k\). Here the
mobile ranks of each refined band and each individual rank between bands are
separate rank classes, and a refined cell is a pair of rank classes. All
choices have constant arity.

\step{Normalizing several cuts in one cell}
Fix now a reference purchase $S$ and a witnessing family
of rectangles. Group all labels having one trace into a
\emph{site}, with one or two occurrences. Fix the refined
band of each of the four gaps of every occurrence.
A band is live when some mobile point survives. If it is
not live, all its mobile points have been placed in $A$ and
bought, and we may take the lowest gap of that band.

A rectangle uses the cell $\mob_1(G)\cap\mob_2(H)$ on both
lines when one of its top boundaries is in $G$ and one bottom
boundary is in $H$. Call the cell shared if both bands are live
and rectangles of at least two distinct sites use it on both
lines. For each such user $R$ let $d_i(R)$ be one when
the interval extends to the right of its cut in this band
and zero when it extends to the left. The common-interval
requirement on a surviving point in this cell says
\[
 [r_1(v)\le g_1(R)]\oplus [r_2(v)\le g_2(R)]
                            =d_1(R)\oplus d_2(R),
\]
where $g_i(R)$ is the relevant gap. Indeed, for a rightward
interval its membership bit is the complement of the prefix
bit. For a leftward interval the bits agree.

The right side is common to all these users. On each line two
users extending in the same direction contain the same nearest
surviving terminal on that side, since the original band has
no terminal in its interior and their traces are nonempty.
Users extending in opposite directions have disjoint traces.
Thus the directions agree on top if and only if they agree
on the bottom. Also two different traces sharing an original
bottom boundary band must have different other bottom boundary
bands, since together the two bands determine the surviving
bottom terminals.

Let \(g,h\) be the original bands of the shared cell \(G,H\). Every surviving
point mobile in \(G\) must be mobile on the bottom in \(h\). Otherwise, for
at least one of two distinct users its bottom rank is mobile in neither
original bottom boundary band. It imposes a one-sided constraint on the top
cut but is mobile inside a refined band wholly satisfying that constraint.
This is impossible. The symmetric conclusion holds at \(H\). The exceptions
to either statement are all publicly bought. In particular a coordinate of
one rectangle cannot be in two of its shared cells, since its two opposite
boundaries use distinct original bands.

Reverse the working bottom direction in this cell if necessary. Each user's
cut then has identical prefixes of the surviving cell points on both working
lines. These prefixes form a chain. Take one cut pair for the smallest prefix
and one for the largest. If they are equal, one pair suffices. Otherwise a
surviving point separates the two pairs, so the pairs are physically ordered
on both working lines. Pick an old surviving point \(w\) between them. Give
the larger pair to each user whose old prefix contained \(w\), and give the
smaller pair to all other users. Each surviving point before both or after
both retains its vector. For each user $R$ whose old common prefix was $I_R$,
the new prefix is
\[
    I'_R=\begin{cases}
         I_{\max} & w\in I_R,\\
         I_{\min} & w\notin I_R.
         \end{cases}
\]
All surviving points between the two prefixes now have $w$'s
old vector. A rectangle that is not a two-mobile user has a fixed bit
throughout the cell on at least one axis. Thus this assertion holds for the
whole membership vector. When only one pair was needed the vectors are
unchanged.

Outside this shared cell, a surviving point mobile on one affected axis has
its other rank in the corresponding original band, by localization. If it is
outside the opposite refined range, it has a fixed comparison there, and the
common sign gives the same bound for all users. Its bit is preserved. Any
other two-mobile cell incident with this rectangle coordinate uses the wrong
original opposite band and has all its points publicly bought. The
normalizations therefore work simultaneously. A survivor's vector can change
only at the shared cell on both of its mobile axes. Rectangles need only be
common individually.

\step{Private purchase tables}
Project the normalized cuts to their gaps among all public names on the
respective line, including the bought names in these projections. The pair
consisting of a refined band and a public gap gives an allowable range of raw
gaps. New choices within this range have identical comparisons to every
public point. A nonpublic point cannot violate a one-sided bound for the
refined quadruple. Otherwise the same comparison would
violate $k+1$ stronger public bounds at the projected
reference position. Fixed disagreements were marked.

Precompute the following tables. Each entry $e$ enumerates
placements $\theta$ of its cuts within the specified ranges.
Its penalty set $F_e(\theta)$ consists of all nonpublic points
that fail its tests. Write $Y_e$ for one minimizing set.
Return the public points and all affordable minimizers,
\[
       \wt(Y_e)=\min_\theta\wt(F_e(\theta)),\qquad
       A^*=A\cup\bigcup_{e:\,\wt(Y_e)\le k}Y_e .
\]
Omit entries with no permissible placement.

\begin{enumerate}[leftmargin=*,label=\arabic*.]
\item For a shared cell enumerate its two band IDs, working sign, projections
of one or two gap pairs, and an allowance bit for each of at most three
slots. Minimize the weight of nonpublic points whose top and working-bottom
slots disagree or whose slot is forbidden. Enumerate the ordered physical cut
pairs within the specified ranges. The comparator allows exactly the slots
with old survivors after normalization.
\item For a site enumerate one or two refined quadruples, their public
projections, and the private two-mobile cells to be priced, at most eight. In
each such cell at most two bits vary, one per occurrence. Every other
rectangle bit is fixed on at least one line. Enumerate the at most four
allowance bits for those local patterns in the cell. Minimize the weight of
the union of nonpublic failures over at most eight physical gap coordinates.
A failure is a disagreement of the two membership tests for a participating
rectangle or a disallowed pattern. Use for the reference solution the patterns
observed on old survivors in that cell.
\end{enumerate}

A private cost uses no coordinate of its rectangle already assigned to a
shared table. The other possible paired cell at that coordinate consists
entirely of publicly bought points. This holds even if another occurrence at
the same site also uses that cell. A bit of a different occurrence that is
immobile on one axis is already accounted for by the cell's pattern
allowance. Cells meeting an empty mobile band have all their points publicly
bought. In every remaining cell with no two-mobile user the vector is fixed;
if it has no old survivor the entire cell was small and publicly bought. This
also covers singleton ranks between bands.

\step{Combining the minima}
Let $\mathcal E$ be the entries corresponding to the normalized
reference cuts and the stated allowances. Buy
\[
                     S^*=(S\cap A)\cup\bigcup_{e\in\mathcal E}Y_e .
\] To see the disjointness of the charges, assign a nonpublic
point to its unique pair of refined rank classes. A shared cell
is priced once for all of its users. A remaining two-mobile cell
with a private point can be used by at most one trace site,
and both occurrences at that site are evaluated together. A point
that is immobile on one axis contributes no independent second
charge, by the one-sided bound and the recorded allowance.
Consequently the charged cells of different entries are disjoint.
At the old normalized coordinates every surviving private point
passes both the equality and the allowance tests. Every failure
charged there belongs to the old purchase outside \(A\).
For the normalized placements $\theta_e^0$ this gives
\[
       \sum_{e\in\mathcal E}\wt(Y_e)
         \le\sum_{e\in\mathcal E}\wt(F_e(\theta_e^0))
         \le\wt(S\setminus A).
\]
Every selected entry is therefore affordable. Since $P\subseteq A$,
the terminal deletions also agree. The projections give the normalized vectors at all public survivors. The
allowances give observed vectors at every new survivor. Each entry uses a
constant number of indices in polynomial dictionaries, each minimizer has at
most \(k\) points, and brute force over at most eight physical coordinates
takes polynomial input time.
\end{proof}

\section{A dense piece with a catalogue of attachments}

\begin{proposition}[A fixed diagram with a list of possible neighborhoods]\label{pvdkernel:prop:piece}
Let \(B\) have specified permutation orders and positive integer weights.
Give a list of \(m\) possible neighborhoods on \(B\). A polynomial-time
algorithm finds \(A_B\subseteq B\), of size \((m+k+2)^{O(1)}\), with the
following universal property. Consider any retained exterior \(J\) using the
listed neighborhoods for which every tuple of at most sixteen exterior
vertices together with the whole raw \(B\) admits a diagram in the specified
\(B\) orders. If \(J+(B-S)\) is permutation at cost at most \(k\), the
interior purchases can be replaced at no greater cost by purchases from
\(A_B\), keeping \(J\) fixed.
\end{proposition}
\begin{proof}

\step{A public set of terminals}
The \emph{type} of an exterior vertex is its neighborhood in
$B$. An ordered $j$-tuple has a pattern consisting of its $j$
types and the induced graph on the $j$ positions. Repeated
types are allowed. A \emph{chart} for this pattern inserts
the $j$ vertices into the two fixed orders of $B$, realizing
all incidences. Call a vertex of $B$ ordinary and an inserted
endpoint virtual.

For every $j\le16$ enumerate the patterns. If a chart exists
choose one, by trying the $2j$ gap positions and the orders
of the endpoints inserted at a common gap. There are at most
$\sum_{j=1}^{16}m^j 2^{\binom j2}$ nonempty patterns.
For the patterns with $j\le4$ collect the ordinary points of
Lemma~\ref{pvdkernel:lem:pin} for every applicable pair and
polarity. In every chosen chart, for each virtual endpoint,
also collect the closest $k+1$ ordinary points on either
side of it on its line, or all points on a shorter side.
Their union $P$ has size $O((k+1)(m+1)^{16})$.

\step{Why the guards suffice}
For any deletion of weight at most $k$, an open gap between
successive surviving members of $P$ containing a virtual endpoint
contains no surviving ordinary point. Include the two outer
gaps in this statement. Indeed any ordinary point outside $P$
on either side of the endpoint has at least $k+1$ closer
members of $P$ on that side. At least one survives. In
particular two ordinary nonterminals in the same pair of
original bands have the same comparisons to all virtual
endpoints of all charts, as well as to $P$.

\step{Two intervals for each trace}
Fix a repair $S$ inside $B$ and a global diagram of $J+(B-S)$.
The reference orders for the next construction are the fixed
source orders restricted to $B-S$. For each attainable
nonempty trace $E$ on $P-S$ let $\mathcal I_E$ consist of all
common intervals of those orders with trace $E$. Select
\[
            I_E^-=\bigcap_{I\in\mathcal I_E}I,\qquad
            I_E^+=\bigcup_{I\in\mathcal I_E}I .
\]
Every member contains every point of $E$, so the intersection
and the union are both common intervals of trace $E$.
There are at most $|P|(|P|+1)/2$ nonempty traces because
each is consecutive in the surviving top order of the terminals.
Use Lemma~\ref{pvdkernel:lem:pool} with these two rectangles
per trace. Its precomputed set $A^*$ is our $A_B$.

Keep the old diagram on \(J\cup(P-S)\). Each unmarked ordinary survivor
\(z'\) after the replacement matches an old survivor \(z\) in its source cell
and in all its matched rectangle memberships. Use \(z\)'s position relative
to the entire shared diagram for \(z'\)'s individual test. To check its
adjacencies to the
\emph{entire} exterior, fix any $x\in J$. Use the chosen
one-vertex diagram for its type. Both endpoints of $x$ have
guarded gaps, so $z$ and $z'$ occupy identical sides of each of
them in the original cell. Their crossing bits with $x$ agree.
Doing this separately for every $x$ proves that the old position
of $z$ gives all required exterior incidences. The comparisons
to $P-S$ agree by the definition of the source cell.

\step{Transferring each redrawing test}
Consider a local host and a pair-of-pairs test in
Lemma~\ref{pvdkernel:lem:redraw}. The relevant source comparisons agree for
\(z'\) and \(z\), in this chart as in every other. For a required separation
the old local diagram supplies a common interval containing the first pair
and omitting an endpoint of the second, or conversely. Project this interval
onto the ordinary ground and let \(E\) be its trace on surviving \(P\). If
\(E\ne\varnothing\), use the largest witness of \(E\) when inclusion of the
private vertex is needed, and the smallest when exclusion is needed. A single
separation never needs both. Membership matching supplies the same inclusion
or exclusion for \(z'\). If neither is needed either rectangle suffices.

The new common rectangle fixes the same ordinary set on both
lines. It remains to recover the old virtual members simultaneously.
On each line adjust the two cuts inside the exposed terminal gaps
so as to include the same suffix at the first gap and the same
prefix at the last gap as in the old witness. These instructions
agree on the virtual subset since they came from one common
interval. The adjustments leave ordinary membership unchanged,
as follows. Any boundary band of the surviving terminals that contains a
virtual endpoint is empty of ordinary survivors, so the boundary may slide
there without changing ordinary membership. Away from the two bounding bands
the trace already fixes the comparisons. If \(E\) is empty and the interval
contains a virtual point, it lies in one such empty gap on each line; copy
its cut positions among the virtual points there. An interval with no real
terminal and no virtual point cannot contain a tested pair, since \(z\) was
the only further real name. The argument without the private point transfers
the shared-boundary test itself. If \(P-S\) is empty and a virtual endpoint
exists, the guards imply that no ordinary point survives. An empty exterior
requires no purchases.

All the tests of Lemma~\ref{pvdkernel:lem:local} thus pass with precisely the
same ordinary deletion and the same retained exterior. Multiple new points
may use one old point for their separate tests.
Lemma~\ref{pvdkernel:lem:local} gives joint membership for the whole graph.
Only the catalogue, the weighted piece and the budget enter
the construction of $A_B$. The choice of $J$, its global
diagram and the repair $S$ belong entirely to the proof.
\end{proof}

\section{Putting arbitrary permutation remainders together}

Take $M,F,\mathcal W$ from Lemma~\ref{pvdkernel:lem:redundant}.
Let $D_0=\{v:\{v\}\in\mathcal W\}$. Charge $|D_0|$, rejecting if
$|D_0|>k$. Delete $D_0$ from the graph and from $M$ and drop
the sets of $\mathcal W$ it meets. The remaining budget is
$k'=k-|D_0|$. All upper bounds below can still use the
original $k$. If $F$ has at most one vertex the entire
remaining graph has polynomial order, so return it directly.
Every remaining $x\in M$ admits a diagram with all of $F$.
The same holds for each pair $x,y$ retained by any feasible
repair. In this section the trees and modules are always
those of the original, undeleted \(F\).

\paragraph{The marked modular tree.}
Say that $x$ is \emph{mixed} on a set when it has both a
neighbor and a nonneighbor there. For each remaining $x\in M$, mark each inclusion-minimal strong module
mixed by \(x\). Each contains an endpoint of \(x\) in the span on one line in
a diagram of \(F+x\). Hence there are at most two disjoint minimal ones. For
each such $D$ choose $w\in D$. Define
\[
   Z_{x,D}=\{v\in V(F)\setminus D:[xv\in E]\ne[wv\in E]\}.
\]
Mark also the smallest strong module containing $D\cup Z_{x,D}$,
possibly $D$ itself. This is the \emph{distinguishing ancestor}
used below. Mark the root
and close under least common ancestors. Before closure this gives at most
$4|M|+1$ marks.
Each new node of the closure branches toward at least two initial
marks in the reduced tree on all marks. A rooted tree has fewer
branching nodes than leaves, so at most $8|M|+1$ marks suffice.

At a marked node \(Q\), each immediate child \(P_0\) containing a mark leads
to a unique highest such mark \(C\), possibly \(C=P_0\). Keep each nonempty
difference \(P_0-C\) as one piece. Every other immediate child of \(Q\) is a
module in the graph after the singleton prepayments, uniform to all remaining
members of \(M\), since it contains no minimal mixed node. Contract each of
these ordinary children to an actual representative at weight equal to its
order. A repair can restore every partially retained child
by substitution. A fully deleted child costs its order. All these contractions are disjoint. The
differences, the groups of ordinary representatives at marked nodes, and any
individually marked leaves partition the remainder.
A singleton child below a marked node is not thereby a marked
leaf. In fact for a remainder with at least two vertices the
initial mixed nodes are nonsingletons, as are their ancestors
and the root, so there is no separate marked-leaf charge. There are \(O(|M|+1)\) parts, even when the tree has long paths of unmarked nodes.

\paragraph{Differences.}
Consider $D'=P_0\setminus C$. Fix $u\in C$, put
$e(v)=[uv\in E]$ for $v\in D'$, and call
$([xv\in E]:v\in D')$ the column of $x$.
An ordinary exterior point outside $P_0$ has a constant
column because $P_0$ is a module of $F$. One in $C$ has
column $e$ because $C$ is also a module.
Now take $x\in M$. If $x$ is uniform on
\(C\) it is uniform on \(P_0\), since all its minimal mixed nodes in \(P_0\)
would be inside \(C\). Otherwise choose such a minimal node inside \(C\). Its
marked distinguishing ancestor is in \(C\) or strictly above \(P_0\). In the
former case \(x\)'s column is \(e\). In the latter, some outside-\(P_0\)
vertex distinguishes \(x\) from the chosen member of that minimal node. Both
endpoints of \(x\) cannot then be inside the two spans of \(P_0\). One
endpoint is inside \(C\), by mixture, and the other is outside \(P_0\) on its
own line. On \(D'\) the column of \(x\) therefore reads a side bit, possibly
complemented, of the point \(v\) relative to \(C\). Indeed let $d_i(v)$ indicate that $v$ follows the block
$C$ on line $i$. Crossing a point of $C$ is exactly a
disagreement of the two bits. Hence
\[
          e(v)=d_1(v)\oplus d_2(v),\qquad
          [xv\in E]\in\{d_j(v),1-d_j(v)\}
\]
where the index $j$ and the choice of complement are fixed
for the whole column of $x$ in the latter case.

If every retained \(x\) is constant on each \(e\) class, color \(D'\) by
\(e\). Otherwise choose a retained pivot \(x\) varying on one such class. For
every other retained \(y\), in a diagram of the entire raw \(F+x+y\), \(x\)
must read a side bit. The color \((e(v),1_{xv\in E})\) determines both side
bits in that diagram and hence the entire \(y\) column. Different \(y\)'s may
need different diagrams, but the two bits defining the color are input bits
independent of \(y\). This establishes a four-color interface on the whole
raw piece for the true retained exterior.

The algorithms need no surviving exterior as input.
Try the coloring by $e$ alone and, for each possible pivot
$x\in M$, the coloring
\[
                         v\longmapsto (e(v),[xv\in E]).
\]
For each of these $|M|+1$ possibilities apply
Lemma~\ref{price:main} below. With a fixed
number of colors on a permutation piece, one can compute in polynomial time a
constant list of actual purchase sets, one of which attains the optimum for
each exterior that sees unions of colors. For the four colors
here, Lemma~\ref{price:witness} bounds the order of a
distinguishing exterior by $110$. This bound is independent
of $k$ and of the order of the actual exterior. Include the
names of each set of
weight at most \(k\). This costs \(O((|M|+1)k)\) candidate names per
difference.

\paragraph{Linear nodes.}
The ordinary positions at a parallel node form an independent group \(I\)
seen uniformly by every other ordinary vertex. At a series node use the
complement. Complementing the bits replaces
\(z\) by \(1+z\) over \(\mathbb F_2\), which preserves the span
of the constant, linear and pair-product coordinates, since
\((1+z)(1+z')=1+z+z'+zz'\) and the substitution is an involution.
For $v\in I$ and $x\in M$ write $a_x(v)=[xv\in E]$.
Over $\mathbb F_2$ use the rows
\[
    r(v)=\bigl(1,\ (a_x(v))_{x\in M},\
        (a_x(v)a_y(v))_{\{x,y\}\subseteq M}\bigr).
\]
Apply Lemma~\ref{filt:copies} with $a=k+1$.
If a row was omitted, some chosen basis survives intact
and spans it even after restriction to the surviving columns. Along an independent set in a
permutation diagram every exterior neighborhood is an interval. On three
retained columns the basis therefore realizes at most six
patterns. Add zero rows at both ends of the line. Each of
the three bits changes at most twice and the final pattern
is the initial one. Adding the omitted row still misses a triple pattern. 
Apply Lemma~\ref{filt:profiles} to this augmented family
with $b=2$. Its degree-two rows are precisely the restrictions
of the rows $r(v)$ to the surviving exterior columns and
their products. The indicator of the omitted pattern could not vanish on the whole basis by
linear dependence. The omitted row thus matches a surviving basis row and may
be restored as its false twin. This places the purchases in
\(O((k+1)(|M|+1)^2)\) candidates per group.

\paragraph{Prime nodes.}
For the ordinary positions \(Y\) of a marked prime node \(Q\), use two orders
inherited from the \emph{full} prime child quotient, represented by one
original point per child. The ordinary exterior outside \(Q\) contributes
only the two uniform neighborhoods on \(Y\). Each continuing child
contributes one type. Each member of \(M\) contributes at most one more.
There are \(m=O(|M|+1)\) types altogether.

Take any tuple of at most sixteen vertices of an exterior currently kept by a
repair. Let \(T\) be the original \(M\) members of this tuple. The full
\(F+T\) admits a diagram by redundancy. Restrict it to the tuple and the
complete raw child frame, including a point of every continuing child,
whether kept or bought in the comparator. This is legitimate in the raw
graph. Align the frame to the chosen orders by prime uniqueness. Restricting
further to \(Y\) and the tuple gives an aligned diagram, hence realizes the
pattern in Proposition~\ref{pvdkernel:prop:piece}. A tuple vertex coinciding
with a frame point is the same vertex throughout. Thus the proposition
supplies the purchase pool here. Neither \(Y\) nor the repaired quotient
needs to be prime.

\section{Size of the candidate set and return to the original problem}

Take the union of the pools and the explicit marks and leaves. Starting from
any affordable optimum, process the disjoint pieces in sequence. Each step
preserves the retained exterior and never increases the price. The \(M\)
statuses stay fixed, so the raw pair and tuple guarantees continue to hold.
Expand an eligible representative of cost at most \(k\) to its original
child. A heavier child cannot be bought. Thus the set $A_0$ of
original candidates has the following guarantee for the graph
$G'=G-D_0$ after the prepayment,
\[
 \tau_{\rm P}(G')\le k'
    \quad\Longrightarrow\quad
    \exists X\subseteq A_0,\quad |X|=\tau_{\rm P}(G'),\
                                G'-X\in\Perm .
\]
This is where we use that the local replacements preserve
the exterior of every treated piece.

For an explicit conservative count put \(t=k+2\). Then \(|M|=O(t^{17})\), and
per prime piece the number \(s=|P|+k+2\) is \(O(t^{273})\). There are
\(O(s^5)\) refined bands, \(O(s^{20})\) refined quadruples and \(O(s^{21})\)
public points. A two-rectangle table needs at most eight band and projection
pairs, each with \(O(s^{26})\) choices. Its remaining flags have absolute
constant arity. The eight choices therefore give $O(s^{208})$ entries,
each storing at most $k$ names. Summing over the pieces
and expanding the weights gives, for example,
\[
             |A_0|=O(t^{17}\cdot (t^{273})^{209}\cdot t)
                        =O(t^{57075}).
\]
In particular the coarser bound $O(t^{60000})$ holds.
This deliberately loose estimate concerns the candidate set
only. It makes no claim about a practical kernel size.

\paragraph{Conversion to an ordinary graph.}
Use Theorem~\ref{protected:main} below on the original graph
after prepayment, with $A_0$ as the optional names. If this
test rejects, the coverage of $A_0$ shows that no solution
within the budget exists. Otherwise we have a graph of order
polynomial in $|A_0|+1$ with the same answer for \emph{each}
permitted choice. For the residual budget $k'\le k$ replace
each protected vertex by $k'+1$ independent twins, with all
cross edges prescribed by the original adjacencies. A permitted
repair lifts by substitution. Conversely at least one twin of
each protected vertex survives. Keeping one such twin from each
group shows that the deletions of optional vertices alone yield
a permitted repair. The resulting graph is an ordinary unweighted
instance with parameter $k'$. This proves
Theorem~\ref{pvdkernel:thm:kernel}, subject to the two statements
proved next.

\section{Pricing a piece with a fixed number of colors}
\label{price:part}

For the differences in the modular tree we used a list of
deletion sets which is computed before the surviving exterior
is known. We now prove the required assertion. The exterior
may contain an unbounded number of vertices, and the vertices
of the interior can have unbounded degree.

\begin{lemma}[Prices for a colored piece]\label{price:main}
Let $B$ be a permutation graph with nonnegative integral vertex
weights and an $r$-coloring, which need not be proper. An exterior
vertex can be adjacent to any union of color classes of $B$.
For fixed $r$ there is a polynomial-time algorithm returning a
constant number of actual subsets of $V(B)$ such that, for every
fixed exterior $E$ admitting a repair inside $B$, one returned
subset is a cheapest such repair. Edges inside $E$ are arbitrary.
The constant depends only on $r$.
\end{lemma}

We prove an optimization lemma and then reduce the possible
exteriors to a finite family of tests. The latter step requires
only one direction of implication. A cheaper surviving piece may
satisfy more tests than the piece it replaces.

\subsection{One set of retained points in several diagrams}

Fix one diagram of $B$. Each vertex is a point whose coordinates
are its ranks on the two lines. For each $j$ let $P_j$ be a set
of additional vertices with all its incidences in $B+P_j$
specified. We call them probes. The sets of probes belong to
separate graphs.

\begin{lemma}[Common optimization]\label{price:dp}
Put $s=\sum_j\lvert P_j\rvert$. In time
$f(s)(\lvert B\rvert+1)^{O(s+1)}$ up to a polynomial in the input
bit length, we can find a maximum-weight set $U\subseteq V(B)$
such that $B[U]+P_j$ is permutation for every $j$, or certify
that no such set exists. The diagrams on $U$ may differ between
the tests.
\end{lemma}
\begin{proof}
Drop tests without probes. Enumerate the two orders of the probes
of each remaining test and reject orders giving an incorrect
probe edge. In test $j$ let $A_j(a)$ denote the first $a$
probes in the top order and $B_j(b)$ the first $b$ in the
bottom order. At the pair of absolute gaps $(a,b)$ an
ordinary point $v$ must satisfy
\[
                    N(v)\cap P_j=A_j(a)\mathbin{\triangle}B_j(b).
\]
A probe belongs to this symmetric difference precisely when
its relative position with respect to $v$ differs between
the lines. This will let us check all
probe incidences without fixing an order on the selected points
in advance.

\paragraph{States.}
Use rectangles $R$ in the supplied diagram, with sides at ranks
of points, and allow the full rectangle as root. On each line of
each test specify a consecutive substring of the probe order,
possibly empty at a specified gap. A solution for this state
selects a common set of points in $R$. On each test line these
points, interleaved with the designated substring, form one block.
Earlier and later probe endpoints remain on the indicated sides
of that block. In particular the \emph{absolute} probe gaps,
including those outside the state, determine the incidences.
Let $\mathcal I$ be the tuple of prescribed substrings,
including their absolute start and end indices. Store
\[
   F(R,\mathcal I)=\max\{\wt(U):U\subseteq R
              \text{ has a block realization in every test}\}.
\]
An impossible state has value $-\infty$. The empty selection
has value zero whenever the prescribed probe orders themselves
are consistent. Use full strings at the root. Process rectangles
in increasing order of the sum of the two coordinate spans.

In both transitions below guess at most $2s$ special child
rectangles. They are proper subrectangles of $R$ with pairwise
disjoint projections on each line of the source diagram. An
ordinary point used by the transition must lie outside
\emph{both} coordinate strips of every selected rectangle.
For fixed children $(R_i,\mathcal I_i)$ both transitions
give a candidate value of the form
\[
      \sum_i F(R_i,\mathcal I_i)
                          +\text{weight of selected ordinary points}.
\]
Take the best candidate across both transitions, placements
of special children and probe orders. Children contributing no points
can be omitted, leaving their endpoints as ordinary probe events.

\paragraph{Keeping the relative order of the source blocks.}
Independently for each test choose a symmetry of the source diagram,
namely reversal of both orders, exchange of the lines, both, or
neither. In each resulting order use one placeholder per child
rectangle and list the remaining eligible individual points.
Merge the current probe substring into this list. Probe endpoints
can also be assigned to the interior of a placeholder, where they
must be consecutive and form its child substring. Enumerate the
merges on both lines. Keep every individual point whose two gaps
give precisely its required probe neighbors in every test.
Add the child values.

This constructs a diagram for each test. The source strips ensure
that all points of a child compare in the same way to each outside
point and to every other child. Replacing a placeholder by its
chosen diagram therefore respects those incidences. The symmetry
preserves all remaining comparisons of ordinary points.

\paragraph{Permuting the blocks of a disjoint union or join.}
Choose whether distinct blocks are to be anticomplete or completely
joined. In the latter case read the bottom order backwards when
ordering the blocks, both in the source and in every test. Convert
each gap back to the actual order for the probe test. The special
rectangles must form a chain in the source top and working bottom
orders. In an individual test they may occur in any common
permutation on its two working lines.

For each test enumerate such a permutation and a sequence of
events. An event consumes the next top probe endpoint, the next
working bottom probe endpoint, or the next special placeholder.
At a placeholder consume a consecutive, possibly empty, substring
of each remaining probe order for recursion. Exhaust the two
substrings. At any gap of this event sequence the two absolute
probe ranks are determined. Several ordinary blocks may be put
in a gap provided they have the same working order there.

It remains to choose the ordinary blocks. In each gap of the
\emph{source} chain of special rectangles, consider all rectangles
between the two bounding strips on both working lines. For each
such rectangle maximize over one event gap per test. Its weight
for those gaps is the sum of the weights of all points in it
with exactly the required probe signatures in every test. These
points may retain their own restricted source diagram inside the
chosen gap. Select a maximum-weight chain of ordinary rectangles
with strictly disjoint, consistently ordered projections on the
two source lines. This is a longest-path calculation, separately between consecutive
special rectangles and at the two ends. In one such gap write
$U\prec V$ if rectangle $U$ ends strictly before $V$ starts
on both working source lines. Let $g(V)$ be the best attainable
weight in $V$ over the tuples of event gaps. Compute
\[
       L(V)=g(V)+\max\bigl(\{0\}\cup\{L(U):U\prec V\}\bigr).
\]
The best chain contributes $\max(\{0\}\cup\{L(V):V\})$
to the ordinary-point term. The empty chain is allowed.

To realize a transition, place the selected ordinary blocks in
their respective gaps and break ties in the same working order
on both lines. Each cross-block pair now has exactly the required
adjacency. The earlier probe tests and the child diagrams take
care of all edges within blocks or incident with probes.

\paragraph{Coverage.}
Take optimal diagrams of a state. Zero or one retained point is
covered by the first transition without children. Otherwise use
the maximal proper strong modules of the graph on the selected
points. By the common-interval property they form blocks in
the restricted source diagram and in all the tests after the
probes are removed. Their source bounding rectangles have disjoint
projections. No selected point outside such a child is in either
of its strips. Mark a child as special if a probe endpoint lies
strictly inside its span in some test. At most $2s$ children are
special, and each is proper since there are at least two children.

If the quotient is prime, its diagram is determined up to the
four symmetries~\cite[Section~2]{pvdkernel:CP}. Each ordinary
child occupies just one probe gap on each line of each test.
We can restore the corresponding source order inside that child.
Unselected points can temporarily occupy dummy slots when
the probe endpoints are merged. Thus one first transition admits
all the chosen points.

If the quotient is complete or independent, the actual order of
the children in each test is a common working order. Between
successive children one can interleave the endpoints on the two
lines in any way respecting their separate orders. Reading the
diagram this way gives one of the event sequences in the second
transition. Every ordinary child has an admissible tuple of gaps,
and their source bounding rectangles form an admissible chain.
The second transition attains at least the optimal value.

There are $O((\lvert B\rvert+1)^4)$ rectangles and a function
of $s$ many possible substrings per state. Choosing rectangles
and merging endpoints costs $(\lvert B\rvert+1)^{O(s+1)}$ times
a function of $s$. The remaining chain computation is polynomial.
Storing the choices recovers a common maximizing set.
\end{proof}

\subsection{A path shortening used in both reductions}\label{price:shorten}

The pricing argument and the protected reduction in
Section~\ref{protected:section} use the same local operation.
We give it before bounding the number of tests in the
optimization lemma.

In a diagram a vertex missing a connected set lies wholly
before it or wholly after it on both lines. Indeed a change
of side across an edge would prevent the two incident segments
from crossing. In particular for an induced path
$v_1,\ldots,v_q$ with $q\ge4$, reverse both orders if necessary
so that $v_1$ precedes $v_q$. Then $v_i$ precedes $v_j$ on both
lines for $j\ge i+2$. First apply the fact to $v_1$ and the
suffix starting at $v_3$, then to $v_j$ and the prefix through $v_i$.

\begin{lemma}[Shortening a bare path]\label{protected:bare}
Let $v_1,\ldots,v_m$, $m\ge 10$, be an induced path of protected
vertices, meaning that they must all survive. Two
distinct attachment vertices, when present, see
just $v_1$ and just $v_m$, respectively, on this path. Every
other vertex is complete or anticomplete to the path. Replacing
it by a path on $8+(m\bmod 2)$ vertices, keeping the two
end incidences and all complete or empty adjacencies,
preserves permutation
membership for every choice of surviving exterior vertices.
\end{lemma}
\begin{proof}
Fix the surviving exterior. If the two attachments are present
and adjacent, they close an induced cycle with the path. Its
length is $m+2$ before shortening and ten or eleven afterwards.
Neither graph is a permutation graph. Indeed, on a chordless
cycle of length at least five, the order fact above on every
four consecutive vertices forces all distance-two comparisons
to go the same way around the cycle, impossible in a linear order.
We may thus assume that the path and the present attachments
together induce a path.

Both the internal path and its complement are connected.
In any diagram an anticomplete exterior point lies outside both
spans by connectedness. For a complete point apply this reasoning
after reversing the bottom line. The diagram of the extended path is
determined up to the four symmetries. Indeed, the preceding
order fact fixes all nonconsecutive pairs after a possible
joint reversal. Consecutive comparisons must alternate on
each line, since a monotone triple there would also be
monotone in reverse on the other line, crossing the two
nonadjacent ends of that triple. Explicitly,
start with the natural path order on both lines. On top swap the
pairs in positions $(1,2),(3,4),\ldots$, and on the bottom swap
$(2,3),(4,5),\ldots$. Exactly consecutive vertices cross.

Keep the first four vertices of the protected path and its
last four or five according to parity, and join the two
retained blocks. On each line the relative order of the
first two and last two protected vertices and all present
attachments is unchanged, since the length difference is
even. Use the corresponding alternating diagram for the new
path. The middle endpoints can be placed between these end
blocks without passing an exterior endpoint. Indeed no
exterior endpoint other than an attachment is in the span
of the protected vertices, and each attachment only crosses
its end vertex. This works equally for lengthening and when
one or both attachments are absent.
\end{proof}

\subsection{How large an exterior can distinguish two choices?}

An exterior $E$ consists of a graph and, for each of its
vertices, a subset of the $r$ colors. Write $I\oplus E$
for the graph obtained from a colored interior $I$ by
joining each exterior vertex to precisely its indicated
color classes. We need to preserve feasibility only in
one direction. A new interior may pass more tests than
the old one.

\begin{lemma}[A small distinguishing exterior]\label{price:witness}
Let $I_1,I_2$ be two graphs colored from the same $r$
colors. Suppose some exterior $E$ satisfies
\[
           I_1\oplus E\in\Perm,\qquad I_2\oplus E\notin\Perm .
\]
Then some exterior of order at most $24r+14$ satisfies
both conditions. Its internal edges may differ from
those of an induced subgraph of $E$. In particular,
$110$ vertices suffice for four colors.
\end{lemma}
\begin{proof}
Choose such an exterior of minimum order. A minimal
obstruction $O$ in $I_2\oplus E$ contains all of $E$.
Indeed a missing vertex could be removed from the
exterior, preserving the obstruction on one side and
permutation membership on the other by heredity.
Suppose $|E|>24r+14$. By Proposition~\ref{C:prop:templates},
in one polarity $O$ consists of a path or cycle spine
and at most three further vertices. These have uniform
adjacency on the internal spine vertices. Use this
polarity for both graphs, complementing also the color
subsets if necessary. Read a cycle in linear order,
cutting at any edge.

\step{Count exterior runs}
Let $b$ be the number of colors of $I_2$ represented
on the spine. For each such color choose one spine
representative. It sees every exterior spine vertex
adjacent to that color, and has at most two neighbors
on the spine. Hence at most $2b$ exterior spine vertices
have a spine neighbor in $I_2$. Each maximal exterior
run except possibly the last ends at one of these
contacts. There are at most $2b+1$ runs.

\step{Pack disjoint blocks}
In each run take consecutive disjoint blocks of twelve
vertices, leaving at most eleven unused. In a block
call the middle ten vertices its interior. The interiors
of distinct blocks are anticomplete, including around
the cut of a cycle. No vertex of a color counted by $b$
in either graph can see a block interior. Both spine
neighbors of each of its ten positions already belong
to the block.

Call a block mixed when a vertex of $I_1$ sees some
but not all of its interior. Charge it to the color
of such a vertex. Three charges to one color would
give three pairwise anticomplete paths mixed for a
single representative of this color in $I_1$. On
each choose an edge with just one end adjacent to
the representative. The six ends and the representative
induce a subdivided claw. Its three leaves form an
asteroidal triple, impossible in the permutation graph
on the first side. Thus at most $2(r-b)$ blocks are
mixed. If all were mixed, counting also the off-spine
vertices would give
\[
        |E|\le 3+11(2b+1)+12\cdot2(r-b)
              =24r+14-2b,
\]
a contradiction.

\step{Shorten a block on both sides}
On an unmixed block use the two end vertices as
attachments to the middle ten. On the first side
every other vertex is uniform on these ten by choice
of the block and the spine structure on $E$. The
same holds inside $O$ by its description. Apply
Lemma~\ref{protected:bare} on the first side and on
$O$, retaining eight of the ten in each. This is the
same operation on the exterior in both graphs. It
changes only vertices and an edge inside $E$. Keep
all color subsets at the retained vertices. Undo
complementation if used.

The shorter exterior still gives a permutation graph
with $I_1$. With $I_2$ it contains the shortened
nonpermutation graph on the vertices of $O$ that
remain. No restriction on the neighbors of vertices
in $I_2$ outside $O$ was needed. This contradicts
minimality of the exterior.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{price:main}]
Let $\mathcal T$ consist of all labeled exteriors on
at most $24r+14$ vertices, including the empty one.
The number of tests is at most
\[
         \sum_{a=0}^{24r+14} 2^{\binom a2+ra}.
\]
For a piece $I$ write
$\mathcal T(I)=\{T\in\mathcal T:I\oplus T\in\Perm\}$.
Lemma~\ref{price:witness} gives the implication
\[
 \mathcal T(I_1)\subseteq\mathcal T(I_2)
    \quad\Longrightarrow\quad
    \forall E,\quad
    I_1\oplus E\in\Perm\ \Longrightarrow\ I_2\oplus E\in\Perm .
\]

Enumerate the subsets of $\mathcal T$. For each subset impose
its tests simultaneously, using their vertices as separate probe
sets in Lemma~\ref{price:dp}. Save the complement of a
maximum-weight common survivor whenever feasible. This is a
constant number of actual deletion sets. Fix an arbitrary
exterior and an optimal survivor for it. Take the subset of
tests this survivor passes. The selected survivor for that subset
has weight at least as large, and the one-sided implication
shows that it also works with the given exterior. All listed
choices are actual subsets of $B$, so none can undercut the
true optimum while working with that exterior.
\end{proof}

Only polynomiality for each fixed number of colors is asserted.
The constant number of tests need not be small. In the use above
the two bits of the pivot construction give at most four colors.

\paragraph{A logical variant.}
There is also a general finite-type explanation for
this kind of gluing. Permutation membership is expressible
by a fixed monadic second-order sentence with vertex-set
quantification. Indeed comparability has such a
sentence~\cite[Lemma~5.1]{courc}, and we can apply it to
the graph and its complement~\cite{PLE}. The following
fact applies to any such sentence. The proof of the price
bound above uses explicit graph witnesses.
Section~\ref{dh:cost} uses the finite records directly.

\begin{lemma}[Replacing an exterior]\label{pvdkernel:logical}
For each fixed monadic second-order sentence $\varphi$ with
vertex-set quantification there are finitely many exterior types
such that for every fixed interior $I$, the truth of $\varphi$
on $I\oplus E$ depends only on the type of $E$. The same
finite records on the two sides compose under disjoint
union, complete joins specified by the two colors and
relabeling.
\end{lemma}
\begin{proof}
Let $\rho$ be the quantifier depth. At depth zero record the atomic
relations on named vertices and their memberships in named sets.
At the next depth record the lower-depth type and the two sets
of lower-depth types obtainable by naming one more vertex or
one more subset. At fixed depth and number of names the number of
types has a computable bound. Each record determines truth by
induction on formulas.

In a gluing, give each named vertex its side and split every
named subset into its two restrictions. The records determine all
internal atomic relations, and colors determine cross edges.
A new point is chosen on one side. A new set is a pair of arbitrary
local choices. Induction therefore shows that the two records
determine the record of the gluing.
\end{proof}
\section{Compressing the protected part of a permutation instance}
\label{protected:section}

A polynomial-size list of allowed deletions can still leave
arbitrarily many protected vertices. We prove the following
statement, which completes the direct kernel. The question here
is whether a \emph{specified} subset of the list works, so no
fast numerical algorithm or choice of an optimal deletion set is
needed in this step.

\begin{theorem}[Protected vertices]\label{protected:main}
Given a graph $H$ and $A\subseteq V(H)$, one can in polynomial
time either reject all deletions contained in $A$, or produce a
graph $H'$ of order $(|A|+2)^{O(1)}$ with the same distinguished
vertices $A$ such that, for all $D\subseteq A$,
\[
                H-D\in\Perm\quad\Longleftrightarrow\quad
                H'-D\in\Perm .
\]
The exponent is an absolute constant.
\end{theorem}

Write $F=H-A$. Call $A$ the optional vertices and $V(F)$ the
protected vertices. Reject if $F$ is not permutation, since
it occurs as an induced subgraph after every allowed deletion.
When $F+x$ fails for an
$x\in A$, every feasible $D$ contains $x$. We may remove these
vertices and put back a constant obstruction through each of them
at the end. More precisely, give each such $x$ four new private vertices making an induced five-cycle through
$x$ and no other old vertex. Apart from its edges inside this
cycle give the new component no further edges. On removal of
$x$ it leaves a disjoint path. Equivalently one can prepay all
such vertices before a budgeted call. We henceforth write $A$
for the remaining optional names. Every $F+x$ with $x\in A$
is permutation. This remains true after the reductions below.

The proof has three steps. We first shorten long paths well
inside a protected region. We then identify a polynomial set
of markers meeting, or lying close to, any long obstruction that
could remain. Finally, two rounds of bounded-tuple selection
suffice to detect the obstruction using only polynomially many
protected vertices. The use of vertices \emph{off} the obstruction
in the second step is essential.

\subsection{Positions along an induced path}

Use either $H$ or its complement as the working graph $J$.
Order the vertices of an induced path $v_1,\ldots,v_q$ as
in Section~\ref{price:shorten}, with $v_1$ before $v_q$
on both lines. Suppose a point $x$ equals $v_i$ or sees $v_i$, and its other
neighbors on the path have indices within $20$ of $i$. When
both flanks $v_{i-23},v_{i+23}$ are present, $x$ lies between
them on both lines. Each flank misses $x$, and placing $x$
outside the two flanks would be inconsistent with its incidence
at $v_i$. Thus two such points with positions more than $50$
apart are ordered consistently on both lines in the direction
of the path.

\subsection{Removing the off-path vertices of a protected interval}
\label{protected:fold}

Here is a test in the current graph. All constants are deliberately
generous. Try every induced path $Q=(v_1,\ldots,v_q)$ in $J-A$
with $q=30{,}000$, in both polarities. Classify vertices as follows.
\begin{itemize}
\item The local set $L$ consists of the path and vertices
having a nonempty set of contacts on it of span at most $20$.
Use position $i$ for $v_i$ and the least contact index otherwise.
Write $L(W)$ for locals positioned in an interval $W$.
\item All other vertices must be either complete or anticomplete
to $Q$. Discard a trial if any vertex fails this test.
\end{itemize}
Let $I=[101,q-100]$. Require that $L(I)$ be protected and induce
a permutation graph. Require that vertices complete to $Q$ be
complete to $L(I)$ and those missing $Q$ be anticomplete to
$L(I)$. Finally every edge between locals with an end in $L(I)$
must change position by at most $44$.

For a passing trial suppress every off-path vertex in
$L([10{,}001,20{,}000])$. The subpath from $v_{10{,}101}$ through
$v_{19{,}900}$ is now bare, with its two path neighbors as
attachments. Shorten it by Lemma~\ref{protected:bare}. The entire
operation changes only protected positions. If the trial was
in the complement, complement back.

\begin{lemma}[Suppressing the local off-path vertices]\label{protected:restore}
The suppression preceding the bare-path replacement preserves
permutation membership for every $D\subseteq A$.
\end{lemma}
\begin{proof}
Fix $D$ and suppose that before suppression there is a minimal
obstruction $O$ in $J-D$, but afterwards there is none. Then
$O$ contains a suppressed vertex. Set $W=[1001,q-1000]$.
We first describe how $O$ can meet $L(W)$. All diagram
arguments below take place in the \emph{original} permutation
graph on $L(I)$, including the flanks of $W$.

A position of $W$ is \emph{deep} if its distance from
both ends of $W$ exceeds $11\cdot44$. In particular all
positions where suppression takes place are deep.
Consider a vertex of $O\cap L(W)$ at a deep position. Its component in $J[O\cap L]$,
if contained in $L(W)$, is a module of $J[O]$. Other local
components miss it and the nonlocals are uniform on it.
It is proper since $L(I)$ is permutation. Primality of the
obstruction makes it a singleton.

\step{A component crossing the interval}
If the component leaves $L(W)$, it has diameter greater than ten
by the bound on position changes, applied even to a shortest
route to the first exit. The diameter argument in the proof
of Lemma~\ref{C:lem:deep} uses only this bound and the obstruction
list. In detail, the bounded obstructions are too small. In a
complemented path or cycle family any five or more spine vertices
induce a graph of diameter at most two, and there are at most
three further vertices. In a sparse path family a component
containing a center has at most four vertices outside its closed
neighborhood, and a top with no center in the component is
isolated. Thus the component consists of spine vertices in
the present polarity.

Take the maximal consecutive subpath $P$ of that spine in
$L(W)$ through the chosen vertex. It has more than five vertices.
A next spine vertex cannot be a nonlocal point, which would miss
all of $P$ or create a chord. Nor can a true endpoint of a path
template lie at an end of $P$. A center missing that endpoint
would see all but at most two points of $P$. It cannot be local
by the component description, and it cannot be uniform on $P$.
Both ends therefore have local exits and lie within $44$ of a
boundary of $W$. The exits are on opposite sides. Otherwise the
flank observation places both ends on the same side of the deep
point on both lines, contrary to the order of an induced path.
The margins of $I$ ensure the required flanks exist.

If such a path $P$ exists, every local vertex of $O$ at
a deep position belongs to $P$. Indeed its coordinates lie strictly between
the two ends on both lines. Unless on $P$ it must see this
connected path and belong to its local component. But an
additional spine neighbor of $P$ would be one of its exits.
Consequently either there is a single such deep vertex in a
singleton component, or all of them lie on this through path.
In the former alternative two deep singletons would have identical
outside neighborhoods in $O$ and form a proper module.

\step{Obtaining an obstruction after suppression}
In the singleton case substitute the unsuppressed vertex
$v_{15{,}000}$ for the suppressed vertex of $O$. All its local
neighbors have deep positions, and all nonlocal adjacencies agree.
This gives an obstruction after suppression.

In the other case read $P$ from its left exit. Retain the prefix
through the first point of position at least $5000$ and the suffix
from the last point of position at most $25{,}000$. These portions
are disjoint, remain present and have overshoots at most $44$.
Indeed the prefix ends by position $5044$ and the suffix
starts no earlier than position $24{,}956$. Every point
of the prefix and suffix is outside the suppression interval.
Connect their inner ends to their assigned vertices of $Q$ and
use $Q$ between them. In this union take a shortest path between
the ends of $P$. It retains the original first and last edges,
since no newly added point is within $44$ of an end. Its length
exceeds ten. Its parity agrees with that of $P$ because the
directions alternate on both induced paths in one transitive
orientation of $J[L(I)]$.

All added vertices have only deep local neighbors in $O$, hence
none outside $P$, and their adjacencies to the nonlocal vertices
of $O$ agree with those of $P$. Splice the new path into $O$.
It closes a long hole, preserves the two arms and the avoiding
base of an asteroidal witness, or preserves the end-edge
contradiction of Lemma~\ref{C:lem:robust}. Each contradicts
permutation membership after suppression. The reverse implication
in the lemma is heredity.
\end{proof}

Exhaust these operations, restarting after each success. Their
number is at most the original order, and the length of a trial
path is an absolute constant. The algorithm is polynomial, with
a large fixed degree. The two lemmas applied to $D=A$ and
$D=A\setminus\{x\}$ show that the protected graph and each of its
one-vertex extensions are still permutation. Reuse $H,F,A$ for
the resulting instance.
\subsection{A small set of markers in the protected graph}
\label{protected:markers}

Fix any diagram of $F$. A set is \emph{co-connected}
when its induced subgraph in the complement is connected.
We make cuts in the two orders of this
diagram. A cell is the intersection of one interval of the first
order with one interval of the second order. For a fixed $x\in A$
call a pair of protected vertices mixed if $x$ sees precisely
one of them.

\begin{lemma}[Cutting the diagram into uniform cells]\label{protected:grid}
Polynomially many elementary operations suffice to make
$O(|A|)$ cuts such that, on every connected and co-connected
subset of a cell, every $x\in A$ is uniform. The same cells
work after reversing the bottom order.
\end{lemma}
\begin{proof}
For a fixed $x$ and each combination of a mixed edge and a
mixed nonedge, consider the two closed intervals spanned by
their endpoints on the two lines. The pairs may share a vertex.
A set of two intervals means their union on the two
\emph{disjoint} lines. Two such sets are disjoint exactly when
their intervals are disjoint on both lines. We claim that
no five sets in this family are pairwise disjoint.
Otherwise order them on the first line. On the second line
there are three in increasing or decreasing order. Indeed,
without either subsequence the lengths of longest increasing
and decreasing subsequences ending at each position would be
distinct pairs in $\{1,2\}^2$. In the increasing case vertices
in distinct chosen rectangles are nonadjacent. Their three
mixed edges with $x$ form a subdivided claw with arms of length
two. Its leaves are an asteroidal triple. In the decreasing
case use the three mixed nonedges in the complement.
Both cases contradict $F+x\in\Perm$.

The two-interval theorem of Tardos~\cite[Theorem~1.2]{tardos}
now gives a transversal of size at most $2\cdot4=8$.
All intervals have integral endpoints. Rounding a piercing
point down to the preceding rank on its own line preserves
every interval it meets. Thus we can find the transversal
by enumerating sets of at most eight ranks on the two lines.

Cut just before and just after each selected rank. In a cell
no mixed edge and mixed nonedge for $x$ coexist. A cell having
a singleton interval on one line has at most one point. In
every other cell both spanned intervals would avoid all the
selected ranks. A nonuniform $x$ on a connected and co-connected
set would have a mixed edge by connectivity and a mixed nonedge
by connectivity of the complement. This proves the assertion
after taking the cuts for all $x$ together.
\end{proof}
\paragraph{An elementary bound for the same step.}
Here is also a short argument if only a constant is
needed. Suppose no $2m$ members are pairwise disjoint.
For each packing $A$ of $m$ members take its two
coordinate hulls, one interval on each line. Write
$A<B$ if the first hull of $A$ lies strictly before
that of $B$. For every $A<B$ take the second-line
hull of their union. All these intervals meet
pairwise. Indeed, for $A<B$ and $C<D$ we have either
$A<D$ or $C<B$. Disjoint second-line hulls would
therefore give a packing of $2m$.

Take a common second-line point $q$. Among the
$m$-packings whose second hull misses $q$, the first
hulls meet pairwise. Otherwise two horizontally
separated packings either lie on the same side of $q$,
contradicting its choice, or give a packing of $2m$.
Take a common first-line point $p$. An empty family
allows an arbitrary point. After piercing at $p,q$,
the remaining members lie in four pairs of half-lines.
Each pair admits fewer than $m$ disjoint members.
Since here even eight disjoint members are impossible,
use $m=4,2,1$ successively. This gives at most
$2(1+4+16)=42$ points. The sharper bound above
reduces the enumeration exponent.

Mark all vertices of $A$, and, on the two lines, the protected
vertices immediately on either side of every cut just constructed.
Let $M$ be this set. It has size $O(|A|+1)$. The cuts are
computed once. In particular they do not depend on which
members of $A$ are subsequently deleted.

\begin{lemma}[Markers at bounded distances]\label{protected:spacing}
Fix $D\subseteq A$ such that $H-D$ is not permutation. Put
$g=10^6$. Either $H-D$ has an obstruction on at most $40g$
vertices, or it has a long obstruction with the following
properties in its sparse polarity. On its spine there are
sites $w_i$ in order, with associated surviving markers
$r_i\in M$.
\begin{enumerate}
\item Consecutive sites have distance at least $200$ and at most
$g$ along the spine. The tails at the ends of a path have length
at most $g$. On a cycle the spacing applies cyclically.
\item Marker $r_i$ equals or sees $w_i$. The markers are distinct
and independent. A marker different from its site has contacts
only within $20$ positions of that site on the spine. In a path
template with a top vertex, all markers miss the top.
\end{enumerate}
\end{lemma}
\begin{proof}
Assume no small obstruction exists. Apply
Theorem~\ref{C:thm:selection} and Lemma~\ref{C:lem:slack} in
$H-D$. Use the resulting obstruction with a passing padded
interval and the local, complete and empty contact alternatives
of Lemmas~\ref{C:lem:attachments} and~\ref{C:lem:local}. We
work away from the first and last $4000$ positions, choosing
an arbitrary seam for a cycle.

There cannot be $100{,}000$ consecutive spine vertices in
the remaining part all lying in the same cell of $F$. To
see this, take $30{,}000$ central vertices as $Q$, leaving
at least $100$ further vertices of the same cell at both
ends. We check the test of Section~\ref{protected:fold} in
the \emph{full} current graph, including $D$. On $H-D$ the
old spine classification gives the three types on $Q$.
A short neighborhood that meets $Q$ but is cut off at one
end still has span at most $20$. The local vertices in the
tested middle have their original positions translated by a
constant. Each of their local neighbors is within $44$, so
its contacts are also away from the ends of $Q$. A former
local that now misses $Q$ cannot be adjacent to this middle.
Its padded permutation test follows by restriction of the
passing core.

The path $Q$ is connected and co-connected. By
Lemma~\ref{protected:grid} no optional name can be mixed on it.
Every off-path local of $Q$ in $H-D$ is therefore protected.
In the chosen diagram of $F$ the flank observation on the longer
same-cell path puts every such local in the same cell as $Q$,
including locals near the two ends of $Q$. The union of $Q$
and those locals remains connected and co-connected since each
added point sees a path vertex and misses a path vertex.
All names in $D$ are consequently uniform on that union.
This verifies the full trial, contradicting exhaustion.

An optional spine vertex provides a marker at itself. Where
two consecutive protected vertices change cell in a protected
run of length at least four, take a subpath of four vertices
containing the change. A grid cut lies inside its span on one
line. A marked point next to that cut on the inside lies on the
subpath or is mixed on it. Indeed the subpath is connected and
co-connected, so a uniform exterior vertex has both endpoints
outside its two spans. Use the marked point itself if on the
path, and otherwise any contact there as the site. At this
distance from the ends a mixed marker is local. Runs of fewer
than four vertices lie next to an optional spine vertex, except
at the two discarded margins. Thus every interval of $100{,}010$
positions away from the margins supplies a site.

Choose a maximal set of these sites at mutual distance at least
$200$. In the cyclic case use cyclic distances. Losing less
than $200$ positions at each side of a chosen site and the two
discarded margins still leaves the claimed bound $g$.
The span and edge bounds of Lemma~\ref{C:lem:local} imply
both distinctness and independence. For a path template a top
vertex misses the middle locals, giving the final assertion.
\end{proof}

\subsection{Keeping all bounded tuples needed by one diagram}
\label{protected:tuples}

\begin{lemma}[Simultaneous copies of bounded tuples]\label{protected:tuple}
For $M\subseteq V(H)$ and fixed $d$ one can construct in
polynomial time a set $B\subseteq V(H)\setminus M$ of size
$(|M|+2)^{O_d(1)}$ with the following property. For every
$D\subseteq M$ with $H[(M\cup B)-D]$ permutation, every ordered
tuple of at most $d$ distinct vertices outside $M$ has a copy
in $B$ with the same induced graph and the same adjacencies
to $M-D$ in every position.
\end{lemma}
\begin{proof}
For $v\notin M$ and $D'\subseteq M$ put
\[
 r(v)_{D'}=\prod_{u\in D'}[uv\in E(H)]
       \quad(|D'|\le6),\qquad
 r(v_1,\ldots,v_j)=\bigotimes_{i=1}^j r(v_i).
\]
The empty product is one. These are the squarefree monomials
of degree at most six and their products across tuple positions. In each length and labeled induced
graph type keep actual tuples forming a row basis over $\mathbb F_2$.
The union of their vertices is $B$. For length $j$ there are at
most $2^{\binom j2}$ types, with dimension at most
$(\sum_{i=0}^6\binom{|M|}i)^j$ for each. This gives the bound.

Fix the asserted diagram and restrict the adjacency profiles
to $M-D$. On six specified vertices, a segment has at most
$7^2$ possible neighbor profiles, each the symmetric difference
of a prefix of each order. Even after adjoining one target profile, this gives at most
$7^2+1=50<64=2^6$ patterns on these six vertices. 
Lemma~\ref{filt:profiles} therefore supplies every indicator
of an individual profile in degree at most five, within the
six-coordinate bound used by the algorithm.

For each tuple position form the indicator selecting its desired
profile on the represented profiles and that one target.
The product over positions is a linear functional on the tensor
vectors. It is one on the desired tuple, so it is one on some
basis tuple of the same type. All arguments transfer to the
complement since agreeing adjacencies also give agreeing
nonadjacencies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{protected:main}]
On the graph after the shortenings, apply
Lemma~\ref{protected:tuple} to $M$ with $d=2g$ and add the
selected vertices to obtain $M_1$. Apply it again to $M_1$
with $d=40g$ to obtain $M_2$ including $M_1$. The two
inclusions have different purposes,
\[
     A\subseteq M
       \ \xrightarrow{\ \text{one window}\ }\ M_1
       \ \xrightarrow{\ \text{joint test on windows and frame}\ }\ M_2 .
\]
The second call fixes every vertex retained by the first.
This is what allows a comparison between a first copy and
several new copies of the same path. We claim that
$H[M_2]$ is the required test graph. Its size is polynomial
because these are two successive calls at fixed arities.
One direction is heredity. For the other fix a diagram of
$H[M_2]-D$, for $D\subseteq A$, and assume $H-D$ is not
permutation. In the sparse polarity reverse the bottom line
if necessary. A configuration of order at most $40g$ can
be copied by the second call, keeping all its names in $M_1$
fixed. Thus take the long obstruction and sites of
Lemma~\ref{protected:spacing}.

\paragraph{The first set of copies.}
Let $P_i$ be the spine subpath from $w_i$ to $w_{i+1}$.
Copy it into $M_1-D$ by the first call, keeping all members
of $M-D$ fixed. Include the contacts to $r_i,r_{i+1}$ to
obtain a connected set $Q_i$. Its closed neighborhood among
the markers is exactly $\{r_i,r_{i+1}\}$. This follows from
the spacing and the preservation of all marker incidences.
Copies for different windows need not be disjoint.

The markers occur in the same order on both lines since they
are independent. A connected set has a consecutive closed
neighborhood among them. Indeed a marker it misses must lie
wholly to one side of it on both lines. Hence every consecutive
pair $r_i,r_{i+1}$ must be consecutive in that common linear
order. For a cyclic spine this is impossible. For a path the
order of the markers is fixed up to reversal. Orient it forwards.
The set $Q_i$ lies after $r_{i-1}$ and before $r_{i+2}$ whenever
these flanks exist.

\paragraph{An asteroidal witness.}
If the obstruction has a top $z$, then $z$ misses all markers.
Use its actual point when $z\in M_1$ and otherwise a singleton
copy from the second call. Both endpoints lie in a common
marker gap. If $j$ markers precede it, a contact with $Q_i$
requires $i-1\le j\le i+1$. This applies also if the point
is itself in $Q_i$. Thus at most three indices have
$Q_i\cap N[z]\ne\varnothing$ in the original graph of this
polarity.

Copy in \emph{one} second-stage tuple the frame, the two spine
tails up to their first and last sites, the short arms and the
original $P_i$ for these at most three indices. The total length
is less than $40g$. For the affected indices use these new
subpaths, with their connections to the actual markers. For
the other indices keep $Q_i$. They all avoid the closed
neighborhood of the newly copied top, since its adjacencies
to $M_1-D$ are fixed. The walks concatenate at the markers,
giving a base walk avoiding the top. The two short arms in the
same tuple give the other two avoiding paths. This contradicts
the absence of an asteroidal triple in the test graph.

\paragraph{A Gallai template.}
For each $i$ fix an edge of the named first copy of $P_i$.
We explain why its direction determines those of all the edges
of any second copy of the original $P_i$. Work in the induced
union of those two paths and the two actual markers. The
paths are prime. Any module containing one path edge contains
its whole path by intersection. It then contains the two
markers, each on that path or mixed on it. Conversely a module
containing both markers contains each end of either path,
since the end is its own marker or sees just that one of the
two. Hence it contains both whole paths. The smallest module
containing any of these edges is the entire union. In particular
all these edges cross children of the same prime quotient.
Indeed a complete or independent root would put a prime path
of order at least four inside one child. The uniqueness of
the diagram on the prime quotient~\cite[Section~2]{pvdkernel:CP}
therefore fixes all the relative edge directions from one edge.
The argument allows common vertices of the two paths. Their
common names and every cross-incidence are fixed in each
second-stage realization by the tuple test against $M_1-D$.

Now realize two adjacent original windows in a single second
tuple. Their common spine site is represented by the same point,
so the forced directions on the two windows alternate through
that point. These forced directions thus alternate along the
whole sequence. A final single tuple realizes the two tails,
the first and last windows and the frame. The first and last
edge directions have exactly the relative orientation imposed
by the full spine. With the frame incidences this contradicts
the end-edge argument of Lemma~\ref{C:lem:robust}. Each of
these tuples has fewer than $40g$ vertices.

This exhausts the obstruction families. The test is simultaneous
for every $D\subseteq A$. The preceding shortenings respected
every such choice and fixed all optional names. Restoring the
forced choices as described at the start proves the theorem.
\end{proof}
\endgroup
\clearpage
\unit{ordercheck}{Verifying a prescribed set of possible deletions}
\section{The test we need on an arbitrary graph}
\label{ori:check}

Let $E$ be a set of $p$ vertices of a graph $G$. All the
vertices outside $E$ must stay. We want a test for transitive
orientability after a deletion from $E$. In a permutation graph algorithm the other polarity may
constrain exactly the same choices. Thus our output must
represent a predicate on $p$ bits. For fixed deletion bits the
orientation is a private witness. The two tests may use
different witnesses. Only their deletion bits must agree
(Theorem~\ref{ori:btsearch}).

We give the construction first. It can be read independently
of the argument that finds $E$. A \emph{field} here is a
variable with a finite set of possible values. A table of values
belongs to a named variable. Thus knowing an index in a small
table can identify a vertex even in a very large input graph.
Throughout the construction, a statement that an input contains
a particular pattern of bounded size can be tested by enumerating
its possible vertices. In particular, the number of constraints
can far exceed the number of variables.

\begin{definition}[Component test]\label{ori:format}
A component test of scale $s$ has $O(s)$ fields, each with
$\log^{O(1)}(s+16)$ possible values. It permits polynomially
many restrictions on tuples of bounded arity. We can also use
$O(s)$ positions, each carrying a status and a bounded number
of fields. The \emph{letter} of a position is its tuple
of field values. For active positions $u,v$ with letters
$\lambda_u,\lambda_v$, the input specifies a Boolean predicate
$A_{uv}(\lambda_u,\lambda_v)$ deciding their adjacency. A test on
\emph{each} active connected component can inspect the positions
and their letters, in polynomial time. We specify a bound
$\log^{O(1)}(s+16)$ on the size of a component. Exceeding this
bound is grounds for rejection.
\end{definition}

More explicitly, let $J(\lambda)$ be the graph on active
positions under the chosen letters. Besides the restrictions
on bounded tuples, the test has the form
\[
       \bigwedge_{C\in\operatorname{cc}(J(\lambda))}
         \Bigl(|C|\le B\ \land\
                    F(C,(\lambda_v)_{v\in C})=1\Bigr),
\]
where $\operatorname{cc}$ denotes the collection of components,
$B$ is the prescribed size bound and $F$ the component
predicate. The component test has access to the input. It cannot inspect
the assignment of a field elsewhere except through an explicitly
charged copy. An occurrence of a common variable in two tests
can be implemented by a copy with an equality constraint.

\begin{lemma}[Evaluation of component tests]\label{ori:eval}
A component test can be decided and a witness recovered in
deterministic time $2^{o(s)}N^{O(1)}$. A fixed number of
tests at this scale can use the same Boolean choices.
\end{lemma}
\begin{proof}
We reduce the possible graph to a graph of polylogarithmic
degree and use Lemma~\ref{num:tour}. The disjoint union
of several tests uses copies of the fields with equality
restrictions where necessary. Pad the number of positions
to at least $s$ with inactive positions. Let the component
bound be $B\le L^c$ for fixed $c$, with
$L=\lceil\log(s+16)\rceil$ as in Section~\ref{ori:markwires}.

For every potential edge $uv$, expand the incidence predicate
into the pairs of active letters that make it true. Each
letter specifies constantly many fields. Use the mismatch
tokens of Section~\ref{S:sec:edges} for these assignments,
including the status fields. There are $sL^{O(1)}$ tokens
on any setting. In a passing solution the maximum degree
is less than $B$. Apply Lemma~\ref{S:edges}.

For each proposed $W$, forbid every pair of letters that
would enable an unlisted edge. On $W$ use the original edge
predicates. Thus for every accepted word the resulting graph
is exactly $J(\lambda)$ from Definition~\ref{ori:format},
and the word of any solution satisfies the restrictions on
some branch. None of the mismatch tokens remains a field.

Apply the bounded-length part of
Lemma~\ref{num:tour} and check the component predicate on the recovered
positions and fields.
\end{proof}

\begin{theorem}[Prescribed deletions]\label{ori:prescribed}
For every fixed $\epsilon>0$ one can construct in deterministic
time $O_\epsilon(2^{\epsilon(p+1)}N^c)$ a disjunction of component
tests of scale $O_\epsilon(p+1)$ with common Boolean variables
$(x_v:v\in E)$. The exponent $c$ is independent of $\epsilon$.
For every $X\subseteq E$,
\begin{equation}\label{ori:allx}
 G-X\text{ is transitively orientable}\quad\Longleftrightarrow\quad
 \text{some test extends }x=\mathbf 1_X .
\end{equation}
There is no restriction on the graph induced by $V(G)\setminus E$.
The construction does not need a fast numerical algorithm.
\end{theorem}

The proof has two reductions which we present in reverse
order. First, Lemma~\ref{ori:small} reduces a graph with
linearly many potential vertices but many additional constraints
to component tests. Then Sections~\ref{ori:homes}--\ref{ori:series}
use the modular decomposition to get that small graph.
For example, if $G-E$ is a clique and $p=1$, a variable for
every clique member would already exceed the bound. We need
to describe how a new vertex compares with the clique using
a bounded number of choices.

\paragraph{One additional vertex at a time.}
On a transitively oriented graph $D$, write $u<v$ for
$u\to v$ and regard the relation as a strict partial order.
A row $w$ assigns a value to each vertex,
\[
      t_w(u)=
      \begin{cases}
        0 & u<w,\\
        1 & u,w\text{ incomparable},\\
        2 & w<u .
      \end{cases}
\]
The order extends by this vertex precisely when
\begin{equation}\label{ori:trits}
 u<v\ \Longrightarrow\ t_w(u)\le t_w(v),\qquad
 uv\notin E(D)\ \Longrightarrow\
                  \{t_w(u),t_w(v)\}\ne\{0,2\}.
\end{equation}
Indeed the first condition checks chains with $w$ at an end
and the second checks those with $w$ in the middle. More
explicitly, $u<v<w$ forces $t_w(u)=0$ and $w<u<v$ forces
$t_w(v)=2$. If $u<w<v$ the second condition forces the edge
$uv$ and the first rules out $v<u$. Conversely these are
all chains using $w$. We refer to the three-valued entries
$t_w(u)$ as \emph{trits}. For a one-sided
row, all contacts are on one side of $w$, so only monotonicity
is needed. Several rows will often be considered \emph{individually}.
The internal order must be the same for every row. No relation
between two additional vertices is being tested in that case.

\paragraph{Reading conditional rows.}
A Boolean event has short certificates if both its truth and
its falsity can be witnessed by a bounded tuple of field values
from a polynomially enumerable family. For every assignment satisfying the local restrictions, at
least one certificate for the true alternative must apply and
none for the false alternative may apply. For a state chosen by a one-hot vector,
membership in any subset of the states and nonmembership both
have single-bit certificates. A conjunction of a bounded
number of such events and its negation still have short
certificates. We can forbid an unwanted combination by
forbidding its certificates. When the fields are Boolean, the
indicator of a single certificate is a product of literals.
When sorting records by priority, we can put one copy per
certificate into the list. This last use requires no polynomial
representing a disjunction of unbounded length.

\begin{lemma}[A small graph with additional rows]\label{ori:small}
Suppose there are at most $n$ possible vertices and $O(n)$
Boolean controls, with polynomially many bounded-width conditions.
Presence of each vertex has short certificates in the controls.
The graph on the possible vertices is fixed. There may be
polynomially many rows with fixed incidences. Their activation
and each choice of a sign on an incidence have short certificates
in the same controls. We require a transitive orientation of
the present vertices satisfying \eqref{ori:trits} for each
active row individually.

At every fixed rate in $n+1$ this question reduces to a
disjunction of component tests of scale $O_\epsilon(n+1)$.
For each setting of the controls, at least one resulting
test has an extension if and only if the present graph
has a transitive orientation satisfying every active row. The input
exponent is absolute for fixed certificate widths.
\end{lemma}

The subtlety is already present on a large complete join.
Inserting many vertices into a chain might require a choice
from a linear number of gaps for each vertex. The following
proof uses the freedom to change a witnessing order while
holding the survivor set and all the row values fixed.

\section{From a small graph to small connected components}
\label{ori:slots}

\paragraph{The sample.}
We prove Lemma~\ref{ori:small}. Fix a feasible assignment
and an orientation for the coverage proof. Put
\[
 L=\lceil\log(n+16)\rceil,\qquad h=8L^4,\qquad d=h+2 .
\]
There is a set $P$ of at most $\lceil2n/L^3\rceil$ present
vertices meeting every set of size greater than $h$ of
either of the following forms.
\begin{enumerate}
\item The present vertices other than $u,v$ adjacent to
exactly one of $u,v$, for two present vertices $u,v$.
\item The open interval $\{z:u<z<v\}$ of a comparable pair.
\end{enumerate}
Sample independently with probability $L^{-3}$. Each large
set is missed with probability at most $\exp(-8L)$. The union
bound over at most $2n^2$ sets and Markov's inequality give
the assertion. Enumerate $P$ and a linear extension of its
order in $2^{O((1+n/L^3)\log(n+2))}$ time up to a polynomial
factor. Require presence of the sample vertices, orient sample
edges forward, and check transitivity and all active rows on
the sample. We use the hitting property only on the branch
chosen by the coverage proof.

\paragraph{Patterns on the sample.}
For $x$ outside $P$, its \emph{signature} is
$A_x=N(x)\cap P$. A \emph{pattern} specifies
\[
        B_x=\{u\in A_x:u<x\},\qquad
        A_x\setminus B_x=\{u\in A_x:x<u\}.
\]
Thus a signature is read from the graph and a pattern
is read from a proposed orientation.
Compute the possible patterns by inserting $x$ into each gap
of the linear extension and checking the triples involving $x$.
This includes all valid patterns for the given sample orientation.
Every predecessor in the sample precedes every successor.
The set of sample predecessors increases by inclusion over
successive gaps. Gaps giving the same $B_x$ describe
one pattern and are counted only once.

If two signatures differ, a vertex of their symmetric difference
determines the direction of any edge between those two sites.
For example, if $uv$ is present and $a\in A_u\setminus A_v$,
the induced path $a,u,v$ forces
\[
                       a<u\quad\Longleftrightarrow\quad v<u .
\]
We call such an induced path a \emph{wedge} at $u$. Its two
edges must both point in or both point out. For equal
signatures, different patterns force a comparison through a
sample vertex. If the patterns too are equal, a chain in this
class has size at most $h+2$. Otherwise its first and last
vertices would have an interval hit by $P$ and have different
patterns. Therefore a height in $[h+2]$ suffices for orienting
edges within an equal pattern, with ties broken by vertex number.
Use the maximum chain length ending at each vertex in the
restricted order to see coverage.

\paragraph{Modular decomposition.}
We recall the facts about this decomposition that we use
here and in the sequel~\cite{spinrad,mrs:orient}.
A module is a set seen uniformly by every outside vertex.
A strong module overlaps no module, where overlap requires
a nonempty intersection and both differences nonempty.
The strong modules form a rooted tree under inclusion, with
singletons as leaves. Between two children all edges or no
edges occur. Replacing each child by a single vertex gives
a quotient which is empty, complete or prime. We call the
first two nodes parallel and series respectively. At a series
node the children are the components of the complement, called
co-components. The dual rule holds at a parallel node.
A module which is not strong is a union of children at a
parallel or series node. A transitive orientation is obtained
by choosing orientations on the quotients independently and
giving each join its quotient direction. Every transitive
orientation arises in this way. A comparable prime quotient
has just two orientations, one the reverse of the other.
The tree, the quotient graphs and a transitive orientation
when one exists can be computed in polynomial time.

\begin{lemma}[Signatures with many patterns]\label{ori:movable}
If a signature admits at least three patterns, there is a
series node $W$ of the sample, with ordered children
$W_1,\ldots,W_q$, such that the $q+1$ patterns correspond
to the slots $0,\ldots,q$ between those children, including
the two ends. The signature is determined by $W$.
Consequently the sum of the numbers of these slots over
the different signatures is $O(|P|)$.
\end{lemma}
\begin{proof}
In the order on $P[A_x]$ its co-components are completely
joined in a linear order. Edges to $x$ from a co-component
have one direction by propagation along nonedges. The
co-components below $x$ form a prefix. If $a\in A_x$ sees
a nonneighbor $b$ of $x$ in $P$, then $a<b$ forces $a<x$
and $b<a$ forces $x<a$. In the former case every earlier
co-component is also forced below by transitivity through
$a,b$. The reverse statement holds in the latter case.
These are all the restrictions. A prefix respecting them
passes every triple at $x$.

Since the number of allowed prefix lengths is at least
three, the interval of unforced co-components contains at
least two members.
Its union $W$ is complete to the remaining neighbors of $x$
and anticomplete to the nonneighbors. It is a module and
$A_x=W\cup N_{P}(W)$, where the neighborhood is external.
If $W$ were not strong it would be a proper union of children
at a series node, since it is a nontrivial complete join.
The remaining children there would be neighbors of $x$ too.
Every sample nonneighbor of $x$ would lie outside that node
and miss all of it. Its children would thus all be unforced
co-components, contradicting maximality of the interval.
This proves the description. The sum of the numbers of
children in the tree is linear in the number of its leaves.
\end{proof}

Choose a representative $b_i$ per child of $W$. These form
a chain. A vertex in another signature class seeing the entire
chain has at most two possible slots on it. This is immediate
for a menu with at most two patterns. Another varying series
node is disjoint from $W$, is contained in a single child of
$W$, or contains $W$ in a single child. In the first case the
projection is fixed, in the second only one representative can
change its comparison, and in the third the whole chain changes
sides together.

For each class in Lemma~\ref{ori:movable} guess either a
common slot for all its survivors or that at least two slots
are used. Call the latter classes split. An empty class may
be put in the first case. We use
$O((1+|P|)\log(n+2))$ bits for these guesses. All other
classes can now name their patterns explicitly. A split
declaration is used to bound sizes on a covering branch.
No assignment is accepted merely on the strength of that
declaration.
\closingpiece{148pt}
\subsection{Short menus in a split class}\label{ori:menus}

Use $C$ for a split class and $J$ for the complement of the
graph on $C$. The child representatives $b_1,\ldots,b_q$
refer to this class. A site in slot $g$ lies above the first
$g$ of them and below the rest.

\begin{lemma}[Occupancy of one slot]\label{ori:slotbound}
On the covering branch the order of any occupied slot of $C$
is at most
\[
                 B=6d+(3d+1)(h+2).
\]
In particular every surviving component of $J$ has at most
$B$ vertices.
\end{lemma}
\begin{proof}
Work on the survivors of $C$. No sample vertex distinguishes
two of them, so the open adjacency rows within the class
have pairwise Hamming distance at most $d$, accounting also
for the two endpoints. Fix a row with $a$ ones and $b$ zeros.
Let $A$ be the $a$ columns with bit one and $B_0$ the
$b$ columns with bit zero, viewing these columns as vertices.
A vertex of $A$ has at most $d$ neighbors in $B_0$, and
a vertex of $B_0$ has at least $a-d$ neighbors in $A$.
Counting the crossing edges in the original graph gives
\[
                 b(a-d)\le |E_G(A,B_0)|\le ad .
\] Either $a\le2d$,
in which case the maximum degree is at most $3d$, or
$b\le2d$, in which case the maximum complement degree is
at most $3d$. In the first case, two vertices in different
occupied slots have neighborhoods whose union contains all
survivors. Indeed distinct slots are completely joined.
In the second case a greedy coloring of the complement in
one slot gives a clique of order at least the slot size
divided by $3d+1$. A clique is a chain, and its size is
at most $h+2$. Finally distinct slots have no $J$-edge
between them.
\end{proof}

We will need to add the menus of neighbors to a site's menu.
For this purpose we reduce the degree in $J$ even before the
surviving set is known. While some vertex has degree greater
than $4BL^2$ in an unprocessed split graph, take the first
such vertex in a fixed global order. Either require it absent
and discard it, or require it present, name at most $B-1$
current neighbors that may stay and require every other
current neighbor absent. Remove only vertices required absent.
Discard incompatible commitments. On a covering branch take
exactly the present neighbors in the second case. Each occurrence of the second case removes more than
$4BL^2-B$ vertices that cannot be counted again. At most
$n/(4BL^2-B)$ steps can therefore use it over all split
graphs, including histories that do not lead to a solution.
The step numbers and the identities guessed then cost
\[
 O\!\left((1+n/(4BL^2-B))(B+1)\log(n+2)\right)=o(n)
\]
bits. The other steps are determined. There are at most $n$
steps since each removes at least one vertex.

\paragraph{Bounds supplied by vertices and rows.}
For a present vertex $y$ outside $C$ and $P$ missing at least
one representative, the missed representatives form an interval
$b_{a+1},\ldots,b_e$ in the chain. A failure of the interval
condition forbids presence. If $x\in C$ is in slot $g$ then
\begin{equation}\label{ori:gap}
       xy\notin E(G)\ \Longrightarrow\ a\le g\le e,\qquad
       a<g<e\ \Longrightarrow\ xy\notin E(G).
\end{equation}
Here $G$ denotes the small graph of Lemma~\ref{ori:small}.
For the first implication an intervening representative would
force comparability. For the second, $b_g<x<b_{g+1}$ and
$y$ misses both flanking representatives. If $y$ sees the
whole chain, a nonedge $xy$ forces $g$ to coincide with
the projected slot of $y$. Recall that $y$ has at most two
possible projections in this case.

An active additional row $w$ similarly determines an interval
$[a,e]$. With no missing representative its point slot $a=e$
has a certificate using the signs at the two consecutive
representatives around it, omitting a test at an end. The
sample conditions ensure uniqueness. With a missing interval
the endpoints are known from incidence alone. According as
$t_w(x)$ is $0,1,2$, the allowed ranges for $g$ are
\[
                    [0,a],\qquad [a,e],\qquad [e,q].
\]
For example $x<w$ implies $b_i<w$ for all $i\le g$.
Distinct ranges can meet only on their boundaries.

For each $x$, let $l_x$ be the maximum of the active lower
bounds and $u_x$ the minimum of the active upper bounds.
We do not know which bounds are active. To list candidates
for $l_x,u_x$ order all lower bounds decreasingly and all
upper bounds increasingly.
Include $0$ and $q$ respectively. For the nonedges to vertices
seeing the entire chain keep a separate priority list of such
vertices. Use only present vertices and active rows in reading
the lists. Each entry is activated by a bounded tuple of the
original Boolean controls. This includes a point slot of an
additional row, where the two sample signs need not depend on
the same bits as the trit at $x$. Use one copy per certificate.
Corollary~\ref{val:first} gives, at every fixed rate, linear
total menu size containing all needed first entries on some
branch. For any menu longer than $L^3$, guess one entry,
including an empty sentinel where needed. There are at most
$O_\epsilon(n/L^3)$ such menus. Deduplicate entries giving
the same bound, or the same pair of possible slots, before
this guess. They have only $O((n+1)^2)$ different outputs
per menu. The guesses therefore use $o(n)$ bits with the rate
fixed, even if the number of additional rows is arbitrarily large.
These guesses only supply possibilities. The eventual test
will check the actual comparisons.

Give each site a menu containing the two ends, all offered
bounds and both possibilities for each offered point witness.
In the proof, call a site \emph{located} for now if it has
a point witness, is in an end slot, or attains $l_x$ or $u_x$.
The true slot of every such site occurs on the covering menus.
Call all remaining sites \emph{free} in this construction.
A free site $x$ in slot $g$ has $l_x<g<u_x$ and has no point
witness. For a free vertex at $g$,
its nonsample nonneighbors outside $C$ are exactly
\begin{equation}\label{ori:D}
       D_g=\{y\text{ present outside }C\cup P:
                 y\text{ misses some }b_i,\ a_y<g<e_y\}.
\end{equation}
This follows from both directions of~\eqref{ori:gap}. Every
active additional trit is also determined at a slot strictly
between the two bounds. In particular two free vertices at
the same slot have identical outside adjacencies and trits.

\paragraph{Components with no located vertex.}
A surviving $J$-component consisting entirely of free vertices
is a module of the whole survivor. It is completely joined to
the rest of its class. Guess the slots containing such components
and put those slots in order of nondecreasing $|D_g|$. We
guess an order, without having to know the sets $D_g$.
For each offered pair of bounds at $x$, include in its menu the
first such slot strictly between them if one exists. The true
slot qualifies for a vertex of a completely free component.

We justify moving the component to the suggested slot. At
every qualifying slot, every former outside nonneighbor still
belongs to the set in~\eqref{ori:D}, since the slot is strictly
between the strongest bounds. The true slot was a candidate.
Indeed if $g'$ is the first offered candidate in the
guessed order of increasing cardinality, then
\[
       D_g\subseteq D_{g'},\qquad |D_{g'}|\le|D_g|,\qquad
                                  D_{g'}=D_g .
\]
The first relation is by the strict bounds, and the second
holds because $g$ itself was among the candidates.
Each active trit is unchanged. Equal outside profiles, including
the trits, give equal bounds and choose the same slot. A
completely free component is already present at that target,
and every free vertex there has the required profile. Thus
the union of all the completely free components of this
profile is a module. Use one actual vertex at the target
as its root and keep the induced order on the roots and
the remaining vertices. We will substitute each module
back after verification. There is at most one such root
per target slot. Guess the designated roots and their slots.
Together the guesses cost $O((1+|P|)\log(n+2))$ bits by
Lemma~\ref{ori:movable}. We have not guessed the memberships
of the modules.

Call the other $J$-components ordinary. Each of them
has an initially located site.

\step{Pass the menus three steps}
In the reduced potential graph $J$ replace each menu
by the union of the menus at distance at most three,
including its own. This is three rounds of taking
unions with neighbors. The size grows by at most
\[
                         (1+4BL^2)^3 ,
\]
still a polylogarithmic factor. The radius is
chosen for Lemma~\ref{ori:generator} below.

In the witness display the true slot of every
ordinary site within distance three of an initially
located site in its surviving component. Each can
do so because a surviving $J$-edge stays in one
slot. Tag all initially free sites of ordinary
components, including those now displayed. Every
undisplayed site reaches a displayed tag by a path
of tags. Indeed take a shortest path toward the
initially located sites and stop upon first entering
the displayed region. Moreover a path of length at
most three touching an undisplayed endpoint can
have no initially located site at the other end.
Both ends are tagged. This will remove the need to
read a slot at an undisplayed endpoint.

\subsection{Checking the comparisons}\label{ori:shortcheck}

We give the local fact that makes it possible to compare a
component with a vertex outside it. Internal comparisons may
be numerous, but they are generated by comparisons on short
paths.

\begin{lemma}[Short comparisons generate the complement order]\label{ori:generator}
Let $J$ be connected and order its vertices by $\rho$. Orient
its complement forward. To test transitivity it suffices to
test it inside connected induced subgraphs of $J$ with at
most four vertices. If these tests pass, every arc in the
oriented complement is implied by a directed path of arcs
whose ends are at distance two or three in $J$.
\end{lemma}
\begin{proof}
On four consecutive vertices $a,b,c,d$ of an induced path
in $J$, the complement has edges $ac,ad,bd$. The wedges
at $a$ and $d$ give
\[
             a<_{\rho}c\quad\Longleftrightarrow\quad
             a<_{\rho}d\quad\Longleftrightarrow\quad b<_{\rho}d .
\]
Thus comparisons over distances two and three agree when
read along the original path. Overlapping four-sets propagate
this agreement. Every integer at least two is a sum of twos
and threes. On a shortest path between nonneighbors in $J$
the order therefore gives the claimed directed path, with
a single arc sufficing at distance two.

A failure of transitivity would place a vertex $y$ between
the ends $u,v$ of a $J$-edge, missing both ends in $J$.
Take a shortest path from $y$ to the pair, say ending at
$u$. If $v$ misses the penultimate vertex, append $v$ to
obtain an induced path. If it sees the penultimate vertex,
replace $u$ by $v$. When the original distance is at least
three, the paths in the second case have their first two
edges in common. The preceding comparisons force $u,v$ to
be on the same side of $y$ in both cases. For distance two
the four sites form a connected set and were checked directly.
\end{proof}

Consequently the first test in~\eqref{ori:trits} can be
checked along paths of lengths two and three in $J$ when
their endpoints are nonadjacent in $J$. The second is a
test on $J$-edges.

\paragraph{Which values are explicit?}
The role of a menu is to bound the number of values one
vertex may report. A true slot missing from a vertex's menu
can still be transmitted by its component. The following
are the possible forms of that transmission.
\begin{center}\small
\begin{tabular}{@{}Z{.245\linewidth}Z{.30\linewidth}Z{.395\linewidth}@{}}
\toprule
Role & Where to read the slot & What ensures agreement\\
\midrule
Member of a group & Designated root & Full external profile and row checks\\
Located ordinary site & Own menu & Equality with the other located members\\
Unlocated ordinary site & Component leader & A path of tagged sites to a located tag with the same outside profile\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The actual fields.}
Use the following choices on the small graph of
Lemma~\ref{ori:small}, conditioning all tests on presence.
The statuses throughout are the original statuses, including
those of vertices now represented by a root.
\begin{enumerate}
\item Each present member of a split class declares membership
in one of the groups with a designated root at a menu slot,
or declares itself ordinary. Each root belongs to its own group.
Give each root a priority in $[B+1]$, in addition to its
slot. Its group uses this one priority for comparisons with
the rest of the class. Group members must have the same
adjacency as the root to
every present vertex outside the class and the same trit at
every active row. A group is completely joined to all other members of its
class. Check the four-site
test of Lemma~\ref{ori:generator} within each group, with
the order given by height and vertex number. Its different
$J$-components can then be completely joined in any order.
\item Ordinary vertices declare a priority in $[B+1]$.
They either report a slot from their menu or are left
unlocated. Tag every unlocated vertex and optionally some
located ones. Check equality of outside adjacencies and
active trits across every tagged $J$-edge, and between
any two located tags at the same slot in the class. Every
ordinary vertex has a height as before.
\item On the ordinary vertices of each split class use $J$
as the component graph of Definition~\ref{ori:format}, with
cap $B$. Inside each component require a common priority,
a common slot among the located vertices, and exactly one
leader, who must be located. Every unlocated vertex must
reach a located tag through tags inside this component.
Check the height order on the complement of the component.
Forbid equal class, slot and priority at two distinct leaders.
Use the same prohibition for a leader and a root, and for
two roots. A root's priority is separate from its height
inside the group.
\end{enumerate}
Each condition outside the component test can be expanded
into tests on bounded tuples. In particular, equality of two
profiles means one test for each other vertex and each active
row. It does not require one field containing an entire profile.

\paragraph{Checking across components.}
Temporarily retain the sample, the present vertices of nonsplit
classes, all located ordinary vertices and the roots. Call
these the displayed vertices. On them the declarations
determine all directions. Read the pattern on the sample,
use a distinguishing sample site between different signatures,
and use pattern inclusion followed by height for nonsplit
classes. Within a split class sort first by slot, then by
priority, then by height with ties broken by vertex number.
For two located ordinary sites in the same slot, equality
of priorities is equivalent to membership in the same
component, by the leader tests. Check every transitivity
triple and every active row on the displayed vertices.
Reject an inconsistent pattern, including a missing edge
forced by different patterns of a single signature.

Also check the short tests following Lemma~\ref{ori:generator}
inside each ordinary component, both for every additional
active row and for every displayed vertex outside the class
used as a row. Enumerate the paths directly. Impose the following
rule on their endpoints.
\begin{enumerate}
\item If both endpoints are displayed, use the already
checked comparisons on those vertices.
\item Otherwise require both endpoints to be tagged.
Each reaches a located tag, and the two reached tags
are in the same slot. Thus the endpoints have identical
outside profiles by the checks on tagged edges and
on located tags. Their trits against each active row
agree. Against a displayed outsider, their adjacency
agrees and any directed comparison uses the same
sample pattern and distinguishing vertex. Thus they
have the same trit in this case too. Equal trits
satisfy the short tests directly.
\end{enumerate}
The membership tests on a path involve at most
four letters besides the row or outsider. In
particular the second test never has to look up
an unreported slot.

\paragraph{Reconstruction.}
Use the common slot of the located members for the entire
ordinary component. Orient its interior by height and its
joins to other components of the class by slot and priority.
For any unlocated vertex use a located tag reached inside
its component for comparisons outside the class. Both its
adjacency and its active trits agree with that tag. This
substitution works even when two unlocated vertices of
different classes meet, by applying the two equalities in
turn. A triple meeting each ordinary component in at most
one vertex reduces to a displayed triple. Inside one component
we checked transitivity. Two sites of one component against
a vertex of another component of the same class have a
uniform join. Against an outsider the short tests give
\eqref{ori:trits} on all pairs. The same argument applies
to the additional rows. Finally restore the groups at
their roots by substitution. They have the required outside
adjacencies and trits, so each individually oriented group
extends the chosen order.

Conversely, start with the witnessing order and
contract the modules as above. In each slot compute
heights in the equal-pattern order on the remaining
ordinary sites and the designated roots. For an
ordinary component take the height of any displayed
leader as its common priority. For a root take its
height in this same order. Two leaders of different
components are adjacent, and so are a root and
any such leader. Hence their heights differ and
give the true order of these uniform joins.
These priorities lie in $[B+1]$ by
Lemma~\ref{ori:slotbound}. Internal heights of a
contracted group are computed separately.

Use the tags and displayed menus of the three-step
construction. They satisfy both the reachability
check and the rule on all short paths. The true
outside profiles and the height bounds in each
equal-pattern set give the remaining conditions.
Thus one branch passes at the original controls.

There are $O_\epsilon(n+1)$ positions and fields and each
menu has size $\log^{O(1)}(n+16)$ with constants allowed to
depend on the fixed rate. The sample, degree and slot guesses
cost $o(n)$ bits. The first-entry lists use an arbitrarily
small fixed rate, with the excess cost for long menus already
accounted for. This proves Lemma~\ref{ori:small}.
\section{Where to place a vertex in the protected graph}
\label{ori:homes}

We return to $H=G-E$. Recall that $E$ is an arbitrary set
of $p$ possible deletions. If $H$ is not transitively orientable
no assignment works. If $H$ is empty apply Lemma~\ref{ori:small}
directly. For each $x\in E$ such that $H+x$ fails recognition
require $x$ deleted. We call the other vertices of $E$ external.
Compute the strong modular tree of $H$, identifying a node with
its leaf set, and one orientation of each $H+x$. This does not
choose the orientation of $H$ in the eventual solution.

The difficulty is that the modular tree itself can change when
we insert the external vertices. We use it only as a tree of
locations. A node $C$ will stand for its protected vertices
together with certain external vertices. Two such enlarged
siblings must retain the original relation. The location of
a vertex can move up the tree to achieve this. Throughout,
$P_x$ is computed from $H$ and $x$ alone, whereas $Q_x$
will denote the final location on a particular branch.
The relation $U\subseteq C$ means that $U$ is a descendant
of $C$, with equality allowed.

\paragraph{The first location.}
For each external vertex $x$ start at the root.
\begin{itemize}
\item At a parallel node descend into the unique child containing
a neighbor of $x$, if there is exactly one such child.
\item At a series node descend into the unique child containing
a nonneighbor of $x$, if there is exactly one such child.
\item At a prime node $P$ descend into a child $U$ if $x$
copies its adjacency on $P\setminus U$. Explicitly, for
any representative $u\in U$, test
\[
                 N(x)\cap(P\setminus U)=N(u)\cap(P\setminus U).
\]
Two children cannot
both qualify, since another quotient vertex distinguishes them.
\end{itemize}
Stop at a leaf or when there is no descent. Denote this first
location by $P_x$. At a contact edge $xy$ the \emph{sign
at $x$} records whether $x<y$ or $y<x$. To see why descent
is useful, on descending into $U$, $x$ copies the
\emph{directed} relations of $U$ to the other children in
every transitive orientation containing $H+x$. For a parallel
node there is no edge, and for a series node a nonneighbor
of $x$ inside $U$ forces the signs by induced three-vertex paths.
At a prime node use a quotient transversal with $x$ in place
of the representative of $U$. An edge elsewhere in the quotient
fixes its reversal. Such an edge exists since a prime quotient
has at least four vertices and is not a star. We can vary each
other representative. Also $x$ has both a neighbor and a
nonneighbor in every strict ancestor of $P_x$.

\begin{lemma}[Uniformity at an exterior vertex]\label{ori:homesigns}
The following properties hold in every transitive orientation
on the protected graph and any retained external vertices.
\begin{enumerate}
\item At a prime first location the signs of all contacts of
$x$ there are determined by the quotient orientation and
the orientation computed on $H+x$, except that a universal
$x$ can use either of two uniform directions.
\item Let $C$ be a proper tree node. If $P_z\not\subseteq C$
and $z$ has a neighbor in $C$, then all contacts of $z$ in $C$
and all its edges to retained $x$ with $P_x\subseteq C$ have
one direction at $z$.
\end{enumerate}
\end{lemma}
\begin{proof}
\step{Spokes at a prime location}
For (1) compare two orientations agreeing on the prime
quotient. Call an edge from $x$ to a member of a child a
spoke. Suppose a spoke $xy$ changes direction.
A vertex in another child seeing $y$ but missing $x$ would
force the sign by a wedge at $y$. A vertex seeing $x$ but
missing $y$ must itself change its spoke by a wedge at $x$.
Consequently the set of children in which some spoke changes
is a quotient module. Indeed every vertex in any other child
must have precisely $x$'s adjacency to each of the changed
vertices, in the sense that its adjacency to them equals
its adjacency to $x$. A singleton module of changed children
would have allowed descent. If all children change, each
protected vertex sees a changed vertex in another child and
must see $x$. The node is co-connected, so all these spokes
agree in direction. This proves (1).

\step{Contacts from outside a child}
For (2) first suppose the paths from the root to $P_z$ and
$C$ diverge. At a parallel divergence $z$ misses $C$.
At a series divergence $z$ sees the whole child containing
$C$, and $x$ has a nonneighbor there. This forces the claimed
sign also on $zx$ if present. At a prime divergence the two
positions must be adjacent, and a third position distinguishing
them forces the comparison by a wedge whenever $zx$ is present.
The directed copy property gives the common sign on $C$.

\step{Contacts from an ancestor}
It remains that $P_z$ strictly contains $C$. Write $U$ for
its child containing $C$. All members of $U$ and all external
vertices descending into $U$ have identical directed relations
to $P_z\setminus U$. If $z$ lay strictly between two of these
vertices, it would copy $U$'s adjacency to $P_z\setminus U$.
A vertex comparable in the same direction to the two ends
must see $z$, and one incomparable to both cannot see $z$.
At a prime node this would force descent. At a parallel node
it contradicts stopping with a contact in $U$. At a series
node it leaves only the case where $z$ is universal in
$P_z$. Indeed it would be complete to every other child
and otherwise descend. In the universal case co-connectivity
puts $U$ on one side of $z$, and each $x$ descending into
$U$ has a nonneighbor there, forcing its sign too.
\end{proof}

\paragraph{Moving to a higher location.}

The first location checks adjacencies to protected vertices.
Two retained external vertices may disagree with the adjacency
required between their first locations. We describe the
adjustment for a fixed set $U$ of retained external vertices.
The algorithm will recover a list of possible adjustments
without guessing $U$.

Process the proper nodes $C$ from the root down.
\begin{enumerate}
\item Start a list $L_C$ of the $x\in U$ with $P_x\subseteq C$
that have not been assigned above $C$.
\item While $x\in L_C$ and $y\in U\setminus L_C$ satisfy either
of the following conditions, remove $x$ from $L_C$ and assign
$Q_x$ to the parent of $C$.
\[
  \bigl(N(y)\cap C=\varnothing\ \land\ xy\in E(G)\bigr)
   \quad\text{or}\quad
  \bigl(C\subseteq N(y)\ \land\ xy\notin E(G)\bigr).
\]
A vertex just removed may witness the next move at this node.
\item Continue to the descendants. At the end give every
unmoved vertex $x$ its first location $Q_x=P_x$.
\end{enumerate}
The expanded set at node $C$ is
\[
                  E_C=C\cup\{x\in U:Q_x\subseteq C\}.
\]

\begin{lemma}[Locations]\label{ori:promotion}
Between two expanded siblings $E_C,E_D$ we have the original
quotient adjacency and its uniform orientation. For each external
vertex $z$ outside $E_C$, a uniform adjacency on $C$ extends to
$E_C$, and all its contacts in $E_C$ have one direction at $z$.
For every fixed rate in $p+1$ we can offer $O_\epsilon(p+1)$
possible pairs $(x,Q_x)$ in total per branch, each with a
constant number of local sign choices. One branch includes all
the required pairs and signs for each feasible assignment.
\end{lemma}
\begin{proof}
The list at $C$ on stopping is precisely $E_C\setminus C$.
Thus uniform adjacencies extend by the stopping rule.
For the directions use induction down the tree and within
a node in order of moves. Original outsiders are covered by
Lemma~\ref{ori:homesigns} whenever they have a contact.
Those missing $C$ now miss every final insider too. A vertex
already removed at a higher node has a single side on its
contacts with the expanded set it left. This set contains
$E_C$.

Consider a move of $x$ witnessed by $y$. If $y$ misses $C$
and sees $x$, it misses every member of the final $E_C$.
Each edge from $x$ into $E_C$ then makes a wedge with $xy$.
If $y$ sees $C$ and misses $x$, then $y$ sees all of $E_C$
on one side by the preceding cases or an earlier move.
At each contact of $x$ the two edges to the nonadjacent
$x,y$ force the required sign. It is important to apply
this argument to the \emph{final} list. Between siblings,
each remaining insider already copied its own child's relations
to the other protected child on descent. The properties just
proved extend these to both enlarged children.

At a prime node use Lemma~\ref{ori:homesigns} for a vertex
at its first location. For a promoted vertex use the directed
copy property outside the child from which it moved, and one
sign inside that child. Include the quotient reversal in
the state and require consistency with the node's own choice.
At a parallel first location with more than one child touched,
the nonedges between children force all signs to agree.
With no contact there is no direction to record. A promoted
vertex can touch just its old child. At a series location at
most two protected children can be seen partially by $x$.
Otherwise a contact in the middle of three such children
could not face either way, by nonneighbors in the first and
last children. This test can already be made in $H+x$.
Record a sign at each partial child. The signs at the fully
seen children remain to be determined by the series order.

\step{Listing the final locations}
Use a retention bit $r_y$ and a bit $b_y$ per external
vertex declaring $Q_y\supsetneq P_y$.
For each $x$ list all mismatches $(C,y)$ along the ancestor
path of $P_x$, including $P_x$ if proper, highest node first.
Omit $y=x$. The adjacency mismatch is public for each
$(x,C,y)$. For a mismatching triple activate its record by
\[
     r_y[P_y\not\subseteq C]+ r_y b_y[P_y=C]\ne0 .
\]
The two terms are mutually exclusive. A strictly lower first
location cannot be uniform on $C$. With the true bits every
actual move has such a witness. Conversely each such witness
is outside the list by the end of processing $C$. Thus an
$x$ still inside then could not have a live mismatch there.
The highest live mismatch specifies the parent to use,
with a sentinel for the first location if none exists.
Apply Corollary~\ref{val:first} to these lists, whose entries
have activations of degree at most two in $O(p+1)$ bits.
Include the sentinel and expand the constant number of sign
choices. This proves the size and coverage assertions.
\end{proof}

The algorithm uses a one-hot choice for each external vertex,
including its deletion state. It can require the reported
location to implement the first live mismatch by checking the
chosen witness and forbidding earlier ones. Alternatively
it suffices to retain the enumerated locations. We use them
only for coverage. The reconstruction below checks actual
adjacencies and directions and does not rely on uniqueness
of a solution of the equations for the bits $b_y$.

\section{Folding the modular tree}\label{ori:fold}

Mark the root, all candidate locations and their least common
ancestors. The number of marks is $O_\epsilon(p+1)$ because
every additional branching node has at least two children
in the tree connecting the candidate locations. Membership
of a name in $E_C$, as well as its absence from $E_C$, has
a single-state certificate. In particular no variable is
needed per pair of a name and an ancestor. For each pair
of children test the actual expanded adjacency against
the quotient. Enforce the same extension for each external
uniform adjacency. These tests forbid bounded tuples of
states.

Call the names assigned at a node its local vertices. A local
vertex is \emph{partial} on a child when it sees some but
not all of its members. It sends its one-sided row, with the
chosen sign, to that child. The subproblem at $C$ asks for
one transitive orientation of $E_C$ satisfying all rows
inherited from above. Their incidences are the real adjacencies
to their originating names. Their signs are fixed in the
originating state, which includes the quotient sign when
necessary. Each row restricts to the descendants. An incoming
row uniform on a protected child must be uniform there also
on the assigned names. This is one of the earlier physical
tests. A single state can thus specify rows at arbitrarily
many descendants, with at most one such row per originating
vertex at each node. Two incoming rows need no comparison
here. The original vertices giving those rows are compared
at the earlier of their two locations, or at their common
location.

\begin{lemma}[A fixed region]\label{ori:static}
On a fixed transitively orientable graph, simultaneous feasibility
of a collection of one-sided rows is equivalent to feasibility
of each singleton and each pair. These conditions can be
checked in polynomial time.
\end{lemma}
\begin{proof}
For a vertex $w$ below its contacts, its neighbors must
form an upset. That is, if $u$ is a neighbor and $u<v$,
then $v$ is a neighbor. For $w$ above its contacts they
form a downset, whose complement is an upset. Thus we may
view every requirement as an upset. A pair of adjacent vertices with different
memberships fixes an arc from zero to one. At each prime
quotient there are two reversal options. If neither is
allowed, one or two rows already witness this. At a series
node a direction from child $C$ to child $D$ forced by any
row means that every cross pair is nondecreasing in this
direction for every row. Otherwise the two rows or a single
one would be inconsistent. At least one pair increases
strictly for one row. For a child $C$ define
\[
      \phi(C)=\frac1{|C|}\sum_{v\in C}\sum_{R\text{ required upset}}
                                             [v\in R].
\]
The pointwise inequalities give $\phi(C)<\phi(D)$ on every
forced comparison from $C$ to $D$, since at least one is
strict. Sort by these means. Together with the allowable prime orientations this
gives an orientation satisfying all pins. The same procedure
with direct verification tests any one or two rows.
\end{proof}

\paragraph{No variable for a long chain.}
A child region with no lower mark is static. Use
Lemma~\ref{ori:static} and forbid the activation of each
infeasible singleton or pair. Otherwise let $U$ be an
unmarked child with next lower mark $B$. The next mark
is unique by closure under least common ancestors. All
its possible assigned external vertices lie in $E_B$.
Choose $b\in B$. In the upper graph on $(U\setminus B)\cup\{b\}$
keep each incoming row on $U\setminus B$ and give it a
separate variant at $b$ for every value that occurs in $E_B$.
Use as guard the row activation and the presence of a
physical witness for the value. Test the upper region by
Lemma~\ref{ori:static} and pass the original rows to $B$.
Require every assigned member of $E_B$ to have $b$'s adjacency
to $U\setminus B$.

On a true orientation every name assigned in $B$ or below
descended at least to $B$. It copies the directed relations
of $b$ to the upper region, so the same upper orientation
passes every variant. Conversely substitute the certified
order on $E_B$ at $b$. Every cross comparison is correct
and monotone since the actual value used there had a variant
at the pivot. This justifies the whole unmarked segment.

\paragraph{Marked nodes other than series nodes.}
At a leaf make a small graph of its protected vertex and
its possible local vertices. At a marked prime or parallel
node make the graph of the local states only, with one
optional vertex per state and the actual edges between
different names. Impose equality of presence with the state
variable. Use one reversal bit for a prime quotient. At
these nodes every local contact with an expanded child
has a sign readable from the state. For each possible child
member add a row on the small graph for its actual relation
to all the local vertices. A protected member is always
present and the state of an assigned vertex activates
its occurrence. Restrict inherited rows to this graph too.

These row tests check triples with two locals and one child
member. A triple with one local and members of two different
children has three directly readable relations. Check it,
together with monotonicity of each incoming row on interchild
and local-to-child arcs. For two members of the same child
and one local, the relevant test is exactly the signed row
sent to that child, or a uniform adjacency. Triples in three
children use the quotient. This exhausts the possibilities.
The total size of these small graphs is linear in the number
of marks and possible states. At a complete join, however,
the direction of a full contact depends on an as yet unknown
order of the children.
\section{A complete join of unbounded order}\label{ori:series}

We finish the proof of Theorem~\ref{ori:prescribed}.
In this section the children at a marked series node are
called positions. Each protected child is co-connected.
On a true solution all the expanded positions form complete
joins in a linear order inherited from the protected quotient.
We must choose these orders simultaneously with all the earlier
states. Both the total number of positions and the sum of the
numbers of incoming rows may be arbitrarily large.
We reduce them in two stages. First keep a few children,
recording enough information to insert all others in order.
Then choose a few actual members of each retained child to
represent its adjacencies. The first selection is across
children. The second counts occurrences of individual
vertices, including occurrences at several ancestors.

\paragraph{The rank calculation we need.}
At different nodes a single variable can activate many
columns. We apply Corollary~\ref{filt:rank} to one matrix
containing all nodes as disjoint blocks. The algorithm keeps
a row basis after restricting the columns and forbids the
omitted activations. This row basis still spans after all
further restrictions of the columns. The matrix is binary,
even though the activation polynomials are given over
the rationals.

\subsection{Which positions have to be kept?}\label{ori:hardpos}

Call a position distinguished if its subtree contains a mark
or some possible local vertex at this node sees it partially.
All others are passive. The total number of distinguished
positions is linear in the number of marks and possible
states. Indeed the first type contributes at most the number
of edges in the tree compressed to the marks and the second
type contributes at most two per local state. For the next
argument use one object per possible local state and a protected
representative per distinguished position. Let $M$ be the
total number of objects across all nodes. Thus $M=O_\epsilon(p+1)$.

\paragraph{A sample shared across the tree.}
Select the true retained external states independently with
probability $1/H_0$ for a large fixed constant $H_0$. The
algorithm enumerates subsets of at most $\lceil4p/H_0\rceil$
of the possible states and requires them present. Once the
earlier linear bound is fixed, the log of the number of choices
is $O_\epsilon((1+p/H_0)\log(2H_0)+\log(p+2))$.
The selected states give incoming rows at all the nodes where
they apply.

For an object $x$ let $\sigma(x)$ be its vector of
adjacencies to the sampled incoming rows at this node.
Call a passive position $U$ unresolved if
\[
       \exists x\text{ among the objects of this node}\quad
                 \forall v\in U,\quad\sigma(x)=\sigma(v).
\]
The quantifier over $x$ is outside the one over members
of $U$. Choose one
matching object for each such position. Even a candidate
local state that will be absent is a legitimate comparison
for this purpose. Call the remaining passive positions resolved.

\begin{lemma}[Few different profiles at unresolved positions]\label{ori:profilecount}
On a covering sample the unresolved positions have
$O(M(H_0+1))$ different active profiles, counted separately
at each node. The profile records, for each incoming row
and each local vertex present, whether some and whether all
protected members of the position miss it.
\end{lemma}
\begin{proof}
Use the true order of the complete join. For an incoming
one-sided row its binary adjacency changes monotonically.
It can be mixed within at most one position. Include a
prohibition on an incoming row mixed at two positions.
At the node, trace the vectors of incoming bits in order,
changing the coordinates that vary inside a position one
at a time. Do the same for changes between positions.
Ignore repetitions. Each coordinate flips at most once.
Thus the Hamming distance between two step vectors equals
the number of steps separating them.

For a fixed object at most $2j+1$ step vectors can lie within
Hamming distance $j$ of its profile. The probability of
matching a vector at distance $j$ on the sample is at most
$(1-1/H_0)^j$, since at this node distinct active rows have
different originating states. If $a_j$ counts vectors in that
ball and $z=1-1/H_0$, the expected number of matches is at most
\[
      (1-z)\sum_{j\ge0} a_j z^j
      \le (1-z)\sum_{j\ge0}(2j+1)z^j=O(H_0).
\]
The equality to $O(H_0)$ follows from $1-z=1/H_0$ and
$\sum_{j\ge0}jz^j=z/(1-z)^2$. For a matched position even
its internal steps match, since
none of the changing coordinates there could have been sampled.
This charges every mixed incidence of an unresolved position
and all different unmixed vectors, with repetitions of an
unmixed vector forming one run. Summing over objects and using
Markov's inequality, some enumerated sample has these bounds
and the asserted sample size. We used no independence between
the different nodes.

A passive position is uniform to every possible local.
The positions missed by a present local form an interval.
Indeed if that local saw a position strictly between two
missed positions, either direction of a contact there would
force a missing edge. These intervals split the runs in at
most twice the number of local vertices additional places.
This proves the bound including the local indicators.
\end{proof}

\paragraph{Keeping one actual occurrence of each profile.}
Over the unresolved positions of each node form a binary
matrix with one row per position. Use as columns a constant,
the separate indicators of the lemma for every possible
originating or local state, and all products of two indicators.
A column is active when the one or two states used in it
are active. Use separate blocks for different nodes in a
single block diagonal matrix. The constant is always active.
Even though a state can occur at many nodes, a column guard
uses at most two Boolean variables. By Lemma~\ref{ori:profilecount}
the rank after true activation is $O(M(H_0+1))$. Apply
Corollary~\ref{filt:rank} and keep a row basis on the admitted
columns. Retain its actual positions.

Forbid any three active indicators at a node that realize all
eight patterns on the original unresolved positions. Three
intervals can have at most six changes and therefore at most
seven patterns. The two indicators of an incoming row are
end intervals, so these prohibitions are necessary.

For each node, restrict to the live indicators. By
Lemma~\ref{filt:profiles}, degree two suffices to distinguish
every realized pattern on these columns. The admitted submatrix
contains all its products through degree two, since both
factors of each such product are active.

Projection of the chosen row basis still
spans, so each omitted position has an actual retained
position at the same node of identical active profile.
These two distinct positions cannot be mixed on an active
incoming row since that row would be mixed twice. Neither
position contains an assigned external vertex, since that
would make it distinguished. Their contacts to incoming
rows and local vertices are uniform and identical. We will insert the omitted
positions next to their retained representative.

\subsection{Sampling members of retained positions}\label{ori:donors}

Retain the distinguished positions and the unresolved
positions just selected. At each retained $C$ form a vector
space with one constant coordinate and one coordinate per
possible local state partial on $C$. Take their direct sum.
If $\mathcal A_C$ is the set of possible local states
partial on $C$, the total dimension satisfies
\[
           D=\sum_{C\text{ retained}}(1+|\mathcal A_C|)
                        =O_\epsilon(p+1)
\]
by the two-child bound in the proof of Lemma~\ref{ori:promotion}.
A member $v$ of $E_C$ has row
$(1,([vx\in E(G)])_{x\in\mathcal A_C})$ in block $C$ and
zero elsewhere. Here $x$ denotes the vertex of the state. A protected row is permanent. A possible
assigned member supplies its row under its own state flag
in \emph{each} relevant ancestral block.

Keep a basis of actual permanent rows. Process each possible
state flag once. Compute a basis of its rows modulo the current
permanent span. If the rank increment is at most a large
constant $b$, keep this basis conditional on its flag. Do
not put it into the permanent span. For a larger increment
either disable the flag or commit to it and add the basis
permanently. There are at most $D/b$ large commitments.
Their positions in the linear sequence determine the
branch, since all other large decisions are negative.
Thus the binomial bound gives an arbitrarily small rate
as $b$ increases. The total retained count is at most $D$
plus $b$ times the number of flags, with one additional
fixed protected member per retained position.

\paragraph{What the chosen rows preserve.}
For every satisfying assignment the retained live rows
span all live rows. This follows at the time each flag is
processed, since the permanent span can only grow.
Inside each block a value of a single adjacency bit that
occurs anywhere has an actual retained witness. Use its
coordinate or the sum with the constant coordinate.
Likewise if two columns differ anywhere, their sum over
$\mathbb F_2$ is nonzero on some row and therefore on a
retained row. We require one witness for a bit or for a
difference of bits. We need not preserve every pair pattern. We call the retained occurrences donors.
A donor is an occurrence at a position and does not incur
a second deletion cost.

\subsection{A graph that records the order of the joins}
\label{ori:markers}

Make a graph of the possible local states and the donors
at this node, with their status bits. Forget the edges between
members of the same position. Keep all joins between positions,
the actual edges of the local vertices and their actual contacts
with donors. In each retained position adjoin a path
$a,u,v,b$ missing its own donors and completely joined to
the other positions. For a local vertex $x$ at a partial position, the
tag \emph{below} requests $x<y$ on every contact $y$ there.
The tag \emph{above} requests $y<x$. Use the following
neighborhoods on the path.
\[
 \begin{array}{ll}
   \text{relation of $x$ to the position}&N(x)\cap\{a,u,v,b\}\\ \hline
   \text{no contact}&\varnothing\\
   \text{complete}&\{a,u,v,b\}\\
   \text{partial, below}&\{a\}\\
   \text{partial, above}&\{b\}.
 \end{array}
\]

\begin{center}
\begin{tikzpicture}[x=1.03cm,y=.8cm,>=stealth,
    point/.style={circle,draw=ink,fill=white,inner sep=1.9pt}]
 \foreach \x/\a in {0/a,1.6/u,3.2/v,4.8/b}{
   \node[point] (\a) at (\x,0) {};
   \node[below=3pt] at (\a) {$\a$};}
 \draw[->,thick] (u)--(a);
 \draw[->,thick] (u)--(v);
 \draw[->,thick] (b)--(v);
 \node[point] (x) at (-1.45,1.06) {};
 \node[left=3pt] at (x) {$x$};
 \node[point] (y) at (6.25,1.06) {};
 \node[right=3pt] at (y) {$y$};
 \draw[->,thick,ocean] (x)--(a);
 \draw[->,thick,ocean] (b)--(y);
 \foreach \k/\i in {d/1.4,e/2.4,f/3.4}{
  \node[point,fill=ocean,draw=ocean] (\k) at (\i,1.8) {};}
 \draw[->,ocean] (x)--(d);
 \draw[->,ocean] (x)--(e);
 \draw[->,ocean] (e)--(y);
 \draw[->,ocean] (f)--(y);
 \node[anchor=west,align=left,font=\small,text=dim] at (7.38,1.1)
 {The donors are independent.\\The path fixes which contacts\\point the same way.};
\end{tikzpicture}
\end{center}
In this example $x$ is below and $y$ above the common donor.
The comparison $x<y$ is then required. The drawing shows
only edges incident with the position.

For two partial locals at one position include two further
physical tests, also on members that were not kept as donors.
\begin{enumerate}
\item If they are nonadjacent and oppositely tagged, forbid
a common live neighbor there.
\item If they are adjacent and equally tagged, forbid two
live members realizing opposite asymmetries of their adjacency
to the pair.
\end{enumerate}
The first condition prevents an unclosed two-step chain.
For the second, each asymmetry forces a direction of the
local edge by a wedge and opposite asymmetries require opposite
directions.

Give each incoming one-sided row its true signed trits on
the locals and donors. Extend a uniform row constantly over
the path, and a mixed row by the same endpoint rule as a
partial local, using its absolute sign. When an incoming
row and a local are both partial at $C$, check monotonicity
of this row on every actual edge of the local into $E_C$
in its declared direction. These checks use only the two
originating states and the presence of the actual member.

\paragraph{Why the path works.}
On a true orientation, deleting the internal edges of each
position leaves a transitive orientation. No local can be
between two contacts of a single position. Each incoming row
individually still extends that orientation for the same
reason. Insert the markers with
\[
                  u\to a,\qquad u\to v,\qquad b\to v.
\]
Each partial name extends by its designated endpoint with
the indicated sign. Two partial names of opposite tags with
an edge must compare from below to above. An edge in reverse
would put a contact of the upper name below the lower name,
contrary to its single side. Two names of equal tag at a
marker meet it on the same side. With a uniform name we
can replace the marker in the triple by a real member giving
the required incidence of the other name. In different positions
the choices can be made separately because their join is
uniform. A partial name with two sites of its own position
passes by the independent donors and the directions at
the one endpoint it sees. This checks every new triple,
also with one incoming row considered as a vertex.

Conversely the path must alternate. Each partial spoke
agrees with its endpoint direction by wedges through the
local and its donors. Thus all partial tags at a position
hold up to one common reversal. A mixed incoming row fixes
the absolute direction by its prescribed incidence at the
endpoint. All comparisons between positions and the
directions of full contacts are uniform since a position
including its markers is co-connected.

Consider two locals and a missing real member. With at most
one partial local, a single-bit donor has both required
incidences. For opposite tags, a common contact requires
the edge from below to above, enforced by the first test
and the path. When just one contact is present, that edge
direction already prevents a chain through the other local.
For equal tags on an edge, any asymmetry has a donor with
a difference, and the second test ensures the difference
is in the required direction. Common contacts have the
same sign. This accounts for the triples with two locals.
For an incoming row the explicit test handles two partial
incidences. If the row or local is uniform, individual
donors or the two extrema on the path suffice. Between
different positions both extrema of a row are represented
on the paths. Hence their comparison also checks the
missing members.

\subsection{Inserting the remaining children}\label{ori:insert}

For a resolved position $U$, a sampled row distinguishes
some member of $U$ from each object used in the sample
comparison. Against a local uniform to $U$ with a contact,
the comparison is forced by monotonicity along that edge.
Against a distinguished position use its representative.
Against a retained unresolved position use its matching
object, since every member matches on the sampled rows.
The resulting comparison holds throughout the join.
When the local has no contact, the trit is one. In this
way the trits of $U$ on the entire small graph are readable
without guessing an order. Insert them as one additional
row. The inferred sign towards an absent local is immaterial.

For every incoming row test both of its actual extrema in
$U$ against the trit at every comparable displayed vertex.
For a pair of resolved positions $U,V$ allow $U<V$ only
if both of the following requirements hold.
\begin{enumerate}
\item The trits of the positions with respect to each
live displayed vertex are nondecreasing in that direction.
\item For each active incoming row, its maximum trit on
$U$ is at most its minimum trit on $V$.
\end{enumerate}
Forbid pairs of witnesses ruling out both directions.
These tests use bounded tuples of states. They give one
order of all the resolved positions simultaneously. Associate
with a position its range of values in each comparison,
a singleton for a displayed vertex. Let $[l_c(U),r_c(U)]$ be the range at position $U$
for comparison $c$. The allowed direction $U<V$ requires
$r_c(U)\le l_c(V)$ for every $c$. Hence for
\[
                 \phi(U)=\sum_c(l_c(U)+r_c(U))
\]
we have $\phi(U)\le\phi(V)$, with equality only when all
corresponding ranges are identical singletons. If only one
direction is allowed, its inequality is strict. Sort by
$\phi$, breaking ties arbitrarily. This provides the order in reconstruction
without storing a variable per position.

The coordinate for one resolved position has checked its
triples with two displayed vertices. The pair inequalities
handle two resolved positions and a displayed vertex.
For a missing donor at a retained position the resolved
position compares uniformly with the entire position.
A real donor witnesses the required individual incidence
to any one local. This verifies these triples as well.

Finally substitute the certified oriented children for
their positions. If the path for a retained position chose
the reverse of the indicated partial signs, reverse its
entire child orientation. Every incoming row there is
uniform, since a mixed row would have fixed the path.
The reversal therefore preserves the incoming requirements
and aligns all local signs at once. With two members of
one child, an outside vertex uses either a uniform join
or the one-sided row already checked inside. A resolved
child has no local partial contact. Each omitted unresolved
child can be joined next to its retained representative
of identical active profile. All these contacts are uniform,
so replacing the representative by the corresponding
complete join preserves the comparison tests.

\begin{proof}[Conclusion of Theorem~\ref{ori:prescribed}]
Take the disjoint union of the small graphs at the marked
nodes. Each additional row has nonedge trits outside its
own graph. The number of possible vertices, including donors
and markers, and the number of control bits are
$O_\epsilon(p+1)$. A local state records the quotient
reversal when needed, so incidences at a marker are fixed
on each concrete state copy. Each restricted incoming row
has just one origin state. A member assigned to a descendant
can occur as a donor at many ancestors, but the basis argument
counts all such occurrences together. All promotion choices,
state commitments, status equalities and degree and rank
restrictions are on the same controls. Impose one-hot
requirements by linear-size counters.

Apply Lemma~\ref{ori:small} to this union. On a true
orientation the placement, sample and basis choices on a
covering branch give accepted tests. Conversely an accepted
assignment determines a placement of each original survivor
once. The construction in Section~\ref{ori:fold} and the
complete-join argument reconstruct the orders from the
leaves upwards, respecting every inherited signed row.
The resulting orientation is on the actual $G-X$.

The number of times an arbitrarily small fixed rate is
needed is absolute. Choose them successively, reducing
each to account for the linear factor obtained in preceding
steps. All other enumerations in the construction take
polynomial time per branch with a common input exponent.
This proves~\eqref{ori:allx}.
\end{proof}
\clearpage
\unit{switches}{Two obstruction families and their geometry}
\section{Changing coordinates without changing the deletion set}
\label{ori:root}

We now turn to finding a list. We will use several different
graphs on the same names. The reason is that a large minimal
obstruction has a particularly simple description after a
suitable change of coordinates. We first make precise which
changes preserve the predicate.

Switching at a set of vertices toggles all adjacencies across
the corresponding cut. Write $\mathcal W$ for the hereditary
class of graphs that can be switched to a comparability graph.
A graph will be called comparable if it admits a transitive
orientation. For a graph $G$ and $x\in V(G)$ put
\[
             J_x(G)(u,v)=G(x,u)\oplus G(x,v)\oplus G(u,v)
                  \qquad(u,v\ne x,\ u\ne v),
\]
where $G(u,v)=[uv\in E(G)]$ and $\oplus$ is addition
modulo two. We call $J_x(G)$ the graph \emph{derived at $x$}.
It is the graph off $x$ after switching at $N_G(x)$, which
isolates $x$. For every $X\subseteq V(G)\setminus\{x\}$,
\[
                   J_x(G-X)=J_x(G)-X .
\]
This is why a root must survive any comparison made in its
derived graph.

\begin{lemma}[Changing the root]\label{ori:reroot}
For any choice of $x$, we have $G\in\mathcal W$ if and
only if $J_x(G)$ is comparable. In particular, adding one
protected isolated vertex $o$ turns comparability deletion
exactly into deletion to $\mathcal W$.
\end{lemma}
\begin{proof}
Represent an orientation by the skew table $c(u,v)$ with
entries $1,-1,0$ according as $uv$ points forward, backward,
or is absent. Its circulation is
\[
           \tau(u,v,w)=c(u,v)+c(v,w)+c(w,u).
\]
Writing $e(u,v,w)$ for the number of edges on the triple,
the transitivity test is
\[
        |\tau(u,v,w)|=e(u,v,w)\bmod 2
                         \quad\text{for every triple }u,v,w .
\] On two edges this excludes an unclosed directed
two-step path. On three it excludes a cyclic triangle.
Switching preserves triple parity. If a switch of $G$ admits
such an orientation, set $c_x(u,v)=\tau(x,u,v)$ off $x$.
It has the right support and values for $J_x(G)$, and
\begin{equation}\label{ori:telescoping}
           c_x(u,v)+c_x(v,w)+c_x(w,u)=\tau(u,v,w)
\end{equation}
by cancellation. This proves transitivity. The converse
uses the switch isolating $x$. With the additional isolate
as root we recover the exact original graph.
\end{proof}

A \emph{view} on a set of vertices is a graph $J$ with
\begin{equation}\label{ori:view}
          J(u,v)=G(u,v)\oplus e\oplus s(u)\oplus s(v)
                       \qquad (u\ne v).
\end{equation}
The bit $e$ selects the positive ($0$) or negative ($1$)
polarity, and $s$ gives the switch up to simultaneous
complementation. In this section polarity is relative to
the graph being tested for $\mathcal W$. For a permutation
instance there are \emph{two} such tests, on $G+o$ and
$\overline G+o$ with the isolate added after taking the
complement. On real vertices we will also group views by
their polarity relative to the original input.

\begin{lemma}[Three anchors]\label{ori:anchor}
Three vertices determine a unique view in which they are
independent and every other vertex sees at most one of them.
If a graph in $\mathcal W$ is written in this view with
positive polarity, the view is comparable. The same assertion
holds on every restriction keeping the three anchors.
\end{lemma}
\begin{proof}
For anchors $A=\{a,b,c\}$ choose
$e=G(a,b)\oplus G(a,c)\oplus G(b,c)$ so that the triple
has even parity after complementation if required. Fix $s(a)=0$
and put $s(u)=G(a,u)\oplus e$ for $u=b,c$. This gives an
independent triple. At every $v\notin A$ set
\[
      s(v)=\operatorname{maj}\{G(v,u)\oplus e\oplus s(u):u\in A\}.
\]
Here the majority counts all three entries with multiplicity.
At most one adjacency to $A$ is now present. This choice is
forced, up to complementing all switch bits at once.

For the second assertion take the circulations of a comparable
switch. They have the required magnitudes on the present
view. Changing the skew table by $c(u,v)\mapsto
c(u,v)+f(v)-f(u)$ leaves all circulations unchanged. Choose
$f$ at the three anchors to make all their pair values zero,
possible because the triple sum is zero. For each remaining
vertex zero its value to one missed anchor. Its value to any
other missed anchor is then also zero by the even triple.
Two vertices have a common missed anchor, using one of the
other anchors for a pair incident with an anchor. Their value
is the circulation with that anchor, of the required absolute
value. The triangle test of Lemma~\ref{ori:reroot} now gives
transitivity. Restricting the construction proves the last
assertion.
\end{proof}

We say an edge pair forms a wedge when the two edges meet
and their other ends are distinct nonneighbors. At their
common end they must both point in or both point out.
Along a walk in which every turn is a wedge, directions
therefore alternate.

\begin{lemma}[The two long obstructions]\label{ori:long}
A vertex-minimal graph outside $\mathcal W$ on more than
$16$ vertices has one of the following descriptions.
\begin{enumerate}
\item A positive view is an induced odd cycle.
\item A negative view is an induced cycle with one additional
isolated vertex, called its top.
\end{enumerate}
Conversely, a positive odd cycle of length at least nine
and a negative cycle of length at least six with an isolated
top each witness failure.
\end{lemma}
\begin{proof}
On an odd cycle of length $l\ge9$, derive at a cycle vertex.
We obtain an even-order path $v_1,\ldots,v_q$ with $q=l-3$,
and two nonadjacent centers $x,y$ missing respectively only
$v_q,v_1$ on the path. Orient $v_1\to v_2$, reversing the
orientation if necessary. Alternation gives
$v_{q-1}\to v_q$. The wedges at $v_2$ force
$y\to v_2$ and then $x\to v_2$. Since $v_2$ misses
$v_{q-1}$ we have $x\to v_{q-1}$, contradicting the
missing edge $xv_q$. For the negative form, derive on
the original polarity at the top. The result is the
complement of a hole of length at least six. The hole
has an asteroidal triple, so its complement is not
comparable~\cite[Theorem~4.15]{JK}.

For exhaustion, isolate one vertex $x$ of a minimal failure
by switching. The graph $D$ off it is a minimal ordinary
noncomparability obstruction by Lemma~\ref{ori:reroot}.
Also $D\in\mathcal W$ by removing $x$. We give the case
check using the obstruction descriptions of Gallai as
presented in~\cite[Definitions~4.8 and~4.16, Theorems~4.9,
4.15 and~4.17]{JK}. The bounded exceptions there have
already been excluded by the order bound.

An odd hole cannot be $D$ by the preceding argument.
The remaining sparse families have the following descriptions
on a path $v_1,\ldots,v_q$. In $\Gamma_2$ one center sees
all but the ends and $q$ is even. In $\Gamma_3,\Gamma_4$
two centers miss opposite ends, each seeing every other
path vertex. The centers are nonadjacent with $q$ even,
or adjacent with $q$ odd, respectively. These are obtained
in the notation of Definition~4.16 by taking the centers
$a_0$, then $a_0,b_1$, then $a_0,a_1$. Switching the centers
in $\Gamma_2$ and $\Gamma_4$ gives an odd hole, so $D$ could
not belong to $\mathcal W$. In $\Gamma_3$ the switch gives
a path ending in the centers, and $x$ now joins just the
ends, closing an odd cycle.

If $\overline D$ contains an asteroidal triple, minimality
makes it a minimal witness. A long hole gives the second
form directly, by complementing and switching at $x$ to
make it isolated. For a large path witness the top sees
only the centers. In the sparse complement, switching the
single center, or both adjacent centers, produces a cycle
and an isolated top. In $D$, switching that now universal
top would therefore give the already forbidden complement
cycle with an isolate. For the two nonadjacent centers
the sparse switch instead leaves a path ending in the
centers and an isolated top. Include $x$ in this calculation.
It started universal in the complement. After the center
switch it sees the interior of this path and the top,
and misses the two ends. Switching $x$ closes the cycle
and isolates the top. This is the second form.
\end{proof}

Call the cycle in either description the \emph{rim}. If
three of its vertices have pairwise cyclic distance at least
three edges, they are independent and no other vertex of the
obstruction sees two of them. Thus Lemma~\ref{ori:anchor}
recovers this precise view on the obstruction, and extends
it to the rest of the input. Even if the original support is
known only as a set, trying all triples and testing the two
descriptions recovers the cyclic order in polynomial time.

\subsection{Finding a cheapest obstruction}\label{ori:minimum}

\begin{lemma}[A cheapest obstruction to switching]\label{ori:oracle}
For nonnegative integral vertex costs of polynomial bit
length we can find a minimum-cost induced subgraph outside
$\mathcal W$, breaking ties by order, or certify that
there is none, in deterministic polynomial time.
\end{lemma}
\begin{proof}
Let $c$ be the prices and use $c'(v)=(n+1)c(v)+1$ to
break ties by the number of vertices. Write $\gamma(H)$
for the minimum $c'$-cost of a vertex set inducing a graph
that is not comparable, with value infinity if none exists.
By Lemma~\ref{ori:reroot} and restriction at a surviving root,
\[
   \min_{U:\,G[U]\notin\mathcal W} c'(U)=
               \min_{x\in V(G)}\bigl(c'(x)+\gamma(J_x(G))\bigr).
\]
We explain how to compute each ordinary minimum on the right.
The empty graph needs no test.

Check bounded ordinary exceptions directly. For an asteroidal
triple in the complement use the large witnesses in the proof
of Lemma~\ref{ori:long}. Two of the three avoiding paths can
be taken to have length at most three. This also holds on a
hole of length at least six by choosing one vertex and the
two vertices at distance two in opposite directions. Guess
the triple and both short paths. Verify independence and
avoidance of the opposite closed neighborhood. Complete with
a cheapest third path avoiding the closed neighborhood of the
opposite vertex, giving already paid sites cost zero. Every
accepted union contains an asteroidal triple in the complement.
A true large minimal witness supplies a trial of its cost.

For an odd hole use the ordered edges of the derived graph
$D$. The transitions in the auxiliary digraph are
\[
       (u,v,i)\longrightarrow(v,w,1-i)
           \quad\text{if }vw\in E(D),\ w\notin N_D[u] .
\]
For each directed edge $(u,v)$ find a shortest path from
$(u,v,0)$ to $(u,v,1)$, assigning the transition price
$c'(w)$. The appended vertices include the return to the
starting edge. One traversal of a simple odd hole charges
each of its vertices once. A closed odd walk of this kind
contradicts alternation, even with repetitions.

For the other sparse families guess the centers and the four
end sites $v_1,v_2,v_{q-1},v_q$. In addition to the end
edges $v_1v_2,v_{q-1}v_q$, test the following chains of
intermediate edges, requiring consecutive edges of the whole
chain to form wedges.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Centers & Intermediate edges in order\\
\midrule
Single $x$ & $v_2x,\ xv_{q-1}$\\
$x,y$ nonadjacent & $v_2y,\ v_2x,\ xv_{q-1}$\\
$x,y$ adjacent & $v_2y,\ yv_q,\ yx,\ xv_1,\ xv_{q-1}$\\
\bottomrule
\end{tabular}
\end{center}
The signs at $v_2,v_{q-1}$ on the two end edges are forced
equal in the first two cases and opposite in the third.
Find a cheapest walk from the first ordered edge to the last
one in the ordered-edge graph that forces the contrary
relation. Again one parity bit suffices. Pay the guessed
frame once and give its sites cost zero on the walk.
In each case the actual path in the obstruction has the
required parity. Every returned support fails by the
wedge implication, and its actual cost is at most the
walk charge. A true minimum supplies a trial attaining
that minimum. This proves both inequalities and the claimed
running time.
\end{proof}
\section{How far can an outside vertex reach?}
\label{ori:locality}

A long obstruction will sometimes have a large set of vertices
that were already present in a protected graph. Its ordinary
length would then be the wrong measure of distance. We count
only sites of weight one, permitting arbitrarily long runs
of weight zero. Write $N[Z]$ for the closed neighborhood of a
set. The trace on a rim of a set $Z$ consists of the rim
vertices in $N[Z]$. The cost of an arc is the number of
unit vertices on it. The circular distance of two positions
is the smaller arc cost, with endpoints included.

Give each vertex $v$ a weight $\omega(v)\in\{0,1\}$ and
write $\omega(S)=\sum_{v\in S}\omega(v)$. For a rim $C$ put
\[
       \operatorname{tr}_C(Z)=N[Z]\cap C,\qquad
       d_C(x,y)=\min\{\omega(P):P\text{ is an $x$--$y$ arc of }C\}.
\]
These are measured in the view being considered. In particular
$d_C$ includes both ends and may be zero for distinct vertices.
Choose a failure of $\mathcal W$ of minimum weight $\mu$,
breaking ties by minimum order.
When $\mu$ is large it is one of the two forms in
Lemma~\ref{ori:long}. Let $m$ be the weight on the rim, so
$\mu-1\le m\le\mu$. Use as anchors three unit rim vertices
a third of the way apart in the cyclic order of the unit
vertices, rounding to neighboring positions. Use the view
they determine on the \emph{entire} ambient graph. A bounded
shift of the anchors in this order is harmless when $m$
is sufficiently large. In particular one may avoid any
fixed number of forbidden anchor positions.

\begin{lemma}[Positive rim]\label{ori:positive-distance}
For $m\ge 10^4$ in the positive case, every single-site
trace fits in an arc of cost at most $40$. Two rim sites
joined by a path of inclusive cost $s$ in the view have
circular distance at most $s+400$.
\end{lemma}
\begin{proof}
\step{A single trace}
Say that a rim edge is a change for an outside vertex $x$
when $x$ sees just one end. Suppose there are two changes,
each with one seen and one missed end. Suppose the two open
arcs between the edges each contain at least twelve unit
positions. Join the two edges by the spokes from their seen
ends to $x$. These spokes form a wedge at $x$ and make
wedges with the respective rim edges. Thus they prescribe
a relation between the directions of the two edges.
The two rim routes prescribe opposite relations, by oddness.
Keep the disagreeing route, the two edges, $x$ and the
three normalizing anchors. The missing arc saves more than
the extra vertices cost. The resulting graph cannot pass
by Lemma~\ref{ori:anchor}, a contradiction.

Relative to one change, all changes therefore occur before
the thirteenth unit position in either direction, allowing
the two ends of a change edge. They lie in an arc of cost
at most $32$. The constant adjacency off this arc is zero,
since at least two anchors are there. The no-change case
has the same conclusion. Rim vertices themselves have
trace of order three. This proves the first assertion.

\step{A connecting path}
For the second assertion suppose both arc costs exceed $s+400$.
At each end take the arc through the sixtieth unit position
in each direction. They are disjoint and anticomplete,
and each intervening open gap has more than $s+200$ units.
Use a shortest path between the two arcs whose interior
is in the given connecting set. There are at least two
interior sites by the trace bound. The first sees some
but not all of the first arc. The second misses that entire
arc, by shortestness. At a change edge on the first arc
we may therefore attach the interior path, forming wedges
both there and at the first interior vertex. Do this also
at the other end. These wedges and the induced interior
path force a relation between the chosen two rim edges.
One rim route disagrees. Keeping it, the short connection
and the three anchors omits more than $s+200$ units at an
extra cost of at most $s+7$. This is the same contradiction.
\end{proof}

For the negative form denote its top by $z$ and the sparse
view by $J$. Switch at $N_J(z)$ and remove $z$, obtaining
a graph $B$. Then $\overline B$ is the graph derived at $z$ in the
original polarity. Indeed for distinct $u,v\ne z$,
\[
      B(u,v)=J(z,u)\oplus J(z,v)\oplus J(u,v)
                 =1\oplus J_z(G)(u,v).
\]
Each switch bit occurs twice. The rim is unchanged in $B$
since $z$ misses it in $J$.
Every induced subgraph of $B$ with noncomparable complement
has weight at least $m$, by adjoining $z$.

\begin{lemma}[Negative rim]\label{ori:negative-distance}
For $m\ge 10^5$ in the negative case, the entire component
of the rim in $J$ consists of the rim and vertices with
nonempty rim neighborhood. Its members have traces in arcs
of cost at most $40$. The top misses that component.
If $Z$ is a connected set in the component of cost at most
$s$ and $m>1000(s+2)$, its trace is contained in an arc
of cost at most $100(s+1)$. In the circular order of the
unit positions, map each vertex in the component to any
one of its contacts, using its own position on the rim.
Distances between images along an edge are at most $D=400$,
with zero-weight sites mapped to their cumulative rank.
\end{lemma}
\begin{proof}
\step{The three possible neighborhoods in $B$}
Suppose an outsider sees two rim sites
with at least ten unit positions in each intervening arc.
It sees every internal site of either arc at ordinary path
distance at least two from its ends. Indeed the arc together
with the outsider has weight less than $m$. In a transitive
orientation of the complement of the arc, comparisons over
distances at least two follow the path indices or their
reverse, as in Lemma~\ref{ori:generator}. A missed internal
site would be comparable to the outsider and strictly between
two sites incomparable to it. This is impossible. For an
end-neighbor that might still be missed, take two of the
now known contacts well inside the arcs on either side of
it and repeat. Thus an outsider is universal to the rim
or has its contacts in an arc of cost at most $30$ about
a first contact, or has none.

Call a site local if on the rim or having a short nonempty
trace in $B$. A universal site sees all local sites,
and a site with no contacts misses all local sites.
To prove this for a local outsider $v$, choose nonadjacent
rim vertices $a,b$ just beyond the trace, for example three
unit positions beyond on each side. They miss $v$.
If a universal $u$ misses $v$, then $a,u,b$ is a path
avoiding $N[v]$. From $v$ go to a contact and along the
short arcs to $a$ and $b$, each time avoiding the closed
neighborhood of the opposite end. This gives an asteroidal
triple on a set of weight less than $m$. If instead a
zero-contact site $u$ sees $v$, use the triple $a,b,u$.
The short rim arc avoids $N[u]$ and the other two routes
start with $u,v$. Both alternatives contradict the bound
on failures in $B$.

\step{Bounding the trace of a connected set}
We first prove the bound within the locals of $B$.
Add vertices of $Z$ in connected order and maintain an arc
of cost at most $100(s+1)$ containing the trace. When a
new vertex is added, the old arc and the new single-site
arc together leave a gap with more than $m/3$ unit positions
and no contacts. Take the gap between the corresponding
successive contacts, treating a singleton trace directly.
If the complementary arc already has cost at most $100(s+1)$
we are done with this step. Otherwise join the two gap ends
by a shortest path with interior in the connected set so far.
Neither end belongs to the set, since its neighbor into
the gap would then be a contact. The gap and this path form
an induced hole of length at least six. Its weight is less
than $m$, because the complementary arc omits more than
$s+2$ unit positions at extra cost at most $s$. The complement
of such a hole is not comparable. This proves the induction
even for connected sets with many weight-zero vertices.

\step{Switching back to $J$}
Every neighbor of $z$ in $J$ sees at least two of
the anchors in $B$, hence is universal to the rim there.
A nonneighbor of $z$ in $J$ cannot be universal in $B$.
Switching back therefore separates all the locals from
every other site. Their internal adjacencies do not change.
They form one component since each off-rim local touches it.
Apply the connected-set bound with $s\le2$ to obtain the
claimed displacement, with room for endpoint rounding.
\end{proof}

\paragraph{Ordinary order and local improvements.}
In the next construction we will store an obstruction whose
vertices need not all survive later operations. We specify
the properties needed at the time of storage. In ordinary
vertex count call a large obstruction \emph{regular} if it
has one of the forms of Lemma~\ref{ori:long} in the indicated
normalized view, adding any one or two host vertices to
its support gives no smaller failure, and in the positive
case ambient distances between rim vertices are at least
their ordinary cycle distances minus $400$. These conditions
can be tested in polynomial time by Lemma~\ref{ori:oracle}.
Every minimum-order failure of sufficiently large order
is regular. In the positive case a shortest path of $a$
edges has inclusive cost $a+1$ and the distance conclusion
subtracts the same endpoint correction.

If the addition tests pass, the single-site and two-site
conclusions of the preceding proofs hold on the full host
by applying them with those one or two added sites. Thus
in a regular view a ball of any fixed radius contains only
constantly many rim positions. In a positive view this
uses the distance test. In a negative view it follows by
adding the displacement bounds in the entire component.
If a positive view passes the addition tests but fails
the distance test, the proof of Lemma~\ref{ori:positive-distance}
gives a smaller failure using only the old rim and a geodesic
between two arcs. Use a shortest path in the full host
between the arcs in that proof, which is no longer than
the offending path. This describes an effective improvement
even if the original support was not globally minimum.

\paragraph{Selecting well-separated positions.}
Here is the particular consequence used in
Section~\ref{ori:discover}. Fix a radius $a$ and choose one
rim site $v$ in a ball that meets the rim. Every other rim
site in the ball is within graph distance $2a$ of $v$.
On a regular positive rim these sites lie within $2a+400$
steps of $v$ on the cycle. On a regular negative rim they
lie within $2aD$ steps, by following the two paths to the
center of the ball and using the displacement bound on
each edge. In this application all rim positions have unit
weight. Thus after excluding any fixed number of positions
we may greedily select any fixed number of rim sites with
pairwise graph distance greater than $a$, provided the
initial length threshold is sufficiently large. For $a=4$
a single outside site meets at most one of the selected
positions, even by paths of length at most two.
\clearpage
\unit{ordprep}{Making every small extension feasible}
\section{Preparing small extensions}\label{ori:tidy}

Fix the input of Theorem~\ref{ori:lists}. Call $M$ public
and the remaining sites private. One may put additional
vertices into the public set at the outset, counting them
in $|M|$. In particular, for the positive requirements we
apply Lemma~\ref{S:lem:positive} first and add an entire
offered list to $M$. On a covering choice the public members
of the hidden repair already meet every requirement.
We will preserve their deletion statuses. Enlarging the
modulator cannot destroy transitive orientability of the
private graph.

Use one protected isolated vertex $o$ in the private part,
with a separate copy of its incident nonedges in each of
the two possible tests. We continue to use $X$ for a
fixed feasible repair of size at most $k$ in the analysis.
A site put aside during the construction becomes public.
It has not been bought. A site held during a stage is one
we follow as a survivor of $X$. The algorithm is never
given $X$. Statements about a covering branch can use $X$,
while the time and size bounds must hold on every branch.

\begin{theorem}[Small extensions]\label{ori:prepare}
Fix $d_0\ge1$ and $\epsilon>0$. In deterministic time
$O_{\epsilon,d_0}(2^{\epsilon t}N^{c_{d_0}})$, where $t=k+|M|+1$,
one can produce a family of sets $P_0\supseteq M$, each of size
$O_{\epsilon,d_0}(t)$. For every feasible $X$ there is one
$P_0$ in this family such that, simultaneously for every required
polarity and every indicated $U$, the graph induced by
\[
              F_0\cup U,\qquad
              F_0=(V(G)\setminus P_0)\cup\{o\},\qquad
              U\subseteq P_0\setminus X,\quad |U|\le d_0,
\]
belongs to $\mathcal W$ in that test. In particular the real
vertices there admit a transitive orientation. No private
vertex is missing from this test, even one bought by $X$.
\end{theorem}

We prove the theorem for $d_0\ge2$, using the construction
for $2$ also when the requested bound is $1$. We will need
to compare two surviving public vertices at once.

\paragraph{Reduction to one round.}
Start a round with public set $P$, initially $M$. For each
required polarity separately we offer a set $Z$ to put aside.
Writing $H$ for the graph under test with its isolate, the
one-round assertion is
\begin{equation}\label{ori:round}
 \begin{aligned}
   F&=(V(G)\setminus(P\cup Z))\cup\{o\},\\
   H[F\cup U]&\in\mathcal W
      &&(U\subseteq P\setminus X,\ |U|\le d_0).
 \end{aligned}
\end{equation}
Thus $U$ ranges over the \emph{old} public sites. Take the union
of the two offers if both polarities are required. Restriction
preserves~\eqref{ori:round}. Begin the next round with the
enlarged public set.

Indeed, let $P^{(0)}=M$ and $P^{(r)}=P^{(r-1)}\cup Z_r$, where
$Z_r$ is the union added in round $r$. Put $P_0=P^{(d_0+1)}$.
Choose the offers following one fixed $X$. For a final query
$U$ at least one of the $d_0+1$ disjoint increments $Z_r$ misses
$U$. With $F^{(r)}=(V(G)\setminus P^{(r)})\cup\{o\}$,
\[
     F_0\cup U\ \subseteq\
     F^{(r)}\cup (U\cap P^{(r-1)}).
\]
This is a restriction of the test performed in that round.
The round budgets can be fixed in chronological order. Once
$k+|P|+1\le ct$ is known, use rate at most
$\epsilon/(2c(d_0+1))$ for each polarity. The resulting linear
size bound fixes the next constant $c$. All choices are made
before running the algorithm.

The main difficulty in one round is that shortening a
witness in one switched graph could expose a different
witness, possibly in another switch. We will maintain
a short list of switches that still suffices when the
private ground shrinks. We first give a counting argument
used both here and after the preparation.

\subsection{Projections between views}\label{ori:projections}

\begin{lemma}\label{ori:finiteproj}
For each $i$ in an $h$-element index set take a separate space
$L_i$ with points $p_i(j)\in L_i$ for all $j\ne i$. Use distances
satisfying the triangle inequality, allowing zero distance
between different points and infinite distances between components.
Write $d_i(j,l)$ for the distance from $p_i(j)$ to $p_i(l)$.
Suppose that for each triple of different indices at most
one of
\[
                        d_i(j,l),\quad d_j(i,l),\quad d_l(i,j)
\]
exceeds $D>0$. Then all these points in their respective
spaces are covered by at most $3(h-1)$ balls of radius $8D$
if $h\ge1$. The centers are among the given points.
\end{lemma}
\begin{proof}
Scale to $D=1$ and choose a root $r$. Keep all the points
of the root space and $p_i(r)$ in each other space as
centers. For each $j\ne r$ put
\[
                  A_j=\{i\ne r,j:d_i(r,j)>4\}.
\]
\step{Ordering the indices}
Within $A_j$ put $i<a$ when $d_i(r,a)>2$. This is a strict
total order. Indeed, if $d_i(r,a)\le2$ then $d_i(a,j)>2$,
so $d_a(i,j)\le1$ and $d_a(r,i)>3$. Conversely $i<a$
gives $d_a(r,i)\le1$, then $d_a(i,j)>3$ and $d_i(a,j)\le1$.
In particular $d_i(r,a)>3$. If also $a<b$, then $d_a(i,b)>2$,
hence $d_i(a,b)\le1$ and $d_i(r,b)>2$.

\step{Charging an uncovered point}
Points with $d_i(r,j)\le 8$ are covered from $p_i(r)$.
For $d_i(r,j)>8$ take the successor $u$ of $i$ in $A_j$
with $j$ appended. We have $d_i(u,j)\le1$ and $d_i(r,u)>7$.
Keep $p_i(u)$ and charge this center to $u$. The same $u$
cannot be charged in two different spaces $i,a$. Otherwise
both belong to $A_u$, say $i<a$ there. Consider the choice
for $i$ made in the list for $j$. If $u=j$ then $a$ intervenes.
If $u\ne j$, then $d_u(r,j)>4$ and $d_u(r,a)\le1$, giving
$d_a(u,j)\le1$. Thus $d_a(r,j)>6$ and $i<a<u$ in the list
for $j$, again impossible. Repeated charges in one space
use the same center. This adds at most $h-1$ balls.
\end{proof}

\begin{lemma}[Overlap of switches]\label{ori:pairs}
Consider views of the form~\eqref{ori:view}, possibly
on different induced grounds, each with a sample $R_i$
of sixteen vertices present in all grounds. In view $i$ the members of $R_i$
are pairwise at distance greater than four. For two distinct
views of the same polarity require that $s_i\oplus s_j$ take
both values on the intersection of all the grounds. Then one can choose
projections as in Lemma~\ref{ori:finiteproj} with $D=4$.
For each vertex $v$ common to the grounds of $i,j$,
\[
     \operatorname{dist}_i(v,p_i(j))\le2
       \quad\text{or}\quad
     \operatorname{dist}_j(v,p_j(i))\le2 .
\]
Here distances are measured on the individual grounds.
\end{lemma}
\begin{proof}
On their common ground put $\delta=s_i\oplus s_j$. For $v\ne w$
the two adjacency bits satisfy
\begin{equation}\label{ori:relative}
      J_i(v,w)\oplus J_j(v,w)
        =e_i\oplus e_j\oplus\delta(v)\oplus\delta(w).
\end{equation}
Let $\alpha_i,\alpha_j$
be its majorities on the corresponding samples. For
independent uniform $v\in R_i,w\in R_j$,
\[
        \delta(v)\oplus\delta(w)=e_i\oplus e_j
\]
except possibly at a coincidence or an edge of one of the
two views. Each exception has probability at most $1/16$. For example,
fixing $w$, at most one $v\in R_i$ sees $w$ in $J_i$.
With $w$ fixed, the error in predicting $\delta(v)$ by
$\delta(w)\oplus e_i\oplus e_j$ is at least the minority
fraction on $R_i$. Averaging and exchanging the roles gives
both minority fractions at most $3/16$. The two majorities must satisfy the
displayed relation, since otherwise the majority pairs alone
would exceed that error.

Let $E_i(j)$ be the common sites with $\delta$-value different
from $\alpha_i$. Every member of $E_i(j)$ sees in $i$
all but at most one of the majority members of $R_j$.
Indeed the pair toggles and it sees at most one in $j$.
In case of coincidence that site can be the one exception
since $R_j$ is independent in $j$. In particular $E_i(j)$
has diameter at most two in $i$, through the common sample.

For equal polarities the two minority shores are the same.
Take a distinguishing site there as both projections.
A site on the opposite shore has its edge to this site
in exactly one view. For opposite polarities the shores
are complementary. A majority member of $R_j$ is on the
$i$-minority shore and supplies $p_i(j)$, and conversely.
The diameter bound proves the assertion for every common
site, even if it was subsequently removed.

For a third index $l$, all but at most one point of $R_l$
lie within two of $p_i(l)$ in $i$, since at most one can
lie within two of $p_l(i)$ in $l$. Pick a point good both
for $i$ and for $j$. The pair assertion at this point implies
$d_i(j,l)\le4$ or $d_j(i,l)\le4$. Apply the argument in
all three ways.
\end{proof}

\begin{corollary}[Counting overlaps and components]\label{ori:overlaps}
Let $h$ be the number of views.
\begin{enumerate}
\item Suppose the hypotheses of Lemma~\ref{ori:pairs} hold. An obstruction is recorded at the creation
of each view. Suppose every radius-$34$ ball in that creation metric
meets its support in boundedly many sites. Count only sites
on the private grounds. Writing $S_i$ for the recorded private support and
$\nu(v)=|\{i:v\in S_i\}|$, we have
$\sum_{v:\nu(v)\ge2}\nu(v)=O(h)$.
\item For distinct switches up to complementation in one
polarity on a common ground $R$, we have
$\sum_i|\operatorname{cc}(J_i[R])|=O(h+|R|)$.
\end{enumerate}
\end{corollary}
\begin{proof}
For the first assertion mark the incidences
within two of any projection in their space. Lemma~\ref{ori:finiteproj}
covers them with $O(h)$ balls of radius $34$. At most one
incidence per repeated site is unmarked and at least one
is marked. This argument allows different private grounds
at different times.

For the second assertion, views with fewer than
sixteen components contribute at most fifteen each. In
the others take one point of each of sixteen components
as the sample. Only $O(h)$ components meet projections, since each covering ball lies in a component.
The others are disjoint as vertex sets even between views,
by Lemma~\ref{ori:pairs}. Sum the two polarities separately
when both are needed.
\end{proof}

The majority and diameter calculations alone need only
that every site see at most one member of each sample in
its own view. We shall also use these calculations for a
tentative sample at pairwise distance at least three.
\section{Finding the views before the repair is known}
\label{ori:discover}

Throughout one round, $F$ denotes the current private ground,
including $o$. It can only shrink. We maintain a set $K\subseteq F$
of vertices that we propose to keep, starting with $o$.
A query adds a set $U$ of at most $d_0$ public vertices.
There are polynomially many queries for fixed $d_0$. The
ones that matter for the coverage proof are those avoiding
$X$. During discovery a larger collection will be called
eligible. It is closed under taking subsets. The rule for
removing queries will be given below.

A stored type records a polarity and switch on $F$, up
to simultaneous complementation of the switch bits. It
retains a defining private triple and a private sample of
sixteen sites in $K$. In its own view the sample is sparse,
meaning that every private site sees at most one of its
members. Switches in a single polarity are distinguished
on $K$. In particular type $i$ has a key
\[
  \left(e_i,\ (s_i(x)\oplus s_i(o))_{x\in K}\right)
\]
that stays distinct on further restrictions retaining $K$.
At registration take well-spaced sample sites of
a regular rim. They may be chosen pairwise at distance
greater than four by the ball bound following
Lemma~\ref{ori:negative-distance}. The $d_0$ public sites
are avoided. In particular this is possible even if almost
every rim position is already in $K$.

For the duration of this construction count the vertices
of $F\setminus K$ as unit sites, all others as weight zero.
For a vertex set $A$ put $\mu(A)=|A\cap(F\setminus K)|$.
A failure is cheap if $\mu(A)\le T$, for
a sufficiently large constant $T$ depending only on $d_0$.
The oracle of Lemma~\ref{ori:oracle} detects this condition.
The next lemma concerns a query on which there is no cheap
failure.

\begin{lemma}[Discovery under restriction]\label{ori:newtype}
Suppose $H[F\cup U]$ has no cheap failure.
There is a polynomial procedure which either supplies a
regular obstruction in the current query with a new private
type, or guarantees the following. On any induced restriction
retaining $K$ and $U$, every regular obstruction, and every
failure minimizing unit weight and then order, has its
normalized private view equal to a listed type on the remaining
private sites. Use a normalizing triple of well-spaced private
rim sites, in ordinary order for the regular case and in
unit positions for the weighted minimum.
\end{lemma}
\begin{proof}
We use a witness consisting of a failing set $A$ and
one private vertex $\xi_i$ for each listed type $i$. Write
$J_i$ for the old view. For a constant $L$ independent of $T$
the required bounds are
\begin{equation}\label{ori:miss}
  |\{\xi_i:i\text{ listed}\}\setminus K|\le 17,\qquad
  \mu\bigl(A\setminus N_{J_i}(\xi_i)\bigr)\le L\quad\text{for each }i .
\end{equation}
The open neighborhood counts $\xi_i$ itself as a miss if it
belongs to $A\cap(F\setminus K)$. We prove three assertions.
A witness yields a new regular type, any new regular type
permits a polynomial search for a witness, and a violation
in any allowed restriction supplies such a witness on the
current ground.

\step{A vertex that excludes an old type}
Take a minimum-\emph{order} failure in
$H[A\cup K\cup U\cup\{\xi_i:i\text{ listed}\}]$. Call its normalized view
$J$. Its rim has more than $T-1$ unit sites. Compare a
well-spaced private sample on this rim to each old sample.
By the majority argument in Lemma~\ref{ori:pairs}, the
minority shore for $J$ of the relative switch has diameter
at most two through the old sample. It meets only a bounded
number of rim positions. The same holds for the trace
of $\xi_i$ in $J$. Among the more than $T-1$ unit positions
on the new rim at most $L+17$ miss $\xi_i$ in $J_i$. For equal polarities $\xi_i$ must lie on
this minority shore. Otherwise its old-view contacts on
the rim are confined to these two bounded sets, whereas it
sees almost all the unit positions there. For opposite
polarities it must instead be on the majority shore.
In particular the private switch differs from every listed
one in the same polarity, already on this minimization
ground. The argument uses the fact that $\xi_i$ is present
there even when it is not needed by the minimizing support.

This also resets the bound on the misses. Let $A_i$ be the minority shore relative to the new
sample and let $F'$ be the private sites on the minimization
ground. By~\eqref{ori:relative}, for $v\in F'\setminus
(A_i\cup N_J[\xi_i])$ the pair $\xi_i v$ toggles and is
absent in $J$. Hence
\begin{equation}\label{ori:twoballs}
      F'\setminus N_{J_i}(\xi_i)\ \subseteq\ A_i\cup N_J[\xi_i].
\end{equation} Both sets have diameter at most two in $J$. Thus the
new support has only a bounded number of such misses in
\emph{total}, allowing one more for the top.

\step{Descent on the full query}
Test additions of one or two sites on the original query
host. If one gives a smaller failure, use that failure
in the same minimization with $K,U$ and the extra sites.
The last bound on misses increases by at most two before
this minimization, apart from the fixed extra sites.
If the addition tests pass, the new sample is sparse on
the entire host by the single-site bounds. Extend the
normalizing switch by its triple. The majorities used above
are unchanged. Formula~\eqref{ori:twoballs} now applies on
the whole private ground. When the positive distance test
fails, use the geodesic improvement in
Section~\ref{ori:locality}. A geodesic meets a set of
diameter two in at most three places. The number of new
misses is therefore at most six per old type. The order
decreases at every improvement and the bound resets at
every minimization. We finish with a regular obstruction
of an unlisted type.

\step{A polynomial search for a starting witness}
Enumerate all private triples and the views they define on
the query. Skip a view of a listed private type. Greedily
take sixteen private sites at pairwise distance at least
three in the view. If this fails, fewer than sixteen radius-two
balls cover the private sites. This particular view cannot
then display a regular large obstruction, since each such
ball meets its rim only constantly often. For a successful
sample use the relative majorities from Lemma~\ref{ori:pairs}.

For an old view in the same polarity use a private minority
member in $K$ as $\xi_i$ if one exists. For at most one old
view there need be no such point, since two such switches
would agree on $K$ up to complementation. For that view
take any private minority member, which exists since the
type is new. For each old opposite polarity take a majority
point of the trial sample, using at most sixteen extra
points in total. These choices ensure~\eqref{ori:twoballs}
on the trial ground. It remains to find a failure that uses
a bounded number of vertices in each radius-two ball.

In a positive trial choose a start and an opposite edge.
Try two walks from the start to the ends of that edge,
specifying the first and last steps and parities, so that
the two walks together with the edge have odd length and
every turn, including the junctions, is a wedge. Use
shortest such walks from the ordered-edge graph. Require
each length to be at most the ordinary distance between
its ends plus $400$. A regular odd rim supplies the choices
by taking a vertex and the opposite edge. Any success
gives a contradiction by alternation after we include the
three normalizing anchors. A walk of length at most the
distance plus $400$ visits a radius-two ball at most $405$
times. Between the first and last visits the walk can be
replaced by at most four edges, even though that shortcut
need not respect the wedge conditions.

In a negative trial fix one geodesic for each connected
pair. Try a top missing the three anchors. Between each
two anchors seek a route avoiding the closed neighborhoods
of the third anchor and the top. Permit at most $20D+20$
successive geodesics per route, each entirely avoiding
the two forbidden neighborhoods. This is reachability in
the graph of allowed geodesics, with a bound on the number
of steps. Each geodesic visits any radius-two ball at most
five times. The routes certify an asteroidal triple. Deriving
at the top in the original polarity therefore certifies
failure. For a regular negative obstruction take private
anchors near the thirds of its rim of order $q$. Divide
each of the three arcs into segments of length at most
$\lceil q/(20D)\rceil$. A replacement geodesic stays in
the rim component. Its displacement from the initial point
is at most $D$ times the length of the segment, so it stays
away from the opposite anchor and its neighbors. The entire
component misses the top. Thus this search succeeds whenever
that regular obstruction is present.

In either case the union found gives the required bound on
unit misses by~\eqref{ori:twoballs}, so the descent applies.
Indeed the two sets on the right of~\eqref{ori:twoballs}
fit in two balls of radius two. A positive trial contributes
at most $2\cdot405+3$ vertices per ball and a negative one
at most $3(20D+20)\cdot5+1$, including the top. The final
type may differ from the trial type.

\step{Why the assertion survives a restriction}
Suppose a restriction retaining $K,U$ had an unlisted
regular obstruction or a minimum-weight failure with an
unlisted normalization. On that smaller ground take sixteen
private, well-spaced rim positions. In the weighted case
choose unit positions. Lemmas~\ref{ori:positive-distance}
and~\ref{ori:negative-distance} give sparsity and a constant
bound on the number of \emph{unit} rim sites in a ball
of radius two. The same choice of $\xi_i$ as above now
bounds the unit misses on this support. These are facts
about actual adjacencies, so the bound persists in the
larger host, even if new paths appear. Apply the descent
directly on that host. It gives a regular unlisted type,
which the polynomial search must detect. This proves the
lemma. To order the constants, first bound the misses
for regular and weighted rims in two balls, then take $L$
large enough also for the two searches and the six extra
misses during descent. Finally take $T$ large enough for
the sample choices, the comparison with $L+17$, and the
later geometric requirements in Section~\ref{ori:sign}.
Only $d_0$ affects these choices.
\end{proof}

\subsection{Accounting for all queries}\label{ori:batchschedule}

Here and below we may stop a branch on exceeding a stated
public bound. A rejection in a covering argument always
means that the required branch has another choice unless
the hypothesized repair does not exist.

We maintain an inclusion-minimal family of positive clauses
on the public purchases and new auxiliary tokens. A token is a new name used only in the clauses.
For the current family $\mathcal D$ let
\[
   \mathcal U(\mathcal D)=
     \{U\subseteq P: |U|\le d_0,\ (\forall D\in\mathcal D)\ D\nsubseteq U\}
\]
be the eligible queries. Start with $\mathcal D$ empty.
Use the following two operations in order of priority.

\step{Cheap failure}
If $A$ fails in an eligible query $U$ with $\mu(A)\le T$,
put aside $A\cap(F\setminus K)$. Insert the clause
$U\cup\{\tau\}$ with a fresh token $\tau$ if any site
was put aside. Otherwise insert $U$.

\step{New type}
When all cheap failures have been dealt with, apply
Lemma~\ref{ori:newtype} on eligible queries. On finding a
new type, propose its sample, defining triple and at most
one extra distinguishing site for $K$. This last site is
needed only if the switch would agree on the previous $K$
with an old one of the same polarity. Retain its private
support for accounting. Put aside every still unprotected
private site of this support which occurred in a previously
recorded support. Insert $U\cup\{\tau\}$ for the query $U$ with a fresh token $\tau$.
Recheck for cheap failures after proposals, since the unit
set can shrink.

\step{Coverage}
Follow a repair $X$ and suppose for now that every protected
proposal survives. Label the tokens by insertion time $j$,
writing $U_j$ for the corresponding query. Use the hitter
\[
    W_X=(X\cap P)\cup\{\tau_j:U_j\cap X=\varnothing\}.
\]
When a tokenless clause is inserted, the obstruction on
$K\cup U$ forces $U\cap X\ne\varnothing$. Each token in $W_X$ is witnessed
by a private purchase of $X$ in a failing support, since
the surviving graph passes. An individual purchase can
be used at most twice. It is put aside on a cheap failure
or on its second occurrence in a recorded support. Thus
the augmented hitter has size at most $3k$. In particular
any query disjoint from $X$ remains eligible through every
strengthening hit by this augmented set. Overlaps cost
only a linear number of put-aside sites in the number of
registrations by Corollary~\ref{ori:overlaps}. The common samples and distinguishing
sites are present in both creation grounds. The relevant
metric for each support is its private view at creation,
so a ball there is contained in the corresponding ball on
that whole query.

\paragraph{Online clause bound.}
Use Corollary~\ref{s:online} at width $w=d_0+1$, budget
$3k$, parameter $a\ge 2$ and $B=4wa$. Handle zero budget
directly. Each operation inserts a new clause by eligibility
and freshness of the token. Stabilize before the next
operation. Whenever $W_X$ misses the heart it hits every
petal. Thus we can maintain the invariant that $W_X$ hits
all the live clauses. In particular a query missed by $X$
stays eligible. On every nonpruned branch the number of
registrations and cheap events together is at most
$\sum_{i=1}^w 6kB^{i-1}$ and the number of petal steps is
at most $6wk/a$.

\paragraph{Proposals without guessing a buyer.}
It would be too expensive to branch independently on
keeping each of the proposed names. Simulate a block of
$b=\lceil a^{w+2}\rceil$ successive proposed retentions,
taking the heart at each tentative fork. Group a bounded
proposal into one step. Commit a complete block, accept
a completed scan, or stop at a specified tentative fork
and take the petals instead. A further option rolls back
the entire block and puts aside just the union of its
newly proposed names. Offer this option also on a terminal
or pruned simulation, provided it has made a proposal.

Follow the first event requiring correction for the intended
$X$. A wrong retention allows a rollback removing at least
one still present buyer. A wrong heart allows commitment
through the appropriate petal choice. Events of discarded
simulations do not contribute tokens or permanent obligations.
At most $k$ rollbacks are needed. When the later bounded
additions described below are included, the total committed
proposals are still $O_w(1+k B^{w-1}+|P|)$ up to constants
from the geometry. Thus there are
$O_w(1+(kB^{w-1}+|P|)/b)$ complete blocks and $O_w(k/a)$
petal stops. Fix all tie breaking. Encode the positions
of the $m$ nonrollback decisions among at most $k+m$ decisions
and their kinds, then the positions of the $p$ petal stops
among at most $f=O_w(kB^{w-1})$ committed forks. The simulation
recovers the discarded parts by always trying hearts first.
For fixed totals the code uses at most
\[
   \log\binom{k+m}{m}+O(m+1)+\log\binom{f}{p}
\]
bits up to rounding. Here $m=O_w(1+(k+|P|)/a)$ and
$p=O_w(k/a)$. Allowing for the totals, the binomial estimate
bounds the logarithm of the number of histories by
\[
 O_{d_0}\big((k+|P|+1)\log(a+2)/a+\log(k+|P|+2)\big)
\]
with fixed geometric constants. The simulations take
polynomial time per node for fixed $d_0,T$, and the
polynomial exponent is independent of $a$. Enforce
the bounds up to the first excess, including the rollback
alternative from that simulation. This gives the desired
arbitrarily small rate and linear total number of held
and put-aside sites at a fixed rate.
\subsection{Separating the protected components}
\label{ori:connectors}

At the end of a successful scan the stored switches alone
need be considered. We strengthen the protected set $K$
before using them. Names put aside in this process are
removed from the private ground and recorded, and the
proposals use the same block rule. Recheck cheap failures
after each enlargement. The absence of new regular types
on restrictions retaining $K$ persists when vertices are
put aside or more vertices are required present. The proof
of Lemma~\ref{ori:newtype} for a weighted minimum still
works with the enlarged $K$. Its initial sample requires
only that more than $T$ unit sites remain in a failure.
The stored samples and distinguishing vertices persist.
We call $K$ the \emph{bank}. In view $i$ its components are
those of $J_i[K]$. The number to control is
\[
             \Phi(K)=\sum_i|\operatorname{cc}(J_i[K])|.
\]
Initially $\Phi(K)=O(h+|K|)$ for $h$ registered types, by
Corollary~\ref{ori:overlaps} applied on $K$ in each polarity.

For a public vertex $x$, a type on $F$ allows two choices
of neighborhood into $F$, complementary to one another,
according to the switch bit at $x$. For bit $b$ the option is
\[
          C_i(x,b)=\{v\in F:H(x,v)\oplus e_i
                                   \oplus b\oplus s_i(v)=1\}.
\] For positive types
first consider an option missing $K$ but having a private
neighbor. Propose one such neighbor for retention in $K$.
For a fixed $x$ the empty option on the initial $K$
determines the private switch there up to complementation,
so this costs at most one successful addition per $x$.
Repeat on a rollback if necessary. At the end, any option
missing $K$ misses the full current private graph.

For view $i$, call
\[
                  Q_i=F\setminus N_i[K]
\]
its free set, using the indicated view for the closed
neighborhood. These sets are disjoint. A site missing
$K$ in two views would give identical switches on $K$
up to complementation in equal polarities. In opposite
polarities the two relative majorities on the samples
would have to coincide, contrary to Lemma~\ref{ori:pairs}.
In particular adding a private site can create a new
protected component in at most one view. Thus the first
contact choices increase $\Phi$ by at most $|P|$.

\paragraph{Removing full contacts.}
In a positive view, if a site $y$ sees an entire component
of the current bank $K$ and also has a free neighbor $u$,
propose $y,u$ for the bank. Choose $y$ to maximize the
number of neighbors on the \emph{initial} free set of this
phase, measured on the fixed snapshot before starting
these proposals. Keep this scoring rule after later
additions or removals.

\begin{lemma}[Full contacts]\label{ori:full}
In one positive view each initial component pays for at most
two successful proposals if the private view is comparable.
The same bound holds under the following local condition.
At the start of the phase the bank contains the defining
triple, and adjoining any set of at most nine other private
sites to that bank gives a graph in $\mathcal W$.
\end{lemma}
\begin{proof}
Charge each success to one initial component $D$ inside the
contacted component. Every bank component still contains an
initial one since both proposed sites attach. Suppose there
are three such choices $(y_i,u_i)$ for $D$ in chronological
order, $1\le i\le3$. Each $y_i$ joins the component of $D$,
so the $y_i$ form a triangle.

Write $Q^{\rm init}$ for the initial free set and
$C_i=N(y_i)\cap Q^{\rm init}$ in that snapshot.
For $i<j$ we have
\[
            u_j\in C_j\setminus C_i,\qquad |C_i|\ge |C_j|.
\]
Indeed $u_j$ misses the enlarged bank. When $y_i$ was chosen,
$y_j$ already saw the whole component then containing $D$ and had
$u_j$ as a free neighbor. The second inequality is precisely
the fixed scoring rule. Hence for each ordered pair $i\ne j$
we may choose $w_{ij}\in C_i\setminus C_j$.

Restore all three $y_i$ and at most six witnesses in the
initial snapshot. The resulting positive view has a transitive
orientation, by restriction in the first case and by
Lemma~\ref{ori:anchor} in the second.
Fix $d\in D$. At $y_i$ the two wedges
\[
             y_j\,y_i\,w_{ij}\qquad\text{and}\qquad
             w_{ij}\,y_i\,d
\]
force $y_i y_j$ to have the same direction there as $y_i d$.
This makes all three triangle vertices sources or sinks,
which is impossible.
\end{proof}

Here the private graph passes $\mathcal W$ throughout by the
initial modulator. The weaker hypothesis of Lemma~\ref{ori:full}
will let us start without that modulator in
Section~\ref{init:idea}.

\paragraph{Short connectors.}
If two components of $K$ in a view can be joined with at
most six intermediate nonbank sites, propose such a
connector, taking a shortest one over all pairs of different
components in that view. Repeat while possible. We verify
that this decreases the sum of the numbers of bank components
and that a full-contact proposal also does not increase it
in other views.

Fix different views $i,j$. Write $C$ for the bank component
of $p_i(j)$ in $J_i$. We claim that
\[
 \begin{aligned}
   x\in Q_j&\ \Longrightarrow\ N_i(x)\cap K\subseteq C,\\
   w\in F\setminus K,\ N_i(w)\cap C=\varnothing
      &\ \Longrightarrow\ w\notin Q_j .
 \end{aligned}
\]
When both premises hold, every edge $xw$ of $J_i$ persists in $J_j$.
Indeed in $i$ all the minority members
of $K$ relative to $R_i$ lie in one component, that of
$p_i(j)$. This follows from the common neighbors in $R_j$
used in Lemma~\ref{ori:pairs}. A site $x$ missing $K$ in
$j$ has all its $i$-contacts with $K$ in this component.
In equal polarities $x$ is on the majority shore, sees the
diagnostic in $i$ and sees only minority sites there in $K$.
In opposite polarities $x$ is on the $i$-minority shore,
and its $i$-contacts in $K$ cannot cross that shore since
the two adjacencies agree across it. Any other site $w$
missing that component in $i$ is on the $i$-majority shore,
as a minority site sees almost all the indicated members
of $R_j$ in $i$. It touches $K$ in $j$. An $i$-edge $xw$
persists in $j$ in either case.

In a shortest connector with one intermediate site, that
site sees two components and therefore touches $K$ in $j$.
In a longer connector, only the first and last intermediate
sites can touch $K$ in $i$, each just at its respective
end component. An interior site missing $K$ in $i$ touches
$K$ in $j$. If the first or last site misses $K$ in $j$,
the next site towards the opposite end misses the center
component in $i$. Their edge attaches it to $K$ in $j$ by
the preceding calculation. The same argument applies to
a full-contact pair, since $u$ misses the bank in $i$.
Consequently these two kinds of proposal never create
a new component elsewhere.

Thus full contacts do not increase $\Phi$, and each
connector decreases $\Phi$ by at least one. With
Lemma~\ref{ori:full} and the first contact choices this
bounds the number of successful additions by
$O_{d_0}(1+|P|+k B^{w-1})$ with $B,w$ as in
Section~\ref{ori:batchschedule}. The couplings of the different
views thus fit its block calculation. At termination keep
the following facts for use on further restrictions.
\begin{enumerate}
\item The sets $Q_i$ are disjoint. Outside $Q_i$ there is
one group per bank component $D$, consisting of $D$ and the
set $Y_D$ of sites touching it off $K$. These groups are
pairwise anticomplete in view $i$. A shared neighbor
or an edge between groups would give a connector with
at most two intermediate sites.
\item In a positive view a site of $Y_D$ seeing $Q_i$
has a nonempty proper neighborhood on $D$. Adding short
connectors cannot create a new full contact, since each
new component contains an earlier one and the free set
can only decrease.
\end{enumerate}
\section{A cycle with an isolated top}\label{ori:winding}

The scan finds a list of possible views. It does not suffice
to break the particular rims used to find them. A different
rim can appear when we look for a minimum in a smaller graph.
For a negative view we use a bit on each edge that detects
even these later failures.

Fix an eligible query $U$. Extend each stored negative type
to the members of $U$ in all $2^{|U|}$ ways. Write $J$ for
one resulting view on $F\cup U$ and $B$ for a connected
component of $J$. We keep the \emph{raw} graph at this
point. In particular no putative cut of $B$ has yet been
applied. A later restriction will retain $K$ and the
specified query. The weights count $F\setminus K$.

\begin{lemma}[Recovering a reference in the same component]
\label{ori:recover}
Suppose that on a later restriction there is a regular negative
obstruction or a failure of minimum weight and then order
in this view, with rim in $B$. Then in the raw graph there
is a regular negative obstruction with the same extension
and rim in $B$. The restriction has some vertex outside $B$.
One can find such a raw obstruction, called a
\emph{reference}, in polynomial time.
\end{lemma}
\begin{proof}
We keep two features during descent. The private switch
must stay fixed up to complementation, and its relative bits
on \emph{all} vertices of $U$ must stay fixed as well.

\step{Fixing the private and public bits}
Use the old-view vertices $\xi_i$ of the proof of
Lemma~\ref{ori:newtype} for all types other than the indicated
one. Now all of them are in $K$. A diagnostic in $K$ exists
in equal polarity. In opposite polarity use a majority member
of the stored sample of the indicated type. Indeed the
majority on that sample agrees with the one on the later
rim sample, since either majority has prescribed xor with
the fixed majority on the other view's sample. Each $\xi_i$
therefore has only boundedly many unit misses on the initial
support in its own old view. Furthermore every $u\in U$ has
only boundedly many unit contacts on that support in $J$,
by the single-site bound.

Reminimize ordinary order on the support with $K,U$ adjoined.
The minimum there is regular and has a listed type by
Lemma~\ref{ori:newtype}. The bounded-miss argument eliminates
every other type. Align the private switch bits. Changing
even one public bit from the specified extension would
give that vertex almost all unit contacts on the new
rim, impossible. Thus the full extension agrees. Both
the miss and the contact bounds reset. The rim remains
in $B$, by connectivity and the fact that all but a
bounded number of the unit sites available were in $B$.
When improving by additions of one or two sites the bounds
increase by at most two before reminimization. This descent
produces a regular obstruction on the raw graph. If the
original restriction had no vertex outside $B$, repeat
the descent just inside $B$, which then contains $K,U$.
The same extension would have a regular rim and a top
in its connected component, impossible by the two-site
calculation of Lemma~\ref{ori:negative-distance}.

\step{Finding the reference}
Try the private defining triples
of the indicated extension, using the geodesic search of
Section~\ref{ori:discover} within $B$ and a top outside $B$.
A regular reference supplies a successful trial. The
bounded number of geodesics have boundedly many contacts
at each public vertex and misses at each $\xi_i$ by
\eqref{ori:twoballs}, using the stored majority sample.
Here a ball of radius two meets a geodesic in at most five
vertices. Apply the descent just proved and keep a regular
reference only for the indicated extension and component.
\end{proof}

\subsection{A signing that detects a later obstruction}
\label{ori:sign}

Take one raw reference in each case that admits one. Write
its rim in cyclic order modulo its length $q$. Map every
vertex of $B$ to an integer coordinate $c(v)\in[0,q-1]$
by taking one of its rim neighbors, or its own position
for a rim vertex. By the two-site bound every edge $vw$
has a unique short displacement $\Delta(v,w)$ from $c(v)$
to $c(w)$, with absolute value at most $D=400$. Give the
undirected edge the bit
\[
             \sigma(vw)=
        \frac{c(v)+\Delta(v,w)-c(w)}{q}\pmod2 .
\]
The numerator is divisible by $q$ and reversal does not
change the bit. Orient the traversal of a closed walk
$W=(v_0,\ldots,v_s=v_0)$ and put
\begin{equation}\label{ori:wind}
   \operatorname{wind}(W)=
   \frac1q\sum_{j=1}^{s}\Delta(v_{j-1},v_j)\in\mathbb Z,
   \qquad
   \sigma(W)=\bigoplus_{j=1}^s\sigma(v_{j-1}v_j)
              =\operatorname{wind}(W)\bmod2 .
\end{equation}
Both identities follow by telescoping the coordinates.
A walk of odd sign has $\sigma(W)=1$.

\paragraph{A crossing argument used in three settings.}
We give the argument with a general displacement bound $d$.
It will apply here, in Section~\ref{init:strip} before we
know a modulator, and in Section~\ref{lc:opening} with a
smaller radius. Write $R=(r_j)_{j\in\mathbb Z/q\mathbb Z}$
for an induced reference cycle. Each site $v$ is equal or
adjacent to $r_{c(v)}$ and $c(r_j)=j$. Every edge has
circular displacement at most $d$, where $q>9d$ and $d\ge1$.
Lift a walk to the integer line by choosing $z_0=c(v_0)$
and setting $z_j=z_{j-1}+\Delta(v_{j-1},v_j)$. Thus
$z_j\equiv c(v_j)\pmod q$ and a closed walk ends at
$z_0+q\operatorname{wind}(W)$.

\begin{lemma}[Two crossings of a strip]\label{ori:strip}
Let $I$ be an interval of integers of width at most $q/3$,
read modulo $q$. For sites $Y$ with coordinates in $I$ suppose
the graph on $Y\cup R[I]$ is cocomparability, where $R[I]$
is the reference segment. Choose levels $l<h$ in $I$ with
$h-l>2d+6$. A crossing in $Y$ is a connected set reaching
coordinates at most $l$ and at least $h$.
Any two crossings meet or have an edge between them.

In particular, take an induced cycle $C$ and let $Y$ consist
of its sites in $I$. If the same hypothesis holds and
$[l-2d,h+2d]\subseteq I$, then
$|\operatorname{wind}(C)|\le1$. If its winding is zero,
the range of its closed lift cannot contain a translate of
$I$ by a multiple of $q$.
\end{lemma}
\begin{proof}
Orient the complement transitively. Nonconsecutive reference
sites compare in index order or its reverse. Indeed, starting
with a pair at distance at least two on the segment, move the
left endpoint one step left or the right endpoint one step
right. A wedge in the complement preserves the comparison.
All pairs reach the same extreme pair. Take the increasing
order. Two sites at coordinates more than $2d+6$ apart
compare in the same direction as their reference sites.
Each is equal or adjacent in the original graph to its own
reference site and misses the opposite one. The complement
wedges propagate the comparison first at one end and then
at the other.

Between disjoint anticomplete connected sets the complete
join in the complement has uniform direction. Propagate along
the original edges of each set. For two crossings the opposite
pairs of extremes force both directions, a contradiction
illustrated in Figure~\ref{fig:ori-strip}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,scale=1,thick]
  \fill[tint] (48,6) rectangle (314,82);
  \draw[dim,thin,dashed] (86,6)--(86,82) (276,6)--(276,82);
  \node[above,font=\small] at (86,82) {Lower level};
  \node[above,font=\small] at (276,82) {Upper level};
  \draw[ocean] (79,64)--(115,68)--(139,59)--(165,66)--(198,63)--(242,70)--(284,64);
  \draw[ocean] (76,23)--(110,27)--(140,18)--(191,21)--(219,16)--(246,24)--(282,21);
  \node[left,font=\small] at (44,64) {$A$};
  \node[left,font=\small] at (44,23) {$B'$};
  \draw[->,rust,densely dashed] (83,63)--(276,22);
  \draw[->,rust,densely dashed] (80,24)--(278,63);
  \foreach \x/\y in {79/64,284/64,76/23,282/21}
    \fill[ocean] (\x,\y) circle (2.2pt);
  \node[below,font=\footnotesize] at (181,5) {Increasing reference coordinate};
\end{tikzpicture}
\caption{Two disjoint anticomplete crossings in a strip admitting the order
would force opposite directions between $A$ and $B'$.
Solid lines show connected subgraphs in the view. Dashed
arrows are forced comparisons in its complement.}
\label{fig:ori-strip}
\end{figure}

\step{Nonzero winding}
Orient $C$ to have positive winding $w$. Repeat the traversal
in both directions in time, with $z_{j+p}=z_j+wq$ for
$p=|C|$. For every integer $m$ take
\[
     b_m=\min\{j:z_j\ge h+mq\},\qquad
     a_m=\max\{j<b_m:z_j\le l+mq\}.
\]
These indices exist by the positive drift. The subpath from
$a_m$ through $b_m$ stays in $[l-d,h+d]+mq$. Its projection
is a crossing. Moreover $b_m<a_{m+1}$ and the gap between
their coordinates is at least $q-(h-l)-2d>d$. Thus at least
two edges separate successive crossings. Since
$a_{m+w}=a_m+p$, if $w\ge2$ the first two crossings project
to disjoint subpaths separated in both cyclic directions.
They are anticomplete by inducedness, which is impossible.

\step{Zero winding}
If the lift spans the indicated translate, take its two arcs
from a minimum to a maximum. On each arc use the same last
visit at or below the lower level before reaching the upper
level. Overshoots cost at most $d$, so both crossings lie in
the strip and omit the two extremes. They are disjoint and
anticomplete, again impossible.
\end{proof}

\begin{lemma}[Detecting negative rims]\label{ori:windingtest}
Use the signing from a raw reference in $B$.
\begin{enumerate}
\item In any restriction a closed walk of odd sign in $B$ and
a surviving vertex of $(F\cup U)\setminus B$ certify failure.
\item For an induced cycle $C$ in $J[B\cap F]$ we have
$\sigma(C)=1$ if and only if $|C|\ge6$.
\item Every later negative rim $C$ as in Lemma~\ref{ori:recover}
has $\sigma(C)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Split a closed walk at repetitions and chords, using the
chord once in each direction. Displacements add, and a
nonzero winding requires at least $q/D$ edges. An odd walk
therefore yields a long induced cycle. Any exterior vertex
of a different raw component misses it, so deriving there
in the original polarity gives a complement hole.

\step{The possible windings}
Let $d=D$. In any strip of at most $q/3$ consecutive positions
containing no public coordinate, the entire graph on the sites
in the strip is cocomparability. A far private reference site
misses them by the displacement bound. The private graph passes
$\mathcal W$, so derive there in the original polarity.
Such a strip therefore meets the hypothesis of
Lemma~\ref{ori:strip} for every induced cycle in $B$.

Choose a strip of width $100(D+2)$ avoiding the at most $d_0$
public coordinates. Its quarter and three-quarter levels
satisfy the margin conditions of Lemma~\ref{ori:strip}.
Thus every induced cycle has absolute winding at most one.
For winding zero the range of the closed lift is at most
\[
                  R_0=1000(d_0+2)(D+2).
\]
Otherwise an interval of width $R_0$ between its extreme
coordinates contains such a strip. Indeed $R_0<q/3$ for the
chosen threshold, so at most $d_0$ residues must be avoided,
and some remaining interval has width at least $100(D+2)$.
This contradicts the last assertion of Lemma~\ref{ori:strip}.

In the private graph alone such a cycle has length
less than six, since deriving at a far private reference
vertex would otherwise give a noncomparable complement.
Conversely a nonzero winding needs at least $q/D>6$
edges. This proves the private assertion.

\step{Excluding winding zero on a later rim}
If it did, adjoin to its support the entire reference
rim interval spanning its lifted range, at most $R_0+1$
positions, together with $K,U$. Take a minimum-order
failure there. The proof of Lemma~\ref{ori:recover} still
identifies the extension $J$, increasing the initial miss
and contact allowances by $R_0+1$. All available unit
sites except possibly the original top are within one
step of that reference interval. Their pairwise distances
in the enlarged support are at most $R_0+2$. Apply the
displacement bound for the new minimum in this very host.
At most $2D(R_0+2)+1$ of its rim positions can occur in
this region. Allowing one more for the exceptional site
and one for the new top contradicts the exclusion of cheap
supports. Hence the later rim winds once in absolute value.
\end{proof}

For fixed $d_0$ the thresholds in these arguments involve
only fixed constants. For example take $T$ above
$10^4(D+1)(R_0+1000)$ and increase it further to cover
the fixed radii in the positive calculation. In particular
$q$ is large relative to all strip and displacement bounds.

\paragraph{One private signing per view.}
The set $B\cap F$ is a union of full private components.
If a private component occurs in several tests, the
signings agree up to a vertex potential over $\mathbb F_2$.
They agree on sums along induced cycles by
Lemma~\ref{ori:windingtest}, hence on all cycles by chord
splitting. Fix one signing $\sigma_0$ per such component.
For a test signing $\sigma$ root a spanning tree, put
$\pi=0$ at its root, and integrate $\sigma\oplus\sigma_0$
along the tree. The cycle equations give
\[
           \sigma(uv)=\sigma_0(uv)\oplus\pi(u)\oplus\pi(v)
\]
also on nontree edges. Record this change of coordinates for
each test. On components used by no test
use the zero signing. On $Q_i$ the signing is balanced,
meaning that every closed walk has sign zero. Indeed a
bank vertex misses the whole free set, so its complement
there is comparable by derivation at that vertex. It
contains no induced cycle of length at least six.

An actual test is the signed component $B$ with its
at most $d_0$ public vertices. It has the public guard
$U$ and, when necessary, one private guard $z\in F\setminus B$
to serve as an exterior point. Make one test per possible
exterior point. A protected exterior point or a public
one in $U$ needs no additional guard. The test is required
to be balanced whenever $U$ survives and $z$, if used,
also survives. Writing $x_v=1$ for deletion and dropping the factor
$1-x_z$ when no private guard is needed, the requirement is
\[
     (1-x_z)\prod_{u\in U}(1-x_u)=1
       \quad\Longrightarrow\quad
          J[B\setminus\{v:x_v=1\}]\text{ is balanced}.
\]
The old solution satisfies every such requirement by
Lemma~\ref{ori:windingtest}(1). Our goal here is a small set to put aside
that destroys every remaining relevant odd walk.
\subsection{Two sheets and one jump per private path}
\label{ori:sheet}

For an edge $uv$ of sign $\sigma$ join $(u,b)$ to
$(v,b\oplus\sigma)$ for both bits $b$. A walk from one
copy of a site to its other copy is precisely a lift of
a closed walk of odd sign. In fact, lifting
$W$ from sheet $b$ ends on sheet $b\oplus \sigma(W)$.
At a vertex $v$ the potential change to a test signing sends
$(v,b)$ to $(v,b\oplus\pi(v))$. Different views have separate two-sheet
graphs, but a charge at a private site always refers to the
\emph{one original vertex}.

We use the panel of Theorem~\ref{jump:panel}. The terminals
will be connected sets of protected vertices. A jump in
the two-sheet graph will preserve both connectivity and
the required sign.

\begin{lemma}[Removing the negative obstructions]\label{ori:negative-ready}
At every fixed rate in $k+|P|+1$ we can offer linear
sets of private names off $K$. On a covering offer,
after setting aside the whole set, each test whose public
guard $U$ avoids $X$ has no odd signed closed walk if its
private guard, when present, still survives. The conclusion
persists under further removal of private names.
\end{lemma}
\begin{proof}
\step{The graphs and their terminals}
Use one private lift per negative view, with the common
signing just chosen. A physical name owns its two copies
in every view. Protect $K$ and make each connected
component of the lift induced on the copies of $K$ a
terminal. A connected component of $J_i[K]$ gives at
most two terminals, since every lift component above it
contains a copy of any one fixed vertex there. The sum
is linear by Corollary~\ref{ori:overlaps} and the bound
on the number of views.

For every removal outside $K$ mark all nonisolated
copies on or adjacent to the bank. These reach a
terminal in at most one step. The remaining nonisolated
vertices belong to the lifts of $Q_i$. Each eligible
name occurs there at most twice in total, since the
$Q_i$ are disjoint by Section~\ref{ori:connectors}.
The signing on $Q_i$ is balanced. A change of potential
therefore splits its lift into two disjoint copies of
$J_i[Q_i]$. Each has no induced cycle of length at least
six by the private assertion above. Thus we have the
two hypotheses of Theorem~\ref{jump:panel} with
$g=2$, $h=5$ and $B_0=\emptyset$.

\step{The demands}
Fix a test on $B$. Translate the sheet bits of its
private endpoints using the potentials $\pi$. A required
private passage of sign $\lambda$ from $v$ to $w$ then
becomes a connection in the private lift between
\[
       (v,\pi(v))\qquad\text{and}\qquad
       (w,\lambda\oplus\pi(w)).
\]
The test uses whole private components. Hence a path
between these vertices cannot use an excluded component.

For every private vertex $v$ of the test prohibit a
connection between its two copies. This deals with a
wholly private odd walk. For cycles through public sites
enumerate the following data.
\begin{enumerate}
\item A nonempty cyclic list of distinct public sites of
the test, including the possibility of a single site.
\item Between successive sites, an actual edge or a
nonempty private passage. For a passage specify the
two joining edges, its private endpoints and its sign.
The private endpoints may coincide.
\end{enumerate}
Keep choices with xor one over the edge and passage signs,
including the joining edges. Prohibit simultaneous
connection of all the specified private pairs.
Every realization gives an odd closed walk, even if
different passages overlap. Conversely, splitting a
closed walk at repetitions gives a simple odd cycle
from any odd walk. Its passages supply one of the
prohibited choices.

Activate each demand by survival of $U$ at $X$, using
at most $d_0$ public bits per guard and $|P|$ in total.
If the test uses an exterior private site $z$, include
its survival as a \emph{singleton in the conjunction}.
This charges the site when needed. In particular, a
later restoration of an exterior site bought at $X$
cannot bypass the test. A wholly public odd cycle gives
only this singleton, or the empty conjunction if there
is no private guard.

\step{Apply the common panel}
Each demand has at most $d_0+2$ tests. All activations
have bounded degree. At the intended setting the old
private purchases meet every active demand by
Lemma~\ref{ori:windingtest}(1). Apply Theorem~\ref{jump:panel}
on the lifts and take the union of the indicated names
in the private ground. The terminal count, the number
of parameters and the budget have linear total size.
Further removal of private vertices preserves each
disconnection and can only disable a private guard.
\end{proof}

Consequently a later minimum failure on a query avoiding
$X$, measured first in the number of remaining private
sites off $K$, cannot have a negative view. If it did,
Lemma~\ref{ori:newtype} identifies its private type,
Lemma~\ref{ori:recover} supplies the extension, component
and surviving exterior point, and Lemma~\ref{ori:windingtest}
gives precisely the odd walk just excluded.
\section{Reconciling directions on the positive views}
\label{ori:pins}

For each positive view choose a transitive orientation $O$
of its raw private graph, which exists by the defining
triple in $K$ and Lemma~\ref{ori:anchor}. On the old
survivor normalize \emph{one} orientation in all the
required views of this test. Write the sign at $x$ on a
contact as zero for an outgoing edge and one for an
incoming edge. For an orientation $O$ denote this bit by
$s_O(x,y)$ on the edge $xy$. The desired signs on old survivors
come from the hidden orientation, while $O$ itself is computed
on the undeleted private graph.

Two skew tables $c,c'$ with identical circulations differ
by a vertex potential. Indeed, for a fixed vertex $r$ put
$f(v)=c'(r,v)-c(r,v)$, with $f(r)=0$. Equality on the
triangles through $r$ gives
\[
            c'(u,v)-c(u,v)=f(v)-f(u).
\] On a set where they describe the same
graph this potential is constant along nonedges. They
therefore agree on a co-connected restriction. For a
further vertex partial on that set they agree there too
for a fixed adjacency option. If the two tables give it
complementary options, their difference from this vertex
to the whole co-connected part is constant. At each pair
exactly one entry is zero. Hence each nonempty option has
a common direction on its contacts and the directions for
the two options are opposite.

\begin{lemma}[Comparing monotone cuts]\label{ori:universal}
In a connected comparable graph with a fixed transitive
orientation, there is a set of edges whose relative
directions are fixed in every transitive orientation and
which crosses every nonconstant upset or downset of the
fixed orientation. Given two cuts which can be made
monotone in one orientation, the relative signs of their
crossings can be determined in polynomial time.
\end{lemma}
\begin{proof}
The assertion for a singleton is vacuous. At a prime root
of the modular tree use all edges between different children.
They reverse together. A cut mixed inside one child can
use any neighboring child to find a crossing. A cut constant
on each child uses connectivity of the quotient. At a
series root take all edges between the first and last
children in the given order. Every proper nonempty upset
omits a point of the first and contains a point of the
last. Complement the set for a downset. These edges also
reverse together. To compute the relative sign without
the witnessing orientation, try the prime crossings or
all pairs of series children. Some such set contains
crossings of both cuts, and their relative sign can be
read in any transitive orientation. The argument applies
afresh on a connected induced subgraph.
\end{proof}

Call a neighborhood \emph{signed} if its incident edges
have a common sign at its exterior vertex. Its binary adjacency is a monotone
cut by~\eqref{ori:trits}. Suppose $y$ sees $a$, misses $b$,
and $ab$ is an edge. For contact sign $s$ at $y$ the wedge
$yab$ forces sign $1\oplus s$ at $a$ on $ab$. We call this a
\emph{pin} from origin $y$ on $ab$. Relative to $O$ it requests
the reversal bit
\begin{equation}\label{ori:pinbit}
              r(y,ab)=s_O(a,b)\oplus1\oplus s .
\end{equation}
Complementing the contact set exchanges $a,b$. Since
$s_O(b,a)=1\oplus s_O(a,b)$, reversing the sign at the
same time leaves $r(y,ab)$ unchanged.

\subsection{How to specify many signs with few controls}
\label{ori:signs}

Fix a view and abbreviate $Q_i$ to $Q$. We need the sign
of an edge from an exterior end to a vertex of $Q$.
The bank itself has no such edge.

\paragraph{Private ends.}
A private end $y$ lies in $Y_D$ for one bank component $D$
and has a proper nonempty neighborhood there. All its
contacts on $D$ and $Q$ have one direction at $y$ in the
raw orientation, because $D$ and $Q$ are anticomplete.
The same argument holds if $y$ and some contact in $Q$
survive in the old solution. Its row on $D$ is then
monotone in both orders. Lemma~\ref{ori:universal} gives
one common bit $t_D$ for the reversal of these contact
signs relative to $O$, over all such surviving $y$.
There are only linearly many components.

The same bit applies under another normalization on a small
witness whenever it agrees on $K,y$ and the contact.
Indeed $K$ is co-connected. A nontrivial complete join
could not contain its independent sample with every point
seeing at most one of its members. The free contact misses
$K$, and $y$ misses a bank point by its partial row.
This restriction is co-connected, so the common circulation
fixes the orientation there.

\paragraph{Public ends.}
An option empty on $K$ is empty on the full private ground
by Section~\ref{ori:connectors}. Its complementary full
option cannot occur under normalization by a private
triple on the full ground. Neither splits a free edge.
For a partial option of $x$ with a surviving free contact
all its spokes towards $K$ and the free contacts agree
by nonadjacency. Let $A$ be its neighborhood in $K$.
Some nonedge of the view crosses $A$ by co-connectivity.
In the graph $D_x$ derived at $x$ on $K$ this is an edge.
Its directed value from the seen to the missed end is
the spoke value at $x$, by the circulation of the triple.
This holds for every such crossing. Thus on any component
of $D_x$ split by $A$ the cut is monotone with the sign
we want.

Choose the first split component in a fixed order, using
the same one for the complementary option. The graph
$D_x$ depends on $x$ and the original graph, independently
of the view. For connected $D_x$ keep a separate index per
$x$. Merge identical disconnected graphs on $K$. Their
derived orientations agree since they have identical
circulations on $K$ and their complement is connected.
These graphs are cut switches of one graph on $K$.
Corollary~\ref{ori:overlaps} gives $O(|P|+|K|)$ component
indices altogether.

At each index form a priority list of the following occasions
when an option at $x$ needs its sign.
\begin{enumerate}
\item Use the stored defining triple and require $x$ and
one specified free contact to survive.
\item Use any surviving private normalizing triple and one
surviving free contact of the surviving $x$, when normalization
by that triple on $K$ and the indicated sites gives the
tested view and option on this restriction.
\end{enumerate}
The second test does not require agreement of the triple
with the view at absent sites. For both kinds of record
the same derived orientation on $D_x$ gives the sign.
Entries have bounded survival guards. With distinct integer
identifiers $\alpha_v$, survival in the old solution is
nonvanishing of
\begin{equation}\label{ori:rootpoly}
           g_X(\alpha_v),\qquad
           g_X(z)=\prod_{u\in X}(z-\alpha_u).
\end{equation}
Each evaluation is linear in the $k+1$ coefficients, which
have polynomial bit length. Apply Corollary~\ref{val:first}.
On one branch the first live record of every applicable
index occurs in menus of linear total length. One-hot
choices of that record and its sign, with an unused state,
determine all other needed signs by Lemma~\ref{ori:universal}.
Use arbitrary defaults for incompatible choices. Always
give complementary options opposite signs. Each possible
pin is thus specified by boundedly many physical survivals
and a bounded tuple of control values, with polynomially
many possible tuples.

\paragraph{What a bounded demand costs.}
We repeatedly need to impose a positive demand on deletions
of a bounded number of sites, conditional on a bounded
tuple of Boolean control values. Add the mismatch literal
of each specified value as an auxiliary object in the
demand, reusing objects for repeated occurrences. With
$O(t)$ Boolean controls the old purchases together with
one true value per control hit all necessary rows at total
cost $O(t)$. Explicitly a demand on sites $A$ under
$c_j=b_j$ for $j\in J$ becomes the row
\[
           \{x_v:v\in A\}\ \cup\ \{[c_j=1-b_j]:j\in J\}.
\]
Here $x_v$ is the object for deleting $v$. A protected
site contributes no object. Lemma~\ref{S:lem:positive} gives linear-size
lists at every fixed rate, one of which retains a hitting
subset of this assignment. In preparation put aside all
the private physical names of this list outside $K$.
On the intended controls every demand with surviving public
sites is now met. This persists on further private removals.
A large menu uses one bit per entry but only one bit to
activate a particular choice. We never guess the whole
assignment of these bits.

\subsection{Comparing pins without a global raw orientation}
\label{ori:pincomparison}

Use the modular tree of each raw connected component of
$Q$. At a prime node consider an edge crossing children
which a row of an exterior end splits. The row determines
a pin relative to $O$. For a public end use its option
in the normalization at the stored triple. Complementing
that option and reversing its sign gives the same pin.
For a private end require physical survival of the origin
as well as both endpoints. Its requested reversal is
$t_D$ by the wedge and the raw reference orientation.

\begin{lemma}[Local raw orientations]\label{ori:localhost}
In a stored positive view every radius-$16$ ball of $Q$,
together with $K$, up to eight other private sites and
at most two public sites of an eligible query, passes
$\mathcal W$.
\end{lemma}
\begin{proof}
Otherwise a minimum-order failure there is regular in that
host. Its type is listed by Lemma~\ref{ori:newtype} on
the subquery of the indicated public sites. In the original
private type the ball has diameter at most $32$, with
all its connecting paths present. In every other type
all vertices of the ball lie within two of the same bank
projection. Indeed they miss $K$ in the first view. The
short paths supplied by Lemma~\ref{ori:pairs} use bank
vertices as intermediates and hence remain available.
In either case the ball bound for a regular obstruction
leaves only constantly many unit rim sites. The top and
extra sites add a constant. Take $T$ above this bound,
for example above $10^5(D+1)$ in addition to the earlier
requirements. This contradicts absence of cheap failures.
\end{proof}

\begin{lemma}[Crossing the root of a restriction]\label{ori:child}
Let $H$ be connected with prime root and $D$ a connected
induced subgraph of diameter at least three. Say an edge
\emph{crosses the root} if it joins different root children.
\begin{enumerate}
\item If $B^H_3(u)\subseteq D$, every edge at $u$ crossing
the root of $H$ crosses the root of $D$.
\item Every induced path in $D$ with two sites at distance at
least three in $H$ crosses the root of $D$ on every edge.
\end{enumerate}
\end{lemma}
\begin{proof}
The root of $D$ is prime, since a series root gives diameter
at most two. Each child $A$ of this root has a common neighbor
in $D\setminus A$, so has ambient diameter at most two.
For the first assertion take the child containing $u$. Then
$A\subseteq B^H_2(u)$, so all its neighbors lie in $D$.
It is therefore a proper module of $H$, contained in one
root child of $H$.

For the second assertion the path has at least four vertices
and hence is prime. A child meeting it in more than one site
would have to contain the entire path, since the intersection
is a module on the path. The diameter bound precludes this.
\end{proof}

\begin{lemma}[Agreement at one prime node]\label{ori:agree}
At a fixed raw prime node $B$, any two old active pins
whose crossing edges are in the same surviving component
of $Q$ request the same reversal.
\end{lemma}
\begin{proof}
Let $C$ be that surviving component. The two rows on $C$
are monotone in the true orientation obtained by normalizing
at the stored anchors. Each has a bank contact aligning
all its free spokes. Assuming a raw orientation with both
origins on the whole private graph would be circular.
We instead compare each pair of pins in a ball where
both origins are allowed. For orientations $O_1,O_2$ write
$\rho_e(O_1,O_2)$ for the bit recording a reversal on $e$.
With $L$ the local orientation, $T'$ the true one and $e$
a surviving pin edge, the required bit is
\[
   \rho_e(O,T')=\rho_e(O,L)\oplus\rho_e(L,T').
\]
We compare the first summands on the raw pin edges and the
second summands on a suitable pair of crossings in $C$.

\step{A component in a small ball}
Suppose first that $C$ is contained in a raw ball of
radius eight. We will choose a radius-$16$ ball containing
$C$ so that the two raw crossings reverse together between
$O$ and an orientation of the ball. Include $K$ and both
origins, using Lemmas~\ref{ori:localhost} and~\ref{ori:anchor}.
The public origins avoid $X$ and hence form an eligible
query. In the resulting graph the two cuts on $C$ again
have uniform spoke signs. By Lemma~\ref{ori:universal}
there are two edges of $C$, one crossing each cut, which
reverse together between this orientation and the true
one. For a given row the change of sign at such an edge
is the same as at its pin edge by the spoke equalities.
Thus it suffices to ensure the promised simultaneous
reversal relative to $O$ at the two original pins.

If $B$ is proper in a connected raw component, an external
neighbor sees all of $B$. A radius-$16$ ball about an
endpoint of a pin contains $C$ and all of $B$. Restriction
to $B$ gives the common reversal. If $B$ is the root of
a component of diameter at most sixteen use the whole
component. For a larger diameter take the radius-$16$
ball about the original center. Its root is prime since
its diameter exceeds two. It contains $B_3(v)$ for
each pin endpoint $v$ since that endpoint is within eight
of the center. Both pin edges are root crossings in the
ball by Lemma~\ref{ori:child}(1).

This proves the comparison in the small case.

\step{A large component at the raw root}
If $C$ is contained in no raw ball of radius eight, its
diameter exceeds eight even in the ambient metric. Its own
root is prime, since a connected series root gives diameter
at most two. First take $B$ to be the raw root.
Every crossing of the root of $C$ is a raw crossing as
well. Indeed a raw child intersects $C$ in a module
proper in $C$ because a raw crossing is present. For a
pin no longer crossing children in $C$, choose a vertex
of a neighboring child of $C$. One of the two edges to
the pin ends splits the same row. It crosses both roots.
The old and replacement edges have a common end. Use
a radius-$16$ ball about that end, or the whole raw
component if its diameter is at most sixteen. The local
argument shows that the two edges reverse together
relative to $O$ in that ball. Their bank contact aligns
the requested directions, so the replacement edge has
the same requested reversal as the pin. The replacement
edges for the two rows now reverse together at the prime
root of $C$.

\step{A large component at a proper node}
If $B$ is proper, $C$ cannot lie entirely inside
$B$, which has ambient diameter at most two. A surviving
neighbor of $B$ in $C$ sees all of $B$. On the surviving
part of $B$ together with that neighbor the two cuts still
vary and both pin edges are present. This connected graph
fits in a radius-two ball. The small-case comparison on
it proves the result.
\end{proof}
\subsection{Turning compatible directions into a small deletion domain}
\label{ori:laminar}

We give a useful rule for nested modules. A crossing request
at a node of the modular tree specifies a bit on an edge
between two children, subject to survival of the endpoints,
possibly a bounded number of additional physical sites, and
a bounded conjunction of control values. We require only
that at a given node, requests on edges in the same surviving
component agree. Requests at different nodes have different
meanings.

\begin{lemma}[Nested modules]\label{ori:tokens}
Suppose the relevant quotient at every tested node is
connected and has at least two children. For disjoint
underlying graphs and a single old deletion of size at
most $k$ satisfying the requirement, one can use at most
$k$ additional true tokens to reduce the requirement to
bounded positive demands and requests for one bit on
each surviving connected component. For $m$ controls put
$t=k+m+1$. At every fixed rate in $t$ we can offer lists of
$O(t)$ possible tokens. For each old solution some list
contains all the tokens it needs.
\end{lemma}
\begin{proof}
Call a node divided if opposite requests are both live
there. It must have lost a whole child, since one survivor
per child would connect all the survivors of that node.
No surviving external neighbor of the node is possible,
since it would also connect the two requests. The lost
children charged to different divided nodes are disjoint.
Indeed a descendant with a live request is not inside an
emptied child. Thus there are at most $k$ divided nodes
across the disjoint graphs.

Write $A_p$ for the physical sites including the endpoints
and $g_p$ for the control guard of a request $p$. For each
opposite pair $p,q$ at a node $B$ with token $\tau_B$ impose
\[
       g_p\wedge g_q\quad\Longrightarrow\quad
       \tau_B\ \lor\ \bigvee_{v\in A_p\cup A_q} x_v ,
\]
where $x_v$ buys $v$. The old values and purchases and
these at most $k$ tokens hit every row. Use the bounded-demand
selection of Section~\ref{ori:signs}. For a divided node
the token was the only true member of the row for an
actual live opposite pair. Thus every divided node is
on the offered list. Give just the offered nodes a flag,
true on the intended assignment precisely for the divided
ones. At all unflagged nodes use direct demands against
every opposite pair. At a flagged node turn its crossing
requests into bit requests at a chosen endpoint, retaining
all guards.

In the old survivor a component with a flagged request
lies inside its node and spans at least two children.
Consequently the least node containing that component
is exactly the flagged node. No other flagged node can
give it a request. Hence a common bit is possible. On
any subsequent solution, a common bit for these requests
and the unflagged demands suffice for the original
agreement condition.
\end{proof}

\closingpiece{153pt}

\begin{lemma}[Putting aside a separator]\label{ori:panel}
In disjoint graphs each request for a bit specifies a site,
a bounded set of physical sites including that site, and a
bounded conjunction of control literals. Protected sites may
be prescribed. A request applies when all
these sites survive and the control guard holds. If on
the old survivor every component can obey its requests
at common control values, one can offer $O(t)$ sites at
every fixed rate in $t$ such that, on a covering offer,
putting them all aside prevents any two opposite active
requests from meeting in a component. This holds on
every further restriction, at the same control values.
Here $t$ counts the budget plus the controls and one,
and guards can involve sites of other graphs.
\end{lemma}
\begin{proof}
For each pair of opposite requests use all paths between
their sites, charging every occurrence of the physical
guards too. Protected sites have zero length
and never appear among the charged names. Thus for an
opposite pair $p,q$ we ask, under $g_p\wedge g_q$, that
every path $P$ between the two request sites satisfy
\[
       \ell(P)+\ell(A_p)+\ell(A_q)\ge1 ,
       \qquad \ell(A)=\sum_{v\in A}\ell_v .
\]
A common guard contributes once for each occurrence. Every such active witness meets the
old purchases. Apply Lemma~\ref{filt:paths} to get total length $O(t)$ on
a covering branch. If there are at most $a$ physical sites
per request, put aside sites of length at least $1/(4a)$
and discard every request involving one of them.

Now require each remaining request under its control guard
alone, even if some physical guard was bought in the old
solution. On a path between opposite requests active in this
stronger sense the guards contribute at most $1/2$ to the
previous inequality. Indeed $\ell(P)\ge
1-2a/(4a)=1/2$. Hence $2\ell$ is a fractional separator
of total cost $O(t)$. The unit vertex-cut theorem, with
endpoints deletable and any protected sites given prohibitive
capacity, gives an integral separator of that size. The
algorithm does not know the control values. Give the sites
source or sink ports with the indicated control activations,
bidirect internal edges and apply Theorem~\ref{val:main}.
Use the ceiling of the fractional cost bound as
the cut budget. Each activation is a product of a bounded
number of literals. On a covering list the whole source-closest
minimum is present. Put aside the entire list. Subsequent removals
can neither introduce requests nor connect two surviving
sites previously separated.
\end{proof}

Apply the last two lemmas to the pins of
Lemma~\ref{ori:agree} on the disjoint free sets $Q_i$.
The controls include the public bits and the sign choices.
A physical guard can belong to another free set.
We now have the needed agreement on every remaining
component at each node, at the intended controls.

\paragraph{Short turns.}
Work still on the raw positive views before these removals.
We include two additional families of bounded demands.
A test specifies a private triple which, on the bank and
all the private sites used in the test, normalizes to the
indicated view. Its normalization on the specified public
sites determines their options. Include the triple and
all physical witnesses outside $K$ in the survival guards.

For both tests write $a,b$ for the exterior ends and $s_a,s_b$
for the proposed signs there on the edges to their adjacent
free sites. On the part $P$ between $a$ and $b$ the required
identity is
\begin{equation}\label{ori:turn}
                    |E(P)|\bmod 2=s_a\oplus s_b .
\end{equation}
First consider a path between exterior ends through one,
two or three free sites, with every internal turn a wedge.
Equation~\eqref{ori:turn} is necessary since the signs
agree at each wedge and change across every edge.
Second, consider a path of nonfree and public vertices
bracketed at both ends by one free contact each, requiring
the outward turns also to be wedges. Require the same
parity equation on the part between the exterior ends.
At a common end of a length-zero part the two signs must
agree. In this second test use at most $d_0$ public sites
and at most $1000(d_0+1)$ nonbank private sites, besides
the bracketing contacts and anchors.

The bank can be arbitrarily large. Enumerate the bounded
sets just specified and search for a violating walk in
the ordered-edge graph on their union with $K$, using a
parity bit and requiring the initial and final wedges.
Repeated vertices do not affect the implication from
alternation. This makes the tests polynomial with bounded
activation width. When a violation is found, require a
hit of its physical support or failure of the control
values specifying the contrary signs. These demands are
necessary in the old solution by the second kind of sign
record in Section~\ref{ori:signs} and the private-end
comparison there. Put aside the resulting linear support
as in that section.

\begin{proof}[Completion of Theorem~\ref{ori:prepare}]
Suppose~\eqref{ori:round} fails on some
$U\subseteq P\setminus X$ with $|U|\le d_0$. Minimize first the number
of private vertices off $K$, then order. The minimum exceeds
$T$ in the first measure. By Lemma~\ref{ori:newtype}
its private type is listed and by
Lemma~\ref{ori:negative-ready} it is positive. Normalize
at three spaced private unit positions on its odd rim.

A stretch of consecutive nonfree private vertices lies
in one bank group. Any two sites there have a connection
of cost at most two through the bank. Their marked ranks
on the rim are thus within $402$ by
Lemma~\ref{ori:positive-distance}. Fixing one position,
all others have marked ranks within $402$ on either side.
Thus the stretch has at most $2\cdot402+1<1000$ unit sites. Between two free runs
there are at most $d_0+1$ such stretches, so every exterior
part was covered by the short-turn tests. There must be
a free site by the cost bound. The whole rim cannot be
free since the private view is comparable.

A run of up to three free sites was tested directly.
A longer induced path is prime. At its least containing
node of the raw free modular tree it uses different
children, at most one vertex of each, since a child would
otherwise give a nontrivial module of the path. The node
is prime since the path is connected and co-connected.
The exterior ends of the run each split its adjacent
end edge within the path. The two pins have the same
reversal by Lemmas~\ref{ori:tokens} and~\ref{ori:panel}.
The reference orientation or its reverse on the whole
run now gives the required alternating directions. If
a public end uses the complementary option to that in
the stored normalization, both its option and sign reverse
and the pin is unchanged. Thus every free run and every
exterior part contributes the xor of its two endpoint
signs. Let $\mathcal P$ denote these successive parts of the rim
$C$, allowing a zero-edge exterior part. Each boundary contact
sign occurs twice. Consequently
\[
   |E(C)|\bmod 2
     =\bigoplus_{P'\in\mathcal P}\bigl(|E(P')|\bmod 2\bigr)
     =\bigoplus_{P'\in\mathcal P}(s_{a(P')}\oplus s_{b(P')})=0 ,
\]
contrary to the odd rim.

All put-aside sets are linear at the chosen rates.
The union is taken only after the tests on the current
private ground have been made. Extra removals preserve
the exclusions, keeping $K$. The repeated rounds at
the start of Section~\ref{ori:tidy} now give the stated
theorem.
\end{proof}
\closingpiece{280pt}
\section{Finding the first modulator without solving a prefix}
\label{init:idea}

The algorithm of Section~\ref{ori:main} can start with
the empty graph and a sequence of numerical tests on
larger and larger prefixes. We now give a way to find
the candidates on the entire graph before making any
such test. We will need the distinction between two
tasks. For a preliminary modulator we can afford to
discard \emph{every} name on an offer. Only after we
restore the whole graph must we pay the exact price.

\begin{theorem}[A first set for transitive orientation]
\label{init:mod}
For every fixed $\epsilon>0$, on input $G,k$ one can
deterministically find a set of $O_\epsilon(k+1)$
vertices whose deletion leaves a comparability graph,
or correctly report that no such deletion of size
at most $k$ exists. The time is
$O_\epsilon(2^{\epsilon k}N^c)$ with $c$ independent of
$\epsilon$. This construction uses no fast numerical
evaluation theorem.
\end{theorem}

\begin{corollary}[Lists from the original graph]\label{init:raw}
Let $A$ be the observed vertices and put $t=k+|A|+2$.
For each fixed rate $\epsilon>0$ one can construct a family
$\mathcal L$ of lists of size $O_{\epsilon,b}(t)$ each for
one or both polarities of~\eqref{ori:target}, with positive
hits of width at most $b$. For every feasible $X$ through
$k$ some $E\in\mathcal L$ contains a feasible $Y$ satisfying
\[
                    |Y|\le |X|,\qquad Y\cap A=X\cap A.
\]
The construction takes deterministic time
$O_{\epsilon,b}(2^{\epsilon t}N^{c_b})$ given just the graph,
budget, polarities, hits and $A$. It uses no fast numerical
solver.
\end{corollary}
\begin{proof}
Use Theorem~\ref{init:mod} separately in each required
polarity, ignoring the hits and the observations.
The union of the returned modulators works in both
by heredity, even if they arose from incompatible
repairs. Restore the whole graph. Use the union as
$M$ in Lemma~\ref{ori:seen}, choosing its rate after
the size coefficient for $M$ is fixed. For example, spend rate $\epsilon/4$
in $k$ per polarity. If $|M|\le c(k+1)$, spend rate
$\epsilon/(2(c+1))$ in $k+|M|+|A|+1$ for the exchange.
This last exchange is joint when both polarities are required.
Its price is compared to $X$, with no charge for
$M$. The proof of Lemma~\ref{ori:seen} uses the
supplied-modulator construction, so this invocation
is independent of Theorem~\ref{init:mod}.
\end{proof}

\paragraph{Why the earlier preparation needs a change.}
With no initial modulator, a long obstruction may lie
entirely in a free graph. We do not have the orientations
used in Sections~\ref{ori:winding} and~\ref{ori:pins}.
We will first reduce these free graphs to signed graphs
on disjoint sets of names. Only this part uses
Theorem~\ref{lp:batch}. A sign in a positive view
compares two local orientations. In a negative view
it measures a turn around an old cycle. We will prove
that the latter test works even if a short strip of
the original graph need not have an order. Finally,
we will use one bit per component of the bank to
handle paths leaving a free graph. These bits are
controls for constructing offers. We will never
solve for their values.

\begin{center}
\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}Z{.26\linewidth}Z{.39\linewidth}Z{.26\linewidth}@{}}
\toprule
Step & Guarantee on the remaining sites & Proof\\
\midrule
Discover the views & A bank and pairwise disjoint free sets &
Lemma~\ref{init:bank}\\
Sign the free sets & A positive ball test or a negative winding test &
Lemmas~\ref{init:balls} and~\ref{init:turn}\\
Remove $Z_1$ & All free signings admit vertex bits &
Section~\ref{init:repair}\\
Extend to the bank & Every remaining minimum obstruction is excluded &
Section~\ref{init:boundary}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The empty query}\label{init:scan}
Cap $k$ by the order of $G$, and use recognition
at zero. Adjoin a protected isolate $o$. Take no
public sites, start the bank at $K=\{o\}$ and use
only the empty query in Sections~\ref{ori:discover}
and~\ref{ori:connectors}. Here and below choose
the constant $T$ for cheap failures after fixing
all the absolute radii in the arguments. It will
not depend on any rate.

\begin{lemma}\label{init:bank}
At every fixed rate in $k+2$ we can offer sets of
sites to put aside and banks to keep, both of linear
size, with the following guarantee. For every repair
$X$ of size at most $k$ some offer has $K\cap X$
empty. On the remaining ground $F$ including $K$
we have the following properties.
\begin{enumerate}
\item No failure uses at most $T$ sites of $F-K$.
The stored views have their defining triples,
sparse samples and distinguishing sites in $K$.
On any further restriction retaining $K$, every
regular failure and every failure minimizing first
the number of sites outside $K$ and then order has
a stored view, restricted to that ground.
\item The free sets $Q_i=F-N_i[K]$ are pairwise
disjoint. In a view $i$ the remaining sites lie
in the pairwise anticomplete groups $D\cup Y_D$
of Section~\ref{ori:connectors}, where $D$ is
a component on $K$ and $Y_D$ consists of its
outside neighbors. In a positive view every member
of $Y_D$ touching $Q_i$ has a proper nonempty
neighborhood in $D$.
\item The number of stored views and the sum of
the numbers of bank components are $O(k+1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The discovery oracle of Lemma~\ref{ori:newtype}
uses cheap failures, sparse samples, comparisons
of switches and minimization on the given graph.
None requires an orientation of $F$. Every new
registration or cheap failure has to meet $X$
outside the bank. Remove all such unprotected sites
on a cheap failure and put aside any unprotected
site on its second registered support. Every buyer
witnesses at most two events, so at most $2k$
events are committed on a covering history.
Corollary~\ref{ori:overlaps} charges $O(k)$
sites to the overlaps, even if some supports have
since disappeared. Recheck cheap failures after
each enlargement.

For full contacts use Lemma~\ref{ori:full}. The bank
with any nine further private vertices passes $\mathcal W$
at the start of this phase, since $T\ge9$ and there is no
cheap failure then. The proof uses no orientation on the
entire private graph. Short connectors use only incidences
in the stored switches. The component count therefore
satisfies the bounds of Section~\ref{ori:connectors}.

There are no public clauses to branch on. Simulate
blocks of $b$ proposed retentions, each proposal of
bounded size. Either commit the block, accept a
completed simulation, or roll back to its start
and put aside all its newly proposed sites. Include
rollback also for a pruned or incomplete simulation.
At the first wrong retention it removes a still
present buyer. There are at most $k$ rollbacks and
$O(1+k/b)$ committed blocks, since the number
of committed proposals is $O(k+1)$ independently
of $b$. As in Section~\ref{ori:batchschedule}, the
logarithm of the number of histories is
$O(k\log(b+2)/b+\log(k+2))$. Enforce the foregoing
bounds also on unsuccessful branches. The total
number of sites put aside is $O_b(k+1)$, and we
may take $b$ as large a fixed constant as needed.
The hereditary certificate and the final group
properties now give all three assertions.
\end{proof}

Fix such a branch. Use $F$ for this snapshot until
the next removal. We use the unit measure on
$F-K$. A minimum below minimizes that measure,
then order, unless ordinary order is specified.
\subsection{Local orientations in a positive view}
\label{init:local}

A signed graph specifies a bit $\sigma(uv)$ on each
edge. It is balanced if there are vertex bits with
$x_u\oplus x_v=\sigma(uv)$ throughout. Equivalently
every closed walk has even sign, as one sees by
propagating the bits on a spanning forest.

\begin{lemma}[Local orientation test]\label{init:balls}
Suppose every closed radius-$16$ ball of $H$ is
comparable. In polynomial time we can make a signed
graph on $V(H)$ such that for \emph{every} $S$,
$H-S$ is comparable if and only if the signed graph
off $S$ is balanced.
\end{lemma}
\begin{proof}
Use the modular decomposition facts in
Section~\ref{ori:check}. A connected component of
diameter at most $16$ already passes and needs no
signed edges. In a larger component the root is prime.
Each child is contained in a ball of radius two,
using a common external neighbor. In particular
it is comparable. Take the prime quotient $J$.
Distances between distinct children are the quotient
distances, and the diameter and radius-$16$ hypothesis
pass to $J$. It suffices to sign $J$ and replace a
quotient edge by all cross edges with its sign.
More explicitly, let $J_S$ be the restriction of $J$ to
children not emptied by $S$. We have
\[
 \begin{aligned}
      H-S\text{ comparable}
        &\ \Longleftrightarrow\ J_S\text{ comparable},\\
      \text{expanded signing off }S\text{ balanced}
        &\ \Longleftrightarrow\ \text{signing on }J_S\text{ balanced}
 \end{aligned}
\]
on this component. For both forward implications choose one
survivor per nonempty child. In the reverse direction substitute
the orientations on the remaining parts of the children, or
give each survivor the quotient bit of its child.

\step{Constructing the signing}
In $J$ choose a transitive orientation $O_v$ of
every ball $B_{16}(v)$. Let $a_v(u)$ be one if
$uv$ is directed into $v$ in $O_v$, zero otherwise.
Set
\[
             \sigma(uv)=1\oplus a_v(u)\oplus a_u(v).
\]
If these equations are balanced on a survivor,
reverse the proposal at $v$ when $x_v=1$. Since
$(a_v(u)\oplus x_v)\oplus(a_u(v)\oplus x_u)=1$,
one endpoint now proposes an incoming edge and the
other an outgoing edge in the same direction. Each induced
two-edge path has its middle vertex a source or
sink on that path. By Ghouila-Houri's theorem
\cite[Theorem~1]{ca:orient} such a graph admits a
transitive orientation.

\step{Necessity on small components}
Measure distances in $J$ before deletion. Each vertex $u$
has eccentricity greater than eight because the diameter
exceeds sixteen. Apply Lemma~\ref{ori:child}(1) with $H=J$
and $D=B_5(u)$. The quotient $J$ is prime, so all edges
at $u$ cross root children of $B_5(u)$.

Fix a component $C$ of the quotient survivor
and a transitive orientation $T_C$ of it. If
$C$ has ambient diameter at most eight, choose
$d\in C$. For each $u\in C$, both $O_d$ and
$O_u$ are defined on $B_5(u)$, and differ by a
single reversal on all edges incident with $u$.
Use this reversal as $x_u$. The resulting
proposals agree with $O_d$ on $C$.

\step{Necessity on large components}
Otherwise from each $u\in C$ take a shortest
path in $C$ to the set of vertices at ambient distance
four from $u$. Such a vertex exists by the
triangle inequality and connectedness. The path
$P_u$ is induced and stays inside $B_4(u)$.
Choose an edge $e_u$ of $P_u$ and take $x_u$
to be the reversal between $O_u$ and $T_C$
on $e_u$. At $uv\in E(C)$ the two paths
$P_u,P_v$ lie in one component of $C[B_5(u)]$.
They both cross its root children by
Lemma~\ref{ori:child}(2). Therefore
$O_u$ and $T_C$ differ by $x_u$ on $e_v$ too.
In the raw $B_5(u)$ both $e_v$ and $uv$ cross
root children. Thus $O_u,O_v$ differ by the
same bit on those two edges. With $\rho_e$ the reversal
bit used in Lemma~\ref{ori:agree},
\[
  \begin{aligned}
     \sigma(uv)&=\rho_{uv}(O_u,O_v)=\rho_{e_v}(O_u,O_v)\\
               &=\rho_{e_v}(O_u,T_C)\oplus\rho_{e_v}(T_C,O_v)
                 =x_u\oplus x_v .
  \end{aligned}
\] The paths and $T_C$ were needed only
to prove necessity.
\end{proof}

In a stored positive view every radius-$16$ ball
in the free graph satisfies the hypothesis needed
for this construction, namely comparability of
the ball itself. Indeed the proof of
Lemma~\ref{ori:localhost} uses only the stored
types and the exclusion of cheap failures. The
same conclusion holds for a ball taken after
any restriction retaining $K$. Add the bank and
normalize at the stored defining triple. This
explains the role of a \emph{local} reference
orientation. A global one on $Q_i$ will be used
only after making the preliminary deletions.
\subsection{A short interval of an old cycle}
\label{init:strip}

For each stored negative view $i$ of $F$ work with
its connected components $B$ having a vertex outside.
Use the reference search of Lemma~\ref{ori:recover}
with no public positions. When it returns a regular
reference of type $i$ with rim in $B$, take one and
give $B$ its signing from Section~\ref{ori:sign}.
A component with no such reference needs no signing.
The search and the implication from a later minimum
in Lemma~\ref{ori:recover} used the descent, the
contact bounds and Lemma~\ref{ori:newtype}. All
are available by Lemma~\ref{init:bank}. In particular,
if a later minimum on a restriction retaining $K$
has negative type $i$, its rim lies in a signed
$B$ and some site of that restriction is outside
$B$.

We need to justify one implication of the winding
test anew. The proof of Lemma~\ref{ori:windingtest}
used an order on an entire strip of the original
private graph. Here we obtain an order only on
the sites of a proposed crossing and its nearby
reference vertices. An obstruction of a different
type in the same strip could invalidate the former
argument.

\begin{lemma}[The sign of a later minimum]\label{init:turn}
Let $R$ be the reference rim in a signed component
$B$ and $R'$ the rim of any later minimum of this
type in $B$, on a restriction retaining $K$. The
sum of the edge bits around $R'$ is one.
\end{lemma}
\begin{proof}
Write $q=|R|$ and use the coordinates $c$ and
short displacements of Section~\ref{ori:sign},
with $D=400$. Every vertex of $B$ is a rim site
or sees its assigned site of $R$. Every edge
has displacement of absolute value at most $D$.
Fix $W=100(D+2)$. Take $T$ sufficiently large
compared with $D(W+10)$, so in particular
$q>10W$. Take a site $z$ outside $B$.

\step{A local assertion about the two rims}
Let $I$ be an interval of at most $W+1$ consecutive
positions of $R$, allowing wraparound. Let $U$ be
any subset of $R'$ whose coordinates lie in $I$.
Then the original graph on
\begin{equation}\label{init:window}
                     K\cup U\cup R[I]\cup\{z\}
\end{equation}
passes $\mathcal W$.

To see this, take a minimum by ordinary order
if there is a failure there. It is regular in
this host. By Lemma~\ref{init:bank} it has a
stored type $j$. For $j\ne i$ the comparison
at the start of the proof of
Lemma~\ref{ori:recover} supplies $\xi_j\in K$ with
only constantly many unit misses on $R'$ in
view $j$. We recall why this bound is independent
of the size of the bank. Take the relative switch
$s_i\oplus s_j$. In equal polarities choose a
diagnostic in $K$ opposite to its majority on the
$i$-sample. In opposite polarities choose a member
of that majority. In either case a missed position
is on the $i$-minority shore, is $\xi_j$ itself,
or sees $\xi_j$ in view $i$. The minority sites have
diameter at most two via the other stored sample
by Lemma~\ref{ori:pairs}, and those paths use $K$,
which is still present. The contact and displacement
bounds for the later minimum therefore bound the
number of unit positions in these exceptions.
On the other hand $\xi_j$ can see only constantly
many positions of the minimizing regular rim in
its own view $j$. The sites of~\eqref{init:window}
outside $K\cup U$ number at most $W+2$. This is
too few possible unit positions for a failure.

For $j=i$ every site outside $K$ except possibly
$z$ lies on the displayed reference segment or
has its chosen neighbor there. The whole segment
is included, so these sites have mutual distance
at most $W+2$ in this very host. The ball bound
in Section~\ref{ori:locality} for the minimizing
regular rim puts at most $2D(W+2)+1$ of its
positions in this region, by centering at one
such position. Allow also $z$ and a top. This
again contradicts the threshold $T$. This proves the local assertion.

\step{Applying the crossing lemma locally}
In the negative view $z$ misses $U\cup R[I]$. Thus by
derivation at $z$ the assertion for~\eqref{init:window}
gives precisely the cocomparability hypothesis of
Lemma~\ref{ori:strip} with $d=D$, $C=R'$ and $Y$ equal to
the sites of $R'$ in $I$. Use any interval of width $W$ and
levels at a quarter and three quarters of its width. We get
$|\operatorname{wind}(R')|\le1$. If the winding were zero,
a lifted range of width at least $W$ would contain the interval
of width $W$ starting at its minimum, also forbidden by that
lemma. For a smaller range use $U=R'$ in~\eqref{init:window}.
Then $R'$ with the isolated top $z$ in the negative view
contradicts the local assertion by Lemma~\ref{ori:long}.

Thus the absolute winding is one. Its parity
gives the assertion.
\end{proof}

The reverse implication needed for coverage is
simpler and requires no minimality. An odd closed
walk in $B$ contains, after splitting at chords
and repetitions, an induced cycle with nonzero
winding. Such a cycle has at least $q/D>6$
edges. Any surviving site outside $B$ is an
isolated top for it. If the whole walk is in
$Q_i$, \emph{any} site of the nonempty bank
can serve as top, even if every site outside
$B$ has been bought. These contradictions use
Lemma~\ref{ori:long}.
\subsection{One preliminary repair on the free sites}
\label{init:repair}

For a positive view take the signing of
Lemma~\ref{init:balls} on its free graph. For a
negative view take the restrictions to $Q_i\cap B$
of the signings in Section~\ref{init:strip}. There
is just one signing per selected raw component.
All these graphs have disjoint grounds, including
across polarities. In a positive view the old
survivor has a transitive orientation by normalization
at its stored triple. In a negative view the last
observation of Section~\ref{init:strip} rules out
an odd walk on old free survivors. Thus one deletion
of cost at most $k$ balances their disjoint union.

Let $J$ be this signed union with $p$ sites. Construct a
graph $L$ on $V(J)\times\{0,1\}$ with edges
\[
 \begin{aligned}
       &(v,0)(v,1) &&(v\in V(J)),\\
       &(u,b)(v,c) &&(uv\in E(J),\ b\oplus c\ne\sigma(uv)).
 \end{aligned}
\]
Choosing a set of surviving sites with consistent bits is
exactly choosing an independent set of that size in $L$.
The matching of $p$ pairs and the all-half fractional cover
give $\lambda(L)=p$. In particular
\[
       \tau(L)-\lambda(L)=\min\{|Z|:J-Z\text{ is balanced}\}\le k
\]
on the branch following $X$. By Theorem~\ref{lp:batch} obtain
a cover $C$ of size at most $p+a k$ for a fixed $a$ depending
on the rate, or reject this branch. Put aside
\[
       Z_1=\{v:(v,0),(v,1)\in C\}.
\]
Every pair has at least one member covered. Hence
$|Z_1|=|C|-p\le ak$, and the uncovered states balance $J-Z_1$.

We continue on $F-Z_1$ with $K$ unchanged. The
deletion $X$ restricted there is still a witness
by heredity, since the preliminary step removed
no protected site. Each positive free graph now
has a transitive orientation, obtainable by
recognition. Each signed negative free graph now
has a known balancing potential, obtainable by
a tree traversal. The same original references
are used in Lemma~\ref{init:turn}, even when a
vertex of a reference was put aside.

\subsection{Extending the free assignments to the bank}
\label{init:boundary}

We describe the two extensions on this common ground,
before putting aside any more vertices. Opposite
requirements will be resolved by Lemma~\ref{ori:panel}.
It returns offers of vertices. On the intended
branch, removing their entire union makes every
system consistent at its intended controls, and
this remains true after further removals. This
last feature permits several uses of the same site
as a guard.

\paragraph{Negative views.}
Fix a signed raw component $B$ and use its original
signs $\sigma$. On every component $D$ of
$B\cap K$ the sign equations are consistent.
Otherwise an odd closed walk there would give a
failure using at most one site outside the bank,
by adjoining a site outside $B$. Root a spanning tree of $D$ at $r_D$ and
let $\pi_v$ be the xor of its edge signs on the path to $v$.
For $y\in Y_D\cap B$ fix one neighbor $v(y)\in D$. A single
control $t_D$ gives the prospective values
\[
   b_v=t_D\oplus\pi_v\quad(v\in D),\qquad
   b_y=b_{v(y)}\oplus \sigma(yv(y))\quad (y\in Y_D\cap B).
\] On a component
of the remaining free part of $B$ use the known
balancing potential $a_v$ from Section~\ref{init:repair}.

For each site $z$ of the current ground outside
the original $B$, impose the following requirements
when $z$ survives.
\begin{enumerate}
\item On an edge $xy$ with both ends outside $Q_i$
require $b_x\oplus b_y=\sigma(xy)$ if the ends
survive. For each offending pair of control values
this is a bounded positive demand on $x,y,z$.
\item For an edge $yv$ with $y$ outside and $v$
inside $Q_i$, request the bit
\[
                    a_v\oplus\sigma(yv)\oplus b_y
\]
at $v$, with physical guards $y,z$. It is a
request for the common reversal of the potential
on the surviving free component.
\end{enumerate}
On the old survivor with an exterior site present
there is a balancing of all of $B$ that remains,
by the odd-walk implication in Section~\ref{init:strip}.
Use it to set the bank controls. With no such site
they can be arbitrary. The number of controls over
all the views is linear, regardless of the number
of possible guards $z$. Use the bounded-demand
construction of Section~\ref{ori:signs} and
Lemma~\ref{ori:panel} on the disjoint free graphs,
omitting bank members from all lists of possible
purchases.

After the offered removals, in every $B$ with
a surviving exterior site the sign equations
can be satisfied. Give each free component its
requested reversal, arbitrary if none is requested.
The second requirement handles every boundary
edge and the first handles every remaining edge
outside the free graph. A later negative minimum
would contradict Lemma~\ref{init:turn} in one such
$B$, since Lemma~\ref{ori:recover} provides an
exterior survivor.

\paragraph{Positive views.}
We can orient each remaining free graph $Q_i$
transitively. Denote this reference by $O$. We
explain how to replace the raw orientation used
for private ends in Section~\ref{ori:signs}.
Fix a bank component $D$ and take the members $y$
of $Y_D$ having at least one remaining free
neighbor. Their cuts on $D$ are nonconstant.
In a transitive orientation of the graph with
one such contact for $y$, all edges from $y$
to $D$ and to the free graph have the same
sign at $y$, since $D$ misses the free graph.

For any two or three such sites take $K$, the
sites and one free neighbor of each. This uses
at most six sites off $K$. It passes $\mathcal W$,
and normalization at the stored triple gives
the positive view. The respective cuts of $D$
are all monotone in the resulting orientation
of $D$. The direction across a cut is forced
by the sign of the spokes, by the wedge with
the missed end. By Lemma~\ref{ori:universal}
the relative spoke signs for any pair are fixed
and computable. Choose one reference site per
nonempty family. Let $\delta_{yy'}$ be the computed xor of
the spoke signs for $y,y'$. On triples the comparison gives
$\delta_{yy'}=\delta_{yy_0}\oplus\delta_{y_0y'}$.
Thus we may write
\[
                 s_y=t_D\oplus\delta_{yy_0}
\]
for a fixed reference $y_0$, taking $\delta_{y_0y_0}=0$.
This works even when $y_0$ is bought. Choose $t_D$ from any
surviving spoke that is needed, or arbitrarily if there is
none.
Consequently one control bit per $D$, together
with the fixed offsets, describes the signs
of every old surviving site with a surviving
free contact.

Use these signs in Sections~\ref{ori:pincomparison}
and~\ref{ori:laminar}. At a split edge of the free
graph compute the required reversal relative to
$O$ on \emph{that edge} by~\eqref{ori:pinbit},
using the spoke sign at the owner. It need not be the same expression
for all edges of a row. The proof of
Lemma~\ref{ori:agree} needs a common orientation
only on the free graph. To compare two pins it
uses that orientation, the true one on the
survivor, and a local orientation of a ball
together with the two origins and $K$. The last
exists by the very same argument as in
Lemma~\ref{ori:localhost}. The wedge comparisons
apply to the computed signs since they are the
true signs at every active pin. Hence the
agreement on a prime node and the nested-module
and separator calculations apply without change.

Include also the short turns of
Section~\ref{ori:laminar}. Here there is no public
site and all edges are in the fixed stored view.
For a through path of one to three free sites
and for a nonfree stretch bracketed by free
contacts, compare the signs at the two exterior
ends. The tests have at most $1000$ nonbank
sites in such a stretch and at most two further
contacts. The sign expressions are fixed up to
one control per end. They are necessary under
$X$ by normalizing at the stored triple. Use
the bounded-demand construction to put aside
the indicated sites.

\begin{proof}[Conclusion of Theorem~\ref{init:mod}]
Remove the union of the sets offered for these
requirements, always retaining $K$. If the graph
left on a covering branch fails, minimize first
in unit sites and then in order. Its stored view
cannot be negative by the sign argument above.
A positive minimum must have a free site. Otherwise
the whole rim is in one bank group, where distances
via $K$ cost at most two, contradicting
Lemma~\ref{ori:positive-distance}. It cannot lie
entirely in the free graph since that graph is
now comparable.

Break the odd rim into its free runs and intervening
nonfree stretches. Each latter stretch lies in
one bank group and has fewer than $1000$ unit
positions by the same distance bound. The short
turns therefore apply. A longer free run is an
induced path on at least four sites and crosses
children of one prime node of the free graph.
Its two pins agree by the separator and nested
module rules, exactly as in the conclusion of
Theorem~\ref{ori:prepare}. Each piece now satisfies~\eqref{ori:turn}. All signs cancel in the sum
around the rim, which is impossible.

Thus the surviving graph passes $\mathcal W$.
It contains the formal isolate, so its real part
is comparable. Verify this directly on each
proposed removal and keep the first successful
one within the size bound. Reject only if no
such branch succeeds. At each fixed rate the
union removed has size $O_\epsilon(k+1)$ and
there are constantly many successive calls on
linear scales. Divide the prescribed exponent
between them, choosing each rate after the
preceding size bounds. The exponents of the
input polynomials are uniform. No step searches
for the true purchase $X$ or enumerates the
bank assignments.
\end{proof}
\section{When one cut of a short interval suffices}\label{lc:opening}

The local hypothesis in Lemma~\ref{init:balls}
turns a comparability test into a signed graph
test. There is a different consequence of
local information in the complementary polarity.
Here the signature of every long induced cycle
is the same, including on cycles of even length.

\begin{theorem}[Local cocomparability]\label{lc:cuts}
Let $J=\overline G$ and assume every closed
radius-$1000$ ball in $J$ induces a
cocomparability graph. One can find a
minimum-weight deletion to comparability
in $G$ in polynomial time, allowing protection
and nonnegative integer weights, or correctly
report infeasibility. There is also a signing
of $E(J)$, computable in polynomial time,
such that for every $X$ the graph $G-X$ is
comparable exactly when the signing on $J-X$
is balanced.
\end{theorem}

\begin{proof}
Work throughout in $J$. For an initially failing component
we will specify overlapping intervals of a cyclic order. A
remaining long induced cycle must traverse every interval.
Conversely a surviving traversal of each interval will let us
construct a closed walk with odd sign. Thus we need only
separate the ends of one interval, chosen at minimum cost.

\step{Which obstructions remain}
The ball hypothesis
persists on induced restrictions. On these
graphs the only obstructions we have to test
are induced cycles of length at least five.
Here are the details of this use of the
obstruction lists. In a minimal failure with
an asteroidal triple, use the witness list
in~\cite[Definition~4.8 and Theorem~4.9]{JK}.
Apart from the holes, the bounded exceptions
fit in a ball of radius ten. In a large path
witness a center sees all but at most two
positions of the path, and the remaining top
has a center neighbor. These graphs fit in
such a ball too. With no asteroidal triple use
the complementary list in~\cite[Definition~4.16
and Theorem~4.17]{JK}. The complement of a
long cycle or of the long path in one of the three
remaining families has diameter at most three.
There are at most two further vertices, and
a minimal failure is connected, since disjoint
unions preserve cocomparability. Again these
graphs have diameter at most ten. Conversely
no induced cycle of length at least five is
cocomparability, as seen in
Section~\ref{ot:dictionary}.

\step{Choosing coordinates}
Take one failing component and a shortest
induced cycle $C$ of length $q\ge5$ there.
Enumerate induced paths $a,b,c,d$ on four
vertices. Find a shortest $d,a$ path with
interior outside $N[b]\cup N[c]$. A successful
trial closes an induced cycle of length at
least five and $C$ supplies a trial attaining
the minimum. Since a ball at a cycle vertex
cannot contain $C$, we have $q\ge2002$.
Index $C$ by $p_i$ modulo $q$.

An outsider with a neighbor on $C$ has all
contacts in three consecutive positions.
Indeed a gap between consecutive contacts
of length from $3$ to $q-3$ would close a
shorter induced cycle with the outsider.
A gap of length at least $q-2$ gives the
claim, including a sole contact. Otherwise
every gap has length one or two. If $p_i$
is missed, choose contacts among $p_{i-3},p_{i-2}$
and among $p_{i+2},p_{i+3}$. Together with
$p_i$ these form an asteroidal triple, using
the outsider between the two contacts and
the short cycle segments for the other two
paths. The witness lies in a radius-five ball.
Seeing the whole cycle contradicts the ball
hypothesis directly.

Every vertex of the component lies on or sees
the cycle. Otherwise take an edge $xy$ with
$x$ seeing the cycle and $y$ missing it.
Write the contacts of $x$ inside $[i,i+2]$.
Now $y,p_{i-2},p_{i+4}$ form an asteroidal
triple. Use the short cycle segment to avoid
$y$ and go via $x$ and one of its contacts
on the other two paths. This is a witness
in a ball of radius ten.

Choose one contact as coordinate for each
outsider and use coordinate $i$ at $p_i$.
Each edge has circular displacement at most
$d=10$. Indeed for an edge between outsiders
whose coordinates are farther apart, their
contact arcs are disjoint with both intervening
gaps longer than two. Take the shorter gap
between extreme contacts. Closing it via the
two outsiders gives an induced cycle of length
at least five and at most $q/2+3<q$.
The bound for edges meeting $C$ is immediate.

\step{A sign for every surviving cycle}
Lift a walk to integer coordinates by using
the unique increments in $[-d,d]$. The sum
around a closed walk divided by $q$ is its
winding. Each strip of at most $300$ consecutive
coordinates together with the corresponding
reference segment lies in a ball of radius
$1000$. Hence Lemma~\ref{ori:strip} applies to any such strip
with these coordinates. In particular for an induced cycle
of length at least five take an interval
$[b,b+120]$ with levels $b+30,b+90$. Its absolute winding
is at most one. If the winding were zero, take $b$ to be the
minimum of the closed lift. Its range has width less than
$120$ by the same lemma. This puts the entire cycle in a
ball of radius $1000$, contradicting the hypothesis.
Thus such a cycle winds once in absolute value. Triangles
and squares have winding zero since $4d<q$.

Give each edge the bit in Section~\ref{ori:sign}
with these coordinates and displacements.
The parity of a winding is its sign sum.
By splitting along chords and at repetitions,
the sign sums on induced cycles determine
balance of every restriction. This proves
the asserted equivalence for all deletions.
Components passing initially can use all
zero signs.

\step{The cut windows}
Put $L=60$, $m=\lfloor q/L\rfloor$ and
$a_i=\lfloor iq/m\rfloor$ for all integers
$i$. Thus $a_{i+m}=a_i+q$ and successive
gaps are between $L$ and $2L$. Use, modulo
$q$, the window
\[
      [a_i-d,a_{i+2}+d]
 \quad\text{with ends}\quad
      [a_i-d,a_i],\qquad [a_{i+2},a_{i+2}+d].
\]
It has length at most $4L+2d<300$.
Write $B$ for this original component of $J$, $W_i$ for
the sites in window $i$ and $S_i,T_i$ for its end sets.
For every $X\subseteq B$,
\begin{equation}\label{lc:one}
 \begin{aligned}
     J[B\setminus X]\text{ is cocomparability}\quad
     \Longleftrightarrow\quad
     &\text{for some }0\le i<m\text{ there is no path}\\[-2pt]
     &\text{from }S_i\setminus X\text{ to }T_i\setminus X
           \text{ in }J[W_i\setminus X].
 \end{aligned}
\end{equation}
Indeed, a remaining long induced cycle winds. Its repeated
lift reaches every level in one of the two directions. Trim
between the last position at or below $a_i$ and the first
subsequent position at or above $a_{i+2}$. Since each step
has size at most $d$, this is a crossing of window $i$.
Conversely choose a remaining crossing path
in each window and repeat these choices
periodically in the lift. On the overlap of
consecutive windows both paths traverse the
gap from $a_{i+1}+d$ to $a_{i+2}-d$.
Trim to those passages. They lie within
$[a_{i+1},a_{i+2}]$ and the gap is at least
$40>2d+6$. Lemma~\ref{ori:strip} makes them meet
or touch. The connection is in the same
lifted overlap since displacements are short.
Consequently the paths connect a vertex
to its own translate one period later,
giving a closed walk of winding one.

\step{Computing the optimum}
For each window split its vertices into
inputs and outputs with the corresponding
prices on the internal arcs. Join source
and sink to the specified terminal sets
so terminal deletions are charged as well.
For protected sites and all other arcs use capacity
$M=1+\sum_{v\text{ unprotected}}w_v$. Write $\kappa_i$ for
the minimum cut value. By~\eqref{lc:one}, if the minimum
is below $M$ then
\[
               \operatorname{opt}(B)=\min_{0\le i<m}\kappa_i .
\]
A deletion separating the ends of a window restricts there to a cut of no
greater cost. Conversely the sites of any cut of cost below
$M$ suffice in the whole component. If the minimum is at
least $M$ there is no permissible repair. Otherwise sum the
optima on separate components and take their chosen cuts. The flows and the
coordinate construction are polynomial,
also for binary prices.
\end{proof}
\clearpage
\unit{ordprice}{A joint exchange for connected requests and paths}
\section{When losing access to a vertex does not pay for it}
\label{ori:payment}

We have put aside sites so that bounded public extensions
are well behaved. We now need purchases in the original
graph. We use Lemma~\ref{ori:tuples} with polynomial
activations. At every fixed rate in $k+m+2$ it gives
lists containing, for each affordable setting of the $m$
controls, an actual minimum deletion on the original gates.
Its last step uses closest cuts in that very network.
The use of the original gates is important for both
applications below. A second distinction is that an unbought
gate can be unreachable behind a cut. A demand forbidding
reachability alone does not force a purchase.

\paragraph{Forcing a payment.}
In this directed model, a static implication
\[
       u\text{ reachable}\quad\Longrightarrow\quad
                              v\text{ bought}
\]
can be imposed by adding the arc $uv$ and forbidding
simultaneous reachability of $u,v$. On a solution satisfying
the implication, every added arc out of a reachable gate
ends in a bought gate. There is no first newly reached
vertex. Conversely the arc would reach an unbought $v$,
contrary to the prohibition. A self-implication uses a
singleton prohibition. Both parts matter, since a pair
alone could leave $v$ unbought behind some other cut.
We use added arcs only when the implication is static.

\paragraph{Postponing a payment.}
Suppose $u$ lies in the network under consideration and $v$
on a disjoint ground to be treated later. Write $u\leadsto v$
for the requirement that reaching $u$ entails buying $v$.
During the first calculation hold the old decisions at
the later sites. Forbid reaching $u$ under the nonvanishing
test $g_X(\alpha_v)$ of~\eqref{ori:rootpoly}. The old solution
satisfies these tests, so the minimum directed purchase can
only be cheaper. Every later target of a reachable trigger
is still an old purchase. It remains to identify a small
set on which to retain those purchases without knowing $X$.

Fix an offered list $L$ from Lemma~\ref{ori:tuples}. Give
each $a\in L$ one hidden bit $r_a$ for reachability under
the intended new directed purchase. Write $f_i$ for the source
activation polynomial at port $i$. For $u\notin L$, let $I(u)$
be the ports with a path to $u$ avoiding $L$, and $B(u)$ the
listed gates with a path to $u$ avoiding $L$ after its start.
These sets depend only on the network and $L$. Put
\[
   p_u=\begin{cases}
            r_u, &u\in L,\\
            \displaystyle\sum_{i\in I(u)}f_i^2+
                         \sum_{a\in B(u)}r_a^2, &u\notin L,
        \end{cases}
       \qquad q_v=\sum_{u:\,u\leadsto v}p_u^2.
\]
The last listed vertex on a path, or the source if there
is none, shows that $p_u\ne0$ precisely for reachable $u$,
as in Proposition~\ref{tuple:cnf}. Here the bits represent
actual reachability in the coverage proof. We do not guess
them. The $q_v$ have bounded degree in $O(k+m+2)$ parameters
at a fixed rate, and their support lies in the old purchases.

Apply Lemma~\ref{S:lem:basis} at a fixed rate to the $q_v$.
One linear list contains every required target. Retaining
all the old purchases on this list in the later calculation
therefore discharges every implication. The same old purchase
can pay for any number of triggers.
\section{One bit for all marked connections}
\label{ori:jointprice}

A clique tree records connectivity in a chordal graph.
A line records connectivity in the ordered graphs that
arise from a transitive orientation. We first give a
condition under which the same calculation works on both.
The only tests of the condition involve at most four
vertices at a time. In the calculation a vertex can
also affect the requirements in arbitrarily many other
graphs.

The point is to preserve paths on the vertices surviving
\emph{both} solutions. Take two triangles sharing an
edge $uv$ and call their other vertices $s,t$. Buying
$u$ or buying $v$ gives the same connection between
$s$ and $t$. Buying both disconnects them. For example with $X=\{u\}$, replacing $X$ by
$Y=\{v\}$ would lose the path $s,v,t$ in the common graph.
The exchange below keeps \emph{all} induced paths between
surviving terminals in the first solution. This is the
condition used in Section~\ref{ov:joint}. Theorem~\ref{ori:price}
provides it for a family of requests. The next three sections
explain which requests to make and how to use the surviving
paths to recover orientations.

\subsection{The allowed observations}\label{ori:jointmodel}

Let $V$ be a ground of unit-price sites. The graphs
have disjoint vertex sets in $V$. For a purchase $D\subseteq V$
a site survives if it lies in $V\setminus D$. We call the graph
before purchases the \emph{raw} graph. There may be protected sites, positive clauses of
bounded width on the purchases and individual observations
of purchase bits. A surviving component has a single bit,
called its sign. A \emph{request} specifies a sign on a
nonempty connected support of bounded size if the support
survives. We can also observe the sign at a specified
surviving site together with its status. Clauses and
ordinary requests for either sign may be activated by
bounded-degree polynomial nonvanishings in common rational
controls. Use the polynomial bit bounds of
Lemma~\ref{ori:tuples}. Intersect a bounded number of
tests by multiplying, take unions by sums of squares
and specify either bit by its own test. We require
unambiguous values on the settings followed in the proof.

\paragraph{Graphs represented on a tree.}
Give each vertex $v$ a nonempty closed subtree $S_v$ of
a supplied finite tree. Points in edge interiors are
allowed. Subdivide at all specified positions. The
\emph{items} are the singletons and the edges of the graph.
The carrier of a singleton is $S_v$. For $A\subseteq V(H)$ let
$\mathcal H(A)$ denote the smallest subtree containing all
$S_v$ for $v\in A$, and write $\mathcal I(H)$ for the items
of the represented graph $H$. Thus $\mathcal H(\{u,v\})$
is the carrier of the edge $uv$. Require
\begin{equation}\label{ori:touch}
 \mathcal H(I)\cap\mathcal H(J)\ne\varnothing
       \ \Longrightarrow\ H[I\cup J]\text{ connected}
          \qquad(I,J\in\mathcal I(H)).
\end{equation}
One tree can represent a disconnected graph. For a
chordal graph use occurrence subtrees in a clique tree,
joining the trees of different components arbitrarily.
The two subtrees of an edge meet, so an intersection
of carriers gives a common bag containing a member
of each item. In an \emph{ordered graph} place the
vertices at distinct points of a line in the given
order. Require that between the ends of every edge
each vertex sees an end. When two closed spans meet,
one contains an endpoint of the other, so
\eqref{ori:touch} holds here too.

\begin{lemma}\label{ori:hulls}
Condition~\eqref{ori:touch} holds exactly when on every
induced restriction the tree hulls of the different
connected components are pairwise disjoint.
\end{lemma}
\begin{proof}
The hull of a connected set is the union of its singleton
and internal edge carriers. This union is connected by
a spanning tree of the set. Thus an intersection between
two component hulls violates~\eqref{ori:touch}. Conversely
a failing pair of items already gives an induced restriction
on their at most four sites witnessing failure of disjointness.
\end{proof}

Mark tree positions. An item is \emph{live} if all its
members survive. A mark is occupied if a live carrier
contains it. Record occupancy and the partition of occupied
marks by the component covering them. This is well defined
by Lemma~\ref{ori:hulls}. More precisely, for marks $M_H$
and deletion $D$, let
\[
   \mathcal R_H(D)=
      \{M_H\cap\mathcal H(C): C\in\operatorname{cc}(H-D)\}
                     \setminus\{\emptyset\}.
\]
This is a partition of a subset of $M_H$. The missing
marks are exactly the unoccupied ones. We may also specify terminals,
observing their statuses and the partition of the survivors.
Add a mark in each terminal subtree and at each site whose
sign is observed. Even a bought terminal can have an
occupied mark, which is why we keep its own status.

Here a request may additionally require survival of a
bounded number of guards anywhere on the ground. Specify
for each request a point in the hull of its support
that also lies in the hull of the marks. For a line,
marking its two ends suffices and we can choose any
support vertex. More generally the intersection can
be checked directly. In particular a tree with no marks
has no requests of this kind.

\paragraph{Graphs used only for signs.}
Here the ordinary requests use just their connected supports
and the control tests. In addition, a site $z$ outside the
graph may \emph{own} a fixed row $r_z$ on a raw component.
Its entries are arbitrary symbols, used only for equality.
An edge $e=uv$ is \emph{split} by this row if
$r_z(u)\ne r_z(v)$. For each such edge the controls prescribe
a bit $d_{z,e}$, even when $z$ is bought. For a component
$C$ after purchase $D$, with sign $s(C)$, impose
\begin{equation}\label{ori:owner-rule}
      z\notin D,\quad e=uv\in E(C),\quad r_z(u)\ne r_z(v)
                       \ \Longrightarrow\ s(C)=d_{z,e}.
\end{equation}
There is at most one row per owner per raw component, but one
owner can act in many graphs. The tests for the two bit values
are bounded-degree nonvanishings as above. At every setting
under consideration exactly one value is prescribed on each
split edge. Different owners, and even different edges of a
single row, may prescribe different bits. There is no separate
activation test that suppresses an individual split.

\begin{theorem}[Joint exchange]\label{ori:price}
Let $t$ be the sum of $k$, the numbers of controls,
individual observations, terminals and marks, and two.
For every fixed $\epsilon>0$ one can construct lists
of $O_\epsilon(t)$ original names in deterministic
$O_\epsilon(2^{\epsilon t}N^c)$ total time. For every
feasible reference $X$ of size at most $k$ at the
given controls, some list contains a purchase
$Y$ of size at most $|X|$ satisfying the same clauses
and requests at the same controls and preserving the
individual observations. In each represented graph $H$
the terminal statuses and partitions agree under
$X,X\cup Y,Y$, and
\begin{equation}\label{ori:three}
       \mathcal R_H(X)=\mathcal R_H(X\cup Y)=\mathcal R_H(Y).
\end{equation}
Every induced path between distinct surviving terminals
after $X$ is present after $X\cup Y$. The exponent $c$
is independent of the rate.
\end{theorem}

For an order include the two ends in the accounting.
The theorem then allows linearly many nonempty orders.
There is no bound on the number of unmarked clique
trees without requests. The proof has three parts.
\begin{enumerate}
\item Replace the original signs on a represented graph
by a small collection of extra marks and reserved hits
(Lemma~\ref{ori:recover-sign}).
\item Use the freed bit to keep the partition of the marks.
After the exchange, restoring specified old survivors will
preserve even the old terminal paths
(Lemma~\ref{ori:restore-tree}).
\item Pay jointly for these temporary bits and the signs on
all remaining graphs (Lemma~\ref{ori:binary}). Undo the
temporary coloring and recover the original signs.
\end{enumerate}

\paragraph{Offers and reservations.}
An entire offered list is known on its branch. Introduce
hidden Boolean controls for old statuses on this list
or one-hot flags designating one choice per menu when
the total menu length is linear. This costs linearly
many scalars. To reserve hits on bounded positive clauses
true at $X$, take an inclusion-minimal subhitter of $X$.
The activated-row construction of Section~\ref{multi:defaults}
puts it on a linear offer on a covering branch. Keep
the old purchases on the offer, using their status bits
as controls. Thus if the offer is $L$ the later purchase
must include $X\cap L$. It can also buy other sites of
$L$ unless their individual statuses were fixed. At no step do we enumerate their values.
Even auxiliary graphs depending on a list use the whole
offered list with conditional restrictions. A covering
choice of the hidden values follows one reference
throughout the proof.

\subsection{Keeping the first opposing request}\label{ori:ordprice}

\paragraph{A panel for two signs.}
For a request $p$, let $A_p$ be the union of its support
and its physical guards. Fix a designated vertex $v_p$
of its support. The request is \emph{enabled} if its
control polynomial $f_p$ is nonzero, and \emph{effective}
on $D$ if also $A_p\cap D=\emptyset$. Write the two possible
signs as separate records if necessary. An observed sign
gives a singleton request with the observed old value. On
a tree we distinguish $v_p$ from the specified \emph{point}
of the support hull. Only $v_p$ is used in the next lemma.

\begin{lemma}[Separating opposite designations]\label{ori:two-panel}
Suppose the effective requests on $X$ are consistent on
each component. At every fixed rate in $t$ we can offer sets
$P$ of $O(t)$ sites, called panels. On a covering offer,
for every enabled opposite pair $p,q$,
\begin{equation}\label{ori:strong-panel}
     v_p,v_q\text{ in one component off }P
          \quad\Longrightarrow\quad
          (A_p\cup A_q)\cap X\cap P\ne\varnothing .
\end{equation}
The implication persists on enlarging $P$.
\end{lemma}
\begin{proof}
On the bidirected disjoint union give $v_p$ a source
or sink port according to its requested sign, activated by
\[
                f_p\prod_{u\in A_p}g_X(\alpha_u)\ne0.
\]
The product has bounded degree by~\eqref{ori:rootpoly}.
The ports are separated by $X$, so Theorem~\ref{val:main}
gives a linear offer $P_1$ containing a minimum separator.
The offer may also include all individually observed sites.

For every pair as above with $v_p,v_q$ connected off $P_1$,
require a hit on $A_p\cup A_q$, activated by $f_p f_q$.
Indeed if the hit were missing at $X$, both ports would be
active and a path off $P_1$ would avoid the separator. Take a
linear offer $P_2$ reserving these hits and set $P=P_1\cup P_2$.
Any pair still connected off $P$ was connected off $P_1$,
and $X\cap P_2$ hits its row. This proves the implication.
Enlarging $P$ only disconnects further pairs and retains all
old hits on $P$.
\end{proof}

Consequently, if $Y$ retains $X\cap P$, any component after
$Y$ missing the panel admits a consistent sign. Indeed two
effective opposite requests there would both avoid the
hit in~\eqref{ori:strong-panel}.

\paragraph{The skeleton of the marks.}
Apply Lemma~\ref{ori:two-panel} to the represented graphs
and reserve the old purchases on the chosen panel.
Add a point of each panel site as a mark. In each
nonempty hull of marks add all branchpoints of the
hull. This at most doubles the count. Call these the
initial marks and join consecutive ones to obtain
a tree, the skeleton. Each skeleton edge represents
a path, called a corridor. We know which marks and
corridors to use even though the occupancies and
signs on them are hidden. Give each initial mark
an old occupancy bit and, when occupied, the sign
of its old component.

At any occupied initial mark require a hit on the
support and guards of each publicly enabled contrary
request whose specified point is there. From each
occupied end of each corridor order the requests
with specified point in the open corridor by increasing
distance to that end. Break ties arbitrarily. Use
as the stopping point the first old effective contrary
request, with a dummy beyond the list when there is
none. Corollary~\ref{val:first} supplies menus of
linear total length, since the old activations have
bounded degree and there are only linearly many
lists. Include \emph{all} real offered points as
further marks. For every publicly enabled contrary
request at a strictly earlier position than the
selected point, require a hit on its support and
guards. For the dummy take the entire open corridor.
Use the chosen-entry flags for these clauses.
They hold at $X$. The case of equal positions needs
no further hits.

\begin{lemma}[Recovering signs]\label{ori:recover-sign}
Fix the old controls. Suppose $Y$ retains the reserved
purchases, satisfies the additional hits, and has the same
enlarged marked record and individually observed statuses as
$X$. Then its surviving components admit signs meeting all
the original requests and observations.
\end{lemma}
\begin{proof}
Give a new component meeting an initial mark the
old sign there. If it meets several, their old
components coincide. An effective contrary request
in the component has its point in its hull, by
connectedness of its support. It cannot be at an
initial mark. Follow the path from the initial
mark to that point and take the last initial mark
on the path. The remainder lies in a single corridor,
since its branchpoints were included. Earlier contrary
requests have been hit. Let $m$ be the last initial mark and $b$ the real stopping
point, if any. For a remaining contrary request at point $a$,
the path $[m,a]$ contains $b$, including when $a=b$. Thus
the new hull covers both $m$ and $b$.
But $m$ and $b$ had opposite signs and so belonged
to different classes in the old record.
In the dummy case every contrary request there was
hit. A component avoiding the initial marks misses
the panel, so the pair clauses suffice. The singleton
requests restore all observed signs.
\end{proof}

Only statuses and positive hits on physical sites
are used in this recovery. In particular a guard
can be paid for in a different graph.

\subsection{One binary coloring of the entire partition}
\label{ori:onebit}

Close the enlarged marks under branching again. In
the resulting skeleton the marks occupied by any one
old component induce a connected subtree, since its
hull contains the whole path between any two of its
points. Erase the unoccupied marks from the skeleton
and contract each occupied class. The result is a
forest. Two-color it, giving the color of each node
to the corresponding old component. Give other old
components arbitrary colors. These are temporary
bits. Three successive classes along a path can have
colors $0,1,0$. A merger of the two outer classes
would have to reach the middle class too.

A skeleton edge is \emph{joined} if its two ends
belong to one occupied class. Use hidden bits for the
occupancies, colors and joined edges. The construction
uses these data only on their true old setting.
On the represented graphs discard the sign requests,
keeping the hits of Section~\ref{ori:ordprice}. Use
the following ordinary requests for colors and
additional positive clauses.
\begin{enumerate}
\item At an empty mark require a hit of every item
covering it. At an occupied mark request its color
on each covering item if live.
\item For each old live item $I$ whose carrier meets
an occupied mark or the closed path of a joined edge,
request the corresponding color at each site of
the closed graph neighborhood $N[I]$ if that site
survives. Use a separate singleton request at each
site, including each member of $I$.
\end{enumerate}
The second instruction uses the mark or edge flags
and the fixed test
\[
                       \prod_{v\in I}g_X(\alpha_v)\ne0 .
\]
The coefficients of the old root polynomial cost
$k+1$ controls over \emph{all} trees. This trigger
is never recalculated on the new purchase. An item
triggering the instruction belongs to the component
of those marks by Lemma~\ref{ori:hulls}. All its
old surviving neighbors have that color too, so
the temporary assignment is feasible at $X$.

\begin{lemma}[Restoring the connections]\label{ori:restore-tree}
Suppose a purchase $Y_0$ admits a constant color on
each surviving represented component satisfying these
requests, and retains an old subhitter of the clauses.
Let $L_H$ be the union in the tree of the occupied marks
and the closed joined corridors. Put
\begin{equation}\label{ori:save}
  Z_H=\bigcup\left\{I\in\mathcal I(H):
     I\cap X=\emptyset,\ \mathcal H(I)\cap L_H\ne\varnothing\right\},
  \qquad Z=\bigcup_H Z_H.
\end{equation}
Then $Y=Y_0\setminus Z$ satisfies~\eqref{ori:three} on every
represented graph.
If the terminal statuses have been kept, every old
induced terminal path survives on the common vertices.
\end{lemma}
\begin{proof}
By~\eqref{ori:save} the sites of $Z$ are precisely those
in the old live items of the second instruction. In particular
\[
        X\cap Y_0\subseteq Y,\qquad
        Z_H\subseteq V(H)\setminus (X\cup Y),\qquad |Y|\le |Y_0|.
\]
Thus no reserved purchase is lost.

\step{Colors after restoration}
Restore the sites of $Z$ with their old colors.
Adjacent restored sites agree by the old assignment,
and a neighbor already present has the required color
by the instruction on the entire closed neighborhood.
Any singleton instruction at a restored site agrees
by old feasibility. At an occupied mark some old item
there is now fully present. Every newly live item
there touches or meets it by~\eqref{ori:touch}. Thus
the new component has the prescribed color at each
occupied mark. Empty marks remain empty by the hits.

\step{No split on the common survivors}
Each joined corridor is entirely covered by old live
items, all now present even on the common vertices.
The intersections of their carriers with the corridor
form a finite closed cover by intervals. Its intersection
graph is connected, since otherwise the corridor
would be a disjoint union of two nonempty closed sets.
By~\eqref{ori:touch} the graph members of these items
are connected. Hence no old class splits even in the
common survivor.

\step{No merger on the new survivors}
Conversely a new component reaching
two marks covers the entire path between them. It
cannot traverse an old empty mark, nor two consecutive
occupied marks from different classes, since those
have different colors. This excludes every new merger.

\step{Why all the old induced paths survive}
Take an induced terminal path $P$ after $X$. Let $L$
be the tree path between its terminal marks. It lies
in the old class, so every point of $L$ belongs to
an occupied mark or a joined corridor. Both terminals
belong to $Z$ by their singleton items. For an internal
vertex $v$, the two pieces of $P-v$ are anticomplete
by inducedness. Their hulls are disjoint by
Lemma~\ref{ori:hulls} on this restriction. Writing $A,B$ for their vertex sets,
the two disjoint closed hulls contain the respective
endpoints of $L$. Thus by connectedness of $L$,
\[
    L\setminus\bigl(\mathcal H(A)\cup\mathcal H(B)\bigr)
                     \ne\emptyset,\qquad L\subseteq\mathcal H(V(P)).
\]
Choose a point of the difference. The singleton and edge
carriers of $P$ cover the path hull. Any such item covering
this point contains $v$, so $v\in Z_H$. This argument also explains
why restoring only vertices whose own subtrees meet
$L$ would be insufficient. On a line the internal
vertex of a two-edge path $a,v,b$ may lie beyond
both ends, in the valid order $a,b,v$. The carrier of
$av$ still covers the whole route from $a$ to $b$.
\end{proof}

The calculation uses a single color bit per live
site whatever the number of components. Both additions
to the construction matter. At three leaves of a star
three different old classes need not be separable by
a coloring of the leaves alone. The empty or colored
branchpoint accounts for the third possibility.
For the neighborhood instruction, use the path
$a,v,b$ in its natural order with the ends marked.
If $X=\{v\}$ the ends receive different colors.
A tentative purchase of both ends would leave $v$
free of demands if we requested colors only at the
ends. Restoring them would then merge the classes.
The two closed neighborhoods give contrary requests
at $v$ and preclude precisely this error. Extra
isolated purchases in $X$ can make the two costs equal.
\subsection{The single calculation with binary requests}
\label{ori:bits}

Use all the represented graphs with their temporary
color requests, all the other graphs with their original
sign requests, and any remaining names as isolated
vertices. Call the resulting bit in either use a color.
At represented sites keep the observed statuses, using
Lemma~\ref{ori:recover-sign} for observations of original
signs. Elsewhere keep observed signs as well. Reserve
old hits for all the positive clauses, including the
new ones. Keep every required old purchase on those
offers. At an observed site insist on the actual old
trit, bought or held with either color.

There is one precaution about owners. For each split
edge with owner $z$ include also an ordinary request
for $d_{z,e}$ on that edge $e$, conditional on
$g_X(\alpha_z)\ne0$.
This is valid at $X$. It anticipates in particular
the restoration of a represented owner in
Lemma~\ref{ori:restore-tree}. The ordinary copy remains
in force even if $z$ is temporarily bought. We prove
the following assertion on the disjoint union, using one
column per physical owner on each raw component, zero
when it has no row there.

\begin{lemma}[Binary requests]\label{ori:binary}
Consider the disjoint union just described. Ordinary
requests have control tests and a connected support of bounded
size. Allow~\eqref{ori:owner-rule}, observed trits, protection
and reserved old purchases. At every fixed rate in $t$ there
are linear lists of sites, one supporting for each feasible
reference $X$ a purchase of cost at most $|X|$ at the same
controls, satisfying these requirements.
\end{lemma}
\begin{proof}
We apply Lemma~\ref{ori:two-panel} twice. The first panel
makes all remaining splits in a component prescribe the
same bit. The second handles the new requirements received
from the boundary of that component. These steps use the same
old solution and keep one purchase bit per physical name.

\step{Removing a panel}
For a split edge $e=uv$ of owner $z$ the support is
$\{u,v\}$ and the charged set is $A_p=\{u,v,z\}$. Use the
control test for its prescribed sign. For an ordinary request
$A_p$ is just its support. Apply Lemma~\ref{ori:two-panel} to
all these requests. Include all individual observations in
the panel $P$ and keep the old trits on $P$ fixed by controls.
Use the following rules whenever we remove a panel.
\begin{enumerate}
\item Simplify positive hits at the fixed statuses. Send
the bit of every surviving panel vertex to each off-panel
neighbor as a singleton request conditional on the trit.
\item If a request support meets the panel, an old purchase
in the support there disables it. Otherwise a surviving
panel vertex of the support fixes its color whenever the
support remains intact, by connectedness. For every disagreement
with such a vertex require a hit on $A_p$, conditional on
the request and the trit. This includes a split edge with
both ends on the panel and a possible payment at its owner.
\item A split edge off the panel with owner on the panel
becomes an ordinary edge request conditional on survival of
that owner. Keep all other internal requests.
\end{enumerate}
All hits hold on $X$. Reserve them by retaining old purchases
on a linear offer. Include its sites in the final list, leaving
them in their graphs. The rules are sufficient on reassembly.
In particular, two adjacent panel survivors already have equal
bits, and every surviving edge going off the panel transmits
that bit. No further decision at a panel site is needed.

\step{Uniformity of splits}
Call the first panel $P_1$. In a component $H$ off $P_1$
discard the rows constant on $H$. For the remaining rows of
owners off $P_1$ we have, at the reference controls,
\begin{equation}\label{ori:owners}
   \left|\{d_{z,e}: z\notin P_1,\ e\in E(H),\
                      e\text{ split by }r_z\}\right|\le1 .
\end{equation}
Indeed the entire charged sets for two such edges miss
$P_1$. Opposite prescribed bits would contradict
\eqref{ori:strong-panel}, even if one or both owners were
bought by $X$. Connectivity guarantees a split for every
nonconstant row. The assertion holds before restricting to
the actual survivors of $H$.

Apply the panel rule a second time to the graphs $H$, including
the transmitted requests. Write $P'$ for the second panel.
Call the owners outside $P_1\cup P'$ unreserved. In the remaining
graph a component $C$ is \emph{mixed} if some unreserved row
splits an edge of $C$, and \emph{pure} otherwise. This distinction
uses only fixed incidences and the two offers. In a mixed
component let $d_C$ be the bit of the first such split. By
\eqref{ori:owners} every split by an unreserved owner in the
whole parent graph $H$ prescribes $d_C$, including edges from
$C$ to $P'$.

All enabled ordinary requests internal to a mixed $C$ also
prescribe $d_C$. Indeed their original charged sets avoid
$X\cap P'$ (a split converted to an ordinary request may
have its surviving owner in $P'$). The charged set of the
first split avoids $P'$ altogether, so~\eqref{ori:strong-panel}
for the second panel gives agreement. In a pure $C$ the same argument gives
agreement of all enabled internal requests, if any. Here
\emph{internal} excludes the transmissions from $P'$ itself.

\paragraph{A small family of profiles.}
In a mixed $C$, reset any component of $C-X$ without
a surviving neighbor in $P'$ to the default $d_C$. This changes
no necessary bit. An intact connected support meeting
$P'$ cannot meet this component. All internal requests,
including any transmissions from $P_1$, ask for $d_C$. Every remaining
nondefault vertex $v$ now has a path of old survivors
to a panel site $p$ of that bit.

Let $U$ be the unreserved owners and write
$\rho(v)=(r_z(v))_{z\in U}$ on each parent graph $H$, encoding
each row's symbols by distinct positive integers and absent or
discarded rows by zeros. Entries need only be compared within
one $H$. For a nondefault survivor $v$ in mixed $C$ take a
surviving path to its first panel vertex $p\in P'$. Then
\begin{equation}\label{ori:profile}
      \rho(v)|_{U\setminus X}=\rho(p)|_{U\setminus X}.
\end{equation}
Indeed a change in a surviving column anywhere on this path
would prescribe $d_C$ by~\eqref{ori:owners}, including on
the last edge. The actual path has the opposite bit. This is
why we obtained uniformity \emph{before} choosing $P'$.

Form a matrix with the vectors of $P'$ as rows. Its column
matroid over $\mathbb Q$ has rank at most $|P'|=O(t)$, using
only one column per physical owner even across many graphs.
Apply Lemma~\ref{edge:rank-sample} with allowance $k$ for
the old bought owners. By~\eqref{em:sampler}, taking its
parameter sufficiently large gives offers
\[
   B'\subseteq D'\subseteq U,\qquad |D'|=O_\epsilon(t),
   \qquad U\setminus D'\subseteq\operatorname{cl}(B').
\]
On a covering offer $B'\cap X=\emptyset$. Fix the old
purchase bits of $D'$ as controls, making old purchases
there mandatory and retaining all split requests of old
survivors there as ordinary requests even if their owners
are subsequently bought. This is safe for the reference.
By linear span any two panel vectors agreeing on $B'$
agree on $U\setminus D'$.

In a mixed component impose the following default requests.
\begin{enumerate}
\item At a site with no matching vector of $P'\cap H$ on $B'$
require the default if it survives. Require it also on
an intact edge whose endpoint vectors differ on $B'$.
\item For a site $u$ with a match choose the first matching
vector of $P'\cap H$ on $B'$, writing $p(u)$ for this
panel vertex. Define the set of static pairs
\[
    \mathcal A=\{(u,z):p(u)\text{ defined},\ z\in U\setminus D',
                         \ \rho(u)_z\ne\rho(p(u))_z\}.
\]
For every $(u,z)\in\mathcal A$ require the default at $u$
if $u,z$ both survive.
\end{enumerate}
The old assignment obeys these requests by~\eqref{ori:profile}. In particular a
nondefault survivor matches a panel vector on all
surviving columns, and every choice of match on $B'$
gives the same values outside $D'$. Conversely two adjacent
nondefault survivors have the same vector on $B'$, hence
use the same matching vector, and agree on every surviving
column outside $D'$. Such a column cannot split their
edge. At a default edge all unreserved rows splitting
it have the required bit. Rows of owners on either panel and those of
owners in $D'$ have been handled separately. In the second condition
the pairs $(u,z)$ are now \emph{static}. Their definition
uses neither the unknown purchases nor the values of
the control bits.

\paragraph{A network on the mixed components.}
Bidirect all internal edges. Interpret reachability as
a deviation from $d_C$. The table gives the construction at
a site $u$ of $C$, conditional on the indicated controls.
Here a prohibited set must have at least one unreachable member.
\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}Z{.52\linewidth}Z{.4\linewidth}@{}}
\toprule
Condition & Directed constraint\\
\midrule
A surviving neighbor in $P'$ has bit $1-d_C$ & Start at $u$\\
A surviving neighbor in $P'$ has bit $d_C$ & Prohibit $\{u\}$\\
An enabled internal request has support $A$ & Prohibit $A$\\
Purchase at $u$ is mandatory & Start at $u$ and prohibit $\{u\}$\\
$(u,z)\in\mathcal A$ & Reaching $u$ forces purchase of $z$\\
\bottomrule
\end{tabular}
\end{center}
Transmissions from $P_1$ are already included in the internal
requests. Each conditional test in the table is a bounded-degree
nonvanishing. For instance, test equality of two control bits by
taking the union of their two matching cases.

Use the protected-gate convention following
Lemma~\ref{ori:tuples} throughout, with copies sufficient
for the cap of the particular call. For each static pair $(u,z)$, reaching $u$
must force purchase of $z$. If $z$ is in another mixed
component, or in this one, use the arc and the pair
prohibition from Section~\ref{ori:payment}. If it is in
a pure component, impose the later obligation of that
section.

The old purchases give a feasible directed solution.
Actual reachability is contained in the old deviations,
since all starts except forced purchases transmit that
bit, and added arcs from reachable sites end at purchases.
Conversely, give each unbought reachable site the nondefault
bit and all other survivors the default. An intact connected
support has a single bit. Its prohibition enforces the
request even if it was inactive in the old survivor because
a support site was then bought. The panel transmissions
are respected. Lemma~\ref{ori:tuples} and the later
obligation argument therefore give a choice of no greater
mixed price on a linear list. Every necessary payment
on a pure component can still be made by retaining the
specified old purchases there.

\paragraph{Pure components.}
There is no need to guess the default independently on
every pure component. Use two disjoint copies of each,
one for each possible default. In either copy impose the
panel transmissions and mandatory purchases, including
the later obligations. In the copy for bit $d$ keep just
the internal requests for $d$. Either copy has a solution
at the old price of this component. To see this, take
the old purchases and reach from the panel sites with
bit different from $d$. Such reachability lies within the
old components of that different bit, so no intact request
for $d$ is violated. Mandatory purchases are also made
starts and prohibited from being reached. Apply
Lemma~\ref{ori:tuples} to the union with twice the cap.
A minimum on the union restricts to a minimum on each
copy. Use the copy of the bit requested by the publicly
enabled internal requests, which agree before examining
their supports by the panel construction. Either copy
suffices if there are none. Keep both lists of candidate
names and pay for only the chosen repair.

\step{Total price}
Write $M$ for the union of the mixed components and
$\mathcal C$ for the family of pure ones. Let $Y_M$ be
the mixed purchase and $Y_C$ the selected purchase on a
pure component. Including the fixed panel purchases gives
\[
 \begin{aligned}
 |Y_0|&=|X\cap(P_1\cup P')|+|Y_M|+\sum_{C\in\mathcal C}|Y_C|\\
      &\le |X\cap(P_1\cup P')|+|X\cap M|
                      +\sum_{C\in\mathcal C}|X\cap C|=|X|.
 \end{aligned}
\]
Every site lies in exactly one of these parts.
Owners in pure components have been covered by the later
obligations. An owner in a mixed component cannot impose
an unreserved split inside a pure component by its
definition. Splits meeting the panel were already
settled. Thus all prices refer to original sites and
the total is at most $|X|$.
\end{proof}

\subsection{Recovering both kinds of observation}
\label{ori:pass}
\begin{proof}[Conclusion of Theorem~\ref{ori:price}]
Take the purchase of Lemma~\ref{ori:binary} as $Y_0$
and restore as in Lemma~\ref{ori:restore-tree}.
Only represented sites return, and each survived $X$.
If an owner $z\in Y_0\setminus Y$ now requires a sign on a
split edge $e$ of a graph used only for signs, we have
$g_X(\alpha_z)\ne0$. The ordinary copy of the request
therefore imposed $d_{z,e}$ already on $Y_0$. The endpoints
of $e$ are outside the represented graphs and their statuses
have not changed. This proves~\eqref{ori:owner-rule} after
restoration, even if returning owners specify different bits.
All reserved purchases persist, as do the statuses
at individual observations and terminals. Apply
Lemma~\ref{ori:recover-sign} with the final physical
guards. Each original sign is now available wherever
required. An observed surviving terminal belongs to
the class of its chosen mark, so the terminal record
and the marked record both persist. The common graph
contains all the claimed paths by the last part of
Lemma~\ref{ori:restore-tree}.

The restoration only removes purchases from the
offered list. At each of a fixed number of stages
the number of additional controls is linear at
the rates already chosen. Choose the next rate
after this bound is fixed, assigning the stages
equal fractions of the requested exponent. Every
test uses a bounded number of sites and control
factors, with the bound independent of these rates.
This gives the claimed total time and list size.
\end{proof}

\paragraph{Where the representations enter.}
For chordality a terminal adjacent to exactly a clique
is simplicial. A clique tree of the augmented graph
therefore supplies the hypothesis even for many pairs
of gate cliques at once. We use this in
Section~\ref{shore:symmetric}. In the orientation
argument the negative views use lines, the positive
views use owner rows, and a site in both roles
pays once. The preparation of these views and the
proof that a changed obstruction can be carried back
to the old graph are separate arguments. For graphs
of bounded chordality where no such tree is supplied,
Theorem~\ref{old:charge} gives another route to
preserving terminal paths.

\subsection{Remembering several names on the same tree}
\label{ori:names}

A useful additional observation is the identity of the
component of a larger graph. Its name may take more
than two values. We first record a consequence of the
four-site test.

\begin{lemma}[Length of an induced cycle]\label{ori:six}
A graph represented as in~\eqref{ori:touch} has no
induced cycle on seven or more vertices.
\end{lemma}
\begin{proof}
Let $v_0,\ldots,v_{q-1}$ be an induced cycle, $q\ge7$,
and consider the carriers of its edges in cyclic order.
Consecutive carriers meet. Carriers at cyclic distance
at least three are disjoint by~\eqref{ori:touch}.
The intersection graph of these subtrees is chordal.
Indeed, in any subfamily root the tree and take a
subtree whose top (closest point to the root) is deepest.
Every member meeting it contains this top. Thus the chosen
subtree is simplicial in the intersection graph of that
subfamily.

Consequently the polygon on the $q$ edge positions
can be triangulated with diagonals from that
intersection graph. Recursively split each cycle of
length at least four at a chord. Each of the $q-3$
diagonals cuts off just one position on its short
side, since its cyclic length is two. No two of
the positions cut off can be consecutive, as the
corresponding diagonals would cross. This gives
$q-3\le\lfloor q/2\rfloor$, a contradiction.
\end{proof}

The bound six is tight. Take a three-leaf star and
place consecutive pairs of vertices of a six-cycle
at its three leaves. The three edges joining different
leaves all cover the center, and every two of those
edges are linked by a cycle edge at their common leaf.
The other intersections occur at a leaf and satisfy
the same condition.

\begin{corollary}[Additional component names]\label{ori:more}
On the represented graphs of Theorem~\ref{ori:price}
one may additionally impose a fixed number of systems
of guarded connected requests for component names.
Each uses the same support, point and guard rules
as for the signs. A name can be any rational function
of bounded degree in the controls with polynomial
witness bit length and nonzero denominator when active.
For each system, all effective requests in one component
must agree. The systems need not agree with each other
or with the sign. The same time, cost and path guarantees
hold.
\end{corollary}
\begin{proof}
In each system designate one support vertex per request
and use a point request there, activated by the original
test and the old survivals of its entire support and
guards. This instance is compatible with $X$. Use
Lemma~\ref{pts:lengths} and then Lemma~\ref{pts:bands}
with $h=6$ by Lemma~\ref{ori:six}. The result is a
panel of linear size off which two old effective
designations of unequal names cannot lie in one raw
component. The first lemma produces lengths separating
all such pairs by at least one, and the second leaves
components of weak diameter less than one for these
lengths. Neither step needs to know the names.

Apply the pair clauses and the first opposing request
argument of Section~\ref{ori:ordprice} separately to
each system. At an occupied initial mark use one more
hidden scalar for the old component name, with a
fixed dummy value if unconstrained. In a corridor with old
name $c$ at one end, an enabled request for $f/g$ with
$g\ne0$ is contrary exactly when $f-cg\ne0$. For a
pair of requests use $f_1g_2-f_2g_1\ne0$. Thus we use
only inequality tests,
including in the clauses activated at a mark. At
the end take the union of the marks and the clauses
of all these constructions. The argument of Lemma~\ref{ori:recover-sign}
also applies to disagreement of names. It uses no
ordering of the values. A single temporary coloring
for the union still suffices, and after restoration
we can recover each system independently.
\end{proof}

\begin{corollary}[Prices on represented graphs]\label{ori:weightedprice}
For the represented graphs of Theorem~\ref{ori:price},
including the additional systems of Corollary~\ref{ori:more},
allow positive integer prices and use their sum for the
budget. The same list bound holds, preserving all the
observations and with no increase in price.
\end{corollary}
\begin{proof}
Protect prices above $k$. Expand a price $c\le k$ into
a clique of $c$ copies, using the same subtree for every
copy and the original adjacencies between groups.
For sites with no graph use independent purchase
positions. This expansion takes place only in the
price problem. A connected component containing a
surviving copy has precisely the hull of its projection.
The four-site condition~\eqref{ori:touch} persists by
projecting the two items, since copies of one vertex
are adjacent. Thus we still have a representation,
even when several vertices have the same position
on a line.

Use all choices of one copy per name in every positive
hit, support and survival guard, consistently within
one constraint. The supports remain connected and
their marked positions unchanged. The expanded records
impose exactly the original conditions when a name is
bought only upon deletion of its entire group. Observe
one representative of every terminal and every
individually observed site. When the original name was
bought in the reference, enforce all its copies bought
by conditional unit hits using one old status bit
for that observed name. If it was held its observed
representative remains. This costs just one control
and one observation per designated name.

Follow the old purchase deleting all copies of each
paid name. Project the replacement onto the names
of its fully bought groups and restore partial groups.
The price can only decrease. Their components and
hulls are unchanged under projection, as are terminal
partitions and observed colors. Every old induced
terminal path lifts using the terminal representatives
and one copy at each internal position, so it survives
on common vertices after projection. Keep all names
occurring in the unit offer. The expansion has size
polynomial in $k$ times an input polynomial of fixed
degree, absorbed in the rate.
\end{proof}

In the next argument one may make this substitution
at the call to the joint exchange, keeping the
landmarks and contact choices on original names.
All earlier selections use only the bound $k$ on
the number of paid names.

\subsection{Connections observed in a larger graph}
\label{ori:fullpaths}

We finally allow a vertex to occur in several graphs on
which connectivity has to be preserved.

\begin{corollary}[Landmarks in overlapping orders]\label{ori:landmarks}
For each ordered graph $Q_i$ of Theorem~\ref{ori:price}
let $N_i$ be an ordered graph inducing $Q_i$ with the
restricted order. Suppose $N_i-V(Q_i)$ is partitioned into
pairwise anticomplete groups. Each group $D$ contains a nonempty
protected connected set $K_D$ with $D\subseteq N_{N_i}[K_D]$.
Designate a set $A_i$ of vertices of $N_i$ as landmarks.
Assume
\[
              \sum_i \bigl(|A_i|+\#\{\text{groups in }N_i\}\bigr)
                    = O(t).
\]
Then one can additionally keep the status and component
partition of all landmarks in $N_i$ under each of $X$,
$X\cup Y$ and $Y$, with the same guarantees. The $N_i$ may
overlap arbitrarily outside the requirement that the graphs
$Q_i$ in the price computation are disjoint.
\end{corollary}
\begin{proof}
A vertex lies in the common graph if it survives both
purchases. We ensure that whenever two landmarks are connected
after either purchase, a path between them exists in the common
graph.

\step{Saving extreme contacts}

For each group take the first and last surviving edges
from it to $Q_i$, in order of their ends in $Q_i$.
Use Corollary~\ref{val:first} with the old survival
polynomials on the two ends, including an empty option.
Preserve the statuses of every offered endpoint, mark
the offered $Q_i$ endpoints and require a hit on every
edge strictly beyond the chosen extremes. With no edge
require a hit on every possible contact. These are bounded
demands using the chosen-entry flags. Also keep the landmark
statuses and mark the landmarks in $Q_i$. Call these
landmarks and the offered endpoints in $Q_i$ the saved
sites. Apply Theorem~\ref{ori:price} with these observations
and marks. The surviving part of $D$ stays connected by $K_D$
even on the common survivors. Its two saved edges, if they
exist, give endpoints $l_D,r_D$ in $Q_i$ and span the
interval $I_D=[l_D,r_D]$ of all its old and new contacts.
Any common site in $I_D$ is connected to $D$ on common sites,
by~\eqref{ori:touch} for the order in $N_i$.

\step{Replacing one segment}
Consider a segment in either solution through a component
$C$ of the surviving $Q_i$, between groups or landmarks.
If $C$ contains a surviving saved site $a$, all its
surviving saved sites are connected through common $Q_i$
sites by~\eqref{ori:three}. For an
incident group, if $a$ lies in its contact interval it
meets the group's common span by the order property.
Otherwise the nearer endpoint of that interval lies
between $a$ and a contact in $C$. This saved endpoint
belongs to $C$ and is itself marked. In either case the
group reaches the common connection. If $C$ contains
no saved site, both ends of the segment are groups. Both contact
intervals contain the entire span of $C$, since an extreme
inside that span would be a saved site in $C$. Thus the groups'
common spans intersect and they connect on common vertices.
Replacing every segment proves the assertion. A landmark
outside $Q_i$ uses its own protected group to reach these
connections. This argument charges no separate payment
for that occurrence.

\end{proof}
\clearpage
\unit{ordviews}{Bounding the number of relevant views}
\section{The views that can witness a failure}\label{ori:catalogue}

We apply the preceding results to Theorem~\ref{ori:lists}.
Take $d_0=10^9$ in Theorem~\ref{ori:prepare}. This deliberately
loose constant makes the length margins below independent
of every running-time choice. We have an original public
set $P_0$ of linear size, the entire private set $F_0$
including $o$, and for every subset of at most $d_0$
surviving public sites the full corresponding extension
is valid. Follow a feasible $X$ of size at most $k$.
Taking $X$ optimal will suffice for Theorem~\ref{ori:lists}.
All public statuses are observed. This means that in the
proof we keep these decisions unchanged, even though
the algorithm only needs to include the possible payments
on its lists.

Give sites of $P_0$ weight one and all other sites weight
zero, including sites that we may add to the public set
later. Throughout this section assume
$Y\cap P_0=X\cap P_0$. For a proposed $Y$ failing one of
the tests on the graph $H$ with its isolate, choose a set
$A$ of vertices by
\[
   \min_{\substack{A\subseteq V(H)\setminus Y\\ H[A]\notin\mathcal W}}
           (|A\cap P_0|,|A|)\qquad\text{in lexicographic order}.
\] The weight exceeds $d_0$
because of the small extensions. Its normalized sparse
view is given by Lemma~\ref{ori:long}, using as anchors
three surviving original public positions on the rim.
We must identify enough such views before we know $Y$.

\subsection{Reading the rim on public vertices}
\label{ori:torso}

Let $J$ denote the normalized sparse view on $V(H)\setminus Y$
and $P^*=P_0\setminus Y$. In this paragraph private means
outside $P_0$. The \emph{torso} on $P^*$ has edge set
\[
    E(J[P^*])\ \cup\
     \bigcup_{D\in\operatorname{cc}(J-P^*)}
           \binom{N_J(D)\cap P^*}{2}.
\]
Call the original edges real, preferring them when both
descriptions apply. Expand every other edge, called a
\emph{fill}, to a path through a witnessing component $D$.
The marks in this argument are the positions of original
public sites on the rim.

\begin{lemma}[Projecting a rim to the torso]\label{ori:rimtorso}
The original public sites on the rim form an induced
cycle in this torso, in their cyclic order. A private
component can touch only two consecutive such sites,
or fewer. Distinct fills of that cycle can use disjoint
private components. For a positive rim each induced
expansion using these components, with no cross chords,
has the original odd parity. For a negative rim the
component of the rim in the sparse graph misses its top.
\end{lemma}
\begin{proof}
For a private component $D$ and the rim $C$, consider
the contacts $C\cap N_J[D]$, including positions of $D$
itself. In the positive case all these contacts lie within bounded marked distance of any
one of them, by Lemma~\ref{ori:positive-distance}. The
connecting paths have cost at most two including the
contacts. Thus they lie on an arc of cost at most $1000$.
In the negative case a component with a rim contact is
in the rim component, so Lemma~\ref{ori:negative-distance}
gives the same bound and the assertion about the top.

\step{Shortening between contacts}
Trim the arc to its first and last contacts. If a public
rim vertex is strictly internal to it, join the two ends
by a shortest path through the private component.
The two ends are not in that component, since otherwise
their next neighbors on the long arc would be contacts.
The interior of the long arc misses the component. Hence
this substitution gives an induced cycle with fewer
original public positions. In the negative case it still
misses the top and the long cycle with this top is forbidden.

\step{The parity of a replacement}
In the positive case compare the two paths with the two
flanking edges of the long arc. A single raw extension
contains all their sites and the three anchors. It needs
only the marks in the short arc, its two flanks and the
anchors. By Theorem~\ref{ori:prepare} it passes $\mathcal W$.
Normalization at those anchors makes its positive view
comparable by Lemma~\ref{ori:anchor}. All sites on the
two paths belong to the proposed survivor, so their
normalized adjacencies are the actual ones. Alternation
from one flanking edge to the other forces equal length
parities. Explicitly, with $P$ the old short arc and
$P'$ the replacement, alternation between the fixed flanks
gives $|E(P)|\equiv |E(P')|\pmod2$. The new rim therefore
has odd length $|E(C)|-|E(P)|+|E(P')|$ and has lost an
internal public site. It is still long, since it keeps all
but at most $1000$ of the more than $d_0-1$ marks. This
is a cheaper failure. Both contradictions prove the contact claim.

\step{Reading the cycle}
The rim itself supplies every necessary real edge or fill.
A torso chord would now require a private component touching
nonconsecutive marks, or an original chord. Distinct fills
cannot use the same component. For any induced alternative
through a component of one fill the same two flanking
edges enforce parity. At the flanks one can use the
actual neighboring edges in the original expanded cycle.
Any other private interior is in a different private
component, and a public flank vertex different from the
two ends misses the chosen component. This also proves
the assertion when changing several fills.
\end{proof}

\paragraph{After promotions.}
We will later promote a set of private sites, recording
their old statuses as additional public statuses. On the
same proposed survivor, split each original filled segment
at the promoted positions. In the enlarged torso take a
shortest path between its ends using only the surviving
promotions in that original private component as possible
internal vertices. The split segment certifies existence.
There are no cross chords between different replacements.
The underlying original private components were distinct
and touched only their respective rim ends. A further edge
between the original public sites would already have been
a chord in the first torso. Thus this procedure again
gives an induced long cycle, with real edges preferred.
For a positive rim, induced expansion gives odd length
by the same flanks in the original host. Promotions have
cost zero for this comparison. In the negative case we
may simply read all the promotions on the original rim
without shortening it. The estimates for short paths
continue to use only the original public positions.

\subsection{The number of different private graphs}

Each triple in $P_0$ normalizes a candidate view on all
vertices. Its restriction to $F_0$ is called its private
type. Each public site has two complementary options
for its private neighbors. Write $C_i(x,b)$ for the neighborhood
of public $x$ in $F_0$ with switch bit $b$ in view $i$.
Its \emph{footprint} is
\[
   \mathcal F_i(x,b)=
      \{D\in\operatorname{cc}(J_i[F_0]): D\cap C_i(x,b)\ne\emptyset\}.
\]
Retain a type when either
\begin{enumerate}
\item some public vertex has an empty option, or
\item sixteen distinct public vertices have nonempty
options with pairwise disjoint footprints.
\end{enumerate}
The second condition is a fixed-arity enumeration. Keep
all the defining triples of a retained type. They need
not each have their own variable.

\begin{lemma}[A linear number of private types]\label{ori:cataloguebound}
The number of retained types is $O(|P_0|+1)$. For each
minimum failure described above, there is a retained
triple of surviving original public sites that gives
its sparse view on the entire proposed survivor.
\end{lemma}
\begin{proof}
\step{Coverage}
Let $M'$ be the original public sites of the failure,
including the top if public. Restore every private
vertex and restrict the original public side to $M'$.
The graph still fails, so choose a new minimum in this
host, minimizing marked weight and then order as before.
Both minima use more than $d_0$ marks. All the public
rim positions of the second one were on the first rim
apart from at most the old top.

On the intersection of the two hosts the views agree.
For any two common sites $u,v$, choose a public position
of the second rim which misses both of them in both
views, avoiding $u,v$ themselves. The trace bounds make
this possible. Calling the spare site $w$ and putting
$\delta=s_1\oplus s_2$, equation~\eqref{ori:relative} gives
\[
   \delta(u)\oplus\delta(w)=e_1\oplus e_2
                       =\delta(v)\oplus\delta(w).
\]
Thus $\delta$ is constant on the intersection. A common
absent pair gives $e_1=e_2$ as well. Choose three common public rim
positions pairwise more than $200$ marks apart in
\emph{both} orders. At each choice only a bounded number
of positions are excluded. The single-site bounds show
that normalization at these same three sites gives the
respective sparse views on their entire hosts. Choose
sixteen nonconsecutive public positions on the second
rim. By Lemma~\ref{ori:rimtorso} their footprints on
the full initial private graph are pairwise disjoint.
They certify one of the two conditions. This proof
does not assume that an arbitrary triple remains suitable
when old private vertices are restored.

\step{Counting}
Work within one polarity. An empty option determines the
private switch up to a constant, giving at most $|P_0|$
types of the first kind. For each of the other $h$ types
select the sixteen witnessing options and a contact in
each of their distinct components. Use these contacts
as the sample of Lemma~\ref{ori:pairs} on the common
ground $F_0$. By Lemma~\ref{ori:finiteproj}, at most
$3(h-1)$ components in total contain pair projections
when $h\ge1$. Call a selected option clean if its footprint
misses all those components of its view. A component
can spoil at most one of the selected options there.

Suppose the same public vertex $x$ has clean selected
options in views $i,j$. Its relative switch bit cannot
be the common majority on the two samples. Otherwise
its incidences to any fixed member of the nonempty
minority shore would be opposite, touching a projection
component on one side. Thus its two contact rows are
complementary off the minority shore. Suppose another
selected option is clean in $i$. A contact $v$ of this
other option misses the projection component in $i$,
so it is outside the minority shore and in the projection
component in $j$ by the pair property. Cleanliness of
$x$ in $j$ makes it miss $v$ there. Hence it sees $v$
in $i$, contradicting disjoint footprints. Consequently
the total number of clean choices is at most $|P_0|+h$,
allowing one per view with at most one clean choice.
For $h\ge1$ this gives
\[
    16h-3(h-1)\le\#\{\text{clean choices}\}
                       \le |P_0|+h,\qquad 12h+3\le|P_0|.
\]
Adding the first kind and summing over polarities proves the bound.
\end{proof}

\paragraph{Testing the two roles.}
Discard a positive role unless the private graph in that
view is comparable. The triple in the proof of coverage
passes this test by small extensions. Discard a negative
role unless its private graph has comparable complement.
For a disconnected private graph derive in the original
polarity on each component at a vertex of another, then
completely join the resulting complementary orders. For a
connected one, Lemma~\ref{ori:rimtorso} gives a surviving
public position of the second rim missing all private
vertices. Derive at that position in the valid raw
one-vertex extension. This proves coverage of the negative
filter as well.

When both input polarities are required, $G+o$ and
$\overline G+o$ differ by complementation followed by
switching the isolate. The same triple therefore produces
the identical sparse graph in the opposite role. Moreover
the preceding raw-host tests for a detecting triple are
available for both input polarities, since the small
extensions are valid for both. One may impose both
filters on these views. Thus a private graph needing
the negative role has an order in which every vertex
between the ends of an edge sees an end, obtained by
a linear extension of its oriented complement. It
may at the same time have the positive role.
\subsection{Making the places where we pay disjoint}\label{ori:banks}

The candidate triples in Lemma~\ref{ori:cataloguebound}
are on the original public set. A view can have many
defining triples and their switches may differ on the
other public vertices. We will continue to use the actual
triples even after promoting more vertices. In the two-test
case we use the convention after Lemma~\ref{ori:cataloguebound}:
the private graph specifies a single view relative to $G+o$.
It has the appropriate positive and negative roles in
the two tests.

\paragraph{A common retained set.}
Write $\mathcal J$ for the retained types and take the
binary matrix on $F_0$ with rows
\[
            a(v)=(1,(s_i(v))_{i\in\mathcal J}).
\]
Its rank $r$ is at most $1+|\mathcal J|=O(t)$ by
Lemma~\ref{ori:cataloguebound}. Apply Lemma~\ref{edge:rank-sample}
to the row matroid over $\mathbb F_2$ with allowance $k$
for avoiding $X$. At each fixed rate it gives pairs $R\subseteq D$
of linear total size per offer such that the rows on $R$
span every row outside $D$, with $R\cap X=\varnothing$
on a covering offer. For a fixed large sampling parameter
$H$ and $f=\lfloor k/H\rfloor$, the logarithmic cost
in~\eqref{em:sampler} is
\[
    O((1+f)\log H+f\log(2+r/\max\{1,f\}))
                            = O((1+t/H)\log H)
\]
apart from polynomial factors. Here $u\log(2+r/u)$ is
increasing and $f\le t/H$. Add $o$ to $R,D$ if needed.
Hold $R$ and promote $D\setminus R$. This makes any two
switches agreeing up to a constant on $R$ agree up to
that constant on the remaining private ground. Indeed
$s_i(v)\oplus s_j(v)\oplus b$ is a linear functional of
$a(v)$ for either choice of $b$. Combine
identical types in each polarity, keeping all their
defining triples and the actual incidences at promoted
sites.

There are linearly many components in all the graphs on
$R$, by Corollary~\ref{ori:overlaps}. In view $i$ set
$K_i=R$ initially. No private vertex can miss $R$ in two
distinct remaining views. Its two switch vectors on $R$
would then agree up to a constant. By the span property
the agreement persists on the private ground. Equal
polarities would have been combined. Opposite polarities
would give complementary incidences to the nonempty $R$.

\paragraph{A separate enlargement in each view.}
For a positive role make the full-contact additions of
Section~\ref{ori:connectors} to $K_i$, choosing the same
maximum on the initial free set. For all roles connect
different bank components when a shortest path has at most
six nonbank sites. Protect every chosen physical site in
every view, and add it to the bank $K_i$ only in the view
that selected it. Within a view each successful addition attaches to
an existing component. There are at most two full-contact
successes per original component by Lemma~\ref{ori:full}. Every connector reduces the number of
components. In particular, if $b_i$ is the initial
component count on $R$, at most $2b_i$ pairs and $b_i-1$
connectors are needed in view $i$. Thus
\[
      \sum_i|K_i\setminus R|\le 10\sum_i b_i=O(t),\qquad
      \sum_i|\operatorname{cc}(J_i[K_i])|\le\sum_i b_i.
\]
The common set $R$ is counted only once.

Use blocks of a large fixed number of tentative successes.
Keep a complete block or the last incomplete one, or roll
it back and promote all its newly proposed physical sites,
apart from any already protected before the block. On the
covering branch each rollback promotes at least one still
private buyer. There are at most $k$ rollbacks. Encoding
the positions of the complete blocks as in
Section~\ref{ori:batchschedule} costs an arbitrarily small rate.
All choices on an accepted block are recomputed in a
fixed public order. A removal can destroy a potential
addition but cannot create a new one with the same bank.
There is no need to repeat the small-extension theorem.

Write $P,F$ for the resulting public and private sets.
Keep the actual old statuses on $P$. Each site of
$P\setminus P_0$ was private when the small extensions
were certified, so it may be included in all raw comparison
graphs without using an extra position in the bound $d_0$.
In the private graph of a view put
\[
             Q_i=F\setminus N_i[K_i].
\]
The $Q_i$ are pairwise disjoint, since already the sites
missing $R$ were disjoint. Each other private site is
in a bank component $H$ or its set $Y_H$ of off-bank
neighbors. These groups are mutually anticomplete.
In a positive view, each $y\in Y_H$ with a neighbor in
$Q_i$ sees some but not all of $H$. A name of one bank
can occur in another view's free set. It is always protected
there. These are precisely the conditions for applying
Theorem~\ref{ori:price} and Corollary~\ref{ori:landmarks}.
The graphs with negative role use the order restricted to
$Q_i$, with bit requests also when there is a positive role.
The positive-only graphs have only bit requests.

\paragraph{Keeping evidence of a contact.}
Apply the sampler again to rows
\[
   a'(v)=(1,(G^+(v,x))_{x\in P},(s_i(v))_{i\in\mathcal J}),
            \qquad v\in F ,
\]
where $G^+$ denotes the fixed base graph with isolate.
Both input tests use these rows because the second graph
differs by complementation and a switch at the isolate. Keep the sampled
basis sites and observe the deletion statuses of all
exceptions, so the basis survives on both masks. The row
of every site surviving on either mask is now spanned by
rows on the common survivors. Indeed only the exceptional
rows might not be spanned by the basis, and they have
identical statuses. Equivalently,
\[
  \operatorname{span}a'(F\setminus(X\cap Y))=
  \operatorname{span}a'(F\setminus(X\cup Y)),
\]
where $a'(A)$ denotes the rows indexed by $A$. The adjacency to a particular public
site in any option is a binary linear functional on these
rows, as is its complement or the difference of any two
such columns. Consequently every occurring contact value
has a common surviving witness. Empty and full columns
persist, and two columns equal on either survivor agree
on the union of the two survivor sets.

Call a public name local to the view if one of its options
misses $R$. The switch on $R$ is then specified up to a
constant by its adjacency row. Thus each name is local to
at most one view per polarity, including names subsequently
promoted. Call the remaining occurrences global. There
can be many of them per name. We may keep a constant
number of controls per local occurrence, but not per
global occurrence.

\paragraph{Chaining selections.}
A choice at an original triple is effective only when its
three vertices survive. We can use the actual old public
bits for this condition because the public decisions do
not change. If a first surviving witness must persist,
offer all possible winners by Corollary~\ref{val:first}
and preserve the old statuses on all offered supports.
For a first position impose hits on every earlier support,
or on all supports for a dummy. Such rows are activated
by the flag of the chosen entry. The controls for these
selections have linear total size, including flags for
unused options. Whenever a subsequent step takes a fixed
number of choices from one menu we use the following
simple precaution.

\begin{lemma}[A bounded choice per record]\label{ori:boundedmenu}
Suppose menus have total length at most $Ct$ and a
bounded number of entries are needed per menu. At
arbitrarily small fixed rate one may reduce every menu
to constant length, with one branch preserving the intended
choices. The bound on the new length can depend on $C$
and the rate.
\end{lemma}
\begin{proof}
Suppose at most $a$ entries are needed per menu.
In each menu longer than $b$ guess those entries, allowing
a dummy. If the long menus have lengths $m_1,\ldots,m_j$,
then $j\le Ct/b$. When $j>0$ the logarithmic cost is
\[
   a\sum_{i=1}^j\log(1+m_i)
     \le aj\log(1+Ct/j)\le aCt\log(1+b)/b
\]
by concavity and monotonicity. With $j=0$ it is zero.
Take $b$ sufficiently large. This does not increase
the arities of any of the tests. One can retain one-hot
flags and enumerate the few entries involved in a test.
\end{proof}
\section{Protecting witnesses without naming all of them}
\label{ori:sample}

Some selections require a price bound on the number of
individual statuses while permitting a large set of sites
to be kept unconditionally on one branch. We record the
precise sampling argument. Every computation below is
deterministic. Probability is used to locate a member of
an enumerated family.

\begin{lemma}[Sampling survivors]\label{ori:protect}
There are at most $t$ bought names. Consider polynomially
many lists in $t$ of distinct surviving names, fixed for
the analysis before sampling. Names may repeat between
lists and their ground may be much larger than $t$.
For a dyadic $0<\rho\le1/4$ with
$1/\rho\le\log^{O(1)}(t+2)$ we can enumerate samples
at logarithmic cost
\[
       O(\rho t\log(2/\rho))+\log^{O(1)}(t+2)
\]
apart from a polynomial in the input. Among the enumerated
sets is a sample $S$ avoiding every purchase with the following
properties. For each list $A$ let $m_A$ count entries before the
first member of $S$, or the entire list if there is no such
member. For $R=\lceil C\log(t+2)/\rho\rceil$,
\[
      m_A<R\quad\text{for every }A,\qquad
      \sum_A m_A=O\bigl(\#\{\text{lists}\}/\rho\bigr).
\]
Here $C$ is sufficiently large for the polynomial bound on the
number of lists. More precisely, the proof uses a distribution
on purchase-avoiding samples that are enumerated except on
an event of probability at most $1/8$. Before excluding that
event, for each list and $1\le i\le R$,
\begin{equation}\label{ori:tail}
               \Pr[m_A\ge i]\le 2\exp(-c\rho i)
\end{equation}
for an absolute constant $c>0$.

\end{lemma}
\begin{proof}
We may round $\rho$ down to a power of two, adjusting
the absolute constants in the estimates. Hash all names to a range polynomial in $t$ by a pairwise
independent map. Some map is injective on the buyers and
all the indicated prefixes, since their total size has a
polynomial bound and we can use a range more than twice
the square of that bound. For instance use an affine map
over a binary extension field and keep the requisite number
of output bits, or use the original indices when already
short enough. The number of maps to try is polynomial
in the input and $t$. This is the only step that needs
the large ground.

On the reduced range sample at rate $\rho$ with $R$-wise
independence and independently assign buckets with
$2R$-wise independence into a power of two $M$ between
$8(t+1)$ and $16(t+1)$. Use polynomial evaluations at
distinct field elements and take the required bits. These
are fields of polynomial order in $t$, and irreducible
polynomials for them can be found by enumeration. Enumerate
the two seeds, then every set of at most $\lfloor8\rho t\rfloor$
buckets to discard from the sample. Lift to the original
names.

\step{The distribution for the proof}
Fix an injective map as above and draw the two seeds.
Before enforcing the cap, discard precisely the buckets
of sampled buyers. This always avoids the purchases. The
expected number of discarded buckets is at most $\rho t$,
so the probability of exceeding the cap is at most $1/8$.
In a prefix of length $i\le R$, at least $\lceil\rho i/2\rceil$
sites are sampled except with probability $\exp(-\rho i/8)$.
For any specified $a\le i$ sampled survivors, the probability
all are spoiled by buyers is at most $(t/M)^a$. Indeed
assign a buyer to each, allowing repetitions. Each assignment
involves at most $2a$ distinct names and requires $a$
bucket equalities to specified buyers. We have even
allowed buyers that were not sampled. For $i\le |A|$,
taking $a=\lceil\rho i/2\rceil$ therefore gives
\[
  \Pr[m_A\ge i]\le \exp(-\rho i/8)+(t/M)^a
                   \le 2\exp(-c\rho i).
\]
For $i>|A|$ the event is empty.

\step{Simultaneous coverage}
The union bound loses at most $1/8$ for all full prefixes of
length $R$ if $C$ is large. By~\eqref{ori:tail},
\[
        \mathbb E\min\{m_A,R\}
          =\sum_{i=1}^R\Pr[m_A\ge i]=O(1/\rho).
\]
Sum over the lists and apply Markov's inequality at four times
the resulting bound. With positive probability none of the
three exceptional events occurs.
On the event that every long prefix is met, truncation
has no effect. The seed length is polylogarithmic and
the binomial bound for the bucket choices gives the
displayed cost. No independence between lists is needed.
\end{proof}

The same estimates give a total of $O(t/\rho)$ missed
members in $O(t)$ disjoint or overlapping classes of old
survivors when the members of a class are counted only
if the entire class is missed. Order each class arbitrarily.

\begin{lemma}[Several incidences per witness]\label{ori:manywitness}
There are at most $t$ rows, at most $t$ column labels
and at most $t$ globally bought names. Each row has a
menu of names and each occurrence covers an arbitrary
subset of the incident column labels. Some rows and
some column labels are live. Each live row with a live
incidence has one unbought name covering all its live
incidences. The algorithm is given neither the live
subsets nor the purchases.

At each fixed rate in $t$ one can offer a set of names
to protect and a linear list of individual statuses to
preserve. On a covering branch the protected set is
disjoint from the purchases and each live incidence in
a live row has an unbought witness among the protected
and observed sites. Different incidences may use different
witnesses.
\end{lemma}
\begin{proof}
We reduce the total menu size in stages, allowing the
protected set to grow without recording its individual bits.
The same physical name can be used in arbitrarily many
rows, with unrelated coverages. Deduplicate a name in a
row by taking the union of its coverages. If an occurrence
requires a bounded tuple of distinct identities, the
following argument would not justify doing this. We use
only one name per occurrence.

\step{Invariant}
At an intermediate stage call a live row unfinished if
some live incidence lacks a protected witness. Maintain
its original full witness somewhere in the current menu.
Let $tx$ bound total menu size. For the first step set
$x=t$ with \emph{no} size bound on the menus. Above a
sufficiently large fixed cutoff put
\[
                 b=\lceil\log(x+2)\rceil,\qquad
                 (2b^2)^{-1}\le\rho\le b^{-2}
\]
with $\rho$ dyadic. Enumerate samples of at most
$\lfloor8\rho t\rfloor$ column labels. For the analysis
sample the live labels independently with probability
$\rho$. Keep as suitable the candidates covering every
incident sampled label. The full witness stays suitable.

\step{How many sets the sample must hit}
For a live unfinished row $i$ write $C_i$ for its unbought
suitable names and $B_{ij}\subseteq C_i$ for those covering
live incidence $j$. Count equal subsets only once per row.
In the first round there are at most $t^2+t$ subsets.
Later the number of distinct proper subsets over all rows
is bounded by the number of missing live incidences of
suitable candidates. A candidate missing $h$ incidences
contributes in expectation $h(1-\rho)^h\le1/\rho$.
The expected sum over all at most $tx$ candidates is
at most $tx/\rho$. By Markov's inequality the sum exceeds
$4tx/\rho$ with probability at most $1/4$, and the label
sample exceeds the cap with probability at most $1/8$.
Thus some enumerated column sample has $O(t+tx/\rho)$ sets
to test, counting the whole $C_i$ once per row too. In the
first round the bound follows directly from $x=t$.
There are always at most $t^2+t$ sets.

Use Lemma~\ref{ori:protect} on candidate names, with one
arbitrarily ordered list per distinct set just counted.
The algorithm enumerates these samples without knowing
the lists. Protect the chosen sample $S$. For each row put
\[
       M_i=\max\bigl(\{0\}\cup
                \{|B_{ij}|: B_{ij}\cap S=\emptyset\}\bigr).
\]
If $M_i\ge\ell$, one of the distinct subsets in row $i$
has missed its first $\ell$ positions. By~\eqref{ori:tail}
the expectation of $\sum_i\min\{M_i,R\}$ is at most
\[
       \sum_{\ell=1}^R
        \min\{t,\ O(t+tx/\rho)\exp(-c\rho\ell)\}
             =O(tb^3).
\]
Indeed the initial part costs $t$ per index up to
$O(\log(x+2)/\rho)$, and the remaining series is geometric.
Together with the two probability losses of
Lemma~\ref{ori:protect} this gives a branch with
$\sum M_i=O(tb^3)$, even without truncation.

\step{Keeping a full witness}
At each row consider the ordered list of incident labels
not covered by a suitable sampled name. We need its first
live entry, if any. For this particular selection, take
the next $b^2$ labels not already declared inactive,
or the whole remaining list if shorter. Offer this block
and finish the row, or declare a full block inactive and
repeat, skipping those labels everywhere. A row whose
first live entry is later can take the latter branch.
At most $t/b^2$ retries and $t$ stops cost
$O(t\log(b+2)/b^2+\log(t+2))$ bits. The column sample
has the same bound.

After the new protections, use a hidden flag $u_{ij}$ per offered entry, with just
the first live entry of each unfinished live row selected,
and zero on other rows. On a suitable occurrence $(i,v)$
test
\[
                g_X(\alpha_v)\sum_{j:\ v\text{ covers }j}u_{ij}.
\]
The number of variables is $O(tb^2)$ and the support has
size $O(tb^3)$ because each selected entry had its
$B_{ij}$ missed by the sample. Apply Lemma~\ref{S:lem:basis}
at degree two with scale $O(tb^3)$ and level
$\lfloor t/b^4\rfloor$. Above a fixed starting threshold
this is positive. Its log cost is $O(t\log(b+2)/b^4)$
apart from polynomial work. Its list has size
$O(tb^3(b^7)^2)=O(tb^{17})$, since the ratio of
scale to level is $O(b^7)$. Retain these occurrences as the next
menus. Every live row still unfinished retains its full
witness. A finished row is already covered by protected
sites. Extra witnesses arising from earlier protection
may be ignored.

\step{Rate and termination}
Take $x_{\rm new}=b^{20}$, increasing the cutoff to
absorb constants. The next $b$ is at most $\sqrt b$
above a fixed threshold, so the sum of the
$O(t\log(b+2)/b^2)$ terms is an arbitrarily small
multiple of $t$ by choice of that threshold. Only the
first stage enumerates hash choices on the original
ground. Thereafter all menus have size polynomial in $t$.
The polylogarithmic costs over $O(1+\log^*t)$ stages are
$o(t)$ and the original input exponent stays uniform.
Once $x$ is bounded after at least one step, observe all
remaining candidates. If $t$ itself is below the fixed
cutoff, hash the universe to $O((t+1)^2)$ values, using
a map injective on all buyers and one full witness per
live row. Enumerate the maps as in Lemma~\ref{ori:protect}
and all subsets of the range. On the desired choice we
can protect all preimages of the witness values without
touching a buyer. The cost depending on the range is
then a constant, and the input exponent is unchanged. This completes the proof.
\end{proof}
\clearpage
\unit{ordsigns}{Preserving a transitive orientation at the ends of a path}
\section{The positive view of an obstruction}
\label{ori:alternate}

We describe what to preserve in a private view with a
positive role. Use its particular input polarity and
abbreviate $K_i,Q_i$ to $K,Q$. A defining triple of
original public vertices is live if all three survive.
It specifies an extension of the view to every public
site. At a single public site there are still just two
options. We use the term \emph{live option} at a surviving
site when it occurs for some live triple. All these
statements have the same meaning in the old and new
solutions, since public bits do not change.

Our aim is to prescribe the parity of a fill without
guessing its path. A transitive orientation would force
one sign at each of its two exterior ends. The end signs
would determine the parity. The point is to record only
enough of these signs for alternation to remain possible
on a \emph{new} path. We give the cases in detail since
a public vertex need not have a common direction on all
its private neighbors.

Write $F_X=F\setminus X$, $F_Y=F\setminus Y$ and,
for a live option of $x$, write $N_x$ for its fixed raw
private neighborhood. Thus $N_x^X=N_x\cap F_X$ and
$N_x^Y=N_x\cap F_Y$. We use signs as in
Section~\ref{ori:pins}. For a proposed fill $P$ from $a$ to
$b$, the identity to enforce is
\begin{equation}\label{ori:fill}
                  |E(P)|\bmod2=s_a\oplus s_b .
\end{equation}
The signs refer to the contacts as seen from $a$ and $b$.
Along an induced path every internal turn is a wedge, so
one sign determines all of them. In constructing the lists
we set aside only a bounded number of records per local
occurrence and share the records for global occurrences.

\subsection{The private orientation and its boundary}\label{ori:bank-signs}

Fix one transitive orientation $O$ of the raw private
graph of this view. On the old solution use the coherent
orientations from the beginning of Section~\ref{ori:pins}.
If no defining triple is live, assign all private reversal
bits zero and impose no public pins. The view cannot
witness a failure.

\paragraph{When two sites dominate the private graph.}
If the complement of the old private survivor is disconnected,
take the first and last surviving sites in a linear extension
of $O$, restricted to the old private survivor. They are
in different co-components since the complete joins between
co-components have a uniform orientation. They are adjacent
and dominate every other survivor. Offer these witnesses
by Corollary~\ref{val:first}, keep their old statuses and
require a hit at every private site missed by both, apart
from the two sites themselves. One flag per view suffices
to choose this case. Thus the old and new private graphs
are connected. More explicitly, for the two retained
sites $l,r$ we impose the singleton hits at
$F\setminus(N[l]\cup N[r])$ in this view.

Consider the refined torso of Section~\ref{ori:torso},
with all promotions included. A long induced public torso cycle can then have at most
two consecutive positions touching the private graph,
since these positions form a clique in the torso. If
there is a fill it is the only one. Its ends still have
contacts on the old solution by the row calculation in
Section~\ref{ori:banks}. Lift through the old connected
graph by a shortest path. Neither flanking public vertex
has private contacts in either solution. Alternation with
these two flanks in a raw extension, using the defining
triple and the two ends and flanks, fixes the same parity
for the old and new paths. All these public sites have
survived $X$ and all private sites are available for
the raw comparison. We would get an old positive odd
hole, impossible under normalization at the live triple.
Without a fill the odd hole was already public. This
settles the disconnected-complement case. It needs no
public pins either.

Assume henceforth that the old private survivor is
co-connected. All orientations obtained from the live
triples agree on it by the potential calculation of
Section~\ref{ori:pins}. They agree also at a public vertex
for a fixed partial option, and two live complementary
options give opposite uniform signs there. The same
comparison works for several such triples in a single
small raw extension of $F_0$, on restricting its orientations
to the old private survivor. We use at most a constant
number of triples in any one comparison. Their union
and the other public sites used in it have size below
$d_0$. We do not need the entire raw extension by all
the surviving public sites to be comparable.

\paragraph{Contacts at a bank component.}
For each component $H$ of $K$ give one reversal $t_H$
relative to $O$. As in Section~\ref{ori:signs} it describes
the signs of every surviving $y\in Y_H$ having a surviving
$Q$ contact. For all private ends in that group, the pin
at any split $Q$-edge asks for exactly $t_H$. Here the
reason is that the bank and $Q$ are anticomplete and the
neighborhood on $H$ is partial. This argument uses $H$
alone and permits a bank with disconnected complement.

Consider a public option partial on the old private graph
and meeting $K$. The following occasions certify a common
sign towards the bank.
\begin{enumerate}
\item Its contacts meet two different bank components.
\item It meets only $H$ there and it has a surviving neighbor,
public or private, outside and missing $H$.
\end{enumerate}
Use the actual defining triple as part of the record.
The signs agree by wedges. The second occasion includes
a surviving free contact. We will also use it at a turn
where the extra neighbor is on an incident rim edge.
These comparisons apply in raw extensions containing
the displayed witnesses.

\paragraph{Recording the signs.}
Recall that a pair $(x,i)$ of a public site and a view is
local if one of its two options misses $R$.
For a local pair keep an individual sign per option.
For every global pair let $A$ be the contact set in $R$.
It is nonempty and proper. If a nonedge of this view on
$R$ crosses $A$, choose the first component split by
$A$ in the graph derived at the public site $x$ on $R$.
The comparisons from $A$ to its complement across this
cut equal the spokes of $x$ by the triangle sum.
Indeed for $u\in A$, $v\in R\setminus A$ with $uv$
absent, the normalized skew table $c$ has
$\tau(x,u,v)=c(x,u)$, since $c(u,v)=c(v,x)=0$.
If no nonedge crosses, the two sides are completely joined
in the view on $R$. Use that graph itself, now connected.
At each crossing a wedge at the seen end determines
the comparison from the spoke of $x$, with the corresponding
fixed change of sign. Apply Lemma~\ref{ori:universal}
in the chosen graph. There are linearly many component
indices. For the derived graphs this is the disconnected
merging argument of Section~\ref{ori:signs}, separately
per input polarity. For the graph of the view itself
it follows from the number of views. The orientation
on the latter is common to all the live triples of the
view by co-connectivity of the old private survivor.

Use one first live certificate per index, with a sign
bit and the relative comparisons to this reference.
There are polynomially many possible certificates but
only linearly many indices and selected signs in total,
by Corollary~\ref{val:first}. When both options need
signs take opposite values. An occurrence depends on
the statuses of a triple, the public site and possibly
one other site, together with a reference flag and bit.
These are bounded tests even when the extra neighbor
is private. At a free pin the free contact itself supplies
the required occasion.

\subsection{A public vertex missing the bank}\label{ori:emptybank}

All pairs considered here are local. Include an old flag
for each of their two options recording whether it occurs
at a live triple. Preserve first witnesses for actual
contacts in $Q$ and among the $Y_H$ and use positive
hits to keep any required absences. Empty and full private
options are already preserved by the row calculation.
The table lists the remaining cases. A \emph{signed} option
records a common spoke direction on the old contacts. For a
\emph{special} option we need only one saved spoke to agree
with a real edge. An option making $x$ simplicial excludes it
from any induced torso cycle of length at least four.

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}Z{.32\linewidth}Z{.39\linewidth}Z{.19\linewidth}@{}}
\toprule
Old contacts & Additional condition & Use\\
\midrule
No contact in $Q$ & One group & Special\\
No contact in $Q$ & At least two groups & Signed\\
A contact in $Q$ & Co-connected neighborhood or two live options & Signed\\
A contact in $Q$ & Remaining case, $W_x\ne\emptyset$ & Simplicial\\
A contact in $Q$ & Remaining case, $W_x=\emptyset$ & Signed\\
\bottomrule
\end{tabular}
\end{center}
Here $W_x$ is the common set of witnesses defined below.
The conditions always refer to the old assignment.

\paragraph{No free contact.}
If all contacts are in a single $Y_H$, keep a witness
$f$ there, retain its sign and forbid new contacts in
other groups. Call this case special. A special site
can have at most one incident fill on an induced long
torso cycle, since all its private contacts are in one
component through $H$. The other incident edge is real
and its other end must miss that whole component, including
$f$. If instead two groups are touched, preserve two
such witnesses by a first selection on pairs. Their
nonadjacency, and the absence of edges between groups,
force all spoke directions equal. Call this option signed.

\paragraph{With a free contact.}
Keep a first old free contact $f$. If the old neighborhood
has connected complement, nonedges force a common sign on
all the contacts. Also use a common sign if both options
are live, by the potential calculation. In both cases
declare the option signed. The first argument works in
any raw extension containing the sites, by using the
nonedges of the old neighborhood. The second needs just
the two live triples.

Suppose only one option at $x$ is live and its old private
neighborhood $C=N_x^X$ has disconnected complement. Recall that
$x$ misses the bank and $f\in C\cap Q$ was retained. Since
$C$ has diameter at most two and different groups are farther
apart, $C$ meets at most one $Y_H$. Keep one witness there
if it does.

For each surviving public $y\ne x$, consider the options
$\sigma$ at $y$ making $xy$ an edge. For local $y$ take only
live options. For global $y$ take the unique such option even
if it never occurs. Omit an incidence if $\sigma$ sees $f$
or, when the group witness exists, touches $H$.
Write $N_\sigma(y)$ for its private neighborhood. For
the remaining incidences $I_x$, put
\[
     W_x=\{v\in C : v\in N_\sigma(y)
                       \text{ for every }(y,\sigma)\in I_x\}.
\]
In particular $W_x=C$ if $I_x$ is empty. This test is for
the coverage proof. To build the static rows, enumerate the
offered choices for $f$ and the group witness by
Lemma~\ref{ori:boundedmenu}. Only selected rows need be live.
Global columns use the label $y$ alone since the option of $x$
and the two switch bits determine $\sigma$. There are linearly many rows and column labels since local
occurrences are linear in number and global labels are shared.

\paragraph{If $W_x\ne\varnothing$, omit $x$ from long induced torso cycles.}
Apply Lemma~\ref{ori:manywitness} to these rows. For each retained
choice of $x,f$ and group witness, the menu consists of the
raw contacts of $x$. A candidate $v$ covers $(y,\sigma)$
exactly if $v\in N_\sigma(y)$. The unknown surviving menu is
$C=N_x^X$, and a member of $W_x$ is the required unbought
name covering all live incidences. This verifies the premise
of the lemma without discovering that member. Its returned
witnesses may differ between incidences. Keep the two extremes of $C$
in a linear extension of $O$. They are adjacent and dominate $C$.
Require a hit at every potential contact violating domination.
All contacts of $x$ in the new survivor lie in one
component. Every surviving real public neighbor touches it, either
through $f$ or $H$ in the omitted cases, or by a saved
witness. Every filled
neighbor also touches that component by definition. Thus the
torso neighborhood of $x$ is a clique.

\paragraph{If $W_x=\varnothing$, declare the option signed.}
For each $v\in C$ some $(y,\sigma)\in I_x$ misses $v$ and $f$.
If $xy$ occurs with this option, wedges at $x$ equate its signs toward $f$ and $v$,
since every live triple uses the same option at $x$.
Otherwise $y$ is global. In the actual normalization it misses
$x$ and sees both $v,f$. Nonadjacent $v,f$ already force equality.
If they are adjacent, choose a bank neighbor of $y$ missing both.
For $v\in Q$ any bank neighbor works. For $v\in Y_H$ the
hypothetical option misses $H$, so the actual one sees all of
$H$. Use a vertex of $H$ missed by $v$, which exists since $v$
sees $f\in Q$ and has partial contact with $H$. Wedges at $y$,
then at $f,v$, give equality at $x$. More explicitly, with
$s(a,b)$ the sign at $a$ on $ab$, these wedges give
\[
        s(x,f)=s(y,f)=s(y,v)=s(x,v).
\] This also proves agreement
in a raw comparison on boundedly many specified old contacts,
using at most one helper and its triple per contact.

The cases just described are choices of the coverage
proof. The algorithms need not recognize them. One-hot
flags for their modes, their constant number of signs
and the offered witnesses suffice. Incompatible speculative
choices may be discarded or yield irrelevant lists. Only
the actual graph verifier can accept a deletion set.
\subsection{The requests passed to the joint exchange}
\label{ori:pintransfer}

For each positive role still under consideration use the
prime nodes of the modular trees of the raw connected
components of $Q$. At a crossing edge split by a signed
public neighborhood, or by a partial public neighborhood
touching $K$, impose the reversal prescribed by the sign
on its seen end. A live triple and the public controls
give the activation, and the support is the edge itself.
If the public site sees $a$ and misses $b$, the bit on
$ab$ is $s_O(a,b)\oplus1\oplus s$ by~\eqref{ori:pinbit},
where $s$ is the recorded sign at the site.
A free contact certifies the sign at an end touching $K$.
For each private $y\in Y_H$ use its actual row on $Q$,
owned by $y$, with the bit $t_H$. It asks for that reversal
at every crossing edge that it splits and whose endpoints
survive together with $y$.

\begin{lemma}[Agreement on the old survivor]\label{ori:oldpins}
Two old pins at one raw prime node in a common surviving
component of $Q$ ask for the same reversal. Surviving private owners touching the same surviving
component have equal bits even if neither splits an edge.
\end{lemma}
\begin{proof}
Let $C$ be this surviving component. Both rows with pins
are nonconstant monotone cuts in the common old orientation
on $C$. Choose crossings of these cuts whose relative
directions are fixed, by Lemma~\ref{ori:universal}. Consider
a raw host containing the private ground, the origins,
the defining triples and the helpers needed for the two
pin edges and these two further crossings. This uses
at most four specified contacts, and a bounded number
of public sites per contact by Section~\ref{ori:emptybank}.
In particular fewer than $100$ original public sites
suffice. Include the witnesses for both options when
complementary options are used. All counted original public
sites survive $X$, and promotions may be included for free.
The host therefore passes $\mathcal W$ by
Theorem~\ref{ori:prepare}.

\step{Comparing the two reversals}
Normalize a single orientation of this raw host at the
required triples. On the old co-connected private survivor
the resulting orders agree. The restrictions to the raw
prime node also agree since that node is co-connected.
For either row, its two relevant contacts have the same
spoke direction in the old order and also in the corresponding
raw comparison, by the sign arguments above. Thus the relative
reversal between these orders at its pin is the same as
at its chosen crossing on $C$. The latter two crossings
reverse together. The raw crossings at the prime node
have a common reversal relative to $O$. More explicitly,
let $e_1,e_2$ be the pins and $e'_1,e'_2$ the chosen
crossings. Write $T$ for the old order and $L$ for the
normalized raw order on the sets where it is common.
Using the notation of Lemma~\ref{ori:agree}, we have
\[
   \rho_{e_j}(O,T)=\rho_{e_j}(O,L)\oplus\rho_{e'_j}(L,T)
                       \qquad(j=1,2).
\]
The first summands agree at the raw prime node, and the
second agree by the choice of the crossings.

\step{Private owners}
Two private owners in the same $Y_H$ use $t_H$. Owners in
different groups are nonadjacent. Join them by a shortest
path with interior in the surviving component that both
touch. This path is induced. Its alternation in $O$ and
in the old transitive order gives equal relative reversals
on its end spokes. This proves agreement without requiring
either row to split an edge there.
\end{proof}

Apply Lemma~\ref{ori:tokens} simultaneously to these raw
prime nodes. At unflagged nodes reserve the bounded hits
preventing opposite live requests. At flagged nodes on
an ordered graph send the bit requests on the crossing
edges to the joint exchange. In a positive-only graph
we can require the private rows on \emph{all} their split
edges, as required by~\eqref{ori:owner-rule}. Indeed a component
with a flagged request spans children of its unique flagged
node. If a private row varies in this component, it splits
a crossing edge there. At a mixed child take an occupied
neighboring child in that component. For uniform children
take a change along a quotient path. Its requested bit
therefore agrees with the flagged requests. In a component
without a flagged request the second conclusion of Lemma~\ref{ori:oldpins}
gives consistency even for these extra edges. The public requests at a flagged
node have ordinary control guards. Thus the hypotheses of
Theorem~\ref{ori:price} hold on the old solution. Views
not needed for a positive test may use zero private bits
and no public requests.

\paragraph{Tests on bounded pieces of a walk.}
We specify the extra hits that will make a local sign usable
even if some of its old contacts disappear. Use the actual
extension of each defining triple on all indicated sites.
A turn consists of an incident edge and a second edge at
that vertex whose other endpoints are distinct and
nonadjacent. The following certificates suffice at an end.
\begin{enumerate}
\item At a public end touching $K$, require that one of its
two turn neighbors be outside and miss some bank component
it touches. The sign then agrees on both incident edges
by the bank wedge and the turn. This certificate is present
on a lifted torso rim. Indeed the two immediate neighbors
cannot both belong to or meet a given such component.
The two other public ends of the incident segments would
then be connected through one private component, a torso
chord.
\item A signed end missing $K$ can use its private spoke.
At a special end require also a real edge to a public
vertex missing the saved contact $f$. Its direction is
then fixed by the wedge through $f$.
\item At a private $y\in Y_H$ next to a free site require
that site present and use the sign from $t_H$ on this
contact. A wedge propagates it to the other incident edge.
\end{enumerate}
These conditions concern nonfull options. When an end
touches a single bank component, the missing-neighbor
condition in the first item supplies exactly the second
occasion in Section~\ref{ori:bank-signs}.

Impose the following requirements whenever the specified
turns, the triple and the indicated witnesses survive.
Use the chosen flags and signs for the corresponding
options.
\begin{itemize}
\item A path between exterior ends through one, two or
three consecutive free vertices, with internal turns
forming wedges, has length parity equal to the xor of
the two indicated end signs as in~\eqref{ori:fill}.
\item The same holds on a portion of a fill through
$K\cup\bigcup_HY_H$ with at most two $Y_H$ sites,
counting any such ends. The ends are public sites of the
fill or sites next to free vertices. Include the bracketing
turn witnesses. A zero-length portion needs just one
common sign.
\item A real edge between two public vertices touching
$K$ requires opposite certified signs. For a real edge
from a signed public $a$ missing $K$ to a public $c$
touching $K$, require these signs opposite also when
a private contact of $a$ misses $c$. Here $a$ itself
supplies the missing neighbor at $c$.
\end{itemize}
All these tests follow on the old solution from its
transitive orientation. As in Section~\ref{ori:laminar},
walks through any number of protected vertices are tested
using ordered-edge reachability with a parity bit on the
bank and the bounded displayed sites. For each violation
require a hit on those sites off the bank, conditional
on the indicated control values. Reserve the old hits.

\paragraph{Nesting on the union of the survivors.}
Let $a,c$ be adjacent signed public ends missing $K$ with
the same sign. Their neighborhoods on $F_X$ are nested by
transitivity. For example, for $a\to c$ and outgoing spokes
we have $N_c^X\subseteq N_a^X$ by the paths $a\to c\to v$.
For the reverse spoke direction the inclusion reverses.
Require a hit on every pair
\[
           \{u,v\},\qquad u\in N_a\setminus N_c,\quad
                             v\in N_c\setminus N_a .
\]
Every such row has a hit in $X$. As in the preceding tests
we reserve a subhitter of $X$, so each hit is paid also in
$Y$. Thus no row survives on
\[
                  F_X\cup F_Y=F\setminus(X\cap Y).
\]
In particular, for $U=F_X\cup F_Y$ we have
\begin{equation}\label{ori:nesting}
           N_a\cap U\subseteq N_c\cap U
           \quad\text{or}\quad N_c\cap U\subseteq N_a\cap U .
\end{equation}
We will use this even for a pair of witnesses of which
one survives only the old deletion and the other only the new.

\subsection{Excluding a new odd rim}\label{ori:oddproof}

\begin{lemma}[Positive obstruction after exchange]\label{ori:odd}
Suppose the old solution $X$ is feasible. If $Y$ respects
the public statuses, protections, observations, hits and
requests above at the intended controls, no minimum failure
of $Y$, measured first in $P_0$ and then by order, can be
detected by a positive view.
\end{lemma}
\begin{proof}
Suppose otherwise. A detecting triple is live by
Lemma~\ref{ori:cataloguebound}, and the case of a disconnected
old private complement was settled in Section~\ref{ori:bank-signs}.
Use the refined public torso cycle of
Section~\ref{ori:torso}. In each fill choose a path within
its component first minimizing the number of vertices off
$K$, then minimizing length. A chord would improve this
choice. The two flanks miss the component, and the same
bounded raw comparison as in Lemma~\ref{ori:rimtorso}
preserves the parity. Even if the two flanks lie on
neighboring fills, one vertex from each suffices. We
still have an odd expansion.

\step{A full option}
Suppose $x$ on the cycle sees every private site. Every
fill must be incident with $x$, since both ends of any
other fill would be its torso neighbors and form a
triangle on the induced long cycle. Without fills the
whole cycle is public and impossible. A fill from $x$
to $y$ has even length since there is a common private
contact. The next public neighbor of $y$ away from $x$
has no private contact, by the torso condition. The same
holds on the old survivor by the row calculation. The
true direction there at $y$ on this real edge agrees
with its sign towards an old common contact with $x$.
Since $x,y$ are nonadjacent, their signs at that contact,
read from their respective ends, agree. The full star of
$x$ in the old view has a common direction by co-connectivity.
An opposite direction on another real incident edge at
$x$ would make its other end full by transitivity. Fullness
persists in the new solution, giving a chord to $y$.
Thus the signs are consistent also at $x$. Alternation on
the remaining real paths makes odd length impossible.

\step{All other fills}
Sites excluded as simplicial cannot occur on the long
induced torso cycle. Each exterior stretch within a fill
lies in one bank group and uses at most two sites of $Y_H$.
Otherwise going through $H$ between the first and last
such sites would save nonbank sites. Thus the exterior
tests apply. Short free runs were tested as well. A free
run of at least four sites is an induced prime path.
At its least containing raw modular node its vertices
cross distinct children of a prime quotient. Both
exterior ends split the corresponding end edges of
the run. By the unflagged hits or the common bit in
a flagged component the two requests use one reversal.
The reference or its reverse therefore supplies the
required alternating directions on the whole run. It
follows that every fill has length parity equal to the
xor of its end signs, proving~\eqref{ori:fill} for it. Two fills at
the same site use
the same sign. A special end has at most one fill.

\step{Joining the fills to real edges}
Use the old directions on real public edges, except
between two ends touching $K$, where we use the checked
opposite signs. An end touching $K$ and adjacent on the
rim to a public site missing $K$ has its old direction
there fixed by the bank wedge. At a site missing $K$
with two real edges use the old wedge. At a special end
on a fill the real edge agrees by the saved $f$.
The additional real-edge test handles a signed end $a$
on a fill when its real neighbor $c$ touches $K$.
Indeed the first private contact of $a$ on the chosen
fill misses $c$, or the expansion would have a chord.

Suppose finally that $c$ also misses $K$. A direction on
$ac$ contrary to the proposed sign of $a$ would force
$c$ to see every old private contact of $a$ with the same
spoke sign as $a$, by transitivity. Then $c$ cannot be
empty or special, since $a$ has a free contact or contacts
in two different groups. It cannot have been omitted as
simplicial. Thus $c$ is signed with the same sign.
Equality of their old neighborhoods persists on the union
by Section~\ref{ori:banks}. Under strict inclusion there
is an old contact of $c$ missing $a$, while the first
private contact of $a$ on the new fill misses $c$.
They contradict~\eqref{ori:nesting}.
This rules out the contrary direction.

Every public position on the cycle now uses one sign.
Write $x_1,\ldots,x_q$ in cyclic order, with $P_j$ the
edge or fill from $x_j$ to $x_{j+1}$, indices modulo $q$.
Putting $s_j$ for the sign at $x_j$ gives
\[
     \left(\sum_{j=1}^q |E(P_j)|\right)\bmod 2
            =\bigoplus_{j=1}^q(s_j\oplus s_{j+1})=0 .
\]
This contradicts the odd expansion.
\end{proof}
\clearpage
\unit{ordnegative}{Keeping a cycle away from its top}
\section{A negative view may have many public extensions}
\label{ori:lift}

A negative obstruction has a rim and an isolated top.
For this part of the argument directions on the rim are
unimportant. We want to turn a proposed new rim into a
closed walk in the old graph, keeping a top that misses
the whole walk. The walk will be allowed to repeat vertices
and take detours. We shall bound the number of original
public sites visited by each detour.

Write $N_i$ for a fixed negative sparse view on the private
vertices $F$. Continue to write $F_X=F\setminus X$ and
$F_Y=F\setminus Y$. The three graphs used below are
\[
                N_i[F_X],\qquad N_i[F_X\cap F_Y],\qquad N_i[F_Y].
\]
A public vertex $x$ specifies a binary column of
contacts on $F$. Switching its option complements the column.
A column is \emph{named} if it is one of the columns on
which we explicitly preserve the values present, with a
witness for each value that occurs in a component under
consideration. There
are potentially quadratically many public occurrences
over the different views. Naming all of them would lose
linearity. We first reduce the possible public extensions
of $N_i$ to a linear family over \emph{all} views, and
then reduce their contact requirements to linearly many
named columns.

\subsection{First differences in several column orders}
\label{ori:trie}

Consider binary matrices with at most $t$ rows in total.
There are at most $t$ different column labels, each occurring
at most once per matrix. Different matrices may order their
columns differently. Some labels are active, the same in
every occurrence. A record specifies one matrix, one row
and a boundary in its column order. It denotes the prefix
of that row before the boundary, restricted to active labels.

For example, two rows $01010$ and $01100$ have common prefix
$01$. If only columns $1,3,5$ are active, the rows read $000$
and $010$, so the first column alone is their common active
prefix. A record for either row with boundary just before
column $3$ denotes that prefix.

\begin{lemma}[First active differences]\label{ori:prefix}
At each fixed rate in $t$ we can deterministically offer
lists of $O_\epsilon(t)$ records. For any active set one
list represents every branching prefix of each matrix
after restriction to that set, as well as every full row.
A branching prefix ends immediately before the first active
difference of two rows.
\end{lemma}
\begin{proof}
For a set $D$ of committed active labels consider a
column $y$. Group the rows in each of its matrices by the
values at the preceding columns of $D$. In each current
class split by $y$ mark its smaller side, breaking ties
consistently. Let $\mathcal C_D(y)$ collect those classes,
keeping classes of different matrices separate. For a class
$C$ let $C_0,C_1$ be the two sides at $y$. The charge is
\[
          w_D(y)=\sum_{C\in\mathcal C_D(y)}
                           \min\{|C_0|,|C_1|\}.
\]
Enlarging $D$ cannot increase this weight since the sum
of the smaller sizes on disjoint subclasses is at most
the smaller size before splitting.

\step{Committing the high charges}
Write $A$ for the active labels. Start with $D$ empty and
$x=t$ bounding each still
uncommitted active weight. While $x$ exceeds a sufficiently
large fixed cutoff, set $b=\lceil\log(x+2)\rceil$ and
$\rho=b^{-2}$. For the analysis sample the remaining active
labels independently at rate $\rho$, with sample $S$ and
$D'=D\cup S$. Then
\[
                      \sum_{y\in S} w_{D'}(y)
                         \le t(1+\log x).
\]
After its first charge in a matrix a row lies in a smaller
side of size at most $x$, and its class at least halves
at each further charge. The value $w_{D'}(y)$ is independent
of whether $y$ itself was sampled, since only earlier
committed columns are consulted in each matrix and $y$
occurs at most once there. Therefore
\[
    \rho\,\mathbb E\sum_{y\in A\setminus D} w_{D'}(y)
          =\mathbb E\sum_{y\in S}w_{D'}(y)\le t(1+\log x).
\]

By Markov's inequality we can take $|S|\le4t/b^2$ and the
new weight sum over $A\setminus D$ at most
$4t(1+\log x)/\rho$. Commit $S$
and also all other active labels with remaining weight
above $b^6$. At most $8t/b^3$ further labels are needed.
Enumerate both sets with these caps and put $x=b^6$.
Their logarithmic cost is $O(t\log(b+2)/b^2)$ per stage.
The next $b$ is at most $\sqrt b$ above a fixed threshold,
so increasing the stopping threshold gives an arbitrarily
small total rate. We discard the intermediate data.

\step{Recording the other charges}
At the final $D$ each remaining active column has bounded
total smaller-side size, say at most $B$. Hence
$\sum_{y\in A\setminus D}w_D(y)\le Bt$ even when the
number of column occurrences is quadratic. For each
uncommitted label use one
unknown active bit. Give every smaller-side occurrence of
that label this bit as its test in Lemma~\ref{S:lem:basis}.
The active support is linear. We may ignore any side above
the size threshold, and take the offered sides whose whole
membership is listed. All remaining active smaller sides
are among these on a covering branch.

\step{Three cases for the first difference}
Consider two rows up to their first active difference. For a split at an
uncommitted column take each offered smaller-side row
just before that column. A genuine split contains a
row on that side.

For a split at a committed column, first consider a common
prefix which already visited a smaller side at an active
uncommitted column. For every offered smaller side build
the tree of prefixes using only columns in $D$ on those
rows. At each split offer the prefix of each member of
the smaller half before the splitting column. This is
linear in total since the original sides have bounded
order. It covers any genuine split at a committed column
whose common prefix already visited an active uncommitted
smaller side. Indeed all rows of that prefix were in that
side, and one of the splitting rows belongs to the smaller
half of the restricted committed class.

Finally consider the case without such an earlier visit.
Build each full tree on the committed columns.
At each split request the first row there which has not
already visited an active uncommitted smaller side.
Its eligibility is read by giving each row a one-hot
choice of its first such visit or a sentinel. Only
occurrences on the offered smaller sides need flags.
If $h_{r,j}$ is the flag for a first visit by row $r$ at
column $j$ and $\infty$ denotes the sentinel, the eligibility
test for a committed split at position $s$ is
\[
                   h_{r,\infty}+\sum_{j>s}h_{r,j}\ne0.
\]
The total number of flags is linear. Use Corollary~\ref{val:first}
at all split nodes simultaneously. All eligible rows
in a committed class have the same earlier active prefix.
At each earlier active uncommitted column they are on the
same unmarked side in the same earlier committed class. Hence
one such row represents every remaining genuine branching
prefix there. Include the full record for every row.
The construction reads no hidden activation during
enumeration.
\end{proof}

\subsection{How a rim selects its public options}
\label{ori:templates}

In one view let $H_1,\ldots,H_s$ be the components of
$N_i[R]$ in a fixed order, with representatives $r_j$.
Here we use $R$, not the possibly larger bank $K_i$.
Local public occurrences, those with some option missing
$R$, are already linear in total. Name them all.
For a global name $y$ use as baseline its option missing
$r_1$. Let $j(y)$ be the first index at which this option
touches $H_j$. It exists. The opposite option sees every
member of every earlier component. Order global names by
nondecreasing $j(y)$, with fixed ties.

Make one matrix per view. Use a column per global name
in that order, with the same label for the same physical
name in all matrices. The rows are the representatives
$r_j$ and the local names in their options missing $R$.
An entry is the actual sparse incidence with the global
name in its baseline option, computed by~\eqref{ori:view}.
All this data is fixed. The total numbers of rows and
column labels are linear. The active columns are the
surviving public names. Apply Lemma~\ref{ori:prefix}.
For each record use the indicated row as the vector of
changes from the baseline before its raw boundary and zero
thereafter. Include also the all-zero vector per view.
Call the resulting vectors \emph{templates}. In symbols,
a record $(i,r,s)$ in matrix $M_i$ gives
\[
        \widehat\beta_y=M_i(r,y)\,[\operatorname{pos}_i(y)<s].
\]
Only agreement on surviving columns matters.

\begin{lemma}[Two probes determine a template]\label{ori:prefixcover}
On a covering branch each minimum negative failure in the
new graph has a detecting view for which some template
agrees with all surviving global names.
\end{lemma}
\begin{proof}
Use the detecting triple of Lemma~\ref{ori:cataloguebound}.
Let $\beta_y$ be the actual change bit at a surviving global
name. If none change we are done. Let $b$ be the largest
$j(y)$ of a changed surviving name and take the last such
name $f$. Then $f$ sees $r_1$ and is complete to all
$H_j$ with $j<b$. Every surviving $y$ with $j(y)\le b$
is within two public visits of either $r_1$ or $r_b$.
Indeed a changed name sees $r_1$. An unchanged one sees
its first component, which either contains $r_b$ or reaches
$f$.

Use the original minimum rim on the new survivor, charging
only original public positions. By
Lemma~\ref{ori:negative-distance}, endpoints on this rim of
a walk costing at most $100$ original public visits have
circular marked distance below $20000$. Indeed the trace lies in an arc of
cost at most $100(100+1)$ after taking a simple subpath
between the two endpoints. Also no such walk from the rim can
reach the top or a neighbor of the top, since the entire
rim component misses it.

At an original public rim position missing $R$ take the
local row of that name as a probe. Otherwise use the
representative of a component it touches. This probe is
reached at the cost of only the original mark, since $R$
is held. Choose two original public rim positions more
than $20000$ apart and neither accessible from $r_1$
or $r_b$ in at most ten marked visits. Each of the latter
two sites rules out only a bounded arc, by concatenating
two accessible walks. The choice of $d_0$ leaves room.
Both probes miss every surviving global name through
group $b$ in the actual view. Their matrix entries on
those columns must therefore equal $\beta_y$. After
that group every surviving name uses the baseline, and
the two probes cannot both see it by their separation.
Indeed an edge to both would join the two chosen rim sites
in at most three original public visits. Thus on surviving
columns the two probe entries are
\[
 \begin{cases}
     (\beta_y,\beta_y) & j(y)\le b,\\
     (0,0),\ (0,1)\text{ or }(1,0)&j(y)>b,\quad \beta_y=0 .
 \end{cases}
\]
Consequently their common active prefix up to the first
difference, padded with zeros, is exactly the vector
$\beta$. If there is no difference take the whole row.
The covering list of records contains the required
template.
\end{proof}

\paragraph{Grouping contacts.}
We arrange the global obligations in linearly many groups.
Within a group every column has a specified option and
a bounded activation guard. The private support of a
group will have one of two forms.
\begin{enumerate}
\item A connected set $L$ split by each column, containing
only protected sites and possibly one surviving public
connector.
\item Two different protected components $H,T$, where
every column sees all of $H$ and misses all of $T$.
\end{enumerate}
Use a baseline group for each $j$, splitting its columns
between those partial on $H_j$ and those full there.
The full ones miss $H_1$ and occur only for $j>1$.
With no change this covers the entire view.

For each template expose its last changed surviving
column by a reverse priority search. Name every offered
connector $f$. Each candidate with $b=j(f)$ requires
only a constant number of additional groups.
For $j>b$ use the original baseline groups without copying
them. At $j=b$ use their restrictions to unchanged columns.
A changed column meeting $H_b$ splits it. One missing
$H_b$ is complete to $H_1$, with this latter case impossible
for $b=1$. Finally for all $j<b$ together use
\[
                   L=\{f\}\cup H_1\cup\cdots\cup H_{b-1}.
\]
This is connected. Each unchanged column in it misses
$r_1$ and touches its first component. Each changed one
sees $r_1$ and misses a former contact. Thus all split
$L$. Use the indicated incidences to $f$ in this extension.
The number of groups is linear by the component count,
Lemma~\ref{ori:prefix} and Corollary~\ref{val:first}.
All proposed data can be built without a rim. In the
application we need only the groups of the template
that matches the actual surviving public names.
\section{Representing a union of many neighborhoods}
\label{ori:groups}

Our next purpose is to name a linear number of occurrences
of public columns, with one list for all the templates of
Section~\ref{ori:templates}. A whole neighborhood need not
be reproduced. We need a contact in the same private component
and, later, a short way of reaching it. The following
observation gives both requirements. An ideal is closed
under moving down in the order and a filter under moving up.
The union below is taken before deleting sites.

\begin{lemma}[Ideal unions]\label{ori:ideals}
There are $O(t)$ questions. Each has a graph $J$ and a
family $\mathcal A$ of subsets of its vertices. A set is
active under a bounded conjunction of specified Boolean
values on $O(t)$ common controls, or a disjunction of such
certificates given explicitly. At most $t$ names are bought. On the old survivors
the active sets are ideals in one partial order per question,
with its incomparable pairs the graph edges. The orders
are needed only for the proof. A site may occur in many
questions.

At every fixed rate in $t$ we may name linearly many sets
in total, observe linearly many statuses and protect a sample
avoiding the old purchases on a covering branch. On that
branch every surviving member of the active union, on
either the old or any new mask respecting these reservations,
belongs to a named active set or is adjacent to a
\emph{common surviving} member of one. The statement
also holds for filters. More precisely, let $U$ be the
union of the active sets of a question and $U_*$ the
union of its named active sets. Then
\begin{equation}\label{ori:dominates}
       U\setminus(X\cap Y)\ \subseteq\
             U_* \cup N_J[U_*\setminus(X\cup Y)] .
\end{equation}
\end{lemma}
\begin{proof}
Write $U$ for the union of a question's active sets,
including their raw occurrences at vertices which may
have been bought. Fix a linear extension on the old
survivors of $U$ for the analysis. Apply
Lemma~\ref{ori:protect} to all these lists in reverse
order with a small fixed $\rho$. Protect the resulting
sample $S$ on the covering branch.

\step{Two selected sets}
Among the active sets take an $A$ maximizing $|A\cap S|$,
using a priority on the known sampled counts. If there
is a point $u\in S\cap(U\setminus A)$ take an active
set $B$ containing such a point. Otherwise put $B$
empty. Use first-live selections with sentinels, also
for an empty family. The second selection can be made
per offered first choice. The total menu sizes are linear
by Corollary~\ref{val:first}, and we name all the offered
sets.

Suppose an old surviving $v\in U\setminus A$ has no
neighbor in $S\cap A$. The absence of edges makes $v$
comparable to every member of $S\cap A$. Since $A$ is
an ideal on old survivors,
\[
                   w<v\qquad (w\in S\cap A).
\] If a sampled
$u$ as above exists, it must be incomparable to $v$.
Otherwise an active ideal containing the higher of $u,v$
contains all of $S\cap A$ and also $u$, contradicting
maximality. Thus the chosen $u$ covers all these remaining
$v$ at once. If no such $u$ exists, all remaining $v$
lie in the unsampled suffix of the fixed linear extension.
By the sampling lemma the total number of remaining old
surviving occurrences is $O_\rho(t)$ on a covering sample.
This bound was on the suffix before choosing $A$ and $B$,
so there is no conditioning on the success of an
adaptive selection.

\step{Keeping the exceptional points covered}
For each point $v$ of question $i$ use a token $\tau_{iv}$,
separate from all purchase bits. Whenever an active set contains $v$
and neither $A,B$ nor their sampled neighbors cover it,
require deletion of $v$ or payment of the token. The
test that $v$ is not in either set and not adjacent to
a sampled member is static once the two choices are given.
Enumerate all their possible flags and activation certificates.
These are positive rows on the objects $v,\tau_{iv}$
and the mismatch literals of the indicated bits. A hitter
uses the old purchases, the old control values and one token
per uncovered surviving occurrence. Its size is
$O_\rho(t)$ by the suffix estimate. By the bounded-demand selection
keep a hitting subset and observe the physical statuses
on its entire offer. For each offered token use a first-live
selection to name an active set containing the indicated
point if one exists. If $v$ now survives while still
requiring coverage, its purchase could not have been
the retained hit. Its token must have been offered.
This includes a point absent in the old solution which
is restored. The selected sets $A,B$ and the sets named
at these tokens give~\eqref{ori:dominates}. The same proof on the reversed order handles
filters.
\end{proof}

\subsection{Columns splitting a connected set}\label{ori:splitgroup}

Fix a proposed group of the first kind with connected
support $L$. Use $V$ for the private sites outside $L$
missing $L$ in the indicated extension of $N_i$. Write
$A_y$ for the sparse contacts there of a participating
public name $y$. Such a name splits an edge $ab$ of $L$,
say it sees $a$ and misses $b$. Let $J$ be the sparse extension. On sites other than $b$
use the dense graph $D_b=\overline{J_b(J)}$. Its adjacency
is
\begin{equation}\label{ori:derived-adj}
    D_b(u,v)=1\oplus J(b,u)\oplus J(b,v)\oplus J(u,v).
\end{equation}
This is the graph derived at $b$ in the original polarity.
It is transitively orientable on the remaining private
ground and any three participating surviving names, with
the connector of $L$ included when present and different
from $b$. Indeed the original
graph on these sites passes $\mathcal W$ by
Theorem~\ref{ori:prepare}. The switch bits cancel in~\eqref{ori:derived-adj},
and the negative polarity contributes one extra bit,
as in Lemma~\ref{ori:negative-distance}. The public switch bits in a proposed group
specify just one extension on the chosen names. The
calculation is valid also on a proposal which will not
ultimately describe a failing rim.

On $V$ the dense graph is $\overline{N_i[V]}$.
For $v\in V$, substitution gives
\[
        D_b(a,y)=1,\qquad D_b(a,v)=0,\qquad
        D_b(y,v)=1\oplus J(y,v).
\] Thus the dense contacts of $y$ in $V$ have one
direction at $y$ by wedges and form a monotone set.
Their complement $A_y$ is an ideal or a filter. Moving
the deriving site along an edge of $L$ preserves the
orientation on $V$ when using one common circulation.
Indeed for consecutive roots $b,b'$ and $v\in V$ the
triple $b,b',v$ is even in the dense polarity. Its
circulation vanishes. Subtracting these equalities for
$v,w\in V$ gives $\tau(b,v,w)=\tau(b',v,w)$.
Thus any three active sets have a common witnessing
orientation on $V$.

\paragraph{From triples to one order.}
Here is why three suffice. Select a first surviving
contact of any active column, naming the column and
retaining that contact. If none exists, impose the
corresponding absence hits at every active contact.
In the former case every point in another connected
component of $\overline{N_i[V]}$ is already adjacent
in $N_i$ to the witness. On its own dense component
take the first nonconstant active cut as reference.
If all are constant there is no choice of relative
directions to make. Otherwise prescribe one direction
to that reference, and use Lemma~\ref{ori:universal}
to give the corresponding direction to every other
nonconstant row. Any two of them are compatible with
these signs, using the witness for that pair and the
reference, reversing the whole order if necessary.
The conditions now prescribe a side for every nonconstant
cut. They are simultaneously feasible by Lemma~\ref{ori:static}
since every singleton and every pair is feasible. Apply Lemma~\ref{ori:ideals} separately to
the two directions. All steps refer to a constant
number of first selections, with the possible contact
and reference occurrences offered before their use.
The result, on both masks, is a named contact at each
required position of $V$ or at an adjacent common survivor.

\subsection{Columns seeing a whole component}\label{ori:fullgroup}

For a group of the second kind each participating $y$
sees the whole of $H$ and misses the whole of $T$.
Write $V$ for the private sites outside and missing
both components. Derive the sparse graph at $r\in H$
and take the complementary order as before. On $V$
the dense contacts of $y$ are now its original sparse
contacts. A fixed $u\in T$ sees all of $V$ densely and
misses $y$ densely. Each component of $N_i[V]$ is on
one side of $u$ in this order, by propagation along
its sparse edges. On such a component all contacts
of $y$ therefore have one side at $y$, and the cut
is monotone on its dense graph.

The components are completely joined in the dense graph
and ordered as whole blocks. On the side below $u$
a contact $v$ must satisfy $v<y$, since $y<v<u$ would
force the missing pair. A contact in any later block
on that side forces all earlier blocks to be entirely
contacted. The reverse statement holds above $u$.
Thus at most two components are partially seen by a
column.

Furthermore two active columns cover the entire union
of the \emph{raw component supports} of the participating
columns, permitting one or zero when possible. Otherwise
an inclusion-minimal cover has at least three columns.
Choose three, each with a component touched only by that column
among the three.
Choose one such contact per column. The three points
are a clique in the dense graph and the column seeing
just the middle member has no possible direction towards
it. Either direction would force a contact with an
extreme. This contradicts the existence of the dense
order with the three names present. We use here that
the small-extension guarantee holds before private
deletions.

Select a pair maximizing the size of its union of
component supports by a priority on the raw counts and
the activation of the columns. Name the two columns.
Off their at most four partial components they already
give literal coverage. On each of those components use
the argument of Section~\ref{ori:splitgroup} from the
choice of a first contact onwards. The fixed deriving
point $r$ supplies the required triple compatibility.
This proves the same direct-or-adjacent conclusion on
$V$. Also find one active contact in or adjacent to $T$,
if present, and name its column and keep the contact.
For an empty answer use absence hits. All points there
connect through the retained $T$. Contacts in or adjacent
to $H$ already reach it. The analogous assertion in
the first kind of group uses $L$, with its one public
connector explicitly named.

\paragraph{Total size and the eventual use of the contacts.}
Perform the constructions for all groups. There are
linearly many groups and the number of successive
selection stages is fixed. If an answer will be used
in more than one subsequent list, use the bounded-menu
rule of Lemma~\ref{ori:boundedmenu} before forming products.
This gives linearly many named column occurrences, including
the local names and the possible connectors, in total.
Inactive speculative names need impose no requirement.
The reservations include the statuses at every proposed
witness, and the protected sample, which can be large.

\begin{lemma}[Access to a private component]\label{ori:reach-port}
Use the detecting view and a template agreeing with all
surviving global names as in Lemma~\ref{ori:prefixcover}.
Let a surviving public name $x$ have a contact in a component
$C$ of $N_i[F_Y]$. On common survivors there is a walk from
$x$ using at most four public visits to one of the following
ports.
\begin{enumerate}
\item A named surviving public vertex with a contact in $C$.
\item A protected component of $N_i[R]$ lying in $C$.
\end{enumerate}
All private sites of this walk can be taken in $R$.
\end{lemma}
\begin{proof}

An already named vertex uses itself. Otherwise two participating
columns both contact the common connected set of their
group. Passing through that set uses at most these two
public sites and the connector. Its private sites lie in
the protected components of $N_i[R]$. In the direct-or-adjacent
case the named column has a contact in the required
component, since adjacency to a common witness puts
them together in the new solution. In the neighborhood
of the missed component use its retained witness. A
contact into the common set itself reaches a protected
component there or the named connector. This is a statement
about the route \emph{to the port}. The actual contact
of the named column may still have to be replaced.

\end{proof}
\section{Remembering contacts on the common survivor}
\label{ori:intervals}

Use one fixed linear extension of the complementary
order of each private negative graph $N_i$ on $F$.
We continue to use its restriction on induced subgraphs.
For each named column keep both options, or equivalently
one option with the convention that all its bits may be
complemented. Only columns of surviving public names need
be read. A profile is the vector of these bits at a
private site. An edge is split by a column when its ends
disagree. Neither equality of profiles nor the set of
split edges depends on the choice of options.

Write $a_i$ for the number of named columns in this view.
For a site $v$ denote its profile by $b_i(v)\in\{0,1\}^{a_i}$,
setting the entries of inactive columns to zero. A connected
component is mixed on a column precisely when some edge in
the component is split by it.

\begin{lemma}[Two mixed components]\label{ori:twocomp}
In the old private survivor one column splits edges
in at most two components. If there are two such components,
then within either of them no two edges split by that column
are disjoint and anticomplete.
\end{lemma}
\begin{proof}
Choose a split edge $ab$ in one component with $a$ seen
and $b$ missed by the public site $x$. Derive the sparse
graph at $b$ and use the transitive orientation of its
complement, which exists by the one-site extension and
\eqref{ori:derived-adj}. On all other components the sparse edges
and the contacts of $x$ are unchanged. In the derived
sparse graph $a$ sees all those components and misses $x$.
In the dense order it compares to $x$ and to none of
their sites. Thus all dense contacts of $x$ in those
components have a single direction at $x$.

Two other mixed components would be completely joined
in the dense graph and oriented as whole blocks. If $x$
is above its dense contacts, a contact in the later one
forces all the earlier block to be contacts. The reverse
holds if it is below them. This rules out two further
mixed components. In a second mixed component apply
the same argument to two anticomplete split edges.
In the dense graph the two incomparable pairs would
be ordered as whole blocks. Interchanging the original
two components gives the assertion for both.
\end{proof}

\paragraph{Choosing the intervals.}
For each named column select a first surviving split edge
ordered by its earlier end and a last one ordered by its
later end. When there are two mixed components these
choices locate both, since their spans in the order are
disjoint. For each proposed edge run the same searches
on the split edges touching or adjacent to that edge.
By Lemma~\ref{ori:twocomp} these recover the extremes
of its component in the two-component case. With one
component the original two searches already suffice.
The records use only bounded survival tests. Include
empty sentinels and preserve the statuses of the endpoints
of all offered records.

Call an old surviving component a \emph{core component} if it
contains a split edge or meets $R$. Inside it take the
closed interval $I_C=[l_C,r_C]$ from the first to the last
of the following sites in the order.
\begin{itemize}
\item the ends of all its split edges on named columns,
\item the first and last sites of each component of
$N_i[R]$ it contains.
\end{itemize}
These endpoints occur among the candidates. The intervals
are disjoint within a graph by~\eqref{ori:touch} on the
line. Each of the $a_i$ named columns contributes to at most
two core components. Thus there are at most
$2a_i+|\operatorname{cc}(N_i[R])|$ cores in view $i$, a
linear total by Section~\ref{ori:banks}. Every value present in the
component on any named column has a common witness in
this interval. For a mixed column use the saved split
edge there. A constant column can use $l_C$. The same
holds for each protected component the interval represents.

For each candidate endpoint keep offers of the first
and last surviving sites reachable from it by surviving
private paths of length at most eight, using the paths
themselves in the records, including the trivial one.
These records involve at most nine sites, so again use
Corollary~\ref{val:first}. Preserve the statuses of their
sites. Enlarge $I_C$ to the hull in the order of
\[
       \{v\in C:\min\{\operatorname{dist}_C(v,l_C),
                     \operatorname{dist}_C(v,r_C)\}\le8\}.
\]
Write $I_C^+$ for this extended interval. The two extreme
positions are among the offered sites. They belong
to $C$, hence these larger intervals are still disjoint.

\paragraph{Encoding the pairing.}
There are linearly many candidate endpoints over all
views. Divide their orders into those singleton positions
and the intervening cells. For a large fixed $J$, guess
the endpoints of the true intervals spanning more than
$J$ cells as a subset of at most twice the total cell
count divided by $J$. Pair them in order in each graph.
The intervals are disjoint, so no permutation of the
endpoints is needed. The log cost of this choice has
arbitrarily small linear coefficient as $J$ increases.
Indeed, for $s$ cells in total it is at most
\[
       \log\sum_{j=0}^{\lfloor2s/J\rfloor}\binom sj
                              =O(s\log(J+1)/J).
\]
Offer every shorter pair at distance at most $J$ cells.
Include all the boundedly many choices of extensions
from Lemma~\ref{ori:boundedmenu}. Thus the total number
of proposed intervals is linear. Use hidden control
flags for the true ones, for the selected split records
of each column and for the cells outside all inner or
all extended intervals, refining the cells at all offered
endpoints. We need these flags only for coverage of the
old assignment.

Require the following by bounded hits, keeping a hitting
subset at its old purchases.
\begin{enumerate}
\item A column constant on the old component must have
its value at $l_C$ at every surviving site in $I_C$.
For the test of constancy use the column's selected
split records and their locations relative to the
interval. There are at most two components to specify
per column. This uses a bounded tuple of flags for the
column and the proposed interval.
\item Every surviving edge with at least one end outside
the union of the inner intervals must have equal profiles
at its ends. Test this separately for every named column,
using the flag of the corresponding cell.
\end{enumerate}
Both assertions are true in the old solution. For the first,
the interval lies in the span of a connected component.
For the second, both endpoints of every split edge are
already in its own inner interval.

\subsection{A representative of each profile}\label{ori:quadratic}

A vector in the span of the common profiles may have no
realizing site. Here we need an actual site on both sides
of the exchange. The distinction
is particularly important for a top which is private
and may itself be an old deletion.

\begin{lemma}[Representatives away from the intervals]
\label{ori:donor}
By a further linear number of status observations at
each fixed rate we can ensure the following. Every new
surviving site outside the extended intervals of a view
has the same named profile as a common surviving site
outside those intervals in that view.
\end{lemma}
\begin{proof}
Fix a view with $a$ named columns, including candidates.
On the old survivor outside the extended intervals there
are at most $2a+2$ distinct profiles. On any three
coordinates they use at most six patterns. To see both
bounds take one point per distinct profile. They form
an independent set in the sparse graph since an edge
with different profiles would be split. Fix one point $u$
and derive in the sparse graph at $u$. In the complementary
order the other points form a chain. Each public site's
derived sparse contacts are an interval in that chain.
The derivation toggles the original column precisely
when it saw $u$. In the original column read around the
chain with $u$ at the break there are therefore at most
two changes. This remains true if the whole column is
complemented. There are at most $2a$ changes altogether
and at most six on a triple. Constant profiles and sets
of at most two representatives meet the same bounds.

We use the same quadratic feature argument as in
Section~\ref{ori:hardpos}, with an extra property for
one new profile. For a binary vector $b$ write
\[
              f(b)=(1,(b_j)_j,(b_j b_l)_{j<l}).
\]
Let $\mathcal P$ be the set of old outside profiles.
For every $b'\in\{0,1\}^a$, each triple of coordinates
in $\mathcal P\cup\{b'\}$ exhibits at most seven patterns.
By Lemma~\ref{filt:profiles} over $\mathbb Q$ with degree
two, the distinct feature vectors of this augmented set
are independent. Thus
\begin{equation}\label{ori:exact-profile}
     f(b')\in\operatorname{span}_{\mathbb Q}\{f(b): b\in\mathcal P\}
                            \quad\Longleftrightarrow\quad b'\in\mathcal P.
\end{equation}
Only one additional profile at a time is needed.

For each possible occurrence $(i,v)$ on the private ground
use the column $f(b)$ for its profile in view $i$, setting
inactive coordinates to zero by the corresponding control
bits. Multiply it by the flag of its cell being outside
all extended intervals. This is a bounded-degree polynomial
column. Project to $2a_i+3$ rows in each view using the
Vandermonde projection of Section~\ref{val:projection},
where $a_i$ counts its named columns. This suffices for
the old span and each one-element extension. We may
use a single projection variable for all views. For
any true setting the product of one witnessing minor
per basis and per one-element extension is nonzero with
polynomially bounded degree. Enumerating the integers
from zero through this degree bound includes a good
specialization. The projection powers concern the public
variable only. All degrees in the hidden controls stay
bounded.

We make two calls with this same choice of projection.
\begin{enumerate}
\item Embed the projected columns in separate row blocks
for the different views, and multiply the column of $(i,v)$
by $g_X(\alpha_v)$. The total row count
$\sum_i(2a_i+3)$ is linear. Use the greedy-basis form of
Corollary~\ref{val:first} to obtain one offer including
a basis of these specialized columns. Every distinct
old outside profile has an actual representative there
by independence. Observe the statuses of all offered
names.
\item In each block use a linear functional annihilating
the old outside span and nonzero on all outside columns
extending it. Such a choice is possible over the rationals
by avoiding finitely many proper subspaces. For a polynomial
bit bound take a rational basis of the annihilator by
elimination. A combination with coefficients $1,s,s^2,\ldots$
avoids every unwanted zero for some polynomially bounded
integer $s$, by counting the roots. Use one hidden scalar
per coefficient of the resulting functional $\lambda_i$,
linearly many in total.

Now \emph{omit} the old survival factor. Write $u_{iv}$ for
the projected column of occurrence $(i,v)$, with its outside
flag. For each physical name form
\[
                p_v=\sum_i \lambda_i(u_{iv})^2 .
\]
A nonzero sum requires an old purchase. Thus at most $k$
polynomials are nonzero. Apply Lemma~\ref{S:lem:basis} at
scale $t$ for the $O(t)$ variables and observe the whole
offered list. A name occurring
in many views still contributes just once.
\end{enumerate}
On the covering choices every outside profile which can
occur after the change lies in its old span. Otherwise
the name in the second list had to remain deleted.
By the simultaneous choice of projection
and~\eqref{ori:exact-profile} this is an actual old profile. Its representative in the first list was
held before and remains held. No single representative
is required to serve two different views.
\end{proof}

\subsection{Common routes inside the intervals}\label{ori:corepaths}

Take all the proposed extreme sites and their short
witness paths as full-graph landmarks. Include the
extremes of every component of $N_i[R]$ too. Applying
Corollary~\ref{ori:landmarks} to the free graphs $Q_i$
and the anticomplete groups around $K_i$ preserves their
connection records in the full graphs. The number of
groups, landmarks and additional individual observations
is linear in total. The intervals used here refer to the
full private orders, not just the orders on $Q_i$.

For an old core $C$ write $C'$ for the new component
containing $l_C$. Then
\[
       l_C\leftrightarrow r_C\text{ in }N_i[F_X\cap F_Y],
       \qquad C'\cap F_X\supseteq\{l_C,r_C\}.
\] The same is true of the endpoints
of its extended interval. Every new survivor in that
interval meets the common connected span by the order property.
Hence $F_Y\cap I_C^+\subseteq C'$. Different
cores cannot coalesce, by the terminal records. Within a
corresponding component a formerly constant named column
retains its value. Indeed it does so on the inner interval,
and a path outside the interval uses only edges of equal
profiles up to its next visit. It cannot visit another
inner interval. For a mixed column both values have
retained witnesses. For each named column $j$ this proves
\begin{equation}\label{ori:common-value}
   \{b_i(v)_j:v\in C\}=\{b_i(v)_j:v\in C'\}
               =\{b_i(v)_j:v\in C\cap C'\cap I_C\}.
\end{equation}
Thus both contact options persist, and the landmarks preserve
the identities of the protected components in $C,C'$.

For later use take a shortest common path from $l_C$ to
$r_C$. It stays inside $I_C$ except possibly the immediate
neighbors of the two ends. On a path of at least three
edges this follows from the comparisons of nonconsecutive
sites in its complement, which follow the path indices
or their reverse. For shorter paths it is immediate.
Every saved contact or protected representative inside
the interval belongs to or touches this path by the
order property. Hence we can join any two of the
required ports on common sites by this path and at most
one attachment at each end. A protected port uses one
of the marked extremes of its component in $N_i[R]$. A
named port uses a common witness from~\eqref{ori:common-value}.

A new component containing none of the old core landmarks
lies outside every extended interval. All its vertices
have the same named profile, and it contains no member
of $R$. Lemma~\ref{ori:donor} supplies a common outside
site with that profile. This site can be in a different
component. We will only use the adjacencies the profile
specifies.
\section{Returning the negative rim to the old survivor}
\label{ori:return}

We are ready to prove the last implication in the list
construction. The conclusion about the top would be false
if we merely picked some vertex of the old survivor with
the right public profile. It must also be far from the
chosen private routes. This is the purpose of using two
intervals per core.

\begin{lemma}[Lifting a negative obstruction]\label{ori:negative-lift}
Suppose $Y$ keeps the public statuses and protections
and preserves the observations, landmark records and hits of
Sections~\ref{ori:templates}--\ref{ori:corepaths} at the
intended controls. A minimum negative failure on the new survivor,
measured in original public sites and then order, would
give a failure of $\mathcal W$ on the old survivor of the
same input polarity.
\end{lemma}
\begin{proof}
Use the detecting view of Lemma~\ref{ori:cataloguebound},
and the template of Lemma~\ref{ori:prefixcover} on the
surviving global public names. We work on the actual
sparse extension to all surviving public names, with its
switches on the full private ground. The old and new
induced graphs use the same edges wherever both sites
survive on both sides. Write $C$ for the new rim, $z$
for its isolated top and $m$ for its original public weight.
Recall that $m\ge d_0$.

\step{A closed walk on common vertices}
Read the current public positions on $C$ in cyclic order,
including the additional promotions. For a real edge use
that edge. A segment with private interior travels in one
new private component. At either end use Lemma~\ref{ori:reach-port}. It gives a route on common
sites from the actual end to a named public contact of
that component or to a protected component there. The
route uses at most four public visits. In a corresponding
core use Section~\ref{ori:corepaths} to join those two ports
on common private vertices. A component with no core can
have no protected port in $R$. In this case the single
common donor of its profile is adjacent to both named
public contacts, so use just that donor between the ports.
The resulting segment has at most ten original public
visits including its ends. Write the current public
positions cyclically as $x_1,\ldots,x_q$ with $x_{q+1}=x_1$.
The replacements $W_j$ from $x_j$ to $x_{j+1}$ give
\[
     W=W_1\cdots W_q,\qquad
     \#\{\text{visits to }P_0\text{ on }W_j\}\le10 .
\]
All sites of $W$ survive both purchases.

\step{A top missing the whole walk}
By Lemma~\ref{ori:negative-distance}, in the new graph the
rim component misses $z$. Every vertex of $W$ is in this
component. A public $z$ survives on both sides, so it
works on the old side too. For a private $z$ in a component
corresponding to an old core, take a common landmark of
that component. This component is disjoint from and
anticomplete to $W$ in the new graph, and the same holds
for the selected landmark on the old side.

Suppose instead that $z$ lies in a new component with
no core. Choose its common outside donor $w$ from
Lemma~\ref{ori:donor}. We verify the following separately.
\begin{itemize}
\item The donor misses $R$. In the old graph every
component containing a point of $R$ has an inner interval.
All its $R$ points lie in that interval. For each old core $D$
containing $w$ we have
\[
          \min_{u\in\{l_D,r_D\}}\operatorname{dist}_{D}(w,u)>8 .
\]
Indeed the extended endpoints included the extremes
reachable in eight steps. An edge into the interval would
give distance at most two to the nearer end by the order
property. A different old component has no edge there either.
This also shows that $w$ cannot lie on or see an inner
route of the preceding construction. The only possible
path positions beyond the interval are neighbors of its
ends. The attachment witnesses themselves lie in the interval.
\item Every local public name on $W$ is missed by $w$ by
profile equality with $z$. Suppose $w$ sees a surviving
global public name $x$ on $W$. Apply its group in the
matching template. The donor misses $R$, so no case
requiring contact with a protected component of $R$ or
a neighbor in it occurs. A contact to the public connector
already gives a named contact. Otherwise the direct-or-adjacent
conclusion gives a named surviving public column $y$ at
$w$ or at an adjacent common point. In the latter case
the incident edge cannot split that named column since
$w$ is outside the inner intervals. Thus $w$ itself sees
$y$ in the actual option. The group joins $x$ to $y$
by a route on common sites. By profile equality $z$ sees
$y$ in the new graph, contradicting its separation from
the rim.
\item A private noncore route uses one donor adjacent to
a named public port. If $w$ were that donor or saw it,
the edge-profile rule would give the same contact at
$w$, and then at $z$. This is impossible. All other
private parts of the routes to the ports are in $R$
or are the common core paths and their attachments
already considered.
\end{itemize}
Thus in all cases there is an old surviving vertex $z'$
disjoint from and anticomplete to $W$.

\step{Why the walk cannot cancel}
Index $C$ by cumulative original public rank modulo $m$,
increasing by one only at an original public position.
For every site of $W$ choose as its image the rank of
one rim point accessible in the new graph with at most
ten original public visits. Make the choice once per
site, using its own rank for a public rim position.
The latter convention is valid even if the site occurs
on another segment. For every edge induced on the sites
of $W$ the two images have circular distance at most
$20000$ by Lemma~\ref{ori:negative-distance}, concatenating
their two access walks and the edge. Give the edge its
short signed displacement. Along a substituted segment
all images are within the same bound of the starting
rank, by the cost of the segment and the chosen access
walks. Write $\delta(u,v)$ for the displacement. Since
$m>4\cdot20000$, all images along $W_j$ lift uniquely
within $20000$ of the starting rank, and each difference
of consecutive lifts is still shorter than $m/2$. Thus
\[
    \sum_{uv\text{ along }W_j}\delta(u,v)=[x_{j+1}\in P_0],
    \qquad \sum_{uv\text{ along }W}\delta(u,v)=m.
\]
The first sum counts every traversal, including repetitions.
Its last lift is determined by the next position on the
actual rim. The walk has winding one in the sense
of~\eqref{ori:wind}.

At repetitions split the walk and then split along
chords. The same image was used at every occurrence of
a vertex, and the two copies of a chord have opposite
displacements. The sums therefore add. Backtracking
has sum zero. Some induced cycle has nonzero sum, a
multiple of $m$, and hence length at least $m/20000$.
Together with $z'$ this gives a negative obstruction
in the old survivor by Lemma~\ref{ori:long}. This proves
the lemma without requiring the detours to be disjoint.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ori:lists}]
We collect the construction to make the order of choices
and the price accounting explicit. All choices below
are deterministic enumerations. In the coverage proof
follow a fixed affordable optimum $X$.

\begin{enumerate}
\item Include a whole offer for the original bounded
positive hits in the initial public set together with
the modulator. On the appropriate choice the original
public purchases suffice for all these hits. Apply
Theorem~\ref{ori:prepare} with both required tests
before pricing anything. Keep the same resulting $P_0$
for both. The records of original public sites refer to
this set even after more promotions.
\item Use Lemma~\ref{ori:cataloguebound} and
Section~\ref{ori:banks}. Keep the common set $R$,
the additional protected sites and the status observations.
Include all the enlarged public sites in the final
offer. In each view the only graph priced there is the
induced graph on its own $Q_i$. No two such graphs
contain the same site.
\item For positive roles make the sign records, the
omission and domination choices, the nested-module
requests and all the short-turn and nesting hits.
For negative roles make the public switch records, the
contact selections, the intervals and the private
profile selections. Keep both sets of obligations.
First survivors and individual modes are represented
by bounded-degree tests on the old solution and on
linearly many new scalars at each stage. The number of
possible triples remains polynomial. They are read by
their actual public survival flags. No auxiliary control
is assigned separately to every public occurrence in
every view.
\item Use Corollary~\ref{ori:landmarks} for the full-graph
landmarks and apply Theorem~\ref{ori:price} \emph{once}
on the disjoint free graphs. Their total number of
orders, terminals, controls and individually observed
sites is linear. Sites with no free role need only honor
the protected positions, observations and reserved hits.
A large protected sample is supplied as a set of sites
which must remain. Its members need no control per site.
Put all the offered physical names, observed sites and
reserved-hit offers in the final list. We keep the old
public decisions. The resulting repair $Y$ costs at most
$|X|$ and uses only names on this list, with one payment
per name. In particular two roles of the same private
graph have been treated together.
\end{enumerate}

If $Y$ fails an orientation requirement, minimize a failure
in the offending polarity. By the catalogue lemma a live
triple describes this very failure. In a positive role
Lemma~\ref{ori:odd} contradicts its odd parity.
In a negative role Lemma~\ref{ori:negative-lift} contradicts
the feasibility of $X$. The initial hits persist and
therefore $Y$ is also optimal.

For the time bound, a linear list here means $C(t+1)$
sites on a branch, with $C$ depending on the earlier
fixed rate choices and the fixed width. At each stage
the number of possible tuples uses an absolute exponent
for that width. A large fixed menu changes the number
of one-hot flags but not the number of values read
in a single tuple. The variable-length sampling procedures
in Lemmas~\ref{ori:manywitness} and~\ref{ori:prefix}
have already summed their own rates. The number of
remaining successive stages is bounded independently
of $t$ and the desired leading coefficient. Choose
their rates in order, spending at most an equal fraction
of that coefficient at scale $t$ after accounting for
every preceding linear factor. Products of the numbers
of choices then have the asserted time bound, absorbing
lower-order costs by starting with half the requested
coefficient. All lists refer to original vertices.
The hypotheses and conclusion of Theorem~\ref{ori:lists}
follow.
\end{proof}
\section{Charging for repeated occurrences}\label{ori:sharing}

There is a second way to handle several graphs. It
uses the preservation of public decisions in the proof
we have just given. It imposes no rank or path condition.
It is useful, for example, when two large graphs disagree
arbitrarily on their intersection and that intersection
has size $O(k)$.

\begin{lemma}[Preserving a designated set]\label{ori:seen}
In Theorem~\ref{ori:lists} one may designate a set $A$ of
vertices and use $t=k+|M|+|A|+1$. For every feasible repair
$X$ of size at most $k$, some list contains a feasible
repair $Y$ with
\[
                  |Y|\le |X|,\qquad Y\cap A=X\cap A .
\]
All lists can include $A$. They are constructed without
knowing $X\cap A$.
\end{lemma}
\begin{proof}
Start with $M\cup A$. In Section~\ref{ori:tidy} the initial
public set is allowed to grow. In particular, the same
positive-hit argument applies. Follow the old repair $X$ in
the proof of Theorem~\ref{ori:lists}. Eligibility, the
obstruction tests and the price comparison use feasibility
and the budget. The last application of
Theorem~\ref{ori:price} changes only decisions on the
private ground. All public decisions persist and the
price cannot increase. Optimality was used only to deduce
equality of the two prices at the end. This gives the
assertion for every $X$, on possibly different lists.
\end{proof}

\paragraph{What the preservation of a trace buys us.}
Suppose a vertex occurs in three graphs with independently
specified edges. Make three copies and consider a solution
using all three. Replacing them by three different local
deletions would keep the sum of the local costs unchanged,
yet could raise the number of names paid for from one to
three. If all copies are designated, such a change is
excluded. In general the difference between the number
of tagged purchases and the number of names bought is
\[
               \sum_{v\text{ bought}} (m_v-1)
\]
when $m_v$ counts occurrences in the graphs and each
name occurs at least once. More explicitly, writing $P(Z)$
for the cost of the tagged copies of a purchase $Z$ and
$A=\{v:m_v>1\}$, we have
\[
  P(Y)-P(X)=|Y|-|X|\quad\text{if }X\cap A=Y\cap A .
\] Fixing the decisions at
repeated names makes this difference constant.

One still has to find a small collection of designations.
Even when each name occurs only twice, the sum of their
multiplicities can be much larger than the budget.
Section~\ref{ori:matching} assigns names to graphs.
We keep a test explicitly when we cannot yet certify it
by bounded hits on unassigned names. The two versions of that
selection will give different consequences for search
and for preprocessing.
\clearpage
\unit{ordkernel}{A polynomial kernel for one transitive orientation}
\section{One set of possible deletions}\label{ck:setup}

In the preceding algorithm we may try many lists, but each list
must be short. For preprocessing we need a different conclusion.
We want a \emph{single} polynomial set of vertices, and we want
it to work even if the fate of certain vertices is specified
after we find the set. We give the proof for a single graph $G$.
Complementing $G$ gives the same result for cocomparability.

\begin{theorem}[Comparability with designated vertices]\label{ck:kernel}
Given $G,k$ and $D\subseteq V(G)$ one can in deterministic
polynomial time find $L\supseteq D$ and a record, both of size
$(k+|D|+1)^{O(1)}$ after renaming, with the following properties.
\begin{enumerate}
\item For every $X$ of size at most $k$ such that $G-X$ is
comparable there is a $Y\subseteq L$ of size at most $|X|$
with $Y\cap D=X\cap D$ and $G-Y$ comparable.
\item Given any $Y\subseteq L$ of size at most $k$, the record
decides in polynomial time whether $G-Y$ is comparable.
\end{enumerate}
In particular, \prob{Comparability Vertex Deletion} and
\prob{Cocomparability Vertex Deletion} admit deterministic
polynomial kernels.
\end{theorem}

The two assertions have different uses. To compare costs it
suffices to move one solution into $L$. To combine graphs, we
must still be able to test an arbitrary choice on $L$. We deal
with the second issue first, after setting up a common boundary.
The proof uses the following order of construction.

\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}Z{.23\linewidth}Z{.51\linewidth}Z{.18\linewidth}@{}}
\toprule
Object & Property needed later & Section\\
\midrule
Boundary $P_0$ & Every small surviving extension passes & \ref{ck:extend}\\
Record for $L$ & Tests every purchase contained in $L$ & \ref{ck:record}\\
Private regions & Distinct regions have disjoint prices & \ref{ck:regions}\\
Negative regions & Common paths and a common isolated top & \ref{ck:paths}\\
Positive regions & Agreement of signs on surviving components & \ref{ck:signs}\\
Final set $L$ & One set for all choices on $D$ & \ref{ck:pool}\\
\bottomrule
\end{tabular}
\end{center}
The final reduction to the original problem may increase
the budget. The exchange inside $G$ never does.

\subsection{A small set leaving a comparable graph}\label{ck:mod}
Adjoin the protected isolate $o$ of Lemma~\ref{ori:reroot}.
A failure means an induced subgraph outside $\mathcal W$.
\begin{lemma}[A protected modulator]\label{ck:cover}
Given a protected set $Q$ containing $o$, one can find in
deterministic polynomial time a set $S$ outside $Q$ of size
$O((k+1)^5)$ meeting every failure, or correctly report that
no set outside $Q$ of size at most $k$ meets all failures.
\end{lemma}
\begin{proof}
We construct a fractional cover, group the obstructions by
weight, and for each weight range pay for only those views
which receive sufficient weight from their defining triples.

\step{A fractional cover}
Cap $k$ at the input order. Zero budget and the absence of any
permitted vertex are handled by recognition. Give every permitted
vertex mass one and all others mass zero, and write $R$ for the
total. While some failure has mass less than $R/(2k)$, find one
by Lemma~\ref{ori:oracle} and double the masses on it. Reject
after $t=6k\lceil\log_2(n+1)\rceil$ updates, where $n$ includes
$o$. Indeed, a feasible set of size at most $k$ would contain a
vertex doubled at least $t/k$ times. But
\[
 R\ \le\ n(1+1/(2k))^t\ <\ n\,3^{t/(2k)}\ <\ 2^{t/k}.
\]
Masses have polynomial bit length. Otherwise let $\mu$ denote the current
mass function. At termination put
\[
          x(v)=\frac{2k\,\mu(v)}{R},\qquad
          \sum_v x(v)=2k,\qquad
          \sum_{v\in A}x(v)\ge 1\quad\text{for every failure }A .
\]
In particular $x$ vanishes on $Q$. Put all vertices with $x(v)\ge 10^{-8}$ in the
output and remove them. Write $w=10^8 x$ on what remains. Thus
$0\le w(v)<1$, the total is at most $K=2\cdot10^8 k$, and
every failure costs at least $10^8$.

\step{An additive margin in the rim estimates}
We use a weighted consequence of Section~\ref{ori:locality}.
For each integer $h\ge10^8$ maintain the invariant that
every remaining failure has weight at least $h$. The
objective of the current level is to eliminate every failure
of weight less than $h+1$. Consider any
inclusion-minimal one of cost in $[h,h+1)$. Its rim has weight
$m\in[h-1,h+1)$ and it has one of the forms of
Lemma~\ref{ori:long}. Give each rim vertex an interval of length
$w(v)$ in cyclic order. Use the midpoints as coordinates,
allowing zero intervals. Choose three rim vertices in arcs
of length $m/40$ centered a third of a circle apart. Their
view on the current ambient graph has these two properties.
\begin{enumerate}
\item It is the same for every such choice in the three arcs.
\item Two rim vertices separated by at least $m/4$ in the
circular metric have no path of inclusive weight at most
$d=h/10^5$ in this view.
\end{enumerate}

Here are the details accounting for the additive margin. On the
failure itself the three anchors give exactly its sparse view.
In the positive case two changes of adjacency of an outside
vertex cannot have more than $20$ weight strictly between them
on both sides. The two wedges at the changes and the disagreeing
rim route of Lemma~\ref{ori:positive-distance} save more than
$20$ at a cost of at most four, giving a failure below $h$.
Thus relative to one change all changes are in a single arc
of weight at most $48$. Outside that arc the adjacency is zero
by normalization at the anchors. Consequently each vertex sees
at most one of any three samples as above. Uniqueness in
Lemma~\ref{ori:anchor} proves the first assertion. Around two
positions at distance at least $m/4$ take arcs extending to
weight $100$ in each direction, stopping at the first position
reaching this weight. The gaps both have weight greater than
$d+500$. A path of weight at most $d$ would join the arcs.
Take a shortest connection with interior in its support.
The $48$ bound gives at least two internal vertices. At either
end the first internal vertex has a change on the arc and
the next misses it. The alternating path between the changes
and the disagreeing rim route give a failure as in the second
part of Lemma~\ref{ori:positive-distance}, saving more than
$d+500$ at extra cost at most $d+7$.

In the negative case form $B$ at the top $z$ as in
Lemma~\ref{ori:negative-distance}. A subgraph of $B$ with
noncomparable complement costs at least $h-w(z)>m-1$.
If an outside vertex sees two positions separated by more
than $20$ weight in both directions, the complement of either
arc with that vertex is comparable. The path order forces
contact with every internal vertex at least two edges from
the ends. Repeating with two of those internal contacts
covers the end neighbors as well. Thus every outside vertex
is universal to the rim, misses it, or has a nonempty trace
in an arc of weight at most $48$. The two asteroidal triples
in that proof separate the last type together with the rim
from the first two types after switching back. Indeed one
may take the two nonneighbors just beyond the trace at
weight between three and five on either side, and both
witnesses cost less than $100$. The universal vertices are
exactly those switched at $z$, by normalization. In the
original sparse view all traces therefore fit in the short
arcs, proving independence of the sample choice.

For clarity, build any connected set of cost at most $d$
in the rim component one vertex at a time. Its trace stays
in an arc of weight at most $100(d+2)$. Otherwise at the
first violation the previous arc and one new short arc
still leave an empty gap of weight greater than $m/3$.
Extend this gap to consecutive contacts. The complementary
arc costs more than $100(d+2)$. Neither gap end belongs to
the connected set, since the next position inside the gap
would be a contact. A shortest connection through that set
closes the gap to an induced hole of length at least six
in $B$ with weight less than $m-1$. This is impossible.
The trace estimate rules out the stated cheap path. In all
these estimates passing from coordinates to an inclusive
arc changes the weight by at most two.

\step{Paying for views by mass}
At level $h$ form the view of each ordered triple of distinct
vertices. For a view $J$, including its polarity, define
\[
    M(J)=\sum_{(a,b,c)\text{ defining }J}w(a)w(b)w(c),
                     \qquad \sum_J M(J)\le K^3 .
\]
Each of the three sampling arcs of a minimal failure in
this range contains sites with total weight at least
$m/40-2\ge h/50$, losing at most one at each end. Every
triple drawn one from each arc gives the same view, so this
view has $M(J)\ge(h/50)^3$. Retain all views meeting the
threshold. There are at most $(50K/h)^3$, and we find them
without knowing any such failure.

In each such view cut vertices so that each remaining component
has weak diameter at most $d$ in the original view of this level.
Use inclusive vertex-weight distance. In a remaining component
with two vertices at distance greater than $d$ in the current
graph, start at one, say $s$. There is a radius
$r\in[d/4,d/2]$ at which at most $4K/d$ vertices satisfy
\[
              \operatorname{dist}_s(v)-w(v)\le r
                  <\operatorname{dist}_s(v).
\]
This follows by summing interval lengths. One can try the
endpoints and intervening intervals. Remove this boundary and
put it in the output. No vertex of weight zero is removed.
The inner ball consists of the vertices at distance at most
$r$. If $uv$ is an edge with $u$ inside and $v$ outside, then
$\operatorname{dist}_s(v)-w(v)\le\operatorname{dist}_s(u)\le r$,
so $v$ belongs to the boundary. The inner ball is therefore
separated, has weak diameter at most $2r\le d$,
and contains weight at least $d/4-1$ by a shortest path to
the far vertex. Set it aside in this view. Thus each view
costs $O((K/d)^2)$ vertices, and further removals cannot spoil
the weak diameter bound in the graph at the start of the level.

Take the union of the cuts before passing to the next level.
An unhit failure in the range would contain an unhit minimal
one in the range. Its rim is connected in its own view and
contains two positions at distance at least $m/4$ around the
rim. This contradicts the two properties above. Starting at
$10^8$, increment $h$ by one until $h>K$, or stop earlier
on recognition. The number of levels is $O(K)$.
Since $d=h/10^5$, at most
\[
     K+\sum_{h=10^8}^{K}(50K/h)^3\,O((K/d)^2)
           =O(K^5)
\]
vertices are put in the output, including the initial heavy
sites. This uses $\sum_{h\ge1}h^{-5}<\infty$. Only sites
of positive weight are ever put in the output.
\end{proof}

\subsection{Every small extension}\label{ck:extend}
Start with $Q=\{o\}$. At a node use Lemma~\ref{ck:cover}
with $Q$ protected. If it rejects, record that every affordable
repair meets $Q-\{o\}$. Otherwise add the returned set to
a common set $P_0$ and recurse with each of its vertices
in turn added to $Q$. Process nodes down to depth
$d_0=10^9$, as in Section~\ref{ori:catalogue}. Add $D$ to
$P_0$. All sizes and times are polynomial since the depth
is fixed. A rejection at the root is a negative answer.
Put $F_0=V(G+o)-P_0$.

For any feasible $X$ and any $T\subseteq P_0-X$ of size
at most $d_0$, the raw graph on $F_0\cup T$ belongs to
$\mathcal W$. Indeed follow a branch always protecting a
member of $T$ in the returned set while one exists.
Rejection is impossible along this branch, and in at most
$|T|$ descents we obtain a set disjoint from $T$. Its
complement contains $F_0\cup T$. The same small-extension
property therefore holds for every proposed repair agreeing
with $X$ on $P_0$, regardless of what happens outside $P_0$.
This is the only promise about the boundary needed below.
\section{Testing any choice from a prescribed set}\label{ck:record}

Suppose for the moment that $L$ is known. The following
construction works for \emph{any} set $L$ of permitted vertices,
without the preceding preparation. Call $L$ public and all
other vertices, including $o$, private. Write $F$ for the
private set and $G^+=G+o$. For a proposed deletion $Y\subseteq L$
a vertex is retained if it lies outside $Y$. The forbidden sets are
\[
  \mathcal B_L=\{T\subseteq L:|T|\le d_0,\ G^+[F\cup T]\notin\mathcal W\},
\]
and require $T\cap Y\ne\emptyset$ for every $T\in\mathcal B_L$.
In particular $\emptyset\in\mathcal B_L$ rejects every choice. For every triple of public vertices prepare the view
of Lemma~\ref{ori:anchor}. Test a view only if all three
anchors are retained.

In a view $J$, form the torso $H$ on $L$, joining vertices
that are adjacent or touch the same private component. As no
private vertex can be bought, the torso after a purchase
$Y$ is exactly $H-Y$. We record two different tests on this
small graph.

\paragraph{Positive views.}
For every torso edge use a shortest path with private
interior, preferring the edge itself. Store only its length
parity $p_{uv}$. On $H-Y$, give each end $u$ of an edge
$uv$ a bit $s_{uv}$ and require
\begin{equation}\label{ck:signcheck}
  \begin{aligned}
   s_{uv}\oplus s_{vu}&=p_{uv} &&(uv\in E(H-Y)),\\
   s_{vu}&=s_{vw} &&(u,v,w\text{ an induced path of }H-Y).
  \end{aligned}
\end{equation}
The record stores $H$ and the bits $p_{uv}$. The test solves
this linear system over $\mathbb F_2$. Necessity follows
from alternation. In the transitive orientation given by
Lemma~\ref{ori:anchor} take the signs of the two end edges
at the public ends. They alternate along an induced path.
Two first steps from the same center into a torso wedge
are distinct and nonadjacent, since otherwise the two
outer ends would be adjacent in the torso.

\paragraph{Negative views.}
We use the following elementary observation. Taking a torso
of a cocomparability graph leaves a cocomparability graph.
Restrict a linear extension of an orientation of the
complement to the retained vertices. A vertex lying between
the ends of a torso edge sees one of the two ends or some
interior vertex of the path realizing the edge. Indeed a
step of the path crosses its position, and missing both
ends of the step would contradict transitivity in the
complement. In the torso it therefore sees at least one
end. This is precisely the condition that orienting the
remaining nonedges in order is transitive.

If $H-Y$ has more than one component, require each to be
a cocomparability graph. For necessity take a public vertex
in a different component and derive at it. It misses the
component in question and every private component used by
that component. Lemma~\ref{ori:reroot}, applied in the dense
polarity, proves the claim by the observation.

We also need to account for a top that is private.
For each private component $C$ write $b$ for the incidence
vector of its public neighborhood $A_C$. Keep a basis of
the rows
\[
             \big(1,\ (b_i)_{i\in L},\
                      (b_i b_j)_{\{i,j\}\subseteq L}\big)
                    \qquad\text{over }\mathbb F_2 .
\]
Keep actual rows, so that their sets $A_C$ are available.
For each retained row require $(H-Y)-A_C$ to be a
cocomparability graph. To see necessity, derive at any
vertex of $C$ and use the observation on the public
vertices outside $Y\cup A_C$ and the other private
components. The removed component cannot supply a torso
edge between these public vertices.

\begin{lemma}[Testing a prescribed deletion]\label{ck:pointwise}
The tests above decide comparability of $G-Y$ for every
$Y\subseteq L$. Their record has polynomial size in $|L|+1$.
\end{lemma}
\begin{proof}
Suppose there is a failure after the forbidden sets have
been checked. Minimize its number of public vertices and
then its order. Its public weight exceeds $d_0$, so it
has a detecting view in our list. The proof of
Lemma~\ref{ori:rimtorso} applies verbatim since the
small-extension property here was tested directly. The
public rim positions induce a long cycle $Z$ of the torso.
In a positive view the chosen paths lift it to an odd hole.
Indeed different fills have disjoint private components
and the parity conclusion of that lemma applies. The
equations~\eqref{ck:signcheck} give
\[
       1=\bigoplus_{uv\in E(Z)}p_{uv}
        =\bigoplus_{uv\in E(Z)}(s_{uv}\oplus s_{vu})=0 ,
\]
since the two incidence bits at each cycle vertex agree.

In a negative view the top misses the whole rim component.
A public top leaves a second torso component, so the
component test finds a hole of length at least six, which
is impossible in a cocomparability graph. For a private
top the set $A_C$ of its component misses $Z$. On any row
the integer $|A_C\cap Z|$ belongs to $\{0,1,2\}$ since
$A_C$ is a torso clique. Thus
\[
             1+\sum_{i\in Z} b_i+
                    \sum_{\{i,j\}\subseteq Z} b_i b_j
                    \quad\text{in }\mathbb F_2
\]
is one exactly for a row missing the cycle. This is a
linear functional on the stored features. Some basis row
also misses the entire cycle, contradicting its test.
All the graphs tested have order at most $|L|$, and the
only data concerning the private vertices are the forbidden
sets, the torso edges, their parity bits and the basis rows.
For $\ell=|L|$ there are at most
$\sum_{i=0}^{d_0}\binom{\ell}{i}$ forbidden sets and
$\binom{\ell}{3}$ views. A view needs $O((\ell+1)^2)$
bits for its torso and parities and $O((\ell+1)^3)$ bits
for at most $1+\ell+\binom{\ell}{2}$ actual neighborhood rows.
The quadratic features can be recomputed from these rows.
\end{proof}

It remains to find $L$. We return to the boundary $P_0$
of Section~\ref{ck:extend} and the original meaning of
private. We never substitute a decision on the record for
the problem of finding a small purchase set.
\section{Which parts of different views can interact?}\label{ck:regions}

Write $X$ for an arbitrary old solution of cost at most $k$.
A status is the decision whether to buy a vertex. To
\emph{freeze} a set means that the new solution $Y$ must
agree with $X$ on all its statuses. The set is computed
without knowing $X$ and included in $L$, except for the
protected $o$. Other choices made in analyzing $X$ need
not be guessed in the preprocessing. In particular we
will take unions over polynomially many possibilities
\emph{locally} without enumerating their products.

Use every triple from $P_0$, keeping its entire view.
Only a triple surviving $X$ will be used to test $Y$.
Freeze $P_0$. If $Y$ fails, minimize the number of
$P_0$ vertices on a failure and then its order.
By Section~\ref{ck:extend} its weight exceeds $d_0$.
We have its detecting view and the induced torso cycle
of Lemma~\ref{ori:rimtorso}.

\paragraph{Separating positive switches.}
Put $f=8k+4$. First promote the isolate $o$, which is always
protected. On the current private set $F$, for each pair of
positive switches $s_i,s_j$ define
\[
        D_{ij}(b)=\{v\in F:s_i(v)\oplus s_j(v)\ne b\}
                       \qquad (b\in\{0,1\}).
\]
Whenever the private graphs are distinct and
$\min_b|D_{ij}(b)|\le 2k+42f+2$, promote a minimizing
difference set and freeze it. This reduces the number
of distinct positive private graphs and never splits an
equality. There are at most $\binom{|P_0|}{3}$ such
iterations. Write $P$
for the resulting public set and $F$ for the private
vertices. Further freezing does not change this partition.
If $|F|\le 2k$ keep everything. As explained after
Lemma~\ref{ori:rimtorso}, the same detecting view still
has an induced torso cycle through all the old public rim
vertices, with odd expansion in the positive case.
In the negative case take shortest torso replacements
within the original components just as in the positive
case. They remain in the rim component, which misses the
top. We call this the public cycle. The small-extension
guarantee for any tuple involving the promotions still
charges only its original $P_0$ vertices.

\paragraph{Bounded sets of witnesses.}
A fault is a name to be avoided. We use the following
polynomial version of the first-record argument of
Section~\ref{s:sec:first}.

\begin{lemma}[First surviving bounded set]\label{ck:first}
Given an ordered list of sets of size at most a fixed $b$,
in polynomial time we can keep $\binom{f+1+b}{b}$ entries
or fewer including the first set disjoint from $D$ whenever
one exists, simultaneously for all $|D|\le f$.
\end{lemma}
\begin{proof}
Cap $f$ at the number of names. Assign distinct integers
$\alpha_v$ to the names. For an entry $U$ take the coefficient
vector in variables $a_0,\ldots,a_f$ of
\[
              p_U(a)=\prod_{v\in U}\left(\sum_{j=0}^f a_j\alpha_v^j\right).
\]
Keep the first row extending the span at each step. There
are at most $\binom{f+1+b}{b}$ monomials and the coefficients
have polynomial bit length. Substitute the coefficients
of $\prod_{x\in D}(z-\alpha_x)$, padded with zeros. Evaluation
is a linear functional on coefficient vectors, zero on every
row before the first disjoint entry and nonzero on that entry.
Thus this entry extends the span and was kept.
\end{proof}

Freeze all retained supports. If two fault sets of size at
most $f$ agree there, their first disjoint entries coincide.
Indeed a first disjoint entry for either is retained and also
disjoint from the other. This preserves absence too. Break
ties in priorities in a fixed order before taking the lists.

\subsection{Finding regions by sampling paths}\label{ck:packing}
For a private graph $J_i[F]$ of either polarity greedily
pack disjoint sets of $a=64$ vertices such that at most
$f$ vertices of $F$ have two or more neighbors in the
set. Count neighbors in the original private graph,
including earlier sets. Try all sets of this fixed size
at each step. Stop on reaching $r=256(f+1)$ sets.
Call a view reaching this many sets long and any other
view short. Use the same packing for identical private
graphs of the same polarity.

In a short view freeze the union $R_i$ of the packing.
After at most $f$ faults take a shortest path between
two public vertices with interior in $F$. Split it at
the vertices of $R_i$ that it visits. Each resulting
segment has fewer than $3a$ internal vertices. Otherwise
select $a$ internal positions at mutual path distance at
least three. No surviving private vertex sees two of
them since it could shorten the original path. These
positions would form an eligible set outside the packing,
contradicting maximality. In particular the argument
allows shortcuts through $R_i$.
For each pair of vertices of $P\cup R_i$ freeze representatives of
the interiors of all paths with fewer than $3a$
internal vertices in $F-R_i$. Splitting a shortest
private connection at $R_i$ shows that it has a
replacement surviving both masks whenever the statuses
of the frozen vertices agree. For a positive public
cycle in a short view this gives an immediate
contradiction. Shorten each replacement on the common
vertices. The lifts induce an odd hole in the new
survivor by the public cycle property, and hence in
the old survivor in the same active positive view.
The latter is comparable.

\paragraph{Long views.}
Let $A_i$ be the union of the $r$ sets, $T=ar$, and put
\[
 E_i=\{v\in F: |N_{J_i}(v)\cap A_i|>T/16\}.
\]
If a vertex has two neighbors in $h_v$ of the sets,
its degree into $A_i$ is at most $r+63h_v$.
Since $T/16=4r$, membership in $E_i$ implies
$h_v>r/21$. Each packed set has at most $f$ exceptional
sites. Hence
\[
      |E_i|\,r/21\le\sum_v h_v\le rf,\qquad |E_i|\le21f .
\]
Freeze all $A_i,E_i$. Let $Z$ be the union of these
sets and the names frozen in short views, excluding $P$.
Regard $Z$ as individual vertices throughout.

For two long views write $s=s_i\oplus s_j$ for their
relative switch, and $p=e_i\oplus e_j$ for the difference
of their polarities in~\eqref{ori:view}. For independent
uniform $u\in A_i$, $v\in A_j$ we have
\[
 \Pr[p\oplus s(u)\oplus s(v)=1]
       \le \tfrac18+(42f+1)/T < \tfrac16 .
\]
For different vertices, disagreement requires an edge
in at least one view. Count the incidences into $A_i$
in view $i$, then into $A_j$ in view $j$, allowing for
the exceptional vertices and at most $T$ diagonal
pairs. Conditioning on either vertex shows that the
minority fraction in each sample is below $1/6$.
Consequently $s$ has respective majorities
$\alpha_{ij},\alpha_{ji}$ on $A_i,A_j$ satisfying
$\alpha_{ij}\oplus\alpha_{ji}=p$, since otherwise the
majority pairs alone contradict the bound.

Define the region of $i$ to be
\[
 C_i=\{v\in F-Z:\ s_i(v)\oplus s_j(v)=\alpha_{ij}
                         \text{ for every long }j\}.
\]
Each nonempty region is one entire class of equal
relative switch vectors. Hence two regions are equal
or disjoint. Call $i$ an owner of $C_i$ when nonempty.
Two owners of the same region have equal polarity and
give the same graph inside it. For $u\in C_i$, $v\in C_j$
distinct, the two owners give the same adjacency on
$uv$, by the majority identity. In fact for $u\in C_i$,
$v\in C_j$ and $u\ne v$, equation~\eqref{ori:relative} gives
\[
         J_i(u,v)\oplus J_j(u,v)
             =e_i\oplus e_j\oplus\alpha_{ij}\oplus\alpha_{ji}=0 .
\]

In view $i$ group the vertices of $F-Z-C_i$ by their
first failed equality, say that for $j$. Each such vertex
sees in $J_i$ all but at most $T/16$ of the majority
of $A_j$, since these adjacencies are complemented from
$J_j$. Two members of a group have more than $f$ common
neighbors there. A single surviving member also has a
surviving neighbor there. Thus every group stays connected
through the frozen sample under any $f$ faults avoiding
the members in question. An entire region of another
owner, if distinct from $C_i$, belongs to one such group.
These three properties, common graphs inside a region,
common edges between owners' regions and short connections
outside the region, will allow us to charge the different
views to one deletion set.
\section{Paying for the negative views}\label{ck:paths}

A negative obstruction has a cycle and an isolated top.
We first arrange that each connection needed to expand
a new public cycle can be made on vertices surviving
\emph{both} purchases. It is important that we may freeze
further statuses later. This permits us to account for
the effects of the other views before fixing the domain
of the purchases made here.

Consider a nonempty region $C$ with negative owners.
If $|C|\le k$, freeze it and treat its members as
singletons. Otherwise freeze $k+1$ possible roots in $C$.
For each possible root $r$ do the following separately,
using the same root for all owners of $C$. In the proof
choose one surviving root. In their common graph put
$B=N_C[r]$ and $W=C-B$. The sparse graph on $W$ is a
cocomparability graph. Indeed $F_0$ passes the raw test
for any feasible instance, and deriving the dense graph
at $r$ on $\{r\}\cup W$ gives the complement of this graph.
If the raw test fails, the root of the construction of
Section~\ref{ck:extend} already rejects. Fix a linear
extension $\pi$ of a transitive orientation of the
complement on $W$. Write $\pi(v)$ for the position of $v$ and
$u\prec v$ for a strict comparison in the poset. A pair in
increasing order satisfies $u\prec v$ precisely when it is
a nonedge of the sparse graph. The components after any deletion
are intervals in the restricted order. This follows
from the same edge-crossing argument as in
Section~\ref{ck:record}. For an empty region or a region
frozen in its entirety use $W=\varnothing$ and omit $B$.

\subsection{A common path between named sites}\label{ck:bands}
We give a construction on $W$ for any polynomial set
$A$ of named positions, called anchors in this subsection.
These anchors are separate from the triples defining the
views. Freeze $A$. We may have any polynomial set of
additional frozen statuses in $W$.

\begin{lemma}[Intervals between named positions]\label{ck:band}
Given $A$, first compute a set $D_0\supseteq A$ to freeze.
Then for any additional frozen statuses, writing $D\supseteq
D_0$ for the full frozen set in $W$, compute $L_W\supseteq D$.
The constructions take polynomial time and the set sizes
are polynomial in $k+|A|+1$ and $k+|D|+1$, respectively.

For every $X_W\subseteq W$ of size at most $k$ some
$Y_W\subseteq L_W$ satisfies
\[
    |Y_W|\le |X_W|,\qquad Y_W\cap D=X_W\cap D .
\]
The two deletions induce the same connectivity partition
on surviving anchors. For each connected pair $s,t$ with
$\pi(s)<\pi(t)$ there is a path on common survivors with
at most six sites from $D_0$ needed as exceptions. All
other sites $v$ on this path satisfy $s\prec v\prec t$.
\end{lemma}
\begin{proof}
For each pair of anchors use Lemma~\ref{ck:first} to
freeze representatives of paths of length at most three,
using their interior sets.
For each anchor $s$ also list all two-step paths $s,u,e$,
ranking $\{u,e\}$ by the position of $e$ in $\pi$.
Freeze representatives for each of the two ranking
directions. This finishes the choices for the six
vertices.

\step{Choosing a gap to preserve}
A gap $g$ means the space after position $g$ in the
original order. A gap is clear if no surviving edge
crosses it. For every consecutive pair of surviving
anchors in distinct components choose a clear gap
between them in the old solution. If $\ell,r$ are
consecutive original anchor positions, the band of
gaps between them is $\ell\le g<r$, and its mobile
vertices have positions strictly between $\ell$ and $r$.
Add sentinels at positions zero and $|W|+1$.
Distinct chosen gaps use disjoint bands. Otherwise
a surviving anchor separating the two gaps would lie
strictly between consecutive original anchors. We need
some clear gap in each chosen band.

In every band prepare the following frozen data. Edges
with endpoints on opposite fixed sides cross every
gap of the band. Freeze representatives of their
two-element supports. Edges with one mobile end and
the other end to the left require the gap to be at
least the mobile position if both ends survive.
Edges from the right impose the reverse strict bound.
Freeze representatives of both lists ordered by
strength, so the strongest surviving bound in each
direction stays unchanged. These tests use both
physical endpoints, even if they lie in other bands.
Together with the anchors and the frozen paths these
supports form $D_0$. Prepare them in all bands before receiving
any additional statuses. For example, in a band $(\ell,r)$
an edge from the left to a mobile site at position $p$
requires $g\ge p$ when intact. An edge from the right requires
$g\le p-1$. By Lemma~\ref{ck:first} the two strongest surviving
bounds agree for any two affordable masks agreeing on $D_0$.

\step{A cut within a band}
Now take all the frozen vertices into account. In
a chosen band intersect its permissible gap range
with the range in which each frozen mobile vertex
is on the same side as in the old choice. Write the
result as $[l,u]$. The old choice witnesses that
the interval is nonempty. In the graph on nonfrozen
mobile vertices require separation of two sets.
Vertices through position $l$ are forced left,
vertices after $u$ are forced right, in each case
unless bought. For each surviving frozen mobile
vertex force all its mobile neighbors to its own
side, again allowing purchases of nonfrozen
neighbors. Check edges among the surviving frozen
vertices directly. With $U$ the nonfrozen mobile vertices
and $D_L,D_R$ the surviving frozen mobile vertices on the
two sides, the two terminal sets in the graph on $U$ are
\[
 \begin{aligned}
     S&=\{v\in U:\pi(v)\le l\}\cup(N(D_L)\cap U),\\
     T&=\{v\in U:\pi(v)> u\}\cup(N(D_R)\cap U).
 \end{aligned}
\]
An overlap forces deletion of the common terminal.

Use one port per possible prefix or suffix. There are
polynomially many by the ranked representatives and frozen
positions. For each frozen mobile vertex $v$ give $N(v)\cap U$
both a source and a sink port. Activate the former for
$v\in D_L$ and the latter for $v\in D_R$. This realizes
the unions without listing them. Use one variable per port,
both arcs per edge and deletable terminal positions.
Theorem~\ref{val:main} gives a polynomial set containing
a minimum separator for every affordable choice.
The old private purchases in this band are a separator.
Pay for such a minimum, then reinsert the frozen
survivors. No resulting component contains vertices
forced to opposite sides. The components are intervals
among surviving mobile positions, so some gap in $[l,u]$
is clear. In detail, any component meeting the prefix
precedes every component meeting the suffix, and the
surviving frozen positions belong to the prefix or
suffix. Empty sides are harmless. The fixed-side tests
prevent any crossing to the outside. Restore all
nonfrozen purchases in the other bands. More formally,
include $D$ and the offers for all bands in $L_W$. If
$\mathcal J$ denotes the chosen bands and $S_j$ the minimum
separator in the nonfrozen part $U_j$ of band $j$, then
\[
   Y_W=(X_W\cap D)\cup\bigcup_{j\in\mathcal J}S_j,\qquad
   |Y_W|\le |X_W\cap D|+\sum_{j\in\mathcal J}|X_W\cap U_j|
            \le |X_W|.
\]
Thus we can apply the ranked bounds at both masks. The cuts
keep a clear gap between every two previously consecutive
surviving anchors in distinct components.

\step{Recovering a common path}
For a previously connected pair $s,t$ no nonfrozen
purchase was added strictly between them, since all
the intervening original bands lie between surviving
anchors in the same component. Take an old shortest
path $s=p_0,\ldots,p_d=t$. For $d\le3$ use the frozen
substitute. Otherwise the induced-path order in the
complementary poset gives
$s<p_j<t$ for $2\le j\le d-2$, by
Lemma~\ref{ori:generator}. These middle vertices survive
both purchases. At $s$ use the best surviving frozen
two-step path ending as far to the right as possible.
Its end $e$ is at least as far as $p_2$. If $u$ precedes
$p_2$ and $e$ follows it, $p_2$ sees $u$ or $e$ by the
order property. If $u$ follows $p_2$, missing $p_2$
would give $s<p_2<u$, contradicting the edge $su$.
Equality of positions needs no edge. The reverse
argument at $t$ finishes the common path. Shortening
the walk only removes vertices. The two anchors and
two positions at each extreme of the path account for
all six possible exceptions. The remaining middle sites
are strictly between the anchors in the poset.
\end{proof}

\subsection{Links whose ends can be bought}\label{ck:links}
In a long negative view the boundary groups are the
individual public vertices, the singletons in $Z$,
the groups outside the region from Section~\ref{ck:packing}
and the group $B$. Use the singleton convention for a
small region. For a fixed purchase a group consists of
its surviving members. For each two distinct groups
consider either a direct edge or a connection whose
nonempty interior lies in $W$. Freeze representatives
of the endpoint pairs of direct edges. For the other
connections we give a procedure that specifies the set
$A$ for Lemma~\ref{ck:band}. Take its union over all
owners of this region at the current root.

An endpoint can be fixed to a particular member, in
which case it is tested only if that member survives.
Initially fix singleton groups. At either end the
contacts are positions of $W$ adjacent to the fixed
member or to some surviving member of the specified
group. Compute a minimum cut for paths in $W$ between
these contacts, allowing a one-vertex path. On a side
that is not fixed, include the group members themselves
as deletable vertices with their whole neighborhood in
$W$. They may be used only to enter on the first side
or to leave on the last. This is an ordinary directed
vertex cut, using disjoint endpoints, unit capacities
and arcs in both directions inside $W$.

If the minimum is greater than $f$, a path exists even
after both masks and the closed private neighborhood
of any one vertex of private degree less than $2k$
are avoided, provided the fixed ends themselves are
available. Otherwise freeze one minimum cut. Write
$Q$ for its members in $W$ and $E$ for its endpoint
members. For each $z\in E$ recurse with
its side fixed to $z$, retaining any earlier fixed end.
An already fixed end has no deletable endpoint vertex,
so the number of unfixed sides drops. There are at most
$1+f+f^2$ calls per group pair. In the parent call omit
$E$ from its own lists of possible endpoint members. For every $q\in Q$ and
each of the two groups prepare the nearest surviving
contact on either side of $q$ in $\pi$, including
equality. Rank by proximity and freeze representatives.
The support of a contact $w$ is $\{w\}$ for a fixed
endpoint and $\{w,z\}$ for a possible endpoint $z$.
Include $Q$ and the retained contact positions in $A$.
All fixed endpoint names are frozen.

To see the guarantee, start with a connection in the
new survivor. If it uses a cut endpoint, follow the
test fixing that endpoint. Otherwise in a test with
a small cut it uses some surviving $q\in Q$. In its
$W$ component the two contact positions can be replaced
by the nearest surviving ones on their respective
sides of $q$, by the interval property. Their endpoint
witnesses survive both purchases. By Lemma~\ref{ck:band}
the two new contact positions can be joined on common
vertices. For a test with large minimum cut use the
avoidance guarantee. Thus every step of this kind has
a common realization, possibly at different members of
the same groups. Within $B$ use the root to join such
members. Within another nonsingleton boundary group
use a common sample neighbor. In particular every new
torso fill can be lifted on common vertices.
\subsection{A vertex missing the whole cycle}\label{ck:top}

We still have to deal with an isolated top. If its component
in the new sparse graph contains a common survivor, that
vertex misses the entire rim component in both graphs on
the common vertices. In particular it misses all the common
paths just obtained. Suppose instead that the entire component
is restored, so all its vertices lie in $X\setminus Y$.
Choose $v$ in it. It is private because public
statuses are frozen. Any private neighbor outside that component was bought
by $Y$. Thus
\[
              N_J[v]\cap F\subseteq X\cup Y,\qquad
              \deg_{J[F]}(v)<2k .
\]

We describe the extra statuses to freeze before applying
Lemma~\ref{ck:band}. The following elementary test will
be useful. Use columns indexed by a polynomial set $U$
of frozen names. For each possible row vertex $z$ use
the bits
\[
                  b_u(z)=[u\in N_J[z]],\qquad u\in U.
\]
Include as features all monomials of degree at most a
fixed constant $c$, including $1$. Apply
Lemma~\ref{filt:copies}(1) over $\mathbb Q$ for $2k+1$
rounds and freeze the selected vertices. This freezes at most
\[
                  (2k+1)\sum_{j=0}^c\binom{|U|}j
\]
sites, using squarefree monomials since the inputs are bits.
The restored vertex $v$ was omitted, so its feature row is
spanned by rows of common survivors, taking $D=X\cup Y$. Consequently a polynomial of degree at most
$c$ that is nonzero on $v$ is nonzero on some common
survivor among these rows.

The columns are the public names and the frozen names
used to certify the connections in this view, before
the bases or further statuses are added. We will exhibit
a subset $H$ of these columns with $N_J[v]\cap H$
empty. It will contain the public cycle. On common
surviving rows $z$ the integer
$q(z)=|N_J[z]\cap H|$ will be bounded by $c$.
On the feature coordinates use the polynomial
\[
    P_H(z)=\prod_{j=1}^c\bigl(1-q(z)/j\bigr),\qquad
    q(z)=\sum_{u\in H} b_u(z).
\]
We have $P_H(v)=1$. On a common survivor $P_H$ is nonzero
only when $q(z)=0$. Thus some frozen common survivor
misses $H$, although $H$ was unspecified at the time
of choosing the bases. The
remaining paths will be chosen to miss it too.
In either kind of view any private row surviving $Y$
sees at most two public cycle vertices since its
component has a clique of public neighbors in the torso.
It can meet the private vertices used for at most
one fill, since different fills use distinct private
components in the new graph.

\paragraph{Short negative views.}
Use the test on all private rows of degree below $2k$.
For a fill start with a shortest path in the new survivor
with private interior. Split it at $R_i$ as in
Section~\ref{ck:packing} and use frozen substitutes for
the segments. Put all the vertices so used into $H$.
There may be many segments, but each has length at most
$3a$. If a surviving private row meets two substituted
segments at private positions, the original starting
points of these segments are at distance at most
$6a+2$ along the original shortest path. Indeed the
two new segments and the row give a walk of that length
with private interior between the starting points.
Thus at most $6a+3$ segments of that fill contribute,
and $c=2+(6a+3)(3a+1)$ suffices. This supplies a common
vertex missing all the substituted paths.

\paragraph{Long negative views.}
The restored $v$ cannot be in a frozen singleton, in
$B$ with its surviving root, or in a group with many
sample neighbors. Thus it lies in $W$ in the open
interval between two consecutive original positions
of $A$, allowing the two sentinels. Apply the row
test for low private degree separately in each such
interval and for each possible local root. Use $c=40$.

For each fill form a graph on the two public endpoints
and the nonempty private boundary groups. Join groups
when there is a direct edge or a connection with
nonempty interior in $W$ under $Y$. Choose a shortest
group path for the fill. For each step use the
construction of Section~\ref{ck:links} and put in
$H$ the following names, omitting repetitions.
\begin{itemize}
\item For a direct edge put in its two frozen endpoints.
For a connection using a small cut put in the endpoint
witnesses and the at most six frozen positions of
Lemma~\ref{ck:band}. For one using a large cut put in
only its fixed endpoints.
\item Include any singleton endpoint of the step and
the root if the step uses $B$.
\end{itemize}
There are at most twelve names per step. All the names
used in $H$ survive both purchases and belong to the
new rim component. In particular $v$ misses them.
The two contact anchors of a small-cut connection
cannot bracket $v$ in $\pi$. They are in the same
surviving $W$ component, distinct from that of $v$.
Consequently every row in the chosen open interval
lies outside their bracket.

For a common surviving row $z$ let $K_z$ be its new
$W$ component. The groups touched by $K_z$ form a
clique in the group graph. Meeting a named position
in $W$ of a step implies that $K_z$ touches both
endpoint groups of that step. Meeting a named member
of a boundary group implies that $K_z$ touches that
group. A shortest group path contains at most two
members of this clique and these are consecutive.
Thus contacts with private names are confined to at
most three steps of one fill. Together with the two
public contacts this gives
\[
                    q(z)\le 2+3\cdot12=38\le c.
\]

Take the common row missing $H$ given by the polynomial
test. In a small-cut connection this row also misses
the unnamed middle by transitivity in the complementary
poset. Indeed for the earlier contact $s$ and a middle
vertex $y$ we have $z<s<y$ when $z$ lies to the left,
and the reverse argument applies at the other end.
Coincident contacts require no middle. For a large-cut
connection and each sample connector avoid $X\cup Y$
and the closed private neighborhood of $z$.
The number of forbidden vertices is at most
$|X|+|Y|+1+\deg_{J[F]}(z)\le4k<f$. Any fixed ends and the root already
miss $z$. This finishes the construction of common
lifts with a common top.

Shorten each lift on its common vertices. The induced
public cycle and the different private components of
its fills now give an induced cycle of length at least
six with an isolated top in the old sparse view. This
contradicts Lemma~\ref{ori:long}. The argument allows
arbitrary changes outside the negative regions provided
that the budget and the specified statuses are respected.
The only purchases made inside each region, beyond
fixed statuses, are those of Lemma~\ref{ck:band}.
Further frozen names do not enter $A$, the endpoint
lists or the row columns.
\section{Which directions must agree?}\label{ck:signs}

For a long positive view it suffices to rule out the odd
expansion of the public cycle. We will only orient the
private graph \emph{two public neighborhoods at a time}.
This avoids having to preserve a single linear extension
or a single modular tree under all purchases.

A bounded test below asks that every set in a specified
family of bounded-size supports be hit. We freeze
representatives by Lemma~\ref{ck:first}, including
for each possible local choice specifying a family.
This ensures that the truth of the test is unchanged.
All such choices have polynomially many possibilities
for each test. A sign, a vertex of $P$, a triple defining
a view and a source orientation chosen from a fixed
polynomial list are examples. We do not enumerate all
orientations of the public graph.

\subsection{The signs at public vertices}\label{ck:rows}
Consider a retained public vertex $x$. Its row is its
neighborhood in $F$. A row with no old survivor is
kept empty by a bounded test. For a nonempty surviving
row we may set aside $x$ under the following certificate.
\begin{enumerate}
\item Two adjacent surviving private neighbors of $x$
together contain or see every surviving private neighbor
of $x$.
\item Each surviving public neighbor of $x$ has a
surviving private neighbor in common with $x$.
\end{enumerate}
Writing $R_x$ for the surviving private neighbors of
$x$, the two conditions ask for $a,b\in R_x$ with
\[
     ab\in E(J),\qquad R_x\subseteq N_J[a]\cup N_J[b],
     \qquad R_x\cap R_y\ne\emptyset
                \quad(y\in N_J(x)\cap(P\setminus X)).
\]
Here $J$ is the view and the same test is later read with
$Y$ in place of $X$. These conditions make $x$ simplicial
in the surviving torso. Indeed all its neighbors there touch one private
component. Such a vertex cannot be on the public cycle.

To see when the certificate is available, take a fixed
transitive orientation of the raw private graph of
this view, which is comparable whenever its defining
triple can survive. If the surviving row is disconnected
in the complement, its co-components are completely
joined and totally ordered in that orientation.
The first and last survivors in a fixed linear
extension are in different co-components and serve
as the two neighbors. Freeze the first and last $k+1$
members of the original row, or all of them if fewer.
For each candidate pair use the bounded test requiring
purchase of every undominated row member. For each
public pair freeze up to $k+1$ common neighbors, taking
all if fewer. Hence every certificate used for $X$
remains valid for $Y$.

Each remaining nonempty row has one direction at $x$
in the old survivor. If the row is co-connected,
nonedges force all its spokes to have the same direction.
Otherwise we use the certificate whenever possible.
If its second condition fails, take a surviving public
neighbor $y$ of $x$ with no surviving common private
neighbor. The edge $xy$ makes a wedge with every
surviving spoke at $x$. This argument also forces
uniformity in every orientation on a restriction
containing the row, $x$ and the helper $y$ when
needed.

Keep the old orientation on the public vertices
not set aside, as well as these spoke signs.
All triples with two such public vertices and one
private vertex can be checked by bounded tests.
For each possible choice of the public edge direction
or nonedge and the two signs, require purchase of
each private vertex giving a forbidden triple. For
a row with all spokes directed away from $x$, the
set of neighbors in the private graph must be an
upset. With the opposite sign it must be a downset.
In symbols, if $s_x$ is the desired sign at $x$,
each surviving private edge $uv$ with $u\in R_x$,
$v\notin R_x$ requires
\[
       v\to u\quad(s_x=0),\qquad
       u\to v\quad(s_x=1).
\]
These are exactly the constraints from triples with one
public vertex and two private ones.

\begin{lemma}[Two rows at a time]\label{ck:tworows}
Suppose the prescribed signs can be realized by a
transitive orientation of the surviving private graph
for every one or two rows used in a positive view. Together
with the preceding tests this excludes an induced public
cycle of length at least four with an odd induced expansion
in that view.
\end{lemma}
\begin{proof}
No vertex set aside is on the cycle. At a real edge
use its public direction. At a fill take an induced
path with private interior. Orient its first and last
edge by the prescribed signs and the interior by a
witness for those two rows. Every internal turn is a
wedge with consistent directions. For a single interior
vertex this uses the test with two public vertices.
At a public turn the two edges agree at their center
by the common spoke sign or by a triple with at least
two public vertices. Thus the entire expansion alternates,
contradicting oddness. In fact each real edge or
fill $P_{xy}$ has
$|E(P_{xy})|\bmod2=s_x^*\oplus s_y^*$, where $s_x^*$
is the common sign at the turn of the cycle at $x$.
Every sign cancels in the sum. Different fills need no
common orientation on their interiors.
\end{proof}

\subsection{Reference orientations for pairs}\label{ck:pair}
A source for one or two rows is a transitive orientation
of the raw private graph, with a choice of upset or
downset for each row. We require these choices to hold
after the purchases. This is a bounded test on the
endpoints of each wrongly directed crossing edge.
Given a pair with source signs $s_i^{ij},s_j^{ij}$ and
required signs $s_i,s_j$, define the conflict bit
\begin{equation}\label{ck:conflict}
          c_{ij}=(s_i\oplus s_i^{ij})\oplus(s_j\oplus s_j^{ij}).
\end{equation}
The signs are in conflict if $c_{ij}=1$. On any surviving connected component the pair
can be realized if and only if it is not in conflict
or at least one row is constant there. Indeed a common
reversal of the component suffices in these cases.
In the remaining case Lemma~\ref{ori:universal} forces
the same reversal for both cuts.

Here is how to obtain the sources, including the case
of several positive views giving the same private
graph $H$. Within a view take its defining anchors,
the one or two row vertices and their helpers, if
used. A feasible choice passes the raw test with these
vertices by Section~\ref{ck:extend}. For each such
choice passing the test, take one orientation from
Lemma~\ref{ori:anchor}. On restriction to the old
survivor its spokes are uniform by the preceding
argument. One of the two choices of sign per row
therefore passes the bounded tests. These choices
can differ between the sources.

\paragraph{Connected private survivor.}
If $H-X$ is connected, handle each view separately.
For a conflicting pair at least one row must be
constant throughout $H-X$. Freeze representatives
requiring deletion of the whole appropriate side
of the row. There are four possible sides for the
pair. Such a pair remains feasible even if the new
purchases disconnect the graph. No further constraints
are needed in this case.

\paragraph{Disconnected private survivor.}
If $H-X$ is disconnected we can treat the rows of
all the active views of $H$ together. When $H$ is
co-connected take $U=F$. Otherwise all survivors
lie in one raw co-component $U$, since two occupied
co-components would connect everything. There is
at most one choice with $|F-U|\le k$ since $|F|>2k$.
If it exists, freeze the whole offshoot $F-U$ and
in this case keep it bought. The graph on $U$ is
co-connected, as is the surviving graph on $U$
before the exchange.

Normalize \emph{one} old orientation at the triples
of all active views by Lemma~\ref{ori:anchor}.
It preserves the same circulations. Where two
normalized graphs agree, the two skew tables differ
by a vertex potential, constant along nonedges.
They therefore agree on the co-connected survivor.
For a source on $U$ for rows from different views,
combine the two triples, row vertices and possible
helpers into a single raw extension. This needs at
most ten original public vertices. Normalize one
orientation in the two views. The same potential
argument now applies on the raw $U$, giving a common
source. On the old survivor the row signs in this
source are again uniform. Only polynomially many
choices have been used. The conflict test consequently
applies to the union of the rows, and it suffices
to realize its conclusions for each pair.

\subsection{One bit per private component}\label{ck:phase}
We reduce the disconnected case to equality of a
bit on the surviving edges of $H$, with requests
for a given bit when a specified edge survives.
We give details since directly comparing the two
desired signs in different source orientations
would be invalid.

Use the strong modular tree of $H[U]$. For a connected
nontrivial node $M$ let $B_M$ be its external neighborhood
in $U$. Only nodes with $|B_M|\le k$ are needed.
There are at most $k+1$ such connected nodes along a
branch. Each descent from a connected node to a proper
child adds a vertex of a neighboring child to the
external neighborhood, and all previous external
neighbors remain. For each pair of rows list the
eligible connected nodes on which both raw rows vary.
The inclusion-minimal ones are disjoint. If there
are more than $k$, a conflict for this pair is
impossible in a feasible choice, since one varying
connected node would be untouched. Otherwise keep
all the listed nodes. There are at most $k(k+1)$
of them by the branch bound. Take the union over
the pairs, and freeze every $B_M$ so obtained.

A connected component with at least two survivors
has a least raw node $M$ containing it. This node
is connected, the component spans children of $M$
and $B_M$ was bought. If two conflicting rows vary
on the component, this node is on their list.
At a series node with exterior bought and at least
two surviving children, all survivors in the node
form one component. For each conflicting pair
enforce constancy of one row there, by the four
possible bounded tests as before. Whether at least
two children survive can be preserved with bounded
data. Freeze $M$ if $|M|\le2k$. Otherwise at most
one child can contain all but at most $k$ sites.
Freeze its exterior in $M$ if it exists. If there
is no such child, at least two children survive.

\paragraph{Prime nodes.}
At a listed prime node $M$ with exterior bought fix a
reference orientation $O_M$ and one edge $e_M$ crossing its
children. Write $O_i,s_i^i$ for the singleton source and its
sign, and let $\rho_e$ be the reversal bit between two
orientations on $e$. Define
\[
          \delta_i(M)=(s_i\oplus s_i^i)
                        \oplus\rho_{e_M}(O_i,O_M).
\]
The reference edge is the same for every row. It is an edge
of the raw graph, so the definition is available even if
this edge does not survive.

For every edge between children split by row
$i$, require its two ends to have bit $\delta_i(M)$
if both survive. In any surviving component spanning
children a nonconstant row splits such an edge.
Indeed, if it varies inside a child, a neighbor in
another occupied child sees both kinds of vertex.
If constant on children use connectivity. All
raw edges between the children of a prime node
reverse together in any two source orientations.
Let $O_{ij}$ be the pair source. On a surviving split
crossing edge for $i$, the two source directions differ by
$s_i^i\oplus s_i^{ij}$. Since this is also their relative
reversal on $e_M$, substitution gives
\[
      \delta_i(M)=(s_i\oplus s_i^{ij})
                          \oplus\rho_{e_M}(O_{ij},O_M).
\]
The analogous equality for $j$ has the same last term.
Thus $\delta_i(M)\oplus\delta_j(M)=c_{ij}$ whenever both
rows vary in this surviving component.

A live request at a node with exterior bought belongs
to a component whose least raw node is that very
node. Thus different levels never require unrelated
bits of the same component. On the old solution
all live requests agree there. Conversely, a
conflicting pair varying on a new component would
be caught at its least node by the series test or
by opposite bit requests. This proves the reduction.
It is harmless to impose equality on all surviving
edges of $H$, since the offshoot is bought in this
case. In the connected case and for an inactive
view class we can give the entire graph one dummy
bit. We have obtained one bit graph for each distinct
long positive private graph, independent of the
eventual choices.
\section{At most two choices at a private vertex}\label{ck:colors}

Write one coordinate for each distinct long positive
private graph. In coordinate $i$ equality is required
on every surviving edge of $J_i[F]$. A family of
specified edges may further request one bit whenever
both ends survive. By Section~\ref{ck:phase} the
number of families is polynomial, even when each
possible node and row is counted separately. We now
combine these equalities and requests. The whole
vector of a site may have many coordinates, but
the argument below leaves at most one of them
undetermined.

Let $I$ be the set of coordinates and write
$c(v)=(c_i(v))_{i\in I}$ for the vector prescribed at a
surviving vertex. The constraints are
\[
  \begin{aligned}
    c_i(u)&=c_i(v) &&(uv\in E(J_i[F])),\\
    c_i(u)&=c_i(v)=b &&(uv\text{ in a family requesting }b\text{ in }i),
  \end{aligned}
\]
whenever $u,v$ both survive. We say a coordinate is
\emph{fixed} at $v$ if its bit, conditional on survival,
is given by a named value chosen in the old solution. The number of possible names in
each coordinate will be polynomial. Different
coordinates can use different names at the same
site. All sets attached to names are defined on the
raw graph before the values are chosen. Give the
singletons of $Z$ their individual bits. Outside the
region of $i$ use one bit per group in that view.
All surviving members really have this bit by the
sample connections of Section~\ref{ck:packing}.

\paragraph{Two positive owners of a single region.}
Let $i,j$ be distinct positive coordinates owning
the same region $C$. Their relative switch is
constant on $C$. On its other shore take $2k+1$
vertices outside $E_i\cup E_j$ and freeze them.
There are enough by the preliminary promotions.
Both relative shores have size greater than $2k+42f+2$ and
$|E_i\cup E_j|\le42f$.
In each view their survivors have a common bit,
denoted $\beta_{ij}$ in $i$ and $\beta_{ji}$ in $j$.
Indeed on the other shore each sees almost all of
the opposite majority sample, exactly as in
Section~\ref{ck:packing}. That estimate still holds
for a vertex in a sample, discounting itself.

For every $v\in C$ and each nominee the two views
give complementary adjacency. At least $k+1$ of
the nominees see $v$ in one of the two views.
Writing $A$ for the nominees, either
$|N_i(v)\cap A|\ge k+1$ or $|N_j(v)\cap A|\ge k+1$.
In that coordinate at least one adjacent nominee survives.
Fix that coordinate at $v$ to the corresponding
$\beta$. This choice of coordinate depends on the
input alone. After doing this for every pair, at
most one owner coordinate at $v$ remains free.
If it is $i$, each other owner $j$ was fixed by
its comparison with $i$ and can use the same
$\beta_{ji}$ throughout this type $(C,i)$. Every
nonowner puts the whole region in one group. Thus
there are polynomially many types for sites with
a free coordinate. At a site with none, use the
first applicable expression in each coordinate.

\paragraph{Two different positive regions.}
For each pair of such regions take a maximal
matching of the missing pairs in their common
cross graph. If its size is at most $k$, freeze
the endpoints as individual fixed sites. The
remaining two parts are completely joined. If
either part has at most $k$ members, freeze all
its members as individual fixed sites. Otherwise
all owner coordinates on either part are fixed
by the group of the opposite region, which has
a survivor in that part. Reclassify those sites
as fixed. These witnesses use the parts at the
time of this pairwise test. Later fixing a vertex
does not remove it from the physical graph.
The tests can use the original pair of regions
each time, retaining the first valid fixing.

Call the sites with a remaining free coordinate
$U^+$. They lie only in positive regions. All
other private sites are called exterior sites.
On $U^+$ form a graph $N$. Inside a region use
its owner's edges. Between different regions
use the agreed cross edges, which can now arise
only for a pair with more than $k$ disjoint
missing pairs. We claim that on $U^+$ the old assignment satisfies
\begin{equation}\label{ck:equal}
         uv\in E(N-X)\quad\Longrightarrow\quad c(u)=c(v).
\end{equation} Within a region this follows from the
common graph and the nonowner groups. Between
regions both owners see the edge. Any third
coordinate either sees the same edge or has
the complementary cross graph throughout the
pair of regions. Indeed relative switch bits
are constant on each region, so the change of adjacency
is constant across the pair of regions. In the complementary
case all matched missing pairs become edges. Since there
are more than $k$ disjoint pairs, one survives and connects
the two groups in that coordinate. This argument still uses
matched pairs whose sites were later fixed.

\paragraph{All remaining requirements.}
For each coordinate, handle edges with both
coordinate values fixed by a bounded test on
the endpoints whenever the two expressions
differ. For an edge requesting a bit with even
one fixed endpoint, do the same if the expression
disagrees with the request. The tests can be
grouped by coordinate, family and expression
names. If the free coordinate of $v$ is $i$,
every $J_i$ edge to another site of $U^+$ is an
edge of $N$. A $J_i$ edge to an exterior site
$z$ imposes its fixed value at $v$ provided $z$
survives. Group these requests by coordinate
and expression name, retaining the identity
of the physical guard $z$ within each group.
Requests with both coordinates free at their
ends are now requests on edges of $N$.

Equivalently, at a free site $v$ of type $(C,i)$ use the list
\[
      \mathcal L_{C,i}
        =\{c\in\{0,1\}^I:c_j=\beta_j(C,i)\text{ for }j\ne i\},
\]
where $\beta_j(C,i)$ denotes the applicable fixed bit in
coordinate $j$. Only the type and the names of its fixed
bits need to be known when constructing the candidate set.

These tests suffice. Equality on $N$ handles
the full vectors and the edge requests there
handle both free ends. The other tests handle
every remaining coordinate on every original
edge. Conversely the old assignment satisfies
all of them. A free site on which a status was
frozen at any earlier step can now be removed
from $N$ with its old status and, if retained,
its old vector. Transmit that vector to each
remaining neighbor by an ordinary unary
requirement. A requested edge to a retained
fixed site with an incompatible bit requires
purchase of its other endpoint. A conditional
request at a retained fixed site is a bounded
test on the guard. In forming these last
representatives we need freeze only guards,
which are already exterior. Requirements
between removed sites are read directly.
We continue to use $N$ for the graph left
after this operation. Its vertices have
polynomially many types, each allowing two
possible vectors after the fixed expressions
have been evaluated.
\section{One purchase per vertex}\label{ck:pool}

We give the remaining reduction in detail. The interaction
with an exterior vertex is one-way. Its survival can
activate several requests in the interior, and its
purchase outside the interior cancels all of them at once.

\closingpiece{164pt}
\begin{lemma}[Two possible colors per type]\label{ck:palette}
Suppose a graph $N$ is partitioned into types. A choice
of data gives each type a list of at most two colors.
Each surviving component must receive one common color
allowed by every member. There are groups of unary
requirements forbidding specified colors. A group may
be given as sets $P_{g,z}$, acting on $P_{g,z}$ only
if the exterior name $z$ survives. At most $k$ exterior
names can be absent. Further groups of edges can forbid
specified colors whenever both ends survive. All groups
and types are fixed before their lists and forbidden
colors are specified. In detail, write $L_{\tau(v)}$ for
the list at type $\tau(v)$ and $B_g$ for the colors banned
by group $g$. Besides equality on edges, impose for a
surviving vertex $v$
\[
     c(v)\in L_{\tau(v)},\qquad
     c(v)\notin B_g\quad
     \text{if }v\in P_{g,z}\text{ and }z\text{ survives}.
\]
Unconditional groups need no $z$. For an edge group the
ban applies to the common color of its two surviving ends.

In deterministic polynomial time one can find a set
of vertices of size polynomial in $k+1$ and the number
of groups and types containing a minimum purchase for
every affordable choice of the data and exterior mask.
\end{lemma}

\begin{proof}
We make vertices permanently unbuyable one by one.
Fix a stage with $s$ still buyable vertices. A vertex
is essential for a choice if every minimum through $k$
buys it. We exhibit a common set of size polynomial
in the stated parameters and $\log(s+2)$ containing
every such vertex. It is enough to protect any
remaining vertex until none is left outside the
current set.

\paragraph{Reducing edge requests to unary requests.}
For each edge group, an edge with a protected end
can be assigned to its other end, choosing arbitrarily
if both are protected. Among the remaining edges,
assign a unary request to each vertex of degree
greater than $k$ in this group and remove its incident
edges from consideration. If this vertex survives,
one such neighbor must survive. The remaining graph
of that group has maximum degree $k$.
We wish to select one endpoint of each remaining
edge for a unary request. Any selection suffices
for soundness, by equality when both ends survive.
For coverage we need a selection sending every hit
edge to a bought endpoint.

Let $b$ count the edge groups. For a given optimum
$S$ with $|S|\le k$, the union of the remaining
graphs has at most $bk^2$ unbought neighbors of $S$.
Let $T$ be this set of unbought neighbors.
It suffices to find a family of maps on the $s$ buyable
vertices containing one with
\[
                  h(S)\cap h(T)=\emptyset .
\] For example, interpret the distinct binary
identifiers, least significant bit first, as coefficients
of polynomials
of degree below $\lceil\log_2(s+2)\rceil$. Evaluate
at all points of a prime field of order greater than
$(bk^3+1)\lceil\log_2(s+2)\rceil$ and at most twice
that bound plus two. The root bound and a union
bound prove separation. Indeed there are at most
$bk^3$ pairs in $S\times T$, and each nonzero difference
polynomial has fewer than $\lceil\log_2(s+2)\rceil$ roots. Such a prime can be found
by trial division by Bertrand's postulate.
For the separating map flag the images of the
bought vertices. Select a flagged end when available,
breaking ties consistently. On a hit edge any
flagged end is bought. For an unhit edge either
choice works.

All possible unary groups are indexed by the edge
group, the map, the two ordered images and the
selected end. There is no enumeration of flag sets.
For each optimum some strengthening to unary groups
has that same optimum. Here a group of unary requests inherits the edge ban
when its specified end is chosen and has an empty ban
otherwise. These are choices of the data, so the algorithm
only constructs the index sets. Every solution to the
strengthened requirements is a solution to the original
requirements. Hence a vertex essential
originally is essential for one of the strengthened
choices. This is why we may repeat the construction
with identifiers of the \emph{current} candidates.
No logarithm of the original graph order will remain.

\paragraph{A linkage test.}
Include the type lists as unary groups banning all
colors outside the respective lists. Give a protected
vertex $k+1$ independent copies with the same
memberships, joining adjacent classes completely.
An affordable purchase cannot remove all these
copies, and a partial removal can always be undone
by copying the color of a survivor. This implements
protection. In the network below use both directions
of every graph edge. Give each unary group
$k(k+1)+k+2$ interchangeable sources of indegree
zero. For an unconditional group they point directly
to its members. For a conditional group $g$ give
each pair $(g,z)$ a set of $k+1$ entry vertices.
Only the sources of $g$ point to these entries,
and they point to all of $P_{g,z}$. Finally add
a sink copy $v'$ of each buyable vertex $v$, with
the same incoming arcs and no outgoing arcs.

For a given color $h$ activate the groups banning
$h$, omitting entries of absent exterior names.
Let $T_g$ denote the sources of $g$ and $E_{g,z}$ its
entries for guard $z$, with $E_{g,z}=\emptyset$ for an
unconditional group. In the linkage matroid, or gammoid,
a set is independent if vertex-disjoint paths from distinct
sources can terminate at its elements. Paths may be trivial.
In the fixed matroid with \emph{all} sources, for the given
color $h$ occupy
\[
        D_h=\bigcup_{g:\,h\notin B_g} T_g
              \ \cup\!
           \bigcup_{\substack{g:\,h\in B_g\\ z\text{ absent}}} E_{g,z}.
\]
The inactive sources require trivial paths. Each omitted
entry of an active group can use a fresh source of that group. At most $k(k+1)$ sources of each active
group are used this way. Any remaining linkage
of at most $k+1$ paths from active groups can
use distinct remaining sources. Conversely, paths
to the occupied entries have to come directly
from the prescribed sources. The remaining paths therefore avoid precisely
the disabled entries. Writing $\mathcal M$ for the fixed gammoid, for a
set $A$ of at most $k+1$ ordinary or sink-copy targets we have
\begin{equation}\label{ck:occupied}
   D_h\cup A\text{ independent in }\mathcal M
      \ \Longleftrightarrow\
      A\text{ linkable in the restricted network for }h .
\end{equation}
The number of exterior names affects the network order but
does not affect the source count.

Fix a minimum interior purchase $S$ of size $K\le k$.
Any cut of size at most $K$ separating the active
sources from $S$ in the restricted network is
a feasible replacement, after ignoring redundant
copies and nonvertex targets. Indeed it cannot eliminate a whole active
source group or a whole set of present entries.
A component meeting a restored member of $S$
therefore avoids all bans on $h$ and can be given
$h$. Other components keep their old colors.
A surviving graph vertex with an active ban
on $h$ has a surviving source and, when required, an intact
entry leading to it. No such vertex can be connected to
a restored member of $S$. One may restore partially bought
protected classes by duplicating a surviving copy. It follows
that a cut smaller than $K$ would contradict optimality.
Deleting $S$ itself is a cut, so the minimum is $K$.

If $v\in S$ is essential, there are $K+1$ disjoint
paths to $S\cup\{v'\}$. Otherwise a cut of size
$K$ suffices by vertex Menger. It cannot use $v'$,
since removing $v'$ from the cut would give a
cheaper cut to $S$. Nor can it use $v$. Restoring
$v$ could not give a first path to $v$, since
its predecessor would have the free arc to $v'$.
This would again give a cheaper cut. We would have
a feasible replacement of size $K$ avoiding $v$,
contrary to essentiality.

\paragraph{Representatives.}
For each type and each possible list size $a=1,2$
use tuples with one coordinate in the uniform
matroid of rank $k+1$ and $a$ coordinates in the
fixed gammoid. The tuple of $v$ consists of $v$
and $a$ copies of $v'$, one per layer. Keep a
representative family, so whenever some tuple
extends specified independent sets in all layers
one of the retained tuples does so. The deterministic
construction of Koana and Kumabe~\cite[Corollary~1.4
and Theorem~1.5]{cover} applies with at most three
layers. To use a common field and scale, take the
gammoid of the disjoint union of the networks,
including a complete source-to-element network
for the uniform layer. Use its restrictions in
the respective layers.
For the common ground pad the restrictions by
zero blocks for loops. Use a positive rank bound $\rho$
given by the source count, adding dummy loops if the ground
is smaller. With $d=1+a\le3$ layers take
\[
           \delta=\frac{1}{12(\rho^2+1)}
                 \le\frac1{4d(\rho^{d-1}+1)} .
\]
Thus the stated accuracy condition holds and $1/\delta$
is polynomial. The number retained
per type and choice of $a$ is at most $2\rho^3$,
and $\rho$ is bounded by the number of sources.
For the possibility that a type receives an empty list
keep up to $k+1$ buyable members of that type. Every member
must then be bought, so an affordable setting has at most
$k$ of them. All these operations use the types and group
memberships alone. In particular the full space of bit
vectors in~\eqref{ck:equal} is never enumerated.

To verify the use of representatives for an
essential $v$ of type with colors $h_1,\ldots,h_a$,
use the following independent sets and tuple.
\[
       Y_0=S\setminus\{v\},\qquad Y_j=S\cup D_{h_j}
       \quad(1\le j\le a),\qquad
       F_v=(v,\underbrace{v',\ldots,v'}_{a}).
\] By~\eqref{ck:occupied} and the $K+1$ paths to $S\cup\{v'\}$,
each $Y_j$ is independent and $F_v$ extends them all. No other member of $S$
can extend the uniform layer. For a candidate
$u$ of the same type outside $S$, use its actual
color in the optimum. No active source in that
layer reaches $u'$ while avoiding $S$, since
its last step would come from an active request
at $u$ or from its surviving component. Thus only
$v$ extends all the layers and it is retained.

At each iteration the unretained candidate is inessential
for every affordable choice of the data. Protecting it
preserves the minimum \emph{value} for each choice, because
some optimum avoids that candidate.
There are at most $|V(N)|$ iterations. At termination
$s\le p(k+b'+1,\log(s+2))$ for a fixed polynomial
$p$, where $b'$ counts the original types and
groups. This implies $s\le(k+b'+2)^{O(1)}$, since
every fixed power of $\log(s+2)$ is $O(\sqrt{s+1})$.
The proof also covers $s=0$.
\end{proof}

\subsection{Allowing exterior purchases to change}\label{ck:exterior}
Apply Lemma~\ref{ck:palette} to $N$, taking colors
to be the full bit vectors and taking its returned
domain to be $R$. Fix for now any purchases inside
$R$. Each component $K$ of $N-R$ is wholly retained.
A surviving $u\in R$ must obey all demands entering
$u$ or any such component touching $u$. For each
$u$ and conditional group $g$ freeze up to $k+1$
distinct guards with an entry there, taking all if
fewer. Thus the presence of each such demand is
unchanged under an exterior change respecting the
frozen statuses.

It remains to treat protected components without
a surviving neighbor in $R$. In our application
all requirements are individual coordinate values.
This includes the fixed coordinates of a type,
a transmitted vector, and the bit of an active
edge internal to a protected component. The
auxiliary endpoint selections in the proof of
Lemma~\ref{ck:palette} need no longer be used.
A protected component cannot meet its demands
exactly when two specified bits disagree in a
coordinate. For each pair of possible demand groups
on that coordinate list the supports witnessing both
in the same protected component. Each support uses
at most two exterior guards, and unconditional
occurrences use none. Internal edge occurrences
are known before the purchases in $R$. Freeze
bounded representatives of the lists. A conflict
in any such component after an exterior change
would therefore already have occurred in some
protected component before that change, which is
impossible even if the latter had a retained
neighbor. The other components keep their old
vectors at $R$ and extend over their protected
neighbors. This proves that the same interior
purchases work after the exterior change. Only
exterior names have been frozen at this step.

\begin{proof}[Proof of Theorem~\ref{ck:kernel}]
Complete the band constructions for the negative
regions, including every additional frozen status
from the positive tests. Take $L$ to contain all
frozen real names, $R$ and the band domains for
every local root choice. Include $D$. For a fixed
old solution first leave its exterior purchases
untouched. Use the certified signs and values from
the old solution and choose a minimum inside $R$.
In each negative region use its surviving root
and the band exchange for the original solution.
Restore every other nonfrozen exterior purchase.
For the cost calculation write $D^*$ for the frozen
real sites and $W_C$ for the selected band ground in
each distinct negative region $C$. Write $N$ also for
the sites of the positive instance after removing its
frozen vertices. The sets
\[
               D^*,\qquad N,\qquad W_C\setminus D^*
                     \quad(C\text{ a negative region})
\]
are disjoint. Indeed two owners of the same region have
the same polarity by Section~\ref{ck:packing}, and all
its negative owners use the same root and band calculation.
In Lemma~\ref{ck:band} the frozen costs agree, so they may
be subtracted on both sides. Consequently
\[
     |Y|\le |X\cap D^*|+|X\cap N|
                  +\sum_C |X\cap(W_C\setminus D^*)|\le |X|.
\]
Since $D\subseteq D^*$ the designated trace is preserved.

Section~\ref{ck:exterior} preserves the positive
requirements at these purchases. A minimum new
failure would have a public cycle in a retained
view. For a short positive view the common path
argument of Section~\ref{ck:packing} contradicts
the old solution. For a long positive view use
Lemma~\ref{ck:tworows} and the conflict tests of
Section~\ref{ck:phase}. A negative view contradicts
Section~\ref{ck:top}. This proves the domain
assertion. Lemma~\ref{ck:pointwise} supplies the
record on the original graph. In a certified
negative instance one may take $L=D$ and a constant
rejecting record. All unions above use fixed
arity, polynomially many local choices or one
polynomial representative computation. None
enumerates the joint assignments.

For the ordinary kernel the question whether
the record accepts some purchase of size at most
$k$ is in $\mathsf{NP}$. Cap $k$ by $|L|$.
Reduce to \prob{Vertex Cover} by the usual
polynomial reduction. For each edge of the
resulting graph keep the edge and add a length-four
path with the same ends and three fresh internal
vertices. A vertex cover leaves disjoint stars
with subdivided arms and paths, hence a bipartite
and therefore comparable graph. Conversely every
comparability deletion hits each of the induced
five-cycles. Replace a bought internal vertex by
an endpoint of its edge to get a vertex cover of
no larger size. This gives a polynomial-size
instance of the original problem. Complement
the final graph for cocomparability.
\end{proof}
\clearpage
\unit{ordbundle}{One deletion budget for many graphs}
\section{Which repetitions must be paid for?}\label{ori:budget}

We now combine the chordal and orientation algorithms.
Theorem~\ref{g:common} would expose every repeated name.
Here we can assign some occurrences to local tests.
Only the remaining interactions require exposed bits. We first bound how
many such bits are needed. Then we show how to make the
bits available in each algorithm, and how to take the
product of the calculations. We also give a polynomial
kernel application. The latter needs a different way of
deciding which tests to keep.

A \emph{test} consists of a graph on distinct names and
one of the $256$ masks of Section~\ref{chap:dictionary}.
Each test asks for its own order on the remaining graph.
There may be any number of tests. The same name can occur
in many tests, with different adjacencies in each. Each
name is either buyable at unit price or protected. Buying
one name removes it in all tests. The budget is $k$.
For test $i$ let $V_i$ consist of its buyable names.
For a fixed nonnegative integer $a$ define
\begin{equation}\label{ori:excess}
 s_a=\max_{I}\left(\sum_{i\in I}|V_i|
             -\left|\bigcup_{i\in I}V_i\right|-a|I|\right),
\end{equation}
where $I$ ranges over subfamilies of the given tests.
The empty subfamily contributes zero. We can also require
bounded positive hits on the purchases, and impose
arbitrary fixed-arity Boolean constraints on a designated
set $U$ of $u$ buyable names. In the absence of these
last constraints take $U=\varnothing$.

For a subfamily $I$ put $m_v(I)=|\{i\in I:v\in V_i\}|$.
The expression being maximized is
\[
           \sum_{v:m_v(I)>0}(m_v(I)-1)-a|I| .
\]
Thus $a$ allows each test a constant number of unassigned
occurrences. Excess above that allowance is paid by $s_a$.
The example following Corollary~\ref{ori:overlap} illustrates
why it is essential to consider subfamilies.

\begin{theorem}[One budget for an arbitrary family of masks]
\label{ori:batch}
Put $t=k+s_a+u+1$. Deterministic decision,
minimization through $k$ and recovery take
$2^{o(t)}N^{O(1)}$ time. The constants may depend on $a$ and
the fixed arity bounds.
\end{theorem}

\begin{theorem}[Polynomial kernels for shared deletions]\label{ori:batchkernel}
With parameter $t$ there is a deterministic polynomial
kernel for arbitrary mixtures of the $256$ masks.
For the subfamily of $232$ masks consisting of the $223$
direct or finite masks, the eight chordal or forest masks
and the permutation mask, there is also a kernel within
that subfamily with no increase in $k$. Both conclusions
hold also for the variant without extra requirements or
protected sites.
\end{theorem}

The second construction may replace a forest test by a
chordal test. For chordal and permutation tests alone
it retains the target of every test that remains.
The general construction may increase the budget and
change the target. For a single fixed mask we give
the return to the same mask in Theorem~\ref{ori:maskrule}.
Neither theorem needs a bound on cut rank. In
Theorem~\ref{ori:maskfamily} the parameter
can remain $k$ even on families of arbitrarily high
overlap with appropriate rank and path bounds.

\begin{corollary}[Charging each occurrence after the first]
\label{ori:overlap}
For arbitrary comparability, cocomparability and permutation
tests write $\sigma=\sum_v(a_v-1)$, where $a_v$ counts
occurrences of a buyable name present in the tests.
Allow bounded positive hits and arbitrary fixed-arity
constraints on repeated names. Then deterministic
decision and recovery take $2^{o(k+\sigma)}N^{O(1)}$ time,
and there is a deterministic polynomial kernel in $k+\sigma$.
\end{corollary}
\begin{proof}
Take $a=0$. Adding a test cannot decrease the number of
occurrences after the first, so $s_0=\sigma$. There are
at most $\sigma$ repeated names. For the kernel use
the return to a single comparability test in the proof
of Theorem~\ref{ori:batchkernel}.
\end{proof}

For two graphs on exactly the same $n$ buyable names
we have $\sigma=n$. For a graph and its complement
Theorem~\ref{ori:search} avoids this entire surcharge.
For two unrelated graphs the hardness in
Proposition~\ref{ord:arbitrary} concerns $k$ alone.

\paragraph{A cycle of intersections.}
Suppose $m\ge3$ graphs, each with an arbitrarily large
private part, are arranged on a cycle. Neighbors share
one name per edge of the cycle and these are the only
repetitions. A subfamily contributes one repetition per
cycle edge internal to it. Thus $s_0=m$ but $s_1=0$.
Likewise, if arbitrarily many tests all contain the same
$a$ names and are otherwise disjoint, then $s_a=0$.
It is important in~\eqref{ori:excess} to maximize over
subfamilies. Adding disjoint graphs cannot remove the
difficulty caused by two heavily overlapping tests.

\subsection{Assigning names by a matching}\label{ori:matching}

The following argument applies to any requirements
polynomially recognizable on a proposed survivor and
preserved under further deletions. We use the word
\emph{owner} only to record the outcome of a matching.
Buying a name at any occurrence still removes it everywhere.

\begin{lemma}[Assigning occurrences]\label{ori:deficiency}
One can assign a subset $F_i\subseteq V_i$ to each test,
with these sets pairwise disjoint, such that for
$A_i=V_i\setminus F_i$ we have
\[
                     \sum_i (|A_i|-a)_+=s_a .
\]
The minimum left side and an assignment attaining it
are computable in polynomial time.
\end{lemma}
\begin{proof}
On the left of a bipartite graph put $r_i=(|V_i|-a)_+$
copies of test $i$, where $x_+=\max\{x,0\}$. On the right
put one vertex for each buyable name. Every copy of $i$
has neighborhood $V_i$. For a matching let $F_i$ consist of
the names matched to copies of $i$. Then
\[
              r_i-|F_i|=(|V_i\setminus F_i|-a)_+ .
\]
The objective counts unmatched copies. By the
deficiency form of Hall's theorem the number left by
a maximum matching is
\[
           \max_I\left(\sum_{i\in I}r_i-
                             \left|\bigcup_{i\in I}V_i\right|\right).
\]
Indeed from any subset of copies we may include all copies
of its types without increasing its neighborhood. Omitting
a test of size at most $a$ cannot decrease the expression
in~\eqref{ori:excess}. This proves the equality. Conversely,
from any disjoint assignment we can match up to $r_i$
assigned names per test, leaving exactly the indicated
sum of deficits.
\end{proof}

\subsection{Discarding tests}\label{ori:screen}

Use a minimizing assignment from Lemma~\ref{ori:deficiency}.
Keep every test with $|A_i|>a$ for the time being.
There are at most $s_a$ of them. For every other test
introduce a distinct formal token $c_i$. For each
$J\subseteq A_i$ run the recognition algorithm keeping
the protected vertices, all of $F_i$ and just $J$ in
$A_i$. On failure add the positive clause
\begin{equation}\label{ori:token}
                             J\cup\{c_i\}.
\end{equation}
This includes the possibility $J=\varnothing$. Include
the original positive hits too. Call the resulting family
$\mathcal H$. Each member has bounded size. Positive
requirements on protected names are simplified by removing
those names as possible purchases.

For a solution $X$ put
\[
       H_X=X\cup\{c_i:c_i\text{ is defined and }X\cap F_i\ne\varnothing\}.
\]
Disjointness of the $F_i$ gives
\[
           |H_X|\le |X|+\sum_i|X\cap F_i|\le2k .
\]
Moreover $H_X$ hits $\mathcal H$.
Indeed if it missed~\eqref{ori:token}, the failed test would
be an induced restriction of a successful one. Conversely
if all bad $J$ of a test are hit by physical purchases,
the test remains satisfied with every member of $F_i$
restored. To see this, take $J$ to be the set of surviving
members of $A_i$. No extra deletion can hurt.

\begin{lemma}[A linear number of observed occurrences]
\label{ori:active}
At every fixed rate in $t$ one can offer a family of choices
of tests to keep, together with a set of $O(t)$ designated
names and bounded positive clauses on them. The number of
designated occurrences in the kept tests is $O(t)$.
Every buyable name occurring more than once among those
tests is designated. Each choice gives a sufficient
subproblem on the kept tests, the designated clauses and
the original constraints on $U$. Every affordable solution
satisfies some such subproblem.
\end{lemma}
\begin{proof}
Use Lemma~\ref{S:lem:positive} on $\mathcal H$ at budget
$2k$, treating $k=0$ directly by testing the empty set.
For an offered list $L$ keep, in addition to the tests
already kept, the tests whose token is listed. In each
discarded test require the physical hit $J\cap L$ for
every clause~\eqref{ori:token}. Also restrict each
original positive hit to its intersection with $L$.
Reject empty hits. No token is charged or assigned to
a solution of the subproblem. The preceding observation
proves sufficiency, including on a choice made without a
solution. On a list for which $L\cap H_X$ still hits
$\mathcal H$, all newly required hits are met by $X$.

Let $I$ index the kept tests. Designate the physical names
in $L$, all of $U$ and every buyable name occurring more
than once in $I$. We have $|I|=O(t)$ and
\[
      \sum_{i\in I}|A_i|\le a|I|+s_a,\qquad
      \sum_{v:\,m_v>0}(m_v-1)\le \sum_{i\in I}|A_i|,
\]
where $m_v$ counts occurrences among kept tests. At most
one occurrence of a name can be assigned to its owner.
Since $m_v\le2(m_v-1)$ when $m_v\ge2$, for the set $D$ of
designated names we obtain
\begin{equation}\label{ori:occ-cost}
       \sum_{v\in D}m_v\le 2(a|I|+s_a)+|L|+u=O(t).
\end{equation} A designated name with no kept
occurrence can still be bought to satisfy an extra condition.
\end{proof}

\begin{lemma}[A polynomial number of tests]\label{ori:screenkernel}
In polynomial time one can keep $t^{O(1)}$ tests and
$t^{O(1)}$ original positive requirements, preserving
feasibility for \emph{every} set of at most $k$ physical
purchases. The total number of occurrences of names
repeated among the remaining tests is polynomial in $t$.
The constraints on $U$ may be retained after removing
duplicates.
\end{lemma}
\begin{proof}
Keep a polynomial-size subfamily $\mathcal H'$ of
$\mathcal H$ with the same hitters through $2k$. Here is
one direct construction at maximum width $b$. Process the
clauses in order. For each subset $C$ of a clause, count
the retained clauses containing $C$. Discard a clause if
some subset $C$ already has count
$(2k+1)^{b-|C|}$. Otherwise retain it and update all its
counts. A hitter disjoint from a saturated $C$ would have
to cover all those retained clauses outside $C$. Any one
element outside $C$ covers at most
$(2k+1)^{b-|C|-1}$ of them when $|C|<b$. This is impossible
with $2k$ elements. When $|C|=b$ the retained clause is
$C$ itself. The empty-subset count bounds the output size.

Keep the tests with $|A_i|>a$ and all tests with a token
appearing in $\mathcal H'$. Retain the original positive
requirements that occur there. No formal clauses or tokens
are output. For any physical solution to the retained
instance, add tokens only for retained tests with a
purchase in $F_i$. This gives a hitter of $\mathcal H'$
of size at most $2k$, hence of $\mathcal H$. No discarded
test has its token in this hitter, so all its bad $J$
are physically hit. The original positive clauses hold
as well. The reverse implication is immediate. The
occurrence count follows from the two inequalities in the
preceding proof. At fixed arity only polynomially many
distinct Boolean constraints on $U$ exist.
\end{proof}
\section{Preprocessing while preserving designated decisions}
\label{ori:marked}

In a graph $G$ with designated set $D$ call $X\cap D$
the \emph{trace} of a deletion $X$. A reduction at cap $K$
preserves prices on $D$ if for each trace it preserves the
minimum size of a deletion with that trace, identifying all
values above $K$ with infinity. More precisely for
$A\subseteq D$ write
\[
       p_G(A)=\min\{|X|: X\cap D=A,\ |X|\le K,\
                                  G-X\text{ passes the test}\},
\]
with $\min\emptyset=\infty$. We require $p_G(A)=p_{G'}(A)$
for every $A$. One way to establish this
is to transform every affordable solution in either direction
to one of no greater cost with the same trace.

A forced deletion is recorded explicitly. On removing a
forced vertex lower the cap by one and add one to every
finite returned price. If the forced vertex is designated,
exclude traces omitting it and remove it from the other
traces. We will stop the reduction at the first such step
when a vertex has occurrences in other graphs. If a forced
$v$ belongs to $D$, for example, the update at $A\ni v$ is
$p_G(A)=1+p_{G-v}(A\setminus\{v\})$ with residual cap $K-1$
and designated set $D\setminus\{v\}$ for the second price.

\begin{lemma}[Designated chordal decisions]\label{ori:markedch}
For chordal deletion one can in polynomial time reject,
identify a forced deletion, or produce a graph of order
$(K+|D|+1)^{O(1)}$ with the same designated vertices and
the same prices through $K$.
\end{lemma}
\begin{proof}
We detail the use of Jansen and Pilipczuk~\cite[Theorem~2, Lemma~2 and Theorem~3]{JP}.
References to numbered reductions, claims and lemmas in this
proof use the arXiv version of that paper. Equivalence of
the ordinary decision instances, on its own, would leave the
trace question open.

\step{Keeping the designated vertices in the modulator}
At cap zero use recognition, rejecting on failure.
On success keep just the designated induced subgraph.
At positive cap use their Theorem~2
to reject or find a polynomial-size chordal modulator.
Enlarge it by $D$. Add $K+1$ isolated, undesignated
vertices and put them in the modulator as well. This
keeps the modulator larger than the cap, so the trivial
positive exit before their annotated reductions is never
needed. Isolated vertices can always be restored for free.
In the construction of their Lemma~2, a flower with more
than $K$ petals forces its center. Return this vertex if
the construction encounters one. Otherwise the enlarged
modulator $M$ they obtain contains the entire starting
modulator. The annotated graph has no required pair yet.

\step{Preserving the trace under each reduction}
Here is the trace verification for their Theorem~3,
with this $M$ fixed. In the annotated problem an extra
pair must be hit by the deletion.
\begin{enumerate}
\item Reductions~1 and~2 add pairs compulsory for every
affordable solution. The added edge disappears in every
such solution. The same applies to the pair outcome of
Reduction~3.
\item Reduction Template~1 deletes a component outside $M$.
Restrict a solution in the forward direction. The proof
of their Lemma~3 lifts the very same deletion in the reverse
direction. For the vertex outcome of Reduction~3 use
Claim~7 of their proof of Lemma~4 in exactly this direction.
The deleted vertex lies outside $M$.
\item Reduction~4 uses the template and may add edges to a
component. In both directions their Lemma~5 takes the same
deletion set and shows that a violation in the other graph
would give a violation in the first. Reduction~5 uses the
template again. Reduction~6 removes a vertex outside $M$
on no permitted hole, with the same reverse lift.
\item In Reduction~7 the neighbors of a vertex are made
a clique and it is removed. For the forward direction use
their Lemma~6. It starts from an arbitrary solution and
changes it only inside the set called $A$ there, disjoint
from $M$, without increasing its size. The changed solution
avoids the vertex. Their Observation~8 permits the bypass.
The reverse direction of their Lemma~7 uses the solution
of the bypassed instance itself.
\end{enumerate}
Thus the reductions preserve prices on $M$ throughout.
The order bound of their Theorem~3 is polynomial in $K$
and $|M|$.

\step{Removing the annotation}
Each final required pair $xy$ is an edge. Add $K+1$
internally disjoint paths of length three between its ends,
with new private interiors of degree two. Keeping both ends
would leave an induced four-cycle on some intact path. If
the pair is hit, the new interiors form only pendant paths
or isolated edges. Thus all extra payments there can be
removed. This simulation preserves even the designated
decisions at the two ends. The resulting graph has the
asserted size and prices.
\end{proof}

\begin{lemma}[Designated permutation decisions]\label{ori:markedperm}
Lemma~\ref{ori:markedch} holds for permutation deletion.
\end{lemma}
\begin{proof}
Use Lemma~\ref{pvdkernel:lem:redundant} and add $D$ to its
modulator $M$ before the modular decomposition. The
necessary subsets remain necessary. For every allowed
tuple of at most sixteen members of the enlarged modulator
the new local graph is an induced subgraph of the old local
graph obtained by retaining just the old modulator members
of that tuple. Thus the redundancy condition persists.
A singleton prepayment, if encountered, is forced.

Start with a cheapest affordable solution for any fixed
trace. Restoring a partially retained child takes place
outside $M$. The successive piece replacements in
Section~\ref{chap:pvdkernel} keep the exterior decisions,
including all of $M$, and compare costs with the given
solution on the piece. Their inequalities do not use
global optimality. Consequently the polynomial purchase
pool, enlarged by $D$, contains a solution for each
affordable trace at its minimum price. Its size remains
polynomial in $K+|D|+1$, since the argument counts the
modulator explicitly. Theorem~\ref{protected:main} then
preserves every permitted purchase set. Represent the
protected remainder by $K+1$ independent copies at each
vertex. Restore all partially retained groups by substitution
in the reverse direction. No designated vertex was copied.
\end{proof}

\begin{lemma}[Replacing a forest test]\label{ori:subdivision}
At a cap $K$ we can turn a forest test into a chordal
one without changing any price through $K$ on original
vertices.
\end{lemma}
\begin{proof}
Subdivide each edge once. The result is bipartite, and
after deletion of any original vertices the subdivision
vertices on edges incident to a deletion have degree at
most one. Every other cycle projects to a cycle on original
vertices and every cycle there lifts. A bipartite graph
is chordal exactly when it is a forest. Finally replace
each subdivision vertex by a clique of $K+1$ true twins.
A hole uses at most one vertex from a twin clique, since
two would be adjacent and have identical external neighbors.
One copy of each group must remain, and restoring all others
preserves chordality. This proves the price assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ori:batchkernel}]
We first give the graph reductions and then describe
the common verification problem.
\paragraph{The budget-preserving subfamily.}
First treat the $232$ masks in the second assertion.
Cap $k$ by the number of buyable names. Deal with cap
zero by directly testing the required predicates and
returning a constant answer. Apply
Lemma~\ref{ori:screenkernel}. For every remaining direct
or finite test enumerate all its forbidden induced
subgraphs on at most six vertices. This suffices by
Theorem~\ref{ord:dict}, since even a class with at most
five survivors has no larger minimal obstruction. Use
the buyable names of each occurrence as a positive
clause, rejecting an empty one. Reduce these clauses at
budget $k$ by the same saturated-subset argument. For each
retained clause keep its own original induced test as a
separate small graph with the original mask. A solution
to the old tests satisfies all these small ones, and a
solution to the small ones hits the retained clauses and
therefore all original occurrences. No additional Boolean
requirement is introduced in the output.

In the remaining large tests pass to the specified polarity
and use Lemma~\ref{ori:subdivision} on forests. Protected
original vertices can be represented by $k+1$ true twins
in each chordal test and $k+1$ independent twins in each
permutation test. Their identities need not be shared,
since none can be bought. These replacements work also
if there are many protected vertices. Use fresh private
names for all new vertices.

Designate the buyable names in more than one remaining
test, those appearing in any retained extra requirement,
and all members of $U$. These sets have polynomial size
in $t$, even after the replacement of finite tests by
a polynomial number of small tests of bounded size.
Apply Lemmas~\ref{ori:markedch} and~\ref{ori:markedperm}
to each large test. A forced original name has to be
bought globally. Delete all its occurrences, simplify
the extra constraints and restart on the original remaining
instance at budget one less. An artificial twin cannot
be compulsory on a feasible instance since its whole group
can be restored. In this case reject. All forced-deletion
steps precede the introduction of internal vertices by
the reductions in the two lemmas. Each restart removes
an original name. The excess does not increase on removing
occurrences. This gives polynomial total time.

Once there is no restart, rename every undesignated
output vertex privately. Complement back where a complementary
test was used, using the chordal or co-chordal mask also
for a converted forest test. The number of vertices, tests,
and Boolean requirements is polynomial in $t$. Use consecutive
indices for names. In either direction keep all designated
decisions and replace the remaining purchases separately
in each graph. More explicitly, for fixed
physical trace $A$ let $D_i$ denote the designated set
in test $i$. The minimum total cost at this trace is
\begin{equation}\label{ori:sum-traces}
          |A|+\sum_i\bigl(p_{G_i}(A\cap D_i)-|A\cap D_i|\bigr)
\end{equation}
through budget $k$, subject to the retained requirements.
All remaining choices are private to a single graph, so
their minima add. Each summand is preserved through the cap. Hence the common budget
is respected in both directions. This proves the kernel
claim, including the version with only chordal and
permutation targets.

\paragraph{All masks.}\label{ori:allkernel}
Apply the same screening lemma to the original tests,
including the $24$ single-orientation masks. On the
remaining tests take out all finite prohibitions
accompanying those masks. Turn their occurrences into
positive requirements on the original buyable names,
before complementing or copying any vertex. Sparsify
these and the other positive clauses together at budget
$k$. The union of their retained scopes has polynomial
size in $t$. As above designate every member of this
union, every repeated name and every name in $U$.
There are polynomially many occurrences of these names
in the remaining tests, by Lemma~\ref{ori:screenkernel}.
Finite tests can now be represented just by their
retained clauses.

Treat a remaining single-orientation test in the
polarity of its transitive orientation. Replace
protected vertices by $k+1$ independent twins each.
As in the permutation case these can be restored
after a partial purchase by substitution in the
orientation. Apply Theorem~\ref{ck:kernel} with the
designated names in this test. It gives a polynomial
record preserving, for every designated trace, the
least number of other purchases through the cap.
The chordal, forest and permutation reductions are
unchanged. In case of a forced payment restart as
above, performing each restart on the original tests
with the forced names removed.

After renaming, the records, reduced graphs and
remaining constraints form a polynomial-size instance
of a fixed language in $\mathsf{NP}$. Its witness gives
one bit per designated name and one private solution
per test, agreeing with these bits. Check the clauses,
the designated constraints and all the individual
predicates. Add the cost of the designated purchases
once and the other purchases separately. This verifier
is polynomial by Lemma~\ref{ck:pointwise}. In either
direction the price assertions give feasibility for
exactly the same total budgets through $k$.
Reduce the resulting instance to one comparability
test as at the end of Section~\ref{ck:pool}. Its names
are all private and it has no additional constraints.
This is an instance of the allowed mixture with
polynomial encoding length and parameter. The final
many-one reduction is the only place we allow a larger
budget in this construction.
\end{proof}
\section{Joining the calculations}\label{ori:glue}

We give the search proof separately. A polynomial bound
on the size of each private graph would still allow a
superlinear number of choices at its boundary. Here the
boundary itself must have linear size at every fixed rate.

\subsection{Passing from tests to three graphs}
\label{ori:threegraphs}

Fix a choice in Lemma~\ref{ori:active}. Turn the direct
and finite tests into bounded positive requirements as
in the kernel proof. Also take out each bounded prohibition
that accompanies a single transitive orientation in
Theorem~\ref{ord:dict}. Do this on original names before
taking any copies. Use Lemma~\ref{S:lem:positive} once
more at budget $k$ on these requirements. Intersect them
with the offered list, rejecting an empty hit, and designate
all names on this list as well. Every satisfying assignment
for the restricted hits satisfies the original ones. Every
affordable solution satisfies the restricted hits on some
choice. At most a linear number of new designated occurrences
are added, since repeated names were already designated.

Let $D$ denote all the designated buyable names now, and
let $b$ be their number of occurrences in the remaining
large tests. Put $K=k+b$. Use distinct tagged vertices
for all occurrences. By~\eqref{ori:occ-cost}, $K=O(t)$.
An affordable physical solution uses at most
$k-|X\cap D|+b\le K$ tagged purchases. All extra conditions are on
the $|D|=O(t)$ common bits. Every other remaining buyable
name occurs once. We will use the following exact price
identity, where $D_i$ comprises the designated occurrences
in test $i$. The global counter reads
\begin{equation}\label{ori:onecounter}
   c(X)=|X\cap D|+\sum_i |X_i\setminus D_i| .
\end{equation}
Here $X_i$ is the set bought in the tagged graph and all
occurrences of each designated name have the indicated
common decision. The expression is the number of distinct
purchases, including any designated name occurring only
in the extra conditions. Unlisted names absent from all
remaining obligations can be left unbought.

We require at most three disjoint unions.
\begin{enumerate}
\item Complement the instances asking for a single
orientation in the opposite polarity. Take the union
of the graphs now requiring transitive orientation.
\item Take the union of the graphs asking for permutation
membership.
\item Take the union of the chordal instances after
complementing when required and converting the forest
instances by Lemma~\ref{ori:subdivision} at cap $K$.
\end{enumerate}
All three classes are closed under disjoint union and
induced subgraphs. In particular, for the second union
place the permutation diagrams side by side in the
same order on both lines. This handles the complete joins
in its complement. Ignore empty unions throughout.

Use $K+1$ copies for a protected vertex, in a clique in
a transitive orientation or chordal test, and in an
independent set in a permutation test. Substitution
and the hole argument of Lemma~\ref{ori:subdivision}
justify restoring all deleted copies when at least one
survives. New vertices and protected copies are private,
so such restorations can only lower~\eqref{ori:onecounter}.
There is one occurrence bit for each originally designated
vertex in these unions.

\paragraph{A preliminary enumeration.}
Enumerate the $2^{|D|}$ settings of the designated bits.
Check the extra constraints. Remove designated purchases
and protect the designated survivors by the same duplication
rule. Minimize the three remaining costs independently
through $k$. For each of the first two unions use
Corollary~\ref{init:raw} at one fixed rate and enumerate
all subsets of each resulting linear list, verifying them
by ordinary recognition. For the last union use the
single-exponential chordal algorithm of~\cite{kkchordal}. Use
\eqref{ori:onecounter}. The choices of tests and positive
hits cost $2^{O(t)}N^{O(1)}$ in total. This proves a single-exponential bound
without the fast numerical evaluation used below.

\subsection{Exposing the decisions in each graph}
\label{ori:ports}

For the faster algorithm we cannot enumerate the settings
of $D$. The following statements allow a union to have many
more vertices than $t$. In each, soundness holds for every
accepting certificate, while coverage may use a different
certificate and a different branch for each trace.

\paragraph{One or two orientations.}
Use Corollary~\ref{init:raw} at cap $K$ separately on the
first two unions, designating the indicated copies of $D$.
All copies of $D$ may be included in every list. The scale
is $K+O(b+1)=O(t)$. For each prescribed list apply
Theorem~\ref{ori:prescribed} once or twice as appropriate.
The inputs to the component tests include every designated
decision. They also contain an ordinary deletion bit for
each listed private vertex. Unlisted vertices contribute
zero. Thus each affordable repair in this union is covered
with the same trace and at most the same private cost.
Conversely, every satisfying choice of these bits admits
the indicated orientations.

If there is no third union, Theorem~\ref{ori:btsearch}
applies directly to the disjoint sets of positions.
Equate designated decisions across copies, impose the
extra restrictions and use the linear-size cardinality
circuit of~\eqref{ori:onecounter}. For the general case
we expose the same ports to the third calculation.

\paragraph{Chordality.}
Apply Lemma~\ref{ori:markedch} to the third union with
its designated vertices, repeating after forced deletions
at decreasing cap. A forced designated purchase pins its
common bit to one. Its cost is already in the first term
of~\eqref{ori:onecounter}. A forced private purchase adds
one to the private cost. In both cases decrease the cap
on the local calculation. A forced artificial copy permits
rejection by the restoration argument. At zero remaining
cap check the residual graph and set all remaining local
purchase bits to zero. There is no need to run the kernel
again in the other unions.

Let $J$ be the resulting graph at positive residual cap
$h$ and $D'$ its remaining designated vertices. We have
$|V(J)|=(K+1)^{O(1)}$ and $|D'|\le b\le K$.

\begin{enumerate}
\item Use Corollary~\ref{B:cor:pools} at scale $K$ with
designated set $D'$. Each affordable repair at cap $h$
has a replacement in some pool $E$ at the same designated
trace and with no greater private price.
\item Obtain one ordinary repair $Z$ of $J$ through $h$
by Theorem~\ref{B:thm:main}, rejecting this branch if there
is none. Set $M=Z\cup D'$, so $|M|\le2K$. Check each domain
$E\cup M$ by Theorem~\ref{B:thm:verified} at scale $2K+2$
and actual budget $h$. Its body $J-M$ is chordal. The only
eligible body vertices lie in $E$ and number at most
$K\log^{O(1)}(K+16)$. We do not require $Z$ to respect any
particular trace.
\item Use the exposed bits of Section~\ref{B:sec:tensor}.
Each terminal purchase has one bit. Each nonpadding entry
in the ordered purchase words records one body purchase,
counted exactly once. The $O(K+1)$ ports thus record both
the designated decisions and the private price. Use all
purchase bits in the local cap. For the global counter
use just the body bits and the undesignated terminal bits
as private costs, together with the forced private payments.
\end{enumerate}

The common information passed to all three unions is just
a trace and a private allowance. For a fixed trace the
minimum private price through the cap agrees before and
after the chordal reductions by Lemma~\ref{ori:markedch}.
The auxiliary certificates may change completely.
Theorem~\ref{side:rawlsts} will also give linear lists in
the original graphs before any numerical call. Here we
use the quantitative chordal argument of
Section~\ref{chap:chordal} so the present proof is
independent of that later construction.

\subsection{Taking a product before summation}\label{ori:multiply}

We spell out how to avoid a separate numerical call for
every assignment to the common bits. The following simple
observation explains which products of signed calculations
are being used.

\begin{lemma}[Products with exposed bits]\label{ori:product}
For a constant number of factors let $f_i(z_i)$ be the
number of accepting certificates for given Boolean ports
$z_i$, with $0\le f_i(z_i)\le 2^{P_i}$. Suppose each such
function is represented, modulo $2^\nu$, by the sum of
a family $\mathcal N_i$ of networks with those external wires.
Write $N(z_i)$ for evaluation at fixed ports. Thus
\[
                f_i(z_i)\equiv \sum_{N\in\mathcal N_i}N(z_i)
                                                   \pmod{2^\nu}.
\] Impose
equality on specified ports and a Boolean circuit with
unique gate values on the ports. One can obtain the sum
of the products over allowed settings, modulo $2^\nu$,
by contracting one network per tuple of family members
and adding the answers. The extra cost in wires is linear
in the number of ports and bounded-fan-in gates. If $q$
free Boolean variables describe a setting, then
$\nu>q+\sum_i P_i$ suffices for an exact answer.
\end{lemma}
\begin{proof}
Join identical occurrences by equality trees. A circuit
uses its usual gate tables and equality trees for fan-out.
Supply a free choice once for every variable that is not
otherwise read, and require the output bit. Subdivide
wires by equality tables to make the graph bipartite.
For fixed consistent ports there is just one way to
supply all auxiliary equality and circuit values.
If $A(z)$ indicates that the equalities and circuit accept
the global setting $z$, distributivity gives
\begin{equation}\label{ori:composition}
  \sum_z A(z)\prod_i f_i(z_i)
     \equiv
  \sum_{(N_i)\in\prod_i\mathcal N_i}
       \sum_z A(z)\prod_i N_i(z_i)\pmod{2^\nu}.
\end{equation}
The inner sum on the right is one contraction. The left
side is at most $2^{q+\sum_iP_i}$. The exact sum is a nonnegative integer less than
$2^\nu$. This argument tests the total after summation.
A single nonzero signed summand would not suffice.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{ori:batch}]
We apply Theorem~\ref{ori:btc}.
Put $T=\lceil\log(t+16)\rceil$ and $L=\lceil\log(T+2)\rceil$.
Fix the previous rates and then fix a choice of all
existential branches. These include the test selection,
the candidate lists, the discrete verifier guesses and
the leaves of each decision sparsification. They can be
taken disjunctively. There is no sum over different leaves
of a decision sparsification. The distinction is that
branches can certify the same solution several times. Inside
one branch, all signed summands of~\eqref{ori:composition}
are needed to evaluate its test.

\step{Preparing the factors}
For the first two unions use the path proof of
Theorem~\ref{ori:btsearch}. Incorporate the extra Boolean
requirements and equalities on the common bits at the
level of the fixed-width clauses. Include a variable for
each common name even if it occurs only in the chordal
union. The resulting calculation is that of
Lemmas~\ref{ori:dense} and~\ref{ori:wordtest}. Use the
exposed deletion bits and their copies as ports. The
private costs can be counted by ordinary bit inputs.
For the third union apply the binary path calculation of
Lemma~\ref{num:binary-lemma} in the form of
Section~\ref{B:sec:tensor}, exposing precisely the ports
specified above.
The equalities to this union and the global sum
\eqref{ori:onecounter} are the outside circuit.

\step{Correctness with ports fixed}
The adaptive parity probes in each calculation
can be completed locally, before connecting any equality
wire between calculations. The probes remove all
assignments with too many violations \emph{throughout}
the corresponding local family. This remains true on
restricting any of the port bits. In the final sum the
weight attached to an individual certificate is one if
it passes all its clauses and zero otherwise, by
Lemma~\ref{ori:probe}. Exposing the ordinary assignment
bit at its owner by an extra equality port therefore
gives the same identity for each port setting separately.
When a bit was pinned by a profile, its exposed value
must agree with that pin. The nonpadding bits can be
defined by the same local comparisons used in the original
counter. Each exposed bit adds bounded incidence.
Virtual forest comparisons are not exposed.

A choice of addresses for the words that was made by
existential branching is fixed before this calculation.
Within a fixed branch we sum the descriptions encoding
marked failures, the high-incidence pin settings and
the request payloads of the forest tours. Their profiles
depend on the selected failures. A mark selection
has only one consistent encoding on an actual certificate.
The accepting word completion for fixed primary choices
in Lemma~\ref{ori:wordtest} is unique on a fixed guess.
Thus these local calculations give nonnegative counts
after summation, bounded respectively by the numbers
of primary settings and of physical certificates.
We can now apply Lemma~\ref{ori:product}.

\step{Size and precision}
All the ports and additional counter bits take $O(t)$
wires at the fixed rates. The primary lengths in the
path calculation total $O(tT^{1/8}L^{O(1)})$, and the
logarithm of the chordal physical count is at most
$O(tT^{1/6}L^{O(1)})$. Take a common final precision
above the sum of these bounds and the number of free
port bits. In applying Lemma~\ref{ori:probe} use this
precision for the final ordinary-row truncation in
\emph{each} calculation. The larger cap for selected
occurrences changes neither the validity of the
signed identity nor the estimates at the common scale.
Indeed each of the incidence universes is bounded by
$t\,2^{O(L^2)}$, every width by $O(L)$, and the new
cap on one-incidences by $tT^{1/6}L^{O(1)}$. The binomial
estimate~\eqref{ori:wiretotal} gives the latter bound
also for the total number of wires, increasing the
fixed power of $L$ as necessary. Group degrees and log
entry costs are at most $t^{4/5+o(1)}$, since the degree
bounds used the uncompressed local incidences after
pinning. If a local scale is smaller, its original
groups and caps on physical incidence suffice. The
same bounds apply to its larger precision. One can
equivalently pad the calculations to a common linear
scale before setting the logarithms.

Choose a wire bound $w=O(tT^{1/6}L^{O(1)})$, padded to
at least $t$ and to the required precision. Then
\[
       \frac{w}{\sqrt{\log(w+2)}}\le
          O\!\left(\frac{tT^{1/6}L^{O(1)}}{T^{1/2}}\right)
        = O\!\left(\frac{t L^{O(1)}}{T^{1/3}}\right)=o(t).
\] The constant product
of the profile counts also costs $2^{o(t)}$.
\step{Recovery}
The self-reduction pins common bits and private cost
bounds in the final calculation. One can recover the
actual physical sets there, or solve each ordinary
union with the resulting trace and private allowance
by removing the designated purchases and protecting
the designated survivors. The latter procedure on
the original tagged graphs avoids any need to reconstruct
the intermediate kernel choices. All names still shared
are designated. Discard artificial purchases by restoration.
Equation~\eqref{ori:onecounter} verifies the price, and
Lemma~\ref{ori:active} verifies the discarded graphs.

The list steps use arbitrarily small fixed rates, chosen
in order after the preceding linear factors are known.
The number of such steps is constant because disjoint
unions are formed before taking products. Use the uniform
simulation in Proposition~\ref{g:three}. Repeating at
smaller physical budgets costs only a polynomial factor.
This proves all the time and recovery claims.
\end{proof}
\section{Boolean rules on the same purchases}\label{ori:languages}

The family theorem exposes a set of decisions at a cost
proportional to their number. We give a way to use this
freedom when formula scopes can cover the whole graph.
Throughout this section a fixed finite Boolean language
$\Gamma$ comes with the constants, repetitions and unary
pins of Section~\ref{R:sec:rules}. Every variable is a
deletion decision. A positive pin costs one, just like
any other purchase. We ignore empty relations in the
language tests, rejecting an instance that uses one.

\begin{proposition}[Keeping the increase test under composition]
\label{ori:compose-rules}
Suppose all relations of $\Gamma$ pass~\eqref{R:eq:test}.
The bounds in Theorem~\ref{ori:batch} still hold with
arbitrarily many additional constraints from $\Gamma$
on \emph{all} buyable names. Their scopes do not count
towards $u$. The kernel of Theorem~\ref{ori:batchkernel}
also extends to these constraints, with polynomial output
size and parameter.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{R:lem:core} to the additional formula
$\Phi$. Write $B$ for the names used in a rigid position
and $\mathcal H$ for the positive requirements of the
upward closures. On a ground $A$ consider the two conditions
\[
                    X\cap (B\setminus A)=\varnothing,
                 \qquad X\cap A\models\Phi .
\]
For the first implication write
$X=(X\cap A)\cup(X\setminus A)$. Since $X\setminus A$
contains no rigid name, adding it to $X\cap A$ preserves
every constraint. Thus $X\models\Phi$. Conversely, given $X\models\Phi$, these
two conditions hold whenever $X\cap A$ hits $\mathcal H$.

For search use each offer $A$ of
Lemma~\ref{S:lem:positive} for $\mathcal H$ at budget $k$,
dealing directly with $k=0$. For each affordable $X$
some offer has the stated property. Protect
$B\setminus A$ and substitute zero in $\Phi$ at every
occurrence outside $A$, including an occurrence of a
name that is still buyable. The latter substitution is
only in this copy of the formula. It implements precisely
the second condition. Count the remaining variables
among the designated names, now at most $u+O_\epsilon(k+1)$.
Protecting names cannot increase~\eqref{ori:excess}.
Apply Theorem~\ref{ori:batch}, choosing the second rate
after the first as before.

For the kernel, use the saturated-subset construction of
Lemma~\ref{ori:screenkernel} at budget $k$ on $\mathcal H$.
Take $A$ to be the union of the retained clauses. This
one polynomial set works simultaneously for all affordable
$X$. Indeed, $X\cap A$ hits the retained clauses and
therefore all the clauses. Use precisely the preceding
two conditions. The marked reductions retain the names
of $A$ wherever needed. Every simplified extra constraint
is still a relation of $\Gamma$ with substitutions and
pins, and duplicate scopes with the same rule can be
removed. During prepayment substitute the forced values.
The proof of Theorem~\ref{ori:batchkernel} now gives a
polynomial kernel for the extended problem. In particular
the new designated names used within the reduction need
not appear as arbitrary new Boolean relations in the output.
\end{proof}

\begin{corollary}[A parameter for arbitrary rules]\label{ori:viol}
For a fixed language of additional rules $\Phi$,
Proposition~\ref{ori:compose-rules} holds without the
increase test if we add $a(\Phi)$ to the parameter
of search and of the kernel. This applies in
particular to all $256$ masks.
\end{corollary}
\begin{proof}
Replace the offers in the proof by the two choices
following Lemma~\ref{R:hit}. The same two conditions
on $A$ are necessary on a covering choice and
sufficient on every choice. The enlarged public
set has linear size for search and polynomial size
for the kernel in the new parameter. Zero substitutions
and repetitions remain permitted. The output rules
use only polynomially many objects, so the new
parameter in the output is polynomially bounded too.
\end{proof}

\paragraph{How sharp is the rule?}
For one mask the answer depends on the kinds of positive
requirements that the graph itself can enforce.
A relation is Horn if it is closed under intersection.
For mergeability, split the positions into a core and a
remainder. For core assignments $c,d$ and sets of ones
$U,V$ in the remainder, require
\[
    (c,U),(c,\varnothing),(d,V),(d,\varnothing)\in R
                     \ \Longrightarrow\ (c,U\cap V)\in R
\]
for every such split and choices~\cite{labels:1}. We use
the Boolean result of Section~\ref{module:F03}, including
the particular form of its selector reduction.

\closingpiece{238pt}
\begin{theorem}[A mask with a Boolean language]\label{ori:maskrule}
Fix one mask and $\Gamma$. In each row the condition in
the last column suffices for deterministic
$2^{o(k)}N^{O(1)}$ decision and search. The first
row uses direct enumeration, the two middle rows use
the Boolean dichotomy of Section~\ref{module:F03}, and
the last row uses Theorem~\ref{ori:batch}.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}rZ{.39\linewidth}Z{.44\linewidth}@{}}
\toprule
Count & Mask family & Condition on $\Gamma$\\
\midrule
64 & At most five survivors & None\\
1 & All graphs & All Horn or all mergeable\\
158 & Other finite obstructions & All mergeable\\
33 & Unbounded obstructions & All pass the increase test\\
\bottomrule
\end{tabular}
\end{center}
Failure of the indicated condition gives a reduction
from $t$-Clique on $n$ vertices with output budget
$O(t^2\log(n+2))$. Hence an effective deterministic
subexponential algorithm implies $\fastbar$, and a
deterministic polynomial compression implies $\compbar$.

In every row the positive condition also gives a
deterministic polynomial kernel for the fixed mask
and language. In particular all $256$ individual masks
have polynomial kernels without extra constraints.
The kernel proof uses no subexponential evaluation algorithm.
\end{theorem}
\begin{proof}
The counts are those of Theorem~\ref{ord:dict}. They sum
to $64+1+158+33=256$. In the first row enumerate the
$O((n+1)^5)$ possible survivors and test the order and the
prescribed formula directly. This also gives a constant-size
kernel by returning a fixed yes- or no-instance.

\step{The two Boolean cases}
The empty mask gives Boolean Min Ones with the two pins. The pin to
one removes the separate zero-valid alternative. Constants
can be implemented with two shared pinned variables at
an extra cost of one, or simplified directly. Use
Section~\ref{module:F03} for the search and the lower
bound. In the Horn case a least satisfying assignment, when
one exists, already minimizes the cost. The resulting
polynomial decision procedure gives a constant-size kernel.
For a mergeable language use also the polynomial kernel of Kratsch and Wahlstr\"om~\cite[Theorem~3]{labels:1}.
In the finite obstruction row add one positive clause
of width at most five per forbidden occurrence. A positive
clause is mergeable, since $(c,\varnothing)$ already
satisfies it in the premise of the merge. The same Boolean
algorithms therefore apply. The contraction theorem
also yields decision SAT by Lemma~\ref{ori:dense}.

\step{Unbounded obstructions and the kernel output}
The last row uses Proposition~\ref{ori:compose-rules}
with one graph and no extra designated names. Here
$s_a=0$ even at $a=0$. For a fixed target, whenever one of
the kernel constructions returns a different problem in
$\mathsf{NP}$, we can return to the original problem as
follows. In the finite obstruction row and the last row
the class is proper, infinite, hereditary and polynomially
recognizable. Its unconstrained vertex deletion problem
is NP-complete by Lewis and Yannakakis~\cite{hw:ly}.
Use the polynomial many-one reduction back to that problem
with an empty extra formula, capping the budget by the
graph order. This step gives a polynomial bound but need
not preserve the budget. The empty mask directly realizes
the Boolean kernel on one vertex per variable.

\paragraph{A disjoint binary choice.}
We prove the necessity in the finite obstruction row.
Every proper infinite hereditary class can realize disjoint
positive clauses of size two. By Ramsey's theorem and
heredity the class contains all edgeless graphs or all
cliques. Complement the construction if needed to assume
the former. Among graphs outside the class choose $F$
lexicographically minimizing the largest component order
$h$ and then the number $q$ of components of that order.
Here $h\ge2$. Take such a component $H$ of $F$. Keep
one protected copy of $F-H$, and a separate copy of $H$
per clause. In each copy place the two variables at
distinct vertices, protecting all other vertices. Other
variables are isolated. There are no edges between these
parts. An unhit clause leaves an induced $F$. Otherwise
all variable copies have components of order less than
$h$, and the resulting graph has
\[
       \max_{C\text{ component}}|C|\le h,\qquad
       \#\{C: C\text{ a component of order }h\}\le q-1 .
\]
Use zero for the maximum in the empty graph. The graph is in the class by minimality. In the
other polarity complement the entire graph. This argument
uses no closure assumption on disjoint unions.

Suppose some relation fails mergeability. Use the failed
merge of Step~5 of Section~\ref{module:F03}. With pins
available the equality construction and the first ternary
selector require no other relation. In the second selector
case the union failure gives a binary condition allowing
$01,10$ and forbidding $11$. To get disequality we need
only exclude $00$ as well. Use one graph-supplied positive
pair per direction pair, once per level per tree. These
pairs are disjoint. In particular the non-Horn witness in
that Boolean proof can be omitted, even if every relation
of the given language is Horn. The same binary trees,
middle-level equalities and transposed leaf equalities
give the claimed budget.

\paragraph{An arbitrarily long choice.}
Each of the $33$ remaining masks, in the appropriate
polarity of the dictionary, admits all linear forests
and excludes odd holes of length at least five. Construct
one odd cycle per disjoint positive clause, padding its
variable positions by protected sites to an odd length
at least five. Other variables are isolated. Every
unhit clause leaves a forbidden induced subgraph, and
hitting all cycles leaves a linear forest. Complement the
whole graph if required. Thus Theorem~\ref{R:thm:barriers}
applies to every failing relation. In all three negative
cases Lemma~\ref{hard:lemma} gives both implications.
\end{proof}

For example, equality of two deletion bits is mergeable.
It fails the increase test. It is therefore allowed with
the stated fast algorithm in the finite obstruction row,
whereas for a permutation target it yields the logarithmic
Clique reduction. In the problem allowing all masks the
latter reduction already uses just one test. This explains
why the sufficiency result of
Proposition~\ref{ori:compose-rules} is sharp there.
\section{One unrestricted layer}\label{ori:distinguished}

As a first example take arbitrarily many graphs with
shared vertex names and ask for an odd cycle transversal
in each, paying only once per name. A graph is bipartite
if and only if it is triangle-free and comparable. Indeed
a bipartition orients every edge from one side to the
other. Conversely a transitive orientation in a
triangle-free graph has no directed two-edge path.
The bipartite target is among the masks of
Theorem~\ref{ord:dict}.

\begin{corollary}[Shared Odd Cycle Transversal]\label{ori:sharedoct}
Suppose every graph except possibly one has at most $r$
names in common with all the other graphs together, where
$r$ is fixed. Shared OCT has deterministic $\rateK$ search
and a deterministic polynomial kernel in $k$. The same
bounds hold for arbitrary mixtures of the $256$ masks
under this overlap condition. A name shared with several
graphs counts once towards the allowance of each graph
in which it occurs.
\end{corollary}
\begin{proof}
In any subfamily count an occurrence in the exceptional
graph first if present. Every repeated occurrence after
the first is then in an ordinary graph and at most $r$
are charged to each. Thus $s_r=0$ even if one name is in
every graph. Apply Theorems~\ref{ori:batch}
and~\ref{ori:batchkernel}. To return to shared OCT alone
reduce the small NP predicate to \prob{Vertex Cover}.
Keep each edge and complete it to a triangle on a fresh
third vertex. A vertex cover leaves a forest. Conversely
an OCT hits every triangle and each bought third vertex
can be replaced by one of its two neighbors. Use this
one graph as the output.
\end{proof}

The same calculation accommodates other types of
constraints in the ordinary layers. A terminal group
is a set of vertices bearing the same prescribed color.
A cut requires that no surviving component meet two
different groups. The number of groups below is fixed.
Groups can contain any number of vertices.

\begin{theorem}[Mixed layers]\label{ori:mixed}
Keep one unrestricted OCT layer and allow each other
layer to be an ordered-triple test or a vertex or edge
cut with a fixed number of terminal groups. If at most
$r$ names per ordinary layer are shared, there is
deterministic $\rateK$ search and a deterministic
polynomial kernel in $k$. An occurrence of a name
may be a vertex in one graph and an edge in another.
\end{theorem}

\begin{proof}
Every individual layer has the search and preprocessing
bounds. For a vertex cut add a protected terminal for
each group, adjacent to all its members. Joining members
of one group this way does not change feasibility, since
components with compatible pins can be joined. Bypass
protected nonterminals by filling their neighborhoods.
For edge cuts put a buyable vertex on each buyable edge
and keep all original vertices and protected edges
permanent, then use the same bypass. This gives Vertex
Multiway Cut with a constant number of protected terminals.
Use Lemma~\ref{grp:fixedcuts} for time and the deterministic
kernel of Koana and Kumabe~\cite{cover} for size.

\paragraph{Search by the cost of keeping shared names.}
Let $Q_i$ be the shared names of ordinary layer $i$.
For a local deletion $Z$ let $P_i(Z)$ mean that
layer $i$ passes. For $B\subseteq Q_i$ write
\[
  d_i(B)=\min\{|Z|: Z\subseteq V_i\setminus(Q_i\setminus B),\
                            P_i((Q_i\setminus B)\cup Z)\},
\]
where $V_i$ consists of the buyable names of that layer.
As usual an empty minimum is infinite. At this stage we \emph{allow} further
purchase of members of $B$. Put $b_i=d_i(\varnothing)$.
Then
\[
  b_i\le d_i(B)\le b_i+|B|,\qquad
  d_i(B')\le d_i(B)\quad(B'\subseteq B).
\]
For the upper bound assume $b_i<\infty$ and buy all of
$B$ before using a solution at cost $b_i$. For the other
bounds, removing more shared names for free cannot hurt.
If a private problem is impossible or $\sum b_i>k$,
reject. Compute the remaining values through $k+r$
using the individual algorithms. There are at most
$2^r$ questions per layer apart from budget trials.

Pay the sum of the $b_i$ and give layer $i$ a private
set of $r$ new unit variables. For each $B$ require,
unless some member of $B$ is bought globally, at least
$d_i(B)-b_i$ purchases in that set. This is a bounded
positive formula. For a positive threshold $j$ take the
union of $B$ with every $(r-j+1)$-subset of the variables
as a clause. For a proposed global purchase $X$ let $B_i=Q_i\setminus X$.
The price enforced by the auxiliary bits of layer $i$ is
\begin{equation}\label{ori:threshold}
     \max_{B\subseteq B_i}\bigl(d_i(B)-b_i\bigr)
                      =d_i(B_i)-b_i\le r.
\end{equation}
Indeed the clauses for threshold $j$ require a hit in
every $(r-j+1)$-set of bits exactly when $B$ survives,
which rules out $r-j+1$ unbought bits. These requirements and
the one unrestricted OCT graph are an instance of
Theorem~\ref{ori:batch} with no overlap cost. Names
used only in clauses can be placed in a disjoint
universal test.

Given a feasible purchase $X$, retain its global decisions
and its private purchases in the unrestricted graph. For
ordinary layer $i$ its private purchases show
$d_i(B_i)\le|X\cap(V_i\setminus Q_i)|$, so it can pay
the base and~\eqref{ori:threshold}.
In the reverse direction take the local solutions and
buy the union of their purchases with the indicated
global purchases, discarding the auxiliary variables.
For global purchases $X_0$
and local optima $Z_i$ we have
\[
      \left|X_0\cup\bigcup_i Z_i\right|
            \le |X_0|+\sum_i d_i(Q_i\setminus X_0).
\]
Extra shared purchases only help the other layers.
Even charging their local occurrences separately gives
the claimed budget bound. This proves search and
recovery with only polynomially many calls.

\paragraph{Preprocessing without computing the costs.}
Use a token $z_i$ for a nonempty private purchase in
ordinary layer $i$. For each $B\subseteq Q_i$ failing
recognition when all private names are kept, form
$B\cup\{z_i\}$. Keep the saturated-subset representatives
through $2k$ of Lemma~\ref{ori:screenkernel}. Retain the
layers with a retained token. There are $O_r((k+1)^{r+1})$
such layers, with a polynomial union $D$ of their shared
names. Any solution of these layers and the exceptional
graph extends to the discarded layers with no additional
payments. Indeed its shared purchases and the tokens of
retained layers using private purchases form a hitter
of the representatives of size at most $2k$. Every
discarded token is absent, so each of its bad sets is
hit physically. The reverse implication is immediate.

For the unrestricted OCT graph designate its names in
$D$. Use Theorem~\ref{ck:kernel} on its comparability
test, adding to the designated set the names in a
representative family of its triangle clauses at cap
$k$. Form the clauses before copying protected vertices
as in Section~\ref{ori:allkernel}. This gives a polynomial
record preserving all the required prices. For each
retained ordinary layer, each $B\subseteq Q_i$ and each
bound $0\le j\le k$, store the kernel of the question
$d_i(B)\le j$. An NP verifier chooses the purchases
on $D$, a compatible exceptional repair and one certified
bound per retained layer using its remaining $B$. Count
the purchases on $D$ only once, add the private exceptional
cost and the certified bounds, and compare with $k$.
The same union argument proves exactness. Reduce back
to a single OCT graph as in Corollary~\ref{ori:sharedoct}.
No exponential-time evaluation is used in this reduction.
\end{proof}
\section{How many decisions are exposed?}\label{ori:exposed}

Call a name \emph{exposed} in a layer if it appears
in another layer or in an outside Boolean constraint.
A private pin can be processed before counting these
names. Exposed names may occur in any number of layers.
Allow Boolean variables that belong to no graph. As
before all selected names cost one, and the fixed
language $\Gamma$ permits pins, constants and repetitions.

\begin{theorem}[Bounded exposure]\label{ori:boundaryrule}
Use any nonempty selection of the following layer
problems, with protection allowed. A layer can ask for
a forest, a bipartite graph, or separation of two
protected vertices. Fix $r\ge2$.
\begin{enumerate}
\item When every layer has at most $r$ exposed names,
the positive condition is mergeability of every
relation of $\Gamma$.
\item When one layer may have arbitrarily many exposed
names, the positive condition is the increase
test~\eqref{R:eq:test} for every relation.
\end{enumerate}
In each case the positive condition gives deterministic
$\rateK$ search and a deterministic polynomial kernel.
On failure, effective deterministic $\rateK$ decision
implies $\fastbar$, and deterministic polynomial
compression implies $\compbar$.
\end{theorem}

For example, the equality relation allows the first
algorithm. With one unrestricted layer the same
relation already yields the logarithmic-budget
reduction. The point of the parameter is that a
vertex occurring in a Boolean rule is exposed even
when it belongs to just one graph.

\begin{proof}
A two-terminal vertex cut can be expressed as OCT
with protection. Subdivide every edge once by a
protected vertex and add the terminal edge. Before
adding it the graph is bipartite, with all original
vertices on one side. The new edge creates an odd
cycle precisely when the terminals remain connected.
Thus every layer has an ordered-triple representation
with protection and the original decisions. Conversely
a disjoint family of positive clauses is realized by
internally disjoint terminal paths, or by disjoint odd
cycles with protected padding, as appropriate.

\paragraph{Search.}
For a bounded layer $i$ let $Q_i$ contain its exposed
names. This time compute $f_i(B)$ for $B\subseteq Q_i$
by removing $Q_i-B$ without charge and \emph{protecting}
every member of $B$. Count private purchases alone,
writing $k+1$ for any value above $k$. In the notation
of Theorem~\ref{ori:mixed}, the underlying minimum is now
\[
     \min\{|Z|:Z\subseteq V_i\setminus Q_i,\
                       P_i((Q_i\setminus B)\cup Z)\}.
\]
A further shared purchase could now violate a rule. This is
the reason for the change from $d_i$ in the proof
of Theorem~\ref{ori:mixed}. This function is still
nondecreasing under inclusion, since the same private
purchase suffices when more exposed sites disappear. Use $k$ new private
bits $z_{i,1},\ldots,z_{i,k}$. For each $B$ and
$1\le j\le f_i(B)$ require
\[
                  \bigvee_{x\in B} x\ \lor\ z_{i,j},
                  \qquad z_{i,k+1}=0.
\]
For any actual surviving set $B_0\subseteq Q_i$
the strongest active requirement is the one for
$B_0$. The first $f_i(B_0)$ bits must therefore be one,
and the remaining ones may be zero. At $f_i(B_0)=k+1$ the
last clause is false under this choice of $B_0$.
Thus the private price is exact, including infeasibility. The clauses have width at most $r+1$,
are mergeable and pass the increase test. Use
Section~\ref{module:F03} in the first case and
Proposition~\ref{ori:compose-rules} with one graph
in the second case. Variables absent from the
unrestricted graph can be placed together in a
disjoint universal test. Restore the local solutions
at the chosen prices. The local calls and the final
calculation take the asserted time.

\paragraph{Keeping only polynomially many layers.}
For preprocessing use the tokens of the proof of
Theorem~\ref{ori:mixed} just on the bounded layers,
taking $Q_i$ to be all exposed names of that layer.
The token proof restores only private purchases
outside the retained layers. Thus it does not
alter any outside constraint. Designate the union
$D$ of the exposed names of the retained bounded
layers. Store a kernel for each local question
$f_i(B)\le j$ through $k$ with $B$ protected.
This takes polynomial space. A fixed NP verifier
can use the actual trace on $D$ and add the certified
private costs, as in that proof.

\paragraph{The formula with a designated trace.}
In the first case it suffices to compress the Boolean
formula while preserving the minimum price through
$k$ for each trace on $D$. We detail a polynomial
version of the closure proof in Section~\ref{module:F03}.
Start with $A=D$. In each round split each remaining
constraint into its core on $A$ and its other positions.
For each possible ordered core and assignment to it,
form the family of outside scopes for which the
empty completion is forbidden at this assignment.
The arity is fixed, so even enumerating all these
cores costs polynomial time. Greedily pack disjoint
nonempty scopes in each family, stopping at $k+1$,
and collect their variables in $B$. Conditions with
no outside variable need no processing. For maximum arity $d$,
the resulting sets satisfy
\[
         |A\cup B|\le |A|+O_{\Gamma}\bigl((k+1)(|A|+1)^d\bigr).
\]
Indeed there are $O_\Gamma((|A|+1)^d)$ choices of ordered
core and assignment. Each contributes at most $d(k+1)$ sites.

If $k+1$ scopes were packed, no solution through
the cap uses this core assignment. Otherwise every
bad nonempty scope meets $B$. Therefore for every
constraint whose outside scope misses $B$ an
affordable solution permits the empty completion
at its actual core. Retire these constraints and
store their common implications on the outside
positions as in Step~2 of Section~\ref{module:F03}.
Replace $A$ by $A\cup B$ and repeat. A nonretired
scope gains a position in $A$ each round. Thus
there are at most the maximum arity many rounds
and $|A|$ remains polynomial in $k+|D|+1$.

Write $\operatorname{cl}$ for reachability in the stored
implication graph, including the starting vertices. For any
affordable solution $X$ set
\[
            Y=\operatorname{cl}(X\cap A)
                =\bigcup_{v\in X\cap A}\operatorname{cl}(\{v\}).
\]
Every stored implication holds in $X$, so $Y\subseteq X$
and $Y\cap A=X\cap A$. It satisfies all
retired constraints by the local closure property.
It satisfies the others directly. Consequently
it suffices to keep the union of the individual
closures of size at most $k$ starting at vertices
of $A$, and all of $D$. A larger individual
closure cannot start at a bought variable. The resulting
set has size at most $k|A|+|D|$ and contains $Y$.
Set other variables to zero and remove duplicates.
This yields the required polynomial record.

In the second case apply the polynomial part of
Proposition~\ref{ori:compose-rules} to the outside
formula and the single unrestricted graph. Include
$D$ among the designated names before reducing
the graph. Keep the prepayment records and the
reduced formula and graph predicates \emph{before}
the final many-one reduction. These preserve the
designated prices, since the removed rigid names
are forced to zero and the other undeclared
purchases are free to extend a satisfying core
by Lemma~\ref{R:lem:core}. In particular a member
of $D$ outside the formula core keeps its actual
purchase bit in the cost comparison. It is set
to zero only in the copy of the formula on that
core. In both cases join the record with the
local questions just prepared.

\step{Returning to the layer problem}
The joint problem admits a polynomial return from
the NP verifier. In a Vertex Cover instance put
the two names of each edge in a separate layer
realizing their positive binary clause. Use the
two internal vertices of a terminal path or a
triangle with its third vertex protected. Each
layer exposes at most two sites. If an unrestricted
layer is required, a trivial extra layer suffices.

\paragraph{Necessity.}
For a failure of mergeability the binary choices
in the proof of Theorem~\ref{ori:maskrule} can
be supplied by exactly these two-site layers.
The remaining constraints are the same pinned
relations. For a failure of the increase test
one unrestricted layer realizes the disjoint
long clauses of Theorem~\ref{R:thm:barriers}.
Apply Lemma~\ref{hard:lemma}.
\end{proof}

\subsection{Two useful specializations}\label{ori:related}
For a fixed number of chordal and interval graphs,
let $q$ count distinct shared names. Then $s_0=O(q)$
since each name occurs at most once per graph.
Theorems~\ref{ori:batch} and~\ref{ori:batchkernel}
give deterministic $2^{o(k+q)}N^{O(1)}$ search
and a polynomial compression in $k+q$. To return to
one of these targets alone use the last reduction
in Theorem~\ref{ori:maskrule} with all vertices
private.

Every fixed finite family of forbidden induced
subgraphs gives bounded positive clauses. This
recovers the fixed-rank consequence of~\cite{after}.
Adding forbidden pairs of purchases still permits
the algorithm and kernel of Section~\ref{module:F03}
and~\cite{labels:1}. Indeed a negative binary clause
is closed under taking subsets and hence mergeable.

Finally, deletion to block graphs admits deterministic
$\rateK$ search. Polynomial kernels are already known~\cite{prior:block2,prior:block}.
A block graph is a chordal graph
with no induced diamond. For the nontrivial direction,
two adjacent maximal cliques in a clique tree of a
chordal graph cannot share two vertices in the
absence of a diamond. Otherwise a nonadjacent pair
in the two differences, which exists by maximality,
and two common vertices induce a diamond. Each
adhesion thus has size at most one, so all blocks
are cliques. Conversely a cycle or a diamond lies
within a block. Take one chordal test and a positive
clause per diamond and use Theorems~\ref{ori:batch}
and~\ref{ori:batchkernel}. For the ordinary kernel
return to the fixed proper infinite hereditary target
by Lewis and Yannakakis~\cite{hw:ly}.
\clearpage
\unit{ordboth}{Chordality and comparability on the same survivor}
\section{Independent orders on the same vertices}\label{dt:start}

A graph may have to admit both a perfect elimination
ordering and a transitive orientation. The orders
are independent. The deletion decisions are identical.
The overlap estimate in Section~\ref{ori:budget} would
charge essentially the entire graph order here.
As in permutation deletion, identifying equal bits solves
the evaluation problem only once we have located a
\emph{common} list. Now the two exchanges use different
kinds of order.
Write $\mathcal D,\mathcal T$ for the chordal and
comparability graphs, respectively, and call a graph
passing both tests valid.

\begin{theorem}[Chordal comparability deletion]\label{dt:main}
On arbitrary graphs, deletion to $\mathcal D\cap\mathcal T$
has deterministic $\rateK$ search and a deterministic
polynomial kernel. Both conclusions hold with the
target complemented or with any fixed additional
forbidden induced subgraphs.
\end{theorem}

The geometric issue is to preserve the absence of
holes and the consistency of directions during one
replacement. We use different observations on the
same clique tree. The verification lemma below handles the two orders once
the eligible set is small. The remaining task is to make one
replacement that works for both. In Section~\ref{dt:gates}
we preserve selected disconnections in order to prevent new
holes. Section~\ref{dt:theta} specifies parity equations on
the very same components. Section~\ref{dt:local} minimizes
the cost with both requirements present.

\subsection{An edge forcing opposite signs}\label{dt:sign}
For a graph $J$ form its \emph{sign graph} $B(J)$ on the
same vertices. Keep the \emph{sign edges}
\[
    E(B(J))=\{uv\in E(J): N_J[u]\nsubseteq N_J[v],\
                              N_J[v]\nsubseteq N_J[u]\}.
\] Each has witnesses on both sides, a
neighbor of each end missing the other end. Thus a
sign edge persists on adding vertices.

\begin{lemma}[Signs in the absence of a square]\label{dt:criterion}
In a graph with no induced four-cycle a transitive
orientation exists exactly when $B(J)$ is bipartite.
In a valid graph the closed neighborhoods in any
clique are covered by two inclusion chains.
\end{lemma}
\begin{proof}
In any open neighborhood the complement has at most
one nonsingleton component. Two such components
would supply a four-cycle by choosing a nonadjacent
pair in each. Thus at a vertex $v$ all spokes to
neighbors missing some other neighbor of $v$ have
one direction at $v$, by wedges. In particular the
two ends of a sign edge have opposite directions.

Conversely identify twins with equal closed neighborhoods.
On representatives the inclusion and incomparability
tests are unchanged. Interpret a proper two-coloring
of the sign graph as outgoing and incoming. On an
edge use the prescription of an end that has a
neighbor missing the other end. At least one qualifies,
and if both qualify they agree, since the edge then
belongs to $B(J)$. In an induced path on three sites the
middle site qualifies at both edges, so the path cannot
be directed. In a cyclic triangle
$u\to v\to w\to u$ choose $u$ with minimum closed
neighborhood size on it. Both $v,w$ have neighbors
missing $u$, since the neighborhoods are distinct.
Thus $v$ prescribes incoming on $uv$ and $w$
outgoing on $wu$. Whichever end qualifies on $vw$ would
force $w\to v$, a contradiction. Restore twins in linear
order. The chain assertion follows by the two colors.
In a clique tree of a chordal graph, containment of
maximal clique occurrences is equivalent to closed
neighborhood containment, by maximality. Indeed every
maximal clique containing $u$ also contains $v$ if
$N[u]\subseteq N[v]$. Conversely each neighbor of $u$
shares a maximal clique with $u$.
\end{proof}

By Gallai's list in~\cite[Definition~4.16 and
Theorem~4.17]{JK}, a vertex-minimal obstruction to
comparability of order greater than $16$ that is
chordal has an induced path
\[
                         \ell,b_1,\ldots,b_m,r
\]
and one or two centers $L,R$, adjacent if distinct,
seeing all internal vertices. The center $L$ misses
$\ell$ and $R$ misses $r$. When $L=R$, $m$ is even.
Otherwise each center sees the opposite terminal
and $m$ is odd. Indeed odd holes fail chordality,
the two nonadjacent centers in the remaining sparse
case give a four-cycle with nonconsecutive internal
positions, and the long complementary families
contain the complement of two independent edges on
their path. The edges $b_i b_{i+1}$ are sign edges by their
flanks. For $Lb_1$ the witnesses are $\ell,b_3$,
and for $Rb_m$ they are $r,b_{m-2}$. The terminals
witness $LR$ when the centers differ. Thus $B(J)$
contains the following odd cycle (the first vertex
is repeated).
\begin{equation}\label{dt:cycle}
 \begin{array}{lll}
 L,b_1,\ldots,b_m,L       & L=R, & \text{length }m+1,\\
 L,b_1,\ldots,b_m,R,L     & L\ne R, & \text{length }m+2 .
 \end{array}
\end{equation}

\begin{lemma}[Testing a designated set]\label{dt:verify}
Given a set $E$ of $p$ possible buyers, with all vertices
outside $E$ protected, the joint problem on this domain has
deterministic $2^{o(p)}N^{O(1)}$ search
and a polynomial compression in $p+1$.
\end{lemma}
\begin{proof}
Put $H=G-E$. For $J\subseteq E$ write
$H+J=G[V(H)\cup J]$. Give each $u\in E$ a purchase bit
$x_u$ and a sign bit $s_u$. Compute the relation $R_J$
of sign assignments on $J$ extending to a proper two-coloring
of $B(H+J)$. Along with chordality require
\[
      \bigwedge_{u\in J}(x_u=0)\quad\Longrightarrow\quad
           (s_u)_{u\in J}\in R_J
           \qquad (J\subseteq E,\ |J|\le16).
\]
These constant-size truth tables are computable by
bipartite propagation. Necessity follows from
persistence. A small obstruction is detected directly.
In a long one consider the odd sign cycle above.
Between successive vertices of $E$ on the cycle
all internal vertices are protected. To witness
the signs of this segment include its two ends,
their immediate flanks, the path terminals and
centers and the first and last internal vertices.
At most $16$ members of $E$ are needed. Consequently for every segment $P$ from $a$ to $b$
we have $s_a\oplus s_b=|E(P)|\bmod2$. The xor of the left
sides is zero and the xor of the right sides is one
by~\eqref{dt:cycle}. With fewer than two eligible cycle
vertices the entire witness is already tested.

Introduce a pair of new variables for each sign
with exactly one bought. Charge a fixed offset
$p$ to the budget and place the pairs in a
disjoint universal test. The tables, the additional
bounded prohibitions and the eligible purchases
use $O(p+1)$ designated variables. Theorems~\ref{ori:batch}
and~\ref{ori:batchkernel} with one chordal test,
all other original vertices protected, give both
conclusions. Cap the original budget by $p$ first.
\end{proof}

\subsection{The two sizes of the exchange}\label{dt:scales}
We now allow positive purchase clauses of fixed width and
a set $D$ of decisions to preserve. The next lemma uses
a modulator $A$ to chordality alone. The private graph
need not yet have a transitive orientation.

\begin{lemma}[One joint repair]\label{dt:offer}
Given $A$ with $G-A$ chordal, put $t=k+|A|+|D|+2$.
For each $B\subseteq D$ let $p(B)$ be the minimum price
through $k$ of a repair satisfying the positive clauses
and meeting $D$ in $B$, with value $\infty$ if impossible.
\begin{enumerate}
\item At each fixed rate in $t$ we can deterministically
offer linear lists. For each $B$ of finite price, some list
contains a repair attaining $p(B)$ with trace $B$.
\item In polynomial time we can compute one set of size
$t^{O(1)}$ with that guarantee for every $B$.
\end{enumerate}
\end{lemma}

For search, a previous repair and one new vertex will
supply $|A|\le k+1$. In preprocessing use the polynomial
modulator of Jansen and Pilipczuk~\cite[Theorem~2]{JP},
rejecting if they rule out affordability. The distinction
between these two scales affects the selection of sites,
while the structural argument is the same.

For coverage fix a trace of finite price and a repair
$X$ attaining this price. We use
\emph{small} to mean $O_\epsilon(t)$ in search and
$t^{O(1)}$ in preprocessing. There are a fixed
number of successive choices of small sets except
for a shrinking argument with an explicit total rate.
\begin{itemize}
\item For bounded positive clauses use
Lemma~\ref{S:lem:positive}. For outputs each enabled
by one of polynomially many bounded-degree nonzero
tests, sum their squares over the rationals per
output. If only a small number of outputs is active,
use Lemma~\ref{S:lem:basis}. Use level one for a
single polynomial offer in both lemmas. Individual
survivals are tested by~\eqref{ori:rootpoly}.
\item For small collections of first choices on
bounded guards use Corollary~\ref{val:first} and
Lemma~\ref{ori:boundedmenu}. In search this gives
constant-size menus, with constants depending on
earlier rates. In preprocessing retain a basis of
the coefficient rows of the guard polynomials in
order per list. The first nonzero row must be kept.
Use one-hot flags. A reference to a chosen entry
uses its own flag, irrespective of menu size.
\item For filtering and shared path lengths use
Lemmas~\ref{ori:filter} and~\ref{filt:paths}. In polynomial
mode apply Corollary~\ref{filt:pre}. The guards are products
of Boolean literals and evaluations of~\eqref{ori:rootpoly}.
The polynomial bound on the number of variables gives a
polynomial dimension at the fixed guard degree.
The weighted bases of the coefficient rows suffice here.

\end{itemize}
For a bounded demand conditional on a bounded number
of flags, add their mismatch literals to the demand,
using names for both signs. The true signs together
with $X$ hit the resulting family. Retain an offered
subhitter, restoring the original sign choices in
the analysis. This reserves only a small set of
actual purchases. To keep a chosen witness observe
its actual status. No false choice need certify
a solution. The final test of Lemma~\ref{dt:verify}
uses the original graph.
\section{Small public traces}\label{dt:prepare}

Add $D$ to the starting modulator $A$. We seek a
public set $P$ containing $A$ and covered by a small
number $q$ of cliques, counting singletons. Write
$H=G-P$ for the raw private graph. At an intermediate
step the same letters refer to the current partition.
For $d=128$ we want the following properties.
\begin{enumerate}
\item Each private component has its retained public
neighbors covered by at most three cliques.
\item The graph $H+J=G[V(H)\cup J]$ is valid for
every $J\subseteq P-X$ with $|J|\le d$.
\end{enumerate}
The second statement includes $J=\varnothing$.
No private purchase has yet been removed from $H$.
We obtain the first property by hitting subtrees, and the
second in two stages. First exclude holes and then exclude
odd cycles of sign edges on the small extensions. At the
start we use only that $G-A$ is chordal.

\paragraph{Contacts.}
Use a clique forest of the chordal graph $G-A$.
The nodes whose bags meet any connected set form a
subtree. For each two nonadjacent members of $A$
take the subtrees of connected private sets touching
both, guarded by the survival of the pair. At most
$k+|A|$ active subtrees can be disjoint. At most
$k$ contain a purchased vertex of the connected set.
An intact one supplies an induced path between its
ends. In a perfect elimination order of $G-X$ the
earliest vertex of the path is an end. Charge it to
that end. Two paths from disjoint subtrees cannot
charge the same end, for the two private neighbors
would be nonadjacent later neighbors.

Use one item per nonadjacent pair $u,v\in A$, with guard
$g_X(\alpha_u)g_X(\alpha_v)\ne0$. Apply Lemma~\ref{ori:filter}.
For the proposed set of eligible pairs
greedily take a subtree with deepest top and mark
that top, ignoring subtrees already met. These
chosen subtrees are disjoint since a later one
meeting an earlier one includes its top. The oracle
is polynomial. To ask for a subtree in an unmarked
descendant region use just private vertices whose
entire occurrence subtrees lie there, and check
for a connected component touching both ends.
Scanning in order of decreasing depth implements
the rule. A packing larger than $H_0(k+|A|+1)$
gives the required weights by assigning each pair its
fraction of the chosen subtrees. For any intended repair
the active fraction is at most
$(k+|A|)/(H_0(k+|A|+1))\le1/H_0$, where $H_0$ is the
prescribed constant or polynomial factor. Otherwise the marks hit all eligible
subtrees. Include branch nodes of the marked hull
in each tree. Promote all sites of marked bags
to $P$.

The old public neighbors retained at a remaining
component are a clique, by the piercing. Each
component of the tree off the marks borders at
most two marks. Every promoted vertex touching a
remaining component therefore occurs in one of
its bordering bags. The contact bound follows,
and persists upon further marking with branch
closure in the same original trees.

\paragraph{A packing on bags.}
First enforce the second property for chordality.
At each round use all proposed public sets $J$
of size at most $d$, with guard
$\prod_{v\in J}g_X(\alpha_v)$. On an eligible
proposal consider every hole in $H+J$. It may
use just a subset of $J$. For an unmarked bag $B$ give its
name a length $x_B$. Define
\[
      x(v)=\sum_{B\ni v}x_B\quad (v\in V(H)),\qquad
      x(v)=0\quad(v\in J).
\]
For every hole $Z$ in $H+J$ of a selected proposal require
\begin{equation}\label{dt:baglen}
             \sum_{v\in Z}x(v)=
             \sum_{B}|B\cap Z\cap V(H)|\,x_B\ \ge1.
\end{equation}
Bags retain their original identities throughout the
construction. A vertex still private occurs in no marked bag.

This is Lemma~\ref{filt:paths} with shared names. In each
proposal guess a pivot and two of its nonadjacent neighbors.
Route between them avoiding the pivot and its other neighbors.
Charge each visited private vertex by its bag list and put the
pivot's charge in series. A shortest path in the support of
any such route gives a hole without increasing any multiplicity.
Conversely each hole supplies a choice of pivot and route.
For an active proposal every route must meet $X$ privately.
Choose one containing bag per private purchase. These at most
$k$ bag names hit all active paths simultaneously. An all-public
failure has no charge and forces the proposal to be inactive.
The length lemma and its polynomial version now give the
required small total length.

A hole has at most $d+1$ private runs and meets each bag in
at most two sites. For a run $R$ let $T(R)$ consist of the
bags meeting it. By~\eqref{dt:baglen},
\[
            1\le 2\sum_R\sum_{B\in T(R)}x_B .
\]
Thus some run subtree has length at least $1/(2(d+1))$.

In postorder
accumulate the lengths returned by the children
plus the node's own length. Mark a node when
the total reaches this threshold and pass zero
upwards there. This uses only a small number
of marks and every remaining open tree component
has smaller total length. Promote the marked
bags with branch closure. After $d+1$ rounds
no hole with at most $d$ final public positions
survives on the raw private ground with the
retained public vertices. Indeed, if a final hole $Z$ were present, the
proposal $J_j=Z\cap P_j$ at the start of round $j$ would
always be active. At least one private site on $Z$ lies
in a newly marked bag, so $|J_{j+1}|\ge |J_j|+1$ each
time. This contradicts $|Z\cap P|\le d$.

\paragraph{The sign obstruction.}
Now repeat for another $d+1$ rounds, this time
covering the comparability failures on the same
kind of proposals. An eligible proposal inducing
a nonchordal graph can be discarded here, since
it cannot survive at the intended point. The
previous property persists under promotions,
by restricting a proposal to its earlier public
sites. Enumerate obstructions on at most $16$
vertices and the center and terminal choices
of Section~\ref{dt:sign}. For a long obstruction
guess the path length and require the corresponding
parity, center adjacencies and terminal roles.
Exclude centers from the path and reserve the
terminals for their specified positions. Use
successive pairs of path vertices as states,
requiring each turn to be an induced two-edge
path. In a chordal graph the resulting walk is
induced. A shortest chord would give a triangle
at a turn or a hole, and a first repetition
would give a reversal, triangle or such a chord.
In the layered graph charge exactly the new vertex
on each transition, the first two vertices on entry, and
the centers once on a mandatory arc. This implements the
same path calculation. Bounded obstructions use one path
charging their vertices individually.
The two forms being packed really are forbidden
by their odd sign cycles.

There are at most $d+16$ private runs and singleton
parts, and a bag meets at most $16$ witness
vertices. The threshold $1/(16(d+16))$ suffices
in the same postorder argument. All guard families
have bounded degree and all rounds have fixed
arity. The two desired properties follow.
For each final raw component impose also a
binary purchase clause on any two nonadjacent
members of $A$ touching it. The contact argument
shows that the old solution meets these clauses.
They guarantee the three-clique bound even on
other masks used in the restoration proof.
Include a mandatory positive clause for every
$J$ of size at most $d$ on which $H+J$ fails
either test, rejecting an empty clause. Thereafter
we use these clauses even on masks other than
the one used for coverage.
\section{Keeping only a small public graph}\label{dt:short}

The number of cliques covering $P$ is small but their
union may still contain most of the graph. We need
a bound on the number of \emph{vertices}. In this
section we drop some public vertices from the test
graph, with the obligation to restore them as survivors.
The private graph $H$ does not change. Write
$s=k+q+|D|+2$. The reduction will use two facts
about the same records. A remaining obstruction has a record
at each of its unsampled public sites
(Lemma~\ref{dt:retain}). Few sites can have such a record
for a suitable sample (Lemma~\ref{dt:prefixes}).

\subsection{Records of a possible failure}\label{dt:records}
Fix a set $S$ of public vertices to be kept, called
the sample. At each $x\in P-S$ test the following
roles on the raw graph. A record names a bounded
set $A$ of vertices, including $x$, and specifies their
roles along the indicated paths. For deletion $X$ the
ordinary guard is
\begin{equation}\label{dt:guard}
              A\cap X=\emptyset\quad\Longleftrightarrow\quad
                      \prod_{a\in A}g_X(\alpha_a)\ne0 .
\end{equation}
A record is \emph{active} if this guard holds. The
preprocessing variant in Section~\ref{dt:shrink} will omit
$x$ from the product when testing restoration of $x$ alone. On each specified path name all its
public positions, the initial four steps from the
tested position or terminal, and the next two steps
after each public position, stopping at the end of
the specified part. In particular name the immediate
neighbors $u,v$ of an internal $x$. Name any centers
and terminals used in the test. Require centers
of the long obstruction to be public. All unnamed positions
are private. We require the prescribed incidences
and the raw validity test on the named public trace.
In tests of a missing adjacency the two vertices
must be distinct. Use also the reflected tests. On an arm,
a numbered public position counts only public vertices
after the origin of the arm. A numbered step counts edges.
For the long comparability obstruction use the notation
of~\eqref{dt:cycle}.
\begin{enumerate}
\item \emph{Hole.} Take an induced segment from the
eighth further public position on one side of $x$
to the eighth on the other. Reject this record if
some sample vertex sees $u,v$ and misses the sixth
public position on at least one side.
\item \emph{Internal path vertex.} At $x=b_i$ take eight further public
internal positions in each direction when available.
Reject if a sample vertex sees $u,v$ and misses
both sixth positions. Near the left end, with
fewer than eight further public internal positions
to the left, take the whole path back to $\ell$,
with $L$ in its prescribed role, and go through
the eighth on the right. Reject if a sample vertex
sees $u,v,L$ and misses the sixth on the right.
\item \emph{Terminal.} At $x=\ell$ use the terminals, centers and
first three internal positions at both ends.
Reject if a sample vertex sees $b_1$, misses
$b_2,L$ and also sees $R$ when $L\ne R$.
\item \emph{Center.} At $x=L$ use two wings, from the terminals
through the seventh public internal site on each
side. Use the prescribed center incidences and
require each wing to be anticomplete to the named path
positions of the other. Reject if a sample vertex
missing $\ell$, and missing $r$ too when $L=R$,
touches both portions from the first to the sixth
public internal position of the respective wing.
Here require also the raw validity tests after
adding any set of at most six further sample vertices
to the trace. The two wings are allowed to meet
at unnamed positions in this test.
\end{enumerate}
All public traces used here have size below $128$.
For a fixed sample $S$ and the specified data,
\emph{success} means that some choice of the unnamed
private interiors passes these tests on the raw graph.
Thus success can be tested before knowing $X$. The guard
in~\eqref{dt:guard} refers only to named sites. In
particular, an active successful record can use interior
sites that were bought.

\paragraph{Finding records.}
For a single segment use the last-two-vertices
calculation of Section~\ref{dt:prepare} in the
chordal raw trace. For the two wings we must also
ensure that no sample vertex as in the fourth
test touches both specified portions. Guess
the bounded named portions first, including
short intervening runs in their entirety. For
a remaining gap between nonadjacent named
positions use private vertices with the prescribed
center incidences. Forbid other named sites,
nonconsecutive contacts with named sites on
the wing and all contacts to the named part of
the other wing. Allow the required incidences
with the gap endpoints. The named adjacent steps
at the ends enforce induced turns. Shortest
connections in the allowed induced graph suffice,
since the whole wing is then induced by chordality.

In a clique tree of the allowed graph, every
edge of the route between the two endpoint
subtrees must be crossed by a private occurrence
subtree. One such choice per edge suffices since
consecutive chosen vertices meet in a bag.
Inside a portion tested for sample contacts,
consider the sets of neighbors of possible
crossing vertices in the specified sample
subset. At most two distinct inclusion-minimal
sets occur per tree edge. Otherwise three
incomparable rows have at most six witnessing
sample sites and give a sign triangle in the
crossing clique, contradicting the extra raw
tests. Use one possible vertex per minimal set
and treat the named positions as fixed choices.
The first and sixth positions were named, so
a gap lies wholly inside or outside the tested portion.
For an edge $e$ on a route let $U_e^0,U_e^1$ be the two
possible inclusion-minimal neighbor sets of a crossing vertex,
repeating a singleton choice if necessary. Use one
variable $z_e$ selecting the set. For choices on routes
of opposite wings impose
\[
     (z_e\ne i)\lor(z_f\ne j)
            \qquad\text{whenever }U_e^i\cap U_f^j\ne\emptyset .
\]
Use unit clauses against fixed witnesses, rejecting a
conflict between two fixed choices. This is 2-SAT. A valid pair of wings gives a choice
by passing to minimal sets, and a satisfying
assignment gives paths by shortening in the
chosen supports. Thus we can enumerate the
bounded guards in polynomial time.

\begin{lemma}[Retention of an obstruction]\label{dt:retain}
On any mask keeping the sample and meeting the
mandatory clauses, if there is a failure then
there is one all of whose public vertices outside
$S$ have active successful records.
\end{lemma}
\begin{proof}
Minimize the number of public vertices outside $S$,
first among holes if there are any, otherwise among
vertex-minimal comparability failures. Each chosen
obstruction has more than $128$ public sites by the
mandatory clauses. For an unsampled public position
$x$ use the actual portions of this obstruction for its
record. All named sites survive. The extra validity tests
also pass, since even after adding the indicated samples
the public trace has size at most $128$.

\step{A hole}
A sampled substitute
seeing both neighbors of $x$ is off this induced
cycle. If it misses the specified further site,
the complementary route has a nonempty gap of
nonneighbors between contacts. This gap and the
substitute give a hole omitting $x$, a contradiction.

\step{The path and its terminals}
Otherwise the graph is chordal. The chosen failure
has the long
form of Section~\ref{dt:sign}. Its centers are
public since a private center sees at most six
public path positions by the three contact cliques.
We use repeatedly that an off-path vertex has
consecutive contacts on an induced path in a
chordal graph.

For an internal $x$ a sampled substitute is off
the path since it sees both its neighbors. In the
middle splice through it and shorten between the
two eighth positions. The missed sixth positions
remain internal on this path, with unchanged outer
flanks. The old and new segments force the same
sign parity between those sixth positions. Indeed
both chains with their flanks occur in a single valid
small trace. In its bipartite sign graph, two sign
walks $P,P'$ with the same ends $a,b$ satisfy
\begin{equation}\label{dt:same}
      |E(P)|\equiv s_a\oplus s_b\equiv |E(P')|\pmod 2 .
\end{equation}
Here the signs are read from one coloring of that trace.
The flanks witness the sign edges at the ends of both walks. Near an end start at $\ell$.
The first internal position after shortening is
$b_1$ or the substitute. It sees $L$ and misses
the far sixth position. The edge to $L$ is still
a sign edge witnessed by $\ell$ and that sixth
position. Compare parities from $L$ to the sixth
position as before. In either case there would
be an odd sign walk omitting $x$. A substitute at
$\ell$ supplies the witnesses for $Lb_1,b_1b_2$
and, when applicable, $LR$. These are all uses
of $\ell$ in the contradiction.

\step{A center}
At $L$ a sampled $y$ meeting both specified
portions is off the path and sees both sixth
positions. At its first internal contact $b_i$
the edge $yb_i$ is a sign edge witnessed by
the preceding position and the far sixth
position. If $y$ misses $r$, use its last
contact $b_j$ in the same way. Otherwise the
centers differ and $yR$ is a sign edge witnessed
by the two terminals. The chain through $y$
between $b_i,b_j$, or through $y,R$ between
$b_i,b_m$, has the parity of the original
route through the wings and centers by~\eqref{dt:same}. Both
are in a small trace, with the seventh positions
supplying the flanks. We obtain an odd closed walk of sign edges
without $L$. Each contradiction uses only the
old obstruction minus the tested vertex and
the sample. By heredity it gives a smaller
failure in the chosen measure. This proves
the lemma.
\end{proof}

\subsection{Counting the vertices that need records}\label{dt:count}
For a fixed repair $X$ write $W=P\setminus X$. For a sample
$S\subseteq W$ let $R_X(S)$ be the set of $x\in W\setminus S$
having an active successful record. For an ordered list $L$
write $\operatorname{pre}_S(L)$ for the prefix strictly before
its first member of $S$, or the whole list if none is present.

\begin{lemma}[Prefixes covering the recorded vertices]\label{dt:prefixes}
For each $X$ there is a family $\mathcal L_X$ of $O(q+k)$
lists of distinct vertices of $W$, fixed independently of $S$,
such that simultaneously for every $S\subseteq W$,
\[
             R_X(S)\subseteq\bigcup_{L\in\mathcal L_X}
                                          \operatorname{pre}_S(L).
\]
\end{lemma}
\begin{proof}
Work on the old valid survivor. Give each surviving public covering clique
a home in its clique forest. We put in a few more
marks to account for the fact that an unnamed path
vertex in a record might have been bought.

For every bought private $z$ in a raw component $C$
let $B=N(C)\cap W$. The graph $C+B$
is chordal, since $B$ is covered by three cliques
and a hole would use at most six public sites.
For each of these cliques having a member missing
$z$ let $U$ be the component outside $N[z]$ in
$C+B$ containing the misses of this clique.
Its neighborhood is a clique. All its neighbors
see $z$, and two nonadjacent ones would close a
hole through $U$ and $z$. Mark a bag in the old
survivor containing the surviving part of this
neighborhood when nonempty. Close the marks
under branching. There are $O(q+k)$ marks in all.

Let $T_v$ be the occurrence subtree of a survivor $v$
and let $M$ be the mark set just constructed. Within either
color of the old sign graph the public occurrence subtrees
are disjoint or nested. Indeed if they meet, the corresponding
vertices lie in a clique, and equal colors force neighborhood
containment in one direction by Lemma~\ref{dt:criterion}.
Their nonempty sets of marks are therefore laminar,
giving $O(q+k)$ distinct sets. Within a class of
equal color and mark set the subtrees form an
inclusion chain. Use its two orders as lists.
Thus the class key is $(s_v,M\cap T_v)$ for a proper
sign coloring $s$. Every public survivor has its home mark,
so the second coordinate is nonempty. Order each class
by inclusion with fixed ties and take this list and its
reverse. If $x\in R_X(S)$ missed both prefixes of its
class we would have sampled $z_-,z_+$ of that class with
\[
          T_{z_-}\subseteq T_x\subseteq T_{z_+}.
\]
We rule this out in each possible role of $x$.

\step{Internal positions, including on a hole}
Put $y=z_+$. It sees both immediate neighbors
and meets the near-end center if present. We show
it misses the sixth position on every long arm.
Otherwise it sees the intervening path by chordality
of the small trace including $y$. It cannot itself
be a path position since it sees the two nonadjacent
neighbors of $x$ and dominates $x$ on the survivor.

If the arm through that sixth position survives,
take the median of the home marks of its first,
third and fifth further public sites. This is a
mark in the third site's subtree. Indeed the
occurrence unions on the two sides of the third
site are disjoint, and its subtree meets both,
so the projection of its home to the route between
the other two homes lies in the subtree. That
part of the route is covered by $y$, since the
first and fifth miss the third and both meet $y$.
The mark is missed by $x$, contradicting equality
of the mark sets.

Otherwise the first bought site $z$ is private.
The preceding public position, possibly $x$, misses
$z$ by the named initial steps and successors.
The path from it to the predecessor $e$ of $z$
lies outside $N[z]$ until $e$. Both $e$ and $y$
see that component and $z$. The extra mark for
this break lies in both their subtrees and is
missed by $x$, since $e$ is already too far along
the induced arm. This is the same contradiction.
In the near-end case $y$ cannot be the center,
which sees the far sixth position. Thus such a
sampled superset would reject the record.

\step{Centers and terminals}
For the portion of a wing from its first to its
sixth public internal site, the same median mark
on an intact portion belongs to the center and
an internal site. At the first break after the
first public position use instead the mark for
that break, in the center and the predecessor.
Since $T_{z_-}$ and $T_L$ contain the same marks
when $x=L$, the site $z_-$ touches both portions and misses the indicated
terminals. It cannot coincide with the contact
on either wing, since a sampled path vertex is
public, hence named and avoided on the other
wing. This rejects the center record.

Finally take $x=\ell$. The named
positions witness the sign edges $Lb_1,b_1b_2$
and also $LR$ if applicable. If $z_+$ misses $L$,
it sees $b_1$ and the required $R$ by containment.
It cannot see $b_2$, since then $Lb_2$ has
witnesses $z_+,b_m$ giving a sign triangle on
$L,b_1,b_2$. It cannot equal $b_2$ either.
Thus it rejects the record. If $z_+$ meets $L$,
their subtrees are incomparable. The first contains
$\ell$'s subtree disjoint from $L$ and misses the
public home mark of $L$. Hence $z_+$ and $\ell$
have the color of $b_1$, opposite $L$. By nesting,
$b_1$'s subtree contains $\ell$'s, since $b_1$
meets $L$. The same holds for $R$ when distinct.
Now $z_-$ sees the required sites and misses
$b_2,L$ by containment. Again the test rejects.
The reflected roles exchange the two ends. This proves the
prefix inclusion.
\end{proof}

\subsection{Two ways to shorten the public part}\label{dt:shrink}
Maintain the bounded positive clauses, including
the mandatory small traces and any additional
requirements. A dropped name is always counted
as surviving in these clauses. Keep all prescribed
observations. On a covering choice the old optimum
will still work, and any repair obeying the clauses
in the smaller graph will lift by restoring the
dropped names.

\paragraph{Search.}
Write the current public order as $sf$ and stop
at a large fixed threshold on $f$. For a large
fixed integer $b$ take a dyadic density
$\rho=\Theta(f^{-1/b})$ and enumerate four-wise
independent samples on these names. This uses
$O(\log(sf+2))$ bits by cubic evaluation over a
binary field with sufficiently many elements,
keeping a prescribed fraction of its values.
For a prefix of length $\ell$, let $Z$ count the sampled
members and put $\mu=\rho\ell$. Four-wise independence gives
the same fourth moment as full independence. For $\mu\ge1$,
\[
  \Pr[Z=0]\le\frac{\mathbb E(Z-\mu)^4}{\mu^4}
             \le\frac{\mu+3\mu^2}{\mu^4}\le\frac4{\mu^2}.
\]
The middle bound counts the terms with one index repeated
four times and with two pairs of equal indices. Summing
$\min\{1,4/(\rho\ell)^2\}$ gives $O(1/\rho)$ expected
initial misses per list of Lemma~\ref{dt:prefixes}. Some sample
has total initial misses $O(s/\rho)$, size
$O(sf\rho)$ and at most $O(k\rho)$ buyers by
Markov's inequality. Guess those sampled buyers
and remove them from the sample to obtain $S$.
The cost is $O(sf^{-1/b}\log(2+f))$ bits, by
the binomial bound and $k\le s$. All sampled
survivors are protected on this branch.

For $x\in P\setminus S$ let $\mathcal A_x$ be the supports
of its successful records for this sample on the raw graph. Use
Lemma~\ref{S:lem:basis} with
\[
        p_x=\sum_{A\in\mathcal A_x}
                     \left(\prod_{a\in A}g_X(\alpha_a)\right)^2 .
\]
Its support on the intended assignment is exactly $R_X(S)$,
of size $O(s/\rho)$ by the prefix bound. Take the offered
set containing this support. For every $x$ outside that offer and
$S$ require a hit on the named sites of each of
its successful records, including $x$. The old
solution hits these clauses. Get an offer
retaining a subhitter in $X$ of all accumulated
clauses. Keep in $P$ just the sample, the
record offer, the public members of the hit
offer and the observations. When restoring the
dropped vertices a failure would give one
entirely on the retained ground by
Lemma~\ref{dt:retain}. Indeed no dropped vertex
can have an active record by the new clauses.
The restriction of $X$ still satisfies all the
clauses by the retained subhitter. Thus no payment
of $X$ was lost, since otherwise lifting would
improve the original optimum. Protections from
previous rounds remain in force.

\step{Accounting across stages}
For the rates, bound all support degrees and
clause widths by a fixed $a$, and choose
$b>4a+6$ independently of the desired rate.
Use level $j=\max(1,\lfloor sf^{-1/b}\rfloor)$
in the two selections. With $K=O(sf^{1/b})$
the offered order is at most
$O(K(K/j)^a)=O(sf^{(2a+1)/b})$. Together with
the sample this makes the new ratio at most
$f^{1-1/(2b)}$ above a fixed threshold. Level
one has just one polynomial output. Otherwise
the logarithmic selection cost is
$O(sf^{-1/b}\log(2+f))$. These costs sum to
an arbitrarily small multiple of $s$ by increasing
the stopping threshold, since $\log f$ decreases
geometrically. For seeds, $\sum\log f=O_b(\log(N+2))$
and the other term is
$O_b(\log(s+2)\log\log(N+16))=o(s)+O_b(\log(N+2))$
by the product inequality. The polynomial work
on each resulting branch has an absolute exponent.

\paragraph{Preprocessing.}
Here we omit one vertex at a time. In the record
guard for $x$ do not test $x$ itself. Keep a
fixed named record if it succeeds on at least
half of a four-wise independent family of samples
of density between $1/(8(k+2))$ and $1/(4(k+2))$.
Count $x$ in a sample as a failure of that trial.
The family has polynomial size. The named trace
and positions are fixed for this count but the
unnamed interiors may vary.

For any affordable valid mask only polynomially
many $x$ have a kept record with its other names
surviving. There are at most $k$ bought ones.
For each unbought such $x$ the record succeeds
on samples avoiding all purchases and $x$ with
probability at least $1/4$ by the union bound.
On those trials use the prefix claim. The
unconditional expected prefix sum on the fixed
lists is $O(s(k+2))$, which bounds also its
expectation with the avoidance indicator.
In particular, let $A_X$ count the unbought vertices
having a frequently successful record with all other
named sites present. With $S$ now the random sample,
\[
 \tfrac14 A_X\le
 \mathbb E\!\left[[S\cap X=\emptyset]\,|R_X(S)|\right]
       \le O(s(k+2)).
\]
Interpret the product as zero on samples meeting $X$.
Adding the at most $k$ purchased vertices preserves the
polynomial bound.

Conversely, if restoring $x$ alone creates a
failure while all mandatory clauses remain true,
choose a hole containing $x$, or a long minimal
sign obstruction containing it if there is no
hole. At $x$ this gives one fixed named record
succeeding on \emph{every} sample avoiding $x$
and the other purchases. A substitute would
already give a failure without $x$, by the proof
of Lemma~\ref{dt:retain}. These samples have
probability greater than one half.

Sum squares as above for the frequently successful
records, using $A\setminus\{x\}$ in place of $A$.
By Lemma~\ref{S:lem:basis} at level one retain one
polynomial set containing all possible active
$x$ for all affordable valid masks. Also keep
a polynomial offer for the positive clauses
and the prescribed observations. If a public
$x$ is outside these sets add the clause of
each kept record at $x$ with $x$ omitted, and
drop $x$. The clauses are satisfied by $X$.
If $X$ bought $x$, restoring it preserves all
previous clauses by the subhitter and cannot
cause a failure by the second fact. In the
reverse direction the new clauses prevent any
failure on restoration. This proves the invariant
for one omission. The selection bounds depend
only on $s$ and the fixed arities, so polynomially
many repetitions leave a polynomial public graph.
\section{Which private paths must stay broken?}\label{dt:gates}

We now have a small number of actual public vertices.
Keep all their statuses as in the old solution. Write
$W=P-X$. In a raw private component $C$ put
$N=N_G(C)\cap W$, covered by at most three cliques.
We have seen that $C+N$ is chordal. For two nonadjacent
contacts $u,v$ write $\phi_{uv}(Y)$ for the existence
of a path from $u$ to $v$ with interior in $Y\subseteq C$.
Here the argument of $\phi$ is the set \emph{kept}. Equivalently,
\[
  \phi_{uv}(Y)=1
    \quad\Longleftrightarrow\quad
    \exists Z\in\operatorname{cc}(G[Y])\quad u,v\in N_G(Z).
\]
Write $N_C(a)=N_G(a)\cap C$. Implication is a test over all
subsets $Y$, but two connectivity tests suffice.
\begin{equation}\label{dt:imply}
 \bigl(\phi_{uv}\Rightarrow\phi_{ab}\bigr)
  \quad\Longleftrightarrow\quad
  \phi_{uv}(C\setminus N_C(a))=\phi_{uv}(C\setminus N_C(b))=0.
\end{equation}
Every connected set witnessing the first predicate
must touch both other ends, and this suffices. Thus
one can group pairs with the same predicate in polynomial time.

In a clique tree of $C+N$, the gap of $u,v$ consists
of the tree edges on the route between their disjoint
subtrees. The predicate holds precisely when each
gap edge is crossed by a subtree of a member of $Y$.
If $\mathcal E(u,v)$ is this gap and $A_e$ the private
vertices present in both bags incident with tree edge $e$,
the formula is
\begin{equation}\label{dt:gap}
            \phi_{uv}(Y)=\bigwedge_{e\in\mathcal E(u,v)}
                                    [Y\cap A_e\ne\emptyset].
\end{equation}
Indeed consecutive crossing vertices meet in a bag,
the first meeting $u$ and the last meeting $v$.
Conversely a connected witness has to cover the gap.

\subsection{A test using two exterior paths}\label{dt:gateproof}
Fix two samples $S_1,S_2\subseteq W$. The algorithm
uses all possible contacts in $P$ and checks chordality
of $C+\{u,v\}$. For a pair passing this test make
a record with three independent public vertices,
possibly including ends, under the following conditions.
\begin{enumerate}
\item All three see every common neighbor of $u,v$
in $S_1$.
\item One may replace $u$ by itself or by a contact
in $S_2$ adjacent to $u$ and missing $v$, and
symmetrically for $v$. Require the resulting ends
to be distinct and nonadjacent. No such change,
including a simultaneous change, may strictly
weaken the predicate. That is, the old predicate
cannot imply the new one without the converse.
\end{enumerate}
A record is live when both ends and the three
witnesses survive.

\begin{lemma}[A sufficient test for chordality]\label{dt:gate}
Fix the surviving public set $W$ and samples $S_1,S_2\subseteq W$.
Assume that $H+J$ is chordal for all $J\subseteq W$ of size at
most $d$, for a fixed $d\ge5$, and that each $C+(N_G(C)\cap W)$ is chordal.
Suppose $(H-X)+W$ is chordal. Then $(H-Y)+W$ is chordal
provided that for every component $C$ of $H$ and every live
record for it,
\[
             \phi_{uv}(C\setminus Y)=1
                  \quad\Longrightarrow\quad
             \phi_{uv}(C\setminus X)=1 .
\]
This statement requires neither the orientation test nor
optimality of the private purchases.
\end{lemma}
\begin{proof}
Change the raw components one at a time and consider
the first failure. Write $C_0,C_1$ for the retained
parts before and after changing the current component.
Let $K$ be the fixed surviving graph outside it, so
$K+C_0$ is chordal. Start at $N+C_1$ and insert the
components of $K-N$ one at a time. Let $U$ be the
first insertion creating a hole and $D_1$ the graph
just before it. Write $D_0$ for the same graph with
$C_0$ in place of $C_1$. Put $B=N_K(U)\subseteq N$.

\step{A clique separating the two sides}
A run on the hole outside $B\cup U$ joins nonadjacent
$x,y\in B$ in $D_1$ with interior avoiding $B$.
Such a run exists since $B+U$ and $D_1$ are chordal.
In $D_0$ every component outside $B$ has a clique of
neighbors in $B$, since otherwise two shortest paths
through it and $U$ give a hole. An inclusion-minimal
$x,y$-separator $S$ in $B$ therefore still separates
in $D_0$, by shortcutting excursions. It is a clique,
possibly empty, since $B$ induces a chordal graph. Each of the two sides of $B-S$
contains a representative $x',y'$ complete to $S$.
Indeed minimality gives contact with each member
of $S$. Use Helly on the occurrence union of the
side and the subtrees of the members of $S$.

\step{The exterior and interior paths}
An induced path avoiding $S$ with ends complete
to $S$ in a chordal graph is complete to $S$
throughout, since any gap would close a hole.
Apply this observation twice.
\begin{enumerate}
\item Join $x',y'$ by a shortest path through $U$
in $D_0+U$. Close it by a shortest path through
the raw $C$. They give an induced hole since $C$
and $U$ are anticomplete. Thus the first path has
more than $d$ public vertices by the small-extension
hypothesis. Indeed the other path uses only raw private
sites internally. Taking alternate public vertices on
the first path supplies three independent public vertices
complete to $S$.
\item Join the same ends by a shortest path in
$D_1-S$, possible via $x,y$ and the initial run.
It is complete to $S$. Since the ends are separated
in $D_0-S$, some run through $C_1$ joins distinct
components of $D_0-S$. Both ends of this run are
in $N-S$ and complete to $S$.
\end{enumerate}

\step{A live record with a new connection}
Let $F,F'$ be their respective components of $N-S$.
In the clique tree of $C+N$ take the shortest bridge
between the disjoint occurrence unions of $F,F'$.
Choose $u,v$ from the respective sides at the two
ends of this bridge. Every member of $S$ covers the
bridge, since it meets both sides. The gap of $u,v$
is contained in the gap of every pair from opposite
sides. By~\eqref{dt:gap} every opposite-side predicate
implies $\phi_{uv}$. Thus $\phi_{uv}$ holds on $C_1$ but was false
on $C_0$ by separation in $D_0-S$. Its common public
neighbors in $W$ are exactly $S$. Another in $N$
would join the sides, and one outside $N$ would
give a hole through raw $C$ on just three public
vertices. The three independent vertices pass the
first test. Any permitted replacement stays on
the same sides, so its predicate implies
$\phi_{uv}$. Hence the second test passes too.
This reopened live record is a contradiction.
\end{proof}

\subsection{How many different predicates?}\label{dt:rectangles}
In preprocessing just keep every pair passing the
raw test $H+\{u,v\}$. For nonadjacent ends at
most one raw component can touch both, since two
would give a hole on two public sites. Thus there
are polynomially many pairs, sufficient by
Lemma~\ref{dt:gate}. In search we need a linear
bound.

Group equal predicates in each $C$. Let $T_\phi$
be the set of common private neighbors of the
ends, determined by the predicate on singletons.
Call the predicate simple if deleting $T_\phi$
breaks it. In this case it is exactly the disjunction
of survival of the members of $T_\phi$. We count
all nonsimple live predicates and those simple
live ones still true on $C-X$.

We may enumerate two independent samples at any
sufficiently small fixed density $\rho$ from the
now linear public ground. For coverage take subsets
of $W$ by independent coins. The expected square
of the number of entries through the first sample
in any fixed list, counting all entries if missed,
is $O(1/\rho^2)$ by the geometric tail. By Markov
we may bound the sample size by $O(\rho |P|+1)$
simultaneously with a constant multiple of each
of the total bounds below. Enumerating all such
subsets costs an arbitrarily small rate by choosing
$\rho$ after the preceding constants.

Partition $N$ into at most three cliques. For a
pair of classes take a route between bags containing
them in $C+N$. On the route the occurrences are
prefixes and suffixes. Nonadjacency is disjointness
of the two portions, by projection onto the route.
Consider a product of subsets of the two classes
in which every cross pair is nonadjacent. Call
this a rectangle. Fix the rectangle before sampling
$S_2$. Order each side by decreasing reach toward
the opposite end. For any pair passing the second
test move each end beyond its first sample to
that sample. The gap only shrinks, so the predicate
can only weaken. By the test it is unchanged.
Write $p_L,p_R$ for the two prefix sizes, each through
its first sample. For the number $Z$ of distinct predicates
passing the second test in a fixed rectangle this gives
\[
       Z\le p_Lp_R,\qquad
       \mathbb E Z\le\sqrt{\mathbb E p_L^2\,\mathbb E p_R^2}
                     =O(\rho^{-2}).
\]
Separate rectangles need no independence. We only require
that their definition precede the draw of $S_2$.

\paragraph{Unbroken connections.}
In the true survivor mark a home per public clique
and the branch nodes of their hull. A true gap
of a live pair connected through $C-X$ lies between
the homes of the endpoints. Each gap edge is covered
by a private crossing vertex. Thus that edge determines
the raw component $C$ uniquely, since different raw
components are anticomplete. Select the hull edges
incident to marks. A remaining gap is strictly inside
a corridor between successive marks $l,r$. Its left
end occurs at $l$ and misses $r$, and conversely at
the right. List all such left names in decreasing
order of reach toward $r$, and symmetrically on the
right.

Suppose a sampled left name in $S_1$ reaches the
first bag of the right end of the gap, and a sampled
right name reaches the last bag of the left end.
Both sampled names are common neighbors of the
ends. Their intersection is strictly internal to
the corridor, possibly with attached unmarked
branches, since each misses one border. By Helly
every one of the three independent witnesses in
the first test reaches the intersection, so must
pass a border on its way to a marked home. Two
border cliques cannot contain three independent
vertices. Thus at least one of the sampled reaches
is absent. Select the edges just after the reaches
of the respective prefixes through their first
sample. On a side missing the crossing sample,
either the actual end is in this prefix or the
first sampled entry reaches at least as far and
stops before the other end. The gap is hit.
Altogether $O(q/\rho)$ edges suffice on a covering
first sample. At each selected edge take the public
subtrees strictly on opposite sides, intersected
with each pair of the local contact classes of
its private owner. This gives constantly many
rectangles per edge, fixed before $S_2$.

\paragraph{Broken nonsimple connections.}
On the route in the raw $C+N$, some gap edge
has all private crossing vertices bought.
One of them is outside $T_\phi$, since otherwise
removing $T_\phi$ would break the predicate.
This vertex cannot cross the entire gap and
hence its first or last crossing edge on the
route is in the gap. Each bought vertex gives
at most two such extremes per route, with at
most three routes in its component. Opposite
sides of these edges again give rectangles.
Their total number is $O(k)$.

\paragraph{From the count to a list.}
Fix $S_1$ with $O(q/\rho)$ selected edges and a small
sample size, as above. Together with the $O(k)$ edges for
broken nonsimple connections this gives $O(q/\rho+k)$
rectangles. Conditional on $S_1$ the expected number of
counted classes is
\[
                         O(q/\rho^3+k/\rho^2).
\]
Markov's inequality gives a covering choice of $S_2$ with
both its size and this count within a constant factor of
their bounds. The same argument for $c$ contact cliques
uses at most $\binom c2$ routes per component, so the
bounds persist for any fixed $c$.

Give each class a token $\tau_\phi$. For each record with
public guard set $A$ (the ends and three witnesses) add
the following positive clauses.
\[
     \begin{cases}
        A\cup\{\tau_\phi\},&\phi\text{ nonsimple},\\
        A\cup\{\tau_\phi,z\}\quad(z\in T_\phi),&\phi\text{ simple}.
     \end{cases}
\]
The old purchases together with the counted tokens hit
these clauses. Apply Lemma~\ref{S:lem:positive}.
Every live nonsimple class is retained since
its token is a sole hit. A live simple predicate true on
the old survivor also has a sole token hit, using a surviving
$z\in T_\phi$. For a broken simple
class every common neighbor must stay paid
and is retained, since its token was omitted.
For a retained class we can use one actual
endpoint pair giving that predicate. The
algorithm never guesses the old clique tree
or the rectangles.

\paragraph{From pairs to marked bags.}
In $C+\{u,v\}$ the possible first private
vertices of an induced $u,v$ path form a clique.
Indeed they are the neighbors of $u$ touching
the component of $v$ outside $N[u]$. Two
nonadjacent ones would close a hole. The
converse follows by a shortest continuation.
The analogous last vertices also form a clique.
Call these the two gates. The predicate holds
precisely when the retained private graph connects
the two gates, allowing a common member. Mark a
bag containing each gate in the clique forest
of $H$. Keep a first surviving member of each
nonempty gate by the first-choice rule. For
empty gates keep all their members bought,
using the conditional positive demands.
For clarity, let $A_u,A_v$ be the two gates, with
chosen bags $a,b$. When both gates have survivors, their
connectivity is exactly that of the surviving parts of
$a,b$, since the bags are cliques. If either gate is empty
on the old survivor, its reserved purchases keep it empty.
Thus preserving the occupied bags and their component
partition suffices for all these tests.
\section{Signs on a private component}\label{dt:parity}

Choose a bit $s_u$ per surviving public vertex from
a coloring of the old sign graph. We first preserve
all sign requirements between public ends. For two
ends of equal color forbid a sign edge by a bounded
hit on each pair of witnesses of the two differences.
More explicitly, if $s_u=s_v$ and $uv\in E(G[W])$,
for every
\[
        a\in N_G[u]\setminus N_G[v],\qquad
        b\in N_G[v]\setminus N_G[u]
\]
impose a hit on $\{a,b\}$, conditional on the surviving
ends and their equal bits. Thus $uv$ cannot become a sign
edge after the change.

Call a public vertex $u$ rigid if it has two
nonadjacent neighbors and no surviving private
neighbor dominates it, where domination means
containment of its closed neighborhood on the
actual survivor.

\begin{lemma}[Rigidity of a minimum obstruction]\label{dt:rigid}
In a chordal replacement failing comparability,
take a minimal obstruction minimizing the number
of public vertices. Its centers and all its
public internal path positions are rigid.
\end{lemma}
\begin{proof}
The small traces force the long form. The centers
are public and see too many public path vertices
for a private dominator. A private dominator of
an internal $x$ sees both adjacent steps and the
required center at a near end. On a side with eight
further public internal positions it must miss
the sixth. Otherwise it would see those six and
$x$ by consecutive contacts, impossible in three
cliques. Thus the internal-position replacement
in Lemma~\ref{dt:retain} applies, with a private
substitute instead of a sampled one. It gives a
contradiction with fewer public vertices. Each
of the stated positions has two nonadjacent
neighbors on the obstruction.
\end{proof}

\subsection{Certifying rigidity by four neighbors}\label{dt:four}
For each $u\in W$ take a first surviving nonadjacent
neighbor pair $a,b$ or keep all such pairs hit.
In the former case the possible private dominators
lie in
\[
               D^0_u=N_H(u)\cap N_G[a]\cap N_G[b].
\]
Here $N_H(u)$ denotes the neighbors of $u$ in $H$.
This set is a clique, since two nonadjacent
members would induce a square with $a,b$ in a
small trace. Neither $a$ nor $b$ belongs to it.
On $D^0_u$ the closed neighborhoods in $H+W$,
before private purchases, have width at most
two. Three incomparable members would give a
sign triangle already on the raw private ground
with at most six public witnesses of differences.

For each surviving neighbor $y$ of $u$ the set
$D^0_u-N_G[y]$ is an initial segment on each
of these two chains. Thus there is a set $Z_u$ of
at most two surviving neighbors such that
\[
   \bigcup_{y\in N_{G-X}(u)}(D^0_u\setminus N_G[y])
          =\bigcup_{y\in Z_u}(D^0_u\setminus N_G[y]).
\]
Choose a longest initial segment on each chain to see
existence. List pairs,
singletons and the empty choice by decreasing
size of this static union with survival guards.
On a covering choice the first live entry therefore
attains the whole union, without knowing the
chains. Together with $a,b$ it gives at most
four witnesses $Q_u=\{a,b\}\cup Z_u$. The set
\[
        D_u=\{v\in N_H(u): Q_u\subseteq N_G[v]\}
\]
consists precisely of the raw candidates covering
all old surviving neighbors, even if the candidate
itself was bought.

If $u$ was rigid keep all of $D_u$ bought.
Otherwise keep a first actual surviving dominator
and keep bought every neighbor of $u$ missed by
it. Retain the selected witnesses. In the rigid case,
every private site not in $D_u$ misses one of $Q_u$,
so no new dominator can appear. In the other case the
retained site still dominates. When there was no nonadjacent
pair, the pair clauses keep the neighborhood a clique.
This preserves rigidity in both directions. For the active rigid
choices the union of $D_u$ has size at most $k$.
Use the support lemma with the chosen flags to
offer a small superset $D_*$ and mark a home of
every private site on this offer later. Only the
actual purchases there need to remain bought.

\subsection{The parity supplied by a connected set}\label{dt:theta}
Fix a rigid public vertex $u$ with its four or fewer
saved neighbors $Q_u$. We say $u$ is \emph{exposed} on a connected
nonempty private set $Z$ if it touches $Z$ and either
misses a member of $Z$ or has a public nonneighbor
$w\in W$ touching $Z$. Using $N_Z(u)=N_G(u)\cap Z$, we write the two possible
\emph{descriptions} as
\[
  \begin{aligned}
     d=u &: \quad \emptyset\ne N_Z(u)\subsetneq Z,\\
     d=(u,w)&: \quad w\in W\setminus N_G[u],\quad
                          N_Z(u),\,N_Z(w)\ne\emptyset .
  \end{aligned}
\]
These alternatives can overlap. Exposure persists
on enlarging $Z$. It can always be seen at one of
two elementary locations. A mixed row splits an
edge of $Z$. If the row is full and a nonneighbor
touches $Z$, one private vertex touches both.

\begin{lemma}[A well-defined parity]\label{dt:chains}
Suppose $u,v$ are exposed by descriptions $d,e$ on a
connected private set $Z$ avoiding $D_u\cup D_v$. There is
a sign walk between them witnessed in $Z$, the selected
private witnesses and a bounded public trace. Its length
modulo two, written $\theta(d,e)$, is independent of the
chosen set and witnesses at these ends. For three
descriptions whose pairwise comparisons exist,
\begin{equation}\label{dt:cocycle}
            \theta(d,e)\oplus\theta(e,f)=\theta(d,f).
\end{equation}
\end{lemma}
\begin{proof}
Use difference zero at equal ends. Whenever a
private neighbor of an end must miss some neighbor
of that end, one is available from its $Q$ by
avoidance of $D_u,D_v$.

\step{Nonadjacent ends or two mixed rows}
For nonadjacent $u,v$ use a shortest path between
them through the set. The internal edges have
their flanks and the end edges use the $Q$ witnesses.
For adjacent ends with mixed incomparable rows
the edge itself is a sign edge. For nested mixed
rows, say $N_Z(u)\subseteq N_Z(v)$, take a shortest
path from $u$ through $Z$ to a site missing $v$.
Its length is at least two. Stop at the penultimate
site and go to $v$. That site has a neighbor
missing $v$, the first private position has a
neighbor missing $u$, and the $Q$ witnesses give
the other directions. Internal edges use their
original flanks. This includes equal mixed rows.

\step{A full row}
Suppose now $u$ sees all of $Z$ and $w$ touches
$Z$ but misses $u$. If $w$ misses $v$, take a
shortest $w,v$ path through $Z$ and in the sign
chain replace its initial $w$ by $u$. The old
start witnesses the first edge and remains a
flank for the first internal edge if needed.
If $w$ sees $v$, it supplies a difference in
favor of $v$. A miss of $v$ in $Z$ gives the
other direction. If both rows are full, the
symmetric witness for $v$ gives either the
preceding path case or the opposite difference.

\step{Independence of the witness}
Each proof uses at most the two public ends,
two public nonneighbors and one actual $Q$
witness per end, besides private sites.
Two proofs with the same ends coexist on a
single small raw trace and so their differences
agree. Three pair proofs likewise fit in one
trace, even when their private sets differ, since
the small extensions include the entire private graph.
The sign edges persist in the union. A bipartition with bits
$\sigma_x$ gives $\theta(d,e)=\sigma_u\oplus\sigma_v$
for each comparison, proving~\eqref{dt:cocycle}.
\end{proof}

For any two descriptions $d,e$ with their choices
of $Q$ compute $\theta(d,e)$ in a component of
$H-(D_u\cup D_v)$ exhibiting both. Scan all
components and leave the comparison undefined
if none exists. All tests are polynomial. One
can read the parity by propagation in the raw
trace of the witnesses. Ignore impossible choices.
Only active descriptions will be used in the proof.

It suffices, besides chordality and the public
sign tests, to have
\begin{equation}\label{dt:eq}
                      s_u\oplus s_v=\theta(d,e)
\end{equation}
for any two exposed rigid ends in each surviving
private component. The old survivor satisfies this
by its actual sign chains. Conversely take the
obstruction of Lemma~\ref{dt:rigid}. Consider two
successive public positions on its odd sign cycle.
For a private segment each end is exposed on the
same private component. The neighbor of the first
private position missing the public end is either
private in that component or a public nonneighbor,
and likewise at the last position. The segment
parity equals the computed one since its flanks
and witnesses and the comparison proof fit in
one raw trace. The centers are public. The public
edges and~\eqref{dt:eq} therefore give consistent
bits around the odd cycle, a contradiction.

\paragraph{Piercing the remaining conflicts.}
For each pair of elementary locations with active
descriptions violating~\eqref{dt:eq}, consider
every path joining them in $H-(D_u\cup D_v)$,
including the locations themselves. The union
of their occurrence subtrees and those on the
path is connected. Each such witness contains
a physical purchase of $X$, since otherwise
the old survivor fails~\eqref{dt:eq}. The
active subtrees therefore have packing number
at most $k$. Mark a small set of bags meeting
all of them using the same filtered deepest-top
argument as in Section~\ref{dt:prepare}. After
the earlier menus are fixed, each guard tests
only the chosen flags, public statuses and
signs of the pair. At the oracle restrict to
vertices whose entire subtrees lie in the
allowed region and check ordinary connectivity
between the elementary locations.

Add all gate marks and a home of every earlier
private observation and reserved purchase,
using the entire offers. Include $D_*$ and
close the marks under branching. A private
component meeting no marked bag cannot violate
\eqref{dt:eq} after any subsequent exchange.
If two contacts in a description occur far
apart, use a split edge instead when the row
is mixed. Lemma~\ref{dt:chains} keeps the
same comparison. The resulting elementary
locations and a connecting path would avoid
all marks.
\section{Joining the two types of information}\label{dt:prices}

For this computation call a private vertex $v$ shared if
its occurrence subtree $T_v$ contains a mark, and internal
otherwise. For mark set $M$ write
\[
       S_*=\{v\in V(H):T_v\cap M\ne\emptyset\},\qquad
       I_*=V(H)\setminus S_*.
\]
Only shared sites can occur in bags of several groups. Consecutive
marks on the marked hull bound a corridor. The open
regions have at most two neighboring marks. Combine
all one-ended regions at the same mark into one
group and take one two-ended group per corridor,
allowing an empty interior. There are only a small
number of groups and two incidences per group at
most. Distinct groups have no edges between their
internal vertices. In an entirely unmarked tree
restore all purchases. It has no gate or reservation
and Section~\ref{dt:theta} applies.

\subsection{The surviving part of a marked bag}\label{dt:bags}
At a marked bag $a$ let $A_a$ denote its surviving
clique. If empty keep its purchases. Otherwise
in each of the two inclusion chains in the raw
private graph $H$ keep a largest surviving member
when one exists. The chains here are computable
by Lemma~\ref{dt:criterion} since $H$ itself is
valid. Let $B_a$ consist of these at most two
representatives and fix $b_a\in B_a$. In particular
\begin{equation}\label{dt:bag}
      \forall v\in A_a\ \exists b\in B_a\quad N_H[v]\subseteq N_H[b].
\end{equation} Use first
choices and require earlier blockers to stay
paid. These requirements ensure
that~\eqref{dt:bag} continues to hold after restoration. Contact between two
bags, meaning intersection or adjacency, and
contact with an internal component can therefore
be read just on the representatives. For two
bags apply domination successively at both ends.

Join consecutive occupied marks if the bags
have direct contact or a surviving internal
component of their group touches both. These
joins give precisely the connectivity of all
occupied bags. In one direction concatenate the
witnesses. In the other, a connection covers every
edge of the tree route by surviving crossing
vertices. In a corridor each shared crossing
vertex reaches at least one bordering mark.
If there is no direct contact, after the last
crossing from one side and before the first
from the other an internal connected part must
join them. An empty bag cannot lie on the
covered route.

In a component meeting marks consider the
following connected sets.
\begin{enumerate}
\item Each surviving bag $A_a$.
\item The union $A_a\cup A_b$ at a direct join.
\item At an incidence of a group with $a$,
the representatives $B_a$ together with all
surviving internal components in that group
touching them. For this set also define a raw
version, including all internal vertices before
purchases in that group and again taking just
the components touching $B_a$.
\end{enumerate}
Call these sets patches. The actual patches
cover the component and are connected by
overlaps. An incidence patch meets its bag,
and two such patches forming an indirect join
share the joining part. Thus a public vertex
exposed on the component is exposed on at
least one patch. Otherwise a row uniform on
each patch is uniform on the union, and a
full row with a public nonneighbor touching
it is exposed in the touched patch.

\subsection{Fixing the signs of the patches}\label{dt:reference}
Give each patch a flag indicating whether it
had an exposure in the old solution. When it
did not, forbid every exposure there. Otherwise
take a first description $d_0$ on the old
surviving patch for the first two kinds, or
on the \emph{raw} patch for the third kind.
In the first two cases a description needs at
most two private witnesses with their actual
survivals. In the third case the raw vertex
set is determined entirely by the representatives
and the group. It avoids all active $D_u$, since
their members are shared, bought, and cannot be
kept representatives. The first-choice rule
therefore applies in all cases.

On a patch with the flag set give its reference
the bit
\[
                      \gamma=s_u\oplus\theta(d,d_0)
\]
using any actual old exposure $d$ of $u$ there.
Even for a raw reference this is independent
of the choice. The old component and the raw
patch form a connected set avoiding all active
$D_u$. Use Lemma~\ref{dt:chains} and the sign
differences on the old component.

Forbid exposure of an active rigid $v$ on this
patch whenever any active description $e$ of $v$
has a defined comparison with the reference and
\[
                       s_v\ne\gamma\oplus\theta(e,d_0).
\]
Here active means that the required public names
survive and the specified choices of witnesses
and rigidity hold. It does not require that $e$
is realized on the patch. This stronger prohibition
is valid on the old patch by uniqueness of the
comparison for the same public ends. On a bag
or direct join impose the prohibitions by bounded
hits on their one- or two-vertex witnesses.
They concern only shared sites, so no further
marks are needed. The chosen modes, flags and
one conflicting description are a bounded
activation test even if a vertex is prohibited
for many reasons.

For an incidence at $a$ use instead a forbidden
subset $F_a$ of the raw private component $C$
containing the bag. Let $U_a$ be the prohibited public
vertices at this incidence. Form
\begin{equation}\label{dt:forbid}
 \begin{aligned}
    F_a&=\bigcup_{v\in U_a}F_a(v),\\
    F_a(v)&=
    \begin{cases}
       N_C(v), & vb_a\notin E(G),\\[2pt]
       (C\setminus N_C(v))\ \cup\
          \displaystyle\bigcup_{w\in W\setminus N_G[v]}N_C(w),
                                  & vb_a\in E(G).
    \end{cases}
 \end{aligned}
\end{equation}
We use $C$ also for its vertex set. A patch
containing $b_a$ must in the first case miss
$v$ entirely. In the second case it must be
complete to $v$ and miss all neighbors of
public nonneighbors of $v$ in the indicated
sense. Thus it is enough to check that $B_a$
avoids $F_a$ and no internal component touching
$B_a$ meets $F_a$.

There are few different sets needed in this
calculation. The nonempty rows $N_C(u)$ on
$W$ are covered by six inclusion chains.
Indeed the contacts are in three cliques, and
in any one clique three incomparable rows
give a sign triangle on $C$ with just those
three public names. Thus each of the two parts
of the union, neighborhoods and their complements,
is attained by at most six active terms. An
empty row contributes nothing or its complement
is the whole component. Enumerate at most six
terms of each kind with witnesses of activation,
including the empty choices. Order by decreasing
size of their static union in $C$. The first
live choice gives the full set~\eqref{dt:forbid}.
This calculation uses no guess of the chains.
The first-choice rule and the bounded menus
give a small total number of choices over the
incidences. In preprocessing there are only
polynomially many alternatives, since each
lookup involves a fixed number of earlier flags.

\paragraph{Why different references agree.}
Preserve the old bit of connection through
the internal vertices of each two-ended group.
This fixes the partition of the marked bags.
For a connected group of occupied marks the
old and new components and all their raw
incidence patches have connected union since
each bag has a common representative. The
union avoids all active $D_u$. It is used only
for comparisons. Every new exposure occurs
in some patch, and that patch had an old
exposure by the flag test. Compare the new
description to its reference in this union.
The comparison is defined. The prohibition
forces the required difference to the reference.
To see the cancellation, take two new descriptions $e,f$
for $u,v$ and let their patch references be $r,r'$.
Let $d,d'$ be old descriptions used to define the reference
bits. The old equation~\eqref{dt:eq} and~\eqref{dt:cocycle}
give
\[
      \gamma_r\oplus\gamma_{r'}
        =\theta(r,d)\oplus\theta(d,d')\oplus\theta(d',r')
        =\theta(r,r').
\]
Hence on the new survivor
\[
    s_u\oplus s_v=\theta(e,r)\oplus\theta(r,r')
                            \oplus\theta(r',f)=\theta(e,f).
\] In particular the
raw references do not have to be old exposures.

\subsection{A polynomial table for each group}\label{dt:local}
Keep the shared purchases required by every
observation or reserved hit, and restore the
remaining shared purchases. Domination by the
representatives ensures that this does not
alter the test of which internal components
touch a bag. All possible shared positions
of the retained payments are on small offers.

Each group has at most two sides, say $a,b$. For a missing
or empty side use empty sets of representatives and prohibitions.
Give each internal site $v$ the four flags
\[
    h(v)=(t_a,t_b,f_a,f_b),\quad
    t_i=[N_H(v)\cap B_i\ne\emptyset],\quad f_i=[v\in F_i].
\]
For a surviving internal component $C$ take the coordinatewise
disjunction $h(C)=\bigvee_{v\in C}h(v)$. With
$h=(t_a,t_b,f_a,f_b)$ define
\[
 \operatorname{bad}(h)=(t_a\wedge f_a)\vee(t_b\wedge f_b),
      \qquad \operatorname{join}(h)=t_a\wedge t_b .
\]
For the prescribed through-connection bit $\lambda$ the local
conditions are exactly
\begin{equation}\label{dt:table}
     \bigvee_C\operatorname{bad}(h(C))=0,\qquad
     \bigvee_C\operatorname{join}(h(C))=\lambda .
\end{equation}
The old solution is feasible at these choices.
All earlier reserved sites are shared, so there
are no other internal decisions to preserve.

\begin{lemma}[Cost of a group]\label{dt:dp}
For fixed side representatives, forbidden sets and
$\lambda$, a cheapest deletion of internal sites
satisfying~\eqref{dt:table} can be found in polynomial time,
or infeasibility certified.
\end{lemma}
\begin{proof}
Use a rooted clique forest of the graph induced
by the internal group. It is valid. Introduce
each vertex once at the highest bag containing
it. Within a bag introduce new vertices successively.
The already introduced survivors in a bag form
one clique. Remember at most two maximal members
under inclusion of their occurrence subtrees. For equal
subtrees keep one site, breaking ties by a fixed order of the
vertices. There are at most two distinct maximal subtrees
by Lemma~\ref{dt:criterion}. Every
omitted member has all its occurrences covered
by a representative. In particular, if it
continues to a child, a representative continues
there, and any future vertex adjacent to it is
adjacent to a representative.

\step{State}
For a bag $p$ let $R$ consist of the maximal representatives
continuing from its parent. If $R$ is nonempty its members
belong to a single open component. Store
\[
         F_p(R,h,c)=\min\{\text{number of purchases introduced
                                    in the subtree of }p\},
\]
with value $\infty$ for an impossible entry. Here $h$ records
only the flags contributed to the open component by sites
introduced in the subtree. Take $h=0$ if $R$ is empty.
All other components must already pass the first
test of~\eqref{dt:table}, and $c$ is the disjunction of
their join bits.

\step{Transitions}
Start with $R$ and zero local flags. At the introduction of
$v$ either add one to the cost or retain $v$, take the union
of its flags with the local ones, and keep the maximal
representatives of the current clique. Every introduced
survivor in the bag joins this clique. With $L$ the updated representatives at $p$ and $Q_q$
the bag of child $q$, use $R_q=L\cap Q_q$. Any survivor
in the parent clique continuing to $q$ has a representative
continuing there, by inclusion of occurrence subtrees.
For each child combine a partial entry of cost $z$ and flags $h,c$ with
each finite child entry by
\[
      (h,c,z)\ \longmapsto\
       \bigl(h\vee h_q,\ c\vee c_q,\ z+F_q(R_q,h_q,c_q)\bigr),
\]
retaining the minimum cost per resulting state. If $R_q$ is
empty the child has already closed its components and contributes
$h_q=0$. Child interiors have no edges to one another. Every
connection to the parent passes through the continuing clique,
so this accounts for all mergers.

If $R=\emptyset$, close the current clique component before
returning. Discard the state when $\operatorname{bad}(h)=1$,
replace $c$ by $c\vee\operatorname{join}(h)$, and reset $h$
to zero. The same update is harmless for an empty clique.
Combine the forest roots by minimum cost and disjunction
of $c$, requiring the final value $\lambda$. An empty forest
realizes only zero at cost zero. Each purchase is charged
at its unique introduction, and the preceding description
proves the recurrence by induction over the tree. There
are polynomially many choices for at most two representatives,
and constantly many choices of flags.

Minimizing successively over the
children and keeping witnesses gives the actual
private purchases in polynomial time.

\end{proof}
\section{One list and all intersections}\label{dt:finish}

\begin{proof}[Proof of Lemma~\ref{dt:offer}]
Complete the construction at the small public
order of Section~\ref{dt:shrink}. First include
the entire remaining public set, the observations
and the offers for payments required by positive
clauses. Then prepare the gates, rigidity choices,
marked bags and patch records. Include the offers
for all reserved shared purchases. Closing under
branch nodes keeps the number of marks small.
A mark with many incident corridors uses its
one choice of representatives in all of them.
After the first-choice operations each group
uses at most two incidences with a bounded
number of fields apiece. Thus in search the
total number of local table entries is at most
$C_\epsilon t$. In preprocessing it is polynomial
in $t$. These are counts of individual entries,
not their Cartesian product.

In preprocessing take the union of the actual
purchases of one cheapest solution at every
entry of cost at most $k$. For search fix a
large constant $b$ after $C_\epsilon$ is known.
Take the purchases of all entries of cost at
most $b$. In addition enumerate at most $k/b$
entries of higher cost subject to total cost
at most $k$. For $h=\lfloor k/b\rfloor\ge1$ their logarithmic
cost is at most
\[
     \log\sum_{j=0}^h\binom{\lceil C_\epsilon t\rceil}{j}
            = O((t/b)\log(2+C_\epsilon b)).
\]
At $h=0$ there is no such choice. Each list uses at most
$b\lceil C_\epsilon t\rceil+k$ names from the tables. This uses
arbitrarily little additional rate.

For the intended choices replace the disjoint
interiors by their table minima from Lemma~\ref{dt:dp}. Keep the
reserved shared and public decisions and
restore the other shared purchases. For the resulting
repair $Y$, let $I_j$ denote the disjoint internal parts
of the groups. On entirely unmarked trees $Y$ is empty.
Thus, using the final public set $P$ and shared set $S_*$,
\[
     |Y|=|Y\cap P|+|Y\cap S_*|+\sum_j|Y\cap I_j|
               \le |X\cap P|+|X\cap S_*|+\sum_j|X\cap I_j|\le |X|.
\] The gate connections and emptiness
tests are preserved, so Lemma~\ref{dt:gate}
rules out a new hole. Equations~\eqref{dt:eq}
hold by the patch argument for every component
meeting marks and by piercing for every other
component. Hence the survivor is comparable.
The retained positive clauses allow all omitted public
vertices to be put back, in reverse order of omission.
In particular the inequality of prices is an equality
by minimality of $X$ at the prescribed trace. The trace on $D$ has not
changed. This proves coverage at the original
price and proves the polynomial assertion
without enumerating any joint choices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dt:main}]
For search use successive vertex prefixes, starting
with the empty graph. The preceding repair together
with the next vertex is a modulator for the next
call. Finite prohibitions give bounded positive
clauses on each prefix. Apply Lemmas~\ref{dt:offer}
and~\ref{dt:verify}, with no extra observations.
The constant number of successive fixed-rate stages
and the summable shrinking cost give deterministic
$\rateK$ time by Proposition~\ref{g:three}.
For preprocessing use the polynomial versions
of the same lemmas. A proper infinite hereditary
target gives a polynomial return from the resulting
NP predicate by Lewis and Yannakakis~\cite{hw:ly}.
For a bounded-order target enumerate its possible
survivors. Complementation commutes with the choice
of deleted vertices, including in the additional
prohibitions.
\end{proof}

\begin{corollary}[Independent orders on one graph]\label{dt:intersection}
Take any family of ordered-triple masks. Ask that
the same surviving graph admit an order for each
mask, allowing the orders to differ. There is
deterministic $\rateK$ search and a polynomial
kernel for every such fixed family.
\end{corollary}
\begin{proof}
Use Theorem~\ref{ord:dict}, putting aside finite
prohibitions. The only predicates remaining are
$\mathcal D,\overline{\mathcal D},\mathcal T,
\overline{\mathcal T}$. Two opposite chordality
conditions are equivalent to forbidding $C_4,C_5$
and $2K_2$, since every longer hole has two
independent edges as an induced subgraph. For
$\mathcal D\cap\overline{\mathcal T}$ one can
keep just $\overline{\mathcal T}$ and forbid
$C_4$. Indeed the complement of a hole of length
at least six is not comparable and neither is
$C_5$. Use the complementary identity for
$\overline{\mathcal D}\cap\mathcal T$. The two
opposite orientation predicates together are
permutation membership. These simplifications
leave one of the earlier tests, the joint test
of Theorem~\ref{dt:main} in either polarity,
or just the bounded prohibitions. Use
Theorems~\ref{ori:batch} and~\ref{ori:batchkernel}
for the earlier tests with the positive clauses.
For a fixed-target kernel return as above, with
direct acceptance for the universal target.
\end{proof}

If a \emph{single} order must satisfy every mask,
simply take the union of the forbidden types.
If instead the graphs may disagree on edges,
neither simplification is available. This is
the setting in which shared names carry the
additional charge of Section~\ref{ori:budget}.

For the same graph, Theorem~\ref{dt:main} used prefixes to
keep the starting modulator small. Corollary~\ref{ws:intersect}
will give candidate lists on the entire input before the
first numerical call, even when the surviving orders may
differ.
\clearpage
\unit{ordhosts}{Intervals with shared labels and fixed tree hosts}
\section{Positive purchases in an order test}\label{trees:fields}

We give an application in which a selected vertex
can remove many occurrences and a single choice
can enable a whole set of intervals. The cost is
charged to the underlying vertex. The additional
parameter in this section will be the number of
cliques in a supplied partition. The graph we ultimately
represent is an intersection graph of subtrees of a fixed
tree after subdivision (Theorem~\ref{trees:fixed}). Its
edge segments give interval tests that share deletion names.
We first describe how those tests can look up the same
purchase in many places.

\begin{lemma}[Looking up purchases]\label{trees:lookup}
In the component tests of Definition~\ref{ori:format}
at scale $s$, allow up to $s$ unit purchases from a
ground set of arbitrary size. In a bounded-arity
restriction on fields, one may stipulate that a
forbidden tuple is allowed if at least one member
of a specified bounded set is bought. At most $O(s)$
specified names may also have their purchase bits
read directly. Thus if $F_j$ are fields, $c_j$ values,
and $X$ the purchase, the extra restrictions have the form
\[
       \bigwedge_{j\in J}(F_j=c_j)
               \ \Longrightarrow\ X\cap A\ne\emptyset,
                 \qquad |J|,|A|=O(1).
\]
The component predicates may see fields and the designated
direct bits. They have no further access to $X$.
With any budget at most $s$, decision and recovery
take deterministic $2^{o(s)}N^{O(1)}$ time.
\end{lemma}
\begin{proof}
Put $L=\lceil\log(s+16)\rceil$. Give the directly
read names ordinary Boolean fields. Use a constant number of
digits of radix $\lceil L^{1/8}\rceil$ for the other
fields. An assignment chooses one sign for each
one-hot bit. In the displayed restriction let $b_{j,c_j}$
denote the bit asserting the indicated value, or use the
conjunction of the corresponding digit bits. For a single
bit per value the clause is
\[
               A\cup\{\neg b_{j,c_j}:j\in J\}
\]
with each sign regarded as a distinct object. Use one
mismatch literal per digit in the general case. A satisfying solution
hits all these clauses at cost at most $K=sL^{O(1)}$
including its signs. Apply Lemma~\ref{S:lem:positive}
with $j=\max(1,\lfloor s/L^2\rfloor)$ and $K$ padded
to at least $s$. In $2^{o(s)}$ choices up to input
polynomials the set of possible remaining purchase
names is reduced to $sL^{O(1)}$. Indeed keep all
signs as in the true solution and only its purchases
on a covering list, together with all directly read
purchases. Require the original tests on every branch.
The component tests see the same fields.

\step{Allocating a block budget}
We next represent a subset of size at most $s$ of this
reduced universe. Separate the directly read names.
Partition the rest of the offered universe in a fixed
order into blocks of size at most $L^c$ for a large
enough constant $c$ to give $O(1+s/L^3)$ blocks.
Guess the number $b$ of purchases per block, with
$0\le b\le m$ for a block of size $m$ and sum at most
the budget. The guesses use
$O((1+s/L^3)\log(L+2))=o(s)$ bits. Charge
this sum and check the other purchases with a
linear-size adder. Ignore empty blocks.

\step{A two-level dictionary}
For a block of $m$ names with $b>0$, use a prime
$p$ between $4m^2$ and $8m^2+2$. For $q\le4m^2$
the maps
\[
               x\longmapsto ((ax+d)\bmod p)\bmod q
\]
have collision probability at most $2/q$ on two
distinct indices when $a,d$ are uniform modulo $p$,
since before the second reduction the two values
are independent. Let $X_{\rm block}$ be the $b$ bought
indices in this block. With $q=b$ there is a map $h$ whose
bucket loads $b_i$ on the bought names satisfy
$\sum_i b_i^2\le3b$, since
\[
   \mathbb E\sum_i b_i^2=
        b+2\sum_{\{u,v\}\subseteq X_{\rm block}}
               \Pr[h(u)=h(v)]
      \le b+2\binom b2\frac{2}{b}\le 3b .
\] In each nonempty
bucket a second map into $4b_i^2$ cells has no
collision on these names for some choice of its
parameters, by a union bound. The total space
is at most $12b$ cells.

\step{Queries of bounded arity}
Represent the first map, the loads, second maps,
successive starting offsets and a padded array of
$12b$ cells by $O(b)$ fields of polylogarithmic
domain. A cell is empty or holds a name of this
block. Check the offsets and the permitted lengths,
and require each occupied cell to be the actual
address of its name. A membership query reads the
first map, one bucket record and one addressed cell.
More precisely, for index $x$ compute $i=1+h(x)$.
An empty bucket answers no. Otherwise, with second map
$h_i$ and starting offset $o_i$, the test is
\[
                     \mathrm{cell}[o_i+h_i(x)]=x .
\]
Require $o_1=0$, $o_{i+1}=o_i+4b_i^2$ and final offset
at most $12b$, using indices $1,\ldots,b$ for buckets
and zero-based cell indices. Every such test, including the matching
of a cell to an address, is a bounded-arity
restriction after enumerating the possible local
lookups. Arbitrary arrays passing these checks
represent sets. To bound their size require exactly
$b$ occupied cells per block using binary presence
bits and a linear-size adder, or require at most
$b$ and charge $b$. The latter suffices. The
number of fields over all the blocks is $O(s)$.
This proves the lemma by Lemma~\ref{ori:eval}.
\end{proof}

\begin{lemma}[Short menus]\label{trees:menus}
Take $O(s)$ ordered lists of tuples of bounded size.
A tuple is enabled if all its names survive and a specified
bounded conjunction of literals on $O(s)$ further Boolean
variables holds. At every fixed rate in $s$ we can produce
families of menus with polylogarithmic size per list
and $O_\epsilon(s)$ entries in total per family.
For \emph{every} deletion of at most $s$ distinct names
and every setting of the Boolean variables, some one
family includes the first enabled entry of each list
having an enabled entry.
\end{lemma}

\begin{proof}
Put $L=\lceil\log(s+16)\rceil$. Use the polynomial
\eqref{ori:rootpoly} for the
at most $s$ bought names and multiply the evaluations
and required Boolean literals of each tuple.
Apply Corollary~\ref{val:first} to these polynomials.
If a menu on an offer has more than $L^3$ entries,
try one entry or the empty choice there. At most
$O(s/L^3)$ lists require such a guess and each
has $O(s)$ choices. This costs $2^{o(s)}$.
At an arbitrarily small fixed rate take the
offer from Corollary~\ref{val:first} at half that rate
to absorb these guesses. The names of all menu entries can be read directly
in Lemma~\ref{trees:lookup}. When the first entry
itself is needed, check survival of the chosen
entry and failure of each earlier original entry.
\end{proof}
\section{Intervals with shared deletion labels}\label{trees:intervals}

Suppose a graph $H$ is partitioned into $d$ cliques,
called groups. A vertex of $H$ is a site. Each site
is disabled if any of a bounded number of its labels
is bought. It may also be disabled by a bounded test
on a fixed number of finite-valued choices. A label
can be used at any number of sites. We allow protected
sites, protected labels and further bounded positive
requirements on purchases, also conditional on
a bounded number of choices. Finite-valued choices
here have constant domain. The problem asks whether
the graph induced by the enabled sites is interval.

Formally, let $\Lambda_v$ be the labels of $v$ and let $A_v$
be its enabling predicate on the indicated choice fields.
Under purchases $X$ and field values $z$, the surviving sites are
\[
      V(X,z)=\{v:A_v(z)=1,\ \Lambda_v\cap X=\emptyset\}.
\]
Protected sites have to survive. One may exclude all their
labels from the purchasable ground and impose $A_v(z)=1$
for each such site. Simplify all clauses and all disabling
sets by removing unavailable labels.

\begin{theorem}[Grouped interval test]\label{trees:interval}
Let $s$ be the sum of $d+1$, the purchase budget
and the number of finite-valued choices. The
preceding problem admits deterministic decision
and recovery in time $2^{o(s)}N^{O(1)}$.
\end{theorem}

\subsection{Testing and reducing an order}\label{trees:reduce}
Assign positions on a line, permitting a tie only
on a clique and then ordering the tied vertices arbitrarily. Orient every nonedge from
the earlier point to the later point. The orientation
is transitive precisely when there is no triple
$u,v,w$ in this order with $uw$ an edge and $v$
missing both. Indeed the only possible failure of
transitivity is the missing comparison on the outer
pair. Call such a triple a violation. A graph is
interval if and only if it has such an order without
violations and has no induced four-cycle. For necessity
take any point in each interval. For sufficiency the
strict predecessor sets of the resulting partial
order are nested. Otherwise take $a<x$ and $b<y$
with $a\not<y$ and $b\not<x$. The four elements
induce precisely two disjoint comparisons, giving
an induced four-cycle in the graph. List the distinct
predecessor sets as $P_1\subsetneq\cdots\subsetneq P_q$.
Give $v$ the closed interval
\[
   [\ell_v,r_v],\qquad
   P_{\ell_v}=\{u:u<v\},\qquad r_v=\max\{i:v\notin P_i\}.
\]
We have $\ell_v\le r_v$ and
$r_v<\ell_w\iff v\in P_{\ell_w}\iff v<w$.
The intervals are thus disjoint exactly at nonedges. This constructs the model.

We first reduce the number of sites to $s^{O(1)}$.
Every surviving group, being a clique in an interval
model, has a common point. Thus in a positive instance the
order can put each group in one consecutive block. A
violation must use three distinct groups, since a middle
site misses both ends. For each three
distinct groups, with one designated as the middle,
list all triples that would violate this order.
For a witness $U$ (the sites of one triple) enumerate
all assignments $\eta$ to the constant number of fields
$I_U$ read by its sites for which all their predicates
hold. For each assignment take the clause
\[
      \bigcup_{v\in U}\Lambda_v\ \cup\
            \{[z_j\ne\eta_j]:j\in I_U\}.
\]
It requires the loss of a site of $U$ when the fields agree.
Use a token for each mismatch literal, with $O(s)$ true
tokens over all fields since the domains are constant.

Treat all induced four-cycles as a further family.
Use the saturated-subset reduction of
Lemma~\ref{ori:screenkernel} at the resulting linear
cap separately in every family and keep the sites
of one original witness per retained clause.
Take the induced graph on all these sites. Keep
all external requirements unchanged.

For every affordable assignment the forward implication follows
by heredity. Conversely use the group points of
a surviving interval model of the reduced graph,
putting unrepresented groups anywhere and refining
ties. In every family forbidden by this group
order, each retained clause was hit, so all
original clauses of that family are hit.
The square clauses are hit as well. The group order
therefore works on the original survivor. This is
why the reduction can precede every choice of the
shared labels.

\subsection{Sampling the line}\label{trees:gaps}
Put $L=\lceil\log(s+16)\rceil$ and $h=L^3$.
In a true model order the maximal cliques along
the line. Each vertex occurs consecutively. Assign
each nonempty surviving group to a containing
maximal clique, charging one there. Mark the next
clique whenever adding its charge makes the total
since the last mark exceed $h$, resetting the
sum to zero. There are at most $d/h$ marks,
and every open gap between them, including the
two exterior gaps, has at most $h$ assigned groups.
A marked clique is the intersection of the closed
neighborhoods of two surviving sites. Choose one
starting and one ending its clique sequence there,
possible by maximality, with repetition allowed.
Any interval meeting both contains that clique
position in the clique sequence. Guess these pairs
in order and require their survival. For $m$ marks this costs
\[
    O(m\log(s+2))=O(d\log(s+2)/h)=o(s)
\]
bits since the reduced graph has polynomial order in $s$.

For guessed pairs $(a_j,b_j)$ the trace of a site $v$
is now the fixed set
\[
      T_v=\{j:v\in N_H[a_j]\cap N_H[b_j]\}.
\]
We can compute $T_v$ before deciding whether $v$ survives.
Test that the surviving marked sets are cliques,
the surviving traces are consecutive and the union
of the traces of any surviving edge is consecutive.
Also impose the square conditions. Each violation
is forbidden by a bounded set of survivals.
Call a site with nonempty trace anchored, with
first and last mark $i_v,j_v$, and assign it the
point $i_v$. The remaining sites are free. All
surviving free sites of one group belong to one
gap in the true model, since they have a common
point and avoid the marks.

\paragraph{The possible graph of groups.}
Apply Lemma~\ref{S:edges} to the $d$ groups, with a pair
for each cross edge on free sites. Its set $T$ consists of
the labels at the two sites and mismatch tokens for one
choice of the fields enabling both. Enumerate all enabling
choices. The actual edges of the group graph are exactly
$E_U$. The cap on $U$ is $O(s)$ and each actual component
has at most $h$ groups, since all its surviving free sites
are in one gap. Write $K_0$ for a proposed graph $W$ and
$\Delta$ for its maximum degree. Require every free cross
edge outside $K_0$ to be disabled, using
Lemma~\ref{trees:lookup}.

\paragraph{Which groups can name their gap?}
Number the gaps $0,\ldots,m$ for $m$ marks. For
an anchored $f$ put $a_f=i_f-1$ and $b_f=j_f$.
For each surviving anchored
$f$ the rule for a free site $v$ in gap $g$ is
\begin{equation}\label{trees:gap-rule}
  [vf\in E(H)] =
        \begin{cases}
             1 & a_f<g<b_f,\\
             0 & g<a_f\ \text{or}\ g>b_f,\\
             \text{either bit} & g\in\{a_f,b_f\} .
        \end{cases}
\end{equation}
An edge in the last case is a \emph{boundary contact}.
Let $D_g$ consist of the surviving anchored sites $f$
with $a_f<g<b_f$.

For a group $A$ restrict attention to its free sites.
Let $N_A$ be the surviving anchored sites with a surviving
edge to one of them. Offer short menus for the extrema
\[
           l_A=\max_{f\in N_A}a_f,\qquad
           r_A=\min_{f\in N_A}b_f,
\]
using $-1,m+1$ as the respective sentinels for $N_A=\emptyset$. This is
Lemma~\ref{trees:menus} for pairs. Also offer
a first surviving free site per group. Require
every nonempty free group to be active, and each
active group to name a surviving member. If the
group has a boundary contact its true gap occurs
as one of the two extrema. Call such groups
carriers. Their gap can be given explicitly by
a short menu index. In a connected component
of the actual graph of free groups all groups
lie in one gap. A group without a boundary
contact has anchored neighborhood exactly $D_g$
at each surviving member.

Some components may have no carrier. Here we
give a short menu of substitute locations, without
assigning one of the $m+1$ gaps to every group
independently. Guess the set of gaps holding
such components and their order by increasing
$|D_g|$, with consistent ties. This costs
$O((m+1)\log(m+2))=o(s)$ bits. For a group of
such a component take the first guessed gap
strictly between the two offered extrema.
The true gap is eligible. Indeed, write $g$ for the true gap and $g'$ for
the first guessed one satisfying $l_A<g'<r_A$. Then
\[
            D_g=N_A\subseteq D_{g'},\qquad |D_{g'}|\le |D_g|.
\]
The inclusion follows from the extrema and the inequality from
the ordering of the guesses, so the two sets coincide. All members of that
component have the same anchored neighbors
and the same extrema, so they choose the same
gap. There are only polylogarithmically many
choices per group over the menus. At each
guessed gap use a single representative point
in place of all components sent there. It has
neighbors $D_g$ among the anchored vertices and
none among any other free groups or representative
points. In the true model we can take the point
of a vertex originally in a component without a
carrier in that gap. Different such components
in one gap need only one representative.

\subsection{Verifying the positions}\label{trees:place}
We describe the test on a fixed offer. Each active
group is either assigned to a representative point
or belongs to an ordinary component. We use
the following data for a group of surviving free sites.

\begin{center}
\small\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}Z{.24\linewidth}Z{.32\linewidth}Z{.35\linewidth}@{}}
\toprule
Group & Gap information & Required anchored contacts\\
\midrule
Carrier & One of $l_A,r_A$ in the gap range &
Coarse test~\eqref{trees:gap-rule}\\
Floating group & Inherits its component's gap &
Precisely $D_g$ by propagation\\
At a representative & A substitute gap from the menu &
Precisely $D_g$ by direct tests\\
\bottomrule
\end{tabular}
\end{center}

The first two rows describe the ordinary components. For a group assigned to a representative point
check directly that every surviving member has
anchored neighborhood $D_g$ at its chosen gap.
Forbid all edges between these groups and ordinary
ones and between groups assigned to different
representatives. These checks use pairs of sites
and the relevant group fields. The internal graphs
at the representative points still need to be
tested.

Give each active group $A$ an interval $J_A$ and
a point $z_A$ in its interior. In the true model
$J_A$ spans the surviving free intervals of that
group and is their union, and $z_A$ is their common
point. Thus two such spans intersect exactly for
an actual group edge. Coordinates can be refined
to avoid ties between endpoints and points while
keeping all required intersections. Use small ranks
within each component with a priority as higher
digit for ordering ordinary components in a gap.
More precisely an ordinary group in gap $g$
uses a component priority $\pi$ and three ranks
$L_A<z_A<R_A$ within that component, with
$J_A=[L_A,R_A]$. Its point is compared lexicographically
by $(g,\pi,z_A)$ whenever the gap is explicit. A
representative point has its own priority in the gap. All these coordinates have domain
$h^{O(1)}$ since at most $h$ actual groups occur
per gap. Components sent to a representative
use separate internal ranks, so may reuse them.

Give each group a color from $1,\ldots,1+h\Delta$.
Within $K_0$ join active groups of equal color
with intersecting spans if both are ordinary,
or both assigned to the same representative.
Call the resulting graph $K'$. Require every
actual free cross edge to be represented in $K'$,
using a bounded test on its two ends. On a true model take the coloring of
Corollary~\ref{S:partition}. Within each actual
component span intersection recovers exactly the group
edges, so $K'$ is then the actual graph. Other guesses
may include additional edges. The following tests apply
to the resulting $K'$ itself.

Use the component test of Lemma~\ref{ori:eval}
on $K'$ with cap $h$. In each component require
that the given intervals realize exactly the
edges of $K'$ within that component. Check that
each ordinary component has a carrier, all carriers
there agree on the gap, and all groups there agree
on the priority. Choose exactly one carrier as
leader. Require two distinct leaders naming the same gap to
have different priorities. Exclude the representative
priority there as well. Each such test can read the gaps
because the leaders are carriers.
Thus different ordinary components in a gap have
disjoint spans. This use of the component test
does not inspect a single unknown physical purchase.

We now check violations of the order of the
nonedges. All tests involving physical sites are
conditional on their survival.
\begin{enumerate}
\item For three free sites in ordinary components,
or within the graphs sent to a representative,
test violations at their group points when the
outer groups coincide or are adjacent in $K'$
and the middle group equals or is adjacent in
$K'$ to at least one of them. Use only the fine
order within a component. This suffices since
the outer spans meet and their union covers any
intervening group point in their component. A
third span there must meet one of the two by
the exact component test. Different components
in the internal graph at a representative can
simply be concatenated.
\item At a carrier test the coarse rule for
$a_f,b_f$ directly against every anchored site.
In a floating group require equality of the
anchored neighborhoods of all surviving members.
Do the same across each $K'$ edge of two floating
groups. At a floating--carrier edge require the
floating neighborhood to be $D_g$ for the explicit
carrier gap. Since each active group has a
surviving member and each ordinary component a
carrier, all floating sites have exactly the
claimed neighborhood in their inherited gap.
\item At each gap allow an optional fine interval
$[l_g,r_g]$. Require a copy of this field along
every ordinary component there, by testing
agreement on its edges and equality at each
carrier with the gap's field. Every floating
span must be inside an enabled interval. When
it is enabled, for any boundary edge from the
left to a member of carrier $A$ require
$\min J_A<l_g$. For one from the right require
$\max J_A>r_g$. These conditions hold on a
true model using the hull of all floating spans.
An anchored interval entering from one side
and missing every floating member cannot reach
that hull. When the interval is enabled also
forbid a surviving edge between any anchored
site ending at mark $g$ and one starting at
mark $g+1$. Such an edge would cover the gap
by the union of those two intervals, which
both miss every floating member.
\item Test every triple of the graph on anchored
sites, ordinary sites and representative points
for which the three positions are explicit,
using the first trace marks, carrier positions
and representative points. The adjacencies of
a representative to anchored sites are specified
by strict spanning. Additionally test the triples
with one anchored outer end $f$, a carrier
member $u$ at the other end, and a floating
middle site in the same group or a $K'$ neighbor
of the carrier, using the carrier gap and the
fine positions.
\end{enumerate}

\paragraph{Completeness of the triple tests.}
A missed violation would have to involve an ordinary
floating site, since the order on all explicit positions
was tested. Three free sites were already covered by the
component test. We examine the possibilities for the
anchored sites.
If a floating middle site misses two adjacent
anchored ends straddling its gap, neither strictly
spans that gap. Their trace union is consecutive,
so one ends at $g$ and the other starts at $g+1$,
which was forbidden. For an anchored middle
site and an edge from an anchored site to a
floating one, every intervening mark belongs
to the anchored end by strict spanning. Two
adjacent free sites are in one gap and cannot
straddle a mark. These observations include
a representative point as a free site with
only strict contacts to anchored sites.

It remains to consider an edge from an anchored
$f$ to a free position with a free middle site.
Every intervening gap distinct from the gap
of that position is strictly spanned by $f$.
In the same gap a strict spanner also sees the
middle site. Thus the only case left is a
boundary contact to a carrier member $u$.
An explicit middle site was checked directly.
A floating middle point intervening from the
left is in $[l_g,r_g]$ and at or before the
point of the carrier. Since $\min J_A<l_g$,
it lies in the carrier span. The right-hand
case is symmetric. Disjoint priorities force
the same component, and the exact span test
forces equality of groups or a $K'$ edge.
This is the last triple test above.

\begin{proof}[Proof of Theorem~\ref{trees:interval}]
On the correct guesses the true interval model
supplies all the certificates just described.
Conversely discard unused representative points.
The main graph with one point per used representative
is an induced subgraph of the survivor, by choosing
one actual site per representative. It has no induced
four-cycle, and the checked order gives an interval
model by Section~\ref{trees:reduce}. Each representative's
internal graph also has these two properties. Its
exterior neighbors $D_g$ are a clique, since they
share a mark, or are empty in an exterior gap.
Thus the representative interval and these neighbors
have a common point. After slightly expanding intervals
if necessary, insert the internal model in a small
open neighborhood of that point avoiding all other
vertices. Representatives are pairwise nonadjacent,
so the insertions can be made independently.
This proves soundness.

There are $O(s)$ fields of polylogarithmic domain,
including the priority and range fields. A check
on a bounded number of sites and fields expands
into bounded-arity restrictions with positive
purchase alternatives. The explicitly named menu
members and sample witnesses use only $O(s)$ direct
reads. The tests on $K'$ inspect only their own
component letters. Thus Lemma~\ref{trees:lookup}
applies. Compose the fixed-rate choices using
Proposition~\ref{g:three}. The construction gives
the actual purchases, and the order test or ordinary
interval recognition recovers a model.
\end{proof}
\section{Deletion to a subdivision of a fixed tree}\label{trees:host}

Fix a finite tree $T$. A $T$-graph is the intersection
graph of nonempty connected subtrees of a subdivision of
$T$. The same definition works on the continuous tree
by subdividing at all relevant endpoints. A nontrivial
path gives interval graphs. Chaplick, T\"opfer,
Voborn\'ik and Zeman~\cite{host:recognition} gave a
polynomial-time recognition algorithm for each fixed $T$.
The following result concerns finding vertices to delete
when no model is supplied.

\begin{theorem}[Fixed tree host]\label{trees:fixed}
For a fixed tree $T$, deletion of at most $k$ vertices
to a $T$-graph admits deterministic decision and recovery
in time
\[
  2^{o(k+\alpha(G))}N^{O_T(1)}
  \quad\text{or}\quad
  2^{o(k+a)}N^{O_T(1)}
\]
given, in the second bound, a partition into $a$ cliques.
The independence number need not be supplied.
\end{theorem}
\begin{proof}
A single host vertex requires a clique, so hit the
nonedges by Vertex Cover. Handle an empty survivor
directly. Suppose first a clique partition is supplied.

\paragraph{Naming the branching points.}
In a representation the vertices whose subtrees contain
a given point form its bag. Every maximal clique occurs
as a bag by the Helly property for subtrees. To see the
property, root the host and take the deepest among the
highest nodes of a pairwise intersecting family. Every
member contains that node by following its path to an
intersection with the chosen member.

One can assume that every bag is maximal. From a nonmaximal
bag proceed towards a maximal one containing it. The next
bag contains the first bag by connectedness. Contract
that edge onto the larger bag. Also contract adjacent
equal bags. Neither operation changes any intersection
or disconnects an occurrence. At termination each
maximal bag occurs once. The resulting tree has at
most as many leaves as $T$. Pull the bags back over
the connected fibers of the contractions to put the
model on the original subdivision.

At a bag $B$ of the contracted tree choose one vertex
of $B-D$ for each neighboring bag $D$. Then $B$ is
the intersection of their closed neighborhoods on
the survivor. Any subtree missing $B$ occurs on one
side and cannot meet the chosen vertex absent from
the first bag on that side. For a single bag one
vertex suffices. Thus for each original node $t$ of
$T$ guess a bounded tuple of surviving vertices.
The intersection $K_t$ of their closed neighborhoods
in the \emph{input} has the desired bag on restriction
to the survivor. The guessing cost is $N^{O_T(1)}$.
Protect the guessed witnesses.

\paragraph{One interval test per host edge.}
For each vertex $v$ write $J(v)=\{t:v\in K_t\}$.
Require deletion if this set is nonempty and
disconnected. For a connected nonempty trace use
$v$ on exactly the host edges incident with a node
of $J(v)$. Its interval on an edge $xy$ must include
the $x$ end precisely when $x\in J(v)$, and likewise
for $y$. A vertex with empty trace lies in the
interior of a single edge. All surviving such
vertices in a clique of the supplied partition
must choose the same edge. One constant-domain
field per clique specifies it.

For each vertex $v$ let $E_v$ be the set of participating
host edges. For a connected trace it is
\[
     E_v=\{xy\in E(T):\{x,y\}\cap J(v)\ne\emptyset\}
                           \qquad(J(v)\ne\emptyset).
\]
For an empty trace $E_v$ consists just of the edge selected
by the field of its clique. Create a site $(v,e)$ in each
possible edge graph, active precisely if $v$ survives and
$e\in E_v$. Use the original adjacency bits within each graph.
Add five protected sites inducing a path
\[
                    z_L,w_L,u,w_R,z_R .
\]
Join $u$ to all ordinary sites. Join both $z_L,w_L$
to exactly the prescribed left-end members, and
similarly on the right. In an interval model the
two $z$ intervals miss $u$ and are on opposite
sides, since otherwise the two $w$ intervals
would share an endpoint of $u$. Indeed each $w$ meets both
$u$ and its own $z$, so it contains the endpoint of $u$ on
that side. Reflect if needed.
Clip the ordinary intervals to $u$. No intersection
is lost by the interval Helly property. All left
members contain the left endpoint of $u$, and
likewise on the right. Add a short segment at
each end, extending just the designated intervals
over it. The new endpoints now have exactly
the prescribed memberships. Conversely, starting
with a segment $[0,1]$, use $[-1,2]$ for $u$,
$[-2,-1]$ and $[2,3]$ for the two $w$ intervals,
and the points $-2,3$ for the $z$ intervals.
Extend the appropriate end members to these
points. This also works with no participants.

Use one physical label per vertex on all its sites.
For each input edge $vw$ require
\[
     E_v\cap E_w=\emptyset\quad\Longrightarrow\quad
                             v\in X\ \lor\ w\in X ,
\]
where $X$ is the set of bought labels. There are only constantly many field
choices per such test. Take the disjoint union of
the site graphs. It is interval exactly when every
piece is interval. Its clique partition has at most
$|E(T)|(a+5)$ groups by restriction and singleton
markers, so Theorem~\ref{trees:interval} gives the
claimed rate.

For correctness, two intersecting subtrees that
both meet a segment intersect in that segment,
by Helly. Thus a true model supplies every
required local edge. Conversely glue the segment
models at their prescribed endpoints. Each
nonempty trace is connected and all segments
with both ends in it are spanned. Every other
retained vertex has just one interval. Every
original edge has a segment on which it is
realized, and any contact across segments is
at a node with the prescribed common membership,
hence also accounted for on an incident segment.
This gives exactly the required intersection graph.

\paragraph{Finding the partition.}
Insert the input vertices in any order. After a
successful prefix, remove its returned solution
and the next vertex temporarily. The remainder
is chordal, since the highest-node argument for
subtrees gives a simplicial vertex in every
induced subgraph. Repeatedly take a simplicial
vertex and erase its closed neighborhood as one
clique. The chosen vertices are independent, so this
gives at most $\alpha(G)$ cliques. Reinsert
the temporarily removed vertices as at most
$k+1$ singleton groups and run the first algorithm.
Thus on every call $a\le\alpha(G)+k+1$ and
$k+a\le2k+\alpha(G)+1$. Failure on a prefix is conclusive
by heredity.
This proves the other bound.
\end{proof}

For a fixed bound on the number of leaves, suppress
degree-two nodes in the host. Only finitely many
trees remain up to isomorphism. Trying each gives
the same running time for this union of host classes.
The parameter in this conclusion still includes
$\alpha(G)$ or the size of the supplied partition.
\clearpage
\unit{ordgroups}{Transitive orientations with prescribed crossing directions}
\section{When the directions between groups are prescribed}
\label{pg:setup}

Divide the vertices of $G$ into groups. Each edge joining
distinct groups has a prescribed direction. We may delete
at most $k$ vertices, respecting protection and bounded
positive purchase clauses. We want a transitive orientation
that respects every surviving prescription. There is no
bound on the number of groups, nor any uniformity assumption
on the edges between them.

This requirement differs from the one in
Proposition~\ref{px:independent}. Here there must be
\emph{one} orientation. The effect can be seen on the
path $x,a,b,y$, where $\{a,b\}$ is one group and the
other groups are singletons. Prescribe $x\to a$ and
$y\to b$. Buying $x,a$ works. Either purchase can be
undone separately but undoing both would require the
edge $ab$ to point both ways. A price comparison
made inside $\{a,b\}$ has to say what it assumes
about the other groups.

\begin{theorem}[Prescribed crossings]\label{pg:main}
Write $X$ for the deletion, and for each group $C$ put
$H_C=\overline{G[C]}$.
Specify one of the following conditions at each group,
with $j$ fixed.
\begin{enumerate}
\item $G[C]$ is triangle-free.
\item Impose the cap $|X\cap C|\le j$.
\item $H_C$ has maximum degree at most two.
\item Require $H_C-X$ to be a forest of caterpillars.
The input $H_C$ can be arbitrary.
\end{enumerate}
At each fixed rate in $k+2$ one can deterministically
offer linear lists supporting an affordable optimum.
The construction does not use fast numerical evaluation.
Decision, minimization through the cap and recovery
take deterministic $2^{o(k)}N^{O(1)}$ time. If only
the first three conditions are used, the numerical
step needs just decision SAT of fixed width.
In the fourth case the forest requirement follows from
transitive orientability of the survivor whenever $H_C$
has no triangle or four-cycle.
\end{theorem}

A caterpillar is a tree in which the vertices of
degree at least two induce a path, possibly one
vertex or the empty graph. To see the last assertion,
the complement of a comparability graph has no
induced cycle of length at least five. In a forest,
three neighbors of a vertex which are themselves
nonleaves give three arms of length two. Their
leaves are an asteroidal triple, forbidden by
cocomparability~\cite[Theorem~4.15]{JK}.
We will use the same argument to impose the
forest condition in the final verification.

\subsection{Two nested subsets per exterior vertex}
\label{pg:rows}

For $z$ outside $C$ and $v\in C$ let $r_z(v)$
be $-1,0,1$ according as $v$ is below $z$,
nonadjacent to $z$, or above $z$. Thus below
means that the prescribed arc is $v\to z$.
Define the two nested sets
\[
             U_z^1=\{v\in C:r_z(v)>0\}
                    \ \subseteq\
             U_z^0=\{v\in C:r_z(v)\ge0\}.
\]
We refer to their incidence vectors as threshold rows. Each identifies a
set which must be an upset in the chosen
orientation of $C$ if $z$ survives. This means
that every edge with one end in the set and
one outside points into the set.

\begin{lemma}[Checking the crossing prescriptions]\label{pg:triples}
The following tests characterize feasibility
of an arbitrary purchase.
\begin{enumerate}
\item Check the directed triples meeting three
groups. For two nonadjacent positions of $C$
forbid the opposite extremes $-1,1$ in any
one surviving exterior row.
\item In each surviving group require a transitive
orientation respecting all its surviving
thresholds. Include any additional restriction
on the surviving group or the local cap.
\end{enumerate}
On a fixed comparable graph, failure of any
family of upset requirements is witnessed by
at most two of its rows.
\end{lemma}
\begin{proof}
In a triple using two sites of $C$ an internal
edge $uv$ may point from $u$ to $v$ only if
$r_z(u)\le r_z(v)$. This comparison is equivalent to
\[
          u\in U_z^i\ \Longrightarrow\ v\in U_z^i
                       \qquad(i=0,1)
\]
and suffices on such a triple. For instance a value $1$
followed by $0$ would give $z\to u\to v$ with $zv$
missing. Equal entries impose no direction. For a nonedge just the
two opposite extremes are forbidden. Checking
these cases gives both directions of the
triple test.

The last assertion is the upset case of
Lemma~\ref{ori:static}. Its two-row criterion applies on
any specified survivor, including one in which the modular
decomposition has changed.

\end{proof}

One polynomial test for a family of rows will
be useful even when we do not know the orientation.
Add an independent tester for each row, adjacent
to exactly the row on the original ground and to
a common new vertex $a$ which sees none of the
original vertices. By the wedges at $a$, reverse
an orientation if necessary to have all tester
edges enter $a$. The wedges at the testers then
force their other edges to leave them. Conversely
place each tester below $a$ and below its upset.
No other comparison is necessary. This proves
the reduction to ordinary transitive orientation,
also after deleting original sites or whole
testers. With no testers just use recognition.

Write $S$ for a feasible reference. Call a set
of offered sites \emph{saved} when we will
retain its old purchases. The set is known
on the branch and its intersection with $S$
is hidden. Repeatedly we use the following
convention.

\begin{lemma}[Preserving an initial choice]\label{pg:first}
Let $|S|\le k$. For $O(k+1)$ priority lists, each
item requiring survival of a bounded set of names,
at every fixed rate in $k+2$ one can save a linear set and
offer the first surviving item of every list
on a covering branch. The same first items work
for every intermediate purchase $T$ with
$S\cap Q\subseteq T\subseteq S$, where $Q$
is the saved set. The statement holds for the
first two distinct keys when a key is a specified
name of an item.
\end{lemma}
\begin{proof}
Use Corollary~\ref{val:first} with a sentinel
per list and the purchase-root polynomial.
Give one flag to each offered item and use the
true winner in each list in the analysis. For
each earlier item require a hit on its names,
activated by the winning flag. Take all items
for the sentinel. Save a subhitter inside $S$
by Section~\ref{multi:defaults}, and include
the names on every offered winning item as well.
Earlier items stay blocked and the true winner
remains. In symbols, writing $\operatorname{first}_L(T)$
for the first surviving record of $L$ after $T$,
\[
      S\cap Q\subseteq T\subseteq S
        \quad\Longrightarrow\quad
      \operatorname{first}_L(T)=\operatorname{first}_L(S)
                             \quad\text{for all }L .
\]
For two keys use one further list
per offered winner, skipping that key entirely.
\end{proof}
\section{When every strict change requires a direction}
\label{pg:split}

A single vertex outside a group can orient many edges
inside it. If that vertex is bought, all its requests
disappear. It can itself lie on a path along which
we are trying to move a purchase. This is why it
matters that the demands along an edge are changes
of a single row on its vertices.

\begin{corollary}[Different signs on different edges]\label{pg:binary}
Use disjoint graphs with a bit constant on each surviving
component. Allow the ordinary requests, controls, observations,
positive hits and protection of Theorem~\ref{ori:price}.
An outside owner may specify a row of fixed symbols on a
component. For every edge with different entries its two
ends must have a prescribed common bit if both ends and
the owner survive. The bit may depend on the edge, subject
to the control convention of~\eqref{ori:owner-rule}.
For each fixed rate there are linear lists supporting a
repair of no greater cost at the same controls and
observations, for every feasible reference.
\end{corollary}
\begin{proof}
Use Theorem~\ref{ori:price} with no represented graphs.
In particular,~\eqref{ori:owners} is obtained by the first
panel in its proof. The input may prescribe incompatible
bits on adjacent edges if the reference buys a site
disabling one of the requirements.
\end{proof}

\subsection{Triangle-free groups}\label{pg:sparse}

Consider the union of the groups of the first
kind in Theorem~\ref{pg:main}. The other groups
will be handled later. A transitive orientation
of a triangle-free graph makes every vertex
a source or a sink. Hence the internal edges
require opposite bits. With the exterior row
values fixed, a strict change forces the edge
from its lower to its higher value. This
specifies the two endpoint bits. Equal entries
make no demand. The first part of
Lemma~\ref{pg:triples} is handled throughout
by bounded hits.

Use Theorem~\ref{lp:batch} as in
Section~\ref{init:repair} to find a set
of $O_\epsilon(k+1)$ sites leaving the
disjoint union bipartite, or reject.
Ignore protection and all exterior conditions
in this preliminary computation. Keep these
sites' actual trits in the analysis. A held
site transmits the opposite bit to its
remaining neighbors. If an internal edge
there has a fixed endpoint trit inconsistent
with its demand on a strict change, require
a purchase among the edge's ends and the
outside owner, using the known trits. As
usual, trits include the bought status.
All resulting hits use a bounded number
of physical sites. If a name belongs to a
later group, test its old survival instead
of charging it here.

Off this set take a known bipartition $\chi$.
Write $b_u=0$ for a source and $b_u=1$ for a sink.
On each surviving edge the variables $c_u=b_u\oplus\chi(u)$
satisfy $c_u=c_v$, since both $b$ and $\chi$ change there.
If $r_z(u)<r_z(v)$ and $z,u,v$ survive, then $u\to v$ is
forced. Hence the request becomes
\[
          c_u=c_v=\chi(u)=1\oplus\chi(v)
                       \qquad(r_z(u)<r_z(v)).
\]
Reversing the inequality exchanges $u,v$. This explains
why different edges of one row may prescribe different bits. The
owners in the other groups are held for now
at the reference, using their survival
polynomial, so their splits are ordinary
requests. For owners which are themselves
in the triangle-free groups use
Corollary~\ref{pg:binary}. Owners among the
fixed trits use their known survival instead.
Take along any further linear set of specified
status observations, and respect the actual
protections in this application. We have a
linear offer with a replacement of at most
the original price on these groups.

\paragraph{What the other groups must still pay.}
On this whole offer take the actual resulting
trits as hidden flags, in the original source
and sink convention. Every unlisted site in
these groups survives. The unlisted graph is
bipartite on a covering offer. Fix a bipartition
in each component. Each surviving listed neighbor
or active strict edge demand gives one required
choice of its flip. Use an instruction at
each appropriate endpoint. On an unlisted
component forbid every two opposite instructions.
Check instructions on listed ends and edges
with both ends listed directly. These checks
are sufficient, since an unconstrained component
can use either flip.

Each conflict gives a bounded hit on the
owners still to be settled. All other enabling
conditions are on the flags or are static.
The original exterior purchases hit the
active clauses. Save an old subhitter on
one linear offer. The unlisted components
can be recolored after any later change
retaining those payments. There is no
dependence on the number of appearances
of an exterior name.
\section{Keeping comparisons under a fixed number of faults}
\label{pg:faults}

We turn to the groups with a fixed cap on purchases.
The number of other groups which use a purchased
vertex as a comparison is unrestricted. A local
optimum in a group may cease to work after a
neighboring group changes its choice. We will
preserve the \emph{entire family} of legal local
purchases by keeping the statuses of a bounded
number of outside owners.

\begin{theorem}[A bounded subfamily of upset requirements]
\label{pg:core}
Let $J$ be any graph and $\mathcal U$ any collection
of subsets of its vertices. For fixed $j$, there
is a subcollection of at most $f(j)$ actual sets
such that for every $X\subseteq V(J)$ of size at
most $j$, the following are equivalent.
\begin{enumerate}
\item $J-X$ has a transitive orientation in which
every member of $\mathcal U$, restricted to the
survivor, is an upset.
\item The same is true for the subcollection.
\end{enumerate}
The bound depends only on $j$. A subcollection
can be found in polynomial time for fixed $j$.
Pairs of sets belonging to one owner can be
retained together at a factor of two.
\end{theorem}

The bound cannot be independent of $j$. On a
binary tree of height $j\ge1$ require every leaf
to be a sink by its singleton upset. Require
the root to be a sink for odd $j$, a source for
even $j$, using its singleton or the complementary
set. Delete the sibling roots along any one path
to a leaf. On the remaining root path the two
endpoint requirements are inconsistent. Dropping
the requirement at that leaf suffices, since in
every other surviving tree the original leaves
lie on one side of its bipartition. Each of
the $2^j$ leaf rows is therefore necessary.

\subsection{Guarded requests on a graph}\label{pg:guarded}

We will use two elementary finite bounds. First,
given positive clauses of width $d$, there is a
set of size bounded in $d,h$ containing a subhitter
of every hitter of size at most $h$. From the
empty choice take any unhit clause and branch on
its members up to depth $h$. Use all names on
this tree. In particular a sole hit of a clause
by such a hitter is in this set.

The other bound concerns vetoes, each forbidding one color
at a site. We isolate the part of the separator argument
also used for the unguarded bound of Lemma~\ref{rc:core}.

\begin{lemma}[A necessary neighbor of the sink]\label{pg:sink}
In an undirected graph with distinct protected vertices
$x,t$, suppose that for each $e$ in an index set there
is a distinct vertex $z_e$ adjacent to $t$ and to $v_e$.
If some $x,t$-separator of size at most $\ell$ leaves
$v_e$ reachable from $x$ for each $e$ (possibly different
separators), there are at most $\ell 4^\ell$ indices.
\end{lemma}
\begin{proof}
For a separator $D$ let $R(D)$ be the vertices reachable
from $x$ outside $D$. A separator is important if it is
inclusion-minimal and no separator of at most its size has
strictly larger reachable set under inclusion. Given a
witness for $e$, take a separator of no greater size
maximizing its reachable side under inclusion subject to
containing the old reachable side. Then choose an
inclusion-minimal such separator. It is important, and
contains $z_e$ since $v_e$ is still reachable.
The bound of Marx and Razgon~\cite[Definition~3.8 and
Lemma~3.9]{mc:4} gives at most $4^\ell$ important separators
of size at most $\ell$. Their union contains every $z_e$.
\end{proof}

\begin{lemma}[Vetoes with surviving guards]\label{pg:guard-core}

Take an undirected graph with each vertex owned
by a name, at most $b$ vertices per name.
A veto of one of $a$ colors at a vertex is
active when a given set of at most $d$ names,
including the owner of that vertex, survives.
Names with no vertex here are permitted as
guards. For all purchases of at most $h$ names
simultaneously, a sublist of size bounded only
in $a,b,d,h$ preserves feasibility of assigning
one color to each surviving component. A sufficient bound
on the number of retained vetoes is
\[
    a\,r!\,(1+h+bh\,\ell4^\ell)^r,\qquad
          r=ad+1,\quad\ell=bh+1+h.
\]
\end{lemma}
\begin{proof}
Take an inclusion-minimal sublist preserving
feasibility. For every veto $e$ in it choose a
purchase $X_e$ which becomes feasible on dropping
just $e$. Take a bad component $C_e$ at this
purchase. The veto $e$ is active there and is
the sole active veto of its color there.
Choose one active veto of each other color in
$C_e$. Let $U_e$ be the union of the guards
of these $a$ vetoes, so $U_e\cap X_e$ is empty.

\step{A common intersection}
Consider the vetoes $e$ of one color. We show that more
than $r!(m-1)^r$ such vetoes yield $m$ sets $U_e$ with
one common intersection and pairwise disjoint remainders.
Pad each with
private dummy symbols to size $r=ad+1$.
A family of more than $r!(m-1)^r$ distinct
$r$-sets has $m$ such members. For a proof
take a maximal disjoint family. Either it
suffices or its union of size at most $r(m-1)$
meets every set. Keep a most frequent member
as part of the common intersection and apply
induction after removing that member from
all sets containing it. The assertion for
$r=1$ is immediate.

\step{A common vertex}
Fix $e_0$ in the resulting family of size $m$.
Its purchase misses the common intersection
and meets at most $h$ remainders. For every
other $e$ apart from these exceptions the
selected vetoes at $C_e$ are still active
under $X_{e_0}$ if their graph vertices
remain. They omit $e_0$, since only $e$ was
selected in its color. Thus $C_e$ must meet
one of the at most $bh$ graph vertices removed
by $X_{e_0}$. Otherwise it still witnesses
failure after dropping $e_0$.

\step{An application of the separator bound}
Fix such a vertex $x$ and the subfamily of
those $e$ with $x\in C_e$. Attach the site
of each member $f$ of this subfamily to a
common fresh sink via its own new vertex
$z_f$. For each $e$ in the subfamily remove
the graph vertices of $X_e$, $z_e$ itself
and the $z_f$ whose guard meets $X_e$.
The number of vertices removed is at most $\ell=bh+1+h$.
Indeed $X_e$ removes at most $bh$ graph vertices, avoids
the common intersection, and meets at most $h$ remainders.
The position of veto $e$ is still reachable from $x$. All
other vetoes of this color whose positions are reachable
have lost a guard, so the sink is separated.
Lemma~\ref{pg:sink} bounds the subfamily at $x$ by
$\ell 4^\ell$. Thus
\[
                 m\le1+h+bh\,\ell 4^\ell .
\]
Apply the first step with $m$ one larger than this upper
bound and sum over colors. This gives the claimed size.

\end{proof}

\paragraph{The version for signed edges.}
In a signed graph a request can prescribe a
particular bit at one end of an edge provided
both ends and a bounded list of other names
survive. It can also be a point request.
Take the two-sheet graph of Section~\ref{ori:sheet}.
For a request for bit $i$ at $v$ pin $(v,i)$
to red and $(v,1-i)$ to blue, with the same
guards. These are two vetoes. Use the sublist
of Lemma~\ref{pg:guard-core} with doubled
multiplicity and retain both pins of every
request selected. On a restriction where the
base signing is balanced this preserves
feasibility exactly. The lift of a component
has two connected parts interchanged by the
sheet involution. A request chooses which part
is red. Conflicting choices are precisely a
red and blue pin on the same part. A pair
of unpinned parts can take either assignment.
We do not infer balance from the pins alone.
\subsection{Local comparisons on a prime quotient}
\label{pg:system}

We record the exact part of the positive-view
argument needed for the proof of
Theorem~\ref{pg:core}. Use a stored positive
view with bank $K$ and free graph $Q$ as in
Lemma~\ref{init:bank}. A site $y$ outside
$Q$ seeing a free vertex sees a proper nonempty
part of its bank component. Give $y$ the
spoke sign of Section~\ref{init:boundary},
using one bit per bank component and the
fixed relative signs there. On a surviving
crossing edge $uv$ of a prime node $B$ in
a raw modular tree of $Q$, a site $y$ seeing
just one end forces a direction by the wedge
at that end. Call this a pin, active on
survival of $u,v,y$. A crossing edge at $B$
joins two different children of $B$.

\begin{lemma}[Sign equations for pins at a prime node]\label{pg:local}
At each such node $B$ there is a signed graph
on its actual sites, with one guarded bit
requirement per pin, having these properties.
\begin{enumerate}
\item On a restriction retaining $K$ and passing
$\mathcal W$, with the true spoke signs, all
these systems are feasible.
\item On any restriction, if the system at $B$
is feasible, an induced path of at least four
vertices all of whose edges cross children
of $B$ can be oriented with alternating turns
and respecting the pins on those edges.
\end{enumerate}
If $B$ is comparable in the positive view,
the underlying signing can use just equality
on the edges of $B$.
\end{lemma}
\begin{proof}
For a comparable node choose a reference
orientation on $B$. Put an equality on each
edge. A pin requires the bit saying whether
its crossing edge must be reversed. The
proof of Lemma~\ref{ori:agree}, applied to
the connected survivor in $B$ containing the
two pins, gives consistency. To detail the
scope of this invocation, a proper node is
contained in the radius-two ball of any
member by an outside neighbor. One such
ball together with the two origins and $K$
passes $\mathcal W$ by
Lemma~\ref{ori:localhost}. Its orientation
restricts on $B$ to a common reversal on
crossing edges. On the connected surviving
part the two monotone cuts have a fixed
relative sign by Lemma~\ref{ori:universal}.
This compares the two pins to the chosen
reference. For a comparable root use
Lemma~\ref{ori:agree} on that component
of $Q$ alone. No orientation of any other
component is involved. Conversely one
common reversal on a path gives the required
directions.

\step{A noncomparable node}
It remains to treat a noncomparable node.
It is necessarily a component root, by
local comparability, and its diameter exceeds
$16$. Write $B$ for the whole component.
At every site $u$ choose a transitive orientation
$O_u$ of the raw ball $B_{16}(u)$. As in
Lemma~\ref{init:balls} the variable at $u$
says whether to reverse the directions it
proposes. Use just the edges crossing children
of $B$ as signed edges. If $a_u(v)$ denotes the bit for
an incoming edge at $u$ in $O_u$ and $x_u$ indicates reversal
of that proposal, impose
\[
    x_u\oplus x_v=1\oplus a_u(v)\oplus a_v(u)
                  \quad(uv\text{ crossing children of }B).
\]
A pin requiring sign $s$ at $u$ on $uv$ adds the equation
$x_u=s\oplus a_u(v)$ when the two ends and its origin survive.
The other end then agrees. In particular on a
path of crossing edges every turn at a
nonadjacent pair alternates, since both
proposals there use the same reversed or
unreversed local orientation. This proves
the second assertion.

We prove necessity on one connected component
$C$ of the survivor in $B$. Its true orientation
comes from normalization at the retained
triple. All distances used to choose the
following balls are in the raw $B$.
By Lemma~\ref{ori:child}(1) any edge at $u$ crossing
the raw root also crosses the root in $B_5(u)$. Indeed
the raw diameter exceeds sixteen, so every vertex has
eccentricity greater than eight. The lemma also applies
to $B_{16}(d)$ whenever $B_3(u)\subseteq B_{16}(d)$.

\step{A component with a nearby center}
If $C\subseteq B_8(d)$ for some $d\in C$,
compare all pins in $C$ with $O_d$.
Every pinned edge crosses root children
of $B_{16}(d)$ by that observation since every endpoint is within
eight of $d$.
Adjoin $K$ and the two origins for any
pair of pins. The local orientation and
monotone-cut argument above proves the
same required reversal for those two pins
relative to $O_d$. Use this common reversal,
arbitrary if there is no pin. Transfer it
from $O_d$ to each $O_u$ on $B_5(u)$.
All incident raw crossing edges reverse
together in this comparison, giving the
required assignment on $C$.

\step{A component of large radius}
Otherwise $C$ has prime root. For each $u$
take an induced path $P_u$ inside $C$
as far as ambient distance four, staying
in $B_4(u)$, by taking a shortest path
to that distance. Compare the true orientation
to $O_u$ on one of its edges $e_u$, obtaining
the bit at $u$. The comparison in the proof
of Lemma~\ref{init:balls} works for every
raw crossing edge $uv$. In the component
of $C[B_5(u)]$ containing $u,v$, both
$P_u,P_v$ cross root children. In the raw $B_5(u)$ the edge $uv$
and the path $P_v$ both cross root children. With $T$
the true orientation this yields
\[
   \rho_{uv}(O_u,O_v)
      =\rho_{e_v}(O_u,O_v)
      =\rho_{e_u}(O_u,T)\oplus\rho_{e_v}(T,O_v)
      =x_u\oplus x_v.
\]
Here $\rho_{e_v}(O_u,T)=\rho_{e_u}(O_u,T)$ by the first
comparison on $C[B_5(u)]$. Hence the proposals agree.

Every edge crossing children of $C$ is a
raw crossing as well. The intersection of
a raw child with $C$ is a module proper
in $C$, since a single child has ambient
diameter at most two. Moreover for an edge
$uv$ crossing children of $C$, the proposal
at $u$ agrees with the actual orientation
on $uv$. Indeed in the above component of
$C[B_5(u)]$ the root child containing $u$
lies in $B_2(u)$ and is a module in $C$
by the same exterior argument. Thus $uv$
and $e_u$ reverse together in that comparison.

If a pin at $uv$ no longer crosses children
of $C$, take a vertex $w$ of a neighboring
child of the child containing $u,v$. It sees
both ends. One of $uw,vw$ is split by the
same origin and crosses children of $C$,
so its proposed direction obeys the pin.
At the common end of this edge and $uv$
use the radius-$16$ ball together with the
origin and $K$. In this local orientation
the two pins prescribe the same relative
reversal as in the proposals, since both
edges cross root children of the ball.
Indeed the wedges prescribe their directions
from the same spoke sign and changing that
sign reverses both. Thus the original pin
is respected as well. This proves feasibility.
\end{proof}
\subsection{Only boundedly many testers are indispensable}
\label{pg:proofcore}

\begin{proof}[Proof of Theorem~\ref{pg:core}]
Pass to an inclusion-minimal subfamily preserving
all the specified answers. Give it the independent
testers and common neighbor $a$ of
Section~\ref{pg:rows}, and add the formal
isolate $o$. Call the resulting graph $A$.
For each remaining tester $e$ there is a set
$X_e$ of at most $j$ original vertices such
that
\[
              A-X_e\notin\mathcal W,\qquad
              A-S_e\in\mathcal W,\qquad
              S_e=X_e\cup\{e\}.
\]
This follows from Lemma~\ref{ori:reroot} and
the tester construction. Write $h=j+1$.
We partition the indispensable testers according to
a history of the scan and a choice of bits at its bank.
There are boundedly many such cases in $h$. Within each
case we record a bounded set of names $L$ and show
\[
         e\notin L\quad\Longrightarrow\quad
            A-(S_e\setminus\{e\})\in\mathcal W .
\]
Since $S_e\setminus\{e\}=X_e$, every tester assigned to
the case must lie in $L$.

\paragraph{A bounded family of scans.}
Use the empty-query scan of Lemma~\ref{init:bank}
on the full graph with initial bank $\{a,o\}$.
Here we may spend a function of $h$ on the
number of histories. On a covering history
remove only members of $S_e$. On a cheap
failure branch on the choice of one buyer
off the bank. At a new type consider its
proposed sample, triple and diagnostic, and
all still unprotected overlaps of its support
with earlier registered supports. Either buy
one site of these proposals and repeat the
scan, or hold them all and register. On every
other retention proposal likewise buy a member
or hold the entire proposal. Use a deterministic
choice of the next test in all these steps.

On a covering history a registered witness
needs a member of $S_e$. No two registered
witnesses can use the same such member since
their entire overlap has been kept. There
are at most $h$ registrations and $h$ purchases.
In fact Corollary~\ref{ori:overlaps}
bounds the total number of repeated support incidences
by $O(h)$, including at most one top per support.
The samples and distinguishing sites are retained in
the bank on every later ground, and the radius-$34$
bound uses the metric at registration. The bank thus has size
bounded in $h$ before the full-contact and
connector steps. As in Lemma~\ref{init:bank}
those steps add only a bounded number of
sites. In the full-contact argument use the
snapshot at the start of that phase. All
chosen sites and witnesses, even ones since
bought, were present there. The bound on
cheap supports justifies the local triangle
test. Truncate histories at these bounds.
The branching and depth are bounded in $h$
alone. Indeed a cheap failure provides at most $T$
choices off the bank. A proposed retention has bounded
size except for overlaps, whose total size was just
bounded. The connector and full-contact steps contribute
$O(h+1)$ further successful retentions. Only boundedly many testers can be
explicitly bought on any of these histories
together. Count them separately.

Fix a history and consider the remaining
testers $e$ for which it covers $S_e$.
The ground left by the scan still contains
$e$. Its bank $K$ avoids $S_e$. The stored
views cover minima on every further restriction
retaining $K$, by the same discovery proof.
Use the original $X_e,S_e$ for removals on
this ground, ignoring sites already bought.

\paragraph{The testers never enter a free graph.}
In every registered view $a,o$ have equal
switch bits. Otherwise every original site
sees exactly one of $a,o$. In a positive
view $a,o$ are adjacent. A tester sees both
or neither, and the testers missing both
are independent. Thus any nonisolated such
tester lies within two of an anchor. In
a negative view the two tester shores are
cliques. The two anchor stars and the two
cliques cover the graph. A path through
their connected union needs only boundedly
many steps, since each of these four sets
has diameter at most two. In the positive case all original
vertices are within one step of the adjacent anchors.
In the negative case connect two of the four sets when
they intersect or have an edge between them. Within any
one component of this auxiliary graph one can visit
at most four sets on a shortest route. Thus distances
in a component are at most $4\cdot2+3=11$. This contradicts the ball bound for
a long regular rim at registration. With equal
bits every tester sees exactly one of $a,o$,
so restoring $e$ cannot change any free graph.

Fix also the bits used on bank components.
In positive views these determine the relative
spoke signs as in Section~\ref{init:boundary}.
In a signed negative component they determine
potentials on the bank. Use bits from the
witness for $S_e$, with arbitrary values
where no constraints apply. The bank and
number of views depend only on $h$ in size.
Consequently it suffices to bound the number
of testers for each such set of choices.

\paragraph{Negative views.}
Take the signings on the full ground left by
the scan, as in Section~\ref{init:strip}.
Do not do the approximate repair. On the
free graph after $S_e$ the signings are
balanced by the bank-top argument there.
They remain balanced after restoring $e$.
On the remainder of each signed component
use the exterior expressions of
Section~\ref{init:boundary}. Check exterior
edges under each possible surviving outside
site $z$ by bounded hits. For a free neighbor
$v$ of an exterior $y$ use the actual
requested value $\sigma(yv)\oplus b_y$
at $v$ with guards $y,z$. There is no need
to have a potential before the purchases.

All these conditions hold on $S_e$.
Use the bounded family of hitting names of
Section~\ref{pg:guarded} on the bounded hits.
Use the signed version of
Lemma~\ref{pg:guard-core} on the disjoint free
graphs and keep all the names in the selected
guards. Each free site has just two sheet
occurrences. The number of kept names depends
only on $h$. If $e$ is outside them, removing
$e$ from the purchase leaves every required
hit in force and all the selected requests
unchanged. The signed lemma therefore gives
the full assignments also after restoring $e$.
This rules out a later minimum of negative
type by Lemma~\ref{init:turn}.

\paragraph{Positive views.}
Keep a bounded set of names for the short-turn
hits of Section~\ref{init:boundary}. There can
be at most $h$ noncomparable free component
roots, since those components are disjoint
and each needs a purchase in $S_e$. A
surviving free graph in one of these views
is comparable by normalization at its triple.
For each such root use the signed version of
Lemma~\ref{pg:guard-core} in the system of
Lemma~\ref{pg:local}, keeping all names in
its selected guards. Again the base signed
graph does not change on restoring $e$.

There may be too many comparable prime nodes
to apply this calculation separately at each.
Give each such node one token. Whenever two
pins there ask for opposite reversals relative
to its reference, require a hit on the union
of their guards and the token. In symbols, for opposite pins $p,q$ at $B$
use the clause
\[
                   A_p\cup A_q\cup\{\tau_B\},
       \qquad A_p=\{\text{two ends and the origin of }p\}.
\]
For the witness $S_e$
pay a token exactly when both pins of some
opposite pair survive. In such a node the
survivor is disconnected by
Lemma~\ref{pg:local}. It must have lost
an entire child, since a surviving representative
in every child would keep it connected.
Emptied children charged to distinct nodes
are disjoint. A descendant with a live pin
cannot be in an emptied child. At most $h$
tokens are therefore paid over the disjoint
free graphs.

Use the first bound of Section~\ref{pg:guarded}
at cap $2h$ on these clauses. Every paid
token is a sole hit of a clause and belongs
to the resulting bounded set. Include all physical names of this bounded set in $L$. For every token in that set,
apply Lemma~\ref{pg:guard-core} on just its
node with the equality signing and keep the
selected guards. Only boundedly many applications
are necessary even if some nodes are nested.
For $e$ outside all these names the old token
choices still suffice after restoring $e$.
An unpaid node has no opposite pair, and at
a paid node the full equality system is
feasible by the guarded sublist. Thus every
system of Lemma~\ref{pg:local} is feasible
and all the short turns pass.

If a minimum positive failure existed after
restoring $e$, the nonfree stretches would
be short as in the conclusion of
Theorem~\ref{init:mod}. A wholly free rim
was absent before restoration and cannot
appear. On every longer free run the induced
path crosses the children of one raw prime
node. Lemma~\ref{pg:local} supplies alternating
turns consistent with the two endpoint
directions. These paths need not share a
global choice of the internal orientations.
Each contributes the correct length parity.
Summing around the rim again contradicts
odd length.

We have excluded both kinds of minimum failure
on the graph after deleting $X_e$. This contradicts
its defining property. Thus every indispensable
tester lies among the boundedly many names
recorded over the histories and choices of
bits. At fixed $j$ one can extract an
inclusion-minimal subfamily by trying to drop
each row and checking all permitted masks
using the polynomial tester reduction. A
bundle of two rows may be kept whenever one
is selected, since adding back any original
rows preserves the equivalence. This proves
the theorem.
\end{proof}
\subsection{The choices in a group with a fixed cap}
\label{pg:table}

Use Theorem~\ref{pg:core} with the second kind
of group in Theorem~\ref{pg:main}. The proof
needs the existence of the bound for a fixed
$j$, and permits a large polynomial exponent
depending on that cap.

\paragraph{Which groups need a computation?}
Give each group one formal token. If its intact
graph is not comparable require its token.
For each one or two exterior owners incompatible
on the intact group, require a hit among those
owners and the token. Use both threshold rows
of each owner. The reference $S$ together with
tokens of the groups meeting $S$ hits all
these clauses at total cost at most $2k$.
Use Lemma~\ref{S:lem:positive} and save the
physical names on the offer. Call a group
named if its token is offered. In any unnamed
group, after the saved payments are kept,
all surviving owners are consistent already
on the intact group by Lemma~\ref{pg:triples}.
This remains true after further deletions.

\paragraph{A table stable under changes elsewhere.}
For a named group $C$ and a subset $L$ of
outside owners let $\mathcal F_C(L)$ consist of sets
$X\subseteq C$ of at most $j$ buyable sites such that
$G[C\setminus X]$ has a transitive orientation respecting
all rows of $L$. Only internal eligibility
and graph and row tests enter this definition.
Use the exterior protected owners in every
table. Theorem~\ref{pg:core} shows that for
any set of surviving owners the full family
equals the family for some subset of at most
$f(j)$ of the buyable survivors together with
all protected owners.

For each $C$ list all subsets of at most $f(j)$
outside buyable owners, including the empty
set, in order of increasing size of the
corresponding feasible family. Compute this
size by enumerating the local purchases and
testing the rows. For the true surviving buyable owners
$U$ an entry $L$ is live when $L\subseteq U$. Then
\[
            \mathcal F_C(U)\subseteq\mathcal F_C(L),
       \qquad
       \min_{\substack{L\subseteq U\\|L|\le f(j)}}|\mathcal F_C(L)|
                              =|\mathcal F_C(U)|.
\]
The equality uses Theorem~\ref{pg:core}. Thus every first live
entry, under arbitrary tie breaking, gives exactly the same
\emph{family} as all live owners together.
Apply Lemma~\ref{pg:first} on these lists.
Save all offered winner names and the
blocking offers for their predecessors.
As long as every one of these saved decisions
keeps its old status, the first entry remains
the same even if unobserved sites change in
both directions. In particular the local
predicate is preserved. Extra purchases of
saved exterior owners only relax it.

\paragraph{Prices after further reservations.}
Suppose a further linear number of purchase
decisions have been designated. In each named
group we want a cheapest member of the winning
table agreeing with the old designated statuses,
including the saved ones in that group. For a
large fixed $B$, guess the old purchased members
in each group having more than $B$ designated
sites. If there are $n_C$ such positions in
one group, this takes $O_j(\log(n_C+1))$
bits because at most $j$ were bought. The total
is $O_j(\sum_C n_C\log(B+1)/B)$, with the
sum taken over the large groups. Similarly
guess the true entries of menus longer than
$B$, or use Lemma~\ref{ori:boundedmenu}.
For each other group try the at most $2^B$
settings and the at most $B$ entries of its
menu locally. Offer the members of one selected
minimum per feasible case. Each contributes
at most $j$ sites. Include all designated
names, using just the old designated purchases
in unnamed groups. The rate can be made as
small as desired after the preceding list
constants have been fixed. The optimal local
choices for the true cases now have linear
total support and remain feasible together.
\section{Reading a comparison along missing edges}
\label{pg:dense}

We now work with groups of the third and fourth
kinds. Use $H$ for the disjoint union of their
internal complements. An edge of $H$ is a
nonedge of the original graph. We call the edges of $G$
positive. Given a current purchase $T$, use the profile
\[
         R_T(v)=\bigl([v\in U_z^0],[v\in U_z^1]\bigr)_
                       {z\notin C\cup T}
                         \quad (v\in C).
\]
Write $R(v)$ when $T$ is fixed. We can read this vector even
at a temporarily absent site. For an edge of
$G$ inside the group, the two vectors must be
comparable coordinatewise. A strict comparison
forces its direction from the smaller vector
to the larger one.

For each group include the following bounded
hits, as well as the first part of
Lemma~\ref{pg:triples}. On each set of at most
$24$ sites with up to two specified exterior
owners test existence of an internal transitive
orientation respecting their thresholds. A
failure gives a hit on these sites and owners.
In particular, the test excludes two opposite
directions on one edge. It also excludes a
binary threshold changing on each of two
$H$-edges completely joined to each other
in $G$. Indeed the four positive cross edges
must all compare the two pairs in the same
direction by the wedges. In the fourth kind
of group also hit every cycle of length three
to six in $H$ and every induced subdivided
claw with three arms of length two.
All these tests are necessary.

\begin{lemma}[Inside a caterpillar]\label{pg:pins}
On a restriction meeting the bounded hits,
each caterpillar component of $H$ admits a
transitive orientation of its positive edges
respecting all the surviving exterior rows.
\end{lemma}
\begin{proof}
The assertion concerns the graph of positive edges
induced by the vertices of the caterpillar.
Write $c_1,\ldots,c_m$ for the spine in order,
placing each leaf in the block of its center.
Handle one or two vertices directly. Within
each block the leaves form a clique in $G$
and have pairwise comparable vectors. Order
them by these vectors, resolving ties arbitrarily.
The center misses all of them in $G$. Between
blocks use increasing indices or their reverse
on every positive edge. Both choices give
transitivity before imposing rows. The only
missing comparisons between blocks are consecutive
centers and neither block allows a two-edge
directed route between them.

\step{A common block direction}
In every transitive orientation the interblock
comparisons all use one of these two directions.
For $m\ge2$ take the path in $H$ from an end
leaf to an opposite end leaf. Its chords of
index differences two and three in $G$ must
point consistently along the path or against it
by Lemma~\ref{ori:generator}. The same follows
for all longer chords by transitivity. Changing
one end leaf keeps the chord from its center
to the opposite end leaf. For an interior leaf,
take its path to the right end leaf. Agreement
on the chord from its center to the right end
leaf fixes its comparisons to later centers.
Use the other end for earlier centers.
Comparisons of leaves at different centers
then follow by a wedge using the center of
one of them.

\step{Bringing conflicting comparisons close to the spine}
A strict threshold comparison between blocks
will be called a pin on the block direction.
If the two indices differ by at least four,
use the center two positions after the earlier
one. The two positive edges via that center
include a strict change of the same sign. Indeed if the bit
is zero at the earlier end and one at the later end, its
value at the intervening center gives either the first or
the second strict comparison. Both index distances are
smaller. Repeating finds a pin with index difference
at most three. If there are opposite pins we
can therefore use two such short pins.

Suppose first their indices together span at
most $14$ steps. Retain the spine segment
between the extreme indices, one more site at
each end using an end leaf when necessary,
and the pin endpoints. This keeps the relevant
centers nonleaves. On at most $21$ sites with
two owners the common direction just proved
is impossible. This was a bounded test.

\step{Separated pins}
Otherwise the two index intervals are disjoint.
Write them $[i,j]$ and $[r,s]$ in increasing
order, with respective endpoints $x,y$ and
$v,w$. Their gap is at least nine. Up to
complementing all thresholds and reversing
the comparisons take thresholds $p,q$ with
\[
            p(x)=0,\quad p(y)=1,\qquad
            q(v)=1,\quad q(w)=0 .
\]
The short padded segment from $i$ through
$j+3$ forces $p(c_{j+3})=1$. Otherwise the
positive comparison from $y$ to that center
opposes the first pin. On the $H$-path from
$x$ to $y$ some edge changes $p$. All edges
on the $H$-path from $c_{j+3}$ to $w$ are
completely joined in $G$ to this edge.
The bounded test for two split edges implies
$p(w)=1$. The symmetric argument gives
$q(x)=1$. But at the positive edge $xw$ we now have
\[
         (p(x),q(x))=(0,1),\qquad(p(w),q(w))=(1,0).
\]
These two thresholds force opposite comparisons, a
bounded violation. Thus
one block direction works.
\end{proof}

\subsection{Between two components}\label{pg:join}
A surviving group of the third kind consists,
in $H$, of paths and possibly intact cycles.
Require a purchase on each entire cycle of
length at least five. An intact triangle or
four-cycle causes only the bounded local tests.
For a triangle the positive graph is empty,
and for a four-cycle it has two disjoint edges
whose directions can be selected independently.
In the fourth kind we need a forest. Once the
bounded hits hold, each vertex of $H$ has at
most two nonleaf neighbors. Otherwise take
one further neighbor at each of three such
neighbors. Any repetition or extra edge gives
a cycle of length at most five, and in the
absence of both we have the prohibited subdivided
claw. Thus a forest satisfying the hits has
only caterpillar components.

There is just one remaining type of conflict.
Use a site $a$ and an induced path in $H$
in the same group
\begin{equation}\label{pg:path}
                     x,u,\ldots,v,y
\end{equation}
all of whose vertices see $a$ in $G$. Two
exterior owners require $x$ strictly below
$a$ and $y$ strictly above it. Reverse the
path if needed. This is impossible because
the sign at $a$ propagates along all the
nonedges of $G$ on the path. Call the portion
from $u$ through $v$ its interior $I$. The
bounded cases, including a single conflicting
endpoint, are already excluded.

\begin{lemma}[Conflicts on a path of nonedges]\label{pg:complete}
When the bounded tests and the indicated cycle
conditions hold, the group is feasible exactly
when it contains no conflict~\eqref{pg:path}.
In a shortest conflict for a fixed $a$, allowing
all surviving owners and requiring just that the
new interior be a subpath of the original one,
\[
                     R(z)=R(a)\quad(z\in I).
\]
\end{lemma}
\begin{proof}
Two components $A,B$ of $H$ must compare uniformly
across their complete join. Suppose a threshold
$p$ requires $A$ before $B$ and another $q$
requires $B$ before $A$. A point of $A$ of type
$(p,q)=(0,1)$ or a point of $B$ of type $(1,0)$
can serve as the common $a$ of these opposite
requests. Join their other ends by a shortest
path in the opposite component. Without either
type, both $A$ and $B$ contain points of types
$(0,0)$ and $(1,1)$, since the strict comparisons
are witnessed. Thus $p$ changes on an edge of
each, contrary to the two-edge bounded test.
If no directions conflict, for each component $A$ compute
the score used at series nodes in Lemma~\ref{ori:static},
\[
       \psi(A)=\frac1{|A|}\sum_{v\in A}\sum_p p(v)
\]
over surviving threshold rows $p$. For a forced direction
from $A$ to $B$ every cross pair is nondecreasing in every
row, and one pair is strict in some row. Thus $\psi(A)<\psi(B)$.
Sort by score and substitute the internal orientations of
Lemma~\ref{pg:pins} and the bounded cases.
Finally, every interior vertex $z$ compares to $a$ in $G$.
If $R(z)\ne R(a)$, then $z$ is forced strictly below or
strictly above $a$ by a surviving row. In the former case
use the subpath from $z$ to $y$, and in the latter the
subpath from $x$ to $z$. Either contradicts minimality.
\end{proof}

\paragraph{Meeting the remaining intervals.}
We record a useful implementation of the
selection on a fixed collection of disjoint
linear tracks. Suppose each interval requires
a purchase when a specified bounded set of
guards survives, with the whole family given
explicitly. On the old assignment the active
intervals have a packing of size at most $k$,
since each must contain an old buyer.
At every fixed rate we can mark a linear
number of positions meeting all active
intervals on a covering branch. Indeed, use
Lemma~\ref{ori:filter} with the guards activated
by the old survival polynomials. For each
proposed family of guards greedily take
the earliest right endpoint, removing all
intervals it pierces, and repeat on each
track. The intervals selected to justify
the piercings are disjoint. A packing exceeding
the constant multiple of the scale required
by that lemma gives its alternative distribution
by uniform choice from the packing. The mass
on active intervals is at most $k$ divided by
the packing size. The other outcome gives
the desired marks. For any interval avoiding
them require a hit on its guards and save a
subhitter inside $S$. Thus every conflict
still possible after the saved purchases meets
a mark. On cyclic tracks first mark an arbitrary
site of each required cycle and apply this
procedure to intervals avoiding the marks.
These marks are for locating the conflicts.
They need not be buyable. In particular the algorithm
has obtained a mark set $M$ and saved names $Q$ such that
\[
   (\text{guards of }I)\cap(S\cap Q)=\emptyset
                        \quad\Longrightarrow\quad I\cap M\ne\emptyset .
\]
We next turn the marks into actual candidate purchases.
\section{Moving the purchases in the dense groups}
\label{pg:move}

We give two constructions. Both save a linear
set $Q$, starting with an offer for a subhitter
of all bounded tests and the given positive
clauses. Throughout the construction consider
\begin{equation}\label{pg:between}
                        S\cap Q\subseteq T\subseteq S .
\end{equation}
Enlarging $Q$ narrows this range. We first
prove a statement about all conflicts still
present after $T$. Only at the end do we
move the actual purchases.

\subsection{Paths and circles}\label{pg:tracks}
For each path or cycle track of the third kind
list the constraints~\eqref{pg:path} as intervals
of the entire path from $x$ to $y$ with guards
$a$ and the two owners. There are polynomially
many such intervals. List the whole required
circles as well. There are at most $k$ of the
latter on a feasible input, since they are
disjoint. Use the marks of Section~\ref{pg:join}.
Take as possible centers the marks and their
immediate track neighbors. Every remaining
conflict on a track has a center in its
interior.

For a center $c$ and direction $\eta$, write $v_j$ for
the site at distance $j$ in direction $\eta$, stopping
at the end of the track or before revisiting $c$.
Give each exterior owner $z$ an entry at
\[
            j_z(c,\eta)=\min\{j\ge1:r_z(v_j)\ne r_z(c)\}.
\] Omit an
owner with no difference. Order entries by
distance from $c$, breaking ties consistently.
Only the owner's survival is tested, even
if the named track position is bought.
Use Lemma~\ref{pg:first} and reduce each
menu to a constant number of choices by
Lemma~\ref{ori:boundedmenu}, saving the
blocking names for the first choices. Thus
the first differences are the same for
every $T$ in~\eqref{pg:between} on the covering
branch. In particular the first finite value among
surviving owners equals
$\min_{z\notin T}j_z(c,\eta)=\min_{z\notin S}j_z(c,\eta)$,
with the minimum restricted to exterior owners. Take as candidates the intervals
between the two offered first differences
through $c$, retaining valid intervals and
adding the required full circles. This family
$\mathcal D$ has linear size.

For each $I\in\mathcal D$ give one token.
For each of the original conflicts whose
whole path is $I$, require its token or one
of its guards bought. At allowance $k+|\mathcal D|$
these clauses are hit by $S$ and the tokens
of intervals met by $S$. Use
Lemma~\ref{S:lem:positive} and save its
physical offer. It follows that these clauses
remain hit by $S\cap Q$ and the same tokens.

Now take any conflict surviving $T$ and shorten
it within its path for the same $a$, allowing
new witnessing owners. The interior vectors
equal $R(a)$ by Lemma~\ref{pg:complete}.
Its endpoints are therefore precisely the two
first differences from any interior center.
The shortened interval belongs to $\mathcal D$.
Since its guards survive $T$, its token is
true, so $S$ hits it. Thus every remaining
conflict contains a candidate interval actually
met by $S$.

Offer the last eligible position in each
nonempty candidate interval, using the forward
direction on a cyclic track. From an old buyer
needed for some such intervals, take the nearest
of these last positions forward, including the
old position itself, among intervals containing
that buyer. It belongs to every one
of them. Indeed for each such interval the forward subarc
from the old buyer to its last eligible position lies inside
the interval. The shortest of these subarcs lies in all of
them, including in the cyclic case.
A whole circle alone can use any eligible
position there. Consequently we can retain
the saved purchases, keep any additional
specified old purchases, and move each other
old purchase to at most one offered position
in its own group. Coalesce repetitions. This
hits every candidate hit by $S$. Any violation
surviving the replacement would already have
survived $S\cap Q$, whose shortened conflict
has just been hit. Thus the price does not
increase. This argument applies even after
other groups change, provided their saved
purchases remain, since the constraints are
positive.

\subsection{Locating the spines in an arbitrary graph}
\label{pg:spine}

For a group of the fourth kind we do not know
the tracks. A center may have many leaves and
may itself become a leaf. We will locate the
ends of the \emph{interior} $I$ in~\eqref{pg:path}
and protect a potential restored choice of
$a$ by one linear dependence.

Let $B$ be the initial saved set from the
bounded hits, restricted to these groups.
All the bounded internal tests hold after
$S\cap Q$. The structural tests on $H$ alone
are hit by $S\cap B$, so in $H-B$ every site
has at most two nonleaf neighbors. The same
holds in $H-T$ for~\eqref{pg:between}.

For each $b\in B$ take the first two distinct
keys $x$ in the list of triples $b,x,y$ with
$bx,xy$ edges of $H$ and $y\ne b$. All three
positions must survive. Apply Lemma~\ref{pg:first}.
For a surviving $b$, these two keys, or the
shorter list with its sentinel, cover every
nonleaf neighbor of $b$ for any such $T$.
Let $P$ contain all offered keys outside $B$,
and let $D$ be the nonleaves of $H-B$.
Build $L$ on $B\cup P\cup D$ with all offered
edges $bx$ and all $H$-edges on $P\cup D$.
Then $L$ contains every nonleaf and every edge
between nonleaves of $H-T$. Indeed an outside
nonleaf seeing a retained member of $B$ is
in $P$, and any other outside nonleaf is in $D$.

Start the marks at
\[
                 M=B\cup P\cup(N_{H-B}(P)\cap D).
\]
There are linearly many marks and incident
edges of $L$. The number of offered edges
from $B$ is linear. In $D$ each site sees
at most two others of $D$, and each member
of $P-D$ has at most one neighbor in $H-B$.
Every site of $L-M$ belongs to $D$ and has
$L$-degree at most two. If it is a surviving
nonleaf in $H-T$ it misses every surviving
site of $B$. Components of $L-M$ are paths
and cycles.

Mark one position on each such cycle. These
cycles are disjoint in the actual graph $H$,
so more than $k$ reject. On the remaining
tracks enumerate every interval which can be
the interior of~\eqref{pg:path}, with the
two endpoints $x,y$, the site $a$ and the
two owners as guards. Use Section~\ref{pg:join}
to add the resulting marks to $M$ and the
blocking offers to $Q$. The degree and number
of marks are still linear in total. On every
intermediate purchase any surviving conflict
has an interior meeting $M$, since its interior
vertices are nonleaves. We never enumerate
paths through the arbitrary subgraph on $M$.

\paragraph{First differences at the exits.}
For each directed step from $M$ into a path
of $L-M$ make one scan in that direction.
Include a return to a marked vertex as the
last forward neighbor if the path has one.
At each position $r$ in the path take the
following entries, in order of the positions,
breaking ties arbitrarily.
\begin{enumerate}
\item For the next $L$-neighbor $w$ use an item
$\{z\}$ for each outside owner whose row differs
on $r,w$. The forward neighbor need not survive
for this item.
\item For each $H$-neighbor $w$ outside $L$
use the item $\{w,z\}$ for the same difference.
\end{enumerate}
Use Lemma~\ref{pg:first}. Add the offered
positions $r$ to $M$ to form a set $E$.
The scans used the original $M$.

\begin{lemma}[The ends of a shortest remaining conflict]\label{pg:ends}
On any intermediate purchase, fix a surviving
conflict and minimize the length for its $a$
among conflicts with interior contained as a
subpath of the given interior. Both ends
$u,v$ of this new interior belong to $E$.
\end{lemma}
\begin{proof}
Consider $u\notin M$ and start from the last
mark of the interior when going from $v$
towards $u$. At an earlier unmarked position
$r$ of this scan the two path neighbors are
nonleaves of $H-T$. The forward one is also
internal. It therefore has the same profile $R_T(a)$ as
$r$ by Lemma~\ref{pg:complete}. Any other
surviving neighbor $w$ must be a leaf, since
a third nonleaf is impossible. Its only neighbor in $H-T$ is
$r$, which differs from $a$. Moreover $a$ misses $r$ in $H$,
so $w\ne a$. Thus $w$ sees $a$ in $G$. If $w$ had a
different profile from $r$, its strict
comparison to $a$ and the appropriate end
of the path would give a shorter conflict
with interior still inside the old one.
Thus there is no earlier live entry.

At $u$ the differing neighbor $x$ cannot
be in $B$. It is either the forward
$L$-neighbor or outside $L$. Indeed $u$
has no neighbor in $P$ outside $D$, by
the definition of $M$, and every live
edge to a member of $D$ is in $L$.
The arrival edge itself cannot give a
difference. Hence $u$ is the first position
with a live item and is in $E$. The other
end follows by reversing the scan.
\end{proof}
\subsection{An identity that prevents restoring the wrong point}
\label{pg:identity}

Take cells consisting of the individual sites of
$E$ and the components of $L-E$ incident to $E$.
Their number is linear by the degree bound
outside the first marks and the total degree
of those marks. The nonsingleton cells are
paths, with no other exit from their internal
vertices. Every simple $L$-path with ends
in $E$ is a union of whole cells. So is
every $L$-cycle, since each cycle meets $M$.
Offer one eligible representative of each cell
having one.

For every $u\in E$ use two lists of pairs
$(x,z)$ with $x$ an $H$-neighbor of $u$
and $z$ an outside owner. One list requires
$r_z(x)<r_z(u)$, the other the reverse
strict inequality. Take the first two
different neighbor keys with both sites
surviving, by Lemma~\ref{pg:first}. Save $E$
and all offered neighbors and owners. Let
$J$ consist of $E$ and these offered neighbors,
and retain the two thresholds of each offered
owner in the group in which it was offered.
There are linearly many such group and
threshold pairs.

\paragraph{A purchase outside the path.}
Consider a shortest conflict from
Lemma~\ref{pg:ends} on a purchase $T$ as
in~\eqref{pg:between}. Suppose for a
contradiction that its entire interior $I$
survived $S$. At $u$ the offered choices
include a pair $x',z'$ surviving $S$ such
that $x'$ sees $a$ in $G$ and
$r_{z'}(x')<r_{z'}(u)$. To see this, the
original choice $x,z$ works on $T$ and
at most one neighbor of $u$ there can
miss $a$ in $G$. Two would give a four-cycle
in $H-T$. The first two keys on $T$ are
the first two on $S$. Use the symmetric
choice $y',w'$ at $v$. By
Lemma~\ref{pg:complete} there are retained
thresholds $p,q$ with
\begin{equation}\label{pg:threshold}
       p(x')=0,\quad p(I)=p(a)=1,\qquad
       q(y')=1,\quad q(I)=q(a)=0 .
\end{equation}
We read the raw rows at $a$ even if $S$
buys it. The two chosen neighbors are
outside $I$, and they are different since
their comparisons with $a$ would otherwise
conflict. They need only attach to the two
ends. If $a$ survived $S$, it would compare
uniformly to this whole connected set,
contrary to~\eqref{pg:threshold}. Thus $a$
is a buyer of $S$ restored in $H-T$.

\paragraph{The parity identity.}
For any $d$ in this group write $H[d]$ for
its closed neighborhood in the \emph{raw}
complement. At every $d$ surviving $S$ with
$H[d]$ missing $u,v,x',y'$ we have the identity
over $\mathbb F_2$
\begin{equation}\label{pg:parity}
                      p(d)+q(d)=|H[d]\cap I|\pmod 2 .
\end{equation}
Indeed the pattern $p(d)=0,q(d)=1$ is impossible.
Outside $I$ the site $d$ compares in $G$ with
at least one of any two consecutive vertices
of $I$, by triangle-freeness of $H-T$, and
the two thresholds would contradict each
other there. On $I$ the specified pattern is
the opposite. If $d$ is outside and misses
$I$ in $H$, the pattern $1,0$ puts it strictly
between $x'$ and $y'$ even though it sees
the whole connected set in $G$. Hence the
two bits agree. On $I$ away from the two
ends the closed neighborhood meets it in
three sites. Outside $I$ a neighbor of its
strict interior must be a leaf in $H-T$,
with exactly the profile on $I$, by the
shortening argument in Lemma~\ref{pg:ends}.
It sees exactly one site of $I$ in $H$.
The three cases therefore give
\[
 \begin{array}{lcc}
     \text{Location of }d & p(d)+q(d)\text{ in }\mathbb F_2 & |H[d]\cap I|\\
     \hline
     d\in I & 1 & 3\\
     d\notin I,\ H[d]\cap I\ne\emptyset & 1 & 1\\
     H[d]\cap I=\emptyset & 0 & 0
 \end{array}
\]
for every $d$ under consideration. The assumption that
$H[d]$ misses $u,v$ excludes endpoints and their neighbors.
At the restored buyer $a$ the left side equals one and the
right side zero, and $H[a]$ misses all four indicated sites.
This discrepancy will force $a$ into the saved set.

\paragraph{One linear calculation for all paths.}
For each site $d$ of a group take the vector
$h_d$ of the retained threshold values there
followed by the parities of its closed
neighborhood sizes in every cell of the
group. In symbols, for retained rows $\mathcal P_C$
and cells $\mathcal B_C$ in group $C$, put
\[
        h_d=\left((p(d))_{p\in\mathcal P_C},\
                (|H[d]\cap B'|\bmod2)_{B'\in\mathcal B_C}\right)
                       \quad(d\in C).
\]
Use disjoint coordinate blocks for different groups.
The total dimension is linear. The right side of~\eqref{pg:parity}
is the sum of the coordinates for the cells
of $I$. We must also account for the four
neighborhood exceptions without one coordinate
per four-tuple.

Save every $d$ outside $B$ having at least
three neighbors in $J-B$ in $H$. There are
linearly many, since such a $d$ has a leaf
neighbor in $J-B$ in the graph $H-B$, and
a leaf names only one vertex. Also save $P$.
Any $d$ still unsaved has at most one neighbor
in $B-S$ in its group complement. Otherwise
$d$ would be a surviving nonleaf in $H-(S\cap Q)$
seeing a retained member of $B$, and hence
would be in $P$.

Fix a large constant $b_0$. Whenever an unsaved
site has $b_0$ still unprocessed neighbors in
$B$, take the first $b_0$ and designate all
except at most one as bought, trying the $b_0+1$
choices. Remove the designated buyers from
further processing. On coverage every designation
is an actual purchase in $S$. The number of
rounds is at most $k/(b_0-1)$, so the logarithmic
cost is $O((1+k/(b_0-1))\log(b_0+1))$.
Remove the designated buyers from $J$ to
obtain $J'$. The four sites of the proposed
exception survive $S$, so all belong to $J'$.
For every unsaved $d$ there are at most two neighbors
in $J\setminus B$ and fewer than $b_0$ unprocessed neighbors
in $B$. Hence
\[
           |H[d]\cap J'|\le 1+2+(b_0-1)=b_0+2.
\]

Over $\mathbb F_2(z)$ use distinct elements
$\alpha_j$ for members of $J'$, for instance
distinct powers of $z$ through exponent $|J'|$.
Let $g_d$ be the coefficient vector, padded through
degree $b_0+2$, of
\[
           G_d(x)=\prod_{j\in H[d]\cap J'}(x-\alpha_j).
\]
Represent each unsaved site $d$ by
$V_d=h_d\otimes g_d^{\otimes 4}$. For one proposed conflict
put $A=\{u,v,x',y'\}$. Since $I$ is a union of whole cells,
the value
\begin{equation}\label{pg:functional}
  \left(p(d)+q(d)+
            \sum_{B'\in\mathcal B_C:\,B'\subseteq I}
                  |H[d]\cap B'|\right)
             \prod_{j\in A}G_d(\alpha_j)
\end{equation}
in characteristic two is a linear functional of $V_d$.
The first factor is a linear functional of $h_d$ and each
evaluation is a linear functional of one copy of $g_d$.
Take the first factor zero on the other group blocks.
If any exceptional site lies in $H[d]$ the product vanishes.
The dimension grows by a factor $(b_0+3)^4$, constant once
the rate is fixed.

The rank computation is polynomial by
ordinary elimination over rational functions
in one variable. Initial degrees are
$O_{b_0}(|J'|+1)$ and the orders of minors
are linear, so the univariate degree bounds
are polynomial as well.

Apply Lemma~\ref{edge:rank-sample} to the vector
matroid of these $V_d$ with allowance $k$ for avoiding
the purchases of $S$.
On the covering choice we can save a further
linear set so every vector outside it is
spanned by vectors of survivors. Use the
\emph{final} $T=S\cap Q$ for the proposed
violation. All the earlier initial-segment
and offer properties still hold by
\eqref{pg:between}. The functional~\eqref{pg:functional} vanishes
on every sampled surviving vector by~\eqref{pg:parity}
or by a zero evaluation factor. At $a$ its value is
$\prod_{j\in A}G_a(\alpha_j)\ne0$.
Hence $a$ cannot be an unsaved buyer, a
contradiction. The calculation is independent
of the particular path giving the functional.

\begin{lemma}[Paying once per cell]\label{pg:replacement}
From the resulting offers we can pay for the
groups of the fourth kind at no increase
of cost, retaining the saved purchases and
any additional specified old purchases.
In other groups it suffices that their saved
purchases remain.
\end{lemma}
\begin{proof}
Keep $S\cap Q$ and the further specified buyers.
Move each other purchase on a cell to its
eligible representative, taking the union
and undoing other payments in these groups.
A surviving cycle in the new complement was
already present with just the saved payments.
All its sites were nonleaves then, so it is
a cycle of $L$ and a union of cells. It must
have been hit by $S$ and hence is still hit.
The bounded tests now give a caterpillar
forest. Any remaining conflict~\eqref{pg:path}
would already be present with just the saved
payments. Shorten there as in Lemma~\ref{pg:ends}.
The preceding argument proves that $S$ hit
the new interior. Since this interior is
a union of cells, it is still hit. It was
contained in the proposed surviving path,
a contradiction. Lemma~\ref{pg:complete}
supplies the required orientations.
\end{proof}
\section{Putting the groups together}\label{pg:finish}

\begin{proof}[Proof of Theorem~\ref{pg:main}]
We first locate a suitable set of buyers.
The order of the following steps is important
because a vertex of one group is an exterior
owner in the other groups.

\begin{enumerate}
\item Save a subhitter of all original positive
constraints, the first part of Lemma~\ref{pg:triples}
and the bounded tests. Prepare the two dense
group offers and the stable tables of
Section~\ref{pg:table}. The tables for groups
of the second kind can be prepared before
the final local reservations are known.
Take the union $Q$ of all these saved names.
Keep track of the full offers. None of the
purchases has moved yet.

\item Apply Section~\ref{pg:sparse}, observing
every member of $Q$ in a group of the first
kind. At this step even a crossing owner in
a named group of the second kind is still
held at its old decision. Take the additional
offers there for its required payments and
those of the other exterior owners. Add them
to the decisions to be preserved elsewhere.

\item In the groups of the second kind realize
the local minima of Section~\ref{pg:table}
at the old statuses of the designated names.
Keep the old designated purchases elsewhere.
Make the two dense replacements of
Section~\ref{pg:tracks} and
Lemma~\ref{pg:replacement}, retaining all
of these further specified old purchases.
\end{enumerate}

We verify the simultaneous claim. The first
kind permits any changes to exterior choices
retaining the last required payments, by its
test of the unlisted components. For the second
kind, first restore to the old status every
exterior designated site newly bought in a
dense replacement, just for this comparison.
The blocking purchases are still made and
the winning entries are live, so the entire
local family is the same. Buying the extra
exterior sites back can only remove constraints.
In the dense groups all tests used to justify
the two replacements depend only on surviving
vertices. Any final violation would already
have been present after just $S\cap Q$.
This is why no choice of direction for the
new survivor was taken from a hypothetical
earlier graph.

Let $V_j$ be the union of the groups of kind $j$ and
let $Y_j$ be the purchases finally selected there. The
triangle-free exchange, the local tables, and the two
interval replacements respectively give
\[
         |Y_1\cup Y_2\cup Y_3\cup Y_4|
             =\sum_{j=1}^4|Y_j|
             \le \sum_{j=1}^4 |S\cap V_j|=|S|.
\]
Exterior owners appearing in another group's tests incur
no extra cost. Starting with a minimum $S$ gives equality.
The union of all the offers has linear size
at each fixed rate. The constructions require
a fixed number of successive calls with the
later rates chosen after the earlier bounds.
There is no rate factor per group.

\paragraph{Checking a proposed domain.}
Put one variable on each proposed purchase
and protect every unlisted site. The bounded
hits and one cardinality circuit use the
original prices. In groups of the first kind
use the trit test of Section~\ref{pg:sparse}
for each unlisted component, this time with
the actual purchase bits at every exterior
owner. A nonbipartite unlisted part rejects
the offer. The listed bits and trits and the
unlisted instructions require only bounded-width
constraints.

At groups of the second kind impose their
actual purchase cap and check each candidate
mask against all single owners and pairs of
owners by Lemma~\ref{pg:triples}. To keep
arity bounded, if more than $B$ listed names
occur in a group guess its entire purchase
through $j$ and fix its bits. The total address
cost is as in Section~\ref{pg:table}. At
other groups enumerate the assignments to
at most $B$ positions locally. For a failing
choice of rows require a purchase among
their owners or a mismatch with the tested
mask. With no owner the entire mask is forbidden.

For the third kind test the original intervals
including the required circles. Project onto
the offered positions in the track. Partition
each linearized track into blocks of a large
constant length $L$, with possibly one shorter
last block. Guess whether each \emph{full}
block contains a purchase and impose the
answer by unit clauses or the width-$L$
disjunction. This uses at most the total
list length divided by $L$ extra bits. In particular for a
list of size at most $C_\epsilon(k+2)$ one can choose $L$
after $C_\epsilon$ to make this cost arbitrarily small
relative to $k+2$. Every
linear range either contains a positive full
block or needs only its two end fragments,
including a possible short final block.
A circular range gives at most two linear
ranges. The entire condition with its at
most three guards has bounded width.
This completes the decision-SAT construction
for the first three kinds.

\closingpiece{281pt}
\paragraph{The fourth kind.}
Here the possible spines through the marked
sites were not enumerated. Use the tester
reduction of Section~\ref{pg:rows}. Take the
disjoint union of the positive graphs within
these groups, with one common hub. For each
original vertex $z$ put two independent tester
sites carrying the two threshold rows of $z$
on all these groups except its own, with zero
entries there. The union requires no comparisons
between these groups, so an upset condition
on it restricts independently to each. Require
both tester sites to be bought exactly when
$z$ is bought, protecting them for unlisted
$z$. For each proposed buyer there are at most
three eligible positions, and the original
bit is counted only once. The hub stays
protected. Theorem~\ref{ori:prescribed} tests
exactly these deletions, with all the preceding
Boolean constraints on the shared variables.
Hit the triangles and four-cycles of the group
complements as before. Since these complements
are now cocomparability, the forest condition
follows from the observation after
Theorem~\ref{pg:main}.

Finally use Lemma~\ref{ori:eval} or fixed-width
decision SAT as appropriate. Interleave the
rates, minimize by budget tests and recover
by pinning the purchase variables. To recover
the directions, solve the tester instance at
the resulting mask on all groups. Use its
orientations within groups and the prescribed
directions between groups. Lemma~\ref{pg:triples}
proves transitivity.
\end{proof}

%% file: part04.tex
\articlegroup{D}{Long obstructions and symmetry}
\unit{localexchange}{A separator theorem for deletion to hereditary classes}
\noindent
How much of a repair must we locate in one step?
Theorem~\ref{ori:lists} covered a complete optimum. For
branching it suffices to give polynomially many nonempty
sets, one of which is contained in a replacement of the
current solution. We can then commit to this part and
apply the argument again with a smaller budget.
The same proof works for six targets. For chordal bipartite
deletion, Theorem~\ref{tu:compression} gives the stronger
linear lists from a supplied modulator, and
Theorem~\ref{tu:main} gives unrestricted search. Can we find such lists directly, without the initial
numerical verification? See
\hyperref[open:lists]{Question~\ref*{open:lists} in
Section~\ref*{first:questions}}.

\begin{center}
\begin{tikzpicture}[x=1.12cm,y=.85cm,thick]
\draw[dim] (0,0)--(11,0);
\foreach \u in {0,...,11}{\fill[ink] (\u,0) circle(2.2pt);}
\foreach \u in {1,4,7,10}{\fill[ocean] (\u,0) circle(3.7pt);}
\draw[rust,line width=1pt] (2.7,-.45)--(5.1,-.45) (6.6,-.45)--(8.7,-.45);
\foreach \v in {2.7,5.1,6.6,8.7}{\draw[rust] (\v,-.59)--(\v,-.31);}
\node[text=rust,font=\small] at (3.9,-.98) {blocked};
\node[text=rust,font=\small] at (7.65,-.98) {blocked};
\draw[->,ocean] (4,.28) to[bend right=28] (1,.28);
\draw[->,ocean] (7,.28) to[bend left=28] (10,.28);
\end{tikzpicture}
\end{center}
\figcap{A repeated neighborhood type along a path. After the other
parts of the obstruction rule out two short intervals, separated
representatives of the same type still remain. The proof chooses
the representatives before the unknown obstruction is seen.}

The shared replacement below gives a $2^{O(k\log(k+2))}$ dependence
on the budget. For permutation deletion the related separator argument
of Section~\ref{chap:permutation} finds a constant-size set
meeting some optimum. This gives an approximation even
without branching. The
quantitative chordal proof in Section~\ref{chap:chordal} has a
different objective again. Neither stronger algorithm is needed
by this path argument. Sections~\ref{chap:localexchange}
and~\ref{chap:attachment} give the common proof and its applications.
Section~\ref{chap:limits} gives the limits by separate reductions.
\section{The choice a common algorithm has to make}
An obstruction to a hereditary class $\C$ can have
arbitrarily many possible deletion sites. It suffices for
branching to find a short list of choices such that an
optimum can be moved to respect one of them. We give one
such argument for six classes.

A graph is \emph{weakly chordal} if neither it nor its
complement has an induced cycle of length at least five.
A \emph{house} consists of a square and one further vertex
adjacent to exactly the ends of one edge of the square.
A \emph{gem} is a four-vertex induced path with a universal
vertex. A \emph{domino} consists of two squares sharing an
edge, with no other identifications or edges.

The algorithm finds a long induced path in a forbidden
subgraph. Except for a bounded frame, the path has a
uniform neighborhood in that frame. The key question is
where we can replace all deletions in a region by a minimum
separator without creating another forbidden subgraph.
We use two facts. First, an obstruction created by restoration
could touch the region only at a bounded number of isolated
vertices. Second, each such vertex can be copied at several
well-separated positions of the path with exactly the same
neighbors in the global set $A$. We mark these positions
before seeing the solution. If it avoids the marks, the
copies would give the same obstruction before restoration.

\begin{theorem}[Path replacement]\label{ex:thm:main}
Let $\C$ be a fixed hereditary subclass of weakly chordal graphs
satisfying the path replacement conditions of Definition~\ref{ex:def:uniform}.
Let $0\le b\le K$ and let $M$ be a set of at most $K+1$
vertices with $G-M\in\C$. In polynomial time one can
recognize $G\in\C$, correctly report that no solution
through $b$ exists, or produce a family $\mathcal B$ of
$O_{\C}((K+1)^3)$ nonempty subsets of $V(G)$ of size at most
$b$ each. If $\mathcal S_b=\{S:|S|\le b,\ G-S\in\C\}$, then
the family satisfies
\begin{equation}\label{ex:branch-cover}
  \forall S\in\mathcal S_b\quad
      \exists B\in\mathcal B,\ S'\in\mathcal S_b\quad
      B\subseteq S',\qquad |S'|\le |S|.
\end{equation}
Each $B$ is either a singleton or a minimum terminal cut
under specified restrictions. In the cut case
$S'=(S\setminus R)\cup B$ for a computed region $R\supseteq B$.

\end{theorem}

\begin{corollary}\label{ex:cor:fpt}
For every fixed class satisfying these conditions, vertex deletion
is solvable in time $2^{O(k\log(k+2))}n^{O(1)}$.
\end{corollary}

Theorem~\ref{ex:thm:uniform-exchange} proves safety for the
computed regions. Theorem~\ref{ex:thm:uniform-coverage} shows
that some region contains an affordable cut if the solution
avoids the marks. Section~\ref{ex:sec:algorithm} combines the two
quantifiers in~\eqref{ex:branch-cover}.

\begin{corollary}[Applications]\label{ex:cor:applications}
The conditions hold for chordal, chordal bipartite, interval, permutation,
house-free weakly chordal, and gem-and-domino-free weakly chordal graphs.
Finite additional forbidden induced subgraphs give further targets,
including distance-hereditary graphs.
\end{corollary}

The first four classes have at most one relevant contact.
The gem-and-domino-free application uses a bound of three.
All six use local tests with at most two global vertices.
The parameters for each class are collected in
Section~\ref{ex:sec:validation}.

\subsection{What the hypotheses distinguish}
Within weak chordality, consider the eight classes obtained
by additionally forbidding any subset of the house, gem and
domino. The positive results below use path replacement.
Section~\ref{chap:limits} proves the negative results by
separate reductions.

\begin{table}[H]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Additional prohibitions & Deletion complexity & Proof\\
\midrule
None & W[2]-hard & Theorem~\ref{ex:thm:hardness}\\
Domino & W[2]-hard & Theorem~\ref{ex:thm:domino-hardness}\\
Gem & W[1]-hard & Theorem~\ref{ex:thm:gem-free-hardness}\\
Gem and domino & FPT & Proposition~\ref{ex:prop:gd-uniform}\\
House, optionally gem or domino or both & FPT & Proposition~\ref{ex:prop:hh-uniform}\\
\bottomrule
\end{tabular}
\caption{Eight targets inside weak chordality. The last row
uses the finite-refinement rule in Proposition~\ref{ex:prop:refinement}.}
\label{ex:tab:weak}
\end{table}

These are also examples of the limits of the approach.
Further thresholds in Section~\ref{chap:limits} concern
hole length and clique number. Section~\ref{ex:sec:colorful-completion}
considers simultaneous requirements from forest and chordal
bipartite deletion.

\subsection{Earlier results and dependencies}

Chordal and interval deletion already have FPT algorithms
\cite{ex:CaoMarxChordal,CM,ex:Marx}. For chordal bipartite
deletion our earlier algorithm~\cite{prior:cbvd} replaces a
separator along a long hole. Theorem~\ref{ex:thm:main}
isolates the path conditions used across the different targets. Section~\ref{ex:sec:geometry} gives the
separator geometry. In the permutation case
Section~\ref{ex:sec:pvd-attachment} applies
Lemma~\ref{C:lem:attachments}, independently of the
approximation obtained from it. Classical recognition and
obstruction descriptions are cited where used.
\section{The path replacement conditions}\label{ex:sec:uniform-framework}
All constants in the conditions depend only on the target
class. We identify vertex sets with their induced subgraphs
when taking intersections. Thus $O[H]$ denotes the subgraph
on $V(O)\cap V(H)$. A minimal obstruction is an induced
nonmember all of whose proper induced subgraphs belong to
$\C$. For a path $P=(p_1,\ldots,p_L)$ and integer interval
$I\subseteq[1,L]$, write $P[I]$ for the subpath at those
positions. The notation $N_H^u(S)$ denotes the closed
distance-$u$ neighborhood of $S$ in $H$.

\subsection{A path with a bounded frame}
A \emph{decorated path scheme} specifies a fixed core graph
$B_0$, an end length $\beta$, sets $L_i,R_i\subseteq V(B_0)$
for $1\le i\le\beta$ and a set $\eta\subseteq V(B_0)$. For
$n\ge2\beta$ its graph $F_n$ adds an induced spine
$v_1,\ldots,v_n$ to $B_0$ with
\[
 N_{F_n}(v_i)\cap V(B_0)=
       \begin{cases}
          L_i & 1\le i\le\beta,\\
          \eta & \beta<i\le n-\beta,\\
          R_{n+1-i} & n-\beta<i\le n .
       \end{cases}
\]
The scheme also specifies $n_0$, $m\in\{1,2\}$ and a residue
$\alpha$ such that $F_n\notin\C$ for every admissible
$n\ge n_0$ with $n\equiv\alpha\pmod m$. A reference of this
form must itself have that residue. For instance, one core
vertex adjacent just to the two ends closes the spine to
a hole. Enlarge the end bands by copying the uniform
prescription as needed so that $2\beta\ge n_0$. We use
the name \emph{frame} for the core and the fixed bands.

Call a graph in $\C$ good. An \emph{$m$-phase labelling}
of a good graph assigns a residue $\phi(u,v)\in\mathbb Z/m\mathbb Z$
to each ordered edge and satisfies
\begin{equation}\label{ex:eq:phase}
 \phi(v,w)-\phi(u,v)=1\pmod m
 \quad\text{whenever }u,v,w\text{ is an induced path}.
\end{equation}
For $m=1$ this is vacuous. For $m=2$ a transitive orientation supplies
the labels, taking $0$ for a forward edge and $1$ for
a backward edge. The equations themselves are polynomially
solvable. Later
we use them only to preserve a path's length parity when its first and
last edges are preserved.

An obstruction $F$ in $G$ is \emph{six-extension-minimal}
if it is minimal and for each $X\subseteq V(G)\setminus V(F)$
of size at most six every induced subgraph of $G[V(F)\cup X]$
of order less than $|V(F)|$ belongs to $\C$. A polynomial recognizer finds one by local minimization
(Lemma~\ref{ex:region:11}).

\begin{definition}[Path replacement conditions]\label{ex:def:uniform}
A nonempty hereditary class $\C$ satisfies the path replacement
conditions if (U1)--(U3) below hold with fixed bounds and the specified
polynomial-time operations. The conditions apply to every eligible
reference and every supplied modulator, without knowing a desired
deletion set.
\end{definition}

\noindent\textbf{(U1) Good graphs.}
The class is polynomially recognizable and contained in the weakly
chordal graphs. For $H\in\C$ and nonadjacent vertices $s,t$
of one component, the union $T_H(s,t)$ of induced terminal paths is polynomially
computable. Polynomial enumeration of minimal separators suffices.

\medskip
\noindent\textbf{(U2) Local attachments to a reference.}
There are constants $B,N_0$ and a finite family of
decorated path schemes. In every ambient $G$ whose induced
subgraphs of order at most $B$ belong to $\C$, each
six-extension-minimal obstruction of order greater than $N_0$
has a description from this family. Complementation
is permitted when the target is complement-closed. A bounded frame
contains the core and the end bands. Removing it leaves one induced
middle path $Q$ and removes at least seven reference vertices.

There is a global set $A$, disjoint from the spine, with
$A\cap V(B_0)=\eta$. Number the vertices of $Q$ consecutively.
For every $v\in V(G)\setminus A$, the indices of its closed
neighbors on $Q$ have maximum minus minimum at most a fixed
$h\ge2$, using span zero for the empty set. Members of $\C$ admit
the labelling~\eqref{ex:eq:phase} required by the reference. Set
\[
 \lambda=2,\qquad \nu=3,\qquad w=8(h+2).
\]
Section~\ref{ex:sec:geometry} derives the geometric bounds
with these constants.
The reference description, frame, and global set must be computable
in polynomial time from $G$ and the chosen obstruction.

\subsection{Local tests and three contact properties}
\noindent\textbf{(U3) Clean path regions.}
Augment a supplied modulator by the reference frame. Outside the globals
this gives an exceptional set $M_0$ and a good graph $H$, with
$V(G)=V(H)\dot\cup A\dot\cup M_0$.
The retained paths are the subpaths of $Q$ left after
the buffered marks of Section~\ref{ex:sec:assembly}. Fix
one of length at least two, denoted by $P$, and let $s,t$
be its ends. Put $T=T_H(s,t)$.

The \emph{support} $T$ is the union of all induced $s$--$t$
paths. For an interval $I$ of $P$, take the sites of $T$
within distance $\nu$ of $P[I]$ together with every component
of $H-T$ having a vertex within that distance. This is the
hull $\mathcal H(I)$ of Section~\ref{ex:sec:geometry}. A center $i$ passes its local test when
\[
 G[\mathcal H([i-a,i+a])\cup F]\in\C
 \quad\text{for every }F\subseteq A,\ |F|\le r,
\]
for fixed $a,r$. This is a concrete polynomial test using recognition.
Every application in this paper uses $r\le2$.

Consider an interval $I$ at coordinate distance greater
than $2w+8$ from the ends of $P$, whose hull has no neighbor
in $M_0$ and whose local tests all pass. Call $I$ clean.
The algorithm marks the first and last $2w+10$ positions
before choosing these intervals.
There is a constant $D_*$ such that the following applies
to every subinterval $J$ with at least $D_*$ positions of
$I$ on each side. Define
\begin{equation}\label{ex:eq:uniform-region}
 R=R_J=\bigl(T\cap N_H^2(P[J])\bigr)\setminus\{s,t\}.
\end{equation}
Require every vertex of $\mathcal H(I)$ to have core
neighborhood $\eta$ and impose the following three conditions.
\begin{enumerate}[label=\arabic*.]
\item \textbf{Recurring neighborhoods.}
Put $\tau(v)=N_G(v)\cap A$. At most $t_0$ different types $\tau(v)$
occur in $R$. Each of them occurs on $P$ in every $\rho$ consecutive
positions of $J$.
\item \textbf{Few isolated contacts.}
Take any minimal obstruction $O$ meeting $R$ such that $s,t$ are
disconnected in $H-(R\setminus O)$. Put $Q_O=O\cap R$.
Then $|Q_O|\le p$, and every vertex of $Q_O$ is isolated in $O[H]$.
\item \textbf{Few blocked intervals.}
Discard $w+\rho+1$ positions at each end of $J$, obtaining $J^*$.
For each type $\tau$ used by $Q_O$, the positions
\[
 \{i\in J^*: \tau(p_i)=\tau,\
       N_H[p_i]\cap(O\setminus Q_O)\ne\varnothing\}
\]
can be covered by at most $d$ intervals of span at most $w$.
\end{enumerate}
The constants $a,r,t_0,\rho,p,d$ and the margins are independent of
the graph and deletion budget. Short intervals are marked in full.

The disconnection premise says that $O$ does not itself force the
terminals to remain connected across the region. It is exactly the
premise available for an obstruction surviving a cut contained in $R$.
The third property counts both unwanted edges and collisions with the
fixed part of $O$. It is an ordinary condition on path positions;
the intervals and obstruction need not be computed by the algorithm.

\subsection{Using the conditions}
The algorithm tests a patch by enumerating its at most $r$
added vertices and calling recognition. The assertions about
an arbitrary obstruction $O$ in (U3) are proved once for each
class. The algorithm does not search for $O$ or the blocked
intervals. It computes the types directly and reserves enough
copies before making a cut.
\section{Why an arbitrary minimum cut is not enough}\label{ex:sec:replacement}
Take two induced even cycles $C_1,C_2$, each of length at
least eight, sharing exactly one vertex $x$,
with no other edges between them. Delete one distant vertex of each
cycle to obtain a forest as the good remainder $H$.
On the path left by the first cycle let $s,t$ be its ends and
choose an internal vertex $y\ne x$. In $H$ we have
\[
                 \lambda_H(s,t)=|\{x\}|=|\{y\}|=1 ,
\]
where $\lambda_H(s,t)$ is the minimum order of a vertex cut
avoiding the terminals.
Deleting $x$ solves chordal or chordal bipartite deletion. Replacing
that deletion by $y$ leaves the second cycle intact.

The missing information is how other obstructions meet the region
being restored. Our construction marks interactions with the
exceptional set and failures of local tests. On the remaining
stretches, the contact condition provides spare vertices with exactly
the right global neighborhood. This is what justifies a minimum cut.

The proof has two separate obligations. \emph{Replacement} shows that
an eligible cut is safe and no more expensive than the old deletions.
\emph{Coverage} shows that some eligible cut must exist in every
solution avoiding the marks. One argument proves each obligation for
every class satisfying the conditions.

For the application proofs, an asteroidal triple is an independent
triple whose vertices can be connected in pairs by paths avoiding the
closed neighborhood of the third. Interval and permutation graphs
are AT-free. A transitive orientation directs edges so that
$u\to v\to w$ implies the edge $u\to w$. A graph is permutation
exactly when it and its complement have transitive orientations~\cite{PLE}.
\section{Geometry around a reference path}\label{ex:sec:geometry}
The good graph has no induced cycle longer than four. In this argument set $\ell=4$, $\lambda=2$, $\nu=3$, and $w=8(h+2)$.
Condition (U2) supplies the direct neighborhood-span bound $h$.
The following elementary facts turn that direct locality into locality
of paths, separators, and attached components.

\subsection{A closed-walk certificate}
\begin{lemma}[An induced cycle in a walk]\label{ex:region:1}
Suppose a closed walk contains $\ell$ consecutive distinct vertices
$v_0,\ldots,v_{\ell-1}$. Its $\ell-2$ internal vertices occur only once
and have degree two in the induced support of the walk. If
$v_0v_{\ell-1}$ is not an edge, the support contains an induced cycle
of order at least $\ell+1$.
\end{lemma}

\begin{proof}
The remainder of the walk connects the two end vertices
without the internal chain. Take a shortest such path. Its length is
at least two. The internal degree conditions and shortestness exclude
all chords of the cycle formed with the displayed chain. Its order is
at least $(\ell-1)+2$.
\end{proof}

At $\ell=4$ it suffices to find two consecutive internal
vertices occurring only once, with no extra neighbors in the
support, between two nonadjacent ends.

\subsection{Metric projections are local}
Let $P=(p_1,\ldots,p_L)$ be induced in $H$. For a nonnegative
integer $u$ and $v\in V(H)$ define
\[
 \pi_u(v)=\{i:\operatorname{dist}_H(v,p_i)\le u\}.
\]
The span of a nonempty set is its maximum minus its minimum.
The empty set has span zero. Assume every closed neighborhood on $P$ has span
at most $h\ge2$.

\begin{lemma}[Projection spans]\label{ex:region:2}
For a vertex $v$ and an edge $vz$,
\[
\begin{aligned}
 \operatorname{span}\pi_u(v)&\le(2u+1)(h+\ell-2)-\ell+2,\\
 \operatorname{span}(\pi_u(v)\cup\pi_u(z))
 &\le(2u+2)(h+\ell-2)-\ell+2.
\end{aligned}
\]
\end{lemma}

\begin{proof}
Join the extreme projected positions by a walk through
the specified vertex or edge, of length at most $2u$ or $2u+1$.
Close the walk by the reference subpath between these
positions. Each vertex of the connecting walk contributes
the interval spanned by its closed reference neighborhood,
of at most $h+1$ positions. Ignore empty intervals. Both
extreme positions are covered. An uncovered run
of $\ell-2$ consecutive positions would occur once and have degree
two in the closed-walk support. Its two outer neighbors are nonadjacent
on the induced reference path. Lemma~\ref{ex:region:1} would give a hole
longer than $\ell$.

Thus each uncovered gap has at most $\ell-3$ positions. For $t$
covering intervals the span is at most
\[
 t(h+1)+(t-1)(\ell-3)-1=t(h+\ell-2)-\ell+2.
\]
Use $t\le2u+1$ or $t\le2u+2$.
\end{proof}

Henceforth write $\pi=\pi_\nu$. With $\ell=4$ and $\nu=3$
the larger bound is $8(h+2)-2<w$, so $w$ bounds both
vertex and edge projection spans.

\subsection{Separator supports and attached components}
Let $s=p_1,t=p_L$, $L\ge3$. Separators exclude their terminals, and
\[
 T=\{s,t\}\cup\bigcup\{X:X\text{ is a minimal }s\text{--}t
 \text{ separator of }H\}.
\]

\begin{lemma}[Support of a terminal path]\label{ex:region:3}
$T$ is the union of all induced terminal paths. Any two vertices of a
minimal terminal separator have distance at most $\lambda$ in $H$.
Every vertex of $T$ is within distance $\lambda$ of $P$.
\end{lemma}

\begin{proof}
An internal vertex $v$ of an induced terminal path $Q$
belongs to a minimal separator contained in
$(V(H)\setminus V(Q))\cup\{v\}$. Indeed deleting that
set separates the ends because $Q$ is induced, while any
subset omitting $v$ leaves $Q$ intact.
Conversely, a member of a minimal separator has neighbors in both
terminal components of the graph minus the separator. Each
of these components is \emph{full}, meaning its open neighborhood
is the entire separator, since restoring any separator vertex
reconnects the terminals. Shortest routes through them give an induced
terminal path through that vertex.

For nonadjacent separator vertices $x,y$, shortest $x$--$y$ paths
through the two full components form an induced cycle. The sum of
their lengths is at most $\ell$, so their minimum is at most
$\lfloor\ell/2\rfloor$. Adjacent pairs need no argument. Each separator
meets $P$, proving the support-distance assertion.
\end{proof}

It suffices in (U1) to compute this union. The following
algorithm also applies if $H$ is disconnected by using the
component containing both terminals.

\begin{lemma}[Computing the support]\label{ex:separators}
For nonadjacent $s,t$ in a connected weakly chordal graph
$H$ one can enumerate the minimal $s$--$t$ separators and
compute $T_H(s,t)$ in polynomial time.
\end{lemma}
\begin{proof}
We use the bound $|V(H)|+|E(H)|$ on the number of minimal
separators in a weakly chordal graph, recorded by Nikolopoulos
and Palios~\cite[p.~382]{ex:NikolopoulosPalios} with attribution
to Berry and Bordat. We describe how to enumerate the separators
needed for this particular pair.

For a connected set $A$ containing $s$ with $t\notin N_H[A]$
write $C_v(J)$ for the component of $v$ in $J$, and put
\[
    B=C_t(H-N_H[A]),\qquad D=N_H(B),\qquad
    A^+=C_s(H-D).
\]
Every member of $D$ touches both $B$ and $A$.
Thus $A\subseteq A^+$ and $D$ is a minimal separator.
Start at $A=\{s\}$. For each new $D$ output it and try
$A^+\cup\{v\}$ for each $v\in D$ with $t\notin N_H[v]$.
Process a separator only once, since $D$ determines $A^+$.

To see coverage, fix a minimal separator $D^*$ with sides
$A^*=C_s(H-D^*)$ and $B^*=C_t(H-D^*)$. If $A\subseteq A^*$,
then $B^*\subseteq B$ by anticompleteness. Every vertex of
$D^*$ touches $B^*$, so $D^*\subseteq B\cup D$. As $A^+$
misses both sets, $A^+\subseteq A^*$. If these sets are
equal, $D=N_H(A^*)=D^*$. Otherwise connectivity of $A^*$
gives a vertex in $D\cap A^*$, and trying it strictly
increases the source side inside $A^*$. This reaches $D^*$.
There are at most $|V(H)|$ trials per output. Finally take
the union in Lemma~\ref{ex:region:3}.
\end{proof}

Call the components of $H-T$ attached components, and put
$\pi(B)=\bigcup_{v\in B}\pi(v)$.

\begin{lemma}[Projection of an attached component]\label{ex:region:4}
Every attached component has projection span at most $w$.
\end{lemma}

\begin{proof}
Otherwise select projected positions $l<r$ at distance
more than $w$, with connectors of length at most $\nu$ from them into
$B$. Join the connector endpoints inside $B$, and add the reference
prefix ending at $p_l$ and suffix starting at $p_r$.
Every vertex of the left prefix and connector has an anchor at or
left of $l$, while every vertex of the right side has an anchor at or
right of $r$. The projection bounds make the two sides disjoint and
anticomplete. Removing $B$ from this support disconnects the terminals,
but the constructed walk connects them before removal. A shortest path
in the induced support therefore meets $B$, contradicting its exclusion
from the union of induced terminal paths.
\end{proof}

For a coordinate interval $J$, define
\[
 \mathcal H(J)=\{v\in T:\pi(v)\cap J\ne\varnothing\}
 \ \cup\!\!\bigcup_{\pi(B)\cap J\ne\varnothing}V(B).
\]
Write $J^{+a}$ for its enlargement by $a$ positions,
clipped to $[1,L]$. For intervals $I,J$ the coordinate
distance is $\min\{|i-j|:i\in I,\ j\in J\}$.

\begin{lemma}[Separation of hulls]\label{ex:region:5}
Hulls at coordinate distance greater than $w$ are disjoint, and
\[
 N_H[\mathcal H(J)]\subseteq\mathcal H(J^{+2w}).
\]
Hulls at coordinate distance greater than $3w$ are anticomplete.
\end{lemma}

\begin{proof}
Disjointness follows from the projection-span bound for
vertices and attached components. For an edge $uv$ with $v$ in the
hull, first suppose $v\in T$. Its distance at most $\lambda$ from
the reference gives $u$ a projection, since $\lambda+1\le\nu$.
The edge-span bound puts that projection within $w$ of $J$.
If $u$ is attached, the component-span bound adds at most another $w$.

Otherwise $v\in B$ for an included attached component. Either $u\in B$
or $u\in T$. In the latter case a reference anchor at distance at most
$\lambda$ from $u$ belongs to both $\pi(u)$ and $\pi(B)$, since
$\lambda+1\le\nu$. Their span bounds give the same enlargement.
The last assertion follows from neighborhood containment and
disjointness.
\end{proof}

\subsection{A common prohibition on long returns}
\begin{lemma}[A path cannot return to the same side]\label{ex:region:6}
Let $Q=(v_1,\ldots,v_m)$ be induced in $H$ and suppose
$\operatorname{dist}_H(v_j,p_s)\le\lambda$. Put $Q^-=\{v_i:i<j\}$ and $Q^+=\{v_i:i>j\}$, with
$\pi(U)=\bigcup_{v\in U}\pi(v)$. At most one of
$\pi(Q^-),\pi(Q^+)$ meets $[1,s-w-1]$, and at most one
meets $[s+w+1,L]$.
\end{lemma}

\begin{proof}
Suppose both sides project below $s-w$, and choose the
nearest such exits on either side of $v_j$. Every vertex at path
distance at most $\nu-\lambda$ from $v_j$ projects to $s$.
An exit cannot occur there by the vertex-span bound.
Since $2(\nu-\lambda)+1\ge\ell-2$, select a central chain of
$\ell-2$ consecutive vertices containing $v_j$, all projecting to $s$.
Its two outer neighbors exist before or at the exits.

Connect the exits to their chosen left reference positions by paths
of length at most $\nu$, and join those positions along $P$.
Every vertex of this closing walk projects below $s-w$.
The vertex and edge span bounds imply that no internal-chain vertex
lies on or sees that closing walk. Those vertices occur once and have
degree two in its union with the intervening subpath of $Q$.
The two outer neighbors are nonadjacent because $Q$ is induced.
Lemma~\ref{ex:region:1} gives a forbidden hole longer than $\ell$.
Reverse the coordinate order for a right return.
\end{proof}
\section{Finding clean stretches of the path}\label{ex:sec:construction}
A local test can fail, or an exceptional vertex can reach
a stretch of the reference path through an attached component.
In either case we find a small set that every solution must
meet, or bound the number of positions to be marked.
Throughout this construction $k$ denotes an upper bound on
the number of purchases. We will use $k=K$ in the algorithm.

\subsection{Disjoint failed patches give a small branch set}
A failed test at center $i$ supplies a set $F_i\subseteq A$ of at
most $r$ globals such that
$G[\mathcal H([i-a,i+a])\cup F_i]\notin\C$.
The failed patch itself may have unbounded order.
The algorithm keeps just its center and the at most $r$
additional vertices in $F_i$.

\begin{lemma}[Covering failed patches]\label{ex:region:7}
In polynomial time, either a set $Z\subseteq A$ of at most $r(k+1)$
vertices is found that every budget-$k$ solution meets, or at most
$(6(a+w)+1)k$ reference positions are marked covering every failed patch.
\end{lemma}

\begin{proof}
Greedily select disjoint expanded intervals
$[i-(a+w),i+(a+w)]$ of failed centers, stopping at $k+1$.
The original radius-$a$ hulls of the selected centers are disjoint
by Lemma~\ref{ex:region:5}.

If $k+1$ centers are selected, let $Z=\bigcup_i F_i$. A solution
avoiding $Z$ must delete a vertex from each of the $k+1$ disjoint
hulls, which exceeds its budget. Also $|Z|\le r(k+1)$.
There is no need to compare the witnesses or their intersections.

Otherwise there are at most $k$ selected centers. Mark a radius
$3(a+w)$ about each. Every unselected expanded interval meets a
selected one, so its original radius-$a$ window lies within these
marks. This proves the stated bound.
\end{proof}

When $r=0$, no test fails because every tested hull is an induced
subgraph of $H\in\C$.
\subsection{Marking attachments to a small exceptional set}

Now partition \(V(G)=V(H)\mathbin{\dot\cup}A\mathbin{\dot\cup}M_0\),
and suppose \(\mathcal C\) excludes every induced cycle
longer than \(\ell\). For \(m\in M_0\), let

\[
\pi(m)=\{i:\operatorname{dist}_{H+m}(m,p_i)\le\nu\}.
\]

Assume this projection has span at most $w$, as supplied by the
trimmed reference and Lemma~\ref{ex:region:10}.

A \emph{flower} with core $\{m\}$ is a family of vertex
sets inducing nonmembers, with pairwise intersections
exactly $\{m\}$. Hence a flower of order $k+1$ forces $m$
in every solution of size at most $k$. Let \(\mathcal B_m\) be the attached components adjacent to \(m\) with
nonempty projection. Set \(c=30(w+6)\), and pad each interval
spanned by \(\pi(B)\), \(B\in\mathcal B_m\), by \(c\) positions.

\begin{lemma}[A flower or a short list of positions]\label{ex:region:8}
In polynomial time one can either find a flower of \(k+1\)
nonmember supports with core \(\{m\}\), or mark
\(O(w(k+1))\) reference positions covering \(\pi(B)\) for every
\(B\in\mathcal B_m\).
\end{lemma}

\begin{proof}
Construct a maximal disjoint family of padded projection
intervals. If fewer than \(2(k+1)\) are selected, enlarge each selected
interval by the maximum padded-interval length. Every unselected interval
meets a selected one and is covered. The claimed marking bound follows.

Otherwise choose \(2(k+1)\) selected components in order and pair
consecutive ones. For a pair \(B_L,B_R\), choose vertices adjacent to
\(m\), paths inside these connected components, and paths of length at
most \(\nu\) from the components to projected reference positions \(l<r\).
Join them using \(P[l,r]\), closing the walk through \(m\).

Let $L'$ be the component path and short connector on
the left. Then
\[
             \{j:p_j\in N_H[L']\}\subseteq[l-w,l+w].
\]
For the component use Lemma~\ref{ex:region:4}, since
$l\in\pi(B_L)$. Every connector vertex projects to $l$,
so Lemma~\ref{ex:region:2} gives the same inclusion.
The right side lies in $[r-w,r+w]$. The reference neighbors of
$m$ lie in one interval of span at most $w$. The padding
leaves more than \(2c-2w-1\) positions between the two endpoint
neighborhood bands. Without an uncovered run of \(\ell-2\) positions,
that neighborhood interval and its gaps would cover at most
\[
 w+3<2c-2w-1
\]
positions, a contradiction. The uncovered run occurs once and has no
extra neighbor in the walk's support. Its outer reference neighbors are
nonadjacent. Lemma~\ref{ex:region:1} gives an induced cycle longer than
\(\ell\), hence a nonmember of
\(\mathcal C\).

Supports from different pairs are disjoint outside \(m\). Their reference
segments and short connectors have separated projections. The chosen
attached components are distinct. A short connector meeting another
pair's attached component would give that component two projections at
distance greater than \(w\), contradicting Lemma~\ref{ex:region:4}. Thus the supports
form the asserted flower.
\end{proof}

Also mark each covering interval of \(\pi(m)\), enlarged by \(w\).
If a vertex \(v\in T\) is adjacent to \(m\), a reference vertex within
distance \(\lambda\) of \(v\) belongs to both \(\pi(v)\) and \(\pi(m)\),
since \(\lambda+1\le\nu\).
Consequently all of \(\pi(v)\) is marked. Together with Lemma~\ref{ex:region:8}, this
ensures that an unmarked interval's hull has no neighbor in \(M_0\).

\subsection{The resulting clean intervals}
\begin{theorem}[Finding a clean interval]\label{ex:region:9}
Suppose $H\in\C$, $P$ has bounded direct attachment span, and the
radius-three projection of each vertex of $M_0$ is contained in an interval
of span $w$. Let the local test add at most
$r$ globals to a radius-$a$ hull. In polynomial time, either a set
of at most $\max\{1,r(k+1)\}$ vertices is found that every budget-$k$
solution meets, or
\[
 O\bigl(w|M_0|(k+1)+(a+w)k\bigr)
\]
reference positions are marked so that every remaining interval has
a hull with no neighbor in $M_0$ and every local test there passes.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{ex:region:8} to the attached components adjacent to each
exceptional vertex, and mark the exceptional projections as above.
A flower of $k+1$ supports sharing only $m$ forces deletion of $m$.
Otherwise these steps account for the first term in the bound.
Apply Lemma~\ref{ex:region:7} to the local tests. It either supplies the
small forced branch set or contributes the second term. Taking the
union of the marks preserves both conclusions. Testing all sets of
at most $r$ globals is polynomial because $r$ is fixed.
\end{proof}

If $a'$ positions were marked there are at most $a'+1$
maximal unmarked intervals.
Running the construction on $O(k+1)$ paths with $|M_0|=O(k+1)$
therefore gives $O((k+1)^3)$ marks and intervals. The bounds are
consequences of the two marking procedures.

\subsection{Obtaining exceptional locality from reference minimality}

\begin{lemma}[A projection bound in the ambient graph]\label{ex:region:10}
Let \(F\) be an induced subgraph of an ambient graph \(G\),
and a nonmember of a hereditary class that excludes
induced cycles longer than \(\ell\). Suppose no smaller nonmember occurs
inside \(F\) plus at most \(2r\) additional vertices. Let \(P\subseteq F\)
be an induced path with at most \(|F|-2r-1\) vertices. In an induced
subgraph \(K\) of \(G\) containing \(P\), suppose all closed neighborhoods on \(P\) have span at
most \(h\). Then the two projection bounds of Lemma~\ref{ex:region:2} hold at radius $r$ for distances
in \(K\), even if \(K\) itself has induced cycles longer than \(\ell\).
\end{lemma}

\begin{proof}
Repeat the proof of Lemma~\ref{ex:region:2}. A violation supplies
an uncovered run of \(\ell-2\) positions and gives an induced cycle
longer than \(\ell\), contained in \(P\) and a walk of
length at most \(2r+1\). The walk adds at most \(2r\) vertices outside
\(P\), and therefore at most \(2r\) outside \(F\). Its union with \(P\)
has at most \(|F|-1\) vertices. This contradicts the assumed minimality
of \(F\).
\end{proof}

The minimality assumption is in the same ambient graph \(G\); \(K\)
need only contain \(P\). For radius \(\nu\), use \(2\nu\)-extension
minimality and remove at least \(2\nu+1\) reference vertices.
Applying the lemma in \(G-A\) bounds the projections in its subgraphs
\(H+m\), giving Theorem~\ref{ex:region:9}'s exceptional one-interval projection condition.

\begin{lemma}[Finding a locally minimal obstruction]\label{ex:region:11}
For fixed \(d_0\), a \(d_0\)-extension-minimal nonmember can be
found in polynomial time from a nonmember, using a polynomial recognizer.
\end{lemma}

\begin{proof}
First minimize its vertex set. For each set \(X\) of at most \(d_0\)
outside vertices, test all subsets of \(F\cup X\) of order \(|F|-1\).
Equivalently, delete \(|X|+1\) vertices. A smaller nonmember exists in
\(F\cup X\) exactly when one of these tests fails, by heredity. Minimize
a failing set and restart. The reference order strictly decreases. There
are at most
\[
       \sum_{j=0}^{d_0}\binom{n}{j}\binom{n}{j+1}
                              =n^{O(d_0+1)}
\]
extension tests per iteration and at most $n$ iterations.
\end{proof}

This replaces a global minimum-obstruction oracle with computable local
minimality. A globally shortest forbidden hole can be used instead when
an application supplies an efficient such oracle.
\section{The reference frame and canonical cuts}\label{ex:sec:assembly}
Fix the original budget $K$, current budget $b\le K$, and a modulator
$M$ of order at most $K+1$. Recognize success and handle $b=0$.
A nonmember of order at most the fixed threshold $B$ gives bounded
branching. Otherwise find a six-extension-minimal obstruction using
Lemma~\ref{ex:region:11}. If its order is at most $N_0$,
branch on its vertices. Otherwise (U2) gives its decorated
path, frame and global set. Work in its
permitted polarity and use the geometric constants of the system.

\subsection{Augmenting the frame}
Let $D_F$ contain the bounded core and fixed end bands, leaving the
uniform middle path $Q$. Put
\[
 \widehat M=M\cup D_F,\qquad M_0=\widehat M\setminus A,\qquad
 H=G-(\widehat M\cup A),\qquad K_G=G-A.
\]
The graph $H$ belongs to $\C$ by heredity. Mark $\widehat M$ for
branching. For each $v\in M_0$ also mark the interval spanned
by its radius-$\nu$ projection in $K_G$ on $Q$, with an
additional $10w+h+5$ positions on each side. Skip empty
projections. Each span is at most $w$ by Lemma~\ref{ex:region:10}.
The maximal remaining stretches of $Q$ lie in $H$ because
a position of $Q$ in $M_0$ projects to itself. There are
$O(K+1)$ such paths $P_i$. Mark short paths entirely.
Marking a site on these paths makes its singleton a branch
choice. It leaves that site in $H$ for all distance, cut
and recognition computations. Separators exclude the terminals.

\begin{lemma}[Keeping an exceptional vertex away from the hull]\label{ex:region:14}
Let \(Q\subseteq F\) be an induced reference path in
\(K=G-A\), satisfying Lemma~\ref{ex:region:10} with radius \(\nu\) and span bound \(h\).
Let \(H\) be an induced subgraph of \(K\), and let \(P_i\) be subpaths
of \(Q\) lying in \(H\). Define \(T_i\) using minimal separators of
the endpoints of \(P_i\) in \(H\). Suppose \(H\) has no induced
cycle longer than \(\ell\). The following properties hold.

\begin{enumerate}
\item If the coordinate distance between \(P_i,P_j\) is greater than
\(w=(2\nu+2)(h+\ell-2)\), the sets \(T_i,T_j\) are disjoint and anticomplete.
\item No vertex of \(T_i\) belongs to or is adjacent to a reference position
farther than \(w\) from \(P_i\).
\item If \(m\in V(K)\setminus V(H)\) and \(P_i\) avoids
\(\pi^K_\nu(m)\), then \(m\) has no neighbor in \(T_i\).
\end{enumerate}
\end{lemma}

\begin{proof}
Every vertex of \(T_i\) is within distance \(\lambda\) in \(H\) of
some reference vertex on \(P_i\), by Lemma~\ref{ex:region:3}. Intersecting supports or
an edge between two supports would therefore contradict the vertex or
edge projection bounds in \(K\). The same bounds prove statement 2.
For statement 3, a neighbor in \(T_i\) would put a vertex of \(P_i\)
within distance \(\lambda+1\le\nu\) of \(m\) in \(K\).
\end{proof}

The original reference paths are separated sufficiently for this lemma.
Their supports are disjoint and anticomplete and avoid the neighborhood
of $M_0$. Hulls from different paths need not be disjoint.

\subsection{Applying the constructor}
Apply Theorem~\ref{ex:region:9} to each $P_i$ with budget $K$,
one exceptional projection interval per vertex, and the fixed local
test of arity $r$. A certificate supplies a forced branch set of at
most $\max\{1,r(K+1)\}$ vertices. Otherwise the total number of
constructor marks is $O_{\C}((K+1)^3)$.
The remaining hulls have no exceptional neighbor,
and their local patches pass after adjoining any set of at
most $r$ global vertices.

Finally mark the first and last $2w+10$ vertices of each $P_i$,
marking the whole path if necessary. Every remaining interval
is now clean in the sense of (U3). These marked vertices
stay in $H$. All local
reconnections later used in coverage will be separated from these
preserved end edges.

\subsection{Restricted cuts and restoration regions}\label{ex:sec:cuts}
Let $P=(p_1,\ldots,p_L)$ be a retained original path, with
terminals $s=p_1,t=p_L$ and support $T=T_H(s,t)$.
For a maximal remaining clean
interval $I=[l,r]$ take a constant $D$ larger than $D_*$
from (U3), $a$ and $10w$. Put
\[
 J_0=[l+D,r-D],\qquad J_1=[l+2D,r-2D].
\]
Intervals too short for these definitions and the representatives are
marked in full.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,thick]
  \draw[dim] (10,73)--(350,73);
  \fill[ink] (10,73) circle (2pt) (350,73) circle (2pt);
  \node[above] at (10,73) {$l$};
  \node[above] at (350,73) {$r$};
  \node[above] at (180,73) {$I$};
  \draw[dim,densely dashed] (57,73)--(57,41) (303,73)--(303,41)
                   (104,73)--(104,13) (256,73)--(256,13);
  \draw[rust] (57,41)--(303,41);
  \fill[rust] (57,41) circle (2.4pt) (303,41) circle (2.4pt);
  \node[above] at (180,41) {$J_0$};
  \node[below] at (57,41) {$l_J$};
  \node[below] at (303,41) {$r_J$};
  \draw[ocean,line width=2pt] (104,13)--(256,13);
  \node[above] at (180,13) {$J_1$};
  \node[below,font=\footnotesize] at (180,13) {Allowed positions on $P$ for the cut};
  \foreach \i in {33.5,80.5,279.5,326.5}
    \node[below,font=\small] at (\i,73) {$D$};
\end{tikzpicture}
\caption{The endpoints of $J_0$ remain available for the
local reconnection. Only the deeper interval $J_1$ admits
deletions of path vertices by the restricted cut. The region
$R$ can also contain vertices off the path.}
\label{ex:fig:bands}
\end{figure}

Let $\mathcal Y$ consist of the minimal $s$--$t$ separators $X$ in $H$
satisfying $X\cap V(P)\subseteq P[J_1]$. Protect $P\setminus P[J_1]$
and compute a minimum unit vertex cut $Y$ by maximum flow.
Use the split-vertex network with capacity $|V(H)|+1$
on protected sites and transition arcs, and capacity one
on every other site. A feasible cut exists, since deleting
all unprotected vertices leaves two separated subpaths of
the induced path. Positive unit costs make $Y$
inclusion-minimal, so it belongs to $\mathcal Y$ and is a smallest member.

Choose $p_Y\in Y\cap P[J_1]$ and use the computable region
\[
 R=\bigl(T\cap N_H^\lambda(P[J_1])\bigr)\setminus\{s,t\}.
\]
The full-component argument of Lemma~\ref{ex:region:3} shows that every
member of $\mathcal Y$ lies in $R$. Each of its vertices has distance
at most $\lambda$ from a selected reference vertex of that separator.
Consequently
\[
 Y\subseteq R\subseteq\mathcal H(J_1)\subseteq\mathcal H(J_0).
\]
Every vertex of $Y$ projects near $p_Y$. These are the localization
properties needed in the uniform proof and the later verification lemmas.
The region need not be the literal union of an enumerated separator family.

\begin{lemma}[Capturing an avoiding separator]\label{ex:lem:eligible-window}
If the unmarked reference positions lie in deep intervals separated
by more than $w$, every minimal terminal separator avoiding the marks
belongs to $\mathcal Y$ for one interval.
\end{lemma}
\begin{proof}
The separator meets $P$. All its reference positions have distance
at most $\lambda$ from a fixed separator vertex, so their coordinate span
is at most $w$. They are unmarked and cannot reach two deep intervals.
\end{proof}

\subsection{Representatives and the number of choices}
For this choice of $D$, let
\[
 L_0=2(w+\rho+1)+t_0(p+d)(\rho+w+1).
\]
If $|I|\le4D+L_0$, mark $I$ entirely. Otherwise mark $I\setminus J_1$
and choose the separated path representatives of
Section~\ref{ex:sec:uniform-exchange} inside $J_1^*$. Mark them as
branch vertices. This does not redefine the intervals or cuts.
Every unmarked reference position still lies in one of the deep
intervals, and different deep intervals are separated by more than $w$.
The marked endpoints of $J_0$ bracket $J_1$ for the
coverage argument (Figure~\ref{ex:fig:bands}).

There is one canonical cut and only constantly many new marks per
retained interval. The total remains $O_{\C}((K+1)^3)$. Keep only
cuts of size at most $b$. Every retained cut is nonempty.
\section{One replacement argument}\label{ex:sec:uniform-exchange}
Fix a clean outer interval $I$, its deep interval $J$, and the region
$R$ in~\eqref{ex:eq:uniform-region}. Here $J=J_1$ of Figure~\ref{ex:fig:bands}. The types
in $R$ are the exact
neighborhoods in $A$. We need only representatives on the path.

\subsection{Mark a few vertices of each type}
There are at most $t_0$ types. In $J^*$ choose $p+d$ path vertices of
each type so that all chosen positions, including those of different
types, have pairwise distance greater than $w$. Let $Z_J$ be their union.
The bound $|J|\ge L_0$ of Section~\ref{ex:sec:cuts}
suffices. Process a list
containing $p+d$ requests for each type, give each request its own
$\rho$-position block, and leave $w+1$ unused positions between blocks.
Every requested type occurs in its assigned block. Thus
\[
 |Z_J|\le t_0(p+d).
\]
The choices are independent of a solution, obstruction, or cut. Mark
the entire interval if it is too short. The representatives themselves
are branch vertices. We handle solutions using one of them
by the corresponding singleton choice.

\begin{theorem}[Replacing all deletions in a region]\label{ex:thm:uniform-exchange}
Let $Y\subseteq R$ be any $s$--$t$ separator in $H$. If $S$ is a
$\C$-deletion set avoiding $Z_J$, then
\[
 S'=(S\setminus R)\cup Y
\]
is also a deletion set. When $|Y|\le|S\cap R|$, its size does not
increase.
\end{theorem}
\begin{proof}
Suppose a minimal obstruction $O$ survives in $G-S'$. Since $S$ was
a solution, $Q_O=O\cap R$ is nonempty. Also $Y\cap O=\varnothing$,
so $H-(R\setminus O)$ is an induced subgraph of $H-Y$ and its
terminals are disconnected. The contact properties apply.

Each of the at most $p$ contacts is isolated in $O[H]$. For a type
used by a contact, the fixed exterior $O\setminus Q_O$ blocks at
most $d$ representatives. Every blocking interval has span at most
$w$, while all representatives are farther apart. At least $p$
representatives of that type remain available. Assign distinct
available representatives to contacts of the same type. Representatives
of different types are already distinct and, being separated on an
induced path, all assigned representatives are pairwise nonadjacent.

Writing $z(v)$ for the assigned representative, define
\[
       f(v)=\begin{cases}
           z(v)&v\in Q_O,\\
           v&v\in V(O)\setminus Q_O .
       \end{cases}
\]
Availability makes $f$ injective and prevents new edges
to the fixed part in $H$. The original contacts were isolated
there, so no such edge is lost. All
incidences to $O\cap A$ agree because the types are equal. Both the
old contacts and their replacements miss $M_0$, by cleanliness.
Consequently $G[f(V(O))]\cong O$. The fixed part survived
$S$, and $S$ misses the marked representatives, contradicting
$G-S\in\C$. The cost identity is
\[
                  |S'|=|S|-|S\cap R|+|Y| .
\]
\end{proof}

This argument uses neither minimality nor optimality of $Y$. A minimum
cut is used later only to compare its size with the old deletions.

\subsection{A convenient way to verify blocked intervals}
The next two observations connect the contact condition to the geometry
used in the application proofs.

\begin{lemma}[Two exits from a clean hull]\label{ex:two-exits}
Let $I$ be a clean interval of $P$ and let $J$ lie more
than $w$ positions inside $I$. Suppose
$Y\subseteq R_J$ separates the ends of $P$ in $H$.
There is no induced path in $H-Y$ with both ends outside
$\mathcal H(I)$, all internal vertices inside it, and some
internal vertex $v$ satisfying
\[
     \operatorname{dist}_H(v,p_i)\le\lambda
       \quad\text{for some }i\in I\text{ more than }w
           \text{ positions from both ends of }I.
\]
\end{lemma}
\begin{proof}
Each end $x$ of such a path has a nonempty projection.
Indeed an edge leaving an included attached component
ends in $T$, and an edge leaving a vertex of $T$ reaches a
site within distance $\lambda+1\le\nu$ of $P$. By definition
of the hull, $\pi(x)$ misses $I$. Choose a projected position
for each end. Lemma~\ref{ex:region:6} at $v$ forces these
positions to lie on opposite sides of $I$.

Connect each end to its chosen position by a path of length
at most $\nu$, and continue along $P$ to the corresponding
terminal outside $I$. Each vertex of the two continuations
projects to a position outside $I$. In contrast, every
$y\in Y$ has some projection in $J$ by~\eqref{ex:eq:uniform-region}.
A single projection cannot contain both positions, since
its span is at most $w$. Hence both continuations avoid $Y$,
giving a terminal walk in $H-Y$. This contradicts separation.
\end{proof}

In particular, for the obstruction in (U3) we may use
$Y=R_J\setminus V(O)$ itself. All vertices of $O$ remain
available. Neither inclusion-minimality of $Y$ nor a common
anchor for its projections is needed.

\begin{lemma}[Interior path representatives]\label{ex:lem:anchored-guards}
For $i\in J^*$, $N_H[p_i]\cap T\subseteq R$. If $p_i$ sees an
attached component $B$ of $H-T$, then $N_H(B)\subseteq R$,
$B\subseteq\mathcal H(I)$, and $i\in\pi(B)$.
\end{lemma}
\begin{proof}
A support neighbor of $p_i$ is within distance two of $P[J]$.
For $u\in N_H(B)$ choose a reference anchor $j$ within distance
two of $u$. Both $i,j$ lie in $\pi(B)$, whose span is at most $w$.
The margin of $J^*$ puts $j$ in $J$, and hence $u$ in $R$.
The same projection places $B$ in the outer hull. Terminals are
excluded by the margin from the ends of the original path.
\end{proof}

\begin{lemma}[Confined components give blocked intervals]
\label{ex:lem:component-footprint}
Suppose the contacts $Q_O=O\cap R$ are isolated in $O[H]$. If at
most $d$ components of $O[H]$ disjoint from $Q_O$ lie wholly inside
$\mathcal H(I)$, then the blocked-interval condition holds for every type.
\end{lemma}
\begin{proof}
If $p_i$ is blocked, choose $x\in N_H[p_i]\cap(O\setminus Q_O)$.
The preceding lemma implies $x\notin T$, so $x$ lies in an attached
component $B$ whose boundary is in $R$. The $O[H]$-component through $x$ cannot exit $B$.
Its first boundary vertex would be an isolated contact,
despite having a neighbor inside $B$. It is therefore confined to $B\subseteq\mathcal H(I)$.
At most $d$ such attached components can occur. Their projections have
span at most $w$ and cover all blocked positions.
\end{proof}

A bound can instead be proved separately for each requested type.
The gem-and-domino-free application uses this slightly sharper form;
the exchange proof is unchanged.
\section{One coverage proof by reconstructing a decorated path}
\label{ex:sec:coverage}
We show why an obstruction persists if every original
terminal pair stays connected. The reconnections can change
the spine length. Preserving the first and last edges of
each replaced part preserves the residue needed for the
decorated path scheme.

\begin{lemma}[Transport of path length]\label{ex:lem:phase-transport}
In a graph with an $m$-phase labelling, two induced paths with the
same ordered first edge and ordered last edge have equal edge counts
modulo $m$.
\end{lemma}
\begin{proof}
For a path with $L$ edges, sum~\eqref{ex:eq:phase} along its
$L-1$ consecutive induced three-vertex paths to obtain
\[
 \phi(e_{\rm last})-\phi(e_{\rm first})=L-1\pmod m.
\]
The two end edges determine the residue.
\end{proof}
For example, in a house with square $a,b,c,d,a$ and roof
$x$ adjacent to $a,b$, the paths $x,b,c$ and $x,a,d,c$
are induced and have different parity. The house is comparable,
as witnessed by $a\to b$, $a\to d$, $c\to b$, $c\to d$,
$a\to x$, $x\to b$. Thus a $2$-phase labelling alone does
not determine the parity from the two terminal vertices.

\begin{lemma}[Local disconnection gives an original separator]
\label{ex:lem:local-global}
Let $P$ be an original retained path in $H$. Suppose its unmarked
positions lie in intervals of pairwise coordinate distance greater
than $w$. For one such interval $J$, choose marked endpoints $l,r$
bracketing it, with no other unmarked interval between them. If a set
$S$ avoids the marks and the original terminals stay connected in
$H-S$, then $l,r$ also stay connected in $H-S$.
\end{lemma}
\begin{proof}
Otherwise choose a minimal $l$--$r$ separator $X\subseteq S$.
Lemma~\ref{ex:region:3}'s full-component argument puts every pair of
separator vertices at distance at most $\lambda$. All reference positions
of $X$ therefore lie in one radius-$\nu$ projection, of span at most $w$.
The separator meets the reference subpath from $l$ to $r$, at an
unmarked position in $J$. Separation of the unmarked intervals implies
$X\cap V(P)\subseteq P[J]$. The reference prefix to $l$ and suffix
from $r$ avoid $X$. An original terminal connection in $H-X$ would
thus reconnect $l,r$, impossible. Hence $X$ also separates the original
terminals, contradicting $X\subseteq S$.
\end{proof}

\begin{lemma}[A local connection lies in the old hull]\label{ex:lem:subpath-hull}
If $l,r$ are reference vertices in an interval $I$, every induced
$l$--$r$ path in $H$ lies in the old hull $\mathcal H(I)$.
\end{lemma}
\begin{proof}
For adjacent ends the only induced path is the edge itself.
For nonadjacent ends every vertex of the local support has distance at most $\lambda$ from
$P[l,r]$, by Lemma~\ref{ex:region:3}. A coordinate of $I$ therefore
belongs to its radius-$\nu$ projection. If the vertex is in the old
support $T$, it belongs to $\mathcal H(I)$ directly. Otherwise its
old attached component has a projection meeting $I$ and is included
in that hull.
\end{proof}
No equality of the old and local separator supports is asserted here.

For every deep interval $J$ in an original path $P_i$, choose marked
endpoints $l_J,r_J$ as in Figure~\ref{ex:fig:bands}. More precisely, for
$I=[l,r]$ take $J=J_1$ and $l_J=p_{l+D}$, $r_J=p_{r-D}$.
Their subpath $P[J_0]$ contains $J$ and no other deep
interval. It lies farther than $w$ from both ends of $P_i$
by the fixed boundary bands. Short intervals were marked
entirely.

Every induced local terminal path lies in $\mathcal H(I)$ and therefore
has the core profile $\eta$, by \textup{(U3)}. Its support vertices have
distance at most $\lambda$ from the local reference subpath, so the global
projection bounds confine their reference neighbors to its
$w$-enlargement. In particular they have no neighbor on the chart
outside $P_i$, or near its first and last edges. The spine's fixed
bands outside the chart are in $M_0$, and the clean hull misses them.
Supports for different original $P_i$ are disjoint and anticomplete
by Lemma~\ref{ex:region:14} and the original separation bands.

\begin{theorem}[Uniform decorated-path coverage]\label{ex:thm:uniform-coverage}
Every $\C$-deletion solution avoiding all marks disconnects the
terminals of some original retained path $P_i$ in $H$.
\end{theorem}
\begin{proof}
Suppose $S$ avoids the marks and all original pairs remain connected in
$H-S$. Lemma~\ref{ex:lem:local-global} gives a surviving local connection
for every $l_J,r_J$. Choose an induced local path $Q_J$ for each.

For a fixed original $P_i$, the union $W_i$ of its marked reference
vertices and the paths $Q_J$ connects its terminals. Each
unmarked gap is bridged and the intervening marks survive. Choose a shortest
terminal path $Q_i$ in $H[W_i]$. It is induced and lies in $H-S$.
The first and last reference edges of $P_i$ lie on $Q_i$, because their
preserved end blocks have no neighbors among the added path vertices.
The reference $P_i$ and replacement $Q_i$ lie in the same phase-labelled
graph $H$. Lemma~\ref{ex:lem:phase-transport} gives
\[
 |E(Q_i)|\equiv |E(P_i)|\pmod m.
\]

Replace each original piece by $Q_i$, keeping the fixed spine segments
and the core. The new spine is induced. Each piece is induced, an added
vertex has no reference neighbor outside its original piece,
and the supports of distinct pieces are disjoint and anticomplete. Its original end bands
are unchanged. Every new middle vertex has core profile $\eta$, and
the original retained vertices retain their prescribed incidences.

The resulting induced graph is therefore $F_{n'}$ from the same
decorated-path scheme. The preserved end bands ensure its order is above
the scheme's threshold. Since each replacement keeps the
two endpoints, its change in vertex count equals its change
in edge count. Hence
\[
        n'=n+\sum_i\bigl(|E(Q_i)|-|E(P_i)|\bigr)
                              \equiv n\equiv\alpha\pmod m.
\] The scheme makes $F_{n'}$ a
nonmember of $\C$ surviving in $G-S$, a contradiction.
\end{proof}
\section{The algorithm and its running time}\label{ex:sec:algorithm}
\begin{proof}[Proof of Theorem~\ref{ex:thm:main}]
Recognition handles success and budget zero. A bounded obstruction
gives bounded branching. A failed-patch or exceptional-vertex
certificate gives a forced set of $O(K+1)$ possible single deletions.

In the remaining case, the construction gives
$O_{\C}((K+1)^3)$ marked vertices and clean intervals, each with a
region $R$, path representatives, and a minimum permitted cut $Y$.
Include the singleton of every marked vertex and every
computed cut of size at most $b$ in $\mathcal B$. If $S$
contains a marked vertex, take $S'=S$ in~\eqref{ex:branch-cover}.
Otherwise Theorem~\ref{ex:thm:uniform-coverage} forces
$S$ to disconnect some original path's terminals. Choose a minimal
separator $X\subseteq S\cap H$ for that pair.
Lemma~\ref{ex:lem:eligible-window} places it in the allowed cut family
of one deep interval and hence in its region $R$. Minimum choice gives
\[
 |Y|\le |X|\le |S\cap R|\le |S|\le b.
\]
In particular $Y$ was retained. Theorem~\ref{ex:thm:uniform-exchange}
proves that $(S\setminus R)\cup Y$ is a
solution of no greater size. It contains the retained choice $Y$.
This proves~\eqref{ex:branch-cover}. An empty family at
a nonmember certifies rejection.
\end{proof}

\subsection{Compression supplies the good remainder}
\begin{proof}[Proof of Corollary~\ref{ex:cor:fpt}]
At a node $(G,b,M)$ with fixed initial cap $K$, compute
$\mathcal B$ or terminate as in Theorem~\ref{ex:thm:main}.
For each $B\in\mathcal B$ recurse on
\[
                 (G-B,\ b-|B|,\ M\setminus B).
\]
Heredity gives $(G-B)-(M\setminus B)=G-(M\cup B)\in\C$.
The temporary frame is recomputed at each node and does
not increase the size of the stored modulator. A successful
child lifts by adding $B$ to its solution. Conversely
\eqref{ex:branch-cover} gives a feasible child of every
feasible nonterminal node.

Each choice spends at least one unit. There are at most
\[
        \sum_{i=0}^{K}\bigl(c_{\C}(K+1)^3\bigr)^i
                    = 2^{O_{\C}(K\log(K+2))}
\]
nodes. At each node we use recognition, the bounded-extension
search of Lemma~\ref{ex:region:11}, support computation, at
most $O(n^r)$ choices of globals per local test, the selection
of path representatives and maximum flow. All are polynomial
for the fixed class.

Process vertex prefixes, starting with the empty graph.
A previous solution of size at most $k$ together with the
next vertex supplies a modulator of size at most $k+1$.
Run the procedure with $K=b=k$. Failure on a prefix rules
out a solution on the whole graph by heredity. The extra
factor of $n$ preserves the time bound.
\end{proof}

\subsection{Costs and protected vertices}
Positive integer costs, parameterized by total budget, and protected
vertices require only the corresponding minimum-cost cuts. A feasible
solution has at most $K$ vertices, so every counting and marking
argument is unchanged. Branch only on permitted vertices of cost at most the
residual budget $b$. A forced set with none certifies
failure. In the network replace unit prices by
$\min\{c(v),b+1\}$, using $b+1$ for all prohibitive
capacities. Discard a cut of value greater than $b$.
For the eligible separator, $c(Y)\le c(X)\le c(S\cap R)$ gives the
same cost comparison. Each branch spends at least one unit.
Adding a protected or expensive vertex in prefix compression still
adds only one vertex to the structural modulator. The theorem does
not assert this parameterization for arbitrary positive rational costs.

Positive hitting requirements and simultaneous forest layers are
treated separately in Section~\ref{ex:sec:colorful-completion}. They
reuse this exchange theorem but need an additional FPT cut algorithm.
\section{Four applications of the same replacement}\label{ex:sec:application-overview}
The four applications share the same geometric and algorithmic steps.
Their differences enter in the proofs of the reference and contact
properties. The complete structural verifications are in
Sections~\ref{ex:sec:framework}--\ref{ex:sec:references}.
Section~\ref{ex:sec:pvd-attachment} explains why the same
permutation attachment lemma applies here.

\begin{center}\small
\begin{tabular}{@{}P{0.20\textwidth}P{0.37\textwidth}P{0.36\textwidth}@{}}
\toprule
Target & Large references & Contacts after local tests\\
\midrule
Chordal & Long holes & No contact survives a local cut\\
Chordal bipartite & Long holes in the input graph & At most one isolated contact, with an alternating type\\
Interval & Holes and bounded-core asteroidal paths & At most one isolated contact, complete to the globals\\
Permutation & Holes and bounded-core paths in a permitted polarity & At most one isolated contact, complete to the globals\\
\bottomrule
\end{tabular}
\end{center}

The common bound is one contact and one blocked interval per type.
One or two recurring global types suffice. A local patch is tested
with at most two global vertices. Chordal, chordal bipartite, and
interval references use modulus one. Permutation references
may require parity, supplied by a transitive orientation.

A chordal bipartite \emph{target} still has odd holes as
obstructions on arbitrary inputs. If the reference hole is
odd, an exactly alternating attachment is impossible, so
$A$ is empty and Lemma~\ref{ex:lem:zero-contact} applies.

House-free weakly chordal graphs permit complete
and alternating attachments together. Gem-and-domino-free weakly
chordal graphs need three contacts and a type-dependent bound on
blocked intervals. Both still use the same elementary path representatives.
\section{Closure rules and representations preserving deletion}
\label{ex:sec:closure}
These rules apply to any hereditary target with an FPT deletion
algorithm. They are elementary consequences of heredity and exact
preservation of deletion sets; they do not require a new contact proof.

\begin{proposition}[Complementary targets]\label{ex:prop:complement}
If deletion to $\C$ is FPT, then deletion to the class
$\overline{\C}=\{\overline H:H\in\C\}$ is FPT with the same parameter
dependence and polynomial overhead.
\end{proposition}
\begin{proof}
Run the original algorithm on $\overline G$, using
$\overline{G-S}=\overline G-S$.
\end{proof}

\begin{proposition}[Finite additional obstructions]\label{ex:prop:refinement}
For every fixed finite family $\mathcal F$ of nonempty graphs, an FPT
algorithm for deletion to $\C$ gives one for deletion to
$\C\cap\operatorname{Forb}(\mathcal F)$. The running-time form
$2^{O(k\log(k+2))}n^{O(1)}$ is preserved.
\end{proposition}
\begin{proof}
The empty family needs no preprocessing. Otherwise put
$s=\max_{F\in\mathcal F}|V(F)|$. Whenever a forbidden induced copy
occurs, branch on deleting each of its at most $s$ vertices. Every
desired solution hits the copy. At a leaf with no such copy, invoke
the $\C$-deletion algorithm with the remaining budget. Further deletions
preserve $\mathcal F$-freeness. The tree has at most $s^k$ leaves, and
copy detection is polynomial because the family is fixed.
\end{proof}

The forbidden family is part of the fixed target definition. This is not
a uniform bound when arbitrarily large forbidden graphs are supplied as
input. Nor does the proposition assert closure under arbitrary
intersections of two FPT deletion targets.

\begin{proposition}[Transport through a representation]\label{ex:prop:transport}
Let $\mathcal D$ be a host class defined by finitely many fixed forbidden
induced subgraphs, and let $\mathcal P\subseteq\mathcal D$ be a desired
target. Suppose that for every $G\in\mathcal D$ one can compute in
polynomial time a graph $R(G)$ on the same labelled vertex set such that
for every $U\subseteq V(G)$,
\[
 G[U]\in\mathcal P\quad\Longleftrightarrow\quad R(G)[U]\in\C.
\]
The representation may carry auxiliary partition data inherited by
induced subgraphs. If $\C$-Vertex Deletion is FPT, then
$\mathcal P$-Vertex Deletion is FPT. The common running-time form is
preserved.
\end{proposition}
\begin{proof}
Branch on the bounded host obstructions until the graph belongs to
$\mathcal D$. Compute its representation and invoke the $\C$ algorithm.
The equivalence identifies all feasible deletion sets, with exactly the
same costs. A desired solution follows some host-branching path, proving
completeness.
\end{proof}

The equivalence must hold for all induced subsets under the same
representation. A membership equivalence for the whole graph alone would
not justify transporting a deletion algorithm. Identity representations
give direct applications of the completion theorem; Section
\ref{ex:sec:split-application} supplies a nonidentity example without
duplicating vertices or changing deletion costs.
\clearpage
\unit{attachment}{Verification of the path conditions for six graph classes}
\noindent
The exchange in Section~\ref{chap:localexchange} depends on three
facts about a candidate obstruction. We must recognize its long
path, bound the exceptional attachments, and show that every
contact left in the clean region can be copied. Here we establish
those facts in the permitted graph polarities. A reader interested
in just one target can start with the comparison in
Section~\ref{ex:sec:application-overview}.

\step{Where permutation deletion enters}
We use the attachment dichotomy of Lemma~\ref{C:lem:attachments}.
Section~\ref{chap:permutation} uses that dichotomy to find a
constant-size set meeting some optimum. Here it identifies
the bounded frame and the vertices with long-range contacts.
The actual cut and its safety are supplied by
Theorem~\ref{ex:thm:main}.
\section{Structural facts used for the original targets}
\label{ex:sec:framework}
The four application proofs are organized around the facts (B)--(W)
below. They organize the verification of (U1)--(U3). The cycle and prime contact lemmas
derive the three common contact properties from these facts.
Section~\ref{ex:sec:references} verifies the facts for the named classes.

Call an ambient graph $B$-clean when every induced subgraph of order
at most $B$ belongs to the target. All bounds here are fixed, and
the common good-graph chordality bound is four.

\subsection{Base graphs and effective recognition}
\label{ex:hyp:base}
\noindent\textbf{(B)} Membership in $\C$ is polynomial-time recognizable.
Every member is weakly chordal, and its minimal
separators can be enumerated in polynomial time.

For the separator assertion use Lemma~\ref{ex:separators}
on the nonadjacent pairs of each component. If disconnected,
also include the empty separator. 

\subsection{Reference forms and attachments}
\label{ex:hyp:reference}
\noindent\textbf{(R)} Every sufficiently large six-extension-minimal
obstruction $F$ in a $B$-clean ambient graph admits the following
description. Smaller references are covered by a fixed order threshold
$N_0$ and can be branched on directly.

The reference is a hole, or an induced spine
$P=(p_1,\ldots,p_q)$ with a bounded core. One may choose a complementary
working polarity only when $\C$ is closed under complementation.
There is a bounded frame $D_F\subseteq V(F)$ such that $Q=F-D_F$ is
an induced subpath of the spine and $|Q|\le |F|-7$. For a hole the
frame is a cyclic arc. For a path template it contains the core and
bounded initial and final spine bands. It contains the certificate
vertices required in \textup{(W)}.

There is a global set $A$ disjoint from the spine, with one
of the patterns in (O). A core vertex belongs to $A$ exactly
when it is complete to the middle path.
All other core vertices miss the middle path. Every closed neighborhood on $Q$
in $G-A$ has span at most $h$. In particular the span bound applies to exceptional
vertices and to any vertices later added to the modulator. The frame, spine, global set, and certificate can be found
in polynomial time. In the applications they are found by enumerating
bounded core and end data, testing the resulting path or cycle, and
checking its neighborhood patterns and bounded certificate.

The quantifier is \emph{every} sufficiently large extension-minimal
reference. Thus the generic minimization procedure need not find a
globally smallest obstruction or guess which minimal obstruction is
usable. The hypothesis concerns the span of the direct neighborhood.
Lemma~\ref{ex:region:10} deduces the locality of metric projections.

\subsection{Obstruction shapes supporting a contact argument}
\label{ex:hyp:obstructions}
\noindent\textbf{(O)} Each reference is assigned one of the modes below.
Its obstruction requirement applies to every minimal nonmember of order
greater than $B$ that can occur in the working ambient graph.

\begin{enumerate}[label=(\roman*)]
\item \emph{Empty global set.} All remaining minimal obstructions are
holes, and $A=\varnothing$.
\item \emph{Complete global set.} All remaining minimal obstructions
are holes, $C_4\notin\C$, and every vertex of $A$ sees all of $Q$.
\item \emph{Alternating global set.} All remaining minimal obstructions
are holes, every graph in $\C$ is bipartite, and $A=A_0\dot\cup A_1$
has the two alternating neighborhood patterns on $Q$.
\item \emph{Prime path templates.} The class $\C$ is AT-free, every
vertex of $A$ sees all of $Q$, and every remaining minimal obstruction
is prime. Such an obstruction is a graph of order at most \(b_0\), a hole, a path with
at most $c$ core vertices, or the complement of such a hole or path
template. Each core vertex in a sparse path template is either
anticomplete to the spine or misses at most $e$ spine vertices, and
each spine endpoint misses a high core vertex. The bounded graph order,
$c$, and $e$ are fixed.
\end{enumerate}

The threshold $B$ is chosen at least \(b_0\) to cover the bounded exceptions.
Here \emph{prime} means having no module of size between
two and the graph order minus one.
In mode (ii), small-obstruction exclusion makes $A$ a clique. In mode
(iii) it makes $A$ a complete bipartite graph with its stated parts.
The four-cycle exclusion in (ii) is necessary for the ordinary cycle
contact proof. Mode (i) uses a separate argument and permits
four-cycles.

Condition \textup{(O)} supplies obstruction shapes and class properties.
Sections~\ref{ex:sec:prime} and~\ref{ex:sec:cycle} derive the contact bounds
from these inputs. Proposition~\ref{ex:prop:shapes-imply-uniform}
uses those bounds to verify (U3). The main theorem
then constructs the representatives and proves replacement uniformly.

\subsection{Bounded reference certificates}
\label{ex:hyp:witness}
\noindent\textbf{(W)} Each reference has one of the following certificates.
The certificate data have bounded size apart from the displayed spine.

\begin{enumerate}[label=(\roman*)]
\item \emph{Cycle.} The reference is a hole, and its frame contains
four consecutive reference vertices.
\item \emph{Asteroidal triple.} The class is AT-free. The two spine
ends and a core vertex $z$ form an independent triple, $z$ is
anticomplete to the spine, and the frame contains a $z$--$p_1$ path
avoiding $N[p_q]$ and a $z$--$p_q$ path avoiding $N[p_1]$.
\item \emph{Transitive orientation.} Every graph in $\C$ is a
comparability graph in the working polarity. The frame contains
$p_1,p_2,p_{q-1},p_q$, and its induced graph has no transitive
orientation compatible with the relation
\[
 \varepsilon_{q-1}=(-1)^{q-2}\varepsilon_1,
\]
where $\varepsilon_i$ is $+1$ when $p_i\to p_{i+1}$ and $-1$ for
the reverse orientation. This is the relation forced by the original
induced spine.
\end{enumerate}

These conditions inspect the original reference and a bounded frame.
They establish forbidden decorated-path residues in
Proposition~\ref{ex:prop:shapes-imply-uniform}. The common coverage proof
then reconstructs such a path using core profiles and modular edge
labels. It does not assume parity preservation for arbitrary detours.
\section{Verifying the trace law for prime path obstructions}
\label{ex:sec:prime}
This section proves the contact theorem for mode (iv) of condition
\textup{(O)}. Its inputs are AT-freeness, primality, and the bounded-core
description of the obstructions. These lemmas verify the clean-strip
conditions. Safety then follows from the shared
Theorem~\ref{ex:thm:uniform-exchange}.
\subsection{A common obstruction-template condition}
\label{ex:sec:template-condition}

Recall mode (iv) of (O). In a sparse path template a
\emph{high} core vertex misses at most $e$ spine vertices.
A \emph{low} core vertex is anticomplete to the spine.
Every spine endpoint misses at least one high vertex.
For a hole take the entire cycle as its spine. The list
in (O) is an upper bound on the possible minimal obstructions.

\begin{lemma}[The shape of a connected fragment]\label{ex:strip:2}
For any vertex subset \(W\) of an obstruction $O$, every
component of \(O[W]\) either has diameter at most

\[
\delta=\max\{b_0-1,\,2(c+e),\,2c+2,\,c+3\},
\]

or is an induced path or cycle consisting of spine vertices of a sparse
template and contains no high core vertex of \(W\).
\end{lemma}

\begin{proof}
The bounded case is immediate. In a sparse template, a component
containing a high vertex has at most \(c+e-1\) vertices outside that
vertex's closed neighborhood. Its radius from that vertex is at most
\(c+e\), and its diameter at most \(2(c+e)\). Without a high vertex,
low-core components have at most \(c\) vertices, while the remaining
components are induced subgraphs of the spine.

For a complemented template, at least five selected spine vertices form
a connected graph of diameter at most two. A pair nonadjacent in this
complement has at most two other vertices forbidden as a common neighbor,
so a common neighbor exists among the remaining selected spine vertices.
Adding at most \(c\) core vertices gives component diameter at most
\(2c+2\). If at most four spine vertices are selected, there are at most
\(c+4\) selected vertices in total.
\end{proof}

The interval and permutation applications use \(b_0=7,c=3,e=2\),
which give \(\delta=10\). The proof below uses the symbolic bound.
The margin will depend only on $\delta,e,w$. We will
apply the two-exit lemma to an arbitrary separating subset
of $R_J$.

\subsection{Uniform clean interiors for AT-free targets}

The following additional consequences apply when the target class is
AT-free, as are interval and permutation graphs. They reduce the contact
proof to the template analysis of Section~\ref{ex:sec:template-condition}.

\begin{lemma}[Support in an AT-free graph]\label{ex:region:15}
Let $P=(p_1,\ldots,p_q)$ be the retained path with
support $T$. If \(H\) is AT-free, every vertex of \(T\) is on
\(P\) or has a neighbor on \(P\). Also, a vertex with no neighbor on
\(P\) cannot be adjacent to a vertex \(u\notin P\) whose nonempty
path neighborhood is contained in \(P[3,q-2]\).
\end{lemma}

\begin{proof}
For the first claim, suppose \(v\in T\) misses \(P\).
Take an induced terminal path through \(v\). Its two halves join \(v\)
to the respective terminals while avoiding the neighborhood of the other
terminal. The reference path joins the terminals avoiding \(N[v]\).
The three vertices form an asteroidal triple.

For the second claim, let \(z\) miss \(P\) and see \(u\). Write
\(a=\min N_P(u)\) and \(b=\max N_P(u)\). The vertices
\(z,p_{a-2},p_{b+2}\) form an asteroidal triple. The reference path
avoids \(N[z]\). The other two routes start \(z,u\) and proceed toward
the respective reference endpoints, avoiding the opposite endpoint's
neighborhood.
\end{proof}

\begin{lemma}[Uniform adjacency in the clean hull]\label{ex:region:16}
Assume the setting of Theorem~\ref{ex:region:9}, with \(H\) AT-free,
\(\mathcal C\) an AT-free class, every vertex of \(A\) complete to
\(P\), \(r\ge1\), and \(a\ge w+2\). Let \(I\) be an unmarked
interval whose distance from both ends of \(P\) is greater than \(w+4\).
Then every vertex of \(\mathcal H(I)\) lies on or has a neighbor on
\(P\), and \(A\) is complete to \(\mathcal H(I)\).
\end{lemma}

\begin{proof}
Vertices of \(T\) have the first property by Lemma~\ref{ex:region:15}.
If an attached component \(B\) meeting the hull contained a vertex with
no path neighbor, follow a path from that vertex toward \(P\) until
the first vertex with a path neighbor. Such a vertex exists because
\(\pi(B)\ne\varnothing\). Before leaving \(B\), the first outside
vertex lies in \(T\), so this step produces an edge \(zu\) with
\(z\in B\), \(N_P(z)=\varnothing\), and \(N_P(u)\ne\varnothing\).
Lemma~\ref{ex:region:15} forces a neighbor of \(u\) among the first two or last two
reference positions. That position belongs to \(\pi(B)\), contradicting
its span bound and its contact with the deep interval \(I\).

Now let \(u\in\mathcal H(I)\) and \(a_0\in A\), with \(a_0u\notin E\).
The vertex \(u\) is not on \(P\). Let \(l,r\) be the extreme indices
of \(N_P(u)\). The triple \(u,p_{l-2},p_{r+2}\) is asteroidal:
\(a_0\) joins the two reference vertices while avoiding \(N[u]\), and
the two paths from \(u\) along the reference avoid the opposite
terminal's neighborhood.

Choose \(s\in I\) belonging to \(\pi(u)\), or to \(\pi(B)\) if
\(u\in B\). The entire reference interval \([l-2,r+2]\) lies in
\([s-w-2,s+w+2]\), and \(u\) belongs to the corresponding local hull.
The asteroidal witness is therefore contained in
\(G[\mathcal H([s-a,s+a])\cup\{a_0\}]\), contradicting local
cleanliness.
\end{proof}

\begin{corollary}[A confined component is a singleton]\label{ex:region:17}
Under Lemma~\ref{ex:region:16}, if \(O\) is a prime minimal obstruction
and \(H\in\mathcal C\), every component of \(O[H]\) contained wholly
in \(\mathcal H(I)\) is a singleton. There is at most one such component.
\end{corollary}

\begin{proof}
Every such component is a module of \(O\) because other \(H\)-components miss
it, \(A\) sees all of it, and \(M_0\) misses it. It cannot be the whole
obstruction because \(H\in\mathcal C\). Primality forces a singleton.
Two such singletons would be false twins.
\end{proof}

The primality premise is part of condition \textup{(O)}. Section~\ref{ex:sec:primality} verifies it
for the two original prime-mode applications.
\subsection{No obstruction can have an extended interior contact}

Use $r\ge1$ and $a\ge w+2$ in the local tests.
Fix a clean interval $I$. Let $J\subseteq J_0\subseteq I$,
where $J$ is more than $w$ positions inside $J_0$ and $J_0$
is more than $2w(\delta+e+5)$ positions inside $I$.
For example, one can take $D_*=4w(\delta+e+6)$ in (U3)
and set $J_0=J^{+(w+1)}$. By Lemma~\ref{ex:region:16}
each site in $\mathcal H(I)$ lies on or sees $P$, and $A$
is complete to $\mathcal H(I)$. Cleanliness makes $M_0$
anticomplete to it. Let $Y\subseteq R_J$ be any set
disconnecting $s,t$ in $H$.

\begin{theorem}[Contact with a prime obstruction]\label{ex:strip:3}
Suppose the obstruction-template condition of Section~\ref{ex:sec:template-condition}
holds. For every minimal obstruction \(O\) in \(G-Y\), every component
of \(O[H]\) meeting \(\mathcal H(J_0)\) is a singleton. There is at most
one vertex of \(O\) in \(\mathcal H(J_0)\).
\end{theorem}

\begin{proof}
By Corollary~\ref{ex:region:17}, at most one component
of $O[H]$ is entirely inside $\mathcal H(I)$ and that
component is a singleton.

Suppose a component \(C\) meeting \(\mathcal H(J_0)\) leaves
\(\mathcal H(I)\). By hull locality,

\[
N_H^\delta(\mathcal H(J_0))
\subseteq\mathcal H(J_0^{+2w\delta})
\subseteq\mathcal H(I).
\]

Thus \(C\) has diameter greater than \(\delta\). Lemma~\ref{ex:strip:2} makes it a
path or cycle of a sparse template spine, with no high core vertex in
\(C\). Choose a maximal consecutive run \(Q\) of that spine inside
\(\mathcal H(I)\), containing a vertex \(v\in\mathcal H(J_0)\).
In fact, repeated application
of Lemma~\ref{ex:region:5} gives
$N_H^{e+3}(\mathcal H(J_0))\subseteq\mathcal H(I)$.
A path in $C$ from $v$ to the first exit must therefore
use more than $e+3$ sites of this run.

Neither end of the run can continue to a spine vertex in $A$.
Such a vertex would see all of $Q$, violating inducedness. Nor can it
continue to \(M_0\), which has no neighbor in the hull. An actual
endpoint of a capped path cannot lie in \(Q\) either. Its missed high
vertex sees all but at most \(e\) vertices of \(Q\). It would belong to
\(C\) if it were in \(H\), cannot be in \(M_0\), and cannot miss the
endpoint if it is in \(A\).

Both ends of $Q$ therefore continue to sites $u_L,u_R$ of
$H$ outside $\mathcal H(I)$. They are distinct, and the
path $u_L Q u_R$ is induced. In the cycle case equality
or an edge closing this run would put the entire hole
in $H$, impossible. In the path case these conclusions
hold by the induced spine.

By Lemma~\ref{ex:region:16}, $v$ lies on or sees a position
$p_i$ of $P$. That index belongs to $\pi(v)$ or to
$\pi(B)$ for the attached component $B$ of $v$. Since
$v\in\mathcal H(J_0)$, we have
$\operatorname{dist}(i,J_0)\le w$. Thus $i$ is more than
$w$ positions from both ends of $I$. The path lies in
$O\subseteq G-Y$ and contradicts Lemma~\ref{ex:two-exits}.
All components meeting the inner hull are therefore confined,
as required.

\end{proof}
\section{Contact lemmas for cycle obstructions}\label{ex:sec:cycle}
We verify modes (i)--(iii) of (O). The good remainder
may have asteroidal triples. In these cases we work with
metric projections and induced paths alone.

\subsection{Setting and small obstructions}

Use the partition \(V(G)=V(H)\dot\cup A\dot\cup M_0\), reference
path \(P\), metric projections \(\pi=\pi_3\), support \(T\), and hulls
from Section~\ref{ex:sec:geometry} and Section~\ref{ex:sec:construction}. The base \(H\)
belongs to the target class and has no induced cycle of length at least
five. Projection and edge-projection spans are at most \(w\).

The ambient graph is $B$-clean with $B\ge12$. By the cycle-mode
obstruction condition, every remaining minimal nonmember is a hole
of length greater than $B$. In these contact arguments a
\emph{long hole} has more than $B$ vertices. The alternating
target allows an induced four-cycle, so the distinction matters.
The following zero-global case uses only these
facts and the constructed hull geometry.

Let $P=(p_1,\ldots,p_q)$ be the retained path and $I$ a
clean interval. Let $J$ lie at least $200w+10$ positions
inside $I$. Throughout use
\begin{equation}\label{ex:eq:separation}
    R=R_J,\qquad Y\subseteq R,\qquad
    p_1,p_q\text{ in distinct components of }H-Y .
\end{equation}
No choice of a minimum separator is required.
\closingpiece{108pt}
\begin{lemma}[Empty global set]\label{ex:lem:zero-contact}
Suppose \(A=\varnothing\), all remaining minimal obstructions are long
holes, and~\eqref{ex:eq:separation} holds. No minimal obstruction of
\(G-Y\) meets \(R\).
\end{lemma}
\begin{proof}
Suppose a minimal obstruction $O$ in $G-Y$ contains $v\in R$.
It is a long hole.
The vertex \(v\) belongs to \(T\) and has distance at most two from a
reference position in $J$. Since \(H\in\C\), the hole is not wholly
in \(H\), and therefore contains a vertex of \(M_0\).

Follow $O$ from $v$ in both directions to the first sites
outside $\mathcal H(I)$. These sites are in $H$ since $A$
is empty and $M_0$ misses the hull. They are distinct and
the intervening segment through $v$ is induced, since the
opposite arc of the hole contains a site of $M_0$. We have
found exactly the forbidden path of Lemma~\ref{ex:two-exits}.

\end{proof}

We now treat the two remaining cycle modes.
\begin{itemize}
\item \emph{Ordinary mode.} $C_4\notin\C$ and every
member of $A$ sees all of $P$.
\item \emph{Alternating mode.} Every member of $\C$ is
bipartite. Partition $A=A_0\dot\cup A_1$ so that
$a\in A_i$ sees $p_j$ exactly when $j\equiv i\pmod2$.
\end{itemize}

In ordinary mode $A$ is a clique. A missing edge and two nonadjacent
reference vertices would induce \(C_4\). In alternating mode \(A\)
induces the complete bipartite graph with its stated parts. A same-part
edge gives a triangle. If an opposite-part edge is absent, six consecutive
reference positions supply a \(C_6\), using two disjoint reference edges
and the two global vertices. These are excluded small obstructions.

Fix a constructed clean interval \(I\), with no \(M_0\)-neighbor in its
hull, and local cleanliness for every set of at most two global vertices.
Use local windows of radius \(a\ge100w\). All centers used below are
far enough inside \(I\) that the windows and short extensions exist.

\subsection{Localizing an induced path}

For an attached component \(B\) of \(H-T\), give every vertex of \(B\)
the support \(\sigma(v)=\pi(B)\); for \(v\in T\), put
\(\sigma(v)=\pi(v)\). On the connected component containing \(P\), these
supports are nonempty, have span at most \(w\), and the union of supports
of adjacent vertices has span at most \(2w\).

The only additional case to check is an edge from \(u\in T\) into
\(B\). A reference vertex within distance two of \(u\) belongs to both
\(\pi(u)\) and \(\pi(B)\), proving the \(2w\) bound. Every attached
component in this connected component has a neighbor in \(T\), so its
support is nonempty.

\begin{lemma}[Localizing an induced path]\label{ex:cycle:1}
Let \(Q=(q_1,\ldots,q_m)\) be an induced path in \(H\),
with \(q_j=v\in T\), \(\operatorname{dist}_H(v,p_s)\le2\), and
\([s-30w-2,s+30w+2]\subseteq[1,q]\). Let $a_L,a_R\in A$ each see at least one vertex of
every two consecutive positions of $P$. This is the only
global adjacency assumption in this lemma. Assign $a_L$
to the half ending at $q_1$ and $a_R$ to the half ending
at $q_m$. Assume each half satisfies one of the following.

\begin{itemize}
\item it contains a vertex with a projection outside \([s-20w,s+20w]\); or
\item its endpoint is adjacent to the assigned global vertex.
\end{itemize}

There is an induced path \(\widehat Q\) in
\(\mathcal H([s-25w,s+25w])\), with endpoints adjacent to \(a_L,a_R\),
that retains the vertices and edges of \(Q\) within path distance three
of \(v\).
\end{lemma}

\begin{proof}
\step{Choosing the exits}
On each side choose the first vertex encountered from \(v\)
whose projection is not contained in \([s-20w,s+20w]\), if one exists.
Call these the exit vertices. The support-span bound shows that none of
the first four vertices on either side can be an exit: at path distance
\(t\le4\), its support lies within \((2t+1)w\) of \(s\).

The central portion before the exits lies in
\(\mathcal H([s-20w,s+20w])\). To see this, consider a first edge leaving
that hull. An outside vertex in \(T\) has a nonempty projection missing
the window. An outside vertex in an attached component is reached from
\(T\), so it too has a nonempty projection missing the window. Either
would be an earlier exit.

Hull locality puts an exit vertex in the enlargement by \(2w\); its
projection is contained in the enlargement by \(3w\). A projection
extending beyond the central window can exit on only
one side, since its span is at most $w$. When both exits exist, the
no-return lemma forces them to lie on opposite sides.

\step{Attaching to the reference}
For a leftward exit \(x\), let \(l=\min\pi(x)\), and take a shortest
path of length at most three from \(x\) to \(p_l\). Replace the removed
part of \(Q\) by this connector, extending to \(p_{l-1}\) if necessary
to reach a neighbor of its assigned global vertex. At least one of these
two consecutive reference vertices is such a neighbor in either mode.
For a rightward exit use the maximum projected position and, if needed,
the next reference vertex.

\step{Checking inducedness}
Consider a left connector at $x$ ending at $p_l$. Any
new vertex of the connector is within distance two of
$p_l$ since the whole connector has at most three edges.
If the new vertex equals or sees a retained vertex $y$
of $Q$ other than $x$, then $l\in\pi(y)$. On the same half
this contradicts the first exit, and on the opposite half
it contradicts Lemma~\ref{ex:region:6}. The same argument
with $l-1$ excludes contact by the optional extension
$p_{l-1}$. This extension cannot equal or see any earlier
connector vertex other than $p_l$, since that puts $l-1$
in $\pi(x)$ against the choice of $l$. If $x=p_l$ the
connector adds no vertex before the optional extension.
The right side is symmetric. Vertices on opposite connectors
project to positions more than $w$ apart, so the connectors
are disjoint and anticomplete by Lemma~\ref{ex:region:2}.

If a half has no exit, retain it; its endpoint has the required global
neighbor by hypothesis. All retained vertices lie in the central hull,
and all connector vertices project within \(24w+1\) of \(s\), hence
belong to the claimed hull. The exits are beyond distance four, so the
specified central neighborhood is retained.
\end{proof}

In particular the proof applies when the two assigned
vertices have different neighborhood patterns, as in
Section~\ref{ex:sec:hh-application}.

\subsection{Global neighborhoods of interior support vertices}

\begin{lemma}[The global neighbors of a deep vertex]\label{ex:cycle:2}
Let $v\in T$ be within distance two of $p_i$ where
$[i-40w,i+40w]\subseteq I$. In ordinary mode it is complete to \(A\).
In alternating mode it sees precisely the global part prescribed by its
color in the bipartition $\chi$ of the $H$-component
containing $P$. In symbols, taking $\chi(p_j)=j\bmod2$,
we have $N_G(v)\cap A=A_{\chi(v)}$.
\end{lemma}

\begin{proof}
\emph{Ordinary mode.} Take an induced terminal path through \(v\).
If \(a\in A\) misses \(v\) but sees both neighbors of \(v\) on this
path, those four vertices induce a forbidden \(C_4\). Otherwise one
neighbor \(u\) also misses \(a\). Apply Lemma~\ref{ex:cycle:1} with assigned endpoints
$a,a$. Both halves escape the local window, since
they reach the two terminals of $P$.
Closing the resulting path through \(a\) retains the edge \(uv\),
whose endpoints have degree two in the resulting support. Their two
outer path neighbors are nonadjacent. The construction's closed-walk
lemma (Lemma~\ref{ex:region:1}) supplies a hole of length
at least five in a local hull plus $a$, contradicting
local cleanliness.

\emph{Alternating mode.} Reference vertices already have the
claimed neighborhood. For other \(v\), first suppose it has a path
neighbor \(p_s\). Triangle exclusion forbids neighbors of \(v\) in
the global part that sees \(p_s\). If a member \(a\) of the expected
part misses \(v\), then \(a\) misses every \(H\)-neighbor \(u\) of $v$. Otherwise

\[
a,u,v,p_s,p_{s+1},a
\]

is a five-cycle, or one of its possible chords gives a triangle. Both
are forbidden.

If \(v\) has no reference neighbor, take a shortest path
\(v,v',p_s\). A wrong-part global neighbor \(a\) of \(v\) would give
the five-cycle

\[
v,v',p_s,p_{s+1},a,v,
\]

or a triangle. This uses a reference vertex in place of an assumed
member of the other global part, so the argument also covers an empty
global part. For a missing expected neighbor \(a\), an \(H\)-neighbor
\(u\) of \(v\) adjacent to \(a\) similarly gives

\[
a,u,v,v',p_s,a.
\]

If $u=v'$, there is a triangle. Otherwise every possible chord in
this five-cycle gives a triangle. Thus a missing expected neighbor again
misses both terminal-path neighbors of \(v\). Lemma~\ref{ex:cycle:1} and the same
closed-walk argument produce a forbidden local long hole.

\end{proof}

All small configurations in this proof lie near the chosen reference
position. They are also excluded by the initial small-obstruction
branching. The expected global part is determined by the bipartition of
\(H\); choices of different short reference connections cannot conflict.

\subsection{Every nontrivial contact crosses the region}

We return to~\eqref{ex:eq:separation}. Every $v\in R$
has a reference anchor $p_s$ with $s\in J$ and
$\operatorname{dist}_H(v,p_s)\le2$. In particular the
margins for both localization and the global neighborhood
lemma are available.

\begin{lemma}[Both neighbors of a contact are global]\label{ex:cycle:3}
Let $O$ be a long hole in $G-Y$ meeting $R$. Every
\(v\in O\cap R\) has both neighbors on \(O\) in \(A\).
\end{lemma}

\begin{proof}
Suppose \(v\) has an \(H\)-neighbor on the hole. Its other
neighbor cannot be in \(M_0\), because the interior hull has no such
neighbor. Follow the hole from \(v\) in both directions until it first
leaves the hull or reaches \(A\). A departure cannot go directly to
\(M_0\). Include the first outside \(H\)-vertex on a departing side.

If neither side reaches $A$ before leaving the hull,
we have an induced path in $H-Y$ with both ends outside
the hull. Indeed the opposite arc must contain a vertex
outside $H$, since the whole hole is forbidden in $H$.
This contradicts Lemma~\ref{ex:two-exits}.

Otherwise at least one side reaches $A$. Stop each such
side just before its first global vertex. Let $F\subseteq A$
consist of these one or two global vertices. They are outside
the resulting induced $H$-path, and each sees the corresponding
end. On a departing side assign the global vertex from the
other side. That side has a projection outside the central
window because its exit projects outside $I$.
Apply Lemma~\ref{ex:cycle:1} to obtain a local induced path with the same central
three-step neighborhood. We show how to close it into a local forbidden
cycle.

If the two assigned global vertices coincide, close through that vertex.
If they are distinct and adjacent, use their edge. In the remaining
alternating case they are in the same global part. Use a reference vertex
near coordinate \(s+30w\), of the parity adjacent to both, to close the
walk. It lies outside the localized path hull and is anticomplete to that
hull by projection locality. Everything lies in the radius-\(100w\)
local hull together with \(F\).

It remains to certify a long hole, allowing chords from the global
vertices to the localized path. The following case analysis supplies a
consecutive pair of central \(H\)-vertices anticomplete to \(F\), or
directly supplies a local \(C_6\).

In ordinary mode, if both neighbors of \(v\) are in \(H\), Lemma~\ref{ex:cycle:2}
implies that the hole contains no vertex of \(A\), contrary to the case
under consideration. If precisely one neighbor is in \(A\), it is the
only global vertex on the hole. The first two vertices in the other
direction are anticomplete to it. They are in \(H\) and inside the hull:
the hole is long, and the region boundary and \(M_0\) are too far away.

In alternating mode, if \(v\) has one global neighbor, every other
global vertex on the hole must be in the opposite global part. Because
it sees that first neighbor, at most one exists and it immediately
precedes it on the hole. The first two vertices in the \(H\)-direction
from \(v\) are consequently anticomplete to both global vertices.

If both neighbors of \(v\) are in \(H\), all global vertices of the
hole lie in the part missed by \(v\). If one of its two \(H\)-neighbors
misses \(F\), that neighbor and \(v\) give the required pair. Otherwise
the local path is exactly \(u_L,v,u_R\), with distinct global endpoints
\(a,b\) of the same part. Closing

\[
a,u_L,v,u_R,b
\]

through the distant reference vertex just described gives an induced
\(C_6\). This is a local forbidden graph.

In the other cases, the consecutive pair and its outer path neighbors
are retained by localization. The pair has degree two in the closed
walk support, and the outer neighbors are nonadjacent because the path
is induced. Lemma~\ref{ex:region:1} gives an induced cycle of length
at least five, forbidden by weak chordality. Every case therefore
contradicts local cleanliness with at most two global vertices.

\end{proof}

\subsection{The residual contact}

\begin{theorem}[The residual contact of a long hole]\label{ex:cycle:4}
In ordinary mode no long hole in $G-Y$ meets $R$.
In alternating mode, every long hole $O$ of $G-Y$ that meets
$R$ satisfies
\[
        O\cap R=\{v\},\qquad O\cap A=\{a,b\},\qquad
        a,b\in A_i\text{ for some }i\in\{0,1\},
\]
where $a,b$ are the two neighbors of $v$ on $O$.
\end{theorem}

\begin{proof}
By Lemma~\ref{ex:cycle:3}, both hole neighbors of a contact vertex are in
\(A\). In ordinary mode their edge is a chord, proving nonexistence.
In alternating mode Lemma~\ref{ex:cycle:2} puts both in the same global part. Another
vertex of that part would be adjacent to \(v\), making a chord. A
vertex of the other part would be adjacent to both \(a,b\), forcing a
four-cycle, contradicting the length of $O$. This proves the assertion
about \(O\cap A\).

Any second vertex of \(O\cap R\) would also have both hole neighbors
in \(A\). They would again be \(a,b\), forcing a four-cycle. Thus the
contact is unique.
\end{proof}
\section{From the application lemmas to the common theorem}
\label{ex:sec:trace-verification}
The preceding shape conditions are used only to verify the common
contact properties. They are not alternatives selected by the algorithm.

\begin{proposition}\label{ex:prop:shapes-imply-uniform}
The structural facts (B)--(W) imply the path replacement conditions. The four original applications use $r=2$,
$p=d=1$, at most two types, and recurrence length at most two.
\end{proposition}
\begin{proof}
Recognition, weak chordality, and separator enumeration give (U1).
Take a six-extension-minimal reference using Lemma~\ref{ex:region:11}.
Its bounded frame and attachment statement give the spine and global
set in (U2). A high core vertex lies in $A$ and all its exceptional
spine incidences lie in the frame; a low core vertex misses the middle.
Thus $A\cap V(\mathrm{core})=\eta$.

A hole is a decorated path with one core vertex. An asteroidal
certificate retains its two fixed avoiding routes and its low top
when the middle path is extended. Both are forbidden for every
sufficiently large length, so use modulus one. An orientation
certificate is forbidden for one spine parity. Comparability supplies
the transitive orientation and hence the modulus-two edge labelling.
This verifies the reference description before any replacement is made.

For (U3), use the local test with at most two globals. In the hole
case the core is exceptional and misses a clean hull. In the prime
case Lemma~\ref{ex:region:16} makes every global complete to the hull,
while the exceptional vertices miss it. These statements give the
required uniform core neighborhood. The support-type lemmas give
one complete type, or the two alternating types, recurring on the
reference in every one or two positions.

To check the last two conditions in (U3), fix any
minimal obstruction $O$ meeting $R=R_J$ for which
$H-(R\setminus V(O))$ disconnects $s,t$. Put
\[
                     Y=R\setminus V(O).
\]
Then $O$ is still a minimal obstruction of $G-Y$. Choose the
margin $D_*$ in (U3) at least $200w+10$ and large enough for
the intermediate interval in Theorem~\ref{ex:strip:3}. Take
the local test radius $a=100w$. All contact arguments apply
to this $Y$ by Lemma~\ref{ex:two-exits}.

For an empty or complete global cycle pattern, no obstruction contacts
$R$. For an alternating cycle pattern, Theorem~\ref{ex:cycle:4} gives
one isolated contact $v$, whose two neighbors $a,b$ are the only
globals of the hole. Removing $a,v,b$ leaves one path. Any other
$O[H]$-component wholly in the clean hull must be that remaining
path. Its outside neighbors are globals because there
is no exceptional neighbor. There is at most one such component.

For prime path obstructions, Theorem~\ref{ex:strip:3} gives one isolated
contact. Another component confined to the clean hull would be a
module, hence a singleton with the same global neighbors. It would
be a false twin of the contact, contrary to primality. Thus there
is no other confined component.

The contact bound is $p=1$. Lemma~\ref{ex:lem:component-footprint}
gives the blocked-interval bound with the common upper bound $d=1$.
This establishes all three contact properties and completes (U3).
\end{proof}

For permutation graphs one can consistently use modulus
two, even for a reference forbidden at both parities.
Empty global parts merely merge types. The parameter table
in Section~\ref{ex:sec:validation} includes these four
applications.

It remains to check the structural hypotheses for the four
classes. Proposition~\ref{ex:prop:four-applications} collects
these verifications. For the permutation attachment bound see
Corollary~\ref{ex:thm:attachments}.
\section{Verifying the four original applications}
\label{ex:sec:references}
We verify the structural facts of Section~\ref{ex:sec:framework}
for the four targets. Proposition~\ref{ex:prop:shapes-imply-uniform}
then gives the path replacement conditions of Definition~\ref{ex:def:uniform}.
All four targets are weakly chordal, so
Lemma~\ref{ex:separators} gives the required support
computation. One can also use the specialized separator
results for chordal bipartite and permutation graphs
\cite{ex:BodlaenderKloksKratsch,ex:KloksKratsch}.
All four have polynomial recognition algorithms. For
interval and permutation graphs see the certifying
algorithms in~\cite{recognition}.

\subsection{Obstruction templates}
A chordal minimal obstruction is a hole. A chordal bipartite minimal
obstruction is a triangle or a hole of length at least five.
A nonbipartite graph has an induced odd cycle, and a bipartite obstruction
is an even hole of length at least six. After branching on every
nonmember of order at most $12$, only long holes remain in these two
cases.

For interval graphs the minimal obstructions are holes,
bounded asteroidal witnesses, and the dagger and double
dagger families~\cite[Theorem~4.1]{CM}. We use the notation
of Table~\ref{C:tab:templates} for their shapes, with
\emph{no} restriction on spine parity in the interval case.
For permutation graphs Proposition~\ref{C:prop:templates}
gives the holes and the six families of that table in the
appropriate polarity, with their displayed parities. It
also accounts for the bounded exceptions of order at most
seven.

In the terminology of (O), centers are high vertices and the
top, when present, is low. For a spine $P=(v_1,\ldots,v_q)$
a left center misses just $v_q$, a right center misses just
$v_1$, and a single center misses both ends. Each family
therefore has at most three core vertices and each high
vertex misses at most two sites. Every spine endpoint
misses a high vertex. The contact argument needs only
these bounds on the obstruction shapes.

\subsection{Attachments to a hole}
\begin{lemma}[Neighbors on a hole]\label{ex:region:12}
Let \(F\) be a sufficiently long hole that is
one-extension-minimal for the target class. The following outside
neighborhood bounds hold.

\begin{itemize}
\item For chordal or interval deletion, a vertex is complete to the hole or
its neighbors lie in three consecutive cyclic positions.
\item For CBVD, after triangle exclusion, a vertex has an alternating
neighborhood, a singleton neighborhood, two neighbors at cyclic distance
two, or no neighbors.
\item For PVD, a vertex is complete to the hole or its neighbors lie in three
consecutive cyclic positions.
\end{itemize}
\end{lemma}

\begin{proof}
Put $q=|F|$ and suppose the outside vertex $x$ has at least
two neighbors on $F$. Measure a gap by the number $d$ of edges
on the arc between consecutive neighbors, in cyclic order.
If $3\le d\le q-3$, the complementary arc has at least three
edges, so the endpoints of the chosen arc are nonadjacent.
The interior misses $x$. Thus the arc and $x$ induce a cycle
of order $d+2$ with $5\le d+2<q$. Every target in the statement
excludes this cycle, contrary to one-extension minimality.

A gap $d\ge q-2$ leaves all neighbors on a complementary arc
of at most two edges. This is the local case. In particular
for $d=q-1$ the endpoints are adjacent, so closing the long
arc through $x$ would give a chord. For CBVD the assumption
excluding triangles also rules out adjacent neighbors, leaving
only the distance-two pair in this case.

Otherwise every gap has size one or two. A gap of size one
gives a triangle, and a gap of size two gives an induced
four-cycle. For the chordal and interval targets the second
is forbidden, so the neighborhood is complete. For CBVD the
first is forbidden, so the neighborhood alternates.

For permutation deletion apply Lemma~\ref{C:hole}.
Its assumption is exactly the absence of a smaller
non-permutation graph within $F+x$, and the present
reference has order at least nine.

\end{proof}

For CBVD, triangle exclusion is automatic for a sufficiently large
six-extension-minimal reference. Any triangle would be a smaller
nonmember in the reference plus at most three vertices.

\subsection{Attachments to interval path templates}
\label{ex:sec:interval-attachment}
Let $F$ be a dagger or double dagger with spine order $q\ge8$.
Its top $t$ is low. In a dagger its center $c$ is middle high and
adjacent to $t$. In a double dagger its adjacent centers $c_L,c_R$
are left and right high, respectively, and both see $t$.
Assume that $F$ is one-extension-minimal. Thus for each $x\notin F$,
the induced graph on $F\cup\{x\}$ contains no non-interval graph
of order less than $|F|$.

\begin{theorem}[Neighbors on an interval obstruction]\label{ex:interval:1}
For $x\notin F$, either $N_P(x)$ is empty or
\[
        N_P(x)=\{v_a,\ldots,v_b\}
           \quad\text{with}\quad b-a\le2
                      \ \text{or}\ (a\le3\text{ and }b\ge q-2).
\]
\end{theorem}

\begin{proof}
If two consecutive neighbors of \(x\) along \(P\) have a gap,
say \(v_a,v_b\) with \(b-a\ge2\), then
\(x,v_a,v_{a+1},\ldots,v_b,x\) is an induced cycle of length at least
four. Its order is at most \(q+1<|F|\), a contradiction. The empty case needs no argument. Otherwise write
$N_P(x)=\{v_a,\ldots,v_b\}$.

Assume \(b-a\ge3\) and this interval does not contain
\(\{v_3,\ldots,v_{q-2}\}\). We construct a smaller obstruction.

The interval contains two nonadjacent internal base vertices. Both are
adjacent to every center of \(F\). Consequently \(x\) is adjacent to
every center. A missing center edge would give an induced four-cycle
on that center, \(x\), and these two base vertices.

\step{Case $xt\notin E(G)$}

Replace \(v_a,v_{a+1},\ldots,v_b\) on the base by \(v_a,x,v_b\), keeping
the original centers and top. The new base is induced, because the
neighbors of \(x\) on the retained base are exactly \(v_a,v_b\).
Its length in vertices is

\[
q'=q-(b-a-2)<q.
\]

The center incidences and top nonincidences are unchanged. Thus we obtain
a smaller witness of the same type. For a dagger we have
$q'\ge4$. The only way to get \(q'=3\) would be \([a,b]=[1,q]\), which contains the whole
middle and was excluded. A double dagger is non-interval already at
\(q'=3\).

\step{Case $xt\in E(G)$}

If \(1<a\le b<q\), take the base
\(v_{a-1},v_a,\ldots,v_b,v_{b+1}\), use \(x\) as its only center,
and keep \(t\) as the top. This is a dagger on \(b-a+5\) vertices.
Since the interval fails to cover the prescribed middle,
\(b-a\le q-4\), so its order is at most \(q+1<|F|\).

If \(a=1\), failure to cover the middle gives \(b\le q-3\). Use the
base \(v_1,\ldots,v_{b+1}\), with left center \(x\), right center
\(c\) in the dagger case or \(c_R\) in the double-dagger case, and
top \(t\). This is a double dagger on \(b+4\le q+1<|F|\) vertices.
The old center misses only the new left endpoint, and \(x\) misses only
the new right endpoint.

If \(b=q\), the symmetric construction uses the base
\(v_{a-1},\ldots,v_q\), the old left center, \(x\) as right center,
and \(t\). Here \(a\ge4\), so the order is
\(q-a+5\le q+1<|F|\).

These exhaust the cases, proving the theorem.
\end{proof}

\subsection{Attachments to permutation path templates}
For a sufficiently long two-extension-minimal permutation obstruction
in a sparse polarity, every vertex outside its spine has empty
neighborhood, neighborhood span at most $20$, or is complete to
$P[21,q-20]$. This is Corollary~\ref{ex:thm:attachments}, obtained
from Lemma~\ref{C:lem:attachments} by the correspondence
in Section~\ref{ex:sec:pvd-attachment}. Six-extension
minimality implies its premise.

\subsection{The resulting common attachment bound}
Let $A$ consist of the global reference type: complete to the reference
middle for the ordinary cases, or alternating on the hole for chordal
bipartite deletion. This definition includes core vertices that have
the global type. In a path template trim $40$ positions at each end;
for a cycle remove a fixed arc of $81$ vertices. The remaining induced
path $Q$ has at most $|F|-7$ vertices. Every closed neighborhood on
$Q$ in $G-A$ has span at most $h=20$. Consequently
Lemma~\ref{ex:region:10} applies with radius three and gives
$w=8(h+2)=176$ as a common projection bound.

\subsection{Primality of interval obstructions}
\label{ex:sec:primality}

A module is a vertex set to which every outside vertex is either complete
or anticomplete. A graph is prime if its only modules are the empty set,
singletons, and the whole vertex set.

\begin{lemma}[Primality of interval obstructions in chordal graphs]\label{ex:strip:1}
Every chordal vertex-minimal non-interval graph is prime.
\end{lemma}

\begin{proof}
Suppose \(U\) is a proper nontrivial module of such a graph
\(F\). Both \(F[U]\) and the quotient obtained by replacing \(U\) by a
single vertex are proper induced subgraphs of \(F\), hence interval.

If \(U\) is a clique, replacing the quotient vertex by identical intervals
recovers an interval model of \(F\). Otherwise choose nonadjacent vertices
\(u,v\in U\). Their common exterior neighborhood \(N(U)\) is a clique:
two nonadjacent vertices in it would form an induced four-cycle with
\(u,v\). Thus the quotient vertex is simplicial.

Interval graphs permit substituting an interval graph for a simplicial
vertex. Indeed, the vertex and its clique neighborhood have a common
point in an interval model. After a sufficiently small endpoint
perturbation preserving all adjacencies, their common intersection has
positive length. Put a scaled interval model of \(F[U]\) inside that
intersection. Nonneighbors of the quotient vertex remain disjoint from
it. This again gives an interval model of \(F\), a contradiction.

\end{proof}

An induced cycle of length at least five is prime. A module containing an
edge must contain the other neighbors of that edge's endpoints and hence,
by propagation, the whole cycle. An independent module would give two
vertices with identical neighborhoods, which such a cycle does not have.

Consequently every minimal interval obstruction is prime except possibly
\(C_4\); the nonchordal ones are themselves holes. In the large-reference
stage, six-extension minimality excludes every \(C_4\) in the ambient
graph, since its four vertices would give a smaller nonmember together
with the reference.

For permutation graphs use closure under substitution.
Replace a quotient vertex by a consecutive block in each of
the two orders. A proper module and its quotient in a minimal obstruction
would both be permutation, contradicting minimality after substitution.

\subsection{The Gamma orientation certificates}
\label{ex:sec:gamma-certificates}
\begin{proposition}[Certificates on the two end edges]\label{ex:prop:gamma-certificates}
Every sufficiently long Gamma template in Table~\ref{C:tab:templates}
has an orientation certificate of type \textup{(W)(iii)}. Its core
and the first and last two spine vertices suffice for the finite check.
\end{proposition}
\begin{proof}
Write the spine as \(v_1,\ldots,v_q\), and reverse all arrows if
necessary so that \(v_1\to v_2\). The required end-edge relation is
the one obtained by orienting the spine from odd to even positions.
All incidences below lie in the stated bounded frame.

For \(\Gamma_2\), \(q\) is even and the high vertex \(a\) misses both
endpoints. The endpoint nonedges force
\[
 v_{q-1}\to a\to v_2,
\]
contradicting the nonedge \(v_{q-1}v_2\).
For \(\Gamma_3\), \(q\) is even and the high vertices \(a,b\) are
nonadjacent. The missing edge \(bv_1\) forces \(b\to v_2\), and the
induced path \(a,v_2,b\) then forces \(a\to v_2\). The missing edge
\(av_q\) forces \(v_{q-1}\to a\), giving the same contradiction.

For \(\Gamma_4\), \(q\) is odd and \(a,b\) are adjacent. Endpoint
constraints give \(b\to v_2\) and \(a\to v_{q-1}\). If \(a\to b\),
the missing edge \(av_q\) forces \(v_q\to b\), contradicting the
nonedge \(v_qv_2\). If \(b\to a\), the missing edge \(bv_1\) forces
\(v_1\to a\), contradicting \(v_1v_{q-1}\notin E\).
Thus no compatible transitive orientation exists.
\end{proof}

This is the entire application-specific coverage check for the Gamma
references. The proof that a surviving connection preserves the
required end-edge relation follows from Lemma~\ref{ex:lem:phase-transport}
inside the uniform reconstruction proof of
Theorem~\ref{ex:thm:uniform-coverage}.

\subsection{Discharging the four groups of hypotheses}
\begin{proposition}[The first four targets]\label{ex:prop:four-applications}
Chordal, chordal bipartite, interval, and permutation graphs satisfy
the path replacement conditions.
\end{proposition}
\begin{proof}
Recognition and separator enumeration establish \textup{(B)}. The
obstruction classifications, the hole and interval attachment lemmas,
and the permutation attachment bound in Section~\ref{ex:sec:pvd-attachment}
establish \textup{(R)}. One may take \(B=12\), \(N_0=10{,}000\),
the common bound \(h=20\), the
specified 40-position path end bands or 81-position cycle arc, and
a frame of at most 83 vertices. The polynomial extension-minimization
procedure is supplied by the generic theorem.

For chordal graphs, \textup{(O)} is complete-global-set cycle mode:
all minimal obstructions are holes and four-cycles are forbidden.
For chordal bipartite graphs it is alternating cycle mode: the class
is bipartite and all obstructions other than the small triangle are
holes. Their references carry cycle certificates.

Interval and permutation graphs are AT-free. Their large obstructions
are prime by Section~\ref{ex:sec:primality}, and their templates satisfy
\textup{(O)} with \(c=3,e=2\), including both polarities for permutation.
The bounded exceptions have order at most seven and are covered by
the small-obstruction threshold \(B=12\). A dagger, double dagger,
or diamond has the required independent triple and two short avoiding
routes in its core and end bands, giving the AT certificate.
The Gamma templates have orientation certificates by
Proposition~\ref{ex:prop:gamma-certificates}. Permutation graphs are
comparability graphs and are closed under complementation, so the
working-polarity and orientation premises hold.

These checks establish all four groups. Proposition~\ref{ex:prop:shapes-imply-uniform},
Theorem~\ref{ex:thm:main}, and
Corollary~\ref{ex:cor:fpt} now supply the four algorithms without a
new application-level marking or replacement proof.
\end{proof}
\section{Permutation attachments in the common construction}
\label{ex:sec:pvd-attachment}

The permutation application uses the same attachment bounds
as the approximation of Section~\ref{chap:permutation}.
We verify the hypotheses here because the reference in this
section is chosen by a different algorithm.

\begin{corollary}[Spine attachment dichotomy]\label{ex:thm:attachments}
Let $F$ be a two-extension-minimal reference obstruction
of order greater than $10{,}000$. Choose a polarity with a
spine $P$ as in Table~\ref{C:tab:templates} or with a hole
as the entire spine. Write $q=|P|$. On a path spine, every
vertex outside $P$ either has no neighbor there, has its
neighbors in an interval of span at most 20, or is complete
to $P[21,q-20]$. On a cycle spine every proper nonempty
neighborhood lies in three consecutive cyclic positions.
\end{corollary}
\begin{proof}
Two-extension minimality is precisely~\eqref{C:eq:extension}.
Six-extension minimality from Lemma~\ref{ex:region:11}
therefore suffices. Complementation preserves the condition
because membership in the permutation class is invariant
under complementation. In the notation of that table, $q$ includes
the two ends of the path. A high vertex is a center and
the low vertex, if present, is the top. A span counts
edges between extreme indices. Thus the conclusion follows
from Lemma~\ref{C:lem:attachments}, whose order threshold
is only $4000$.
\end{proof}

For the application, put into the global set the vertices
complete to the middle. In the path case, the first and last
20 positions are outside the middle. After these positions
have been removed, a vertex with local neighbors still has
neighborhood span at most 20. A spine vertex on the retained
subpath has closed neighborhood of span at most two there,
and a discarded spine vertex has at most one neighbor on it. In the cycle case, open the spine by removing a
consecutive arc of at least three vertices. A surviving local
neighborhood cannot cross this arc, since it originally lay
in three consecutive positions. These are the precise
bounds used in condition \textup{(R)}. The proof has used
only the neighborhood lemmas from the permutation chapter.
It does not require running the approximation or assuming the
existence of a deletion algorithm.
\section{Two further direct applications}\label{ex:sec:further-applications}
These verifications establish the reference and contact conditions.
The common theorem then supplies the deletion algorithm.

\subsection{House--hole-free graphs and mixed attachments}
\label{ex:sec:hh-application}
Let $\mathrm{HH}$ denote the graphs with no induced house and no hole
of length at least five. Equivalently,
\[
 \mathrm{HH}=\WC\cap\operatorname{Forb}(\mathrm{house}).
\]
Indeed an antihole of order at least six contains a house on the complement
of five consecutive cycle vertices, and the five-antihole is $C_5$.
This standard class has polynomial recognition~\cite{ex:HoangSritharanHH}.
We prove a direct uniform system allowing complete and alternating
attachments simultaneously. Several earlier targets then follow by
finite refinement, without separate cycle-contact proofs.

\begin{lemma}[HH path words]\label{ex:lem:hh-path}
For an induced path $P$ and an outside vertex $a$, the graph
$G[P\cup\{a\}]$ is HH-free if and only if the successive positions
of neighbors of $a$ have all gaps one or all gaps two, including the
cases of zero or one neighbor.
\end{lemma}
\begin{proof}
A gap of at least three edges gives a hole of length at least five.
A transition between gaps one and two gives a house on four path
positions and $a$. Conversely, gaps all one give a chordal graph.
Gaps all two give a bipartite graph in which every induced cycle through $a$
uses one consecutive neighbor gap and has length four.
\end{proof}

Thus neighborhoods on an induced path are intervals or one parity of
an interval, with possibly empty tails. A consecutive pair
of neighbors forces the interval alternative. A pair of
successive neighbors at distance two forces alternation.

\begin{lemma}[Mixed reference attachments]\label{ex:lem:hh-attachments}
For a one-extension-minimal HH obstruction $F=C_n$, $n\ge13$,
every outside neighborhood is local in three consecutive cyclic
positions, complete, or exactly alternating around $F$.
Let $A_\ast$ be the complete vertices and $A_0,A_1$ the alternating
vertices. In a $12$-clean ambient graph these
three sets are pairwise complete. No restriction inside any one set is asserted.
\end{lemma}
\begin{proof}
Empty and singleton neighborhoods are local. A cyclic gap $g$ with
$3\le g\le n-3$ gives a smaller forbidden
hole. A gap at least $n-2$ localizes all neighbors in three positions.
Otherwise all gaps are one or two. A transition gives a smaller house.
Uniform gaps give the complete or alternating neighborhood.
Alternation requires even $n$.

For $c\in A_\ast$, $a\in A_i$, a missing edge $ca$ gives a house
on $c,a,p_0,p_1,p_4$, after choosing the cyclic origin so that $a$
sees $p_0,p_4$ and misses $p_1$. The only reference edge among these
three vertices is $p_0p_1$. A missing edge between $A_0$ and $A_1$
gives a $C_6$ using two disjoint reference edges and the two globals.
Both contradict the absence of bounded obstructions.
\end{proof}

Put $A=A_\ast\dot\cup A_0\dot\cup A_1$. For the path
obtained after opening the cycle, number the two alternating
classes so that a vertex of $A_i$ sees precisely positions
congruent to $i$ modulo two. If the cycle has odd length,
both alternating classes are empty. Outside $A$ the direct
reference span is at most two. Opening a fixed arc of $F$ gives the
usual hole scheme with empty middle core profile and
modulus one. Here and for the gem- and domino-free target
take $a=100w$ and $D_*=200w+10$. A deep support vertex
is a member of $R_J$ for $J$ as in (U3).

\begin{lemma}[Reference-ended localization]\label{ex:lem:hh-localization}
Let $v\in R_J$ and $j\in J$ with
$\operatorname{dist}_H(v,p_j)\le2$. For every induced
terminal path through $v$ and $1\le b\le w$ we can retain
the central three-step neighborhood of $v$ in an induced
path $\widehat Q$ in
$\mathcal H([j-26w,j+26w])$. Its first and last $b$
vertices each follow consecutive reference positions.
The construction is independent of the global vertices.
\end{lemma}
\begin{proof}
Both halves of the terminal path escape the local window. Use the exits
and shortest connectors of Lemma~\ref{ex:cycle:1}. At a left exit $x$,
take $l=\min\pi_3(x)$, connect to $p_l$ by a shortest path of length
at most three, and extend backwards along the reference until the
prescribed number of consecutive reference vertices is present.
Use the symmetric right extension.

An extension vertex cannot see an internal connector vertex. It would
be within distance three of $x$, contradicting extremality of $l$.
Its possible edge to the connector endpoint is just the prescribed
reference edge, because $P$ is induced. An edge to a retained central
path vertex would be an earlier exit on the same half, or violate
no-return on the other half. Opposite connectors and extensions have
separated projections and are disjoint and anticomplete. These are the
same inducedness checks as in Lemma~\ref{ex:cycle:1}. Connector projections
are within $24w+1$ of the center. At most $w-1$ additional reference
steps fit within radius $26w$. The exits are beyond the
retained central neighborhood.
\end{proof}

\begin{lemma}[Two support types]\label{ex:lem:hh-types}
If local hulls remain HH-free after adjoining any one global vertex,
every deep support vertex has one of the types
$A_\ast\cup A_0$ and $A_\ast\cup A_1$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{ex:lem:hh-localization} with $b=4$
to get the same path through $v$ for every global vertex. For $c\in A_\ast$, both end
segments contain consecutive $c$-neighbors bracketing $v$.
Lemma~\ref{ex:lem:hh-path} makes $c$ see $v$. For $a\in A_i$, each
four-position end segment supplies a neighbor gap of two, again
bracketing the center. Its neighborhood must alternate throughout
that intervening path. Members of the same $A_i$ have the same phase
on the fixed left end segment. Opposite classes have
opposite phases.
Applying the path-word lemma separately to each global vertex proves
the assertion. Empty strata may cause the types to coincide.
\end{proof}

\begin{proposition}[HH completion]\label{ex:prop:hh-uniform}
HH satisfies the path replacement conditions with $h=2$, $r=2$,
$p=d=1$, $t_0\le2$, and $\rho=2$. Its vertex-deletion
problem has a $2^{O(k\log(k+2))}n^{O(1)}$ algorithm.
\end{proposition}
\begin{proof}
Recognition and weak chordality give \textup{(U1)}. Bounded-obstruction
branching leaves only long holes, and Lemma~\ref{ex:lem:hh-attachments}
gives \textup{(U2)}. The hole core is in $M_0$, so its hull profile
is empty. Lemma~\ref{ex:lem:hh-types} gives the two exact global
neighborhoods $A_\ast\cup A_i$, $i\in\{0,1\}$, each recurring
on the reference in every two-position window.

\step{Excluding a private neighbor at a contact}
Suppose a minimal obstruction $O$ meets $R_J$ and
$H-(R_J\setminus O)$ disconnects $s,t$. Set $Y=R_J\setminus V(O)$.
Then $O$ is a long hole of $G-Y$. Fix $v\in O\cap R_J$ of type
$A_\ast\cup A_i$, let $p_j$ be a deep reference anchor of $v$,
and suppose it has an $H$-neighbor on $O$.

Follow both hole directions until first reaching $A$ or exiting the
clean hull. A first departure is in $H$, since the hull misses
$N(M_0)$. If neither side reaches $A$, the two
departures contradict Lemma~\ref{ex:two-exits}, as in
Lemma~\ref{ex:lem:zero-contact}. Otherwise let $F$ be the one or two
actual global endpoints. On a departing side assign the endpoint
from the other side. Lemma~\ref{ex:cycle:1} gives an induced local
$H$-path with the assigned global neighbors and the same central
three-step neighborhood.

If $v$ has a global neighbor $a$, any other global vertex of $O$
must lie in $A_{1-i}$. It sees $a$ by the joins between strata, so
there is at most one and it immediately precedes $a$ on $O$.
The first two $H$ vertices away from $a$ miss every member of $F$.
Close the localized path through the single assigned global vertex,
or through the edge between the two assigned globals. The two missed
vertices have degree two in this closed-walk support and their outer
path neighbors are nonadjacent. Lemma~\ref{ex:region:1} gives a local
hole of length at least five, contradicting cleanliness.

If both neighbors of $v$ lie in $H$, every global vertex of $O$
lies in $A_{1-i}$. When a central neighbor of $v$ misses $F$, it and
$v$ supply the same degree-two pair. Close through one global vertex
if the assignments coincide, through their edge if adjacent, and
otherwise through a distant reference vertex of parity $1-i$.
Choose that vertex near coordinate $j+30w$, outside the localized
path hull. It sees both globals and is anticomplete to the local
$H$-path by projection locality. The same certificate gives a
forbidden local hole. All vertices used lie in the radius-$100w$
hull together with at most two globals.

In the remaining case each central $H$-neighbor sees
a member of $F$. Since $O$ is induced, they are the actual
ends of its $H$-segment. That segment is $u_L,v,u_R$, with distinct endpoints $a,b\in A_{1-i}$.
Each global misses the other $H$-neighbor. If $ab$ is an edge, this
is a local $C_5$. Otherwise the same distant reference vertex closes
a local $C_6$. Every alternative contradicts local cleanliness.
Consequently both hole neighbors of every contact lie in $A$.

\step{Counting contacts and blocked intervals}
For one contact $v$, its two neighbors $a,b$ must lie in the same
stratum, since different strata are joined. Every other global
vertex seen by $v$ would be a chord. A global missed by $v$ lies
in $A_{1-i}$ and sees both $a,b$, which would force a four-cycle.
Thus $a,b$ are the only global vertices of $O$. A second contact
would use the same two hole neighbors and also force a four-cycle.
There is exactly one contact, isolated in $O[H]$.

Removing $a,v,b$ leaves one path. Any other $O[H]$-component
confined to the clean hull has both outside hole neighbors in $A$,
because it has no $M_0$ neighbor. It is therefore the whole remaining
path, so Lemma~\ref{ex:lem:component-footprint} gives at most one
blocked interval of span $w$. The contact type recurs in every
two-position path window. This verifies \textup{(U3)} and the
uniform theorem applies.
\end{proof}

Write HHD for the class excluding houses, holes of length
at least five, and dominoes. A graph is distance-hereditary
(DH) if distances are preserved in every connected induced
subgraph. We use the characterization of Bandelt and Mulder,
as stated in~\cite[Theorem~2.1]{prior:dh}.

\begin{corollary}[A common cycle-target route]\label{ex:cor:hh-refinements}
The following identities give FPT deletion by finite
refinement of $\mathrm{HH}$.
\[
\begin{aligned}
 \mathrm{Chordal}&=\mathrm{HH}\cap\operatorname{Forb}(C_4),\\
 \mathrm{ChordalBipartite}&=\mathrm{HH}\cap\operatorname{Forb}(K_3),\\
 \mathrm{HHD}&=\mathrm{HH}\cap\operatorname{Forb}(\mathrm{domino}),\\
 \mathrm{DH}&=\mathrm{HH}\cap
   \operatorname{Forb}(\mathrm{domino},\mathrm{gem}).
\end{aligned}
\]
\end{corollary}
\begin{proof}
The characterizations give all identities except possibly the second.
A triangle-free graph in $\mathrm{HH}$ cannot contain
an odd cycle, since a shortest one would be an induced
odd hole. Thus it is bipartite, and the
absence of longer holes makes it chordal bipartite. The converse
is immediate. Proposition~\ref{ex:prop:refinement} applies.
\end{proof}

For the HHD target one can also take $r=1$ in the direct
argument. For background on this class see
\cite{ex:ChepoiDraganHHD}. An alternating attachment on five
consecutive positions gives the word $10101$, inducing
a domino together with that vertex. After bounded
obstructions have been excluded only $A_\ast$ remains.
Every deep support vertex is complete to it by the
one-vertex test in Lemma~\ref{ex:lem:hh-types}. If a
contact on a long hole has an $H$-neighbor, the hole can
therefore contain at most one global vertex. The two-exit
argument and the case of a single assigned global vertex
in Proposition~\ref{ex:prop:hh-uniform} exclude the contact.
The argument for two global neighbors uses only the degree
of a vertex on the hole and gives the same bound on blocked
intervals. Thus the cubic branching bound still applies.

\begin{corollary}[Removing the house prohibition]\label{ex:cor:house-boundary}
Deletion to house-free weakly chordal graphs is FPT. Deletion to
weakly chordal graphs is W[2]-hard.
\end{corollary}
\begin{proof}
The first assertion is Proposition~\ref{ex:prop:hh-uniform}.
The second is known~\cite{ex:HeggernesEtAl} and also follows from
Theorem~\ref{ex:thm:hardness}.
\end{proof}

This comparison removes the house prohibition while keeping
the two weak chordality conditions. The hardness result
concerns that particular enlargement.

\subsection{Gem-and-domino-free weakly chordal graphs}
\label{ex:sec:gd-application}
Put
\[
 \C_{\mathrm{gd}}=\WC\cap
       \operatorname{Forb}(\mathrm{gem},\mathrm{domino}).
\]
This application bounds the blocked intervals separately for each
contact type. Recognition and support
computation follow from weak chordality and tests for the two fixed
graphs. An antihole of order at least seven contains a gem, on four
consecutive original cycle vertices and the sixth position. After
bounded-obstruction branching, only long holes remain. We take the
cleaning threshold at least $32$ and local hull radius at least $100w$.

\begin{lemma}[Dense reference profiles]\label{ex:lem:gd-reference}
Let $F=C_n$, $n\ge13$, be a one-extension-minimal obstruction for
$\C_{\mathrm{gd}}$ in a small-obstruction-free ambient graph. An
outside vertex is local in three consecutive positions, or the cyclic
spacings of its missed positions are all three or four. There are at
most two distinct nonlocal profiles. If there are two, then $4\mid n$,
their missed positions are opposite residues modulo four, and their
vertex classes $A_0,A_1$ are anticomplete.
\end{lemma}
\begin{proof}
An empty neighborhood or a singleton is local.
Otherwise a gap of $g$ edges with $3\le g\le n-3$
closes through the outside vertex to an induced cycle
of order $g+2$, with $5\le g+2<n$. A gap of at least
$n-2$ leaves every neighbor on the complementary arc
of at most two edges. In particular the gap $n-1$ has
adjacent ends and is dealt with by this latter rule. Otherwise all neighbor gaps are one or two. Four consecutive
neighbors give a gem, while the word $10101$ gives a domino. Thus missed
positions have spacings three or four.

\step{Comparing two profiles}
Consider two nonlocal vertices $a,b$. Each sees at least two thirds of
$F$, so they have at least $n-2\lfloor n/3\rfloor\ge5$ common
neighbors. For any reference edge, one can choose a common neighbor
$y$ outside the edge's closed reference neighborhood, which has at
most four positions. Encode their incidences by $00,01,10,11$.

If $ab$ is an edge, an edge between an exclusive position $x$ and a
common position $z$ gives a gem. When $x$ sees $b$ only, the path
$x,z,a,y$ lies in $N(b)$. If the profiles differ, such a transition
exists. A $00$ position can only neighbor $11$ positions, since neither
profile has consecutive zeros. Thus an exclusive region cannot be
separated from every common position by $00$. Adjacent globals
therefore have identical profiles.

If $ab$ is absent, an edge between opposite exclusive positions gives
an induced $C_5$ through $a,b,y$, so no such edge exists. Starting
from a position $01$, the first profile sees both positions at distance
one and two on either side. Its adjacent positions must be $11$ by
the $C_5$ exclusion. If a position at distance two were also $11$,
the intervening reference vertex would be the
center of a gem. Writing $x$ for the position $01$ and
$z$ for the second $11$, the induced path is $x,b,z,a$.
Thus both positions at distance two are $10$. Repetition forces
\[
 01,11,10,11,01,11,10,11,\ldots .
\]
Cyclic closure gives the claimed residue relation. Any profile
different from a fixed one is forced to be its unique opposite
period-four profile, proving the bound of two. Their classes are
anticomplete by the adjacent-pair conclusion.
\end{proof}

Let $A$ contain exactly the nonlocal vertices. Outside $A$, reference
span is at most $h=2$, hence $w=32$. Opening a fixed arc gives the
hole scheme with empty core profile and modulus one. With a single
profile use the name $A$. With two, write $A_0,A_1$
for the two profile classes. Every pair of consecutive
reference positions contains one complete to all of $A$.
Indeed in the two-profile case the common positions alternate. No assumption on
edges within a profile class is needed below.

\begin{lemma}[Transferring the profiles]\label{ex:lem:gd-support}
Suppose every local hull remains in $\C_{\mathrm{gd}}$ after
adjoining any set of at most two global vertices. For a
deep support vertex $v$ the possible types are
\[
   \tau(v)\in\begin{cases}
      \{\emptyset\} & A=\emptyset,\\
      \{\emptyset,A\} & \text{one nonlocal profile},\\
      \{A_0,A_1,A_0\cup A_1\} & \text{two nonlocal profiles}.
   \end{cases}
\]
Each listed type occurs on the reference in every four
consecutive positions.
\end{lemma}
\begin{proof}
Use Lemma~\ref{ex:lem:hh-localization} with sixteen reference vertices
at each end of the induced local path $\widehat Q$ through the given
vertex. Here $16\le w$. This path is chosen independently of $A$.

For $a\in A$, a gap of at least three between successive neighbors
on $\widehat Q$ gives a hole. The words $1111$ and $10101$ give a
gem and domino. The reference end segments bracket the center by
neighbors and have zero spacings three or four. Consequently there
are no consecutive zeros anywhere on the path. Two zeros at distance
two would give $10101$ unless one were an endpoint; that endpoint
exception is excluded by its reference end segment. Four consecutive
ones are already excluded. Hence all successive zero spacings are
three or four throughout $\widehat Q$.

\step{Consistency between vertices of a profile class}
The end segments supply at least eight common neighbors
for any pair $a,b$. Identical profiles see at least ten of
sixteen positions and different profiles have eight common
positions. The pair proof of
Lemma~\ref{ex:lem:gd-reference} therefore applies on this path, with a
common reference vertex away from any prescribed edge. An adjacent
pair with different words gives the same gem. For a nonadjacent pair,
any difference propagates the period-four joint word to both ends.
If their reference profiles are identical, this is impossible because
their identical end segment contains consecutive common positions.
If the reference profiles differ, their period-four relation persists
through the center. All members of a reference profile class thus
agree there, and the two different classes never both miss a position.
The displayed full types follow. Their recurrence is immediate from
the original reference words.
\end{proof}

The long end segments are needed. The good path word $0101$ has zero
spacing two at an endpoint, so the cyclic word classification cannot
be transferred to an arbitrary path without controlling its ends.

\begin{lemma}[Isolated contacts]\label{ex:lem:gd-contacts}
In a clean strip for $\C_{\mathrm{gd}}$, a minimal obstruction $O$
meeting $R_J$ with $s,t$ disconnected in
$H-(R_J\setminus V(O))$ has at most three contacts,
each isolated in $O[H]$.
\end{lemma}
\begin{proof}
Put $Y=R_J\setminus V(O)$. This separates the ends of
$P$ by the disconnection hypothesis of (U3).

The obstruction $O$ is
a long hole in $G-Y$. Fix a contact $v$ and a deep anchor $p_j$.
Follow both hole directions until first reaching $A$ or leaving the
\emph{outer} clean hull. A departure is in $H$, since this hull has
no $M_0$-neighbor. If neither direction reaches $A$, the two departures
contradict Lemma~\ref{ex:two-exits}, as in
Lemma~\ref{ex:lem:zero-contact}.

Otherwise use the one or two actual global endpoints. On an exiting
side assign the global endpoint from the other side. Lemma~\ref{ex:cycle:1}
applies because each global sees one of every two reference positions.
It retains the central three-step neighborhood in a hull of radius
$25w$. Close the resulting path through the single assigned global,
through the edge of two adjacent globals, or through a common reference
neighbor of two nonadjacent globals. In the last case choose that
neighbor within two positions of coordinate $j+30w$. It is
anticomplete to the localized hull by hull separation. The whole
construction lies in one radius-$100w$ hull plus at most two globals.

If the $O[H]$-component through $v$ has at least four vertices, choose
four consecutive vertices of it through $v$. Their internal pair and
outer neighbors are within distance three of $v$ and survive localization.
The pair misses the assigned globals, because its vertices are internal
to an induced hole component. The outer neighbors are nonadjacent.
Lemma~\ref{ex:region:1} now gives a forbidden local hole.

If the component has two or three vertices, its ends are still deep
in the hull and cannot see $M_0$. Their outside hole neighbors are
distinct nonadjacent globals. Coincidence or adjacency would make $O$
have order at most five. A distant common reference neighbor closes
the component into an induced $C_5$ or $C_6$, again contradicting local
cleanliness. Thus every contact is isolated in $O[H]$.

Its two hole neighbors lie in $A$. Two contacts with the same full
$A$-type would be false twins in the long hole, which is impossible.
Lemma~\ref{ex:lem:gd-support} gives at most three possible types, and
the empty type cannot occur at an isolated contact. This proves the
claim, including vacuity when $A=\varnothing$.
\end{proof}

\begin{lemma}[At most two blocked intervals]\label{ex:lem:gd-footprint}
For $Q_O=O\cap R$ as above and a type $\tau$ used by $Q_O$, the
positions $i\in J^*$ with $\tau(p_i)=\tau$ and
$N_H[p_i]\cap(O\setminus Q_O)\ne\varnothing$ lie in the projections
of at most two attached components. Hence they are covered by two
intervals of span at most $w$.
\end{lemma}
\begin{proof}
Put $g=p_i$ and choose $x\in N_H[g]\cap(O\setminus Q_O)$.
As $g\in R$, $x=g$ is impossible. Lemma~\ref{ex:lem:anchored-guards}
puts $x$ in an attached component $B$ with boundary in $R$ and
with $i\in\pi(B)$. The $O[H]$-component $C$ through $x$ cannot
leave $B$, since its first exit would be an isolated contact.

The two outside hole neighbors of $C$ are global, as its hull misses
$N(M_0)$. If those globals coincide or are adjacent, $O$ lies in
that local hull plus at most two globals, contradicting cleanliness.
Otherwise choose a distant common reference neighbor $y$ of them,
anticomplete to $B$, near coordinate $i+30w$. It closes $C$ into
a hole of order $|C|+3$ within the radius-$100w$ test. Cleanliness
forces $C=\{x\}$.

Let $v\in Q_O$ have the requested type. If it is complete to $A$,
the only globals on $O$ are its neighbors $a,b$. The singleton $x$
would have the same two neighbors, forcing $O=C_4$, impossible.
There are no blocked positions of this type.

Otherwise the type is $A_j$ in the two-profile case. Exactly two
vertices $a,b$ of $O\cap A_j$ occur, namely the neighbors of $v$.
If both global neighbors of $x$ belonged to $A_{1-j}$, choose one,
$c$. Then $a,g,x,c,y,a$ is an induced $C_5$, where $y$ is a distant
common reference neighbor of $a,c$ anticomplete to $g$ and $B$.
The edges and nonedges follow from the exact type of $g$, the
anticompleteness of the two global parts, and the two hole neighbors
of $x$. This contradicts the local test with globals $a,c$.

Every such $x$ is therefore a hole neighbor of $a$ or $b$. Each
already sees $v$ and has only one other hole neighbor. There are
at most two possible $x$, hence at most two attached components
$B$ whose projections contain the blocked positions. Each projection
has span at most $w$.
\end{proof}

\begin{proposition}[Gem-and-domino-free completion]\label{ex:prop:gd-uniform}
The class $\C_{\mathrm{gd}}$ satisfies the path replacement conditions
with $h=2$, $r=2$, $p=3$, $d=2$, $t_0\le3$, and $\rho=4$. Vertex deletion to this class is solvable
in time $2^{O(k\log(k+2))}n^{O(1)}$.
\end{proposition}
\begin{proof}
Recognition and weak-chordal support computation give \textup{(U1)}.
Lemma~\ref{ex:lem:gd-reference} gives \textup{(U2)} with the hole
scheme and modulus one. The core is in $M_0$, so the clean hull has
the required empty core profile. The global types in Lemma~\ref{ex:lem:gd-support} are computable
and recur on the reference in every four-position window. Lemma~\ref{ex:lem:gd-contacts} makes $Q=O\cap R_J$
a union of at most three singleton $O[H]$-components. Lemma~\ref{ex:lem:gd-footprint} gives the two blocked intervals.
These are precisely the remaining assertions of \textup{(U3)}. Corollary~\ref{ex:cor:fpt} applies.
\end{proof}

\paragraph{A graph separating the applications.}
Identify one vertex each of a square, a house and a net
(a triangle with one leaf attached to each vertex), with
no further identifications or edges. The resulting graph
has $4+5+6-2=13$ vertices and belongs to $\C_{\rm gd}$.
Indeed, every forbidden induced subgraph is 2-connected
and hence lies in a single summand. The square and the
house have order at most five, contain no gem, and are
distinct from $C_5$. In the net every 2-connected induced
subgraph with at least three vertices lies in the triangle.
Thus no summand contains a gem or domino, or a hole
or antihole of length at least five.

The square excludes both chordal and interval membership.
The triangle excludes bipartiteness. The three leaves of
the net form an asteroidal triple, excluding permutation
membership. The house excludes $\mathrm{HH}$ and all
its refinements. Thus this application reaches graphs
outside all five preceding targets.

\subsection{Finite refinements}
Corollary~\ref{ex:cor:hh-refinements} recovers fixed-parameter
tractability of distance-hereditary deletion. For that target
Eiben, Ganian and Kwon~\cite{ex:EibenEtAl} give a
single-exponential algorithm. Proposition~\ref{ex:prop:refinement}
also gives forests by excluding $K_3$ from the chordal target,
and block graphs by excluding the diamond $K_4-e$.
\section{A representation application}\label{ex:sec:representation-application}
\subsection{Strongly chordal split graphs}
\label{ex:sec:split-application}
A split graph has a partition \(V(G)=K\dot\cup I\), where \(K\)
is a clique and \(I\) is independent. Its forbidden characterization
is \(\{2K_2,C_4,C_5\}\). To find a split partition give each vertex a bit $x_v$
indicating membership in $K$. Solve the 2-SAT instance
\[
    \bigwedge_{uv\in E(G)}(x_u\lor x_v)\quad\land\quad
    \bigwedge_{uv\notin E(G),\,u\ne v}(\neg x_u\lor\neg x_v).
\]

Let \(B_G\) be obtained by removing the edges inside \(K\).
The classical split--bipartite correspondence states that
\[
 G\text{ is strongly chordal}
 \quad\Longleftrightarrow\quad B_G\text{ is chordal bipartite}.
\]
See~\cite[Lemma~2.1]{ex:KloksKratsch}. The point for deletion is that this
equivalence holds for every induced subset under the inherited partition.

\begin{proposition}[One split partition for all deletions]\label{ex:prop:split-transport}
For every \(S\subseteq V(G)\), the graph \(G-S\) is strongly chordal
if and only if \(B_G-S\) is chordal bipartite.
\end{proposition}
\begin{proof}
A split graph is chordal, and strong chordality further excludes all
suns~\cite{ex:Farber}. A \(q\)-sun has a \(q\)-clique as its core and
\(q\) independent tips, each adjacent to two consecutive core vertices.
Every induced sun respects the chosen split partition. A core vertex
in \(I\) would have two tip neighbors in \(K\), contradicting their
independence. A tip in \(K\) would see all at least three core
vertices. Thus suns correspond exactly to induced cycles of length
at least six in \(B_G\).

The partition restricts to \(G-S\), whose associated bipartite graph
is exactly \(B_G-S\). Applying the same correspondence proves the
assertion.
\end{proof}

\begin{corollary}[Strongly chordal split deletion]\label{ex:cor:strongly-split}
Deletion to strongly chordal split graphs has the common FPT bound
as a consequence of the chordal bipartite application.
\end{corollary}
\begin{proof}
Use Proposition~\ref{ex:prop:transport} with the split host, the
representation \(G\mapsto B_G\), and the chordal bipartite target.
Vertex labels and deletion costs are unchanged.
\end{proof}

Here the split partition is found after branching on the
three forbidden split obstructions. For unrestricted strongly
chordal deletion the incidence construction of
Corollary~\ref{tu:both} treats both copies of a vertex as
one purchase. With the additional split obstructions as
positive clauses, Corollary~\ref{tu:rule-targets} will also
give subexponential search and a polynomial kernel here.
\section{Positive hitting requirements and forest layers}
\label{ex:sec:colorful-completion}
The exchange proof also supports additional requirements on the deleted
vertices, using an FPT cut computation. This extension is unweighted.

\begin{theorem}[Additional sets to hit]\label{ex:thm:colorful-completion}
Let $\C$ satisfy the path replacement conditions. Given
$G,k$ and vertex sets $D_1,\ldots,D_r$, finding a
$\C$-deletion set $S$ with $|S|\le k$ and $S\cap D_i\ne\varnothing$
for every $i$ is FPT in $k+r$. Protected vertices are also permitted.
\end{theorem}
\begin{proof}
First find an uncolored modulator of size at most $k$ using the
ordinary algorithm, respecting protection. Reject if none exists.
Run compression on the full graph with that modulator. Imposing the
requirements on vertex prefixes would be incorrect, since a prefix
may not yet contain a required vertex.

After each branch, discard requirements already hit and restrict the
others to the remaining graph. When the graph belongs to $\C$, subset
dynamic programming on the $r$ requirement bits finds a smallest
additional hitting set among unprotected vertices.
For example, let $F(A)$ be the additional price of hitting
all sets indexed by $A\subseteq[r]$ and
$I_v=\{i:v\in D_i\}$. With $F(\emptyset)=0$ use
\[
    F(A)=1+\min_{v\text{ permitted},\,I_v\cap A\ne\emptyset}
                           F(A\setminus I_v)
                           \qquad(A\ne\emptyset).
\]
An empty minimum is infinite. Heredity permits these additional
deletions.
The ordinary bounded-obstruction, mark, and failed-patch branches
are literal choices from a solution, so their completeness is unchanged.

Keep the usual regions $R$ and their representatives. For every subset
$J\subseteq[r]$ of the remaining requirements, find a smallest permitted
$s$--$t$ separator $Y\subseteq R$ meeting every $D_j$, $j\in J$.
Retain it if its size is within the remaining budget. These computations
are FPT by the two-terminal case of Colorful Multiway
Cut of Agrawal et al.~\cite[Theorem~4.8 and proof of
Corollary~4.9]{simult}. Use their Colorful Separator problem
on $H$, with $s,t$ protected and color sets
$D_j\cap R$ for $j\in J$. Prohibit deletion outside the
permitted part of $R$ by replacing every forbidden nonterminal with
$k+1$ independent false twins,
giving those copies no colors. Partial copy deletions can be restored.
Restrict each color set to the permitted vertices of
$R$. Discard a choice with an empty required color set.
Try successive budgets up to the residual budget to find
the minimum size. To recover the set using decision only,
at the minimum budget try forbidding each remaining candidate
in turn, retaining each prohibition that keeps feasibility.
At the end every permitted vertex belongs to every feasible
cut at that budget, so the permitted set is the desired cut.
This uses only polynomially many further calls.

For an old feasible $S$ avoiding the marks, the coverage proof gives
a region in which $S\cap R$ contains an eligible separator. Choose
\[
 J=\{j:(S\setminus R)\cap D_j=\varnothing\}.
\]
Then $S\cap R$ itself is feasible for the colored cut, so
$|Y|\le|S\cap R|$. Theorem~\ref{ex:thm:uniform-exchange} requires only
that $Y$ separate the terminals and lie in $R$. It may
contain sites needed solely to hit the color sets. Thus $(S\setminus R)\cup Y$ remains a
$\C$-deletion set. Its outside part hits requirements outside $J$,
and $Y$ hits all requirements in $J$, without increasing cardinality.

There are at most $2^r$ cuts per ordinary region. Every retained cut
is nonempty because the reference path connects its terminals.
Each node therefore has $O_{\C}((k+1)^3 2^r)$ children.
The depth is at most $k$. The decision bound
of~\cite[Theorem~4.8]{simult} with two terminals and at most
$r$ color sets gives $2^{O(k^3\log(k+2)+kr)}N^{O(1)}$
total time for $k\ge1$, including the search tree and the
cost of recovery. Handle $k=0$ directly.
\end{proof}

Controlling the number of requirements is essential in general.
For a target containing every edgeless graph, arbitrary requirements
on an edgeless input encode Hitting Set. Parameterizing only by the
deletion budget is therefore W[2]-hard.

\begin{corollary}[Additional forest layers]\label{ex:cor:one-completion-forest-layers}
For any fixed $\C$ as above, simultaneous deletion into $\C$ in one
layer and forests in $a$ other layers on the same vertex universe is
FPT in $k+a$.
\end{corollary}
\begin{proof}
Use the compact representations of Guo et al.\
\cite{ex:GuoCompactFVS}, as stated in~\cite[Definition~2.2
and Lemma~2.3]{simult}. We can enumerate $2^{O(k)}$ families per forest layer, each with at most $k$
pairwise disjoint vertex sets. Choosing one vertex from each set
gives a minimal feedback vertex set, and the families
together cover every minimal feedback vertex set through
$k$. Find an initial feedback vertex set through $k$ by
the forest case of Proposition~\ref{ex:prop:refinement},
or reject if none exists. If the graph has at most $k$ vertices,
delete all vertices. Otherwise pad the initial set to size
$k+1$ for the enumeration.

For every tuple of representations, treat all its parts as positive
requirements for deletion in the $\C$ layer. There are at most $ak$
requirements and $2^{O(ak)}$ tuples. Any simultaneous solution contains
a minimal feedback vertex set in each forest layer and therefore
hits the parts of one such tuple. Conversely, hitting those parts
contains a valid feedback vertex set in every forest layer. Apply
Theorem~\ref{ex:thm:colorful-completion}. Parts from different layers may
overlap. The theorem charges their common hits once.
\end{proof}
\section{Parameters of the six applications}\label{ex:sec:validation}

\begin{proof}[Proof of Corollary~\ref{ex:cor:applications}]
For the first four classes apply
Propositions~\ref{ex:prop:four-applications}
and~\ref{ex:prop:shapes-imply-uniform}. For the two
weakly chordal subclasses use Propositions~\ref{ex:prop:hh-uniform}
and~\ref{ex:prop:gd-uniform}. Each gives the hypotheses of
Theorem~\ref{ex:thm:main}. Apply Corollary~\ref{ex:cor:fpt}
and then Proposition~\ref{ex:prop:refinement} for additional
finite prohibitions. The applications of the latter rule
are detailed in Section~\ref{ex:sec:further-applications}.
\end{proof}

The table gives sufficient bounds in
Definition~\ref{ex:def:uniform}. Here WC abbreviates weakly
chordal. The columns specify the reference modulus $m$, the
direct span $h$, the number $r$ of global vertices in a local
test, the contact bound $p$, the number $d$ of blocked
intervals per type, the number $t_0$ of types, and the
recurrence length $\rho$. The last column bounds the number
of marked representatives per deep interval.
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Target & $m$ & $h$ & $r$ & $p$ & $d$ & $t_0$ & $\rho$ & $t_0(p+d)$\\
\midrule
Chordal                  & 1 & 20 & 2 & 1 & 1 & 1 & 1 & 2\\
Chordal bipartite        & 1 & 20 & 2 & 1 & 1 & 2 & 2 & 4\\
Interval                 & 1 & 20 & 2 & 1 & 1 & 1 & 1 & 2\\
Permutation              & 2 & 20 & 2 & 1 & 1 & 1 & 1 & 2\\
House-free WC            & 1 &  2 & 2 & 1 & 1 & 2 & 2 & 4\\
Gem- and domino-free WC  & 1 &  2 & 2 & 3 & 2 & 3 & 4 & 15\\
\bottomrule
\end{tabular}
\end{center}

For example, in the last row one type can lose two marked
representatives to blocked intervals. Five of that type
leave three available copies. The common bound for chordal
graphs allows one contact even though the cycle proof
excludes all contacts.

\paragraph{Dependence on the budget.}
The number of marks determines the cubic bound. If there are $q$
retained paths, the number of positions marked by the
constructor of Theorem~\ref{ex:region:9} is at most
\[
      O_{\C}\bigl(q(|M_0|(K+1)+K)\bigr)=O_{\C}((K+1)^3),
\]
since $q,|M_0|=O_{\C}(K+1)$. Each remaining interval adds
one cut and constantly many branch positions. A failed
patch yields at most $r(K+1)$ choices instead. Only the
extension of Section~\ref{ex:sec:colorful-completion} needs
the additional algorithms for Colorful Separator~\cite{simult}
and compact feedback vertex set representations~\cite{ex:GuoCompactFVS}.
\clearpage
\unit{limits}{Weak chordality, induced cycles and suns in split graphs}
\noindent
The requirement that an old path repeatedly supplies a specific
neighborhood can be fragile. We test its scope by allowing one
more neighbor, changing a small forbidden induced graph, or
increasing an allowed cycle length. The lower bounds here come
from explicit reductions. The failure of a sufficient condition
alone would give no such conclusion.

\begin{center}\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}Z{.30\linewidth}Z{.28\linewidth}Z{.31\linewidth}@{}}
\toprule
Target or constraint & Positive side & Negative side\\
\midrule
Maximum induced cycle length $\ell$ & $\rateK$ at $\ell=3$ &
$\mathsf{W[2]}$-hard for fixed $\ell\ge4$\\
Same bound in a bipartite target & $\rateK$ for $\ell=3,4,5$ &
$\mathsf{W[2]}$-hard for fixed $\ell\ge6$\\
A fixed number of forest and chordal bipartite layers &
At most one chordal bipartite layer & Two such layers already give
$\mathsf{W[1]}$-hardness\\
Gem-free weakly chordal graphs of clique number at most $r$ &
$\rateK$ for $1\le r\le2$ & $\mathsf{W[1]}$-hard for fixed $r\ge3$\\
Split targets excluding all $j$-suns for $j>r$ &
$\rateK$, polynomial kernel at $r=2$ & $\mathsf{W[2]}$-hard for fixed $r\ge3$\\
\bottomrule
\end{tabular}
\end{center}
The prescribed-pair construction in
Corollary~\ref{ex:cor:paired-cb-hardness} will also explain what
is special about the automorphism orbits in
Section~\ref{chap:orbits}.
\section{Hardness one added neighbor beyond alternation}
\label{ex:sec:hard-boundary}
The joined-gadget idea follows the Hitting Set reduction of
Heggernes et al.~\cite[Section~3]{ex:HeggernesEtAl}.
We use even cycles and separate the shared elements of each
cycle by private positions. We verify the resulting restrictions
directly. The same analysis of holes will also handle the
matching blocks in Section~\ref{ex:sec:domino-boundary}.

\begin{theorem}[An additional neighbor per attachment]\label{ex:thm:hardness}
For every fixed $B,d$, Weakly Chordal Vertex Deletion is W[2]-hard,
parameterized by the deletion budget, on perfect sun-free graphs satisfying all
the following properties.
\begin{enumerate}
\item There is no antihole of length at least five.
\item Every minimal weak-chordality obstruction is a designated even
hole of order greater than $B$.
\item Every designated hole is $d$-extension-minimal.
\item Relative to each designated hole, every external vertex is either
anticomplete or sees one complete alternating side together with at most
one vertex of the other side.
\end{enumerate}
The same reduction proves W[2]-hardness of deletion to graphs with no
induced cycle of length at least five, under the same input restrictions.
\end{theorem}

\subsection{Construction}
In \prob{Hitting Set} the input is a family
$\mathcal E=\{E_1,\ldots,E_m\}$ on a ground $U$ and a
budget $k$. Write $\tau(U,\mathcal E)$ for the minimum
cardinality of a subset of $U$ meeting each $E_i$. We may
assume $m\ge1$, all sets nonempty and $k\le |U|$. The
discarded cases are decidable directly. Fix an integer
\[
 L\ge\max\{3,d+1,\lfloor B/2\rfloor+1\}.
\]
List each nonempty edge $E_i$ cyclically, insert a distinct private
element after every original element, and add further private elements
until the list $E'_i$ has at least $L$ entries.
Write $\mathcal E'$ for the family of enlarged edges. All padding elements
belong to exactly one edge. No two original elements are consecutive,
including across the wraparound. Let $U'$ be the enlarged universe.

The optimum hitting-set size is unchanged. An original hitting set
hits every enlarged edge. Conversely, replace a chosen padding element
by any original element of its owning edge, losing no coverage and
increasing no cost.

Write $E'_i=(u_{i,1},\ldots,u_{i,r_i})$. Make $U'$ independent.
Create an independent set $W_i=\{w_{i,1},\ldots,w_{i,r_i}\}$ with
\[
 N(w_{i,j})\cap U'=\{u_{i,j},u_{i,j+1}\},
\]
using cyclic subscripts. Add all edges between distinct $W_i,W_j$ and
no others. Each
\[
 F_i=G[E'_i\cup W_i]
\]
is an induced cycle of length $2r_i>B$. The graph is polynomial in
the Hitting Set input for fixed $B,d$, and the budget remains $k$.

\subsection{The induced cycles are exactly the intended ones}
\begin{lemma}[Holes in joined blocks]\label{ex:lem:joined}
Let $G$ consist of an independent set $U'$ and blocks
$B_i$ joined completely to one another. Each $G[B_i]$ is a
cograph, that is, contains no induced four-vertex path.
There is no restriction on edges from $U'$ to the blocks.
Every hole of length at least five lies in one $G[U'\cup B_i]$,
and there is no antihole of length at least six.
\end{lemma}
\begin{proof}
The graph outside $U'$ is a cograph. Indeed the complement
of a $P_4$ is connected, so an induced $P_4$ in the join
would lie in one block. A long hole must contain at least two
vertices of $U'$, since omitting at most one vertex of a
cycle of length at least five leaves an induced $P_4$.
Removing those independent vertices from the hole leaves
at least two nonempty path components. Consequently its
remaining vertices cannot meet two joined blocks.

In $\overline G$ the set $U'$ is a clique and the blocks
are mutually anticomplete cographs. A hole uses at most two
vertices of $U'$, consecutive if there are two. In a hole
of length at least six there would then be four consecutive
vertices outside $U'$, again inducing a $P_4$ in one block.
\end{proof}

\begin{lemma}[The designated holes]\label{ex:lem:holes}
Every induced cycle of length at least five in $G$ is one of the $F_i$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{ex:lem:joined} with $B_i=W_i$. The graph
on $U'\cup W_i$ is $F_i$ together with isolated vertices.
\end{proof}

\begin{lemma}[Antiholes]\label{ex:lem:antiholes}
$G$ has no antihole of length at least five.
\end{lemma}
\begin{proof}
The only additional case after Lemma~\ref{ex:lem:joined}
is $\overline{C_5}=C_5$, excluded by Lemma~\ref{ex:lem:holes}.
\end{proof}

All the $F_i$ are even. The absence of odd holes and odd antiholes
implies that $G$ is perfect by the
Strong Perfect Graph Theorem~\cite{perfect}.
In particular, for any deletion $S$,
\[
       G-S\in\WC\quad\Longleftrightarrow\quad
                     S\cap V(F_i)\ne\emptyset\quad(1\le i\le m).
\]

\subsection{Preservation of the optimum}
A hitting set $X\subseteq U'$ intersects every $F_i$, so $G-X$ is weakly
chordal by Lemmas~\ref{ex:lem:holes} and~\ref{ex:lem:antiholes}.
Conversely, every deletion solution $S$ must hit every $F_i$. Replace
each selected vertex of $W_i$ by any element of $E'_i$. Such a vertex
belongs to only the obstruction $F_i$, so no required coverage is lost.
The resulting subset of $U'$ is a hitting set of size at most $|S|$.
Undoing the private-element padding gives an original hitting set of
no larger size. Hence
\[
 \operatorname{opt}_{\WC}(G)=\tau(U',\mathcal E')=
 \tau(U,\mathcal E).
\]
The same equality holds for deletion to graphs without long holes,
because no long antihole occurs in the input or any induced subgraph.

\subsection{The attachment and minimality restrictions}
Fix $F_i$. An element vertex outside $F_i$ has no neighbor in it.
A vertex $w\in W_j$, $j\ne i$, sees every vertex of $W_i$. Its other
neighbors on $F_i$ are among two consecutive elements of $E'_j$.
At most one can lie in $E'_i$. Two original elements are never
consecutive, and a private element of $E'_j$ occurs in no other edge.
Thus
\[
 N(w)\cap V(F_i)=W_i\cup D_{w,i},\qquad |D_{w,i}|\le1.
\]
The set $W_i$ is one alternating side of the reference hole. Thus the only possible discrepancy from alternation is
one additional neighbor.

Each $F_i$ is vertex-minimal outside $\WC$, since proper induced
subgraphs of a cycle are disjoint unions of paths. Another $F_j$
requires all $r_j\ge L>d$ vertices of $W_j$, which lie outside $F_i$.
No other obstruction can therefore occur inside $F_i$ plus at most
$d$ external vertices. Lemmas~\ref{ex:lem:holes} and~\ref{ex:lem:antiholes}
exclude all remaining possibilities. This proves $d$-extension-minimality
and proves the extension-minimality assertion of Theorem~\ref{ex:thm:hardness}.

\subsection{The construction excludes all suns}
An $r$-sun consists of a clique $c_1,\ldots,c_r$ and an independent
set $s_1,\ldots,s_r$, where $s_i$ sees precisely $c_i,c_{i+1}$ in
the clique, with cyclic indices and $r\ge3$.

\begin{lemma}\label{ex:lem:sunfree}
The padded construction contains no induced $r$-sun for any $r\ge3$.
\end{lemma}
\begin{proof}
Separate the cases according to the sun clique.
A clique contains at most one element of $U'$ and at most one vertex
from each $W_i$. Every private graph vertex has at most one neighbor
among the original elements of $U$, and a padding element has neighbors
in only its own private graph block.

\step{A clique meeting the element set}
Suppose a sun clique contains an element $u$ and $r-1$ private
vertices. Any leaf adjacent to $u$ is private, and sees at least $r-2$
of the clique-private vertices in addition to $u$. For $r\ge4$ this
exceeds its required clique degree two. For $r=3$, write the clique
as $\{u,a,b\}$ with $a\in W_i,b\in W_j$. The leaf seeing $u,a$
but missing $b$ must lie in $W_j$. The leaf seeing $u,b$ but missing
$a$ must lie in $W_i$. These leaves are adjacent, a contradiction.

\step{A clique of private vertices}
Otherwise all clique vertices are private in distinct blocks. If
$r\ge4$, a private leaf sees at least $r-1\ge3$ clique vertices,
so all leaves are elements. Each sees two distinct blocks and must
therefore be an original element. Every clique vertex would then have
two original-element neighbors, contrary to the padding rule.
For $r=3$ there is at most one private leaf. Two realizing different
required pairs lie in distinct blocks and are adjacent. If all leaves
are elements the same contradiction applies. With one private leaf,
the other two are original elements and both see the clique vertex
missed by that private leaf. That vertex again has two original-element
neighbors.
\end{proof}
Together with the preceding arguments this completes
Theorem~\ref{ex:thm:hardness}.

\begin{corollary}\label{ex:cor:finite-suns}
For each fixed $q\ge3$, vertex deletion to
\[
 \WC\cap\operatorname{Forb}(S_3,S_4,\ldots,S_q)
\]
is W[2]-hard. In particular, deletion to 3-sun-free weakly chordal
graphs is W[2]-hard. These targets are polynomially recognizable.
\end{corollary}
\begin{proof}
Sun-freeness survives every vertex deletion, so on the constructed
instances each target has exactly the same deletion optimum as $\WC$.
Use Theorem~\ref{ex:thm:hardness}. Recognition combines weak-chordality
recognition with enumeration of the finitely many specified sun orders.
\end{proof}
Since the input has no sun of any order, the same reduction
also gives hardness for deletion to weakly chordal graphs
without any induced sun.

\subsection{A structural sufficient condition on the hard side}
Let $\mathcal J$ consist of graphs admitting a partition into an
independent set $U$ and independent blocks $W_1,\ldots,W_m$, joined
completely across different blocks, such that each $G[U\cup W_i]$
is a linear forest. Call an element of $U$ shared if it has neighbors in
at least two blocks, and additionally require that each private vertex
has at most one shared neighbor. This is a hereditary subclass of $\WC$.
Lemma~\ref{ex:lem:joined} and the linear forests exclude
all long holes and antiholes.
It is also sun-free. The proof of Lemma~\ref{ex:lem:sunfree} uses only
the block partition, the fact that an unshared element sees one block,
and the bound of one shared neighbor per private vertex. All these
conditions hold here and persist under vertex deletion.

\begin{proposition}[A sufficient containment for hardness]\label{ex:prop:independent-blocks}
If a hereditary target $\C$ contains $\mathcal J$ and excludes every
even cycle of length at least $2L$ for a fixed $L$, then
$\C$-Vertex Deletion is W[2]-hard.
\end{proposition}
\begin{proof}
Use the construction with all $r_i\ge L$. A solution must hit each
$F_i$, since it is forbidden in $\C$. Conversely, deleting an element
hitting set breaks every single-block cycle into paths. Separated padding
gives at most one shared neighbor per private vertex, and deletion cannot
increase that count. The residue is in $\mathcal J\subseteq\C$.
The same optimum-preserving mapping applies.
\end{proof}
This containment criterion is sufficient rather than necessary.
Since $\mathcal J$ is sun-free, it also gives the finite-sun-free
targets of Corollary~\ref{ex:cor:finite-suns} from one structural criterion.

\paragraph{Scope of the boundary.}
Bounded error per vertex is insufficient even with arbitrarily large
fixed small-obstruction thresholds and extension-minimality allowances.
The union of error positions over all external vertices remains
unbounded and encodes arbitrary Hitting Set incidence.
This is not a converse to the full structural theorem. In particular,
the joined private sets introduce triangles, so these inputs need not
have the bipartite remainder required by the chordal bipartite contact
proof. The construction does not assert that changing only one axiom
of that full application suffices for hardness.
\subsection{The shared-element parameter of the hard instances}
On the padded construction, call an element shared if it belongs to
at least two indexed hyperedges, and let $s$ be the maximum number of
shared elements in an edge. Suppose there are at least two edges.
For a reference $F_i$, put $A_i=\bigcup_{j\ne i}W_j$.
Its exceptional reference positions are exactly the shared elements
of $E'_i$. Its number of distinct reference neighborhoods into $A_i$ is
\[
 t_i=|E'_i\cap\{\text{shared elements}\}|+2.
\]
The vertices of $W_i$ see all of $A_i$. Unshared elements
see none. Each shared element has a nonempty proper neighborhood,
and different shared elements have disjoint such neighborhoods:
no private graph vertex sees two original elements. Thus all those
profiles are distinct.

\begin{proposition}\label{ex:prop:shared-rank}
On the padded construction family with its gadget partition supplied,
deletion to $\WC$, or to any fixed finite-sun-free $\WC$ target, is
solvable in $(s+1)^k n^{O(1)}$ time. With unbounded $s$ it is W[2]-hard
parameterized by $k$, even with the annotation.
\end{proposition}
\begin{proof}
Collapse all unshared elements of each padded edge to one private option.
Writing $S$ for the set of shared elements,
replace $E'_i$ by
\[
                  (E'_i\cap S)\cup\{d_i\},
\]
where $d_i$ is one of its private padding positions.
All discarded elements cover only that edge, and an element
can be replaced by $d_i$ at the same unit price. The resulting hyperedges have at most
$s+1$ elements. Branch on an element of an uncovered edge, to depth $k$.
A private option corresponds to an actual padding vertex.
The optimum correspondence and sun-freeness give the graph algorithm.
The earlier reduction supplies its gadget partition, proving the
unbounded-$s$ hardness even with the annotation.
\end{proof}

This is a parameter boundary for the explicit encoding family, not a
dichotomy for all hereditary targets. One added neighbor per external
vertex permits an unbounded union of exceptional positions; one extra
reference type does not.
\section{A house--domino dichotomy inside weak chordality}
\label{ex:sec:domino-boundary}
The previous house-prohibition boundary can be strengthened: retaining
the domino prohibition still leaves W[2]-hardness when houses are
allowed. We modify the joined-gadget construction of
Heggernes et al.~\cite{ex:HeggernesEtAl} so that the private blocks are
matchings and each private vertex has only one element neighbor.
The full input will be domino-free and sun-free.

\begin{lemma}[An independent set next to a cograph]\label{ex:lem:one-neighbor-cograph}
Suppose $X$ is independent, $G-X$ is a cograph, and every vertex
outside $X$ has at most one neighbor in $X$. Then $G$ contains no
domino, no sun of any order, and no antihole of length at least five.
\end{lemma}
\begin{proof}
Label a domino by its central edge $uv$ and its two other three-edge
paths $u,a,b,v$ and $u,c,d,v$. Every pair in one bipartition side has
a common neighbor. Thus at most one vertex of each side can belong
to $X$, since that common neighbor would be private and see both.
If the domino misses $X$, it contains a private $P_4$. If it meets
$X$ once, deleting a center leaves $P_5$ and deleting an outer vertex
leaves a graph containing $P_4$. If it meets $X$ twice, independence
forces the pair $\{a,d\}$ or $\{b,c\}$; deleting either leaves
$P_4$. Every possibility contradicts the private cograph condition.

For a sun with clique $K$, suppose first that a clique vertex $c$
belongs to $X$. Its two incident sun leaves are private, as are
their distinct other clique neighbors $a,b$. They induce the private
path $\mathrm{leaf}_1,a,b,\mathrm{leaf}_2$, a contradiction.
Otherwise the whole clique is private. Any two private leaves have
different clique neighborhoods; choosing a clique vertex in each
of the two neighborhood differences gives a private $P_4$. Hence
at most one leaf is private. At least $|K|-1$ leaves are in $X$,
and their $2(|K|-1)>|K|$ clique incidences give some private clique
vertex two $X$-neighbors, again impossible.

Finally, in $\overline G$ the set $X$ is a clique and its complement
is $P_4$-free. A long hole uses at most two consecutive $X$-vertices.
With zero or one it contains a private induced $P_4$. With two, its
remaining induced private path has at most three vertices, leaving
only a five-cycle. The middle private vertex would miss both
$X$-vertices in $\overline G$ and therefore see both in $G$.
This is also impossible.
\end{proof}

\begin{theorem}[Domino-free hard inputs]\label{ex:thm:domino-hardness}
For every fixed $B,d$, deletion to domino-free weakly chordal graphs
is W[2]-hard on perfect, domino-free, sun-free inputs. Their only
weak-chordality obstructions are designated even cycles of order
greater than $B$, each $d$-extension-minimal. The same inputs give
hardness after any fixed finite set of additional sun prohibitions.
\end{theorem}
\begin{proof}
Take a Hitting Set instance $(U,\mathcal E,k)$ with no empty edge.
Pad each edge by its own private elements until its cyclic list
$E'_i=(u_{i,1},\ldots,u_{i,r_i})$ has even length $r_i\ge L$, where
\[
 L\ge\max\{4,d+1,\lfloor B/3\rfloor+1\}.
\]
Padding preserves the optimum. A chosen padding element can be
replaced by any original member of its owning edge. Make the enlarged
element set $U'$ independent. For each consecutive pair of $E'_i$
add fresh vertices $a_{i,j},b_{i,j}$ and the path
\[
 u_{i,j},a_{i,j},b_{i,j},u_{i,j+1}.
\]
The private block $B_i$ consists of the matching edges
$a_{i,j}b_{i,j}$. Join every two distinct blocks completely.
The graph $F_i=G[E'_i\cup B_i]$ is an induced cycle of length
$3r_i>B$, divisible by six. The construction is polynomial for
fixed $B,d$ and the budget stays $k$.

The graph $G-U'$ is a cograph, since each block is $P_4$-free and
complete joins preserve this property. Each private vertex has exactly
one element neighbor. Lemma~\ref{ex:lem:one-neighbor-cograph} makes the
whole input domino-free, sun-free, and long-antihole-free.

Apply Lemma~\ref{ex:lem:joined} with the matching blocks
$B_i$. Every long hole lies in a single $G[U'\cup B_i]$
and is therefore $F_i$.

All long holes are even and there are no long antiholes, so the
input is perfect. It also excludes $K_3\dot\cup K_2$.
Indeed a triangle uses
private vertices from two blocks, because every $U'\cup B_i$ is
triangle-free. Every private vertex sees that triangle, and every
edge has a private endpoint, so no edge is anticomplete to it.
An element hitting set $X$ destroys every $F_i$;
$G-X$ is weakly chordal and retains the domino and sun exclusions.
Conversely every deletion set into the stated target must hit every
$F_i$. Replace each selected private vertex by any original element
of its owning edge, and do the same for padding elements. This gives
an original hitting set of no greater size. Therefore
\[
 \operatorname{opt}_{\WC\cap\operatorname{Forb}(\mathrm{domino})}(G)
 =\tau(U,\mathcal E).
\]
Every other designated cycle requires all $2r_j>d$ vertices of its
own private block outside a fixed reference. As there are no other
target obstructions, this proves $d$-extension-minimality. Every
induced subgraph remains sun-free, so any fixed additional sun
prohibitions leave the same optimum equality.
\end{proof}

\begin{corollary}[The house--domino family]\label{ex:cor:house-domino-dichotomy}
Fix $\mathcal F\subseteq\{\mathrm{house},\mathrm{domino}\}$ and
a fixed finite collection $\mathcal S$ of suns. Vertex deletion to
\[
 \WC\cap\operatorname{Forb}(\mathcal F\cup\mathcal S)
\]
is FPT when $\mathrm{house}\in\mathcal F$, and W[2]-hard otherwise.
\end{corollary}
\begin{proof}
If the house is forbidden, the target is a finite refinement of HH,
so Proposition~\ref{ex:prop:hh-uniform} and the finite-refinement rule
apply. Otherwise Theorem~\ref{ex:thm:domino-hardness} gives the required
reduction whether or not the domino is forbidden.
\end{proof}

Adding $K_3\dot\cup K_2$ to the list of prohibitions preserves
this dichotomy. The hard inputs already exclude it, and the
positive side is a finite refinement. Complementation replaces
the house by $P_5$, the domino by its complement, and each
sun by its complement.

\paragraph{Adding the gem prohibition.}
Together with Proposition~\ref{ex:prop:gd-uniform} and
Theorem~\ref{ex:thm:gem-free-hardness} we obtain the full
classification of Table~\ref{ex:tab:weak}. Forbidding the gem
on the domino-free side gives an FPT algorithm. Forbidding
the gem alone leaves a W[1]-hard problem. All hard rows
survive the stated additional sun and $K_3\dot\cup K_2$
prohibitions, using the corresponding restrictions on the
constructed inputs.

\begin{corollary}[A supplied compression modulator]\label{ex:cor:domino-compression}
The W[2]-hard side of
Corollary~\ref{ex:cor:house-domino-dichotomy} persists when a
modulator $M$ of order $k+1$ into the target is supplied. There is also an annotated global set $A$ for
which $G-(M\cup A)$ is a linear forest.
\end{corollary}
\begin{proof}
Add a common element $z$ to every original hyperedge and replace it
after construction by $k+1$ independent false twins, forming $M$.
Long holes, long antiholes, dominoes, suns, and $K_3\dot\cup K_2$
have no false-twin
pair. Every induced copy therefore uses at most one clone and maps
back to the original graph. The input remains perfect, domino-free,
and sun-free, with exactly one designated cycle for each hyperedge
and choice of clone. This argument replaces the one-element-neighbor
lemma, whose degree premise is no longer true after cloning.

Deleting $M$ destroys every designated cycle. Any budget-$k$ solution
leaves a clone and must hit every hyperedge cycle elsewhere. Replacing
private and padding choices by original members of their owning
edges, excluding $z$, gives a hitting set for the original instance.
Indeed, if all clones are bought the cost is at least
$k+1$, and if any clone survives the preceding projection
costs at least $\tau(U,\mathcal E)$. Both alternatives can be
attained separately, by $M$ and by a minimum original hitter.
Consequently
\[
                  \operatorname{opt}(G)
                          =\min\{\tau(U,\mathcal E),k+1\}.
\] Finally take $A$
to be the union of all private blocks except the first. Removing
$M\cup A$ leaves the first cycle with $z$ deleted and isolated
element vertices, a linear forest. Removing $M$ alone need not do so.
\end{proof}

\subsection{A structural hard-side condition}
Let $\mathcal J_{\rm match}$ consist of graphs admitting a partition
into an independent set $X$ and pairwise joined matching blocks $B_i$
(isolated vertices are allowed), with at most one $X$-neighbor per
private vertex and with every $G[X\cup B_i]$ a linear forest.
This class is hereditary. The long-hole argument above and
Lemma~\ref{ex:lem:one-neighbor-cograph} show that it is weakly chordal,
domino-free, and sun-free.

\begin{proposition}\label{ex:prop:matching-hard-side}
If a hereditary target contains $\mathcal J_{\rm match}$ and excludes
all sufficiently long cycles whose lengths are divisible by six,
then its vertex-deletion problem is W[2]-hard.
\end{proposition}
\begin{proof}
Use the matching-block reduction with every designated cycle above
the exclusion threshold. Every solution must hit those cycles and
therefore maps to a hitting set. Deleting an element hitting set
leaves every $U'\cup B_i$ a linear forest, so the remainder belongs
to $\mathcal J_{\rm match}$ and hence to the target.
\end{proof}

The residue class contains a house. Take its roof as $X$ and the
two opposite pairs of the underlying $C_4$ as the private blocks.
Thus the HH positive side does not meet this hard-side premise.
The partition is explicit in the reduction; no recognition algorithm
for the unannotated residue class is being assumed.
\section{Gem-free hardness and sharp boundaries}
\label{ex:sec:gem-free-hardness}
Put $\C_{\mathrm g}=\WC\cap\operatorname{Forb}(\mathrm{gem})$.
We resolve the remaining row by a parameterized reduction from
Multicolored Clique. The choice-and-consistency organization is inspired
by the simultaneous-cut reduction of Agrawal et al.~\cite{simult}.
The bipartite fans, private spacers, and gem-free completion used here
are established directly below.

\begin{theorem}[Gem-free weakly chordal deletion]\label{ex:thm:gem-free-hardness}
Vertex deletion to $\C_{\mathrm g}$ is W[1]-hard on perfect,
three-colorable, gem-free, sun-free, and $(K_3\dot\cup K_2)$-free inputs.
For every fixed $B$, the inputs can have no target obstruction of
order at most $B$. They can also be supplied with a modulator of
order $K+1$ for budget $K$, a globally shortest long-hole reference,
and an independent global set whose reference profiles are one fixed
alternating side plus at most one added neighbor. Outside the global
set, direct reference span is at most two.
\end{theorem}

\subsection{A gem-free completion of two bipartite layers}
Use independent sets $X,U,A$. Red edges join $U$ to $X$, blue edges
join $A$ to $X$, and complete the $U$--$A$ join. Say the incidence
graph has no \emph{mixed $C_4$} if no two $X$-vertices share both
a red neighbor and a blue neighbor. With
$N_U(x)=N(x)\cap U$ and $N_A(x)=N(x)\cap A$ this means
\[
  x,y\in X,\quad x\ne y,\quad N_U(x)\cap N_U(y)\ne\emptyset
       \quad\Longrightarrow\quad N_A(x)\cap N_A(y)=\emptyset.
\]

\begin{lemma}[Completing two incidence graphs]\label{ex:lem:gem-free-two-layer-completion}
If there is no mixed $C_4$, the completed graph is gem-free and
long-antihole-free. Every long hole lies in one color layer. The
graph is perfect, three-colorable, and $(K_3\dot\cup K_2)$-free.
\end{lemma}
\begin{proof}
The neighborhood of $x\in X$ is complete bipartite. In the
neighborhood of $u\in U$, its different $X$ neighbors have disjoint
$A$-neighborhoods. Thus this neighborhood induces a
disjoint union of stars and isolated vertices.
The argument at $a\in A$ is symmetric. Every neighborhood is $P_4$-free.

Apply Lemma~\ref{ex:lem:joined} with independent ground
$X$ and the two joined blocks $U,A$. Every long hole lies
entirely in $G[U\cup X]$ or $G[A\cup X]$, so its length is
even. The lemma excludes antiholes of length at least six,
and $\overline{C_5}=C_5$ excludes the last case.

Every induced subgraph is three-colorable. If it contains a triangle,
this is optimal. Otherwise each $X$-vertex has neighbors on at most
one of the other sides and can be placed opposite that side in a
bipartition. This proves perfection. Every triangle uses all three
parts, and every edge has an endpoint in $U$ or $A$ adjacent to a
triangle vertex. Hence $K_3\dot\cup K_2$ is absent.
\end{proof}

The no-mixed-$C_4$ condition is hereditary. Let
$G_R=G[U\cup X]$ and $G_B=G[A\cup X]$. For every deletion
$S$ we have
\begin{equation}\label{ex:layers}
        G-S\in\C_{\mathrm g}
        \quad\Longleftrightarrow\quad
        G_R-S\text{ and }G_B-S\text{ are chordal bipartite}.
\end{equation}
A vertex of $X$ is charged just once.

\subsection{Red choice cycles}
In \prob{Multicolored Clique} we seek one vertex in each
part of a given graph such that all chosen pairs are edges.
Take $p\ge3$ parts $V_1,\ldots,V_p$ and write $E_{ij}$
for the source edges between $V_i$ and $V_j$. Pad smaller
parts with isolated vertices so each has order $n$ and
index each part by $[n]$. Treat $E_{ij}=\emptyset$ as a
trivial negative case. Put
\[
 K=p(p-1)+2\binom p2=2p(p-1).
\]
We initially protect the auxiliary vertices and remove
the protection by replication at the end. For each $i\ne j$ and $\ell\in[n]$, make
a choice vertex $v_{i,j,\ell}\in X$. For each source edge $e$
between parts $i,j$, make distinct copies $e_{ij},e_{ji}\in X$.

A red cycle has disjoint nonempty selectable groups
$P_1,\ldots,P_m\subseteq X$. For each group $P_t$ use
one private vertex $u_t^-$ immediately before it and one
$u_t^+$ immediately after it, both in $U$. Join each to
every member of $P_t$. Connect $u_t^+$ to $u_{t+1}^-$
(indices cyclic) by a protected even path alternating
between $U$ and $X$, with at least one private spacer in
$X$. These paths have disjoint interiors. Thus different
groups have disjoint red neighborhoods. Contracting each
group to a single position gives a cycle of length $4m$
when every connecting path has length two. Choose a common
even $L>B$ with $L\ge8$ and $L\ge4m$ for every cycle.
Add $L-4m$ steps to one connecting path in each cycle.

\begin{lemma}[Cost of breaking a red cycle]\label{ex:lem:red-choice-cycle}
Every long hole of a red choice cycle selects exactly one vertex
from each group and contains all its protected cycle vertices.
With protection enforced, hitting all long holes requires deleting
an entire selectable group.
\end{lemma}
\begin{proof}
The members of a group are false twins in the red layer, so a long
hole uses at most one of them. Contracting the groups gives a
chordless cycle of length $L$, whose only long cycle is itself.
Conversely every choice of one member per group lifts that cycle.
If every group has a survivor, a hole remains; if one group is
empty, the quotient is a path and only $C_4$s may remain.
\end{proof}

For each part $i$, make a red cycle whose $\ell$th group is
$\{v_{i,j,\ell}:j\ne i\}$, of order $p-1$. For each unordered
pair $i,j$, make a red cycle with a group $\{e_{ij},e_{ji}\}$ for
each source edge $e$ between them. These red cycles are vertex-disjoint.
For each part every option costs $p-1$ and for each
edge pair every option costs two. Thus the red lower bound is
\[
                   \sum_{i=1}^p(p-1)+\sum_{i<j}2=K .
\] Every budget-$K$ solution
must therefore delete exactly one whole group in each cycle and
nothing else. It selects one source vertex per part and one source
edge per unordered pair.

\subsection{Blue bipartite fans enforce incidence}
For each ordered pair $i,j$, make a separate chain of $n$ blocks
with protected boundary vertices $q_0,\ldots,q_n\in A$.
In block $\ell$, its hub is $v_{i,j,\ell}$. Put the edge copies
$e_{ij}$ incident with source vertex $\ell$ of part $i$ on an
alternating $q_{\ell-1}$--$q_\ell$ path, inserting private protected
$A$-vertices between them. Join the hub to every $A$-vertex of this
path, including its endpoints. If the edge list is empty, its path
has a single protected internal $X$-vertex instead.

\begin{lemma}[Cutting a blue block]\label{ex:lem:blue-fan}
Each block is chordal bipartite. With protected vertices retained,
choice deletions separate its boundaries exactly when they delete
the hub and at least one edge copy from that block. An empty-list
block cannot be separated by choice deletions.
\end{lemma}
\begin{proof}
Deleting the hub leaves a path. In an induced cycle through the hub,
its two used neighbors are consecutive along that path, at distance
two, giving a $C_4$. The undeleted hub always supplies a two-edge
boundary path. Once it is deleted, the spine is cut exactly by an
edge-choice deletion; all its other vertices are protected. In the
empty case the protected alternate path always remains.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,thick]
 \draw[ocean] (0,74)--(336,74);
 \foreach \x in {0,112,224,336}{\draw[ocean] (168,10)--(\x,74);}
 \foreach \x/\letter in {0/{q_{\ell-1}},112/{d_1},224/{d_2},336/{q_\ell}}{
   \draw[fill=white,line width=1.0pt] ({\x-3.8},70.2) rectangle ({\x+3.8},77.8);
   \node[above] at (\x,78) {$\letter$};}
 \foreach \x/\i in {56/1,168/2,280/3}{
   \fill[rust] (\x,74) circle (4pt);
   \node[above] at (\x,78) {$e_{\i}$};}
 \fill[rust] (168,10) circle (4pt);
 \node[below] at (168,5) {$h=v_{i,j,\ell}$};
\end{tikzpicture}
\caption{One blue block. The open squares are protected.
The solid circles are selectable. Deleting the hub $h$
blocks every two-edge route through it. A boundary path
along the top row remains until an edge copy is deleted.}
\label{ex:fig:blue-fan}
\end{figure}

The block chain is an articulation sum of chordal bipartite graphs.
Close $q_n$ to $q_0$ by an even return path of length $L$, with
protected internal vertices except one $X$-vertex $z$. Use the same
$z$ in every ordered gadget; otherwise the blue gadgets are disjoint.
Sharing only this vertex creates no cycle crossing two gadgets.

Every long blue hole consists of the whole return path and an
induced boundary path through the chain, and is longer than $L$.
Unless $z$ is deleted, all such holes are hit exactly when some
block of the chain is separated. The red cycles already consume
the whole budget, so $z$ cannot be deleted by a budget-$K$ solution.

Under the forced red choices, the only deleted hub in gadget $i,j$
is the copy of the selected source vertex of part $i$. Its only
deleted edge copy is the selected edge for pair $i,j$.
Writing $\ell_i$ for the vertex selected at part $i$ and
$e^{ij}$ for the edge selected for the unordered pair, the
blue conditions of Lemma~\ref{ex:lem:blue-fan} are
\[
    q_0\not\leftrightarrow q_n\text{ in chain }(i,j)
       \quad\Longleftrightarrow\quad
      \text{the endpoint of }e^{ij}\text{ in }V_i\text{ is }\ell_i .
\] The reversed chain $(j,i)$ enforces the other endpoint.
Figure~\ref{ex:fig:blue-fan} shows one block.
All blue gadgets are satisfied precisely when the selected source
vertices form a multicolored clique.

\subsection{Completion, protection, and the supplied modulator}
Two choice vertices with overlapping red neighborhoods belong to
one selectable group. In a vertex group they have different ordered
partners and hence disjoint blue gadgets. In an edge group the two
copies belong to gadgets $i,j$ and $j,i$, again with disjoint blue
neighborhoods. Different groups have disjoint red neighborhoods
because of the spacers. Every other $X$-vertex is monochromatic.
Thus no mixed $C_4$ exists, and
Lemma~\ref{ex:lem:gem-free-two-layer-completion} applies.

Replace each protected vertex by $K+1$ independent false twins.
A long hole or six-antihole cannot use two such twins. Every old
hole lifts as long as each of its vertex groups has a survivor,
and every new long hole projects injectively to an old one. A
budget-$K$ deletion cannot empty a protected group; partial deletions
of those groups can be restored. A gem also has no false-twin pair,
so the unweighted construction remains gem-free. The three-part
structure and perfectness persist. Protection copies on the $X$
side are monochromatic, so the no-mixed-$C_4$ property persists too.

\step{Reading the solution}
The red budget argument now applies to the ordinary unweighted
instance. By~\eqref{ex:layers} destruction of the long
holes in the two layers is sufficient. A source clique gives the prescribed $K$ choice deletions,
which hit every red and blue hole. Conversely any budget-$K$ solution
gives the consistent choices and therefore a source clique. Every
sun contains a gem. At $c_i$ its two incident rays and
the clique vertices $c_{i-1},c_{i+1}$ induce a four-vertex
path in $N(c_i)$. Thus the input is sun-free as well. The length $L$, number
of gadgets and replication factor $K+1$ are all polynomial. The reduction does not enumerate its
potentially exponential family of red holes.

\step{A modulator and an explicit reference}
Choose one group in every red cycle and let $M$ consist
of their $K$ vertices together with $z$. Then $|M|=K+1$
and $G-M\in\C_{\mathrm g}$, since all red cycles are
broken and every blue return cycle loses $z$.
This is valid on both yes- and no-instances. Removing $M\cup A$
leaves a chordal bipartite graph, possibly with $C_4$s.

Every red hole has length $L$, whereas the blue holes
include $L$ return edges and at least two chain edges.
Thus all red holes are globally shortest. In one vertex-selection cycle,
choose copies from two alternating ordered partners as $\ell$
advances. A blue boundary is adjacent to hubs only at two consecutive
indices of its own gadget, so it sees at most one chosen reference
copy. A fan's internal vertex sees only one index, and return-path
vertices see none. Every global sees the whole $U$ side. This gives
the promised alternating-plus-one profiles. The alternation need
not close cyclically, since the blue boundary chain is a path.
Other reference attachments have span at most two after fixed end
trimming. Taking $L>B$ removes every small target obstruction.
Trivial source failures can be mapped to an even cycle longer than
$B$ with budget zero and a one-vertex modulator. This completes
Theorem~\ref{ex:thm:gem-free-hardness}.

\subsection{Clique-number and simultaneous-layer dichotomies}
\begin{corollary}\label{ex:cor:gem-clique-threshold}
For $r\ge1$, let $\mathcal C_r$ be the gem-free weakly chordal
graphs of clique number at most $r$. Deletion to $\mathcal C_r$
admits deterministic $\rateK$ search and a polynomial
kernel for $r\le2$, and is W[1]-hard for every fixed $r\ge3$.
\end{corollary}
\begin{proof}
The first target is edgeless, so the purchases are a vertex
cover. Use the positive clauses $x_u\lor x_v$ for the
edges. For search use Lemma~\ref{S:lem:positive} at fixed
rate followed by fixed-width SAT. For preprocessing the
saturated-subset argument of Lemma~\ref{ori:screenkernel}
retains $O((k+1)^2)$ edges with the same covers through $k$.

The triangle-free weakly chordal graphs are exactly the
chordal bipartite graphs. Thus for $r=2$ use
Corollary~\ref{tu:both} and Theorem~\ref{bp:budget}. The hard inputs above are three-colorable, so imposing any
fixed clique bound at least three leaves their feasible deletions
unchanged.
\end{proof}

\begin{corollary}\label{ex:cor:forest-cb-layer-dichotomy}
For a fixed number of layers with targets chosen from forests and
chordal bipartite graphs, simultaneous deletion is FPT when at most
one target is chordal bipartite, and W[1]-hard when at least two are.
The positive result is also FPT jointly in the budget and layer count.
\end{corollary}
\begin{proof}
Use Corollary~\ref{ex:cor:one-completion-forest-layers} for one chordal
bipartite layer, and the simultaneous feedback-vertex-set result for
all forest layers~\cite{ex:AgrawalSimFVS}. The construction above proves
hardness already for its red and blue chordal bipartite targets.
Additional empty layers preserve that hardness.
\end{proof}

\begin{corollary}\label{ex:cor:paired-cb-hardness}
Chordal bipartite deletion with prescribed vertex pairs, where deleting
one pair removes both vertices at cost one, is W[1]-hard parameterized
by the number of deleted pairs. This holds on bipartite inputs with
the pairs crossing two disjoint layer copies.
\end{corollary}
\begin{proof}
Take the disjoint union of the two layer graphs from the reduction
and pair the two copies of every original vertex. Deleting at most
$K$ pairs makes the union chordal bipartite exactly when the same
$K$ original vertices solve both layers.
\end{proof}

\paragraph{A limit of compact independent choices.}
Blow up a $2m$-cycle, $m\ge3$, by independent groups of alternating
orders two and three. Its only long holes choose one vertex from
each group. The budget-two chordal bipartite deletion sets are
exactly its $m$ two-vertex groups. A compact Cartesian representation
of these solutions must have two disjoint choice sets, with every
cross-pair an allowed group. Disjointness of the allowed pairs
forces both choice sets to be singletons. Thus at least $m$
representations are needed even at budget two; a three-vertex group
supplies a compression modulator. This explains why the feedback-set
representation step cannot simply be repeated for a second chordal
bipartite layer. It does not limit the single-target completion proof,
which normalizes solutions instead of representing them all.
\section{Dichotomies by allowed induced-cycle length}
\label{ex:sec:chordality-dichotomies}
Let $\mathcal H_\ell$ be the class of graphs with no induced cycle
longer than $\ell$, and let $\mathcal B_\ell$ be its bipartite
subclass. Here $\ell$ is a fixed target constant and the parameter is
the deletion budget $k$.

\begin{theorem}[Ordinary chordality threshold]\label{ex:thm:chordality-threshold}
Vertex deletion to $\mathcal H_3$ admits deterministic
$\rateK$ search and a polynomial kernel. For every fixed $\ell\ge4$,
vertex deletion to $\mathcal H_\ell$ is W[2]-hard.
\end{theorem}
\begin{proof}
$\mathcal H_3$ is the chordal class. Apply
Theorem~\ref{B:thm:main} for search and the kernel of
Jansen and Pilipczuk~\cite{JP}. For $\ell\ge4$, use the padded
incidence construction of Theorem~\ref{ex:thm:hardness}, making every
designated cycle longer than $\ell$. Any solution must hit those cycles,
while deleting an element hitting set leaves a graph of chordality
at most four. The private-vertex mapping preserves the optimum.
The argument uses the stated restrictions on the constructed instances.
\end{proof}

For a bipartite target the transition occurs two steps
later. A bipartite input rules out the complete joins
in Lemma~\ref{ex:lem:joined}, so the construction below
orders the blocks and joins only opposite shores.

\subsection{Ordered bipartite incidence gadgets}
Fix $\ell\ge6$ and a Hitting Set instance $(U,\mathcal E,k)$ without
empty edges. Index its edges $E_1,\ldots,E_m$ in a total order.
For each edge insert a distinct private dummy after every original
element in a cyclic listing, then add further private dummies until
the padded edge
\[
 E'_i=(u_{i,1},\ldots,u_{i,r_i})=E_i\cup D_i
\]
has $r_i\ge L>\max\{3,\ell/2\}$. No two original elements are
consecutive, including across the wraparound.

Create a bipartite graph with left side $U\cup\bigcup_iD_i$ and
right side the independent private blocks
$W_i=\{w_{i,1},\ldots,w_{i,r_i}\}$. Join $w_{i,j}$ to
$u_{i,j},u_{i,j+1}$ cyclically. These edges induce the designated
cycle $F_i$ on $E'_i\cup W_i$, of order $2r_i>\ell$.
Every right vertex has at most one neighbor in the original universe $U$.

For every $i<j$, add all edges between $W_i$ and $D_j$.
For $i>j$ add none. These ordered joins preserve bipartiteness.
Joining in both directions would permit unintended eight-cycles;
the order is the structural distinction used below.
The bipartite adjacency matrix has the block pattern
\[
\begin{array}{c|cccc}
 &W_1&W_2&\cdots&W_m\\\hline
 U&B_1&B_2&\cdots&B_m\\
 D_1&L_1&0&\cdots&0\\
 D_2&J&L_2&\cdots&0\\
 \vdots&\vdots&\ddots&\ddots&\vdots\\
 D_m&J&\cdots&J&L_m
\end{array}
\]
where $J$ is all ones, $L_i$ records the cycle incidences to private
dummies, and each column of $B_i$ has at most one entry equal to one.

\begin{lemma}[Localization in the highest dummy block]\label{ex:lem:bipartite-long-holes}
Every induced cycle of length at least eight is a designated $F_i$.
\end{lemma}
\begin{proof}
Let $O$ be such a hole, with $p\ge4$ vertices in each color class.
Every right vertex needs at least one dummy neighbor on $O$, since
it has at most one neighbor in $U$. Let $j$ be the maximum index
of a dummy block meeting $O$.

A right vertex in a block of index greater than $j$
has no dummy neighbor on $O$, so cannot have degree two
there. Thus $O$ uses only the blocks $W_1,\ldots,W_j$.
Put $b=|O\cap\bigcup_{i<j}W_i|$. Each selected dummy in
$D_j$ sees all $b$ lower-index right vertices, so $b\le2$.
If a selected dummy were in $D_i$ with $i<j$, it would miss all
selected vertices of $W_j$ and would need two lower-index right
neighbors. Those two vertices and the two dummies form a four-cycle
component of $O$, contradicting its connectedness and order.
Thus all selected dummies lie in $D_j$.

Let $d$ be their number. If a lower-index right vertex exists, it
sees all $d$ dummies, so $d\le2$. Every right vertex has at least
one dummy neighbor, and each of the $b\ge1$ lower-index
right vertices has $d$. Counting incidences at the dummies gives
\[
 2d\ge bd+(p-b)=p+b(d-1)\ge p+d-1,
       \qquad p\le d+1\le3,
\]
contradicting $p\ge4$. Hence all selected right vertices lie in $W_j$.
The graph induced by $U\cup D_j\cup W_j$ is exactly $F_j$ and isolated
original elements, so $O=F_j$.
\end{proof}

\begin{theorem}[Bipartite hardness]\label{ex:thm:bipartite-threshold-hard}
For every fixed $\ell\ge6$, deletion to $\mathcal B_\ell$ is
W[2]-hard parameterized by $k$, even on bipartite input graphs.
\end{theorem}
\begin{proof}
An original hitting set $X\subseteq U$ hits all $F_i$. By
Lemma~\ref{ex:lem:bipartite-long-holes}, the bipartite graph $G-X$ then
has chordality at most six, and belongs to $\mathcal B_\ell$.

Conversely a solution must hit every $F_i$, whose order exceeds $\ell$.
Replace each selected vertex of $D_i\cup W_i$ by any element of
nonempty $E_i$. Such a vertex belongs to only $F_i$ among the long
designated obstructions, so no required coverage is lost. Keep selected
original elements. This yields an original hitting set of no greater
size. Therefore
\[
 \operatorname{opt}_{\mathcal B_\ell}(G)=\tau(U,\mathcal E).
\]
The construction is polynomial for fixed $\ell$ and keeps $k$ unchanged.
\end{proof}

Mixed six-cycles can occur, exactly where the incidence inequality in
the proof allows $p=3$. For arbitrary fixed $B,d_0$, choose the padding
also to satisfy $2r_i>B$ and $r_i>d_0$. The graph then has no target
obstruction of order at most $B$, and every $F_i$ is
$d_0$-extension-minimal: another long obstruction requires all vertices
of a different private block. Thus stronger fixed local minimality
and bounded-obstruction branching do not remove this hardness.

\begin{corollary}[Bipartite chordality threshold]\label{ex:cor:bipartite-threshold}
Deletion to $\mathcal B_\ell$ admits deterministic
$\rateK$ search and a polynomial kernel for $\ell=3,4,5$.
It is W[2]-hard for every fixed $\ell\ge6$.
\end{corollary}
\begin{proof}
$\mathcal B_3$ is the forest class, covered by the forest
mask in Theorem~\ref{ori:maskrule}. Since bipartite cycles
are even, $\mathcal B_4=\mathcal B_5$ is the chordal
bipartite class. Use Corollary~\ref{tu:both} and
Theorem~\ref{bp:budget}.
Theorem~\ref{ex:thm:bipartite-threshold-hard} gives the other side.
\end{proof}

Under $\mathrm{FPT}\ne\mathrm W[2]$, these are tractability dichotomies
for the two specified target families. Allowing $C_4$ beyond chordal
graphs, or $C_6$ beyond chordal bipartite graphs, removes just one
forbidden induced cycle and reaches the hard side.
All fixed target classes are polynomially recognizable. Enumerate
induced paths on $\ell$ vertices and seek a shortest endpoint connection
avoiding their internal vertices and all other neighbors of those internal
vertices. Such a connection closes a hole longer than $\ell$, and every
such hole supplies a tested path. Add a bipartiteness test when required.

\subsection{A structural hard-side residue class}
Let $\mathcal J_b$ consist of bipartite graphs with left side
$U\cup\bigcup_iD_i$ and right side $\bigcup_iW_i$, with ordered blocks,
such that $W_i$ is complete to $D_j$ for $i<j$ and anticomplete for
$i>j$, each right vertex sees at most one vertex of $U$, and every
graph on $U\cup D_i\cup W_i$ is a linear forest.
This class is hereditary. Lemma~\ref{ex:lem:bipartite-long-holes}'s proof
shows its chordality is at most six.

Every hitting-set residue in the reduction belongs to $\mathcal J_b$.
Therefore any hereditary target containing $\mathcal J_b$ and excluding
all sufficiently long even cycles has W[2]-hard vertex deletion,
by the same optimum-preserving argument. This is an explicit sufficient
structural condition on the hard side, not an assumed reduction oracle.

\subsection{Hardness with a supplied compression modulator}
\begin{corollary}\label{ex:cor:bipartite-compression-hard}
The hard instances of Theorem~\ref{ex:thm:bipartite-threshold-hard}
can be supplied with a modulator $M$ of order $k+1$ and a global set $A$
such that $G-M\in\mathcal B_\ell$, $G-(M\cup A)$ is a forest,
and $A$ has an exact alternating neighborhood on a designated reference.
All designated references can be globally shortest obstructions.
\end{corollary}
\begin{proof}
Add a common element $z$ to every original hyperedge and use the ordered
construction, padding all lists to the same sufficiently large length.
Replace $z$ by $k+1$ independent false twins $z_0,\ldots,z_k$.
A hole of order at least five cannot contain two false twins,
since their common pair of neighbors would close a four-cycle
component. Hence every hole of length at least eight
projects to a designated cycle before cloning, and is a copy
of some $F_i$ using exactly one clone. Six-cycles are allowed.

Deleting $M=\{z_0,\ldots,z_k\}$ hits all copies and leaves a bipartite
graph of chordality at most six. A solution of size at most $k$ leaves
a clone, so every designated cycle using that clone must be hit
elsewhere. Drop the selected clones and map each selected private
vertex of block $i$ to an element of the original nonempty $E_i$.
This recovers a hitting set of no greater size. Conversely an original
hitting set hits every long-hole copy. The optimum is
$\min\{\tau(U,\mathcal E),k+1\}$.

Take $A=\bigcup_{i\ge2}D_i$. After deleting $M\cup A$,
the first cycle becomes a path and every later right vertex has
at most one remaining neighbor, an original element. The remainder
is a forest. Each vertex of $A$ sees exactly the alternating $W_1$
side of the first reference. Fixed end trimming leaves all other
reference attachments local. Uniform padding makes every long
obstruction the same order, proving the last assertion.
\end{proof}
The forest is obtained after removing the possibly unbounded global
set $A$ as well as $M$. The graph $G-M$ may contain six-cycles.

\subsection{Why local cleanliness cannot replace the trace bound}
Take two copies of the same hyperedge
$U=\{u_0,\ldots,u_{t-1}\}$, $t\ge3$, and one private dummy after each element in the ordered construction. Both designated
cycles have order $4t$. Put $M=\{u_0\}$ and $A=D_2$.
Then $G-M\in\mathcal B_6$, while $H=G-(M\cup A)$ is the path
$F_1-u_0$ with private $W_2$ leaves and some isolated vertices.

After fixed frame trimming, arbitrarily long central strips have no
exceptional neighbor. Since $H\cup A$ is an induced subgraph of $G-M$,
every local hull together with any subset of $A$ belongs to
$\mathcal B_6$. Thus even unrestricted external-arity cleanliness holds.
There are exactly two alternating reference types.

Let $P$ be the trimmed path in $F_1-u_0$, and let $J$ be
a deep subinterval. The support $T$ in the forest is just
$P$, since the terminal path is unique. Consequently
\[
       \{u_j:u_j\in P[J]\}\subseteq V(F_2)\cap R_J,\qquad
       |\{u_j:u_j\in P[J]\}|\ge\lfloor |J|/4\rfloor .
\]
Each such element sees its two private $W_2$ leaves in $H$.
These contacts are not isolated and their number is unbounded.
For $|J|\ge4$ a dummy in $D_1\cap P[J]$
belongs to $R_J\setminus V(F_2)$. Removing this set
disconnects the forest's terminal path as required in (U3). An extension of the theorem to this larger
chordality bound would therefore need to control precisely such a contact.

Deleting one deep original element solves the instance. Replacing it
by a private $D_1$ dummy is an equal-cost terminal cut but leaves $F_2$.
For large $t$, the old deleted element can avoid any fixed number of
guards. This demonstrates failure of the local inference.
Corollary~\ref{ex:cor:bipartite-compression-hard} proves
hardness even with the supplied modulator.
The CBVD contact proof excludes the local six-cycle witness, whereas
$\mathcal B_6$ permits it. No increase in external-arity cleanliness
alone restores that argument.
\section{Suns in split graphs and the size of the input obstructions}
\label{ob:both}
Forbidding all holes above a fixed length has two quite different
interpretations. We may change the class that the surviving graph
must belong to, or bound the length of a hole in the input. The first
change can destroy fixed-parameter tractability. The second gives a
branching algorithm even on the hard side of the preceding dichotomy.
We show that the same examples distinguish these questions for split
graphs, which have no induced cycle of length at least four.

\subsection{Which suns have to be hit?}
For $j\ge3$, a \emph{$j$-sun} has a clique $c_1,\ldots,c_j$ and
independent vertices $v_1,\ldots,v_j$, where the neighbors of $v_i$
in the clique are precisely $c_i$ and $c_{i+1}$, with cyclic indices.
Write $\mathcal S_r$ for the split graphs with no induced $j$-sun
for any $j>r$, where $r\ge2$ is fixed.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.88cm,y=.88cm]
\foreach \a/\side in {0/0,7/1}{
 \begin{scope}[xshift=\a cm]
 \foreach \i/\theta in {1/90,2/210,3/330}{
    \coordinate (c\i) at (\theta:1.14);
    \coordinate (v\i) at ({\theta+60}:1.90);}
 \draw[thick] (c1)--(v1)--(c2)--(v2)--(c3)--(v3)--cycle;
 \ifnum\side=1
    \draw[citered,densely dashed,thick] (c1)--(c2)--(c3)--cycle;
 \fi
 \foreach \i/\theta in {1/90,2/210,3/330}{
    \fill[ink] (c\i) circle(2.7pt);
    \draw[thick,fill=white] (v\i) circle(2.7pt);
    \node[font=\small] at (\theta:.70) {$c_{\i}$};
    \node[font=\small] at ({\theta+60}:2.31) {$v_{\i}$};}
 \end{scope}}
\draw[->,line width=.65pt] (2.97,0)--(4.99,0);
\node[font=\small,align=center] at (3.98,.56) {complete\\the $c_i$};
\end{tikzpicture}
\caption{The alternating cycle and the three-sun. Adding the dashed
edges turns one side of the bipartition into a clique. Deleting a
vertex before this operation has precisely the same effect on the
displayed obstruction as deleting it afterwards.}\label{fig:sun}
\end{figure}
\begin{lemma}[Removing the clique edges]\label{ob:strip}
Let $G$ have a split partition $(C,I)$, with $C$ a clique. Let
$B$ be the bipartite graph obtained by removing the edges in $C$.
For every $Y\subseteq V(G)$ and every $j\ge3$, the induced $j$-suns
in $G[Y]$ and the induced $2j$-cycles in $B[Y]$ have precisely
the same vertex sets.
\end{lemma}
\begin{proof}
Use the partition argument in the proof of
Proposition~\ref{ex:prop:split-transport}. The centers
of every sun belong to $C$ and its rays to $I$, even for
a partition chosen before restricting to $Y$. Removing
or restoring the clique edges on those $2j$ vertices gives
the two directions in Figure~\ref{fig:sun}.

\end{proof}

\begin{theorem}[Sun threshold]\label{ob:sun}
Deletion to $\mathcal S_2$ admits deterministic
$\rateK$ search and a polynomial kernel in $k+1$. For
each fixed $r\ge3$, deletion to $\mathcal S_r$ is
$\mathsf{W[2]}$-hard in $k$, even on split graphs.
\end{theorem}
\begin{proof}
By Farber's characterization~\cite{ex:Farber},
$\mathcal S_2$ consists of the strongly chordal split graphs.
For the two upper bounds on arbitrary inputs use
Corollary~\ref{tu:rule-targets}. In the closed-neighborhood
matrix impose one hit for each induced $2K_2,C_4,C_5$.
Their absence says exactly that the survivor is split
\cite{split}. Thus these hits keep the split condition
without branching on its obstructions. The earlier argument
of Corollary~\ref{ex:cor:strongly-split} gives FPT already
using just path replacement.

For a split input and any $r\ge2$, Lemma~\ref{ob:strip} gives
\[
        G-X\in\mathcal S_r\quad\Longleftrightarrow\quad
                        B-X\in\mathcal B_{2r}.
\]

For $r\ge3$, apply Theorem~\ref{ex:thm:bipartite-threshold-hard}
with $\ell=2r$. Complete one side of the supplied bipartition to a
clique. Lemma~\ref{ob:strip} holds for every possible surviving set,
so this is a parameter-preserving reduction.
\end{proof}

Thus allowing the three-sun while still forbidding all
larger suns already reaches the hard side.

\subsection{A joint parameter and a compression barrier}
Let $h(G)$ be the maximum number of vertices of an induced cycle
of $G$, or zero for a forest. Let $s(G)$ be the largest $j$ for
which $G$ has an induced $j$-sun, or zero if no such $j$ exists.
Thus $s(G)$ counts the centers. The next statement uses the
\emph{input} graph for both measurements.

\begin{theorem}[The largest input obstruction]\label{ob:joint}
Fix any row of the following table.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Target class & Input class & Parameter $p$\\
\midrule
$\mathcal H_\ell$, $\ell\ge4$ & all graphs & $k+h(G)$\\
$\mathcal B_\ell$, $\ell\ge6$ & bipartite graphs & $k+h(G)$\\
$\mathcal S_r$, $r\ge3$ & split graphs & $k+s(G)$\\
\bottomrule
\end{tabular}
\end{center}
Vertex deletion to the target class can be solved in time
$2^{O(p\log(p+2))}N^{O(1)}$. A deterministic polynomial compression
in $p$ to any fixed language implies $\compbar$ by
\cite[Theorem~3]{fg}. This implication holds even with the value
of the additional parameter supplied. A
$2^{o(p\log p)}N^{O(1)}$ algorithm for any row would give a
$2^{o(a\log a)}|J|^{O(1)}$ algorithm for $a\times a$ Hitting Set
on the instances $J$ of~\cite[Theorem~2.12]{thinHS}.
\end{theorem}
\begin{proof}
\step{Finding an obstruction}
For fixed $\ell$ enumerate induced paths of $\ell-1$ edges.
For each path with endpoints $u,v$, remove its internal vertices
and all their neighbors other than $u,v$. A shortest remaining
$u,v$-path, if one exists, closes the chosen path to an induced
cycle of length at least $\ell+1$. Its endpoints were nonadjacent,
and its interior has no edge to the removed interior. Conversely
every longer induced cycle gives a successful choice of the first
path. For the third row use the bipartite graph from
Lemma~\ref{ob:strip} and threshold $2r$.

Branch on the vertices of the obstruction. Its size is bounded by
$h(G)$ in the first two rows and by $2s(G)$ in the third, since
deleting vertices preserves every adjacency on a remaining set.
The depth is at most $k$. For $p\ge1$ the number of nodes is
at most $\sum_{i=0}^k(2p)^i=2^{O(p\log(p+2))}$. The
algorithm need not compute either additional parameter.

\step{The common source}
Let $J$ have universe $[a]\times[a]$ and a collection of sets,
each containing at most one element from any row. We must choose
one position per row and hit every set. Add the $a$ full rows as
further requirements and set $k=a$. Hitting the resulting family
with at most $a$ elements is equivalent to the original problem.
Empty requirements can be handled directly. We can assume that
$a$ is greater than every fixed threshold in the chosen reduction,
by solving bounded orders directly.

In the ordinary construction of Lemma~\ref{ex:lem:holes} pad every
requirement of size $m$ to exactly $2a$ entries.
Place a private dummy after each original element and add
$2(a-m)$ more private dummies. Every hole of order at least five is a designated
cycle of order $4a$. For the bipartite construction of
Lemma~\ref{ex:lem:bipartite-long-holes} use the same lengths and
the ordered joins between blocks. Every hole of order at least
eight is a designated cycle of order $4a$. In either graph each
private vertex belongs to just one designated cycle. A deletion
of such a vertex can therefore be replaced by any original
element of its requirement. The reverse direction uses the
original hitting set itself. The added rows guarantee that
$h(G)=4a$. Completing the left side in the second graph gives
the split instance, with $s(G)=2a$ by Lemma~\ref{ob:strip}.
The parameter calculation is therefore
\[
       \begin{array}{c|ccc}
         &\mathcal H_\ell&\mathcal B_\ell&\mathcal S_r\\ \hline
         k&a&a&a\\
         h(G)\ \text{or}\ s(G)&4a&4a&2a\\
         p&5a&5a&3a
       \end{array}
\]
and the graph order is polynomial in $|J|$. This proves
the time transfer.

\step{An OR of satisfiability instances}
Take $t$ CNF formulas, renaming variables to the same list of
length at most the largest input length $L$. Use
$b=\lceil\log_2 t\rceil$ selector variables
$z_1,\ldots,z_b$. Index the formulas by $0,\ldots,t-1$ and
write $i_j$ for bit $j$ of index $i$. Replace a clause $C$
of formula $i$ by
\[
                    C\lor\bigvee_{j=1}^b [z_j\ne i_j].
\] Exclude unused selector codes
by one clause apiece. The resulting formula is satisfiable if and
only if at least one input is. It has $d=O(L+\log(t+1))$ variables
and polynomial length in the sum of the input lengths.

Pad $d$ by a fixed constant if necessary. Put $a=2d$ and use
two distinguished column labels $0,1$. For each variable $i$ add
the two requirements
\[
       \{(i,0),(d+i,0)\},\qquad
       \{(i,1),(d+i,1)\}.
\]
They force the selected entries of rows $i$ and $d+i$ to be
opposite Boolean values. After removing tautologies and repeated
literals, each clause gives a requirement with $(i,1)$ for a
positive literal and $(i,0)$ for a negative one. Each requirement
uses every row at most once. An empty clause can be replaced by
two contradictory unit clauses. Apply the construction above.
This is a deterministic OR-cross-composition from CNF satisfiability,
with $p=O(L+\log(t+1))$ and with the value of $p$ known.

For precision, even a compressor whose size guarantee is stated
only in terms of the measured value gives the claimed consequence.
Use an explicit parameter $p'$ and the language obtained by testing
whether the compressor's output belongs to its target language,
truncating to a fixed rejection if the output exceeds
the promised polynomial in $p'$ or the algorithm exceeds
its polynomial time bound. This last convention covers a
compressor promised the exact parameter as input. On the constructed inputs take $p'=p$.
Off that family the definition still gives a parameterized problem
with a polynomial compression, using a fresh tag for rejection.
The composition is correct on its entire image, as required for
\cite[Theorem~3]{fg}.
\end{proof}

The two conclusions have different premises. The time transfer is
the one used in the ETH lower bound for the grid problem
in~\cite{thinHS}. The compression argument uses no ETH assumption.
It is independent of the SAT algorithms used for the positive results.
\section{Scope of the replacement theorem}\label{ex:sec:scope}
Theorem~\ref{ex:thm:main} gives a branching algorithm when
a target supplies a long reference path, sparse contact with
the restoration region and recurring neighborhoods on that
path. The six applications in Section~\ref{chap:attachment}
use one safety proof and one coverage proof.

A representation can bypass the direct path hypothesis.
For example, strongly chordal split deletion is FPT by
Section~\ref{ex:sec:representation-application}. Its minimal obstructions
include arbitrarily large suns. A sun and its complement both have
an unbounded clique, so removing a bounded core cannot leave an induced
path. On a sun itself, the only induced nonmember is the whole graph.
Thus the direct reference condition fails in both polarities, although
representation transport proves FPT deletion.

The reductions concern specific families. They depend on the
allowed small patterns, cycle lengths, clique bounds or number of
layers. Failure of the path hypotheses is not by itself a hardness
criterion. In particular, Corollary~\ref{ex:cor:paired-cb-hardness}
uses arbitrary pairs, while Section~\ref{chap:orbits} preserves
the symmetry of the closed-neighborhood incidence graph. That
symmetry permits a polynomial kernel even when a direct reference
path is unavailable. Corollary~\ref{tu:both} supplies
the associated search algorithm.
\clearpage
\unit{cbkernel}{Chordal Bipartite Vertex Deletion}
\begingroup
\newcommand{\cb}{\mathrm{CB}}
\newcommand{\cc}{\mathcal C}
\newcommand{\Nb}{N}
\newcommand{\HH}{\mathcal H}
\section{Two reductions on the same input}\label{cbkernel:plan}

A graph is \emph{chordal bipartite} (CB) if it is bipartite
and contains no induced cycle of length at least six. In a
bipartite graph we call such a cycle a \emph{hole}.
We give a polynomial kernel on arbitrary simple inputs,
answering~\cite[Section~8]{prior:cbvd}. For subexponential
search see Section~\ref{chap:tinterval}. The kernel has two tasks.
\begin{enumerate}
\item Compute a polynomial set of \emph{possible buyers}.
The vertices outside the set must still be present.
\item Keep the chosen names and compress the entire graph
outside them, preserving the answer for every choice on the
names, including choices too expensive for the given budget.
\end{enumerate}
We call a set of possible buyers a \emph{pool}. The first
task alone gives the following result.

\begin{theorem}[A polynomial purchase domain]\label{cbkernel:thm:main}
For \prob{Chordal Bipartite Vertex Deletion} one can in
deterministic polynomial time reject correctly or find a set
$A^\star\subseteq V(G)$ of size $(k+1)^{O(1)}$ such that
\[
    |X|\le k,\ G-X\text{ CB}\quad\Longrightarrow\quad
    \exists Y\subseteq A^\star\quad |Y|\le |X|,\ G-Y\text{ CB}.
\]
\end{theorem}

\noindent Theorem~\ref{bp:point} will solve the second task.
Combining the two gives an ordinary polynomial kernel with
$k'\le k$ (Theorem~\ref{bp:budget}).

Compare the permutation kernel in Section~\ref{chap:pvdkernel}.
Both reductions switch from preserving one optimum to preserving
all choices on the remaining names. In a permutation diagram
the latter step must protect comparisons on two lines. Here a
shortening must preserve even a long induced cycle completed
through a single surviving exterior vertex.

\paragraph{A common graph for the tests.}
The \emph{open double cover} of $G$ has positions $v_L,v_R$
for each original name $v$ and edges $u_Lv_R$ for $uv\in E(G)$.
A shortest odd cycle in $G$ lifts to an induced cycle of twice
its length. An induced even hole lifts to a hole on one copy
of each position. If $G$ is CB, the cover is two disjoint
copies of $G$. The same argument on every survivor gives
\begin{equation}\label{cbkernel:cover}
   G-X\text{ CB}\quad\Longleftrightarrow\quad
    H-\{v_L,v_R:v\in X\}\text{ CB},
\end{equation}
where $H$ is the cover. The price of the pair is one.

We also need the analogous construction when a group
of automorphisms acts on a bipartite graph $H$. For a vertex
$v$, let $\Gamma v=\{\gamma(v):\gamma\in\Gamma\}$ be its
orbit. For a set $A$ write $\Gamma A=\bigcup_{v\in A}\Gamma v$
and call $A$ invariant if $\Gamma A=A$. Let $d$ bound the
orbit sizes. In~\eqref{cbkernel:cover} interchanging the
two copies is one automorphism, so $d=2$ suffices. The
identity action has $d=1$.

\paragraph{Which connections must be preserved?}
For named positions $T$ in a graph, its \emph{torso} on $T$
joins $a,b'\in T$ if there is an edge between them or a
path with all internal vertices outside $T$. Call this a
\emph{transit}. A filter temporarily omits vertices from
one or both shores before asking for transits.
\begin{itemize}
\item Section~\ref{orbp:2} reduces recognition after an
unknown purchase to the absence of long induced cycles in
a polynomial list of such torsos.
\item Sections~\ref{orbp:3} and~\ref{orbp:4} find a polynomial
pool preserving both present and absent transits, first with
no omissions and then for different filters on the same graph.
It is important to retain a positive transit that serves as
a chord, as well as to keep a disconnected pair apart.
\item Section~\ref{cbkernel:ordinary} applies these results
with ordinary vertex prices. Section~\ref{chap:orbits}
will need their invariant form for closed neighborhoods
and larger automorphism groups.
\end{itemize}

\section{Polynomial preparation for a family of torso tests}
\label{orbp:2}\hypertarget{orbch2}{}
Let $H$ be a bipartite graph, with a cap of $b$ deleted
positions. The two shores are called rows and columns.
Assume a group $\Gamma$ of automorphisms given by generators,
possibly the identity group. In this preparation we use it
only to close two sets of names. Use $d\ge1$ for an upper bound on
orbit size. The first set $M$ makes every small extension
well behaved. The second, $T\supseteq M$, lets us identify
a filter using only surviving named vertices. We start with a metric on an induced
cycle, used first to find a small modulator and later to
detect a surviving hole on a torso.

\subsection{Locality of a light rim}
Give the positions nonnegative weights bounded by $\eta>0$ and
let $h$ be a lower bound on the weight of any hole. On a
hole of positive weight $W$, called the rim, give an edge $uv$
length $(w(u)+w(v))/2$. Thus the resulting circle has
circumference $W=\sum_{v\text{ on the rim}}w(v)$. A path
on the rim from $u$ to $v$ has length equal to the weight
of its interior plus $(w(u)+w(v))/2$. A \emph{cap} is a vertex outside the rim adjacent to
every rim vertex of the opposite shore.

\begin{lemma}[Locality on the rim]\label{orb:arc}
The closed neighborhood of a noncap $v$ meets the rim
within an arc of length at most $W-h+w(v)+\eta$.
More generally, let $S$ be a connected set of noncaps,
with $w(S)\le D$. If
\begin{equation}\label{orb:room}
                     W>2(W-h)+D+6\eta ,
\end{equation}
then $N[S]$ meets the rim within an arc of length at most
$W-h+w(S)+\eta$. In particular, on a minimum-weight rim
it suffices that $W>D+6\eta$, and the arc length is at
most $D+\eta$.
\end{lemma}
\begin{proof}
For a rim vertex the two incident edges have total length
at most $w(v)+\eta$. A noncap off the rim with at least
two contacts has a gap of at least four edges between
successive contacts. Otherwise all gaps have two edges
and it is a cap. Closing this gap through $v$ gives a
hole. If the gap has length $g$, then
$h\le g+w(v)+\eta$. Take its complementary arc.
Zero or one contact is immediate.

\step{An induction on connected sets}
Add vertices one at a time in connected order. At a
current prefix $A$ with last vertex $v$, the arc for
$A-\{v\}$ and the arc for $v$ have total length at most
\[
                      2(W-h)+w(A)+2\eta<W-4\eta.
\]
They leave at most two complementary intervals. If
there are at least two actual contacts of $N[A]$
with the rim, some gap between successive contacts
therefore has length $g>2\eta$, hence at least three
edges. This holds also when several contacts have
the same coordinate. If the ends are adjacent, use
the complementary edge. Otherwise neither end lies
in $A$, since the next rim vertex inside the gap
would then be a contact.

Join the ends $u,v'$ by a shortest path with interior
in $A$. The open gap is anticomplete to $A$. This gives
an induced cycle with at least five edges and hence,
by bipartiteness, at least six. Thus
\[
       h\le g+w(A)+(w(u)+w(v'))/2\le g+w(A)+\eta .
\]
The complementary arc has the claimed length.
\end{proof}

\subsection{Finding a polynomial modulator}\label{orb:mod}
\begin{lemma}[A polynomial modulator in a bipartite graph]\label{orb:apx}
In deterministic polynomial time one can either rule out a CB
repair of size at most $b$, or find a set of at most
$B=10^9(b+1)^4$ positions whose removal leaves a CB graph.
\end{lemma}
\begin{proof}
\emph{Initialization.}
Minimize $\sum_v x_v$ over $0\le x_v\le1$ subject to
$\sum_{v\in Q}x_v\ge1$ for every hole $Q$.
For separation, enumerate induced paths $a,x,y,b'$ of
three edges. Remove $x,y$ and all their neighbors other than
the two ends. A lightest remaining $a,b'$ path, breaking
ties by fewest edges, is induced. It closes a hole with
the original path. Every hole supplies such a frame. Charge
the endpoints once. This is a polynomial strong separation
oracle for the rational LP, so separation and optimization
give the optimum in polynomial time.

Return the empty set if there is no hole and reject if the
optimum exceeds $b$. For $n$ vertices put
\[
             w(v)=x_v+\frac1{100n},\qquad K=\sum_v w(v)
                                   \le b+0.01 .
\]
Delete all vertices heavier than $\eta=0.001$, at most
$1000K$ of them. Start at $h=1$. In one phase hit all
holes of weight in $[h,1.01h]$, using the same graph
throughout the phase. Multiply $h$ by $1.01$ and repeat
until $h>K$ or the graph is CB.

\step{Enumerating the two sets of caps}
For each ordered pair $s,t$ of distinct same-shore vertices
put $C=N(s)\cap N(t)$. In the graph without $C$ let $R$
consist of vertices on the shore of $s,t$ that share a
neighbor with $s$ and a neighbor with $t$. Add $w(s)w(t)$
to the key consisting of the two omitted sets $C,R$ on
their respective shores. Write $\kappa(s,t)$ for this ordered key. For each key $A$
accumulate
\[
              m(A)=\sum_{(s,t):\kappa(s,t)=A} w(s)w(t).
\]
Keep the keys of mass at least $h^2/10$. There are at most
$10K^2/h^2$ since $\sum_A m(A)\le K^2$.

Fix a hole of weight $W\in[h,1.01h]$.
For same-shore rim vertices at circular distance more than
$W/8$, Lemma~\ref{orb:arc} identifies $C$ as precisely
the opposite caps. The other caps belong to $R$ by the rim
flanks. A noncap in $R$ would give a connected cap-free
set on at most five vertices joining the two ends.
This contradicts Lemma~\ref{orb:arc} with $D=h/100$,
since $5\eta\le D$ and $L\le0.021h<W/8$.

Choose a shore of rim weight at least $W/2$. Intervals
of lengths $w(v)$ centered at the rim vertices tile
the circle. A ball of radius $W/8$ thus contains vertex
weight at most $W/4+\eta$. The far ordered pairs supply
mass at least $(W/2)(W/4-\eta)\ge h^2/10$ to this key,
which is therefore kept.

\step{Cutting at the right scale}
Temporarily omit the two sets of each kept key. Measure
path weight including both endpoints. While a remaining
component has $s,t$ at distance greater than $D=h/100$,
choose $r\in[D/4,D/2]$ and remove the vertices
\[
       \{v:\operatorname{dist}_s(v)-w(v)\le r
                                      <\operatorname{dist}_s(v)\}.
\]
Averaging gives a choice of at most $4K/D$ vertices since
$v$ belongs for an interval of radii of length at most $w(v)$.
Scan the endpoints of these intervals. Finalize the inner ball
of distances at most $r$. It has diameter at most $2r$ and
every neighbor outside it has just been removed.
A shortest path to $t$ shows that this ball has weight at
least $r-\eta\ge0.15D$. The finalized balls are disjoint.

Delete the union of the cuts for all keys from the phase
graph, without deleting the omitted sets on their account.
A surviving target hole would connect its far rim points by
a path of weight at most $D$ in its own cap-free graph,
contradicting Lemma~\ref{orb:arc}. The number removed is at
most
\[
       \frac{10K^2}{h^2}\cdot\frac{K}{0.15D}\cdot\frac{4K}{D}
                       \le 3\cdot10^6 K^4/h^4 .
\]
Since $\sum_{j\ge0}1.01^{-4j}<26$, the total is at most
$1000K+78\cdot10^6 K^4\le10^9(b+1)^4$. The number of phases and
the bit lengths of all scales are polynomial.
\end{proof}

\subsection{Redundancy}
Set $r_0=240$. In the spirit of the redundant modulator for
Interval Vertex Deletion~\cite{cbkernel:ivd}, we construct a polynomial set of marks $M$
and necessary positive clauses of width at most $r_0$ on $M$.
Write $\mathcal D$ for the resulting clauses. For every
purchase $X$ hitting $\mathcal D$ we require
\begin{equation}\label{orb:small}
    H[(V(H)\setminus M)\cup J]\text{ is CB}
               \qquad(J\subseteq M\setminus X,\ |J|\le r_0).
\end{equation}
In particular this assertion uses no deletion outside $M$.

Start with no protected positions. At a node with protected
set $Q$ replace each member of $Q$ by $B+1$ independent copies,
expanding each former incidence into all corresponding
incidences. No hole contains two copies of the same vertex,
so this substitution preserves the CB test as long as one
copy remains per protected vertex. Run Lemma~\ref{orb:apx}
with bound $b$.
\begin{enumerate}
\item On rejection require a hit on $Q$. A through-budget
repair avoiding $Q$ would have lifted. An empty clause rejects.
\item Otherwise let $Y$ be the unprotected members of the
returned modulator. Every protected vertex still has a copy,
so $Y$ is a modulator in the original graph. Mark $Y$.
If $|Q|<r_0$, recurse on the original graph with protected
set $Q\cup\{y\}$ for each $y\in Y$.
\end{enumerate}
An induced hole avoiding the purchased marks cannot contain
an entire recorded clause. Follow it down the recursion by
choosing one of its vertices in each $Y$. Each is fresh
since $Y$ avoids $Q$. This gives at least $r_0+1$ marks on
the hole. The depth is constant and the branching polynomial.
Enlarging $M$ preserves the conclusion. Close it under the
group at a cost of at most a factor $d$, retaining the
original clauses. In the following construction $M$ means
this enlarged set.

\subsection{A polynomial set of named witnesses}\label{orb:wit}
We now choose the positions for the torso tests. The order of operations is
important. The algorithm chooses $T\supseteq M$ before seeing
the repair. Given a purchase, remove the purchased positions,
apply each active filter separately, and only then take the
torso on the remaining members of $T$. We show that $|T|$
can be bounded by a polynomial in $|M|+b+d+1$, also
when we start with extra prescribed marks. A filter omits on each shore
either nothing or the common neighbors of one or two generators in \(T\) on
the other shore. It is active if all generators survive. Take all such filters within each original component,
including the empty one. For a filter $U$ with surviving
generators and a purchase $X$ write
\[
        T_{X,U}=T\setminus(X\cup U),\qquad
        H_{X,U}=H-(X\cup U).
\]
The test graph is the torso of $H_{X,U}$ on $T_{X,U}$.
There are only $O((|T|+1)^4)$ different choices of the
generators, counting the empty filter once.

For each pair \(s,t\) of distinct same-shore initial marks write \(C=N(s)\cap
N(t)\) and call their shore rows for this calculation. Try the following
choices of two sets \(B_s,B_t\). At each end use all unmarked exclusive
column neighbors of that end, or one specified marked exclusive neighbor.
Exclusive means not adjacent to the other end. On each set impose adjacency
to zero, one or two selected marked rows. Skip empty sets. Also skip if the
raw unmarked graph with \(s,t\) and any chosen singleton columns is not CB.

Form
\[
    R(B_s,B_t)=\{v\text{ an unmarked row}:
                   N(v)\cap B_s\ne\emptyset,\ N(v)\cap B_t\ne\emptyset\}.
\]
One column in $B_s$ sees every row of $R(B_s,B_t)$. Indeed if two of the rows have no common neighbor there, they
have an induced length-four route through that side and \(s\). A shortest
route through the other side and \(t\) has length two or four. Exclusivity
gives a hole. Thus every pair has a common neighbor in \(B_s\). A minimal
family of size at least three with no common neighbor there gives three
witnesses of a six-cycle. The other side works identically.

For each side independently, keep the other set intact. Select one such
common column on this side, remove it and repeat with the currently eligible
rows, at most \(b+1\) times or until exhaustion. When no row qualifies any
column works. Name all the selected columns. All choices, including the
singleton marks and restrictions, have fixed arity. At the end close the
enlarged set under the group. The total size is polynomial,
since at most $2(b+1)$ columns were chosen per tuple of marks
and the orbit of each has size at most $d$.

\subsection{The torso equivalence}
\begin{lemma}[Testing all active torsos]\label{orb:torso}\label{cbkernel:lem:masks}
After any purchase $X$ of at most $b$ positions hitting
the clauses the
survivor is CB if and only if for every active $U$
the torso of $H_{X,U}$ on $T_{X,U}$ has no induced cycle of length
at least five. Any further
promotion of names is permitted with the same filters.
\end{lemma}

\begin{proof}
\emph{Expanding a torso cycle.}
An induced cycle of length at least five in a torso lifts to an induced cycle
of at least that length by expanding missing adjacencies through shortest
private paths. The named contacts of a private component form a clique in the
torso. Such a component cannot supply two cycle edges or touch a third cycle
site. Therefore the expansions are in distinct anticomplete components with
no unwanted contacts. A filtered graph is an induced subgraph, proving
necessity.

\emph{Finding a filter that removes exactly the caps.}
Conversely take a bad survivor. Give each position weight \(1/(100n)\) plus
one for an initial mark. The total unmarked mass is at most \(0.01\). A
minimum-weight hole has weight \(W\ge241\). Use Lemma~\ref{orb:arc} with
\(h=W\), \(\eta=1.01\) and \(D=8\). Two initial marks \(s,t\) of one shore
are at distance greater than \(W/8\) around the rim, by the heavy-shore
calculation of Section~\ref{orb:mod} and the bound on unmarked mass. Among
survivors their common columns are exactly the column caps. After omitting
those columns any row sharing a surviving neighbor with each of \(s,t\) must
be a cap by the five-site argument of Section~\ref{orb:mod}.

If there are no row caps use only the filter \(C\). Otherwise at each end
choose a surviving marked rim flank as the singleton when possible, and use
the unmarked side otherwise. Impose adjacency to all surviving \textbf{marked
row caps}. On each side at most two of them suffice to give the same
restriction on the raw candidates. A minimal generating family of at least
three gives witnesses missing just one member each and thus a six-cycle. On
an unmarked side all three witness columns are in the raw unmarked graph and
the three marks are retained, contradicting redundancy. For a chosen
singleton the flank already passes. Both sets contain an actual surviving
flank, and redundancy ensures the raw test with singleton choices passed.

The first unbought selected sample on each side sees all surviving unmarked
row caps. Each earlier removed sample was bought, so the two actual flanks
still certify their eligibility throughout that side's procedure. The sample
sees all the marked caps by construction. Conversely any surviving row common
to the two samples is a row cap by the five-site argument. Thus the filter
from \(s,t\) and these two samples omits \textbf{exactly} the caps on the
survivor. In particular it misses the entire rim.

\emph{Projecting the hole.}
Every component of the surviving unnamed graph outside this filter has weight
at most \(0.01\). Lemma~\ref{orb:arc} bounds the circular displacement
between any two of its rim contacts by \(8+\eta\). This is therefore true for
every torso edge between named rim points, including direct ones. Consecutive
named points in circular order give a closed walk in the torso, with each
forward arc of length at most \(\eta+0.01\). Assign each directed edge among
these points its shorter signed circular displacement. On this walk the sum
is \(W\). On every closed walk it is a multiple of \(W\). Splitting at
repeated vertices and along chords writes the walk as backtracks and induced
cycles on the same positions, without changing the total signed sum. Every
piece of at most four steps has displacement zero since \(4(8+\eta)<W\). Thus
some induced cycle has length at least five. Further named points only
subdivide the same argument. \end{proof}
The torso size bound is useful only after we have a polynomial pool of names
in which to confine purchases. This is supplied by
Theorem~\ref{orb:filtered}, using exact preservation in both directions.
\section{Exact transit replacement under a group of symmetries}\label{orbp:3}\hypertarget{orbch3}{}
\medskip

The first price comparison concerns a single host graph.
Fix its terminals, but leave open which of them must be
connected. We seek one set of potential deletions that
works for every admissible answer to those questions.

\subsection{The symmetry rule}
Let $\Gamma$ be a group of automorphisms given by generators,
and let $d$ bound the sizes of its vertex orbits. The price
of a set $X$ is $w(X)=\sum_{v\in X}w(v)$, where $w$ is rational,
constant on each orbit, and $w(v)\ge1/d$. Taking
$w(v)=1/|\Gamma v|$ charges one per orbit of an invariant
set. Later we pass to a subgroup but keep the old weights.

The common host $H$ has private vertices \(F\) and exterior vertices \(T\), both
invariant. Write \(t=|T|\). Assume the private graph is CB. For two distinct
exterior vertices, a positive transit means a direct edge or a path with
every internal vertex in the surviving private set. No other exterior vertex
can be internal. Only private vertices can be bought here. Fix integer price
bound \(k\) and position bound \(b=dk\), capped by the vertex count when
needed.

\begin{theorem}[An invariant set for a common host]\label{orb:host}
There is a deterministic polynomial-time invariant pool of
\((b+d+t+1)^{O(1)}\) private positions with the following property. Take an
invariant held set \(J\subseteq T\) such that \(F\) plus any at most four of
its members induces a CB graph. For every invariant private purchase \(X\) of
weight at most \(k\), the pool contains an invariant purchase of weight at
most \(w(X)\) with exactly the same positive and negative transits on \(J\).
\end{theorem}

There is no compatibility assumption on all of \(T\) together. Both \(J\) and
\(X\) are unknown during construction. A terminal pair consists of two actual
positions, possibly
in the same orbit. Write $\Theta_J(X)$ for the set of
unordered pairs in $J$ with a transit after $X$. The
conclusion for the computed pool $P^\star$ is
\[
     \exists Y\subseteq P^\star:\quad
       \Gamma Y=Y,\quad w(Y)\le w(X),\quad
                          \Theta_J(Y)=\Theta_J(X).
\]
We must preserve $\Theta_J$ exactly. Merely keeping all
disconnected pairs disconnected could remove a chord from
a torso cycle.

The idea is to choose one minimum-price \textbf{union of translates} in a run
of separators. It is not enough to minimize a separator and then duplicate
it. A different separator of the same size can meet fewer orbits. For example
at two consecutive levels of a chain of complete joins, one level may be one
swapped pair and the other two fixed points. Buying the levels costs one and
two respectively.

\subsection{Minimal separators of a CB graph}
For an initially connected nonadjacent pair \(a,b'\) an inclusion-minimal
separator \(S\) avoids the ends. Write \(C(S),D(S)\) for their respective
components after removing \(S\). Both components are full, meaning each
separator member has a neighbor in each. Indeed, restoring one separator
member allows a path using that member. Conversely fullness of the two end
components proves minimality.

\begin{lemma}[Two witnesses for a separator shore]\label{orb:biclique}
In a CB graph every minimal separator induces a biclique, allowing an empty
shore. Each full component contains a common neighbor of each nonempty shore
of the separator.
\end{lemma}

\begin{proof}
For nonadjacent separator members take shortest paths between them with
interiors in two distinct full components. The two paths give an induced
cycle, so both have length two. Thus members on opposite shores are adjacent.
For members of one shore this proves pairwise common neighbors in each full
component. A smallest family of size at least three lacking a common neighbor
within that component would have one witness missing just each member. Three
members with their three witnesses give a hole. The singleton case follows
from fullness. \end{proof}
Two witnesses of the same shore from different full components have common
neighborhood \textbf{exactly} the opposite separator shore. A further
neighbor off the separator would join the components. Try each pair of
witnesses or the empty set for each shore, then test minimality. This lists
all minimal separators in polynomial time.

If a minimal separator \(S\) of size at most \(b\) meets two components of
the graph minus a set \(U\), then all of \(S-U\) is on one shore by the
biclique property. Two witnesses in different full components seeing all of
that separator shore must both be in \(U\), since each joins the split
members. Hence $S$ is contained in
\begin{equation}\label{orb:crossbound}
          E_b(U)=U\cup
        \bigcup_{\substack{x,y\in U,\ x\ne y\\|N(x)\cap N(y)|\le b}}
                             (N(x)\cap N(y)).
\end{equation}
This costs at most \(|U|+b|U|^2\) vertices.

\subsection{Chains}
Order the minimal separators of the same pair by
$S\preceq R$ if $C(S)\subseteq C(R)$. The
order is antisymmetric since \(S\) is the neighborhood of this component. If
\(C(S)\subseteq C(R)\) then

\[
     S\subseteq C(R)\cup R,\qquad D(R)\subseteq D(S),\qquad
                      R\subseteq D(S)\cup S .
\]
The first follows by fullness. The second follows since \(D(R)\) is
connected, contains the second end and avoids \(S\). Every member of \(R-S\)
touches \(D(R)\), giving the third. In particular, membership in the separators of a chain
is consecutive. Indeed for $L\preceq S\preceq R$ we have
\[
        L\cap R\subseteq S,\qquad
        S\setminus(L\cup R)\subseteq D(L)\cap C(R).
\]
A vertex of $L\cap R$ has a neighbor in $C(L)\subseteq C(S)$
and lies outside $C(R)$, hence belongs to $S$. The second
inclusion follows from the chain relations.

Two incomparable separators cross, in the sense that
each meets at least two components of the graph minus the
other. Each source component must meet the other
separator, or it would be included in the other source component. If all of
\(R-S\) lay in \(C(S)\), then \(D(S)\subseteq D(R)\), so every member of
\(S-R\) would lie in \(D(R)\) by fullness. This contradicts \(C(R)\) meeting
\(S\). Thus \(R\) meets two components after removing \(S\), and conversely.
When \(R-S\) consists of rows, the witnesses for that separator shore lie in
\(S-R\) and are columns. All of \(S-R\) must then be columns by the reverse
crossing. The row parts are strictly nested one way, and the column parts
strictly the other. Consequently any antichain of separators of size at most
\(b\) has distinct row sizes, hence size at most \(b+1\). Use the finite
poset chain partition theorem, implemented by matching on two copies of the
ordered set, to form at most \(b+1\) chains. The ordering of the two ends is
arbitrary and can be fixed independently per pair.

\subsection{Runs and their signatures}
For each exterior pair \(i\) with compatible host \(H_i=H[F\cup i]\), no
direct edge and a positive initial transit, form the chains through size
\(b\) just described. A cut always consists of private sites. For an exterior
pair \(j\) let \(f_j(Z)\) record a transit with private interior in \(F\cap
Z\), using the original edges. This predicate is monotone in \(Z\). Split a
chain into runs where every \(f_j(C(S)), f_j(D(S))\) is constant. Include all
exterior pairs in these flags. For fixed $j$ the pair of bits
\[
                       \bigl(f_j(C(S)),f_j(D(S))\bigr)
\]
has nondecreasing first coordinate and nonincreasing
second coordinate. Hence each chain has at most
$1+2\binom{t}{2}$ runs.

For each run with first and last separators \(L,R\), place both in a public
set \(P\). Also include the private portion of~\eqref{orb:crossbound} in each
compatible joint host \(H[F\cup i\cup j]\) at size \(b+2\) and with
\(U=L\cup(j-i)\) or \(U=R\cup(j-i)\). Take the union over the runs and close
this whole set under \(\Gamma\). This is polynomial in \(b+d+t+1\). No tie in
the chain partition must respect the symmetry.

Define the \emph{signature} of a cut $S$ by
\[
                  \Sigma(S)=\Theta_T(\varnothing)-\Theta_T(S).
\]
For a particular held set $J$ we use the restricted signature
$\Sigma(S)\cap\binom J2$. The following two facts are the exchange mechanism.

\begin{lemma}[What a run preserves]\label{orb:signature}
In a run all signatures agree. For cuts $S,Q$ of size at
most $b$ in the enumerations for pairs $i,j$, respectively,
\[
  (S\cap Q)\setminus P\ne\emptyset,\quad H[F\cup i\cup j]\text{ CB}
                          \quad\Longrightarrow\quad \Sigma(Q)\subseteq\Sigma(S).
\]
\end{lemma}

\begin{proof}
We first describe transits surviving \(S\). A nondirect one has its connected
private interior in a single component of \(H_i-S\). In \(C(S)\) or \(D(S)\)
the flags supply a route using \(C(L)\) or \(D(R)\) respectively. These two
sets avoid every separator of the run.

Consider a third component \(Z\). It avoids \(R-S\), which lies in \(D(S)\).
If it touches \(S-R\), it is absorbed in \(C(R)\) since \(S-R\subseteq
C(R)\). The flags again supply a route in \(C(L)\). Otherwise \(Z\) is also a
component after \(R\). Applying the analogous test toward \(L\) either
supplies a route in \(D(R)\) or leaves \(Z\) a component there too. In the
latter case its neighbors all lie in \(L\cap R\), and \(Z\) itself avoids
every intermediate separator. For example it lies off \(C(R)\) and avoids
\(R\), so cannot contain a member of an earlier separator. This proves the
signature assertion.

\step{A common vertex outside the public set}
Let \(v\in(S\cap Q)-P\). Then \(v\in D(L)\cap C(R)\). Extend \(Q\) to a
minimal separator of its generating pair in the joint host using
\(Q\cup(i-j)\) as an initial separator. All original members of \(Q\) must
remain, by minimality in the smaller host. If \(Q\) met \(C(L)\) or one of
the persistent third components, this extension would cross components after
removing \(L\cup(j-i)\). The witness \(v\) would then be public
by~\eqref{orb:crossbound}. Similarly it cannot meet \(D(R)\). Every pair
surviving \(S\) therefore has a transit avoiding \(Q\), proving the
implication. \end{proof}
On held compatible pairs the intersection implication holds in both
directions. This applies also to a translated cut, whether or not it was
selected as a winner. Indeed it is still an enumerated minimal separator in
its translated host. This observation handles chain orders that change on
translation.

\subsection{Paying for an orbit of signatures}
\begin{proof}[Proof of Theorem~\ref{orb:host}]
\emph{Construction.}
Subdivide each run further by \(S\cap P\). Interval occurrence gives at most \(2|P|+1\) consecutive subdivisions per run. For each subdivision $\mathcal D$ choose
\[
       S_{\mathcal D}\in\arg\min_{S\in\mathcal D}
                              w\bigl(\Gamma(S\setminus P)\bigr).
\]
Store its entire orbit union in the pool, together with \(P\). For every such
calculation one can just traverse the vertex orbits, without generating the
group. All bounds are polynomial.

\emph{Coverage and price.}
Fix $X,J$ as in the statement. For the proof take \textbf{all}
size-at-most-\(b\) minimal cuts inside \(X\) of the held pairs whose initial
transits were lost. Restrict their signatures to held pairs. The positive
weight lower bound ensures \(|X|\le b\). Every lost pair is covered by one of
these signatures. Keep the distinct inclusion-maximal restricted signatures.
This collection is invariant and still covers all losses. If two of its
distinct signatures had generators sharing a vertex outside \(P\),
Lemma~\ref{orb:signature} in both directions would give equality.

Take one generating cut \(S\) for one signature in each orbit of this
collection. The sets \(\Gamma(S-P)\) are therefore disjoint across the chosen
orbits, and all are contained in \(X-P\). Within one orbit they may overlap
arbitrarily, including when the signature is fixed but its generators move.
Replace \(S\) by the winner in its own subdivision and buy all translates of
that winner. Also buy \(X\cap P\). The public part of every translated winner
was already paid by invariance of \(P,X\). Its nonpublic orbit costs no more
than the corresponding old orbit by a single minimization.
With $\mathcal A$ the set of chosen old generators and
$\mathcal D(S)$ their subdivisions, this proves
\[
 \begin{aligned}
 Y&=(X\cap P)\cup\bigcup_{S\in\mathcal A}\Gamma S_{\mathcal D(S)},\\
 w(Y)&\le w(X\cap P)+\sum_{S\in\mathcal A}
                      w(\Gamma(S\setminus P))\le w(X).
 \end{aligned}
\]
The bound uses disjointness only across distinct orbits
of restricted signatures.

 \emph{Preserving the positive answers.}
The signatures ensure that every lost transit stays absent.
If a transit present after $X$ is now lost, take a minimal cut \(Q\) of that
pair inside the new purchase. It has at most \(b\) members by the weight
bound. It cannot be entirely public. Thus it shares a nonpublic member with a
translated winner. By Lemma~\ref{orb:signature} that single winner image
already kills the pair, so the corresponding translate of the old generating
cut also killed it. That translate lay in \(X\), a contradiction. \end{proof}
We will need this last implication again after trimming
purchases in the filtered graphs.
\section{Pricing an orbit of overlapping filtered regions}\label{orbp:4}\hypertarget{orbch4}{}
\medskip

Different filters can use overlapping parts of the same
private graph. We show that the \emph{old purchases} needed
by different regions can be made disjoint. This is the
step that lets us pay for each orbit once when applying
the common-host result, Theorem~\ref{orb:host}.

\subsection{Different filters, one payment}
Let \(H\) be a bipartite graph with fixed shores. The private vertices \(F\)
induce a CB graph, and \(T\) consists of the remaining named vertices. Let
\(\Gamma\) be a group of automorphisms preserving \(F\) and \(T\) setwise,
given by generators. Each generator respects the two shores as a pair,
possibly exchanging them. Orbits have size at most \(d\). Use invariant
positive rational weights at least \(1/d\), a weight budget \(k\) and a cap
\(b=dk\) on positions, as in the common-host theorem.

There are \(m\) queries. Query \(i\) has distinct named ends \(a_i,b_i\). It
omits a set \(U_i\) of private vertices. On each shore this is either empty
or the common neighbors there of one or two named generators on the opposite
shore, restricted to \(F\). Refer to the corresponding untruncated common
neighborhood as the filter on that shore. Neither end may belong to its
filter. A query asks whether its ends are connected, after purchases, in

\[
                       H_i=H[(F-U_i)\cup\{a_i,b_i\}].
\]
Keep all the original incidences in this expression.
We say that query $i$ is \emph{positive} under $X$ if $a_i$
and $b_i$ are connected in $H_i-X$, and \emph{negative}
otherwise. Query families are closed under the action, with
generators and ends moved too.

\begin{theorem}[Simultaneous filtered transits]\label{orb:filtered}
A deterministic polynomial construction gives an invariant pool of
\((k+d+m+|T|+1)^{O(1)}\) private positions with the following property.
Suppose \(J\subseteq T\) is invariant and \(F\) together with every
at-most-sixteen members of \(J\) induces a CB graph. Use the queries with all
ends and generators in \(J\), or any invariant subfamily of them. For every
invariant \(X\subseteq F\) of weight at most \(k\) the pool contains an
invariant purchase of no greater weight preserving every such answer exactly.
\end{theorem}

Write $q_i(X)$ for the indicator of a positive answer to
query $i$ under $X$. If $\mathcal I$ is the chosen active
subfamily, a replacement $Y$ must satisfy
\[
       \Gamma Y=Y,\qquad w(Y)\le w(X),\qquad
                           q_i(Y)=q_i(X)\quad(i\in\mathcal I).
\]
The proof compares negative answers first. It will use
the same assertion about shared purchases a second time
to ensure that a positive answer cannot be lost.

The vertices of the pool are physical positions. At unit price per orbit the
weights are reciprocals of the original orbit sizes. No predicate for
choosing \(J\) is required.

\subsection{The first public set and its regions}
We can ignore a query that already has a direct edge or no path, and skip any
query whose own endpoints and generators fail the raw CB test with \(F\).
Keep all ties deterministic. Later we will explicitly close the choices under
the action.

A CB graph stays CB on adjoining a new vertex whose neighborhood is the
intersection of neighborhoods of vertices on one shore. Indeed a new hole
gives an induced path of length at least four between two common neighbors.
Each generator sees both ends, cannot occur on the path by inducedness and
must see every position of their parity. A gap would close a hole. The new
vertex would consequently have a chord. We may use such a virtual vertex even
if a generator is an endpoint of the query.

For each remaining \(H_i\) enumerate all minimal separators of its ends
through size \(b\). Form at most \(b+1\) chains ordered by inclusion of the
first end's component \(C(S)\), with \(D(S)\) the other end's component. For
each other filter shore make two flags. They say whether the untruncated
filter meets \(C(S)\) and whether it meets \(D(S)\). Include flags from the
same query as well. Along a chain the first is nondecreasing, the second
nonincreasing. Split into runs of constant flags, with \(O(m+1)\) per chain.
Put the first and last separators of each run in \(A\), then close \(A\)
under \(\Gamma\). Its order is \(O(d(m+1)^2(b+1)^2)\).

For query \(i\) call the components on \(F-U_i-A\) its regions. For \(v\in
S-A\) and first and last cuts \(L,R\) of its run the entire region of \(v\)
is in \(D(L)\cap C(R)\). Indeed \(v\) is in this intersection by the chain
relations. The region avoids the two boundary cuts and is connected.

\begin{lemma}[A filter meeting a region]\label{orb:ports}\label{cbkernel:lem:bridge}
Let $i,j$ be active queries with all their ends and generators
in a set $J$ as in Theorem~\ref{orb:filtered}.
For a separator $S$ of query $i$ in one of the above runs
and $v\in S-A$, suppose the region of $v$ meets the column filter of \(j\).
Every column of \(S\) belongs to that filter. There are two columns \(p,q\)
of the filter in different full end components of \(H_i-S\) such that

\[
                         S_{\rm row}=N_{H_i}(p)\cap N_{H_i}(q).
\]
The transposed assertion holds as well.
\end{lemma}
\begin{proof}
Adjoin the virtual row \(g\) for the column filter of \(j\) to \(H_i\). Do
this by first restoring its actual generators to the unfiltered raw small
host, adjoining the row, then restricting. This enlarged graph is CB by
compatibility and intersection extension. Its new vertex sees a point in
\(D(L)\cap C(R)\), so both constant flags are one throughout the run.
Indeed the column in the region lies in $D(L)$, giving
the second flag at $L$, and in $C(R)$, giving the first
at $R$. Thus $g$ sees both $C(S)$ and $D(S)$. Thus \(S\cup\{g\}\) is a minimal separator of the ends.
Restoring \(g\) reconnects the ends and each old cut member was already
necessary. The biclique assertion and the two full-component witnesses for
the row shore give the claims. In particular both witnesses see \(g\).
\end{proof}
Add to a larger public set \(P\supseteq A\) all members of every enumerated
cut meeting more than one of its query's regions off \(A\). By the crossing
bound~\eqref{orb:crossbound} of the common-host proof on \(H_i\) with
\(U=A\cap V(H_i)\) enlarged by the two ends, this adds only a polynomial
number of vertices. Every cut with a nonpublic member now has all its members
off \(A\) in a unique region. Call this region its home.

Only polynomially many regions need later prices, even when \(|F|\) is
arbitrarily large. In a chain \(S\cap A\) has at most \(2|A|+1\)
possibilities. Fix such an intersection \(B\). If some minimal cut with that
intersection strictly contains \(B\), fix any path between the ends in
\(H_i-B\). A cut with a home must hit this path in that home. Splitting the
path at \(A\) gives at most \(|A|+1\) possible homes. Thus across all queries
there are at most

\[
                m(b+1)(2|A|+1)(|A|+1)
\]
different regions to price. Enumerating cuts and recording the distinct sets
suffices. Include their translates. In fact the list of possible homes is
invariant if obtained from all cuts and the invariant \(A\) without removing
any one-region option on account of later public sites.

\subsection{Additional public sites}
For each query \(j\) and each of its nonempty filter shores, say columns,
take the ordinary columns in that filter as ports. Start a forest of
computations with its regions as nodes. At a node \(Z\) with ports touching
it, choose a row \(z\in Z\) seeing every such port. Indeed the graph on
\(Z\), those ports and their virtual generator is CB by intersection
extension. The ports separate the virtual vertex from \(Z\), forming a
minimal separator with two full components. The common neighbor inside \(Z\)
exists by Lemma~\ref{orb:biclique} and is found by inspection. With no
incident port stop the branch. Otherwise the connected components of \(Z-z\)
are its children. Perform \(b+1\) levels, including the roots.

Say a pair of distinct names in \(A\cup T\) supports a node if each has a
neighbor in it. At a given level in this forest, for every pair supporting at
most \(b\) nodes, put all those nodes' chosen vertices into \(P\). The nodes
of a level are disjoint. The count added per forest is at most
\((b+1)b\binom{|A|+|T|}{2}\). Do this in both directions and close the final
\(P\) under the action. One uses the same fixed regions throughout. Taking
additional public vertices does not change their definition.

\subsection{Where shared purchases occur}
\begin{lemma}[One home for a shared purchase]\label{orb:home}\label{cbkernel:lem:ownership}
Fix a set \(X\subseteq F\) of size at most \(b\), not necessarily invariant,
and put \(X_0=X\cap P\). Let $i,j$ be active queries as in
Lemma~\ref{orb:ports}. For $\ell\in\{i,j\}$ suppose
$T_\ell\subseteq X\setminus P$ is a nonempty minimal
separator of its ends in $H_\ell-X_0$. If $T_i$ and $T_j$ share a vertex,
their homes are equal as vertex sets.
\end{lemma}

\begin{proof}
Lift \(T_i\) to a minimal separator \(S_i\) of the raw \(H_i\) inside
\(X_0\cup T_i\), ignoring positions absent in that host. All members of
\(T_i\) are needed by minimality after \(X_0\), so \(S_i-P=T_i\). Its home
\(K_i\) is the region containing \(T_i\), independent of which lift was
chosen. Do likewise for \(j\). Take a common \(v\), a row by symmetry.

The region \(K_i\) cannot meet the row filter of \(j\), since then
Lemma~\ref{orb:ports} would put \(v\) in that filter. Likewise \(K_j\) misses
the row filter of \(i\). Suppose \(K_i\) meets the column filter of \(j\).
The two columns \(p,q\) from Lemma~\ref{orb:ports} are ordinary positions.
Indeed \(v\in D(L)\cap C(R)\) has no edge to either end of \(H_i\), so
neither witness is an end. They are ports of the column forest for \(j\).
Every row of \(K_j\) seeing both lies in \(S_i\) by the formula of
Lemma~\ref{orb:ports}, since all those rows are present in \(H_i\). In
particular these rows were bought in \(X\).

Restoring \(v\) alone in \(H_j-X_0-T_j\) gives a simple path between the
ends. Let \(\alpha,\beta\) be the nearest names in \(A\cup T\) on either side
of \(v\) on this path. They are distinct and the open subpath between them is
in \(K_j\). The two names are disconnected before restoring $v$.
Otherwise substitute a connection for the open subpath
to reconnect the two ends without $v$. At each level at most
\(b\) nodes of the indicated forest can support both. More would give too
many disjoint private interiors between them for \(X_0\cup T_j\) to separate
them.

Follow \(K_j\) down this forest along \(v\). The open subpath remains inside
the current node initially. Both ports meet it at \(v\). Its chosen row is
public by the support count and was bought in \(X\) since it sees both ports.
It is therefore in \(X_0\), cannot be \(v\), and does not occur anywhere on
the displayed path. The whole open subpath continues inside a single child.
Repeating at \(b+1\) levels would find \(b+1\) distinct buyers. This is
impossible.

Thus each of \(K_i,K_j\) misses the other query's entire filter. Each is
connected on the other region ground and meets the other at \(v\). Mutual
containment proves equality. \end{proof}
\subsection{The orbit calculation}\label{orb:calc}
\begin{proof}[Proof of Theorem~\ref{orb:filtered}]
\emph{Constructing the candidate set.}
For each home \(K\) use the common-host theorem on the private graph \(K-P\)
with exterior names \(P\cup T\) and the original adjacencies. Use the
stabilizer \(\Gamma_K\), the permutations in \(\Gamma\) sending \(K\) to
itself. The weights remain those of the full action. The local theorem needs
only that they be invariant and at least \(1/d\). For a reference $X$ let $X_0=X\cap P$. The held
names for this application are $(P\setminus X_0)\cup J$. Compatibility for their small tuples holds since members
of \(P\) were private and members of \(J\) satisfy the raw hypothesis. Work
at one representative per orbit of regions and include all translates of its
pool, together with all of \(P\).

This operation is polynomial even if the group has exponential order. Compute
orbits of regions by following the generators and their inverses on the
polynomial list of possible homes. Save one transporting group element as a
permutation for each reached region. For a representative \(K\), let
\(\pi_B\) take it to \(B\), taking \(\pi_K\) to be the identity. A generating
list for the stabilizer consists of
\[
                  \pi_{gB}^{-1}g\pi_B
       \qquad(B\in\Gamma K,\ g\text{ an input generator or inverse}).
\] These permutations fix
\(K\) setwise, and multiplying along a generator walk back to \(K\)
telescopes to its group element. No enumeration of all images of an arbitrary
purchase set is required.

\emph{Assigning the negative answers.}
Fix this reference $X$. For each active
negative query not already disconnected by \(X_0\), take \textbf{all} its
nonempty minimal residual separators in \(X-P\). Group them by home \(K\).
Write \(Y_K\) for their union within that group and assign to \(K\) every
query represented there. A query may be assigned several times. The unions
for distinct homes are pairwise disjoint by Lemma~\ref{orb:home}.
Explicitly, with $\mathcal S_i(X)$ the minimal residual cuts
of $i$ contained in $X\setminus P$, write $K(T_i)$ for
their home and use
\[
     Y_K=\bigcup_{i\in\mathcal I}
               \ \bigcup_{\substack{T_i\in\mathcal S_i(X)\\ K(T_i)=K}}T_i,
       \qquad \sum_K w(Y_K)\le w(X\setminus P).
\]
Only initially connected pairs that lose their connection
after the remaining private purchases enter $\mathcal S_i(X)$.
Thus every $T_i$ in these families is nonempty. This
family, with the assignments, is equivariant, so \(Y_K\) is invariant under
\(\Gamma_K\). None of these choices using \(X\) is made by the pool
algorithm.

\emph{Replacing purchases.}
For each used representative \(K\) replace \(Y_K\) by a no-more-expensive
invariant subset of its local pool preserving all local transits. With
\(X_0\) fixed and just this one group paid, its assigned negatives are
preserved. Indeed \(K\) is a region of every assigned query. The query omits
no site of \(K\) by its filter. Every exterior neighbor available in that
query is in \(A\) or is a query end. Cutting a path into segments at the
surviving public names, including those within \(K\), shows that the transits
in \(K-P\) determine its contribution exactly.

Trim the local replacement by whole stabilizer orbits to an inclusion-minimal
invariant subset \(Y'_K\) still preserving its assigned negatives with
\(X_0\) fixed. Translate it to the other homes in its orbit. This is
well-defined by stabilizer invariance. Then

\[
 Y=X_0\cup\bigcup_K Y'_K,\qquad
 w(Y)\le w(X_0)+\sum_K w(Y'_K)\le w(X_0)+\sum_K w(Y_K)\le w(X).
\]
This uses disjointness of the old unions. New overlaps would only help this
inequality. The set \(Y\) is invariant, of size at most \(b\), with the same
public purchases. All negatives are preserved.

\step{A second use of ownership}
Suppose a formerly positive query \(j\) is now negative. It has a nonempty
minimal residual separator \(T_j\) in \(Y-P\) after \(X_0\). Fix \(v\in T_j\)
bought by group \(K\). By minimal invariant trimming, restoring the
\textbf{whole stabilizer orbit} of \(v\) in \(Y'_K\) reconnects some assigned
query \(i\). Every minimal residual separator of \(i\) in \(Y'_K\) must
therefore meet that orbit. Take one and move a member of the intersection to
\(v\) by a permutation in \(\Gamma_K\). This gives a minimal residual
separator containing \(v\) for a possibly different assigned query, still in
\(Y'_K\), since the assigned family and that purchase are stabilizer
invariant. Its home is \(K\).

Apply Lemma~\ref{orb:home} now with the \textbf{new} purchase \(Y\). Both
residual separators are minimal in their hosts minus \(X_0\), and lie inside
\(Y-P\). Thus \(K\) is the home of \(T_j\). Repeating for every member of
\(T_j\) shows that this single group's purchase alone disconnects \(j\) with
\(X_0\). But \(j\) was positive under \(X_0\cup Y_K\subseteq X\) and the
identical region \(K\) was a region for \(j\) as well. Exact transit
preservation in that group keeps it positive, and trimming only restores
vertices. This is a contradiction.
\end{proof}
One cannot justify this step by merely asserting that each copy on a
purchased orbit is individually indispensable for the same query. The witness
may change under the stabilizer, even for two copies.

\paragraph{Where the group enters.}
\begin{enumerate}
\item In Section~\ref{orbp:3} the public positions are closed under the
action \emph{before} refining the separator runs. The charge is for images
outside that public set.
\item Section~\ref{orbp:4}'s first ownership argument concerns the old purchase. Only the corresponding private costs are disjoint. The local regions may overlap.
\item For a supposed lost positive transit, the second ownership argument
uses the \emph{new} purchase. A witness to the necessity of one copy may be a
different query in its orbit.
\end{enumerate}

\section{The ordinary vertex prices}\label{cbkernel:ordinary}

\begin{lemma}[A modulator on an arbitrary input]\label{cbkernel:lem:mod}
In polynomial time one can reject correctly or find
$O((k+1)^4)$ vertices whose deletion makes $G$ CB.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{orb:apx} at bound $b=2k$ to the open double
cover and project its output to the corresponding original
vertices. Removing both copies of each projected vertex
leaves an induced subgraph of the repaired cover. Conversely
a solution of size at most $k$ removes at most $2k$ positions
in~\eqref{cbkernel:cover}. Thus rejection is sound.
\end{proof}

\paragraph{Unit prices without invariance.}
We state explicitly the form of the two transit results
needed after projection to a component of the original graph.
There may be incompatible choices among the exterior names.

\begin{lemma}[A common graph]\label{cbkernel:lem:one}
Let $F$ be CB, with $t$ exterior names $T$ and arbitrary
incidences to $F$. A polynomial-time construction gives a
pool of $(t+k+1)^{O(1)}$ private vertices. For any choice
$J\subseteq T$ for which every extension of $F$ by at most
four members of $J$ is CB and any $X\subseteq F$ of size
at most $k$, some purchase of at most $|X|$ vertices in the
pool gives exactly the same transits on $J$.
\end{lemma}
\begin{proof}
Use Theorem~\ref{orb:host} with the identity group and
unit weights. Each set is invariant and $b=k$.
\end{proof}

For the next assertion let $F$ be connected with a fixed
bipartition. There are $m$ queries with distinct named
ends $a_i,b_i$ and a filter $U_i$ as in Section~\ref{orbp:4}.
The answer on private purchase $X$ is
\[
   q_i(X)=[a_i,b_i\text{ are connected in }
               G[(V(F)\setminus(U_i\cup X))\cup\{a_i,b_i\}]].
\]
We allow arbitrary incidences on the full exterior set $T$.
A family $I$ of active queries is compatible if all sets of
at most sixteen of its ends and generators extend $F$ to a
CB graph. The test is on the original incidences among names.
Only queries whose ends survive their filters are used.

\begin{theorem}[Joint pool]\label{cbkernel:thm:joint}
In deterministic polynomial time we can construct a set
$P\subseteq V(F)$ of size $(k+|T|+m+1)^{O(1)}$ satisfying
\[
 \begin{gathered}
    \forall I\text{ compatible},\quad
    \forall X\subseteq V(F),\ |X|\le k,\quad
      \exists Y\subseteq P,\quad |Y|\le |X|,\\
                     q_i(Y)=q_i(X)\quad(i\in I).
 \end{gathered}
\]
\end{theorem}
\begin{proof}
When the host is bipartite with specified shores, take the
identity action and unit weights in Theorem~\ref{orb:filtered}.
Its compatibility assumption is exactly the one on the set
of names used by $I$. We justify reducing to this case even
if different possible exterior assignments are incompatible.

Discard queries whose own names fail the extension test.
Directly adjacent ends give a constant answer. Without
a direct edge, an end having no contact in $F$ gives a
constant negative answer. A generator without a contact
makes its entire shore omission empty. Forget this part
of the filter. The remaining names all have contacts in $F$.
Since $F$ is connected, each such name has a forced shore
relative to the fixed bipartition of $F$, determined by
any one of its neighbors. An individually feasible name
has all contacts on the opposite shore. Drop edges between
names assigned the same shore. No such edge can have both
ends in the names of a compatible family, since those two
names alone would give a nonbipartite extension of $F$.
Thus the resulting fixed bipartite host agrees on all
queries and all extensions needed for the intended family.
The pool above works. All operations precede the choice of $I$.
\end{proof}

At unit prices the first public set in Section~\ref{orbp:4}
satisfies $|A|=O((m+1)^2(k+1)^2)$. The crossing bound
adds $O(m(|A|+2)^2(k+1))$ positions, and the forests add
$O(m(k+1)^2(|A|+t+1)^2)$, where $t=|T|$. There are at most
$m(k+1)(2|A|+1)(|A|+1)$ regions to price. Each uses one
polynomial-size common-host pool.

\subsection{Using the action on the two shores}

\begin{lemma}[One pool for every trace on the marks]\label{orb:pool}
Let $H$ be bipartite with fixed shores and let a group
$\Gamma$ given by generators preserve the shores as a pair.
Write $d$ for the maximum orbit size, or one for the empty graph. Given an orbit budget
$k$ and an invariant set $D$ of positions, one can in
deterministic polynomial time reject correctly or compute an
invariant set $P^\star\supseteq D$ of size
$(k+d+|D|+1)^{O(1)}$. For every invariant deletion $X$ of at
most $k$ orbits making $H-X$ CB, an invariant deletion
$Y\subseteq P^\star$ of at most as many orbits makes $H-Y$
CB and satisfies $X\cap D=Y\cap D$.
\end{lemma}
\begin{proof}
Use Section~\ref{orbp:2} with cap $b=\min\{dk,|V(H)|\}$ on
positions. Enlarge the marks $M$ by $D$ before constructing
the invariant named set $T$. This is safe by the redundancy
property. Let $F=V(H)\setminus T$. On each original component
take all the filters of Section~\ref{orb:wit}. For each filter
and each pair of named ends not omitted by it use the query
of Section~\ref{orbp:4}. There are at most
$O((|T|+1)^6)$ queries because two ends and at most four
generators suffice. A pair in another component is tested
there by the empty filter, and names in different components
are always disconnected. The query family is invariant. The
empty filter is included.

Apply Theorem~\ref{orb:filtered} with
$w(v)=1/|\Gamma v|$ and let $P$ be its pool. Output
$P^\star=T\cup P$. For coverage take $J=T\setminus X$.
The original clauses hold since $H-X$ is CB. For any
$Z\subseteq J$ with $|Z|\le16$ the graph $H[F\cup Z]$
is CB by the $240$-mark guarantee, since every vertex of
$Z\setminus M$ was present in the raw graph off $M$.
Retain precisely the queries with all generators and ends
in $J$. The filtered theorem applied to $X\cap F$ gives
$Y_F\subseteq P$ preserving all these answers and
\[
      Y=(X\cap T)\cup Y_F,\qquad
      w(Y)=w(X\cap T)+w(Y_F)\le w(X).
\]
The price is the number of orbits for each invariant
purchase. All clauses and guards retain their values and
every active torso retains its entire edge set. By
Lemma~\ref{orb:torso}, $H-Y$ is CB. Since $D\subseteq T$,
all observations agree.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cbkernel:thm:main}]
In the open double cover set $\tau(v_L)=v_R$ and
$\tau(v_R)=v_L$. The edge $u_Lv_R$ maps to $v_Lu_R$,
so $\tau$ is an automorphism interchanging the two shores.
Apply Lemma~\ref{orb:pool} to $\Gamma=\langle\tau\rangle$
with no designated positions. Its orbits are precisely the
pairs of positions of original vertices. Put
\[
                 A^\star=\{v:v_L\in P^\star\}.
\]
The equivalence~\eqref{cbkernel:cover} holds for each such
choice, and orbit prices are the original prices, so the
lemma gives the desired domain.

More generally, to preserve a set $D_0$ of original decisions
use $D=\{v_L,v_R:v\in D_0\}$ in the lemma. The same proof
then gives a domain of size $(k+|D_0|+1)^{O(1)}$ preserving
every affordable trace. Section~\ref{chap:orbits} uses exactly the same
involution on the closed-neighborhood matrix.
\end{proof}

\subsection{Why one shared deletion matters}
Take four paths of twelve edges extending west, east, north and south from a
single ordinary row \(v\). Attach a named leaf to the outer end of each path.
Write \(c_W,c_E,c_N\) for the columns next to \(v\) on three of the arms. Add
four ordinary rows \(d_1,\ldots,d_4\), each adjacent exactly to
\(c_W,c_E,c_N\). Add two named rows \(g,h\), each seeing every ordinary
column on the horizontal arms and no other vertex.

The central rows and the three indicated columns form a biclique. Without
\(g,h\), the remaining arm segments attach at articulation vertices. Any
induced path between horizontal columns passes between \(c_W,c_E\) by a
single central row if it crosses the junction. Consequently all its column
positions are horizontal, and adjoining \(g\) preserves CB. The second guard
is a false twin. Consider the horizontal transit in the raw graph and the
vertical transit with \(N(g)\cap N(h)\) omitted. Buying all five central rows
gives a minimal horizontal cut. In the vertical view each \(d_i\) is a leaf
at \(c_N\), and buying \(v\) alone cuts the vertical transit. The two cuts
share \(v\).

This distinguishes a raw minimal cut and a residual cut after the public
decisions. With only the run boundaries and crossing marks public, the shared
\(v\) can belong to different regions in the two views. In the column-port
forest for the vertical view, the common-neighbor choices can be
\(d_1,d_2,d_3,d_4,v\) in that order. Restoring \(v\) supplies the vertical
path avoiding the four preceding purchases. On the fifth level \(v\) itself
is public. The example concerns the universal exchange for this purchase,
which need not minimize the cost of these two queries alone.
\endgroup
\section{Removing vertices from a square representation}\label{link:span}

We use the same local condition twice. In the protected
reduction it will certify that a walk remains an obstruction
after replacing its private segments. In
Section~\ref{link:square} it will give a scalar equation
on each edge of a graph where deletions are still unknown.

The \emph{link} at $v$ in a simple graph $G$ is the bipartite
incidence with rows $N_G(v)$ and columns $V(G)\setminus\{v\}$,
with entries inherited from adjacency in $G$. Use separate
copies on the two shores. Call $v$ \emph{safe} if this link
is chordal bipartite. Safety persists on taking induced
subgraphs. For a bipartite $G$, a link hole is precisely
a hole in $G-v$ whose entire shore opposite $v$ is adjacent
to $v$. We say that $v$ \emph{caps} this hole.

Fix an orientation of every edge and a field $\mathbb K$.
Write $[x,y]$ for its unit vector with the sign of traversal
from $x$ to $y$, so $[y,x]=-[x,y]$. For a walk $W$ let
$\partial W$ be the sum of these vectors along the walk.
Put
\[
   \mathcal Q_{\mathbb K}(G)=
      \operatorname{span}_{\mathbb K}
          \{\partial C:C\text{ is a four-cycle of }G\}.
\]
The four-cycles need not be induced. For $\mathbb K=\mathbb F_2$
the vector records edge multiplicities modulo two.

\begin{lemma}[Eliminating safe vertices]\label{link:eliminate}
Let $H$ be an induced subgraph of $G$ such that every
vertex outside $H$ is safe in $G$. Extend edge vectors
of $H$ by zeros to the ground $E(G)$. Then
\begin{equation}\label{link:eq:span}
    \mathcal Q_{\mathbb K}(H)=\mathcal Q_{\mathbb K}(G)
                      \cap\mathbb K^{E(H)} .
\end{equation}
In particular a square representation of a closed walk can
avoid any prescribed safe vertices outside that walk.
\end{lemma}
\begin{proof}
One inclusion follows from containment of the squares.
For the reverse eliminate one vertex $v$ outside $H$ at a
time. In an expression for a vector supported on $E(H)$,
write each square through $v$ as $v,a,u,b,v$. Its terms are
\[
    [v,a]-[v,b] + [a,u]-[b,u].
\]
Place the last two terms on the link, using the two
edges $a_Lu_R,b_Lu_R$ directed from rows to columns with
coefficients $+1,-1$ times the coefficient of the square.
The net flow is zero at each column by construction.
At a row $a_L$ the net flow is the total coefficient of
$[v,a]$, which is zero since the given vector vanishes
at edges incident with $v$. Thus the link vector is a
circulation.

Every circulation is a linear combination of signed cycle
vectors. Cancel each nonforest edge by its fundamental
cycle and then remove forest leaves. In the CB link
split each cycle along chords into squares with the
two traversals of the chord opposite. Project a link edge
$a_Lu_R$ to $[a,u]$. A link square projects to a genuine
square avoiding $v$. Its opposite names are distinct on
each shore, and equality across shores would require a
loop. The projected sum replaces the entire contribution
of the squares through $v$. Continue in the induced graph
with $v$ removed, where all remaining vertices to eliminate
are still safe.
\end{proof}

\section{Compressing the protected graph without increasing the budget}\label{module:K34}\label{bp:main}

\begin{theorem}[A kernel with no budget increase]\label{bare:kernel}\label{bp:budget}
Chordal Bipartite Vertex Deletion on ordinary simple graphs
admits a deterministic polynomial-time kernel of order
$(k+1)^{O(1)}$. The output is one unweighted graph and a
budget $k'\le k$. If the input is bipartite so is the output.
Every solution through $k'$ lifts to original vertices with
the $k-k'$ forced payments added, and the optima agree up to
these payments whenever affordable.
\end{theorem}

We reduce to a statement with a different parameter. For a
graph $G$ write $P$ for its $p$ exterior vertices, $F=G-P$
for its protected part, and $F+J=G[V(F)\cup J]$ for $J\subseteq P$.

\begin{theorem}[Preserving every exterior choice]\label{bare:all}\label{bp:point}
In deterministic polynomial time one can replace $F$ by a
protected graph $F'$ on $O((p+1)^{36})$ vertices, with specified
incidences to $P$, such that
\begin{equation}\label{bare:preserve}
          \forall J\subseteq P,\qquad
          F+J\text{ is CB}\ \Longleftrightarrow\
          F'+J\text{ is CB}.
\end{equation}
Keep the vertices of $P$ and all edges among them. Thus
for the output graph $G'$ we have $G'[P]=G[P]$ and
\begin{equation}\label{bp:iff}
     G-X\text{ is CB}\quad\Longleftrightarrow\quad
     G'-X\text{ is CB}\qquad (X\subseteq P).
\end{equation}
On a bipartite input the output respects the two shores.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{bp:point}]
The proof uses Theorem~\ref{bare:paths} on a polynomial
family of path requirements, called jobs. Its proof in
\mref{K35} is independent of the choice of jobs here.

\bstep{K34}{1}{Preprocessing and the two implications}\label{bp:tasks}
For Theorem~\ref{bare:all} it suffices to treat instances where the private
graph and all its individual extensions by a member of $P$ are CB. If the
private graph is bad, return a protected six-cycle together with the exterior
graph and no other edges. When an individual extension fails, any choice
retaining that exterior position is bad. Put it aside and at the end include
it only with its original exterior edges and a fresh otherwise protected
induced six-cycle through it. The other five positions are private to this
cycle. Its absence leaves just a separate path there. This treats the
rejected choices without changing the others.

We begin with a bipartite host with fixed shores. For an
exterior assignment $J$ call its answer positive if $F+J$
is CB. The two implications in~\eqref{bare:preserve} require
different arguments.
\begin{itemize}
\item For a negative answer, Steps~2 and~3 select a polynomial
list of connections sufficient to witness a hole. Each
\emph{job} names two private edges that must remain connected
after a specified set of private vertices is temporarily
omitted. Each omitted vertex must see the endpoint opposite
to it on each edge.
\item A positive answer survives taking induced subgraphs,
but can be lost when we delete an edge. Theorem~\ref{bare:paths}
shows how to keep the jobs while removing edges safely.
Its paths can still be long. Only after establishing both
implications do we shorten them.
\end{itemize}
We will use all exterior assignments in the proof. The
algorithm never enumerates them.

\bstep{K34}{2}{Small failures and a nonzero walk}

Enumerate the inclusion-minimal sets $J\subseteq P$ of
size at most six such that $F+J$ is not CB. These are
$O((p+1)^6)$ small failures. If $F+J$ has an induced
six-cycle, mark its vertices and retain all its edges.
It certifies failure for every assignment containing $J$.
In all other cases the selected hole may be long, even
when there are only two exterior positions.
A bad assignment containing such a set must remain bad.
We arrange a witness for each. The algorithm treats both shores
symmetrically.

In each $F+J$ without an induced six-cycle start with all
rows and columns. While intersecting one current
shore with the neighborhood of any opposite site of $F+J$ gives a proper
restriction still having a hole, make such a restriction. Generators outside
the current domains are allowed. Stop at the two resulting domains, and take
any induced hole $H$ there. This takes polynomial time, by recognition and
witness extraction. For instance, try every induced three-edge path and take
a shortest return between its ends excluding its two internal sites and all
their other neighbors. Every hole in the final domains uses all of $J$ by
minimality.

Let $U$ consist of all private caps of $H$, that is, the
sites of the entire $F$ adjacent to every member of $H$
on the opposite shore. Include caps outside the final domains. No exterior position of $J$ can be such a
cap. No position of $H$ is a cap. Within the two domains the caps are exactly
the positions universal on the opposite domain, by the stopping rule. Delete
$U$ within the domains to obtain the layer $L$. No hole in $L$ has a cap in
$L$. Otherwise the neighborhood of that cap would allow a proper restriction
keeping this hole. Equivalently all links in $L$ are CB, where the link at
$v$ uses its neighbors against all other positions on its own shore.

\begin{lemma}[A cycle outside the square span]\label{bare:squares}\label{bp:square}
In $\mathbb F_2^{E(L)}$ the incidence vector of $H$ is
outside the span of the incidence vectors of the four-cycles
of $L$.
\end{lemma}

\begin{proof}
Every vertex in $L$ is safe. Apply
Lemma~\ref{link:eliminate} over $\mathbb F_2$ with
the induced subgraph on the vertices of $H$. An
expression on $L$ would give one on $H$ itself,
which has no four-cycle. Conversely in a CB graph
every closed walk is a sum of squares by the same
cycle decomposition and chord splitting.
\end{proof}

Split $H$ at its exterior positions. Keep the endpoints of each nonempty
private segment. For a segment of at least two sites keep its first and last
edges and give the job connecting those edges in $F-U$. Overlapping or equal
end edges can just be kept. A singleton segment is kept directly. There are
at most six segments per test. Every cap in $U$ sees the opposite endpoints
of both private edges.

\textbf{Why the omission is permitted.} Each shore of $U$ is an intersection
of neighborhoods of rim positions, restricted to the private graph. Its
individual virtual extension preserves CB. Otherwise there is an induced
private path of length at least four between members of this intersection
with an internal site of the same parity outside the intersection. Each
generator sees both ends, cannot be internal on such a path, and must see
every position of that parity, by the CB individual extensions. This is a
contradiction. The same argument applies whenever we use the actual cap sets
in Step~3.

\textbf{Why an alternative connection works.} In any retained subgraph where
the jobs still hold and all the individual extensions are CB with the
original exterior contacts on retained private positions, join the two end
edges by a shortest route in the masked private graph. If its length is at
most one there are no new positions to check. Otherwise prepend and append
the unused endpoints. The resulting path is induced by the argument of
Lemma~\ref{bare:ends}. Each original defining generator sees all positions of
its parity between the two end edges, provided its contacts to the remaining
graph are still in place. Ensure this by keeping the private generators as
specified sites. Their incident edges will never be deleted. Each segment now
has a walk between its original end sites inside the original layer, using
retained edges.

The number of generators to keep is polynomial in $p+1$.
Each final domain has a description using at most two of
its defining generators. Indeed, from an inclusion-minimal
description of size at least three take three generators.
For each choose a position missed by that generator and
seen by all the others. The six sites induce a six-cycle,
excluded in this case. Empty intersections are allowed.
Private generators are not endpoints of edges deleted by the path reduction,
as they are individual marks.

Let $Z$ be the resulting walk, let $\chi_W$ count edges
of a walk $W$ modulo two, and write $\mathcal Q(L)$ for
the square span in Lemma~\ref{bare:squares}. Each old
segment followed by the reverse of its replacement is
a closed walk in the original CB private part of $L$, hence
a sum of squares there. It follows that
\[
       \chi_Z+\chi_H\in\mathcal Q(L),\qquad
       \chi_H\notin\mathcal Q(L)\quad\Longrightarrow\quad
                                  \chi_Z\notin\mathcal Q(L).
\] All retained edges of the new walk belong to $L$, and deleting
positions or edges can only remove available squares. Thus the retained
subgraph on the small test still has a hole. Note that the argument
uses neither simplicity of $Z$ nor disjointness of the
substituted segments.

\bstep{K34}{3}{At least seven exterior positions}\label{bp:caps}

Fix a negative assignment containing none of the sets found in Step~2. Take a
hole $H$ in its graph using as few exterior positions as possible. Write $M$
for that number, so $M\ge7$. Give exterior vertices weight one and private
vertices weight zero. Number the marked positions along $H$ cyclically, where
marked means exterior. Give each edge half the sum of its endpoint weights as
its length. The circumference is $M$, and consecutive marks on this circle
are at unit distance, even though whole private subpaths can have zero
length.

\begin{lemma}[One gap]\label{bare:gap}\label{bp:gap}
The rim positions in the closed neighborhood of a connected set of private noncaps lie in an arc of length at most one.
\end{lemma}

\begin{proof}
Use Lemma~\ref{orb:arc} with $W=h=M$, $\eta=1$
and $D=0$. Indeed $M>6$ and every private vertex
has weight zero.

\end{proof}

In particular a private noncap cannot see two marks that are not consecutive
in the cyclic marked order. We now enumerate a polynomial menu of omissions
$U$ in $F$ with the following property. For the actual $H$, one member omits
exactly all its private caps on both shores. The menu depends only on the
input.

\bpoint{$\circ$}{If each shore has two marked positions nonconsecutive among
the marks, take one such pair on each shore. On the opposite shore take their
common private neighbors. By Lemma~\ref{bare:gap} these are precisely the
caps. Try all same-shore pairs for this rule.}

\bpoint{$\circ$}{Otherwise call a shore with no such pair columns. It
contains at most two marks and any two are consecutive. There are at least
five marked rows. Choose two nonconsecutive marked rows $s,t$ and let $C$ be
their common private columns. These are exactly the column caps. As the
second shore of the mask take all private rows sharing a column of $F-C$ with
$s$ and sharing a possibly different column of $F-C$ with $t$. Each chosen
mark has a private rim flank, since two exterior flanks would be
nonconsecutive column marks. Those flanks certify every row cap. Conversely a
noncap row passing this test, with its two witnessing columns, would be a
connected set of private noncaps meeting both marks in its closed
neighborhood. Lemma~\ref{bare:gap} forbids that. Try all pairs and both
orientations.}

This computation uses every private position even when some exterior
positions are absent. It only needs $O((p+1)^4)$ possibilities. Omit a
candidate if either of its two virtual extensions of $F$ fails the CB test.
The actual one passes by the individual-extension argument of Step~2.
Exterior caps are not needed in these masks.

\textbf{Select only the right positive tests.} For each remaining $U$ and
each pair of distinct exterior points, look for a path between them with
nonempty interior in $F-U$, every internal vertex adjacent to \textbf{all
opposite sites of $U$}. This is ordinary reachability after a restriction.
Take one such path whenever available. Keep its private endpoints and, for
two or more private positions, the first and last private edges. As in Step~2
give the corresponding job for the connection between these edges in $F-U$,
using the full masked graph. Keep singleton cases directly. Edges between
exterior positions stay fixed.

For consecutive marked positions on $H$ this rule preserves a route whenever
the original rim arc is not a direct edge, since that arc itself qualified.
The two particular edges retained by the algorithm need not be on the rim. No
requirement has been placed on a pair for which only a positive route outside
the stated restriction existed.

\closingpiece{152pt}

\begin{lemma}[Retaining a witness for a large failure]\label{bare:keep}\label{bp:torso}
In every subgraph retaining all these jobs, the specified edges, the exterior
vertices and their contacts to retained sites, the fixed negative assignment
still gives a graph that is not CB.
\end{lemma}

\begin{proof}
Use the exact mask for $H$. Make a torso on the surviving exterior positions.
Join two whenever directly adjacent or joined through the remaining private
graph outside the mask. On the marks of $H$ all edges between consecutive
marks are present by construction. No edge between nonconsecutive marks
exists. A direct edge was excluded by inducedness of $H$, and an interior
route would have existed before the reduction and violated
Lemma~\ref{bare:gap}. Thus these marks induce a cycle of length $M$ in the
torso.

A cycle of length at least five induced in a torso lifts to a hole in the
filtered graph. A private component makes a clique on its exterior contacts.
Thus it cannot touch a third cycle point if used to expand a nondirect edge,
or be used for two expansions. Expand by shortest paths in distinct such
components. Direct edges remain direct. The resulting cycle has no chord, and
its length is at least six by bipartiteness. The filtered graph is induced in
the current graph, proving the assertion.
\end{proof}

\bstep{K34}{4}{Assemble the protected graph}

Use Theorem~\ref{bare:paths} on all jobs from Steps~2--3, with the indicated
specified sites. There are $O((p+1)^6)$ jobs and specified sites. Every job
meets the end condition on both shores. The private induced crop and the
subsequent edge deletions preserve all positive jobs and do not change any
incidence between two specified single sites. In particular, the end edges
and their exterior contact edges survive. No good exterior assignment becomes
bad. Each individual extension and the private graph itself were good, giving
the hypotheses used in the bracketing argument of Step~2. That step and
Lemma~\ref{bare:keep} prove that each bad assignment remains bad, before any
path is shortened.

Now use the final run replacement of Lemma~\ref{bare:run}. Its
hypotheses hold on all the paths simultaneously with the given exterior
traces and fixed contacts on the other paths. It preserves the graph answer
for every exterior assignment in both directions. It is unnecessary to
maintain the auxiliary path tests at this point. The number of paths,
individual sites and runs is polynomial in $p+1$ and all run lengths are now
bounded by 23. More explicitly the bound of Section~\ref{module:K35} gives
$O((p+1)^{36})$ vertices. The exponent is only an upper bound. This proves
Theorem~\ref{bare:all} for bipartite inputs.

\paragraph{Returning from the open double cover.} Use the open double cover.
Each physical position has a row and a column, with the two cross incidences
for every edge. An induced even hole lifts to a hole. A shortest odd cycle is
induced and its double is a hole, including for a triangle. A CB graph lifts
to two disjoint copies. Thus testing the two copies of each retained name
gives exactly the original condition.

Apply the small and large test constructions to the cover, using both
exterior copies of every name in $P$. Each individual exterior extension of
the private cover is CB, being a restriction of the double cover of the
corresponding good individual extension. In a private connected component of
the original graph its two sheets are disjoint copies with reversed shores.
Each job's connecting path is within one such sheet. Project the jobs of both
sheets down to the actual component, restricting each omission to its own
sheet first. Each projected omission still has the end
condition and the two individual virtual extensions by
restriction. A private component receiving no job and
no mark need not be retained. Also project all specified private sites from
both sheets.

Use the same single copy of this construction for the actual protected
component. Supply all exterior traces on each sheet. In a good assignment the
proof of each edge deletion in Lemma~\ref{bare:delete} applies directly in
the cover. Delete one image edge and then its other image. The witnesses for
that proof use the unchanged complete joins and paths on the sheet of the
respective edge. Every required contact at an exterior position is included
among the traces of that sheet. The retained subgraph of the cover is
precisely the double cover of the physical subgraph. The arguments for bad
assignments apply on the respective sheets with all required jobs still
present.

Use identical run replacements on both sheets, splitting at all required
changes of contact on either one. Again each individual replacement is valid
on the whole cover, and the final result is the double cover of the physical
graph after the same operations. The two answers therefore agree on all
physical choices. To count the output let $m_C,u_C$ be the numbers
of jobs and specified private sites in a retained physical
component $C$. Across both sheets
$\sum_C(m_C+u_C)=O((p+1)^6)$, and each component uses at
most $2p$ exterior traces. Section~\ref{module:K35} therefore
bounds the number of output sites by
\[
 \begin{aligned}
     \sum_C O((m_C+u_C+2p+1)^6)
       &\le O\!\left(\left(\sum_C(m_C+u_C)\right)^6
                      +(p+1)^6\sum_C(m_C+u_C)\right)\\
       &=O((p+1)^{36}).
 \end{aligned}
\]
Here each retained component has at least one job or
specified site. The initially excluded singleton failures
cost only five fresh vertices each. This proves the claim
also on arbitrary inputs.
\end{proof}

\bstep{K34}{5}{Kernel and budget}

\begin{proof}[Proof of Theorem~\ref{bp:budget}]
If $k\ge |V(G)|$, return $(G,k)$ unchanged. Its order already
satisfies the required bound. Henceforth $k<|V(G)|$.

Use the preceding pool $A^\star$ of original vertices. Any
polynomial pool containing an optimum whenever one is
affordable suffices.

Take this pool as $P$ in Theorem~\ref{bare:all}. Reject if the private graph
fails. Individually force any position whose addition to the private graph
fails, charge one per forced position and remove it, rejecting a negative
remaining budget. These forces are necessary for every repair confined to the
pool, which suffices. The other exterior positions remain available with
their original names. Apply Theorem~\ref{bare:all} with private protection.

To output an ordinary graph at the remaining budget $k'$ replace each
protected site by $k'+1$ independent twins, using all incidences between
corresponding classes. A triangle or induced cycle of length at least five
cannot use two members of a twin class. In the latter case the two positions
would need the same two cycle neighbors, impossible on that length. The
characterization of CB by absence of triangles, induced odd cycles and long
even holes shows that duplicating a protected survivor preserves the answer.
Every affordable solution leaves at least one representative of each
protected class. Drop partial purchases in those classes and retain just the
purchased exterior positions. Together with the forced payments this lifts to
a solution on the input with no excess cost. Conversely an affordable input
optimum in the pool supplies a solution at the remaining cap. The two optima
through the cap agree up to forced payments.

Use a fixed negative instance at budget zero on rejection, for example a
six-cycle. All other steps are polynomial and preserve bipartiteness when
required. This proves Theorem~\ref{bare:kernel}.
\end{proof}

\paragraph{Scope.}
The reduction preserves the original budget by first confining
deletions to named vertices and then replacing the protected
part for \emph{all} choices on those names. A polynomial
candidate set alone would leave its complement unbounded.
The subexponential time bound in Corollary~\ref{tu:both}
uses a separate list construction.
\section{The partial order on the required paths}\label{module:K35}\label{bp:order}

\bstep{K35}{1}{What a job asks for}
Let $F$ be a chordal bipartite graph with fixed shores. A
\emph{job} $i$ consists of a temporary omission $U_i$ and
two specified edges $e_i,f_i$ of $F-U_i$ in the same
connected component. We identify an edge with its endpoint
set when taking distances.
For each shore separately, adding a virtual vertex whose
neighborhood is the part of $U_i$ on that shore must preserve
chordal bipartiteness. We make no assumption on the graph with
both virtual vertices. We require the following \emph{end
condition}. Each member of $U_i$ sees the endpoint opposite
to it on each specified edge.

The job survives a reduction if both edges remain and still
belong to one component after the omission. In addition to
$m$ jobs we may specify $p$ private vertices to retain, and $t$
exterior vertices with given neighborhoods in $F$. The exterior
edges respect the shores. Each single exterior vertex together
with $F$ must induce a CB graph. An exterior assignment
specifies which of the $t$ vertices survive, with the
edges among them inherited from the given exterior graph.
Use a fixed bipartition of this graph compatible with the
shores. A \emph{run} is an interval of a path in a
partition into consecutive intervals.

\begin{theorem}[Reducing the paths required by the jobs]\label{bare:paths}
In deterministic polynomial time we can take an induced subgraph
of $F$, then delete private edges, with the following properties.
\begin{enumerate}
\item All jobs and specified vertices survive. The exterior
contacts on retained vertices are unchanged.
\item Every exterior assignment that gave a CB graph still does.
\item The resulting private graph consists of marked vertices
and induced paths. Each path splits into runs. Within one run
all vertices of a given parity have the same neighborhood
outside the whole path, including the exterior.
\end{enumerate}
There are $O(s^2)$ marks and paths and $O(s^6)$ runs for
$s=m+p+t+1$. Several exterior contexts can use the same
reduction if we count all their traces in $t$. The length
of a run is not bounded at this stage.
\end{theorem}

The proof has three operations. We remove redundant vertices,
order the remaining long path segments and use that order to
discard all but polynomially many exceptional edges.
Step~6 then shortens the runs, after the jobs have served
their purpose.

\bstep{K35}{2}{Routes covered by their omitted positions}

Keep the specified sites and edge endpoints. Take a minimal induced subgraph
$J$ satisfying these requirements and all jobs, by dropping positions as long
as possible. Every other remaining position is indispensable to some job. For
job fix a path $P_i$ in $J-U_i$ from $e_i$ to $f_i$
minimizing
\[
     \left(|E(P_i)|,\ \sum_{e\in E(P_i)}2^{\sigma(e)}\right)
\]
in lexicographic order, where $\sigma$ is one numbering
of the edges of $J$ starting at zero. These costs have
polynomial bit length. For intersecting edges choose one
common endpoint as a path of length zero. The same
tie rule applies to every subpath with distinct ends.

\begin{lemma}[Contacts of an omitted vertex]\label{bare:ends}
Every member of $U_i$ in $J$ sees every opposite position of $P_i$.
\end{lemma}

\begin{proof}
If the distance is zero or one this is the end condition. Otherwise prepend
and append the two unused endpoints. This still gives an induced path. An
additional edge to a strictly later path position gives a shorter distance
between the sets. A tie at the first neighbor is excluded by bipartiteness,
and an edge between the unused ends would give distance one. Each omitted
vertex sees the first and last position of the relevant parity by the end
condition. The trace of any outside vertex on an induced path in a CB graph
is consecutive on that parity, since a gap would close a hole. This proves
the lemma. In fact it is enough to know the end condition for the members
that remain in $J$.
\end{proof}

\begin{lemma}[Common subpaths]\label{bare:stretches}\label{bp:stretches}
Outside a polynomial set of individual sites the chosen paths split into
disjoint stretches, each of at least twelve positions. Any $P_i$ meeting such
a stretch traverses it entirely. Every position on it is indispensable for
every such job. Membership in each $U_j$ is constant on each
of its parities. All traversing jobs have the same omission
on the remaining graph $J$.
\end{lemma}

\begin{proof}
\step{Bound the changes on a pair of paths}
On $P_i$ membership in either shore of $U_j$ is consecutive on its parity by
the individual virtual extension. For a pair $P_i,P_j$ split each path into a
bounded number of intervals of constant presence on each parity in the other
job. Mark boundary positions. On a part with one parity omitted, at most two
interior positions can lie on the other path. If an interior position is
shared, both neighboring positions are omitted in the other job and therefore
each sees all positions of that shared parity on the other path by
Lemma~\ref{bare:ends}. Any other shared position on that parity of $P_i$
would have to be adjacent to both neighbors in $P_i$, impossible by
inducedness. If both parities are omitted there is no intersection. On two
parts entirely present in the other job the intersection is one common
stretch, or empty. Between two common positions the two intervening subpaths
are available to both jobs. Each must be the same unique shortest path under
the common tie rule.

\step{Make the partition global}
Mark the endpoints of all these common stretches and all exceptional shared
sites, the specified positions and the original endpoints. Mark also both
positions and the intervening position at any change in a mask two steps
apart along any path. This takes polynomially many marks. Split the paths at
all the marks. Remaining parts meeting at a position coincide up to reversal.
Put parts of fewer than twelve positions into the marks as well. Any
uncovered site was specified by minimality.

\step{Identify the omissions}
For any two jobs carrying the same remaining stretch, $U_i$ and $U_j$ are
identical on $J$. Indeed, a member of $U_i-U_j$ there would see at least
three positions of the opposite parity on the stretch in $P_j$, contradicting
shortestness if it is off $P_j$, or inducedness if on it. The reverse
inclusion is identical. On a common internal stretch in this same graph,
indispensability for one of the jobs implies it for the other. A bypass
through an alternative route of the second job would join the two path
neighbors of the site without it, using the two connected end edges and the
rest of that route. It therefore bypasses it for the first job as well. All
end-edge positions were marked. Minimality now gives indispensability for
each remaining site in every traversing job.
\end{proof}

\paragraph{Change of index.}
From here to the end of this section $i$ indexes a stretch
$S_i$, not a job. Write $b$ for the number of stretches.
This $b$ is independent of the position budget in
Section~\ref{orbp:2}. Write $R_i,C_i$ for its rows and columns. Let $V_i$ be
the omission on $J$ of any job traversing $S_i$. No site of $S_i$ is omitted
there. No two distinct positions of the stretch can be joined around an
intervening site in $J-V_i$, since that would bypass an indispensable
position.

\bstep{K35}{3}{The order}

Let $M_{ij}$ be the incidence matrix of $J[R_i,C_j]$,
with rows $R_i$ and columns $C_j$. Define $i<j$ when
$M_{ij}$ is all ones. We first classify all off-diagonal
blocks. The symbol $<$ here refers to the relation on
stretches.

\begin{lemma}[Order of the stretches]\label{bare:order}\label{bp:poset}
 The relation is a strict partial order. For $i\ne j$ we have

\begin{equation}\label{bp:complete}
      i<j\quad\Longleftrightarrow\quad R_i\subseteq V_j
      \quad\Longleftrightarrow\quad C_j\subseteq V_i.
\end{equation}

If $i\ne j$ and $i\not< j$, then $M_{ij}$ has at
most one entry equal to one in each row and in each
column. If $i,j$ are incomparable, it has at most
one such entry in total.

\end{lemma}
\begin{proof}
If one row of $R_i$ is omitted by $V_j$, all are omitted
by Lemma~\ref{bare:stretches}, and all see $C_j$ by
Lemma~\ref{bare:ends}. Conversely a row seeing all of
$C_j$ cannot remain in
$J-V_j$, since a path of length two through it bypasses an intervening site
of $S_j$. In fact two neighbors in $C_j$ suffice
for this bypass. Transposition gives the column version
and completes the matching assertion. In the incomparable case the whole other
stretch is available. Two edges in the indicated direction would bypass an
intervening site via that stretch.

Irreflexivity holds since $S_i$ is a long induced path. If $i<j$ and $j<l$,
take any row $r$ of $S_i$ and column $c$ of $S_l$. Two far apart edges of
$S_j$ induce just those edges on their four sites. If $rc$ is absent, these
four sites with $r,c$ form a hole of length six. Thus $i<l$. This argument
also excludes $i=l$.
\end{proof}

Call an edge $xy$ with $x\in R_i$, $y\in C_j$ and $j<i$
a \emph{reverse matching edge}. Its interval is
$[j,i]=\{h:j\le h\le i\}$ in the partial order, where
$\le$ denotes its reflexive closure. Complete joins in the opposite direction will never be changed.

Figure~\ref{fig:crossing} shows a complete join and the
reverse matching between two ordered stretches. We will
keep only specified matching edges and those required
by a nesting rule.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \off/\flag in {0/0,6.7/1}{
\begin{scope}[xshift=\off cm]
 \foreach \j in {0,...,4}{
  \foreach \k in {0,...,4}{
   \draw[black!32,line width=.34pt] ({1.25*\j},0)--({1.25*\k},-1.99);}}
 \foreach \j in {0,...,3}{
    \draw[linkblue,line width=1pt] ({1.25*\j},0)--({1.25*(\j+.5)},-.43)--({1.25*(\j+1)},0);
    \draw[ink,line width=1pt] ({1.25*\j},-1.99)--({1.25*(\j+.5)},-1.56)--({1.25*(\j+1)},-1.99);
    \ifnum\flag=0
      \draw[citered,thick,dashed] ({1.25*(\j+.5)},-.43)--({1.25*(\j+.5)},-1.56);
    \fi
    \node[rectangle,inner sep=0pt,minimum size=5.4pt,draw=linkblue,thick,fill=white] at ({1.25*(\j+.5)},-.43) {};
    \draw[ink,thick,fill=white] ({1.25*(\j+.5)},-1.56) circle (2.7pt);}
 \foreach \j in {0,...,4}{
   \fill[linkblue] ({1.25*\j},0) circle(2.93pt);
   \node[inner sep=0pt,rectangle,minimum size=5.9pt,fill=ink] at ({1.25*\j},-1.99) {};}
 \ifnum\flag=0
   \node at (2.5,.49) {Two paths and a matching};
 \else
   \node at (2.5,.49) {After removing the matching};
 \fi
\end{scope}}
\end{tikzpicture}
\caption{Portions of two stretches $S_j$ (top) and $S_i$
(bottom), with $j<i$. Circles are rows and squares
are columns. The filled positions give the complete
join $R_j,C_i$. The dashed edges in $R_i,C_j$ form
a reverse matching. Only unprotected edges of this
matching are removed.}
\label{fig:crossing}
\end{figure}

\begin{lemma}[Two edges at a common endpoint]\label{bare:nested}\label{bp:nest}
Suppose two reverse matching edges at the same endpoint have their other
endpoints internal on their respective stretches. Then their intervals are
comparable by inclusion.
\end{lemma}

\begin{proof}
For a common row $x\in R_i$ write the other ends as $y\in C_j$ and $a\in
C_h$. The matching property gives $j\ne h$. If $j,h$ were incomparable,
choose a path neighbor $r\in R_j$ of $y$ missed by $a$, and a path neighbor
$s\in R_h$ of $a$ missed by $y$. They exist since each has two path neighbors
and the other column sees at most one of them. There is a column $c\in C_i$
missing $x$. It sees both $r,s$ by $j,h<i$. The induced six-cycle
$x,y,r,c,s,a,x$ is impossible. This proves comparability, and the column case
follows by transposition.
\end{proof}

\bstep{K35}{4}{Bounding all the exceptions}\label{bp:retained}

Let $W$ contain the private positions outside the disjoint stretches and
every possible exterior position. Begin with the following exceptional
positions on the stretches.

\bpoint{$\circ$}{Include the first and last five positions of each stretch.
For every position of $W$ mark the first and last of its neighbors on each
stretch where present, and include both ends of each edge between
incomparable stretches.}

\bpoint{$\circ$}{For every reverse matching edge with one endpoint a stretch end, include its other endpoint.}

Denote this exceptional set by $Z$. Write $\mathcal M$ for the
reverse matching edges, $I(e)$ for the interval of $e$,
and $E_0$ for the edges of $\mathcal M$ meeting $Z$.
Direct an arc
\begin{equation}\label{bare:arcs}
       e\longrightarrow f
        \quad\Longleftrightarrow\quad
       e,f\in\mathcal M,\quad e\cap f\ne\emptyset,\quad
       I(f)\subsetneq I(e).
\end{equation}
Protect precisely the edges reachable from $E_0$,
including the starting edges. Thus a complete join
never propagates protection. Intervals strictly decrease
along arcs, which will also determine the order in
which we delete unprotected edges.

\begin{lemma}[Propagation from one edge]\label{bare:seed}\label{bp:closure}
From a single seed at most $2b$ different positions can be reached by this edge rule.
\end{lemma}

\begin{proof}
Consider all reached row positions on a particular $S_s$. On any chain from
the seed to an edge at such a row, all row indices are at least $s$ in the
partial order, and all column indices strictly below $s$. Indeed the
intervals are nested and the final interval has upper end $s$. By
Lemma~\ref{bare:order} every vertex on this chain is available to the job of
$S_s$. More explicitly, a row from $S_u$ with $s\le u$
could be omitted only for $u<s$, and a column from
$S_v$ with $v<s$ only for $s<v$, by~\eqref{bp:complete}.
There is no column of $S_s$ on the chain. Two different reached rows on $S_s$
could therefore be joined by following their two chains to the common seed.
This would bypass an intervening column of $S_s$. There is at most one such
row. Reversing the order and the shores gives at most one reached column per
stretch as well.
\end{proof}

The number of reverse matching edges incident to any one vertex is at most
$b$. The seed list and all its consequences therefore have
polynomial size. A directed search using~\eqref{bare:arcs}
constructs the closure. One may
equivalently compare upper or lower endpoints at each step with the other
endpoint fixed. No linear extension is used to define reachability.

\bstep{K35}{5}{Delete the remaining reverse matchings}\label{bp:remove}

Delete unprotected reverse matching edges in order of
nonincreasing $|[j,i]|$, breaking ties arbitrarily. Each is between internal
sites of different stretches so it was never used by a chosen path. A chosen
path meeting one end uses only the two path neighbors there.

\begin{lemma}[Deleting a reverse matching edge]\label{bare:delete}\label{bp:safe}
If an exterior assignment gives a CB graph just before
one of these deletions, it still gives a CB graph afterwards.
\end{lemma}

\begin{proof}
Fix an assignment still CB just before deleting $xy$, with $x\in R_i$, $y\in C_j$, $j<i$. All sites of the two stretches still exist. Set

\[
A=C_i-N(x), \qquad B=R_j-N(y).
\]

These sets are nonempty and form a complete join. They have no adjacency to
$x,y$. In the current graph outside the closed neighborhoods of $x,y$ let $D$
be the component containing $A,B$. Both rows at path distance two from $x$
belong to $D$. Each sees a column of $A$ three steps from $x$, and neither
sees $y$ by the matching property. Similarly the two columns at distance two
from $y$ belong to $D$.

We claim that $N(x)-\{y\}\subseteq N(D)$. For a
neighbor $a\ne y$ of $x$, distinguish three possibilities.

\bpoint{1.}{Its own path neighbors see all of $B$. A neighbor from $W$ sees a row two steps from $x$ because $x$ was not a first or last contact on that stretch.}

\bpoint{2.}{A neighbor on $C_h$ with $i<h$ sees all of $R_i$. A neighbor from an incomparable stretch would make $x$ exceptional.}

\bpoint{3.}{For a remaining reverse matching neighbor $a\in C_h$ with $h<i$,
both $a$ and $y$ are internal, since $x$ is not exceptional. By
Lemma~\ref{bare:nested} the indices $j,h$ are comparable. Equality is
excluded by the matching property. If $h<j$, the edge $xa$ had a larger
interval. It has either been deleted or was protected. In the latter case the
closure would have protected $xy$. Both are impossible here. Hence $j<h$, and
$a$ sees all of $B$.}

Reversing the order and the shores gives
$N(y)-\{x\}\subseteq N(D)$. In the graph just before
deletion we therefore have
\begin{equation}\label{bare:bisimplicial}
     ab'\in E
      \quad\text{for all }a\in N(x)-\{y\},\
                            b'\in N(y)-\{x\}.
\end{equation}
Indeed, for a nonadjacent pair take a shortest route
between them with interior in $D$. It has odd length
at least three. Closing it by $b',y,x,a$ gives an
induced hole, since neither $x$ nor $y$ sees $D$.

After deleting $xy$ any newly induced hole would have to use $x,y$
nonconsecutively. Its two neighbors at $x$ see both neighbors at $y$
by~\eqref{bare:bisimplicial}. Each already has a cycle
neighbor in $\{x,y\}$, so at least one of these four
edges is a chord. This proves the lemma and the induction over the deletions.
\end{proof}

\paragraph{Where to split a stretch.}
There are polynomially many incidences outside complete joins and the chosen
paths, apart from contacts to $W$. Indeed the incomparable directions
contribute at most one edge each and all remaining reverse matchings were
protected by Lemma~\ref{bare:seed}. On each stretch isolate the endpoints of
these edges as singleton runs. Split also at every change of trace into $W$
on either parity, using the interval property. Complete joins are uniform
throughout. This gives the stated run structure and finishes
Theorem~\ref{bare:paths}.

\bstep{K35}{6}{Shortening after the tests}\label{bp:shorten}

\begin{lemma}[Shortening an ordered run]\label{bare:run}\label{bp:run}
Replace a run of more than $23$ vertices by a run on $22$
or $23$ vertices of the same parity of order. Keep the two
ends, the path incidences and the external incidences on
each parity. This preserves the CB answer for every exterior
assignment.
\end{lemma}
\begin{proof}
Consider a hole meeting the run in either graph.
If none of its edges joins a run vertex to a vertex
outside the whole stretch, it must traverse the run.
Substitute the other run in full. The length is still
at least six, and the parity and inducedness are unchanged.
Otherwise
an outside contact sees all run vertices of the appropriate
parity. At most two of those are on the hole. The opposite
parity also contributes at most two if contacted from
outside, and at most four otherwise since each of its
selected sites needs a selected neighbor inside the run.
Even at a run end there is only one path neighbor beyond
the run. Each selected neighbor serves at most two sites.

To place the at most six selected sites in the other run,
write $g_0,\ldots,g_a$ for the numbers of unselected
sites before, between and after the $a$ selected sites.
For each gap use
\[
        g'_h=\begin{cases}
                 0 & g_h=0,\\
                 1 & g_h\text{ odd},\\
                 2 & g_h>0\text{ even}.
              \end{cases}
       \qquad a+\sum_{h=0}^{a}g'_h\le 6+2\cdot7=20.
\]
Both runs have length at least $22$, so some gap is
nonempty. Increase its new length by the remaining
even difference. Zero gaps and parity determine the
path edges and which ends occur. The parities of all
selected sites are unchanged, so the external edges
of the hole are unchanged as well.

The changes on one run preserve the required uniformity on
the others. Between different stretches the incidences of
run interiors are uniform on each pair of parities. On a
single stretch only path edges change. The replacements
therefore compose. Only the graph answers are needed here.
We no longer require preservation of the auxiliary jobs.
\end{proof}

\paragraph{Counting positions.}
Recall $s=m+p+t+1$. Before short stretches
are put aside, the number of individual marks is $O(s^2)$, since each pair of
paths contributes a constant and each omission makes a constant number of
transitions per path. There are $O(s^2)$ distinct stretches as well. In the
union of the chosen path edges, at each mark choose one path through it when
possible. Each other incident edge not on that path is witnessed by a pair of
paths leaving a common stretch at the mark. Any two paths have only
constantly many such departures. Summing incidences at marks therefore costs
$O(s^2)$. Each remaining stretch begins next to a mark. Putting aside the
short ones leaves $b+|W|=O(s^2)$.

There are $O(b+b|W|+b^2)=O(s^4)$ exceptional sites.
For each $z\in Z$, consider all incident reverse edges
whose other endpoints are internal. Their intervals form
a chain by Lemma~\ref{bare:nested} and are distinct by
the matching property. The largest interval reaches
the rest by~\eqref{bare:arcs}. Use its edge as a single
seed when the chain is nonempty. Treat all edges incident
to stretch ends separately, at most $2b^2$ further seeds.
By Lemma~\ref{bare:seed}, the set $Q$ of endpoints of
all protected edges has size
\[
         |Q|\le 2b\bigl(|Z|+2b^2\bigr)=O(s^6).
\]
A split at one position pays for all its protected edges.
There are $O(b+b|W|+b^2+|Q|)$ runs. These bounds prove
the size assertion of Theorem~\ref{bare:paths}, and
Lemma~\ref{bare:run} leaves $O(s^6)$ vertices after
shortening.
\section{Additional prohibitions in individual blocks}\label{bp:extra}

The protected reduction also explains when
additional forbidden induced graphs are easy
to incorporate. The relevant property is that
these additional tests have bounded witnesses
\emph{on a chordal bipartite graph}. On the
original graph the obstructions can be arbitrarily
large.

Write $c(X)=\sum_{v\in X}c_v$ for the price of a deletion,
where $c_v$ is a positive integer given in binary. Unit
prices are a special case. A protected vertex may not be
deleted. A positive clause on $A$ requires $X\cap A\ne
\emptyset$. For a designated set $D$ and a trace $T\subseteq D$
write
\[
    \mu(T)=\min\bigl(\{k+1\}\cup
       \{c(X):X\text{ feasible},\ X\cap D=T\}\bigr).
\]

\begin{lemma}[Keeping additional hits]\label{bp:marked}
Chordal Bipartite Vertex Deletion with protection, positive
integer prices and positive clauses of fixed width admits
a deterministic polynomial kernel with the same kinds of
data and no increase in budget. Given $D$, one can instead
retain its names and the entire function $\mu$ in a single
instance of bit size polynomial in $k+|D|+1$. This
construction preserves bipartiteness of the input.
\end{lemma}
\begin{proof}
For $k$ greater than the input length return the instance
unchanged. Otherwise protect names of price greater than $k$.
Omit protected names from positive clauses. An empty clause
or a certified failure of the graph test can be represented by
a protected six-cycle and the designated names as isolated
vertices. Every trace then has value $k+1$.

\step{Which names to observe}
Apply the saturation argument of Lemma~\ref{ori:screenkernel}
to the positive clauses. It retains polynomially many,
equivalent on all sets of at most $k$ names and hence on all
affordable purchases. Enlarge $D$ by the vertices in retained
clauses. Preserving every trace on the larger set suffices
by minimizing over the extra decisions.

\step{Which names to offer}
To compute a pool replace $v$ by a class $C_v$ of $c_v$
independent twins, or $k+1$ twins if protected. As in
Theorem~\ref{bp:budget}, any partial deletion from a class
can be undone. Use the designated construction of
Theorem~\ref{cbkernel:thm:main}, marking both positions of
every twin of every $v\in D$ in the open double cover.
Let $A^\star$ be the resulting pool of twins and take
\[
        P=D\cup\{v:C_v\subseteq A^\star\}.
\]
For any affordable reference solution $X$, deleting
$\bigcup_{v\in X}C_v$ costs $c(X)$. Lemma~\ref{orb:pool}
moves it to $A^\star$ without increasing the cost or
changing any decision on a designated class. Undo partial
deletions. The fully deleted classes give an original
solution $Y\subseteq P$ with $c(Y)\le c(X)$ and
$Y\cap D=X\cap D$. All retained clauses are satisfied.
The number of designated twins is at most $(k+1)|D|$,
so $|P|$ is polynomial in the claimed parameter.

\step{Return to the original graph}
Apply Theorem~\ref{bp:point} on the \emph{original} graph
with exterior $P$. Protect the new interior, retain the
prices and protections of $P$ and keep the reduced clauses.
Prices above $k$ can be recorded as $k+1$. Every affordable
output deletion is an original solution on the same names
by~\eqref{bp:iff} and saturation. The preceding paragraph
proves the other inequality for every trace. This also
proves the bit bound after renaming. In the unit version
all output prices may be one.
\end{proof}

Let $\mathcal A$ be a fixed finite family of
connected graphs each having at least one edge.
Suppose some fan $B_m$ of Section~\ref{window:fans}
contains an induced member of $\mathcal A$.
Fix $d\ge1$. We allow each block of a chordal
bipartite graph either to avoid all induced
members of $\mathcal A$ or to have induced
matching number at most $d$. The choice may
differ from one block to another.

\begin{lemma}[A local witness in one block]\label{bp:finite}
Within chordal bipartite graphs failure of this
block condition is witnessed in an induced
subgraph of order bounded in $d,\mathcal A$.
\end{lemma}
\begin{proof}
Let $r=d+1$ and fix an even integer
$l\ge\max(2m,3r+4)$. Take a block containing
both a forbidden member and an induced matching
of $r$ edges. It is two-connected. Consider
any incident pair $uv,vw$ there and a shortest
$u,w$ path in the block avoiding $v$. It is
induced. Along this path $v$ must see every
vertex of the parity of $u$ by the gap
argument for a chordal bipartite graph.
If the path has at least $l$ edges, take its
first $l$ edges and $v$. The endpoints
see $v$, so these vertices lie in one
two-connected induced subgraph. It contains
a $B_m$ on its initial segment and an
induced $r$-edge matching by taking every
third path edge. This gives the bound in
this case.

Thus each incident pair can be included
in a cycle of length at most $l+2$.
Start with the connected forbidden member.
From a fixed vertex there, if a matching
endpoint is at distance greater than $l$,
adjoin just the first $l$ edges of a shortest
path towards it. This supplies another
induced matching of the required size.
Otherwise adjoin shortest paths to all
the given matching ends and include the
matching edges. The resulting connected
subgraph has at most
$h=\max_{A\in\mathcal A}|E(A)|+2rl+r$
edges. Take a spanning tree of its line
graph. For every tree edge adjoin a short
cycle through the corresponding incident
pair. Starting at a root edge and following
this tree, each further cycle shares an edge
with the preceding union. The union is
two-connected. Every tree edge adds at most $l$
new vertices to the initial two, because a cycle
containing the parent edge has at most $l+2$
vertices. In either case the order is bounded by
\[
                L=\max\{l+2,\ 2+(h-1)l\}.
\]
Passing to the induced graph preserves both
witnesses, as required.
\end{proof}

\closingpiece{338pt}
\begin{corollary}[Different conditions in different blocks]
\label{bp:mix}
Deletion to the preceding class admits a
deterministic polynomial kernel and deterministic
$\rateK$ search. Both conclusions hold for
positive integer prices. This includes the
following block conditions.
\begin{enumerate}
\item Every block is distance-hereditary or
has induced matching number at most $d$.
\item Every block has induced matching number
at most $d$. In particular one can require
every block to be a bipartite chain graph.
\end{enumerate}
The same bounds hold for deletion to chordal
bipartite graphs excluding any fixed additional
finite list of induced graphs having an edge.
\end{corollary}
\begin{proof}
Each block of an induced subgraph lies in
an original block, and each original block
contains every edge between its own vertices.
Thus the condition is hereditary. Enumerate
the bounded failures of Lemma~\ref{bp:finite}
by testing each set of at most $L$ vertices.
For every induced CB graph in the enumeration
violating the block condition, impose a positive
clause on its vertices. Any deletion that fails to reach the
target class must violate the CB test or leave
one such set untouched.
For the first case take the domino, using
the characterization in
Corollary~\ref{window:fan}. For the second
take $\mathcal A=\{K_2\}$. A bipartite
graph has no induced two-edge matching
precisely when the neighborhoods on one
shore are linearly ordered by inclusion.
A fixed additional list can of course be
used directly.

For search apply Corollary~\ref{tu:both} with
the bounded hits and, for integer prices, the
duplication of Section~\ref{wp:prices}. Translate
the hits from the \emph{original} graph. For
preprocessing use Lemma~\ref{bp:marked} directly.
The resulting compression
is into a language in $\mathsf{NP}$.
For a return to the required fixed class
without extra annotations use the theorem
of Lewis and Yannakakis~\cite{hw:ly}
as in Theorem~\ref{ori:maskrule}.
The class is proper, hereditary, contains
all edgeless graphs and is polynomially
recognizable. This last return can increase
the output budget.
\end{proof}
\clearpage
\unit{cborder}{Verifying purchases on both shores}
\section{The size of the purchase domain}\label{ib:start}

For a bipartite graph we call the two shores rows
and columns. An incidence is an edge between them.
In this chapter and the next a hole in the incidence
means an induced cycle of length at least six.
There are two distinct size questions. The first
is the number of names from which we can purchase.
The second is the number we may actually purchase.
Theorem~\ref{bp:point} can shrink the protected part for every
choice of the eligible sites. The evaluation question here
asks whether \emph{some} choice within the budget works
without enumerating all subsets of the eligible sites.
Sections~\ref{chap:cbshore}--\ref{chap:regions} develop
structural tools and give direct constructions for
several restrictions. For the unrestricted search
theorem proceed to Section~\ref{tu:start}. Its proof
uses the verifier here and the component and sampling
lemmas indicated there.

\begin{theorem}[A prescribed domain on both shores]\label{ib:main}
In a bipartite graph let $p$ names each control at
most one row and at most one column. Each site has at
most one controlling name. Buying a name deletes all
its sites. Sites with no name are protected.
Finding a minimum purchase through a given budget
that leaves a chordal bipartite graph takes deterministic
$2^{o(p)}N^{O(1)}$ time. Additional bounded-width
clauses on the purchases are allowed. With positive
integer prices and budget $k$ the bound is
$2^{o(k+p)}N^{O(1)}$.
\end{theorem}

This theorem alone does not imply a budget bound
when $p$ is a large polynomial in $k$. It also
applies when just the list is small and the protected
incidence has arbitrary order. We call positions
controlled by the $p$ names \emph{eligible}. We may first
reject if the graph of all protected sites has a hole.

\paragraph{The certificate.}
For each fixed rate we produce tests on the $p$ purchase
bits. The argument preserves every feasible assignment to
these bits. We first mark $O(p+1)$ columns and exclude
holes using few eligible names by bounded clauses. For
any remaining hole, consecutive marks on it are separated
by few eligible sites, even if their distance in edges is
large. We save representative paths across such gaps.
On the marks alone we require an order in which the
middle mark of each surviving pair of paths has an
earlier flank. The earliest mark on a remaining hole
would violate this rule. The main work is certifying
enough comparisons without writing down a permutation
of all the marks.

\subsection{An order on one shore}\label{ib:beta}
Write $N_E(c)=N(c)\cap E$ for the trace of a column $c$
on a set $E$ of rows. An order $r_1,\ldots,r_n$ of the
rows is a \emph{$\beta$-order} if, putting
$E_i=\{r_i,\ldots,r_n\}$, the family
\[
                  \{N_{E_i}(c):c\in N(r_i)\}
\]
is linearly ordered by inclusion for every $i$. Call a
column \emph{proper} on $E$ if $N_E(c)\ne E$. The
\emph{proper primal} on $E$ is the graph on these rows
joining two of them when some proper column sees both.

The existence criterion is the weakly simplicial
vertex characterization~\cite[Proposition~1]{weaksimplicial}.
We give a construction because we need the recursive
domains of the order.

\begin{lemma}[An order and its recursive domains]\label{ib:order}
A bipartite incidence is chordal bipartite if and only
if it has a $\beta$-order of its rows. In this case the
proper primal on every $E$ is chordal and every maximal
clique of size at least two in it is a proper column
trace. One can construct the order in polynomial time
by the recursion below.
\end{lemma}
\begin{proof}
For three consecutive rows $a,x,b$ on a path with
intervening columns $c,d$ suppose
\[
          c\in N(a)\setminus N(b),\qquad
          d\in N(b)\setminus N(a).
\]
In a $\beta$-order, $x$ cannot be earlier than both
$a,b$, since $N_{E_i}(c)$ and $N_{E_i}(d)$ would be
incomparable at the removal of $x=r_i$. The first
row on a hole violates this property.

\step{The proper primal}
Suppose now the incidence is CB. A chordless cycle
of length at least four in the proper primal lifts
to a hole by selecting one proper column per edge.
A selected column meeting a third cycle row would
give a chord. For a nonsingleton clique not covered
by any proper column choose an inclusion-minimal
uncovered subset. It has at least three rows. For
each of three selected rows a proper column contains
all the others and misses that one. These six sites
induce a six-cycle. Thus every nonsingleton clique
is covered, with equality for a maximal clique.

\step{The recursive call}
A call $(E,S)$ orders $E\setminus S$, leaving the suffix
$S$ present throughout. Here $S$ is empty or the trace
of a proper column on $E$. Start with all rows and
empty suffix, and handle $|E|\le1$ directly. Join the
clique trees of the proper primal arbitrarily and root
at a bag containing $S$. For a bag $K$ put
\[
    S_K=\begin{cases}
             S & K\text{ is the root},\\
             K\cap\operatorname{parent}(K)&\text{otherwise}.
        \end{cases}
\]
Process bags with descendants before ancestors,
concatenating the outputs of the calls $(K,S_K)$.
The suffix in a child call is empty or a proper
column trace there. For a nonroot bag this follows
from the description of its parent clique and
maximality. At the root, if $S$ itself is a maximal
clique, $S_K$ can be the whole root bag. In that
case skip this empty output. Every bag in a nonsingleton
call is strictly smaller than $E$. At each depth the
outputs partition subsets of the original rows,
because a row outside $S$ is introduced only at its
highest bag, its \emph{top}. Skipping empty outputs
therefore gives polynomially many calls.

\step{Why the concatenation works}
For a row being removed at top $K$, all remaining
rows of any proper column through it are in $K$.
Indeed a bag containing the column trace lies at
or below $K$. Each row still present there reaches
$K$ by connectedness of its occurrences and the
order of processing. At this step the nestedness
test on $K$ thus compares the full remaining traces
of these columns. Universal columns contain every
remaining row. Induction gives a $\beta$-order,
with the output of each call consecutive.
\end{proof}

Two consequences will be used repeatedly, also with
the shores exchanged. In a CB incidence,
\begin{equation}\label{ib:two}
  \forall C\quad\exists C'\subseteq C,\quad
       |C'|\le2,\qquad
       \bigcap_{c\in C}N(c)=\bigcap_{c\in C'}N(c),
\end{equation}
where $C$ is a set of columns and the empty intersection
is the whole row shore. Otherwise an inclusion-minimal
generating family has three distinct members each with
a row missed by it alone, again giving a six-cycle.

On an induced row-to-row path the row ranks first
increase and then decrease, allowing either part to
be empty. This follows from absence of a local minimum.
It holds as well for a concatenation of such paths
when the two columns at each join distinguish the
immediate row flanks, even with distant repetitions.
Moreover, the neighbors of any column along a single
induced path are consecutive among its rows. For a
column off the path a gap would close a hole, and for
a column on the path this follows from inducedness.
Thus a path with both ends in an intersection
of column neighborhoods has all its rows there.

\subsection{Selecting first letters}\label{ib:letters}
We need a selection rule in which a comparison of
two unknown ranks can control many different tests.
It is important that the number of \emph{different
answers} be small. A single answer may be used
many times.

\begin{lemma}[Support under one strict comparison]\label{ib:valuation}
In Lemma~\ref{S:lem:basis} allow each output a list of
tests. A test is a polynomial nonvanishing condition and,
optionally, one comparison $x_i<x_j$ of ranks. Use
$O(K)$ controls and ranks in total and polynomially many
tests of bounded degree. Count an output if any of its
tests holds. The list and time bounds hold with a constant
increase of the degree.

More generally a test can ask whether a bounded-degree
polynomial in the hidden controls has negative valuation
after a Laurent series substitution, in the bit model of
Lemma~\ref{val:select}. Here $\nu(f)$ is the least exponent
of $z$ with nonzero coefficient, and $\nu(0)=+\infty$.
\end{lemma}
\begin{proof}
Replace ranks by integers preserving comparisons. Use
hidden variables with intended values $z^{x_i},z^{-x_i}$.
For an ordinary polynomial $p$ independent of $z$,
\[
     \nu(p z^{x_i}z^{-x_j})<0
       \quad\Longleftrightarrow\quad
      p\ne0\ \text{ and }\ x_i<x_j.
\]
When no comparison is required use a common variable
for $z^{-1}$. This adds at most two to the degree.

Write $p_{va}$ for the resulting tests and $w_v$ for
the Vandermonde column of output $v$ of height the
support cap, as in Lemma~\ref{S:lem:basis}. Use columns
$p_{va}w_v$ in Lemma~\ref{val:select}. For the active
set $A$ within the cap let $h_v=\min_a\nu(p_{va})<0$
for $v\in A$. Take a constant linear form $\lambda_v$
equal to one on $w_v$ and zero on the other columns
indexed by $A$. The forms $z^{-h_v}\lambda_v$ meet
the two requirements of Lemma~\ref{val:select}. At
$v$ some test attains $h_v$, and outside $A$ all
scaled values have positive valuation. The algorithm
needs neither the ranks nor the series.
\end{proof}

\begin{corollary}[First positions and ties]\label{ib:extreme-bit}
Consider an unknown ordering of blocks of symbols,
with symbols of the same block tied. On a nonempty
set $T$ of at most $a$ symbols, for fixed $a$, a
single valuation test can require a specified $i\in T$
to be first alone or to be among the first. There
are two shared controls per symbol. The same assertion
holds for last positions.
\end{corollary}
\begin{proof}
Assign weight $s_i$ to the block of $i$, using powers
of $a+2$ with earlier blocks receiving larger powers.
Use hidden controls $z^{s_i},z^{-s_i}$ and test
\begin{equation}\label{ib:extreme-monomial}
           \nu\left((z^{-s_i})^c
                 \prod_{j\in T\setminus\{i\}}z^{s_j}\right)<0.
\end{equation}
For $c=1$ a tied competitor alone suffices to make
the exponent nonnegative, and all strictly later
terms sum to less than $s_i$. For $c=a$ a tie is
permitted, but a single earlier term exceeds $a s_i$.
Reverse the order for last positions. Only the
bounded-degree monomial in the hidden controls is
constructed. None of the integer powers $s_i$ needs
to be written by the algorithm.
\end{proof}

\subsection{Linear observations for bounded witnesses}\label{arms:whole}

We frequently need to mark actual vertices in a graph
whose surviving induced subgraph is unknown. The following
lemma applies, for example, when a yes answer is witnessed
by a short path. It also preserves a no answer if we put
back every purchase outside the marked set.

A question $i$ has an explicit family $\mathcal H_i$
of witnesses, each a set of at most $a$ sites of a ground
set $V$, for fixed $a$. Its answer on $U\subseteq V$ is
\[
           h_i(U)=[\exists W\in\mathcal H_i:\ W\subseteq U].
\]
Allow each question any of the activations of
Lemma~\ref{ib:valuation}, on $m$ common controls. A question
is relevant if at least one of its tests succeeds.
Fix the controls and a reference purchase $X$ of at most
$k$ sites. Relevance stays fixed when we restrict the
witness ground. Assume
\begin{equation}\label{arms:critical}
 \left|\{v\in U:\exists\,i\text{ relevant},\
             h_i(U)>h_i(U-\{v\})\}\right|
                  \le b\qquad (U\subseteq V-X).
\end{equation}
Equivalently, on each such $U$ we can supply one witness
per relevant yes answer using at most $b$ sites in total.
Indeed, any such supply contains every indispensable
site. Conversely an inclusion-minimal supply consists
of sites indispensable on that smaller ground.

\begin{lemma}[The union of the witnesses]\label{arms:union}
Suppose there are polynomially many questions in
$t=k+b+m+16$, with witness and activation lists of
total polynomial input length. At every fixed rate in
$t$ we can deterministically offer linear lists $M$.
For each reference and setting satisfying
\eqref{arms:critical}, one list gives simultaneously
for all relevant questions
\begin{equation}\label{arms:three}
          h_i\big(V-(M\cap X)\big)=h_i(V-X)=h_i(M-X).
\end{equation}
Consequently every purchase $Y$ agreeing with $X$ on
$M$ preserves all these answers, with no bound on $|Y|$.
\end{lemma}
\begin{proof}
\step{Reduce the witness ground}
First use the saturated-subset reduction of
Lemma~\ref{ori:screenkernel} per question
at cap $k$. Take the union of the retained
supports and restore \emph{all} original
witnesses contained in this ground. This
gives polynomial ground and family sizes,
preserving the answers through $k$ while
retaining the restriction hypothesis. Indeed
a negative answer is precisely a hit on all the
witnesses, and any restriction of the reduced
ground now has exactly its original witnesses.

\step{The expected number of remaining sites}
Write $U$ for the current ground, initially the
polynomial ground just constructed. Consider all original
witnesses contained in $U$. For an independent sample $S$ of surviving
sites at density $\rho$ call $W-S$ a residue
of a witness $W$. Keep all inclusion-minimal
residues per family, including in this
minimization the witnesses using buyers.
A live residue uses only survivors. Let $L_0$
be the union of the live minimal residues
of relevant questions. We claim
$\mathbb E|L_0|\le b\rho^{-a}$.

Fix a survivor $v$. Order the pairs of a
relevant question and a surviving witness
$W$ for it containing $v$. Call a pair
available when $S\cup W$ contains no witness
for that question missing $v$. Membership
in $L_0$ implies availability of some pair,
since such a witness would give a strictly
smaller residue. Condition on all sample
bits outside a given $W$. If the pair
can be first available, adding all of $W$
to the sample leaves it available and
cannot make an earlier unavailable pair
available. Thus the probability that this
pair is first available and fully sampled
is at least $\rho^a$ times the probability
it is first available. In that event $v$
is individually necessary on $S$. Summing over
the disjoint first choices at each $v$ gives
\[
       \rho^a\Pr[v\in L_0]\le
       \Pr[\exists\, i\text{ relevant},\
                          h_i(S)>h_i(S\setminus\{v\})].
\]
Now sum over $v$ and use~\eqref{arms:critical}.

\step{One restriction}
For a proposed sample $S$ and each question, compute
its minimal residues, including an empty residue when
available. For each site of a minimal residue $A$ take
the tests of that question multiplied by
\[
                       \prod_{x\in A} g_X(\alpha_x),
\]
where $g_X$ is the survival polynomial of~\eqref{ori:rootpoly}.
The survival factors are constant in the valuation
parameter. Consequently the active outputs are exactly
$L_0$. Use Lemma~\ref{ib:valuation} with the cap below
to offer $L\subseteq U$ containing these outputs.

Record a positive hit on each minimal residue not
contained in $L$, activated by the original question
guard. At the intended setting every such active
residue meets $X$. Pass to the smaller ground
\[
                            U'=S\cup L .
\]
The sample leaves every purchase decision free in the
output, unless it is observed for another reason. We
will require only one subhitter for all recorded hits.

\step{Size and cost of a restriction}
Write $n=|U|$ and $u=\lceil\log_2(n/t)\rceil$,
stopping if $n\le 2^{u_0}t$ for a sufficiently large
constant $u_0$. Use a dyadic density
$1/(2u^6)\le\rho\le1/u^6$. Sample all of $U$ and
guess the sampled buyers, removing them from the sample.
On the intended branch this leaves an independent
sample of the surviving ground in the expectation
calculation. We can achieve simultaneously
\[
       |S|\le8\rho n,\qquad
       \#\{\text{sampled buyers}\}\le8\rho t,\qquad
       |L_0|\le 8(b+1)\rho^{-a}.
\]
Indeed the independent experiment satisfies these
bounds with positive probability by Markov's inequality.
To enumerate seeds, fix the buyers and relevance flags
for the analysis only. Membership of a site in $L_0$
is a constant-depth Boolean circuit of polynomial
size in $t$. Test membership in a live residue and
absence of a strictly smaller residue of the same
question. Each residue involves at most $a$ sample
flags. Implement a dyadic coin by an AND of
$O(\log(u+2))$ bits, choosing a power of two for
$1/\rho$. By Braverman's theorem~\cite{prior:braverman},
polylogarithmic independence gives inverse-polynomial
error small enough to increase the expected union size
by at most one. The other two estimates use first
moments alone.

Generate the independent bits to this order by evaluating
polynomials of degree below the independence order at
distinct elements of a binary field of polynomial size,
using one fixed coordinate of each evaluation. Enumerate
all seeds and all choices of at most $\lfloor8\rho t\rfloor$
sampled buyers. The logarithmic cost is at most
\[
 O\big(\rho t\log(2+n/(\rho t))\big)+\log^{O(1)}t
                  =O(t/u^5)+\log^{O(1)}t .
\]
Only the size bounds are enforced on arbitrary branches.

In Lemma~\ref{ib:valuation} take total scale
$K=O(tu^{6a})$ covering both the support cap and
the controls. Use level $j=\max(1,\lfloor t/u^6\rfloor)$.
The output size and logarithmic cost, apart from
polynomial work, are bounded respectively by
\[
       K(K/j)^{O(1)}=t\,u^{O(1)},\qquad
       O\big(j\log(2K/j)\big)
        =O(t\log(2+u)/u^6)+\log^{O(1)}t .
\]
Thus $|U'|\le8n/u^6+t\,u^{O(1)}\le n/2$ above a
sufficiently large cutoff. The integer $u$ decreases.
Summing both costs over $u>u_0$ gives an arbitrarily
small rate by taking $u_0$ large. The additive seed
costs sum to $o(t)$ over $O(\log t)$ rounds. Each node
processes polynomial-size data. The number of nodes
multiplies the work per node, so the exponent on the
original input stays uniform.

\step{Reserve one subhitter and lift}
At the end choose in the analysis a minimal
$D\subseteq X$ meeting the active recorded hits from
\emph{all} rounds. For each hit $A$ and $v\in A$
multiply its guard by the survival product for $A-\{v\}$
using $g_D$ in place of $g_X$. A site is active precisely
when it is the unique member of $D$ on some active hit.
The active support is therefore $D$. By
Lemma~\ref{ib:valuation} we can offer a linear set
containing $D$ at a further arbitrarily small rate.
Take $M$ to be this entire offer together with the
last ground.

Put $R=V-(M\cap X)$. Each intermediate sample survives
in $R$ because it avoided $X$. A relevant witness in
$R\cap U$ has a minimal residue contained in its residue.
That minimal residue belongs to $L$, since otherwise
the reserved hit would meet it. Its realizing witness
is therefore contained in $R\cap(S\cup L)=R\cap U'$.
Every yes answer on $R$ has a witness on the initial
reduced ground since $|V-R|\le k$. Repeating the
argument down to the last ground gives a witness
on $M-X$. The reverse implications in~\eqref{arms:three}
follow from inclusion. The same inclusions put $V-Y$
between the two outer sets for any agreeing $Y$.
\end{proof}

An application may require a hit in each of many sets
without prescribing the hit. We call a member of the
ground set a \emph{letter} and a subset a \emph{dictionary}.
The following criterion uses the different possible
singletons on arbitrary restrictions.

\begin{lemma}[A dictionary of answers]\label{ib:dictionary}
Let $V$ be a ground set and $\mathcal H$ a family of
subsets, both of size $(t+1)^{O(1)}$ for $t\ge1$. Each
set has activation tests as in Lemma~\ref{ib:valuation}
on $O(t)$ controls. There may be polynomially many tests
in the full input length. For a fixed setting let
$\mathcal A$ be the enabled family. Suppose
\begin{equation}\label{ib:singletons}
 \left|\{x\in W:\exists H\in\mathcal A,\ H\cap W=\{x\}\}\right|
                   \le b\qquad(W\subseteq V),
\end{equation}
where $b=O(t)$. At every fixed rate in $t$ we can
deterministically offer dictionaries of size $O_\epsilon(t)$.
For each setting satisfying~\eqref{ib:singletons} some
dictionary meets every nonempty enabled set.
\end{lemma}
\begin{proof}
Give each set a question with the singletons of its
letters as witnesses. Take $X=\emptyset$ and $k=0$.
Then~\eqref{ib:singletons} is exactly
\eqref{arms:critical}. Increase $b$ to at least $t$
to account for the polynomial number of questions.
Apply Lemma~\ref{arms:union} and take $M$ for the
dictionary. In this singleton case the missed-union
test is a DNF, so Bazzi's theorem~\cite{bazzi} also
suffices for the sampling step.
\end{proof}
\section{Making the gaps between marks short}\label{ib:marking}

Write $G$ for the input incidence and $R,Z$ for its
eligible rows and columns. A \emph{letter} here is a
protected column. In $G-Z$
a \emph{private arm} joins two distinct members of $R$ by
an induced path whose interior is protected.
For distinct $i,j,l\in R$ take all starts $j,c,x$
of private $j,l$ arms with $c$ missing $i$, allowing
$x=l$. Let $\mathcal P(i,j,l)$ consist of these pairs
$(c,x)$. The request for this triple is
\begin{equation}\label{ib:request}
  D(i,j,l)=
     \bigcap_{(c,x)\in\mathcal P(i,j,l)}
     \bigl((N(j)\cap N(x))\setminus(N(i)\cup Z)\bigr).
\end{equation}
Any answer can replace the first column of \emph{every}
listed start and avoids the preceding row $i$.
Use the empty set when there is no start. The sets
are static. For a proposed start with $x\ne l$
require $c$ to miss $l$, exclude further neighbors
of $c$ other than $x$ and allow no further column
seeing $j$. A shortest continuation through the
allowed sites suffices.

\paragraph{When is a request needed?}
Fix a constant $q\ge4$. The value $q=4$ suffices for
this proof. We will also use $q=6$ in
Section~\ref{window:setup}. A \emph{trigger} is a sequence
of $q$ distinct eligible rows admitting private
arms between successive rows with the following
properties. At each join the two columns are
distinct and each misses the other immediate
row flank. Moreover at the center of each
consecutive triple the first column of either
outgoing arm misses the opposite eligible end.
No disjointness of different arms is required.
The test is polynomial. Fix the two end steps
of each arm, checking arms of length at most
six directly. For longer arms require the fixed
two-step end paths to have exactly the indicated
induced incidences. Exclude the outer two sites
of each and their other neighbors from a shortest
connection of the inner tips.

\begin{lemma}[Marking the answers]\label{ib:requests}
At every fixed rate in $p+1$ we can offer sets of $O_\epsilon(p+1)$
columns containing $Z$. For any purchase leaving a CB incidence,
one offered set meets at least one request of every trigger whose
rows survive. Use the $2(q-2)$ oriented consecutive triples of the
trigger as its requests.
\end{lemma}
\begin{proof}
Keep one letter from each nonempty request and let $V$
be their union. This fixed alphabet has size at most $|R|^3$.
In the analysis fix a purchase leaving a CB graph and
take a $\beta$-order of the surviving rows in $G-Z$.
Enable a request at a trigger when all its rows survive
and $j<l$ in this order. The activation uses a product
of at most $q$ survival bits and one rank comparison.

\step{An enabled request exists and is nonempty}
Along a witnessing concatenation the ranks increase
and then decrease by Section~\ref{ib:beta}. The same
holds on its subsequence of trigger rows. Of at least
four distinct ranks, three consecutive ones increase in
one of the two directions. Moreover, in any enabled
direction $j<l$ forces $i<j<l$. Every private arm in
$\mathcal P(i,j,l)$ survives. On such an arm $j<x$,
since an initial decrease would force a decrease all
the way to $l$. The columns through $j$ have nested
traces on the remaining rows. The sets of these
columns seeing $x$ are therefore nested as $x$ varies.
Removing $N(i)\cup Z$ preserves nesting, and every
one of these sets contains its own start column $c$.
There is at least one start, by the trigger condition.
Hence their intersection is nonempty and meets $V$.

\step{Count singleton traces}
Restrict $V$ arbitrarily to $W$. Sort its letters in
decreasing lexicographic order on the surviving rows,
reading the last row first and breaking ties consistently.
For each surviving eligible $a$ write $L_a$ for its
incident letters in this order. For $i<j$ the common
letters are a prefix of $L_i$, since on the rows from
$i$ onwards the traces at $i$ are nested. Thus the first
letter of $L_j$ missing $i$, when it exists, is precisely
the next letter after the common prefix of $L_i,L_j$.
If $D(i,j,l)\cap W\ne\emptyset$, this letter belongs to
that intersection. Indeed, among the letters incident
with $j$ and missing $i$ it has largest remaining trace
at $j$, so it sees every required $x>j$.

In the prefix tree of the $L_a$, retain the root, every
list end and every branch node. Suppress other nodes.
Each of the first differing letters just identified
begins an edge in this tree. There are at most $2|R|$
such edges. This proves~\eqref{ib:singletons} on every
restriction, even if a letter answers many requests.
Apply Lemma~\ref{ib:dictionary} on $V$ and add all of $Z$.
\end{proof}

For each offer mark its columns. For every trigger whose
requests all miss the marks, add a clause requiring the
purchase of at least one of its $q$ rows. By
Lemma~\ref{ib:requests} a feasible purchase satisfies the
clauses on some offer. If $|R|<q$, use $Z$ alone.

\begin{lemma}[The gap bound]\label{ib:short}
After these clauses, if a hole survives then some
hole uses at most $2q$ eligible sites, or some
hole has at least three marked columns and at most
$q-1$ eligible sites strictly between successive
marked columns.
\end{lemma}
\begin{proof}
Take a hole with the fewest unmarked columns.
Suppose a mark-free interval has $q$ eligible
rows, and take $q$ consecutive such rows. Their
arms give a trigger, also when the whole cycle
is unmarked. In a direction with an offered
answer, write $i,j,l$ for the oriented triple and
replace the segment $j,c,x$ by $j,c',x$
using a marked column of $D(i,j,l)$. This is
valid for the actual start by~\eqref{ib:request}.
The column $c'$ is protected and misses $i$.
Keep the two original columns flanking $i$.
The modified return between them away from $i$
avoids all other neighbors of $i$, and none
of its rows sees both flanks, since the rows
are unchanged. Hence a shortest return on these
vertices has length at least four and closes
an induced hole with $i$. It has lost $c$ and
gained no unmarked column, a contradiction.
This argument allows repetitions on the modified
walk. Each open gap therefore has at most $q-1$
eligible rows and no eligible column. With no marks
there are at most $q-1$ eligible rows. With $m=1,2$
marks there are at most $m(q-1)+m\le2q$ eligible sites.
\end{proof}

\paragraph{Two kinds of bounded guards.}
Enumerate sets of at most $2q$ eligible names.
If their sites together with all protected sites
contain a hole, require a purchase in the set.
We use here polynomial recognition, for instance
by removing any row with nested columns successively
as justified by Lemma~\ref{ib:order}. A valid incidence has
such a row and remains valid on removal, whereas
a successful order excludes all holes.

Transpose the graph so that the marks are now
on the row shore. For every three distinct marks
with specified middle, look for two induced arms
from the middle to the flanks, without internal
marks and with at most $q-1$ eligible internal
positions each. The two columns at the join
must distinguish the immediate row flanks.
For each choice of permitted eligible interiors
it suffices to keep one such pair if one exists.
Guess the first two steps on each side and use
the preceding continuation test. Guard a saved
pair by the actual eligible names it uses.
The list of arms is polynomial in $p$ and the
number of marks, even when the paths themselves
are very long.

\begin{lemma}[The order on the marks]\label{ib:extreme}
For a fixed purchase the original clauses and the CB test
hold if and only if on some offer the original, trigger
and small-hole clauses hold and there is a linear order
of the surviving marks satisfying
\begin{equation}\label{ib:flanks}
  \text{the saved pair }(a,v,b)\text{ survives}
          \quad\Longrightarrow\quad a<v\text{ or }b<v.
\end{equation}
Here $v$ is the common end of the two arms.
\end{lemma}
\begin{proof}
For necessity take the offer of Lemma~\ref{ib:requests}
and a $\beta$-order in the transposed survivor.
The ranks first increase and then decrease along the
concatenation of the two arms, so the middle mark
cannot be first. For sufficiency suppose a hole remains.
The small-hole clauses exclude the first alternative
of Lemma~\ref{ib:short}. On a hole in the second
alternative take its earliest mark $v$ and the two
neighboring marks $a,b$ in cyclic order. The arcs
give a permitted pair. For the eligible interiors
of those arcs the saved pair may use different protected
sites, but all its eligible sites survive. This
contradicts~\eqref{ib:flanks}.
\end{proof}

\paragraph{Two ways to finish.}
At $q=4$ we test at most eight names at a time for
the small holes and permit at most three eligible
internal sites on each saved arm. In general the
guard in~\eqref{ib:flanks} uses at most $2q+1$ names.
The order condition is exactly a guarded prohibition
on the first of three symbols. Theorem~\ref{eg:main}
thus gives a short proof of the unit-price bound in
Theorem~\ref{ib:main}. Use the $p$ purchase bits and
one symbol per mark, with absence determined by the
owner. The theorem's proof does not use the incidence
verifier. For minimization combine the minimum values
on the different offers at successively smaller fixed
rates, as in Proposition~\ref{g:three}.

We give a direct proof as well. It describes the order
by small component tests, the method also used on
clique trees in Section~\ref{B:sec:order}. In particular
it provides the local comparisons used for distance
heredity in Section~\ref{chap:distance}.
\section{Describing a small part of a long order}\label{ib:coarse}

After the transposition let $t$ count the marked rows.
Put
\[
            M=p+t+16,\qquad h=\lceil\log M\rceil^3 .
\]
The hierarchy has two kinds of trees. The recursion tree
of Lemma~\ref{ib:order} describes which suborders are
consecutive. Inside one call, a clique tree tells us which
comparisons between these suborders can matter. We sample
the first tree to name a few calls, then sample a clique
tree inside each named call. This keeps the number of
long addresses below the number of symbols by a factor
of order $h$.
We have polynomially many saved pairs of arms in
$M$. Each arm has boundedly many eligible positions.
The number of protected positions is unbounded.
For coverage fix a chordal bipartite survivor and
the order construction of Section~\ref{ib:beta}.
For soundness we will insist only that all certified
comparisons hold in one decoded order.

\subsection{Short addresses for protected columns}\label{ib:address}

A \emph{join tree} on the columns is a tree in which
each nonempty row neighborhood induces a connected
subtree. The tree edges need not be incidences.
The symmetric definition applies to the rows.

\begin{lemma}[A tree for the columns]\label{ib:join}
Every CB incidence with at least one column has a
join tree on the columns, constructible in polynomial
time. After an arbitrary deletion of rows, the component
partition on columns is obtained by cutting each tree
edge whose two ends have no surviving common row.
\end{lemma}
\begin{proof}
Take a $\beta$-order $c_1,\ldots,c_n$ of the columns
by Lemma~\ref{ib:order}. Join each $c_i$, $i<n$,
to a later column with the most common rows. The sets
$N(c_i)\cap N(c_j)$, $j>i$, are nested. Two incomparable
sets would give two rows through $c_i$ incomparable on
the remaining columns. Thus every row through $c_i$
that also sees a later column sees the chosen successor.
The edges point forward and lead to $c_n$, and all
occurrences of each row lead to its last occurrence.
This proves the subtree property. After deletions,
each uncut tree edge is witnessed by a surviving row.
Conversely each step through such a row can be
expanded along its uncut subtree.
\end{proof}

\begin{lemma}[Addresses for masked connectivity]\label{ib:profile}
In a fixed CB incidence $F$ specify $q$ columns $D$
and at most $q$ row probes $P$. For a column $z$ record
\[
     \left(N_F(z)\cap P,\quad
       \text{partition of }D\text{ by connectivity in }
                                 F-N_F(z)\right).
\]
There are $O((q+1)^3)$ different records, enumerable
in polynomial time.
\end{lemma}
\begin{proof}
For a join-tree edge $e=uv$ let $W_e=N_F(u)\cap N_F(v)$.
By Lemma~\ref{ib:join} the mask of $z$ cuts exactly those
edges with $W_e\subseteq N_F(z)$.

In the subtree spanning $D$ keep its specified
nodes and its branch nodes and suppress the other
degree-two vertices. This leaves $O(q)$ segments.
The cases $q\le1$ are immediate. In each direction
of a segment list its edges as $e_1,\ldots,e_a$.
For this direction choose
\[
       j=\max\left\{u:W_{e_u}\subseteq
                              \bigcap_{i<u} W_{e_i}\right\},
\]
where the first edge always qualifies. If the projection of $z$ to the spanning
subtree lies on the entry side, the segment
is broken precisely when
$W_{e_j}\subseteq N_F(z)$. Indeed all witnesses
of a broken edge extend back to $z$ along the
preceding edges. Its index therefore qualifies,
and the last qualifying set is contained in
every earlier one.

Record the projection as a retained node or
an open segment, with one extra bit for blockage
of the exceptional segment. This fixes the entry
side for every other segment. Each selected
witness test uses at most two row incidences
by~\eqref{ib:two}. An empty witness set always
blocks. Thus it remains to record a trace on
$O(q)$ rows. On $a$ specified rows, a column
trace is determined by at most two of its
positive rows. Take generators of the common
neighborhood of all the positive rows. A row
sees every column of this common neighborhood
exactly when it is positive, since $z$ belongs
to the neighborhood. In particular, for a row probe set $P'$
and a suitable $I\subseteq P'$ of size at most two,
\begin{equation}\label{ib:probes}
       N_F(z)\cap P'
          =\left\{x\in P':\bigcap_{i\in I}N_F(i)
                                      \subseteq N_F(x)\right\}.
\end{equation}
Use $P'$ consisting of the witness probes in both
directions and the original probes $P$. There are
$O((q+1)^2)$ traces on this fixed set and $O(q+1)$
projection records including the extra bit. This
gives the claimed cubic bound. Test the actual
columns and remove duplicates.
\end{proof}

If some of $a$ row probes may be deleted, the
same construction~\eqref{ib:probes} on the protected columns
gives a list of $1+a+\binom a2$ \emph{possible}
traces. For each set of at most two probes use
all probes seeing their entire common protected
neighborhood. For every protected column, on
a true survivor some trace in the list agrees
on every surviving probe by~\eqref{ib:two}.
Agreement on the deleted probes is unnecessary.
For an eligible column one may simply name it.

\subsection{A hierarchy of sampled calls}\label{ib:levels}
\step{The recursion tree}
In the recursion of Section~\ref{ib:beta} give
one unit to each output leaf representing a
surviving marked row. Mark a call in postorder
when its accumulated unremoved weight exceeds
$h$, passing zero upwards at a mark. Include
the root and close under least common ancestors.
There are $O(1+t/h)$ named calls. Between a
named call and each of its next named descendants
record the output of its immediate child containing
that descendant. Call this the containing group.
The different containing groups at a call are
disjoint by the closure. Each has at most $h$
marked output rows outside the specified descendant,
since these contributed to the unremoved weight
of the immediate child unless that child was
itself the named descendant. Their order can be specified by short ranks.

More precisely, write $O(C)=E_C\setminus S_C$ for the
output of a call $C$. For a named descendant $D$ with
next named ancestor $C$, let $C_D$ be the child of $C$
towards $D$. The containing group is $O(C_D)$. In
the order restricted to the surviving marked rows
it is the concatenation
\[
       \underbrace{P_{CD}}_{\text{short prefix}}
             \quad O(D)\quad
       \underbrace{Q_{CD}}_{\text{short suffix}},
       \qquad |P_{CD}|+|Q_{CD}|\le h ,
\]
where the middle output is also restricted to marked
rows. Hence even a very deep recursive order requires
at most two short ranks for a row that leaves this
route, namely a side and a position within the side.

\step{The local clique trees}
At a named call collapse each containing group to one
symbol and use one ordinary symbol per other marked
output row. Every ordinary symbol accounts for a
different marked row. Every collapsed symbol accounts
for a different edge in the tree of named calls.
There are $O(t+1)$ symbols in total. At a group top
there is just one collapsed symbol or at most
$h$ ordinary symbols. In its local clique tree
put one unit per symbol at its top. Use the
same postorder marking, include the root and
every collapsed top, and close under least
common ancestors. The total number of named
bags is again $O(1+t/h)$. Each open component
has at most $h$ symbols, one upper border
and at most one lower border.

\step{Levels and ties}
Give the named bags increasing indices in
descendant-first order starting at one. A
symbol with top at a named bag takes its
index as level and kind zero. In an open
component take the index of its lower border,
or zero if absent, and kind one. Use in order
the level, kind and a short rank within the
named top or open component, with fixed ties.
Within an open component take descendants before
ancestors and respect the recursive order inside each
group. This is consistent with processing tops in
descendant-first order. A named bag precedes the open
component immediately above it, and that component
precedes its upper border.
Open components without a lower border may use
the same short ranks. Conceptually they may first
be processed consecutively. Their orders can
then be interleaved because a proper column
through rows introduced in one such component
cannot contain a row introduced in another.
In particular comparisons within a component
survive this change. A collapsed group stays
consecutive.

A row whose subtree contains a named bag is
initially visible. The largest index of such
a bag is its level, since occurrences are
connected and the marks are closed under least
common ancestors. Collapsed symbols are visible
at their named tops. Every other symbol is a
single row confined to an open component.
Kinds and short ranks use domains of size
$O(h+1)$.

\step{What the algorithm guesses}
The guesses so far are the named recursion
tree, the domains and suffixes for routing,
the containing groups, local bag indices and
their traces, and the tops of collapsed symbols.
Every domain and suffix is an intersection of
column neighborhoods, empty, full or a singleton
by the recursive construction. Only membership
of the marked rows is needed for routing.
For each of at most two generating columns
by~\eqref{ib:two}, either give its eligible identity or
a trace from~\eqref{ib:probes} on the marked rows. An
empty set, a full set or a singleton trace has a direct
address as well. Intersect to obtain the domain and
subtract the suffix to obtain the output. Each address
uses $O(\log M)$ bits even when the graph is very large. For a raw marked row take the first
containing group whose descriptor includes it.
Descend if the lower call's output includes it,
otherwise assign it a short rank before or
after that output. If no group applies put
the row in the current ordinary list. Thus
even inconsistent guesses route each row
only once. Discard layouts exceeding the total
bounds, allowing unused fields on bought rows.
The true surviving routes are reproduced by
some guess. The total cost of all named objects,
including the addresses specified next, is
$O((1+t/h)\log M)=o(M)$ bits. These choices
are enumerated. We do \emph{not} enumerate the
short ranks. The remaining order uses a constant
number of fields per symbol or marked row, each
of domain $\log^{O(1)}M$.
\section{What a protected path must report}\label{ib:check}

At a named call we need to compare two marked rows
routed to distinct symbols. Consider a walk between
them in the proper primal on its domain $E$. A
direct adjacency can always be used. A surviving saved
arm with at least two row steps and both ends
in the domain also gives such a walk. Its rows
stay in $E$ by the consecutive-contact property
of Section~\ref{ib:beta} for each generator of
the domain. Each step is proper since its column
misses some other row of this induced path.
For a single row step use a direct adjacency
only when a proper witness exists.

For such a walk allow a nonempty family of
replacement walks including the given walk.
A named bag is compulsory if every replacement
visits a row occurring in the bag. If there is
such a bag, make its largest compulsory index
a contact value for each initially nonvisible
endpoint. Thus the value of this walk $P$, with its
specified family $\mathcal W(P)$, is
\[
   \max\{j:\ \forall Q\in\mathcal W(P),\
                       V(Q)\cap K_j\ne\emptyset\},
\]
where $K_j$ is the bag of index $j$. If the set is empty, link the two
nonvisible symbols. Three facts will suffice.
\begin{enumerate}
\item In the latter case both endpoints are
indeed nonvisible and in the same open
component. A fixed separating marked bag
would be met by every walk since the union
of its row subtrees is connected.
\item A contact value is at least the level of
either initially nonvisible endpoint. The first
border from its open component toward a compulsory
bag is itself compulsory and has index at least
that level.
\item On a walk given by an arm increasing to
$v$ in the conceptual order within this output,
the value is at most the level of $v$. Each
compulsory bag is met on that actual arm and
its index is bounded by the level of a row
meeting it. This also holds for a direct
adjacency between two ordered endpoints.
\end{enumerate}

\subsection{Obtaining compulsory meetings}\label{ib:tips}
Let $B$ be the surviving marked rows in the call
domain, including suffix rows. Guess whether a
proper column contains all of $B$. If so use
just direct adjacencies between relevant ends,
with the two endpoint rows as walk. If $|B|<2$
there is no question about distinct ends.

Otherwise the universal columns on $E$ are
precisely the surviving columns containing $B$.
Guess at most two marked rows generating their
set by~\eqref{ib:two}. Remove from the completely
protected incidence the columns containing all
these generators. This gives a fixed chordal
bipartite graph $F_0$ for this guess. The choice of at most
two generators is an $O(\log M)$-bit address. Use the
same generators to test properness for eligible
columns when held. The direct adjacencies
have bounded guards on endpoint owners and
at most one column owner.

For a longer arm specify both ends, every
eligible row and both rows next to each eligible
column as explicit positions. In each remaining
run of protected columns between consecutive
explicit rows declare also its first and last
internal protected row explicit when present.
Call these rows the \emph{tips} of the run.
If there are fewer than two distinct tips, keep the
run unchanged. Otherwise keep the steps outside the
two tips unchanged. Between them allow any connecting walk
in $F_0$ on rows of $E$. The list of explicit
positions and tip pairs over all arms has
polynomial size in $M$. For each tip pair
include the first and last columns between
its tips as terminals in Lemma~\ref{ib:profile}.
Figure~\ref{ib:fig:tips} shows which segment may change.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.2cm,y=1cm, every node/.style={font=\small,inner sep=2pt}]
\draw[dim,thick] (0,0)--(2,0) (8,0)--(10,0);
\draw[linkblue,thick] (2,0)--(8,0);
\draw[linkblue,dashed] (2,0) .. controls (3.4,-1.35) and (6.6,-1.35) .. (8,0);
\foreach \a in {0,2,8,10} \fill[ink] (\a,0) circle (3pt);
\foreach \a in {4,6} \draw[thick,fill=white] (\a,0) circle (3pt);
\foreach \a in {1,5,9} \node[rectangle,minimum size=5.8pt,draw=dim,thick,fill=white] at (\a,0) {};
\foreach \a in {3,7} \node[rectangle,minimum size=6.3pt,draw=linkblue,fill=linkblue] at (\a,0) {};
\foreach \a/\b in {0/u,2/r,3/c,7/d,8/s,10/v} \node[above] at (\a,.115) {$\b$};
\node[dim] at (1,-.43) {fixed};
\node[dim] at (9,-.43) {fixed};
\node[linkblue] at (5,-1.38) {possible replacement in $F_0-N(z)$};
\end{tikzpicture}
\caption{A run of protected columns between two explicit
rows. The circles at $r,s$ are the first and last internal
rows, the \emph{tips}. Keep the outer steps. When neither tip
sees $z$, the terminal columns $c,d$ remain attached to them,
so the recorded partition tests whether the middle can avoid
the bag of $z$. The replacement need not use $c$ or $d$.}
\label{ib:fig:tips}
\end{figure}

For each named bag with column $z$ record the
incidences of $z$ on the explicit and marked
rows and the partition of these terminal columns
in $F_0-N(z)$. For a protected proper $z$ these
two records have polynomially many possible
values by Section~\ref{ib:address}. Use the trace
on potentially deleted probes from that section.
For an eligible $z$ compute both records from
its identity. A singleton bag of an isolated
row in the proper primal needs only endpoint
incidences, since no positive-length walk can
visit it. These are the remaining polynomial
address choices per named bag.

Report a compulsory meeting if an explicit
row sees $z$ or the two terminal columns of
some tip pair disconnect in $F_0-N(z)$. To see exactness on the true
guess, suppose no explicit row sees $z$.
The two terminal columns remain attached
to their tips. A connecting walk in the
masked graph shortens to an induced path
between the tips. This path is induced on
its own sites in the survivor. Its rows
belong to $E$ by consecutive contacts with
the generators of $E$. Conversely a permitted
replacement avoiding the bag proves the
recorded connection. Replacements of different
runs can be made independently because a
walk suffices. The explicit tips are needed
here. A shortcut of the entire arm might lose
the ends of a protected run. A protected
tip pair separated by a single column gives two
equal terminals and cannot be disconnected by a
mask missing both tips.

Thus on the guessed layout contact values
and possible links are static, each with a
bounded survival guard. A wrong guess need
not be the record of any real column. Soundness
will use the decoded order alone.

\subsection{A common order from local comparisons}\label{ib:decode}

For each initially nonvisible symbol $x$, order its
contact records by increasing index. Let $\beta(x)$ be
the first active value, with a permanent last entry
$+\infty$. Each guard is a conjunction of a bounded
number of survival literals, so Lemma~\ref{trees:menus}
at scale $M$ gives short menus containing these minima
on one offer. We allow a symbol to select any entry of
its menu. The interpretation as an upper bound on the
geometric level is needed only for coverage.

\step{Make a component test}
The vertices are the initially nonvisible symbols.
Each is an ordinary marked row and is active precisely
on survival. For each possible link use in Lemma~\ref{S:edges}
a pair consisting of the link and its guard names,
with $U$ the purchase. On a true assignment a link
component is contained in one open component, hence
has at most $h$ symbols. Take an offered graph $W$
and give each symbol a color in $1,\ldots,1+h\Delta(W)$.
Join two active symbols if they are adjacent in $W$
and of the same color. This test reads only the two
letters. Require components of size at most $h$.
By Corollary~\ref{S:partition}, on a covering choice
these can be exactly the actual link components.
Extra edges on other choices are harmless because we
will enforce consistency on the resulting components.

\step{Decode comparisons}
Use the levels of initially visible symbols as given.
For the others use their chosen bounds $\beta(x)$ and
take the components just constructed as groups in
Lemma~\ref{B:levels}. Each tail consists of the kind,
short rank and a fixed tie breaker from
Section~\ref{ib:levels}. Apply~\eqref{B:leveltests},
requiring in its last line a same-color edge of $W$
with active ends. This proves equal assigned levels,
using no access to a third letter.

Compare two marked rows where their routes first
separate. Within a containing group use the explicit
ranks before and after the lower call's output.
Otherwise use the tests on distinct local symbols.
Expanding the symbols recursively gives one linear
order, so all the resulting comparisons are sound.

\step{Coverage on an increasing arm}
An actual link is certified by the last test, since
its two ends have the same true level. Otherwise
a compulsory contact on the arm gives, for every
initially nonvisible endpoint $x$ and upper end $v$,
\[
       \ell(x)\le\beta(x)\le
       \text{contact index on the arm}\le\ell(v).
\]
The outside inequalities are the second and third
facts of Section~\ref{ib:check}. In particular $v$
has a given level or a tight bound. The second case
of Lemma~\ref{B:levels} certifies the comparison.
The same argument works for a direct adjacency.

\begin{lemma}[One certified flank]\label{ib:certified}
On the choices induced by a CB survivor,
every surviving saved pair has an end certified to
precede the middle. The choices of the component tests
and menus can be made simultaneously for all pairs.
\end{lemma}
\begin{proof}
It remains to justify that one needed comparison
per saved pair has this form. At its middle
$v$ take the immediate row flanks and the
two columns distinguishing them. Descend
through the group introducing $v$ while its
bag still contains both flanks. The columns
are proper on every such domain. Eventually
one flank is outside the introducing bag.
It touches $v$, so its top is strictly below
that bag and it precedes $v$. Along its arm
the ranks continue decreasing away from $v$
by absence of a local minimum. Compare its
marked end to $v$ at their first separation.
A comparison internal to the short ranks
of a containing group is explicit. Within a
single uncollapsed top group its proper bag
gives a direct adjacency. Otherwise a longer
increasing arm lies wholly in the separating
call's output since the output is consecutive.
For a one-step arm, the separating call is
at or above the separation from the immediate
flank, so the distinguishing column is proper
there. Thus the preceding contact or link
argument applies. These comparisons are also
preserved if the orders in different pendant
components are interleaved. No comparison
between two such components uses a link.
The guesses used here were for the whole survivor.
The contact lists use all its saved arms and the
coloring is chosen for all its link components, so
the comparisons are certified simultaneously.
\end{proof}

\closingpiece{166pt}
\begin{proof}[Proof of Theorem~\ref{ib:main}]
Require the disjunction of the two certified
comparisons on every saved pair whose guard
holds. These are bounded-arity restrictions
on the fields and purchase bits. Any solution
of the tests gives an actual order satisfying
the comparisons, hence a chordal bipartite
survivor by Lemma~\ref{ib:extreme}. On a true
solution Lemma~\ref{ib:certified} gives coverage.

For the cost, choose the rate of the dictionary
first. Thereafter $M=p+t+16=O_\epsilon(p+1)$.
All addresses in the two sampling steps together
cost $O((1+t/h)\log M)=o(M)$ bits. Lemma~\ref{S:edges}
also costs $o(M)$ bits. Choose the rate for the
menus at this new scale after fixing the first
constant. Over all named calls there are $O(M)$
symbols, each with a constant number of fields of
polylogarithmic domain. Take the disjoint union of
the component graphs of the calls. Every component
has size at most $h$ and checks its own equalities
and strict inequalities. Testing~\eqref{ib:flanks}
requires only the guard bits and the fields at the
first separations of two pairs of routes. A bound
on the number of purchases uses a linear counter.
Use Lemma~\ref{ori:eval} and
Proposition~\ref{g:three} to conclude.

With binary prices discard purchases above
budget and put $s=k+p+16$. Guess all purchases
of price greater than $\log^2 s$. There are
at most $k/\log^2 s$ of them. Naming them
takes $O(1+k/\log s)=o(s)$ bits. Pin all heavy
bits and charge the guessed cost first. For the remaining prices a
balanced addition tree in radix
$\lceil\log^2 s\rceil+1$ uses $O(s)$ fields
of polylogarithmic domain. At height $j$
there are $O(p/2^j+1)$ values each using
$O(j+1)$ digits. Check addition with the
ordinary carry constraints. This gives the
claimed bound, including recovery. Minimize
by threshold queries.
\end{proof}

\begin{corollary}[Several incidences with shared decisions]\label{ib:circuits}
Let $p$ count the input decisions, the gates of a given
Boolean circuit of bounded fan-in and the total number
of controlled sites in a family of bipartite graphs.
The other sites are protected. The circuit specifies
which controlled sites to delete. Its outputs may be
reused, and there may also be arbitrary bounded-width
clauses on the bits. One can minimize the number of
purchased input decisions through a given budget,
requiring all resulting graphs to be CB, in deterministic
$2^{o(p)}N^{O(1)}$ time. With positive integer prices
and budget $k$ the time is $2^{o(k+p)}N^{O(1)}$.
\end{corollary}
\begin{proof}
Take the disjoint union. Use one name without a graph
site for each input decision. Give every gate and
every controlled site a new bit $y$ and impose the
gate or copy relation by clauses on a bounded tuple.
The bit for a site deletes only that site. Pair each
new bit with a fresh bit $\bar y$ having no site,
imposing $y\lor\bar y$ and $\neg y\lor\neg\bar y$.
These auxiliary names have unit price. With $a$
pairs the expanded cost is exactly
\[
                       a+\sum_i c_i x_i ,
\]
where $x_i$ are the input bits. Use cap $k+a$ in
Theorem~\ref{ib:main} and subtract $a$ from the
minimum. Names without sites may alternatively
be given isolated vertices. There are $O(p)$
names in all. Recovery reads the input bits.
\end{proof}

\begin{corollary}[Kernel on a prescribed domain]\label{ib:kernel}
Theorem~\ref{ib:main} also admits a deterministic polynomial
kernel at parameter $p$ for unit prices or $k+p$ for positive
integer prices. The budget does not increase. The same is
true in Corollary~\ref{ib:circuits} when $p$ counts the
decisions, gates and controlled sites.
\end{corollary}
\begin{proof}
Use the disjoint union if necessary and take all eligible
sites as the exterior in Theorem~\ref{bp:point}. There
are at most $2p$ of them. Keep every name and its original
control of the exterior, and protect the new interior.
For any input decisions the circuit determines a subset
of the exterior, so~\eqref{bp:iff} preserves the answer
pointwise. Distinct fixed-width clauses on $O(p)$ bits
are polynomially many. Cap a unit budget by the number
of decisions and replace each price above $k$ by $k+1$.
All remaining data have polynomial bit length.
\end{proof}
\clearpage
\unit{cbshore}{Finding a repair on one shore}
\section{One name in several chordal tests}\label{shore:joint}

An ordinary chordality test will let us move deletions
on one shore of an incidence. Its difficulty is that a
single name can occur in arbitrarily many of the tests.
Charging once per occurrence would lose the bound.

Let $(G_i)_{i\in I}$ be graphs on subsets of one ground
$V$ of names. A name occurs at most once per graph.
In each $G_i$ specify a public set $A_i$. Assume that
each $G_i-A_i$ is chordal and that their vertex sets
are pairwise disjoint. A private name in one graph can
be public in any number of others. A purchase of a name
costs one and deletes it everywhere. A solution respects
protection, hits all specified bounded-width positive
clauses and leaves every graph chordal.

\begin{theorem}[Overlapping chordal tests]\label{shore:overlap}
Let $D\subseteq V$ be observed. Suppose a bound $q$ is given
such that for every purchase $B$ through $k$ respecting
protection and the clauses and making every $G_i[A_i-B]$
chordal,
\begin{equation}\label{shore:independence}
                  \sum_{i\in I}\alpha(G_i[A_i-B])\le q .
\end{equation}
At every fixed rate in $t=k+q+|D|+2$ we can deterministically
offer linear lists $L\supseteq D$ of physical names. For
every solution $X$ of size at most $k$ some list contains
a solution $Y$ satisfying
\[
                  |Y|\le |X|,\qquad Y\cap D=X\cap D .
\]
In fact, for every $R\subseteq V$ disjoint from all the
initial private sets, the same replacement satisfies
\begin{equation}\label{shore:public}
          Y\cap R\subseteq X\cap R,\qquad
          |Y\setminus R|\le |X\setminus R| .
\end{equation}
\end{theorem}

For example, when all public sets are supplied as unions of
$q$ cliques in total,~\eqref{shore:independence} is automatic.
Only the bound \emph{after} the public purchases is required.
We will apply it first to $X$ and later to a subset $B$ of $X$.

\paragraph{Why we change the private choices twice.}
Write $P_i$ for an enlarged public set to be constructed,
$F_i=G_i-P_i$ and $X_i=X\cap V(F_i)$. For a public
purchase $B$ and a private purchase $Z$ put
\[
          H_i(B,Z)=G_i[(P_i\setminus B)
                             \cup(V(F_i)\setminus Z)] .
\]
Temporarily these two payments need not agree across
different graphs. The following table describes the proof.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
Public & Private in $G_i$ & Reason for the step\\
\midrule
$X$ & $X_i$ & Reference solution\\
$X$ & $Z_i$ & Confine private choices to linear lists\\
$B\subseteq X$ & $Z_i$ & Identify necessary public payments\\
$B$ & $X_i$ & Return to the reference private choices\\
$B$ & $Y_i$ & Keep every shared payment of $B$\\
\bottomrule
\end{tabular}
\end{center}
Only the last row will be used to bound the cost of
the physical union. The algorithm computes offers for
the entries of the table without guessing the subsets
shown in it.

\subsection{Preparing the contacts}\label{shore:prepare}
Fix a reference solution $X$, $|X|\le k$. In a chordal graph,
any chosen set of vertices can be covered by as
many clique bags as its independence number.
Apply the deepest-top rule to the occurrence
subtrees, selecting disjoint ones along with
a piercing of equal size.

Apply the first part of Section~\ref{dt:prepare}
on the disjoint union of all private clique
forests, with the following change. Use connected
sets touching \emph{three} pairwise nonadjacent
surviving public vertices. The number of disjoint active subtrees
in this packing is at most
\[
              k+2q .
\] At most $k$ disjoint witnesses
contain a private purchase since the private
grounds are disjoint. In the true survivors
mark at most $q$ home bags for the original
public sites and close under branching.
An intact witness has to meet a mark in
these trees. Otherwise its occurrence union
has at most two bordering marks, and each
of the three contacting public subtrees
would have to pass one of those borders
on its way to its home. The intact witnesses
are anticomplete within a graph and hence
have disjoint occurrence unions also in the
true clique trees. This proves the bound.
For a proposed triple $U$ test
$\prod_{x\in U}g_X(\alpha_x)\ne0$ using~\eqref{ori:rootpoly}.
To find a witness inside a region of the private clique
tree, keep the vertices with occurrence subtrees inside
it and look for a component touching all three sites.
Thus the same filtered deepest-top procedure of
Section~\ref{dt:prepare} applies.

Promote all vertices in the selected bags.
Require a purchase from every independent
triple of original public contacts at a
remaining component. Also hit all four-
and five-holes on the original public sites.
These clauses hold at $X$. The surviving
old contacts of a component are now chordal,
since a longer hole has an independent
triple. Thus they have a two-clique cover.
Promotions from bordering bags add at most
two more cliques. Take $d=8$. Perform the $d+1$ hole rounds of
Section~\ref{dt:prepare}, without the sign rounds.
Use one disjoint union and one list of guards. One
bag charge per private purchase suffices simultaneously
on all active proposals, since the private sets are
disjoint. For each hole on an active proposal
some private run has bag length at least $1/(2(d+1))$ by
\eqref{dt:baglen}. Marking at this threshold with
branch closure promotes $O_\epsilon(t)$ bags in total.
Every still private component sees new promotions
only in its two boundary bags in the original tree.
Take all corresponding mandatory positive
clauses. Write $P_i$ for the resulting public
sets and $F_i=G_i-P_i$.

On any public statuses meeting these clauses,
if $C$ is a raw component of $F_i$ the retained
public neighbors $N$ of $C$ are covered by
four cliques. Also $C+N$ is chordal since
any hole there would meet at most eight
public vertices, two per clique, and would already
violate a clause. More generally
\[
         F_i+J\text{ is chordal}\qquad
       (J\subseteq P_i\text{ held},\ |J|\le8).
\]
Here $F_i+J$ means the graph induced by the indicated
sites of $G_i$. This is the small-extension condition in
Lemma~\ref{dt:gate}.
On the old statuses the sum of public clique
cover sizes is $O_\epsilon(t)$ by
\eqref{shore:independence} and the promotions.

\subsection{A symmetric use of the path test}\label{shore:symmetric}
For a raw private component $C$ of $F_i$ let
$\phi_{uv}(Y)$ mean that the two nonadjacent public contacts $u,v$
have a path with interior in $Y\subseteq C$, using at
least one private vertex. Use the records and the two
samples of Section~\ref{dt:gateproof}. For each $C$
group pairs with identical predicates by~\eqref{dt:imply}.
The class is simple if removing all common private
neighbors of its ends makes the predicate false.
Every class has its own token, indexed also by $i,C$.

Apply the count of Section~\ref{dt:rectangles} to all
graphs at once. Its proof needs
only chordality, the small-trace property and
a constant number of contact cliques. In
particular there are now up to six routes
per private component in the count of broken
connections. The hull and rectangle counts
sum over the graphs. Private disjointness
bounds the total number of extremes charged
to old private purchases.

There is one further change to the sampling.
The total number of public \emph{occurrences}
is no longer bounded. Apply Lemma~\ref{ori:protect}
with constant dyadic density to the lists of
public names in each stage, using their physical
identities. There are only $O_\epsilon(t)$ lists
on the covering history. Entries are distinct
within a list, and repetitions between lists
are allowed. For the prefix length $m_A$ before the first
sampled site on list $A$, truncate at the length
$R$ of that lemma. By~\eqref{ori:tail},
\[
  \mathbb E\min(m_A,R)^2
       =\sum_{j=1}^R(2j-1)\Pr[m_A\ge j]=O(\rho^{-2}).
\]
Thus we can require $\sum_A(1+m_A)^2=O_\epsilon(t)$
along with avoiding $X$ and hitting every full prefix
of length $R$. Apply Markov's inequality before
discarding the bad seeds as in Lemma~\ref{ori:protect}.
For the second sample fix the first sample and the
resulting rectangles first. The sum of their two-side
products is bounded by the sum of squared prefix
lengths. This proves the same bound on the number of
class tokens needed on the true survivor. Both samples
avoid $X$, so they are present for every $B\subseteq X$.

\begin{lemma}[One exchange for all intermediate public sets]\label{shore:swap}
At every fixed rate in $t$ one can offer a set $L_0$
of $O_\epsilon(t)$ physical names including $D$ and a
linear set $\mathcal T$ of class tokens. For the reference
$X$ choose the covering offer and put $D_0=X\cap L_0$.
It hits the original and preparatory clauses. For
any further specified $D'$ of $O_\epsilon(t)$ observations
one can then offer private lists $L_i\subseteq V(F_i)$ of
linear total size. On a covering choice there are
$Z_i\subseteq L_i$ respecting protection with
\[
  \sum_i|Z_i|\le\sum_i|X_i|,\qquad
  Z_i\cap(L_0\cup D')=X_i\cap(L_0\cup D') .
\]
The same $Z_i$ work for every $B$ with $D_0\subseteq B\subseteq X$,
in the sense that
\begin{equation}\label{shore:two}
    H_i(B,X_i)\text{ is chordal}\quad\Longleftrightarrow\quad
    H_i(B,Z_i)\text{ is chordal}\qquad(i\in I).
\end{equation}
\end{lemma}
\begin{proof}
\step{Reserve the clauses once}
Use the gate clauses of Section~\ref{dt:rectangles}
together with all original and preparatory clauses.
A record with guard $A$ gives the clause $A\cup\{\tau_\phi\}$
in the nonsimple case and one $A\cup\{\tau_\phi,z\}$
for each common private neighbor $z$ in the simple case.
The guard consists of the ends and three independent
witnesses. All names except the tokens are physical.
The reference and the counted tokens hit these clauses.
Apply Lemma~\ref{S:lem:positive}, add $D$ and separate
the offer into $L_0$ and $\mathcal T$.

For any $B$ in the stated interval a live record
has no member of $D_0$ in its guard. Thus either
the token is offered or the predicate is simple
and every common private neighbor belongs to $D_0$.
In the latter case the predicate stays false as
long as the decisions on $L_0$ are kept.

\step{Represent offered predicates by terminal pairs}
Use any one end pair defining a class and its two gates
as constructed in Section~\ref{dt:rectangles}.
For each offered class put a fresh protected
terminal on each of its two gate cliques,
adjacent exactly to the vertices of that gate.
The added terminals are simplicial, so the
private graphs remain chordal. Their addition
cannot connect two previously separate private
components, since each gate is a clique. The
two terminals are connected exactly when the
path predicate holds. In each augmented private
graph take a clique tree. Mark a point of each
terminal subtree. The new terminals themselves
are protected, so there are linearly many marks
even if the cliques are large. Apply
Theorem~\ref{ori:price} to all these trees at
once with the physical offers observed and all
protections respected. There are no sign requests
here. Only the one bit for the marked partition
in Section~\ref{ori:onebit} is needed. This produces private lists $L_i$
of total size $O_\epsilon(t)$ containing choices
$Z_i$ of total cost at most $\sum_i|X\cap V(F_i)|$.
Every offered predicate has the same truth value
on $F_i-X_i$ and $F_i-Z_i$. Protected terminals used
inside other paths can be bypassed across their
neighborhood cliques. Apply the exchange with all
private names in $L_0\cup D'$ observed. Private
disjointness charges each such observation at most
once. In particular the unoffered predicates above
remain false.

\step{Use both implications}
Fix any $B$ in the interval. The small-extension
clauses hold, the samples survive and all live
records agree. If either graph in~\eqref{shore:two}
is chordal, use it as the starting graph of
Lemma~\ref{dt:gate}. No false predicate of a live
record becomes true when switching private choices.
This proves both implications without requiring an
optimal purchase on either private ground.
\end{proof}
\subsection{A temporary copy of a private name}\label{shore:nine}
Take $D'=\emptyset$ in Lemma~\ref{shore:swap}.
Keep the entire offered private lists. We never guess
their purchased subsets. Give their occurrences in $F_i$ new
private names, different from all public names.
Take $P_i$ and the renamed $L_i$ as eligible and
temporarily protect the other private vertices.
For coverage fix $Z_i$ as above and choose an
inclusion-minimal set $B$ with
\[
       D_0\subseteq B\subseteq X,\qquad
       H_i(B,Z_i)\text{ chordal for all }i.
\]
Such a set exists by~\eqref{shore:two} at $B=X$.
It satisfies the original clauses and makes the
original public graphs chordal. Thus in these
temporary survivors the sum of the independence
numbers on surviving eligible sites is
$O_\epsilon(t)$ by~\eqref{shore:independence},
the promotions and the size of the private lists.
If $\widetilde Z_i$ denotes the fresh names of
$Z_i$, the temporary purchases satisfy
\[
   \left|B\cup\bigcup_i\widetilde Z_i\right|
       = |B|+\sum_i|Z_i|\le2k .
\]
Only the list calculation uses this larger allowance.

By minimality, restoring any name of $B-D_0$ alone
creates a hole. We isolate the exact list guarantee
needed to capture all these names.

\begin{lemma}[Individually necessary purchases]\label{shore:centers}
Take any family of graphs with eligible and protected
positions. Each eligible position has a name, without
repetition inside a graph. For a set $U$ of at most
$b$ names suppose deletion of $U$ leaves all the
graphs chordal and the independence numbers on
the surviving eligible positions sum to at most $h$.
At every fixed rate in $s=b+h+2$ we can deterministically
offer linear lists. For each such $U$, one list contains
every $x\in U$ for which restoring $x$ alone creates
a hole in some graph.
\end{lemma}
\begin{proof}
\step{Clauses from nine positions}
For coverage fix $U$. Use Lemma~\ref{ori:protect}
to take one sample of eligible names avoiding $U$.
We specify the lists for this sample below.
Write it as $S$, restricted to the relevant
graph. In each graph impose a purchase clause
for every set of at most nine eligible vertices
that gives a hole with the protected remainder.
For a nine-set passing that test consider induced
paths on those vertices and the protected remainder,
with eligible positions in order
\[
                         a,*,p,*,x,*,q',*,b_0
\]
and ends $a,b_0$. Each star denotes one eligible
position and there may be protected vertices in
any gap. Write $u,w$ for the actual path
neighbors of $x$. For a vertex $r$ and a forbidden
end $v$, let $K(r,v)$ be the component of $r$ in
$G[(S\cup\{r\})\setminus N[v]]$. For every such
path in graph $i$ with nine eligible names $Q$ add
the positive clause
\begin{equation}\label{shore:nineclause}
        Q\cup\{\tau_{i,x}\}
        \qquad\text{if }K(u,a)\text{ and }K(w,b_0)
          \text{ are disjoint and anticomplete}.
\end{equation}
Use the same token for each occurrence of this
center in this graph. This is a polynomial construction.
With the nine names and the immediate neighbors
fixed, search for an induced path in the chordal
context by the last-two-vertices rule of
Section~\ref{dt:prepare}, checking the eligible
positions in order.

\step{A necessary purchase is a sole hit}
Take the hitter consisting of $U$ and the tokens
whose clauses~\eqref{shore:nineclause} have a
witnessing path wholly surviving after $U$. A
clause with no paid name has such a path, since
its remaining vertices are protected. For each
required $x\in U$ take a hole after restoring
just $x$. If there are at most nine eligible
positions, or if the nine eligible positions
around $x$ with four on each side already give
a bad context, there is a clause hit solely by
$x$. Otherwise take the segment with these nine
positions. The complementary path from $u$ to
$w$ in the chordal survivor passes
$a$ and then $b_0$. In its clique tree every
route from the subtree of $u$ to that of $w$
passes the subtrees of $a$ and $b_0$ in that
order. Indeed the subtrees strictly preceding
and following $a$ on the induced path have
disjoint connected unions meeting $a$, so
the bridge between them is in the subtree
of $a$. The same argument at $b_0$ gives the
second disjoint bridge. Thus the two tested
components are disjoint and anticomplete.
There is again a clause hit solely by $x$,
since no bought center uses a token.

\step{Bound the tokens}
In the clique forests after $U$ mark home bags
covering the surviving eligible vertices and close
under branching. The deepest-top rule uses at most
$h$ homes and the closure at most $2h$ marks. Root each
relevant tree at a home mark. For each corridor
from a lower mark $d$ to its parent mark $c$
make two lists of surviving eligible vertices
containing $c$ and missing $d$. The first
orders them by farthest reach from $c$ toward
$d$, the second by highest occurrence closest
to the root.

Consider a surviving path giving a token.
On the route from the home of $a$ to the home
of $b_0$ the subtrees of the path vertices occur
as intervals in path order, with consecutive
ones intersecting and nonconsecutive ones
disjoint. Each internal subtree meets this
route by the bridge observation. Project the
home of $p$ to it. This is a mark, strictly
between the last occurrence of $a$ and the
first of $x$, since $p$ misses both. There
is a symmetric mark using $q'$.

The subtree of $x$ crosses the whole gap from
the last occurrence of $u$ to the first of $w$.
Starting from $u$, let $e$ be the first gap
edge without a sampled crossing vertex outside
$N[a]$. Define $e'$ from $w$ using $N[b_0]$.
Both exist since otherwise sampled vertices
would join the two ends. In the forward direction
$e$ is at or before $e'$. Otherwise the two
reachable parts would meet in a bag, contrary
to the test. One of the two directions traverses
its first missing edge upwards. Reverse if
necessary so this holds at $e$.

Take $d$ to be the last mark before the first
occurrence of $x$ on this route. It is past $a$
by the projection of $p$. Its parent mark $c$
belongs to the subtree of $x$. Indeed if $e$
is above $c$ the subtree passes $c$. If $e$
is between $d,c$, the subtree must extend to
$c$ to reach a marked home since it misses $d$.
In the latter case every predecessor of $x$
in the first list crosses $e$. In the former
every predecessor in the second list does so
by reaching at least as high on the ancestor
chain. They all miss $d$ and hence miss $a$.
None, including $x$, could have been sampled.
The prefix bound of Lemma~\ref{ori:protect}
on the two lists per corridor bounds the total
number of tokens by $O_\epsilon(s)$ on a
covering sample.

There are $O(h)$ lists in this argument, fixed by the
survivor before drawing $S$. Each token is charged to
a prefix containing its center. Different tokens cannot
charge the same position in the same list. Repetitions
of a physical name in other graphs cost no extra
purchase in the sample. We have a hitter of size
$b+O_\epsilon(s)$. Lemma~\ref{S:lem:positive} offers
every sole hit simultaneously at a sufficiently small
second rate. Discard the artificial tokens.
\end{proof}

Apply Lemma~\ref{shore:centers} with $b=2k$ and the
linear bound $h$ on the sum of eligible independence
numbers in the temporary graphs. Take $U=B\cup
\bigcup_i\widetilde Z_i$ in the analysis. Every
$x\in B-D_0$ is necessary at its public occurrences.
Drop the temporary names from each offer and include
$L_0$. We obtain a linear list $L$ containing $B$ on
a covering branch. The calculation did not require
$B$ or the subsets $Z_i$ as input.

\begin{proof}[Proof of Theorem~\ref{shore:overlap}]
Use Lemma~\ref{shore:swap} backwards at $B$. The
original private choices of $X$ work with
these public choices. Discard the temporary
private payments and run the terminal calculation
again in the same branch of Lemma~\ref{shore:swap},
now with $D'=L$. On a covering list the
new private choices $Y_i$ cost at most the old
private total. By~\eqref{shore:two} they work
with $B$. They retain all purchases in
$B\cap V(F_i)$ since $B\subseteq L\cap X$.
Take the physical union $Y=B\cup\bigcup_i Y_i$.
Its public deletions can only increase, so the
chordal tests and the positive clauses hold.
The private sets are disjoint, whence
\[
 |Y|\le \left|B-\bigcup_i V(F_i)\right|
                  +\sum_i |Y_i|
       \le \left|X-\bigcup_i V(F_i)\right|
                  +\sum_i |X\cap V(F_i)|=|X|.
\]
For~\eqref{shore:public}, put $F=\bigcup_i V(F_i)$.
All of $R$ is outside $F$. The only payments there
are in $B\subseteq X$, and
\[
      |Y\setminus R|\le |B\setminus(F\cup R)|+\sum_i |Y_i|
               \le |X\setminus(F\cup R)|+|X\cap F|
               =|X\setminus R|.
\]
Every member of $X\cap D$ belongs to $D_0\subseteq B$.
The inclusion $B\subseteq X$ and the private observations
on $L_0\supseteq D$ exclude any new purchase in $D$.
The union of $L_0,L$ and the second family of private
lists contains $Y$. Each step takes a fixed rate at a
scale linear in the original $t$ after the preceding
rates are fixed. Choose those rates in sequence.
\end{proof}

\begin{corollary}[An additional test on shared names]\label{shore:plus}
In Theorem~\ref{shore:overlap} let $R$ be disjoint from
the private sets. Impose any further test $\mathcal P$ on
the purchase in $R$. Suppose that for every set $U\subseteq R$
we can offer linear lists at every fixed rate in
$k+|U|+r+2$, for a further parameter $r$. For each
affordable purchase passing $\mathcal P$ and respecting
protection, some list must contain such a purchase of
no greater cost with the same decisions on $U$.
Then the joint instance has the list guarantee of
Theorem~\ref{shore:overlap} at scale $t+r$, including
the observations on $D$.
\end{corollary}
\begin{proof}
Ignore $\mathcal P$ for the first list construction.
For a joint reference $X$ take a covering list $L$
and replacement $Y$ of Theorem~\ref{shore:overlap}.
Now apply the assumed procedure to $X\cap R$, observing
$U=L\cap R$. A covering list contains $Z$ passing
$\mathcal P$ with
\[
       |Z|\le |X\cap R|,\qquad
             Z\supseteq X\cap U\supseteq Y\cap R .
\]
Use $(Y\setminus R)\cup Z$. Relative to $Y$ this
only deletes further vertices in the chordal tests
and cannot lose a positive hit. Its cost is at most
$|X\setminus R|+|X\cap R|$ by~\eqref{shore:public}.
The trace is unchanged since $D\subseteq L$. Take
the union of the two lists and choose the second
rate after the first.
\end{proof}
\section{Obtaining the first clique cover}\label{ws:start}

Theorem~\ref{shore:overlap} accepts a public set covered
by few cliques. We show how to obtain one on the input
graph at any fixed rate, without solving a subexponential
decision problem first. The point is that deleting a
whole offered list is safe for finding a balanced split,
even though we cannot afford to do this in the final
deletion problem.

\begin{lemma}[A boundary as a sample]\label{ws:sample}
For positive rational vertex weights on a nonempty
undirected graph and integral $k\ge1$, normalize the total
to $M=100k$. In polynomial time one can either find
at most $100k$ sites whose removal leaves each
component of weight at most $.99M$, or find a set
$B$ of $b\le100k$ vertices with $b>98k-1$ such that
for every deletion $Y$ of at most $k$ sites and
every union $C$ of components of $G-Y$,
\[
        \left|\frac{|B\cap C|}{b}-\frac{w(C)}{M}\right|
                          \le\frac1{25}.
\]
\end{lemma}
\begin{proof}
\step{Sweep the sink demands}
Write $w(Q)=\sum_{v\in Q}w(v)$. Split each vertex
into an input and output joined by a unit gate. Give the input a source arc of
capacity $w(v)$, and for each edge add arcs from
each output to the opposite input of capacity
greater than $M$. Fix a vertex order and for each
of its prefixes attach the outputs there to the
sink with capacity greater than $M$. In a minimum
source shore discard any output with input outside,
which has no incoming arc from inside. Let $S$
have both copies inside, $P$ just the input inside
and $R$ both outside. There is no edge from $S$
to $R$. Write $f_j$ for the minimum value at
prefix length $j$. We have
\[
       f_j=|P|+w(R)\le M,\qquad
       f_j\le f_{j+1}\le f_j+1 .
\]
The cut at the source costs $M$. A new sink
demand can only increase the minimum, and moving
just the demanded output outside costs at most one.

The empty prefix has $S=V(G)$ and the final one
has $S=\varnothing$. At the first prefix with
$w(S)\le .99M$, if $w(R)\le .99M$ as well, use
$P$ as separator. Otherwise $f>.99M$, so on the
preceding prefix the value exceeded $.99M-1$
and $w(R)<.01M$. Take that preceding boundary
$P$ for $B$, giving the claimed size.

\step{The boundary represents all small cuts}
A maximum flow for the preceding prefix saturates these gates and has no
flow back across the minimum cut. Decompose it
into paths, stopping paths using a boundary gate
at that gate and discarding the others. These paths
deliver one unit to each member of $B$, draw at
most $w(v)$ at any start $v$, and have vertex
load at most one including their ends. The mass
meeting $Y$ is at most $|Y|$. On the other paths
both ends agree on membership in $C$. Thus
\[
         |B\cap C|-|Y|\le w(C)
             \le |B\cap C|+M-b+|Y| .
\]
To normalize, put $u=|B\cap C|$. Subtract $Mu/b$
from the two bounds on $w(C)$ to get
\[
     -|Y|-(M-b)u/b
      \ \le\ w(C)-Mu/b\
      \le\ |Y|+(M-b)(1-u/b).
\]
Since $b>98k-1$ is integral, $M-b\le2k$.
Division by $M$ gives the claim, simultaneously
for all $Y,C$. The same flow was used throughout.
\end{proof}

\begin{lemma}[A verified split]\label{ws:verified}
At any fixed rate in $k+1$, given positive rational
vertex weights, we can deterministically find a set of
$O_\epsilon(k)$ sites leaving each component with
at most three quarters of the original weight,
or certify that no $k$ sites give balance $2/3$.
\end{lemma}
\begin{proof}
For $k=0$ test directly. We first produce balance
$.99$ under the promise of balance $8/9$.
In the second outcome of Lemma~\ref{ws:sample}
fix a promised deletion $X$. Group the sample
by the components of $G-X$, with singleton groups
on $X$. Every group has size at most
$\beta b$ for $\beta=8/9+1/25$. Divide them into
two sides of at most $\beta b$ each. A group of
size at least $b/3$ can stand alone. Otherwise
accumulate groups up to the first total at least
$b/3$.

Attach a possible source port and sink port at
each sample site with complementary activations
controlled by one bit. The sites remain unit gates.
Deleting $X$ separates the active source and sink
ports. This includes paying for a sample vertex of
$X$ itself whenever necessary.
By Theorem~\ref{val:main} at scale $k+b+2$,
some linear list contains a minimum separator $Y$
for that activation. Every remaining component
has sample vertices from at most one side. Hence
for every component $C$ of $G-Y$,
\[
       \frac{w(C)}{M}\le
           \frac{|B\cap C|}{b}+\frac1{25}
              \le \frac89+\frac2{25}<.99.
\]
Use the estimate on $Y$, of size at most $k$, before
enlarging the separator. Deletion of more vertices
can only decrease the maximum component weight.
We therefore try each \emph{whole} offered list
and check the resulting component weights directly,
without guessing a sample bipartition.
Return any list that passes. The first outcome
of Lemma~\ref{ws:sample} needs no list.

While a component exceeds three quarters of the
original weight, repeat this procedure in that
component only. A separator giving balance $2/3$
in the full graph restricts to one giving balance
$8/9$ there. The heavy component is unique and
shrinks by a factor at most $.99$ whenever it
persists. After at most
$\lceil\log(3/4)/\log(.99)\rceil$ such calls we obtain the desired split or a justified failure.
\end{proof}

\begin{theorem}[Chordal lists from the input]\label{ws:lists}
Given $G,k$ and a set $D$ of observed sites, at
any fixed rate in $k+|D|+1$ we can offer linear
lists for chordal deletion preserving every affordable
trace on $D$ at its minimum cost. Arbitrary protection
and bounded positive hits are allowed. The construction
is deterministic and does not need fast SAT or tensor
evaluation even to start the search.
\end{theorem}

\begin{proof}
\step{Find cliques to use in a split}
For $k=0$ use recognition and check the empty
purchase. Otherwise ignore protection, observations
and additional hits only while finding a modulator.
Set aside
the four sites of each of a maximal collection
of vertex-disjoint induced squares. More than
$k$ such squares rejects. In the square-free
remainder every induced piece has a polynomial
list of all maximal cliques. Indeed insert vertices
one by one. A new maximal clique through $v$ is
a singleton, extends a maximal old clique, or
equals $\{v\}\cup(N(u)\cap N(v))$ for an earlier
nonneighbor $u$. In the last case extend its old
part to an old maximal clique, choosing a member
$u$ missing $v$. The common neighborhood is a
clique by square-freeness and contains the old
part. Maximality gives equality. Each old maximal
clique either extends by $v$ or stays maximal.
Thus at most quadratically many need be maintained.

\step{Find a small separator together with one clique}
In an affordable piece with arbitrary positive
weights, some such clique, possibly empty, together
with at most $k$ sites leaves balance $1/2$.
Take a clique forest of the chordal survivor, join
the trees arbitrarily, assign each surviving site's
weight to one containing bag and take a weighted
centroid. Every remaining component after removing
that bag lies on one side of the centroid. Extend
the clique to a maximal clique of the full piece.
If the survivor is empty use the empty clique.
We can now obtain a verified split at balance $3/4$
by trying each possible clique. When removal of
that clique leaves more than $3/4$ of the total
weight, the correct choice guarantees balance
$2/3$ on the remainder through $k$ additional
sites. Use Lemma~\ref{ws:verified}. Otherwise the
clique itself suffices. Failure is conclusive
only if every tried clique fails. There are
polynomially many. We may use any successful
choice, because we check the split and have
not charged any vertices to the final solution.

\step{Solve small pieces at a local cap}
For a local budget $h$ we also have a deterministic
$2^{O(h+1)}N^{O(1)}$ exact solver. Insert vertices
one by one. The old repair and next vertex form
a public set of at most $h+1$ singleton cliques.
Use Theorem~\ref{shore:overlap} on one graph at
one fixed rate and enumerate every subset of
each linear list. Ordinary chordality recognition
checks the answers. This uses only the supplied-set
version of the list theorem.

Choose a large fixed integer $a$ and put
$h=\lfloor k/a\rfloor$. Start with unit weights.
In one trial split components by the verified
procedure until each weighs at most $1/(4a)$
of the trial's total. The number of splits is
$O(a)$. Group the split components into geometric
weight intervals with ratio $3/4$. Within each
interval they are disjoint, and summing the
reciprocal lower endpoints relative to total
weight gives the bound. Use the local solver
through $h$ in each final component. If all succeed
but their optima sum to more than $k$, reject by
heredity. Otherwise if all succeed we have a
modulator covered by $O_\epsilon(k+1)$ individual
sites and $O_\epsilon(1)$ cliques. This includes
the square sites. The union of the remaining
chordal components is chordal.

\step{Bound the restarts}
If some local call fails, choose one failing component
$C$ and double the weights on $C$ only. Restart on
the entire square-free graph, retaining only the
weights. Write $w_j$ for the weights after $j$
failures and $n$ for the original order. Every affordable global
repair has more than $k/a$ purchases in this component.
For a fixed such repair $X$ restricted to the
square-free graph, the sum of $\log_2 w_j(v)$
over $v\in X$ grows by $|C\cap X|>k/a$. The
total weight grows by a factor at most $1+1/(4a)$.
Hence for $j>0$,
\[
       \frac ja<\max_{v\in X}\log_2 w_j(v)
             \le \log_2 n+j\log_2(1+1/(4a))
             \le \log_2 n+\frac{j}{4a\ln 2}.
\]
This is impossible at $j=2a\lceil\log_2(n+1)\rceil$.
If $X$ is empty, no failure is possible at all. Thus rejection
is then justified. All weights have polynomial bit
length. Fix $a$ first for the local exponential
solver. The split calls are sequential and only
verified splits are used, so their individual rates
can be made small enough.

\step{Return to the original cap}
Restore the entire instance, using the verified
modulator as public set in Theorem~\ref{shore:overlap}.
Its clique cover bounds the independence number
for every partial restoration of public purchases.
Use the observation set $D$ directly in the theorem.
It preserves the trace, including every designated
decision that is negative on the reference solution.

The scale is $k+|D|+1$ times a fixed constant
from the initialization. Choose the final rate
after this constant. This proves the theorem.
\end{proof}

\begin{corollary}[Lists for independent orders on one input]\label{ws:intersect}
Let $\mathcal A$ be any family of ordered-triple masks. After
deleting the same vertices of $G$, require a possibly different
order for each mask in $\mathcal A$. Allow protection,
observations on a set $D$ of buyable sites and positive
purchase clauses of fixed width. For
$t=k+|D|+2$ and each fixed $\epsilon>0$, in deterministic time
$O_\epsilon(2^{\epsilon t}N^c)$ one can produce lists of
$O_\epsilon(t)$ original vertices. For each affordable trace
on $D$, some list contains a minimum repair at that trace.
Only $G$, the masks, the budget and the additional conditions
are given. The construction uses no fast numerical evaluation.
\end{corollary}
\begin{proof}
First ignore protection and consider the joint target $\mathcal D\cap\mathcal T$ of
Theorem~\ref{dt:main}. Run Theorem~\ref{ws:lists} for ordinary
chordality, ignoring the observations and the clauses. Delete
each whole offered list in turn and check chordality.
If no list succeeds, no affordable joint repair exists.
Otherwise take any successful list $A$ and restore all vertices.
Then $G-A$ is chordal and $|A|=O_\epsilon(k+1)$. Apply
Lemma~\ref{dt:offer} with $A,D$ and all the original clauses.
That lemma only requires chordality of $G-A$, since the
second set of rounds in Section~\ref{dt:prepare} supplies
the orientation property. No decision of the preliminary
chordal repair is fixed. Spend half the rate on finding $A$
and choose the second rate after bounding $(t+|A|)/t$.
The proof of Theorem~\ref{ws:lists} uses the chordal parts
of Sections~\ref{dt:prepare} and~\ref{dt:gates} independently
of the joint list conclusion.

Use the reductions in Corollary~\ref{dt:intersection}. Finite
prohibitions add bounded positive clauses. A restriction to at
most five survivors also uses the clauses on all six-sets.
A chordal test uses Theorem~\ref{ws:lists}, and one or two
orientation tests use Corollary~\ref{init:raw}. Complement
the input first when needed. If only bounded clauses remain,
use Lemma~\ref{S:lem:positive}. Include $D$ in every offer.
For a reference $X$, on a covering offer $L$ the set
$X\cap(L\cup D)$ still hits all clauses and keeps the exact
trace. These cases exhaust the possibilities.

To include protection, form the bounded clauses and remove
protected names from the clauses on the original graph, before
any duplication. An empty clause rejects. Cap $k$ by the number
of buyable vertices. In any remaining graph test replace each
protected vertex by $k+1$ adjacent twins in the tested polarity.
A hole cannot use two such twins, and transitive orientations
allow substitution of a clique, or an independent set in the
opposite polarity. Thus an affordable deletion leaves a twin,
and every partial deletion in its class can be undone. Each
original repair lifts at its exact price and each returned
repair projects at no greater price. Discard artificial names
from the lists. These steps preserve the trace on $D$.
\end{proof}
\section{Only rows may be deleted}\label{shore:only}

\begin{theorem}[One buyable shore]\label{shore:one}
On any bipartite incidence with purchases restricted
to one shore, Chordal Bipartite Vertex Deletion has
deterministic $\rateK$ decision and recovery.
Additional row protections and bounded positive
requirements on purchases are allowed. The problem
admits a deterministic polynomial kernel with no
increase in budget.
\end{theorem}

\paragraph{The kernel.}
Use Lemma~\ref{bp:marked} with all columns protected.
The output is bipartite with the given shores and all
buyable names still rows. For the version with no extra
conditions, eliminate protection of interior rows by
$k+1$ independent twins per protected row as in
Theorem~\ref{bp:budget}. All columns are protected by
the problem definition. This kernel argument also
allows positive integer prices, taking the copies at
unit price when protection is unavailable. As usual
one may return an instance of length at most $k$
unchanged.

The search proof has a different purpose. It will
give linear lists using only the input incidence, with
no need to solve a smaller search problem first
(Proposition~\ref{ws:shorelists}).

\subsection{A fixed family of chordal graphs}\label{shore:closed}
Let the input have row set $R$ and column set $Z$.
Use the fixed index family
\[
   \mathcal C=\{\emptyset\}\cup
       \{N(u)\cap N(v):u,v\in R,\ u\ne v\}.
\]
For $C\in\mathcal C$ define
\begin{equation}\label{shore:shadow}
  E_C=\{x\in R:C\subseteq N(x)\},\qquad
  xy\in E(J_C)\ \Longleftrightarrow\
       (N(x)\cap N(y))\setminus C\ne\emptyset
       \quad(x\ne y\in E_C).
\end{equation}
The graph $J_C$ has vertex set $E_C$. Buying rows
only restricts these graphs to subsets of their
vertices. Buying columns could change their edges,
which is why the proof uses only one shore.

\begin{lemma}[A fixed family of ordinary graphs]\label{shore:static}
A row purchase works precisely when it hits the
rows of every induced six-cycle and makes all
the graphs $J_C$ chordal.
\end{lemma}
\begin{proof}
If a chordless cycle on at least four rows
survives in $J_C$, choose for each edge one witnessing
column outside $C$. On the cycle rows that column sees
only its endpoints, since any third incidence would
give a chord. The chosen columns are distinct and lift
the cycle to an incidence hole.
For the converse suppose all six-cycles are hit
and take a shortest surviving incidence hole, with
$m\ge4$ rows. A
column seeing two nonconsecutive rows of the
hole sees every row of it. Otherwise two
successive contacts straddling a missed row
give a shorter hole. Indeed their distance in
row steps is at least two and at most the row
count minus two, since there are nonconsecutive
contacts. The shorter hole would have length
$2d+2<2m$ for that gap of $d\le m-2$ row steps.
Thus the common columns of any two
nonconsecutive rows are precisely the set $C$
universal on the rim rows. Those rows induce
a chordless cycle in $J_C$. The indices need
not be recomputed when their original generators
are bought.
\end{proof}

Call an intersection of column neighborhoods
a \emph{closed row set}. In a chordal bipartite
incidence one can add any number of closed
sets as columns and preserve chordal bipartiteness.
Indeed removing a new column from a hole through
it gives an induced path whose ends belong to
every defining neighborhood. By consecutive
contacts all its rows are in the intersection,
impossible on a hole. Add the columns one at
a time.

\begin{lemma}[Two marks on average]\label{shore:twice}
For $m$ distinct nonempty closed row sets of a
chordal bipartite incidence one can mark at most
$2m$ proper closed subsets in total, each in one
of the sets, so that every row is unmarked in
at most one of its containing sets. The marks
are cliques of the respective proper primals.
\end{lemma}
\begin{proof}
On the incidence with these sets as columns take
a $\beta$-order $E_1,\ldots,E_m$ of the columns.
For each $i$ the intersections with later columns
are nested. Indeed each such intersection is
a final segment in the inclusion order of
remaining row traces through $i$. Mark the
largest proper intersection with a later set
when one exists. For a row $x$ unmarked in
$E_i$ after this step, every later set
containing $x$ contains $E_i$.

For each $i$ choose the first $j>i$, if any,
such that $E_i\subsetneq E_j$ and
$E_j\subseteq E_l$ for every $l>j$ containing
$E_i$. Mark $E_i$ in $E_j$. Suppose $x$ was
unmarked after the first step in $E_i$ and
$E_j$, $i<j$. Then $j$ qualifies as a possible
successor of $i$. Follow chosen successors.
At every intermediate step the new set
contains $x$ and is contained in $E_j$.
Also $j$ still qualifies, since every later
set containing the current one contains $x$.
The increasing indices reach $j$, where $x$
is marked. A proper closed subset has a
defining column missing a member of its
parent and hence is a clique on proper traces.
\end{proof}

Restrict to any rows $Q$ inducing a chordal
bipartite incidence with all the original
columns. If $J_C[E_C\cap Q]$ is noncomplete,
the columns universal on $E_C\cap Q$ are
exactly $C$. An additional one would make
it complete. Hence all these noncomplete
domains are distinct closed sets on $Q$
and the graphs are the proper primals.

\begin{lemma}[A common weight bound]\label{shore:load}
Fix any $m$ indices and give $Q$ nonnegative weights
$x_v\le\eta$. In each $J_C[E_C\cap Q]$ choose a set
$U_C$ meeting every clique in at most $b$ positions.
Then
\begin{equation}\label{shore:total}
         \sum_C x(U_C)\le x(Q)+2mb\eta .
\end{equation}
\end{lemma}
\begin{proof}
Use Lemma~\ref{shore:twice} on the distinct noncomplete
domains and mark every complete domain in full.
This uses at most $2m$ cliques. The marked part of
$U_C$ costs at most $b\eta$ per clique, and the
unmarked parts are pairwise disjoint.
\end{proof}

Take maximum independent sets and unit weights.
Equation~\eqref{shore:total} with $b=1$ gives
\begin{equation}\label{shore:sum}
                   \sum_C\alpha(J_C[E_C\cap Q])
                                \le |Q|+2m .
\end{equation}
Thus at most $|Q|$ indices can have an independent
triple. With induced paths of weight at least
$\sigma>4\eta$ use $b=2$ to obtain
\begin{equation}\label{shore:mass}
                       m(\sigma-4\eta)\le x(Q).
\end{equation}
The same estimate applies if, for each index, we
choose surviving vertices of a single induced cycle
of length at least four in the original $J_C$, with
weight at least $\sigma$. The chosen set still meets
any clique in at most two vertices, even if it is
disconnected.

\subsection{Selecting the graphs before the exchange}\label{shore:seven}

\begin{lemma}[Lists from a row modulator]\label{shore:given}
Suppose a given row set $P_0$ leaves a CB incidence
when deleted. Let $D$ be a set of observed rows.
At every fixed rate in $k+|P_0|+|D|+2$ we can offer
linear lists of rows. For every feasible reference
$X$ through $k$ some list contains a solution of no
greater cost with the same trace on $D$. The
construction respects row protection and positive
clauses of fixed width.
\end{lemma}
\begin{proof}
Keep the indices~\eqref{shore:shadow} of the original
instance. Add a purchase clause on the three rows
of every induced six-cycle. For the coverage proof
fix $X$. Start with $P_0$ public and all other rows
private. The incidence on any subset of the initial
private rows is CB, so every $J_C$ restricted to
those rows is chordal.

\step{Promote rows and retain heavy graphs}
Perform seven rounds. At a round consider in
each $J_C$ every proposal of at most six
public rows. On this proposal and all private
rows require a nonnegative length $x_v$ for each private row.
Every induced cycle $H$ of length at least four
in an active proposal must satisfy
\[
     \sum_{v\in V(H)\setminus P_{\rm now}}x_v\ge1,
\]
where $P_{\rm now}$ is the current public set.
Use \emph{one} length per physical row across
all graphs. Activate
a proposal by survival of its public rows
via~\eqref{ori:rootpoly}. The path flow
calculation of Section~\ref{dt:prepare}, with
unit loads per row in place of bag loads,
applies without change. The active packing
mass is at most $k$ since every active witness
meets a private purchase. Thus
Lemma~\ref{filt:paths} gives total weight
$O_\epsilon(k+1)$ covering every active
proposal on a covering choice.

Move every row of weight at least $\eta=1/1000$
to the public set. Among the remaining rows
include in a list $\mathcal I$ every graph
having an induced path of weight at least
$\sigma=1/8$. By~\eqref{shore:mass} this adds
only $O_\epsilon(k+1)$ graphs. The remaining
private incidence is chordal bipartite, so
the primal graphs being tested are chordal.
The last-two-vertices rule finds a maximum
weight induced path by dynamic programming
through lengths up to the graph order.

\step{Retain graphs with many public contacts}
Let $P,Q$ be the final public and private sets.
At most $O_\epsilon(k+1)$ rows were promoted,
so $|P|=|P_0|+O_\epsilon(k+1)$.
Include also an offer for every index with
three independent held rows of $P-X$.
By~\eqref{shore:sum} there are at most $|P|$
such indices. Use the sum of squares of
three-site survival tests for each index
and Lemma~\ref{S:lem:basis}. The combined
list $\mathcal I$ is linear at the fixed rate.

\step{Certify the omitted graphs}
For every omitted index require a purchase
in each independent triple on $P$ and each
set of at most six public positions that
admits a chordless cycle with all of $Q$.
These clauses hold at $X$. For the second
kind consider a contrary cycle with its
final public trace retained. Its then-public
trace was active in every round. It is not
entirely public since $X$ is a solution,
and not entirely private by chordality of
the private graph. If it gained no public
row in a round, the entire weight of at
least one on this cycle lay on light private
vertices. One of at most six private runs
therefore had weight at least $1/6$ and
the graph was included. Otherwise it gained
a public vertex in every round, impossible.
Conversely these two families of clauses
keep every omitted graph chordal even if
all final private rows are restored. A
chordless cycle using more than six public
rows contains an independent triple among
them.

\step{Apply the common price comparison}
On $Q$ apply Lemma~\ref{shore:twice} to the
noncomplete domains of $\mathcal I$, marking
each complete domain in full. Add to $A_i$
in each selected graph its members of $P$
and the vertices in these marked cliques.
The remaining private sets are disjoint.
For any purchase $B$ satisfying all the
positive clauses, including the six-cycle
clauses, and making the public graphs
chordal, the incidence on $P-B$ is chordal
bipartite by Lemma~\ref{shore:static}.
Indeed every selected primal on these rows
is chordal and every omitted one is handled
by its clauses. By~\eqref{shore:sum} and
the added cliques the sum in
\eqref{shore:independence} is at most
$|P|+4|\mathcal I|$. Apply
Theorem~\ref{shore:overlap} with observations $D$
and all the positive clauses. Its parameter is
$O_\epsilon(k+|P_0|+|D|+2)$. A covering offer
contains a repair with the required trace and
price. The omitted tests remain true by their
clauses, so Lemma~\ref{shore:static} proves that
this repair works on the original incidence.
\end{proof}

\begin{proof}[Search in Theorem~\ref{shore:one}]
Insert rows, including the protected rows, one at a
time. Activate a positive clause on insertion of its
last member, rejecting an empty clause. A repair of
the preceding prefix together with the next row
gives $P_0$ of size at most $k+1$. The modulator
may contain protected rows, since it is used only
to initialize Lemma~\ref{shore:given}. Evaluate
each list on the \emph{original} prefix incidence by
Theorem~\ref{ib:main}, with the original protections
and active clauses. Heredity justifies rejection.
Apply Proposition~\ref{g:three} to obtain the stated
bound, including minimization and recovery.
\end{proof}
\section{A direct start with one buyable shore}\label{ws:shore}

In the proof of Theorem~\ref{shore:one} we found
a modulator by successively solving smaller
instances. When only rows may be deleted, the
following argument obtains a list directly from
the input. We use Theorem~\ref{ws:lists} and
a reservation from Lemma~\ref{window:reserve}.

\begin{proposition}[One shore from the input]\label{ws:shorelists}
For a bipartite incidence with columns protected and
observed rows $D$, deterministic linear lists can be
obtained at every fixed rate in $k+|D|+2$, without
a supplied modulator or fast numerical evaluation.
One list contains a minimum solution for each
affordable trace, with the choice of list allowed
to depend on the trace. Additional row protection
and bounded positive hits are allowed.
\end{proposition}

\begin{proof}
As in the chordal start, ignore extra protections
and hits only to obtain a verified coarse repair.
Set aside the three rows of a found induced
six-cycle repeatedly. More than $k$ repetitions
reject. Form all the graphs $J_C$ of
Section~\ref{shore:closed} on the remaining rows,
including the empty exclusion. Keep these graphs
fixed under later row restrictions.

\step{A common length on the rows}
Use the linear program
\begin{equation}\label{ws:length}
\begin{aligned}
 \min\quad &\sum_v x_v\\
 \text{subject to}\quad&x_v\ge0&&\text{for every remaining row }v,\\
 &\sum_{v\in V(H)}x_v\ge 1&&\text{for every hole }H
                                      \text{ in every }J_C .
\end{aligned}
\end{equation}
Here holes in the ordinary graphs $J_C$ include induced
four-cycles. To separate the inequalities try a center
and its two nonadjacent neighbors, and join the
neighbors by a shortest path after removing the
center and its other neighbors. Break ties by
fewest edges. Any $k$-repair restricted to these
rows gives a feasible vector of total at most $k$.
Reject a larger minimum. Otherwise fix an optimum $x$.
Choose a large fixed
integer $B\ge 8$ and set aside all rows of length
above $\eta=1/(8B)$. Retain this same length vector
for the rest of the following procedure.

\paragraph{Listing a graph or losing a prefix.}
Take the first still nonchordal graph not listed
previously, with a fixed choice of chordless cycle.
Either list this graph, retaining its rows, or set aside a prefix of
at least $B$ of its cycle vertices in decreasing
order of weight. We justify caps on these branches
by a reference $X$ of size through $k$.

List when the cycle has weight at least $1/2$
outside $X$. Apply Lemma~\ref{shore:load} on the fixed ground
of light rows left by $X$. Each of the $m$ cycles
$H_C$ recorded in this way was induced in its
original $J_C$, even if selected much later. Each
$V(H_C)\setminus X$ meets a clique in at most
two sites. Hence
\[
          m/2\le\sum_C x(V(H_C)\setminus X)
               \le k+4\eta m,\qquad
          m\le k/(1/2-4\eta).
\]

Otherwise the weight on buyers exceeds half
the total cycle weight. Some prefix of length
$j\ge B$ has at least $j/3$ buyers. To see this,
write $x_i$ for the sorted lengths with a final
zero, and $b_i$ for the number of purchases
through $i$. If there is no such prefix then
\[
\begin{aligned}
 x(V(H)\cap X)
   &=\sum_i(x_i-x_{i+1})b_i\\
   &\le B\eta+\tfrac13\sum_i i(x_i-x_{i+1})
    =\tfrac18+\tfrac13 x(V(H))
    <\tfrac12 x(V(H)).
\end{aligned}
\]
Here $H$ is the current cycle, with $x(V(H))\ge1$
by~\eqref{ws:length}. This contradicts the choice
of branch. Choose such
a prefix. The prefixes removed on this route
are disjoint, of total length at most $3k$.

Impose both caps on all branches. Each history
is given by the locations of at most $3k/B$
prefix choices among $O(k+1)$ steps and their
positive lengths summing to at most $3k$.
Break every tie by the input order. All graphs
and cycles at these steps are determined by
simulation. For $j$ prefix choices the number
of length sequences is at most $\binom{3k}{j}$,
by using partial sums. The logarithmic
cost is $O((k+1)\log(B+1)/B+\log(k+2))$.

\paragraph{Disjoint private parts.}
For the linearly many listed indices form an
auxiliary incidence on the remaining rows with
one protected column of trace $E_C$ per listed
index. At the reference this incidence is
chordal bipartite by closure under intersections.
Mark all these columns. Every gap on a hole
has just one row, so Lemma~\ref{window:reserve}
gives a linear offer whose whole removal makes
this auxiliary incidence chordal bipartite.
Check the result and discard any failing choice.

Ignore listed graphs that are now complete.
The remaining domains are distinct. Indeed on
a noncomplete domain the original columns that
are universal there are precisely $C$. Use
the marking procedure of Lemma~\ref{shore:twice}
on their auxiliary incidence. Its proper pair
intersections and contained domains are cliques
in their respective $J_C$, since some original
generator defining the smaller set misses a
member of the larger one. That generator is
outside $C$. This argument only used chordal
bipartiteness of the auxiliary incidence.

Take out these marked cliques in each listed
graph, so the private parts are pairwise
disjoint. Their disjoint union has a chordal
repair through $k$ on the covering branch.
Use Theorem~\ref{ws:lists} on this union and
remove an entire verified successful list on
the physical rows. The remaining private parts
are chordal. The public sets in the listed graphs
are covered by the marked cliques, of linear
total number. This bounds the required sum of
independence numbers even for arbitrary partial
restorations of public sites. Apply
Theorem~\ref{shore:overlap} to these listed
tests and delete a whole successful list. The
other tests pass by heredity. Check the complete
preliminary deletion directly by chordal bipartite
recognition. On the covering route it has
$O_\epsilon(k+1)$ rows and works on the original
incidence.

Restore all rows. Use the verified deletion as the
modulator $P_0$ in Lemma~\ref{shore:given}, reimposing
every protection, observation and positive hit.
The modulator need not itself respect these conditions.
Once $B$ and the earlier rates are fixed the final
parameter is $O_\epsilon(k+|D|+2)$. Choose $B$ first
to pay for the histories, then choose the rates of
successive list calls in order. At zero budget use
recognition.
\end{proof}

\begin{corollary}[Rules on row purchases]\label{ws:rowrules}
With all columns protected, the classification of
Theorem~\ref{tu:language} applies to local rules on
row purchases, also for positive integer prices.
The polynomial kernel for a passing language has
output budget at most $k$. For unit prices the
linear lists in the positive case require no fast
numerical solver.
\end{corollary}
\begin{proof}
On the biadjacency matrix forbid column purchases by
keep pins. For search and the kernel on passing rules
apply the rectangular case of
Corollary~\ref{tu:rule-targets} and Theorem~\ref{wp:main}.
In the direct kernel the retained columns were already
protected and every new interior column is protected.
For the lists use~\eqref{R:eq:identity} on the row
bits and take the linear offers of
Lemma~\ref{S:lem:positive}. Observe each such offer
in Proposition~\ref{ws:shorelists} and protect all
rigid names outside it. The exact trace suffices
to retain the formula. For a failing relation realize
each disjoint demand on its own induced even cycle.
Place its names on the row shore, padding to at
least three rows by protected names. The columns
are protected, so the cycle imposes precisely this
demand. Use Theorem~\ref{R:thm:barriers}.
\end{proof}

\section{When every link is chordal bipartite}\label{link:square}

We now allow purchases on both shores, even on ordinary
graphs with no given bipartition. In the notation of
Section~\ref{link:span} take $\mathbb K=\mathbb Q$ and put
$B=\mathcal Q_{\mathbb Q}(G)$. When every vertex is safe,
for every $S\subseteq V(G)$ we have
\begin{equation}\label{link:criterion}
    G[S]\text{ is CB}\quad\Longleftrightarrow\quad
      \partial W+B=0\text{ in }\mathbb Q^{E(G)}/B
             \ \text{for every closed walk }W\text{ of }G[S].
\end{equation}
A CB survivor has the property by chord splitting. If it
fails, take a shortest odd cycle or, in a bipartite
survivor, a hole of length at least six. Its vector
cannot lie in the original square span by
Lemma~\ref{link:eliminate}, since the cycle is induced
and has no square. The quotient in~\eqref{link:criterion}
is computed only once on the original graph.

\begin{theorem}[Safe links]\label{link:local}
On ordinary graphs in which every vertex is safe,
Chordal Bipartite Vertex Deletion admits deterministic
$\rateK$ decision and recovery, with protection
and bounded positive requirements allowed.
\end{theorem}
\begin{proof}
\step{One scalar equation per edge}
We first explain why a single scalar per vertex
will suffice even if the quotient has large
dimension. Compute coordinates of the edge
images by rational elimination, clearing a
common denominator. All bit lengths are
polynomial by the determinant bound. If $D$
bounds the absolute coordinate entries, let $n=|V(G)|$
and encode an integer coordinate vector $a$ by
\[
       \psi(a)=\sum_{j=0}^{d-1}a_j M^j,\qquad
        d=\dim(\mathbb Q^{E(G)}/B),\qquad
        M=4(n+1)(D+1)+1 .
\]
A signed sum of at most $n$ edge images has each
coordinate of magnitude at most $nD$. If nonzero,
its highest nonzero term dominates all the others
since $nD/(M-1)<1$. The numbers $\psi(a)$ have
polynomial bit length. Thus vanishing on
all simple cycles is still tested exactly.
Write $\gamma(x,y)$ for the resulting directed
edge value, changing sign on reversal.

A graph passes the zero-sum test if and only
if there are potentials $\pi$ with
$\pi(y)-\pi(x)=\gamma(x,y)$. Use path sums
on a spanning forest and check the fundamental
cycles. By~\eqref{link:criterion} these potentials
are equivalent to the CB test.

\step{Put the unknowns on the public vertices}
In a prefix take the previous repair
and the new vertex as a public set $P$ of
size at most $k+1$. The private graph
$F=G-P$ is chordal bipartite. Compute one
potential $b$ on it. In a true repair let
$a_p$ be the surviving public potentials.
In each surviving private component the
difference $\pi-b$ is constant, say $\lambda_C$
on component $C$. Every edge
$px$ from a surviving public vertex to a
private vertex prescribes the value
\[
                       \lambda_C=a_p+\gamma(p,x)-b_x
                            \qquad(x\in C)
\]
there if $x$ survives. Use the public status
bits and the $a_p$ as the controls in
Theorem~\ref{pts:main}. A bounded
positive requirement acts on its private
members if all public members are held.
Include the public ground on every offer.
The old potentials have polynomial bit
length. A covering private replacement costs
no more and extends the same public potentials
by adding the common requested value to $b$
on each component, with zero available on
an unconstrained component. Public edges
are unchanged. This proves coverage.

To test a list, use the open double cover
of~\eqref{cbkernel:cover} and Theorem~\ref{ib:main}
with one name per offered vertex. This checks the
original prefix, independently of the proposed
potentials. Activate a positive clause when its last
member enters and use Proposition~\ref{g:three}.
\end{proof}
\clearpage
\unit{cbvalues}{Pricing component colors with ordered requirements}
\section{A cut controlled by an ordered comparison}\label{lv:setup}

The hypothesis that every link passes allowed one
potential at each public vertex. We want to handle
an arbitrarily long sequence of exceptions. In the
application, a component will receive a word and
a request can prescribe just its last few coordinates.
There is a useful asymmetry. We can ask for a
minimum cut with such requests on one side. We
will arrange the graph calculation so that this
one-sided operation suffices.

Use the gate networks and coefficient model of
Theorem~\ref{val:main}. An ordinary guard is the
nonvanishing of a bounded-degree polynomial on
hidden scalars, with both the coefficients and
the scalars independent of $z$. For a second
kind of guard, allow Laurent polynomials in $z$
as coefficients and hidden scalars taking values
in a Laurent series field. The guard holds when
\[
                            \nu(f)<0 ,
\]
where $\nu$ is the lowest exponent of $z$ and
$\nu(0)=+\infty$. We call this a valuation test.
An ordinary guard can multiply a valuation test.
We may combine alternatives using a sum with
distinct powers of a fresh public variable,
independent of the specialization, to avoid
cancellation. An ordinary test is itself a
valuation test after multiplication by $z^{-1}$.
For instance $z^{a-b}$ has negative valuation
exactly when $a<b$. The product of two such
comparisons tests a sum of differences, so we
will use at most one valuation test in each
conjunction. Sections~\ref{lv:prices}
and~\ref{lv:roles} explain how to enforce
this restriction for a whole component.

All formulas have bounded degree in the hidden
variables. The public coefficient degrees in
either direction and the bit lengths are polynomial
in the input, with the quasipolynomial allowance
of Section~\ref{val:projection} when using the
exact scalar representation. There are a fixed
number of public indeterminates. Public computations
use rational functions. The series are needed
only to prove coverage.

\begin{lemma}[Valuation tests on the sink side]\label{lv:cut}
The polynomial set and fixed-rate linear lists of
Theorem~\ref{val:main} still exist when source
ports have ordinary guards and sink ports use
valuation tests. The separator guaranteed on a
list is the one closest to the source.
\end{lemma}

\subsection{Normalization of the terminal rows}\label{lv:normal}
Let $B$ be an unscaled transfer matrix, regular
at zero, and $D$ a bound on the valuation of
each nonzero minor, obtained by clearing
denominators and using determinant degree.
Write $n$ for the number of scalar rows, indexed
from one, and $f_i$ for the guard of the port
supplying row $i$. The row is active if $\nu(f_i)<0$.
Use the same guard on all rows of one block.
With an integer $M>D+2$ and projection height
$q$, put
\[
 d_i=z^{Mi}f_i(z^{M(n+1)}),\qquad
 C=P\operatorname{diag}(d_i)B,\qquad
 P_{ji}=\alpha_i^j w^i \quad(0\le j<q)
\]
using distinct positive integers $\alpha_i$
and a fresh $w$. In the input replace only the
explicit powers of $z$ in $f_i$. On the intended
values apply the same change of variable to
the hidden series. Thus the finite weights
are distinct and satisfy
\[
     \nu(d_i)=M((n+1)\nu(f_i)+i),\qquad
       \begin{cases}
        \nu(d_i)\le -M &\text{if active},\\
        \nu(d_i)\ge M &\text{otherwise}.
       \end{cases}
\]
A zero guard gives the second case directly.
Write $C^+$ for the same
matrix with inactive rows zeroed before the
projection. Only $C$ is constructed. The
difference $C-C^+$ has valuation at least $M$
in every entry. In this construction the substitution
is made in the guards only. The $z$ in the transfer
matrix $B$ still counts individual moves.

\begin{lemma}[Recovering the active row space]\label{lv:minor}
Suppose a column set $J$ has rank $r\le q$
on the active rows of $B$. There is an
$r$-by-$q$ matrix $L$ of valuation at least
$M-D$ entrywise such that $LC^+_J$ is regular
of rank $r$ at zero and has the row space
of $B_J$ on the active rows over the series
field. If $B$ is constant in $z$, this
normalized matrix can be taken constant.
\end{lemma}
\begin{proof}
The assertion is empty at rank zero. Greedily
choose independent active rows of $B_J$ in
increasing weight and let $w_j$ be the sum
of the first $j$ chosen weights. By
Cauchy--Binet every nonzero $(r-1)$-minor
of $C^+_J$ has valuation at least $w_{r-1}$.
On the first $r$ projected rows some $r$-minor
has valuation at most $w_r+D$. Indeed take
any $r$ columns independent on the active
rows. Every row basis stays independent on
these columns. In every prefix of the sorted rows the greedy basis
uses as many entries as the rank of that prefix.
Its sorted weights are therefore coordinatewise
at most those of any other basis. Each finite
weight is a multiple of $M$ and they are distinct,
so every other basis costs at least $M$ more. Its Vandermonde minor is nonzero and
its term cannot cancel.

On these first $r$ rows take an $r$-by-$r$
submatrix $T$ of minimum determinant valuation.
Set $L=T^{-1}[\operatorname{Id}_r\ \ 0]$.
The inverse entries
have valuation at least
$w_{r-1}-(w_r+D)\ge M-D$. The other columns
give regular coordinates by Cramer's rule
and the minimum choice. The identity on
the chosen columns and equality of the
two dimensions prove the rank and row-space
claims. For a constant original row space
its normalization on the chosen columns
is unique and constant. In either case $LC_J$
and $LC^+_J$ have the same reduction at zero,
since $L(C-C^+)$ has valuation at least $2M-D$.
\end{proof}

\subsection{Using the normalized matrix}\label{lv:apply}
The regularity condition of Lemma~\ref{val:select}
is imposed on the images under the isolating forms.
This is why a hidden variable with a pole is harmless
here. The same condition was used for the scalar tests
in Lemma~\ref{ib:valuation}. We now construct the forms
for a minimum cut.

\begin{proof}[Proof of Lemma~\ref{lv:cut}]
Write $W$ for the source-closest minimum
separator, $\lambda=|W|$ and $U$ for the
gates whose inputs are reached. Use the
forward representation of Theorem~\ref{val:main}
with the ordinary guards and independent
transfer parameter. For the reverse
representation use the unscaled transfer
matrix with each move carrying a factor $z$.
Before any row scaling, on the active sink
rows the columns of $U-W$ are combinations
of the columns of $W$ with coefficients
in $z\mathcal O$, by~\eqref{val:drop}.
These combinations persist under the row
scaling and projection.

\step{Retain polynomially many gates}
For the polynomial calculation use the
blocks of size $b$ and rank loss at most $e$
of Lemma~\ref{val:ranks}. Both projections
have $(k+1)b$ rows. On the active reverse
rows the $W$ columns have rank between
$b\lambda-e$ and $b\lambda$. Apply
Lemma~\ref{lv:minor} to these columns.
After $L$ the reverse blocks of $W$ have
that rank at zero, and those of $U-W$
vanish at zero. This remains true on $C$
itself by the estimate on inactive rows.

For each $v$ form the tensor of the forward
block of its test copy $v^*$ and the reverse
block $C_v$. Flatten the coefficients in
the hidden variables. The public dimension
is at most $b^2 H$, where
$H=(k+1)^2\binom{m+2d}{2d}$ for $m$ controls and
degree bound $d$.
In the forward factor quotient by the
span of the $W$ columns and all outside
test copies as in~\eqref{val:outside}
and~\eqref{val:inside}. This kills every
block outside $U$. Inside $U$ the reverse
factor after $L$ is regular, vanishing on
$U-W$. For any particular $v\in W$ quotient
the reverse reduction also by the other
$W$ blocks. At least $b-e$ dimensions remain
on $v$ in each factor. Thus the reduction
loses at least $(b-e)^2$ dimensions if
this block is removed. These losses sum
to at most the public dimension. Keep all
blocks meeting this threshold, using a block
size $b>4(e+1)(H+1)$ from the start. The number
kept is at most $b^2H/(b-e)^2<H+1$, as required.

\step{Use exact scalar linkages}
Bypass the other gates, propagating the
port guards, exactly as in the proof of
Theorem~\ref{val:main}. The source-closest
minimum is unchanged. Combine a menu at a
port with the fresh variable above. On
the resulting small graph use exact scalar
linkage and $k+1$ projected rows. A forward
functional kills the outside test copies
and is nonzero on each reached test copy,
independently of $z$. Use its coefficients
as additional ordinary controls. Multiplying
the reverse columns by these readings gives
independent reductions on $W$ and zero
elsewhere after normalization. Apply the
selection of Lemma~\ref{val:select} to the
product columns. All small
network operations are quasipolynomial in
$k+m+2$ times a fixed input polynomial.
\end{proof}

\begin{lemma}[Testing one extra linkage]\label{lv:link}
Use a directed network with active sources
specified by valuation tests. For fixed
hidden values suppose a set $R$ of endpoints
has linkage rank $l\le k$. In the exact scalar
representation one polynomial per endpoint
with $k+1$ further hidden scalars can be
given negative valuation at every endpoint
raising the rank and nonnegative valuation
on $R$. The polynomials are constructed
without knowing $R$.
\end{lemma}
\begin{proof}
Reverse the network and use an independent
transfer parameter so the unscaled matrix
is constant in $z$. For any one extra endpoint
raising rank apply Lemma~\ref{lv:minor} to
$R$ and that endpoint with height $k+1$.
A constant functional on the normalized
rows kills $R$ and takes value one at this
endpoint. Multiply by $z^{-1}$ and compose
with the normalizing map. The inactive part
has valuation high enough to remain regular.
Thus on the public columns the functional
is regular on $R$ and has a pole at the
desired endpoint. In detail, the error from
the inactive rows has valuation at least
$2M-D-1>0$ after the factor $z^{-1}$. A generic constant linear
combination of these functionals works at
all desired endpoints, by avoiding the finitely
many cancellations of leading coefficients.
Its $k+1$ entries are the additional controls.
\end{proof}
\section{One ordered veto in a component}\label{lv:prices}

Fix a palette of $q\ge1$ colors. Every surviving component
must receive one common color. A veto at a
vertex forbids one color there, conditional
on survival. A pin prescribes one color,
so gives ordinary vetoes of all other colors.
Pins may themselves be bought. Use the following
rule for the information specifying the instance.
\begin{itemize}
\item Pin designations use ordinary guards.
Other vetoes may use ordinary or valuation tests
on $m$ common controls.
\item There is a public family of induced pieces
with ordinary guards. On the setting under
consideration the active pieces partition the
unpinned sites and different active pieces are
anticomplete. In each active piece at most one
color has active valuation vetoes. Which color
this is need not be known. Other colors
have ordinary vetoes alone.
\item The pieces, lists and guards have polynomial
total description length. The possible pieces may
overlap. Only the active ones must be disjoint.
\end{itemize}
Vetoes on a piece can be guarded by its ordinary
activation test. At a pinned site any additional
vetoes are allowed. We require the full list of
vetoes at each site to be specified by the tests
above, including any conditions on the choice of piece.
The rule applies to the intended assignments.
The construction does not need to learn which
pins or pieces are active.

\begin{theorem}[Lists for component colors]\label{lv:palette}
On an arbitrary undirected graph with these data,
put $K=k+m+16$. There are deterministic
fixed-rate linear lists in $K$ containing a
minimum purchase for every feasible setting
through $k$. One can also protect sites.
One may preserve the purchase status and surviving
color at $r$ specified sites at scale $K+r$. For ordinary
bounded Boolean guards and $m$ input bits
the unrestricted-list version with a fixed
palette admits deterministic
$2^{o(k+m)}N^{O(1)}$ search.
\end{theorem}

A bounded positive requirement with one valuation
test times ordinary factors as activation can be
reserved before applying the theorem. For a
minimal subhitter $D$ multiply its clause guard
by the survivals under $D$ of the other sites,
as in Section~\ref{multi:defaults}. The active
site support is exactly $D$, using
the Laurent series form of
Lemma~\ref{ib:valuation}. Observe the
statuses on the entire offer. To preserve
observations, take their sites out temporarily,
holding their statuses and colors. Each held
site transmits its color to its neighbors by
ordinary vetoes. Keep those observations for
the final lift and optimize the rest. In
particular a chosen deletion on an observation
is charged just once.

We first give a common selection argument. It also
explains which parts of this theorem need a restriction
on the valuation tests. We use the
rank tests to retain compulsory sites and purchases
at pins, and the reverse transfer to retain the boundary
of a color.

\subsection{Detecting gains of rank}\label{lv:indispensable}

Take a fixed number $h$ of linkage networks. The
sources in each are activated by ordinary guards,
except that one network can have valuation guards.
Use $m$ common controls. A site $v$ has a test
column $v_i^*$ in each network $i$ and an ordinary
guard $g_v$. For a fixed setting let $R_i$ be a
set of targets of linkage rank $l_i\le k$. The
$R_i$ need not be given. A column \emph{increases
rank} if adding its target to $R_i$ increases this
rank.

\begin{lemma}[One exceptional factor]\label{lv:targets}
Let $X$ be a set of at most $k$ sites. Suppose that
for each $v\notin X$ with $g_v\ne0$, at least one
test target belongs to its $R_i$. Write $D$ for the
sites with $g_v\ne0$ increasing rank in every network.
Then $D\subseteq X$. Put $K=k+m+16$.
\begin{enumerate}
\item There is a single set of $K^{O(1)}$ sites
containing $D$ for every such choice, computable
in polynomial time in the explicit coefficient model.
\item If the networks have order polynomial in $K$,
one can offer linear lists at every fixed rate in
$K$, each intended $D$ contained in some list.
More precisely, the support test used for this
selection has support between $D$ and $X$.
\end{enumerate}
The choices of settings, $X$ and $R_i$ are used only
for the coverage proof.
\end{lemma}
\begin{proof}
\step{Exact columns on small networks}
Use the scalar representations following
Lemma~\ref{val:ranks}, projected to $k+1$ rows.
For each ordinary layer choose a functional $y_i$
that vanishes on the columns of $R_i$ and is nonzero
on all rank-increasing test columns. The coefficient
field is infinite, so one can avoid the finitely
many additional hyperplanes. Use transfer variables
independent of $z$ for these layers. For the
exceptional layer, say $h$, take the polynomial
$p_{hv}$ of Lemma~\ref{lv:link}. The test
\begin{equation}\label{lv:sandwich}
       \nu\left(g_v\, p_{hv}
              \prod_{i<h} y_i(A_{iv})\right)<0
\end{equation}
uses $A_{iv}$ for the ordinary test column.
When all layers are ordinary use their whole
product in place of the displayed product and
$z^{-1}$ in place of $p_{hv}$. All the functionals
together cost $O_h(k+1)$ additional controls.
Every $v\in D$ passes. A site outside $X$ has
zero guard, a zero factor or a regular exceptional
factor. Lemma~\ref{ib:valuation} proves the linear
claim.

\step{Block columns on the full graph}
Assume $k>0$. Use the block representation with common
order $b>4h(e+1)$ and rank loss at most $e$ in each
layer. The projection height is $(k+1)b$. Use the
ordinary projection of Section~\ref{val:projection}
in ordinary layers and the scaled projection of
Lemma~\ref{lv:minor} in the exceptional layer.
Write $A_{iv}$ for the test block in either case.
Take the coefficient arrays in the hidden variables
of
\[
       g_v\, w_v\otimes\bigotimes_{i=1}^h A_{iv},
           \qquad w_v=(1,\alpha_v,\ldots,\alpha_v^{k-1})^{\mathsf T},
\]
where the $\alpha_v$ are distinct. The height of the
arrays is $b^h K^{O(1)}$. In the module of all these
columns, reduce modulo $z$ as in Lemma~\ref{val:pivot}.
Keep each site contributing at least $(b-e)^h$
dimensions modulo all other sites in the reduction.

\step{Isolate a required block}
Fix $v\in D$. Evaluate at the intended controls, using
the change of series variable from Section~\ref{lv:normal}.
On $w$ use the coefficients of
$\prod_{u\in X\setminus\{v\}}(x-\alpha_u)$.
In each ordinary layer quotient by the span of $R_i$.
At the test block for $v$ at least
$b(l_i+1)-e-bl_i=b-e$ dimensions remain.
These operations annihilate every other buyer and
every nonbuyer covered by an ordinary factor.

For the exceptional layer normalize on the columns
of $R_h$ and the block for $v$ together. On active
rows this set has rank at most $(l_h+1)b$, since
a separator for $R_h$ and the additional target itself
suffice. Take the unscaled transfer independent of $z$.
Lemma~\ref{lv:minor} gives regular images, with the
active row space at zero. The remaining nonbuyers have
their exceptional target in $R_h$, so the images of
\emph{all} products are now regular. At zero quotient
also by the image of $R_h$. The exceptional factor
at $v$ retains at least $b-e$ dimensions. All other
sites vanish.

The resulting map on the public module kills its
multiple by $z$ and therefore factors through the
reduction. This proves the required exclusive dimension
$(b-e)^h$ at $v$. That quantity exceeds $b^h/2$,
and the sum of the exclusive dimensions is at most
the height, by choosing a basis among the reduced
columns. Thus polynomially many sites suffice.
This is the block argument of
Theorem~\ref{palette:pool} with just one normalization.
\end{proof}

A site can have several possible roles. We may use
a union over a fixed number of choices of the layers
and combine ordinary alternatives by a fresh-power
sum as in Section~\ref{lv:setup}. For a network
restricted to few eligible sites, combine the
veto menu at each site in the same way before
making source copies. The number of ports is then
polynomial in the size of this domain and $k+1$.
The degrees in the public menu variable may still
depend polynomially on the full input length. The
scalar transfers are computed on the small graph
before the guard multiplications.

\subsection{One exceptional color throughout the graph}\label{lv:single}

We first treat a fixed palette in which all valuation
vetoes concern color $1$. There are no required
observations or positive hits in this step.

\begin{lemma}[An exceptional color]\label{lv:one}
For this problem on an arbitrary graph, one polynomial
set and fixed-rate linear lists at scale $K=k+m+16$
each suffice to contain a minimum for every affordable
setting. Protection is allowed.
\end{lemma}
\begin{proof}
\step{A polynomial domain}
At a viable restriction take a minimum $X$. In each
layer $i$ use the targets $R_i$ of Lemma~\ref{palette:link}.
This is a statement about the active vetoes, so its
rank proof is unchanged. Every site outside $X$ has
its test copy in the targets of its surviving color.
Every indispensable site, meaning a site bought by
all minima, increases rank in each layer. Use
Lemma~\ref{lv:targets} with $g_v=1$. While the
current number of eligible sites exceeds the polynomial
bound, protect one outside the returned set and
recompute. Each viable setting retains a minimum.
Bypass the resulting protected components as in
Lemma~\ref{palette:link}. Only color $1$ can still
have valuation vetoes.

\step{The boundary}
If there is just one color, use Lemma~\ref{ib:valuation}
to offer all sites with an active veto. Otherwise take
the preferred solution $X$ from Section~\ref{lv:general}
and the boundary $B$ of $R(X)$. The proof of
Lemma~\ref{palette:boundary} used no restriction on the
activation tests. We can still expose all of $B$ by
\eqref{palette:product}. The forward factors are
ordinary because only colors other than $1$ occur
in them.

For the reverse factor use the scaled transfer of
Section~\ref{lv:normal} in the exact scalar version.
Apply Lemma~\ref{lv:minor} to the $X$ columns. Their
rank on active rows is $|X|$, so their images after
normalization are independent at zero. On the active
rows every column of $R(X)$ is a combination of the
$X$ columns with coefficients in $z\mathcal O$ by
the same exit recurrence as in
Lemma~\ref{palette:offer}. This persists under row
scaling and projection, and the contribution of the
inactive rows vanishes at zero. Thus all columns of
$R(X)$ have regular images zero at zero. Other
survivors are killed by the ordinary factors.
Use coordinate forms at zero on the images of $X$
to isolate the boundary in Lemma~\ref{val:select}.
We obtain a linear offer $L$ containing $B$.

\step{Remove the exceptional color}
Give $L$ the same hidden status and color indicators
as in Lemma~\ref{palette:drop}. We cannot use the
ordinary polynomial for activating an entire component
when the veto of color $1$ is a valuation test.
Instead first identify all components of $G-L$
which cannot be kept in full with those boundary
states. For each component and color the reasons
for exclusion are
\begin{itemize}
\item an active veto there of this color, or
\item a surviving neighbor in $L$ of a different color.
\end{itemize}
Take one reason per color. A conjunction uses at most
one valuation test, multiplied by ordinary factors.
The disjunction over tuples detects exactly these
components. There are at most $k$ of them, since
each requires an internal purchase. Apply
Lemma~\ref{ib:valuation} to obtain a linear list
containing every such component.

Restore unlisted components in full, each at any
color satisfying its lists and boundary. For each
listed component use one additional hidden bit
stating whether it is active in the sense of
Lemma~\ref{palette:drop}. Now keep only ordinary
vetoes on colors $2,\ldots,q$, including transmissions
from $L$, and multiply them by this bit. Use
Theorem~\ref{lv:ordinary} on their disjoint union.
On the true bits the lifting of Lemma~\ref{palette:drop}
applies to each listed component and the unlisted ones
cost zero. Take the union with $L$. No evaluation of
an unknown series is required.
\end{proof}

\closingpiece{242pt}

\subsection{Which of the pins must be bought?}\label{lv:pin-step}

The exceptional color can differ between pieces. To
solve the pieces independently we will first retain
the purchases of one solution at \emph{all} pinned
sites. Being pinned refers to the original designations,
not to having only one remaining allowed color.
Let $P_i$ be the sites with an active pin of color $i$,
and put $P=\bigcup_i P_i$. These sets are known only
in the coverage proof. A site with two different pins
must be bought.

\begin{lemma}[Purchases at the pins]\label{lv:pin-list}
At a fixed restriction choose a minimum $X$ minimizing
$|X\cap P|$ among all minima. For each $i$ there is
a linkage problem using vetoes of color $i$ and ordinary
controls in which
\[
 \begin{aligned}
        r_i\bigl(X\cup\{u^*:u\in P_i\setminus X\}\bigr)
                                               &=|X|,\\
        r_i(X\cup\{v^*\})&=|X|+1
                                      &&(v\in X\cap P_i).
 \end{aligned}
\]
Here the targets refer only to eligible vertices.
One can offer a polynomial set covering $X\cap P$
for every such choice and, on a polynomial eligible
domain, linear lists at every fixed rate.
\end{lemma}
\begin{proof}
Bypass the ineligible vertices and transmit all their
vetoes, including vetoes from pins. Count only the
remaining original pins in the tie rule, since the
bypassed vertices cannot be bought. Use the network
of Lemma~\ref{palette:link} for $i$, with one addition.
For each held pin of a different color put an active
source at \emph{every neighbor} of that pin in the
torso. As usual this means $k+1$ source leaves, also
entering the test copy. In the construction the new
ports have the ordinary guard
\[
       \text{pin guard at }u
                 \ \cdot\ g_X(\alpha_u)
\]
for the relevant pin at $u$. The $k+1$ coefficients
of the polynomial in~\eqref{ori:rootpoly} are common
to all such ports. The guard is fixed using $X$
throughout the following comparison with another cut.

The set $X$ still separates the sources from the
targets in the first equality. Any path to an unbought
test copy of a pin of color $i$ avoiding $X$ would
place either a veto of $i$ or a surviving pin of a
different color in its component. The old sources
alone give the lower bound.

Suppose a cut $Y$ of size $|X|$ also separates the
extra copy of $v\in X\cap P_i$. As in
Lemma~\ref{palette:link} this is a minimum purchase,
a minimal cut to $X$, and $v\notin Y$. We claim
\begin{equation}\label{lv:kept-pins}
                        Y\cap(P\setminus X)=\emptyset.
\end{equation}
Indeed each $y\in Y$ lies on a path from an active
source to $X$ meeting $Y$ only at $y$. Truncate
at the first hit of $X$. The prefix must still
meet $Y$. If $y$ was a surviving pin of color $i$,
the prefix to $y$ avoids $X$ and contradicts its
color as in the first equality. If $y$ was a
surviving pin of any other color, the vertex after
$y$ on the path has an added source. Starting there
gives a path to $X$ avoiding $Y$, again impossible.
This proves~\eqref{lv:kept-pins}. The new purchase
restores the pinned $v$ and loses no old surviving
pin, contradicting the tie rule.

Apply Lemma~\ref{lv:targets} separately to each color
with just this network and with the ordinary pin
designation as guard. Its required set is precisely
$X\cap P_i$. The union over the fixed palette has
the claimed size.
\end{proof}

For example take one edge with endpoints pinned to
different colors. Either endpoint alone is an optimum
purchase. With only the original sources for the
chosen endpoint's color, buying the opposite endpoint
can also block the test copy. The extra source at
its neighbor is what makes the second equality hold.

\begin{lemma}[Offering only pieces that need a purchase]\label{lv:pieces}
Fix the states of the pins as in a reference solution
$X$, transmitting the colors of surviving pins to their
neighbors. In each active piece consider the connected
components with all their sites present. Suppose that
whenever such a component has no possible common color
there is a tuple of reasons excluding all colors, at
most one reason using a valuation test. Then we can
offer all pieces containing such a component, either
in one polynomial set or by fixed-rate linear lists.
\end{lemma}
\begin{proof}
For each possible component a reason is a veto at a
vertex or a contrary transmission from a pin. Use the
pin guard times $g_X(\alpha_u)$ for the survival of a
pin at $u$. A transmission is therefore ordinary.
Multiply the piece activation by a reason for each
color, using only tuples with at most one valuation
test. Make a menu of the resulting tests per piece.
The support consists exactly of the required pieces.
Each needs a purchase of $X$, so there are at most
$k$ of them. Use Lemma~\ref{ib:valuation} at level
one or at a sufficiently small linear level.
This selection uses only $k+1$ extra coefficients
for all survival tests combined.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lv:palette}]
Reserve the positive hits and take out the observations
as at the start of Section~\ref{lv:prices}. A transmission
from an observation is an ordinary veto for each other
color. The active pieces restricted to the remaining
sites still partition the unpinned vertices, with no
edges between distinct pieces.

\step{A calculation with the pin states fixed}
In the analysis take a minimum $X$ minimizing
the number of pinned purchases. Apply
Lemma~\ref{lv:pin-list} to capture those purchases and
Lemma~\ref{lv:pieces} to offer the pieces which cannot
be kept in full. The tuple condition holds since in
each active piece only one color can use a valuation
test and transmissions from pins are ordinary.
For each offered piece use a constant number of hidden
bits indicating whether it is active and, if active,
which color to use as exceptional. Take any color if
none is needed. These indicators are needed only on
the offer. Their number can therefore be paid for at
the new scale.

For each color $i$ form a disjoint union of copies of
the offered pieces. Retain the ordinary vetoes and
the valuation vetoes of $i$, together with transmissions
from surviving pins. Multiply each test by the ordinary
indicator that its copy is active with exception $i$.
Use the pin guards and the coefficients of $g_X$ for
the transmissions. At the intended values, discarded
vetoes in an active copy are inactive in the original
problem. All inactive copies have optimum zero.

The active copies are independent once pin states are
fixed. Indeed no edge joins two such copies and every
edge to a surviving pin has its transmission. Restore
unoffered pieces in full, giving each component a common
allowed color under the fixed transmissions. Apply
Lemma~\ref{lv:one} once to each of the $q$ unions.
Each union has a feasible solution through $k$, obtained
by restriction of $X$. Combine the returned private
choices with $X\cap P$. We have
\[
               |X\cap P|+\sum_{\text{active copies }C}
                               \operatorname{OPT}(C)\le |X|.
\]
Each active site contributes once, even when it occurs
in many possible pieces.

\step{Two sizes of the same calculation}
First perform these steps with single polynomial
offers. The number of new hidden bits per stage is
polynomial in $K$. The number of stages is fixed.
The union of the resulting offers on original names
is a polynomial domain that retains a minimum.

Now restrict purchases to that domain, choosing
a minimum there with the fewest pinned purchases
anew. Use the linear part of Lemma~\ref{lv:pin-list},
taking the torso only for the linkage calculations.
In Lemma~\ref{lv:pieces} use the original induced
pieces and their original incidences to pins. The
linear offer adds $O_\epsilon(K)$ hidden indicators.
Use the linear part of Lemma~\ref{lv:one} for the
resulting unions. Its own initial polynomial reduction
can be applied on each union, so there is no size
restriction on the possible copies. All extra bits
and survival polynomials are shared across a union.
Project lists to original identities and include the
pin offer. The previous price argument still applies.
Choose the rates in order after bounding each preceding
linear factor. For ordinary bounded Boolean guards
use Lemma~\ref{palette:fixed-time} for the search claim.
\end{proof}
\section{Two exceptional colors with local restrictions}\label{lv:roles}

With three colors we can sometimes permit valuation
vetoes of both $1$ and $2$. We cannot simply multiply
two polynomials and test the sum of their valuations.
Instead we expose different parts of the same boundary
with different rank tests.

\begin{lemma}[Two tests for one boundary]\label{lv:two}
Use three colors on an arbitrary graph, with the
control model of Section~\ref{lv:setup}. Vetoes of
$3$ are ordinary. Wherever one is active, there is
also an active ordinary veto of $1$ or $2$ at that
site. Vetoes of $1,2$ can otherwise use valuation tests.

At every restriction retaining a minimum, use the
torso on the eligible vertices as in
Lemma~\ref{palette:link}. Suppose a preferred minimum
$X$ in the sense of Section~\ref{lv:general} admits
two ordinary tests $g_1(v),g_2(v)$ per eligible vertex,
using $O(K)$ extra common controls, $K=k+m+16$.
The tests can be given by polynomial menus. At the
intended controls require the following.
\begin{enumerate}
\item Each bought site passes at least one test.
\item If a survivor passes $g_i$, its component
permits color $3$ or has $i$ as its only allowed
color.
\end{enumerate}
The tests and their extra controls may use the
current minimum. Their formulas must be available
without it. Then both the polynomial and fixed-rate
linear conclusions of Lemma~\ref{lv:one} hold.
\end{lemma}
\begin{proof}
Use $3$ whenever permitted, choosing $2$ in preference
to $1$ elsewhere. Thus color $1$ is used precisely
in $R(X)$. In particular a survivor passing $g_i$
uses $i$ or $3$.

\step{A polynomial domain}
At each viable restriction use Lemma~\ref{lv:targets}
twice. In test $i$ take the two layers $i,3$ of
Lemma~\ref{palette:link}, with guard $g_i$. A survivor
passing the guard has its test copy in the targets
of one layer. Every indispensable site increases rank
in all layers, and it passes some guard since it
belongs to $X$. Thus the union of the two polynomial
sets contains every indispensable site. Protect one
site outside the union and recompute while the number
of eligible sites exceeds the polynomial bound.
Vetoes are transmitted by the torso bypass, so the
condition on vetoes of $3$ persists.

\step{The side using the forward tests}
Now expose the boundary $B$ of $R(X)$ on the small
domain. For $v\in B$ passing $g_2$, rank increases in
layers $2,3$ by Lemma~\ref{palette:boundary}. Apply
the linear part of Lemma~\ref{lv:targets} with these
layers. Only layer $2$ has valuation vetoes.

\closingpiece{285pt}

\step{The side using a reverse test}
For $v\in B$ passing $g_1$ we need only one forward
layer. In the notation of~\eqref{palette:product}
use the column
\[
                        g_1(v)\, A_v\,\ell_3(F^3_{v^*}) .
\]
Here $A_v$ is the reverse transfer for color $1$,
normalized in the analysis as in Lemma~\ref{lv:one}.
A survivor passing $g_1$ either vanishes in the
ordinary factor for color $3$ or lies in $R(X)$ and
vanishes at zero in the normalized reverse factor.
By Lemma~\ref{palette:boundary} each required boundary
vertex increases rank in layer $3$. The normalized
$X$ columns are independent at zero. Thus
Lemma~\ref{val:select} offers the required sites.
The union $L$ of the two offers contains the whole
boundary. Both tests used the \emph{same} preferred
minimum.

\step{Recurse on colors $2,3$}
As in Lemma~\ref{lv:one}, offer the components of
$G-L$ that cannot be kept intact under the fixed
boundary states. Any such failure excludes color
$3$. Its exclusion is ordinary and is accompanied
by an ordinary exclusion of $1$ or $2$. This also
holds for a transmitted color different from $3$.
A tuple of reasons therefore needs at most one
valuation test. The support calculation and the
single activation bit per offered component apply.
Use Lemma~\ref{palette:drop} to drop color $1$.
This time the residual problem may still have
valuation vetoes of $2$. Use Lemma~\ref{lv:one}
on the disjoint union and lift as before. This
proves the linear conclusion.
\end{proof}
\clearpage
\unit{linkchain}{A chain of unsafe neighborhoods}
\section{Words on a chordal bipartite graph}\label{chain:words}

Take a chordal bipartite graph $F$ with unit
purchases. Give each surviving component one
word $w=(w_0,\ldots,w_s)$.
A coordinate takes values in a rational vector
space of specified finite dimension. There are
two kinds of requests at vertices.
\begin{enumerate}
\item A full request is an unknown external word
$y_a$ plus a fixed offset. One of the $p$ external
words can be the constant zero word.
\item A suffix request specifies fixed values in
all coordinates from $i$ through $s$ for some $i$.
\end{enumerate}
For a suffix request at $i$ the condition on $w$
is $w_{[i,s]}=q_{[i,s]}$. Thus a request starting
earlier is more specific, provided the two requests
agree where they overlap. Each request has an
ordinary guard on $m$ scalar
controls. An active request must hold if its
site survives. We need only solutions with
polynomial-bit coordinates and known polynomial
bounds on their lengths.

\begin{theorem}[A common word]\label{chain:common}
For each feasible setting of the controls and
external words, and any solution through $k$,
a deterministic family of fixed-rate linear
lists at scale $K=k+p+m+r+16$ covers a solution
of no greater cost with those same data.
The statuses of $r$ specified vertices can
be kept. Protection and bounded positive
purchase clauses with ordinary guards are
permitted.
\end{theorem}

The full words are used in the proof. The
algorithm does not enumerate their contents.
There are two different uses of the same word.
To compare two full words use an additive
scalar encoding of all the coordinates by
powers of a sufficiently large integer.
Clear the known-bit denominators in any
single comparison for the analysis. Their
product and the resulting numerator bounds
have polynomial bit length. A base larger
than twice this bound makes a first nonzero
coefficient decisive, also when offsets
are added. Likewise encode a coordinate
by a scalar $b_j(w_j)$ and set
\[
                        P(w)=\sum_{j=0}^s z^{-j-1} b_j(w_j).
\]
A full word $w$ fails the fixed suffix $q$
starting at $i$ if and only if
\begin{equation}\label{chain:valuation}
                \nu\big(z^i(P(w)-P(\widehat q))\big)<0 ,
\end{equation}
where $\widehat q$ pads the earlier coordinates
by zero. Indeed the coefficient for $j$ has exponent
$i-j-1$, negative precisely for $j\ge i$. The largest
disagreeing suffix index gives the least exponent
and cannot cancel with another term. Thus each external word
uses just one ordinary and one series control.
Ordinary and valued encodings of a fixed
offset are public.

\subsection{Separating off the full requests}\label{chain:full}
Fix a reference repair and use two sets of marks.
For conflicting full requests use Theorem~\ref{col:panel}
on their scalar encodings. For pairs of incompatible
fixed suffixes use Lemmas~\ref{pts:lengths}
and~\ref{pts:bands} with $h=4$. Two suffixes are
incompatible when their values differ on a common
coordinate. This is static apart from the ordinary
activations. Compatibility here need not be transitive,
but a path between incompatible active suffixes
has length at least one in the offered metric.
Each remaining component has diameter less than one
in that same metric, so no such pair remains in it.
Add to the union $A$
of the panels the specified observations
and the offer for a minimal subhitter of
the positive requirements. Hold the resulting
statuses and component words at $A$. Each surviving site of $A$ contributes
only a status, one scalar and one Laurent series
to the controls. Reserve a hit before any restoration
below.

In each raw component $C$ of $F-A$ the active
full requests have one common value $d_C$
if present, and the active suffixes form a
chain under extension. This holds even
at the purchased sites. It need not be
the case that $d_C$ accepts the chain.
In components with a full request put
\[
\begin{aligned}
 S_C &= \{v\in C:v\text{ has an active full request}\},\\
 T_C &= \{v\in C:\text{some active suffix at }v\text{ rejects }d_C\}\\
     &\quad{}\cup \{v\in C:\text{some surviving neighbor in }A
                                   \text{ has word different from }d_C\}.
\end{aligned}
\]
Use $S_C$ as sources and $T_C$ as targets.
Use a copy of a target test for every
possible active full request specifying
$d_C$, including that request's ordinary
guard. Therefore we use no control per
raw component. The sources are ordinary
and the sinks are valuation tests
by~\eqref{chain:valuation}. Use Lemma~\ref{lv:cut}
once on the disjoint union. The old
private purchases separate these two
sets.

For clarity, a protected vertex can be
represented throughout the construction
by $k+1$ independent twins, with all
requests copied. This keeps the incidence
chordal bipartite since a hole cannot
contain two such twins. Restore unused
partial purchases by copying a surviving
twin's color or word. For observations use
a specified surviving copy in the reference.
Positive requirements have their protected
names removed as alternatives before this
expansion. In particular the separating
calculation uses ordinary unit gates.

Take the chosen minimum separator $W_C$ and let
$R_C$ be the sites reached from $S_C$ after removing
$W_C$. Put $Q_C=C\setminus(R_C\cup W_C)$. This time
use Lemma~\ref{col:restore} \emph{in reverse}, with
$T_C$ the forbidding side and $S_C$ the side requiring
$d_C$. Indeed the word $d_C$ is permitted everywhere
outside $T_C$, including under the transmissions from
$A$. Restore $R_C$ at $d_C$, leave $Q_C$ unchanged
and keep on $W_C$ only its old survivors of word $d_C$.
The disjoint prefixes ending at $W_C$ pay for the
change.

Add the entire separator offer to $A$,
calling the enlargement $A'$. Hold the
resulting statuses and words on $A'$.
It suffices now to enforce suffixes off
$A'$ and the words at its survivors.
Indeed every full request in $C$ either
is on the separator or is on its source
side. On reaching the separator it meets
a surviving vertex of word $d_C$. A first
direct contact with the old panel from
the source side also has that word, since
a different contact made a target.
Other observations there were given
$d_C$. A component staying on the source
side with no fixed word can use $d_C$,
since every suffix there accepts it.

\subsection{Choosing junctions that survive}\label{chain:layout}
We give the layout argument for any specified
linear set of observed sites of a chordal
bipartite graph, here $A'$. Give each named
row a protected pendant column. If the row
survives, transmit its word from this pendant.
A pendant at a bought row stays isolated.
The terminal columns are the pendants and
the named columns. The following construction
uses the reference after the preceding change.

We will use the following split procedure also in
Sections~\ref{chap:onesite} and~\ref{chap:observations}.
A \emph{part} consists of a set of columns and the rows
incident to them, with incidence restricted to those
columns. A row may thus be in more than one part.
Terminal columns carry one unit of mass each.

\begin{lemma}[Splitting the column tree]\label{chain:split}
Consider one or more chordal bipartite incidences,
with $m$ terminal columns in total. Let $k$ bound
the number of paid column names. Fix $L\ge4$.
One can branch so that every purchase has a branch
on which the following decisions are correct.
\begin{enumerate}
\item Some paid column names are removed and some
held columns are chosen as junctions.
\item The remaining parts have at most $L$ terminal
columns each, counting shared junctions as terminals.
The sum of the terminal counts over parts with at
least two terminals is $O(m)$.
\item A row used on both sides of a split sees
its shared junction. The column join trees of the
parts can be glued there.
\end{enumerate}
The logarithmic cost is
$O((m+k+1)\log(2L)/L+\log(m+k+2))$, apart from
polynomial input work. A column name may occur several times in the same
graph or in different graphs, and may also name
rows. A deletion removes all occurrences and costs
only one decision.
\end{lemma}
\begin{proof}
Fix all tie breaking and the order of processing.
In a part of mass $a>L$ take a weighted centroid
of the join tree of Lemma~\ref{ib:join}. If paid,
remove its name everywhere, drop its mass if present
and rebuild the affected join trees. Otherwise hold
its name permanently and split at that occurrence.
If the name is already held this is the only case. Give each
child its incident part and a copy of the centroid,
now a terminal in every child. All copies refer to
the same physical site. Respect all prior decisions.
The connected subtree of a row crossing the split
contains the centroid. Conversely, independently
rebuilt join trees in the parts glue to a join tree,
since every common row contains the shared column.
A name
shared by different columns does not identify their
positions in the tree. A payment removes every column
with that name before the next split, including any in
other current parts. No previous junction can be lost.
Use all rows for this construction, even paid ones.
If removing a name also pays for a row, the row
can still be used when constructing the tree.

Use potential $(a-2)_+$ for a part. Write $j_i$
for the number of terminals other than the centroid
in a child and ignore children with $j_i=0$ in the
recursion. Let $d$ count the other children. Then
\[
 \max_i (j_i-1)_+\le (a-2)/2,\qquad
       \sum_i(j_i-1)_+\le a-d\le a-2 ,
\]
since $j_i\le a/2$ and $d\ge2$. Removals can only
decrease the potential. The split nodes with
potential in a dyadic interval $[b,2b)$ are
incomparable and number at most $m/b$. Summing
above $L-2$ bounds the number of splits by $O(m/L)$.
Each split contributes at most two plus its potential
drop to the child count, giving the claimed total
terminal mass.

Only the sequence of splits and payments needs
to be given. There are at most $k$ payments. For
a public upper bound $r=O(1+m/L)$ on the number
of splits, record their positions among at most
$k+r$ events. The binomial estimate gives the
claimed cost. A branch reconstructs all sites by
simulation, so there is no factor for the order
of the original incidence in this logarithmic bound.
\end{proof}

\paragraph{The local choices.}
Return to a single incidence with distinct column
identities. Apply Lemma~\ref{chain:split} with a large
fixed cutoff $L_0$. Call the held junctions \emph{hubs}.
Branches with no other terminal are left attached
to their shared hub, with no further choice.
In each remaining small part first specify which
terminal columns are bought, keeping every shared
hub. Remove the bought terminal columns, rebuilding
the join tree. Run the same centroid rule until at
most two terminals remain per part. Hold every
remaining terminal and every surviving splitting
column as a hub.

For one original small part there are only $O_{L_0}(1)$
splits, by the same potential calculation down
to positive potential one. Consecutive payments
before a split or a stop are described by their
count. If the part uses at most $B_0$ payments,
for fixed $B_0$, keep the constant-size menu of
all flags and counts. In at most $k/B_0$ other
parts guess their indices, terminal flags and the
counts by weak compositions of at most $k$ among
$O_{L_0}(k/B_0+1)$ slots. This costs
\[
          O_{L_0}\bigl(K\log(2B_0)/B_0+\log(K+2)\bigr)
\]
bits. Choose $L_0$ and then $B_0$ large, accounting
for the preceding constants. Each small part needs
one local menu choice. On the intended branch
the chosen layout uses only genuine purchases
and held junctions. Their union over the menus
on this branch has size $O_\epsilon(K)$, counting
the explicit payments as well.

\begin{lemma}[The two borders]\label{chain:borders}
On a covering choice the surviving terminals and
all branch nodes of the subtree spanned by the hubs
are hubs. Each component of the column join tree
outside the hubs is adjacent to at most two hubs.
\end{lemma}
\begin{proof}
A final part has at most two terminals, including
all junctions shared with other parts. The subtree
spanned in that part is empty, a singleton or a
path. Gluing adds branches only at the shared hubs.
Three neighboring hubs at an open component would
give an unmarked branching node inside it.
\end{proof}

Call a row meeting a hub a \emph{boundary row}.
The \emph{interior components} are the components
of the incidence after removing the hubs and
boundary rows. Here the previously specified bought
columns have already been removed. The columns
of each interior component lie in one open part
of the column tree by the subtree property.
A boundary row touching this component sees
a neighboring hub of its open part. Call these
neighboring hubs its \emph{borders}. When there
are two they are consecutive in the subtree of hubs.
An isolated row has no access to a hub.

A row meeting columns in two different parts
of the large-cutoff calculation sees a fixed
shared hub. Thus every interior row with nonempty
trace is local to one such part. The possible
interiors and their contacts are specified by
one local layout flag each. Each interior site
has only constantly many possible copies at the
chosen rates. A boundary row remains one physical
site even when it meets several parts.
\section{Two boundary colors and a third interior color}
\label{chain:three}

Use the layout of Section~\ref{chain:layout} on $A'$
and keep the resulting structural decisions. Call the
repair after isolating full requests the reference.
At a held hub take the actual full component word.
Color the hubs from $\{1,2\}$ along the tree on
consecutive hubs, changing color exactly at a change
of reference component. These are choices in the
proof. The algorithm uses a bounded number of
controls per potential hub.

\begin{lemma}[Two colors on the hubs]\label{chain:hubcolors}
More generally, label the hubs so that the hubs of
each reference component have one label, and change
the color along a tree edge exactly when its endpoint
labels differ. In any later choice preserving the structural purchases
and the hubs, suppose that all hubs in each surviving
component have equal colors. Then no component meets
hubs of different labels. In particular we may take
the reference components themselves as labels.
\end{lemma}
\begin{proof}
Take a path between surviving hubs. The union of
the neighborhoods of its rows in the layout's column
tree is connected. Indeed each is a subtree and
consecutive rows on the path share a column. These
are the row neighborhoods \emph{before} the later
changes. Each intervening hub on the tree path
therefore sees a surviving row of the graph path
and itself survives. Thus the component includes
every intervening hub. Consecutive hubs of one
color have a single label,
and the assertion follows by transitivity.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1.02cm,y=.84cm,every node/.style={font=\small}]
\draw[dim,thick] (0,0)--(8,0) (4,0)--(4,-1.25);
\foreach \x in {1,3,5,7} \draw[dim,fill=white] (\x,0) circle (2.4pt);
\foreach \x/\c/\a in {0/1/A,2/1/A,4/2/B,6/1/C,8/1/C}{
  \ifnum\c=1 \node[circle,draw=linkblue,fill=linkblue!9,minimum size=14pt,inner sep=0pt] at (\x,0) {$\c$};
  \else \node[circle,draw=rust,fill=rust!10,minimum size=14pt,inner sep=0pt] at (\x,0) {$\c$};\fi
  \node[above] at (\x,.33) {$\a$};}
\node[circle,draw=rust,fill=rust!10,minimum size=14pt,inner sep=0pt] at (4,-1.25) {$2$};
\node[right] at (4.28,-1.25) {$B$};
\node[left,align=right,font=\footnotesize,text=dim] at (-.54,.65) {Old component};
\node[left,font=\footnotesize,text=dim] at (-.54,0) {Hub color};
\end{tikzpicture}
\end{center}
\noindent
For instance, the two outer groups in this tree have
color $1$ but different reference words may occur in
$A$ and $C$. A new path joining them would meet the
middle color-$2$ hub as well. Only the marked hubs
are constrained by this two-color argument. We use
a third, neutral color for an interior that meets no
hub.

\paragraph{Boundary rows.}
A surviving boundary row is pinned to each
incident hub color. If all these colors agree the
hub words agree too, since the row sees all
intervening hubs in the tree. Incompatible colors or an
active suffix rejected by an incident hub word
require the row to be bought. These forced sites
have support at most $k$. Use the ordinary
tests of hub choice and incidence together
with at most one test~\eqref{chain:valuation}
per reason. Offer the sites and keep their
statuses. A row may see many hubs, but the
set of all enabled reasons at one row is a
menu on a single physical site. Thus
Lemma~\ref{ib:valuation} supplies a linear offer
containing all these forced purchases.

\paragraph{The interior list.}
Each interior component $C$ avoids $A'$, so
its active suffix requests form a chain.
There are at most two bordering hubs.
Allow color 3 everywhere inside. For any
bordering color $i$ allow an interior site
to have color $i$ only if all its active
suffixes agree with the corresponding
word. Two borders of the same color are
consecutive and have the same word. In
the reference use the color of the hubs
on each component meeting a hub and use
3 elsewhere. An interior site connected
to a hub reaches a bordering one, by the
first boundary row of the path. Thus a
component can acquire no incompatible
word under these rules. A component meeting
no hub lies in one interior and can choose
a word extending its chain.

\step{Which interiors need an individual choice?}
For a possible interior $C$ and bordering hub
$h$, let $B(C,h)$ be the boundary rows meeting
both $C$ and $h$. Let $V(C,h)$ be the sites in
$C$ with an active suffix rejected by the word
of $h$. We track the interiors with
\[
           V(C,h)\ne\emptyset,\qquad B(C,h)\setminus X\ne\emptyset
                     \quad\text{for some border }h ,
\]
where $X$ is the reference purchase. For each possible $C$
test whether a suffix in it rejects a
bordering hub word and a boundary row
touching $C$ at that hub survives in the
reference. This is an ordinary layout flag
and row survival times a single valuation
test. When it holds, $C$ contains a purchase.
Otherwise the intact component connects the
request to that hub. Offer those at most $k$
components by Lemma~\ref{ib:valuation}. In a
component outside the offer force purchase
of each row that would have witnessed this
test, now omitting its survival factor.
These are reference purchases, so they
too can be offered and observed. We may
now omit the interior vetoes there. Any
later contact with an incompatible bordering
hub would have to use one of these rows.

\step{Which veto remains?}
In an offered component with two different
border colors, the sets of active suffixes
rejected by the two words are nested.
Indeed, in order of increasing specificity a
word accepts an initial segment. A suffix may
occur at several sites, so taking the unions
of its occurrence sets preserves the nesting.
If $h,h'$ are the two borders, interchange
them if necessary to obtain
\[
                      V(C,h')\subseteq V(C,h).
\]
Then $h$ supplies the more restrictive color. Give
each offered component one bit specifying
the more restrictive color, breaking
ties arbitrarily. Every
site of $V(C,h')$ is forbidden both colors.
Treat them for now as requiring color 3,
using just the test of the less restrictive
color. Keep also the veto of the more
restrictive color. With a single bordering
color only its own veto is needed. Notice
that we never multiply two independent
valuation tests to find the sites required
to be 3.

\paragraph{Moving the double vetoes to a separator.}
Take out the full observation offers, including
the earlier panels, all possible structural
columns and all offers of forced boundary
purchases. Hold their actual statuses and
colors in the reference, and transmit the
colors of their surviving members to their
neighbors by ordinary pins. Pins at a
boundary row are ordinary, since all hubs
are observed. The remaining graph is a fixed
induced chordal bipartite graph even if the
active local layouts are unknown.

Take all pins to 1 or 2 as ordinary sources,
and all requirements of color 3 as targets,
including the double vetoes. Use all active
positions even at buyers. The reference
separates these sets. Use Lemma~\ref{lv:cut}
on this one graph with every boundary row
appearing only once. Let $W$ be the resulting
separator, $R$ its open source side and $Q$ the
remaining open side. Apply Lemma~\ref{col:restore}
with $d=3$. No site of $Q$ is a source, so every
such site permits $3$. Restore all of $Q$ at $3$,
retain decisions on $R$ and keep on $W$ just the
old survivors of color $3$. This costs no more
than the reference.

Hold the resulting statuses and colors
on the entire separator offer, transmitting
colors at retained observations. We can
drop the requirements of color $3$ at
$V(C,h')$ while retaining the vetoes at $V(C,h)$.
This uses the last assertion of
Lemma~\ref{col:restore}. Indeed a double veto
in $W$ is either bought or still colored 3.
One in $Q$ cannot meet a source without
going through a surviving member of $W$.
If its component stays entirely in $Q$,
it may be recolored 3. There is no original
pin of another color there and every further
observation in $Q$ was given 3. Keep all
ordinary transmissions throughout.

\begin{proof}[Proof of Theorem~\ref{chain:common}]
After removing the observations just made,
designate the remaining boundary rows as
ordinary pins. Use any other transmitted
requirements within the interiors as ordinary
vetoes. Each possible interior restricted to
this fixed graph is an option in
Theorem~\ref{lv:palette}. The local layout
and the choice of the more restrictive
color give its ordinary option flag.
Interior copies have bounded multiplicity,
and two different active interiors are
anticomplete. Each has at most one color
with valuation tests. For an isolated
interior without a bordering hub the
suffixes can be completed freely.

Apply Theorem~\ref{lv:palette} once. An
unobserved boundary row is a single site
even when it has many incidences. The new
solution has no larger price. Restore the
double-veto demands by the preceding argument.
In each component meeting hubs use their
common word. Components missing the hubs
can satisfy all suffixes by extending a
chain. The only fixed word requirements
of $A'$ are represented at the surviving
hubs or their pendant rows, so they hold.
Recover the full requests of
Section~\ref{chain:full} and all original
observations. Project away any protected
copies. Each stage may use new controls
for the reference reached by the preceding
stage. The number of stages is fixed.
The linear lists and the prescribed rate
follow by successive choices of the rates.
\end{proof}
\section{An unbounded chain of unsafe vertices}\label{chain:bad}

\begin{theorem}[Nested neighborhoods]\label{chain:main}
In an ordinary graph let the open neighborhoods
of the vertices with unsafe links be linearly
ordered by inclusion. Then Chordal Bipartite
Vertex Deletion has deterministic $\rateK$
search, with protection and additional
bounded positive requirements allowed.
Neither the number of unsafe vertices nor the
number of distinct neighborhoods enters the
parameter.
\end{theorem}

\begin{proof}
\step{Which cycles can witness failure?}
Use any nested set $U=\{u_1,\ldots,u_s\}$
containing all unsafe vertices, ordered by
increasing neighborhood. This property passes
to the corresponding restrictions in vertex
prefixes. The set is independent since open
neighborhoods of adjacent vertices cannot be
comparable. A triangle uses at most one such
vertex, and a chordless cycle of length at
least five cannot use two. Two independent
cycle vertices with comparable neighborhoods
would have the same two cycle neighbors.

Set $H=G-U$, $H_0=H$ and $H_i=G[V(H)\cup\{u_i\}]$
for $i\ge1$. Use the full edge vectors of
Section~\ref{link:span}, before any scalar encoding.
Put
\[
        V_i=\mathbb Q^{E(H_i)}/\mathcal Q_{\mathbb Q}(H_i),
         \qquad \gamma_i(a,b)=[a,b]+\mathcal Q_{\mathbb Q}(H_i).
\]
Say that a survivor in layer $i$ is \emph{balanced}
if the sum of its $\gamma_i$ values on every closed
walk vanishes, equivalently if they are differences
of vertex potentials. For $0\le i\le j$ let
$\pi_{ij}:V_i\to V_j$ fix base edge images and,
when $i>0$, send $\gamma_i(u_i,x)$ to $\gamma_j(u_j,x)$.
These latter edges exist by nesting. Use consistent
directions on all layers. Every square in $H_i$ goes
to a square in $H_j$, so the linear maps descend to
the quotients and satisfy $\pi_{j\ell}\pi_{ij}=\pi_{i\ell}$.

A deletion $X$ works exactly when the base
survivor and every single addition with $u_i$
retained are balanced in their own raw
quotients. Necessity follows by chord splitting.
For sufficiency a forbidden induced cycle occurs
in a layer where all off-cycle vertices are
safe. Its nonzero vector on that cycle cannot
be a sum of raw squares by
Lemma~\ref{link:eliminate}. This uses only
the layer with the indicated addition, even
if many other additions cap the same cycle.

\step{Write the equations as words}
Fix an affordable reference $X$ of the current
prefix. In a compression step take the earlier repair
and the new vertex, restricted to $H$, as
$M$ of size at most $k+1$. Now $F=H-M$ is
chordal bipartite. Take path potentials $b_0$
on $F$ in the base quotient and
$b_i=\pi_{0i}b_0$. Give each surviving
$a\in M$ a full word $y(a)$ of potentials
and give $u_i$ potential zero in its own
layer. Use the following requirements.
\begin{enumerate}
\item Every edge $ax$ with $a\in M$ retained
and $x\in F$ gives at $x$ the full request
\[
                 (y_j(a)+\gamma_j(a,x)-b_j(x))_{j=0}^s .
\]
\item Every edge $u_i x$ with $u_i$ retained
and $x\in F$ gives at $x$ the fixed suffix
\[
                   (\gamma_j(u_j,x)-b_j(x))_{j=i}^s .
\]
\item A surviving edge $aa'$ inside $M$
must satisfy the potential difference in
every coordinate. For $u_i a$ retained
require $y_j(a)=\gamma_j(u_j,a)$ for all $j\ge i$.
\end{enumerate}
More explicitly, with component word $w(C)$ set
\[
         a_j(x)=b_j(x)+w_j(C)\quad (x\in C),\qquad
         a_j(v)=y_j(v)\quad(v\in M-X).
\]
Here $a_j$ is the potential in layer $j$, completed
by $a_j(u_j)=0$ when the addition survives. Conditions
1 and 3 handle every surviving base edge outside $F$.
Conditions 2 and 3 give the equations at $u_j$.
Thus the requirements imply all the balance tests.

\step{Why later coordinates can be required}
The suffix from a surviving $u_i$ constrains even
coordinates indexed by bought additions. To prove
necessity we must extend the old solution to these
coordinates too. Indeed in each component of
$H-X$ take base potentials. If no surviving
addition touches it, use the projected base
potentials throughout. Otherwise let $r$
be the first touching surviving addition.
Use the projected base potentials before $r$.
From $r$ on, take path sums from $u_r$ in the
surviving graph with this addition and project
to every later coordinate. For any later
retained addition $u_i$ touching the component,
the same paths now starting at $u_i$ exist
by nesting. Their values agree with every
direct contact at level $i$ by balance.
Projecting this equality gives the suffix
requirements at all subsequent levels.
These values have polynomial bit length by
the explicit edge maps and path sums.
Restriction to $M-X$ gives the external words.

\step{Replace the private purchase}
Keep a minimal subhitter of the original
positive requirements. Observe all sites
on its linear offer. Initially keep the
old decisions on $M$ and $U$ in the analysis.
Survival guards for any of them can use the
$k+1$ coefficients of~\eqref{ori:rootpoly}.
Theorem~\ref{chain:common} offers a new
private purchase $Y$ with $|Y|\le|X\cap F|$
and the same external words. Direct equations
have not changed. Include $M$ in the list.

\paragraph{Finding the few paid additions.}
We cannot afford to include all of $U$.
Consider restoring all its members for the
purpose of the following tests. Connectivity
in $F-Y$ between any specified sites can
be witnessed by a disjunction of ordinary
bounded-degree nonzero tests with linearly
many controls. To see this, use the private
offer as the only eligible ground. Take all
its positions as terminals in
Theorem~\ref{side:main}, adding a separate
protected pendant per position to meet its
connected-set assumption. This does not
alter any existing connections. For two
sites outside the offer in the same fixed
component connectivity is immediate.
Otherwise use a surviving neighboring
terminal at either outside end and the
terminal lookup, or the terminal itself
for an eligible end. Each lookup uses a
bounded number of bits, so it can be expanded
into its true tuples, one product of literals
per tuple. This uses the positive answers on the
covering history only. The number of bits per
lookup can depend on its rate. Fix this rate
before using the tests as guards in the next
support calculation. This also tests endpoint
survival. All positions of $Y$ are on the
offer. The calculation has the required
rate with no term for $|U|$.

Use the following clauses on the chain
purchases. Activate a singleton $u_i$ if
a suffix of $u_i$ is connected to a full
request it rejects. The activation uses
the ordinary contact and survival tests
and just one test~\eqref{chain:valuation}.
For two incompatible fixed suffixes on
connected positions require one of their
additions bought. This comparison is static,
with repeated names giving a singleton.
For any failed direct suffix on $u_i a$
with $a$ retained require $u_i$ bought,
again with one valuation test. Keep the
originally reserved payments in $U$.

The old chain purchases hit all these
requirements. The valued support calculation
of Section~\ref{lv:prices} therefore offers
a subhitter $Z\subseteq X\cap U$, together
with the reserved names. Full requests still
agree wherever required. In a component
with a full request all effective suffixes
accept it. Else the suffixes form a chain
and can be completed to a common word.
The direct equations also hold. Consequently
the returned purchase $X'=(X\cap M)\cup Y\cup Z$
works and
\[
             |X'|=|X\cap M|+|Y|+|Z|
                   \le |X\cap M|+|X\cap V(F)|+|X\cap U|=|X|.
\]
Every buyer is on one
of the linear offers. Test them in the
original graph by Theorem~\ref{ib:main}
on the open double cover as in
Theorem~\ref{link:local}. This proves
the result by insertion and rate composition.
\end{proof}
\clearpage
\unit{linkdist}{Shortest paths and guarded stars}
\section{Reading a short distance}\label{arms:dist}

For the next extension a pair of sites can have
many alternative short connections. We will
need to know, in particular, when none of them
survives. Recording one yes-or-no bit per pair
would in general use too many controls.

We will use Lemma~\ref{arms:union} to keep all the
witnesses on a linear ground. Its hypothesis permits
an arbitrary restriction of one common set of sites.
Short paths admit the following choice on each
restriction.

\subsection{Compatible orders on the two shores}\label{arms:gamma}
In a chordal bipartite graph take a
$\beta$-order of the rows. Order columns
by increasing incidence vectors read from
the last row first. For earlier $a$ and
later $b$ on one shore and earlier $x$
and later $y$ on the other we have
\begin{equation}\label{arms:rule}
                  ax,ay,bx\in E\ \Longrightarrow\ by\in E.
\end{equation}
For the row order this is nesting of
the two column traces at $a$, with the
ordering breaking ties on their earlier
positions. The statement is symmetric in
the shores. For an induced path $v_0,\ldots,v_\ell$
write a plus at $j$ if $v_j<v_{j+2}$ and a minus
otherwise. A minus followed by a plus gives the
chord $v_jv_{j+3}$ by~\eqref{arms:rule}, using
$a=v_{j+2}$ and $x=v_{j+1}$. Thus the signs are
a string of pluses followed by minuses. In one
of the two directions the first sign is a plus
when $\ell\ge2$. At such a step we can replace
$v_1$ by the largest allowed neighbor of $v_0$.
Indeed, if $v_1<y$ and $v_0y$ is an edge, then
$v_2y$ is also an edge by~\eqref{arms:rule}.
On a shortest route the new walk remains a
shortest route, since a repetition or shortcut
would give a shorter one.

Take a set of $p$ terminals in an ordinary
graph and a set $D$ of allowed internal
sites, possibly overlapping the terminals.
Fix a reference deletion $X$ of cost at
most $k$ with chordal bipartite survivor.
For distinct held terminals let $\delta(v,w)$
be the shortest length with all internal
vertices in $D-X$, using infinity when
there is no such path.

\begin{theorem}[Short routes]\label{arms:distance}
For fixed $d\ge1$, at every fixed rate in
$t=k+p+16$ one can obtain bounded-degree
polynomials on linearly many ordinary
controls giving the indicators of each
distance through $d$ and of a larger
distance, on a covering choice. One may
also read a specified bit of the first
edge when constant on every shortest
route of the given query. Polynomially
many such bits can use the same controls. The
degree bound may depend on $d$ and the rates.
The algorithm needs the raw graph and sets, but
neither the survivor nor its two orders.
\end{theorem}
\begin{proof}
\step{Keep the internal ground small}
For each held terminal and each restriction
of $D-X$ take the walk of at most $d$
steps always going to the largest allowable
neighbor on the other shore. The walks
may repeat. Their union of at most $dp$
internal names preserves all distances
through $d$. Indeed take a shortest route
and replace its first step from an increasing
end as above. Fix the replaced edge and
repeat from one of the two ends of the
remaining subpath while it has at least two
edges. A repetition or a shortcut would
contradict shortestness of the entire
route. Both ends follow their predetermined
walks. This works even when the original
terminals are allowed as endpoints only.
Thus Lemma~\ref{arms:union} applies to the
distance-at-most questions, using interiors
as witnesses and the two endpoint survivals
as guard. For~\eqref{arms:critical} take $b=dp$,
since deleting a site outside this union keeps a
witness to every current positive distance test.
We obtain a linear list $L$ supplying every needed
witness by~\eqref{arms:three}. Work on the common
internal ground $L-X$, with endpoints
from the original terminals and $L$.
Use only held endpoints.

\paragraph{One position of a shortest route.}
Fix a length $l\le d$ and an allowed set of
retained internal sites at each position,
the same for every pair. Consider pairs at
unrestricted distance $l$ on this common
ground. For $m$ possible ends, the sets
of possible occupants of any specified
internal position are unions of at most
four sets from $O_d(m)$ inclusion chains.

The chains and their members may
depend on the surviving ground. They are only used
to prove the existence of a small sample below.

For the first position at length two, the
common neighborhoods of an earlier endpoint
with later ones are nested by~\eqref{arms:rule}.
Intersect with the allowed set. For longer
paths a first plus makes every larger
allowed neighbor of the start a possible
first position. Take the smallest such first
choice. Every allowed neighbor from there to
the end of the list is possible on a path with
that same first plus. All these suffixes for
one start form one chain. If the first sign is a
minus, all signs are minuses. Replace from the
far end $w$ greedily through position two.
Until position two is replaced, the original
first minus is intact. Since the whole route is
still shortest, no later plus can follow this
minus. Thus every replacement in the reverse
direction is justified, even if a neighbor used
at the preceding step has changed. This gives
a fixed position $y_w$
depending only on the far end $w$ and
the allowed sets. Every original first
position from such a path sees $y_w$.
Conversely every allowed common neighbor
of the start and $y_w$ gives a walk of the
prescribed length with this fixed suffix,
hence a shortest path. These intersections
have at most $2m$ possible defining ends,
and so use at most $2m$ chains. This
proves the assertion for the first position
and, by reversal, the last.

At an interior position $1<i<l-1$ use the
comparison from position $i-1$ to $i+1$.
If increasing, all earlier comparisons
increase. Replace from the left greedily
through position $i-1$, fixing that position
from the left endpoint alone. The original
occupant at $i$ is a possible first step
in the remaining query. If this construction
occurs, every possible first step in the
shorter query extends using the fixed prefix,
and a shorter path would contradict the
original distance. The comparison across
position $i$ stays intact until the last replacement,
so it justifies the greedy choices from the left.
The first-position argument gives two sets in
inclusion chains with first endpoints now determined
by the old left endpoints. Reverse for a decrease,
giving at most two further sets. This proves the
four-set assertion.

\paragraph{A bounded polynomial for an OR.}
For a variable position ranging over a
subset of the $ct$ names in $L$, where
$c$ is fixed, guess a small
set $T$ of surviving allowed entries meeting
every possible-occupant set of size above
a fixed $B$. One such set of size at most
$\eta t$ exists for each fixed small $\eta$.
Sample actual allowed entries at density
$\eta/(4c)$. In each of the linearly many
chains also hit its smallest member of
size at least $b$ if missed. This costs
$O_d(ct)\exp(-\eta b/(4c))$ extra entries
in expectation. Choose $b$ large and
$B=4b$. Enumeration uses
$O(\eta t\log(2c/\eta))$ bits. The chains
themselves need never be found.

\step{Recover all the indicators}
For fixed internal allowed sets $D_1,\ldots,D_{l-1}$
write $f_l(v,w)$ for the existence of a walk of
length $l$ from $v$ to $w$ respecting these sets.
We require the polynomial to be correct only when
the unrestricted distance on the common ground is
at least $l$. At equality any such walk is a shortest
path. For $l=1$ use the actual edge bit. Process lengths
increasingly. Initially every position ranges over
$L-X$. This gives the unrestricted answer at that length,
omitting pairs at shorter distances already handled.

Within length $l$, induct on the number of variable
positions, allowing fixed subsets of known survivors
as well. With all positions fixed, a layered walk
test suffices. Otherwise choose a variable position
$i$. Compute $a$ for the same query with the allowed
set there restricted to the guessed sample $T$.
For $x\in L$ let
\[
        b_x=[x\notin X]\, f_i(v,x) f_{l-i}(x,w),
\]
with the appropriate restricted lists on the two
sides. In a shorter factor use zero for coincident
ends or if the unrestricted shorter distance falls
below the length requested there. These filters
are polynomials in earlier indicators. Such a
shortcut precludes a shortest walk of the current
length. Thus on pairs of interest the $b_x$ are
exactly the possible-occupant indicators.

If $a=0$, at most $B$ of the $b_x$ are true. Use
\begin{equation}\label{arms:or}
 f_l(v,w)=
     a+(1-a)\sum_{j=1}^B(-1)^{j+1}
           \sum_{\substack{I\subseteq L\\ |I|=j}}
                            \prod_{x\in I} b_x .
\end{equation}
Indeed, for $z$ true terms with $z\le B$, the sum
is $1-(1-1)^z$. When $a=1$ the sum is masked out.
Boolean operations on indicators use $1-x$, $xy$
and $1-(1-x)(1-y)$.

For a common first-edge bit, use the restricted
bit if $a=1$. Otherwise apply the same truncated
disjunction to $b_x$ times the first-edge bit of
the left subquery, using the edge $vx$ itself
when $i=1$. Every contributing left subquery has
an unambiguous bit, because each of its shortest
paths extends using the same right suffix. Give
zero for absent routes. Finally exclude shorter
lengths and take the complement of the union
of all lengths through $d$ for the last indicator.

At fixed $d$ only constantly many rounds
of choices arise. Each small set $T$ is
guessed for a whole table of queries,
not separately for each pair. The polynomial
degrees depend only on $d$ and the fixed
rates. All rate-dependent powers used in
the small tables are on the reduced ground
of size polynomial in $t$. Such a factor
can be absorbed into the rate. All other
input powers are uniform.
\end{proof}
\section{A small set of stars with surviving centers}\label{arms:stars}

Consider a chordal bipartite graph $F$ with a specified
column shore. Each request has a connected nonempty
support containing a column, and one of polynomially
many ordinary activation guards. Assume an oracle
on any induced restriction and any sublist of guards
can find a permitted support contained there or
report none. The supports themselves are fixed
before restriction. There may be exponentially
many. For a setting of $m$ controls the active
family is the union of the supports of its enabled
guards. Assume every subfamily of pairwise disjoint,
pairwise anticomplete active supports has size at
most $b$.

\begin{lemma}[Held stars]\label{arms:star}
At every fixed rate in $t=k+b+m+16$ there
are deterministic linear offers $A$ of columns
such that for each intended setting and each
purchase $X$ through $k$, an offer has the
following property. Removing $A$ and the rows
adjacent to $A-X$ leaves no active support.
In other words every active support meets
\[
                          A\cup N_F(A\setminus X).
\]
\end{lemma}
\begin{proof}
All sites of $A$ are available for observation.
A bought column of $A$ can hit a support only at
that column. The star of a surviving column can
also hit it at any of its adjacent rows.

\step{Pierce the current supports}
First fix a sublist of guards proposed by
Lemma~\ref{ori:filter}. We call their supports
eligible, reserving \emph{active} for the unknown
setting. Use a join tree of Lemma~\ref{ib:join} on
the columns the footprint of a support consists
of its columns and all columns seen by its
rows. It is connected because the support is connected
and each row trace is a subtree. Two disjoint footprints
give anticomplete disjoint supports. Use
deepest-top piercing up to a large fixed
integer $L\ge8$. Its oracle tests a descendant
region excluding previously selected points
by retaining the columns there and just the
rows whose traces are entirely there. Thus
either fewer than $L$ tops meet all footprints
or we have $L$ disjoint footprints.

\step{The decisions in a domain}
In a current domain stop if there is no eligible
support. In a small packing add all the
greedy tops to the offer, remove only
these columns, and rebuild. In a large
packing take a centroid column $c$ for
one unit at a fixed point of each packed
footprint. Offer $c$. The default removes
just $c$. The exceptional action splits,
removing $c$ and its rows and continuing
on the parts off $c$ in the tree. The
parts are anticomplete since a row's
remaining trace belongs to one part.
Ignore isolated rows in this step. After
$L$ nonsplit rounds in a domain stop by
default, with an exceptional continuation
of another block of $L$ rounds. After
each split restart the allowance on each
nonempty child. Use a fixed traversal order.

\step{Coverage}
Suppose all active guards are eligible.
In the proof split at a large packing
exactly when $c$ is held. At a block end
continue only if some active support in
the remaining domain avoids all the held
stars selected so far. Each continued block
has paid for at least $L$ different old
purchases. Indeed the surviving support
was hit in every preceding small round
of the block. It contains none of those
removed columns, so it has a row touching
one of them. This column must be a buyer.
Every large nonsplit also removed a buyer.
The removed columns are distinct. There
are at most $k/L$ continuations on this
history.

\step{Bound every history}
We need a bound even when a history splits at a
bought center. Use
a threshold $Q=\lceil H_0t\rceil$, with
$H_0$ the constant in Lemma~\ref{ori:filter}.
Stop and give a packing certificate when
more than $Q$ disjoint anticomplete
supports have been found. In the tree
of actual splits, omitting chains of
nonsplits, at a last split use its $L$
packed supports. At a split with just one
child leading to another split, at least
$L/2-1$ packed supports are wholly in
the other children, since at most one
footprint meets $c$ and the continuing
child has at most $L/2$ chosen points.
Combine them with the continuing child's
certificate. At a branching split join
the children's certificates. The number
of branching nodes is at most the number
of leaves. More precisely, if the split tree has
$n_0$ leaves and $n_1$ unary nodes, $s\le2n_0+n_1$.
Our packing has size at least
\[
        Ln_0+(L/2-1)n_1\ge sL/8.
\]
Supports combined from distinct children have
no common vertex and no edge between them in
the original graph. The split removed the center
and every row that could cross the split. The same count
applies to a partial history. Further,
at most $Q$ domains can end after some
rounds without a split, by taking one
witness from each. Hence there are
$O(L(Q+Q/L+1)+k)$ rounds in the absence
of a certificate.

Encode a history by at most $8Q/L$
exceptional splits and $k/L$ block
continuations among this many events.
The logarithmic cost is
$O(H_0t\log(2L)/L+\log(t+2))$ by the
binomial bound. Include partial histories
up to the first large certificate.
Each round adds at most $L$ columns, so each
offer has linear size for fixed $L,H_0$.

\step{Recover the unknown guards}
Use the entire search as the procedure in the
proof of Lemma~\ref{ori:filter}. A large packing
on \emph{any} history gives normalized
weights on the eligible guard names. Assign one
guard to each packed support and use its fraction
of the packing as its weight. The total on active
guards is at most $b/Q\le1/H_0$. These are
real disjoint anticomplete witnesses, even
if the splitting choices were incorrect.
Otherwise accept the proposed sublist and return
the bounded family just constructed. Although the
procedure supplies a family at a small exponential
cost, the filter needs one call per node and its
matrix calculations use only the polynomial-size
weight vectors. Multiply its original work bound
by the cost per call. Choose its rate first,
then $L$ large enough for the additional
rate, and keep all offers. The covering
history above gives the assertion.
\end{proof}

\closingpiece{230pt}

\begin{corollary}[One or two exterior vertices]\label{arms:pair}
Let $F=G-P$ be chordal bipartite and let $G-X$
be chordal bipartite for $|X|\le k$.
Use either bipartition of each component of
$F$. At every fixed rate in $k+|P|+16$ one
can obtain the layout of Section~\ref{chain:layout}
with the following additional properties of
each raw interior component $C$.
\begin{enumerate}
\item $C$ together with any one or two held
public sites is chordal bipartite.
\item Two nonadjacent held public vertices
have no induced path of length at least three
with all interior vertices in $C$.
\end{enumerate}
\end{corollary}
\begin{proof}
Add a protected pendant column to each private
row for the construction. These leaves do
not affect cycles. Write $X$ for the intended purchase. Use
all connected private supports with a column for which one of the
two tests fails, guarded by survival of the one
or two public sites. For a set $J$ of these sites
use $\prod_{x\in J}g_X(\alpha_x)$ as in~\eqref{ori:rootpoly}.
The guards together cost $k+1$ controls. For the oracle take
private components in the induced restriction,
testing the additions by recognition. For
the path test remove all common private
neighbors of the two public ends and take
a shortest connection through what remains.
A longer induced alternative avoids those
common neighbors, and a returned path has
the required length. If a final interior
consisted only of one row, its pendant is
still present there unless it was selected
as a hub, in which case the row is already
a boundary row. Thus the convention about
a column does not omit a bad one-row test.

In a packing at most $k$ supports contain
a purchase. An intact active one must
supply the indicated long induced path
in the true chordal bipartite graph.
By~\eqref{arms:rule} at least one public
end has an increasing first comparison.
Charge that end. It can be charged only
once. Otherwise the two first and second
steps on different anticomplete supports
would give incomparable traces on later
positions at that public end. This
contradicts nesting. Thus $b=k+|P|$
suffices. Use Lemma~\ref{arms:star} and
pass its columns as terminals to
Section~\ref{chain:layout}. The two
properties persist when further columns
are removed or further hubs selected.
\end{proof}
\section{Two lists of restrictions at a complete join}\label{arms:prices}

In the three-color application of Theorem~\ref{lv:palette}
the neutral color 3 is available away from the prescribed
contacts. We now permit both colors 1 and 2 to have
valuation vetoes in a piece, but restrict the places
where they can compete. An ordinary veto is one
specified by nonvanishing alone.

\begin{lemma}[Complete boundaries]\label{arms:price}
On an arbitrary undirected graph keep the hypotheses
on guards and pieces of Theorem~\ref{lv:palette}
for colors $1,2,3$, with all vetoes of 3 ordinary. In a piece
we may replace the one-color condition by
the following alternative. Each site has an
ordinary veto of at least one of 1 and 2,
except possibly in sets $Z$ of unpinned sites
as follows.
\begin{enumerate}
\item The sets $Z$ are disjoint and anticomplete.
For each there are disjoint exterior sets $M_1,M_2$
outside every $Z$. They are complete to one
another and $M_i$ has an ordinary veto of $3-i$.
Some sets may be empty, and different boundaries
may use the same vertex.
\item There may be a designation of one side $i$.
It imposes an ordinary veto of $3-i$ throughout
$Z$ and requires every vertex of $M_{3-i}$ bought
by ordinary vetoes of all three colors.
\item Inside $Z$ the only exclusions of 3 are
ordinary prescriptions of a color $i$ with
that side designated. A neighbor of $Z$
outside $Z\cup M_1\cup M_2$ is a pin. If
it can survive in a nonneutral color $i$,
that side is designated.
\end{enumerate}
There are ordinary positive tests for membership
in each set and for each designation, allowing
a polynomial menu. A set $Z$ may run through
several pieces of the second kind. Then deterministic
linear offers at the same rates cover a minimum.
Protection and observations of purchase status are
allowed. A surviving color can be retained when the
reference uses $3$ on every component permitting it.
The algorithm need not be given the kind of each
active piece.
\end{lemma}
\begin{proof}
\step{Which colors can occur in a set $Z$?}
For the analysis use color $3$ on every component
permitting it. If a vertex of $Z$ uses color $i\ne3$,
then all of $M_{3-i}$ is bought. With a designation
this is part of the hypothesis. Without one the
component must leave $Z$ to encounter an exclusion
of $3$. Its first exit cannot be a pin, since a
surviving pin of this color forces a designation.
It must pass through a member of $M_i$. Each survivor
of the opposite set would then have color $i$ by
the complete join, contradicting its veto. The same
argument shows that two nonneutral colors cannot
both occur on $Z$.

\step{Remove observations}
Take out the observations and transmit surviving
colors as in Section~\ref{lv:prices}. Restrict
$Z,M_1,M_2$ to the remaining ground. Keep the old
designation if present. Give $Z$ the additional
designation $i$ if an observed member has color
$i\ne3$ or a held observed neighbor transmits that
color to a member of $Z$. Impose the two ordinary
restrictions of a designation. These activations
are ordinary, using the observed states.

For an observed member the first step proves both
restrictions. A transmitting neighbor in $M_i$
forces the entire opposite set bought by the
complete join. A transmitting neighbor outside
the three sets is a pin and already forces the
designation. These arguments apply even if the
receiving site was bought. Opposite designations
cannot arise. Thus a reference of the indicated
kind remains feasible and any solution of the
strengthened problem lifts. Surviving colors need
not be prescribed when only purchase statuses
are observed.

\step{Separate the pins and the pieces}
Use the two stages of Theorem~\ref{lv:palette}.
Lemma~\ref{lv:pin-list} uses only one layer at
a time and therefore still captures the pinned
purchases. For Lemma~\ref{lv:pieces}, a piece of
the first kind has at most one exceptional color.
In a piece of the second kind each veto of $3$
is accompanied at that site by an ordinary veto
of $1$ or $2$. Outside all $Z$ this is explicit.
Inside $Z$ it follows from the designation.
Transmission of a fixed pin has the same property.
A failing component therefore has a tuple of
reasons with at most one valuation test. Add a
hidden flag for the kind of each \emph{offered}
piece. Use Lemma~\ref{lv:one} on the unions of the
first kind as before.

\step{The two tests in the second kind}
In the union for the second kind take the original
vetoes and the transmissions from the fixed pins.
For $i=1,2$ give $v$ the guard
\begin{equation}\label{arms:guard}
 \begin{aligned}
 g_i(v)\ne0\quad\Longleftrightarrow\quad
    &\text{an ordinary veto of }3-i\text{ is active at }v\\
    &\text{or } v\in Z\text{ for some }Z
               \text{ with a surviving member of }M_i .
 \end{aligned}
\end{equation}
Multiply by the flag of the copy. For the second
alternative use the two membership tests and
$g_X(\alpha_x)$ for $x\in M_i$, one menu entry per
possible witness. Here $X$ is the current minimum
on the original sites. Its status polynomial may
be chosen anew at every restriction.

To justify the last statement, keep all pin states
fixed. A minimum on the selected pieces at any
restriction retaining that minimum price combines
with the old choices elsewhere. There are no edges
between active pieces, and the transmissions impose
every requirement of a held pin. The combined
solution still uses at most $k$ purchases. Thus its
$k+1$ status coefficients suffice for every set
$M_i$, even if $Z$ meets several pieces. For a
calculation on a torso, expand the unbuyable sites
when reasoning about the colors. The possible colors
of a surviving component meeting the torso are
exactly the intersection of the transmitted lists.

\closingpiece{242pt}
\step{Why the two guards suffice}
Consider any preferred minimum as in
Lemma~\ref{lv:two}. A buyer passing neither guard
would be in an undesignated $Z$ with no surviving
member of either exterior set. We could restore
its portion of $Z$ entirely at color $3$, because
no vertex there excludes $3$ and each remaining
exterior contact is a pin requiring $3$. This
contradicts minimality. For a survivor passing
$g_i$, suppose its component cannot use $3$.
An ordinary veto of $3-i$ forces color $i$.
In the other case the first step excludes
$3-i$ as well. Indeed a feasible choice of that
color could be extended to a coloring using $3$
wherever permitted and would force all of $M_i$
bought. This proves the two conditions in
Lemma~\ref{lv:two}.

Use that lemma once on the disjoint union, at
polynomial size in the first stage and at linear
size in the second. As in Theorem~\ref{lv:palette},
inactive copies cost zero and all active payments
are on distinct names. The argument never tests
a product of two valuation conditions.
\end{proof}
\clearpage
\unit{linkall}{Arbitrary interactions among unsafe vertices}
\section{Moving a path past arbitrary unsafe vertices}\label{raw:passage}

\begin{theorem}[Arbitrary unsafe vertices]\label{raw:main}
Let $U$ consist of the vertices with nonchordal-bipartite
links in an ordinary graph. Chordal Bipartite Vertex
Deletion admits deterministic decision and recovery in
time $2^{o(k+|U|)}N^{O(1)}$, allowing protection and
bounded positive requirements. No restriction is made
on $G[U]$.
\end{theorem}

We prove a more useful statement for a prescribed set $P$.
Safety is tested in a graph containing the \emph{uncut}
private part. Testing it only after the reference purchases
would be insufficient for the final lifting argument.

\begin{lemma}[Discovery at a fixed public trace]\label{raw:offer}
Let $F=G-P$ be CB. For each fixed rate in $t=k+|P|+16$
we can deterministically offer linear sets of names
containing $P$. Let $X$ be any solution through $k$
for which every site of $F$ is safe in $G-(P\cap X)$.
On one offer there is a solution $X'$ of price at most
$|X|$ with $X'\cap P=X\cap P$. Protection and bounded
positive purchase clauses are allowed.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{raw:main} from Lemma~\ref{raw:offer}]
Insert vertices. Take $P$ to consist of the old repair,
the new vertex and every member of $U$ in the current
prefix. The graph off $P$ is CB. All other sites
remain safe since safety persists under restriction.
Use Theorem~\ref{ib:main} on the open double cover
for each offer, as in Theorem~\ref{link:local}.
Activate each positive clause at its last vertex,
checking for an empty clause first. The scale of
each call is $O(k+|U|+1)$, so Proposition~\ref{g:three}
gives the bound.
\end{proof}

In Lemma~\ref{raw:offer} one can move further
observations into $P$. We fix the reference $X$ for
the rest of the proof. A public site is held if it
is in $P\setminus X$.

\subsection{What must be transported?}\label{raw:types}

For a held public site $p$, work in the quotient
$\mathbb Q^{E(F+p)}/\mathcal Q_{\mathbb Q}(F+p)$
of Section~\ref{link:span}. For each component $K$
of $F$ choose a root $r_K$. For $x\in K$ adjacent
to $p$ the contact type at $p$ is
\begin{equation}\label{raw:type}
  \tau_p(x)=\bigl(K,\ [p,x]+\partial P_{x,r_K}
                                +\mathcal Q_{\mathbb Q}(F+p)\bigr),
\end{equation}
where $P_{x,r_K}$ is any private path to the root.
Two choices give the same coset by chord splitting
in $F$. The paths to the root need not survive.

We will replace a passage starting at $p$ by an old
walk starting at $p$ and ending at the same private
site. Equal contact types suffice for this replacement.
Indeed append the same path from the private end to
the root to both walks, use~\eqref{raw:type}, then
cancel the common suffix. This equality of cosets
persists in every larger graph containing $F+p$.
Conversely two walks from $p$ to the same private
end, otherwise private and surviving in $G-X$, have
equal types. Their difference is a closed walk in
the CB graph $(F-X)+p$, so is a sum of squares.

Apply Corollary~\ref{arms:pair} to the public
vertices and $F$, with the pendant convention.
The set of hubs and the structural purchases are
as in Lemma~\ref{chain:borders}. The protections can
be kept in the price calculation.
Pendants are permanent and can be discarded at
the end. They give no additional cycle and no
new path with distinct original endpoints.
At a raw interior component $C$ in the resulting
layout, a held public name meeting $C$ touches
only one shore by bipartiteness of $C+p$.
Call it of row type if it meets columns and
column type if it meets rows. All its contacts
in $C$ have one and the same type in the square
quotient. Two public names of the same shore
type are nonadjacent and have no induced path
of length at least three with interior in $C$.
Two of different shore types are adjacent,
since otherwise a shortest path through $C$
has odd length at least three. Their joint
extension with $C$ is chordal bipartite.
These local shore types describe the component
$C$ alone. They are different from the contact
types~\eqref{raw:type}, which are computed in the
full $F+p$.
 
\step{Reserve old short passages}

Use Theorem~\ref{arms:distance} with all
public names and possible hubs as terminals
and $F$ as interior, through length five.
Use the type of the first edge at the
public end when asking for a route to a hub.
For each potential type use the first-edge
bit indicating membership in that type. It is
constant on the shortest routes by~\eqref{raw:type},
including when the shortest route is a single edge. Reserve a hit on the internal names
of the following prospective simple paths.
\begin{enumerate}
\item A path of length two between distinct
surviving public vertices when there is no
such old private route.
\item A path from a held public vertex to a
held hub through at most five steps, with
a type for which there is no old private
route that short.
\end{enumerate}
In the first case an existing direct edge
cannot coexist with such a surviving path
in the bipartite reference, so its negative
answer can also be read from the shortest
distance. A direct edge in the second case
is unchanged and hence never demands an
empty hit. The bounded indicators of
Section~\ref{arms:dist} give all the ordinary
activations, including negative answers.
The old buyers hit them. Retain an offered
subhitter and also keep a subhitter of the
original positive clauses. Let $L$ include
the offers and every possible structural
position, with their actual statuses observed.
The sample in the distance calculation was
used only to read old answers.

\subsection{Choosing the regions needing a record}\label{raw:regions}
We use three different graphs on the interior sites.
The distinction concerns which purchases have already
been removed.
\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}Z{.13\linewidth}Z{.39\linewidth}Z{.4\linewidth}@{}}
\toprule
Set & Where it is a component & What is known\\
\midrule
$C$ & Interior after removing hubs and boundary rows &
Fixed by one layout choice\\
$D$ & $C-(X\cap L)$ & Only observed purchases are removed\\
$I$ & $C-L$ & Fixed before the decisions on $L$\\
\bottomrule
\end{tabular}
\end{center}
Inside each $C$ call each such $D$ a \emph{region}. Such a $D$ may still
contain other private buyers. A region containing
a held observed vertex can be indexed by that
vertex in the local layout, choosing just one
such index per region. To test membership
positively use the lookup of Section~\ref{chain:bad}
with the possible buyers $C\cap L$ as terminals.
Use the disjoint union of the relevant possible
local layouts. Their total terminal count is
linear because an interior site lies in at most
constantly many possible copies. Membership of
an unobserved site is the disjunction over
neighboring held terminals of its static
component off $L$. The graph tested by this
lookup is the one after deleting just $X\cap L$.

For regions with no such name consider every
static component $I$ of $C-L$, including
those adjacent to held observations. Mark
$I$ for attention when there are a held
public $p$ touching it and a surviving
boundary row $r$ touching it at a local
hub $h$, but no old private route from
$h$ to $p$ of the type in $C$ through
four steps. This is a menu of ordinary
nonzero tests on the layout, the two
survivals and the negative distance bit.

\begin{lemma}[Counting the additional regions]\label{raw:triggers}
On the intended layout with $h_0$ hubs at most
$k+|P|+h_0$ components $I$ are marked for attention.
\end{lemma}
\begin{proof}
The components in question are pairwise
disjoint and anticomplete. At most $k$
meet $X$. Work in the actual surviving
graph for the others. For an outside position
$z$ touching such a component call the
contact exceptional if $z$ precedes some
site of its own shore there in the orders
of Section~\ref{arms:gamma}. For fixed $z$
this can happen in at most one of these
components. A shortest path to the last
such site starts with an increase. Indeed
a first decrease forces all the subsequent
ones, so it cannot end at a later site
on the same shore. Two different exceptional
contacts would contradict nesting at $z$,
as in Corollary~\ref{arms:pair}.

Use a witnessing $p,h,r$. A shortest route
from $h$ to $p$ in $h,r,I,p$ has length at
least five. A direct $hp$ or $rp$ shortcut
has the same type by chord splitting, and
$h$ misses $I$. Charge $p$ if exceptional.
Otherwise the final two-step comparison toward
$p$ increases, since the position two before
$p$ belongs to $I$. Thus the first comparison
also increases. The first column $x$ of $I$
on this route comes after $h$. Let $r_h$ be
the last surviving private row neighbor of
$h$. By~\eqref{arms:rule} it sees $x$, using
$r,x,h$ or equality with $r$. This gives a route from $r_h$ to $p$
through $I$. A shortest one has length at least
four, since a shorter one would give a short
route of the required type from $h$. As before,
a direct shortcut in the old graph would have
the same type. Its last two-step comparison
again increases. Thus its first comparison
makes $r_h$ exceptional for $I$. This
charges $h$ at most once, proving the bound.
\end{proof}

Offer the triggered components by sparse
supports. In an unoffered component force
the purchase of every offending boundary
row by the same test without its own
survival. They are all old buyers and can
be observed on one more linear offer.
These additional boundary payments do
not change $D$. Offer one further possible
index per offered $I$, used when it is an
entire $D$ with no held observation.
Choosing the correct indices is part of
the analysis. For a region with no index
no additional record is needed. Any permitted
entrance from a bordering hub already
guarantees the required short old route
for every public contact there.
\section{Two entrances and their permitted contacts}\label{raw:profile}

Fix an indexed region $D$ in an interior component
$C$. There are at most two borders by
Lemma~\ref{chain:borders}. We first work with a
single border $h$. The other border, if present,
will require a comparison of two descriptions of
the same region.
Allow as entrance any column $x\in D$ seeing a boundary
row adjacent to $h$ that is not fixed as bought by
the observations. In particular include entrants
whose witnessing row is itself an unobserved buyer.
The test uses only ordinary flags and membership
in the region. Denote the entrance columns by
$J_h$ and put
\[
               T_h=J_h\cup (N_C(J_h)\cap D).
\]
In particular $T_h$ uses all permitted entrances
before we decide which of their witnessing rows
to buy.

If nonempty, $T_h$ is connected. On a shortest
path in $D$ between two entrance columns the two
witnessing boundary rows see an initial and a
final interval of the path columns respectively.
This follows by absence of holes in $F$. If the
witnesses are identical all columns are seen.
Otherwise the intervals overlap. If disjoint,
the last column of the first interval and the
first of the other would close a hole along
the path and through the two witnesses and $h$,
since no path row sees $h$. Thus all path
columns are entrances.

\paragraph{The reach of an old entrance.}
Let $E_h$ be the union of components of $D-X$
reached by an actual surviving boundary row
of $h$ through a surviving entrance. Write
\[
              K_h=T_h\cup E_h,\qquad
              K_h^+=K_h\cup(N_C(T_h)\cap D).
\]
Every component contributing to $E_h$ meets $T_h$.
Consequently both displayed sets are connected
when nonempty. Every held public
contact on $K_h^+$ has an old representative
of its type from $h$. This holds directly
on $E_h$. All other positions in $K_h^+$
are within four steps of $h$ via a permitted
boundary row and otherwise inside $D$.
Appending the public contact gives a path
of length at most five avoiding the reserved
buyers, so the original reservation proves
the claim. The statement allows the connector
through $T_h$ to use old unobserved buyers.

\paragraph{An ordered description on each shore.}
Write $A_p$ for the column contacts in $C$
of a public name of row type and $B_q$ for
the row contacts of a name of column type.
Use only held public names with nonempty
contact in $C$. For a site $x$ let $R_p(x)$
be the component of $x$ in $C-A_p$, empty
for $x\in A_p$, with analogous notation for
$B_q$. The sets $R_p(x)$ are nested within
one type. Indeed no component of
$C-(A_p\cap A_{p'})$ meets both exclusive
differences. Otherwise a shortest path
after removing the common neighbors would
violate Corollary~\ref{arms:pair}. The component
at $x$ off the intersection therefore equals
the larger of the two sets, with the empty
cases immediate.

\begin{lemma}[Two thresholds for a connected set]\label{raw:threshold}
For a connected $J\subseteq C$ containing $x$ let
\[
   \mathcal A(J)=\{p:A_p\cap J\ne\emptyset\},\qquad
   \mathcal B(J)=\{q:B_q\cap J\ne\emptyset\}.
\]
Call this pair the \emph{profile} of $J$. Each of
the two sets is a prefix in the corresponding order
by increasing $|R_p(x)|$ or $|R_q(x)|$. Sites tied
in the order agree on membership.
\end{lemma}
\begin{proof}
If $J$ misses $A_p$, then $J\subseteq R_p(x)$.
For every $p'$ with $|R_{p'}(x)|\ge|R_p(x)|$,
nesting gives $J\subseteq R_{p'}(x)$, so $J$
misses $A_{p'}$ too. Exchange shores for the
other assertion.
\end{proof}

Choose a first permitted entrance for each region
index and border, using Corollary~\ref{val:first}
with ordinary guards and a sentinel for absence.
The offered entries are linear in total. Use one
ordinary bit per offered entry to specify the
choice in the analysis. For a chosen root $x$
the two sets $K_h,K_h^+$ now need only two
thresholds each. For example let $\theta$ be the
largest $|R_p(x)|$ in $\mathcal A(K_h)$, taking
$-1$ for an empty prefix. For a held name of the
given type the exclusion test is
\begin{equation}\label{raw:outside}
       p\notin\mathcal A(K_h)\quad\Longleftrightarrow\quad
          \nu(z^\theta z^{-|R_p(x)|})<0 .
\end{equation}
Only $z^\theta$ is hidden. Compute the other factor
in the raw $C$, even though the connected set
was found in $D$. This is why the record needs no
variable per public contact.

In the rest of this section use subscripts $1,2$
for the two borders, with entrance roots $a,b$.
We discuss only the case in which both exist.

\subsection{Incomparability on one shore}\label{raw:incomparable}
Suppose that at two hubs the profiles of
$K_1,K_2$ are incomparable already within
one type, say the row type. Call a held name of this type
$p$ mandatory if $A_p$ meets every $a,b$
path in $C$, including the ends. Each
member of either profile difference is
mandatory. In fact for names $i,j$ in
the two opposite differences, $K_1$ misses
$A_j$ and $K_2$ misses $A_i$. An $a,b$
path avoiding their intersection would
combine with these two sets to meet
both exclusive differences while avoiding
the intersection.

Take a mandatory $p$ maximizing $|R_p(a)|$.
Put $R=R_p(a)$ and let $Z$ be its external
neighborhood in $C$. This region is nonempty
because a mandatory name of the second
difference misses $K_1$. For any mandatory
$q$ the $a$ component off $A_p\cap A_q$
equals $R$ by maximality and nesting. Thus
$Z\subseteq A_q$ for every such $q$. It
follows that $K_1\subseteq R$ and
$K_2\subseteq C-(R\cup Z)$. Indeed $K_1$
misses one of the mandatory contact sets
and contains $a$, whereas $K_2$ misses
another and contains $b\notin R$. The
maximizer is obtained by sorting the names in
decreasing $|R_p(a)|$. Membership in the list
is a fixed reachability test in $C-A_p$ once
the roots are chosen. The only remaining
guard is survival of the name. The algorithm needs no knowledge
of the particular opposite differences.

We may therefore confine the two entrance
roles to the two indicated sides, using
their original thresholds on both types
there. With different exterior colors
this gives at least one ordinary veto of
1 or 2 everywhere. With equal colors use
the corresponding profile on each side,
forbidding the color on $Z$.

\subsection{When the two shores give opposite answers}\label{raw:opposite}
The remaining separation argument uses
the fact that $p,q$ of opposite types are
adjacent and $C+p+q$ is chordal bipartite.
Write $H=D-X$ and $L_i=H\cup T_i$ for
the two hubs. Suppose there exist names
$p_0,q_0$ of opposite types with
\begin{equation}\label{raw:op}
 \begin{array}{ll}
 A_{p_0}\cap K_1\ne\varnothing,&
 A_{p_0}\cap K_2^+=\varnothing,\\
 B_{q_0}\cap K_2\ne\varnothing,&
 B_{q_0}\cap K_1^+=\varnothing .
 \end{array}
\end{equation}
These are the opposite differences that remain
even when each smaller profile is enlarged using
$K_i^+$. The algorithm is not given the names.

For any $p,q$ every component off $A_p\cup B_q$
has all its exterior neighbors in $A_p$
adjacent to all its exterior neighbors in
$B_q$. Otherwise a shortest path between
two nonadjacent such neighbors through the
component has odd length at least three.
It gives an induced hole with $p,q$ and
the edge $pq$. Also if $A_p$ misses $K_2^+$
and $B_q$ misses $K_1^+$, then
\begin{equation}\label{raw:absent}
  E(A_p\cap K_1,B_q\cap L_2)=
  E(A_p\cap L_1,B_q\cap K_2)=\varnothing .
\end{equation}
An edge involving $T_i$ would put its
other end in $K_i^+$. Otherwise both
ends survive in $H$ and a whole component
meeting $E_i$ stays in $E_i$.

Call $p,q$ separating if $a,b$ do not
connect in $C-(A_p\cup B_q)$, including
a missing end. A first witness on side one
is $x\in A_p\cap L_1$ reached from $a$
in $C$ avoiding $B_q$ and meeting $A_p$
only at $x$. Use the symmetric condition
from $b$ on side two. A zero-length path
is allowed. Call the pair eligible if it
separates and has both witnesses. The
pair in~\eqref{raw:op} is eligible. Take
first contacts in the two $K_i$. If a path
avoiding both sets joined the roots, its
component would border both witnesses,
contradicting~\eqref{raw:absent}.

\step{Two successive choices}
Fix ties in every list. Use
\begin{equation}\label{raw:choices}
 \begin{aligned}
   (p,u)&\in\arg\max_{(s,t)\ {\rm eligible}} |R_s(b)|,\\
   (w,q)&\in\arg\max_{\substack{(s,t)\ {\rm eligible}\\
                                      (p,t)\ {\rm separating}}}|R_t(a)|.
 \end{aligned}
\end{equation}
Retain a first witness $x$ on side one for $(p,u)$
and a first witness $y$ on side two for $(w,q)$.
The first choice is admissible in the second
maximization.
Both are first-active calculations with
ordinary guards. Separation and reachability
before each last witness are computed in
the raw $C$. The only membership test at
the end is positive membership in $L_i$,
which is an ordinary disjunction by
Section~\ref{raw:regions} and old survival.

\begin{lemma}[The two chosen regions]\label{raw:regions-max}
For $U=R_q(a)$ and $V=R_p(b)$ the choices
in~\eqref{raw:choices} satisfy
\[
       K_2^+\subseteq V,\quad K_1^+\subseteq U,\qquad
                        x\in A_p\cap U,\quad y\in B_q\cap V .
\]
\end{lemma}
\begin{proof}
The first maximum gives $R_{p_0}(b)\subseteq V$
and hence the first inclusion. Suppose $p,q_0$
do not separate. The roots then lie in some
component off $A_p\cup B_{q_0}$. By nesting,
$R_u(a)\subseteq R_{q_0}(a)$, for the reverse
inclusion would contradict separation by
$p,u$. Thus the path to $x$ avoids $B_{q_0}$
and borders that component at $x$. A first
contact with $B_{q_0}$ from $b$ in $K_2$ also
borders it, since $K_2$ misses $A_p$.
The complete exterior adjacency contradicts
\eqref{raw:absent} for $p,q_0$. Hence $p,q_0$
separate, so the second maximum gives
$R_{q_0}(a)\subseteq U$. Finally the path
to $x$ lies in $R_u(a)\subseteq U$ and
the path to $y$ in $R_w(b)\subseteq V$. These
last two inclusions use the eligibility of $(p,u)$
in the second maximum and of $(w,q)$ in the first.
\end{proof}

\step{What can meet both sides}

For each component $Y$ of $C[U\cap V]$ take
\[
            M_Y=N_C(Y)\cap A_p,\qquad
            N_Y=N_C(Y)\cap B_q .
\]
It is a component off the two contact sets,
since a path avoiding them cannot leave
either region. These two sets exhaust its
exterior neighbors and are complete to each
other. Paths inside $U$ to $x$ and inside
$V$ to $y$ show that both sets are nonempty
and that $M_Y\subseteq U-V$, $N_Y\subseteq V-U$.
The roots cannot belong to the same such $Y$
by separation.

Assign $U-V$ to the first side and $V-U$ to
the second, with neither side outside their
union. A component $Y$ containing a root
is assigned wholly to that root's side.
For example, if $a\in Y$ then $x\in M_Y$,
since the first-witness path is in $U$
and before $x$ stays in $V$. A path in $K_2$
from $b$ entering $Y$ would use $N_Y$,
contradicting~\eqref{raw:absent} since
$x\in L_1$. The other case is symmetric.

For a component $Y$ containing neither root
we have
\begin{equation}\label{raw:middle}
 \begin{split}
 K_1\cap Y\ne\varnothing&\ \Longrightarrow\
 M_Y\cap K_1\ne\varnothing,\qquad N_Y\cap L_2=\varnothing,\\
 K_2\cap Y\ne\varnothing&\ \Longrightarrow\
 N_Y\cap K_2\ne\varnothing,\qquad M_Y\cap L_1=\varnothing .
 \end{split}
\end{equation}
Indeed a path in $K_1\subseteq U$ entering
$Y$ from $a$ must use $M_Y$. Apply the
complete join and~\eqref{raw:absent}.
Reverse the roles for the second statement.
These conclusions were proved in $C$.
In the next section we intersect the sets with
$D$. In particular the cross-completeness of
$M_Y,N_Y$ survives this restriction, even when
$Y\cap D$ is disconnected. This supplies the exact
boundary required by Lemma~\ref{arms:price}.
\section{The cost and the returned paths}\label{raw:end}

We now prove Lemma~\ref{raw:offer}. Use the two hub colors of
Section~\ref{chain:three}, changing color at a
change of component of $F-X$. The neutral color
is 3. Each surviving boundary row is pinned
to every incident hub color. Give an old component
without hubs color 3. For an old interior site in
a hub component take a path to a hub. At its
first boundary row the remaining interior
segment uses an actual entrance, so the site
belongs to $E_h$ of that color in its region.
On a later solution we need only a representative
old path of the correct type.

\paragraph{Which profile to use.}
A profile for a color prohibits that color at
a site if a held public contact there is outside
the profile. Use one test per offending contact.
All profile thresholds below are on the two
separate types. Make the following case choices
by ordinary flags, a constant number per index.
The following are the possibilities, with the tests
to be justified below. Write $\mathcal P_i$ for the
profile of $K_i$. Compare the two coordinates of a
profile separately by inclusion.
\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}Z{.32\linewidth}Z{.29\linewidth}Z{.31\linewidth}@{}}
\toprule
Profile relation & Choice for pricing & Reason for transport\\
\midrule
Common hub color, nested on each shore &
Use the larger prefix on each shore &
The hubs already communicate\\
Incomparable on one shore &
Separate the entrance roles &
A common mandatory boundary\\
Different colors, one full profile contained in the other &
Retain one veto and a requirement of $3$ &
The smaller set of vetoed sites is vetoed on both sides\\
Opposite inclusions &
Enlarge one prefix if possible, otherwise split the overlap &
Representative contacts on $K_i^+$ or the complete join in~\eqref{raw:middle}\\
\bottomrule
\end{tabular}
\end{center}
\begin{enumerate}
\item With no entrance no contact limitation
is required. With one entrance use its profile.
A color with no entrance can be excluded if
different. For two hubs of one color, if the
profiles are nested separately on each type,
use the larger prefix on each. The larger
prefixes can come from different hubs. An
old private path joins those hubs, so each
contact has a representative from either.
\item If the profiles are incomparable within
a single type use Section~\ref{raw:incomparable}
for that type. It separates the two whole
sets $K_1,K_2$. On either side use both
original thresholds of its own hub and
forbid the other color if different.
On the intervening boundary forbid both
roles. With a common color use the two
different thresholds on their indicated
sides. The old colored sites are covered by
the corresponding $K_i$.
\item For different colors with comparable
full profiles use the smaller and larger
profiles for the respective colors. A veto
of the larger is a requirement of color 3,
using one valuation test. Retain the veto
of the smaller.
\item Otherwise the two types give opposite
inclusions. After relabeling, the row-type
profile at $K_2$ is contained in that at
$K_1$, with the reverse inclusion on the
column type. If the row profile at $K_1$
is contained in the row profile at $K_2^+$,
use this latter enlargement on side two.
The full profiles are now comparable and
all added contacts have old representatives.
Likewise we may enlarge the column profile
of $K_1$ to that of $K_1^+$. If neither
works,~\eqref{raw:op} holds. Use the two
successive maximizations of
Section~\ref{raw:opposite}. Keep the
original two vetoes and the ordinary
side restrictions there.
\end{enumerate}

In the last case at a component $Y$ containing
neither root take
\[
              Z=Y\cap D,\qquad M_1=M_Y\cap D,\quad
              M_2=N_Y\cap D
\]
with indices mapped to the two exterior colors.
The boundary sets are complete to each other
and each has the ordinary veto of the other
color. Every interior neighbor outside $D$
was removed by a fixed purchase. Give $Z$
designation $i$ if $T_i$ meets $Z$, or if
a retained observation in $Z$ has that
nonneutral color. Such a retained observation
belongs to $E_i$. By~\eqref{raw:middle}
opposite designations cannot occur and
one may forbid $3-i$ on all of $Z$ and
force purchase of $M_{3-i}$. This accounts
for \emph{every} unobserved boundary row
meeting $Z$. Its possible entrance was
included in $T_i$ even if the reference
bought that row. In this case
the restrictions on the two sides use ordinary
membership tests and the selected witnesses.
Only the exclusions~\eqref{raw:outside} from a
profile require a valuation test.
The number of $Y$ or of incidences at a
common boundary row does not enter the
number of controls.

\paragraph{The number of controls.}
The case choices identify which calculation to perform.
They do not certify the hidden containment relations.
There are linearly many region indices and a constant
number of profiles, roots and threshold coordinates
per index. For each successive first-choice query in
Section~\ref{raw:profile} use Corollary~\ref{val:first}.
A bit per offered entry records the old choice in the
analysis. Membership witnesses can be expanded over
these entries since only constantly many are consulted
per test. Each active indexed region chooses one
record. Regions without an index need only the short
passages of Section~\ref{raw:regions}. The final list
is always checked against the original incidence.

\paragraph{Changing the private solution.}
Remove the fixed observations for pricing,
transmitting their held colors as ordinary
pins. Restrict each of the displayed triples
to the remaining graph. An observed member
of $M_i$ of color $i$ transmitting into $Z$
also gives designation $i$. In that case
the complete join forces purchase of every
opposite boundary member. A held site of
color $3-i$ in $Z$ would belong to $K_{3-i}$,
contrary to~\eqref{raw:middle}. Thus these
additional restrictions are consistent with
the reference.

Apply the double-veto separation in
Section~\ref{chain:three}. Use as sources
the ordinary pins to 1 or 2, and as targets
the ordinary and single-valued requirements
of 3. Place any compulsory purchase induced
by a designation in both sets. Every such
site is in the resulting minimum separator.
The reference separates the sets even at
positions where several different pins
are active. Restore the open target side
in color 3, keep the paid separator sites
and buy the nonneutral survivors of the
separator. Lemma~\ref{col:restore}
bounds the number of added payments by the
number of restored ones. No unobserved boundary
row is restored on the open target side.
All restrictions just imposed persist.

Before fixing the statuses and colors on
the full separator offer, use 3 on every
component permitting it. This respects
the ordinary pins. For a set $Z$ the first
paragraph of Lemma~\ref{arms:price} applies.
Remove the separator observations and
use the corresponding ordinary transmissions.
When an observed member of $Z$ has color
$i\ne3$, or a held neighbor transmits it
into $Z$, impose the designation $i$ with
the ordinary purchase and color restrictions
on the remaining sets. The local restriction
proof of Lemma~\ref{arms:price} verifies
affordability even at a purchased receiving
site. There is no further round of observation.

Use the unobserved boundary rows as designated
pins. The unpinned pieces are the original
possible interior components of the local
layouts restricted to the pricing graph,
split at the fixed set $L$. A site still
appears in only constantly many possible
pieces. Each active piece lies in one region.
The index handling a region, if any,
controls the vetoes on its sites by the
positive membership tests. We do not
duplicate the pieces once per possible
index. Unindexed regions have no valued
veto. The common-color and comparable
cases now have at most one color with a
valuation test. The separated cases have
an ordinary veto of 1 or 2 everywhere
except in the indicated sets $Z$.
Different such sets are anticomplete,
with exterior sets outside them all.
A remaining neighbor through a boundary
row has exactly the required designation.
The only vetoes of 3 within any $Z$ are
the ordinary prescriptions already treated.
Thus Lemma~\ref{arms:price} applies. Its
piece selection requires a flag for the kind
of a piece only after the offer of
Lemma~\ref{lv:pieces}.
It provides linear lists on the single
physical graph.

Recover the color-3 demands by the lifting
argument of Section~\ref{chain:three}.
Every new contact from a hub via a boundary
row and a subsequent interior passage now
has an old representative of its type from
the hub. With a common color it may be
necessary to prepend a private path between
the two hubs in their old component. For
unindexed regions use their short-route
guarantee. A new path between hubs cannot
meet different old hub components by the
color change rule. These assertions suffice
without requiring that all the new interior
paths occur literally in the old graph.

\begin{proof}[Proof of Lemma~\ref{raw:offer}]
We finish by verifying that these purchases
always suffice on the covering history.
Let $Y$ be the new private purchase and set
$X'=(X\cap P)\cup Y$. Suppose that a triangle
or an induced cycle $D$ of length at least
five survives in $G-X'$. In the triangle case
use $D$ for it as well. Work in the raw graph
\[
                      J=G[V(F)\cup(V(D)\cap P)] .
\]
The cycle is still induced in $J$. Every site
of $J$ outside it is private, hence safe in $J$
by the hypothesis of Lemma~\ref{raw:offer}. Between public visits on
the cycle, insert at each boundary row
a step to an incident held hub and back.
These insertions add zero in the signed
square quotient. Split the walk at hub
and public visits.
\begin{enumerate}
\item Between hubs take an old private
path in their common component. All walks
in $F$ with those ends agree modulo squares.
\item Between a public end and a hub use
the contact assertion above, or the short
reservation for a direct or two-step route.
If necessary insert the visit to the
bordering hub at the last boundary row.
Equality of contact types gives equality
of the two signed sums in the chosen graph.
\item A private passage between public ends
without a hub visit lies in one raw interior
component. Its extensions by one or two
public vertices are chordal bipartite.
Thus its sum is zero for equal ends, and
agrees with the public edge for adjacent
ends. For distinct nonadjacent ends a
shortest path through the surviving
interior has length two by
Corollary~\ref{arms:pair}. The reservation
gives an old common neighbor. The two
length-two paths agree by a square or
are identical.
\end{enumerate}
A private-only cycle is impossible and
public edges remain unchanged. Call the resulting walk $W$.
Every edge of $W$ is on old survivors in $J-X$,
a CB graph. The three comparisons above imply
\[
  \partial D-\partial W\in\mathcal Q_{\mathbb Q}(J),
       \qquad
  \partial W\in\mathcal Q_{\mathbb Q}(J-X)
                             \subseteq\mathcal Q_{\mathbb Q}(J).
\]
By Lemma~\ref{link:eliminate} this would put
$\partial D$ in the square span of $J[V(D)]$.
That graph has no square. This contradiction
proves the discovery assertion. All the
observations, required positive hits and
public purchases were retained, and no
private site is charged in two layers.
The bounded number of stages permits
successive rate choices. The price calculation gives
$|X\cap P|+|Y|\le |X|$.
\end{proof}

\section{Charging two witnesses at a vertex}\label{window:setup}

In Theorem~\ref{raw:main} we paid for every unsafe
vertex, including those which cannot lie on a long
obstruction. We give a different charge. It uses
a short part of a hole in a link and a short part
of a hole in the graph. The two holes can be quite
different. We first give a reservation lemma for
an arbitrary incidence with specified marks.

\subsection{A dictionary for nested requests}\label{window:group}

In Lemma~\ref{ib:dictionary} the alphabet is polynomial
in the parameter. Here the alphabet and the number of
requests can be much larger. We exploit nesting after
the unknown purchases, and distinguish an arbitrary
answer from one specified by the request itself.

Use an alphabet $V$ of sites with distinct purchase
names. Give polynomially many records in the input
length, partitioned into $(t+1)^{O(1)}$ groups. A record
$i$ consists of a bounded set $B_i$ of names, a request
$D_i\subseteq V$ and a specified answer $c_i\in D_i$
whose name belongs to $B_i$. Each group has a common
activation test of Lemma~\ref{ib:valuation} on $O(t)$
controls in total. For a purchase $X$ of at most $k\le t$
names, a record is \emph{enabled} if its group is active
and $B_i\cap X=\emptyset$. Subtracting names from an
alphabet removes the corresponding letters.

\begin{lemma}[A dictionary with a specified alternative]\label{window:choice}
Suppose that at the intended setting the following hold.
\begin{enumerate}
\item In each group the sets $D_i-X$ of enabled records
are linearly ordered by inclusion.
\item On every $W\subseteq V-X$ there are at most
$b=O(t)$ different letters occurring as singleton
intersections $D_i\cap W$ of enabled records.
\end{enumerate}
At every fixed rate in $t$ we can offer pairs of
linear sets $D_0,E\subseteq V$. For each intended
setting one pair satisfies $D_0\cap X=\emptyset$ and
\[
          i\text{ enabled}\quad\Longrightarrow\quad
          D_i\cap D_0\ne\emptyset\ \text{ or }\ c_i\in E.
\]
\end{lemma}
\begin{proof}
\step{Bound the union of the missed requests}
In the analysis express each chain of held traces as
prefixes of one list of distinct held letters. By
Lemma~\ref{ori:protect} some sample avoiding $X$ hits
all these prefixes of size at least
$r=\lceil C\log(t+2)/\rho\rceil$, for a small fixed
density $\rho$. In each group the union of the held
traces of missed enabled records now has fewer than
$r$ letters, and there are at most $r+1$ distinct
missed traces. Thus both totals are polynomial in $t$.

Apply the sampling argument of Lemma~\ref{arms:union}
a second time, to the remaining traces with their
single letters as witnesses. Keep the enabled family
fixed for this calculation. The indispensable-site
bound is precisely~(2). For singleton witnesses the
live residues of a missed trace are all its letters.
Consequently on some enlarged sample $S$ avoiding $X$
we have
\[
 \left|\bigcup_{\substack{i\text{ enabled}\\D_i\cap S=\emptyset}}
              (D_i-X)\right|=O_\epsilon(t).
\]
We need not know the missed traces to make this
second sample. Enumerate the maps in the proof of
Lemma~\ref{ori:protect}. Some map to a polynomial
range is injective on their union and the buyers.
On this range use the sample and bucket construction
of Lemma~\ref{ori:protect}, increasing the independence
order to a suitable polylogarithm. In the fully independent
experiment discard exactly the buckets of sampled buyers.
Conditioning on the buyers' choices, held sites are sampled
independently with probability at least $7\rho/8$, since
at most $t$ of at least $8t$ buckets are lost. Thus the
singleton expectation bound applies. Membership in the
missed union is a constant-depth polynomial-size Boolean
test on this range, including bucket comparisons. The
same use of Braverman's theorem as in
Lemma~\ref{arms:union} preserves its expectation up to
one in total. With positive probability both the union
bound above and the cap of $\lfloor8\rho t\rfloor$ on
discarded buckets hold by Markov's inequality. Enumerate
these seeds and bucket sets. Pulling back may give a
large sample. Only the final dictionary and specified
answers count toward the list size.

\step{A specified answer on a miss}
For each letter use all tests of records with that
specified answer and with $D_i\cap S=\emptyset$.
For each test multiply the group activation polynomial
by the product of the survival polynomials on $B_i$
in~\eqref{ori:rootpoly}. The product either vanishes
or preserves the valuation. The specified answer of
an enabled record survives, so the displayed bound
applies to the active letters. Lemma~\ref{ib:valuation}
offers these letters in a linear set $E$.

\step{An arbitrary answer on a hit}
For each group sort the records with $D_i\cap S\ne
\emptyset$ by increasing $|D_i\cap S|$, breaking ties
arbitrarily. Apply the saturation procedure of
Lemma~\ref{ori:screenkernel} to their supports $B_i$
in this order. A skipped enabled support contains
a saturated subset disjoint from $X$. Among the
earlier retained supports containing that subset
at least one misses $X$, by the saturation count.
Its record $j$ is enabled, since the group test is
common. Nesting on held letters and the ordering give
\[
                     \emptyset\ne D_j\cap S\subseteq D_i\cap S.
\]
The retained subfamily is polynomial in $t$ over all
groups. Choose any one sampled letter per retained
record and use their union as alphabet. Apply
Lemma~\ref{ib:dictionary} to the retained records
on this alphabet with their original activation and
survival tests. Condition~(2) holds since $S$ avoids
$X$. The resulting dictionary $D_0\subseteq S$ meets
every sampled enabled request by the inclusion above.
\end{proof}

\closingpiece{205pt}
\subsection{Reserving hits on holes}\label{window:hits}

\begin{lemma}[Hitting short gaps]\label{window:reserve}
In a bipartite incidence mark $m$ row and column
positions in total. As in Theorem~\ref{ib:main}
one name may buy at most one position on each
shore. Fix $d\ge3$. At any fixed rate in
$k+m+16$ there are deterministic linear lists
$L$ such that for every purchase $X$ through
$k$ leaving a chordal bipartite graph, some
$X\cap L$ hits all the following holes simultaneously.
\begin{itemize}
\item All holes of length at most $12(d+1)$.
\item Every hole meeting the marks with at most
$d$ unmarked positions in each circular gap
between successive marks.
\end{itemize}
\end{lemma}
\begin{proof}
Write $R,J$ for the row and column marks, and
put $t=k+m+16$. A witness to be retained will
always be charged to the names of its positions.
We use a common purchase bit when a name has
positions on both shores. Adapt
the triggers of Section~\ref{ib:marking} with $q=6$,
using consecutive marked rows joined by induced
arms with no internal mark and at most $d$
internal vertices. Fix the actual arms. The
entire trigger has bounded size. In a direction
$i,j,l$ with outgoing step $j,c,x$ put
\[
             D=(N(j)\cap N(x))-(N(i)\cup J).
\]
It contains $c$. In a $\beta$-order of the
actual surviving rows after excluding $J$,
activate this direction when the entire trigger
survives and $j<l$. Then $i<j<x$ and some
direction is active on every surviving trigger
by the local-minimum argument. The column sets
on surviving letters for a fixed $i,j$ are
nested among enabled directions. The prefix-tree
proof of Section~\ref{ib:marking} gives the
same $2|R|$ singleton bound on every restriction.

\step{A marked substitute for the outgoing column}
Apply Lemma~\ref{window:choice} with one group per
ordered triple $i,j,l$. Its activation is $j<l$.
Each actual direction has the trigger's vertex names
as support, the set $D$ above as request and $c$ as
specified answer. A column name occurs only once on
its shore. The lemma gives a held dictionary $D_0$
and a list $E$ containing $c$ whenever an enabled
direction lacks a dictionary answer.

Let $J'$ include $J$, $D_0$ and $E$. Require
a purchase on each trigger for which no
direction has a dictionary answer
or an actual outgoing column in $J'$.
Require a purchase on every short hole of
the first kind in the statement. Finally
take a $\beta$-order on the surviving
columns of the full incidence and extend
its restriction to $J'$ arbitrarily over
the bought marks. Require a hit on every
pair of compatible induced arms between
three distinct marks of $J'$ with the
middle one first in this order. Use at
most $5+6d$ interior positions per arm,
no intermediate column mark from $J'$,
and the two distinguishing incident rows
at the middle. All these requirements
hold at $X$ by the $\beta$-order test.

Use Corollary~\ref{ib:extreme-bit} with
$c=1$ for the first marked column in a triple.
This is one valuation condition with two
shared controls per mark. Use the
minimal-subhitter argument of
Section~\ref{lv:prices} and include all
marked names. Buying only $X\cap L$ now
preserves the clauses at this fixed order.
The dictionary still survives. If a
formerly broken trigger now survives, any
marked actual outgoing column on it also
survives, which is all that is needed.

\paragraph{Why a shortcut respects the gaps.}
Consider all surviving holes with the gap
bound for $R\cup J'$, a family including
any counterexample for the original marks.
Choose one with fewest columns outside
$J'$. It is longer than $12(d+1)$. An
interval without a column mark in $J'$
containing six row marks gives a trigger
on six consecutive such marks. This also
works on a circle with no column mark.
Replace $c$ by its surviving marked answer
as in Lemma~\ref{ib:short}. If $c$ was
already marked that interval was impossible.
Take the pivot $i$ of the oriented triple.
The replacement misses $i$, so the two original
columns flanking $i$ can still be joined by
the return avoiding its other neighbors, as
in the proof of Lemma~\ref{ib:short}. More explicitly, deleting $c$
from the original rim leaves an induced
path. The new hole must use the replacement
column and a contiguous subpath of this
path. The replacement cannot be another
column of the original hole since that
would already give both its end contacts.
Thus no two unmarked gaps are joined by
an unmarked shortcut. Every new gap is a
subinterval of an old gap. The new hole still
meets a mark because it contains the replacement
column. It has fewer columns outside $J'$, a
contradiction.

There are consequently at most five
row marks between consecutive marked
columns, hence at most $5+6d$ positions.
With no marked column there are at most
five gaps between row marks. With $j=1,2$
marked columns the length is at most
$j(1+5+6d)\le12(d+1)$. In all these cases a
short-hole clause has already been violated. Otherwise the earliest marked
column violates the arm condition for its
two flanks. This proves the lemma.
\end{proof}

\paragraph{Charging only eligible positions.}\label{window:eligible}
The same assertion holds if every marked position
and every eligible occurrence has weight one,
and other positions have weight zero. The
length and gap bounds now count weight.
An owner with two eligible copies counts once
per copy on a path. Use an eligible-position
activation for each actual buyer. To implement
the search, enumerate the bounded set of
permitted positive-weight interiors of each
arm and its first and last two actual steps.
Forbid all other positive-weight interiors
and keep the endpoint steps by the continuation
test in Section~\ref{ib:marking}. Short arms
are checked directly. Only existence is needed,
and arms can be chosen independently since
only the joins and named contacts are tested.
A witness of a surviving trigger on the original
hole has a stored one with the same starts and
no additional guard names. The selected letter
therefore replaces the actual start on the
original hole. For the comparison arms use
the same convention. For the short-hole
requirements enumerate the allowed sets of
at most $12(d+1)$ owners with all permanent
sites and use direct recognition, retaining
a purchase clause on a bad set. Restoring
both copies of a permitted name in this test
is harmless. A newly marked column, even if
protected, can be counted positively. The
shortcut creates a marked position and does
not concatenate unmarked runs. The proof
of Lemma~\ref{window:reserve} now applies
to these weighted gaps.

\subsection{The two witnesses}\label{window:two}
In the open double cover of $G$, call a hole
containing the column copy of $v$ a through
hole at $v$. A link hole at $v$ instead
uses rows in $N(v)$ and columns other than
$v$. It avoids that column. An induced
forbidden cycle of the original graph
through $v$ always supplies a through hole,
by lifting an even cycle or doubling an
odd cycle, including a triangle.

Fix $s\ge2$. A window is a consecutive path
of $2s$ edges. For a vertex $v$ take these
two witnesses.
\begin{enumerate}
\item A row-to-row window $A$ on a link
hole at $v$.
\item A window $B$ centered at the column
copy of $v$ and a further window $D$ in
the cover. Each is consecutive on some
hole of the cover. They are disjoint and
anticomplete as positions. There is a
simple cycle using both as consecutive
subpaths, with no chord at any of their
internal positions.
\end{enumerate}
The two individual holes of the second
witness may differ, and the common cycle
need not be induced. No disjointness is
required between the first and second
witnesses. Charge $v$ and the owners of
the positions of $A,D$, at most $4s+3$
names. Let $r_s(G)$ be the maximum number
of such records with pairwise disjoint
charged sets. In particular $r_s(G)\le|U|$.

\begin{theorem}[Two witnesses]\label{window:main}
The time in Theorem~\ref{raw:main} can be
replaced by $2^{o(k+r_s(G))}N^{O_s(1)}$.
The size of any supplied set hitting all
charged sets can replace $r_s(G)$.
\end{theorem}
\begin{proof}
We can test the windows by polynomial
enumeration. For a single window exclude
its internal vertices and their neighbors,
put back its ends and find a shortest
return. The ends are nonadjacent so the
resulting cycle has length at least six.
For the common cycle remove both interiors
and their neighbors except the four ends.
Find two vertex-disjoint paths from the
ends of $B$ to the ends of $D$, with no
prescribed matching. This is an ordinary
flow with unit vertex capacities, including
the four ends. It is equivalent to the
required common cycle.

In a prefix let $S$ consist of the previous
repair, the new vertex and the charged
sets of a greedy maximal packing, or a
given hitting set restricted to the prefix.
The records found there persist in the
full input. Thus $|S|\le k+1+(4s+3)r_s(G)$
in the packing case. Mark both copies of
every name in $S$. For $v\notin S$ test
whether a first witness has all owners
of $A$ outside $S$. Also test whether
a second witness has the owners of $D$
outside $S$. Both cannot hold by coverage
of the charged sets. Write $W$ for those
passing the first test.

For a site outside $S\cup W$ every link
hole has bounded gaps, since a run of
$2s+2$ unmarked positions already gives
a row-to-row window. All holes meet a mark
since the graph off $S$ is chordal bipartite.
For $v\in W$ all through holes have bounded
gaps or are short. An unmarked run of
at least $8s+12$ positions would allow
the window of $s$ positions on either
side of the center and a window $D$ fully
inside the run, avoiding the centered
window and its two immediate exterior
neighbors. Indeed at most two contiguous
stretches of the run remain and together
they have at least $8s+12-(2s+3)$ positions.
The induced hole itself would give the
second witness, impossible.

Apply Lemma~\ref{window:reserve} with
$d=8s+12$ and reserve also a subhitter
of the original positive clauses. Add
both offers to $S$ to get $P$. For
discovery omit every site of $W-P$.
After the public purchases alone every
remaining private center has good link
by the first guarantee and heredity.
The private graph is still chordal
bipartite. Apply the discovery assertion
of Lemma~\ref{raw:offer}, preserving
the public choices. Restore the omitted
vertices for free. Any new obstruction
through one would give an original
through hole already hit by the retained
public purchases. The positive clauses
are still met. The final verifier runs on
the original prefix with the actual names.
This gives the claimed rate.
\end{proof}
\subsection{Removing windows already ruled out by purchase clauses}
\label{pc:blocked}

The packing in Section~\ref{window:two} can be
computed after removing witnesses that are
already impossible. This is useful even when
we want to keep every private vertex available
and make no decision about which buyer will
satisfy a short requirement.

Let $\mathcal P$ be a polynomial family of
bounded positive clauses valid for every repair
through the cap, including any input clauses.
For instance, project every short induced hole
of the open double cover to its original names.
A further valid clause $S$ follows from the
clauses $S\cup\{x\}$ for distinct $x\notin S$
of total price greater than $k$, interpreting
protection as price $k+1$. Avoiding $S$ would
require all those purchases. More generally
one may use disjoint petals and sum their
minimum prices. The singleton rule can be
iterated to closure in polynomial time at
fixed clause width.

In a specified induced graph of the incidence
take an induced path of at least four edges.
We want to rule out every hole containing
the path as a consecutive segment. Search
for a return as in Section~\ref{window:two},
allowing an arbitrary prescribed set of
original names to be omitted. Omit a name
on both shores. If a position of the window
is absent, the search fails. Otherwise remove
the internal sites and their neighbors,
putting back the ends. The shortest return,
when present, completes the window to a hole.
The test applies inside a specified link block
as well, for example after restriction to the
opposite neighbors of a set of required caps.

\begin{lemma}[Blocking a return]\label{pc:blocked-test}
At any fixed depth one can certify in polynomial
time that every such completion contains some
entire clause of $\mathcal P$, using the following
rules.
\begin{enumerate}
\item Stop successfully if there is no completion
or if the names compulsory in every completion
contain a clause.
\item Otherwise choose one clause and require
a successful certificate with each of its names
omitted in turn, at depth one less.
\end{enumerate}
The absence of a certificate makes no assertion
about existence of a completion avoiding every
clause.
\end{lemma}
\begin{proof}
Test whether each name is compulsory by running
the search with just that extra name omitted.
Try all clauses at a recursive step. A completion
containing no whole clause would miss some name
of the chosen clause and persist in that child.
Induction proves soundness. The fixed depth and
width give the time bound.
\end{proof}

As one application, include all ordinary
obstructions of length at most $2r+2$, for
fixed $r\ge2$. On the ordinary graph use the
same return test on $2r$-edge windows, allowing
odd cycles as well. If every such window
centered at a vertex is certified, isolate
that vertex while retaining all its purchase
clauses. This preserves the answer for each
purchase meeting those clauses. An obstruction
using the vertex would be short or would give
one of the certified windows. Conversely
isolating it creates no cycle. The operation
also permits integer prices.

\begin{corollary}\label{pc:through}
In Theorem~\ref{window:main} one may count
only records whose link window is uncertified
in the link and whose two through windows
are uncertified in the full double cover.
Keep the joint two-path test. The certificates
are computed on the input before prefix insertion.
\end{corollary}
\begin{proof}
Impose every derived clause in a prefix as
soon as its support is entirely present.
A true solution of the full graph restricts
to a feasible choice on each prefix. Include
an old subhitter of these clauses with the
short-gap reservations. Use only the indicated
records in the packing and in deciding which
vertices to omit temporarily in that proof.

Any link hole surviving the reserved hits
in a prefix is also a link hole in the
original graph. If one of its relevant
windows had a certificate, the hole would
contain a whole clause. That clause has
already entered the prefix, a contradiction.
Thus the same bound on gaps holds for every
link hole still requiring attention. Likewise
a through hole surviving the hits with a
long gap would supply two uncertified windows
and the joint paths. This excludes the only
additional way a failure could be created
by restoring an omitted site. The rest of
the proof is unchanged.
\end{proof}

The certificate applies separately within any
prescribed cap restriction and block. In
particular, one can omit a block from a
count of unrepresented windows if all its
relevant returns have certificates there.
The budget-only algorithms of
Theorems~\ref{tu:main} and~\ref{wp:main}
do not require an upper bound on the number
of remaining witnesses, protected cap
representatives or their overlaps.

\subsection{A chain of squares at one center}\label{window:fans}
Write $B_d$ for an induced path
$v_0,\ldots,v_{2d}$ together with one additional
vertex adjacent exactly to $v_0,v_2,\ldots,v_{2d}$
on the path. We call the path together with
the vertex a fan, of order $d$ here. In
particular $B_2$ is the domino. A fan itself
is chordal bipartite, since a long cycle
through the center would have a chord there.

\begin{corollary}[Packing fans]\label{window:fan}
For fixed $d\ge2$ let $p_d$ be the maximum
number of vertex-disjoint induced copies of
$B_d$. Chordal Bipartite Vertex Deletion admits
deterministic $2^{o(k+p_d)}N^{O_d(1)}$ search.
Deletion to the class of chordal bipartite graphs
excluding $B_d$ has deterministic $\rateK$ search
on arbitrary inputs. In particular this applies to
bipartite distance-hereditary deletion.
\end{corollary}
\begin{proof}
In a prefix remove the previous solution and
the new vertex into $S$, then greedily move
a maximal packing of $B_d$ in the remaining
chordal bipartite graph into $S$. Thus
$|S|\le k+1+(2d+2)p_d$. Mark both copies
of $S$ in the double cover. At any center
outside $S$, a link hole meets the marks
since off them the cover is chordal bipartite.
A run of $2d+2$ unmarked positions contains
a row-to-row path of $2d$ edges. It projects
to an induced path in a single copy of the
bipartite remainder. Its rows are neighbors
of the center and the columns are not, by
bipartiteness there. The center is absent
from the window by the definition of a
link. This gives a missed $B_d$.

Use Lemma~\ref{window:reserve} and add
its entire offer to $S$. Buying just the
public part of the reference now makes
all remaining private centers safe.
Lemma~\ref{raw:offer} therefore gives
the desired lists. Test them as before.
For the stronger target add one bounded
positive clause per induced $B_d$. On a
yes instance the packing number is at
most $k$, and a larger greedy packing
permits rejection. Finally the only
obstructions to distance heredity that
can occur in a chordal bipartite graph
are dominoes by~\cite[Theorem~2.1]{prior:dh}.
\end{proof}

\closingpiece{362pt}
\paragraph{Counting eligible positions.}
There is an alternative parameter when
protection is present. For fixed $d\ge5$
take fans of arbitrary order whose paths
have at least $d$ eligible positions.
Charge the center and the eligible path
positions only. Write $\nu_d$ for the
maximum number with disjoint charged
sets. The same proof gives time
$2^{o(k+\nu_d)}N^{O_d(1)}$. Indeed
within the current bipartite remainder
take a shortest qualifying consecutive
subfan whenever one exists. Its path
has at most $d+1$ eligible positions by
trimming two vertices at an end. Move
just the charged set to $S$. The search
for such a fan is polynomial. At a fixed
center omit it and seek a walk starting
and ending in its neighbors, alternating
membership on the specified parity.
Keep the last four positions to check
induced windows of five positions,
a length flag through four edges and
a counter capped at $d$. Every such
walk in the chordal bipartite remainder
is induced, since a shortest shortcut
after excluding chords of span three
gives a hole, and a repetition gives
a reversal or a shorter shortcut.
Between the first and last row in
an unmarked run of a link hole the
path is a fan path or has fewer than
four steps. Thus $d+4$ bounds the
number of eligible positions in such
a gap. Apply the eligible version of
Lemma~\ref{window:reserve}. No extra
charge is assigned to long protected
segments.

\subsection{The smaller shore of each biclique}\label{lv:bags}

For the next consequence we need a width bound for the
\emph{target}. We use the following completion on a chordal
bipartite incidence.
We give the particular triangulation argument
of Kloks and Kratsch~\cite{ex:KloksKratsch}
that we need. In each maximal biclique with
both shores of size at least two complete
the smaller shore, using one fixed side on
ties. There are only polynomially many
such bicliques by~\eqref{ib:two} and closure
under common neighborhoods.

Here is a direct check of chordality of
the completion. For every chosen row set
add a new column with exactly these neighbors.
It is a closed set of original rows. For
every chosen column set $C$ next add a row
by intersecting the extended neighborhoods
of the original rows $R$ opposite $C$ in
its maximal biclique. No new column is
included in this intersection. If one was
added for the chosen row side $R'$ of a
biclique $(R',C')$, we would have
$R\subseteq R'$ and $C'\subseteq C$. Hence
\[
                  |R|\le |R'|\le |C'|\le |C|\le |R|.
\]
Equality would choose both shores of the
same biclique. Thus no two new vertices
are adjacent. The extended incidence is
chordal bipartite by the closed-set argument
of Section~\ref{shore:closed} on each shore.
Any chordless cycle of length at least four
in the completion lifts by expanding each
same-shore edge via its new vertex. Distinct
expansions are disjoint and have no other
contacts on the cycle, since each completed
set is a clique. This gives a hole unless
the cycle was an original square. Every
original square has a completed diagonal,
so the completion is chordal.

\closingpiece{325pt}

\begin{corollary}[Bounded bicliques]\label{window:bounded}
For a fixed $b$ the chordal bipartite
target additionally excluding $K_{b+1,b+1}$
as a subgraph admits deterministic
$\rateK$ search and a polynomial kernel.
This gives the same search bound for
ordinary chordal bipartite deletion on
inputs with that exclusion.
\end{corollary}
\begin{proof}
There is a direct proof by Corollary~\ref{bp:mix}.
On a CB survivor every $K_{b+1,b+1}$ subgraph
induces that graph, so it suffices to exclude one
fixed induced graph. Here is a second proof giving
an explicit width bound. The smaller-shore completion of
Section~\ref{lv:bags} has bags of order
at most $2\max(b,1)$ on the target.
A larger bag has more than $b$ vertices
on one shore, say rows. Each pair of these
rows belongs to a completed set. In the incidence
on the rows with just the new columns these
sets are still CB. Thus all the indicated rows
lie in one completed set. Indeed either one of
the columns covers them already or, restricting
to these rows, they are a clique in the proper
primal and Lemma~\ref{ib:order} gives a covering
column. The original biclique for this completed
set has at least as many opposite vertices.
Thus the target has bounded treewidth.
It is hereditary and definable in monadic
second-order logic by forbidding that
biclique, requiring a bipartition and
forbidding a connected induced set of
at least six vertices of internal
degree two. Apply Theorem~\ref{hw:thm:struct}
and the fixed-target return. On inputs
of the specified kind the extra exclusion
is inherited.
\end{proof}
\clearpage
\unit{regions}{One repair across separated regions}
\section{One surviving component per region}\label{reg:start}

Let $A$ be a given set such that $G-A$ is chordal
bipartite. Partition $G-A$ into sets $V_i$ with
no edges between different sets. They may themselves
be disconnected. Put $A_i=N(V_i)\cap A$. In each
$V_i$ designate a set $W_i$ of vertices called
switches. Write
$F_i=G[V_i\setminus W_i]$ and use $F_i$ also
for its vertex set. Each of its vertices must be
safe in the original graph. This
is possible by taking the unsafe vertices of
$V_i$ as switches. Put
\[
      t=k+|A|+16,\qquad
      b_t=\max_{J:\,|J|\le t}\sum_{i\in J}|A_i|.
\]
Thus the same public site is counted once for each
of the selected regions it touches, with at most
$t$ regions used in this definition.

\begin{theorem}[Several regions]\label{reg:many}
Suppose that whenever there is an affordable
repair there is one $X$ with the following
property. Whenever $W_i\setminus X$ is
nonempty, there is a component $K_i$ of $F_i-X$
such that
\begin{equation}\label{reg:hyp}
                    W_i\setminus X\subseteq N_G(K_i).
\end{equation} Then Chordal Bipartite Vertex Deletion
admits deterministic decision and recovery
in time $2^{o(k+|A|+b_t)}N^{O(1)}$.
Protection and bounded positive clauses are
allowed. A minimum is obtained through the
budget if an affordable optimum has the
stated property. Neither the components
nor their roots have to be supplied.
\end{theorem}

For example each region with switches may
have a connected protected private set seeing
all of them. A constant number of neighbors
in $A$ per region then suffices for an exponent
$o(k)$ when $|A|=O(k+1)$. There is no bound
on the total number of incidences with $A$.
More generally, for fixed $a$,
\[
               b_t\le at+\sum_i(|A_i|-a)_+ .
\]
The same bound in $k$ follows if the sum on the
right and $|A|$ are $O(k+1)$.
The promise is used for discovery. The solution
returned need not satisfy it.

The proof gives deterministic linear lists at
every fixed rate in $t+b_t$. We select only
$O_\epsilon(t)$ regions, change the private purchases
there while keeping the switch decisions fixed,
and then restore most of the switch purchases.
The component in~\eqref{reg:hyp} is needed between
the two changes. It lets us detect the switches
which cannot be restored at the last step.

\subsection{Finding the relevant regions}\label{reg:select}
Work in the open double cover and mark both
copies of $A$. For each region consider the
following events, using the survival of the
specified one or two marked positions as guard.
\begin{enumerate}
\item Its two copies together with those
positions contain a hole.
\item Two distinct nonadjacent marked positions
have an induced path of length at least three
with interior in the copies of this region.
\end{enumerate}
These tests are polynomial by the same
common-neighbor removal as in
Corollary~\ref{arms:pair}. On the true survivor
at most $k$ regions are touched by purchases
off $A$. The other active regions have a
surviving long path of the second kind.
Charge the end with an increasing first
comparison, using~\eqref{arms:rule} on the
true double cover. Each marked position has
this event at most once on anticomplete
interiors. Thus at most $k+2|A|$ regions
need to be selected. Offer them by sparse
supports. On this offer there are
$O_\epsilon(t)$ regions, with
$\sum |A_i|=O_\epsilon(b_t)$ over these
regions by grouping them into sets of $t$.
The original names are shared in all these
observations, so none of their purchases is
charged twice.

In every unselected region a passage on
a hole of the cover between consecutive
marked positions contains at most one
internal site. Indeed a longer passage
has either nonadjacent ends contradicting
the second test, or adjacent ends which
must use their edge on the other side
of the hole, contradicting the first.
One marked position on the entire hole
is also excluded by the first test, and
there is no entirely unmarked hole.
This assertion uses just the fixed statuses
on $A$ and persists under arbitrary purchases
inside the regions.

\subsection{Choosing a root without guessing its name}\label{reg:root}
We will choose a vertex $r_i$ of a component $K_i$
as in~\eqref{reg:hyp}, without naming a new arbitrary
vertex for every region. Two lists suffice per region,
one for an edge forcing the component and one for
a common neighbor or adjacent pair. We may use any
component satisfying~\eqref{reg:hyp}.

Fix a selected region and abbreviate
$F_i,W_i$ to $F,W$. A reference $X$
is as in the theorem. First detect emptiness
of $W-X$ by a first surviving entry. If
empty, all those switches can be offered
by the sparse support rule on the emptiness
flags. Suppose instead that $K$ is a component
of $F-X$ meeting all the surviving switches
by adjacency.

\step{Force the root into the covering component}
Make a list of edges $uv$ in $F$ and pairs
of switches such that no component of
$F-N_F[\{u,v\}]$ meets both switch
neighborhoods. Require both ends and both
switches to survive. If this list has a
live member, either end works as a root in
$K$. Indeed $K$ meets the closed neighborhood
of the edge and the edge is held.

If the list fails, no two held switches
have an induced path of length at least
three through $K$. Otherwise choose a
consecutive private edge of the path.
A component avoiding its closed neighborhood
and touching both switches would provide
a return between the two flanking sites
of this edge. Use the original path
prefix and suffix and a route through
that component, shortening the return.
The flanks are nonadjacent and the return
has no internal contact to the two private
vertices. It has odd length at least three,
giving a hole in $F+W$. The argument
includes the case when a flank is a switch.

\step{If there is no such edge}
On each nonempty shore of $W-X$ the switches now
have a common neighbor in $K$. For two
take a shortest path through $K$, necessarily
of length two. For more,
on the common candidate ground $K$ take an
inclusion-minimal subfamily of neighborhoods with
empty intersection. If it has at least three
members, the witnesses for any three of them
induce a six-cycle as in~\eqref{ib:two}. Switches
on different shores must be adjacent,
by a shortest path through $K$ otherwise.
When both shores occur take a shortest
path in $K$ between their two common
neighbors. A switch at the first end
sees a prefix on that parity of the path,
and one at the other end sees a suffix
on the other parity, by absence of holes.
Take the shortest such prefix and suffix.
If the last column in the shortest prefix
and the first row in the shortest suffix are
separated by a forward gap of at least three
edges, those two switches and the gap close
a hole. If the prefix and suffix overlap,
use two consecutive positions in their common
range, one of each parity.
Hence an edge of the path has ends
together seeing all held switches.
For one shore a single vertex suffices.
Thus the second list seeks a held private
vertex or edge seeing all the held switches.
It may be in a different component which
also covers them.

\step{Price the choices of roots}
To read this condition across all selected
regions, take a large fixed integer $B$ and
guess the integers $\lfloor|W_i\cap X|/B\rfloor$
by weak compositions with sum at most $k/B$.
The logarithmic cost is
$O_\epsilon(t\log(B+1)/B+\log(t+2))$.
For the selected index set $\mathcal I$, put
\[
      t_i=B(1+\lfloor|W_i\cap X|/B\rfloor),\quad
      |W_i\cap X|<t_i,\qquad
             \sum_{i\in\mathcal I}t_i\le B|\mathcal I|+k .
\]
For one shore of switches list all opposite
private vertices missing at most $t_i$ of
them. Include the empty trace if it qualifies.
A deficit of $v$ on this shore is
the set of its nonneighbors there. The union
of the listed deficits has at most $2t_i$
members. An inclusion-minimal cover
of the union uses at most two deficits,
since three private witnesses missed by
just one of three respective vertices
would give a six-cycle.

Restrict to this small union. Group the
nonempty traces of the possible private
vertices by the first switch in a
$\beta$-order. In each group the traces
are nested. Include an empty case. This
gives $O(t_i+1)$ chains of deficits, which
can be listed as prefixes. A first surviving
switch on each list or a sentinel tells
which deficits have a survivor. The sum
of the corresponding one-hot winner flags
in a prefix gives its ordinary indicator.
A private edge uses one such test for
each shore. The two lists for the root thus
have ordinary activations, and their first
live members have linear total offers.
Use Lemma~\ref{ori:boundedmenu} so that
each index has constantly many candidates
in subsequent tests. For a disconnected
region the two shores can be chosen in any
consistent bipartition of $F+W$. All switches
that survive and are relevant to the covering
component lie in its connected component
of the original graph $F+W$.
\section{Moving the private payments first}\label{reg:pay}

Follow the choices of roots in Section~\ref{reg:root}.
Names in $A_i$ are called \emph{counted ends} in region $i$.
The same name has one status everywhere. We will
use a separate contact record per incidence with
a selected region. Their total is linear at scale
$t+b_t$. The surviving switches in a selected
region need no individual records.

\subsection{Holding a connection to the switches}\label{reg:first}
In one region with a surviving switch take its
chosen root $r$ in the component $K$ of $F-X$.
\step{Anchor the connections}
For a vertex or an edge $e$ of $F$ and a switch
$w$ test whether $r$ fails to connect to $w$
in $(F-N_F[e])+w$, using the closed neighborhood
of the one or two sites. Count an absent root as
a failure. Use an item $e$ if its own sites survive
and some surviving switch gives a failure. Also
use the singleton $r$. Write $Z$ for the union
of the items. Membership is an ordinary disjunction
of bounded survival tests.

We have $Z\subseteq K$, and $Z$ contains a
connected set $D$ containing $r$ and seeing
all held switches. For the first assertion
an $r,w$ path through $K$ has to meet the
closed neighborhood of an active item at
a private vertex. Since the item is connected
and held, it lies in $K$. For the second
assertion choose a shortest $r,w$ path in
$K+w$ for each surviving $w$. Every consecutive
private edge $uv$ on this path is an item.
If not incident to the root, write $x,u,v,y$
for its segment, possibly with $y=w$. A
bypass avoiding the closed private neighborhood
of $uv$, together with the prefix and suffix,
would give a return between $x$ and $y$
with interior missing both $u,v$. When $w$
is an internal vertex of the return it also
misses $u,v$ by inducedness. Shortening the
return gives an induced odd-length path of
length at least three between the nonadjacent
flanks, hence a hole in $F+w$. Edges incident
to $r$ are immediate. The private portions
of the chosen paths give $D$, which is used
only in the proof.

\step{Keep the counted contacts}
For each surviving counted end $a$ its contacts
with $K$ have one type~\eqref{raw:type} in $F+a$, since $K+a$
is chordal bipartite. Give it that identifier
$\tau_a$, with a dummy for no contact.
Let $B$ be the sites of $F$ having a contact
to some such $a$ with type different from
$\tau_a$. This is an ordinary nonzero test
using one scalar per counted end. We have
$B\cap K=\varnothing$.

On the disjoint union of all selected $F_i$
use sources at $Z$ and all held private
neighbors of $Z$, and targets at $B$ including
its buyers. For a region without a held switch
use no sources and all vertices as targets.
Reserve an old minimal subhitter of all the
positive clauses. Its private purchases in
the chosen regions are put on both sides of
the cut. These are forced and are ignored
below when referring to open sources and
targets. The old private purchases separate
the sets. Obtain a minimum separator $T$ on
a linear offer by Theorem~\ref{val:main}.
In each region let $Q$ be the union of
components of $F-T$ meeting targets and let
$R=F-(T\cup Q)$. These two sets have no
edges between them. The test for $Q$ is
positive. Use membership flags of $T$ on
the full cut offer and the connectivity
lookup of Section~\ref{chain:bad} with just
those possible buyers, then a disjunction
over the targets.

\step{Pay on the cut}
Change the private purchases to
\begin{equation}\label{reg:move}
                  X'\cap F=(X\cap Q)\cup(T-K),
\end{equation}
using $K=\varnothing$ in a region without
a surviving switch. The other decisions
do not change. To verify the cost, give $K$ the
default color and all other old private components
a different color. Require the default at the
sources, exclude it at $B$, and allow no color at
a forced site. This auxiliary instance is feasible
under $X$. Use Lemma~\ref{col:restore} with $R$
the side to be restored, reversing the roles of
the two terminal sets. The cut members retained
at the default are exactly $T\cap K$. Thus
\[
       |X'\cap F|=|X\cap Q|+|T\setminus K|\le |X\cap F|.
\]
When no switch survives the only sources are
the forced sites, $R$ is empty and the same
formula holds. The cut can use large capacity at
protected positions. In a region with a surviving
switch the whole of $K$ remains, in particular
the connected set $D$.

\paragraph{Validity in the full graph.}
On a hypothetical new forbidden induced
cycle keep all private vertices of selected
regions in the raw graph and elsewhere
just the cycle positions. Split at all
exterior positions and at visits to $T$.
Every surviving vertex on $T$ lies in $K$.
Only passages through $R$ can be new.
A counted contact on one of these has
type $\tau_a$ since $R$ misses $B$. It
can be moved to $K$ using type equality
in $F+a$. At a surviving switch use any
of its contacts with $K$. For two switch
ends the passage has the same signed sum
as a walk through $K$ because $F+W$
is chordal bipartite. With a counted
contact or an end on $T$, the raw private
component already contains $K$ by its
type or by that end. Moving any switch
contact in it is valid in $F+w$. Thus
the entire cycle is replaced by a walk
on old survivors of the same signed sum.
All transformations are valid in the
larger raw graph by inclusion. The
off-cycle vertices there are safe, so
Lemma~\ref{link:eliminate} gives a
contradiction. This also handles a cycle
crossing several regions.

\subsection{A fixed graph in which prices may move}\label{reg:active}
Every site of $Q$ touching $Z$ was bought
in $X$, since all held neighbors of $Z$
were sources. Offer them by sparse support
using the positive $Q$ test and the item
guards. Let $O$ include this offer, the
entire cut offer and the private observations
for reserved clauses. Hold their statuses
in $X'$. Every component of the fixed
graph $F'=F-O$ lies entirely in $Q$ or $R$.
Only those in $Q$ need further purchases.
Call them \emph{active}. They are anticomplete to
$D$. Activate such a component by testing
$Q$ on a fixed member.

Run the construction of
Sections~\ref{raw:passage}--\ref{raw:end}
on these components, with the counted
ends $A_i\cup O_i$ and the switches of
the corresponding region. Use the full
fixed graph for the price networks, placing
the component guard on requests and
interior restrictions. Inactive components
can be left intact as in $X'$. Keep a
separate copy of a counted end for each
selected region in short-path calculations,
with its common status. Only actual private
vertices are purchased in this calculation.
For a region with no held switch the unmodified
proof of Lemma~\ref{raw:offer} applies, with the
counted ends alone. In all other selected regions
we need the following changes so that the surviving
switches do not count as additional public names.

\begin{lemma}[Two anticomplete connected sets]\label{reg:two}
In a CB graph let $D,C$ be disjoint, connected and
anticomplete. Consider vertices outside both sets
with a neighbor in each. Opposite-shore pairs of
these vertices are adjacent. On either shore all
these vertices, if any, have a common neighbor in $D$
and a common neighbor in $C$.
\end{lemma}
\begin{proof}
For two nonadjacent such vertices an induced path
of length at least three through one set, together
with a shortest path through the other set, gives
a hole. Nonadjacent ends on opposite shores would
require such a path by parity. Ends on the same
shore therefore have a common neighbor in each
set. Apply~\eqref{ib:two} in the graph restricted
to the chosen ends and one set at a time. Pairwise
intersection gives total intersection.
\end{proof}

\paragraph{The packing charges.}

In the actual survivor $D$ sees every
surviving switch and misses the active
private sites. Thus two nonadjacent switches
cannot supply a long intact path through
an active support in Corollary~\ref{arms:pair}.
For a fixed held counted end $m$ touching
$D$ the same holds between $m$ and a
switch. If $m$ belongs to $D$ it has no
active contact. In the remaining case $m$ misses
$D$. Take $m$ together
with all surviving active private components
touching it. This connected set misses $D$.
Switches reached from it have, per shore,
a common neighbor in $D$.

In a chordal bipartite graph we may prescribe
any vertex $g$ last on its shore in
\eqref{arms:rule}, with $N(g)$ a suffix on
the other shore. Use Section~\ref{ib:beta}
on that other shore with the indicated
suffix and order the suffix itself recursively.
Put the remaining shore in the stated
lexicographic order except for $g$ placed
last. For a new instance of~\eqref{arms:rule}
with $g$ the later column, the earlier row sees
$g$ and so the later row must also see it by the
suffix. If the suffix is full, any $\beta$-order
on the row shore works. Therefore in the two orders
toward the two possible common neighbors
the switch end has no first increase into
the active private part. Indeed for each shore
Lemma~\ref{reg:two} gives one $g\in D$ adjacent to
all the relevant switches on that shore. No active
private site sees $g$. They are therefore earlier
than the switches in that order. The increase is
at $m$, at most once per order in the
packing. The ordinary counted pairs use
the old charge. Similarly at a held hub
use its surviving private component with
its entering rows in the argument of
Lemma~\ref{raw:triggers}. Switches reaching
that component have a common neighbor
on each side in $D$. In the two respective
orders they follow all private positions
of their shore in that component. The
last-neighbor argument therefore charges
at most two further occurrences per hub.
These orders are needed only in the counts.
Thus in the packing there are at most two new
charges per counted end, and in the region selection
at most two new charges per held hub. Summed over
the selected regions these are $O_\epsilon(t+b_t)$,
regardless of the number of switches.

\paragraph{Reading short contacts.}
Between counted ends and for their routes
to hubs use the original bounded-distance
tests. For a hub in an active private part
and a held switch $w$ use a public order
toward $r$ in the known graph $F+W$,
with pendant leaves included when needed.
Write $h$ for the hub. A shortest old $h,w$
path with interior in the active private graph
can be
extended by a shortest path from $w$ to $r$
in $D+w$. The concatenation is induced
since the private prefix misses $D$.
Thus all two-step comparisons increase
towards $w$, by the last position at $r$.
At each of the first four steps one may
choose the last surviving private neighbor
in the order, without knowing the desired
switch. Each choice remains valid by
\eqref{arms:rule} and the comparison
toward the far end. More explicitly set $v_0=h$
and, while defined, take
\[
     v_{j+1}=\max\{x\in N(v_j):
          x\text{ is a surviving private site of }F'\},
                  \qquad 0\le j<4.
\]
Use the order on the opposite shore in each maximum.
The first $v_j$ adjacent to $w$ gives distance $j+1$.
If a route of length at most five exists, each
replacement up to its last private position still
has the next increase on the path extended to $r$.
It therefore gives the same length and the same
contact type in $F'+w$. If the walk repeats a vertex
before any contact to $w$, the walk need not be used
as a shortest witness. Any contact on it would give
a route at most that long, for which the preceding
argument finds a first contact already at the
shortest distance. Four successive
first-choice operations over the possible
hubs give the step indicators. These
ordinary flags also give both signs of
the resulting short answer. The possible
orders at each region use the bounded
root menus of Section~\ref{reg:root}.

\paragraph{Passages with no hub.}
A passage between switches can use the old
walk through $K$. For a counted $m$ and
a switch $w$ the only additional case is
a possible two-step passage. Take a first
actual contact from $m$ to $Z$ in the
original $F$, with an empty alternative.
If one exists it lies in $K$. Combine
that contact with a fixed private path
to a raw contact of $w$ in the component
of $r$. Such a contact exists since $w$
sees $K$. The resulting sum in $F+m+w$
equals that of an actual old walk via
$K$, by the chordal bipartiteness of
$F+w$. This works also for $m\in O$,
allowing a walk to revisit $m$. For each potential common neighbor $x$
compare the signed walk $m,x,w$ with the fixed
reference walk in the same quotient. If the two
differ require a hit at $x$, using the ordinary
guard of the selected contact and endpoints. These hits hold in $X'$.

If $m$ has no contact to $Z$, it misses
$D$. When in $D$ it has no active neighbor.
Otherwise its surviving active private
common-neighbor sets with held switches
are nested. They all use switches on one
shore in the survivor. The nonempty ones
have a common switch neighbor in $D$
by the connected-set observation above.
Two exclusive common neighbors would
therefore give a six-cycle through that
neighbor, the two switches and $m$.
Use Lemma~\ref{ori:protect} on all of
$F'$ with one prefix list per counted end
of these actual common neighbors. If any
sampled common neighbor exists, even an
inactive one, it gives an old two-step
representative by a square or equality.
For missed pairs offer all the active
raw common neighbors by sparse support.
They are among the missed prefixes and
the old buyers. Observe their statuses.
Only the absence of a sampled common
neighbor in the known graph and positive
ordinary activations are used.

\paragraph{Lifting the second movement.}
All required estimates now refer to the
total number of counted ends over the
selected regions, the structural offers
and the sum of actual private payments.
Apply the two-entrance argument and
Lemma~\ref{arms:price} on the disjoint
union, respecting $O$ and all further
observations. Each modified private
passage has an old walk of the same
signed sum, by the preceding paragraphs
and Section~\ref{raw:end}. In the proof
of validity keep the whole $F_i$ in
each selected region and only the
remaining rim vertices elsewhere.
The earlier private equalities hold
there by inclusion. All off-rim vertices
are safe. Thus the lift by
Lemma~\ref{link:eliminate} is global,
even when several regions meet the
same counted ends. The protected set
$D$ of the argument has been left
intact since active components miss it
and all other decisions were retained.
Consequently the new private survivor
still has a component at $r$ seeing
every old surviving switch.
\section{Returning switches without losing a connection}
\label{reg:restore}

The computation so far kept every decision on
the switches. The number of switches can be
much larger than $k+|A|+b_t$. We show how
to retain a small number of their old payments.

\subsection{Reading all contacts to one component}\label{reg:projection}
\begin{lemma}[An incidence obtained from paths]\label{reg:incidence}
Consider a chordal bipartite graph $J$
with disjoint independent sets $L,W$ and
a set $D$ outside them. In the bipartite
incidence between $L,W$ put an edge for a
path with interior in $D$, including a direct
edge. The incidence is chordal bipartite.
\end{lemma}
\begin{proof}
Suppose it has an induced cycle of
length $a\ge6$. Assign its vertices circular
coordinates $0,\ldots,a-1$. Keep these
vertices in $J$ and the components of $J[D]$
meeting both kinds of vertices on the cycle.
Each such component supplies a complete
bipartite graph among its cycle neighbors.
Consequently those neighbors fit in three
consecutive positions, supplying one edge
or two successive edges. Give every vertex
of that component a middle coordinate,
using either end for a single edge.

Every edge of the resulting induced graph
has signed step $0,1$ or $-1$ around the
circle. This includes edges among endpoints
by independence within either type. Every
forward cycle edge has a walk of signed sum
one, so the whole closed walk has sum $a$.
Every square has sum zero since it has
absolute sum at most four and is a multiple
of $a$. Chord splitting and cancellation
therefore give a contradiction.
\end{proof}

In a selected region let $L$ be the offered
private permissions after the second movement,
including all possible roots. For any
purchase $Y\subseteq L$ we can read on a
covering branch, for every switch $w$,
both answers to
\begin{equation}\label{reg:query}
       \text{does $w$ have a neighbor in the
       component of $r$ in $F-Y$?}
\end{equation}
Use the empty component for an absent $r$.
Write $c_x$ for the indicator of a surviving
connection from $r$ to $x\in L$. If $D_w$
consists of the members of $L$ reachable from
$w$ with interior in $F-L$, the answer is
\[
                      \bigvee_{x\in D_w}c_x .
\]
We implement this possibly long disjunction by
a linear number of first choices over all switches.
Read the status and connection to $r$ of each
$x\in L$ by Section~\ref{chain:bad} with
just those possible buyers. Partition both
$L,W$ by shore in $F+W$. For each of the
four pairs use the incidence of Lemma~\ref{reg:incidence}
on paths with interior in $F-L$. Its sets
of neighbors on the $L$ side are partitioned
into at most $|L|$ inclusion chains by
assigning each nonempty set to its first
position in a $\beta$-order. On each chain
take the first available member in a prefix
order, with a sentinel if absent. Availability
means connection to $r$ in the surviving
graph, including survival. As before one-hot
winner flags give both answers for every
prefix on that chain, using linear total
offers. There are two possible opposite
classes to test per switch. The result
is exact by taking the first member of
$L$ on a path from $w$ to $r$, or concatenating
the two witnessed paths. The same calculation
uses a linear number of controls in total
over the selected regions.

\subsection{An arc of a minimum-weight hole}\label{reg:arcs}
\begin{lemma}[One arc in a region]\label{reg:arc}
Give the vertices of a bipartite graph weights zero or
one. Let $C$ be a hole of minimum weight, of weight
at least seven. If $R$ is a connected set of weight
zero with no off-cycle member adjacent to the entire
opposite shore of $C$, then $C\cap N[R]$ lies in an
arc of weight at most two.
\end{lemma}
\begin{proof}
Use the weight-one sites as the exterior positions in
Lemma~\ref{bare:gap}, the case $D=0$ of
Lemma~\ref{orb:arc}. The arc there
has length at most one, counting its two ends by
halves. Restoring full endpoint weights adds at
most one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{reg:many}]
In each selected region keep all switch
payments when there was no surviving
switch. In the other selected regions
use the private domain and purchases
obtained above and reserve every switch
failing~\eqref{reg:query}. Each was bought
in the old solution, since the component
of $r$ still sees every old surviving
switch. Their union has size at most $k$,
so the ordinary support lemma applies.

Keep the actual private purchases in the
selected regions, the decisions on $A$,
the reserved switch purchases and the
initial subhitter of the positive clauses.
Mark both copies of $A$ and of the selected
regions' private offers. In those regions
make every private vertex outside its offer
permanent. Apply the eligible-position version
of Lemma~\ref{window:reserve} at $d=6$
to the current feasible solution, adding
just its purchases on that offer to the
ones already retained. This takes only
a subset of the feasible payments.

If there is a hole left in the open double
cover, minimize its number of occurrences
of selected-region switches, giving only
these positions weight one. Every hole
uses a mark since $G-A$ was chordal
bipartite. If its weight is at most six,
each open gap in a selected region contains
at most six eligible positions, all
of them switches. Otherwise the component
of $r$ in each selected private survivor
lifts to at most two connected weight-zero
sets in the cover. No off-cycle member
can cap the hole, since every private
vertex has a safe link in the original
graph. All switches now surviving in this
region see the root component. Thus
Lemma~\ref{reg:arc} bounds the number of
switch positions of this region on the
hole by $2\cdot2=4$, independently of how
many other regions are visited. The arc estimate
uses the zero-weight private root component,
not the switches themselves.

A gap stays within one region since $A$
is marked. In an unselected region it has
length at most one by Section~\ref{reg:select}.
Thus this very hole was among those hit by
the reservation, a contradiction. The
actual names on the combined offers are
tested by Theorem~\ref{ib:main}. Take
the minimum among the answers on the
offers when an optimum has the promise.
All calls involving many regions use their
disjoint union with the aggregate budget.
The total scale is $t+b_t$, as required.
\end{proof}

\closingpiece{260pt}

\begin{corollary}[Protected witnesses in separate regions]\label{reg:protected}
In Theorem~\ref{reg:many} one can dispense with
the assumption that $G-A$
is already chordal bipartite when in each
region there is a connected set of protected
safe sites seeing every unsafe site of the
region, or there is no unsafe site. The
same time bound applies.
\end{corollary}
\begin{proof}
Start with the indicated protected sets,
rejecting if they already contain an
obstruction. Insert the other vertices.
In each prefix include the previous repair
and the new vertex as additional counted
positions in their own regions. Always
select the at most $k+1$ regions meeting
these positions, and apply the original
region tests to the others. In each
selected region the remaining uncounted
vertices give a chordal bipartite graph.
Use as switches the remaining sites that were
unsafe in the original graph. Safety of the
others persists on restriction. The
protected set has not been bought or designated
as a new counted name, and supplies
the required component. The extra positions
are local to their own regions and contribute
at most $k+1$ more incidences and marks.
The original bound using the largest
$t$ region boundaries is unchanged up to
a constant factor. Every final hole meets
a mark since it must use $A$ or an additional
counted name. The same proof applies at
each prefix.
\end{proof}
\clearpage
\unit{orbits}{Symmetry and Strongly Chordal Vertex Deletion}
In the incidence graph of closed neighborhoods, an automorphism
interchanges the two copies of each vertex. We exploit this
symmetry to charge once for both copies in the kernel.
Section~\ref{chap:tinterval} gives the subexponential algorithm.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
 \foreach \y/\i in {.58/1,-.58/2}{
   \draw[dim,thick] (0,0)--(3,\y) (7,\y)--(10,0);
   \foreach \z in {-.58,.58}{\draw[dim,thick] (3,\y)--(7,\z);}}
 \node[draw=ink,thick,circle,fill=white,minimum size=6mm] at (0,0) {$s$};
 \node[draw=ink,thick,circle,fill=white,minimum size=6mm] at (10,0) {$t$};
 \foreach \y/\i in {.58/1,-.58/2}{
  \node[draw=citered,thick,circle,fill=white,inner sep=2pt,minimum size=6.8mm] at (3,\y) {$a_{\i}$};
  \node[draw=linkblue,thick,circle,fill=white,inner sep=2pt,minimum size=6.8mm] at (7,\y) {$b_{\i}$};}
 \draw[linkblue,rounded corners=9pt,densely dashed,thick] (6.51,-1.06) rectangle (7.49,1.06);
 \node[text=citered] at (3,1.40) {Two fixed vertices};
 \node[text=linkblue] at (7,1.40) {One orbit of size two};
 \node at (3,-1.42) {Cost $2$};
 \node at (7,-1.42) {Cost $1$};
\end{tikzpicture}
\caption{Equal-size separators can have different prices.
The only nontrivial permutation swaps $b_1$ and $b_2$.
Deleting one orbit separates $s$ and $t$.}
\label{fig:two-orbits}
\end{figure}

\section{Two kernel theorems}\label{orbp:1}\hypertarget{orbch1}{}
\subsection{Results}

A graph is \emph{chordal bipartite} (CB) if it is bipartite
and has no induced cycle of length at least six. In a
bipartite graph we call such a cycle a \emph{hole}.

\begin{theorem}[Strongly chordal deletion]\label{orb:strong}
Strongly Chordal Vertex Deletion on arbitrary finite simple
graphs admits a deterministic polynomial kernel in the
number $k$ of vertices to be deleted. It returns one unweighted
instance of the same problem. The output budget may grow
polynomially in $k+1$.
\end{theorem}

Let a group $\Gamma$ act by automorphisms on a bipartite
graph $H$. A set is \emph{invariant} if it is a union of
orbits. Write $\Gamma v$ for a vertex orbit and
$\Gamma S=\bigcup_{v\in S}\Gamma v$ for the closure of a
set $S$. Our second problem asks whether we can make $H$
chordal bipartite by removing at most $k$ vertex orbits.
The input lists generators of the group. Put
$d=\max_v|\Gamma v|$, taking $d=1$ for the empty graph.

\begin{theorem}[Deletion by orbits]\label{orb:orbits}
In deterministic polynomial time one can find a set of
$(k+d+1)^{O(1)}$ candidate orbits containing an optimum
whenever one costs at most $k$, or correctly reject.
The problem also admits a polynomial compression and a
polynomial kernel with $(k+d+1)^{O(1)}$ bits.
\end{theorem}

The candidate set uses the original budget. The final
encoding need not preserve it. Neither the order of the
generators nor the group order is bounded, and the action
need not be free. For general bounded orbits the single-
and subexponential search questions remain open here.
Corollary~\ref{tu:both} gives subexponential search for
the particular two-copy graphs arising from chordal
bipartite and strongly chordal deletion.

\paragraph{Reduction to the orbit problem.}
For Theorem~\ref{orb:strong} give each vertex $v$ a row $v_L$
and a column $v_R$, with
\[
                 u_Lv_R\in E(H)
             \quad\Longleftrightarrow\quad
                 u=v\ \text{or}\ uv\in E(G).
\]
By Farber's theorem~\cite{ex:Farber}, $G$ is strongly chordal
exactly when its closed-neighborhood matrix is totally
balanced. A cycle submatrix corresponds to a hole in $H$,
so this is equivalent to $H$ being CB. See also Brandst\"adt
and Dragan~\cite[Theorem~29.32]{structured}.
Symmetry makes the simultaneous swap of the two shores an
automorphism with orbits $\{v_L,v_R\}$. Deleting the orbits
of $X$ gives precisely the same construction on $G-X$.
Section~\ref{orb:out} will return the compressed instance
to the original target.

\paragraph{Two positions can cost one or two.}
Take the three-sun with central clique $a,b,c$ and
independent vertices $x,y,z$ adjacent to the pairs
$ab,bc,ca$, respectively. The incidence has a hole on
$x_L,y_L,z_L,a_R,b_R,c_R$ and a disjoint mirror hole.
The unpaired minimum has size two. Indeed, after deleting
$a_L,b_R$, remove the rows in order $x_L,y_L,b_L,c_L,z_L$.
At each step the columns incident with the current row
have nested traces on the remaining rows, excluding any
hole by its earliest row. This minimum uses two orbits,
whereas deleting $a$ alone suffices in $G$ (remove the
simplicial leaves $x,z$ and then the remaining triangle).
In general closing an arbitrary $2k$-position solution
under the swap might charge $2k$ original vertices.

\subsection{The reduction in three steps}\label{orb:algorithm}

Handle $k=0$ by recognition and accept if the budget
covers all orbits. Otherwise put $b=\min\{dk,|V(H)|\}$.
Throughout this argument $k$ counts orbits and $b$
bounds the number of positions removed. Only the latter
bound is needed to recognize which connections must
be preserved.

\paragraph{1. Specify the connections.}
Section~\ref{orbp:2} marks a set $M$ of polynomial size
and constructs necessary positive clauses of bounded width
on $M$. Close $M$ under the group. After any through-budget
purchase hitting the clauses, the graph on all positions
outside $M$ together with any at most $240$ surviving marks
is CB. This holds even with all private purchases restored.

Extend $M$ to an invariant named set $T$ by
Section~\ref{orb:wit}. Within an original connected
component, a filter omits on either shore the common
neighbors of one or two named generators on the other
shore, or omits nothing there. It is active when its
generators survive. In the surviving graph after filtering,
form the \emph{torso} on the remaining names. Join two
names if they are adjacent or joined by a path with
unnamed interior. We call each such connection a
\emph{transit}. Lemma~\ref{orb:torso} reduces recognition
to excluding induced cycles of length at least five in
all the active torsos.

\paragraph{2. Charge one unit per orbit.}
Group the connected components of the \emph{input} into
orbits. Ignore components missing $T$, since they lie
in the CB graph $H-M$. For each remaining component orbit
choose one representative $C$ and take its setwise
stabilizer $\Gamma_C$. For $v\in C$,
\[
                       (\Gamma v)\cap C=\Gamma_C v .
\]
Indeed an automorphism sending $v$ to a vertex of $C$ must
send the entire component to $C$. Thus an invariant choice
on $C$ extends to all its translates at the cost of the
number of local orbits selected, paid once. The group
$\Gamma_C$ respects the pair of shores since a connected
bipartite graph has unique shores up to interchange.
Singletons need no private calculation.

Use the already computed exterior $T\cap C$ and clauses
on this component. Apply the proof of Lemma~\ref{orb:pool}
from the choice of queries onward, taking the action of
$\Gamma_C$ and weights $1/|\Gamma_C v|$.
No new preparation is needed. For each possible global
solution the local reference is invariant under this group.
Its restriction to $C$ costs at most $k$, and the same
$240$-mark property applies inside $C$. In particular
the query answer for any two names in $C$ depends only
on purchases in this component.

\paragraph{3. Assemble the candidates.}
Let $P_C$ be the private candidates for the representative
$C$. Use
\[
                   P^\star=T\cup\bigcup_C\Gamma P_C ,
\]
where the union ranges over representatives meeting $T$.
There are at most $|T|$ such representatives. Closing their
candidate sets under the action increases the count by at
most $d$. The stabilizers and the maps between components
are obtained by the generator traversal in
Section~\ref{orb:calc}, here on the list of components.

Take the local replacement on each representative and
transport it to all other components of its orbit. Two
transport maps differ by an element of $\Gamma_C$ at the
source, so the resulting purchase is well defined. The
identity $(\Gamma v)\cap C=\Gamma_Cv$ shows that the
global orbit price is the sum of the representative
prices. Components missing $T$ require no purchases.
This gives the candidate assertion of
Theorem~\ref{orb:orbits}.

\subsection{A kernel in the requested problem}\label{orb:out}
Promote all of \(P^\star\) to torso names, keeping the same filters and
guards. Store the raw torso on these positions separately for each filter.
Purchases are now confined to named positions. For such a purchase, forming
the torso after removing its names is identical to deleting its names from
the stored torso. This is because the unnamed interior of a transit is
untouched. The promotion conclusion in \hyperlink{orbch2}{the preparation
proof} is important. The enlarged torso need not have the same edges as an
induced subgraph of the graph on the original names.

Record the orbit partition of the new names, the capped budget, the original
clauses, guard sets and these adjacency matrices. All names can be reindexed
by consecutive integers. The bit length depends polynomially on \(k+d+1\),
including the cost of all indices. We need not store the group. A bit per
recorded orbit and one cardinality counter suffice for the purchases.

For an explicit Boolean encoding of an active torso, enumerate induced paths
of three edges \(a,x,y,b'\) there. When the four sites and the guards stay,
require \(a,b'\) disconnected after omitting \(x,y\) and all their neighbors
except the ends, in addition to the actual purchases. A shortest remaining
path together with the frame gives an induced cycle of length at least five.
Its ends are nonadjacent. Conversely every such induced cycle gives this
frame and path. Implement disconnection with one side bit for each vertex in
the fixed bypass graph, requiring opposite end bits and equal bits on every
edge whose ends both survive. Use separate bits for the different frames.
Equate all purchases of the same orbit by using the same bit. This is an
exact polynomial-size Boolean calculation. Convert it by ordinary gate
clauses to 3-CNF, padding short clauses by repetition. Handle an empty
contradictory clause directly.

For clarity, for \(p\) variables and \(q\) three-literal clauses, use one
edge of opposite literals per variable and a triangle of distinct occurrence
vertices per clause. Join each occurrence to its matching literal vertex. The
resulting Vertex Cover instance has budget \(p+2q\). Every assignment buys
its true literal at each variable and leaves one true occurrence unbought in
each triangle, provided the formula is satisfied. Conversely an affordable
cover has these prescribed counts and each unbought occurrence forces its
matching literal bought. Thus satisfaction and cover feasibility agree.

\begin{itemize}
\item To output Strongly Chordal Vertex Deletion, make the original cover
vertices independent. For each edge of the cover instance introduce two new
private vertices, each adjacent just to the two corresponding originals. This
is an induced four-cycle. Keep the cover budget. A vertex cover leaves a
forest of stars and isolated sites, which is strongly chordal. Every strong
deletion has to hit each designated four-cycle, since strongly chordal graphs
are chordal. For each edge whose two originals escaped, use one of its
distinct purchased private vertices to buy an original end instead. This
gives a vertex cover at no higher price.
\item To output orbit CB deletion, use two internally disjoint paths of
lengths two and four between the two original endpoints for each edge
instead, with no direct edge and with completely private interiors. All
originals are on one shore. Take the identity action. The six-cycle of each
edge forces the same charge, and deleting a cover leaves a forest. Thus the
output is an instance of the orbit problem with maximum orbit size one.
\end{itemize}
Both transformations have polynomial size. Together with the
candidate construction, they prove Theorems~\ref{orb:strong}
and~\ref{orb:orbits}. If the parameter is required to include a specified
bound \(d\ge1\), the identity group still satisfies it. Trivial yes and no
outputs can use a singleton and a forbidden cycle, respectively, at budget
zero.

\paragraph{Where symmetry matters.}
Section~\ref{orbp:2} prepares the torso tests before any
purchases are specified. Section~\ref{orbp:3} minimizes the
cost of a whole orbit of separators, including the case of
a signature with no fixed generating separator. In
Section~\ref{orbp:4} the regions can overlap. There we trim
by stabilizer orbits and transport a witness of necessity
to the required copy. Together these arguments control the
number of original names bought in Section~\ref{orb:algorithm}.

\begin{corollary}[Keeping a prescribed set of orbit decisions]\label{orb:trace}
In Theorem~\ref{orb:orbits} let $D$ be a set of designated
orbits. Allow arbitrary protection of orbits. In polynomial
time one can construct a record of size
$(k+d+|D|+1)^{O(1)}$ with the following property. For every
$A\subseteq D$ simultaneously, the minimum price through $k$
of a repair whose trace on $D$ is $A$ is the same on the
record and on the input. The record can test any proposed
purchase on its retained orbits in polynomial time.
\end{corollary}
\begin{proof}
Omit protected decisions from $D$, pinning their bits to zero.
Cap $k$ by the number of buyable orbits. At $k=0$ use recognition.
For protection replace each position $v$ of a protected orbit
by $k+1$ independent copies, expanding each incident edge to
all available copies. Act by $\gamma(v,i)=(\gamma v,i)$ on
these copies, so each new orbit has size at most $d$.
An affordable choice leaves at least one copy at every such
position. A hole of length at least six uses at most one
of a set of false twins, since the two neighbors of two
twins on the cycle would form a four-cycle with them.
Thus every partial purchase in these classes can be undone.
In the record require all their positions to stay.

Use the construction of Section~\ref{orb:algorithm} without
the shortcut that accepts when all orbits are affordable.
In Section~\ref{orbp:2} enlarge $M$ before computing the
named witnesses, by adding every position in every orbit
of $D$. This adds at most $d|D|$ positions. For a set of
at most $240$ surviving marks of the enlarged $M$, each
new mark was already present in the former raw private
graph, so the required chordal bipartite test follows by
restriction. The original clauses remain in force.

The resulting named set $T$ contains the added positions.
The exchange in steps~2 and~3 of
Section~\ref{orb:algorithm}
fixes $T$ and does not increase the price, for any
through-budget reference. If it purchases some protected
copies, undo these purchases. The unbought protected
positions need no candidate name. Conversely the record
of Section~\ref{orb:out} checks the actual deletion on
the expanded graph, which projects to the original one.
The directions give the claimed price equality. All bounds
in the construction are polynomial in the enlarged marking
size, $k$ and $d$. If the construction rejects, use a
constant rejecting record.
\end{proof}

For instance we may add positive clauses of fixed width on
arbitrary orbit purchases. Use Lemma~\ref{ori:screenkernel}'s
saturated-subset argument at budget $k$ to retain a polynomial
subfamily with exactly the same hitters through $k$. Designate
all its names and test the retained clauses on the record.
This also permits fixed-arity Boolean tests on the designated
decisions, with repeated constraints removed. The last step
of Section~\ref{orb:out} returns a polynomial kernel by
encoding this polynomial-size predicate.

\begin{corollary}[Direct search on a group orbit pool]\label{orb:search}
For the group action in Theorem~\ref{orb:orbits}
we can find a minimum orbit purchase through $k$
in deterministic time
\[
                     2^{O(k\log(k+d+2))}N^{O(1)}.
\]
This permits protection and bounded positive hits.
For fixed-arity Boolean conditions on a designated
set $D$, replace the logarithm by
$\log(k+d+|D|+2)$.
\end{corollary}
\begin{proof}
Use Corollary~\ref{orb:trace}, including the designated
choices from the reduced positive hits. There are
$(k+d+|D|+2)^{O(1)}$ candidate orbits. Enumerate
subsets of at most $k$ of them and test the original
incidence with its conditions. Each affordable trace
retains its minimum. The enumeration uses the original
budget, before the return of Section~\ref{orb:out}.
\end{proof}

For the action swapping the two copies of a vertex,
Corollary~\ref{tu:elementary} gives $2^{O(k)}N^{O(1)}$
search by a different list construction, and
Corollary~\ref{tu:both} gives $\rateK$ with the numerical
verification. Neither argument applies to arbitrary
prescribed pairs. Even on a bipartite input those pairs
give $\mathsf{W[1]}$-hardness by
Corollary~\ref{ex:cor:paired-cb-hardness}. The symmetry
here concerns the whole graph and supplies the stabilizer
and the common orbit price used above.

\paragraph{The budget in the two applications.}
In the open double cover the same component analysis is
unnecessary, since the simultaneous swap interchanges the
two shores globally. Theorem~\ref{cbkernel:thm:main}
uses Lemma~\ref{orb:pool} directly. The stronger return
in Theorem~\ref{bp:budget} then replaces the protected
graph. This explains why the output budget can stay at
most $k$ for chordal bipartite deletion, while the return
through the Boolean record for strongly chordal deletion
may raise it.

\section{Strong chordality at the price of a packing}\label{sunwin:sec}

Theorem~\ref{orb:strong} gives a kernel in $k$ alone.
We give a separate way to find a list, with an additional
parameter. It measures the number of separate places at which a
long sun can escape the chordal test.

Identify vertices with equal closed neighborhoods, keeping one
representative of each class. Write $J$ for the resulting graph.
Let $B(J)$ have a row and a column per vertex, a row being adjacent
to the columns of its closed neighborhood. Strong chordality is
equivalent both to chordality with no induced complete sun and
to chordal bipartiteness of $B(J)$~\cite{ex:Farber}.
These tests give different information when we try to move a
deletion.

Call a column a possible center if the rows adjacent to it,
together with the other columns, induce a graph containing a
hole of length at least six. This is a polynomial-time test.
Every center of a complete sun is possible. The independent
vertices as rows and the centers as columns induce a hole.
Each center row sees all its columns, and reflection gives the
column test.

For fixed $d\ge2$ take sequences of distinct names
\[
                  c_0,u_0,c_1,u_1,\ldots,u_{d-1},c_d
\]
in $J$. Require that the centers $c_i$ be a clique of possible
centers, that the $u_i$ be independent, and that each $u_i$ see
precisely $c_i,c_{i+1}$ among these centers. Require also that
the corresponding columns and rows form a consecutive segment
of a hole in $B(J)$. Call such a sequence a \emph{window} and
write $s_d$ for the maximum number of windows disjoint in names.
One can enumerate all windows in polynomial time for fixed $d$.
For the last test remove the interior of the segment and its
neighbors except the endpoints. A shortest return path completes
an induced cycle, and any completing hole supplies a return.

\begin{theorem}[A list from sun windows]\label{sunwin:main}
On ordinary graphs, Strongly Chordal Vertex Deletion admits
deterministic linear lists at each fixed rate in $k+s_d+1$,
without a supplied repair or a fast numerical algorithm.
Decision, minimization through $k$ and recovery take
$2^{o(k+s_d)}N^{O_d(1)}$ time.
\end{theorem}
\begin{proof}
In $B(G)$ the copies of a true-twin class on the same shore
are independent twins. An induced cycle of length at least six
cannot contain two such twins on one shore. Hence strong
chordality depends only on the nonempty classes. Every minimum
deletes entire classes. Let $X$ be one such minimum of size at
most $k$ and $X_0$ the corresponding set of at most $k$ names
of $J$.

Take a maximal disjoint family of windows. Its union $A$ has
size at most $(2d+1)s_d$ and meets every window. Mark both copies
of $A$ in $B(J)$. A complete sun with more than $d$ centers
gives a hole with at least one mark and gaps of at most $2d+1$
unmarked positions. Indeed a run of $2d+2$ unmarked positions
would contain a whole window starting at a center. Shorter
suns have bounded size. Apply Lemma~\ref{window:reserve}
with gap $2d+1$ and both copies charged to their common owner.
Since $B(J)-X_0$ is chordal bipartite, one offered list $L$
has the property that $X_0\cap L$ already hits every complete
sun of $J$.

An offered class can be much larger than the budget. To observe
the required original vertices, choose a large constant $D$.
Include all vertices of offered classes of size at most $D$.
Among the remaining offered classes guess at most $k/D$ that are
fully bought, discarding guesses of total size above $k$.
This adds at most $k$ names. If $|L|\le C(k+s_d+1)$, the
logarithm of the number of guesses is at most
\[
 O\left((k+s_d+1)\frac{\log((C+1)(D+1))}{D}
                       +\log(k+s_d+2)\right).
\]
Choose $D$ after $C$. On one branch the observed set includes
every original vertex of each class in $X_0\cap L$.

Use Theorem~\ref{ws:lists} on the original graph for
ordinary chordal deletion, with this entire set of
observations. Its parameter is linear in $k+s_d+1$
after the earlier constants have been chosen. This is
the last list construction. No chordal decision procedure
is needed to initialize it.

Thus one list contains a chordal repair $Y$ no more expensive
than $X$ that keeps the observed purchases. The nonempty classes after
$Y$ induce a chordal subgraph of $J-(X_0\cap L)$, which has
no complete sun. Restoring twin multiplicities preserves strong
chordality. This proves coverage. To check a proposed list use
Theorem~\ref{ib:main} on the full $B(G)$,
tying each pair of copies to one decision.
The verifier has twice the list size as an upper bound on the
number of eligible positions, and counts each name once.
Apply the rate composition of Section~\ref{chap:guide}.
\end{proof}

\closingpiece{265pt}

\paragraph{When the packing argument suffices.}
Compute the set $C$ of possible centers once, in the original
true-twin quotient $J$. Suppose some $D\subseteq V(J)$ satisfies
\[
          |D|=O(k+1),\qquad \omega(J[C\setminus D])\le d .
\]
Each original window contains a clique of $d+1$ members of $C$,
so it meets $D$. Disjoint windows use distinct members of $D$.
Thus $s_d\le |D|$ and Theorem~\ref{sunwin:main} gives the
subexponential bound in $k$ alone.

Recomputing $C$ in $J-D$ would invalidate this argument.
An $n$-sun contains at least $\lfloor n/(d+1)\rfloor$ disjoint
windows by taking disjoint consecutive groups of $d+1$ centers
with their intervening independent vertices. Deleting one
independent vertex breaks the sun. Indeed the remaining graph
is split and the surviving degree-two vertices encode a path
on the clique, so they cannot form another sun. The resulting
strongly chordal graph has no possible centers, although
the original packing was arbitrarily large.

The unrestricted bound follows
from Corollary~\ref{tu:both} by the other construction.
\clearpage
\unit{distance}{Distance-hereditary graphs}
\section{When every induced path is a shortest path}
\label{dh:setup}

A graph is distance-hereditary if every connected
induced subgraph preserves all distances between
its vertices. Equivalently every induced path
is a geodesic. By Bandelt and Mulder the forbidden
induced subgraphs are the house, gem, domino
and cycles of length at least five
\cite[Theorem~2.1]{prior:dh}. Two tools that
we have already used will reappear here. We
locate parts of the graph by piercing subtrees
and we check an order on the eventual domain.
The trees here describe the splits of a
distance-hereditary graph. The final order will
be a perfect elimination order in a different
graph, the square of the surviving torso.

\begin{theorem}[Distance-hereditary deletion]\label{dh:main}
\prob{Distance-Hereditary Vertex Deletion} admits
deterministic $\rateK$ search on arbitrary graphs.
\end{theorem}

For comparison, the single-exponential algorithm
of Eiben, Ganian and Kwon~\cite{ex:EibenEtAl} and
the polynomial kernel of Kim and Kwon~\cite{prior:dh}
are prior results. Our argument also yields a
record of the minimum price at every prescribed
trace, including for positive prices and protection
(Theorem~\ref{dh:record}). This extra property uses
both sizes of the following construction.

\begin{lemma}[Agreements on a modulator]\label{dh:offer}
Suppose $G-A$ is distance-hereditary and
$m=|A|$. Put $t=k+m+1$. At each fixed rate
in $t$ we can deterministically offer linear
lists of original vertices. For every deletion
$X$ of size at most $k$ into the class, one
list contains a deletion of no greater size
agreeing with $X$ on $A$. In deterministic
polynomial time we can also give a single set
of size $t^{O(1)}$ with this guarantee.
\end{lemma}
We call a family of sites \emph{small} if it has
size $O_\epsilon(t)$ for the linear lists or
$t^{O(1)}$ for the single polynomial set. The
following three tasks will occupy the proof.
\begin{enumerate}
\item In the split trees of $G-A$, mark a small
number of positions so that each remaining part
has at most two different nonempty neighborhoods
of surviving vertices of $A$.
\item Compute a table of local prices in each of
a small number of parts. All other parts will be
represented by single vertices on the surviving
choice of $A$.
\item Identify the representative vertices that
have to be bought. Lemma~\ref{dh:radius} supplies
this last step using only distances in the
survivor. The proof needs no decomposition
of the unknown survivor as input.
\end{enumerate}

\subsection{Directions at a split}\label{dh:tree}
We use the canonical split decomposition in
\cite[Section~2, Theorems~2.3--2.5]{prior:dh}.
In the leaf convention each connected component
is a tree with the vertices as leaves. A node
of degree at least three is a clique or a
star on its incident directions. A turn at
a clique is always permitted. At a star it
must use the center direction. Two leaves are
adjacent exactly when all turns on their route
are permitted. Trees on one or two leaves
are immediate. In the canonical representation
there are no adjacent cliques or two stars
joined at a center and a noncenter direction.
Such neighboring nodes can be merged when
reducing a representation. A merge leaves the
type of each remaining incidence unchanged.
We can also use a ternary representation by
reversing such merges. At every tree edge
the graph edges across the cut form a complete
join between the sets reaching the edge by
permitted turns. Each of the two reaching
sets is nonempty. The resulting graph is
connected because each direction has a
reaching leaf and the graph on the directions
is connected. Equivalently one can build the
ternary representation from pendant and twin
additions. At a pair of leaves of a common
terminal node they are twins if the node
is a clique or the center points toward
the remainder, and one is pendant otherwise.
Removing a leaf of the indicated kind and
suppressing the degree-two node gives the
reverse construction.

\paragraph{Barriers on a route.}
A \emph{barrier} on a tree route is a star where
the route uses two noncenter directions. Write $S_z$
for all leaves reached by starting in the center
direction of star $z$ and making only permitted turns.

\begin{lemma}[Paths in the split tree]\label{dh:barriers}
For distinct leaves $a,b$ of one tree let
$z_1,\ldots,z_j$ be the barriers in order on their
route. All induced $a,b$ paths in the represented
graph, and only these, have the form
\begin{equation}\label{dh:path}
               a,s_1,\ldots,s_j,b,\qquad s_i\in S_{z_i}.
\end{equation}
In particular the distance is $j+1$.
\end{lemma}
\begin{proof}
The side branches used in~\eqref{dh:path} are disjoint.
Consecutive positions see one another by the turn rule.
Any nonconsecutive pair has an intervening barrier.
With just one barrier $z$ the set of common neighbors
is exactly $S_z$. Every other leaf has a route
to one of the ends still blocked at $z$, or cannot
reach $z$ by permitted turns.

To see that every induced path is obtained,
root the graph at $a$ and use distance layers.
Vertices at level $i$ connected through
levels at least $i$ have identical neighbors
at level $i-1$. Otherwise from a distinguishing
neighbor take a shortest path to a missed
vertex through the upper component. Prepending
a geodesic to that neighbor gives an induced
path longer than $i$. Thus on two geodesics
with the same ends every position at index
$i$ sees the positions at index $i-1$ on
both paths. Compare an arbitrary induced
path with a displayed path. Its $i$th
internal vertex sees the displayed flanks,
which have just the barrier $z_i$ between
them. The single-barrier assertion puts that
vertex in $S_{z_i}$.
\end{proof}

\begin{lemma}[Gluing at a split]\label{dh:glue} Suppose
the only edges across a cut form the complete
join $L\times R$. For nonempty shores it
suffices to test each side with one vertex
representing the opposite active shore. For an
empty join test the two sides separately.
\end{lemma}
\begin{proof}
In each augmented component containing
the representative remove its leaf and join
the two exposed directions. The permitted
routes give exactly the desired join.
If an augmented component is just an edge,
its other leaf attaches directly. Components
disjoint from the join are unchanged. Necessity
is by restriction to one opposite representative.
For an empty join use closure under disjoint union.
\end{proof}

\subsection{A small number of centers}\label{dh:centers}
The following lemma will be applied to a graph
with temporary vertices. Its bound concerns
the geometry of a particular solution.

\begin{lemma}[Exposing a minimal purchase near a few centers]\label{dh:radius}
Let $E$ be the possible buyers and $X\subseteq E$
an inclusion-minimal deletion of size at most $k$
to a distance-hereditary graph. Suppose all
nonisolated surviving eligible vertices are
within distance two in that graph of a set of at most
$r$ surviving centers. At every fixed rate in
$k+r+1$ we can offer linear lists, one containing
$X$ itself, without knowing the centers. One
polynomial set in $k+r+1$, computable in polynomial
time, contains every such $X$.
\end{lemma}
\begin{proof}
\step{The nine positions}
In the linear calculation sample eligible
vertices by Lemma~\ref{ori:protect}, including
all protected vertices automatically. The
sample avoids $X$ on the covering branch. Add purchase clauses on sets $J$ of
at most nine eligible positions giving a bad
graph with the protected remainder. For every
good such graph with nine eligible positions
consider induced paths having exactly these
nine in order
\[
                         a,*,p,*,x,*,q,*,b,
\]
with ends $a,b$. Let $u,w$ be the immediate
neighbors of $x$ on the path. If their common
neighborhood misses the sample, require some
purchase in $J$ or a token for $x$. These
signatures are enumerable in polynomial time.
In a distance-hereditary graph any walk with
all contiguous subwalks of at most three edges
induced is itself induced. A shortest
shortcut would violate a window or close an
induced cycle of length at least five. A first
repetition also gives such a shortcut or a
reversal. Use a search remembering the last
three positions, the order in $J$ and the
specified flanks.

On the covering sample reserve a token only
when some corresponding path survives entirely.
Restoring a bought $x$ gives an obstruction
through $x$. With at most nine eligible sites
this gives a clause hit only by $x$. Otherwise
the obstruction is a cycle and we take four
eligible positions on either side. Unless their
context is already bad, the two flanks of $x$
have no common neighbor in the sample. Indeed
the complementary induced path between them
survives and has length greater than two, so
it is a geodesic. Thus again only $x$ hits
the clause.

To count tokens, use a ternary split tree of
the survivor. At the middle site $x$ of a surviving
nine-position path, the common neighbors of
$u,w$ are $S_z$ at a barrier $z$. There are
at least three other barriers before $z$
and three after it by the distance to the
path ends. A radius-two center for $a$ is
in its direction at $z$, since any other
direction retains all those earlier barriers.
Likewise for $b$. Hence $z$ is a barrier
in the hull of the centers. Mark the centers
and the branch nodes of their hull, in each
tree separately. If $z$ is internal to a
corridor between marks its center direction
leaves the hull. To get from $x$ to its own
radius-two center the route passes $z$ and
one end of this corridor, with at most one
further barrier. Thus $z$ is a branch node
or one of the first or last two barriers of
a corridor. There are at most $2r$ marked nodes and
at most $2r$ corridors, so $O(r)$ different
stars can contribute. For each such star the
set $S_z$ is independent of the pair of
flanks by Lemma~\ref{dh:barriers}.

Each contributing $S_z$ is entirely missed by
the sample. Order its eligible members once
and apply the full-list consequence of
Lemma~\ref{ori:protect} on these $O(r)$ lists.
A protected member precludes the test.
Thus there are only $O_\epsilon(r+1)$ tokens
on a suitable sample. The positive clause
lemma keeps every sole hit, including all of $X$.

\step{One set in polynomial time}
Instead of the sample test use
\[
                     N_G(u)\cap N_G(w)\subseteq E,
                \qquad |N_G(u)\cap N_G(w)|\le k .
\]
The graph in this test is the original graph of
the lemma, before any purchases. These conditions
hold for the flanks witnessing a necessary $x$.
Indeed their complementary induced path is a
geodesic in the survivor, so every common neighbor
of the flanks lies in $X$. For a token justified
by a surviving path, the same star argument now
places its site in $S_z$ of size at most $k$.
The total number of required tokens is $O(kr)$.
Apply Lemma~\ref{S:lem:positive} at level one with
this enlarged allowance and the $k$ actual buyers.
The single polynomial offer contains every required
sole hit for every such reference.
\end{proof}
\section{Traces in the split trees}\label{dh:traces}

For Lemma~\ref{dh:offer} fix a solution $X$,
put $H=G-A$, and write $W=A-X$. A trace of
$a\in W$ on a vertex set is its neighborhood
restricted to that set. Count \emph{distinct}
nonempty traces. We first control this number
in the survivor, then find a small set of
positions in the original split trees.

\begin{lemma}[Counting distinct attachments]\label{dh:rank}
In a distance-hereditary graph with $m$ specified
vertices, let $C_i$ be disjoint, pairwise
anticomplete connected sets outside them.
Write $d_i$ for the number of nonempty traces
on $C_i$ of the specified vertices. At most
$4m$ sets have $d_i\ge2$ and on these sets
$\sum d_i\le9m$.
\end{lemma}
\begin{proof}
Take ternary split trees. The minimal subtrees
spanning the $C_i$ are vertex-disjoint.
Indeed each edge of such a subtree has a
crossing graph edge inside $C_i$ by connectivity.
A common tree edge would give adjacency between
two sets by the complete join. A shared
branch position in a ternary tree would entail
a shared edge, and a singleton contributes just
its own leaf.

Through each outgoing tree edge at such a
subtree the specified vertices give at most
one nonempty trace. If there are two, the
subtree meets the hull of the specified leaves.
Mark those leaves and branch nodes of their
hull. At most $2m$ subtrees contain a mark.
Each other subtree with two traces is internal
to a single corridor of the hull and sees
specified leaves through both ends. Two such
subtrees in order along the corridor would
give a graph edge between them. At a tree
edge separating them, use a vertex of the
first set seeing a specified leaf to the
right and one of the second seeing a leaf
to the left. The complete join applies.
Thus there is at most one per corridor, giving
the first bound. For each $d_i\ge2$ the
subtree spanning one specified leaf for
each distinct trace has at least $d_i-2$
branch nodes in the subtree of $C_i$, since
the outgoing directions used are distinct.
These are branch nodes of the specified
hull and their total is at most $m$. Thus
\[
     \sum_{i:d_i\ge2}d_i
        \le 2\,|\{i:d_i\ge2\}|+\sum_{i:d_i\ge2}(d_i-2)
        \le8m+m .
\]
\end{proof}

\paragraph{The first choice of components.}
For each original component $C$ of $H$ give
one token. Require it or purchase of $a$ if
$C+a$ is bad. Also require it or purchase of
$a$ or $b$ if their traces on $C$ are nonempty
and distinct. Use tokens for components met
by $X$ and for the remaining components with
two or more live traces. Lemma~\ref{dh:rank}
bounds this by $k+4m$. Use
Lemma~\ref{S:lem:positive} at the chosen level,
using level one for the polynomial set, and name the
components with offered tokens. Each other
component has at most one nonempty live trace
and every single live public addition is
good. Set these components aside. In the
named components of order at most two list
all sites separately. Use canonical split
trees on the remaining named components.

\subsection{Where a public attachment can enter}\label{dh:attach}
Suppose $C'$ is a surviving connected component
of $H-X$ and a public $a$ has nonempty trace
there. In the canonical tree of $C'$ one can
specify one node or two adjacent nodes such
that on any side of a tree edge avoiding
these nodes the trace is empty or consists
of exactly the leaves reaching that edge.
For components of order at most two just
take all positions. Otherwise form the
canonical tree of $C'+a$ and remove the
leaf $a$. Its former neighbor cannot have
been a star centered at this leaf since
$C'$ is connected. If its degree remains
at least three take that node. Otherwise
suppress it, a permitted turn, and take the
two neighboring positions. If their new edge
is reducible merge them and take the merged
node. No further reduction is needed since
the remaining directions keep their types.
By uniqueness this gives the tree of $C'$.
The crossing property before removal proves
the assertion. One such location per distinct
trace suffices.

\begin{lemma}[Marks in the original split trees]\label{dh:marks}
There is a set of $O(k+m)$ nodes in the
original named split trees such that every
connected subtree avoiding them has at most
two different nonempty traces of $W$ on
its original leaves.
\end{lemma}
\begin{proof}
Mark the private leaves in $X$. Simulate
their removal to keep track of changes to
the canonical trees. At a clique or a
noncenter direction of a star, losing a
leaf changes just the incident node, unless
its degree becomes two. Then suppress the
node and merge the two neighbors if the new
edge permits a merge. Mark the changed node
and endpoints of the suppression. Constituents
of any earlier merger were already marked.

If a leaf removed at a star is its center,
mark the star. Its other directions become
different connected components. The next
node along any one direction is a leaf, a
clique or a star with the lost direction
a noncenter, by canonicity. The remaining
directions there stay connected. A child
component with no further deletion and at
most one final live trace requires no work.
For every other child account for the loss
of that boundary incidence as above, with
at most one suppression and merge. The
number of children so processed is $O(k+m)$.
Charge a child with further deletions to
its first such deletion, which cannot
also be the first deletion in a descendant
call. The other processed children are
distinct final components with at least
two traces, bounded by Lemma~\ref{dh:rank}.
This accounting is essential at a star of
unbounded degree.

In each final component with at least two
traces mark the locations just described,
using $O(m)$ nodes altogether. Pull the
marks back to original nodes, with merged
nodes already accounted for. Close under
branching of the unrooted hull in each
original tree. This at most doubles the count.

Every remaining connected part with leaves
lies in one final component, since any
separating star was marked. With at most
one trace the claim is automatic. Otherwise
the untouched internal nodes, directions
and edges still form a patch of the final
canonical tree. A node losing an incidence
during a processed change was marked.
Redirecting an edge toward a merged neighbor
does not change the turn at an untouched
node. Hence a maximal untouched patch has
at most its original two border edges.
Each trace location is outside it on one
side or the other. On the patch its trace
is empty or the reaching set of that border.
This proves the assertion on the original
leaves, and also on every smaller subtree.
\end{proof}

\paragraph{Finding the parts.}
For each triple of public vertices use every
choice of at most six leaves of a named tree
on which the three traces are nonempty and
pairwise distinct. A leaf per nonemptiness
and per difference suffices. Guard the minimal
spanning subtree by the three public survivals.
Every disjoint packing of active subtrees has
order $O(k+m)$ by Lemma~\ref{dh:marks}.
Use the filtered deepest-top algorithm of
Section~\ref{dt:prepare}. Here the subtrees
are explicit, so even with a polynomial
packing threshold we can stop at the first
excess packing and return its normalized
weights. The guards are products of three
public survival bits. For a single polynomial
set use Corollary~\ref{filt:pre} on their
coefficient rows.
Include an internal root per named tree and
close under least common ancestors. The number
$f$ of marks is $O_\epsilon(t)$ in the linear
construction and polynomial in $t$ in the other. List marked original leaves as separate
candidates. Each open component has at most
two border edges and at most two live nonempty
traces on its \emph{raw} leaves, even on
vertices that $X$ buys.
\section{Replacing the interiors of splits}\label{dh:cost}

Call the original leaf set of an open component
a \emph{region} when this set is nonempty.
The word \emph{live} refers to the chosen $X$.
An untouched region has no member in $X$. Name each region with two border
edges. On a single border also name the
center direction at a marked star and any
region incident to a marked leaf. There are
$O(f)$ of these. The other regions $Y$ are
pendant at a marked clique or at a noncenter
direction of a marked star. Write $L_Y$ for
the reaching leaves inside and $B_Y$ for those
outside in $H$. The crossing edges of $H$
are precisely $L_Y\times B_Y$.

\subsection{A bounded number of exceptional directions}\label{dh:directions}
For each such $Y$ use one token. In the following
cases require the indicated purchases or the
token. Write $R_a=N_G(a)\cap Y$.
\begin{itemize}
\item Require $a$ if $Y+a$ fails the target.
\item Require $a$ or $b$ for two different
nonempty traces $R_a,R_b$.
\item For a nonempty $R_a\ne L_Y$ require $a$
or $y$ for every $y\in B_Y$. At a marked
clique include these demands also for
$y\in L_Y$.
\end{itemize}

We claim $O(k+m+f)$ tokens suffice with $X$.
Use a token for each region hit by $X$.
These cost at most $k$ tokens in total. Call a
direction at a marked node active if it has
a surviving reaching leaf. At a clique with
fewer than three active directions, or a
star with its center active and fewer than
three active directions, there are at most
two untouched pendants. At a star with
inactive center every untouched pendant on
a noncenter direction is a whole component
of $H-X$. Indeed its outside reaching set
has no survivor and its inside is connected
by the canonical direction rule of
Lemma~\ref{dh:marks}. Only the second demand
can require a token. Use Lemma~\ref{dh:rank}.

At a node with at least three active directions,
including the center in the star case, all
untouched pendants there and all surviving
reaching leaves belong to one component $C'$
of $H-X$. Each untouched pendant is still a
side of an edge of its canonical tree, with
the same inside reaching set. To see this,
take the minimal subtree spanning the component
in the original tree. A degree-two node here
must have a permitted turn and a surviving
star must keep its center, by connectedness.
Suppress the degree-two nodes and reduce.
The full pendant and its attachment node
retain their types and at least three
directions at the attachment remain. Merges
elsewhere do not change the types at this
edge, so it cannot be suppressed or merged
away.

A token needed here has a surviving public
trace nonempty and different from $L_Y$.
Its location in Section~\ref{dh:attach}
must meet the pendant side. For a given
$C'$ these sides are disjoint since they
have disjoint leaf sets in a tree without
degree-two internal nodes. At most two can
be paid by one location. There are at most
$f$ components involved in this case and
the sum of their numbers of traces is at
most $f+9m$ by Lemma~\ref{dh:rank}. This
proves the claim.

Name all regions with offered tokens by
Lemma~\ref{S:lem:positive}. Each remaining
pendant $Y$ has at most one live nonempty
trace $R$, each single public addition is
valid, and if $R\ne L_Y$ the set $B_Y$ was
bought, as was $L_Y$ at a clique.

\subsection{Holding an empty side empty}\label{dh:options}
For each marked star consider the set of
private leaves accessible through its center.
For each marked clique take all its accessible
leaves. These sets number at most $f$. Any
pendant in the last case of the preceding
paragraph has its corresponding set wholly
bought. At a star it is $B_Y$, at a clique
it is $B_Y\cup L_Y$.

For a small list of sets one can offer the union of all sets wholly purchased
by a given solution. For a set $D_i$ require
purchase of $v$ or a skip token for $i$ for
every $v\in D_i$. Use skips just for the sets
not wholly bought. The positive clause lemma
retains every required purchase in the other
sets. Name also every pendant meeting this offer.
For a set whose members were all bought, the skip
token is absent. Each actual purchase in that set
is the only hit of its two-element clause. Thus
the wholly bought sets are contained in named
regions and separately listed sites.

In each named region we need the at most two
live nonempty public traces on the region.
Give one token per possible nonempty trace
and require the public purchase or its trace
token. At most two tokens per region are
needed. Apply Lemmas~\ref{S:lem:positive}
and~\ref{ori:boundedmenu} for linear lists.
For the polynomial construction we can instead
enumerate all choices of up to two public traces
\emph{separately in each region}. There are
at most $1+m+\binom m2$ choices per region.
For each local
choice of at most two traces, including the
empty choice, color the leaves by membership
in these traces and accessibility to the
at most two borders. Four bits suffice.
For the true choices each exterior adjacency
of a leaf is determined by its color for
the held public vertices and \emph{all}
private vertices outside the region.
Membership in the set at any marked node is
also constant on a color, since the route
outside the border is fixed.

\paragraph{A finite table.}
For each setting of these four color bits per leaf,
use the finite records of Lemma~\ref{pvdkernel:logical}
with unary predicates for the resulting colors.
Distance heredity is definable by a fixed monadic
second-order sentence on vertices and vertex sets.
The house, gem and domino are fixed patterns and
a longer hole is a connected induced set of at
least five vertices with every internal degree two.
Include also a test for presence of each color.
Take the largest quantifier rank of these tests.

The proof of Lemma~\ref{pvdkernel:logical} computes
the record of a disjoint union followed by complete
joins between colors and relabeling. In the atomic
diagram, edges between the sides are determined by
the two colors. A set quantifier acts independently
on the two sides. In particular two interiors with
equal records may replace one another against any
exterior whose neighborhoods distinguish no two
vertices of the same interior color.

Use a rooted ternary representation of the
original private graph restricted to the
region's leaves. At each tree edge carry one
extra bit for accessibility to that edge.
At a node join the accessible child colors
exactly for permitted turns, and compute
accessibility toward the parent by the same
rule. Leaves outside the region are absent.
At a leaf allow deletion or retention.
If $D_z(\tau)$ is the least price giving type $\tau$
in the subtree of $z$ and $\Phi_z$ is the table
for the corresponding turns and relabeling, the
binary-node recurrence is
\[
    D_z(\tau)=
         \min_{\Phi_z(\tau_1,\tau_2)=\tau}
              \bigl(D_{z_1}(\tau_1)+D_{z_2}(\tau_2)\bigr).
\]
An empty choice costs infinity. Retain the minimizing
child entries to recover actual purchases. Rooting
at a subdivided tree edge gives binary nodes.
The finite tables give polynomial time. In the output type forget the extra
bit. This proves the claimed response rule.

Replace the purchase inside every named
region by its minimum for the old type at
the true traces. This preserves distance
heredity successively by the exterior
property. It also preserves absence of
the wholly purchased sets by equality
of color presence. There are constantly many local options
per region at fixed rates, and polynomially
many in the single-set construction. Use the skip-token construction on
all their purchase sets for the resulting
solution. Thus every purchase in a named
region is in a known linear list. Separately
listed vertices retain their actual statuses.

\subsection{Using one representative for a complete join}\label{dh:proxy}
Keep $A$, the named regions and separately
listed vertices with their original edges.
For an entire component set aside after
Lemma~\ref{dh:rank} make one independent
representative per possible nonempty
public trace $R$. Give it just the public
neighbors with trace $R$. Its purchase
stands for buying the whole set $R$.

At an unnamed pendant $Y$ make a body
representative for $L_Y$, with the private
adjacencies of any one of its members and
with public neighbors having trace $L_Y$.
Use the chosen representatives to determine
the edges between body representatives.
For each other possible nonempty trace $R$
use an independent representative with just
the public neighbors of that trace, as before.
At the held public choices, if the live trace
is $L_Y$ or absent, the only possibly
nonisolated representative is the body one.
If the trace is different, the outside
private reaching set remains absent by
Section~\ref{dh:options}. No unnamed region
meets the corresponding wholly bought set.
Thus the body representative is isolated
and only the representative for $R$ can be
nonisolated. In either case there is just
one active complete join. The region
together with one opposite marker is
distance-hereditary by restriction of $H$
or the single public addition test.

\begin{proof}[Proof of Lemma~\ref{dh:offer}]
Give representatives temporary price one.
From the moved solution delete the active
representative when all members of its
shore were bought. Keep the others. This
leaves a distance-hereditary graph, since
we may keep one surviving member of each
actual join and add isolated vertices.
The temporary price is affordable since
the represented purchases are disjoint,
at most one set per region.

Make all representatives eligible together
with $A$, the captured candidates in the
named regions and the separately listed
positions. Protect the rest. Trim the
temporary deletion to an inclusion-minimal
one. Nonisolated independent representatives
have surviving public neighbors. At each
marked clique the body representatives are
true twins in the private graph alone,
and at the extremities of a marked star
they are false twins there. For surviving
members with private neighbors use one
surviving clique member or one common
surviving neighbor, respectively. Those
with only public contacts are already
covered by $A$. Adding all remaining
eligible nonrepresentatives as possible
centers gives a small set of centers on
the survivor. There is one per relevant marked
node, one per surviving eligible nonrepresentative
when needed, and the surviving public sites. Lemma~\ref{dh:radius} therefore
offers the entire trimmed deletion.

Reimpose all nonrepresentative purchases of
the moved solution. This preserves the target
by heredity. Public decisions and the required
absences are restored. Each representative
still bought stands for its entire original
set. These are a subset of the disjoint
purchases charged before trimming. Restore
the other leaves of every unnamed region.
The complete-join rule of Section~\ref{dh:tree}
applies successively, since each live join
has precisely the indicated active shore.
If a shore is absent the remaining interior
is an induced subgraph of $H$ and can be
added disjointly. Use the skip-token
construction on the listed representatives'
purchase sets to expose the actual buyers.
Together with the previously listed names
this gives the required list. For linear lists
there are a fixed number of successive choices
of rates and all intermediate bounds are linear
after the preceding choices. For the polynomial
set use the single-set part of
Lemma~\ref{dh:radius} and level one of
Lemma~\ref{S:lem:positive} at every other offer
of hits. The number of options per table is
polynomial, and we use their union for the final
skip-token argument. These tables are never
multiplied across regions. Thus the second
construction produces one polynomial set.
\end{proof}
\section{Eliminating the protected graph and ordering the square}
\label{dh:square}

\begin{lemma}[Distance-hereditary torso]\label{dh:torso}
Let $E$ be the possible buyers, $F=G-E$ and
$T$ the torso on $E$. For $X\subseteq E$,
$G-X$ is distance-hereditary precisely when
$T-X$ is distance-hereditary and $F+J$ is
distance-hereditary for every $J\subseteq E-X$
with $|J|\le6$. More precisely it suffices
that $T-X$ be distance-hereditary, that $G-X$
contain no induced house, gem or domino, and
that no induced cycle of length at least five
in $G-X$ use at most four vertices of $E$.
\end{lemma}
\begin{proof}
Eliminating a vertex $z$ by making its neighborhood
a clique and removing it preserves distance heredity.
An induced path in the resulting graph lifts to
an induced path by inserting $z$ if it uses a
new edge. It contains at most two neighbors of
$z$, necessarily consecutive when both occur.
If two induced paths with the same ends now
have different lengths, their lifts have the
same length and exactly one uses $z$. At its
index the preceding and following positions on
the other path both see $z$ by the layer
property in Section~\ref{dh:tree}. Thus
the second path has a chord after elimination.
This proves necessity by successive elimination.

For sufficiency assume the more precise conditions.
The six-site tests imply them since the three
finite obstructions have order at most six.
Suppose a long hole survives and choose one with
as few eligible positions as possible, say $m$.
Now $m\ge5$. Every graph on $F$ and fewer
than $m$ surviving eligible sites is
distance-hereditary by minimality and exclusion
of the finite obstructions. The eligible positions
give a cycle of the torso. A chord between
two nonconsecutive eligible positions $s,t$
would give an induced path $Q$ between them
with private interior. Both original arcs
are geodesics of the same length $d$ as $Q$
by considering $F$ with just the eligible
sites of that arc. Each arc omits an eligible
site on the other arc. As $m\ge5$, one arc has
at least two internal eligible sites. On this
arc take the first
one $a$ at distance $j$ from $s$. The layer
property lets us follow the suffix of $Q$
from $a$ to $t$ in length $d-j$, with private
interior. On the other hand the original
$a,t$ path via $s$ has length $d+j$ and
is induced. Together with $F$ it omits the
next eligible site after $a$ on the first
arc, a contradiction. Thus the torso cycle
is induced and has length at least five,
contrary to distance heredity of $T-X$.
\end{proof}

For a graph $D$ let $D^2$ join distinct vertices
at distance at most two in $D$.

\begin{lemma}[A first-position test]\label{dh:order-test}
Exclude the house, gem, domino and induced five-cycle.
Then $D$ is distance-hereditary if and only if it
has an order $<$ in which every induced path
$a,u,v,w,b$ satisfies
\begin{equation}\label{dh:order}
                              a<v\quad\text{or}\quad b<v .
\end{equation}
\end{lemma}
\begin{proof}
The square of a distance-hereditary graph is chordal.
In its pendant and twin construction a new pendant is
simplicial in the square and a twin of a nonisolated
vertex gives a true twin in the square. Earlier
distances do not change and isolates are immediate.
For necessity take a perfect elimination order of
$D^2$. The displayed path is geodesic in $D$, so
$a,b$ are nonadjacent neighbors of $v$ in $D^2$.
For sufficiency take the earliest vertex on an
induced cycle of length at least six. Two steps on
either side give the forbidden path with that
vertex in the middle. The obstruction characterization
finishes the proof.
\end{proof}

\begin{lemma}[A prescribed domain]\label{dh:domain}
For $p$ possible buyers and fixed-width Boolean
conditions on their purchases there is a polynomial
record preserving the answer on \emph{every} purchase
and deterministic $2^{o(p)}N^{O(1)}$ unit-price
search. For positive integer prices the time is
$2^{o(k+p)}N^{O(1)}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{dh:torso}. Keep the torso $T$ and for
each failing $F+J$ with $|J|\le6$ the positive clause
on $J$. These are at most $\sum_{j=0}^6\binom pj$
clauses and take polynomial time by recognition.
A failed empty clause rejects. Keep the given Boolean
conditions after deduplication. This is the record.

On the torso itself add positive clauses for the
four bounded obstructions of Lemma~\ref{dh:order-test}.
For each induced five-vertex path impose
\eqref{dh:order} conditional on all its vertices
surviving. Induced subgraphs create no new such path.
This gives one order on at most $p$ symbols, with a
survival bit per symbol and a five-bit guard per
instruction. Apply Theorem~\ref{eg:main}. For integer
prices guess the purchases above a large fixed price
and repeat the remaining inputs to the adder a
bounded number of times, as in
Lemma~\ref{sf:domain}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dh:main}]
Insert the vertices in order, giving
Lemma~\ref{dh:offer} the previous solution and
the new vertex as $A$. Thus $|A|\le k+1$ at
each step. Test each offer on the original prefix
using Lemma~\ref{dh:domain}. Heredity justifies
rejection and a covering branch gives a solution
whenever one exists. Apply Proposition~\ref{g:three}.
\end{proof}

\subsection{A local construction of the order}
\label{dh:four}
One can avoid the general first-position algorithm
by using the square of the unknown survivor. The
maximal bags must then have short descriptions
before that survivor is known.

\begin{lemma}[Four names for a bag]\label{dh:bags}
For a distance-hereditary graph $D$, every maximal
clique $K$ of $D^2$ is a closed neighborhood in $D$
or has the form
\[
          (N_D(x)\cap N_D(y))\cup (N_D(z)\cap N_D(w))
\]
for some $x,y,z,w\in K$.
\end{lemma}
\begin{proof}
First $D[K]$ is connected. In a minimal
connected induced graph containing $K$,
an extra vertex would separate parts each
containing members of $K$. Every member has
a member in another part and their distance
in this graph is at most two by distance
heredity. The extra vertex therefore sees
all of $K$ and could be added to the square
clique. It follows that $D[K]$ has diameter
at most two and is $P_4$-free.

With a universal vertex $x$ in $D[K]$ we
have $K=N_D[x]$ by maximality. Otherwise
the components of the complement on $K$
are at least two completely joined parts
in $D$, each disconnected in $D$.
For completeness, every connected $P_4$-free
graph with at least two vertices has
disconnected complement. Induct by deleting
a noncut vertex $z$, starting with order
two. If $z$ misses some vertex in every
remaining complement component, choose
one such component where it also has a
neighbor. Take a consecutive neighbor
$u$ and nonneighbor $v$ on a complement
path there. A nonneighbor $w$ in another
component gives the induced path $z,u,w,v$.
Otherwise a component is completely joined
to $z$, proving the assertion. Apply the
same assertion inside each nonsingleton
part. A singleton part would be universal.

No outside vertex sees two parts, by
maximality of $K$. For a part $U$ consider
the components of $D[U]$. An outside vertex
meeting two of them is complete to every
one it meets. Otherwise a missed vertex
followed by a seen neighbor there, then
the outside vertex and a neighbor in
another component give an induced
three-edge path whose ends have distance
two via a different part. The sets of
components met by such outside vertices
are laminar. For crossing sets take a
vertex in each exclusive component and
in one common component. The two exclusive
positions have an induced three-edge path
through the two outside vertices if they
are adjacent. Otherwise insert the common
vertex to get an induced four-edge path.
Both are impossible. None of these sets
can cover all components by maximality of
the square clique. Add the singleton sets.
The maximal sets partition the components
into at least two blocks. Choose $x,y$ in
different blocks. No outside vertex sees
both. Taking such pairs $x,y$ and $z,w$
in two parts gives
\[
        K=(N_D(x)\cap N_D(y))\cup(N_D(z)\cap N_D(w)).
\]
\end{proof}

Evaluate these descriptions using the raw
torso and restrict to the surviving sites.
This describes the real bags even when the
two-step witnesses of many raw adjacencies
have been bought.

\paragraph{A second verification.}
Write $D=T-X$ for the actual surviving torso.
On an offer of $p$ sites impose the clauses
from Lemma~\ref{dh:torso} and the finite
torso tests. Use the local clique-tree
order of Sections~\ref{ib:levels}
and~\ref{ib:decode} on $D^2$ with a single
call, without recursion. We detail the
specialization. Mark bags by the number of
vertex tops at threshold
$\lceil\log(p+16)\rceil^3$, adding the root
and least common ancestors. Guess their
order and the four-name descriptions. The
logarithmic cost is $o(p)$ apart from bounded
cases. A single marked bag may introduce
many vertices. Break such ties by input order,
since any order at one top works for chordal
elimination. Open components have only the
threshold number of tops and use short ranks.

The only walks needed are edges of $D^2$.
These have bounded survival witnesses in the
torso, either the two ends of an edge, or
those ends and a specified common neighbor.
For initially nonvisible endpoints the contact
and link rules apply with the walk consisting
of its two square positions. A square edge
whose ends both miss all marks is within one
open component. At a visible neighbor use its
largest marked index as a contact bound.
This index is at least the nonvisible endpoint's
level, since the visible subtree enters its
open component through a bordering mark.
The same first-choice menus, sparse link
construction and equal-color component test
as in Section~\ref{ib:decode} certify every
earlier adjacent pair of the true square
order. That order is a perfect elimination
order because all later neighbors occur in
the earlier vertex's top bag. On every
guess the certified comparisons respect
one decoded order. Thus~\eqref{dh:order}
is a bounded-arity test. The counter and all
other restrictions fit Lemma~\ref{ori:eval}.

\subsection{A graph preserving all decisions on the domain}
\label{dh:protected}

The torso and its short clauses already suffice for
decision. To obtain a graph at the same budget we
must preserve each of the small failures without
leaving arbitrarily long protected paths.

\begin{theorem}[A protected graph for distance heredity]\label{dh:point}
Given $G$ and $P\subseteq V(G)$, $p=|P|$, one can
construct in deterministic polynomial time a graph
$G'$ with $G'[P]=G[P]$ and $O((p+1)^5)$ vertices
such that
\begin{equation}\label{dh:pointwise}
     G-X\text{ is distance-hereditary}
         \quad\Longleftrightarrow\quad
     G'-X\text{ is distance-hereditary}\qquad(X\subseteq P).
\end{equation}
\end{theorem}
\begin{proof}
Write $F=G-P$. If $F$ fails, use a disjoint
protected five-cycle alongside $G[P]$. If $F+x$
fails for some $x\in P$, omit $x$ from the working
instance. At the end restore all such vertices with
their original edges in $P$ and a private five-cycle
through each, using four new protected sites apiece
and no other private incidences. Every valid choice
must buy each such $x$. On buying it the gadget
leaves just an isolated path. We may therefore assume
$F$ and all its single extensions are distance-hereditary.

\step{Bound induced paths in the protected graph}
Handle each component $C$ of $F$ separately. Leave
components of order at most two unchanged. In the
canonical split tree of $C$ mark an internal node.
For every $x\in P$ meeting $C$, mark the one or
two positions locating its trace in
Section~\ref{dh:attach}, using distance heredity of
$C+x$. These positions can be found by testing
all single nodes and neighboring pairs for the
stated property on each incident side. Close under
branching in the hull. There are $O(p+1)$ marks in
this tree. Each remaining region of leaves has at
most two border edges. Only $O(p+1)$ regions have
two, as each corresponds to an edge of the compressed
hull of the marks.

The adjacencies of any exterior vertex to a region
are determined by the bits of accessibility to its
borders. For a private vertex this is the split rule.
For a public vertex with a nonempty trace on $C$,
its trace location lies beyond one of the borders
and the attachment property applies there. This
time all these assertions hold on the original tree
for \emph{every} public name simultaneously.

For a one-border region the only edges to the rest
are a complete join between its reaching leaves and
a subset of the exterior. Keep just one reaching leaf.
Indeed the region with one opposite marker is an induced
subgraph of the original $C$, using a reaching leaf on
the other side of the tree edge. Lemma~\ref{dh:glue}
therefore proves equivalence on every choice of public
sites. If no exterior contact remains, both versions
of the region can be included disjointly. At a fixed
marked clique the retained leaves of its pendant
directions are true twins in the private graph. At
a marked star those in noncenter directions are false
twins. A center direction and the direction at a
marked leaf contribute at most one singleton each.
The twins need not agree on their public contacts.

For a two-border region use its two accessibility
bits as colors and replace it by a constant-size
graph with the same finite record as in
Section~\ref{dh:options}. Here we preserve the record
of the entire region and take no deletion. To see that
bounded representatives are effective, process the
same binary tree from the leaves. For each record
including its accessibility information keep the
first graph realizing it. Combine the stored child
graphs by the prescribed joins and relabeling.
After a repeated record reuse the stored graph.
Only constantly many records are possible, and
the largest stored order at most doubles when
a new record is encountered. The comparisons of
records therefore involve only bounded graphs.
At the root forget the auxiliary accessibility bit.
The record includes the presence of each color, so
give every new site the exterior incidences of an
old site of its color. By composition this replacement
works against \emph{every} exterior subset. It also
preserves uniform private adjacency to the pendant
twin classes just described.

Call the resulting graph $H$ and its private part
$F'=H-P$. Equation~\eqref{dh:pointwise} holds with
$H$ in place of $G'$. Every induced path in $F'$
has order $O(p+1)$. Indeed it lies within the part
replacing a single original component. The marked
leaves and two-border representatives there total
$O(p+1)$ vertices. There are $O(p+1)$ pendant twin
classes, each contributing at most two path
positions. Three true twins would form a triangle,
and three false twins would give degree at least
three at any of their path neighbors.

\step{Keep a torso and its small witnesses}
Keep $P$ and the following private vertices of $H$.
\begin{enumerate}
\item For each edge of the torso on $P$ not already
present, keep a shortest path realizing the edge
through $F'$. This costs $O((p+1)^3)$ vertices.
\item For each $J\subseteq P$ of size at most five,
if $F'+J$ contains an induced house, gem or domino,
keep the private positions of one such occurrence.
This costs $O((p+1)^5)$ vertices. An occurrence
with six public positions is already contained in $P$.
\item For each $J\subseteq P$ of size at most four,
if $F'+J$ contains a hole of length at least five,
keep its private positions for one such hole. No
hole lies entirely in $F'$. The private positions
of a hole are partitioned into at most four induced
paths. Thus at most $O(p+1)$ positions are needed
per $J$, or $O((p+1)^5)$ in total.
\end{enumerate}
All searches are polynomial. For the last one try
each induced four-vertex path and find a shortest
return between its ends after excluding its internal
vertices and their other neighbors.

Take the induced subgraph on the kept positions.
It preserves the torso exactly, also after any
deletion $X\subseteq P$. A positive answer persists
by heredity. If this subgraph passes after $X$,
its torso passes by Lemma~\ref{dh:torso}. Every
finite obstruction or hole on at most four public
sites in $H-X$ would have a retained witness on its public
set $J$, since all those names survive. The
more precise assertion of Lemma~\ref{dh:torso}
therefore shows that $H-X$ passes. This proves
the equivalence and the order bound.
\end{proof}

\subsection{Retaining specified decisions and their costs}
\label{dh:designate}

\begin{theorem}[A price record for distance heredity]\label{dh:record}
Allow positive integer prices, protection and bounded
positive purchase clauses in Distance-Hereditary
Vertex Deletion. Let $D$ be a set of designated
vertices and put $s=k+|D|+2$.
\begin{enumerate}
\item In polynomial time we can give a set $P\supseteq D$
of polynomial size in $s$ and a polynomial record on $P$.
For each trace on $D$ some minimum-price solution at
that trace, if affordable, lies in $P$. The record
checks every proposed purchase in $P$. It can be a
graph with protection at the original budget, with
all the same kinds of local conditions.
\item At every fixed rate in $s$ we can give linear
lists with the same coverage, allowing different
lists for different traces. With additional fixed-arity
relations on $D$ the search time is deterministic
$2^{o(s)}N^{O(1)}$.
\end{enumerate}
\end{theorem}
\begin{proof}
\step{Choose the starting modulator}
Ignore the extra constraints and prices for this
step, using the fact that each purchase costs at
least one. In the second assertion take any repair
of size at most $k$ from Theorem~\ref{dh:main},
or reject. In the first assertion take a polynomial
modulator as follows. If $k\le\lceil\log_2(n+2)\rceil$
use the single-exponential algorithm of Eiben, Ganian
and Kwon~\cite{ex:EibenEtAl}, with recovery by
self-reduction. Otherwise the polynomial-time
algorithm of Kim and Kwon~\cite[Theorem~3.1]{prior:dh}
rejects correctly or gives a modulator of order
$O(k^3\log n)=O(k^4)$. Empty and zero-budget instances
are immediate.

\step{Pay only outside the modulator}
Enlarge this modulator to $A$ by including $D$
and an offer of Lemma~\ref{S:lem:positive} for the
positive clauses. Take level one in the polynomial
construction. For a reference $X$ and a covering
choice, $X\cap A$ already hits every clause.
Protect prices above $k$. Outside $A$ only, replace
a vertex of price $c$ by $c$ true twins and a protected
vertex by $k+1$ such twins. In the polynomial
construction first return the input itself as a
record on the full domain if its length is below $k$.
Twin multiplication preserves distance heredity by
the split representation, and the private part
remains distance-hereditary.

Keep one vertex per public name, regardless of price.
Use Lemma~\ref{dh:offer} in the expanded graph with
unit prices and cap $k$. The reference pays
\[
               |X\cap A|+\sum_{v\in X\setminus A}c_v\le k .
\]
Since the entire trace on $A$ is kept, the number of
private copies bought cannot increase. Undo partial
purchases in twin classes and project to original
names. All public prices can be restored exactly.
The resulting repair has no greater price and has
the same trace on $D$. The replacement works for
every reference and thus also for each minimum
at a specified trace. Its computation needs no
values of the trace.

\step{Check the original graph}
Include $A$ in every projected offer, restrict
purchases to this domain and apply
Lemma~\ref{dh:domain} on the original graph. For the graph return apply
Theorem~\ref{dh:point} with this same domain,
protecting every new vertex. Keep
the distinct clauses and relations on these bits
after substituting zero elsewhere. This tests the
unchanged input predicate. In the record truncate
prices above the cap at $k+1$. In the search use
the constant sequence of rates and
Proposition~\ref{g:three}. For binary prices the
expansion costs a polynomial in $k$ times a
polynomial in the input length.
\end{proof}

\closingpiece{300pt}

\begin{corollary}[Local rules for distance heredity]\label{dh:rules}
Distance-Hereditary Vertex Deletion with purchase rules
in the model of Section~\ref{R:sec:rules} admits
deterministic $\rateK$ search and a polynomial kernel
with $k'\le k$ for every passing language, also with
positive integer prices. A failing relation gives the two implications
of Theorem~\ref{R:thm:barriers} already at unit prices.
\end{corollary}
\begin{proof}
Use~\eqref{R:eq:identity}, observing the offer $D$ and
protecting rigid names outside it. For search take
the linear offers and retain the local formula on
the observed bits with zeros substituted elsewhere.
For the kernel use the single polynomial offer and
the graph return of Theorem~\ref{dh:record}.
The new protected vertices need only keep pins,
allowed in the model of Section~\ref{R:sec:rules}.
For ordinary deletion with no pins in the input,
replace each protected vertex by $k+1$ true twins
with the original exterior edges. Each affordable
solution leaves a member of every such class and
an affordable input repair extends to all copies.
Cap $k$ first by the input order at unit prices.
The budget does not increase. For the converse
use disjoint cycles of length at least five with
protected padding. Deleting any vertex of such a
cycle leaves a path, so these realize the disjoint
demands of Theorem~\ref{R:thm:barriers}.
\end{proof}
\clearpage
\unit{paired}{Hardness for prescribed pairs of deletions}
\section{When equality is imposed from outside}
An orbit of graph automorphisms is one way to require several
deletion decisions to agree. Here we retain the equalities and drop
the requirement that the graph explains them by a symmetry.
For a set $X$ write $x_v=[v\in X]$. A pair $(u,v)$
imposes $x_u=x_v$. The cost is $\sum_v x_v$, so a
chosen pair costs two. In the cut problem the terminals
$s,z$ are distinct, may not be deleted and must lie in
different components after the deletion.

\begin{theorem}\label{pair:main}
Two-terminal vertex separation and Odd Cycle Transversal with
disjoint equality pairs of deletion bits are $\mathsf{W[1]}$-hard
in the number of physical deletions. The pairs can cover every
nonterminal in the separation instance and every vertex in the
OCT instance. Both underlying graphs can be planar,
with maximum degree three except at the cut terminals. In
the cut case the graph can also be bipartite. All
nonterminals are eligible. Both conclusions still hold
if each pair imposes only the implication $x_u\le x_v$.
\end{theorem}
For unrestricted graphs the equality case follows already from
simultaneous two-layer hardness~\cite[Theorems~5.2 and 5.3]{simult}.
Take the two copies of each name, identify corresponding terminals
for separation and double the budget. The direct construction below
adds the stated restrictions. Planarity is a property of the
underlying graph, with the equalities supplied separately.

Both reductions use the same budget argument. Each of
$K$ disjoint sets needs a deletion. A chosen vertex
therefore cannot force any payment outside their union.
This implements protection and lets us compare the
physical budget with the number of purchased pairs.
\section{The same bit in two disjoint locations}\label{module:Q12}

\begin{prooftext}{Q12}
We prove Theorem~\ref{pair:main}. The reductions use two
different graphs to enforce the same consistency condition.

\bstep{Q12}{1}{From a clique to a choice in each row}

Let $H$ be a simple graph with vertex set $[n]$ and
let $2\le t\le n$. Seek a value in $[n]$ for each of
$t$ left positions and $t$ right positions. At left
position $i$ and right position $j$ the two values must
lie in
\[
 D_{ij}=\begin{cases}
 \{(u,u):u\in[n]\},& i=j,\\
 \{(u,v):uv\in E(H)\},&i\ne j .
 \end{cases}
\]
The diagonal forces identical left and right choices.
The off-diagonal tests all pairs for adjacency, in both
orders. A feasible choice is equivalent to a $t$-clique.

Make a row for each position. A row consists of $t$ lanes,
indexed by the opposite positions. Each lane contains
$n$ consecutive segments, in value order. For each
$(u,v)\in D_{ij}$ install a fresh pair of candidates
\[
  \underbrace{(i,j,u)}_{\text{left row, lane, segment}}
       \ \longleftrightarrow\
  \underbrace{(j,i,v)}_{\text{right row, lane, segment}} .
\]
The triples specify \emph{locations}. Two candidates in the same
segment are distinct vertices. Use any order within a segment.
The physical budget equals the number of lanes,
\[
                         K=2t^2.
\]
Pair each padding or junction vertex with a private isolated
dummy. Each construction will force exactly one deletion
per lane. This excludes all dummies, hence also every vertex
paired to one.

\step{What remains to prove} Call the deletions in a row
\emph{aligned} if they all use the same segment number.
We claim that the graph test in either construction holds
exactly for alignment in every row, once one candidate
per lane is bought. Indeed, given this claim, a purchase
on the left forces its matching purchase on the right.
This certifies membership of the two row values in $D_{ij}$.
Conversely, a feasible assignment specifies one candidate
pair for each $i,j$ and gives aligned purchases of total
cost $K$.

\bstep{Q12}{2}{Alignment by separation}

Each lane is an $s$--$z$ path with private internal
vertices. After segment $h<n$ put two adjacent junctions
$u_{j,h},w_{j,h}$ on lane $j$ of the row, in that order.
At boundary $h$ add the rungs
\[
                   w_{j,h}u_{j+1,h}\qquad(1\le j<t).
\]
Pad each segment to a positive even number of vertices,
including its candidates. Put one further padding vertex
after the last segment of each lane. The $s$--$z$ paths
have even length. First junctions all have the same
distance parity along their lanes and second junctions
have the other parity. Thus the rungs respect the
bipartition. Every nonterminal has degree at most three.
Draw each row in a strip, with rungs between consecutive
lanes. The strips can meet only at their common ends
$s,z$.

The $K$ internally disjoint paths force the claimed
one deletion per lane. If the choices on adjacent lanes
differ, take a boundary between their values. Both
junctions there are reachable along one lane from $s$
and along the other from $z$. The rung connects those
two sides. If all choices align in each row, the prefixes
and suffixes left on the lanes give a cut, since every
rung has both ends on the same side.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\node[anchor=east] at (.08,1.2) {lane $j$};
\node[anchor=east] at (.08,0) {lane $j+1$};
\foreach \y in {0,1.2}{
  \draw[dim] (.25,\y)--(8.25,\y);
  \foreach \x in {1.35,2.1,6.4,7.15}{\fill[ink] (\x,\y) circle (2pt);}
  \node[fill=white,draw=mist,minimum width=2.6cm,minimum height=.48cm]
       at (4.25,\y) {segment $h$};
}
\draw[very thick,rust] (2.1,1.2)--(1.35,0) (7.15,1.2)--(6.4,0);
\node[above] at (1.35,1.31) {$u$};
\node[above] at (2.1,1.31) {$w$};
\node[above] at (6.4,1.31) {$u$};
\node[above] at (7.15,1.31) {$w$};
\node[below] at (1.72,-.16) {boundary $h-1$};
\node[below] at (6.77,-.16) {boundary $h$};
\end{tikzpicture}
\caption{A segment between two boundaries. At either boundary
the rung and the upper junction edge give a path of length
two between the first junctions. The cut argument uses the
rung alone. The OCT argument uses both edges.}

\end{figure}

\bstep{Q12}{3}{Alignment by odd cycles}

For OCT close each lane into a cycle. Use the same pairs
of junctions and rungs, now also after segment $n$, with
segment $1$ following the last boundary. There are no
terminals or extra end sites. Pad segment $1$ to positive
odd order and every other segment to positive even order.
The $K$ cycles are vertex-disjoint and odd. Again precisely
one candidate is deleted from each. Each row has a planar
drawing on concentric circles, reserving a sector at each
boundary for the rungs. Each junction is incident with
at most one rung.

Suppose the survivor has a proper two-coloring. For fixed
$h$ in a row the colors of the $u_{j,h}$ coincide, since
consecutive first junctions are linked by a two-edge
path. Write $b_h$ for this bit, with $b_0=b_n$.
If $S_{j,h}$ is segment $h$ of lane $j$ and it is intact,
the path from $u_{j,h-1}$ through $w_{j,h-1}$ and
$S_{j,h}$ to $u_{j,h}$ has $|S_{j,h}|+2$ edges. Hence
\[
         b_{h-1}\oplus b_h = |S_{j,h}|\bmod 2 = [h=1] .
\]
If the deletions fail to align, for every $h$ some lane
supplies this equation. Adding modulo two over all $h$
gives $0=1$.

Conversely, suppose segment $a$ is broken on every lane
of the row. Omitting its equation leaves a path of
equations. Fix $b_a$ arbitrarily and propagate the bits.
Give second junctions the complementary bits. Every
rung is then proper. Color each intact segment from one
end and each of the two fragments of a broken segment
from its own end. This proves the claim.

\bstep{Q12}{4}{Parameter and price conventions}

The constructions have $O(t^2n^2)$ vertices and edges.
They prove the hardness assertion since $K=2t^2$.
An FPT algorithm would imply $\fastbar$. A bounded-error
randomized FPT algorithm would give one for Clique.

In both constructions direct each candidate pair from
left to right and each other pair towards the dummy.
The single implication in this direction still excludes
every padding or junction deletion. For each $i,j$ the
left choice forces the unique right choice on its partner
lane. The same proof therefore works with implications.

For equality one may instead put the rows on two graphs,
left and right, using one name per pair and placing each
dummy in the layer opposite its mate. In the cut case
the terminal names are common. A simultaneous purchase
now costs one per name, giving budget $t^2$. If disjoint
edge sets are required, insert two padding vertices
between consecutive candidates and, on the terminal
paths, two padding vertices just after $s$. This preserves
all parities. Every edge now has an endpoint whose
corresponding vertex is isolated in the other layer.
\end{prooftext}
\section{Which extra choices make the problem hard?}
\label{px:relax}

In the matrix algorithm the same row or column
can enter many comparisons. One cannot infer
from the small number of terms in a comparison
that arbitrary lists of such comparisons can
be imposed. We give four examples, then contrast
two different quantifiers for transitive
orientations.

Use a graph with $q\ge 2$ colors, asking for one
vertex of each color inducing a clique. Ordinary
$q$-Clique reduces to this question by taking
$q$ copies of the vertex set and allowing only
pairs corresponding to an edge of the original
graph. We may use a common domain $[n]$ by
padding with isolated choices, so $n\ge 2$.
The examples below are reductions in the
solution budget. A hardness assertion concerns
the indicated \emph{additional} input.

\subsection{Two intervals of one line}\label{px:line}

In the incidence matrix whose columns are the positions
and whose rows are the demands, each row has at most two
runs of ones. This is the 2-C1P Set Cover problem of
Dom~\cite[Theorem~6.2]{dom:intervals}. We include a reduction
with two purchases per clique position for use in the next proof.

\begin{lemma}[Dom]\label{px:stabs}
Hitting a collection of unions of at most two
intervals of one finite linear order is
$\mathsf{W[1]}$-hard in the number of selected
positions.
\end{lemma}
\begin{proof}
For each color $i$ put two consecutive blocks
$A_i,B_i$ of choices $1,\ldots,n$ in this
order. Demand a hit on each block. At budget
$2q$ exactly one position of each must be used.
For each $1\le h<n$ require hits on
\[
 (A_i[1,h]\cup B_i[h+1,n]),\qquad
 (B_i[1,h]\cup A_i[h+1,n]).
\]
The value chosen in $A_i$ is at most $h$ exactly
when the value in $B_i$ is. Thus the choices
coincide.

For a value $a$ the single interval
\[
                  I_{i,a}=A_i[a+1,n]\cup B_i[1,a-1]
\]
is hit precisely when this common value differs
from $a$. The two portions are consecutive
across the block boundary, with either portion
possibly empty. For every forbidden cross pair
$(i,a),(j,b)$ require a hit on
$I_{i,a}\cup I_{j,b}$. These demands are
exactly the clique condition.
\end{proof}

\begin{proposition}[One shared partial vector]\label{px:offset}
On the sites of a path give partial Boolean
vectors with constants and references to entries
of \emph{one} unknown global Boolean vector.
Each component left after deletion must have
consistent values in every coordinate specified
there. With protected spacers this problem is
$\mathsf{W[1]}$-hard in the number of deletions.
Without protection a connected chordal bipartite
host of pathwidth at most two suffices.
\end{proposition}
\begin{proof}
Use the path $s_0,v_1,s_1,\ldots,v_m,s_m$
with the $s_i$ protected. The $v_i$ are the
positions of Lemma~\ref{px:stabs}. Give each
demand its own coordinate $e$ and use the global
vector $Z$. For intervals $[a,b]$ and $[c,d]$
with $b<c$ impose
\[
\begin{array}{c|cccc}
\text{site}&s_{a-1}&s_b&s_{c-1}&s_d\\
\hline
\text{entry at }e&0&Z_e&Z_e&1 .
\end{array}
\]
Coincident middle positions impose the same
entry. Missing both intervals forces both
values of $Z_e$, even if the two middle sites
have been separated. If only the first interval
is hit, use one. If only the second is hit,
use zero. If both are hit either choice works.
A single interval needs just the two opposing
constant entries. The independent entries of
$Z$ implement all these demands simultaneously.

For a budget $k$ replace each protected spacer
by $k+1$ independent twins with identical
entries. At least one survives. The status
of its adjacent choices determines exactly the
same connections, and extra surviving twins
contribute no conflicting value. This gives
a chordal bipartite graph since a hole of
length at least six cannot contain two twins.
Indeed, two such twins would have the same two
cycle neighbors, closing a four-cycle, and one
copy per class lies on a path. Order the bags by
spacer index. Each bag consists of one copy and
its at most two adjacent choices. Every choice
occurs in two consecutive groups of bags, so
this is a path decomposition of width at most two.
\end{proof}

\begin{proposition}[One extra position per circular interval]
\label{px:circle}
On disjoint circles require hits on specified
circular intervals, each possibly enlarged by
one position on another circle. This is
$\mathsf{W[1]}$-hard even if the budget equals
the number of circles and each entire circle
is a demand.
\end{proposition}
\begin{proof}
Make a circle of vertex choices for each color
and a circle of edge choices for each color
pair. Reject an empty domain. Replicate edge
options so each edge circle has at least two
positions. Use budget
$q+\binom q2$. For each edge position $e=uv$
use its entire circle except $e$ as the interval.
One demand adds position $u$ to this interval
and another adds $v$. A selected edge forces
both of its endpoints to be selected. At every
unselected edge the interval already contains
the selected edge of that circle. Thus the
selections are exactly the clique choices.
For any fixed minimum circumference, first pad
the vertex sets with isolated choices. Repeat
edge options as necessary. A copy has its own
omitted position and refers to the original
endpoint positions.
\end{proof}

\subsection{Two paths per request}\label{px:tracks}

Let one purchase act in every induced layer of
a graph. Each request specifies its own layer
and asks to disconnect two given vertices
there. The following example describes what is
lost if the layers can be supplied independently.

\begin{proposition}\label{px:layers}
The problem is $\mathsf{W[1]}$-hard in the
purchase budget even if every layer is chordal
bipartite, all layers contain the same disjoint
private paths and each request uses at most two
of them. The graph induced by the protected
sites can be a forest. For any fixed $\rho$
the private paths together with any $\rho$
additional vertices can be required to be
chordal bipartite.
\end{proposition}
\begin{proof}
Use $n\ge2$ choices at each of the $q$ colors.
Make one path of columns
$z_0,z_1,\ldots,z_n,z_{n+1}$ per color, with
one intervening row between consecutive columns.
Only the $n$ value columns $z_1,\ldots,z_n$
can be bought. On path $i$ add public row ends
$p_i,q_i$ seeing the two padding columns
$z_0,z_{n+1}$ respectively. Require their
separation in a layer consisting of all the
private paths and just these two ends.
At budget $q$ exactly one value must be
bought per path.

For each mentioned value $a$ add a public row
$b_{i,a}$ on the three columns
$z_{a-1},z_a,z_{a+1}$. With just this additional
row the two ends communicate after the purchase
precisely if $z_a$ was bought. Indeed this is
the only purchase for which the row bridges
the two sides. More generally, without a
one-purchase restriction, a passage
with private interior from $p_i$ to $b_{i,a}$
is lost when the chosen positions meet
$[1,a-1]$, and one from $b_{i,a}$ to $q_i$
is lost when they meet $[a+1,n]$. Thus the
two resulting families of sets are just a
prefix chain and a suffix chain.

Join every end to a common new hub by its
own path of length $2\rho+4$, disjoint except
at the hub. All the additional sites are
protected. For each forbidden pair
$(i,a),(j,b)$ with $i<j$, use a layer containing
all private paths, the four indicated ends,
the two bypass rows $b_{i,a},b_{j,b}$ and
the two complete arms from $q_i,p_j$ to the
hub. This means the graph induced on exactly
the specified vertices. Require $p_i$ separated from $q_j$.
The connection occurs exactly on this forbidden
choice of values, proving the reduction.

In each local piece all rows see intervals of
the column path, so it is chordal bipartite.
Indeed in a putative hole on at least three
columns, each row of the hole must see two
consecutive columns in the restricted order.
These pairs cannot close a cycle. In the
two-piece layer the joining route consists of
bridges. A bounded extension by $\rho$ public
sites cannot complete even one arm. All added
arm fragments therefore attach as trees or
are disjoint paths. After removing all value
sites no bypass sees both padding columns,
since $n\ge2$. The intervening rows then have
degree at most one.
Each remaining padding column with its leaves
has just one arm to the common hub. The
protected graph is a forest.
\end{proof}

For comparison, keep every public and spacer site
and ask for ordinary chordal bipartite deletion
in this same full graph. Each track has an exterior
return between its ends through the two arms. A
surviving interior connection would close an
induced long cycle with this return by taking a
shortest interior path. Hence one payment per
track is necessary, and any selected value having
a bypass still fails. Conversely, deleting on each
track a value having no bypass leaves two interval
pieces each attached at just one end. Thus the
ordinary test on this family is simply the
existence of an unmentioned value on each track.
It can disagree with the answer for the prescribed
layers.

\subsection{Two uses of signs}\label{px:signs}

A signed graph in which arbitrary \emph{pairs}
of sites are bought for one unit already gives
a $\mathsf{W[1]}$-hard problem by
Theorem~\ref{pair:main}. Give every edge sign
one. Balance is bipartiteness. In the paired
OCT construction a purchase of one pair replaces
exactly two physical deletions. Thus the budget
in pair units is half the even budget there.
This is a restriction of the arbitrary signed
problem. In Section~\ref{init:repair} each
signed state has a single underlying location.

\subsection{A different orientation for each request}

Let $G$ be bipartite with a fixed bipartition $L,R$. A request
specifies directions on two edges. We buy one set of at most
$k$ eligible vertices. The endpoints of prescribed edges are
protected. Every request must extend to a transitive orientation
of the survivor, with a separate orientation allowed for each
request. This last quantifier is crucial.

Give a direction sign zero if it points from $L$ to $R$ and
one otherwise. Form the \emph{conflict graph} on the prescribed
edges. Join two when some request gives them opposite signs.
A request giving the same edge both directions is immediately
infeasible.

\begin{proposition}[Independent orientation requests]\label{px:independent}
This problem and Vertex Multicut reduce to each other at the
same budget. The reductions preserve an upper bound on the
biclique cover number of the conflict graph and the demand
graph, respectively. Edge Multicut also reduces to this
orientation problem at the same budget.
\end{proposition}
\begin{proof}
At a vertex of a transitively oriented triangle-free graph
all edges point in or all point out. Otherwise a directed
two-edge path requires an edge between its ends. Consequently
every connected bipartite component with an edge has exactly
two transitive orientations, each of constant sign. Conversely
both signs work since neither permits a directed two-edge path.

\step{Project the conflicts}
For a prescribed edge $e$ write $\ell(e)$ for its end in $L$.
Its ends survive together. A request of equal signs extends
automatically. For opposite signs extension is equivalent to
\[
                    \ell(e),\ell(f)\ \text{disconnected in } G-X .
\]
A coincident pair rules out every solution. Otherwise use these
pairs as the demands of Vertex Multicut, with eligibility unchanged.
Projecting each shore of a covering biclique under $\ell$ gives
a biclique of demands. If the projected shores overlap then a
coincident pair has already certified failure.

\step{Realize the demands}
Subdivide every edge of a Vertex Multicut instance once,
protecting the new vertices. The original sites, with their
original eligibility, form one shore of a bipartition. For each
demand endpoint $v$ attach a path $v a_v b_v$ with two new
protected vertices. Use its outer edge $e_v=a_v b_v$ for
\emph{every} demand incident with $v$. Ask for opposite signs
on $e_v,e_w$ for a demand $vw$. If $v$ is bought, $e_v$
becomes isolated from all other prescribed edges. If both
endpoints survive, their outer edges communicate exactly when
$v,w$ do. Thus the reduction is correct, and the prescribed
edges inherit precisely the demand graph without isolated
vertices. For Edge Multicut instead protect all original sites
and allow the purchase of exactly the subdivision vertices.
\end{proof}

\closingpiece{265pt}

\begin{corollary}\label{px:boundary}
Independent orientation requests on bipartite graphs are
$\wk$-complete in the deletion budget. An effective deterministic
$\rateK$ algorithm would imply $\fastbar$, and a deterministic
polynomial compression would imply $\compbar$. For a conflict
graph covered by a fixed number of bicliques there is both
deterministic $\rateK$ search and a polynomial kernel with
$k'\le k$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{mc:classification} in both directions.
The compression implication uses the edge reduction and
Section~\ref{mc:sec:10}, which strengthens the usual kernel
implication of Cygan et al.~\cite[Section~5]{mc:5}.
For the last assertion use Theorem~\ref{mc:fixed-cover}
between the two transformations. If a projection immediately
fails, one can output two incident protected edges with
opposite prescribed signs at budget zero.
\end{proof}

In particular, asking for a single orientation extending
one consistent list of directions produces at most one
biclique, with shores the two sign classes. Reusing the
deletion set while allowing independent tests changes that
biclique into an arbitrary graph.

%% file: part05.tex
\articlegroup{M}{Long cycles in a binary matrix}
\unit{tinterval}{Chordal bipartite and strongly chordal deletion}
\section{One algorithm for two adjacency matrices}\label{tu:start}

Consider the following question about a binary matrix.
Can we erase at most $k$ indices so that the remaining
incidence has no induced cycle of length at least six?
The choice of what constitutes one index matters.
We allow a row and a column to disappear together.
The obstructions themselves may use different sets
of row and column indices.

For example, an induced six-cycle in the incidence
graph can use rows $a,b,c$ and columns $b,d,e$.
Buying $b$ removes two of its six positions, while
buying $a$ removes just one of them. In either case
the payment is one.

A binary matrix is \emph{totally balanced} if it
contains no submatrix which, up to permutations of
rows and columns, is the vertex-edge incidence
matrix of a cycle of length at least three. In its
bipartite incidence a one represents an edge between
the corresponding row and column. Thus total
balance is exactly chordal bipartiteness of this
incidence. A principal deletion of $X$ keeps the
rows and columns outside $X$.

\begin{theorem}[Total balance on a common submatrix]\label{tu:main}
Fix $b\ge1$. Let $M_1,\ldots,M_b$ be binary square
matrices indexed by the same set $V$. Put
\[
 r=\min\{|R|:\text{the principal matrices on }V-R
                   \text{ are identical and symmetric}\}.
\]
One can find a smallest principal deletion through
budget $k$ making every matrix totally balanced,
or report infeasibility, in deterministic
$2^{o_b(k+r)}N^{O_b(1)}$ time. An index costs one
for its two positions in all the matrices together.
Protection and bounded positive hits are allowed.
The set $R$ need not be given and none of its
members is required to be bought.
\end{theorem}

\begin{corollary}\label{tu:both}
For a single symmetric binary matrix, with
no condition on its diagonal, the time is
deterministic $\rateK$. This includes each of
the following problems on unrestricted inputs.
\begin{enumerate}
\item \prob{Chordal Bipartite Vertex Deletion}.
\item \prob{Strongly Chordal Vertex Deletion}.
\item Deleting rows and columns at separate unit
prices in a rectangular matrix to obtain total
balance.
\end{enumerate}
\end{corollary}
\begin{proof}
For an ordinary graph take its adjacency matrix.
Its incidence is the open bipartite double cover.
A shortest odd cycle, if present, lifts to an
induced cycle of double length. For a bipartite
graph the cover is two copies, with opposite
choices of shores. For the second problem use
the adjacency matrix with ones on the diagonal,
by Farber's characterization~\cite{ex:Farber}.
Both transformations commute with deletion.
For a rectangular matrix $B$ take
\[
               \begin{pmatrix}0&B\\B^\top&0\end{pmatrix}
\]
on disjoint row and column names. The two incidence
graphs on the opposite blocks are copies with
shores interchanged. An original row and an
original column are now different purchase names.
\end{proof}

For two ordinary graphs with the same vertex set,
$r$ for their open adjacency matrices is the
minimum vertex cover size of their symmetric
difference. The same is true using closed neighborhoods.
Thus two graphs can disagree on arbitrarily many
adjacencies at one vertex at a cost of one additional
parameter unit. For two rectangular matrices with
common names one can alternatively use the single
matrix with opposite blocks $B_1,B_2^\top$.
Its incidence consists of the two tests separately
and its asymmetric pairs are exactly the differing
entries. Corollary~\ref{mx:nonsymmetric} uses this construction
to prove $\mathsf{W[1]}$-hardness for one arbitrary
matrix when only $k$ is charged.

\paragraph{What the proof has to supply.}
In the notation following Theorem~\ref{intro:incidence},
deleting an index removes its row and column in both $A$ and
$A+I$. The same argument works for either diagonal.
Theorem~\ref{ib:main} checks a list on the two
shores. We must locate original indices while preserving
the decisions on a supplied set $S$. This is the content of
the next theorem. A supplied modulator here can be
the previous solution in an insertion procedure
together with the next index.

\begin{theorem}[Lists for principal deletion]\label{tu:compression}
Fix $b$ and use the purchases of Theorem~\ref{tu:main}.
Suppose removing a supplied set $S$ leaves all matrices identical
and symmetric with chordal bipartite incidence.
At every fixed rate in $k+|S|+1$ one can give
deterministic linear lists of original indices.
For every feasible purchase through the budget,
one list contains a feasible purchase of no greater
price with the same decisions on $S$. Further
observations can be added to $S$ at their own
size. The construction needs no accelerated
numerical evaluation.
\end{theorem}

The word \emph{linear} always refers to the number
of distinct names, with constants depending on the
rate, $b$ and the fixed clause width. The proof
has three main tasks.
\begin{enumerate}
\item For connectivity with certain rows and
columns omitted, locate a price for a vertex
that occurs in many different tests. Lemma~\ref{ti:center}
places each repeated occurrence within two steps of
one of few centers, with one exception per site.
This has two applications. Theorem~\ref{ti:exact}
preserves terminal answers at the original price.
For preparing the incidence we use
Theorem~\ref{ti:all}, which sets aside more sites
but has no parameter charge for the number of tests.
It applies Theorem~\ref{jump:panel}, also used for
the signed graphs in Section~\ref{ori:sheet}.
\item Enlarge the marked set until every remaining
hole would have to use many marks. Show that
one pair of omissions can serve all parts of
a shortest such hole. A walk using a bounded
number of marks in place of each run then
excludes the hole (Theorem~\ref{tf:detour}).
\item Find purchases that guarantee these walks.
Different tests on the same private graph need
different distance information. A common component
identifier permits us to compare only the information
needed near the current path. At the last step
a fixed palette restores the joint cost of the
row and column (Theorem~\ref{tm:main}).
\end{enumerate}
We will use the first-difference and terminal
observations proved in Section~\ref{chap:observations}.
Their proofs are independent of the results of
this part.
\section{Several restrictions of one incidence graph}\label{ti:start}

Consider a chordal bipartite graph $F$, with shores
called rows and columns. A column may be common to all
rows of a long induced path. It can then hide the
distinction between distant parts of the path in a
connectivity test. We will ask the question after
excluding such columns, and apply the same operation
on the other shore. A deletion is paid for just once,
even if the site occurs in many of the tests.

For a subset $C$ of columns let $E_C$ be the common
neighbors of its members, with the whole row shore for
$C=\varnothing$. Use the transposed notation for
a set $Z$ of rows. A \emph{mask} in this chapter is
a pair $(C,Z)$ inducing a complete bipartite graph,
allowing either shore to be empty. Its \emph{interval}
is the induced graph
\begin{equation}\label{ti:interval}
       I_F(C,Z)=F[(E_C-Z)\cup(E_Z-C)] .
\end{equation}
This use of masks is separate from the eight-bit
description in Theorem~\ref{ord:dict}. The graph
in~\eqref{ti:interval} is computed before buying any sites.
In particular, buying a column in $C$ does not enlarge
the row set in this test. When we do restrict a mask
to a smaller host we say so explicitly.

Write $I_i=I_F(C_i,Z_i)$ for the interval of the
$i$th mask. Fix compatible orders as in
Section~\ref{arms:gamma} and read indicator vectors
in decreasing order within each shore. The masks have
\emph{protected first differences} if, on either shore,
the first differing position of any two distinct
vectors is protected. A mask may still contain eligible
sites. For the general case put
\[
 \rho=\dim_{\mathbb F_2}\operatorname{span}
    \{\chi_{C_i\triangle C_1}\}\ +\
      \dim_{\mathbb F_2}\operatorname{span}
    \{\chi_{Z_i\triangle Z_1}\},
\]
with $1\le i\le m$, restricting both kinds of vectors
to eligible positions. Set $\rho=0$ for $m=0$.
In particular $\rho\le 2\max(0,m-1)$.

For $p$ specified terminals we read their physical statuses,
and also survival and pair
connectivity in every $I_i-X$. A connection requires
both ends present. Denote the entire Boolean answer
vector by $A(X)$. The next theorem keeps the answer
exact. Section~\ref{ti:panel} will instead require
only a set whose removal breaks prescribed connections,
and will eliminate the dependence on $m$ altogether.

\begin{theorem}[Connections in several intervals]\label{ti:exact}
Let $m$ masks on $F$ and $p$ terminal sites be given.
Allow protection, unit purchases and positive purchase
clauses of fixed width. Impose bounded-arity relations
on $A(X)$ and $q$ further Boolean choices. Put
$t=k+p+m+q+1$.
\begin{enumerate}
\item With protected first differences, at every fixed
rate in $t$ there are deterministic linear lists of sites.
For each affordable reference $X$ satisfying the positive
clauses, some list contains a purchase $Y$ satisfying
them with
\[
       |Y|\le |X|,\qquad A(X)=A(Y)=A(X\cup Y).
\]
Decision, minimization through $k$ and recovery take
deterministic $2^{o(t)}N^{O(1)}$ time.
\item For arbitrary eligibility the same conclusions
hold with an additional factor of at most
$\binom{k+\rho}{\rho}$ in time and number of lists.
Individual lists still have linear size in $t$.
In particular we have the first bounds at scale
$t+\rho\log\log(\rho+4)$, hence also at scale
$t+m^{1+\delta}$ for every fixed $\delta>0$.
\end{enumerate}
\end{theorem}
We can require agreement on additional specified
statuses by including their sites among the terminals,
or by observing them directly in the proof. Charge
each such name once. Terminals outside a specific
interval have a constant absence flag for that interval.

The difficulty is the number of occurrences. With
$m$ masks a single terminal can have $m$ distinct
components. A single purchase may also affect all $m$
graphs. We first compress the terminal answers,
then prove that only one occurrence of each unobserved
name needs to carry a price. The following fact permits
us to remove a bought mask letter from the underlying
graph in the last step of the proof.

\begin{lemma}[Bracketing a path]\label{ti:bracket}
Delete arbitrary sites from $F$. Suppose two edges
remain in the original interval. Their endpoints
are in one component of the surviving interval if
and only if the edges are connected in the surviving
graph off $C\cup Z$.
\end{lemma}
\begin{proof}
One implication is inclusion. For the other take
a shortest path between the endpoint sets off
$C\cup Z$. If its length is zero or one, no extra interior
vertex is needed. Otherwise extend this path at
both ends by the unused ends of the given edges.
This longer path is induced. A chord from an unused
end to the first step beyond its partner is impossible
by bipartiteness. Any farther chord, including one
between the unused ends, contradicts shortestness
between the endpoint sets. Every column of $C$
sees both row ends of the given edges and hence
all intervening rows by the consecutive-contact
property of Section~\ref{ib:beta}. The same argument, transposed,
uses $Z$. In using consecutive contacts one can
restore the single mask letter as a witness in $F$,
even when it was bought. Thus every required site
belongs to the original interval.
\end{proof}

The edge condition cannot in general be omitted. Take the
path $p,u,x,v,y$ with columns $p,x,y$ and mask
$(\{p\},\emptyset)$. Its interval has the edge $ux$ and
the isolated column $y$. Buy $p$ and also remove it from
the mask. Now $x$ and $y$ communicate through $v$ in the
enlarged interval. We will always test activity in the
original interval before using such an enlargement.
\section{A linear number of terminal occurrences}\label{ti:read}

One terminal may occur in all the intervals. We first
show how to name a few occurrences that together suffice
for the questions on every terminal. An offer in this
section consists of a branch, its tests on specified
deletion bits and a set of positions whose statuses
are read. A bounded lookup uses a table on a bounded
number of those bits, with the bound allowed to depend
on the fixed rate. Whenever the branch tests are only
individual pins, the tables are correct throughout
the Boolean cube left by these pins, even beyond the
budget. A linear bound below is at scale $k+p+m+1$,
unless further controls or observations are specified.

We first work with arbitrary eligibility, including
eligible mask letters.

\begin{lemma}[Next positions]\label{ti:next}
For a fixed $d\ge1$, linear observations suffice to determine
the distances through $d$ between the given sites in
all surviving intervals, including whether an answer is
larger. We may require the interior to lie in a common
specified set. The procedure is deterministic at any
fixed rate, uses only individual pins as branch conditions,
and every answer is a bounded lookup. The exponent on
the input length depends only on $d$. The first step
described below, including its identity, is available
by the same kind of lookup.
\end{lemma}
\begin{proof}
Use the orders in~\eqref{arms:rule}. Write $D$ for
the allowed interior sites that still survive. In a
given interval let $v$ be a row of the interval and
$f_i(v)$ its greatest column neighbor in $D$ in
that interval, allowing a missing answer $\bot$ when the
set of choices is empty. The test
does not require $v$ itself to belong to $D$. Let
$x$ be the earliest row in $\{v\}\cup Z_i$. Choose
the greatest column of
\[
                         (N(x)\cap D)-C_i
\]
and test whether it sees $v$ and every row of $Z_i$.
On failure the answer is missing. Indeed any witness
of existence sees this entire row set, so by the
order rule a greater neighbor of the first row does
too. If the first two edges of a path from $v$ go
to a later row, the replacement also sees that row.

The computation for all starts under consideration
is by first differences. Make a binary word of
$N(v)$ for each start and one for the first row
of every nonempty $Z_i$, as well as the words of
$C_i$, on the allowed column ground read in decreasing
order. For the compared words $C_i\subseteq N(x)$
by interval membership and completeness of the mask.
The candidate is exactly their first surviving
difference. Section~\ref{side:matrix} gives the required
lookups. All answers belong to the columns observed in
Lemma~\ref{side:linear}, so the set of possible next
positions has linear total size. The commitments, the sample and the
remaining individual decisions in that proof are
pins. An intended purchase of size at most $k$ determines
a covering choice. Correctness of the resulting
lookup under those pins uses no bound on the other
bits.

Transpose, then repeat this construction from the
enlarged set of possible starts for $d$ rounds in
total. Write $P_j(u,v)$ for a walk of length at
most $j$ with interiors in $D$, using only surviving
vertices of the interval. For valid endpoints use
equality at $j=0$ and equality or adjacency at $j=1$.
Treat a missing argument as failure. For $j\ge2$ use
\[
 P_j(u,v)=P_1(u,v)\ \lor\ P_{j-1}(f_i(u),v)
                       \ \lor\ P_{j-1}(u,f_i(v)).
\]
A positive test expands
to an allowed walk. Conversely a shortest allowed
path is induced. From at least one end its first
comparison over two steps is increasing by
Section~\ref{arms:gamma}, so the greatest neighbor
keeps the next edge. Missing endpoints give no
connection. The bounded depth and bounded choices
per lookup prove the assertion. We can tabulate the
entire finite tree of possible answers, so an adaptive
query here still gives a table on a fixed bounded set
of observed bits.
\end{proof}

\subsection{One center for many occurrences}\label{ti:centers}

An \emph{occurrence} specifies a site and an interval.
Identify repeated masks. A site is \emph{active} in a graph
if it belongs to the graph and has a neighbor there. We need
two uses of this definition. For recording connections we
look at the graph left after purchases. For locating a price
we first exclude a set of observed sites, whatever their
eventual purchase status. The following lemma uses a set $B$
for either exclusion. It makes no assumption on $|B|$.

Use $m$ distinct masks $(C,Z)$ with protected first
differences as in Theorem~\ref{ti:exact}. On each shore
write a set as the decreasing list of its members. A first
difference means the greatest position of the symmetric
difference, as in the indicator vectors. Take minima
of empty sets to be $+\infty$.

\step{Two priority orders per interval}
The column list for $I=I_F(C,Z)$ consists of
\begin{enumerate}
\item all columns $c$ of $I$ above $\min C$ with a neighbor
in $I$, in increasing order of their least such row, with
fixed ties, followed by
\item all remaining columns of $I$ in decreasing order.
\end{enumerate}
Define the row list by transposition. Each nonempty list has
one potential center, its first available member. We specify
availability below. All lists are made in the original graph.

\step{Prefixes on the protected positions}
Keep only protected letters in the decreasing lists.
Distinct words on the same shore remain distinct. For
the column words form a prefix tree. For each distinct
column word $C$ form a second tree on the row words $Z$
paired with it. A \emph{child letter} of a whole word
is the letter on an edge leaving that word towards a
longer word. We record $(C,w)$ in the first tree and
$(C,Z,r)$ in the second. Build the transposed trees as well.

A tree on $s\ge 1$ whole words has at most $s-1$ such
records. Charge a child to a nearest whole descendant
in its branch. The descendant determines its nearest
strict whole ancestor and the child used. A shortest
word receives no charge. Thus if there are $c$ distinct
column words, the two levels together give at most
\[
             (c-1)+\sum_C(\#\{Z:(C,Z)\text{ a mask}\}-1)
                       =m-1
\]
records when $m>0$. The same count holds after transposition.

Here is why the protected trees suffice. Delete any subset
$B$ of eligible sites from the words. If one resulting
word extends another as a list, its next letter is the
first surviving difference. This is the original first
difference and is protected. Further restriction to
protected positions retains the shorter prefix and that
next letter. Consequently the record is present in our
tree, which may also contain records unused at this $B$.

\step{Fixing the intervals of the child letters}
A second-tree record $(C,Z,r)$ always gives the protected
row $r$ in $I_F(C,Z)$. It lies outside $Z$ and sees $C$
by the mask furnishing the longer word. A first-tree record
$(C,w)$ needs an interval too. In the protected neighborhood
of $w$ in $F$, read only the protected rows, in decreasing
order. Among the row words paired with $C$, take the one
whose protected subsequence is the longest prefix of that
list. If there is no such word, ignore this record.
Otherwise the word $Z$ is unique, $w$ is adjacent to its
protected members, and we use $w$ in $I_F(C,Z)$ if it
belongs there. Make the transposed choices as well.

\begin{lemma}[Centers and private occurrences]\label{ti:center}
For each priority list with an entry outside $B$ take a
winner no later than its first such entry. The winner may
belong to $B$. Each occurrence active in $I-B$ can be
assigned a center in $I$ or left private, with these
properties.
\begin{enumerate}
\item Each physical site has at most one private occurrence.
\item For $m>0$ there are at most $4m-2$ center occurrences.
There is one possible winner per priority list and one
possible protected center per tree record.
\item An assigned occurrence reaches its center in at most
two steps in $I$, with any middle vertex outside $B$. A
two-step assignment uses a list winner or a second-tree
center. All centers supplied by the trees, including
their intervals, are fixed before $B$ is given.
\end{enumerate}
The choice of list, record or private occurrence uses only
the original input and, starting from the site, two successive
greatest neighbors in $I-B$. It is independent of the
identity of a priority winner.
\end{lemma}
\begin{proof}
Consider a row $v$ active in $I-B$. Let $w$ be its greatest
neighbor in this graph and $r$ the greatest neighbor of
$w$ there. We may have $r=v$.

\step{Use a priority list}
If $w>\min C$, the column winner $b$ is in the first
part of its list. Its earliest interval neighbor $u$
satisfies $u\le v$, by comparison with $w$. Both $u,v$
see $\min C$, and $b>\min C$. Hence $v$ sees $b$
by~\eqref{arms:rule}. If $w<\min C$ but $v>\min Z$,
then $b\ge w$ by the list order. The row $\min Z$
sees $w,b$, and $v$ sees $w$. Again $v$ sees $b$.
This proves the direct assignment whenever
\[
                      v>\min Z\quad\text{or}\quad w>\min C .
\]
If neither holds but $r>\min Z$, use the direct argument
with the shores reversed at $w$. The row winner is reached
through $w$. All uses of the order rule concern the original
graph. The minima can belong to $B$.

\step{Use a protected letter}
The remaining case has
\[
                 v<\min Z,\qquad w<\min C,\qquad r<\min Z .
\]
The neighborhoods in $F-B$, in decreasing order, start as
follows, with a set denoting the entire decreasing list.
\begin{equation}\label{ti:prefixes}
 \begin{aligned}
       N_{F-B}(v)&=(C-B),\ w,\ \ldots ,\\
       N_{F-B}(w)&=(Z-B),\ r,\ \ldots .
 \end{aligned}
\end{equation}
Indeed a larger neighbor than $w$ outside $B\cup C$
would see every row of $Z$ by~\eqref{arms:rule} at
$v,w$. It would contradict maximality in $I-B$.
The second prefix follows by transposition.

If $(C,Z,r)$ is recorded, assign $v$ to $r$ via $w$.
All uses of this record specify the same interval.
Otherwise $Z-B$ is the longest whole row word at $C$
prefixing the second list in~\eqref{ti:prefixes}.
A longer one would have recorded $r$. Thus $C,w$
determine $Z$, since the words remain distinct.
Suppose $(C,w)$ is recorded. Then $w$ is protected.
The protected subsequence of $Z$ prefixes the protected
neighborhood of $w$, by~\eqref{ti:prefixes}. If this
is the longest such prefix, the first-tree record has
placed $w$ in this very interval. Use it directly.
Otherwise the next protected row $a$ on a longer prefix
is a recorded child of $Z$. It sees $w$ and belongs to
$I$ by the second-tree rule. Assign $v$ to $a$ through
$w$. This extra case allows us to place all the centers
before seeing $B$.

\step{Leave the site private}
Without either record, $C-B$ is the longest whole
column word prefixing the first list. Hence $v$
determines $C,w$ and then $Z$. This proves uniqueness.
The argument for a column start is the transpose.
The lists on the two shores have already been counted,
so the total number of centers is at most
$2m+2(m-1)$.
\end{proof}

\begin{lemma}[Balls covering repeated sites]\label{ti:balls}
For $m$ distinct masks, with no protection hypothesis,
one can find in polynomial time at most $4m$ balls of
radius two in total, each in its own interval, such that
the active sites outside the assigned balls are pairwise
disjoint across the intervals.
\end{lemma}
\begin{proof}
Declare every site protected for this calculation, take
$B=\emptyset$ and use the first entry of each nonempty
priority list. Place a ball at each center in its
interval. By Lemma~\ref{ti:center} every active occurrence
outside the balls is private.
\end{proof}

\begin{corollary}\label{ti:mass}
Give sites nonnegative lengths at most $\eta$. For
each of $m$ distinct masks take a shortest path
between two distinct connected sites of its interval,
including both ends in the length. The sum of these
lengths is at most $\sum_v x_v+20m\eta$, where
$x_v$ is the length at $v$.
\end{corollary}
\begin{proof}
Between the first and last visits of a path to a
ball assigned to its interval, the walk through
the center costs at most $5\eta$. These portions
cover all its visits to assigned balls. The other
sites are charged only once by Lemma~\ref{ti:balls}.
\end{proof}

\subsection{Reading a label for each terminal}\label{ti:reading}

\begin{lemma}[Sharing component labels]\label{ti:slots}
Under the protected first-difference condition, after the
observations of Lemma~\ref{ti:next} through distance four,
at most $p+4m$ slots suffice for all active occurrences of
$p$ sites. For every setting respecting the pins, occurrences
using one slot are in the same interval at pairwise distance
at most four in its survivor. The slot or inactivity of
each occurrence is a bounded lookup. Thus at a fixed reference
one can store a component identifier for every active
occurrence using only linearly many scalars.
\end{lemma}
\begin{proof}
Use the deletion set for $B$ in Lemma~\ref{ti:center}.
Take the first surviving member of each priority list
when it exists. Reserve a slot per list and per record
and one private slot per given site. The center of a
used shared slot survives. The two assignments to it
give distance at most four. To compute a slot we need
only activity and the two successive greatest neighbors
on the surviving interval, which are bounded lookups
by Lemma~\ref{ti:next}. In particular we need no lookup
for the identity of the center itself.
\end{proof}

\paragraph{Choosing actual probes.}
For each slot take the first active occurrence
assigned to it in a fixed order, or a final dummy.
Use Lemma~\ref{s:lem:first} on the bounded lookup
indicators to offer linear total occurrences
including these representatives. Keep the individual
statuses read in Lemma~\ref{ti:next}. Each active
terminal is connected to its representative by a
path of length at most four in every physical
mask agreeing on the observations. Thus it suffices
to preserve the partition of the offered occurrences
in each interval. Inactive terminals have no
connections to other sites. For an optional terminal
we may use a protected leaf as a probe, still reading
the actual terminal's status. To put the probe on
a given shore use a pendant path of length one or
two. Exempt its original endpoint from local changes.
Probes are added only to the particular interval,
never to the host defining masks.

For later Boolean evaluation choose one offered
answer per slot, using a linear total number of
selection bits and binary gates for the disjunctions.
A chosen answer has to be active and all earlier
occurrences inactive, including earlier occurrences
that were not offered. Each requirement reads a
bounded table. There can be polynomially many such
requirements. To use any two chosen representatives
in a further condition, write the condition separately
for each possible choice, guarded by their selection
bits. This requires no variable per terminal pair.
\section{Changing one occurrence without changing a payment}\label{ti:local}

We distinguish the status of a physical site, which
determines its cost, from its presence in an auxiliary
graph used to read connections. For example, it may be
possible to omit a row from one connectivity test but
necessary to buy that row in another. We first prove
a statement local to the auxiliary graphs.

Take a family of chordal bipartite graphs with physical
names, each occurring at most once per graph. Different
graphs can share names. Allow permanently held positions,
including protected probes, and a specified list of
occurrences exempt from changes, which we tag at the outset. Give a list of
\emph{anchors}, which are positions with a status that
can be read, possibly absent. In the next lemma charge
each probe, anchor and exemption by occurrence. A
\emph{tag} at a position requires keeping its actual
status there. Globally committed purchases are absent
in every graph, and are charged by name only.

\begin{lemma}[Local comparisons]\label{ti:passes}
Let $a$ count the probes, anchors and initial tags,
all by occurrence. A probe is a protected vertex.
Observe an optional probe's original endpoint and
attach a protected pendant probe as above.
At every fixed rate in $k+a+1$ there are deterministic
branches imposing pins and bounded-width conditions
on linearly many physical statuses, introducing at
most linearly many tags. Every purchase through $k$
has a covering branch. For every setting satisfying
a branch the following comparisons are possible.
\begin{enumerate}
\item With column anchors, any eligible untagged row
touching a held anchor can be inserted or removed.
\item With row anchors, an eligible untagged row $v$
can be inserted or removed if it has a route $v,w,r$
to a held anchor $r$ in this graph, where $w$ is
protected or an untagged column. The column need
not be present. It cannot be a globally committed
purchase of this calculation.
\end{enumerate}
In each assertion the indicated changes can be
made independently and simultaneously without
altering the partition of the probes. The same
holds with shores reversed. For these comparisons
the other occurrences need only respect the local
tags, branch tests, protections and global absences
of this calculation. They need not agree in different
graphs or respect a budget.
\end{lemma}

\begin{proof}
We give the details of how to use the component
orders of Section~\ref{side:paths} when only some
rows are to be changed. In a part let $D$ be a
set of held positions forming a bounded number
of connected components. Use as candidates any
specified eligible untagged rows outside $D$ touching
$D$. At each ordered pair of distinct components
$A,C$ of $D$ use the order in Lemma~\ref{side:prefix}
on the candidates touching $A$. Once the first
surviving member of each order is fixed, all other
candidates may be omitted if not needed as a first
member in any order.

Indeed leave all noncandidates at their given statuses.
At every candidate on a connecting walk detour to
$D$ and back. A stretch between visits to components
of $D$ can now use candidates only at its first and
last internal positions. When the components differ,
shorten the stretch using its vertices and the two
components. After its first candidate at $A$, if
one is used, the suffix together with $C$ is connected
outside $N[A]$. Otherwise the stretch shortens.
For a single candidate joining the components take
$C$ itself as suffix. The first surviving row of the
order therefore reaches the suffix by
Lemma~\ref{side:prefix}. Replace, shorten and repeat
from the other end if necessary. Components that
coincide need no comparison. Thus the reduced
graph using only the required first candidates gives
the same partition for every extension that keeps
the first answers unchanged. No assumption about
the noncandidates touching $D$ was made.

\paragraph{Direct changes.}
Put all probes on the column shore by protected
pendant paths. Tag the original anchors, probes
and optional probe endpoints. Apply
Lemma~\ref{chain:split} to the column join trees
as in Section~\ref{side:paths}, counting all anchors
as marks before knowing which will survive. Bought
centroids are removed globally. Held centroids
are tagged and serve as common marks in their
children. Dropping a mark can only decrease the
potential in that calculation. A retained splitting
position stays held. The bound there therefore
gives a linear total of marks over parts with at
least two marks, and at most a fixed $L$ per such
part. A part with at most one mark cannot affect
a connection between marks elsewhere.

Try all local patterns on the marks of each final
part, without taking a product over parts. For
one pattern delete the missing marks locally,
use the held ones as $D$ and list all eligible
untagged rows touching them. Use the orders
just proved correct. The number of orders over
all parts and patterns is $O(2^L L^2(a+1))$.
Expose a first surviving candidate by the block
procedure of Section~\ref{side:paths}. A failed
full block buys all its positions globally and
a successful one requires some survivor. For
a last short block expose all its positions.
Tag all exposed occurrences, throughout their
own input graph. The logarithmic cost of these
histories can be made arbitrarily small by taking
the block size large after fixing $L$.

In every part where the row is used, it sees
a held local mark whenever it touches a held
anchor in the graph. A trace leaving the part
to reach that anchor passes through a retained
splitting column. All first answers therefore
stay unchanged on arbitrary indicated row changes.
Glue the actual partitions through the held
splitting columns, as in Section~\ref{side:paths}.
This proves the first assertion, including changes
at rows that were absent before the comparison.

\paragraph{Changes through a possibly absent middle.}
Split instead on the row join tree with the anchors
and probes on that shore. To move a protected
probe to the other shore one may append a leaf.
Connectivity among the original probes is unchanged. Use the preceding local
calculation first on the columns meeting held row
marks, simultaneously for every part and possible
mark pattern. Tag the exposed columns. In each part,
temporarily restore all the remaining untagged
eligible columns adjacent to its held marks, except
global purchases of this first calculation. This
local operation preserves the marked partition
for arbitrary ordinary row statuses. Include these
columns, the held marks and all their originally
protected column neighbors in $D$. Each component
of $D$ contains a mark. The eligible tagged
columns stay outside $D$ with their actual statuses.

Now apply the component orders to the unmarked
eligible rows touching $D$. Use another set of
prefix blocks and tags. At a route in the statement
the middle $w$ touches a held mark in the part
of $v$. If the anchor is outside, the first split
towards it supplies that mark by connectedness
of the trace of $w$. Hence $w$ was included in
$D$. Make the desired changes, then undo the
temporary column restorations. The first comparison
continues to apply, since only ordinary rows changed.
A column shared between parts has its original
status again before gluing. This proves the second
assertion.
\end{proof}

\paragraph{Combining comparisons.}
A fixed number of passes on the same graphs can
use the union of the tags, retaining the local
status tests of each pass. For direct changes the
anchors stay held where needed. For changes in
two steps the status of an untagged middle in its
own pass is immaterial. Thus we may make such
changes successively even when the middle was
changed elsewhere. For a separate comparison
using only an earlier pass, later tags need not
be kept in that comparison. In particular an
otherwise untagged middle that was paid at a
later step can temporarily be restored by an
earlier direct pass. The actual purchase is never
modified in this interpretation.

\begin{corollary}\label{ti:near}
Suppose every held nonisolated occurrence among
a specified family of eligible occurrences has
a route of at most two surviving edges to one
of a linear number of anchor occurrences. Then
one can omit all the specified occurrences except
linearly many tags, preserving probe connections.
The assertion holds at every setting with this
coverage and the branch conditions.
\end{corollary}
\begin{proof}
Apply both two-step passes. For a held exceptional
middle use that middle as an additional anchor
in a direct pass. Include the original direct
anchors as well. A new tag in this last step
does not change the earlier comparisons. A held
isolate has no effect and an absent occurrence
was already omitted. All changes for this conclusion
are removals.
\end{proof}

\begin{lemma}[Reducing a set of repeated names]\label{ti:tag}
Assume the protected first differences of
Theorem~\ref{ti:exact}. Given $b$ eligible names
and a linear list of probes and tags on the
intervals, at scale $k+b+m+1$ all but linearly
many of the occurrences of these names can be
omitted while preserving the probe answers.
The comparisons use bounded-width branch conditions
and linear observations, with no need to know
the assignment.
\end{lemma}
\begin{proof}
Use the observations of Lemma~\ref{ti:next} through
distance four with the $b$ names as starts. On any
survivor use the assignments of Lemma~\ref{ti:center}
with its deletions for $B$. The tree centers come with
their intervals. We need to find the private occurrences
to exempt and the possible priority winners to use as
additional anchors.

\step{A small set of private occurrences}
Work on the Boolean cube left by the individual pins
of Lemma~\ref{ti:next}, before imposing any further
requirements. The event that a given occurrence
is active and private is a lookup on at most $c$
free bits, for a constant $c$. Test these tables for
nonemptiness. Each nonempty event has probability
at least $2^{-c}$ on the uniform cube. By
Lemma~\ref{ti:center} each name is private at most
once at any setting. Summing probabilities shows
that a name has at most $2^c$ possible private
occurrences. This uses correctness on the entire
cube, since purchases on it can exceed the budget.

\step{A small set of possible sites}
Expose each of the two priority lists per interval
in prefix blocks as in Section~\ref{side:paths}.
Skip global purchases. A full block either has a
survivor, required by a clause, or is bought in
full. Read all statuses on the final block, even
when it is short. Thus a linear total of positions
contains every first survivor on this branch.

Use those occurrences and all tree centers as
anchors. Tag the possible private occurrences.
Every other held active start reaches a held anchor
within two surviving steps. Corollary~\ref{ti:near}
proves the result. The additional tests never
enlarge the cube used in the nomination count.
\end{proof}
\section{Charging a repeated site in only one interval}\label{ti:where}

The price argument needs a comparison stronger than
omitting visible neighbors. A site may have to pay
for a connection in one graph and be harmless in
all the others, even if its only route to a held
anchor in those other graphs passes through a
purchase. We state separately the part of the
construction that can be used after the observations
have been chosen.

\begin{lemma}[Locating the price]\label{ti:location}
Use the protected first differences of
Theorem~\ref{ti:exact}. A nominal anchor is a
candidate anchor at a specified occurrence. At scale $k+m+1$ we can
offer a linear set $H_0$ of physical names, linear
lists of nominal anchor occurrences among them,
and priority conditions on linear observations.
For every purchase of at most $k$ a branch covers
its statuses. On each branch the following holds
for every setting satisfying its conditions.
For any set $B$ of eligible sites including all
eligible priority observations and commitments,
work in the original intervals minus $B$. For
every site $v$ outside $B$, in all but at most
one of the intervals in which it has a neighbor
outside $B$, we can designate its occurrence for
one of the following reasons.
\begin{enumerate}
\item It touches a held nominal anchor.
\item It reaches a held nominal anchor in two steps,
with middle outside $B$.

\end{enumerate}
The nominal occurrences are fixed before $B$.
The designations depend on the branch, graph and $B$.
The indicated held anchor may be a winner determined
only by the observed priority statuses. It is an
anchor in the original interval, possibly itself in
$B$. The statement also applies to protected starts.
\end{lemma}

\begin{proof}
Use the priority lists of Lemma~\ref{ti:center}.
Process them in prefix blocks as in the proof of
Lemma~\ref{ti:tag}. Include in $H_0$ all exposed
names and all child letters on both shores.
Take every possible priority winner as a nominal
anchor in its interval and include all the protected
tree centers fixed in Section~\ref{ti:centers}.

For any allowed $B$, consider a list having a
member outside $B$. Its first survivor is no later
than its first such member. Indeed, skipped sites
have been globally committed and lie in $B$. A
stopping full block has a survivor. In a final
short block all eligible sites belong to $B$, and
any protected site survives. Here the two sets of
sites play different roles. A winner may be in
$B$, and a site outside $B$ may itself be bought.

Apply Lemma~\ref{ti:center} to $B$ with these
winners. Designate each nonprivate occurrence
by its direct or two-step assignment. The choice
depends on the list to be used, and the comparison
works for any actual winner meeting the preceding
bound.

\end{proof}

\paragraph{A comparison we will use twice.}
Here is the exact order of operations when a
linear set of probe occurrences and additional
status observations has been specified after
choosing $H_0$. On the original intervals first
run both one-step and both two-step passes
of Lemma~\ref{ti:passes} for the nominal
anchors. Include in $B$ all \emph{eligible}
names observed or committed so far, including
all eligible tags and anchors and the extra
status observations. Keep their statuses on
the physical ground. Use Lemma~\ref{ti:location}
on this $B$. The passes just made already cover
all possible centers.

Drop designated eligible occurrences outside
$B$, except tags. Each designation gives an
allowed comparison. In particular the two-step
middles are either protected or untagged in
the two-step passes. We obtain two statements
about the probe partitions, both relative to
the same physical assignment satisfying the
observations.
\begin{enumerate}
\item Making the indicated drops in the interval
graphs preserves the probe partitions.
\item In a \emph{separate} copy of the undropped
graphs one can instead restore every middle
of a two-step approach. This too preserves the
probe partitions. Each such middle touches
a held anchor and the corresponding direct
pass applies.
\end{enumerate}
Neither comparison pays for a local copy of
a deleted name. Both will matter when we use
the lemma for long cycles.

\subsection{The exact connection theorem}\label{ti:price}

\begin{proof}[Proof of Theorem~\ref{ti:exact} with protected first differences]
\step{Fix the observed statuses} Take the probes and observations from
Section~\ref{ti:read}. Reserve a minimal subhitter
of the positive clauses by Lemma~\ref{S:lem:positive}
and observe the offered names. Use the comparison
just described, also applying Lemma~\ref{ti:tag}
to $B$ on the original intervals, exempting the
earlier tags. Keep the union of local tags of all
passes. First remove the permitted occurrences
of $B$. The short coverage used to justify their
removal holds on the actual assignment. Now make
the designated drops outside $B$. Their anchors
were exempted and none of the required two-step
middles was in $B$. Later observations have their
actual statuses throughout the price comparison.

\step{Remove the remaining repetitions}
Only a linear number of occurrences of $B$ are
left. An untagged occurrence outside $B$ with
no original neighbor outside $B$ can now meet
only these remaining occurrences. Use them as
nominal anchors for direct passes on each shore.
An occurrence with no held neighbor can simply
be discarded for connectivity. Whether its
neighbors are held depends only on the fixed
statuses on $B$. This removes all these occurrences
apart from linearly many tags. A position made
a tag in a later pass is always kept where it
is needed. Equivalently apply the last direct
passes in the graphs after the previous drops,
with all previous tags there exempt. Local
isolates other than probes play no role.

\step{Charge the surviving copies}
Apart from the tags, every eligible name has
at most one remaining occurrence over the interval
graphs. Split off the tags as distinct sites with
their true statuses observed. Give each physical
eligible name one primary position, isolated if
it has none. If a tagged site is a further copy,
observe its primary position as well. Take the
disjoint union, keeping all permanent positions
and probe leaves as local protected sites. The
graphs are still chordal bipartite.

Let $D$ be the extra copies and $\nu(d)$ the name
of copy $d$. For a purchase $U$ on the physical
sites its expansion $\widehat U$ has cost
\[
       |\widehat U|=|U|+\sum_{d\in D}[\nu(d)\in U].
\]
Use Theorem~\ref{old:charge} with budget $k+|D|$,
the actual probes, the observed statuses on primary
and extra copies and the positive clauses on primary
positions. Every copy agrees with its primary before
the exchange, and both statuses are preserved. Hence
the new purchase is also an expansion. The sum over
$D$ cancels, giving $|Y|\le |X|$.

Project back to the physical names. The comparisons
apply to the old, new and common masks, since the
observed statuses agree on all three. At the
common mask one does not need the budget cap to
justify any of the local comparisons. The probe
partitions are thus unchanged in the full intervals,
and the short approaches of Section~\ref{ti:read}
give the asserted terminal answers. Adding the
observed names and taking the underlying physical
names of the offers proves discovery.

\step{Verify one list}
For verification on a domain of $b$ eligible names,
use the short lookups and the representative bits
of Section~\ref{ti:read}, now treating all sites
off the domain as protected. Apply Lemma~\ref{ti:tag}
to these $b$ names. This leaves a linear number
of actual eligible occurrences over the interval
graphs, at scale $k+b+m+p+q+1$. Give each occurrence
a protected pendant neighbor, used as a singleton
marked set in Theorem~\ref{side:main} with no primary
order problem. This does not change the connections
between probes. Its connectivity construction reads
the probe answers by bounded tables with linear
total extra bits. Enforce the projection branches,
the representative tests, all given relations and
the cost on physical bits. All Boolean clauses have
bounded width after the rates have been fixed. Every
accepting mask passes on the full graph by the
comparisons, and every affordable setting has a
covering choice. The fixed-width evaluation and
interleaving of Section~\ref{chap:guide} now give
the result.
\end{proof}

We will use this verification calculation in a
purely structural way as well. At a fixed reference,
the status and connectivity answers on a supplied
linear domain have polynomial nonvanishing tests
on linearly many controls. Take the branch of
the reference, using the actual representative
bits and the true conjunction bits of the local
tables as additional hidden controls. A disjunction
of bounded tests may use the sum of their squares
over the rationals. The same construction can read
a prescribed answer bit of either sign. If the
domain has first been obtained by the preceding
exchange, read the answers on the covering smaller
purchase, which has the same terminal partition.
This observation invokes no Boolean solver.

\closingpiece{350pt}
\begin{proof}[Proof of Theorem~\ref{ti:exact} with arbitrary eligibility]
Before modifying any interval, make the short
observations of Lemma~\ref{ti:next} on the original
graph, including activity at every terminal.
\step{Separate only the words that still differ}
Read the columns in decreasing order. Maintain the
partition of the masks by the already retained column
positions. If the next bit is constant within every
class, skip it. Otherwise a protected column must be
retained. At an eligible column branch between buying
it globally in advance and requiring it to survive.
A purchase removes the column. A retention refines
the classes by that bit and makes the position
protected. Repeat on the row shore with a fresh partition.

To count the binary choices, view a retained column
as a vector on the $m$ masks. Subtract its first
coordinate at every entry, over $\mathbb F_2$.
At a genuine split this vector distinguishes two
masks that agree on all previously retained vectors.
It is therefore outside their span. The number of
retained \emph{eligible} columns is bounded by the
column contribution to $\rho$, by equality of row
and column ranks. The transposed argument bounds
the other contribution.

The scan has at most $k$ purchases and $\rho$ chosen
retentions. Its completed binary histories are
prefix-free, since all other steps are deterministic.
Pad each to $k$ purchase symbols and $\rho$ retention
symbols in a fixed order. The resulting words are
distinct, giving the claimed binomial factor.
For $\rho>0$ its logarithm is at most
\[
       \rho\log\!\big(e(1+k/\rho)\big)
                    =o\big(t+\rho\log\log(\rho+4)\big).
\]
For $k/\rho$ tending to infinity the bound is $o(k)$.
On any bounded range of ratios it is $O(\rho)$,
which suffices whether $\rho$ grows or stays bounded.

\step{Return to the original questions}
After removing the prepaid sites, different projected
words have a held first difference by the scan.
Use the preceding case on the distinct projected
masks, subtracting the prepaid cost from the
budget. Discard clauses already hit and apply the
remaining clauses to the surviving names. Sites of
the earlier short observations that remain must
keep their actual statuses,
which we can require in the observed set of the
price comparison. For two different originally
active terminals use a surviving original incident
edge at each. By Lemma~\ref{ti:bracket} connecting
these edges in the enlarged interval already gives
a connection in the original one, even when a
generator has been prepaid. The converse follows
by inclusion. An inactive end and a repeated end
use just the original activity and status flags.
Apply this argument separately to $X$, $Y$ and
$X\cup Y$ after putting the prepayments into both
purchases. On the fixed scan branch both discovery
and verification use the protected case. The verifier
checks the original lookups and retains the scan
commitments. The binomial factor is incurred once. Observe any
further designated names in the same manner,
adding their number to the scale.
\end{proof}
\clearpage
\unit{tpanel}{One panel for arbitrarily many connectivity demands}
\section{Breaking paths in arbitrarily many intervals}\label{ti:panel}

Here the object we want is a set of eligible sites
whose \emph{whole removal} is sufficient. We call
it a panel. It may be much more expensive than a
reference purchase. We use such panels to determine
which positions to observe, with the actual decisions
at these positions left open. Compare the role of
the modulator in Section~\ref{chap:permutation}. We can
afford to set aside more vertices than the optimum buys,
provided we later charge only the vertices actually used.

A demand prohibits the simultaneous presence of
at most $d$ connections, for fixed $d$. Each connection
has two specified ends in one specified interval.
Different connections of a demand need not use the
same interval. A singleton means survival of a site,
and may also be specified on an extra site outside
the host. The demand can have an ordinary activation
as in Lemma~\ref{ori:filter}, by nonvanishing of a
bounded-degree polynomial in $a$ common controls.

\begin{theorem}[A simultaneous panel]\label{ti:all}
For any polynomially listed masks and demands on a
chordal bipartite $F$ one can offer panels of linear
size at any fixed rate in $k+a+2$, deterministically.
For every setting admitting a purchase $X$ of size
at most $k$ meeting the active demands, some offered
panel meets all of them. Arbitrary sites may be
protected. There is no charge for the number of
intervals or the number of different endpoints.
\end{theorem}

This is an application of Theorem~\ref{jump:panel}.
The difficulty is to specify only linearly many terminal
occurrences when there may be arbitrarily many intervals.
We give first a simpler quadratic bound. It explains
which intervals can require many removals. We will then
prepare jumps for just these intervals. In particular the
linear panel proof does not use the exchange of
Theorem~\ref{ti:exact} or any verifier for an exact price.

\subsection{The intervals that need attention}\label{ti:heavy}

A \emph{leg} below is a connection of distinct vertices.
Treat a connection of a vertex to itself as a singleton
if the vertex belongs to the interval. A conjunction with
an impossible test may be discarded. Use one nonnegative
length $x_v$ per physical site, zero on protected sites.
Write $W=\sum_v x_v$. Put aside the heavy sites
$B=\{v:x_v\ge\eta\}$, where $\eta>0$ is a fixed constant.
For mask $(C,Z)$ define its projection by
\[
             (C',Z')=(C-B,Z-B),\qquad
                  I'=I_{F-B}(C',Z').
\]
Then $I_F(C,Z)-B\subseteq I'$. Equality can fail.

\begin{lemma}[Long projections]\label{ti:long}
Let $\lambda>20\eta$. Call a projection long if some two
distinct connected vertices of $I'$ have inclusive distance
at least $\lambda$ in $I'$. There are at most
$W/(\lambda-20\eta)$ distinct long projections.
If a leg of the original interval survives $B$ and its
ends have distance less than $\lambda$ in $I'$, the leg
has a path of length less than $\lambda+2\eta$ in the
original interval.
\end{lemma}
\begin{proof}
Use one shortest path witnessing each long projection.
Corollary~\ref{ti:mass} on $F-B$ gives
$b\lambda\le W+20b\eta$ for their number $b$.

Take the two end edges of a surviving original path.
In $I'$ a path between their endpoint sets has inclusive
length below $\lambda$. Induce on its vertices and all
four endpoints. The total weight is below $\lambda+2\eta$,
since at most two new vertices are added. In this subgraph
minimize the \emph{number of edges} between the endpoint sets.
The bracketing argument of Lemma~\ref{ti:bracket} now applies
inside the induced subgraph, including when the sets meet
or are adjacent. It gives a path between the original ends
in the original interval, within the stated weight.
\end{proof}

\begin{proposition}[Rounding a fractional cover]\label{ti:quadratic}
Suppose every system of paths realizing one of the
specified demands has total inclusive length at least
one, counting a singleton once and visits with
multiplicity. A panel of size $O_d(W+W^2)$ can be
found in polynomial time.
\end{proposition}
\begin{proof}
Use $\eta=1/(100(d+1))$ and $\lambda=1/(2(d+1))$.
Include the heavy sites. For each distinct long projection
apply Lemma~\ref{pts:bands} on $I'$ to lengths $x_v/\lambda$
and include the returned sites. There are $O_d(W)$ such
graphs by Lemma~\ref{ti:long}, and each costs $O_d(W)$.
Every path surviving these removals also survives
in its projection. Its ends have distance less than
$\lambda$ there before the band cuts, either by this
rounding or by shortness of the projection. Hence a
surviving demand has replacements of total charge below
$d(\lambda+2\eta)<1$, a contradiction.
\end{proof}

For explicit demands one may minimize $W$ in polynomial
time by the path programs in Lemma~\ref{filt:paths}.
For polynomial guards of bounded degree
Corollary~\ref{filt:pre} gives one
polynomial-size panel in $k+a+2$ for \emph{all}
intended assignments. Indeed, joining the required
legs in series produces a common length assignment of
polynomial total for every demand active at any such
assignment. Rounding uses the lengths alone.

\paragraph{Why a single length assignment is insufficient
for a linear bound.}
Let $\ell\ge 4$ and take the $n=\ell^h$ leaves of a full
$\ell$-ary tree of height $h$ as the row shore, in tree
order. Write $E_p$ for the leaves under node $p$. Include
a column on each $E_p$ and, for each internal $p$,
$n+1$ copies of the union of each pair of consecutive
child blocks of $p$. These columns are intervals on
the row order, giving a chordal bipartite incidence.
Indeed on the rows of a hole every used column would
join consecutive rows of the restricted order.

For every internal $p$ mask out the columns containing
$E_p$ and use the empty row mask. The remaining rows
of this interval are precisely $E_p$. A surviving
column meeting them lies within one child or joins
consecutive children. Require separation of every row
of the first child from every row of the last. Length
$1/\ell$ per row and zero per column is feasible,
since a path traverses all $\ell$ children. An optimum
has cost at most $n$, so it cannot remove all copies
of a consecutive pair. It must empty a child at every
internal node. Conversely this suffices. The maximum
number of leaves retained is $(\ell-1)^h$, attained by
retaining the first $\ell-1$ children at each step.
Thus the ratio to the displayed fractional cost is
\[
          \frac{n-(\ell-1)^h}{n/\ell}
                =\ell\big(1-(1-1/\ell)^h\big),
\]
unbounded for $h=\ell$. The linear bound in
Theorem~\ref{ti:all} uses an integral reference.

\subsection{Preparing one family}\label{ti:prepare}

Throughout the rest of the proof put
\[
           t=k+a+2,\quad D=10d+1,\quad
           \eta=\frac1{100(D+1)},\quad
           \lambda=\frac1{2D}.
\]
A family consists of $O_\epsilon(t)$ distinct masks
on one fixed induced restriction of $F$. We first
explain how to prepare such a family, then how to
choose it. Different families can use different
restrictions. All compare to the same $X$, restricted
to the appropriate ground.

\step{Passing to a smaller host}
When removing a set from a host and projecting a
mask, replace a leg by a connection in the projected
interval and at most four singleton tests. They
require both ends of an original interval edge at
each endpoint of the leg. Enumerate all such pairs
of edges avoiding the removed set. Each choice gives
a separate prohibition. If there is no choice then
the original leg cannot survive the removal.

This operation has two implications. First, a new
conjunction true off $X$ would make the old one true
off $X$. Indeed the two surviving edges bracket the
path in the projected graph, which still avoids every
original mask letter. Apply Lemma~\ref{ti:bracket}.
Second, a path in the old interval surviving all sites
put aside supplies both edge witnesses and a path in
the new one. Both implications concern existence of
connections. No equality of the two intervals is
needed.

\step{Securing the differences}
Apply Lemma~\ref{side:linear} to the indicator words
on each shore in decreasing order. Work on the branch
covering the reference. Protect the committed sites.
Put aside the eligible members of every unsuccessful
block and remove them from this host. These operations
cost linear total size at each fixed rate since there
are only linearly many words. Any unobserved letter
is spanned by earlier commitments. Thus two projected
words cannot first differ there. A remaining member
of an unsuccessful block is protected. Apply the
preceding edge expansion and identify duplicate masks.

\step{Fixing the terminals}
Use Lemma~\ref{ti:location}. Take its nominal anchor
occurrences as singleton terminals, and take as $B_0$
all eligible priority observations and commitments.
For every enlargement $B$ the designations in that
lemma give the marks in Theorem~\ref{jump:panel}.
Each reaches a held terminal in at most two steps.
The unmarked nonisolated sites have disjoint names
across intervals. Their induced graphs are chordal
bipartite. This gives $g=1$ and $h=4$. Apply
Lemma~\ref{jump:first} and put aside the resulting
$B_1$. Store its static list of jumps. We need only
the first rounding at this stage.

\subsection{One length per physical name}\label{ti:rounds}

\begin{proof}[Proof of Theorem~\ref{ti:all}]
Each leg is either \emph{waiting}, still in its
original interval, or \emph{prepared}, in one fixed
family with its jump list. Initially all legs are
waiting. A prepared leg never changes family. A
waiting leg moves to a family by two projections,
first removing heavy sites and then securing the
differences. This adds at most eight singletons
per original leg, so $D$ bounds the arity throughout.
All preexisting singleton tests stay on physical names.

\step{Compute common lengths}
For every prohibition use ordinary paths on its
waiting legs and allow at most one jump on each
prepared leg. Expand the bounded choices of jumps
and endpoints. The activation is the original one
times the survival flags at the jumps. Compute lengths
as in Theorem~\ref{jump:panel} on the graphs \emph{before}
the cuts of the prepared families. For a waiting leg
use its original graph. A true realization has a
counted purchase in $X$, since every active jump can
be replaced by a connection off $X$ in its own family.
Use a single application of Lemma~\ref{filt:paths}
across all families. Assign length zero to all
protected sites and all held commitments.
The resulting total length $W$ is $O_\epsilon(t)$.

\step{Round and test the waiting legs}
Add all heavy sites to the panel. In every prepared
family apply the second rounding, starting at its
own $B_1$, with these new lengths. Take the union
of all the resulting cuts. By Lemma~\ref{jump:second}
any surviving prepared leg has a realization of
charge below $6\eta$.

For the waiting legs project the original masks off
the current heavy sites only. Retain the projections
that are long in Lemma~\ref{ti:long}, found by
ordinary shortest paths. Their number is $O_\epsilon(t)$.
If a waiting leg with short projection survives,
the same lemma supplies an ordinary path of charge
less than $\lambda+2\eta$. A surviving singleton
costs less than $\eta$. Thus an active demand without
a waiting leg of long projection cannot survive, since
\[
                  D\max(6\eta,\lambda+2\eta)<1 .
\]
Discard all such demands. In each remaining demand
prepare every waiting leg with long projection.
Use one new family on the original host minus the
current heavy sites. The other waiting legs are
unchanged.

\step{Terminate}
Every surviving violation of an original active demand
would yield a surviving violation after each expansion,
by the edge witnesses. Conversely every expanded
active demand holds at the reference. At each enlargement
the number of waiting legs in each retained demand drops
strictly. After at most $d$ enlargements a final length
calculation therefore suffices. Only a fixed number of
families and length calculations occur. All controls
added for a family and all its cuts have linear total
size. Choose the successive rates as in
Section~\ref{chap:guide}, accounting for the preceding
linear constants. All enumerations have arity bounded
in terms of $d$ alone.
\end{proof}
\section{Making small extensions chordal bipartite}\label{tp:setup}

Let $G$ be bipartite with public set $P$ and private
incidence $F=G-P$. Only $F$ is required to be chordal
bipartite. In this part a hole is an induced cycle
of length at least six. The notation $F+W$ means
$G[V(F)\cup W]$, also after restricting $F$. We
will put aside a few more sites so that each small
set of held public vertices can be added back to
the \emph{entire} remaining private graph. Both
rows and columns may be bought.

\begin{theorem}[Small public extensions]\label{tp:small}
Fix $d\ge1$. Let $F$ be chordal bipartite and let
$X$ be any purchase of at most $k$ sites such that
\[
              (F-X)+W\text{ is chordal bipartite}
                  \quad(W\subseteq P-X,\ |W|\le d).
\]
At any fixed rate in $k+1$ there are deterministic
linear lists of eligible private sites, one of which
satisfies
\[
              (F-L)+W\text{ is chordal bipartite}
                  \quad(W\subseteq P-X,\ |W|\le d).
\]
Here $L$ denotes the whole list on that choice.
The algorithm receives $G,P,k$ and the protections.
The lists are chosen without $X$. The polynomial input
exponent can depend on $d$, and there is no charge
for $|P|$.
\end{theorem}

\begin{corollary}\label{tp:rounds}
If $G-X$ is chordal bipartite for some $|X|\le k$, at
each fixed rate one can
enlarge the initial public set by $O_\epsilon(k+1)$
sites so that on some offer every hole after only
the public purchases $X\cap P'$ has more than $d$
positions in the enlarged public set $P'$. At every stage additional promotions
are permitted. For paired purchases in a symmetric
incidence use cap $2k$ on sites and promote the
reflections as well.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{tp:small} for $d+1$ rounds,
promoting each whole returned list to the public
set. A contrary hole at the end misses the new
promotions of at least one round. Its then-public
positions were held, and its then-private positions
avoid that whole list, a contradiction.
\end{proof}

A natural attempt is to guess a short interval of a
hole and break every possible path through that interval.
The two ends of such a path need witnesses making it part
of a hole. Those witnesses can themselves be bought at
$X$. We will shorten twice. The first choice will give
usable endpoints and the second will identify a mask on
a short, computable list.

\subsection{A shortening at one column}\label{tp:one}

Suppose $D$ is chordal bipartite, $p$ is a further
column and $D+p$ has no holes of length six or eight.
Take a hole through $p$ with successive row neighbors
$a,b$ on its two sides. Its path off $p$ between
$a,b$ has internal rows missing $p$. Put
\[
 C=N_D(a)\cap N_D(b),\qquad A=N(p)\cap E_C .
\]
Every column in $C$ lies outside the path and sees
all its rows, by consecutive contacts. For an
internal path row $x$ form
\[
            L_x=\bigcup_{c\in N_D(x)-C}(N_D(c)\cap A).
\]

\begin{lemma}\label{tp:shorter}
There is a subpath $Q$ of the given path from
an internal row $x$ to an internal row $y$ with
at least one further row strictly between them,
and a possibly different hole
\[
                         p,u,f,Q,g,v,p .
\]
Here $u,v\in A$, $f,g$ are columns outside $C$,
and the four added sites are distinct and off $Q$.
Writing $Z=A\cap N_D(f)\cap N_D(g)$, we have
$L_w=Z$ at every strictly internal row $w$ of $Q$.
Every column of $Q$ sees all of $Z$.
\end{lemma}
\begin{proof}
At an internal row the terms of the union are
nested. Two incomparable terms would give a
six-cycle through their difference witnesses,
their two columns, $p$ and the row. Choose a
column realizing the entire union. Two consecutive
internal rows have comparable unions. Otherwise
take realizing columns and one row in each difference.
Each realizing column misses the other internal
row. The intervening path column misses both
difference rows, since it contributes to both
unions. The resulting eight-cycle through $p$
is induced.

The first union contains $a$ and the last contains
$b$. None contains both since a realizing column
is outside $C$. Choose a shortest consecutive
sequence of unions with no greatest member.
Removing either end leaves a greatest member.
The two greatest members must occur at the two
ends $x,y$. If either occurred internally, the
greatest member of the other shortened sequence
would dominate it, hence the whole sequence.
Thus the end sets are incomparable and every
intermediate set is contained in their intersection.
There is an intermediate row by comparability
of consecutive unions.

Equivalently, if $Q$ visits rows
$x=w_0,w_1,\ldots,w_j=y$, then $j\ge2$ and
\[
      L_{w_i}\subseteq L_x\cap L_y
                  \qquad (0<i<j),\qquad
      L_x\not\subseteq L_y,\quad L_y\not\subseteq L_x .
\]
Take the realizing columns $f,g$ at $x,y$ and
$u\in L_x-L_y$, $v\in L_y-L_x$. No other row of
$Q$ sees $f$, since it would acquire $u$. The
same applies at $g$. Each column of $Q$ is outside
$C$ and touches an intermediate row. Thus it
misses $u,v$. This proves inducedness, including
distinctness of the extra positions. The common
members of $L_x,L_y$ see all columns of $Q$ by
consecutive contacts on $f,Q,g$. The intermediate
unions equal this intersection.
\end{proof}

\paragraph{A disconnection that can be tested.}
Use $J=I_D(C,Z)$ for this shortening. All positions
of $u,f,Q,g,v$ belong to $J$. The columns $f,g$
are disconnected in $J$ if we use only rows seeing
$p$. Indeed choose an intermediate row $w$ and an
incident column $e$ on $Q$. All columns through
$w$ outside $C$ miss the rows of $A-Z$, by $L_w=Z$.
In particular no allowed row sees $e$. A proposed
$f,g$ path would avoid the closed neighborhood
of $we$ altogether. Neither end lies in it.
This contradicts Lemma~\ref{old:segment}
in the chordal bipartite graph $J$ on the induced
path $f,Q,g$, using the two consecutive sites $w,e$.

Consequently any $x,y$ path in $J$, together with
$u,f,g,v,p$, contains a hole in $D+p$. Otherwise
on these sites take a shortest path from $u$ to
$v$ off $p$. Each row of that path must see $p$,
since a gap between contacts of $p$ would give
a hole. Appending the incidences $fu,vg$ contradicts
the tested disconnection.

\section{Two different graphs for the shortening}\label{tp:twice}

\begin{proof}[Proof of Theorem~\ref{tp:small}]
Process proposals $W$ by increasing size, permanently
setting aside the panels of preceding sizes. Continue
to write $F$ for the current private graph. For
a proposal of the current size put $H=F+W$.
On a covering branch all its proper public restrictions
pass if the proposal is active. Skip it if those
checks fail. Activation uses the product over $W$
of the survival tests in~\eqref{ori:rootpoly}
for the reference $X$. The number of coefficients
is $k+1$ even when $P$ is large. An active hole
meets a private purchase in $X$.

\step{Cover all active holes}
Use Lemma~\ref{filt:paths} with one item per proposal
and a common length on each eligible private site.
To represent all holes in $H$, enumerate an induced
three-edge path $a,b,c,d'$. Charge $b,c$ on two
mandatory arcs. Use an inclusive $a,d'$ path in
\[
                 H-\big((N[b]\cup N[c])-\{a,d'\}\big)
\]
for the rest. The ends are nonadjacent and on opposite
shores. Any such return can be shortened to an
induced path and then closes a hole. Every hole
itself has such a representation. Hence each
active path system contains a private purchase
of $X$ at a charged site. Public and protected
sites have zero length. We obtain nonnegative
lengths of sum $O_\epsilon(k+1)$ giving every
active hole length at least one.

Put aside all sites of length at least
$\eta=1/(1000(d+1))$. Keep writing $F,H$ for
the graphs after this removal. They are now fixed
until the end of this proposal size. An active
proposal has no remaining hole of length six
or eight. Discard a proposal if the explicit
short-hole test or a proper restriction fails.

\step{List the relevant masks}
Fix one position $p\in W$, transposing so it is a
column, and put $D=H-p$. Every hole uses every
site of $W$ by the proper restriction tests.
For an active proposal apply Lemma~\ref{tp:shorter}
to any hole in this fixed graph.
Both $C$ and $Z$ are private. Indeed $C$ misses
the original hole and $Z$ misses the shortened
hole. The latter rows see $p$ and both $f,g$,
excluding every row of the shortened hole.

Every $x,y$ path in $I_D(C,Z)$ costs at least
$1-4\eta$. With the four sites $u,f,g,v$ and the
zero-length $p$ it contains a hole by the preceding
disconnection argument.
Split $Q$ at public positions. If in all the
at most $d$ nonempty private stretches their
endpoints were at inclusive distance less than
$1/(2(d+1))$ in $I_F(C,Z)$, substituting shortest
paths would contradict this bound. The public
positions cost zero. In particular there must be
a pair of distinct private vertices in the same
component this far apart. All possible masks here
can be enumerated by the original two flanks at
$p$, the choice of $p$ and the two realizing
columns. Keep those complete pairs on $F$ meeting
this distance test. By Corollary~\ref{ti:mass}
the total number of different pairs kept is linear,
even over all proposals of this size. Keep both
orientations. We did not use an old survival
requirement at $u,f,g,v$.

For each listed row set $Z_0$ offer a first held
tuple of at most two of its members minimizing
the size of its common neighborhood in the
\emph{private} columns, allowing the empty tuple.
This gives the common neighborhood of $Z_0-X$.
By~\eqref{ib:two} some tuple of size at most
two defines this entire neighborhood, and every
other held tuple defines a superset. Order the
tuples by neighborhood size and then by a fixed
tie rule. A tuple is active if all its members are
held, using their survival polynomials. The empty
tuple is always available. Use Lemma~\ref{s:lem:first}
and one flag for each proposed answer. The total number of flags
is linear. Only the true setting is needed in
the following selection.

\step{Specify the prohibitions}
For each listed pair $(C_1,Z_0)$ try six sites
$u,f,x,y,g,v$ in $D$ all distinct, with $u,x,y,v$ rows and
$f,g$ columns. Require
\[
   pu,uf,fx,yg,gv,vp\in E(H),
             \qquad ug,vf,px,py\notin E(H).
\]
Check or define
\[
       C_1=N_D(u)\cap N_D(v),\qquad
       Z'=Z_0\cap N_D(f)\cap N_D(g).
\]
Use $J=I_D(C_1,Z')$. Require all six sites in
$J$. Check that in $J$ there is no path from
$f$ to $g$ using only rows of $N(p)-Z_0$.
Require also
\begin{equation}\label{tp:accept}
                          Z_0-X\ \subseteq\ Z'.
\end{equation}
For a private end column $f$ or $g$, test adjacency
to the selected tuple. For a public end column
require the stronger condition of seeing all of
$Z_0$. These operations use static tests and the
tuple flags.

Prohibit the connection $x\leftrightarrow y$ in $J$
in the presence of $u,f,g,v$. The distinction between
an activation and a singleton is essential here.
Write $S=\{u,f,g,v\}\cap V(F)$. For every $R\subseteq S$
use the prohibition
\[
 \left.
 \begin{array}{l}
   W\cap X=\emptyset,\quad R\cap X=\emptyset,\\
   \text{the tuple tests pass}
 \end{array}
 \right\}
 \quad\Longrightarrow\quad
 \neg\Bigl[
      (x\leftrightarrow y\text{ in }J-L)
          \ \land\ (S-R)\cap L=\emptyset\Bigr] .
\]
The left side includes the tuple tests
for~\eqref{tp:accept}. It uses the reference only through
polynomial activations. On the right $L$ denotes the set being tried.
The sites in $S-R$ are singleton tests. Public sites are
held under the proposal activation.
\step{Check validity at the reference}
Every such prohibition holds for $L=X\cap V(F)$.
Otherwise a shortest path between $u,v$ on
the indicated held sites off $p$ uses only
rows seeing $p$, by the old repair. All rows
of $Z_0$ are absent from $J-X$ by~\eqref{tp:accept}.
Adding the end incidences would contradict the
tested disconnection.

Split the connection requirement at the public
positions. Enumerate their order without repetitions,
the two ends of each nonempty intervening private
piece and the joining edges, verifying membership
in $J$. The private pieces use precisely the
interval $I_F(C_1,Z')$. A realized expansion
gives a walk by concatenation, and any path has
an expansion. This supplies bounded-arity demands
of Theorem~\ref{ti:all}. Their arity is bounded
in terms of $d$. The number of distinct $Z'$
need not be linear. Let $L$ be the panel returned
by that theorem on the covering branch. Include it in the
set put aside for this proposal size.

\step{Why a surviving violation would have been listed}
The two applications of Lemma~\ref{tp:shorter}
in the rest of the proof serve different purposes.
Only the second uses the graph on which we enumerated
the masks.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Graph off $p$ & Path retained & Information used\\
\midrule
$D^*$, depending on $X$ and $P_0$ & $Q\subseteq P_0$ &
the end sites $u,f,g,v$\\
$D$, fixed for the proposal & $Q_1\subseteq Q$ &
the listed pair $(C_1,Z_0)$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{First shortening on the reference plus a path.}
Suppose an active hole remains off $L$. Write
$P_0$ for its path off $p$. First use
Lemma~\ref{tp:shorter} in $D^*+p$ where
\[
                      D^*=D[(V(D)-X)\cup V(P_0)] .
\]
Use $C^*,Z^*$ for the resulting masks, and
$p,u,f,Q,g,v,p$ for its shortened hole.
This first choice ensures that each of the
four extra sites is either on $P_0$, hence
off $L$, or genuinely held at $X$. In the
latter case use its activation, even if $L$
contains it. The segment $Q$ itself
is part of $P_0$.

\paragraph{Second shortening on the raw graph.}
Use the shortened hole as a hole of the full
$H$. Its column cap set $C_1=N_D(u)\cap N_D(v)$
contains $C^*$. Apply Lemma~\ref{tp:shorter}
to it on that full ground. Its internal path rows
are the rows of $Q$, so the new segment $Q_1$
is contained in $Q$. Write $Z_0$ for this second
row set. We know that $(C_1,Z_0)$ is listed.
Take an intermediate row $w$ of $Q_1$ and an
incident column $e$ there. Then
\begin{equation}\label{tp:contain}
          L_w^{\rm raw}=Z_0,\qquad
          Z_0\cap V(D^*)\subseteq Z^* .
\end{equation}
In fact every member of $Z_0$ sees $e$. The
column $e$ belongs to the original $P_0$, hence
to $D^*$, and it is outside $C_1$ and therefore
outside $C^*$. A member of $Z_0$ in $D^*$ sees
$p$ and all of $C^*$ and shares $e$ with $w$.
Thus it belongs to $L_w$ of the first shortening,
which equals $Z^*$. In particular every held
member of $Z_0$ sees both $f,g$. If $f$ or $g$
is public it must lie on the second shortened
hole as well. Since it is outside $Q_1$, it
is one of the two realizing columns of this
second shortening and sees \emph{all} of $Z_0$.

Now take $Z'=Z_0\cap N_D(f)\cap N_D(g)$ as in
the demands. Every column of $Q$ sees $Z'$ by
consecutive contacts on $f,Q,g$. Every row of
$Q$ sees $C_1$ by the same argument between
$u,v$. All the six named sites and $Q$ lie in
$J$. Finally an $f,g$ path in the static test
cannot visit the closed neighborhood of $we$.
By~\eqref{tp:contain}, no column through $w$
outside $C_1$ sees a permitted row, and no
permitted row sees $e$. Neither end is in the
neighborhood. Lemma~\ref{old:segment}
on the induced path $f,Q,g$ rules out this detour.
This proves the static disconnection.

All qualifications for the demand are now met.
Use $R=S-V(P_0)$ in the prohibition. It avoids
$X$ by construction of $D^*$. Its complement in
$S$ avoids $L$ and the connection is witnessed by
$Q$, a contradiction. This proves
the panel assertion for the current size. There
are only $d$ sizes and a fixed number of successive
rate choices at each. This proves the theorem.
\end{proof}

\closingpiece{330pt}

\begin{corollary}[One set for all small extensions]\label{tp:poly}
In Theorem~\ref{tp:small} one can instead compute in
polynomial time a single set of $(k+1)^{O_d(1)}$ eligible
private sites covering every such $X$. The same holds
for the promotions in Corollary~\ref{tp:rounds}.
\end{corollary}
\begin{proof}
We specify how to make each choice simultaneously for
all references. Use Corollary~\ref{filt:pre} in the path
calculation for holes. The guards are products of at most
$d$ survival evaluations of~\eqref{ori:rootpoly}.
Using the coefficient rows gives polynomial total
length. The heavy sites and the different retained masks
are therefore polynomial in number, in terms of $k+1$
for fixed $d$.

For the first held tuples use the single offer at
$j=1$ in Lemma~\ref{s:lem:first}, with the scale enlarged
by the number of lists. This offer has polynomial size
and contains every possible first tuple. Use Boolean
flags for the true winners as before. There is no need
to choose values for them. For a particular tuple we
may test all its incidences on the input, making a
separate guarded prohibition for each successful option.
Thus these guards too are products of survival evaluations
and Boolean flags, of bounded degree on polynomially
many controls.

Apply the polynomial version following
Proposition~\ref{ti:quadratic} to all the prohibitions.
Its panel works for every intended setting. The two
shortenings apply separately to each reference with
this same panel. A fixed number of proposal sizes and
promotion rounds preserves polynomial size and time.
\end{proof}
\clearpage
\unit{tframes}{Recognizing both sets of caps on a long cycle}
\section{Two observations on a bipartite graph}\label{tf:start}

We are given a bipartite graph $G$ and a reference
purchase $X$ through $k$ in the analysis, with
$O=G-X$ chordal bipartite. The next arguments locate
the neighborhoods to exclude when testing paths on
a possible new hole. No upper bound on the number
of vertices capping a hole will be used. We will
name the two sets of caps by a constant number of
actual edges, and retain a linear list of such
descriptions.

\subsection{Preserving negative answers}\label{tf:negative}

We will use the following form of the linear observation
lemma. It is important that the same choice works both on
a small set and after restoring all unobserved purchases.

\begin{lemma}[Three equivalent tests]\label{tf:both}
Use $p$ marked sites and allow activations of
Lemma~\ref{ib:valuation} on $a$ common controls.
There are polynomially many questions in
$t=k+b+p+a+16$, each with a polynomially listed
family of witnesses of bounded size. Include any
required bounded set of marks in each witness of
its question. Suppose that on every restriction
of $O$ at most $b$ sites are indispensable in
total to the active positive answers. At every
fixed rate in $t$ there are linear lists $M$
including the marks such that on a covering choice
the answers to every active question coincide on
\[
            G[M-X],\qquad O,\qquad G-(M\cap X).
\]
In particular they are unchanged on every purchase
agreeing on $M$, of any size.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{arms:union} with the same guards.
Adding the marks to its offer preserves
\eqref{arms:three} by inclusion.
\end{proof}

\subsection{Two of three sites and two of many edges}

Fix a set $T_0$ of $p$ marked positions. For three distinct
marked rows ask whether a column from a specified
common ground sees exactly two of the three. The
three marks must survive. For a particular triple
the answer is existential over the three ways
to choose the missed row. Include
the transposed questions as well. For the second
observation use a fixed $h\ge9$. For an induced
matching of $h$ edges $r_jc_j$ on $T_0$ write
\begin{equation}\label{tf:mask}
                   C=\bigcap_j N(r_j),\qquad
                   Z=\bigcap_j N(c_j).
\end{equation}
We call this matching a \emph{frame}. Its two
sets consist of columns seeing every row endpoint
and rows seeing every column endpoint. They are
defined by the frame even on a graph where
completeness has yet to be proved. On any induced
restriction retaining the frame, both sets are
simply intersected with the restriction. Ask whether
all its endpoints survive and two distinct edges
of the frame have endpoint sets at distance at
most four off $C\cup Z$. Call a held frame
\emph{separated} if there is no such connection.

\begin{lemma}\label{tf:critical}
The triple questions and the frame questions satisfy
the hypothesis of Lemma~\ref{tf:both} with
$b=O_h(p+1)$.
\end{lemma}
\begin{proof}
There are $O(p^3+p^{2h}+1)$ questions. For a triple
use its endpoints and one witnessing letter. A frame
uses its endpoints and the vertices of a path of at
most four edges avoiding its two sets. These are
fixed witness families of bounded width. Consider
any induced restriction of $O$, and charge all marked
vertices at once.

\step{An indispensable column for a triple}
Take
a $\beta$-order on rows and the compatible order
on columns. Form the words $A_x$ of incident
permitted columns at marked rows, in decreasing
column order. For $x<y$ the common letters of
$x,y$ form a prefix of $A_x$ by~\eqref{arms:rule}.

Suppose $z$ is the unique exactly-two witness,
seeing $x<y$ and missing $w$. All other permitted columns
meeting two rows of the triple meet all three.
The common word for $x,y$ is the common word
for $w,y$ with just $z$ added in its ordered
position. If $w<y$, these are prefixes of
$A_x,A_w$, respectively. Since $A_w$ lacks
$z$, the first divergence, allowing a word end,
is at $z$ in $A_x$. If $y<w$, the shorter
common word prefixes $A_y$, which itself contains
$z$. Thus $z$ comes after that shorter common
word. Either the two words $A_x,A_y$ diverge
at $z$ or their common prefix ends precisely
with $z$, since no further common letter exists.
Consequently $z$ occurs first or last on an
edge of the compressed prefix tree of the $p$
words, keeping word ends. At most $4p$ different
letters are charged. This bound uses the question
about \emph{any} two. It does not prescribe the
missed row.

\step{An indispensable position for a frame}
For each held frame the pair in~\eqref{tf:mask}
is complete. If $c\in C$ and $z\in Z$ missed
each other, the cycle
\[
             c,r_1,c_1,z,c_2,r_2,c
\]
would be an induced six-cycle. Here $c,z$ are off
the matching by its inducedness. The matched edges
belong to the interval of the pair. A shortest
route between two of them off the masks can be
taken in the interval with the same length, by
the bracketing proof of Lemma~\ref{ti:bracket}.
This remains true on losing any further nonendpoint
site, using the original masks.

Let $w$ be an indispensable unmarked site for a
positive answer. Then $w$ is in the interval.
Call a frame edge close if the distance in the
interval from $w$ to its endpoint set is at most
two. We associate a mask with at least $h/2$
mutually distant active marks to this example.
\begin{enumerate}
\item If fewer than $h/2$ frame edges have distance
at most two from $w$ there, the far edges are
pairwise at distance greater than four. A shorter
route between two of them would not use $w$.
\item Otherwise suppose $w$ is a row, and use the
enlarged mask $(C,Z\cup\{w\})$. Each close
edge has an active row in the new interval.
Use its own column if that column sees $w$,
and otherwise the column witnessing distance
two between the row and $w$. All these rows
are still present, and at mutual distances
greater than four, since the interval lies
in the former one minus $w$. Transpose when
$w$ is a column.
\end{enumerate}
In the first case use the original pair and take
one marked endpoint of each far edge. In both cases
the chosen marks are active in the associated
interval and at pairwise distance greater than four.

\step{Count the masks before counting sites}
For each original pair with a critical example
take one resulting pair. Each distinct resulting
pair uses at least $h/2$ slots in
Lemma~\ref{ti:slots} on this \emph{fixed} restriction,
treating every letter as held. With $s$ distinct
pairs this gives
\[
                       hs/2\le p+4s,\qquad
                       s\le 2p/(h-8).
\]
This is the reason for the lower bound on $h$.
Moreover at
most five original pairs give one resulting pair.
For an enlargement on the row side the possible
added $w$ has a matching column seeing every
other member of the enlarged row mask and missing
$w$. Three possibilities would induce a six-cycle.
There are at most two on each side and one
unchanged pair.

Thus only $O_h(p+1)$ original pairs need be
considered. Apply the next-position calculation
of Lemma~\ref{ti:next} through four steps on
these intervals on the fixed graph with no
purchases. The total set of possible next
positions is linear. Some shortest realization
of every positive short query uses only these
positions internally, so every indispensable
site is included. No order of the graph before
the reference deletions was used in either count.
\end{proof}
\section{Finding both shores on a future hole}\label{tf:mates}

Use the following constants throughout the transfer.
\[
              h=9,\qquad b=h+2=11,\qquad
              L=160,\qquad d=512 .
\]
Here $h$ counts matching edges, $L$ sets the scale of
an arc, and $d$ is the number of public sites allowed
in Corollary~\ref{tp:rounds}. Fix the public set $P$
at the end of that construction. Give each member of
$P$ weight one and all other vertices weight zero.
Later observations do not change these weights.
Put $t=k+|P|+16$.

Suppose $Y$ agrees with $X$ on $P$. If $G-Y$ has
a hole, take one, $R$, with the fewest public sites.
Its weight $W=|P\cap V(R)|$ exceeds $d$, since the
new graph is a restriction of $G-(P\cap X)$.
A \emph{cap} of $R$ is a vertex off $R$ adjacent to
every opposite vertex of $R$. As in
Lemma~\ref{orb:arc} give each rim edge half the
sum of its endpoint weights. In this circular
distance consecutive public sites are one unit apart.

\begin{lemma}[Short paths away from the caps]\label{tf:light}
Two rim sites at circular distance at least seven
cannot both lie in the closed neighborhood of a
connected set of at most five noncaps in $G-Y$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{orb:arc} with $\eta=1$, $D=5$ and
lower bound $W$ on the weight of a hole. The arc
covering the contacts has length at most six.
\end{proof}

\begin{lemma}[Matching on a long arc]\label{tf:arc}
There are deterministic fixed-rate offers of a linear
set $T_0\supseteq P$ of status observations. For any reference $X$ a covering
choice has the following property on every purchase
respecting the observations and protections.
On every arc of a minimum-weight hole containing
between $L-10$ and $3L+10$ sites of $P$, one can
find $h$ public sites of that arc which are the
ends on one shore of a separated frame on held
sites of $T_0$. Its two masks on the survivor are
exactly the two cap sets of the hole.
\end{lemma}

\begin{proof}
Choose the shore with more public sites in the
arc, breaking ties arbitrarily, and call it the row
shore. There are at least $(L-10)/2=75$ public rows.
Read them along the arc and take rows in positions
\[
                   1,8,15,\ldots,71 .
\]
These $b$ rows have forward gaps of at least seven
public steps. The complementary arc contains at least
$W-(3L+10)>22$ public sites. Thus the distances are
also at least seven around the circle. Call the chosen
set $A$. A column
of the survivor sees at most one member of $A$
or sees all of it, by Lemma~\ref{tf:light}.
We have to find partners for these rows without
knowing this hole or even its heavier shore.

\paragraph{The questions for a missing partner.}
First apply Lemmas~\ref{tf:both} and~\ref{tf:critical}
to triples of public rows with private columns
as possible witnesses. Observe the returned list.
Use as alphabet $\mathcal L$ all private columns
outside this list. Test all $b$-sets
$A$ of public rows for sparseness, meaning that every
letter of this alphabet sees at most one or all
rows in $A$. The set chosen on the rim must pass,
since all its exactly-two questions are negative
even with every unobserved buyer restored.

For any such sparse set let $C_A$ be the letters
seeing all its rows. For $j\in A$ and a list $Z$
of at most two additional rows put
\[
       D(j,A,Z)=\{c\in\mathcal L-C_A:
                         c\text{ sees }j\text{ and all of }Z\}.
\]
We need a guarantee in the \emph{new} graph. For any
held $A,Z$ and three distinct $j_1,j_2,j_3\in A$,
suppose each $D(j_i,A,Z)$ contains a held letter.
At least one of these three sets should contain a
\emph{marked} held letter. The rows of $Z$ may be
private. The enumeration of these rows will be polynomial
in the input length with a fixed exponent.

\step{Three proposed answers}
Fix the sparse $A$ and a triple $J\subseteq A$.
For every $Z$ of size at most two and every choice
\[
           c_i\in D(i,A,Z)\qquad(i\in J)
\]
make a tuple with support $B=A\cup Z\cup\{c_i:i\in J\}$.
Make one record per $j\in J$ with support $B$, request
$D(j,A,Z)$ and specified answer $c_j$. Its group is
$(A,J,j)$, so there are polynomially many groups in
$t$, even though the number of tuples may depend on
the whole input.

In the analysis fix compatible orders of $O$ and extend
the order on held public rows arbitrarily to all public
rows. Activate the group if $j$ is first in $J$. This
uses a single valuation test on public ranks by
Corollary~\ref{ib:extreme-bit}. A record is enabled
when in addition its entire support survives $X$.

\step{Check nesting}
Every row of $Z$ is later than $j$ in an enabled
record. Otherwise two later rows of the triple
have witnesses seeing that row and distinguishing
the two later rows in opposite directions, violating
suffix nesting. Equality with a row of $A$ is
impossible by sparseness. Thus $D(j,A,Z)-X$ is a
prefix of the decreasing list of held letters
through $j$ outside $C_A$, by~\eqref{arms:rule}.
This verifies nesting within each group.

\step{Count singleton answers}
Restrict arbitrarily to held letters $W$. For every
held public row $a$ write $L_a$ for its incident
letters in $W$, in decreasing order. For any enabled
record let $j<i<l$ be the order of its triple. By
sparseness each pair of these rows has common letters
exactly $C_A\cap W$. Comparing $j$ and $i$ separately
with $l$ shows that this common word prefixes both
$L_j$ and $L_i$. It is their longest common prefix,
so it ends at a node of the compressed prefix tree,
where we retain all word ends. Whenever the request
has an answer in $W$, the next letter on $L_j$ is
an answer, by the prefix property for $Z$ just proved.
Each singleton therefore begins an edge of this tree.
There are at most $2|P|$ such letters on every
restriction.

\step{Remove the order comparison}
Apply Lemma~\ref{window:choice}. Mark the dictionary
$D_0$ and the offered set $E$, observing their statuses.
For each tuple impose the positive purchase clause
on its support $B$ unless
\[
         \exists j\in J:\quad
           D(j,A,Z)\cap D_0\ne\emptyset\ \text{ or }\ c_j\in E .
\]
Both exceptions are known without any ranks. If $B$
survives $X$, the record of the first row is enabled,
so the clause is unnecessary. All imposed clauses
therefore hold at $X$. Observe the offer for a minimal
old subhitter given by Lemma~\ref{S:lem:positive}.

Any tuple surviving under the observed statuses now
has one of the two exceptions. A dictionary letter
remains held. In the second case the specific proposed
letter survives with the tuple, whether or not other
members of $E$ survive. This proves the three-answer
guarantee. Include the transposed observations too.

\paragraph{Reading the rim.}
Take the row caps of the actual rim in the new
survivor. Their common column neighborhood is
determined by at most two of them, say $Z$,
by the proof of~\eqref{ib:two}. Indeed the new
graph has no six-hole by the small-extension property. When there are none
use the empty set. Each chosen rim row has
a neighboring rim column seeing these caps
and missing all other chosen rows. If already
marked, this is a suitable partner. Otherwise
it lies in the original alphabet. By the
three-answer assertion at most two of the
$b$ rows can lack a suitable marked held
partner. Take $h$ of the pairs.

These pairs form an induced matching. The column
partners need not be on the rim, but they see
all the row caps and are not column caps.
A noncap row seeing two partners would form,
together with those two columns, a connected set of at most three
noncaps whose closed neighborhood contains both
rim rows. Lemma~\ref{tf:light} forbids this. A column seeing two of
the rows must also be a cap. Thus the common
neighborhoods are exactly the two cap sets.
A route of length at most four between distinct
matched edges avoiding the caps would consist of at most five vertices,
with both rim rows in their closed neighborhood,
again contrary to Lemma~\ref{tf:light}. This proves separation.
\end{proof}
\section{A single exclusion for the entire walk}\label{tf:whole}

The location of a frame on one arc does not determine
where the public positions lie on a different arc.
We need the same pair of masks for the entire
walk, including on sites used by an old detour
that a new solution has deleted. Naming a frame
only up to the surviving letters would lose this
information.

\begin{lemma}[Whole representatives]\label{tf:represent}
For any initial set $T_0$ of marked sites we can
offer a linear enlargement $T$
and a linear list of actual frames on $T_0$ at
every fixed rate in $k+|T_0|+16$. Write
\[
       O=G-X,\qquad H=G[(V(G)-T)\cup(T-X)] .
\]
On a covering choice every separated held frame
on $T_0$ in $H$ has a listed representative with
the same two masks in $H$. For any purchase agreeing
on $T$, separation of held
frames agrees with that in $H$, and two such separated
frames have the same masks in its survivor exactly
when they have the same masks in $H$.
\end{lemma}
\begin{proof}
\step{Two successive observations}
Apply Lemma~\ref{tf:critical} and
Lemma~\ref{tf:both} to the short connection questions
for the frames. Denote the enlarged marked set by
$T_1$ and its complement by $V_1$. Apply the triple
observations in both directions to the original
marks, now allowing witnesses only in $V_1$.
Denote the new marked set by $T$ and its complement
by $V_2$. Separation
is preserved by the first step. In particular the
first step applies both when all of $V_1$ is
restored and when only $T-X$ is retained.

\step{Recover equality before the remaining purchases}
For a frame $M$ write $U_D(M)=(C_D(M),Z_D(M))$ for
its ordered pair of sets in an agreeing survivor $D$,
possibly $O$. Then $D\subseteq H$. We claim that
for any two separated frames $M,N$ on $T_0$ held in $D$,
\[
                U_D(M)=U_D(N)
                   \quad\Longleftrightarrow\quad
                U_H(M)=U_H(N).
\]
Let $C,Z$ be their common masks in $D$.
Suppose a column in $H$ sees every row end of
the first frame but misses a row end $z$ of the
second. This column lies in $V_2$. The row $z$
lies outside $Z$, since it sees only its own
partner in the second frame. At most one row end
of the first frame shares with $z$ a column of
$D-C$. Two such contacts would connect two of
the matched edges in at most four steps off the
masks. Take two other ends $u,v$. The distinguishing
column in $V_2$ sees exactly two of $u,v,z$.
Thus the second observation gives an exactly-two
witness in $V_1\cap V(D)$. If it misses $z$,
it is outside $C$ and connects $u,v$, contradicting
separation. If it sees $z$, it is again outside
$C$ and contradicts the choice of $u,v$.
Transpose to exclude the other kind of distinction.
Equality in $H$ persists by restriction. This proves
the assertion about whole masks.

\step{Certify a small set of representatives}
Take a subset
$K\subseteq T_0-X$. In $O$ let $s$ be the number
of different mask pairs from separated frames
on $K$. Each contributes $h$ active rows at
mutual distances greater than four in its interval,
so $hs\le |K|+4s$ by Lemma~\ref{ti:slots}.
The number is the same in $H$ and on $T-X$.
Indeed both $G[T-X]$ and $O$ are agreeing survivors.
On $K$ one can certify both separation and equality
of masks using only $O_h(|K|+1)$ additional members
of $T-X$. Indeed in $G[T-X]$ take a minimal restriction
containing $K$ that preserves the positive short
answers for all frames on $K$. Every extra site
is indispensable on this restriction, hence their
number is linear by Lemma~\ref{tf:critical}.
Keep these extra sites. Distinguish
the $s$ different pairs of words on $T-X$ by at
most $\max(0,s-1)$ coordinates, each splitting
a still tied class. Keep these sites as well. The resulting set $J$ of
extra sites suffices. In $G[K\cup J]$
the positive short answers have witnesses,
negative ones persist by restriction, and the
same equivalence classes of separated frames
remain.

\step{Enumerate small subsets without $X$}
Fix a public order on frames. Let $\mathcal R$ be
the family consisting of the first separated held
frame of each class in $H$ on $T_0-X$. For
each $j$ through a small fixed fraction of the
scale $t=k+|T_0|+16$, try all $K\subseteq T_0$
of size at most $2hj$ and $J\subseteq T$ of
size at most $c_h(j+1)$ for the preceding bound.
Compute classes just among frames on $K$ using
$G[K\cup J]$, discarding trials with
more than $|K|/(h-4)$ separated classes. Retain all $j$-subsets
of their first representatives. Every $j$-subset
of $\mathcal R$ occurs. Take the union of
the endpoints for $K$ and the certificate just
proved for $J$. A global first member remains
first on this restriction. The level count and
time apart from a polynomial factor are
$2^{O_h(j\log(2+t/j))}$ after earlier rate choices
are fixed. The frequency argument of
Lemma~\ref{lc:containers} gives linear lists at
the chosen rate. Indeed at a prefix contained in
$\mathcal R$ each extension inside $\mathcal R$
to size $j$ is enumerated, which suffices for the
frequency argument. Extraneous sets can increase
the initial count only up to the displayed bound.
\end{proof}

Further observations simply restrict $H$ by removing
old purchases. The preceding assertions persist at
all surviving frames since both $O$ and the new
restriction obey both observations. Extra protections
can be imposed on known old holders.

\subsection{Transferring one arc of intermediate length}\label{tf:polygon}

An old path replacing a new one can contain newly bought
vertices. We will join many such paths and use the
following fact about a closed walk. Weights are attached to
edge \emph{occurrences}, so two visits to the same edge
may have different weights.

\begin{lemma}[An interval in a closed walk]\label{tf:face}
In a graph with no induced cycle longer than $g\ge3$,
give the edge occurrences of a closed walk weights
zero or one. For an integer $L\ge1$, if the total
weight $W$ exceeds $(g-1)L$, some contiguous interval
of the circular walk has weight in $[L,(g-1)L]$ and
has equal or adjacent endpoints.
\end{lemma}
\begin{proof}
Treat the circular list of vertex occurrences as a
polygon. Split along diagonals joining equal or adjacent
vertices until each face has at most $g$ sides. This is
always possible. Split at a nonconsecutive repetition,
or clip a triangle at a consecutive repetition using
the edge incident with its neighbor. Without repetitions
a larger face has a chord by hypothesis. A side produced
by splitting can itself have equal endpoints.

Choose one original side as the closing side. Its
complement has weight at least $W-1\ge L$. The face
incident with the closing side partitions this linear
interval into at most $g-1$ strictly shorter intervals,
one for each other side of the face. Their weights sum
to the parent weight. While the current interval weighs
more than $(g-1)L$, descend to a child of weight at least
$L$, using that child's side to close it. The weight
bound prevents descent past a single edge.
\end{proof}

Use the enlarged marks from Lemmas~\ref{tf:arc}
and~\ref{tf:represent}, with any further enlargement
$T$. Keep the original public weights fixed. Denote
the union of the masks of a listed frame on $H$
by $U$. We will use the following sufficient condition
for a new purchase $Y$ agreeing
on the marks and keeping the protections.

\closingpiece{344pt}

\begin{theorem}[Bounded detours]\label{tf:detour}
If there is a minimum-weight hole $R$ on the new
survivor, the frames of Lemma~\ref{tf:arc} for its
arcs all have the same pair of masks on $H$, represented
by a listed frame. For that pair, split the hole at
the marked sites of $T$. At least one run between
consecutive marks has no walk between its ends in
$O-U$ using at most $d$ distinct members of $P$.
In particular, to exclude the hole it suffices to
provide walks using at most $241$ distinct members
of $T$ for every run. A direct edge can serve as
its own walk.
\end{theorem}
\begin{proof}
\step{One exclusion on every arc}
The masks on the new survivor are exactly the
two cap sets of $R$. Thus the first assertion
follows by Lemma~\ref{tf:represent}. In $H-U$
every arc of the specified length in public
positions contains $h$ public sites pairwise
at distance greater than four. All rim positions
remain outside $U$.

\step{Stay close to the corresponding run}
Suppose that each run has a walk with at most $d$
public sites. Shorten each walk on its own
sites to an induced path between its ends. This is
also an induced path in $H-U$. Its union with
the corresponding run induces a chordal bipartite
graph. Indeed this union lies in $H$ and has at
most $d$ original public positions. The run has
no internal mark and its ends already belong to
the walk. Use Corollary~\ref{tp:rounds}. Every vertex
of the replacement path has distance at most
two from the run there. Indeed apply
Lemma~\ref{old:segment} in this union with
induced-cycle bound four. A segment of one
or two positions containing the vertex has
its closed neighborhood meeting the run, since
the run connects the endpoints. This gives the
distance bound even when the walk uses vertices
missing from $G-Y$.

\step{Choose an arc using the old graph}
Concatenate the replacement paths as a circular
walk of occurrences. Give the first edge of each
path weight one if the run starts in $P$ and
all other edge occurrences weight zero. The total
$W$ is the number of original public positions
on $R$. The graph $O-U$ is chordal bipartite.
By Lemma~\ref{tf:face} with $g=4$, since
\[
                        W>d=512>3L=480,
\]
the walk has a contiguous interval of weight between
$L$ and $3L$ with equal or adjacent ends in $O-U$.

\closingpiece{250pt}

At an end between runs use the run starting
there, and otherwise the run containing that
occurrence. The two resulting runs are distinct
since traveling within one run in either direction
around the walk would collect at most one unit or
at least $W-1$ units. Move each end to a rim
position of its run within two steps. The resulting
rim positions are joined by a walk of at most
five edges in $H-U$. Their forward arc has between
$L-4$ and $3L+4$ public positions, since full
runs contribute exactly their public starts and
only the two end runs and endpoints can change
the count. Its complementary arc is long as
well. Thus the forward arc is an induced path.

\step{Return to the common graph}
The graph on this arc and the short walk in
$H-U$ is chordal bipartite by the small-extension
bound, using at most $3L+10=490<d$ original public
positions. Apply Lemma~\ref{old:segment} on the
arc. Every point is within two steps of one
of the at most six vertices on the short walk.
Two of the $h=9$ separated public sites on this
arc would be within four steps of each other,
a contradiction.
\end{proof}

This is a one-sided transfer. Different runs
may have completely different old detours. A
position on one of these detours may be newly
bought. The proof needs one fixed set $U$ and
a bound on how many original public sites an
individual detour uses.
\clearpage
\unit{taddress}{Finding a nearby representative without an elimination order}
\section{Short questions when the order is unknown}\label{tr:lookups}

For a path between marked vertices we want a detour
in the old survivor $O=G-X$ avoiding a specified
pair of sets. The short descriptions in this section
locate the ends of such a detour. The main points are
as follows.
\begin{enumerate}
\item On a linear ground we can name an active site
within three steps of every active occurrence, with
only linearly many site--interval pairs in total
(Theorem~\ref{tr:near}).
\item On the full input we can select a linear ground
containing witnesses for approaches of at most two
steps (Lemma~\ref{tr:two}). Together the bounds give
an old walk of at most five steps to a named site.
\item A code placed at this site measures distance
in an auxiliary graph counting marked positions
(Lemma~\ref{tm:metric}). We use these codes in
Section~\ref{tm:price} to control the length of the detour.
\end{enumerate}

The input gives a bipartite incidence and a
linear list of possible sites. At a fixed reference,
the held sites induce a chordal bipartite graph. Which of these sites survive can
depend on an optimum. The following difference from
Section~\ref{ti:read} is important. We need polynomial
indicators correct at the intended point only. We
will not use an existentially chosen order as a
verification of a proposed purchase.

Write $O'$ for the held induced graph on this
linear ground. Some of the $m$ proposed masks
are active, with a bit for each. The scale $t$
bounds both the number of sites and $m$ up to
a constant. For each active mask the two words
are specified subsets restricted to the held
ground and form a complete pair there. When
comparing words by inclusion we take the right
side to be the common neighborhood of a bounded
tuple of held generators. Each coordinate of
an individual word is a known entry at a held
position. This includes the masks in~\eqref{tf:mask}.
Ranks below always belong to compatible orders
of $O'$.

\begin{lemma}[Membership without the order]\label{tr:bits}
At every fixed rate in $t$ one can deterministically
offer bounded-degree polynomial indicators on $O_\epsilon(t)$
common controls for membership in the intervals and
equality of words on the held ground. One may also
test inclusion in a word given by a bounded tuple
of generators. These are ordinary indicators, equal
to zero or one on the intended setting of a covering
branch. The polynomial degree may depend on the rate
and the input exponent is uniform.
\end{lemma}
\begin{proof}
Here and below all auxiliary flags have their
intended values in the proof of coverage. Their
number, rather than the number of queries that
read them, is charged. Enumeration of any subset
of at most $\alpha t$ positions on a ground of
size $c_0t$ costs
$O(\alpha t\log(2+c_0/\alpha)+\log(t+2))$ bits.
Choose $\alpha$ small after fixing the preceding rates.
A computation with polynomial exponent depending on
the rate on this linear ground costs at most
$t^{O_\epsilon(1)}$, absorbed in the fixed rate.
Large graphs will not be used as the ground of
such an enumeration.

\paragraph{Reading an empty answer.}
For bits $b_j$ with at most $B$ ones use
\[
   \mathcal O_B(b)=
          \sum_{r=1}^B(-1)^{r+1}
             \sum_{|J|=r}\prod_{j\in J}b_j
\]
for their disjunction. More generally first test
a sample meeting all answer sets larger than $B$.
If $a$ is the indicator of a hit in the sample,
use $a+(1-a)\mathcal O_B(b)$. Subtract this from
one for a negative answer. This device requires
a separate test on the sample. It would be
incorrect to use an unbounded disjunction of
hidden bits as a constant-degree indicator.

For the test $C\subseteq N(x)$ consider the
possible answers $C-N(x)$ for held rows $x$.
On every restriction at most two distinct letters
can occur as singleton answers for this word.
Three would give a six-cycle with their witnessing
rows. Thus a transversal of the nonempty answers
has size at most two, by taking a minimal one.
On a sample of held columns at density $\rho$,
the expected size of the union of missed answers
for one word is at most $2/\rho$, by toggling a
missed letter into the sample. Correct any word
having a missed answer larger than $B$ by adding
at most two letters of a transversal. The expected
number of corrections is at most $2m/(\rho B)$.
First choose $\rho$ small, then $B$ large. Some
corrected sample has size at most $\alpha t$.
Enumerate such samples. A hit on the guessed
held sample is static. The formula above gives
both signs of the inclusion. Multiply by the survival
and activity flags
and the known negative exclusion to test interval
membership. For a right side given by a bounded tuple,
multiply the indicators for all its generators to test
inclusion. The empty intersection requires no test.

For equality of two arbitrary words one may use the
comparison calculation of Section~\ref{side:matrix}
on their specified indicator vectors, with the missing
sites as erasures. The auxiliary erasure budget may be
the whole linear ground. An equality lookup reads
boundedly many held bits, hence gives a bounded-degree
indicator by multilinear interpolation.
\end{proof}
\section{Naming a nearby site in each active interval}\label{tr:address}

\begin{theorem}[A linear set of addresses]\label{tr:near}
In the setting of Lemma~\ref{tr:bits}, suppose the
active mask pairs on $O'$ are distinct. At any fixed rate
we can offer linear lists of pairs $(i,x)$ of a mask
index and a site. On a covering choice some subset
of these pairs, called addresses, has the following
properties. Each address is an active site of the
indicated interval, and every active site in each
active interval has distance at most three there
from an address of that interval.
\end{theorem}
\begin{proof}
Fix compatible orders of $O'$ in the analysis. A
site is active in an interval if it belongs to a
surviving edge there. We will use two extreme sites
per interval and two rounds of prefix selection.
An address may cover many occurrences, but it is
always a site in the interval to which it is assigned.

\step{The extreme sites}
In each interval with an edge select the greatest
active row and the greatest active column. For a
column of rank $j$ use one common control with value
$z^{-j}$ and for an interval whose greatest active
column has rank $q$ use another with value $z^{q-1}$.
Multiply these controls and the ordinary indicator
that a particular edge belongs to the interval.
This test has negative valuation precisely for a
witnessing edge at the greatest active column.
Lemma~\ref{ib:valuation} gives a linear offer of
site--interval pairs since at most one such column
per interval is selected. Use the transpose for rows.
Flag the true entries and take them as addresses.

An active column $w>\min C$ in $I(C,Z)$ sees the
greatest active row. An interval neighbor of $w$
and that row both see $\min C$, so~\eqref{arms:rule}
applies. Likewise an active row above $\min Z$
sees the greatest active column. Again empty minima
are $+\infty$. Failure to see an extreme thus gives
an order inequality using only an ordinary test.

\step{Testing the next letter}
For a site $w$ of rank $j_w$ and a word $A$ on its
shore put
\[
                   s_w=4^{j_w},\qquad
                   s(A)=\sum_{u\in A}s_u.
\]
For $C\subseteq A$ and $w\in A-C$ we have
\begin{equation}\label{tr:next}
     w=\max(A-C)\quad\Longleftrightarrow\quad
             \nu\big(z^{s(A)} z^{-s(C)} z^{-2s_w}\big)<0.
\end{equation}
If $w$ is greatest, all smaller powers together
sum to less than $s_w$. Otherwise a greater power
alone is at least $4s_w$. Each monomial for a word,
neighborhood or letter is one hidden control. Only
linearly many of them occur. The public tests
multiply a bounded number of controls, without
writing any of the powers $s_w$.

\step{First prefixes}
Designate one active index for each distinct column
word $C$, using one bit per index and the equality
indicators of Lemma~\ref{tr:bits}. Refer to $C$ by
this designated index. For each edge $vw$ in an active
interval $I(C,Z)$ with row $v$ and column $w$, select
the pair $(C,w)$ if
\begin{enumerate}
\item $w$ misses the greatest active row of the interval,
and
\item $w=\max(N_{O'}(v)-C)$.
\end{enumerate}
The first test uses an offered extreme and its flag.
For the second use~\eqref{tr:next}, since $v$ sees $C$.
The ordinary qualifications, including edge membership,
are multiplied into that single valuation test.

Every selected $w$ lies below all of $C$. Hence the
decreasing word $N_{O'}(v)$ begins with the entire
word $C$ followed by $w$. In the prefix tree formed
by the column words and \emph{all row neighborhoods}
of $O'$, this is a child letter at $C$. By the count
of Section~\ref{ti:centers} there are only $O(t)$
different selected pairs. Apply Lemma~\ref{ib:valuation}
to offer them and use one flag per offered pair.

\step{Second prefixes}
For a selected $(C,w)$ and an active interval
$i=(C,Z)$, consider each edge $wr$ of this interval.
Select $(i,r)$ if $r$ misses the greatest active
column there and $r=\max(N_{O'}(w)-Z)$. The first
round is used only through its flags. We again
have one valuation comparison by~\eqref{tr:next}.

For a fixed $C$ take the prefix tree on the row words
$Z$ paired with $C$ and the neighborhoods $N_{O'}(w)$
for the selected $(C,w)$. Each selected $r$ is
the next letter after $Z$ in such a neighborhood.
The total number of input words to these trees is
bounded by
\[
             m+\#\{\text{selected first pairs }(C,w)\}.
\]
Distinct active indices have distinct pairs of words.
Thus the child count gives a linear total of second
pairs $(i,r)$. Offer these pairs and take the true
ones as addresses.

\step{Coverage}
Consider an active row $v$ in $i=(C,Z)$ farther than
three from both extremes. Take its greatest interval
neighbor $w$, then the greatest interval neighbor $r$
of $w$. The three sites respectively miss the greatest
active column, row and column. Thus
\[
                 v<\min Z,\qquad w<\min C,\qquad r<\min Z .
\]
By the prefix calculation~\eqref{ti:prefixes} in $O'$
with no further erasures, $w$ and $r$ are the two
successive maxima tested above. The first round
selects $(C,w)$ and the second selects $(i,r)$.
The address $r$ is at distance at most two from $v$.
Transpose the construction to cover active columns.
All rank choices were used only for this coverage
argument.

\end{proof}

We use the addresses in a larger old graph containing
$O'$. Give an actual address a fixed number of
scalar entries. At a site allow the entries of every
address of the appropriate index within a specified
constant walk length avoiding both full excluded
sets in the old graph. Test an individual walk by
the address flag and old survival of its sites.
There is no negative distance test on this larger
ground. The point of the theorem is to be able
to assign these entries to $O_\epsilon(t)$ addresses
altogether, even with quadratically many possible
site and interval pairs.
\section{Reaching an edge from a distinguished site}\label{tr:approach}

There are two different restrictions in the price
calculation. A mask can omit sites on the public
ground and yet induce exactly the same private
interval as many other masks. We will pay on the
private interval and test the resulting detour
against the full omission.

Let $T$ be the current marked set, $F=G-T$
chordal bipartite, and $O=G-X$ chordal bipartite
at the reference. Use a list of $m$ raw pairs
$(C_i,Z_i)$ as in~\eqref{tf:mask} defined by marked
frames. Write $U_i=C_i\cup Z_i$. A flag per index
selects the active pairs, with held generators,
complete masks and distinct pairs on $O$. A linear
set of held distinctions between the pairs on
$O$ will be available. The full graph before pricing
contains all of $F$, also the sites of $X\cap F$.

Write $C_i^0=C_i\cap F$, $Z_i^0=Z_i\cap F$,
using the vertex set in intersections. The private
pair will be called the base of $i$ and
$I_i=I_F(C_i^0,Z_i^0)$ its fixed interval. Repeated
bases share this one graph. We need two larger
sources of witnesses. With the positive requirements
interpreted at the old holders put
\begin{align*}
 J_i&=(F-X)\big[(E_{C_i^0-X}-Z_i^0)
                          \cup(E_{Z_i^0-X}-C_i^0)\big],\\
 D_i&=(F-X)\big[(E_{C_i-X}-Z_i)
                          \cup(E_{Z_i-X}-C_i)\big].
\end{align*}
Here the positive neighborhoods are computed against
the indicated letters on the whole graph. We have
$I_i-X\subseteq J_i$ and $D_i\subseteq J_i$.
One cannot in general require every member of
$I_i-X$ to belong to $D_i$.

For each of the four positive requirements offer
a first held tuple of at most two defining letters
minimizing common neighborhood size on the raw
private ground. As in the proof of
Theorem~\ref{tp:small}, the selected tuple defines
the exact positive requirement on that ground,
provided three held generators and three private
sites cannot induce a six-cycle. This follows from
Corollary~\ref{tp:rounds} for all the applications
here. Keep the actual winners held by observing the
linear offers and use individual flags to identify
the winners. Let $J_i^*,D_i^*$ be the graphs fixed by these
choices
on all private sites using the winning tuples
for positive requirements and the original negative
exclusions. Thus they restrict to $J_i,D_i$ on
the old holders. We may intersect $D_i^*$ with
$J_i^*$ as well.

Here is the distinction for a private row $v$ outside $Z_i^0$.
The column case reverses the shores. All rows of this
table refer to the fixed raw private ground.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Graph & Required adjacency of $v$\\
\midrule
$I_i$ & Every private column in $C_i^0$\\
$J_i^*$ & Every old surviving private column in $C_i^0-X$\\
$D_i^*$ & Every old surviving column in $C_i-X$, including marks\\
\bottomrule
\end{tabular}
\end{center}
All three use the same negative exclusion. We will
use $I_i$ to place the payment, $J_i^*$ to approach
an edge and $D_i^*$ to specify the type of that edge.

\closingpiece{180pt}
\begin{lemma}[Two steps to an active edge]\label{tr:two}
Given $q$ specified private starts, at every fixed
rate in $s=k+|T|+q+m+16$ we can observe linearly
many statuses,
with the following guarantees for all active indices
on a covering choice.
\begin{enumerate}
\item For a held start $h\in I_i$ preserve whether
it is within $j$ edges in $J_i^*$ of an edge of
$D_i^*$ with both ends present, for $j=0,1,2$.
\item For a held $a\in T-U_i$ seeing all opposite
base letters, preserve whether it has a private
neighbor in $D_i^*$.
\end{enumerate}
The tests on an assignment use the indicated
graphs after its purchases. Preservation includes
restoration of all unobserved purchases. Moreover
there is an offered set $M$ of linear size containing
the starts, $T$ and a witness entirely in $M$ for
every old affirmative answer.
\end{lemma}

\begin{proof}
Make one question for each bound $j=0,1,2$. For
a private row start $h$ the witnesses, with $h$
itself omitted, have one of the following forms.
Only rows of the table with distance at most $j$
are allowed.
\[
\begin{array}{c|c|l}
 \text{distance}&\text{walk}&\text{membership conditions}\\
 \hline
 0 & h,x     & h,x\in D_i^*\\
 1 & h,x,y   & x,y\in D_i^*\\
 2 & h,w,v,x & w\in J_i^*,\quad v,x\in D_i^*
\end{array}
\]
Here a walk denotes the incidences between the
successive vertices shown. For a marked start $a$
use $a,x$ with just $x\in D_i^*$. Transpose for a
column start. We may take the vertices of a witness
distinct and different from the start. A repetition
would give a shorter witness on a subset of its sites.
Observe every start.

Use Lemma~\ref{arms:union} for the three cumulative
questions. We must bound the number of indispensable
sites after \emph{any common restriction} of the old
private sites. It suffices to give one witness per yes
answer on that restriction using $O(s)$ sites in total.
In this count we may always choose a shortest witness.
Its length is never supplied to the algorithm.
Include the start itself in each witness.

\step{How many common-neighbor choices are needed?}
Work in the old survivor $O$. Restrict the allowable
held private sites to a common set $W$. Use compatible
orders of $O$, so that generator letters are still
available for the proof even if outside $W$. Seek
a column in $W-C_i^0$ adjacent to a set of rows
each seeing $C_i^0-X$. If a choice exists, the
greatest allowed neighbor of the earliest row works
by~\eqref{arms:rule}.

If the possible earliest rows range over $O(s)$ sites,
these greatest choices also form a set of $O(s)$ sites.
Indeed use the indicator vectors of their neighborhoods
and of the words $C_i^0-X$ on $W$, read in decreasing
order. Each answer is the first differing column of
two such vectors, since the word is contained in the
neighborhood. With no further erasures all such
differences lie in a greedy column basis by the
argument of Lemma~\ref{side:linear}. Its rank is at
most the number of vectors. Required rows may
include $Z_i-X$ or $Z_i^0-X$, since completeness
gives the base adjacencies. Each such set contributes
at most its earliest member to the count. The same
argument works on the other shore.

\step{Count witnesses at distances zero and one}
For each question admitting a witness in the
restriction, take a shortest one. Below, permitted
choices are in $W$ and obey the indicated neighborhood
and exclusion requirements. In particular $J_i,D_i$
are tested against all old generators, before intersecting
the available positions with $W$.

At distance zero take the common neighbor through
$h$ and $Z_i-X$ off the base column word. For a
marked start use the same argument through $a$,
which sees all base columns by hypothesis.

For a shortest witness $h,x,y$ we have $h\notin D_i$.
Indeed $x\in D_i$ would otherwise give a shorter
witness. The row $h$ is in $J_i$, so it misses
a column of $C_i-X$.
\begin{enumerate}
\item If $h<y$, take the greatest permitted column
through $h$ and $Z_i-X$ off the base exclusion.
It is at least $x$ and still sees $y$. Then choose
the last row through this column and $C_i-X$ outside
the row exclusion.
\item If $y<h$, put $c=\min(C_i-X)$. Necessarily
$x>c$, since otherwise~\eqref{arms:rule} at $y,x$
forces $h$ to see all of $C_i-X$. Use the greatest
allowed row of $D_i$ for the last position. It
still sees $x$ by the order rule at $y,c$. There is
just one such greatest choice per index. Finish by
choosing a common column through that row, $h$ and
$Z_i-X$.
\end{enumerate}
We have used $O(s)$ names. This argument also works
for any linear pool of starts in $J_i-D_i$.

\step{Count witnesses at distance two}
Consider a shortest fitting witness
\[
                        h,\ w,\ v,\ x .
\]
Here $w\notin D_i$, since $h,w,v$ would be shorter.
Also $h$ misses $x$, since $h,x,v$ would use two
of the available vertices.

If $h<v$, choose the greatest permitted base column
through $h$ and $Z_i^0-X$. It still sees $v$, so
it cannot belong to $D_i$. These first steps form
a linear pool of starts for the distance-one
calculation with the shores exchanged.

Suppose $v<h$. Then $w>x$ since $h$ misses $x$.
Also $v>\min(Z_i-X)$. Indeed $w$ misses some row
of this word, and $v$ sees both $x,w$ while $x$
sees the entire word. Take $x'$ to be the greatest
permitted column of $D_i$ in $W$. It still sees $v$ by
the common minimum row, since $x'\ge x$. The
shorter witness $h,x',v$ is impossible, so $h$
misses $x'$ and $x'<w$. Now choose the greatest
permitted row $v'$ through $x'$ and $C_i-X$
outside the row exclusion. We have $v'\ge v$,
so it sees $w$ by~\eqref{arms:rule} at $v,x'$.
Finish by choosing the base column through $h,v'$
and $Z_i^0-X$. Each stage used only linearly many
possible sites from the preceding stage. Any
coincidence or shortcut giving a shorter witness
uses only permitted vertices.

\step{Apply the witness lemma}
For every combination of offered defining tuples
take a separate question guarded by its winner
flags, index activity and survival of the start.
There are polynomially many questions in $s$,
with ordinary guards on $O(s)$ controls. The
witness families on the full input have bounded
width. The preceding count verifies~\eqref{arms:critical}
on every common restriction, including the starts
which are charged once. Apply Lemma~\ref{arms:union}. It gives
both signs of every answer and a linear supply
of complete old witnesses. Include in $M$ that
supply, the observations, all tuple candidates,
the starts and $T$. This proves all assertions.
\end{proof}

\begin{corollary}[Reading near an approach]\label{tr:five}
Include the held distinctions of the active full
pairs in $M$. For every start of Lemma~\ref{tr:two}
one can offer addresses with the following property.
A held private start having a witness, even after
restoration of unobserved sites, can reach an
address for this index by an old walk of at most
five edges in $O-U_i$. The same holds for a held
marked start with a witness if it sees every
opposite full mask letter in $O$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{tr:near} in $O[M-X]$ to the
restrictions of the full pairs. The distinctions
keep these pairs different. The selected old
private edge of $D_i$ is still an active edge
in the restricted full interval. One endpoint
is reached in at most two steps in $J_i$.
These private steps avoid the full exclusions.
The edge is within three further steps of an
address. For a marked start use its old incidence
to the chosen neighbor, which belongs to the
full interval on the restricted ground by the
additional visibility. This also gives the bound.
\end{proof}
\section{Fixing the private ground}\label{tr:prepare}

We describe how to arrange the hypotheses of
Section~\ref{tr:approach}. The essential point
is the order in which positions are promoted.
Promoting a position means putting it in the
marked set and observing its old status. It need
not be purchased.

Begin with the frame list of Lemma~\ref{tf:represent}.
Call the marked set at this stage $T'$ and the
private graph $F'=G-T'$. The first public set
$P$ used for the weights remains unchanged.
We want a site of a hypothetical new minimum
hole to see even the generators of its mask that
were bought at the new price, as long as those
generators are still on the private ground.

\begin{lemma}\label{tr:visible}
At any fixed rate we can enlarge $T'$ by linearly
many observations so that the following assertion
holds for each listed frame with held generators.
If its two masks in an agreeing survivor are the
caps of a minimum hole there, every site of the
hole sees every remaining raw private letter of
the opposite mask. In addition any two different
remaining private words on a shore first differ
at a protected position in decreasing compatible
order. There is a linear set of held sites witnessing
the necessary distinctions on the old graph.
\end{lemma}
\begin{proof}
First consider a held mark $a\in T'$ and a
private word $C$ on the opposite shore. Test
whether $C-N(a)$ has a held letter. For one word
at most two distinct singleton letters are possible
on any restriction of the held vertices, by the
six-cycle argument in Lemma~\ref{tr:bits}. Thus
we may apply Lemma~\ref{tf:both} to all these
questions with a linear bound. On a covering
choice a negative answer survives restoration
of all unobserved buyers.

For each $C$ on $F'$ offer a first tuple of at
most two old held letters minimizing common
neighborhood size on $F'$, as before. Reserve
the purchases of all letters of $C$ missing
some member of that common neighborhood. These
are unit hits activated by the winner flag.
They all hold since the winning tuple gives
the same intersection as all held letters.
The support of these purchases over all words
has size at most the budget. Observe the offers
and all tuple sites. Perform both calculations
with the shores exchanged as well.

For an original mark on the hole use the first
calculation. Every surviving opposite letter of
its word is a cap, so a negative answer to the
missing-neighbor question holds. For a site
originally in $F'$ use the second calculation.
It sees all the held tuple members, hence every
remaining private letter of the word. This
argument remains valid if the site itself was
just promoted.

On the remaining private ground use the two
ordered basis scans of Lemma~\ref{side:linear}
on the indicator coordinates of all the raw
words in decreasing order. Promote the sites
of the failed blocks and protect the committed
sites. Any difference at an unobserved site
already has an earlier committed witness. Thus
the first differences are protected. Include
the linear set of these possible distinctions
in later applications of the address theorem.
Two different full pairs on the graph with
observed statuses fixed differ at a held mark
or at one of the held private distinctions.
Equality of pairs is preserved by
Lemma~\ref{tf:represent}.
\end{proof}

From now on $T$ is the enlarged marked set, $F$
its complement and $H=G[F\cup(T-X)]$. The notation
$G[F\cup(T-X)]$ uses the vertex set of $F$.
Further observations do not change this split.
Use one active index per distinct full pair in
$H$ supplied by a separated frame, with flags
on the linear offer. Each such pair is complete
in $H$. A missing cross edge together with two
matching edges gives a six-hole, impossible even
on restoring all unobserved private purchases.
Ignore proposed private mask pairs that fail
the public completeness test on $F$. One may
form all distinct remaining private bases without
knowing which full indices are active. The
positive tuples in Section~\ref{tr:approach}
are available, since a six-hole using any three
held letters and three raw private sites would
violate Corollary~\ref{tp:rounds}. Keep their
statuses and true winner flags.

For a full index $i$ write $l(i)$ for its private
base and $I_l$ for the corresponding interval
on $F$. In the rest of the proof a \emph{run}
for $i$ is a new surviving path with different
ends $a,b\in T-U_i$ and nonempty interior in
$I_l\cap D_i^*$. Require the ends to see all
opposite mask letters in the old marked ground
and all opposite raw private letters. Every
consecutive marked run with nonempty interior
of the hole in Theorem~\ref{tf:detour} has these
properties. Indeed the masks are exactly its
surviving caps, the raw private letters are
covered by Lemma~\ref{tr:visible}, and the held
defining tuples of $D_i^*$ remain present.
The requirement on $D_i^*$ does not ask whether
the interior positions were paid at $X$.

\section{A short description of an old detour}\label{tm:code}

For a fixed active $i$ work in the graph $O-U_i$.
Take its torso on the remaining marks of $T$,
and add a vertex for each unmarked component,
adjacent to every mark touching that component.
Call the resulting graph $M_i$. Map any site
$v$ of $O-U_i$ to the corresponding point
$\pi_i(v)$, a mark or a component vertex.
Every component of $I_l-X$ has one image for
this $i$. It consists of unmarked sites outside
both exclusions. A path of length $j$ between
marks in $M_i$ lifts to a walk using at most
$j+1$ distinct marks in $O-U_i$. Use internal
unmarked paths at torso edges and at visits to
component vertices.

The graph $M_i$ has no induced cycle longer
than four. Its new vertices are simplicial.
A longer induced cycle on the torso lifts to one
in $O-U_i$ by using shortest paths through
unmarked components. A component used twice
or touching a third cycle vertex would supply
a torso chord.

\begin{lemma}[Distance codes]\label{tm:metric}
The points of $M_i$ admit two-coordinate codes
$\gamma(x)$ of polynomial bit length such that
\[
   d(x,y)\le12
   \ \Longrightarrow\
         \bigl[\gamma_0(x)=\gamma_0(y)\ \lor\ \gamma_1(x)=\gamma_1(y)\bigr]
   \ \Longrightarrow\ d(x,y)\le 50.
\]
Disagreement in both coordinates has a single
quadratic nonvanishing test.
\end{lemma}
\begin{proof}
Use Corollary~\ref{jump:codes} with $s=12$ and $h=4$.
For disagreement test
\[
               (\gamma_0(x)-\gamma_0(y))
               (\gamma_1(x)-\gamma_1(y))\ne0 .
\]
No graph or breadth-first order needs to be guessed.
We supply the two integers only at the addresses
that will be used.
\end{proof}

For any linear collection of private starts use
Lemma~\ref{tr:two} and Corollary~\ref{tr:five}.
At an address $(i,x)$ give the code of $\pi_i(x)$
using the same names across all invocations for
that index. A \emph{reading} at $v$ is such a code
with a witnessed old walk of at most five edges
from $v$ to $x$ off $U_i$. Allow every such
reading, using the index and address flags and
ordinary old survival on each bounded walk. All
possible comparisons can be made separately.
No condition tests that a reading is absent.
Each true reading represents a point within
five of $\pi_i(v)$ in $M_i$. Two such readings
from one old base component are at distance at
most ten. Allowing a marked neighbor at each
end increases the bound to twelve. Thus all
these pairs agree somewhere in the code.

Run the calculation first for all marked ends.
Place a record at each private position of
$I_{l(i)}$ adjacent to a held mark $a\notin U_i$,
for every reading at $a$ for $i$. Do this even
when the private position does not belong to
$D_i^*$. If two records of the same index at
a site disagree at every coordinate, require
its purchase. Such a unit hit is valid at $X$
by the old distance bound. Reserve the old hits
and observe their offers. Every end of a required
run has a reading. It sees a new private neighbor
in $D_i^*$ with the required visibility. The
second assertion of Lemma~\ref{tr:two} gives
an old witness and Corollary~\ref{tr:five}
supplies the reading. In particular a run
having just one interior vertex already gives
distance at most $50+10$ between its ends
in the old metric.
\section{Further distance tests on the linear ground}
\label{tr:further}

The address construction uses only membership, equality
and individual edges. We record a stronger option for
queries that also need negative answers about short
paths. This section is independent of the subsequent
price argument.

We will also use the following elementary property of
chordal bipartite graphs.

\begin{lemma}[Pairs sharing a column]\label{tr:square}
Join two distinct rows when they have a common column.
The resulting graph is strongly chordal. In particular
its closed neighborhood incidence is chordal bipartite.
\end{lemma}
\begin{proof}
A chordless cycle of length at least four in the row graph
lifts to an incidence hole by choosing one witnessing column
per edge. Each such column sees just the two required
cycle rows. Also every clique of at least two rows lies
in one column. Otherwise in a smallest counterexample
choose three rows and, for each, a column covering all
the others in the clique. Each selected column misses
its omitted row, giving an induced six-cycle.

In an induced sun, each tip and its two consecutive centers
would therefore have a common column. This column sees no
other center, since the tip misses the other centers in
the row graph. The selected columns and centers would
induce a hole. Both assertions now follow from Farber's
characterizations~\cite{ex:Farber}.
\end{proof}

\begin{lemma}[Local tests with an unknown order]\label{tr:more}
In the setting of Lemma~\ref{tr:bits}, at any fixed rate
the following also have bounded-degree indicators with
linear total controls.
\begin{enumerate}
\item Distances through three within an interval, including
failure through this bound. Each internal role may be
restricted to a fixed common ground, the same across
intervals.
\item For lists of linear total length with flags selecting
held entries, adjacency to some selected member of a
specified list, optionally requiring that member to see
a specified opposite mask word.
\item For one such list of rows per interval, with the
selected entries in the interval, distance at most two
from a given interval row to a selected entry. The same
holds for columns.
\end{enumerate}
\end{lemma}
\begin{proof}
Use a fixed number of families of lists and common
grounds. The size of a list family counts the sum of
the lengths of its lists. Use the convention on small
samples and the indicator
$\mathcal O_B$ of Lemma~\ref{tr:bits}. In all tests,
eligibility for a role means membership in the indicated
held ground and the indicated interval. It is unrelated
to eligibility for purchase.

\paragraph{A common sample for many prefixes.}
Take a common allowed set $D$ of held columns,
possibly one already restricted by earlier sampling.
Given rows having a common excluded column word
$C$ in their neighborhoods, let $u$ be their
earliest member. Their common neighbors in $D-C$
form a prefix of
\[
                   (N(u)\cap D)-(C\cap D)
                     \quad\text{in decreasing order}.
\]
This follows from~\eqref{arms:rule}. There is a
sample of at most $\alpha t$ held positions
meeting every such prefix of size at least a
constant $B$. Indeed apply Lemma~\ref{side:sample}
to the binary words $N(u)\cap D$ and $C\cap D$
in the hidden order. The latter is contained in
the former, so the first differences are exactly
the first positions of the indicated list.
There are only linearly many distinct words
used on the two sides of these comparisons.
We enumerate the sample and never need its order.
The same argument handles prefixes truncated
at arbitrary positions.

On a chosen held sample, we can make the interval
membership tests static for each of a linear total
of possibilities. For each word $Z$ take at most
two of its held rows with the same common neighbors
on the sampled columns, by the six-cycle argument.
Choose the first eligible tuple of minimum common
neighborhood size there, including the empty tuple.
A defining tuple exists and has common neighborhood
contained in every candidate's. The score is
static, and eligibility uses ordinary membership
and survival. Lemma~\ref{s:lem:first} offers the
winners with a linear total number of flags.
The column word $C$ excludes known sampled
positions directly. Use both directions and,
if necessary, the union of a fixed number of
samples. For any static calculation under these
tuple choices sum its answers against the
indicators of the chosen tuples. Only a bounded
number of tuples is used by any one calculation.

\paragraph{Distances through three.}
Length zero and adjacency are immediate. For a
pair of held interval rows the possible intermediate
columns on a two-edge route are the common neighbors
of these rows and $Z$ in $D-C$. Use the prefix
sample and the preceding static test, then the
bounded missed disjunction. For length three take
nonadjacent ends $x,y$ and a path
$x,c,r,y$ from a row to a column. The allowed
grounds for $c,r$ can differ. The possible $c$'s
are a union of at most two prefixes of the indicated
kind, each consisting of possible choices.
\begin{itemize}
\item Where $x<r$, a greater eligible neighbor
of $x$ in the interval keeps the same witness $r$.
This gives a prefix of the list for $x$ and $Z$.
\item Where $r<x$, we must have $y<c$ or the
order rule would give $xy$. Replace $r$ by the
greatest allowed row neighbor of $y$ in this
interval. It still sees $c$. With this row
fixed, use common neighbors of it, $x$ and $Z$.
\end{itemize}
The second prefix can include extra choices,
but all of them give a path. The bound holds
with the two internal roles interchanged by
reversing and transposing. It also holds after
restricting one role to a common sample. Guess
a small sample in the column role and then a
small sample in the row role for the question
using the sampled columns. With both roles
sampled the test is static given the tuples.
For a prescribed column the remaining test uses
just a two-edge route with the row restriction,
and symmetrically for a prescribed row. A missed
role has at most $2B$ possible occupants.
Using the bounded disjunction twice proves the
distance assertion. Existence of an interval
neighbor uses a single prefix.

\paragraph{Selection from a list.}
For a fixed list of held columns the sets of
answers to the neighbor test are intersections
of row neighborhoods on that list. They can
all be added as rows of a chordal bipartite
graph by intersection closure. Consequently
they form subtrees of one column join tree,
as constructed in Lemma~\ref{ib:join}.
For a tree on $n$ sites, at most $n/B$ sites
meet every subtree of size at least $B$. Mark
bottom up at accumulated size $B$ and reset
the charge to zero at a mark. Each component
left has size below $B$. Sum over the selected
portions of all lists. We may therefore guess
a small sample of selected entries meeting every
large answer. An occurrence is sampled in its
particular list. Use the tuple calculation to
test the extra word condition on that sample,
and the bounded disjunction for misses. Repeated
entries may be combined using one selection flag
per distinct entry in a list at the intended
setting.

It remains to test distance two to the selected
rows $R_i$ of interval $i$. Equality uses just
the selection bits. For each possible selected
row $r$ offer its greatest interval neighbor
$f_i(r)$ if present. This is a linear total of
choices in the analysis. Use the
maximum test from Theorem~\ref{tr:near} once per
list entry, with one shared rank per column. On
an empty neighborhood no choice is active.

Give their true entries ordinary flags.

Test adjacency from the query row $v$ to any of
the selected greatest neighbors by the first
list test. This answers all positive cases using
$r<v$, since a common column could then be replaced
by $f_i(r)$. For queries still unanswered, every
witness $r$ is later than $v$. The possible
columns joining $v$ to some such $r$ consequently
form a prefix of the eligible neighbors of $v$.
Use the common prefix sample. At an individual
column the condition of seeing a selected row
is the first list test.

For the test on that sampled column set, join
two interval rows when they share a sampled
interval column. Its closed neighborhood
incidence is chordal bipartite by
Lemma~\ref{tr:square}.
Thus on the selected row list of each interval
we can again meet every large answer by a
small sample of list entries using the join
tree argument. Equality was already tested.
On both samples together use the static tuple
calculation, and on misses the two bounded
disjunctions. This proves the last assertion.
\end{proof}
\clearpage
\unit{tprice}{A common price for total balance and permutation graphs}
\section{One private graph, many full exclusions}\label{tm:price}

We now carry out the common purchase calculation.
There may be a fixed number of input incidences,
which we call layers. They have the same site set
and shores, the same marks $T$ and statuses of
the reference, and \emph{identical} induced
private graph $F$. All definitions from
Section~\ref{tr:prepare} apply layer by layer.
In particular a full index $i$ specifies its
layer as well as its two words. Its old graph
$O$, its metric $M_i$ and all its readings refer
to that layer. No comparisons of distances are
made between layers.

Group the indices by their raw private pair, over
all layers together. For each distinct pair $l$
there is now just one interval $I_l$. Suppose
the protected first differences on $F$ hold
across this entire collection. Use the same
identifier for a component of $I_l-X$ at all
indices using $l$. Its image under $\pi_i$ is
one point for each such $i$, even though the
different metrics need have no relation to one
another.

We first work on individual positions. When
prices are coupled by a reflection, we also give
the required symmetry conventions. A reflection
$\tau$ interchanges the two shores of $F$ and
is an automorphism there. We include for each
layer its transpose, so it need not be an
automorphism of a whole layer. The reference
buys reflected pairs together. Close promotions,
protections, status observations and required
full pairs under reflection. Put
$\bar l=(\tau Z,\tau C)$ for $l=(C,Z)$.
Thus $I_{\bar l}=\tau I_l$, and the reflected
full index has the same tests with the shores
interchanged in the transposed layer.

For clarity, there are three objects associated with a
single payment. A position is a row or a column. An
occurrence is that position in a particular base interval.
A name is the unit of payment. In the reflected case
it has two positions, each with potentially many
occurrences. All status and protection requirements
refer to the original name. Omitting an occurrence
in a local path test never pays for a name.

The following table summarizes the data that can be
shared. The metrics count steps on the old marked
ground. The identifiers refer only to private connections.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Index & Data assigned there\\
\midrule
Full index $i$ & Layer, exclusion $U_i$, metric $M_i$, readings\\
Base $l(i)$ & Private interval $I_l$, components of $I_l-X$\\
Orbit of bases & One representative for the price calculation\\
Physical name & One bit with one price\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[One price for all detours]\label{tm:main}
Under these hypotheses, at any fixed rate in the
budget plus the numbers of marks, indices and
additional observations, there are deterministic
linear offers of purchase names. Some offer supports
a purchase $Y$ keeping the marked statuses, other
observations, protections and given bounded positive
hits, with the following two properties.
\begin{enumerate}
\item Its private price is at most the private
price of the reference. In the reflection case
one payment deletes both positions and is counted
only once.
\item Every run as defined in Section~\ref{tr:prepare}
has a walk between its ends in its own old layer
off its full exclusion using at most $241$ distinct
members of $T$.
\end{enumerate}
This assertion needs no fast numerical evaluation.
\end{theorem}

We give the construction before proving the two
guarantees. At all preparatory steps one may count
the individual positions of a paired purchase,
at most twice its price. We use this upper bound
only to locate observations. We never pay that
price in the final optimization.

\subsection{Keeping a route to an old component}\label{tm:approaches}

Use Lemma~\ref{ti:location} on the bases to prepare
$H_0$ and the nominal anchor occurrences.
Observe the statuses of $H_0$. Apply
Lemma~\ref{ti:slots} with these starts, and observe
all statuses needed for their activity. At a
held but inactive occurrence, require a purchase
of each of its neighbors in that interval. All
these unit hits hold at $X$. Offer the union of
their forced buyers by Lemma~\ref{S:lem:basis}
and observe it. In particular every eligible
neighbor of such a position will enter the
early set $B$ below. Obtain the readings of
Corollary~\ref{tr:five} at the sites of $H_0$,
for each layer, \emph{before} choosing $B$.

For each held $h\in H_0$ in $I_l$ and each
reading there for $i$ with $l(i)=l$, consider
an exterior record of index $i$ at $x$ disagreeing
with that reading at every coordinate. Prohibit
a connection in $I_l$ from $x$ to any neighbor
of $h$, one demand per neighbor, equality allowed.
These prohibitions use ordinary guards, including
both reading activations. They hold on $X$ because
a surviving connection would put the recorded
end next to the component of $h$. Use
Theorem~\ref{ti:all} on all these demands,
obtaining a linear panel $A$ of eligible sites.
Observe its statuses. The property of $A$ that
we use is
\begin{equation}\label{tm:first}
\begin{split}
 &\text{a route in $I_l$ from $x$ to $h$ avoiding
       $A$ except possibly at $h$}\\
 &\quad\Longrightarrow\
 \text{the record at $x$ agrees somewhere with
       each reading at $h$ for that index.}
\end{split}
\end{equation}
For $x=h$ use the reference itself since $h$ is
held. Otherwise remove $h$ from the end of the
route to get the prohibited connection if the
codes disagree. The assertion holds even through
restored purchases. Asking for a disconnection
from $h$ itself could let the panel pay for $h$
and would not give~\eqref{tm:first}.

Use the physical sites of $H_0\cup A$ as terminals
in Section~\ref{ti:read}. Keep the short observations,
select the representative probe occurrences and
exempt them. Their short approaches hold on the
old and the eventual physical purchases. We will
use preservation of the partition on these probes,
without presuming that a local change of one copy
preserves all short lookups.

Make the two comparisons following
Lemma~\ref{ti:location}. In the reflection case
use both the anchor sets and their reflections
at the outset, and include reflected demands
with their own full indices. Close the panel
under reflection, which preserves~\eqref{tm:first}.
Include the reflected probes before \emph{all}
passes. Form $B$ of just the eligible physical
positions of the following sets and their mates.
\begin{itemize}
\item the priority observations, $H_0\cup A$,
the probe endpoints and all initial status
observations, including those for the early
readings and forced purchases.
\item the eligible tags and global commitments
of the direct and two-step passes for
all nominal anchors.
\end{itemize}
This is a linear set of positions. Protected
sites remain in $F-B$. Use this fixed $B$
to compute the designations of
Lemma~\ref{ti:location}. Its nominal occurrences
were fixed before the passes. No new anchor needs
to be considered.

\paragraph{Two distinct comparisons.}
When using a reflection take the union of
designations with the reflected designations,
and exempt the union of tags with reflected
tags. Write $E$ for all physical positions of
$B$, all tags, probe endpoints, anchors
and the other positions used for these status
conditions, with their mates. Include protected
terminals as well. This set has linear size
although its occurrences need not. We may keep
every occurrence of $E$ at its observed status.
Drop only designated eligible occurrences outside
$E$.

First these drops preserve the probe partitions
on the physical purchase. The original permitted
changes can use any subset of their designations.
Perform them first and then the remaining ones
by the reflected passes. By Lemma~\ref{ti:passes}
the latter changes withstand arbitrary previous
changes to untagged positions. All specified
anchors, splitting sites and earlier exposed
blocks are respected in both versions. This
argument also permits loss of an untagged middle.

Second, starting again from the physical purchase
with \emph{no drops}, restore locally all the
middle positions of the indicated two-step
approaches. Each either is protected or lies
outside $B$ and touches a held nominal
anchor. Both direct passes for these anchors,
and their reflections when applicable, give
the same probe partition after these additions.
The purpose of this comparison
is to prove connectivity in a temporary graph.
No temporary choice has a physical price.

\paragraph{Where a name can still occur.}
Call the interval after the drops the reduced
interval. Every retained eligible occurrence
outside $E$ with a neighbor outside $B$ in the
original interval is unique for its position,
by Lemma~\ref{ti:location}. This remains true
on taking the union with reflected drops.
Occurrences outside $E$ with neighbors only
in $B$ can instead be handled as singletons.
Set aside those eligible occurrences. They
have no edges to each other or to any position
off $E$. Protected positions may have local
copies wherever necessary.

In the reflection case keep one representative
per orbit of bases for the price. In a nonfixed
representative a physical name has at most one
remaining eligible occurrence outside $E$ and
the singletons. Otherwise its two retained
positions also occur in the reflected graph,
contradicting uniqueness. Two different
representatives cannot share such a name for
the same reason. In a fixed base the retained
graph is invariant under reflection. The
singleton criterion is invariant as well,
since $B$ is closed under reflection. Hence
the two copies of a remaining name both stay
in this graph. This argument needs no diagonal
adjacency. Forces on singletons are always
applied to their physical names, even when
another occurrence has its own price location.

\subsection{What a remaining graph has to enforce}\label{tm:records}

An \emph{identifier record} carries an integer naming an
old component of $I_l-X$. A \emph{metric record}
carries a full index $i$ and the two integers of one
reading at that index. A record is enabled by its
ordinary guard at the fixed setting. It is effective
if enabled and its site survives the purchase. Two
metric records are compared only if they have the
same full index. Disagreement means inequality of
both coordinates, tested by Lemma~\ref{tm:metric}.

On the physical set $E$, before any drops, use
Lemma~\ref{ti:slots} to retain old activity and
to give each active occurrence its old base
component identifier. The total number of slots
is linear. Use the original set of active indices
and apply Corollary~\ref{tr:five} again for the
starts $E$. These new observations do not affect
$B$, $E$ or the two comparisons. In particular
a held inactive position of $E$ cannot acquire
a neighbor at the new physical purchase. Its
activity test on the original interval is preserved.

Delete the $E$ occurrences and the set-aside
singletons from the reduced intervals of the
chosen representatives. Denote the remaining
disjoint graphs by $J$. Keep all exterior
records of Section~\ref{tm:code}. From each
held active $e\in E$ send to every adjacent
site of $J$ and to each adjacent set-aside
singleton its old component identifier and
all its available readings with their full
indices. The transmissions use the held and
activity flags. At a singleton require a
purchase for unequal identifiers or two codes of the
same full index disagreeing everywhere. At
any neighbor of a held inactive sender require
purchase. Use physical hits for these conditions.
The old setting satisfies them all. Adjacent
held $E$ sites already agree on their old
identifier.

Let $D=50$ as in Lemma~\ref{tm:metric}. We require the following of the
new purchase inside each $J$.
\begin{enumerate}
\item In each surviving component, all effective
identifier records agree.
\item For a path with effective metric records
of the same full index $i$ at its ends, suppose
that \emph{each position} belongs to a surviving
edge of $D_i^*$, measured before dropping sites.
The other end of this edge need not belong to
$J$. Then the two recorded points are at distance
at most $2D+10$ in $M_i$. Include paths of one
site.
\end{enumerate}
The second condition is only needed near the
paths of that index. Keeping an identifier per
component for the first condition will let us
compare two such readings without storing every
possible metric on a component.
\section{Three colors and partial records}\label{tm:three}

We reduce the two requirements of Section~\ref{tm:records}
to a fixed palette. Neither the number of distinct
identifiers nor the number of full masks above one
base is bounded by a constant.

\paragraph{An ordinary separation panel.}
In the disjoint graphs $J$ prohibit connections
between sites with different effective identifiers,
and between sites with disagreeing codes of the
\emph{same} full index. Use one test per pair
of records, including coincident sites. These
are ordinary activations. The old purchase meets
them. Its surviving components are contained in
old base components and all exterior ends of the
records there touch that component. Two such
readings are within twelve, so agree somewhere.
For these particular disjoint graphs no interval
machinery is necessary. Apply Theorem~\ref{jump:panel}
with no terminals or marks, $g=1$ and $h=4$, on
individual positions. A reflected purchase contributes
two positions at this preparatory step. A single-leg
demand on coincident ends is a singleton. If a test
needs survival of another position, include it as
a singleton in that demand. Thus in each component
left on removing the entire panel, all enabled
records supported there pass the pair tests. Any
further restriction preserves these comparisons.

\paragraph{The junctions.}
Use Lemmas~\ref{chain:split} and~\ref{chain:borders}
on this panel as in Section~\ref{chain:layout}.
Recall the effect of the construction. Give a
panel row a protected pendant column. After some
actual old column purchases are set aside, the
held panel columns, the pendant columns and
the branching positions of their connecting
subtrees are among the held columns called hubs.
All possible structural positions from the large
splits and the local menus together have linear
size. Within one small part use a flag for
each possible layout. A row meeting a hub is
a boundary row. Removing all hubs and boundary
rows gives the strict interiors. Each strict
component lies off the panel and has at most
two local bordering hubs. A boundary row
touching it sees one of these borders. If
there are two, they are consecutive on the
tree of hubs. A path joining surviving hubs
contains in its component every intervening
hub, since the column trace of each row is
connected. This assertion uses connectivity
of the traces in the original layout and
retention of the hubs, even if some intervening
nonhub columns are later bought.

Obtain the readings of Corollary~\ref{tr:five}
at all possible actual hubs on the original
ground. For a pendant use its parent when held.
If that parent was bought, the pendant is
isolated and has a new dummy identifier with
no readings. These calls across the fixed
number of layers have linear total cost in
observations. The eligible sites used in the
structural choices keep their old statuses.
In particular we observe the panel itself.
No invocation here extends the earlier set
$B$ of Section~\ref{tm:approaches}.

\paragraph{The colors.}
Give each hub the identifier of its true old
base component, with the preceding convention
for pendants. Apply Lemma~\ref{chain:hubcolors} with these
identifiers as labels. They are constant on the
hubs of each old component of the retained graph,
even when dropping occurrences has split an old
base component. Thus along each tree edge we
change between colors $1,2$ precisely on a change
of identifier. A boundary row must have the color of every
incident hub on survival. Impose the following point vetoes
on the three colors $1,2,3$.
\begin{itemize}
\item At a hub or boundary row, require a
purchase on disagreement of an identifier
record with the hub identifier or disagreement
of a metric record with an available hub reading
of the same full index. At a boundary row use
each incident hub.
\item At a strict site, for each local border
with either such disagreement, veto the color
of that border. Leave color three available.
\end{itemize}
Each comparison is activated by ordinary flags
for the records and the appropriate local layout.
The hub locations, colors and readings require
only linearly many controls in total. A row that
crosses two parts sees a fixed shared hub, so
need never be recognized as a strict vertex
using many simultaneous menu choices. For a
boundary test use a separate condition per
incident hub. For a strict test one local flag
specifies the part and its borders. For a mandatory
purchase one may veto all three colors.
There is no veto for an absent reading.

The true old coloring exists. Give a component
meeting a hub the color of its hubs, and another
component color three. In one such component all
hubs have the same old identifier, as do the
intervening hubs, so all have the same color.
A strict position reaching a hub first meets
a boundary row touching a local border. A second
local border of that same color must have the
same identifier since the borders are consecutive.
Even its readings agree with the demanded records
by the old distance bound through the common base
component. A pendant at an absent parent is
isolated and its dummy identifier cannot equal
that of a border reached from a strict part.
These facts prove all the required vetoes at
the old coloring.

\begin{lemma}\label{tm:local}
Any feasible choice preserving the structural
observations and respecting these color tests
satisfies the two requirements of
Section~\ref{tm:records} on the indicated paths.
\end{lemma}
\begin{proof}
A component meeting no hub stays inside a raw
strict component. Its records obey the panel
tests. A component meeting hubs has the same
color on every one of them by equality across
surviving edges. Every intervening hub belongs
to the component. Thus consecutive hub identifiers
agree along the route and all these hubs have
one identifier. Every effective identifier
record agrees with it by the direct test or the
veto at the first local border on a route to
a hub. This proves the first requirement.

For the second take a path of index $i$ as in
that requirement. A path entirely in one strict
component has its two records within distance
$D$ by the panel. Otherwise, from each end
approach the first hub or boundary row on the
path. For a boundary row use an incident hub
bordering the preceding strict part, or any
incident hub when the end itself is the boundary
row. This hub lies on or within one step of the
path. Its position has a reading for $i$. Indeed
the path site is on a surviving edge of $D_i^*$,
the approach uses the original base and hence
$J_i^*$, and for a pendant we use the row on
the path. Apply Corollary~\ref{tr:five} at the
hub. The endpoint record therefore agrees
somewhere with a hub reading, by the direct
test or the strict-site veto of that hub color.
The distance is at most $D$. Let $z,z'$ be the two endpoint readings and
$u,u'$ the readings used at the two hubs. The
hubs have a common old base identifier by the
first part of the proof, so their images agree.
Each hub reading is within five of this image.
Consequently
\[
   d_{M_i}(z,z')\le d_{M_i}(z,u)+d_{M_i}(u,u')
                        +d_{M_i}(u',z')\le 2D+10 .
\]
\end{proof}

\subsection{The physical price of a symmetric pair}\label{tm:symmetric}

We now have equality on surviving edges, a fixed
palette and point vetoes on the retained positions.
Set aside the structural observations with their
true statuses and colors, sending a held position's
color to every remaining neighbor. Imposing the
transmitted color on survival is an ordinary
point veto for every other color. At a position
that is removed this way, all its own tests and
its edges to other such positions hold at their
fixed old data. Use the same treatment for all
possible structural positions in the menus,
including ones not needed on the chosen layout.
Artificial pendants disappear after transmission.
All corresponding eligible physical names now
have fixed statuses. At a fixed base observe the
two positions of each such name together. Their
colors when held need not agree if there is
no diagonal edge. Fixed decisions still cost
one per bought name.

A nonfixed representative has only individual
price positions. A fixed base can be an incidence
of a symmetric matrix with some diagonal entries
zero and others one. Here we must keep one price
for the two positions without identifying their
colors.

\begin{lemma}[Contraction of price positions]\label{tm:contract}
Contract any specified partition of a graph into connected
parts and give each part one purchase bit and one color
when held. Require equality on edges between surviving
parts. For a fixed palette with ordinary vetoes,
protection, observations and bounded positive hits,
Theorem~\ref{lv:ordinary} applies at the price of the parts.
\end{lemma}
\begin{proof}
On each part use the union of the vetoes at its positions,
since they must all agree on survival and color. Keep
one edge for each adjacent pair of distinct parts.
Feasibility is exact on every purchase mask. The quotient
is an ordinary graph, so Theorem~\ref{lv:ordinary} applies
without any bound on the part sizes. In particular,
the quotient need not be chordal bipartite.
\end{proof}

\begin{lemma}[A pair of colors]\label{tm:paired}
For a symmetric binary matrix let $Q$ be its ordinary
graph of off-diagonal ones. If the subgraph of $Q$ on
indices with diagonal zero is bipartite, paired deletion
with a fixed palette, equality on surviving incidences
and a list per position reduces to the ordinary color
problem on $Q$ with the square of the palette. This
hypothesis holds whenever the incidence is CB.
The reduction is exact on every deletion mask.
\end{lemma}
\begin{proof}
Partition the sites into $U$ of diagonal zero and
$R$ of diagonal one. If the incidence is CB, a shortest
odd cycle of $Q[U]$ would lift to an induced cycle
twice as long on its two copies, which is impossible.
Fix a bipartition of $Q[U]$. At a site of $U$
read the row color first on one side of this
bipartition and the column color first on the
other. The remaining color comes second. At $R$
take the row first and require equal coordinates.
In each pair apply the old lists to their own
coordinates.

An edge within $U$ compares first with first
and second with second. At an edge meeting $R$
its two incidences have exactly the effect of
equality of pairs because the coordinates at
the looped end agree. This is true even if a
later purchase disconnects a component of $Q[U]$.
Keep in the incidence just the first position
at each site in $U$ and both positions at $R$.
Contract the remaining diagonal edges. After
contraction the adjacencies are exactly those of
$Q$. Alternatively the pair constraints above can
be read directly on $Q$.
\end{proof}

On the disjoint union use the nine ordered pairs
of three colors, restricting to equal coordinates
for ordinary individual positions. Apply
Lemma~\ref{tm:contract} once. Supply an isolated
price site for every eligible name with no other
location. A held site used as a protected copy
in several intervals has no purchase cost.
Use all required physical hits, including the
singleton tests, and all observed decisions.
Names taken out with fixed statuses can equivalently
have isolated positions with those statuses.
Their transmitted colors were already accounted
for. Inactive local menus give no conditions.

The reference provides a feasible point of
this one price calculation, costing its actual
number of private bought names. In particular
there is no multiplier for the number of layers,
masks or copies. For the paired case the retained
graph of each fixed base after the structural
observations is still symmetric by the reflected
drop and singleton conventions. This is the
hypothesis needed to use Lemma~\ref{tm:paired}.
The resulting linear lists therefore support
a price at most the reference price.
We show next that the solution lifts.
\section{Lifting through the first omitted occurrence}\label{tm:lift}

\begin{proof}[Proof of Theorem~\ref{tm:main}]
Use the actual price returned on the covering choice,
add the marked payments at their old statuses, and
undo the local representations of the preceding
section. It remains to compare the ends of a run
in the metric of its own index. All comparisons
on an interval below concern one base at a time.
We will use both comparisons of
Section~\ref{tm:approaches}. One removes occurrences
to make the price unique. The other starts again on
the full physical purchase and adds temporary middle
vertices. In neither case are the altered graphs
used as the answer.

\paragraph{No merger at the anchors.}
Reinsert the held fixed occurrences of $E$ and
the set-aside singletons in a reduced interval.
A path between two held active $E$ sites forces
equality of their old base component identifiers.
Split it at $E$. A direct edge gives equality
already at the reference. Across a singleton
use its pair tests and across a remaining graph
$J$ use the identifier assertion of
Lemma~\ref{tm:local}. A held inactive $E$ site
has no neighbor on the actual assignment.

In particular two connected active probe endpoints
have equal old identifiers. For the terminals
of $H_0\cup A$, each active terminal has the same
short approach to its designated probe in the old
and actual assignments in the sense of
Section~\ref{ti:read}. The two paths need not
coincide. If two such terminals connect on the
actual assignment, their probes connect there
and hence also in the reduced interval by the
drop comparison. The probes therefore agree
in old identifier and so do the terminals.
The same implication holds on the separate
temporary restoration of middles. The original
short approaches there survive by addition and
the probe partition is unchanged by that second
comparison. We have not used short-distance
lookups on an arbitrary graph with individual
copies changed.

\paragraph{An initial segment without drops.}
Fix a run from $a$ to $b$ for $i$ with at least
two interior positions. Every private site of
the run belongs to a surviving edge of $D_i^*$
before any drops. It also belongs to $I_l$.
The marked ends have readings by
Corollary~\ref{tr:five}. Starting at $a$, suppose
we reach a site $u$ of $E$ on the run without
a drop. Then
\begin{equation}\label{tm:prefix}
                      d_{M_i}(a,\pi_i(u))\le2D+20 .
\end{equation}
For the first such site a direct edge suffices
if $u$ is the first private site. Otherwise
compare the exterior record from $a$ to a
transmission from $u$ on the last site before
$u$. The reading at $u$ exists since it belongs
to the surviving full-domain edge. Use the
second assertion of Lemma~\ref{tm:local} on
the intervening path, or the singleton tests.
This costs at most $2D+10$ between records
and at most five more at each end. All subsequent
$E$ sites on the retained portion have the same
old base identifier and therefore the same
$\pi_i$ image. They are active, since activity
at $E$ was preserved and each has a private
neighbor on the actual run.

If the run has no drops and meets $E$, use
\eqref{tm:prefix} at both ends. If it avoids
$E$ too, use the second assertion directly
between its exterior readings. An interior
singleton uses the direct comparisons.
This gives distance at most $4D+40$ between
the actual marks.

\paragraph{A first drop from either end.}
Suppose there is a drop. From $a$ stop at the
first dropped site $v$. It has a designated
approach to a held anchor $h\in H_0$ in the
same interval, either by an edge or by a
two-step route through a site outside $B$.
This includes an approach from the reflected
designation in the paired case. In the direct
case $h$ has neighbor $v$ in the actual graph.
In the other case a held anchor inactive at
the reference would have had every eligible
neighbor included among the forced purchases
in $B$. A protected neighbor would already
make it active. Thus $h$ is active at the
reference and also on the actual assignment.

The reading for this index at $h$ exists. The
site $v$ belongs to the surviving private edge
of $D_i^*$, and the approach lies in $I_l$
and therefore in $J_i^*$. If its middle was
bought, restore just this middle for the early
application of Lemma~\ref{tr:two} at $H_0$.
It is outside $B$, which contains every eligible
observation of that invocation. All earlier status observations
are preserved. This supplies the old witness
and reading at $h$. Later uses of the two-step
lemma cannot invalidate this inference.

If the prefix to $v$ meets the panel $A$, its
first such site $u$ occurs before the drop and
is active. In the temporary restoration $u$
reaches $h$, so they have one old identifier
by the no-merger assertion. Thus~\eqref{tm:prefix}
also bounds the distance from $a$ to $\pi_i(h)$.
If the prefix misses $A$, take its first private
position $x$ and append the approach from $v$
to $h$. This route avoids $A$ except possibly
at $h$ since $A\subseteq B$. Apply~\eqref{tm:first}
to the exterior record at $x$. This gives
distance at most $D+10$ from $a$ to $\pi_i(h)$.

Repeat from $b$. The two chosen anchors are
connected in the temporary restoration, using
their approaches and the actual run between
the two drops, with no drops made in that
comparison. They therefore have the same
old base identifier and the same image in
$M_i$. Writing $h_a,h_b$ for these anchors we obtain
\[
\begin{aligned}
 d_{M_i}(a,b)
 &\le d_{M_i}(a,\pi_i(h_a))+d_{M_i}(\pi_i(h_b),b)\\
 &\le 2(2D+20)=4D+40 .
\end{aligned}
\] An original run of a single
private site was handled in Section~\ref{tm:code}
by the unit hits. Every required metric path
lifts using at most $4D+41=241$ marked sites.

In a nonrepresentative base reflect the entire
run into the transposed layer. Use the index
with the reflected exclusions there and reflect
the old walk back. The private base geometry
is common, but this step never moves an edge
from one arbitrary exterior to another.
At a fixed base all full indices were already
included. All observations needed for the
comparison of a direct or reflected approach
were taken before choosing $B$.

The panels, lookups, projection passes and palette
reduction form a fixed number of stages at a
fixed number of layers. Each stage has linear
scale after the previous rates have been fixed.
Choose rates successively. All actual hits are
imposed on the same physical decisions, after
reserving the old hits on the initial bounded
clauses. This proves the price and time assertions.
\end{proof}
\section{A common survivor for the matrices}\label{tu:assemble}

\begin{proof}[Proof of Theorem~\ref{tu:compression}]
For each layer $M_j$ include a formal transposed
layer. Write $\tau$ for the map interchanging the
two positions of each name. It takes a layer to
its transpose and preserves the common private
incidence. We use the same enlarged marked sets
in every layer. Fix an affordable joint reference
in the analysis and let $X$ be the set of its
positions, of size at most $2k$. Reserve a minimal
subhitter of all additional bounded positive
clauses on physical names and observe the offered
sites. Use both positions of $S$ and these offers
as initial public sites. Every time we observe,
protect or promote a set of sites, include their
reflections. This is consistent with the reference.

\paragraph{A common choice of public sites.}
In each round of Corollary~\ref{tp:rounds} use the
same current public set in each layer. Promote
the union of all the offered panels and their
reflections at the end of the round. Any contrary
hole would miss the promotions of a whole round
and contradict its own layer's guarantee. Freeze
the resulting $P$ for the weights in
Section~\ref{tf:mates}. New marks outside $P$
still have weight zero.

Apply the frame construction and the two observation
passes of Lemma~\ref{tf:represent} separately in
each original layer. Copy these choices to their
transposes. Unite the resulting observations and
their reflections. Apply the two private-letter
visibility calculations of Lemma~\ref{tr:visible}
on these enlarged sets before taking the next
union of observations. A subsequent promotion
only removes a raw private generator from the
visibility requirement. If it remains held as
a mark, the full cap requirement on the new hole
already gives its needed adjacency.

\paragraph{One order per private shore.}
On the common remaining private graph compute
compatible orders. They need not be reflections.
Use coordinates for \emph{every} offered word
on the shore, including the transposed choices.
First run Lemma~\ref{side:linear} in decreasing
row order. Promote all failed blocks with their
mates and protect all commitments with their
mates. On the remaining column order run the
scan again. At a failed block set its entries
aside for the scan, but do not promote any
earlier committed pair. Such a pair stays in the
graph protected. Promote the other failed positions
with their mates. Each failed block still hits
a real buyer on the covering route. In the second
order any unprotected difference at a skipped
letter has an earlier committed witness. In
the first order all its original committed
witnesses are still present. Thus both private
orders have protected first differences across
the entire collection. Keep all positions read
in these scans as possible distinctions. Their
number is linear since the rank is at most the
number of words.

This fixes the final marked ground $T$ and the
common private incidence $F$. Within each layer
take one true active representative for every
required distinct full pair, and its reflection
in the transpose, using the flags of
Section~\ref{tr:prepare}. All these choices exist
simultaneously for the same reference. Distinguish
two different full pairs of one layer on the held
marks or on the private distinctions. Different
layers do not have to be distinguished by their
words. Each true private pair is complete even
on restoring the private purchases, by the
six-cycle test on small public extensions.

\paragraph{Moving the purchases.}
Apply Theorem~\ref{tm:main} to this fixed input
and use one price call for the family. A full
index includes the layer and orientation. All
layers sharing a private pair therefore use one
base graph and one old component identifier there,
but the address calculations and the walks they
give always use the correct original layer. Include
all prescribed observations on the physical names.
The resulting price is at most the old number
of \emph{indices} bought in the private ground.
Add the original marked purchases, again by index.
The original positive requirements hold because
their reserved hits have not changed.

If any resulting incidence fails, take a minimum
public-weight hole in that layer. By
Theorem~\ref{tf:detour} a single listed pair of
full exclusions represents all its arcs. Each
private run has precisely the visibility and
membership required at the end of
Section~\ref{tr:prepare}. The price theorem supplies
an old detour for each such run with at most $241$
marked sites in that layer. A direct edge is unchanged.
This contradicts Theorem~\ref{tf:detour}, proving
the simultaneous repair. In particular we did
not take the edge union of different layers,
which could introduce a hole absent in each of
them.

Offer all marked names and those returned by
the physical price calculation. The number of
successive choices of rates, including the rounds
making small public extensions feasible, is
bounded independently of the input and the
requested rate. When a status lookup is given
by a polynomial of degree depending on an earlier
rate, expand it on its linear or parameter-polynomial
ground. A factor polynomial in the parameter
of degree depending on the fixed rate is absorbed
in a smaller rate. All tuple lengths used to
enumerate positions on the original input are
absolute constants at fixed $b$ and clause width.
This proves the list theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tu:main}]
First put in $R$ every index with different diagonal
entries across the layers. On the other indices
join $u,v$ if the $2b$ entries with indices
$(u,v)$ or $(v,u)$ do not all agree. Add both
ends of a maximal matching in this graph to $R$.
Any feasible set for the definition of $r$ contains
the mandatory diagonal sites and covers the rest
of these edges. Hence $|R|\le 2r$. This calculation
includes protected sites, since we are only locating
an exceptional submatrix.

Insert indices one at a time in the original
matrices. Use the previous joint repair, the
next index and the current part of $R$ as $S$
in Theorem~\ref{tu:compression}. This leaves
the same symmetric chordal bipartite incidence
in every layer. Impose a positive requirement
when all its names have entered. Heredity and
restriction of any full repair justify rejection
at an infeasible prefix. A single previous
repair suffices irrespective of which optimum
will be followed at the next step.

On an offer with $p$ eligible names, take the original $b$
incidences. Protect every site outside the offer. Each
eligible name has one bit controlling its row and column
in each layer. There are at most $2bp$ controlled sites.
Apply Corollary~\ref{ib:circuits}, with the positive clauses
on the original bits. A shared purchase still costs one.
Acceptance checks the original matrices on every branch
and requires no promise about guessed metric codes,
old orders or representatives.

A feasible purchase
survives on a covering branch by the list theorem.
Use thresholds and pins for minimization and
recovery. At each fixed rate $p=O_{b,\epsilon}(k+r+1)$,
so the evaluation is subexponential on this
scale. Interleaving the rates proves the assertion.
\end{proof}

\begin{corollary}\label{tu:elementary}
Without fast SAT or tensor evaluation the same
problem admits deterministic $2^{O_b(k+r)}N^{O_b(1)}$
search. In particular both graph deletion problems
of Corollary~\ref{tu:both} have single-exponential
algorithms by this route.
\end{corollary}
\begin{proof}
Use just one fixed rate in the insertion proof,
enumerate subsets of each linear list and test
the actual incidences by ordinary chordal
bipartite recognition.
\end{proof}

\section{Local Boolean rules on matrix indices}\label{tu:rules}

The diagonal of a symmetric matrix can vary from vertex to
vertex. The automorphism used in the kernel proof still
exists. We first separate the cost of exposing a trace from
the cost of satisfying a rule on that trace.

\begin{lemma}[Designated matrix indices]\label{tu:designated}
Allow protection in Theorem~\ref{tu:main} and impose
arbitrary Boolean constraints of fixed arity on $D\subseteq V$.
The running time for search is
$2^{o_b(k+r+|D|+1)}N^{O_b(1)}$. For a single symmetric
matrix this problem also admits a deterministic polynomial
kernel in $k+|D|+1$.
\end{lemma}
\begin{proof}
Ignore the extra constraints for one call to
Theorem~\ref{tu:main}, obtaining a joint deletion $Z$
through $k$ or correctly rejecting. Let $R$ be the
exceptional set of size at most $2r$ from that proof.
For $S=Z\cup R\cup D$ all principal matrices outside $S$
are identical and symmetric with chordal bipartite
incidence, and
\[
                    |S|\le k+2r+|D|.
\]
Theorem~\ref{tu:compression} supplies lists preserving the
whole trace on $D$. Include $D$ in each list. As in the
proof of Theorem~\ref{tu:main}, control all copies of one
index by the same purchase bit in
Corollary~\ref{ib:circuits}. For each forbidden assignment
on a fixed scope impose the corresponding bounded-width
clause on the designated bits. The preliminary deletion
$Z$ need not satisfy the additional constraints.

For one symmetric matrix $M$, the permutation
$\tau(v_L)=v_R$, $\tau(v_R)=v_L$ of the incidence graph
is an automorphism because
\[
             u_Lv_R\in E\quad\Longleftrightarrow\quad
             M_{uv}=M_{vu}=1
                    \quad\Longleftrightarrow\quad v_Lu_R\in E .
\]
This includes $u=v$. The orbits of $\langle\tau\rangle$
are precisely the pairs of positions of each index.
Apply Corollary~\ref{orb:trace} with $d=2$. Append the
constraint tables on $D$, removing duplicate scopes and
relations. There are polynomially many for fixed arity.

For a kernel in the matrix problem use Section~\ref{orb:out}
to turn this record into an ordinary bipartite graph $H'$ with
the identity action, with a polynomial budget. Let $B$ be
its biadjacency matrix. Return the symmetric matrix
\begin{equation}\label{tu:return}
                 M'=\begin{pmatrix}0&B\\B^\top&0\end{pmatrix}
\end{equation}
on disjoint row and column names with no additional constraints.
The incidence consists of two copies of $H'$ with opposite
shores. Deleting one principal index deletes the corresponding
vertex in both copies and pays once. Thus the resulting
instance has the required equivalence and polynomial size.
\end{proof}

\begin{theorem}[An increase test for principal deletion]\label{tu:language}
Use the local-rule model of Section~\ref{R:sec:rules} on the
index purchases in Theorem~\ref{tu:main}. For a fixed finite
language $\Gamma$ whose relations pass~\eqref{R:eq:test},
search takes deterministic $2^{o_b(k+r+1)}N^{O_b(1)}$ time.
For a single symmetric matrix there is a deterministic
polynomial kernel in $k+1$.

If a relation fails, already for one symmetric matrix,
effective deterministic $2^{o(k)}N^{O(1)}$ decision implies
$\fastbar$, and a deterministic polynomial compression in
$k$ implies $\compbar$.
\end{theorem}
\begin{proof}
Fix a passing language and apply~\eqref{R:eq:identity}
to the local formula $\Phi$. For each proposed set $D$ of
that identity protect all rigid indices outside $D$ and
impose $\Phi$ on the designated indices by substituting
zero outside $D$ in the formula. A free index outside $D$
can still be bought for the matrix test. This is exactly
the problem of Lemma~\ref{tu:designated}.

For search take the linear offers of
Lemma~\ref{S:lem:positive} for the positive clauses of
the upward closures. Each affordable reference satisfies
the two conditions on a covering offer. Conversely the
conditions imply $\Phi$ on the returned physical purchase.
Take the first rate arbitrarily small and apply
Proposition~\ref{g:three}. The proof also allows separate
positive requirements of any fixed width, since such
clauses pass the increase test. For a polynomial kernel
on one symmetric input use the single level-one offer,
of size polynomial in $k+1$, and then the record and
return~\eqref{tu:return} of Lemma~\ref{tu:designated}.
At $k=0$ simply test the empty purchase.

For necessity realize disjoint positive demands of arbitrary
lengths by disjoint even cycles of length at least six,
padding with protected vertices. Put unused variables at
isolated vertices. The open adjacency matrix is symmetric,
and by Corollary~\ref{tu:both} its total balance is equivalent
to destroying all these cycles. Thus
Theorem~\ref{R:thm:barriers} applies.
\end{proof}

\begin{corollary}[Two graph targets, a split target and a rectangle]
\label{tu:rule-targets}
The single-matrix dichotomy of Theorem~\ref{tu:language}
holds also for each of the following problems, with rules
on its own unit purchases.
\begin{enumerate}
\item Chordal Bipartite Vertex Deletion.
\item Strongly Chordal Vertex Deletion.
\item Vertex deletion to strongly chordal split graphs.
\item Deletion of individual rows and columns of a rectangular
binary matrix to obtain total balance.
\end{enumerate}
For the first and fourth problems with a passing language,
the kernel can retain the same language and have output
budget at most $k$.
\end{corollary}
\begin{proof}
Use the matrices of Corollary~\ref{tu:both}. For the split
target use the closed neighborhood matrix and add a positive
clause on each induced $2K_2,C_4,C_5$ of the original graph.
These are exactly the additional conditions for split
membership~\cite{split}. Hence the positive results apply.

For the return to the same problem use the bipartite graph
$H'$ and its biadjacency matrix $B$ from the proof of
Lemma~\ref{tu:designated}. For the first target output $H'$.
For the second use the strongly chordal output of
Section~\ref{orb:out}. For the third complete one shore of
$H'$ to a clique and use Proposition~\ref{ex:prop:split-transport}.
For the fourth return $B$. In every case the output needs
no local formula. This general return can raise the budget.

\step{Keeping the budget in the first and fourth cases}
Take the single polynomial offer $D$ in~\eqref{R:eq:identity}
as in Theorem~\ref{tu:language}. Use the underlying graph,
or the bipartite incidence of the rectangular matrix.
Protect every rigid name outside $D$. Apply
Lemma~\ref{bp:marked} with $D$ designated. On the retained
names impose just
\[
              \Phi_D=\Phi[x_v\gets 0 \text{ for } v\notin D].
\]
The formula still uses $\Gamma$, because constants are
allowed. Remove duplicate constraints. There are at most
$|\Gamma|(|D|+2)^a$ distinct relation applications for
maximum arity $a$, apart from the unary pins. Protect the
new interior by keep pins. For a rectangle read off the
new biadjacency matrix, with each designated name still on
its original shore. In either case the exact trace guarantee
gives an affordable solution precisely when the original
instance has one. Free names outside $D$ may be deleted
even though their occurrences in $\Phi_D$ are set to zero.
The cap does not increase. For a rectangle with no rules
use Theorem~\ref{bp:budget} to avoid even the keep pins.

\step{Lower bounds}
For a failing relation take the disjoint even cycles of the
preceding proof. Each must be hit also for strong chordality,
and a union of paths and isolated vertices is strongly
chordal. For the split target complete one shore to a clique
before applying the same deletion choices. For a rectangle
use the biadjacency matrix. Each encoding realizes the same
disjoint demands with exactly the original bits. Apply
Theorem~\ref{R:thm:barriers}.
\end{proof}
\section{A permutation graph with a prescribed diagonal}
\label{diag:problem}

The two preceding search constructions share the
path calculation of Theorem~\ref{jump:panel}. We now
use the two preparations for \emph{one} purchase.
The overlap can be the entire vertex set. For a set
$R$ of vertices of a simple graph $G$, let $I_R$ have
a one at each diagonal position indexed by $R$ and
zeros elsewhere.

\begin{theorem}[Prescribed diagonals]\label{diag:main}
Fix $b\ge1$. Give a graph $G$, sets $R_1,\ldots,R_b$
of vertices and a budget $k$. Find a smallest
$X$ through the budget such that $G-X$ is permutation
and the principal restriction to $V(G)-X$ of every
\[
                       A(G)+I_{R_j}
\]
is totally balanced. Allow protection and positive
purchase clauses of fixed width. This problem admits
deterministic $2^{o_b(k)}N^{O_b(1)}$ search. Given a
set $M$ whose removal gives all the target properties,
one can construct deterministic linear lists at every
fixed rate in $k+|M|+1$ without fast numerical evaluation.
For each feasible $X$ through $k$, some list supports
a feasible purchase of size at most $|X|$ with the same
decisions on $M$.
\end{theorem}

No restriction is placed on the overlap of the $R_j$.
For $b=1$ and $R_1=\emptyset$ we are asking for
a bipartite permutation graph. For $b=1$ and
$R_1=V(G)$ we require both
permutation and strong chordality. The next lemma explains why a mixed
diagonal requires an additional path argument. For one fixed $R=R_j$
write $U=V(G)-R$ and call the vertices of $R$ looped.
All edges and paths below are those of the simple
graph.

\begin{lemma}[Two kinds of obstruction]\label{diag:shapes}
On a cocomparability graph $G$, total balance of
$A(G)+I_R$ is equivalent to the following conditions.
\begin{enumerate}
\item Every principal restriction to at most nine names
is totally balanced.
\item Whenever a path between two distinct looped sites
has unlooped interior, its ends are adjacent.
Equivalently, the looped neighbors of every component
of $G[U]$ form a clique.
\end{enumerate}
Both conditions are necessary on arbitrary graphs.
\end{lemma}
\begin{proof}
For necessity of the second condition take a shortest
offending path. It is induced. Its two alternating lifts
to the incidence, joined by the two diagonal edges at
the ends, form an induced cycle of length at least six.
The clique formulation follows by joining neighbors
through their common component.

For sufficiency apply the characterization of graphs
with possible loops by Hell, Hern\'andez-Cruz, Huang
and Lin~\cite[Theorems~1 and 3]{diag:hell}. A
cocomparability graph contains no asteroidal triple.
Indeed in an umbrella-free order a path between the
two outside members of an independent triple must
cross the middle member's position and hence meet
its closed neighborhood. In particular an induced
cycle of length at least six is impossible, using
three independent cycle positions. An induced
five-cycle is impossible too, since its complement
is a five-cycle and cannot be transitively oriented.

An obstruction of order greater than nine in the
first four families of that characterization would
give such a long induced cycle. In a cycle with a
regular fan, families 5--7, use the numbering
$0,\ldots,n-1$ of their Figure~2. For $n\ge10$ the
vertices $3,5,7$ form an asteroidal triple. Use
$3,4,5$ and $5,6,7$ for the successive pairs and
$3,2,0,8,7$ for the outside pair. These paths work
also when there is a second fan at $n-1$.

In a weak trampoline of order greater than nine
there are at least five tips. The added edges among
the tips are a matching, so choose three independent
tips. After deleting the two centers incident with
one of them, the other centers remain connected
along the remaining part of their cycle. Each other
tip still sees a remaining center. The three tips
therefore form an asteroidal triple. This excludes
family 8. Family 9 is precisely the induced path
forbidden by condition~(2).
\end{proof}

Condition~(2) says precisely that $R$ is convex for
induced paths, also called monophonic convexity
\cite{diag:convex}. An induced path leaving and
returning to $R$ has a subpath with nonadjacent
ends in $R$ and interior in $U$. Conversely a shortest
path violating~(2) witnesses failure of this convexity.
For instance, a long path with just the two end
vertices looped passes every proper principal test,
but its full incidence is a cycle. The second
condition cannot be replaced by any fixed size
bound in~(1).

We also record a property of ordinary paths, including
paths in a small restriction where other vertices
have been restored.

\begin{lemma}[Between two contacts]\label{diag:between}
Let $v_0,\ldots,v_n$ be an induced path in a
cocomparability graph. A vertex off the path seeing
$v_i,v_j$, $i<j$, sees every $v_r$ with
$i+2\le r\le j-2$.
\end{lemma}
\begin{proof}
In a transitive orientation of the complement,
nonconsecutive path positions compare by increasing
index or by decreasing index throughout. Indeed all
comparisons from one position to positions at least
two steps later point alike, since successive later
positions are incomparable. The comparisons from
$v_i,v_{i+1}$ to $v_{i+3}$ then propagate the
choice. Suppose $v_i<v_r<v_j$. If the extra vertex
were comparable to $v_r$, transitivity would make it
comparable to $v_i$ or $v_j$, a contradiction.
\end{proof}

\subsection{The observations used in both tests}\label{diag:setup}

Fix a joint reference $X$ of size at most $k$ for
the analysis. We will run the two-orientation list
proof of Lemma~\ref{ori:seen}, adding observations and
requests to its final, single price calculation.
We spell out first which preparations can be shared.

\step{A common public set}
Start with $M$ and the offers for the positive hits
as in Section~\ref{ori:tidy}. The original protections can be ignored while locating
the observations. Keep all of them in the final exchange,
which permits arbitrary protected sites. Include one hit on the
names of every failing principal matrix of order at
most nine, in every diagonal. Use both orientation
tests with the isolate $o$. In each round of
Theorem~\ref{ori:prepare} also apply
Theorem~\ref{tp:small} on each incidence, at positional
budget $2k$ and public depth $2d_0$, where $d_0=10^9$
as in Section~\ref{ori:catalogue}. A public name
contributes both copies. Promote a name whenever any
construction proposes it, and use the same union
in all tests. The incidence off the current public
set is chordal bipartite by the modulator hypothesis.

After $d_0+1$ rounds call the public set $P_0$.
On a covering choice, every induced restriction
of $G-(X\cap P_0)$ using at most $d_0$ members of
$P_0$ passes all the tests. Indeed one promotion
round misses the entire restriction. At that round
its public positions were held and each incidence
used at most $2d_0$ of them. This is the argument
of Corollary~\ref{tp:rounds} on physical names.
The same argument gives the required two tests
with the formal isolate.

\step{Extend the switching basis}
Run the catalogue of Section~\ref{ori:catalogue}
and the bank construction of Section~\ref{ori:banks}.
To avoid conflict with the diagonal $R$ denote the
common held basis there by $K$, including $o$.
For every diagonal $R$ and $p\in P_0\cap U$, include
the following additional column on the initial private
ground.
\begin{equation}\label{diag:column}
                   s_p(x)=[x\in R,\ px\in E(G)],
                      \qquad s_p(o)=0.
\end{equation}
Use it as a switch of polarity zero. This adds at
most $b|P_0|$ columns to the basis computation.
For the original views normalize every switch to
be zero at $o$, using the same base graph $G+o$
in both tests. Write a view as
\[
           J_i(x,y)=G^+(x,y)\oplus e_i\oplus
                         s_i(x)\oplus s_i(y)\qquad (x\ne y).
\]
Here $G^+$ is $G$ with the isolate.

Identify equal private switches of the same polarity
on the retained ground. Distinct columns of the
same polarity that remain different there differ
already on $K$, by the span argument in
Section~\ref{ori:banks}. Make the usual bank
enlargements only for the original orientation roles.
For a new view coinciding with such a role use its
enlarged bank $K_i\supseteq K$. For a new view with
no such role use $K_i=K$. The union of the banks
has linear size. The new columns need no orientation
or obstruction tests. They will only determine the
locations at which we impose requests.

Write $P$ for the final public set in that proof,
called the checkpoints, and $F$ for the final private
ground, including $o$. Thus $P_0\subseteq P$. Put
\[
             O=G-X,\qquad H=G-(P\cap X).
\]
All future purchases agree on $P$. From the preparation,
every induced subgraph of $H$ on at most $d_0$
checkpoints passes all the tests, regardless of its
private vertices. We use this fact also when all
intermediate vertices of a long private path are
present. The sets $P,F$ are fixed from now on.

\step{Which occurrences have one price?}
Use the free sets $Q_i=F-N_{J_i}[K_i]$. These sets
remain pairwise disjoint even with the extra columns.
Indeed, missing the common $K$ in two views forces
their switch words on $K$ to agree up to a constant.
They agree at $o$, hence on the entire private ground.
Opposite polarities would then give complementary
contacts with $K$, which is impossible. On an added
view every member of $Q_i$ has bit zero, by its
nonadjacency to $o$. Thus $J_i[Q_i]=G[Q_i]$.
An added free graph with no previous role admits
an umbrella-free order by the permutation property
of the private graph. Use it as an additional
represented graph in Theorem~\ref{ori:price}, marking
the ends of its line. For an old view with both
roles use its existing line. The observation after
Lemma~\ref{ori:cataloguebound} permits the two
role filters together for the permutation problem.

\step{Keep equality of public neighborhoods}
For every diagonal preserve, for $p,q\in P$, equality
of their sets of private looped neighbors. Apply
Lemma~\ref{edge:rank-sample} on $F\cap R$ to the rows
\[
                 \big([vx\in E(G)]\big)_{x\in P}
                              \qquad(v\in F\cap R).
\]
Keep the basis and observe the exceptions as in
Section~\ref{ori:banks}. Let $B$ consist
of $P$ and all these exceptional names, for every
diagonal. For the rest of the argument restrict $H$
to $G-(X\cap B)$, keeping the split $P,F$ unchanged.
This preserves the small-extension property. For every
purchase $Y$ respecting the observations,
\begin{equation}\label{diag:equality}
 \begin{split}
       S=G-Y,\quad O,S\subseteq H,\qquad
       N_S(p)\cap R=N_S(q)\cap R\\
       {}\Longrightarrow\quad N_H(p)\cap R=N_H(q)\cap R
             \qquad(p,q\in P-X).
 \end{split}
\end{equation}
On public and exceptional sites this follows from
the statuses. On the other private sites the linear
functional comparing the two columns vanishes on
the held basis and hence everywhere.

\subsection{Signals from unlooped checkpoints}\label{diag:signals}

Fix one diagonal. Use the indices $i$ added for this
diagonal after merging identical columns, including
ones already used in the permutation proof. Write
\[
 \begin{aligned}
  A_i&=\{x\in K_i:s_i(x)=1\},&
  L_i&=\{x\in F\cap R:s_i(x)=0\},\\
  \tau_i(v)&=N_G(v)\cap K_i\cap R.&&
 \end{aligned}
\]
Thus $A_i$ consists of held looped vertices and $L_i$
consists of private looped vertices of bit zero.
A private unlooped vertex $x$ is \emph{permitted}
for $i$ when $A_i\subseteq\tau_i(x)$. A public
unlooped $p$ is \emph{assigned} to $i$ when
$\tau_i(p)=A_i$. Assignment is unique if it exists,
since the sets $A_i\cap K$ are distinct. Every
vertex of $Q_i$ has bit zero and sees $A_i$ in $G$.
Thus every unlooped member is permitted and every
looped member belongs to $L_i$.

A held assigned $p$ sends a signal if in $O$ there
is \emph{no} path from $p$ to a member of $L_i$
with unlooped interior and at most two checkpoints
counting $p$. Use a hidden bit for this decision
at $p$, setting it to zero in all other cases.
We never need to verify such an absence. We use
the bit only to construct lists containing a repair.

\begin{lemma}[Private paths at a signal]\label{diag:paths}
One can add requirements to the single exchange of
Theorem~\ref{ori:price} so that the following holds for
the resulting purchase $Y$ on a covering choice. Let
$p$ send a signal for $i$. Consider an ordinary path
in $S$ from $p$ to a different site $q$ with all
internal vertices permitted private unlooped sites.
\begin{enumerate}
\item Its last site cannot be in $L_i$, or be a public
unlooped site with $\tau_i(q)\supsetneq A_i$.
\item If $q$ is a public unlooped site assigned to $i$
or any public looped site, there is a path from $p$
to $q$ in $O$ with private unlooped interior.
\end{enumerate}
The increase in the scale is linear in $k+|P|+1$,
up to the preceding fixed-rate constants. One may
impose these requirements for all the fixed diagonals
in the same exchange.
\end{lemma}

\begin{proof}
Put $D=G[(F-X)\cap U]$. Every component of $D$ receives
the index of each signaling site adjacent to it.
There is at most one such index. If $p,p'$ send
different indices $i,j$ to the same component,
take a member of $(A_j-A_i)\cap K$, interchanging
them if needed. It is an old looped neighbor of $p'$
in $L_i$. Going from $p$ through the component to $p'$
and using this neighbor contradicts the signal at $p$.
This explains the allowance of two checkpoints.
A component receiving $i$ has no neighbor in $L_i-X$
by the same argument with just its sending site.

\step{Read a received index at a linear number of locations}
We use an umbrella-free order on the ordinary graph
$G[F\cap U]$, known by recognition of the private
permutation graph. In any induced restriction each
connected component is consecutive among surviving
vertices. A vertex between two sites of a component
belongs to it, since some edge of a component path
spans that position.

We will use the following calculation also at further
linear lists of private sites. A contact is a pair
$(v,p)$ where $v$ survives in $D$, $vp$ is an ordinary
edge and $p$ sends a signal. At a specified held site
$w$ of $D$ take the nearest contact from each side
including $w$, with fixed ties, or none. These are
first-active records using the signal bit and the
survival evaluation at $v$. Corollary~\ref{val:first}
offers all the winners in linear total size. If the
component of $w$ receives an index, some winner lies
in that very component by consecutiveness. Flag one
such winner, or none if the component receives no
index. Then
\[
 b_i(w)=\sum_{(v,p)\text{ offered at }w\,:\,p\text{ assigned to }i}
                 f_{w,v,p}
\]
is the indicator of reception of $i$ there. The sum
is over all offered entries of the specified kind,
where $f_{w,v,p}$ is the corresponding flag, zero
on unused entries. Use one copy when the two lists
have a common candidate. Both $b_i(w)$ and
$1-b_i(w)$ are ordinary indicators on the intended
setting. A separate scalar $\lambda(w)$ identifies
the component of $w$ in $D$, consistently at all
locations. We use distinct positive integer identifiers.
Only requests at the same diagonal compare these
identifiers.
The flags and identifiers together cost linear space,
including for the common bank. In particular the
calculation uses no array of bits on the product
of the bank and the indices.

\step{The sites outside the line}
Use the preceding calculation on all unlooped bank
sites. For an index $i$, the private vertices considered
here are its permitted unlooped vertices and the
members of $L_i$. Call these the allowed vertices.
Their graph is ordinary because all have bit zero.
For each allowed $x$ off $Q_i$ prescribe a bit
$\beta_i(x)$, and when the bit is one also a name.
Use the following suggestions.
\begin{enumerate}
\item A looped $x$ has bit zero.
\item At an unlooped $x$, for every $w\in K_i\cap U$
equal or adjacent to $x$ suggest $b_i(w)$, with
name $\lambda(w)$ if the bit is one. For every
neighbor in $K_i\cap L_i$ suggest zero.
\end{enumerate}
There is a suggestion, since a permitted unlooped
vertex off $Q_i$ belongs to or sees the bank in $J_i$
and misses $o$ and every bit-one bank site there.
Choose the first suggestion in a fixed order.
On survival require all suggestions at a site to
agree and impose equality across every surviving
edge of the allowed vertices off $Q_i$. Equality
includes equality of names when the bit is one.
In particular the name of a bit-one site $x$
comes from a known $w\in K_i\cap U$ with $w=x$
or $wx\in E(G)$.
These are positive hits on at most two names,
with ordinary activation tests for disagreement.

The requirements hold at $X$. At a surviving
unlooped site its bit says exactly whether its
component in $D$ receives $i$. A zero suggestion
from a looped neighbor is consistent since such
a component has no neighbor in $L_i-X$. A positive
bit has the actual component identifier as its name.
These facts give agreement on the edges as well.

\step{The requests on the line}
Use two systems of Corollary~\ref{ori:more} on $Q_i$,
one bit and one component name. A record specifying
only a bit imposes no condition in the other system.
\begin{itemize}
\item At a looped site require zero.
\item At a neighbor of a signaling $p$ assigned to
$i$ require one. At a neighbor of a held public
unlooped $q$ with $\tau_i(q)\supsetneq A_i$ require
zero.
\item For each edge from an allowed outside site
$x$ to a line site, request the bit of $x$ and, for
a one, its prescribed name. Guard the request by
the actual survival of $x$.
\end{itemize}
The second rule applies also off the line at every
allowed site, by positive hits for a contrary bit.

For feasibility color an old line component one if
it lies inside a component of $D$ receiving $i$,
and zero otherwise. A component touching such a
component of $D$ at an unlooped site lies entirely
in it. Indeed a first looped vertex on a line
path would give a neighbor in $L_i-X$. Thus the
bit-one line components are unlooped and inherit
a name from $D$. An edge from one of them to
the indicated $q$ would give an old path from a
signaling $p$ through $D$ and $q$ to a looped
vertex of $\tau_i(q)-A_i$, using only two checkpoints.
This proves consistency of all the requests.

After the exchange, follow a path as in the lemma.
The bit one propagates from $p$ across outside edges
and through every line component visited. It cannot
reach a private vertex in $L_i$ or a neighbor of the
indicated $q$. A direct edge from $p$ to such a $q$
was already impossible at $X$, by its extra held
looped neighbor. This proves part~(1).

\step{Retain short unlooped connections}
Let $T$ consist of $P$ and all unlooped bank sites.
For each pair in $T$ observe existence of a path of
at most three edges with interior in $F\cap U$.
We use Lemma~\ref{arms:union} with the endpoints
in the witness. Here is the required bound on every
restriction of $O$.

Use a permutation diagram on this restriction. For
one surviving start $a$ let $B_j$ consist of $a$ and
the allowed internal sites reachable from it within
$j$ steps, using only allowed internal sites after
leaving $a$. Retain the two extremes of each of the
two orders on $B_j$, for $j=1,2$. These vertices
suffice simultaneously for every end. To see this,
let $y$ first be reachable at distance $j+1$, where
$j=1$ or $2$. It misses $B_{j-1}$ and lies above
all its sites in both orders, or below them all.
Indeed $B_{j-1}$ is connected and $y$ cannot lie
between the ends of an inversion while missing both.
In the first case a predecessor of $y$ extends above
$y$ on one axis. The maximum on that axis in $B_j$
also does, and sees a member of $B_{j-1}$. It must
therefore be below $y$ on the other axis. Thus this
extreme is also a predecessor. Reverse both orders
in the second case. Induction gives the whole short
path using the retained sites. Including the ends,
$9|T|$ sites suffice on each restriction. Consequently
each such connection on the new solution has an old
one with the same ends.

\step{Which public sites can split a line component?}
If $q$ is public, call a private edge \emph{split}
by $q$ when it sees exactly one end. We need only
linearly many pairs $(q,i)$ for which a bit-one
component of $Q_i-Y$ can contain a split edge.
For public unlooped $q$ include its assigned pair
if it has one. These are the only unlooped ends
in part~(2). The following argument treats all
public looped $q$.

First work in $D$. A held $q$ splits edges in
at most two components of $D$. Indeed orient the
complement of $O$ transitively. Distinct components
of $D$ are ordered, all comparisons between two
components going the same way by propagation along
edges. If $q$ has contacts in two components, it
is adjacent to every vertex of each intervening
component by transitivity. Only the first and
last contacted components can be mixed.

For each $q$ use first-active lists to retain the
first and last old surviving split edges of $D$,
ordered by left endpoint in the raw umbrella-free
order on $F\cap U$ with fixed ties. Include their
offered endpoints in the calculation of received
indices above. Every old component with a split is
represented, by consecutiveness in the order.
Every such component receives at most one index.
For each $q$ include the pairs $(q,i)$ obtained
from all possible sending contacts offered at its
edge endpoints. The total number of pairs is
linear. Formally, use one edge list per direction
at $q$, then two contact lists for each offered
endpoint \emph{occurrence}. This charges repeated
endpoints to their own lists. For every remaining
pair $(q,i)$ require bit zero on each edge of
$Q_i$ split by $q$, guarded by survival of $q$.
This is an ordinary request on a connected support
of size two. It holds at $X$, since an old bit-one
component lies in a component of $D$ receiving $i$
and a split there would have caused the pair to
be included.

\step{Retain a split inside its component}
For every included pair $(q,i)$ with $q$ held,
use the same first and last edge calculation on
the \emph{whole} graph $Q_i$, in its own umbrella-free
order. Use hidden winner flags, also for empty lists.
Make the offered endpoints terminals on the line,
preserve their statuses, and require a hit on every
split edge earlier than the first winner or later
than the last. For an empty answer hit all split
edges. The clauses are activated by the appropriate
flags and survival of $q$. At each surviving offered
endpoint require its old line bit and, for a one,
its name in $D$. The number of status observations,
terminal occurrences, bits and names is linear.

It follows that each new bit-one component on the
line split by such a $q$ contains an old surviving
split edge, with both endpoints preserved. To prove
this, the old and the new graphs on the line with
$q$ are permutation, by restriction of $O$ and the
small-extension property, respectively. Thus each
has at most two mixed components off $q$. The
preserved edges still witness splits. If they were
in distinct old components their endpoints remain
separated, by the terminal partition guarantee of
Theorem~\ref{ori:price}, so these account for all
new mixed components. If they were in one component
they remain together. Every new split edge has its
left endpoint between the two saved left endpoints,
so lies in that same component by consecutiveness.
An empty list leaves no split. This proves the
claim also for an arbitrary public looped $q$, since
we ruled out bit-one splits for omitted pairs.

\step{Lift a path between two checkpoints}
Consider now part~(2). If the path is a single edge
then it is old. Otherwise its private vertices all
have bit one. For each outside vertex $x$ there is
a held $w\in K_i\cap U$ equal or adjacent to $x$
whose old component in $D$ supplies its name.
Consecutive outside vertices have equal names.
A stretch of the line between two outside sites
forces the same equality by the guarded name requests.
Thus if there is any outside vertex on the path,
all these bank witnesses lie in a single old
component of $D$.

We show that each public end reaches that component
in $O$ with private unlooped interior. Write $x$ for
the nearest outside vertex along the path and $w$
for its bank witness. If the public end sees $x$,
the path to $w$ has length at most two. Otherwise
the initial segment visits a bit-one line component
$C$. If the end sees all of $C$, use the last site
of $C$ before $x$, giving a path of at most three
edges to $w$. All these short connections persist
in $O$. If the end is mixed on $C$, it sees an
endpoint of a saved split edge in $C$. This endpoint
is an old unlooped vertex with the name of $w$, by
the name request from $x$. Thus the assertion holds
in every case.

Finally suppose the entire private part lies in
one bit-one line component. If both public ends
see that entire component, use a common neighbor
and the short connection guarantee. If only one
is mixed, use the old saved neighbor at that end,
also seen by the other end. If both are mixed,
their saved neighbors have equal names and can
be joined in $D$. Shortening the resulting walk
proves part~(2).

All added requests are either bounded positive
hits, status and terminal observations or two
systems of component names on represented graphs.
Their guards use ordinary controls, including the
status of a public end, or a bounded number of
actual outside guards as in Section~\ref{ori:jointmodel}.
The first-active lists and the applications of
Lemma~\ref{arms:union} take a fixed number of stages.
For fixed $b$ use the union of their observations
and two systems per diagonal, on the same disjoint
free graphs. Apply Corollary~\ref{ori:more} with
the original requirements, once. This preserves all
the original conclusions of the orientation proof
and proves the lemma.
\end{proof}
\subsection{A path between two looped ends}\label{diag:transfer}

Take the replacement $Y$ of Lemma~\ref{diag:paths}.
It still passes the two orientation tests, so $S=G-Y$
is permutation. Its small principal matrices pass by
the reserved hits. By Lemma~\ref{diag:shapes} only
one obstruction can remain for a specified diagonal.
Suppose it does. Among paths
\[
                       C=(a,u_1,\ldots,u_n,b)
\]
in $S$ with distinct nonadjacent looped ends and
unlooped interior, minimize first the number of
checkpoints and then the length. Such a path is
induced. Write $p_1,\ldots,p_m$ for its internal
checkpoints in order. More than $d_0$ of its
vertices are in $P_0$, by the small-extension
property. In particular $m\ge d_0-1$.

\begin{lemma}[A single private column]\label{diag:high}
There is a set $Z$ of looped vertices in $H$ with
\[
           N_H(p_j)\cap R=Z\qquad(3\le j\le m-2).
\]
Every member of $Z$ sees every vertex of $C$.
For some one added index $i$ we have
\[
       Z\cap F=\{x\in F\cap V(H):s_i(x)=1\}.
\]
All unlooped sites of $C$ are permitted for this
index when private, and $p_2,\ldots,p_{m-1}$ are
assigned to it.
\end{lemma}
\begin{proof}
\step{Equality on the new survivor}
A looped neighbor $z$ of $p_j$ for $3\le j\le m-2$
lies off the path and sees both $a$ and $b$. If
it missed $a$, for example, replace the suffix
after $p_j$ by the edge to $z$. This loses at
least two checkpoints and adds at most one.
Conversely every looped site off the path seeing
both ends sees all positions at least two edges
from both ends by Lemma~\ref{diag:between}. This
proves equality of the looped neighborhoods at
these checkpoints in $S$. Equation~\eqref{diag:equality}
extends their equality to $H$. Call the common set $Z$.

\step{Adjacency on the restoration}
Fix $z\in Z$. If $z$ is public, we already proved
$az,bz$ in $S$. Otherwise $z$ adds no checkpoint.
The prefix through $p_3$ and suffix from $p_{m-2}$
use at most eight in all. The path condition of
Lemma~\ref{diag:shapes} forces both adjacencies
$az,bz$. Here $z$ cannot be either end since $C$
is still induced in $H$ and $z$ sees $p_3,p_{m-2}$.

Each path position at least two edges from either
end can be bracketed by known contacts of $z$ at
least two edges away on either side. Use the nearest
such choices among
\[
                a,\ p_3,\ldots,p_{m-2},\ b .
\]
The bracketed subpath and $z$ use at most twelve
checkpoints. Indeed apart from the chosen ends,
only the four omitted internal checkpoints, the
position itself and its two neighbors can occur as
checkpoints there. The small-extension property and
Lemma~\ref{diag:between} force adjacency to that
position. If $z$ misses $u_1$, take rows $a,u_1,u_3$
and columns $a,u_2,z$ of the prescribed matrix.
They give
\[
               \begin{pmatrix}
                 1&0&1\\
                 1&1&0\\
                 0&1&1
               \end{pmatrix},
\]
contradicting total balance on this small restriction.
Reverse the path for $u_n$.

\step{Identify the index}
Some $p_j$ with $3\le j\le m-2$ lies in $P_0$.
Its column~\eqref{diag:column} gives $i$. On private
sites present in $H$ the column has exactly the
asserted support. In particular $Z\cap K_i=A_i$,
so every unlooped path site sees all of $A_i$.
Any additional looped bank neighbor of $p_j$ with
$2\le j\le m-1$ would also have to see both $a,b$,
by the first shortening argument. This time one
saved checkpoint suffices since a bank site is
private. It would then see $p_3$ by
Lemma~\ref{diag:between} in $S$, and belong to $Z$.
This proves the assignment assertion.
\end{proof}

\begin{lemma}[An old walk along the new path]\label{diag:walk}
For the index $i$ of Lemma~\ref{diag:high}, let
$p_r,\ldots,p_t$ be the maximal consecutive sequence
of assigned checkpoints containing $p_2,\ldots,p_{m-1}$.
Thus $r\le2$ and $t\ge m-1$. In $O-Z$ there is a
walk
\[
                 c\ \leadsto\ p_r\ \leadsto\ \cdots\
                      \leadsto\ p_t\ \leadsto\ f
\]
with looped ends $c,f$. Each displayed section is
an induced path using at most four checkpoints.
Each of its sites can be joined in $H-Z$ by at
most three edges to the corresponding section of
$C$, using the section from $a$ or to $b$ at the
two ends.
\end{lemma}
\begin{proof}
At every assigned $p_j$ sending no signal fix an old
path to $y_j\in L_i-X$ with unlooped interior and
at most two checkpoints. All these paths avoid $Z$.
We use them only where they are needed.

\step{Between successive assigned sites}
If either site sends a signal, use
Lemma~\ref{diag:paths}(2). Indeed the intervening
section of $C$ has only permitted private unlooped
sites inside. Otherwise $y_j,y_{j+1}$ are equal or
adjacent. Their two old paths and the intervening
new section join them by a walk with unlooped
interior using at most four checkpoints. Apply
Lemma~\ref{diag:shapes} on this restriction of $H$.
The equality or edge is present also in $O$. It
therefore joins the two old paths into the required
old walk between $p_j,p_{j+1}$.

\step{At the left end}
If $p_r$ sends no signal use its old path and
$c=y_r$. Then $c=a$ or $ca$ is an edge, by applying
the small-extension property to the old path and
the prefix from $a$ to $p_r$. If $p_r$ sends a
signal we must have $r=1$. Otherwise $p_1$ sees
all of $A_i$ and has an additional looped bank
neighbor, contrary to Lemma~\ref{diag:paths}(1)
on the part from $p_2$ to $p_1$. Also $a$ cannot
be private, since it would be in $L_i$ and the
prefix would again contradict part~(1). Thus $a$
is a checkpoint. Use part~(2) with $q=a$ and
take $c=a$. The same argument at the right end
gives $f$ equal or adjacent to $b$.

\step{Project the walk}
Shorten each section on its own sites to an induced
path. For an internal section, the union of this path
and the corresponding new section induces a permutation
graph in $H-Z$, since it uses at most four checkpoints.
Such a graph has no induced cycle longer than four,
as in Lemma~\ref{diag:shapes}. Apply
Lemma~\ref{old:segment} to an edge of the old path.
Its closed neighborhood meets the new section joining
the same ends. Hence every old site is within two
steps of the new section. At an end use also the
edge $ca$ or $fb$ if needed. The same proof on
this small restriction gives distance at most three
to the corresponding end section.
\end{proof}

\begin{lemma}[Closing the intervals of an open walk]\label{diag:end}
The walk in Lemma~\ref{diag:walk} cannot exist.
\end{lemma}
\begin{proof}
Give each occurrence on $C$ its rank, the number of
internal checkpoints encountered up to and including
it. In the walk of Lemma~\ref{diag:walk}, give weight
one to the first edge leaving each displayed $p_j$
towards the next section and zero to all other edge
occurrences. The partial weight at an occurrence is
the sum of the weights before it. The total weight is
$t-r+1\ge m-2$. By the bounds on $r,t$, each occurrence
projects to a position of $C$ whose rank differs from
its partial weight by at most three. This remains
true if some checkpoint occurs again inside a section,
since we count only the displayed departures.

\step{An interval of intermediate weight}
Set $L=200$. We first exclude an interval of this walk
with weight in $[L,3L]$ whose ends are equal or adjacent.
Otherwise projection supplies a walk of at most seven
edges in $H-Z$ between two positions of $C$ whose
rank difference lies in $[L-6,3L+6]$. The corresponding
subpath of $C$ and this short walk induce a permutation
graph with totally balanced prescribed diagonal, since
they use at most $3L+20<d_0$ checkpoints.

For any one vertex $v$ of the short walk, its closed
neighborhood on the subpath has rank span at most
eleven. This is immediate on the subpath. If two
contacts of a vertex off it had rank difference at
least twelve, Lemma~\ref{diag:between} would make $v$
adjacent to all intervening positions at least two
edges from the contacts. These include both a checkpoint
$p_j$ with $3\le j\le m-2$ and two consecutive unlooped
sites. A looped $v$ would therefore be in $Z$, and an
unlooped $v$ would create an unlooped triangle, whose
open incidence is a six-cycle. Both are impossible.

For each internal checkpoint on the subpath take an
incident subpath edge. By Lemma~\ref{old:segment}
its closed neighborhood meets the short walk between
the ends of the subpath. The rank of the checkpoint
is therefore within one of a contact rank for some
vertex of that walk. Each walk vertex accounts for
at most fourteen integer ranks, whereas the subpath
contains at least $L-6>8\cdot14$ internal checkpoints
of $C$. This proves the exclusion.

\step{All larger weights}
If any forward interval of weight above $3L$ had
equal or adjacent ends, close it by that equality or
edge, of weight zero. Apply the polygon argument
of Lemma~\ref{tf:face} in $O-Z$ with $g=4$, rooting
at this closing side. The proof works for a zero
step by clipping a triangle there. It gives a
subinterval of the \emph{original linear interval}
of weight in $[L,3L]$ with equal or adjacent ends.
Consequently no forward interval of weight at least
$L$ has such ends.

\step{The looped visits}
Consecutive looped visits on the old walk are equal or
adjacent by Lemma~\ref{diag:shapes} in $O$. Their
partial weights therefore increase by less than $L$.
Take the first looped visit of weight at least $L$
and the first of weight at least $4L$. They have weights
in $[L,2L)$ and $[4L,5L)$, respectively. They occur
in internal sections, since the walk starts and ends
at looped sites and its total weight exceeds $5L+2$.
In each section use instead its first looped visit.
This changes the partial weight by at most one.

Follow the two unlooped prefixes of those sections back
to their starting checkpoints and join them by the
corresponding unlooped part of $C$. This uses fewer
than $5L+20$ checkpoints, hence forces the two looped
visits equal or adjacent by the small-extension property.
Their weights differ by at least $2L-2>L$, a
contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{diag:main}]
Lemma~\ref{diag:end} excludes the remaining path
obstruction for each diagonal. All the observations
and requests were imposed before the single price
calculation. On a covering branch the orientation
proof still supplies a permutation survivor of price
at most $|X|$, with the same decisions on the initial
marks. It is now feasible for every diagonal by
Lemma~\ref{diag:shapes}. The number of rounds and
successive rate choices is fixed for fixed $b$.

For search insert the original vertices one at a time.
The preceding solution and the inserted vertex supply
a modulator at the next step, of size at most $k+1$.
Introduce a positive clause when its whole scope is
present. The target conditions are hereditary, so an
infeasible prefix rules out a full solution. We describe joint verification since a decision
algorithm for each factor alone would be insufficient.

On an offer of $p$ names take Theorem~\ref{ori:prescribed}
for the two orientation tests. For the matrices take
the component tests in the proof of
Theorem~\ref{ib:main}, with the disjoint union and
copy constraints of Corollary~\ref{ib:circuits}.
There are at most $2bp$ controlled positions. In all
these tests expose the same original purchase bits,
equating occurrences by bounded clauses. Take the
disjoint union of the component graphs and impose
the original positive clauses and one counter for
the original bits. Any auxiliary prices used for
copying in Corollary~\ref{ib:circuits} are constant
in total and can be dropped. Each combination of
branches has linear scale at fixed rates. Its
acceptance implies that these particular bits pass
every test. Conversely, for any such purchase choose
a covering branch in each factor, using
\eqref{ori:allx} and Lemma~\ref{ib:certified}.
Lemma~\ref{ori:eval} gives subexponential evaluation
and recovery at this scale. Choose the fixed number
of rates successively and apply Proposition~\ref{g:three}.

Using one fixed list rate and enumerating all subsets
also gives deterministic $2^{O_b(k+1)}N^{O_b(1)}$
search without any fast numerical premise. At each
prefix either method optimizes on the original input
through the cap, preserving the parameter $k$.

\end{proof}

\subsection{A price, a trace and local rules}\label{diag:rules}
\begin{corollary}\label{diag:local}
Theorem~\ref{diag:main} holds with positive integer
prices. Arbitrary fixed-arity relations on a specified
set $D$ can be imposed with parameter $k+|D|$.
A fixed finite language passing~\eqref{R:eq:test}
can be imposed on all names with parameter $k$.
For a failing relation, effective deterministic
$2^{o(k)}N^{O(1)}$ decision implies $\fastbar$ and a
deterministic polynomial compression implies $\compbar$,
already at unit prices.
\end{corollary}
\begin{proof}
At every stage before the price comparison we used
only the number of purchases. It is at most $k$.
The final price problem uses only represented graphs
because both orientations were required. Apply
Corollary~\ref{ori:weightedprice} there, including all
original hits, signs, observations and the two new
systems per diagonal. This counts one price per
real vertex even when the diagonal sets differ.
The verifier uses the price counter in the proof of
Theorem~\ref{ib:main} on the original bits.

For designated names, put $D$ in the modulator at every
prefix, include it in the offer and impose each relation
when all its names have entered. The trace guarantee
allows this at additional cost $|D|$. For passing rules
use~\eqref{R:eq:identity}. Use a linear offer for the
positive requirements of the upward closures, protect
rigid names outside the offer and evaluate the formula
with zero substituted outside the offer. The original
positive hit requirements, if any, remain in force.
Apply the designated version. This is the same trace
argument as in Theorem~\ref{tu:language}.
For the lower bounds take all diagonals empty and
use the disjoint padded even cycles of that proof.
After a hit in every cycle the graph is a disjoint
union of paths, hence bipartite permutation. Apply
Theorem~\ref{R:thm:barriers}.
\end{proof}
\section{Several graphs related by switching}\label{diag:switches}

There is also a joint result for different edge sets.
The relevant notion of agreement permits complementation
and toggling all edges of a cut.

\begin{theorem}[Agreement away from $r$ vertices]\label{diag:family}
Fix the number of simple graphs $G_1,\ldots,G_a$ on
the same vertex set. In each graph require permutation
membership, and optionally total balance for a fixed
number of prescribed diagonals as in
Theorem~\ref{diag:main}. Let $r$ be the smallest size
of a set $E$ such that, off $E$, there are bits $e_j$
and words $z_j$ with
\begin{equation}\label{diag:relate}
 G_j(u,v)=G_1(u,v)\oplus e_j\oplus z_j(u)\oplus z_j(v)
                    \qquad (u\ne v).
\end{equation}
One purchase removes the vertex in every graph.
With parameter $k+r$ there is deterministic
$2^{o(k+r)}N^{O(1)}$ search, minimization and recovery.
The constants may depend on the numbers of graphs
and diagonals. Neither the exception set nor the
words need be supplied. Positive integer prices,
protection, bounded positive hits and passing local
rules are allowed.
\end{theorem}
Taking $G$ and $\overline G$ costs no exceptions.
Their permutation requirements are equivalent, so
one can impose prescribed diagonals on both sides
of a single permutation graph. For a general switch,
permutation membership is required separately in
each layer.

\begin{proof}
\step{Find the exceptions}
Try the constantly many polarity vectors with $e_1=0$.
On each trial call a triple bad if for some $j$ the
sum modulo two of the three differences $G_j\oplus G_1$
on its pairs differs from $e_j$. Take all sites of a
maximal packing of disjoint bad triples. On the remaining
sites the equations hold. Indeed anchor $z_j$ at zero
at any one remaining site $w$ and take
\[
           z_j(v)=G_j(v,w)\oplus G_1(v,w)\oplus e_j
                                  \qquad(v\ne w).
\]
For two other sites use their triple with $w$.
The empty ground needs no word. For the correct
polarity vector every packed triple costs the
exception set at least one site. Take the smallest
set constructed, of size at most $3r$.

\step{Preserve the individual catalogues}
Use prefix insertion with these exceptions public
whenever present. Start with the preceding repair,
the incoming vertex, the exceptions and the reserved
hit offers. In each round of the common preparation
in Section~\ref{diag:setup} take the union over all
layers. Thus the same real $P_0$ works everywhere.
Construct the orientation catalogues separately,
still using each layer's own protected isolate $o_j$
and its two native tests. Add the words
\eqref{diag:column} for its prescribed diagonals.

After constructing the catalogues, move $o_j$ to the
public side of its own layer as a protected promotion.
It is not a real name and has weight zero. This is
the promotion following Lemma~\ref{ori:rimtorso}.
For clarity, the original triples still come from
$P_0$, and every full view keeps its actual option
at $o_j$. All small restrictions needed later may
include this site because it was initially private.
The torso proof splits at a promotion on a rim,
and a promoted top is present on both sides. The
private comparison and cocomparison tests persist
by restriction. In particular this move neither
adds a vertex to another input graph nor changes
the original tests at verification.

\step{Use a common real bank}
In each layer describe a private view by polarity
$e$ and switch $s$ relative to its native graph.
By~\eqref{diag:relate} its description relative
to $G_1$ is
\[
                      (e_j\oplus e,\ z_j\oplus s).
\]
Sample a held basis $K$ on real private sites with
the leading one and \emph{both} the native and the
converted words as coordinates. Their number is
linear. Promote the exceptions of this basis as
in Section~\ref{ori:banks}. If there are no real
private sites left, all decisions are already on a
linear list. Otherwise $K\ne\emptyset$ by the
leading one.

Merge descriptions with equal converted polarity
whose converted words agree up to a constant on
$K$. They give the same graph on the whole remaining
private ground. Keep the original layer, public
options and detecting triples separately. In particular
the option at a promoted isolate is retained even
if two private views merged on its removal.
For each resulting graph perform the necessary
enlargements of $K_i$ in Section~\ref{ori:banks}
once. These use just the private graph and its bank.
The component count follows from
Corollary~\ref{ori:overlaps} separately in the two
converted polarities. As before one real private
site can miss the bank in at most one merged view.
Also within a native layer a public site is local
in at most one merged view per polarity, since its
contact vector on $K$ prescribes the native word
up to complementation. Thus all the original counts,
including the public option counts, apply. Keep the
final status observations and contact samples of
all layers together.

\step{Check the extra diagonal roles}
For the signal calculation in one native layer and
one diagonal use its \emph{literal} native words of
polarity zero from~\eqref{diag:column}. Keep distinct
words separately. At most two of them can give the
same merged graph in this layer, since they must
coincide or be complements. Their actual values on
$K$ distinguish them. Assignment of a public source
is therefore still unique for that diagonal.

There is one use of the isolate in the proof of
Lemma~\ref{diag:paths} to replace. On a required
line $Q_i$ every native bit must be zero. We can
discard just the diagonal role of a word if this
test fails. To see coverage, consider a word
coming from a held $p\in P_0\cap U$ for this layer.
If it vanishes on $K$, the basis implies it vanishes
on all remaining private sites. Otherwise a bit-one
site off the bank and a bit-one site in $K$ are
looped neighbors of $p$. They are adjacent by
Lemma~\ref{diag:shapes} in the small restriction
including both sites and $p$, even if one of the
two sites is bought privately. Switching leaves
that edge intact, so the site off the bank is
outside $Q_i$. This proves the required property.
In particular the word furnished by
Lemma~\ref{diag:high} is always retained. In that
lemma equality on restored sites uses the separate
neighborhood sample in each layer. A permitted
unlooped vertex off the line belongs to or sees
a real bit-zero bank site, exactly as in the proof
of Lemma~\ref{diag:paths}.

\step{One price}
Each required line has one order available to all
its roles. A view used by the original permutation
catalogues has a common private graph admitting the
two orientations. Use the same umbrella-free order
for its negative roles. A view used only for a diagonal
coincides on its free line with the corresponding
native permutation graph restricted there. For
an unused view impose no requirements. Each layer
contributes at most one system of sign requests on
a merged line, retaining all its options. A sign
system can equally be a component-name system
with two values. These are represented graphs,
so the instructions on a surviving edge with
an outside owner use that owner as a survival
guard, as in Section~\ref{ori:jointmodel}. Each
literal diagonal role adds two more systems.
The total number of systems per line is bounded
by a constant.

Take all marks, landmarks, requests, observation
sites and reserved hits before applying
Corollaries~\ref{ori:more} and~\ref{ori:landmarks}.
On coincident private views one can use the union
of the landmarks since the private graph and the
bank groups coincide. A single exchange, with
Corollary~\ref{ori:weightedprice} for prices, now
serves all the layers. Its hypotheses are witnessed
by the common reference. Each proof uses its own
original graph and orientation at the held sites,
so the coverage conclusions apply separately to
the same new purchase. In particular no agreement
is required between layers on a public adjacency.
The component tests in the proof of
Theorem~\ref{diag:main} can be combined for the
fixed number of layers with one cost counter.
Apply the trace argument of Corollary~\ref{diag:local}
for the passing rules.
\end{proof}
\section{Positive integer prices}\label{wp:prices}

A name of price $c$ costs $c$ once, however many
tests use it. Prices may be given in binary. In
this section $k$ denotes the budget in these units.
We first explain when the price can be paid by
$c$ identical choices. We then deal with cases
in which making copies would increase an auxiliary
parameter.

\begin{theorem}[Integer prices]\label{wp:main}
The deterministic search, minimization through the
cap and recovery bounds of the following theorems
hold with positive integer prices.
\begin{enumerate}
\item Theorem~\ref{tu:main} on principal deletions
in a fixed number of matrices, with parameter
$k+r$. In particular the time is $\rateK$ for a
symmetric matrix with arbitrary diagonal, for
chordal bipartite and strongly chordal deletion
and for buying rows and columns separately.
\item Theorem~\ref{ori:batch} on arbitrary families
of the $256$ ordered-triple masks, with parameter
$k+s_a+u$. The matching parameter and the count
of designated sites are computed on the original
names. The direct list bound in
Theorem~\ref{side:rawlsts} for these masks also
holds, with no auxiliary graphs or row questions.
\item Theorem~\ref{ot:groups} with the same eligible
polarities and parameter $k+t$.
\end{enumerate}
The polynomial kernel for the mask family extends
to these prices. Each single mask without additional
constraints has a polynomial kernel for its own
weighted deletion problem. The same holds for
ordinary weighted deletion to chordal bipartite
or strongly chordal graphs. Theorem~\ref{ot:kernel}
gives polynomial kernels also for part~3.

For the matrices in part~1 the bounds also hold with
arbitrary fixed-arity relations on specified $D$ at an
additional parameter cost $|D|$, or with a passing
language on all names at no extra parameter cost.
This includes the polynomial kernel for a single
symmetric matrix and all four graph and matrix problems
of Corollary~\ref{tu:rule-targets}, with the same budget
guarantees. A failing language has the same lower bounds
already at unit prices.
\end{theorem}

\paragraph{Paying by copies.}
Protect any name of price greater than $k$. Otherwise
make $c$ unit copies of a name of price $c$. Use one
representative for a protected name when the procedure
accepts protection. Reading a purchase as the loss
of the entire group, a positive clause on original
names becomes all clauses choosing one copy of
each member. Indeed a missed new clause chooses a
survivor from every group in the old clause.
This translation preserves bounded width.
It permits restoration of all partly bought groups.
A designated name whose purchase bit is used with
either sign will instead have all its copy bits
equated.

In a matrix copy the row and the column together,
using the old entry also throughout a block copied
from a diagonal position. In the incidence graph
this replaces a vertex by independent vertices
with identical neighborhoods on its shore.
An induced cycle of length at least six cannot
use two such vertices, since their two cycle
neighbors would be the same. Hence the graph
after an arbitrary purchase passes exactly when
the restriction to one representative of every
nonempty group passes. This holds in every layer.
For a graph test the same observation uses false
twins in the open-neighborhood matrix and true
twins in the closed-neighborhood matrix.

For an ordered graph test first use the dictionary
of Theorem~\ref{ord:dict}. Take out all bounded
prohibitions on original names and translate them
as positive clauses. For the small-survivor case
use hits on all six-sets and all smaller failing
sets. A forest uses chordality and triangle hits.
In a chordal base use a clique of twins, since
a hole cannot contain adjacent twins. In a
transitive base a clique or an independent set
of twins is permissible. Replace the element of
a partial order by a chain or by incomparable
copies with the same exterior relations.
For permutation apply these two substitutions
in opposite polarities. All choices can be made
separately for each graph on the \emph{same}
unit names. In each base a survivor passes if
and only if one representative per nonempty
group passes. Extra prohibitions concern the
original names even if new copies would themselves
form a prohibited subgraph.

For a single mask with no further parameter this
already proves the time and list bounds. For the
terminal assertion use distinct original names for
the terminals of each polarity and retain their
protected representatives. For two different names
a path in the expanded graph projects to a walk
in the representative graph after consecutive
repetitions are removed. Every representative path
is available in the expansion. This holds also
in the complement. Use the constructions of
Section~\ref{ot:main} for the chosen bases with
the translated clauses. On a short side apply
the length-three witness and exclusion tests
to the protected terminal pairs. Existence of a
path of at most three edges between such a pair
is itself preserved by the projection. For
Lemma~\ref{ot:verify} the cycle bound may be
increased to five, since an induced cycle on
at least five vertices cannot use twins.
Thus no short-side promise is required of new
triples within a single group of copies.

\subsection{Making few copies at the exceptional sites}
\label{wp:heavy}

Suppose a designated set $D$ has size at most
$Ct$, where $t\ge k+1$ and $C$ was fixed at an
earlier rate. Choose a large fixed integer $B$.
For the sites of $D$ with price greater than $B$
specify the subset to be bought. Its size is at
most $k/B$. The logarithm of the number of choices
is bounded by
\[
  \log\left(\sum_{j\le k/B}\binom{|D|}{j}\right)
           =O\left(1+\frac{t}{B}\log(2+CB)\right).
\]
For this bound enlarge the universe to
$\lceil(C+1)t\rceil$ and the cutoff to
$\lfloor t/B\rfloor$, using one choice below
the first nonzero cutoff. Prepay the specified
purchases, rejecting an overrun, and protect the
other heavy sites of $D$. Substitute their bits
in all side conditions. Only the lighter sites
of $D$ still need copies, at most $B$ per name.
The ordinary sites outside $D$ may use all their
copies. This enumeration costs any prescribed
fixed rate by taking $B$ large after $C$.

\paragraph{Direct prices in a matrix.}
In fact the list construction in Theorem~\ref{tu:compression}
can keep the original names and the original modulator.
Every step before the last price calculation uses only
the number of paid positions, still at most $2k$. Fixed
purchases are charged their original prices. In the
last step of Section~\ref{tm:symmetric} give each
remaining name its actual price and use the weighted
statement of Theorem~\ref{lv:ordinary}. No charged
position is duplicated. Thus cancelling fixed payments
gives the same cost inequality as before.

Run the insertion proof of Theorem~\ref{tu:main} with
these lists. The set of exceptional indices still has
size at most $2r$, including any mandatory diagonal
differences. Corollary~\ref{ib:circuits} checks the
weighted cap. Put observed names in the supplied
modulator and add their number to the scale.
For passing rules apply~\eqref{R:eq:identity} and
the linear offers of Lemma~\ref{S:lem:positive} on
the original names. In the split case impose the
positive hits on induced $2K_2,C_4,C_5$ in the
original graph.

\paragraph{Repeated names in a family.}
Apply Lemma~\ref{ori:active} before making copies.
It uses $|X|\le k$, valid for the present prices.
Keep its designated set $D$, including all repeated
buyable names of the retained tests and all names
of $U$. Both $|D|$ and the total number of its
retained occurrences are $O_\epsilon(k+s_a+u+1)$.
Use the heavy choices above on $D$. After expanding
the remaining predicates and bounded hits, every
buyable name outside $D$ has at most one graph
occurrence per copy. The total number of repeated
occurrences and the number of designated copies
are linear at the fixed rates. Use one copy for
each occurrence in an original Boolean constraint
and equate the copies of the designated name
by pairwise constraints. A site needed only for
side conditions may have a trivial graph test.

Now apply Theorem~\ref{ori:batch}, using even
the parameter $s_0$ on this expanded family.
For lists alone use Theorem~\ref{side:rawlsts}.
Replace each offered copy by its original name
and add the prepaid names. Restoring partial
groups cannot increase the cost, and the reserved
hits on $D$ still suffice in the discarded tests.
A covering branch exists for each trace. The
number of stages is fixed. The expansion costs
$(k+1)^{O(1)}N^{O(1)}$, since the clause width
is fixed. The polynomial in $k$ is absorbed in
an arbitrarily small fixed rate, also for binary
input prices. Use Proposition~\ref{g:three} to
finish the search bounds.

\paragraph{Polynomial preprocessing.}
If $k$ exceeds the input length, return the input
itself. Otherwise expansion takes polynomial time.
For the family use Lemma~\ref{ori:screenkernel}
on the unexpanded names. It preserves every
purchase of at most $k$ names, hence every one
of cost at most $k$. After screening there are
polynomially many repeated occurrences in the
parameter. Expand them all, with at most $k$
copies per buyable name, and do the same for
the designated decisions. The repetition excess
and the new designated set are polynomial.
Use Theorem~\ref{ori:batchkernel} and give each
output vertex unit price. For a single fixed
mask, return to its target as in the proof of
Theorem~\ref{ori:maskrule}, using direct solutions
for the empty mask and for at most five survivors.
For the two graph applications of total balance
without extra clauses, use the corresponding
ordinary graph kernels after substitution. A
protected group can use $k+1$ unit twins if
protection is unavailable. This proves
the claims without local rules in Theorem~\ref{wp:main}.

For one symmetric matrix and a prescribed set $U$, use
all copies of $U$ as observations, at most $(k+1)|U|$.
The copy equalities and the original constraints can be
included in the record of Lemma~\ref{tu:designated}.
For a passing language use the one polynomial offer for
$U$ first. The returns of Corollary~\ref{tu:rule-targets}
use unit prices on their outputs. For its first and fourth
problems the direct return via Lemma~\ref{bp:marked}
on the original weighted instance keeps $k'\le k$.
The lower bounds follow by restriction. This completes
the proof of Theorem~\ref{wp:main}.
\section{Repeated names inside modules}\label{mx:modules}

We have allowed a fixed number of inputs sharing all
their names but related by switches. Here we allow
arbitrarily many inputs and unrelated edge sets.
The useful restriction will concern how an input
sees a set of shared names.

Use layers of the following two types. A simple
graph must become permutation, or a symmetric binary
matrix with any diagonal must become totally balanced.
A module in a graph or matrix is a set $B$ whose
members have identical entries to each outside name.
No restriction on the entries inside $B$ is part of
the definition, even on the diagonal. In particular
two disjoint modules have a constant block between
them.

\begin{lemma}[Five states of a matrix module]\label{mx:five}
If the principal matrix of a module is totally
balanced, its effect on the exterior is determined
by the following four tests on its entries.
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Representative & Nonempty & Zero & One & Permutation submatrix\\
\midrule
Empty & no & no & no & no\\
$(0)$ & yes & yes & no & no\\
$(1)$ & yes & no & yes & no\\
$\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$
 & yes & yes & yes & no\\[2pt]
$\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)$
 & yes & yes & yes & yes\\
\bottomrule
\end{tabular}
\end{center}
Here the last test asks for a two-by-two permutation
submatrix. The rows and columns can use different
index sets. Replacing the module by its representative
is exact, including after any further exterior deletion.
If a replacement has a superset of the positive tests
of the actual module, acceptance after replacement
implies acceptance before replacement. The five states
are pairwise distinguishable by symmetric exteriors.
\end{lemma}
\begin{proof}
Consider an incidence hole using both the module and
its exterior. Let $x,y$ count the internal rows and
columns of the hole. Let $a$ count its edges from
internal rows to exterior columns and $b$ those from
internal columns to exterior rows. Each crossing is
a complete bipartite graph after omission of isolates,
so contributes at most two edges. Indeed a longer
induced cycle has maximum degree two and cannot
contain a square. Counting the cut and then the
internal edges gives
\[
           a+b\in\{2,4\},\qquad 2x-a=2y-b .
\]
\begin{enumerate}
\item For $(a,b)=(2,0)$, we have $x=y+1\le2$.
If $x=2$ both rows see the same exterior column
and the unique internal column, a square. Thus
there is just one internal row. The transposed
case uses just one internal column. Nonemptiness
suffices.
\item For $(1,1)$ there is one internal row and one
internal column, with entry one.
\item For $(2,2)$ we have $x=y\in\{1,2\}$. At one,
the entry must be zero. At two each internal
position has exactly one internal neighbor, giving
a permutation submatrix.
\end{enumerate}
A witness for the indicated test substitutes for
the internal positions without changing any exterior
incidence. This proves both replacement assertions.
One may even take a principal restriction to at
most four actual names preserving every positive
test. Take the indices of a permutation submatrix
if present, and otherwise those of one entry of
each present value.

For distinction use the following three exterior
matrices, with the bit vector after each matrix
specifying which exterior names see the whole module.
\[
 \left(\begin{pmatrix}1&0\\0&1\end{pmatrix},11\right),\qquad
 \left(\begin{pmatrix}0&1\\1&1\end{pmatrix},10\right),\qquad
 \big((0),1\big).
\]
The first closes a six-cycle on an internal zero,
the second on an internal one, the last on a
permutation submatrix. On the five representatives
in table order the three failure bits are respectively
$000,100,010,110,111$, by direct inspection.
\end{proof}

For a permutation layer with an internally valid
module, nonemptiness is the only test. Choose one
representative when nonempty. In the reverse direction
expand the representative to a contiguous block on
each of the two lines of the diagram, using the
internal diagram within these blocks. Disjoint
modules may be replaced in succession in either
model.

\subsection{From states to one price}\label{mx:prices}

In layer $i$ supply a partition into a set $D_i$,
called its core here, and at most $h$ disjoint modules,
each already passing the layer's predicate internally.
The core is unrestricted. A name may occur in many
layers. A purchase pays its positive integer price
once for all its occurrences. Allow protection,
bounded positive hits and fixed-arity Boolean
constraints on a designated set $U$ of $u$ names.
As in~\eqref{ori:excess}, for $a\ge0$ put
\[
 s_a=\max_I\left\{
     \sum_{i\in I}|D_i^+|-
           \left|\bigcup_{i\in I}D_i^+\right|-a|I|\right\},
\]
where $D_i^+$ consists of the eligible names of
$D_i$ and $I$ ranges over subfamilies. In particular
$s_0=0$ for disjoint cores. Even then one name in
a core may belong to modules in every other layer.

\begin{theorem}[Shared modules]\label{mx:main}
For fixed $h,a$ and arity bounds these instances
admit deterministic $2^{o(t)}N^{O(1)}$ search and
a deterministic polynomial kernel, where
$t=k+s_a+u+1$. The kernel may increase the budget.
Search also holds if some layers require permutation
membership together with a fixed number of prescribed
diagonals as in Theorem~\ref{diag:main}, using modules
that pass all their internal tests.
\end{theorem}

For example, take one arbitrary permutation input and
any number of chordal bipartite tests. In each latter
test let the vertices shared with the first graph
form at most $h$ sets of false twins, and let the
additional vertices be private to that test. The sets
of twins may be completely different in different
tests. The theorem applies with $s_0=0$ by using the
open adjacency matrices.

\begin{proof}
We give the construction at both scales. For search
we will obtain linear size at each fixed rate, and for
preprocessing polynomial size in polynomial time.
In particular the preprocessing will not invoke
the search algorithms. At budget zero use recognition.
Declare prices above the budget protected.

\step{Assign the cores}
Apply Lemma~\ref{ori:deficiency} just to the eligible
core names, treating each unassigned occurrence as
a further singleton module. Protected core names
can use separate local copies, since their purchase
bits are identically zero. Thus the remaining eligible
cores are disjoint. Write $F_i$ for the resulting
core including protected positions and $q_i$ for
the number of extra singleton modules. Then
\[
                  \sum_i(q_i-a)_+=s_a.
\]
Keep all layers with $q_i>a$ immediately. There
are at most $s_a$ of these and their total number
of modules is at most $(h+a+1)s_a$.

\step{Screen the other layers}
For each remaining layer take a private token
$y_i$. For every set $J$ choosing at most four
names from each module and no core name, test
the layer restricted to $F_i\cup J$. On failure
take the row $J\cup\{y_i\}$. Include all original
positive hits. In the additional mixed case take
the union of witnesses for its several predicates,
at most $1+4b$ names per module for $b$ diagonals.
This is still bounded enumeration. By
Lemma~\ref{mx:five} and the diagram substitution,
a layer with its entire core present fails precisely
when some such failing $J$ survives.

An affordable solution $X$ together with the tokens
of layers where it buys a core member hits all these
rows. It has at most $2k$ elements. Remove protected
choices from all rows. Use Lemma~\ref{S:lem:positive}
at cap $2k$ or the polynomial construction
of~\eqref{trace:hitter}. For a resulting support
$L$ keep precisely those additional layers whose
token is in $L$. For each discarded layer require
$J\cap L$ to be hit on each of its rows. Restrict
the original positive hits to $L$ as well. Empty
required hits reject this branch. These conditions
suffice to pass each discarded layer even if all
its core sites are restored. They hold for $X$ on
a covering choice. The total number of modules
in all retained layers is now linear or polynomial
in $t$ at the respective scale.

\step{Keep the false tests false}
For every test of every retained module introduce
one token $z$ and the rows
\[
                         W\cup\{z\}
\]
for all its witnessing tuples $W$, interpreted as
sets of original names. A nonemptiness witness is
one name. Keep separate tokens for different
diagonals. Adding all tokens of tests true after
$X$ gives a hitter together with $X$, of size
at most $k$ plus the number of tokens. Apply the
same support construction with this cap to obtain
$L'$. Add to the designated names all physical
members of $L,L'$. Denote the resulting set by $B$.

Give each module a state. Require
\begin{equation}\label{mx:choice}
              X\cap (W\cap L')\ne\emptyset
                  \quad\text{or the state includes the test of }W .
\end{equation}
This is a bounded-arity condition on the state and
designated decisions. At the actual state after $X$,
each false test has all its witnesses hit on $L'$
on a covering choice. Conversely, on every branch
a state satisfying~\eqref{mx:choice} includes all
tests true of the actual surviving module. This is
exactly the direction of substitution required for
soundness. The tokens are only used in obtaining
the supports. They have no price in the new problem.

\step{Represent states by ordinary vertices}
On each retained core prepare a fixed menu of
representatives for every module. Use the table of
Lemma~\ref{mx:five}, or a single representative for
a nonempty permutation module. For a mixed layer,
use one menu entry per realizable vector of states.
Such an entry is found by enumerating at most $1+4b$
members of that module and taking the induced graph
with its own diagonal entries. The witness bound
ensures that every attainable state after a purchase
occurs. There are only constantly many menu vertices
per module. Copy its exterior relations to every
alternative. Put no edges between different
alternatives of the same module. A chosen state
keeps its entry and removes all other entries,
using no vertices for the empty state.

Take one disjoint union per kind of layer, with
a block diagonal sum in the matrix case. For mixed
layers group by the number of diagonals. These
operations preserve each predicate exactly. Only
the remaining core names and fresh menu names now
occur in the aggregates. Every eligible original
name has at most one occurrence in total.

\step{Search on the retained aggregates}
For search use prefix insertion on the original
names. At each prefix recompute the supports and
retained layers. The private predicate on a module
and the module property persist on restriction.
One can keep the original assignment of core names
and the exceptional layers, using the same size
bounds. A previous repair of the whole instance on
the preceding prefix leaves each corresponding
core valid. Thus its restriction to the cores,
the incoming name and all menu vertices form a
modulator of linear size, including for newly
retained layers.

In the list construction give each menu vertex
unit price, raising the working cap by the total
number of menu vertices. Observe their statuses
and the statuses of the real designated names on
each aggregate. Apply Lemma~\ref{ori:seen} for
permutation, Theorem~\ref{tu:compression} for
total balance and Theorem~\ref{diag:main} for
the mixed case. With integer prices the same
list arguments use Corollary~\ref{ori:weightedprice}
and the direct matrix prices of
Section~\ref{wp:prices}. All observations may be
added to the modulators.

On the reference choose the actual states and
delete exactly their unused alternatives.
The list guarantees keep the same designated
decisions, including every menu decision.
The auxiliary prices thus cancel separately in
each aggregate. The remaining prices add, since
the eligible cores are disjoint. Keep the original
purchases on $B$ outside the cores and restore
all other names outside the cores. The projected
hits and~\eqref{mx:choice} still hold. Hence the
union of the real offers and $B$ supports a
solution of no greater price.

For verification make the module states variables
of constant domain. Impose all menu decisions by
the states, the projected hits,~\eqref{mx:choice}
and the given conditions on $U$. The real bits
outside the offer are zero. Use the component
tests in the proof of Theorem~\ref{diag:main}
for a constant number of aggregates, including
only those predicates required in each one.
Pay only for real names. Every accepted word gives
a solution on the original prefix by the two
screening steps and substitution. This proves
the search bound by Proposition~\ref{g:three}.
Direct enumeration on one fixed-rate family
also gives $2^{O(t)}N^{O(1)}$ search.

\step{A polynomial record}
For preprocessing use the whole instance and
the polynomial supports. We now have only the
two separate types of layer. Retain the designated
names, states, projected rows and constraints,
removing duplicates. Their total length is
polynomial in $t$ for fixed arities. Cap prices
above $k$ at $k+1$. If $k$ exceeds the input
length one may return the input itself.

Write $l$ for the number of menu vertices and
put $K=k+l$. For each of the two aggregates
retain a record of minimum prices through $K$
at every trace on its menu vertices and on the
real names of $B$ in that aggregate. Use
Lemma~\ref{ori:markedperm} with the forced-price
convention of Section~\ref{ori:marked} for permutation,
and Corollary~\ref{orb:trace} with the two-position
swap for a symmetric matrix. These records are of
polynomial size. For a price $c\le K$ first use
$c$ copies of the site, with a clique in a
permutation graph and copied rows and columns
in a matrix. Use $K+1$ copies to enforce protection
when necessary. A projected trace prescribes all
copies of each designated site identically.
Partial payments on other sites can be undone
by substitution as in Section~\ref{wp:prices}.
The number of designated copies is polynomial.
Record forced payments and any forced designation
bits explicitly, repeating reductions after a
payment and rejecting an overrun.

To verify the record guess the decisions on $B$,
the states and feasible local prices $a_i$ through
$K$ with certificates in the corresponding records.
Here $i$ indexes aggregates. If $l_i$ menu vertices
are removed there, check
\[
       \sum_i(a_i-l_i)
           +\sum_{\substack{v\in B\text{ outside the aggregates}\\
                            v\text{ bought}}} c_v
                    \ \le\ k .
\]
The menu decisions are part of each prescribed
trace, so their cost can be subtracted. Real
traces are paid just once. The retained conditions
suffice in both directions by the same substitution
argument. This is a polynomial compression into
an NP language. Return to the stated problem by
a polynomial reduction to Vertex Cover, using
one edgeless layer and one positive pair per
edge. This return need not preserve the cap.
\end{proof}

\subsection{Two unrelated inputs}\label{mx:limits}

\begin{theorem}[A permutation layer and a chordal bipartite layer]
\label{mx:hard}
Deletion to permutation in one graph and to chordal
bipartite in another on the same names is
$\mathsf{W[1]}$-hard in the common budget. Both
graphs can be bipartite with the same bipartition
and disjoint edge sets. Their nonisolated vertices
overlap only on one independent shore. Prices are
one and no vertex is protected.
\end{theorem}
\begin{proof}
We use the selection and consistency idea of
simultaneous cut~\cite{simult} and the two-layer
reduction of Corollary~\ref{ex:cor:forest-cb-layer-dichotomy}.
Here we close each selector separately so that its
successful survivor has a permutation diagram.

Use Multicolored Clique with $r\ge2$ nonempty
color classes. If a pair of classes has no edge,
return a fixed no instance, for example one
six-cycle and an empty second graph at budget
zero. Use the following common names on the left
shore, with all auxiliary positions isolated in
the opposite layer.
\begin{itemize}
\item For each vertex $v$ of color $i$, use
$x_{v,j}$ for every other color $j$.
\item For each edge $e=vw$ between different
colors, use $y_{e,v},y_{e,w}$.
\end{itemize}
Set the budget to
\[
                    K=r(r-1)+2\binom r2=2r(r-1).
\]

\step{Choose one vertex and one edge}
In the first graph use a separate even cycle of
independent bags for each color and each unordered
color pair. Join consecutive bags completely.
For color $i$ use one left bag
$\{x_{v,j}:j\ne i\}$ per vertex $v$ of that color.
For a color pair use one left bag
$\{y_{e,v},y_{e,w}\}$ per edge $e=vw$ of the pair.
Add two more left bags per cycle and alternate
with right bags. Every additional left bag and
every right bag has $K+1$ private vertices.

If no bag is emptied, representatives give an
induced cycle of length at least six. If a bag
is emptied the result is a disjoint union of
paths with independent sets substituted for
vertices. A path is permutation, since its edges
can be oriented by the bipartition and its
nonedges forward in path order. Thus passing
requires one entire candidate bag per cycle,
and this suffices. The minimum costs sum to $K$.
Every feasible purchase selects exactly one vertex
per color and one edge per pair and buys nothing
else.

\step{Check both ends of each edge}
In the second graph use one chain per ordered
pair $(i,j)$. For the vertices $v_1,\ldots,v_n$
of color $i$ use right boundary vertices
$b_0,\ldots,b_n$. In block $t$ for $v=v_t$
list its edges $e_1,\ldots,e_q$ to color $j$.
When $q>0$ use the path
\[
    b_{t-1},y_{e_1,v},c_1,y_{e_2,v},\ldots,
                    c_{q-1},y_{e_q,v},b_t ,
\]
with fresh right vertices between successive
$y$'s. For $q=1$ just use $b_{t-1},y_{e_1,v},b_t$. Join $x_{v,j}$ to every right vertex of
this block. With $q=0$ use a two-edge path with
a private middle and leave $x_{v,j}$ isolated.
Close the chain by a private path of length four
between $b_0,b_n$.

An unclosed block is chordal bipartite. A cycle
through the added $x$ with at least three right
vertices has a chord, and without $x$ the block
is a path. Consecutive blocks meet in cut vertices.
A shortest surviving path through the chain
together with its return gives an induced cycle
of length at least six. Without such a path there
is no hole. Since the auxiliary sites survive by
tightness, a positive-degree block is disconnected
between its boundaries exactly when $x_{v,j}$ and
one of its own $y_{e,v}$ are bought. A zero-degree
block never disconnects.

Thus the chain passes precisely when the selected
edge of the color pair has the selected color-$i$
endpoint. The reverse chain checks its other end.
All chains pass exactly for a multicolored clique.
The graphs have polynomial size and the budget
depends only on $r$.
\end{proof}

\begin{corollary}[Arbitrary asymmetry]\label{mx:nonsymmetric}
For one unrestricted square binary matrix, principal
deletion to total balance is $\mathsf{W[1]}$-hard
parameterized by the deletion budget alone.
\end{corollary}
\begin{proof}
On the selector graphs of Theorem~\ref{mx:hard},
passing the first test is equivalent to passing
chordal bipartite recognition. Indeed a surviving
cycle of bags contains an induced hole, and the
path substitutions left after breaking all cycles
are bipartite permutation. If the two biadjacency
matrices on the padded common shores are $B_1,B_2$,
take one matrix
\[
                   \begin{pmatrix}0&B_1\\B_2^\top&0\end{pmatrix}.
\]
Its incidence is the disjoint union of the two
tests, with the second transposed. Each index
acts on both layers at cost one.
\end{proof}
\section{Three costs at a graph split}\label{wp:split}

In a tree of graph splits a single bag can meet
arbitrarily many other bags. Guessing the state of
every incident branch could therefore be expensive.
We show how to let an algorithm for one weighted
bag make all these choices at once. This applies
to chordal bipartite deletion by Theorem~\ref{wp:main}.

A \emph{split} of a connected graph divides its
vertices into two parts of size at least two,
with all edges across the cut forming a complete
bipartite graph between nonempty subsets of the
two sides. Call these subsets the frontiers.
Replace each side by the graph on that side and
one new marker adjacent precisely to its frontier.
Composition removes the markers and joins their
neighborhoods completely.

Suppose $\mathcal C$ is hereditary and all its
minimal forbidden induced graphs are connected,
of order at least three, and have no split.

\begin{lemma}\label{wp:marker}
On either side keep its marker just when the
opposite frontier has a surviving vertex. The
whole survivor belongs to $\mathcal C$ exactly
when both of these marked survivors do.
\end{lemma}
\begin{proof}
A kept marker can be represented by any surviving
member of the opposite frontier, so necessity
follows by restriction. A forbidden induced
subgraph meeting both sides has an edge across
the cut by connectedness. If it used at least
two vertices on each side it would have a split.
Its single vertex on one side therefore plays
exactly the role of the other side's marker.
\end{proof}

For example a triangle and every cycle of length
at least five satisfy the obstruction condition.
A cycle crossing a split must have at least two
frontier vertices on each side, since otherwise
one of them would separate the cycle. The complete
crossing would then give a four-cycle within the
cycle. This proves the condition for bipartite
graphs and for chordal bipartite graphs. In the
latter case a shortest odd cycle is a triangle or
an induced cycle of length at least five, and the
remaining obstructions are the even holes of
length at least six. A four-cycle itself has a
split, so the same reasoning does not cover
ordinary chordal deletion.

\paragraph{A tree of bags.}
Split repeatedly, distributing any earlier
markers to the side containing them. One edge
of the resulting tree corresponds to a pair
of markers. For vertices of different bags,
adjacency means that all transitions on the
tree path are graph edges in their respective
bags, including the end transitions. This follows
by induction on composition and shows that its
order is immaterial. A supplied tree need not
be maximal. If desired one can find a split
in polynomial time by trying a crossing edge
$ab$ and an additional site forced to each side.
For each ordered pair $x,y$ forbid putting $x$
on the side of $a$ and $y$ on the side of $b$
when
\[
                [xy\in E]\ne [xb\in E]\,[ay\in E].
\]
These two-literal clauses, with the forced
positions, describe exactly the choices for this
trial. The sum over bags of their orders minus
two stays constant. Starting at order at least
three every resulting bag has order at least
three, so the total size is linear. Smaller
components already pass. Different connected
components can be solved separately.

\begin{theorem}[Three calls per bag]\label{wp:three}
With positive integer prices and protection, minimum
deletion to $\mathcal C$ through a budget $k$ and
recovery reduce to at most three calls at each
bag. Each call is weighted deletion to $\mathcal C$
on that bag, allowing isolated extra vertices,
protection and bounded positive hits of width
at most two. The local budget never exceeds
$k$. The original problem here has no additional
clauses across branches.
\end{theorem}
\begin{proof}
Root the tree. For a branch compose its descendants
but keep the marker towards its parent available.
Write $Q$ for the neighborhood of that marker in
the branch. Pass three costs to the parent.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cl@{}}
\toprule
Entry & Minimum required cost\\
\midrule
$P$ & Omit the parent marker.\\
$R$ & Keep and protect the parent marker.\\
$E$ & Omit the parent marker and buy every site of $Q$.\\
\bottomrule
\end{tabular}
\end{center}
The marker is never charged. Use $\infty$ for
infeasibility. Neither of the first two costs
requires a survivor in $Q$. Omitting a marker is
safe by heredity, and after losing $Q$ the marker
is isolated. Adding an isolate preserves the target
by the obstruction hypothesis. Hence
\[
                          0\le P\le R\le E .
\]
At the root only $P$ is needed.

View each actual vertex of a bag as a singleton
child with costs $(0,0,c)$ for its price $c$.
Use an infinite last cost for protection.
Each other site except the possible parent marker
represents a child with costs $P_i,R_i,E_i$.

\paragraph{Opening a child.}
For each child choose open or closed. A closed
one costs $E_i$. An open one costs $R_i$ if it
has an open neighbor and $P_i$ otherwise. A
present parent marker counts as an open vertex.
More explicitly let $D$ be the set of closed
child positions, and let $J$ be the graph of the
bag on the remaining positions including the
parent marker only in the $R$ calculation.
Subject to $J\in\mathcal C$, minimize
\begin{equation}\label{wp:child}
  \sum_{i\in D} E_i+
  \sum_{\substack{i\notin D\\\deg_J(i)=0}}P_i+
  \sum_{\substack{i\notin D\\\deg_J(i)>0}}R_i ,
\end{equation}
where the sums are over children. For entry $E$
force all children adjacent to the parent marker
to be closed.

To see exactness, in an actual solution open
the children with a surviving frontier. Choosing
one such survivor per open child gives the induced
open graph. A neighbor outside a child stands
for its parent marker whenever required.
Thus the computed prices do not exceed the
actual cost. Conversely take the indicated
child optimizers. A nominally open child with
empty surviving frontier can only remove a site
from the actual open graph or remove an outside
contact. A minimal obstruction using two sites
in a child and two outside would have a split.
One using just that child and at most one outside
site is excluded by its own calculation. In the
remaining case each child supplies at most one
site and the obstruction would occur in the
open graph. The prescribed forced closures for
$E$ erase the whole frontier by the path rule
for composition. This proves the cost rule.

\paragraph{One call for an entry.}
Subtract $\sum_i P_i$ from the budget. Give
child site $i$ price $E_i-R_i$ for deletion
and an additional isolated site $z_i$ price
$R_i-P_i$. For each bag edge $ij$ between
children require the three positive hits
\begin{equation}\label{wp:pair}
                  \{z_i,j\},\qquad
                  \{z_j,i\},\qquad
                  \{z_i,z_j\}.
\end{equation}
For entry $R$ keep the parent marker protected
and force every neighboring $z_i$. For $E$
omit the marker and force both $i$ and $z_i$
at those neighbors. Omit it without additional
demands for $P$.

A closed child pays both increments. An open
one pays only the second if it has an open
neighbor, and neither if isolated. Thus the total
including the baseline is~\eqref{wp:child}. This meets~\eqref{wp:pair}.
Conversely if $i$ was bought and $z_i$ was not,
reopen $i$. Every adjacent child $j$ was bought
and every adjacent $z_j$ was paid for. Thus all
sites reopened together are independent and
become isolated. None is a forced closure or
adjacent to a present parent marker. Adding
isolates preserves membership. Drop any
unnecessary second payment on an isolated open
child. This realizes the cost rule without any
increase.

Cap the entries at $k+1$ before differencing.
An excessive baseline returns overflow. An
increment above the remaining budget is prohibited,
and an increment zero may be paid initially,
including the removal of the corresponding vertex
when appropriate. The same normalization can
undo that payment. After normalization each
child is charged a full table entry, so a
truncated entry cannot be used within the cap.
Save the chosen solutions of the calls to recover
the original purchases from the root down.
\end{proof}

\closingpiece{233pt}

\paragraph{Why there are three hits.}
For two adjacent sites with costs $(0,5,6)$
each, formula~\eqref{wp:child} costs at least six.
Such a branch occurs for deletion to maximum degree
one. Take six independent unit-price sites as the
frontier of a marker. Keeping the marker requires
deleting at least five, and losing the whole frontier
costs six.
If the third hit in~\eqref{wp:pair} is dropped,
paying just the two first increments would cost
two. The two simultaneous reopenings would be
adjacent. At the other extreme, if $P_i=R_i$
there is no second price to pay. After accounting
for its baseline, an arbitrarily large branch
then acts as one marker of price $E_i-P_i$.

\begin{corollary}[Evaluating the bags]\label{wp:bag}
For chordal bipartite deletion the three calls
can use the weighted algorithm of
Theorem~\ref{wp:main}. Alternatively, if every
bag has order at most $d$, the calculation for
any such $\mathcal C$ with polynomial recognition
takes $2^{O(d)}N^{O(1)}$ time, independently of
the number of bits in the budget apart from
the polynomial factor.
\end{corollary}
\begin{proof}
The incidence algorithm permits the local
positive clauses and protection. For the second
assertion enumerate the open subsets of each
bag and use the cost rule directly.
\end{proof}
\clearpage
\unit{onesite}{One extra vertex, a supplied order or a small frontier}
\section{When the initial modulator is one vertex}
\label{pc:one}

Suppose a specified vertex $p$ of $G$ is protected
and $G-p$ is chordal bipartite. We can buy vertices
at unit price, protect other sites and impose bounded
positive clauses. With just $\{p\}$ as modulator,
Theorem~\ref{tu:compression} on the adjacency matrix
offers linear lists at every fixed rate in $k+2$.
The general verifier in Section~\ref{chap:cborder}
uses component tests. Here we give three situations
where a direct encoding by fixed-width clauses on
linearly many Boolean variables suffices.
Theorem~\ref{pc:seven} below addresses a separate
question, in which a row order forms part of the input.

\begin{theorem}[One additional vertex]\label{pc:width}
If $G-N[p]$ has treewidth at most a fixed $w$,
decision, optimization through $k$ and recovery take
deterministic $\rateK$ time using just fixed-width
decision SAT for numerical evaluation. No assumption
of bipartiteness of $G$ is required. All neighbors
of $p$ may be bought and protection is arbitrary.
\end{theorem}

In the bipartite case call $p$ a column. Write
$A=N(p)$ for the neighboring rows, $U$ for the other
rows and $V$ for the other columns. For $v\in V$
its trace is $T_v=N(v)\cap A$. A column meeting
at least two rows of $U$ is called internal.

\begin{theorem}[Local height]\label{pc:height}
If $A$ is protected and at each $x\in U$
the distinct traces of its incident internal
columns have bounded height under strict inclusion,
the conclusion of Theorem~\ref{pc:width} holds
without any width bound. Different rows may use
different chains. There is no bound on the number
of different traces over the whole graph.
\end{theorem}

The third situation charges for a packing of
overlaps of certain trace classes. We give its
statement in Theorem~\ref{pc:packing}. In all
three cases the input can have arbitrarily many
induced six-cycles. If $p$ is buyable one can
also try buying it, leaving only the initial
positive clauses after its deletion.

\subsection{How many variable positions can a path use?}
\label{pc:paths}

In the next two tests only buyers on one
proposed list $L$ are available. All other
sites stay. All occurrences of an eligible
name use the same price bit. For each requested pair $x,y$ a \emph{positive
connection witness} is one term in a representation
\[
      [x\leftrightarrow y]
            =\bigvee_{J\in\mathcal J_{xy}}\ 
                        \bigwedge_{\ell\in J}\ell ,
\]
where $\ell$ is a literal on a branch variable
and each $|J|$ is bounded at the chosen rate.
A connection requires both ends present. It
is enough to forbid each such witness for
a connection which cannot be allowed.
A polynomial number of witnesses can use
the very same bits.

\begin{lemma}[Many copies at marked columns]\label{pc:marked}
Consider a disjoint collection of chordal
bipartite graphs. Designate some columns as
marks. Count every occurrence of an eligible
column, whether marked or not. Each occurrence
of an eligible row is either counted or has
all its neighbors marked. Let $s$ count the
number of marks, the counted occurrences, the
size of $L$ and two. At each fixed rate in $s$
there are branches with $O_\epsilon(s)$ Boolean
variables and bounded-width checks giving
exact positive witnesses for any prescribed
pairs. Every purchase has a covering branch.
An assignment passing all checks gives the
actual answers. There is no term for the
number of uncounted row occurrences.
\end{lemma}
\begin{proof}
Give each counted eligible row occurrence a
protected pendant column. Use the marks,
the eligible columns and the pendants as
terminal columns. Remember each terminal's
actual status separately. Use Lemma~\ref{chain:split}, stopping at a
large fixed terminal count $B$ per part.
We describe what is needed from this
construction. The only centroids guessed
as bought are eligible column occurrences,
of which there are at most $s$. A held
splitting column stays in all incident parts.
Take the hypotheses of the branches as actual
purchase conditions on their names. The
terminal-mass calculation there gives a total
of $O(s)$ terminal incidences at the end and
logarithmic branching cost
$O(s\log(B+2)/B+\log(s+2))$.
Only parts with at least two terminal columns
need pair tables. A row shared across a split sees
the held splitting column by the join-tree
property. Thus an excursion through another
part can be shortened at the shared column.
Local paths can also be concatenated there.

\step{Bound the number of variable occurrences}
In one final part a shortest surviving path
between terminal columns uses at most $4B$
eligible occurrences. There are at most
$B$ eligible columns and at most $B$ eligible
rows whose named pendant is in the part.
Every other eligible row used sees a held
terminal column there. A row with its pendant
elsewhere sees a splitting column, and an
uncounted row on the path sees a retained
mark or a splitting column. At most two rows
of a shortest path can see the same retained
column, since otherwise that column gives a
shortcut. The three contributions are therefore
at most $B+B+2B=4B$.

\step{Encode the local tests}
For each local terminal pair enumerate subsets
of at most $4B$ eligible names. Check the pair
with just those eligible names present in the
part in addition to the fixed held sites.
A successful check gives a term requiring
survival of those names. Include endpoint
survivals and handle a removed terminal
directly. The disjunction is exact by the
shortest-path bound. Its construction costs
$(s+1)^{O(B)}$ times a uniform polynomial
in the input. Give the disjunction one
output bit and require every true term to
imply that bit. For the converse use
Corollary~\ref{val:first} on the local lists
of terms. On a covering branch all nonempty
answers have a true offered term. Check
that a positive bit has such a term, by a
linear circuit over the offered terms.
Their total size is linear at fixed rates.

\step{Combine the pair bits}
Read an arbitrary pair of terminals along
the tree of parts and shared hubs. Each
step through a part uses its local pair bit.
As in Section~\ref{side:paths}, group depths
modulo a large fixed integer $B'$. Choose a least populated residue class.
From each of its vertices guess and verify
the conjunction on the upward run of $B'$
steps to the preceding selected vertex,
truncating at the root. There are
$O(1+s/B')$ guesses. An upward route reads
only its two end fragments and the intervening
fixed bits. At a turn through one part use
its direct entry between the two child hubs.
The entire lookup depends on a bounded number
of remaining bits.

\step{Attach arbitrary endpoints}
Finally take an endpoint not represented by
a terminal. A counted row uses its pendant
and its own presence. An uncounted eligible
row, if present, can leave only through a
marked column. For two equal endpoints
test just presence. All other unnamed
positions form fixed components after removing
the terminal columns and all eligible rows.
From one such component use any adjacent
retained terminal column or retained counted
row. An uncounted eligible row cannot be its
first exit, since that row sees only marks.
Two endpoints in the same fixed component
are already connected. Expanding these
attachments and the terminal lookup gives
the stated witnesses. The enumeration on
$s$ positions at a fixed power is absorbed
by an arbitrarily small additional rate.
\end{proof}
\section{Columns with the same trace}\label{pc:levels}

For this section use the bipartite setting of
Theorem~\ref{pc:height}, allowing purchases in
$A$ unless specified otherwise. All traces are
raw until intersected with the surviving rows.
For a purchase $X$ write $\widehat T_c=T_c-X$.
A column path is a simple path
\[
             c_0,x_1,c_1,\ldots,x_l,c_l
        \qquad(c_i\in V,\ x_i\in U).
\]
All comparisons refer to $\widehat T_c$ unless
the traces are explicitly called raw.

\begin{lemma}\label{pc:greatest}
After a purchase keeping $p$, the survivor is
chordal bipartite exactly when on every surviving
column path some surviving trace contains all
the others. In a shortest path violating this
condition the two end traces are incomparable
and all intervening traces equal their intersection,
that is,
\[
              \widehat T_{c_i}
               =\widehat T_{c_0}\cap\widehat T_{c_l}
                              \qquad (0<i<l).
\]
\end{lemma}
\begin{proof}
A hole must use $p$. On the column path left
after dropping $p$ and its two neighboring
rows of the hole, each of those rows sees
only the corresponding end column. There
is no greatest trace. Conversely take a
shortest violating path. Its proper prefix
and suffix each have greatest traces. The
prefix maximum must occur at its first
column only, since any interior maximum
would be contained in the suffix maximum.
The symmetric assertion holds at the other
end. These two maxima are incomparable.
Taking a shortcut would leave both maxima
and no greatest trace, so the path is induced.
Every intervening trace is contained in their
intersection. A row in the intersection
cannot miss an intervening column. A gap
between successive contacts of that row
would close an induced cycle of length at
least six already in $G-p$. Thus we have
equality. Choose one surviving row in each
of the two differences. They see only their
respective ends, and closing the path through
them and $p$ gives the desired hole.
\end{proof}

Include hits on all induced six-cycles, omitting
$p$. In particular any two surviving columns
incident with a surviving row of $U$ have
nested surviving traces. Otherwise their
opposite differences and the shared row close
a six-cycle through $p$.

\paragraph{Grouping the columns.}
Use a base $A_0\subseteq A$ and call $S_c=T_c\cap A_0$
the name of an internal column $c$. This groups
columns by a raw trace, independent of $X$. It
never identifies their purchase bits. For each
different name take the graph of those internal
columns against their neighbors in $U$.
Its connected components are the pieces of
this name. In a piece of name $S$, place
the following records.
\begin{enumerate}
\item At each of its own columns $c$ put
the set $T_c-S$.
\item At each of its rows $x$ put $T_e-S$
for every other column $e$ adjacent to $x$
outside the piece. This record also requires
survival of $e$.
\end{enumerate}
Empty records can be omitted. A record is
effective if its location and its indicated
column survive and at least one of its letters
survives. Its live set consists of the surviving
letters. The raw sets are fixed before purchases.
Use these two tests on the input.
\begin{enumerate}
\item At a row of $U$ two different incident
internal names must have a protected letter
or more than $k$ letters in their symmetric
difference.
\item No record of the first kind may meet
both members of an inclusion-incomparable
pair of raw records in its piece.
\end{enumerate}
With $A$ protected take $A_0=A$. The tests
are automatic and all records of the first
kind are empty.

\begin{lemma}\label{pc:disjoint}
For any purchase through $k$ keeping $p$ and
meeting the six-cycle hits, the following
conditions are equivalent.
\begin{enumerate}
\item The survivor is chordal bipartite.
\item In each surviving component of each
piece the effective records have comparable
live sets.
\item In each such component no two effective
records have disjoint raw sets.
\end{enumerate}
\end{lemma}
\begin{proof}
\step{From a component to a hole}
Two incomparable live sets in one component
have incomparable original sets. Choose a
surviving letter in each difference. Join
these two letters using the record columns
and the component. The two record columns
each miss one of the letters. No column of
the piece can see both by the second input
test. A shortest such path therefore has
length at least four, and has no internal
vertex in $A$. It closes a hole with $p$.
This gives the first implication, and the
second follows from nonemptiness.

\step{Why raw disjointness is enough}
In fact incomparable live sets in a common
component must have disjoint raw sets.
Otherwise choose a letter in the raw
intersection, even if it was bought. No
column of the piece meets it by the second
test, since a first-kind record meeting
this letter would meet both incomparable
sets. Thus both witnessing columns are
external. A shortest path between them
through the component cannot have length
at least four, since it would form a hole
with that letter in the original $G-p$.
A surviving common private row therefore
exists. The six-cycle hits make the full
surviving traces comparable, also after
removing $S$, a contradiction.

\step{From a hole to a component}
Now take a shortest violating path from
Lemma~\ref{pc:greatest} if there is a failure.
The six-cycle hits ensure a nonempty middle.
Its columns are internal. Their surviving
traces coincide, so the first input test
makes all their raw names identical. They
lie together in one surviving piece.
At either end use the record of the end
column itself if it is in this piece and
the record on its attaching row otherwise.
The two end traces contain the surviving
middle trace and hence the surviving part
of $S$. Subtracting $S$ preserves their
incomparability. We have just proved that
these effective records must be disjoint
before the purchase, contradicting the
third condition.
\end{proof}

\subsection{Which overlaps to charge}\label{pc:charge}

Discard every piece with no two nonempty
disjoint raw records. For a row $x$ in two
different remaining pieces $i,j$, choose
a neighbor $u$ of this occurrence in $i$
and a neighbor $v$ in $j$. Make the support
\begin{equation}\label{pc:four}
                       \{(x,i),(x,j),u,v\}.
\end{equation}
Let $f$ be the maximum number of disjoint
such supports. The objects of the packing are individual row
occurrences and actual columns. Row occurrences in
different pieces are distinct even when they use
one purchase bit.
In particular if $x$ occurs $r_x$ times,
at most $\lfloor r_x/2\rfloor$ packed
supports use it. One column can cover many
overlapping rows.

\begin{theorem}[Overlap at one column]\label{pc:packing}
Under the two input tests the time bound with
fixed-width decision SAT is deterministic
$2^{o(k+f)}N^{O(1)}$. One may use any supplied
cover size in place of $f$.
\end{theorem}
\begin{proof}
A greedy maximal packing gives a cover of
size at most $4f$ by its union. Use its
columns as marks and count its row occurrences
individually. At any one row at most one
other occurrence can have a neighbor outside
the marks, since otherwise~\eqref{pc:four}
would escape the cover. A column belongs to
only one piece. Apply Lemma~\ref{pc:marked}
on all these raw graphs with the offered
domain $L$. The number of counted positions
is $O(|L|+f+1)$. To exclude a disjoint pair
of effective records use the positive witnesses
of connection between their sites, survival
of the two record columns and one surviving
letter from each record. Take all such choices.
By Lemma~\ref{pc:disjoint} these bounded
clauses together with the six-cycle hits
are exact.

Use the original clauses, protection and
counter on one bit per actual name. Theorem~\ref{tu:compression} gives the lists at
the original budget even before we use the
packing. Choose the subsequent rates after
the list bound. Fixed-width SAT, interleaving
and pinning finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pc:height}]
Use the same pieces with $A_0=A$. On a
given offer mark all listed internal columns.
At a row incident to unmarked internal columns
of incomparable traces the row itself must
be bought, by the six-cycle hits. Require
this, rejecting if unavailable, and erase
its occurrences from the pieces. At any
remaining listed row the different traces
of unmarked incident columns form a chain.
Only a bounded number of pieces with such a
neighbor remain, since an occurrence belongs
to at most one piece of each name. Count
these occurrences. All other occurrences
of the listed row have only marked neighbors.
Consequently Lemma~\ref{pc:marked} now applies
with scale $O(|L|+1)$ without a packing charge.
The same verification proves the bound.
\end{proof}
\section{A small private treewidth}\label{pc:private}

Here the neighbors of $p$ need not be protected.
All the comparisons defining the levels in the
previous section could change. We will instead
use fixed graphs defined by pairs of neighbors.

\begin{proof}[Proof of Theorem~\ref{pc:width}]
First take a bipartite input with the notation
of Section~\ref{pc:one}. Put $K=G-N[p]$.
For each $a\in A$ write $N_a=N(a)\cap V$.
Take the distinct sets
\[
                         C=N_a\cap N_b
                        \qquad(a,b\in A,\ a\ne b),
\]
including the empty set if it occurs. In
$J_C$ keep just the rows of $U$ seeing all
of $C$ and the columns of $V-C$ touching
at least one such row. Use their induced
incidence. At a column $v$ of $J_C$ put a
record $N_a-C$ whenever $C\cup\{v\}\subseteq N_a$.
This record is effective on survival of
$a,v$. Use its original set even when some
of its members are bought. Forbid disjoint
effective records in one surviving component
of $J_C$.

\paragraph{Exactness on every mask.}
On a chordal bipartite survivor choose a
column of largest surviving trace in a
component carrying records. Join it to
any other column of this component.
Lemma~\ref{pc:greatest} gives a greatest
trace on the path, necessarily equal to
the chosen one. Thus the chosen column
belongs to every effective record in this
component.

Conversely a surviving hole through $p$
has two neighboring rows $a,b$ on it.
Take $C=N_a\cap N_b$ in the \emph{raw}
graph. The part between $a,b$ away from
$p$ avoids every column of $C$ by inducedness.
Each of its internal rows sees every column
of $C$. Indeed a missed row between contacts
of such a column gives a gap, closing an
induced cycle of length at least six in
the original $G-p$. This argument also
applies when the column has since been
bought. Thus the private return lies in
$J_C$. The columns at its two ends carry
the disjoint records $N_a-C,N_b-C$.

\paragraph{Counting appearances on an offer.}
Use a width-$w$ elimination order of $K$,
including its fill edges, so every vertex
has at most $w$ later neighbors and they
form a clique. One obtains such an order
by eliminating sites exclusive to a leaf
bag and completing the bag, then removing
the leaf, using~\cite{hw:bod} for a fixed-width
decomposition if needed.

For $C\ne\varnothing$ let $c$ be its earliest
column in the order.
\begin{enumerate}
\item Mark every row of $J_C$ later than $c$.
There are at most $w$, since all see $c$.
\item Call a column narrow if all its neighbors
in $J_C$ are marked. Among the other columns
mark those later than $c$. Each such column
and $c$ have an earlier common neighboring
row, so are joined in the filled graph.
There are at most $w$ such columns.
\item All other positions are ordinary. In
the empty mask take all sites as ordinary.
\end{enumerate}

A row in an ordinary position has $C$ among
the subsets of its later neighbors. For a
column $v$ in an ordinary position of a
nonempty mask, take an unmarked row $x$
seeing it. Both precede $c$. If $x$ precedes
$v$, all of $C$ are later filled neighbors
of $v$. Otherwise each member of $C$ can
be reached from $v$ in two increasing steps
through $x$. There are at most $w+w^2$
positions accessible in one or two such steps.
Since we took distinct masks, the number of
ordinary occurrences per row is at most $1+2^w$
and per column at most $1+2^{w+w^2}$. The extra
one allows for the empty mask. This count ignores
how many different pairs generate a given mask.

In any simple path at most $2w$ positions
are marked. At most $w+1$ are narrow columns
because each narrow column except possibly the last
uses a different marked row immediately after it. Split a possible
path at these at most $3w+1$ sites. On the
disjoint union of the ordinary pieces use
the lookup of Lemma~\ref{pc:marked} with
all eligible occurrences counted. It costs
$O_\epsilon(|L|+1)$ bits by the occurrence
bound. Each remaining segment is an ordinary
connection between specified endpoints.
Enumerate choices of the exceptional sites
in their path order and their incident
edges, checking their actual survival.
Allow direct edges or empty end segments
where appropriate. Concatenation suffices
because a walk certifies a connection.
Thus every test in every $J_C$ has positive
witnesses of bounded width on the common
bits. The exponent of the enumeration depends
only on $w$. Add the two activations and
forbid each connection between disjoint records.

\paragraph{When $G$ itself need not be bipartite.}
Fix a bipartition of $G-p$. Use $A=N(p)$
and the same private graph $K$. For each
of the two shores of $A$ separately, omit
the other shore of $A$ and apply the construction
above. Additionally hit every edge inside $A$
and forbid a surviving component of $K$ from
touching surviving members of $A$ on opposite
shores. The latter uses just one more ordinary
lookup with the two contacts specified.
These requirements are necessary. They also
guarantee that no component of the surviving
$G-p$ contains neighbors of $p$ on opposite
shores. Otherwise follow a path between
them and take consecutive visits to $A$
at a change of shore. This gives either
a surviving edge or a prohibited contact
through $K$. We can therefore flip entire
components to extend the bipartition to $p$.
A remaining hole has both flanks on a
single original shore and is excluded by
the test for that shore.

Apply the shared counter and the original
constraints to the same bits on $L$.
Theorem~\ref{tu:compression}, the fixed-width
calculation of Theorem~\ref{hyp:sat} and
rate composition prove the assertion.
In this proof the width bound was used
only for counting the occurrences needed
to \emph{check} a given offer. In particular
there was no bound on the number of
buyable neighbors of a protected component
of $K$.
\end{proof}

For a bipartite input, bounded degree on the
rows of $U$ alone suffices for bounded private
treewidth. Use a join tree on those rows.
A bag holds the row and all its neighboring
private columns. Each private column occurs
on a connected subtree. Add singleton bags
for isolated columns. There is no bound needed
on the column degrees.
\section{If the order on one shore is given}
\label{pc:ordered}

For background on permuting two orders to avoid
small matrices see Deineko, Rudolf and
Woeginger~\cite{diag:DRW}. Here one order is given.
A matrix admitting some compatible orders need
not admit a compatible column order for every
row order. We show that for \emph{every} choice of
forbidden binary two-by-two patterns a fixed row
order gives a bounded obstruction theorem. The
bound of seven positions is tight.

Forbid any collection $\mathcal M$ of the $16$
binary two-by-two matrices. Distinct rows and
columns of a submatrix need not be consecutive.
When rows are deleted use the restriction of
the supplied order. The column order may be
chosen freely after the purchases.

\begin{theorem}[Seven positions suffice]\label{pc:seven}
For every one of the $65\,536$ choices of $\mathcal M$,
if no column order avoids $\mathcal M$, there is a
submatrix with the same property on at most seven
positions in total, counting rows plus columns.
At most four of either kind are needed. The bound
seven cannot be lowered.
\end{theorem}

\begin{proof}
On the columns draw an arc $x\to y$ if some two
rows in their given order give a forbidden pattern
on columns $x,y$ in that order. A permissible order
must put $y$ before $x$ for every arc. Conversely
any reverse topological order works. Thus the only
obstruction is a directed cycle.

Choose a shortest directed cycle. A two-cycle needs
at most four rows, by taking one pair per arc.
Otherwise the entire digraph has no opposite arcs
and the cycle has no chord, since a chord in either
direction would shorten it. Delete from the forbidden
family each pattern whose column exchange is also
forbidden, including the patterns fixed by that
exchange. None can occur, since it would give a
two-cycle. Encode the pattern with rows $ab,cd$ by
$8a+4b+2c+d$. In the remaining family $T$ there
is at most one member of each of
\[
 (1,2),\ (4,8),\ (5,10),\ (6,9),\ (7,11),\ (13,14).
\]
Thus there are $3^6=729$ families to consider.

\step{A finite calculation on at most five columns}
For a word $w$ of binary rows of length $m$ let
$A_T(w)$ be the arc set just defined. For a target
arc set $E$, call a word minimal if $A_T(w)=E$
and deleting any one row changes this equality.
Write $C_m$ for the directed cycle in order
$1,\ldots,m,1$ and $P_m$ for the directed path in
order $1,\ldots,m$, in each case with no other arcs.
The following table counts pairs $(T,w)$ with
$w$ minimal for the indicated target. A word is
counted in its given order, with no symmetry quotient.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 &\multicolumn{5}{c}{Number of rows in $w$}&
 Families with\\
Target &2&3&4&5&$\ge6$&a word\\
\midrule
$C_3$ &648&252&36&0&0&250\\
$C_4$ &24&96&0&0&0&30\\
$C_5$ &0&0&0&0&0&0\\
$P_5$ &0&0&4&8&0&12\\
\bottomrule
\end{tabular}
\end{center}
The twelve families in the last row are exactly
the images of $\{1\}$ and $\{1,8\}$ under reversing
row order, complementing all bits and exchanging
the two columns of every forbidden pattern.

Here is a complete recurrence for the table and
the last list, requiring only sets of ordered pairs.
For each $T,E$ start with the empty word. At a
word $w$ write $w-i$ for removal of row position
$i$, and $wr$ for appending a row $r$.
\begin{enumerate}
\item Return if $A_T(w)\nsubseteq E$ or if some
$A_T(w-i)=E$. If $A_T(w)=E$, count this $T,w$
and return.
\item Return at $|w|=2|E|$. Otherwise form
\[
            B=\{r\in\{0,1\}^m:A_T(wr)\subseteq E\}.
\]
\item If for some $i$ we have $A_T(w-i)=A_T(w)$
and $A_T((w-i)r)=A_T(wr)$ for every $r\in B$,
return. Otherwise visit $wr$ for each $r\in B$.
\end{enumerate}
For an incremental implementation, the only new
arcs when appending $r$ are
\[
 \bigcup_{u\text{ a row of }w}
       \{(i,j):i\ne j,\ 8u_i+4u_j+2r_i+r_j\in T\}.
\]
As a check, the counts of visits that either count
a word or reach the recursive loop in step~3 are
$9\,597$, $8\,005$, $17\,389$ and $11\,397$ in
table order. These include visits with $B$ empty
if they pass the stated tests.

For correctness, a minimal word uses at most two
rows per required arc, since taking one witnessing
pair for each arc already suffices. An extra arc
cannot disappear by appending rows. For the last
pruning rule, every subsequent row of a valid
extension lies individually in $B$. An arc using
the redundant position $i$ is already present
without it or has a witness not using it when
the same later row is appended. Pairs of future
rows are unaffected. Hence $i$ can never become
indispensable in an extension. This proves the
recurrence.

\step{Why five columns settle all lengths}
The first two rows of the table give at most four
rows for a triangle and at most three for a
four-cycle. A five-cycle is impossible. A shortest
cycle of length at least six induces $P_5$ on any
five consecutive vertices. Restricting to those
columns and then minimizing its rows puts $T$
in the last line of the table. The three symmetries
there preserve acyclicity, since column exchange
in the pattern set reverses all arcs. It remains
to check the two representatives.

For $T=\{1\}$, an arc $x\to y$ has a common zero
row followed by a difference $01$. The last
difference must be $01$, since $10$ there would
give a reverse arc using the same common zero.
Thus every arc strictly increases the lexicographic
order read from the last row. For $T=\{1,8\}$
write $X,Y$ for the sets of zero positions in $x,y$.
An arc $x\to y$ requires a common zero and a
difference. Absence of the reverse arc gives
\[
  Y-X\ \text{entirely before}\ X\cap Y,\qquad
  X-Y\ \text{entirely after}\ X\cap Y .
\]
It follows that $\min X+\max X>\min Y+\max Y$.
Both representatives therefore exclude the proposed
cycle.

\step{Sharpness}
Forbid patterns $1,14$ and use the three rows
\[
                   1100,\qquad 1001,\qquad 0011.
\]
The arcs are exactly $1\to2\to3\to4\to1$.
Removing a column breaks the cycle. Removing a
row leaves at most two of these arcs. Thus all
seven positions are necessary.
\end{proof}

\begin{corollary}[Fixed row orders]\label{pc:all}
Allow any number of binary matrices, each with its
own supplied row order and forbidden family. Each
position has a single name. One purchase deletes
all occurrences of its name, possibly on either
shore of several matrices. Allow
positive integer prices, protection and additional
positive hits of fixed width $b$. For
$w=\max(7,b)$ there is a deterministic polynomial
kernel retaining at most $w(k+1)^w$ row and column
positions in total, with no budget increase.
Deterministic decision, optimization through the
cap and recovery take $\rateK$ time using only
fixed-width decision SAT for numerical evaluation.
\end{corollary}
\begin{proof}
Enumerate all submatrices of at most seven positions
and test all their column orders. Each failure
requires a purchase among the names of its positions,
removing duplicates and protected choices.
These positive hits are sufficient by
Theorem~\ref{pc:seven}, since the row order restricts.
Use Lemma~\ref{S:lem:positive} for linear lists.
The purchase bits, the hits and a counter give
fixed-width SAT. For integer prices one may first
use the unit-copy translation of Section~\ref{wp:prices},
expanding each hit by all choices of a copy per
name. Restore partial groups and recover the column
orders by reverse topological sorting.

For the kernel saturate all the rows together as
in~\eqref{trace:hitter}. Keep the original witnesses
of the retained matrix hits and the retained
explicit positive hits. In each matrix take the
restriction to the union of its retained witness
positions and discard empty matrices. A feasible
purchase still works by restriction. Conversely
any passing purchase hits all retained rows, hence
every row through the cap, including in the original
matrices. There are at most $(k+1)^w$ retained
rows. An empty required hit certifies failure.
Cap prices at $k+1$ and renumber the remaining names.
The argument also works for a single matrix with
distinct names and no extra constraints.
\end{proof}

\subsection{When lexicographic sorting suffices}\label{pc:priorities}
The preceding proof finds an order by a graph
search. For a smaller subfamily it suffices to
sort the columns once. A priority
sorts columns lexicographically, scanning the
rows from the top or bottom, preferring zero
or one at the first difference. Identical
columns can be tied in any fixed way.

\begin{lemma}[Testing a priority]\label{pc:finite}
A fixed priority gives a permissible column
order whenever one exists if and only if it
does so for every matrix of two columns and
two or three ordered rows. If the test passes,
every failure has a witness on at most three
rows and two columns admitting neither column
order.
\end{lemma}
\begin{proof}
If the priority fails, keep the two columns
and two rows witnessing the forbidden pattern.
If the columns differ, also keep their decisive
comparison row. Their order under the priority
is unchanged. If identical, exchanging them
makes no difference. By the finite test the
restricted instance can have no allowed order.
Conversely every permissible order restricts
to a permissible order on every submatrix.
\end{proof}

\begin{corollary}\label{pc:masks}
For $26\,336$ of the $65\,536$ masks some
priority passes for a supplied row order.
Allowing the supplied shore to be chosen
for each mask gives $37\,792$ masks.
In these cases the matrix hits can be restricted
to width five, counting both shores.
\end{corollary}
\begin{proof}
Here is a reproducible enumeration for the
counts. Encode a row on the ordered pair by
$2a+b$ for its two entries. Enumerate all
$4^2+4^3=80$ words $w$ of lengths two and
three on these four letters. For a priority
exchange the two columns if necessary to
put them in the indicated order. Let
$\bar w$ be the word with the columns
exchanged, and put
\[
                    A(w)=\{4w_i+w_j:i<j\}.
\]
For each subset of $\{0,\ldots,15\}$ discard
it for this priority if some word has
$\mathcal M\cap A(w)\ne\varnothing$ and
$\mathcal M\cap A(\bar w)=\varnothing$.
The enumeration gives the following distribution.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Number of priorities passing & 0 & 1 & 2 & 3 & 4\\
Number of masks & $39\,200$ & $15\,424$ & $9\,888$ & 0 & $1\,024$\\
\bottomrule
\end{tabular}
\end{center}
Each priority passes on $9\,824$ masks. Take
the union of the passing masks and their
transposes for the second count. To transpose
a pattern exchange its two middle binary
digits. These counts concern the four
priorities only.

Use a positive purchase clause for every
small obstruction in Lemma~\ref{pc:finite}.
One may also couple purchases by giving
positions a common name, taking each name
only once in a clause. The reduction is exact.
The smaller witness bound gives the claimed
width and the corresponding reduction of
Corollary~\ref{pc:all}.
\end{proof}

For the matrix with successive rows $11,10$
as the sole prohibition, the reverse scan
with zero first works. Indeed, if a pair in
the priority order exhibited $11,10$, its
last differing row would have to be $01$,
following the $10$. Thus both orders fail.
Equivalently at each row the incident columns
must have nested traces on the remaining
suffix. The three-row example $11,10,01$
fails in the displayed row order, but moving
$11$ last removes the difficulty. Thus
Lemma~\ref{pc:finite} alone does not provide
the unknown elimination order for the
unrestricted incidence problem.
\section{Common regions in different cut tests}
\label{pc:ports}

We finish with a branching algorithm for many
layers. It requires no fast numerical subroutine. A request asks to separate
two public terminals in one specified layer of
an undirected graph. A layer may omit public
sites. Each name denotes one site. Paying for an
eligible name removes that site in every layer. A missing endpoint makes
the separation true. We also allow a bounded
number of extra public names per request, any
one of whose purchases satisfies that request,
and bounded positive clauses on public purchases.
Prices are positive integers. Names may be protected.

Suppose the private sites are partitioned into
regions with no edges between regions. A region
is present in its entirety or absent in each
layer. Its internal graph and all incidences
to public sites present with it are fixed
wherever it occurs. It touches at most $b$
distinct public sites, called its ports.
Here $b$ is fixed. Public edges can vary.
A sufficient way to obtain such regions is
to make public every terminal and guard and
the endpoints of any edge that varies where
both its ends are present. Cover the edges
between sites having different layer memberships
by public ends. Take components of the remaining
union graph and promote any with too many ports.

\begin{lemma}\label{pc:menus}
For one region and at most $b$ ports there is
a menu of at most $1+2^{\binom b2}$ actual
purchases. For every private deletion through the cap there
is a menu entry of no greater price preserving
all separations between pairs of ports by
paths with interior wholly in this region.
For these prices the menu through budget $k$
can be found in $C_b^kN^{O_b(1)}$ time,
allowing protection.
\end{lemma}
\begin{proof}
Use only nonempty private interiors for the
tests. For each set $B$ of prohibited port pairs
find a cheapest through-budget purchase
ensuring that no surviving private component
touches both members of any such pair.
A component is valid precisely if all its
contacts fit inside one maximal clique of
the graph of allowed pairs on the ports.
Use these at most $2^b$ cliques as labels, with
the empty label available for no ports. At each
site $x$ forbid every label omitting a port
adjacent to $x$. This gives exactly
\[
 \exists \text{ common label on component }C
   \quad\Longleftrightarrow\quad
      \binom{N(C)\cap\{\text{ports}\}}2\cap B=\emptyset .
\]
Store the resulting purchase and its actual
set of connected pairs. Include the empty
purchase. For a given comparator prohibit
every pair it disconnects. The selected
minimum may disconnect further pairs,
which is safe in every layer. We need only
comparators through the cap when constructing
the truncated menu.

For each choice of $B$ apply Theorem~\ref{lv:ordinary}
with a single fixed rate on the private graph. Enumerate
all subsets of each linear list, respecting the actual
prices and protection. Evaluate the contact condition
by component searches. This costs $2^{O_b(k+1)}N^{O(1)}$
and finds a minimum through the cap by the list
guarantee. No fast numerical subroutine is needed.

\end{proof}

\paragraph{The size of the current witness.}
On a layer keep the actual public edges.
For each present region add an edge for
each strict port pair it still connects.
Use just present, surviving ports. Do not
complete the transitive closure of the
region's pairs before removing absent ports.
A missing port cannot serve as a junction.
Paths in this graph correspond exactly to
connections in the actual layer, by expanding
or projecting each private passage.

Initially give each region its empty purchase.
After a decision in that region commit to
its whole menu entry. At a violation of a
request take a public path and name one
actual provider of each transition on it.
Prefer a public edge or a committed provider
whenever available. Expose the remaining
eligible public names on the path and in
the request's guards, and the distinct
uncommitted regions used as providers.
One can select a witness by shortest paths,
charging one per eligible site and one per
transition with an uncommitted provider.
We only need an upper bound on the number
of exposed names and regions in the selected
witnesses. For a violated positive clause
expose its eligible names.

\begin{theorem}[A bounded exposed frontier]\label{pc:frontier}
Let $w$ bound the number of distinct eligible
public names and uncommitted provider regions
exposed by the chosen witness at every node.
Then
minimum cost through $k$ and recovery take
\[
                          [C_b(1+w)]^k N^{O_b(1)}
\]
time. The constant can also depend on the
fixed clause and guard widths. One can use
a given cutoff by declining any trial that
exceeds it, with the guarantee applying when
the stated bound holds throughout.
\end{theorem}
\begin{proof}
Buy an exposed public name or commit one
of the exposed regions to an affordable menu
entry which destroys a selected transition
there. Every action costs at least one.
A comparator expressed by the menu lemma
must destroy that actual walk if it buys
none of the exposed public sites or guards.
For this comparison replace every private purchase
of an optimum by a dominating menu choice at the
outset. Removing additional transitions cannot create
a forbidden path, and the private regions are disjoint.
A committed region already agrees with the
branch comparator. Thus some action is
consistent with it. When no action is
possible the witness cannot be destroyed.
There are at most $(1+w)(1+2^{\binom b2})$
actions and depth at most $k$. Compute the
menus once and keep a cheapest successful
branch.
\end{proof}

\closingpiece{321pt}

\paragraph{Applying the bound to chordal bipartite deletion.}
In vertex insertion take the preceding repair
and the next vertex as a modulator. Guess the
purchases on the modulator and protect the
other members. Fix an order on those remaining
marks. For each mark $r$ temporarily omit
all earlier marks. For each pair of distinct
neighbors $a,b$ of $r$ in this graph require
a hit on $a,b$ if adjacent. Otherwise keep
$a,b$ and remove $r$, the rest of its
neighbors and all common neighbors of $a,b$.
Require separation of $a,b$ in this layer.
A surviving shortest return has at least
three edges and gives an induced cycle
through $r$ of length at least five.
Conversely a surviving triangle or induced
cycle of length at least five has an earliest
mark, since the private graph is chordal
bipartite. It violates its corresponding
test. This argument includes odd obstructions
and does not require a bipartite input.

All these tests are on induced layers.
Apply the region decomposition and the
theorem. Take the maximum frontier over
the trials actually used. The factor
$2^{k+1}$ per insertion changes only the
constant in the base. Recover an actual
solution on each prefix, so these factors
do not multiply across prefixes. With a
positive side clause impose it only on
prefixes containing its entire support.
No universal bound on this frontier is
asserted. For instance when $w=O(\log(n+2))$
the argument gives a logarithmic base, while
the unrestricted algorithm of
Section~\ref{tu:assemble} uses different
structure.

%% file: part06.tex
\articlegroup{E}{Additional constraints on paths, cycles and orders}
\unit{transport}{Terminal paths, short lists and compatibility of bounded rank}
\section{From prescribed colors to a small terminal set}
\label{pts:setup}

For the coloring requests in Section~\ref{ov:network}, separating
opposite colors was enough. We now also have to preserve
connections. How can we locate candidates without first
selecting a path for every required connection? First we prove a statement
about requirements at individual vertices. In
Section~\ref{module:O13} a short segment of a path will give rise
to these requirements.

A point request at $v$ prescribes a color at $v$ if $v$ survives.
All surviving edges require equal colors. Different requests may use
an unbounded number of colors and may refer to the same vertex.
There is no restriction on the lengths of induced cycles.
For instance, a color can be
the identifier of a component whose terminal connections must be kept.

\paragraph{Controls.}
A list of $m$ unknown rational numbers can activate requests.
Each activation is the nonvanishing of a given bounded-degree
polynomial. A color is a ratio of two such polynomials with nonzero
denominator whenever the request is active. We may add nonvanishing
of that denominator to the guard. Inequality of two active colors
is tested by cross multiplication. The input specifies all the
polynomials. We assume a known polynomial bit bound on the rational
values needed as witnesses. Only the coverage proof uses them.
For the path application the identifiers and charges can be integers
of polynomial magnitude. More generally we can encode survival of
a bounded set relative to a hidden deletion $X$ by evaluating
\begin{equation}\label{pts:roots}
                 g_X(y)=\prod_{x\in X}(y-\mathrm{id}(x))
\end{equation}
at its distinct integer vertex names. Although the polynomial in
$y$ can have degree $k$, each evaluation is linear in the $k+1$
hidden coefficients. These coefficients have polynomial bit length.

\begin{theorem}[Point requests]\label{pts:main}
Let $F$ be any undirected graph with positive integer
vertex prices and a budget $k$. Allow protected vertices
and point requests as above. There may also be positive
clauses of bounded width on the purchases, each with a
polynomial activation of the same kind. Fix a set $B$
of observations and put $t=k+m+|B|+2$.

At every fixed rate in $t$ one can construct deterministic
linear lists of original sites. For every control setting,
compatible purchase $X$ through the budget and corresponding
coloring $\sigma$, one list contains a compatible purchase
$Y$ and the survivor admits a coloring $\tau$ with
\[
        c(Y)\le c(X),\qquad
        Y\cap B=X\cap B,\qquad
        \tau|_{B\setminus X}=\sigma|_{B\setminus X}.
\]
Here $c$ denotes the sum of the prices. The construction
uses Theorem~\ref{mv:lists} for simultaneous partition
queries and needs no numerical solver.
\end{theorem}

Theorem~\ref{col:panel} provides the first set of names
on arbitrary graphs. We give also the following metric
variant. When large induced cycles are absent it applies
to \emph{any} publicly tested incompatible pair, without
requiring that compatibility be an equivalence relation.
In particular it applies to incomparable word suffixes
in Section~\ref{chain:full}.

\subsection{A filter for path packings}\label{pts:filter}
\begin{lemma}[Lengths for active paths]\label{pts:lengths}
For every fixed rate in $t$, one can produce a family of
nonnegative vertex lengths of sum $O_\epsilon(t)$ each. For every
control setting admitting a compatible $X$, some member of the
family gives length at least one to every path joining two
active requests of different colors. Path length here includes
the vertices of both ends. A one-vertex path is allowed.
The same conclusion holds for any polynomially activated
list of incompatible pairs, provided every corresponding
path meets the reference purchase.
\end{lemma}
\begin{proof}
Make one item for each pair of requests. Its activation polynomial
$f_i$ tests that both requests are active and have different colors.
Apply Lemma~\ref{filt:paths} using the original vertex names,
with the endpoints charged. If both requests are at $v$, the
single arc through $v$ represents the one-vertex path. Every
active path meets $X$, since otherwise the two colors would
be prescribed in the same surviving component. This supplies
the required hitter and proves the length bound.

\end{proof}

For the component arguments that use bounded chordality
we also use the band construction of
Lemma~\ref{pts:bands}. It bounds distances in the graph
before the band boundaries are removed.

\subsection{Concentrating the requests on named vertices}
\begin{proof}[Proof of Theorem~\ref{pts:main}]

\step{Fix the observed states in the analysis}
Fix a setting, a reference $X$ and its coloring. We may
use polynomial-bit colors. On a component with a request
this follows from the formula for its color. Other
distinct colors needed at the observations may be
renamed to distinct small integers not used by any
active request and renamed back at the end.

Offer a minimal subset $D\subseteq X$ hitting all
active positive clauses, using the guarded hitting
calculation of Section~\ref{multi:defaults}. The number
of purchases is at most $k$. Observe the entire offer
in addition to $B$ and include it and $B$ on every
final list. Remove all these vertices temporarily.
Use two hidden scalars per removed site, one for its
status and one for its surviving color. Transmit the
color of each surviving observation to all its remaining
neighbors by point requests. Conditions within the
observations already hold at the fixed values. Their
purchases remain charged exactly once and all active
positive clauses have a reserved hit there.

\step{Unit copies}
For each remaining vertex of price $c$ use a clique of
$\min\{c,k+1\}$ identical copies with all original
requests at each copy and complete joins for edges.
Use $k+1$ copies for protection. Any partly bought
clique can be restored at its surviving color.
Fully bought cliques project to original purchases
of the same cost. At the end project each offered
site to its original name. The extra polynomial in
$k+1$ is absorbed at a smaller fixed rate for binary
prices. Only the point-request problem uses these
copies. There is no assumption that copying a vertex
preserves a different graph property.

\step{Agree outside a linear set}
Write $F$ for the resulting all-deletable graph and
$X$ for the remaining reference purchase in it.
Apply Theorem~\ref{col:panel} in the prescribed-label
model with singleton supports. On a covering choice
we obtain $P$ of size $O_\epsilon(t)$ such that all
active requests in each component of $F-P$ have the
same color, even at vertices of $X$. We will keep
$P$ as names in a later cut problem. Its sites are
still eligible for purchase.

\paragraph{One cut for all remaining components.}
For each component $C$ of $F-P$ with any active request let $d_C$
be its common requested color. With $\sigma$ denoting the old
coloring, define
\[
 \begin{aligned}
 S_C&=\{v\in C:\exists u\in N(v)\cap(P-X),\
                                   \sigma(u)\ne d_C\},\\
 T_C&=\{v\in C:\text{there is an active request at }v\}.
 \end{aligned}
\] Use $S_C$ as starts and $T_C$ as targets, including
vertices already in $X$. The old set $X\cap C$ separates the starts from the targets,
even when a site is both. A component with no active request
needs no start or target.

This is one polynomially activated cut problem on the disjoint union
of the $C$. Introduce one hidden status and one old color per member
of $P$. A color without a request may be chosen from the input
colors or assigned a common dummy value. To activate a start, use a
separate port for each incident surviving vertex of $P$ and each
active request witnessing the color difference in $C$. This avoids
one unknown per component. All guards have bounded degree and
the total number of controls is $O_\epsilon(t)$. By
Theorem~\ref{val:main} there are linear lists, one containing a
minimum separator $W=\bigcup_C W_C$ for this simultaneous query.
In this application any minimum separator suffices.

\paragraph{Changing the deletion.}
In a component $C$ with a requested color, let
$R_C$ be the set reached from the starts after
removing $W_C$ and $Q_C=C\setminus(R_C\cup W_C)$.
Since
\[
        \sum_C |W_C|=\sum_C \min\{|Z|:Z\text{ separates }S_C,T_C\}
                     \le \sum_C|X\cap C|,
\]
we have a minimum in each component. Use Lemma~\ref{col:restore} with $d=d_C$.
Indeed every vertex of $Q_C$ permits $d_C$ even
after the surviving members of $P$ transmit their
old colors. A neighbor of a contrary member of $P$
would be a start. Restore $Q_C$ and keep on $W_C$
only the old survivors of color $d_C$. The price
does not increase. The states on $P$ and inside
components without requests are unchanged.

\paragraph{One terminal query.}
Use as named vertices $P$ and the entire list containing $W$.
On the successful branch predelete precisely the named vertices
deleted in the preceding coloring and partition the remaining
names by their colors. These are choices made in the proof only.
By the simultaneous named-vertex assertion in
Theorem~\ref{mv:lists}(2), a linear list contains an optimum for
this query. Additional named deletions are permitted.
Its cost is at most $|X|$. These names are different
from the original observations, which were removed
before making copies.

Assign to a surviving component meeting $P$ the common color of its
surviving panel names. A component missing $P$ lies inside one
$C$ and may take $d_C$ if defined. Suppose an active internal
request is joined to a differently colored panel vertex. On the
path to its first panel encounter there is a target-to-start
path in $C$. This meets $W_C$, where the surviving named vertex
has prescribed color $d_C$. It could not have been joined to the
panel vertex of another prescribed color. Requests on $P$
itself were correct before the last call. Undo partial
purchases in the copy classes and put back the original
observations in their prescribed states. The transmitted
requests give agreement across this boundary. This
preserves the observations and their reserved hits.

There are constantly many successive list constructions. Choose
each later rate after fixing the linear factor obtained from all
earlier ones. The time bound at the original scale follows.
\end{proof}

\subsection{A single set for all point requests}\label{pts:one}

The hidden labels in the preceding proof can take
many different numerical values. For preprocessing
it is important that testing the inequality of labels
uses only bounded degree. We never have to enumerate
the possible values of a label.

\begin{theorem}[Simultaneous point requests]\label{pts:quasi}
Under the assumptions of Theorem~\ref{pts:main}, one
can select a single set of
$(t+2)^{O(\log(t+2))}$ original vertices with the
same guarantee for every setting, reference purchase
and observed coloring. The running time is deterministic
polynomial in the input length.
\end{theorem}
\begin{proof}
Return the entire vertex set if $k$ exceeds the input
length. Otherwise the unit-copy construction is
polynomial. For the active positive rows take the
one polynomial offer in Lemma~\ref{S:lem:basis} at
level one, using the root polynomial for a minimal
subhitter as in Section~\ref{multi:defaults}. Keep
the given observations and this whole offer.
The additional controls for their statuses and colors
are polynomial in $t$.

Use Corollary~\ref{col:single} for the prescribed-label
problem. After fixing this single panel, the guards
of the simultaneous cut still have bounded degree
in polynomially many controls. The first part of
Theorem~\ref{val:main} gives one polynomial set
containing a suitable minimum cut for each setting.
The panel and the cut offer together have at most
$t^{O(1)}$ sites. For the one remaining partition
query use Lemma~\ref{multi:initial}. Its size bound
becomes $(t+2)^{O(\log(t+2))}$. Include the observations
set aside initially and project back to original
names as in Theorem~\ref{pts:main}. The choices of
hidden colors, predeletions and partitions can vary
with the reference throughout this argument.
\end{proof}
\section{Recovering terminal classes from charges}\label{module:O13}

\begin{prooftext}{O13}

\bstep{O13}{1}{The three surviving graphs}

Fix $h\ge3$. Let $J$ be an undirected graph with no induced cycle
longer than $h$. A terminal record specifies which vertices of
$T$ survive and the partition of the surviving terminals into
connected components. Vertices have positive integer prices and we may
protect any of them against deletion.
Allow positive clauses of bounded width with polynomial activation
on $m$ common controls as in Section~\ref{pts:setup}. An additional
set $B$ of vertices has individually observed deletion bits.

\begin{theorem}[Preserving terminal paths]\label{old:charge}
Put $p=k+|T|+|B|+m+16$. For every fixed $\epsilon>0$ there is a
deterministic construction of lists of $O_\epsilon(p)$ vertices in
$O_\epsilon(2^{\epsilon p}N^c)$ total time. For each setting of the
controls and each deletion $X$ of price at most $k$ satisfying the
active clauses and protections, one list contains a deletion $Y$
of no greater cost satisfying the same constraints, with
$X\cap B=Y\cap B$. The terminal record is identical on the three
graphs
\begin{equation}\label{old:three}
                   J-X,\qquad J-(X\cup Y),\qquad J-Y .
\end{equation}
Moreover, every induced path in $J-X$ between distinct surviving
terminals is present in $J-(X\cup Y)$. The exponent $c$ is independent
of $\epsilon$.
\end{theorem}

The path conclusion concerns paths in the old survivor. It is stronger
than equality of the partitions on $J-X$ and $J-Y$. The middle graph
is needed because later we use a path both to read the old solution
and to certify a property of its replacement.

\step{Proof plan}
We construct the requests in the next two steps. There
will be one label per old terminal class, and each
request will ask for one of these labels at a specified
site. All the instructions can be constructed without
a guess of the partition.

\bstep{O13}{2}{A short segment of an induced path}

Use a site set $I$ consisting of at most $h-2$ vertices inducing a nonempty connected subgraph. The closed neighborhood $N[I]$ includes $I$ itself.

\begin{lemma}[Short segments on an induced path]\label{old:segment}
Let $P$ be an induced path with endpoints $s,t$.
Let $I$ consist of any $\min\{h-2,|V(P)|\}$ consecutive
vertices of $P$. Either $N[I]$ contains an endpoint or
$s,t$ lie in different components of $J-N[I]$.
In particular every vertex of $P$ lies in such a segment.

\end{lemma}
\begin{proof}
If the segment is all of $P$ the assertion holds.
Otherwise suppose its closed neighborhood misses both
ends. Let $x,y$ immediately precede and follow $I$
on $P$. An $s$--$t$ path avoiding $N[I]$, together
with the two end portions of $P$, gives an $x$--$y$
walk with interior anticomplete to $I$. Take a
shortest path of this kind. It has length at least
two since $x,y$ are nonadjacent. Closing it by the
subpath through $I$ gives an induced cycle of length
at least $2+(h-1)>h$, a contradiction.

\end{proof}

For chordality one vertex suffices, and for bipartite
chordality one edge or a single vertex suffices. This
is the only use of bounded chordality. Theorem~\ref{old:charge}
also holds with any fixed local size bound in place of
$h-2$ if the indicated closed-neighborhood property holds
for every induced path with the relevant terminal ends.
The pricing step uses Theorem~\ref{pts:main} on arbitrary
graphs.

\bstep{O13}{3}{Reading one class without testing equality of unknown names}

Keep the old decisions on $B$ and on the terminals.
Use a hidden bit for each terminal status and two
scalars $\lambda_v,c_v$ per terminal. For a held
terminal $\lambda_v$ identifies its class in $J-X$.
Use distinct positive integers for different classes.
For each such class $K$ select one $r_K\in K$ in the
analysis. Give its members charges
\[
             c_v=\begin{cases}
                  1-|K| & v=r_K,\\
                  1     & v\in K-\{r_K\}.
                 \end{cases}
\]
A whole class sums to zero, and no nonempty proper
subset does. A bought terminal has charge zero and
an arbitrary identifier. For $A\subseteq T$ put
\[
        c(A)=\sum_{v\in A}c_v,\qquad
        d(A)=\sum_{v\in A}c_v\lambda_v .
\]

Enumerate all nonempty connected sets $I$ of size
at most $h-2$. Call $I$ live if
$\prod_{x\in I}g_X(\mathrm{id}(x))\ne0$, with
$g_X$ from~\eqref{pts:roots}. This is a bounded-degree
test in the coefficients since $|X|\le k$. At each
live $I$ use the following instructions.
\begin{enumerate}
\item Take $\lambda_v$ for every held terminal
$v\in N[I]$.
\item For every component $C$ of $J-N[I]$ put
$A=V(C)\cap T$. If $c(A)\ne0$ take $d(A)/c(A)$.
\end{enumerate}
All sets $C,A$ are computed before purchases. Only
the charges, labels and guards refer to the old solution.

\begin{lemma}[Identifying the component]\label{old:instruction}
Every instruction at a live $I$ gives the identifier
of the old component containing $I$. Every vertex of
every induced path in $J-X$ between distinct held
terminals belongs to a live $I$ receiving an instruction.
\end{lemma}
\begin{proof}
For the second kind of instruction, any terminal
class meeting both $A$ and $T-A$ has an old connecting
path meeting $N[I]$. Since $I$ is connected and held,
such a class belongs to the component of $I$. Thus
at most one class $K$ is split. Whole classes contribute
zero to both sums, as do bought terminals. If there
is a split then
\[
        c(A)=c(A\cap K)\ne0,\qquad
        d(A)=\lambda_{r_K}c(A).
\]
This proves correctness. The first kind uses direct
contact with $I$.

An induced path of $J-X$ is induced in $J$. For
each of its sites take a segment $I$ as in
Lemma~\ref{old:segment}. It is live. Either one
terminal lies in $N[I]$ or the two terminals are
in different components of $J-N[I]$. In the latter
case the component containing one of them splits
their class and gives an instruction.
\end{proof}

Compare two active ratios by testing
$dc'-d'c\ne0$ for disagreement. A denominator
is used only under its nonzero guard. No equality
test on unknown identifiers is needed.

\bstep{O13}{4}{The price is on the original graph}

\begin{proof}[Proof of Theorem~\ref{old:charge}]
Put each instruction at $I$ on every vertex of $N[I]$
as a point request. In addition give each held terminal
its own label. Freeze the instruction activations at
the reference, so the presence of the entire set $I$
is tested on $X$. A point request then applies at its
own site if that site survives the new purchase.
This distinction allows us to restore the path.

Use the guarded hitting argument of
Section~\ref{multi:defaults} for a minimal subset of
$X$ meeting the active positive clauses. Include the
entire offer for this subset in the observations,
together with $B$ and the terminal statuses. These
are linearly many observations. The prescribed
labels are consistent at $X$ by
Lemma~\ref{old:instruction}. Apply Theorem~\ref{pts:main}
at this scale to get a covering list containing
a compatible purchase $Y_0$ of price at most that
of $X$, preserving the observations.

Let $Z$ be the union of the instructed sets $I$
and all held terminals. A held terminal itself
gives the singleton instruction on its closed
neighborhood. Put
\[
                            Y=Y_0-Z .
\]
Every member of $Z$ survived $X$, so restoring
these sites changes no observed purchase and loses
no reserved hit. Assign to each restored site
its old component identifier. Two adjacent restored
sites agree by the old solution. Every neighboring
survivor of $Y_0$ has that same identifier because
the point requests applied throughout $N[I]$.
All requests at restored sites were already satisfied
there by the old solution. This proves compatibility
without any further purchase.

Distinct terminal classes cannot merge by their
different identifiers. Every old induced path
between held terminals is contained in $Z$, so each
class stays connected even in the middle graph
of~\eqref{old:three}. This proves the path and
partition assertions. The number of successive
rate choices is constant and all enumerations
have input exponent depending only on the fixed
arity bounds and $h$.
\end{proof}

\begin{corollary}[A prescribed partition]\label{old:given}
If the terminals are protected and their partition
is given, one may omit $|T|$ from the scale in
Theorem~\ref{old:charge}, for references realizing
that partition.
\end{corollary}
\begin{proof}
The identifiers and charges are now known integers,
even for a class with many terminals. Every terminal
has a fixed held status. Use its point request and
protect it, omitting terminals from the individual
observations. The activation degree and the number
of hidden variables are unchanged by these given
values. The proof therefore works at
$k+|B|+m+16$. This is a bound for finding the
lists. The cost of checking arbitrary terminal
requirements on them is addressed in
Section~\ref{chap:terminal}.
\end{proof}

\begin{corollary}[One set preserving old paths]\label{old:all}
With the respective parameters of
Theorem~\ref{old:charge} and Corollary~\ref{old:given},
one can find in polynomial time a single set of
$(t+2)^{O_h(\log(t+2))}$ sites with their full
replacement guarantees, writing $t$ for the
applicable parameter.
\end{corollary}
\begin{proof}
Take the polynomial offer for the reserved hits
by Lemma~\ref{S:lem:basis} at level one. The number
of observations is now polynomial in $t$. In
Step~4 use Theorem~\ref{pts:quasi} in place of
the linear lists for point requests. The restoration
only removes payments, so it stays on the same
offer. In the prescribed case the terminal data
remain constants and the terminals are protected.
\end{proof}

\end{prooftext}

\section{Short lists from an unbounded set of colors}
\label{sl:setup}

So far an instruction could specify one color, or
it could exclude a color from a fixed palette.
Already a list $\{a,b\}$ gives a different question.
If a connected component contains the lists
$\{a,b\},\{b,c\},\{c,a\}$, every pair is compatible
but the three lists cannot all be satisfied.

Fix constants $a,s,d\ge1$. The input is an
undirected graph $G$ and a nonempty finite palette
$\Sigma$ with distinct integer names. A record
$(U,L)$ consists of a nonempty connected vertex
set $U$ of size at most $a$ and a list $L\subseteq
\Sigma$ of size at most $s$. Multiple records are
allowed. There are $m$ Boolean controls and each
record may have a trigger on at most $d$ of them.
We can impose bounded-arity conditions on the
controls. We may also give bounded-width positive
hits on the purchases with triggers of the same
kind. Each surviving component requires a single
color, with no requirement of different colors
on different components. For each triggered record we impose
\begin{equation}\label{sl:record}
                 X\cap U=\emptyset
              \quad\Longrightarrow\quad
                 c(C_U)\in L ,
\end{equation}
where $C_U$ is the component containing $U$ in
$G-X$. A surviving component with no requirement
may have any color. A record with $|U|=1$ is a
point list. A record with $L=\emptyset$ requires a
purchase in $U$. Use positive integer prices with
possible protection.

\begin{theorem}[Short lists]\label{sl:main}
Put $t=k+m+16$. For the above problem there are
deterministic linear lists of possible purchases
at every fixed rate in $t$. For every setting of
the controls and every feasible reference $X$
through the cap, some list supports a solution at
that setting of price at most $c(X)$. The following
bounds hold.
\begin{enumerate}
\item Decision, minimization through the budget and
recovery take deterministic $2^{o(t)}N^{O(1)}$ time.
\item There is a deterministic polynomial-time kernel
of $(t+2)^{O(\log(t+2))}$ bits with output budget
at most $k$.
\item If every induced path on $h$ vertices contains
a vertex with an unconditional point list, for
fixed $h$, the kernel has polynomial size. This includes
arbitrary short lists at every vertex.
\end{enumerate}
The constants may depend on $a,s,d,h$ and the
fixed arities, independently of the palette size.
The list construction and the kernels use no
accelerated numerical evaluation.
\end{theorem}

Here and below $c(X)$ is the sum of prices.
For instance one may label certain edges of $G$
by edges of a second graph. Requiring the labels
of surviving edges in each component to have a
common endpoint uses $a=s=2$. To permit purchases
of edges as well, subdivide each edge once and put
the record on the whole three-vertex path. If an
endpoint is lost, the remaining stub carries no
requirement and adds no connection. In a hypergraph
one may buy either points or hyperedges and put
point lists on either kind of site in its incidence
graph.

\paragraph{Organization.}
A polynomial in one color variable lets us treat
all colors in the same rank calculation. We first
prove the kernel bounds and give a verifier on any
specified purchase domain. The linear lists will
follow from the more general compatibility theorem
in Section~\ref{cr:problem}. The size of a list
has two further uses specific to this problem.
It gives a polynomial kernel when sufficiently
many sites have unconditional requirements, and
it lets us check an offer by a single extra
component count after naming the relevant colors.

\subsection{From a connected support to points}\label{sl:point}

The following reduction is for discovery. It can
strengthen the requirements. In return it preserves
a specified reference on some setting of its extra
controls and every feasible answer on that setting
lifts to the original instance.

\begin{lemma}[Projecting a connected record]\label{sl:project}
Replace the condition of each active intact record
by $P(z)=0$ at the color $z$ of its component,
where $P$ is a polynomial of degree at most $s$.
Its coefficient row and its activation are given
by bounded-degree polynomials in common rational
controls, with the bit bounds of
Section~\ref{pts:setup}. There are point conditions
with polynomial nonvanishing guards, using only
$O_{a,s}(k+1)$ additional controls and bounded
degree, with the following property. For each
reference $X$ with at most $k$ purchases satisfying
the original conditions there is a setting at
which $X$ with its coloring satisfies the point
conditions and every solution of the point
conditions satisfies the original ones. The
construction is polynomial in the input and $k+1$.
\end{lemma}
\begin{proof}
For a list use the coefficient vector $p$ of
\[
                   P_L(z)=\prod_{c\in L}(z-c)
\]
in the basis $1,z,\ldots,z^s$. An empty product
is one. The same proof works for a general $P$.
On a connected intact support the condition can
be tested at any one of its sites.

\step{An implication stored at a buyer}
Maintain, for the proof only, the span of the
rows received at each buyer in $X$. At the end
of round $j$ let $D_j$ consist of the buyers
that have received a row. For $v\in D_j$ take
a linear map on coefficient vectors with kernel
equal to the stored span. Use square matrices of
order $s+1$, with unused rows zero. Interpolate their
entries at the distinct site identifiers by a matrix
$M_j(y)$ of polynomials of degree at most $k$.
Together with the coefficients of $g_{D_j}$ in
\eqref{pts:roots}, this needs $O_s(k+1)$ scalars.
For a site $v$ write
\[
   \theta_j(v,p)=
        g_{D_j}(\mathrm{id}(v))^2+
        \sum_{\ell=0}^{s}
            \big(M_j(\mathrm{id}(v))p\big)_{\ell}^{\,2}.
\]
This is nonzero exactly when $v$ does not yet
supply the implication for row $p$. Start with
$D_0=\emptyset$. The argument of each interpolant
is a public site identifier. The hidden degree is
bounded, and the bit bound follows from elimination
in fixed dimension and interpolation at $k$ integer
points.

\step{Send a condition}
Use $a$ rounds. In round $j$ consider each original
record with support $U$, activation polynomial $f$
and row $p$, and each $A\subseteq U$ of size $j$.
At every member of $A$ add the point condition
with row $p$ and guard
\begin{equation}\label{sl:rowguard}
     f\prod_{v\in U}\theta_{j-1}(v,p)
                    \prod_{v\in U-A}g_X(\mathrm{id}(v))\ne0 .
\end{equation}
Update the stored spans only at the end of a round.
The algorithm simply writes the guards, with separate
interpolation controls per round.

Consider an active record meeting $X$ for which no
buyer in its support yet supplies the implication.
At the start of round $j$ it has at least $j$ buyers
in $U$. This is true initially. In the equality
case the only choice that passes~\eqref{sl:rowguard}
is $A=U\cap X$, and its buyers receive the row.
With more buyers no choice passes. This proves the
invariant and shows that no old survivor gets an
unjustified requirement. A record missing $X$
sends its condition to every member in round one.

At the end any record restored in a new solution
either has a direct point condition or its row
lies in the stored span at a restored site. All
rows in that span evaluate to zero at the site's
color. This proves~\eqref{sl:record} on its whole
intact support. In particular the argument allows
every former buyer in a support to return together.
\end{proof}

For $P(z)=g z-f$ this proves the point reduction for
the rational colors of Section~\ref{pts:setup}. Hence
Theorem~\ref{pts:main} extends to requests on connected
sets of any fixed bounded size, with the same status
and color observations. The extra controls refer to
a reference satisfying those observations.

\paragraph{Prices and positive hits.}
For Theorem~\ref{sl:main} first replace each eligible
vertex of price $c$ by a clique of $\min(c,k+1)$
twins and a protected one by $k+1$ twins. Use all
choices of one copy per name for each original
record and hit. This preserves support connectivity.
Undoing a partial purchase of a clique is safe,
since any newly intact original support already
had a surviving choice of representatives. Project
offers back to the names of their members.

In the unit problem reserve an inclusion-minimal
subhitter of the active positive clauses inside the
reference by Section~\ref{multi:defaults}. At every
site of the offer add an empty point list under a
new flag, set in the analysis precisely for the
subhitter. Use a linear offer for search or a single
polynomial offer at level one for preprocessing.
Apply Lemma~\ref{sl:project} once, retaining the
original point lists verbatim. We are left with
public short lists at vertices with ordinary
nonvanishing guards. For the structural arguments
below use $m'$ for the current number of hidden
scalars, including these extra controls. All
current vertices may be bought. At every relevant
setting a minimum of this stronger system costs
no more than the given reference.

\begin{corollary}[Vetoes on connected supports]\label{sl:fixed}
For the fixed palette in Theorem~\ref{lv:ordinary}
a veto may apply when a specified nonempty connected
support of bounded size survives. Its guard and the
positive hits may still use bounded-degree polynomial
nonvanishings. Keep the same status and color
observations, prices and protection. We have both
the fixed-rate linear lists of that theorem and
one polynomial-size set with simultaneous coverage
computable in deterministic polynomial time.
\end{corollary}
\begin{proof}
Forbid color $c$ by the public list consisting
of all other colors. Apply Lemma~\ref{sl:project}
on the original sites. Its proof uses only
$|X|\le k$ and keeps the entire old coloring
feasible on a suitable choice of its new controls.
All resulting point lists are public, with
polynomial guards. Replace them by individual
vetoes and apply Theorem~\ref{lv:ordinary}.
Its coverage includes the observations, and
every replacement at the intended controls
satisfies the original vetoes.

For the single set, return the ground if $k$
exceeds the input length. Use the one polynomial
offer of Lemma~\ref{S:lem:basis} for the minimal
subhitter of the positive clauses. Remove the
observations and that entire offer, transmitting
the actual surviving colors with unknown flags
as in Theorem~\ref{lv:ordinary}. Expand remaining
prices and protections into unit copies. There
are polynomially many controls in the original
parameter. Apply Theorem~\ref{palette:pool} and
project to the original names. Add back the sites
set aside at the beginning. For every viable
reference, the selected subhitter and all observed
decisions stay fixed, and the residual minimum
costs at most the reference expenditure there.
\end{proof}
\section{One polynomial for all the colors}\label{sl:polynomial}

We first find a single set of possible purchases, in
polynomial time. Write $\ell$ for the current unit
budget and $m'$ for the number of controls on the
point lists. Call a site compulsory at a setting
if the minimum is at most $\ell$ and every minimum
buys it. Our first calculation will mark compulsory
sites carrying a list. It need not find a compulsory
site in a long unlisted path.

\begin{lemma}[Marking listed buyers]\label{sl:mark}
For fixed $s$ and activation degree, in deterministic
polynomial time one can mark $(\ell+m'+2)^{O(1)}$
sites containing, at every setting simultaneously,
every compulsory site with an active list.
For fixed $h$ the same size bound covers a compulsory
site $v$ with a path of fewer than $h$ edges to an
active list avoiding all purchases of some minimum
except $v$. This includes the length-zero case.
\end{lemma}
\begin{proof}
Use $\ell\le |V|$, truncating if necessary. For
$\ell=0$ there are no compulsory sites. Combine the
point lists at each site $v$ into
\begin{equation}\label{sl:colorrow}
        A_v(z)=\sum_{i\text{ at }v} f_i^2
                              \prod_{c\in L_i}(z-c)^2 .
\end{equation}
Here $f_i$ is the activation polynomial of list $L_i$.
At a fixed color $c$ the value $A_v(c)$ is nonzero
precisely when some active list at $v$ forbids $c$.
The degree in $z$ is at most $D=2s$. The degree in
the hidden controls is bounded independently of
the number of lists. All sums of squares here are
over the rationals.

\step{The same transfer for every color}
Use the linkage graph of Lemma~\ref{palette:link}
with $\ell+1$ source copies per vertex. For color
$c$ the sources at $v$ are active when $A_v(c)\ne0$.
We write $v^*$ for the sink-only test copy.
As in Theorem~\ref{palette:pool}, take the block
transfer of Lemma~\ref{val:ranks} on the reverse
network. Let $B$ be the block order and let
$e=2n_0^2$ bound the rank loss there. Multiply
each source row block by $A_v(z)$ before projecting
to $(\ell+1)B$ rows as in Section~\ref{val:projection}.
Denote the resulting block at $u$ by $F_u(z)$.
The color variable $z$ occurs only in these
multipliers. Use independent public variables for
the transfer and projection.

For the proof fix the controls, a minimum $X$ of
size $q\le\ell$ and a compatible coloring. Restrict
the blocks to their first $(q+1)B$ rows, a projection
that still preserves the required ranks. Concatenate
$F_x(z)$ for $x\in X$ to obtain $M(z)$. For each
$c\in\Sigma$ put $R_c=\{u\notin X:u\text{ has color }c\}$.
By Lemmas~\ref{palette:link} and~\ref{val:ranks},
\begin{equation}\label{sl:gains}
\begin{aligned}
 qB-e&\le\operatorname{rank} M(c),\\
 \operatorname{rank}[M(c),\,F_{u^*}(c):u\in R_c]&\le qB,\\
 \operatorname{rank}[M(c),\,F_{v^*}(c)]&\ge(q+1)B-e
                                  &&(v\text{ compulsory}).
\end{aligned}
\end{equation}
The number of colors has no effect on the linkage
argument for one color.

\step{A common row space}
Put $b=8s(\ell+1)D$ and let $\mathcal L_j$ be the
space of polynomial rows $p(z)$ of degree at most
$j$ satisfying $p(z)M(z)\equiv0$. Here coefficients
belong to the field of the public transfer computation.
By counting equations,
\[
 \dim\mathcal L_b\ \ge\
     (b+1)(q+1)B-(b+D+1)qB
                         =(b+1)B-qBD .
\]
For any scalar $c$ the kernel of evaluation at $c$
on $\mathcal L_j$ is $(z-c)\mathcal L_{j-1}$,
where $\mathcal L_{-1}=0$. Indeed the identity
permits division by $z-c$ when the row vanishes
at $c$. The images are nested as $j$ increases,
so the dimension increments are nondecreasing.
The last one is at least their average. Thus
\begin{equation}\label{sl:evaldim}
       \dim\{p(c):p\in\mathcal L_b\}
                        \ge B-\frac{qBD}{b+1}.
\end{equation}
This holds even at a color where the matrix rank
drops.

Require also that $p(c)$ annihilate the test blocks
of $R_c$ for every color $c$. By the first two
lines of~\eqref{sl:gains} this costs at most $e$
linear conditions per color. Denote the resulting
single space by $\mathcal L'$. For every compulsory
$v$ and every $c$ the last line of~\eqref{sl:gains}
and~\eqref{sl:evaldim} give
\begin{equation}\label{sl:common}
 \dim\{p(c)F_{v^*}(c):p\in\mathcal L'\}
       \ \ge\ B-\frac{qBD}{b+1}-(|\Sigma|+1)e .
\end{equation}
Indeed a row annihilating the additional block
already annihilates the concatenation and its left
nullity is at most $e$. Use
$B>8s(|\Sigma|+1)(e+1)$, also satisfying the block
construction's size requirement. The lower bound
is at least $B(1-1/(4s))$.

\step{One block for each possible witness}
At $v$ take as options all paths $P$ from $v$ of
fewer than $h$ edges and all lists $L_i$ at their
last sites. For the first assertion use only
length zero. Write the entries of $L_i$ as
$c_1,\ldots,c_s$, repeating a member as necessary.
For an empty list use $s$ copies of any palette
color. Define
\[
 \begin{aligned}
 J_v(c)&=(1,c,\ldots,c^b)^{\mathsf T}\otimes F_{v^*}(c),\\
 D_{v,P,i}&= f_i\prod_{u\in V(P)-\{v\}}g_X(\mathrm{id}(u))
       \ \cdot\ w_v\otimes\bigotimes_{j=1}^s J_v(c_j),
 \end{aligned}
\]
where $w_v=(1,\mathrm{id}(v),\ldots,
\mathrm{id}(v)^{\ell-1})^{\mathsf T}$. In this
formula the $\ell+1$ coefficients of $g_X$ are
new hidden controls. The construction uses the
full row blocks. Stack the coefficients of the
hidden variables through their fixed degree bound
$d'$ as additional rows. The ambient row count
is at most $B^s H$ with
\[
           H=\ell((b+1)(\ell+1))^s
                        \binom{m'+\ell+1+d'}{d'}.
\]
Only powers of \emph{public} color values occur
in $J_v$. The growing degree $b$ has no effect
on $d'$.

\step{Rank lost at a site}
Mark $v$ if removing all its option blocks from
the concatenation lowers rank by at least $B^s/2$.
A column basis must pay at least this many columns
in each marked group, so there are at most $2H$
marked sites. The construction has polynomial
bit cost by the same fixed-variable arithmetic as
Theorem~\ref{palette:pool}. In particular the block
order can depend polynomially on the palette size
while $H$ is independent of it.

To prove coverage specialize the hidden variables,
truncate to the stated row height and act on each
tensor factor with a basis of $\mathcal L'$, using
the row coefficients on the stack of powers.
This same operation at $J_v(c)$ gives exactly
the rows $p(c)F_{v^*}(c)$. For a survivor every
option vanishes. Either the trigger or path fails,
or the actual color belongs to the list and kills
the corresponding factor. At a compulsory $v$
with the asserted path and active list, apply on
the $w_v$ factor the coefficient row of the polynomial
with roots the identifiers of $X-\{v\}$. This kills
all other buyers. At the indicated option of $v$
the remaining tensor rank is at least
\[
             B^s(1-1/(4s))^s>B^s/2 .
\]
The linear map thus annihilates every other site's
blocks and preserves this much rank at $v$. This
proves the marking assertion.
\end{proof}

\subsection{What to do far from a list}\label{sl:transmit}

If we insist that every compulsory buyer have a
nearby list, four long arms already cause difficulty.
Prescribe red at two leaves and blue at the other two.
Deleting their common center is the unique solution
of size one, independently of the arm lengths.

\begin{lemma}[An initial set of original sites]\label{sl:initial}
For unit prices and point lists with the stated
polynomial guards put $p=\ell+m'+2$. In deterministic
polynomial time we can select
$(p+2)^{O(\log(p+2))}$ vertices containing a minimum
for every setting of optimum at most $\ell$.
If a fixed set of vertices carrying unconditional lists
meets every induced path on $h$ vertices, for fixed $h$,
the size is polynomial in $p$. One may insist that
an additional set of $r$ specified sites remain on the
offer by increasing $p$ by $r$.
\end{lemma}

\begin{proof}
\step{When every long path meets a list}
On declaring a site permanently held, complete the
neighborhood of its held component on the eligible
ground to a clique and transmit all lists of the
component to every such neighbor. On every viable
setting this is exact. A surviving neighbor determines
the common allowed color, and an isolated held
component can keep a color from a viable solution.
This is the bypass in Lemma~\ref{palette:link}.
A path on unlisted sites of the new graph lifts to
an induced path on at least as many unlisted sites
if the given path was induced. Indeed an omitted
component used for a shortcut between unlisted sites
has no unconditional list. Its boundary is a clique,
so it cannot be used at two path edges or touch any
further path vertex. Expand a fill by a shortest path,
preferring a real edge when present.

A compulsory $v$ must have an applicable option of
Lemma~\ref{sl:mark}. Restore just $v$ in a minimum.
The resulting component contains an active list,
since otherwise it could use any color. A shortest
path to such a list has fewer than $h$ edges. Its
prefix before the last site consists entirely of
unlisted vertices and is induced. Thus while there
is an unmarked eligible site outside the specified
set, bypass one and recompute the marks. Each viable
setting retains a minimum. The number of eligible
sites strictly decreases. The order bound at
termination is the one of Lemma~\ref{sl:mark} plus
$r$.

\step{Without any path bound}
Now keep all sites eligible. Apply the length-zero
calculation of Lemma~\ref{sl:mark} and include the
specified sites among the marks. Whenever an unmarked
site $v$ has a list occurrence not yet present at
a neighbor $w$, add that occurrence to $w$ with
its unchanged guard. Keep its original location.
This only strengthens the conditions. At any viable
setting either the guard fails or some minimum
retains $v$, by the marking property. That minimum
already satisfies the new requirement if $w$ survives.
Recompute the marks after each transmission. The
number of changes is at most the product of the
number of vertices and the original number of
occurrences, identifying copies by origin.

At termination let $T$ be the final marked set,
of polynomial size. Each component of $G-T$ has
the same list occurrences at every site and sends
them all to every neighbor in $T$. At a viable
setting their intersection is nonempty. Otherwise
every site of this component would be compulsory
with an active list. For a minimum of the strengthened
problem predelete its purchases in $T$ and partition
the other terminals by their actual color. A
partition query as in Theorem~\ref{mv:lists} may
buy additional terminals. Any answer extends to
the strengthened problem, since every component
outside $T$ can take the color of a surviving
contact, or a common allowed color in isolation.

Lemma~\ref{multi:initial} gives a single set of
$(|T|+2)^{O(\log(|T|+2))}$ original vertices
covering all these partition queries in polynomial
time. It includes $T$. A minimum on that set is
also sufficient before the transmissions, which
never raised the optimum. This proves the lemma.
\end{proof}
\subsection{Returning to the original records}\label{sl:torso}

For either kind of offer, return to the input graph
and the input conditions. The strengthening used in
finding the offer will no longer be tested. Call
the allowed purchase domain $A$. Include in it the
possible original buyers of the reserved positive
hits. If copies were used, include their original
names. The following two facts are useful also for
checking a list obtained by some other method.

\begin{lemma}[A prescribed domain for short lists]\label{sl:domain}
Given $A$, one can represent all purchases confined
to $A$ and all settings of the Boolean input controls
by an instance on at most $|A|$ graph vertices.
For fixed arity and list bounds its bit length is
polynomial in $|A|+m+\log(k+2)$, after truncating
prices at $k+1$. Purchases through the cap and the
colorings they permit extend back to the input.
\end{lemma}
\begin{proof}
Make the neighbors in $A$ of each component of $G-A$
a clique. A connected record meeting $A$ is placed
on $U\cap A$ with its original list and trigger.
This set is connected in the torso, and the
record becomes effective under exactly the same
condition as before.

For a record wholly in a component $C$ of $G-A$
send a point copy to every neighbor of $C$ in $A$.
Also require that the triggered records wholly
in $C$ have nonempty intersection. If their
intersection is empty, at most $s+1$ records
witness this, by the argument of
Theorem~\ref{col:panel}. Forbid the conjunction
of their triggers, a bounded-arity condition
on the input controls. These tests include
components with no neighbors in $A$.

A component $C$ with a surviving neighbor
can now use that neighbor's color, which is
common to all its surviving neighbors. Without
one, use a color of the nonempty intersection,
or any color if there are no active records.
This extends the coloring. Restriction in the
other direction works since each fill edge has
an intact path through the held component.

In positive hits substitute zero for all decisions
outside $A$. Group records with the same support
and trigger by intersecting their lists. Keep only
one copy of every bounded-arity Boolean condition
or hit. There are polynomially many scopes, and
at fixed arity only constantly many predicates per
scope. Renumber the colors still occurring, keeping
one extra color if any unused color exists. All
length bounds follow. If the original input requires
an unconditional list on every induced $h$-vertex
path, the same promise holds here by the path
lifting in Lemma~\ref{sl:initial}.
\end{proof}

\begin{proof}[Proof of the kernel bounds in Theorem~\ref{sl:main}]
Use Lemma~\ref{sl:initial} after the level-one
preparation of Section~\ref{sl:point}. In that
calculation $\ell\le k$ and $m'$ is polynomial in
$t$. For each viable setting a specialization of
Lemma~\ref{sl:project} preserves a minimum. A solution
of the strengthened problem satisfies the original
lists, and its mandatory payments preserve the
positive hits. Thus the single selected domain is
sufficient simultaneously at all settings. Apply
Lemma~\ref{sl:domain}. A clique of true twins
preserves the path promise with $\max(3,h)$ in
place of $h$, since an induced path with at least
three vertices cannot contain two true twins.
In the last reduction use the original graph and
hence the original promise. For polynomial running
time with binary prices, return the input unchanged
when $k$ exceeds its bit length.
\end{proof}

\begin{lemma}[Checking a short-list purchase]\label{sl:check}
For a prescribed set $A$ of possible buyers,
feasibility and recovery in Theorem~\ref{sl:main}
take deterministic $2^{o(k+m+|A|+1)}N^{O(1)}$ time.
\end{lemma}
\begin{proof}
Use Lemma~\ref{sl:domain}. Assign each record
to one vertex of its support. Its current trigger
includes survival of the whole support. Agreement
on surviving edges makes the single location
sufficient. An active empty list rejects.

\step{Expose only the colors used as options}
At each site order its records arbitrarily and
append an always-active dummy. Apply
Lemma~\ref{s:lem:first} with the Boolean trigger
polynomials, including the support bits. One
offer of linear total length contains every
first active entry. Use a choice flag per
offered entry. Require exactly one at each site
by a linear counter, require its trigger, and
require failure of the trigger of every earlier
entry of the full list. These implications have
bounded width.

For each selected nondummy entry choose one of
its at most $s$ colors. Require this color to be
allowed by every other active record at the site.
One clause per contrary record suffices after
expanding its fixed-width trigger. The palette
may be large but among the offered entries there
are only $O_\epsilon(k+m+|A|+1)$ different colors.

\step{Test agreement through unconstrained sites}
Take the torso with an edge active precisely
when its two ends survive. Add a new vertex $v_c$
for each offered color $c$. For every chosen color
at a site activate an edge from that site to $v_c$.
The required condition is that all the $v_c$ lie
in different components. Indeed a path joining
two such vertices would involve a component with
two different chosen colors. In the converse
direction give each component of the surviving
torso the one color it sees, or any color if
it sees none.

If there are $p$ color vertices and the augmented
graph has $\kappa$ components, add a fresh vertex
adjacent precisely to the $p$ color vertices. The
new count must be $\kappa+1-p$, by
Lemma~\ref{multi:star}. This single equality even
handles $p=0$. Use two copies of the active graph
with the same triggers. Theorem~\ref{active:thm}
applies with linear total order and linear
Boolean information. In particular it charges
no bit per pair of colors.

For binary prices, after fixing the list constants,
guess the purchases among sites costing more than
a large fixed $B$ as in Section~\ref{wp:heavy}.
Pin their decisions and use a counter of linear
size for the remaining prices by repeating an input
bit at most $B$ times. Apply the given Boolean
constraints and use Proposition~\ref{g:three}.
The selected colors and the extension in
Lemma~\ref{sl:domain} recover a coloring as well
as the purchases.
\end{proof}

\section{One compatibility matrix for an arbitrary graph}
\label{cr:problem}

There is a different way to replace a bound on
the number of colors. In the next theorem a record
can permit many colors and forbid many others.
We bound the rank of a matrix specifying which
entries are allowed. No tree layout of the graph
is needed.

Fix positive integers $a,r$. Give an undirected
graph $G$, a nonempty finite palette $\Sigma$
and records indexed by $i$. Record $i$ has a
nonempty connected support $U_i$ on at most $a$
vertices. Specify rational vectors $p_i,z_c$ in
$\mathbb Q^r$, one per record and one per color.
There are $m$ Boolean controls. A record may be
activated by a condition on a bounded number of
controls. For every activated record and purchase
$X$ the rule is
\begin{equation}\label{cr:table}
   X\cap U_i=\emptyset
        \quad\Longrightarrow\quad
   p_i^{\mathsf T} z_{c(C_i)}=0 ,
\end{equation}
where $C_i$ contains the intact support in $G-X$
and $c(C)$ is one chosen color for the whole
component $C$. An equivalent input is a rational
matrix $M$ of rank at most $r$ whose zero entries
are exactly the permitted pairs. Factor it by
Gaussian elimination. If colors must be named
individually, add a separate identifier coordinate
and put zero in the corresponding record coordinate.

\begin{theorem}[Bounded rank of the compatibility matrix]\label{cr:main}
With the conditions~\eqref{cr:table}, positive
integer prices, protection and bounded-width
positive purchase clauses, put $t=k+m+16$.
Allow bounded-arity conditions on the controls
and the same triggers on the positive clauses.
The following hold.
\begin{enumerate}
\item At every fixed rate in $t$ we can offer
linear lists of possible buyers. For every
control setting with an affordable solution
one contains a minimum at that setting.
A single set of $t^{O(\log t)}$ original vertices with
this guarantee can be found in polynomial time.
\item Decision, minimization through $k$ and
recovery of controls and purchases take deterministic
$2^{o(t)}N^{O(1)}$ time.
\item There is a deterministic kernel with
$t^{O(\log t)}$ bits. Its budget may
increase.
\end{enumerate}
All constants may depend on the fixed bounds.
The entries of the matrix are given at the
outset. Only the activation of a row depends
on the control word. The first assertion uses no fast
numerical subroutine.
\end{theorem}

For example, represent an integer list $L_i$ of
length at most $s$ by evaluating
$\prod_{c\in L_i}(z-c)$ in the monomial basis
of degree at most $s$. This gives $r\le s+1$.
A genuinely different example takes colors to
be rational points in a fixed dimension and
each record to prescribe a hyperplane. There is
no bound on the number of points on either
side of the membership test. More generally
we can use all monomials of bounded total degree
for polynomial equations at the points.

\paragraph{Outline.}
We first explain how to choose a small boundary
outside which the records are consistent, when
their activations are known. We then prove a
terminal cut theorem permitting vetoes throughout
the interior. It gives one first set of possible
buyers even for hidden activations. To obtain
linear lists we use one shared calculation
for all the pieces in a division of the graph.
The proof applies also to the short lists of
Theorem~\ref{sl:main}.

For numerical verification the special case of
short lists needs only the component test in
Lemma~\ref{sl:check}. For general rows we use
the listed-integer calculation of
Corollary~\ref{eg:domain}, proved independently.

\subsection{A boundary from the changes of a span}
\label{cr:round}

For the next lemma take any specified setting and
retain its active records. Use unit prices and
allow purchases everywhere. The lemma permits $p$
specified vertices, called names here, which the
boundary has to include.

Call a span of rows allowed if some $z_c$ is
orthogonal to it. Legality is closed under taking
subspaces, and at most $r$ rows witness failure.

\begin{lemma}[A linear boundary]\label{cr:panel}
In polynomial time we can find $T$ containing
the names with $|T|\le p+O_{a,r}(k)$ such that
each component of $G-T$ admits one color for
all records contained in it, or correctly report
that there is no feasible purchase through $k$.
\end{lemma}
\begin{proof}
Remove the names for this calculation and keep
only records entirely outside them. Choose one
site $u_i$ in each remaining support. Give each
vertex a nonnegative length $x_v$ and write
$D(v,u)$ for the shortest length from $v$ to
$u$, omitting the charge at the initial $v$.
Put $w_i=\sum_{y\in U_i-\{u_i\}}x_y$.
Require $\sum_v x_v\le k$ and
\begin{equation}\label{cr:length}
 x_v+\sum_{i\in I}\big(D(v,u_i)+w_i\big)\ge1
\end{equation}
for each $v$ and each tuple $I$ of at most $r$
records with forbidden span. Disconnected terms
make the constraint vacuous. As in
Lemma~\ref{filt:paths}, impose the inequality
on all choices of paths by the linear program
with distance variables. Distances truncated
at one suffice. The indicator of any feasible
purchase supplies lengths, since otherwise
intact incompatible records meet in one component.
Reject if the program is infeasible.

Put $\delta=1/(1+(r+1)(r+a-1))$. Add to $T$
all vertices of length at least $\delta$ and
discard records touching them. Recompute the
distances. Define
\[
   V_v(s)=\operatorname{span}
           \{p_i:D(v,u_i)+w_i\le s\}.
\]
For $s\le(r+a-1)\delta$ the span is allowed.
Indeed a forbidden basis in it would give a
left side of~\eqref{cr:length} at most
$\delta+r(r+a-1)\delta\le1$, with strict
inequality from $x_v<\delta$.

Choose a common $s$ uniformly on
$[(a-1)\delta,(r+a-1)\delta]$. Add $v$ to $T$
if $V_v(s)\ne V_v(s-x_v)$. The span changes
at most $r$ times, so this event has probability
at most $x_v/\delta$. For remaining neighbors
$v,y$ the edge into $y$ gives
\[
           V_y(s)=V_y(s-x_y)\subseteq V_v(s).
\]
The reverse inclusion also holds. Each designated
site sees its own row, since $w_i\le(a-1)\delta$.
The common span on a component thus certifies its
legality. Including the initially long vertices,
the expected number added to the names is at most
$k/\delta$. Try one rational value in each open
interval between the finitely many change points
and their shifts by the lengths, retaining a
smallest resulting set.
\end{proof}

\begin{corollary}[A constant-factor approximation]\label{cr:approx}
For any fixed control word the deletion problem
of Theorem~\ref{cr:main} admits a deterministic
polynomial-time constant-factor approximation.
This includes positive integer prices, protection
and bounded positive hits.
\end{corollary}
\begin{proof}
Test the conditions on the control word and use only
active constraints. In Lemma~\ref{cr:panel} take
no specified sites. Minimize $\sum_v c_v x_v$
for prices $c_v$, imposing $x_v=0$ on protected
sites and $\sum_{v\in A}x_v\ge1$ on every active
positive hit $A$. Bound $\delta$ also by the
reciprocal of the maximum hit width, interpreted
as at least one. The heavy sites meet all hits.
The same rounding has expected cost at most
$1/\delta$ times the fractional minimum, and
a protected site is never selected. Use a cheapest
outcome over the radius intervals. The selected
boundary itself is now a feasible purchase. If
the linear program is infeasible so is the instance.
\end{proof}
\section{A terminal cut with restrictions throughout the graph}
\label{tv:setup}

Consider the following generalization of the partition
queries of Theorem~\ref{mv:lists}. The same graph is
used for all queries. Every vertex can be bought at
unit price. There are $b$ designated terminals $T$.
Each vertex has a list of polynomials
\[
              f(\theta,z),\qquad \theta\in\mathbb Q^m,
                        \quad z\in\mathbb Q^r ,
\]
of total degree at most $d$, with rational coefficients.
A nonzero value vetoes $z$ at that vertex.
A query chooses $\theta$ and a nonempty palette of
vectors $z$. Each surviving component needs one
common permitted color from the palette.

We ask for simultaneous coverage of the queries
for which one color $z_0$ is allowed at \emph{all}
nonterminals before any purchase. This color can
depend on the query. There is no such restriction
at the terminals. In particular a nonzero constant
veto there forces purchase. To prescribe a color
$w$ upon survival use the coordinate vetoes
$a(z_j-w_j)$ with prescription flag $a$.
The optimum of every indicated query is at most
$b$, by deleting all terminals.

\begin{theorem}[A simultaneous set with a common interior color]\label{tv:cover}
For fixed $d$, in deterministic polynomial time
one can find a set containing $T$ and at most
\[
                     (b+m+r+2)^{O_d(\log(b+2))}
\]
original vertices in total which contains a
minimum for every indicated query. The parameter
setting, palette and common interior color need
not be supplied.
\end{theorem}

We adapt the reduction for vertex cuts of Eiben,
Sharma and Wahlstr\"om~\cite[Sections~4--7]{mc:9}.
A terminal which can be kept by itself need not
be keepable when another vertex is restored. A
blue terminal with just one neighbor allowing
only red already illustrates the problem. We
will copy vetoes before reducing the degree,
use twelve large components to locate most
purchases and include the vetoes of a color
in the cut that isolates it.

For the recursion take $d\ge3$ by padding the
degree bound, $\alpha=39/40$, and
\begin{equation}\label{tv:scale}
     P=100+d+r+m_{\rm top}+40(r+1)b_{\rm top}.
\end{equation}
Unsubscripted $b,m$ are local to a call. A child
will have at most $\alpha b$ terminals, each
adding at most $r+1$ parameters for its new
local conditions. The geometric series bounds
$m+r+b$ by $P$ throughout. Temporary selection
parameters will not pass to the next call.
All polynomial bounds in $P$ below have exponents
depending at most on $d$.

\subsection{Reducing the degree}

\begin{lemma}[Transfer of vetoes]\label{tv:degree}
One can bring the maximum degree down to
$\Delta=b+(2b+1)\binom{m+r+d}{d}$ in deterministic
polynomial time. Each reduction preserves the
optimum and the common interior color. Any
solution through cost $b$ in the reduced graph
lifts with the same purchases, allowing recoloring.
\end{lemma}
\begin{proof}
Put $D=\binom{m+r+d}{d}$. At a vertex $u$ of
excessive degree let $H=G-u$ and
$A=N_G(u)-T$. In $H$ use as targets $B$ all
remaining terminals and every other vertex
with at least one unprocessed veto. Start with
all its vetoes unprocessed. Processing a veto
will only change this target set and will never
remove the veto from its site.

\step{Copy a necessary condition}
While there are more than $(2b+1)D$ vertex-disjoint
paths from $A$ to $B$, take that many plus one
by flow. Paths of length zero and payments at
the endpoints are allowed. Dropping paths ending
at terminals leaves more than $bD$ paths.
Take one unprocessed veto at the end of each
and write its coefficient row on the $D$ monomials.
Peel $b$ disjoint bases as in Lemma~\ref{filt:copies}.
Choose a remaining row $f$.

If $u$ survives with color $z$ and $f(\theta,z)$
is nonzero, so is at least one row of each basis.
The chosen row and those $b$ rows have disjoint
paths to neighbors of $u$. One path survives any
$b$ payments and contradicts the color of $u$.
Hence we may copy $f$ to $u$. Mark this occurrence
at its original vertex as processed and update $B$.
The paths can change at the next step. The copied
polynomial came from a nonterminal, so it allows
$z_0$.

\step{Change the neighbors}
Take a minimum $A,B$ vertex separator $C$ in $H$
of size at most $(2b+1)D$, and let $R$ be the
reach of $A-C$ in $H-C$. Then $N_H(R)\subseteq C$.
There is no terminal in $R$, and every color now
allowed at $u$ is allowed everywhere in $R$, since
each veto there has been copied. Replace the edges
from $u$ into $A$ by edges from $u$ to all of $C$,
retaining all old terminal neighbors. In lifting
a solution with $u$ held, recolor the survivors
of $R$ by the color at $u$. All surviving neighbors
in $C$ already have this color. With $u$ bought
there is nothing to change.

In the other direction use a minimum $X$ immediately
before changing the edges. Suppose $u$ survives
in component $V$ of color $z$, since otherwise
the same purchase works. Put
\[
                D'=C-(V\cup X),\qquad X_R=X\cap R .
\]
The set $(C-D')\cup X_R$ separates $A$ from $B$
in $H$. On an avoiding path the first vertex
of $C$ would be in $D'$. Either it starts the
path at a neighbor of $u$, or its preceding
segment lies in $R$ and avoids $X_R$. Both cases
connect this vertex to $u$ in the old survivor.
Consequently $|D'|\le |X_R|$. Use the purchase
\[
                       (X-X_R)\cup D'
\]
and color $V\cup R$ by $z$. Every neighbor outside
this union is bought. All new neighbors of $u$
that survive belong to $V$. Thus the new solution
costs no more.

The operation strictly decreases the edge count
whenever the degree at $u$ exceeds $\Delta$.
Use simple edges and keep at most one copy of a
given original veto per site. There are polynomially
many operations even after copying.
\end{proof}

\subsection{Two polynomial sets for one call}\label{tv:two}

First, if membership in the two endpoint sets of
a vertex cut is a disjunction of bounded-degree
nonvanishings in $q$ controls, Theorem~\ref{val:main}
gives a set of size $(q+l+2)^{O_d(1)}$ containing
a minimum separator whenever the cut value is at
most $l$. We include an arbitrary subset $Z$ of
a prescribed ground in \emph{both} endpoint sets
to work in $G-Z$. This forces every site of $Z$
by a trivial path and costs an additional $|Z|$.
Use one flag per position of the prescribed ground
for this purpose.

The second calculation is a version of
Theorem~\ref{palette:pool} with exceptional
survivors. Call a vertex indispensable at a
query if every minimum buys it.

\begin{lemma}[Twelve colors with exceptions]\label{tv:few}
For an integer $s\ge0$ one can mark at most
$(s+1)P^{O_d(1)}$ sites in deterministic polynomial
time with the following property. For every query
having a minimum in which all but $s$ or fewer
survivors use at most twelve colors, every
indispensable site is marked.
\end{lemma}
\begin{proof}
Let $X$ be such a minimum, $q=|X|\le b$, and
$Y$ the at most $s$ exceptional survivors. Write
$z_1,\ldots,z_{12}$ for the colors on the other
survivors, padding by repetition or $z_0$.
These are hidden vectors. Cap $s$ by the graph
order.

For each $z_i$ use the source and test copies of
Lemma~\ref{palette:link} with $b+1$ source copies
per site. Activate the sources at $v$ by
$\sum_{f\text{ at }v}f(\theta,z_i)^2$.
Apply Lemma~\ref{val:ranks} with block order
$B>100e$ for the additive rank error $e$, projecting
to $(b+1)B$ rows as in Section~\ref{val:projection}.
Denote the test block at $v^*$ by $F_i(v^*)$.

Restrict to the first $(q+1)B$ rows after
specialization. Quotient by the columns of $X$
and the test blocks of all survivors colored $z_i$.
The discarded rank is at most $qB$, by separation
with $X$. For an indispensable $v$, adding its test
block gives rank at least $(q+1)B-e$ before taking
the quotient. These are the assertions of
Lemma~\ref{palette:link} for one color at a time.
Their recoloring proof works with any palette.
In particular terminal prescriptions are just
vetoes, and the calculation has no extra protected
positions.

Using distinct integer identifiers, form the
column groups
\[
           g(\mathrm{id}(v))\,h(\mathrm{id}(v))
                    \bigotimes_{i=1}^{12} F_i(v^*),
\]
where $g,h$ have degrees at most $b,s$ with
independent hidden coefficients. Expand in the
hidden variables, keeping the public transfer
field. The row count is bounded by
\[
                   B^{12}(s+1)P^{O_d(1)} .
\]
The coefficients of $h$ enter only linearly.
Every other hidden degree is bounded independently
of $b,r,m,s$ for fixed $d$.

For an indispensable $v$ specialize $g,h$ to the
monic polynomials with roots the identifiers of
$X-\{v\}$ and $Y$, respectively. The quotients
just described now kill every other group. The
group of $v$ retains rank at least
$(B-e)^{12}>B^{12}/2$. Thus omitting it costs at
least that much rank already in the public matrix.
Mark all groups with this rank loss. A column basis
contains at least that many columns from each
marked group. This proves the bound, and the
constant number of factors permits the same
bit arithmetic as in Theorem~\ref{palette:pool}.
\end{proof}
\subsection{Finding a region with a smaller boundary}
\label{tv:region}

We prove Theorem~\ref{tv:cover}. Put
\[
 h=\lfloor\alpha b\rfloor,\qquad B_0=1,\qquad
 B_b=P^A B_h\quad (b\ge1)
\]
for a sufficiently large constant $A$. Use the same
$P$ from~\eqref{tv:scale} in all calls. This bound
is nondecreasing in $b$ and $B_h\ge h+1$. A call
with no terminals returns the empty set. Drop
components containing no terminal, since color
$z_0$ suffices on each. Apply Lemma~\ref{tv:degree}
and drop such components again. Write $n$ for
the remaining order. There are at most $b$
components.

When $n\le B_b$ return all remaining vertices.
Otherwise choose
\begin{equation}\label{tv:margin}
             s=\lfloor n/P^a\rfloor,\qquad n>P^A B_h .
\end{equation}
Choose $a$ first so that the bound in
Lemma~\ref{tv:few} is less than $n/8$. Below,
the other polynomial factors in $P$ will depend
on $a$ and $d$ but not $A$. Choose $A$ last,
large enough for the explicit slack in all the
size estimates.

\paragraph{A test for a smaller region.}
We seek a set $R$ satisfying
\begin{equation}\label{tv:smaller}
              R\cap T=\emptyset,\qquad
              |N_G(R)|\le h,\qquad |R|>2B_h .
\end{equation}
Here the neighborhood is external. For a set
$M\supseteq T$ of polynomial size in $P$, inspect
every component $D$ of $G-M$ of size greater
than $3B_h$. If $D$ can be separated from $T$
by at most $h$ vertices, take such a cut $F$.
The union of the components of $G-F$ meeting
$D-F$ gives~\eqref{tv:smaller}, since its order
is at least $|D|-h$. We use ordinary vertex
cuts with deletable endpoints.

If this test fails, every component of $G-M$
separable at that price has order at most $3B_h$.
Even the union of $M$ and \emph{all} components of
$G-M$ of size at most $3B_h$ has order at most
\begin{equation}\label{tv:small}
           |M|+3(b+\Delta |M|)B_h .
\end{equation}
Indeed deleting one site increases the number of
components by at most its degree. We apply this
test with two successively chosen sets.

\step{Sample the large components}
Construct $S$ of polynomial size in $P$ such
that, after any $2b$ or fewer deletions, the
components missing $S$ have fewer than $s/(3b)$
sites in total. Put
\[
       l=\left\lfloor\frac{s}{20b^2(\Delta+1)}
                                         \right\rfloor .
\]
Take a spanning forest. From the leaves upward,
close a connected piece when the unassigned
subtree at a node has reached $l$ sites. Its
order is at most $1+\Delta l$. Close the remaining
sites of each tree as one last piece if needed.
Take one sample site per piece. Thus
$|S|\le n/l+b=P^{O_d(1)}$.
Only a piece containing a deletion can contribute
to an unsampled component, and
$2b(1+\Delta l)<s/(3b)$ by~\eqref{tv:margin}.

\step{The first set of cuts}
Put $T'=T\cup S$. Use Section~\ref{tv:two} with
arbitrary subset flags to obtain $M_1\supseteq T'$
containing a minimum separator for every pair of
subsets of $T'$. The cap $|T'|$ suffices.
Apply the test for a smaller region to $M_1$.
If it succeeds, use the recursion below.
In case of failure we have, for every $|X|\le b$
and every component $V$ of $G-X$ of size $>s/b$,
\begin{equation}\label{tv:flow}
                   \lambda_G(V\cap T',T)>\alpha b ,
\end{equation}
where $\lambda$ is minimum vertex separator size.
Indeed otherwise take a minimum cut $F\subseteq M_1$
of size at most $h$. In $G-(X\cup F)$ all but
fewer than $s/(3b)$ of the remaining vertices of
$V$ are connected to surviving members of $V\cap S$.
Any such vertex outside $M_1$ belongs to a component
of $G-M_1$ separated from $T$ by $F$. Thus
\eqref{tv:small} counts all such vertices, the
members of $M_1$ and the deleted vertices of
$V$, which belong to $F$. Its bound is less
than $s/(3b)$ by~\eqref{tv:margin}, contradicting
the size of $V$.

\subsection{Locating most of a minimum}\label{tv:twelve}

At a fixed query, order the components of the
survivor meeting $T$ by decreasing size. Every
other component can have color $z_0$. If for some
minimum the vertices in the terminal components
after the first eleven number at most $s$, then
the first eleven colors and $z_0$ suffice for
Lemma~\ref{tv:few}. Otherwise every minimum has
at least twelve components of size $>s/b$ meeting
$T$. Indeed there are at most $b$ terminal
components. We will use only this latter case
until the final reduction.

\begin{lemma}[Two groups of six]\label{tv:most}
If the first test for a smaller region failed,
every such minimum $X$ satisfies
\[
                        |X-M_1|\le 13b/50 .
\]
\end{lemma}
\begin{proof}
Take the twelve components $V_i$ of largest order
meeting $T$, and put $P_i=V_i\cap T'$. Let
$q=|X|$. Choose in $M_1$ a minimum cut $C$
between the union of the first six $P_i$ and
the union of the other six. Since $X$ separates
the two unions, $|C|\le q$. Write
\[
       j=|C\cap X|,\qquad
       R_i=X\cap\operatorname{Reach}_{G-C}(P_i-C).
\]

A separator from $P_i$ to $T$ is
\[
            \big(C\cap(V_i\cup X)\big)\cup R_i\cup(T\cap V_i).
\]
Indeed a path leaving $V_i$ must first encounter a
site of $X$. Up to and including that site it meets
the indicated part of $C$, or the first such site
is in $R_i$. A path ending inside $V_i$ meets
$T\cap V_i$. Apply~\eqref{tv:flow}.

No member of $X-C$ is reachable from both sides
of the six-against-six cut. Each therefore occurs
in at most six sets $R_i$. Summing over the
twelve components gives
\[
\begin{aligned}
  12\alpha b
      &\le\sum_i|C\cap V_i|+12j+\sum_i|R_i|
                                      +\sum_i|T\cap V_i|\\
      &\le(q-j)+12j+6(q-j)+b
       =12q-5(q-j)+b .
\end{aligned}
\]
Since $q\le b$, this yields
$5(q-j)\le(13-12\alpha)b=13b/10$.
Now $C\subseteq M_1$ proves the claim.
\end{proof}

\subsection{Three cuts for a remaining site}\label{tv:three}

Set $Q=N_G[M_1]$, the closed neighborhood.
Its size is polynomial in $P$. Use a second
polynomial set $M_2\supseteq Q$ containing
the following minimum cuts in $H=G-Z$, for
all $Z\subseteq Q$ and $U\subseteq Q-Z$.
\begin{enumerate}
\item Separate $U$ from $Q-(U\cup Z)$.
\item Separate $U$ from the same set together
with every site of $H$ vetoing a specified
color $z$.
\end{enumerate}
For the second cut $z$ and the veto parameters
are hidden. Use Section~\ref{tv:two}, placing
$Z$ in both endpoint sets in $G$. The scale is
$m+r+O(|Q|)$, since buying $Q$ suffices.
Apply the smaller-region test to $M_2$. Again
if it succeeds use the recursion below.

\begin{lemma}[Separating the entire remaining component]\label{tv:last}
Suppose neither test gave a smaller region.
In the twelve-component case there is a minimum
contained in the union of $M_2$ and the components
of $G-M_2$ of size at most $3B_h$.
\end{lemma}
\begin{proof}
Choose a minimum $X$ minimizing $|X-M_2|$.
Fix a compatible coloring. Use
\[
       Z=X\cap Q,\qquad X'=X-Q,\qquad p=|X'|.
\]
In $H=G-Z$ write $V_i$ for the components of
$H-X'$ meeting $Q-Z$, $Q_i=Q\cap V_i$ and
$z_i$ for their colors. This indexing is new.
Fix $v\in X-M_2$.

\step{One color}
For $U=Q_i$ take the second cut $B$ with color
$z_i$. It costs at most $p$ since $X'$ suffices.
Let $R$ be the reach of $Q_i-B$ in $H-B$.
It avoids the vetoes of $z_i$ and every other
$Q_j$. We claim $v\notin R$.

Otherwise put $X_R=X'\cap R$. As in the proof of
Lemma~\ref{tv:most}, another separator to the
same target is
\[
                 \big(B\cap(V_i\cup X')\big)\cup X_R .
\]
The target misses $V_i$ because its color is
permitted there. Every path leaving $V_i$ first
passes through $X'$. Unless it meets the displayed
part of $B$ by then, that first purchase is in
$X_R$. Minimality of $B$ now gives
\[
                     |B-(V_i\cup X')|\le |X_R| .
\]
Restore $X_R$, buy $B-(V_i\cup X')$ and color
$R\cup V_i$ by $z_i$. This color is allowed
throughout the union. Any neighbor outside the
union in $H$ belongs to the new purchase, by
the definitions of $V_i$ and $R$. With $Z$
still bought we get a solution of no greater
price. It restores $v$ and introduces payments
only in $M_2$, a contradiction. This is the step
that needs the extra veto targets.

\step{A minimal collection}
For every nonempty subcollection of the $Q_i$
consider one of the cuts in $M_2-Z$ with their
union as source. For one class use its second
cut as above. For several classes use the first
cut. All these cuts cost at most $p$ in $H$.
This argument is only for the proof. The algorithm
has already constructed the common set $M_2$.

If $v$ can never reach a surviving source after
the corresponding cut, the cut for the full
collection separates $v$ from $Q-Z$. Use the
empty cut if there are no classes. Otherwise
take an inclusion-minimal collection $I$ allowing
such reachability. It has at least two classes.
Its cut separates $v$ from every class outside
$I$ because $v$ reaches a surviving source.
Divide $I$ into two nonempty proper subcollections.
By minimality their cuts separate $v$ from
their respective sources. The union of these
three cuts separates $v$ from $Q-Z$ in $H$.

\step{Return to the original graph}
Add just $Z-M_1$ to this separator. A path in
$G$ from $v\notin Q$ to $T\subseteq M_1$ first
enters $Q$ outside $M_1$, since all neighbors
of $M_1$ lie in $Q$. A prefix avoiding $Z-M_1$
as far as this first entry is a path in $H$
to $Q-Z$. Thus we have a separator from $v$
to $T$ inside $M_2$ of size at most
\[
     3p+|Z-M_1|\le3|X-M_1|
                 \le39b/50<\alpha b
\]
by Lemma~\ref{tv:most}. As the separator lies
in $M_2$, it separates the whole component of
$G-M_2$ containing $v$. Failure of the second
test implies that this component has size at
most $3B_h$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{tv:cover}]
We give the reduction when $n>B_b$. If neither
region test succeeds, mark $T$, the set of
Lemma~\ref{tv:few} and the union in
Lemma~\ref{tv:last}. By~\eqref{tv:small} and
\eqref{tv:margin} this marks fewer than $n$
sites after choosing $A$ sufficiently large.
The constants in the polynomial bounds for
$\Delta,|S|,|M_1|,|Q|,|M_2|$ were fixed before
this choice. Every indispensable site of every
query is marked.

Bypass \emph{one} unmarked site, completing its
neighborhood to a clique, copying all its vetoes
to its neighbors and removing the site. For each
query some minimum keeps that site. Conversely
a solution extends at the common color of the
surviving neighbors, or at $z_0$ if there is
none. This step preserves each optimum and the
common interior color. Recompute the markings
before making another bypass.

If either test finds a region $R$ as in
\eqref{tv:smaller}, take $B=N_G(R)$ and recurse
on $R\cup B$ with $B$ as terminals. Omit edges
within $B$ but keep all vetoes. Add a predeletion
bit and a color vector per boundary vertex.
For bit $p_v$ and prescribed vector $w_v$ impose
the vetoes
\[
                         p_v,\qquad (z_j-w_{vj})_{j=1}^r .
\]
At the setting induced by a parent minimum, predelete
its boundary purchases and prescribe its surviving
colors. The colors at prepaid sites are immaterial.
The child has common interior color $z_0$ on $R$,
since $R$ misses the parent terminals. Its optimum
is at most $|B|$, even if the restriction of the
parent solution pays more. Its replacement agrees
at every surviving boundary vertex and can buy
further boundary vertices without harming the
exterior. Thus the union with the exterior purchases
costs no more.

Bypass in the parent all sites of $R$ omitted
by the returned child set. We have just exhibited
a minimum avoiding them simultaneously. The
bypasses use the parent edges and vetoes alone.
No child modification is imported. With empty
boundary drop $R$ directly. This step removes
at least $|R|-B_h>|R|/2$ vertices.

In each call a reduction of order is followed by
another degree reduction if necessary. All the
transformations lift purchases by their original
identities. The total of the initial orders of
the immediate child calls is at most four times
the initial parent order, since $|R|+|B|\le2|R|$.
The depth is $O(\log(b_{\rm top}+2))$. Each
iteration has polynomial work, and actual vetoes
are copies of input polynomials or terminal
prescriptions. This proves polynomial total time.
Stopping at order $B_b$ gives the asserted size.
\end{proof}
\section{Common controls for active rows of bounded rank}
\label{cr:single}

We prove the structural assertions of
Theorem~\ref{cr:main} in a more general form. In the active
tests of~\eqref{cr:table}, the rows can themselves
depend on the controls during selection. For a fixed setting of $m$ rational
controls $\theta$, each record has a row $p_i(\theta)$
of fixed dimension $r$. Its coordinates and the
activation test are bounded-degree polynomials, with
the bit bounds of Section~\ref{pts:setup}. A veto on
a color $z$ means $p_i(\theta)^{\mathsf T}z\ne0$ at
an active record. The palette of vectors $z$ may
depend on $\theta$.

We require one further input for a variable palette.
An infeasible collection of active rows, in any
subset of the records, must be recognized by a
polynomial list of bounded tuples with ordinary
nonvanishing guards. In other words, a collection
admits no common color if and only if it contains
a tuple with true guard. Include activation of each
record in the guard. For a fixed explicit matrix
and palette we can enumerate the forbidden bases
of size at most $r$ once and for all.

\begin{lemma}[A panel with unknown active rows]\label{cr:guard}
For a fixed support bound and fixed dimension,
write $t=k+m+2$ and use unit-price purchases. At
every fixed rate in $t$ we can offer linear sets
$T$. At every intended setting with a purchase
through $k$, some $T$ has the following property.
Each component of $G-T$ has a common permitted
color for every active record contained there.
One set of polynomial size in $t$ works
simultaneously in deterministic polynomial time.
\end{lemma}
\begin{proof}
The linear sets need a little more care than the
single polynomial set. Different centers may admit
many unrelated colors. We use the bounded dimension
to limit the number of colors needed near one site.

\step{A metric independent of the controls}
Let $h$ bound the tuple size, increased to at
least one. Designate one site in each support.
Use the path lengths of~\eqref{col:metric-bound},
one path from a common start to the designation
of each record in a forbidden tuple, charging
the whole support as well. The sum of the charges
must be at least one whenever the guard holds.
A feasible purchase meets every such family.
Use Lemma~\ref{filt:paths} at fixed rate or
Corollary~\ref{filt:pre} for a single set.
Call the total mass $M$.

Put $\delta=1/(256h(r+1))$. Include in $T$
all vertices of length at least $\delta/(8a)$
and disregard records meeting them. Use inclusive
distance in the remaining graph. In any ball
of radius $(34+24r)\delta$, the active rows
with designations in the ball admit a common
color, since otherwise the witnessing tuple
would have charge at most
\[
                  h\big((34+24r)\delta+\delta/8\big)<1 .
\]
Ignore components of diameter at most $4\delta$
and in every other component use the centers of
Theorem~\ref{col:panel}. Their total number is
$O(M/\delta)$. Each designation is assigned
to a center within $\delta$.

\step{Intervals of constant span}
For center $v$ let $W_v(R)$ be the span of the
active rows with designation at distance at most
$R$ from $v$. There are $r+1$ intervals
\[
      [R_j,R_j+22\delta],\qquad R_j=(12+24j)\delta,
                    \quad 0\le j\le r .
\]
The span can strictly increase at most $r$
times. At least one interval has
$W_v(R_j)=W_v(R_j+22\delta)$. Call $j$ a
possible level for $v$. Two centers within
$20\delta$ of one another with the same possible
level have the same span at its left endpoint.
Indeed each smaller ball is contained in the
other larger ball. This assertion only concerns
the proof at the intended setting.

\step{Group a few centers}
With $l$ centers in all, choose and enumerate at
most $4\eta l$ of them for a small fixed
$0<\eta<1/8$, and one level per chosen center.
Group the chosen centers by the components of
the graph joining equal levels at distance at
most $20\delta$. Assign each other center to
a chosen center within $8\delta$ if possible,
using fixed ties. Otherwise make it a singleton.

On the intended branch use possible levels.
One color annihilates the common span at the
chosen centers of a group. At a singleton with
no chosen center use any color annihilating the
span at radius $12\delta$. Use one hidden vector
per group. For a group take as sources all active
designations assigned to it and as targets all
active designations whose row rejects its vector.
Their distance is greater than $3\delta$.
Indeed a source is within $9\delta$ of an
appropriate center and all the relevant radii
are at least $12\delta$.

\step{Sum the cut values}
Use one copy of the graph per group. Integrate
\eqref{col:radius} on $[\delta/4,\delta/2]$.
A site can contribute in a copy only if its
distance from a source is at most
$\delta/2+\delta/(8a)$. Fix a site and suppose
$j$ centers have active designations this close.
The centers are pairwise at distance at most
$3\delta+2\delta/(8a)<4\delta$. Sample centers
independently with probability $\eta$. If any
one of the $j$ centers is selected, all of them
are assigned to selected groups. The selected
centers in these assignments are each within
$8\delta$ of an original contributing center.

Thus all selected centers used are within
$20\delta$ of one another, leaving at most
$r+1$ groups. When none of the $j$ is selected,
use the bound $j$. The expected number of
contributing groups is at most
\[
                r+1+j(1-\eta)^j\le r+1+1/\eta .
\]
By averaging as in Theorem~\ref{col:panel}
some enumerated sample gives total cut value
$O((r+1+1/\eta)M/\delta)$.

The source and target tests have bounded degree.
Apply Theorem~\ref{val:main} to the disjoint union
and include all offered original sites in $T$.
A remaining component containing any relevant
record contains a source. Since it contains no
target of that group, the group's color works
throughout. Enlarging $T$ only weakens the
required lists of records. The logarithmic cost
of the subset and level choices is
$O_r(1+\eta l\log(2/\eta))$. Choose the filter
rate first, then $\eta$, then the cut rate.

For a single set take every center as a singleton
without any enumeration. The number of centers
and the total cut bound, even summed separately
over all centers, are polynomial in $t$.
The polynomial part of Theorem~\ref{val:main}
suffices.
\end{proof}

\subsection{From connected supports to one common set}\label{cr:cross}

We need the following structural result, with
no assumption that the numerical values of the
controls can be found. Use the polynomial rows
and activation tests of Section~\ref{cr:single}.
Require polynomial bit bounds on the hidden
parameters and colors, as in Section~\ref{pts:setup}.
Allow positive integer prices, protection and
bounded positive hits with guards of the same
kind. Let $P$ be a set of $p$ observations and put
\[
                            t=k+p+m+16 .
\]
At a fixed setting a replacement must agree with
the reference purchase on $P$ and keep its actual
colors at surviving observations. We will prove
two size bounds for this same task.

\begin{lemma}[One offer for all settings]\label{cr:query}
In deterministic polynomial time we can select
a single set of $t^{O(\log t)}$ original sites
including $P$. For every feasible reference of
price through $k$ at an intended setting, there
is a feasible replacement on the set at the same
setting and no greater price, preserving the
observations.
\end{lemma}
\begin{proof}
The first three steps also prepare the linear
lists of Lemma~\ref{cr:offers}. We state the
sizes for both versions. Return the whole
ground if $k$ exceeds the input length in
the polynomial-time version.

\step{Remove the observed sites}
Fix a reference $X$ in the proof. Supply one
hidden bit per observed status and the actual
color vector of each held observation. Keep
their purchases separate, with exact cost.
For a record meeting $P$ require a positive
hit on $U_i-P$ if the record is active, all
its sites of $P$ are held and at least one of
their colors is forbidden by the row. This is
a bounded-degree guard. Use the original
activation times the product of the held bits
and the sum of squares of the indicated row
evaluations. Every intact connected record has
the same color on all its sites, which proves
the need for the hit. Conversely the hits
ensure that every intact record touching $P$
will be satisfied on restoring $P$ with the
specified colors. Remove the observed members
of the original positive clauses too, requiring
their survival in the new guard.

Transmit each held observation's color $w$ to
each surviving neighbor by the single equation
\begin{equation}\label{cr:transmit}
       \|z\|^2-2w^{\mathsf T}z+\|w\|^2=0 .
\end{equation}
This is a row test on the augmented color
$(z,\|z\|^2,1)$. Extend the old rows by zeros.
Using a single equation avoids having to consider
partial prescriptions. An incompatible collection
including a prescription is witnessed by two
different prescribed colors or one row failing
at the prescribed color. Their tests have
bounded degree. This preserves the witness
requirement of Section~\ref{cr:single}. All
edges inside $P$ already agree. Thus any solution
at these controls extends with the original
observed decisions and colors.

\step{Reserve actual hits}
After removing the observations use the cliques
of unit copies in Section~\ref{sl:point}, with
all choices of representatives in each record
and hit. Copy the reference by buying whole
groups. This preserves the conflict witnesses
by using their original records. Partial payments
can be undone by copying a surviving color.
At the end project each offered site to its
original name.

Offer a minimal subhitter of all active positive
clauses inside the reference by
Section~\ref{multi:defaults}. Use the single offer
of Lemma~\ref{S:lem:basis} at level one, or its
linear offers for search. Give each offered site
a flag activating the row that reads the last
constant coordinate of the augmented vector.
It forbids all colors there. Set these flags
exactly on the reserved subhitter. Such a row
gives its own singleton witness.

\step{Point conditions}
Apply Lemma~\ref{sl:project} once to all remaining
records. Its proof only uses linearity in the row.
Replace evaluation of a coefficient vector on
$(1,z,\ldots,z^s)$ by the dot product with the
augmented color vector. Use interpolated maps of
the corresponding constant order. The resulting
point conditions have the form
\begin{equation}\label{cr:pt}
                     f_i(\theta')\,p_i(\theta')^{\mathsf T}z=0 ,
\end{equation}
writing $z$ for the augmented vector and $\theta'$
for all current controls. They use a polynomial
number of scalars in $t$ for preprocessing and
$O_\epsilon(t)$ for linear offers. Every point
row is a copy of an original or newly added row
under a stronger guard. Use the conflict tuples
of those rows with their actual guards. The
projection keeps the reference feasible at the
intended specialization. Every subsequent
solution lifts at this setting. We will never
have to compute fresh projections inside a piece.

\step{One common interior color}
For the point conditions take a single polynomial
panel $T$ by Lemma~\ref{cr:guard}. Its size and
the number of controls are polynomial in $t$.
Give $T$ terminal status. At its sites predelete
the actual reference purchases and prescribe
the surviving colors conditional on survival.
Append the zero vector $\ast$ to the palette.
No original color is zero, because of the
constant coordinate. Thus the prescriptions
exclude $\ast$ on $T$, whereas $\ast$ satisfies
all the homogeneous point equations off $T$.

Theorem~\ref{tv:cover} now gives a single set
of $t^{O(\log t)}$ sites. The reference still
works. Any component using $\ast$ in a solution
on this set misses $T$, so it lies inside one
raw component off $T$. Recolor it by a common
permitted color of that raw component, available
by Lemma~\ref{cr:guard}. This satisfies all its
point conditions. The other components use
original colors already. Undo partial payments
and restore the observations. The single set,
projected to original sites and enlarged by $P$,
has the required guarantee.
\end{proof}

\begin{corollary}[Prescribing a trace]\label{cr:observe}
The same offer contains an affordable minimum
for each query that predeletes some observations
and prescribes colors on survival at others.
It also works when every observed purchase status
is prescribed exactly.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{cr:query} to a minimum of that
query with its actual coloring. Even if additional
purchases were allowed, the status-preserving
replacement is an admissible solution.
\end{proof}
\section{From the first set to a linear list}\label{sl:core}

For the linear lists use the first three steps of
Lemma~\ref{cr:query} at fixed rates. We have point
conditions~\eqref{cr:pt} of bounded degree on a
shared set of $O_\epsilon(t)$ controls and unit
prices. Fix the intended setting in the analysis.
It suffices to preserve a minimum of this point
problem. Its cost is at most the expenditure of
the original reference away from the observations.

Apply the single-set calculation in the last step
of Lemma~\ref{cr:query} to these point conditions.
Use the resulting set as the first eligible ground.
On a torso, transmit the point conditions of
each permanently held component to every eligible
neighbor and make these neighbors a clique. This
preserves the minimum on a covering choice. If
a surviving neighbor exists, it gives a common
permitted color. With none, take the color in the
solution that avoids the held component. Keep
one copy per destination and original occurrence.

Now apply the linear part of Lemma~\ref{cr:guard}
to these point conditions. We obtain a set $T$
of linear size. On a covering branch every raw
component off $T$ admits a common color for all
its active conditions, before further purchases.
This persists when restricting eligibility again,
as long as we retain $T$ except for prepaid sites.
Indeed a path off $T$ in the torso expands to a
walk off $T$ in the old graph. Every transmitted
condition comes from the same old component off
$T$. A point constraint never changes its row or
guard when it is transmitted.

Fix $K=O_\epsilon(t)$ bounding the controls, $|T|$
and the cap, with $K\ge16$. At the start of a round
let $n$ count the remaining sites and put
$u=\lceil\log_2(n/K)\rceil$. Stop at $n\le 2^{u_0}K$
for a sufficiently large fixed $u_0$. By the first
reduction $u=O(\log^2(K+2))$. At each round we
will keep a set of order at most
\begin{equation}\label{sl:shrink}
                K\,2^{O(\log^2(u+2))}
\end{equation}
preserving a minimum on a covering choice, with
logarithmic work and branching cost
\begin{equation}\label{sl:cost}
               O(K/u^4)+\log^{O(1)}(K+2)
\end{equation}
apart from polynomial input work. Components
without members of $T$ can be restored for free
and discarded at any step. If discarding them
already suffices, stop or start at the smaller
order.

\subsection{Keeping the pieces until their costs are known}\label{mv:delay}

For the common color problem of Theorem~\ref{cr:main},
an interior can contain restrictions described by unknown
parameters. A cut problem on its boundary need not record
these restrictions. We isolate the part of the proof
of Theorem~\ref{mv:lists} that makes no local replacement.

\begin{lemma}[A core and pieces with small boundaries]\label{mv:deferred}
Let $G$ have $n$ vertices and a set $T$ of at most $K$
named vertices meeting every component. Put
$u=\lceil\log_2(n/K)\rceil$ and suppose $u$ exceeds a
sufficiently large constant and $u\le\log^{O(1)}(K+2)$.
One can deterministically offer the following data.
\begin{enumerate}
\item A set $Z$ of at most $K$ vertices to prepay and
a core $W\subseteq V(G)\setminus Z$ containing $T\setminus Z$.
\item A map $\sigma$ from $W$ to at most $K u^{O(1)}$
symbols. Each component of $G-(W\cup Z)$ has at most
$u^{O(1)}$ neighbors in $W$. Its order is unrestricted.
\end{enumerate}
For every $X$ of size at most $K$ and every coloring $c$
constant on the components of $G-X$, some offer has
$Z\subseteq X$ and there is an assignment $d$ of colors
to the symbols such that
\[
        |\{v\in W\setminus X:c(v)\ne d(\sigma(v))\}|
                                  \le K u^{O(1)}.
\]
The logarithm of the number of offers and of the work
apart from a fixed input polynomial is at most
$O(K/u^4)+\log^{O(1)}(K+2)$.
\end{lemma}
\begin{proof}
Use Steps~2--5 of Section~\ref{module:M07} with the
following two changes. All references in this proof
to objects, the contact set $P$, and the quotient $H$
refer to those steps.

\step{Leave the light subtrees intact}
At Step~2 skip both the initial reduction and the
replacement of the light subtrees. Keep the same
sampling and prepayments, with $f=u^6$ and $L_0=u^{10}$.
Each peripheral is one connected light subtree with
at most $d=\max\{2,L_0(f+1)\}$ unpaid core neighbors.
No peripheral contains a name or a prepaid site.
An intact subtree agrees with each of its surviving
neighbors. The count of changes in the order uses
the original subtree sizes and is still $O(K(u+1))$.

In Step~3 a peripheral is a single object. If dirty,
it contributes itself and at most $d$ core contacts
to the exceptional objects. No bound on its order was
used in the witness packings, the two identifications
or the proof of Lemma~\ref{multi:links}. Thus with
the parameters of~\eqref{mv:parameters} we obtain the
same regions, roots and symbols. In particular
$D,g,q,L,L',\ell$ are now bounded by fixed powers
of $u$. The bad-region count is
\[
          4\ell^2(B_0+1)+B_0+K(d+2)=K u^{O(1)}.
\]
Keep the second prepayments in $P$ from Step~5.
The union $Z$ of all prepayments is a subset of $X$
on the intended branch. No other deletion or recoloring
of the witness has been made.

\step{Choose the new boundary of each region}
Use the same pairwise disjoint minimum token sets $V_R$
of Step~5. For each region $R$, retain in the new core
the positions in $R$ whose objects are split by $V_R$,
and all positions in $R$ adjacent to a peripheral split
by that cut. This retains at most $3L(1+d)$ positions
per region. Keep also all remaining core positions at
roots and high vertices, in particular all unpaid names.
These retained positions form $W$.

Every other core position of $R$ has all its tokens
in $V_R$. Each adjacent peripheral is regular and has
all its tokens there too. A neighboring core object
outside $P$ and outside $R$ then has a token in $V_R$
but its own marker outside. It is split. If it belongs
to another region, disjointness of the minimum token
sets makes it split by its own cut as well. The same
argument works for an edge through a regular peripheral.
Thus outside $W$ there is no connection between two
distinct regions. The neighbors in $W$ of a piece from
$R$ consist of retained positions of $R$, split core
objects at the cut, and unpaid contacts in $P$. Their
number is at most
\[
                    6L(1+d)+L'(f+1).
\]
Any remaining peripheral with no such interior neighbor
has at most $d$ core neighbors. Taking connected
components only decreases these bounds.

Retain each core position's proposed symbol. Outside
bad regions only the tainted positions at roots
and high vertices can disagree with their symbols.
Indeed in an untainted region the forest assignments
give the actual constant color, and there was no
change of the coloring on any light subtree.
A bad region has at most $3L(1+d)$ retained positions,
so the claimed exception bound follows. Finally
\eqref{mv:sides} and the charges for the guesses of
Steps~2--5 give the stated logarithmic cost. All
other powers of $u$ times powers of $\log(n+2)$
are polylogarithmic in $K+2$ in the stated range.
\end{proof}

\subsection{Paying on the core}\label{sl:snapshot}

Apply Lemma~\ref{mv:deferred}. Delete the prepaid
vertices, reserving their identities in the final
list. Write $W$ for the core and $I$ for a connected
component off $W$, with $B_I=N(I)\subseteq W$.
Call $I$ a piece. Fix a bound $b=u^{O(1)}$,
$b\ge1$, on $|B_I|$. The sets $B_I$ can overlap.
Each piece admits a single color on all its sites
before any further purchases because the core
contains the remaining members of $T$.

\begin{lemma}[One choice of the core states]\label{sl:coreprice}
Within~\eqref{sl:cost} one can offer a set $L$ of
$K u^{O(1)}$ core sites and a collection $\mathcal I$
of at most $K u^{O(1)}$ pieces. On a covering choice
there is a minimum $X$ in the current graph satisfying
\[
                   X\subseteq L\ \cup\ \bigcup_{I\in\mathcal I} I.
\]
We may include $T$ and the contacts of all offered
pieces in $L$. The proof uses a single coloring of
this minimum, giving a common choice of colors at
contacts shared by several pieces.
\end{lemma}
\begin{proof}
Use the proposal of Lemma~\ref{mv:deferred}
for the minimum before the prepayments and
retain its remaining purchases and coloring.
These are still minimum for the residual graph.
The proof follows the two applications in
Section~\ref{multi:defaults}. The new feature is
that a row anywhere in a large piece can rule out
a proposed color.

\step{Make the defaults constant}
Give each symbol a hidden vector of the fixed
color dimension. Write $d_v$ for the resulting
default at $v\in W$.
There are $e=K u^{O(1)}$ or fewer errors among surviving
core sites. A piece is dirty if some site in it is paid.
Activate the following positive rows when
$\|d_v-d_w\|^2\ne0$.
\[
 \begin{array}{ll}
     \{v,w\}&vw\text{ a core edge},\\
     \{v,w,I\}& v,w\in B_I,\quad v\ne w.
 \end{array}
\]
Here a piece index is a single auxiliary object.
The core buyers, surviving errors and dirty indices
hit all active rows. Offer a minimal subhitter as
in Section~\ref{multi:defaults}. Take $A$ to contain
$T$, the offered core sites and the contacts of
every offered piece. Temporarily keep $A$ and the
indicated pieces at their old states. There is no
need to store states at internal vertices of these
pieces. All their contacts are in $A$.

In each residual component all remaining core sites
have a common default, since consecutive core sites
on a path occur together in one of the rows.
For each such component use any one of its core
symbols for the value $z$. With no core site use
one extra hidden color from the palette.

\step{Locate contrary instructions}
Give each member of $A$ a hidden survival bit
and a color vector. Transmit the color of each surviving
member to its residual neighbors. An instruction
is contrary if it excludes $z$. A row $p_i$
with guard $f_i$ uses the test
$f_i p_i^{\mathsf T}z\ne0$. For transmission from
a site of survival bit $b_v$ and color $c_v$ use
$b_v\|c_v-z\|^2\ne0$. Both tests have bounded degree.

For a contrary instruction on a core site $v$
require a hit on $\{v\}$. For one in a residual
piece $I$ require hits on $\{v,I\}$ for all
$v\in B_I-A$. The same objects as before hit
every active row. An intact piece subject to
such an instruction would transmit a nondefault
color to each surviving core contact. Make
a second offer of a minimal subhitter, with
core sites $Y$ and piece indices $\mathcal Z$.

\step{Use one cut of small rank}
In the residual graph take as sources all of $Y$,
the pieces in $\mathcal Z$ and all other pieces
whose residual contacts are contained in $Y$.
This includes pieces with no residual contacts.
Every contrary instruction lies at a source.
The linkage rank from this set to the residual
core is at most
\[
                        r=|Y|+b|\mathcal Z| .
\]
Deleting $Y$ and all residual contacts of the
pieces in $\mathcal Z$ suffices, regardless of
the sizes of the pieces. Apply Lemma~\ref{em:default}
with these sources, residual core as the controlled
set and allowance $e$. Outside an offer of size
$(H+1)r+e$ all remaining core vertices can be kept
at their proposed colors, where $H$ is specified
below. The transmitted colors permit us to put
back $A$ and the temporarily omitted pieces in
their old states. No price increased, so the
result is still a minimum.

\step{Select only pieces requiring a purchase}
At sites in the core offer and $A$ use fresh
bits $b_v$ for survival and vectors $c_v$ for
actual color.
Elsewhere on the core use $b_v=1$ and $c_v=d_v$.
For each piece $I$ of the original division test
\[
 \begin{array}{ll}
 b_vb_w\|c_v-c_w\|^2\ne0 & v,w\in B_I,\\
 b_v f_i p_i^{\mathsf T}c_v\ne0 & v\in B_I,\quad
            i\text{ a point condition in }I .
 \end{array}
\]
Every piece with a successful test contains a
purchase. Use Lemma~\ref{S:lem:basis} to offer
all such indices, combining tests by sums of
squares. An unoffered piece can be restored at the
common color of its surviving contacts, or a raw
allowed color if none survive. This yields the
claimed minimum. Take $L$ to contain $A$, the
core offer and all contacts of the final offered
pieces. The temporary decisions made inside the
first collection of pieces are no longer imposed.

\step{Account for the sizes}
For each support call use the actual bound
$K u^{O(1)}$ on the number of controls and on the
support, and level $\max(1,\lfloor K/u^8\rfloor)$.
The output still has size $K u^{O(1)}$, and
the logarithmic work is within~\eqref{sl:cost}
by the calculation in Section~\ref{multi:defaults}.
Use $H=\lceil u^8(2+(e+r)/K)^2\rceil$ for the
rank sampler of Lemma~\ref{em:default}.
In~\eqref{em:sampler} at most $K/u^8$ objects
are guessed and the ratios have logarithms
$O(\log(u+2))$ at that upper bound. This gives
the same cost. All these operations occur a fixed
number of times. Only contact sets of size at
most $b$ were expanded.
\end{proof}
\section{Many partial cuts with the same controls}
\label{tc:shared}

Theorem~\ref{tv:cover} can reduce a graph whose
conditions are governed by $m$ unknown scalars.
What if the graph breaks into many pieces, each
with very few terminals but all depending on the
\emph{same} $m$ scalars? Applying that theorem
in each piece separately gives a factor depending
on $m$ per piece. We show how to pay for the
shared data only once.

\begin{theorem}[Simultaneous terminal cuts]\label{tc:all}
Let $K\ge1$ and $2\le u\le\log^p(K+2)$ for fixed
$p$. Use the unit-price problem of
Theorem~\ref{tv:cover} in several disjoint pieces.
Use at most $K u^c$ pieces with at most
$K2^u u^c$ vertices in total, for fixed $c$.
The polynomials at a vertex are of the form
\[
                         f(\theta,\chi,z)
\]
with a fixed degree bound. The $m\le K u^c$
controls $\theta$ are common. Each piece has
its own local parameters $\chi$ and palette of
color vectors $z$. In each piece there are at
most $u^B$ terminals, $u^B$ local parameters
and $u^B$ color coordinates, for fixed $B$.
A query is admissible if some color in each
piece is permitted at every nonterminal there
before any purchase.

For any fixed $g\ge1$ there are deterministic
offers of total size
\begin{equation}\label{tc:size}
                         K\,2^{O(\log^2(u+2))}
\end{equation}
per offer. For every joint admissible setting
one offer contains a minimum in each piece
simultaneously. We may include all terminals.
The number of offers and the construction time,
apart from a fixed input polynomial for the
latter, are bounded by
\begin{equation}\label{tc:work}
                 2^{O(K/u^g)+\log^{O(1)}(K+2)} .
\end{equation}
The input exponent is independent of $g$.
\end{theorem}

For bounded $u$ take the entire ground, enlarging
the constant in~\eqref{tc:size}. We can thus assume
$u$ sufficiently large for the fixed powers below.
Call a purchase indispensable in one piece when
every minimum there contains it. We first explain
why it suffices to mark just the indispensable
sites, then how to obtain such markings.

\subsection{Paying for the failure of two alternatives}

A construction at \emph{power $D$} will mean
that $D$ replaces $g$ in the denominator of the
exponent in~\eqref{tc:work}. Fix $C>c+B+g+5$. Put aside the pieces of order
greater than
\begin{equation}\label{tc:order}
                               2^u u^C .
\end{equation}
There are at most $K u^{c-C}$ such pieces. Each
minimum has size at most $u^B$, by buying the
terminals. Guess the union of their minima,
include it on the final offer and finish those
pieces. Choosing at most $K u^{c+B-C}$ vertices
of the whole ground costs $O(K/u^{g+2})$ bits by
the binomial bound, using only the empty guess
if the size bound is below one.

\begin{lemma}[From a marking to an offer]\label{tc:alternative}
Suppose that on every current collection with
$n$ sites in total and with~\eqref{tc:order}
one can offer sets of size
\begin{equation}\label{tc:quarter}
                   n/4+K\,2^{O(\log^2(u+2))}
\end{equation}
containing all terminals, with some set covering
the indispensable sites of every piece at the
given setting. The latter choice can depend on
the setting. Suppose the work and number of
offers obey~\eqref{tc:work} at any requested
fixed power. Then Theorem~\ref{tc:all} holds.
\end{lemma}
\begin{proof}
Choose constants $E>g+c+3B+8$ and $D_0>E+g+5$.
Use the marking at power $D_0$. Stop when the
order bound in~\eqref{tc:size}, with a sufficiently
large constant, has been reached. Until then
use only markings of at most $n/2$ sites.

\step{Two losses before an optimum is in danger}
Fix at the intended setting one minimum $X$
per piece. For each unmarked $x\in X$ fix another
minimum $X_x$ avoiding $x$. Suppose we sample
only unmarked sites and intend to keep them
all. In this piece we can do so without losing
every minimum unless the sample contains
a pair of distinct sites
\begin{equation}\label{tc:pair}
            x\in X,\qquad y\in(X-\{x\})\cup X_x ,
\end{equation}
with $x$ unmarked. Indeed a sample missing $X$
leaves $X$ available, and if only $x$ is sampled
there we can use $X_x$ unless the sample hits
it as well. There are at most $2u^{2B}$ such
ordered pairs per piece.

\step{Sample and pay for exceptions}
Take a pairwise independent sample of unmarked
sites with marginal
$\rho=2^{-\lceil E\log u\rceil}$. Use affine
binary maps as in Step~2 of Section~\ref{module:M07},
with one trial, enumerating seeds of
$\log^{O(1)}(K+2)$ bits. With probability at
least $3/4$, the number of pieces with a
sampled pair in~\eqref{tc:pair} is at most
$8K u^{c+2B}\rho^2$, by expectation and Markov's
inequality. The expected sample size is at least
$\rho n/2$, with variance at most its mean.
Above the stopping threshold the probability
of obtaining at least $\rho n/4$ sites is greater
than $3/4$ by Chebyshev's inequality.

Follow a seed satisfying both bounds. Guess
the exceptional pieces and their entire minima.
Choose the piece indices by a subset of
$K u^c$ indices of the indicated size. A
vertex within a named piece has an address of
$O(u)$ bits by~\eqref{tc:order}. The total
logarithmic cost for these guesses in one
round is
\[
                       O(Ku^{c+3B+1}\rho^2).
\]
For the indices use the binomial estimate with
the upper bound on the subset size. If the
bound is below one no index is sent. For the
sites only local addresses were used.

Finish those pieces, recording the guessed
payments. Elsewhere bypass every sampled site.
Complete the boundary of each connected sampled
set to a clique and transmit its vetoes to all
its neighbors. Use maximal such connected sets
and deduplicate by original occurrence per site.
This represents exactly the payments keeping
the whole sample. In a lift use the common color
of the surviving neighbors, or the interior
default if none survive. All sampled sites were
nonterminals, so the common default still works
off the terminals. Equation~\eqref{tc:pair}
ensures that no optimum price increases on the
chosen branch.

\step{Total work}
Discard a branch if fewer than $\rho n/4$ sites
were removed, counting the finished pieces too.
There are $O(u/\rho)$ rounds since the initial
ratio to $K$ is at most $2^u u^c$. The sums
of the marking and exception charges are bounded,
apart from the polylogarithmic terms, by
\[
      O\left(\frac{K u}{\rho u^{D_0}}
                     +K u^{c+3B+2}\rho\right)=O(K/u^g).
\]
The seed costs and other polylogarithmic terms
remain polylogarithmic. Finished pieces use at
most $K u^{c+B}$ payments. Adding all terminals
fits the same bound. Lifting preserves the paid
identities, proving the lemma.
\end{proof}

\subsection{Eliminating local parameters before a selection}
\label{tc:local}

A selection in the rest of the proof has a
number of independent inputs, one for each
current graph. We call such an input a job.
Different selections for one graph can also be
treated as different jobs. Each job has columns
depending on the common variables $\theta$ and
on local variables. We need to cover all exposed
columns for one common setting \emph{even if
the local settings exposing them differ}.

\begin{lemma}[The dimension charged to the common variables]\label{tc:wedge}
Use the regular reduction of Lemma~\ref{val:select},
with valuation variable $y$. Expand every column
in its local variables and keep separate rows
for their coefficients. Take a direct sum over
jobs, leaving $\theta$ unexpanded. Suppose the
total row dimension $R$ satisfies
\[
                       R\le K\,2^{O(u+\log^2(u+2))}
\]
and the remaining degree is bounded by a fixed
$d\ge1$. For one common setting, consider the union
of the columns exposed in their own jobs for at
least one local setting independent of $y$.
At any fixed power $D$ of~\eqref{tc:work} we
can offer sets of size
\begin{equation}\label{tc:dimension}
                           R\,u^{O(1)}
\end{equation}
covering this union. The exponent in this size
bound depends only on $D,d,c$, apart from constant
factors. The assertion also holds for ordinary
linear independence in place of regular reduction,
where exposure means lying outside the span of
the other columns.
\end{lemma}
\begin{proof}
After fixing $\theta$, projection to a job and
evaluation of its local monomials define a linear
map of the generated modules. It takes every
generator to the specialized generator in the
job, or to zero. Any dependence modulo $y$
times the module survives the map. Thus a
column exposed after either operation was already
exposed before it. This argument applies
independently to each column. In particular we
use no common assignment of the local parameters.

Take $j=\lfloor K/u^{D+3}\rfloor$. We may assume
$j\ge1$, since $u\le\log^p(K+2)$ and bounded
values were handled separately. At level
$i\le\min(j,R)$ the number of coefficient rows
of the exterior products in Lemma~\ref{val:select}
is at most
\begin{equation}\label{tc:wedges}
                        \binom Ri\binom{m+di}{di}.
\end{equation}
All subsets of the exposed columns through this
level are retained. Indeed, after specialization
the determinant of their exposing forms is a
unit on the subset and has zero constant term on
every other wedge of that size. The same regular
basis argument applies before specialization.

For $R\le j$ offer the retained sets themselves.
Otherwise take a frequency denominator strictly
larger than
\[
                (eR/j)\big(e(1+m/(dj))\big)^d
\]
and at most one larger than this value. Use the prefix
construction of Lemma~\ref{lc:containers} with
this denominator. Its proof uses only an upper
bound on the $j$th root of the number at level
$j$ and the presence of all the smaller subsets
of the set in question. Thus the size bound is
$O_d(R(1+m/j)^d)$, giving~\eqref{tc:dimension}.
In particular the local dimension occurs
\emph{linearly} even for $R$ much larger than $K$.

The logarithm of~\eqref{tc:wedges} is at most
$O(j(u+\log^2(u+2)))$ by the binomial bound,
using $2^R$ for the first factor when $R<j$.
Generating the levels by the proof of
Lemma~\ref{val:select} takes polynomial work in
these dimensions, the number of columns and
the bit bounds there. The number of offers is
bounded by the sum of the dimensions alone.
This gives~\eqref{tc:work} at the indicated power.
\end{proof}

\paragraph{Three applications of Lemma~\ref{tc:wedge}.}
All graph orders in a job are bounded by
\eqref{tc:order}. We use the following versions.
\begin{enumerate}
\item \emph{Activated separators.} Obtain a
minimum separator of value through $l=u^{O(1)}$
for each pair of endpoint sets specified by
bounded-degree tests. Use the exact scalar
transfers of Section~\ref{val:matrix}. For site
$v$ use one column
\[
                        F_{v^*}\otimes B_v(y)
\]
with both transfers projected to $l+1$ rows.
The forward transfer is independent of $y$.
By the proof of Theorem~\ref{val:main} each
member of the closest minimum cut is exposed
in this module. More explicitly, the forward
quotient kills sites outside the reachable
inputs and keeps the test of each cut vertex.
Inside the reach the reverse columns off the cut
are in $y$ times the module of the cut columns.
Those cut columns are independent. Reducing
modulo $y$ and killing the other cut columns
therefore exposes the required site.
Combine many ports at one site by a sum of
squares before constructing the graph. Including
the local parameters, the row dimension is a
fixed power of $u$ per job.

\item \emph{First entries.} For the first $l$
active entries of a list use the columns
\[
              f_i\, y^i(1,i,\ldots,i^{l-1})^{\mathsf T},
\]
where $f_i$ tests entry $i$. Any $l$ unscaled
columns are independent. After specialization,
every later column is in $y$ times the regular
span of the first $l$ active columns. If fewer
are active they are all exposed. Again the local
row dimension is $u^{O(1)}$.

\item \emph{A small number of colors on selected sites.}
Give a job with $b$ terminals a set of target
vertices $U$ and a number $s\ge0$. Mark every
indispensable site of $U$ for queries with a
minimum using at most twelve colors on the
surviving targets apart from at most $s$ of
them. Use only columns for $v\in U$ in
Lemma~\ref{tv:few}. Use the exact scalar transfers
on the full graph with projection to $b+1$
rows. For a minimum $X$ every indispensable
test column lies outside the span of $X$
and the tests of survivors of the specified
color, by Lemma~\ref{palette:link}. Thus the
same twelve factors used there and the two
polynomials on site identifiers isolate the
column of $v$. The roots of the second polynomial
need only include the exceptional surviving
\emph{targets}. With no columns for the other
vertices, their colors do not matter. The local
dimension is at most
\begin{equation}\label{tc:exception}
                         (s+1)u^{L_0}
\end{equation}
for a fixed $L_0$. The coefficients of the
second polynomial enter linearly. Use ordinary
exposure for this selection.
\end{enumerate}

All transfers use the same fixed set of public
indeterminates. The exact construction has
quasipolynomial cost in a graph of order at most
$2^u u^{O(1)}$, after combining guards at each
site. Thus its logarithmic cost is $u^{O(1)}$
apart from polynomial work in the input. The
local expansions have fixed degree, with the
separate linear factor in~\eqref{tc:exception}.
The degrees and bit lengths of the public
coefficients satisfy the same bounds times a
fixed input polynomial by the minor calculation
of Lemma~\ref{val:pivot}. In particular we never
raise the original input length to a power
depending on $u$.

\paragraph{A bound for one graph.}
Some steps need a polynomial number of selected
sites \emph{per graph}. Suppose there are $q$
current graphs with between $w$ and $2w$ targets
each. Use one selection on their direct sum,
including all the $u^{O(1)}$ lists or cuts needed
per graph. In the first two applications the
total number of selected columns is at most
$q u^L$ for a fixed $L$. If a graph receives
more than $u^{L+f}$ columns, mark all its targets
and finish that graph. At most $q/u^f$ graphs
can have this property. The fraction of the total
target weight marked in this way is at most
$2/u^f$. We do this in dyadic ranges of target
sizes. For~\eqref{tc:exception} we use the
aggregate size directly.
\subsection{Recurse on the targets, allowing the graphs to overlap}
\label{tc:targets}

\begin{proof}[Proof of Theorem~\ref{tc:all}]
It remains to construct~\eqref{tc:quarter} at
power $D_0$ of Lemma~\ref{tc:alternative}. Work
one depth at a time on the pieces after the order
cutoff~\eqref{tc:order}. A node has a graph $G$,
a terminal set $T$ of size $b$ and a target
set $U$ of size $w$. We are to mark the members
of $U$ indispensable at the common setting of
$\theta$ for any admissible local choice. At the
root of a piece every site is a target. Mark the
terminals in $U$ and remove them from the targets.
With no terminals a minimum costs zero. In all
remaining nodes let $h=\lfloor39b/40\rfloor$.

\step{The recursion rule}
For $R\cap T=\emptyset$ with external neighborhood
$B'$ of order at most $h$, give a child the graph
on $R\cup B'$ without edges internal to $B'$.
Its terminals are $B'$. Keep all vetoes and allow
new local controls for predeletion and color on
the boundary. Give it any specified subset of the
targets in $R$. As in the last step of
Theorem~\ref{tv:cover}, the parent solution gives
one setting on this boundary. Its restriction
must be minimum in the child. A cheaper solution
could be combined with the exterior, since any
additional boundary purchases preserve feasibility
there. The same argument shows that an indispensable
target in $R$ stays indispensable in that child
query. We may use overlapping regions for children,
provided their target sets are disjoint. We are
only locating indispensable vertices, without
putting together these child solutions.

The local parameters on any path still number
$u^{O(1)}$ by the geometric decrease in $b$.
New prescriptions have bounded degree and actual
vetoes are only copied. A graph in a child has
order at most~\eqref{tc:order}.

\step{Remove target sets behind small cuts}
Choose a constant $a$ as specified below.
If $s=\lfloor w/u^a\rfloor<16b^2$, mark all
targets and finish. Otherwise put
$l=\lceil s/(4b)\rceil$. For every set $C'$
of at most $h$ vertices consider the union
of the components of $G-C'$ disjoint from
$T$. While some such union contains at least
$l$ unassigned targets, give this union as
region to a child and assign to it all those
targets. No graph is changed. There are at
most $w/l=u^{O(1)}$ such children. In the
residual target set $U'$ every such union
contains fewer than $l$ targets. Enumerating
all the cuts costs $2^{u^{O(1)}}$ operations
per node by~\eqref{tc:order}.

Apply the twelve-color calculation
\eqref{tc:exception} on $U'$ with allowance $s$.
Fix a local query with an indispensable residual
target still missed at the covering choice.
In every minimum $X$ at least twelve components
of $G-X$ meeting $T$ each have more than $s/b$
members of $U'$. Otherwise, order the terminal
components by residual target count. Those after
the first eleven have at most $s$ such targets
together, and the components missing $T$ can
all use the interior default. This would be
a query covered by the twelve-color calculation.

\step{Sample before reducing the degree}
For every set $X$ of at most $b$ sites, every
component $V$ of $G-X$ with $|V\cap U'|>s/b$
and every $|C'|\le h$, use the set
\[
           V\cap U'\cap
                 \operatorname{Reach}_{G-C'}(T-C').
\]
It contains at least $s/b-h-l\ge s/(2b)$
vertices by the residual target bound. Greedily
hit all these sets by $S\subseteq U'$. Among
at most $(|V(G)|+2)^{O(b+1)}$ sets, some site
hits at least a fraction $s/(2bw)$ of the
remaining ones. Thus $|S|=u^{O(1)}$, and
enumeration and greedy selection again take
$2^{u^{O(1)}}$ operations. For every such $V$,
\[
                        \lambda_G(V\cap S,T)>39b/40 .
\]
A smaller cut $C'$ would contradict the hit
for that very cut.

Put $T'=T\cup S$. The ordinary polynomial
selection of Theorem~\ref{val:main}, with just
local subset flags, gives $M_1\supseteq T'$
of order $u^{O(1)}$ containing a minimum separator
between every two subsets of $T'$. For a missed
query apply Lemma~\ref{tv:most} to the twelve
components just found, using the displayed flow
bound in place of~\eqref{tv:flow}. Its proof
uses only these cuts and $|X|\le b$. We obtain
\begin{equation}\label{tc:outside}
                         |X-M_1|\le13b/50
\end{equation}
for every minimum at that query.

\step{Bound the degrees at $M_1$ only}
A degree bound polynomial in the number of common
parameters would be too expensive. Instead process
each $x\in M_1$ in turn, making one simultaneous
selection per step over all current nodes.
In $G-x$ put $A=N_G(x)-T$. Use the activated
separator calculation of Section~\ref{tc:local}
from $A$ to $T-\{x\}$ together with every
nonterminal vetoing a free color $z$ of the job.
Use cap $2b$ and the separate bounds per graph.
If a minimum $X$ holds $x$ at color $z$, then
$X\cup(T-\{x\})$ is a separator at that cap.
Thus one offer $L$ contains a separator for
every color used at $x$ in any such minimum,
over all the local settings in question.

Take a public minimum cut $C'$ from $A$ to
$(T-\{x\})\cup L$ in $G-x$. It costs at most
$b+|L|$. Let $R$ be the reach from $A-C'$
after this cut. It contains no terminal, and
every color used at $x$ by a current minimum
is permitted throughout $R$. A path from $A$
to a veto of that color would have crossed $L$.
Copy every veto of $R$ to $x$. Replace its
edges to $A$ by edges to $C'$, keeping its
terminal neighbors.

This is the second step of Lemma~\ref{tv:degree}.
For clarity, when $x$ survives in a component
$V$ of a minimum $X$, minimality of $C'$ gives
\[
                 |C'-(V\cup X)|\le |X\cap R|.
\]
The proof uses the first entrance into $C'$.
Restore $X\cap R$, buy $C'-(V\cup X)$ and give
$R\cup V$ the color at $x$. The copied vetoes
permit this on a covering choice. Conversely
a solution after the change lifts with the same
purchases, recoloring $R$ from $x$ when $x$
survives. Therefore later minima lift to earlier
minima on the same paid sites. Indispensability
and~\eqref{tc:outside} persist where needed.
We do not need the flow bound to persist.

A later operation adds at most one edge at
a previously processed site. Hence
$Q=N_G[M_1]$ in the resulting graph has order
$u^{O(1)}$.

\step{Which remaining components need attention?}
Find $M_2\supseteq Q$ by the two cut selections
of Section~\ref{tv:three}, now using the common
variables once as in Section~\ref{tc:local}.
Use local flags for the two subsets of $Q$
and a local vector for the one color whose
vetoes enter the cut. Use cap $|Q|$ and the
separate bound per graph. Mark every residual
target in $M_2$.

For the missed query choose a minimum $X$
minimizing $|X-M_2|$ in this graph. The proof
of Lemma~\ref{tv:last}, up to its final use
of the region test, gives the following fact.
For every $v\in X-M_2$, the component of
$G-M_2$ containing $v$ can be separated from
$T$ by at most $3|X-M_1|\le39b/50$ sites of
$M_2$. Thus at most $h$ suffice.

There can be many components of $G-M_2$. In a
fixed order retain the following indices.
\begin{enumerate}
\item For each pair of distinct sites of $M_2$,
the first $b+1$ components adjacent to both.
\item For each $x\in M_2$ and color $z$, the
first $b+1$ components adjacent to $x$ having
some veto of $z$. Use the first-entry selection
of Section~\ref{tc:local} for these lists, with
a disjunction of vetoes per component and the
separate bound per graph.
\end{enumerate}
Take shorter lists in full. A component with a
purchase must be among the retained indices.
If it has surviving contacts of two colors, each
of $b+1$ earlier components for that pair would
also need a purchase. The same holds for a
contact whose color is vetoed in the component,
using the second list. Otherwise one can restore
the entire component at its common contact color,
or at the default if it has no surviving contact.
This would decrease the minimum. This argument
needs no degree bound at $M_2-M_1$.

In a retained component with fewer than $w/u^A$
residual targets, mark those targets. For each
other retained component with targets, try all
subsets of $M_2$ of size at most $h$ for a
separator from $T$. If successful use the
region reachable from the component after that
cut as a child. Give it just the remaining targets
of this particular component of $G-M_2$. A
component with no such separator needs no action
by the preceding bound. All child target sets
are disjoint, including those assigned earlier.
This proves coverage inductively.

\step{Order of the constants}
We give the bounds to justify~\eqref{tc:quarter}
and the summation over depths. The per-round
marking uses the current total order $n$.
\begin{enumerate}
\item Fix $C,E,D_0$ first as above. At each
depth take the twelve-color selection at power
$D_0+5$. Its multiplier in~\eqref{tc:dimension}
and the exponent $L_0$ in~\eqref{tc:exception}
are independent of $a,A$. Choose $a$ so that
the aggregate number marked by these selections
at one depth is at most $n/u^3$, using
$s+1\le2w/u^a$ and $\sum w\le n$.
\item The sample bound and the exponent $L_1$
in $|M_1|\le u^{L_1}$ are now fixed. Use power
$D_0+L_1+10$ for the degree steps, the second
cuts and the ordered selections. In the separate
caps of Section~\ref{tc:local} use $f=L_1+8$.
Each operation across all dyadic classes costs
at most $2n/u^f$ marks from graphs exceeding
their caps. Successively this bounds $Q$, $M_2$
and the number of retained component indices
per graph by powers of $u$ independent of $A$.
There are at most $u^{L_1}$ degree steps.
\item Choose $A$ so large that marking the small
retained components costs at most $w/u^3$ per
node. The number of children per node is at most
$w/l+u^A$. The depth is $O(\log(u+2))$ by the
decrease of $b$. Hence there are at most
$K\,2^{O(\log^2(u+2))}$ nodes. All terminal
marks, small target sets and $M_2$ marks together
fit~\eqref{tc:size}. All other charges over the
depths sum to less than $n/4$ for sufficiently
large $u$.
\end{enumerate}

At each selection take the direct sum over
the current depth and weight class, with all
the lists of that step. The summed row dimension
satisfies the hypothesis of Lemma~\ref{tc:wedge}
by the node count and~\eqref{tc:order}. Its
implicit constant may now depend on $A$.
It does not affect the multiplier used in
choosing $a$. There are $O(u)$ dyadic classes,
so the stated power margins pay for all steps
and depths. The coefficient work and the local
enumerations contribute only $\log^{O(1)}(K+2)$
to the exponent apart from polynomial input
work. Every choice at one step covers the
required local specializations on at least
one branch for the same common $\theta$.
This proves~\eqref{tc:quarter} at the required
power. Lemma~\ref{tc:alternative} finishes the
proof.
\end{proof}
\section{Completing the list and checking the original graph}
\label{cr:linear}

\begin{lemma}[One exchange for all the components]\label{cr:offers}
Under the assumptions of Lemma~\ref{cr:query},
at every fixed rate in $t=k+p+m+16$ we can
deterministically offer linear lists of original
sites with the same replacement and observation
guarantee. For a given setting and reference
purchase one list suffices, independently of
the number of components.
\end{lemma}
\begin{proof}
Use the point conditions and the first eligible
ground in Section~\ref{sl:core}. At each round
take the core $W$, its offer $L$ and the pieces
$\mathcal I$ in Lemma~\ref{sl:coreprice}. Let
$X$ be the minimum of the current point problem
supplied by that lemma on a covering choice.
Recall that the core purchases are in $L$ and
that each unoffered piece is intact.

\step{One local minimum per piece}
For each offered piece $I$ with contacts $B_I$
use the graph on $I\cup B_I$ with the edges
internal to $B_I$ omitted. Give the contacts
separate copies in these local graphs. Include
all point conditions in $I$ with their unchanged
shared parameters. The only terminals are $B_I$.
Predelete $X\cap B_I$ and prescribe the color
of each remaining contact on survival, using
one local bit and one local vector per contact.
These local settings describe the intended
replacement. The algorithm does not know them.

Each piece has a common color on its interior
before any purchase, by the panel property.
Buying all contacts therefore suffices.
There are at most $K u^{O(1)}$ pieces and at
most $K2^u u^{O(1)}$ sites in their disjoint
union, including contact copies. The number
of contacts at one piece is $u^{O(1)}$. Thus
Theorem~\ref{tc:all} at power four gives, within
\eqref{sl:cost}, an offer of size~\eqref{sl:shrink}
containing a minimum $Y_I$ in each piece at once.

\step{A contact pays at most once}
The restriction of $X$ is one feasible local
solution. Every old payment at a contact was
required. Subtracting those payments gives
\begin{equation}\label{cr:contact}
            |Y_I\cap I|+|(Y_I-X)\cap B_I|
                         \le |X\cap I| .
\end{equation}
Take the union of the local purchases, retaining
$X\cap W$. Even a contact bought in many pieces
is charged at most the sum of its local payments.
A surviving contact has the same prescribed
color in all of them. An additional purchase
in another piece merely restricts the local
coloring. The core and unoffered pieces remain
feasible by restriction. Summing~\eqref{cr:contact}
shows that the price has not increased. This
is again a minimum.

\step{Repeat on the smaller ground}
Keep the core offer, all contacts of the offered
pieces, the local offers and the unpaid members
of $T$. Discard the temporary contact prescriptions.
Prepayments are permanent and their original
identities stay on the final list. Restrict the
point conditions by the torso as before. By
\eqref{sl:shrink} the new value of the logarithmic
ratio is $O(\log^2(u+2))$, at most $u/2$ above
a sufficiently large cutoff $u_0$.

Sum~\eqref{sl:cost} backwards from the last
large round. The logarithmic cost is
$O(K/u_0^4)+o(K)$ apart from a fixed input
polynomial. The maximum product of the branching
bounds along a path bounds the number of leaves.
The work on input data occurs once per visited
node. Cap all resources at the public bounds.
At termination take the whole remaining domain,
of order at most $2^{u_0}K$, and add the prepaid
names. Choose $u_0$ after fixing the earlier rates.

Finally project the copies to original sites,
add the observations and use the lift of
Lemma~\ref{cr:query}. This proves the assertion
for connected supports, activated positive
clauses, protection and integer prices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cr:main}]
The matrix is fixed. We can enumerate all
tuples of at most $r$ records admitting no
column that vanishes on them all. Every illegal
collection contains such a tuple, by taking
a basis. Use the product of the activation
tests for each tuple. Lemmas~\ref{cr:query}
and~\ref{cr:offers} give the structural assertions.
For the linear-list construction each control
setting can be represented by the same $m$
Boolean bits among the rational controls.

On a linear list take the span of active rows
as join, accepting those spans annihilated by some
given $z_c$. The height is at most $r$. A basis
and a scan of the palette decide permission.
Use Corollary~\ref{eg:domain} on the original
records, including the Boolean controls in the
certificate and enforcing the positive hits
on the actual purchase bits. Interleaving
gives the time bound. After recovering the
purchase and controls a scan of the palette
gives all component colors.

\step{Return to a small instance}
Take the single domain of size $t^{O(\log t)}$.
We describe the circuit explicitly to avoid a
dependence on the bit length of the matrix.
Use a torso on that domain and a Boolean circuit
for connectivity there. For every forbidden
tuple just enumerated require that its records
not all be active and intact in one component.
This uses their actual guards and the survival
of their bounded supports. For a connection
between two sites outside the domain it suffices
to know whether they belong to the same permanently
held component. If they do not, enumerate their
possible surviving domain contacts and test the
connection of the two contacts in the torso.
With one or both ends on the domain use these ends
as their own contacts. A tuple needs connections
only from its first record to all others, using
one site per support. Forbid each combination of
these witnesses.

The resulting bounded-width clauses use only
domain, control and connection bits. Deduplicate
the clauses, including the positive hits and
the tests on the controls. Truncate prices at
$k+1$ and include a binary addition circuit.
This has size polynomial in the domain size,
$m$ and $\log(k+2)$. It involves neither the
input vectors nor a rational witness.

Convert the circuit to clauses of size at most
three and use the Vertex Cover reduction described
in the proof of Theorem~\ref{rc:kernel}. Give the
cover vertices unit price and encode its edges
as positive pairs, with one permissible color
and no restrictive records. This return uses
the model with positive hits including pairs.
For $r\ge2$ one can also return without additional
clauses. Give each cover vertex $i$ a singleton
record allowing just color $i$. The matrix with
entry $i-j$ has rank at most two and precisely
the required zeros. Use the cover graph itself.
A survivor is feasible exactly when independent.
This gives the claimed kernel.
\end{proof}

\subsection{Returning to short lists}\label{sl:small}

\begin{proof}[Completion of the proof of Theorem~\ref{sl:main}]
For each list $L_i$ take as $p_i$ the row of
coefficients of $\prod_{c\in L_i}(z-c)$,
with zeros through degree $s$ where needed.
An empty list gives the constant one. Use
$(1,c,\ldots,c^s)$ as the vector for color $c$.
The resulting matrix fits~\eqref{cr:table}.
Apply Lemma~\ref{cr:offers} and check the resulting
linear offers directly by Lemma~\ref{sl:check}.
Interleaving and threshold search give the time
bound and recover the purchases. We proved both
kernel assertions in Section~\ref{sl:torso}, using
the sharper marking rule for unconditional lists.
\end{proof}

\begin{corollary}[Lists on points and hyperedges]\label{sl:hyper}
Form the incidence graph of an arbitrary hypergraph,
allowing purchases of points and whole hyperedges.
Place a short list of colors at any subset of the
sites of either kind. Each connected component must
admit a common color. With the same triggers and
positive hits the first two bounds of
Theorem~\ref{sl:main} hold without a rank bound.
If every point has an unconditional list, or
every hyperedge does, the kernel is polynomial.
\end{corollary}
\begin{proof}
Use a point record at the corresponding incidence
vertex. The unlisted vertices in the last case
form an independent set, so $h=2$ suffices for
part~(3).
\end{proof}
\section{A request with a separate owner}\label{sl:owners}

An edge record of Section~\ref{sl:setup} applies
only when both ends survive. In particular a path
between them is already available when the record
applies. We now permit the second site to be
arbitrarily far away, even in another graph.

An \emph{owned request} specifies an ordered
pair $(x,v)$ and a color. It prescribes that color
at $x$ whenever $x,v$ both survive. Call $v$ the
owner. Each pair is fixed in the input. Its color
can be given by a table on a bounded number of the
Boolean controls, with a value for every setting.
There is no further guard that can switch off the
pair. An owner may have its own requests.

\begin{theorem}[One outside owner]\label{sl:outside}
The linear list and subexponential search assertions
of Theorem~\ref{sl:main} still hold with arbitrarily
many owned requests. Both the graph and the palette
are unrestricted. The parameter is $k+m+16$.
\end{theorem}

We need a version of the ordinary list calculation
with colors specified only in the proof.

\begin{lemma}[Conditional colors at named sites]\label{sl:named}
In the unit-price point-list problem on an arbitrary
graph use ordinary bounded-degree polynomial guards
on $m'$ common rational controls. Designate $p$ sites.
At a setting we may require purchase of any designated
sites and prescribe one color on survival at any of
the others. The designated choices can depend on the
setting. There are fixed-rate linear offers at scale
$k+m'+p+16$ covering a minimum for every affordable
choice. Additional purchases of designated names
are allowed.
\end{lemma}
\begin{proof}
Use the polynomial encoding of a short list
from Section~\ref{sl:small} and apply
Lemma~\ref{cr:offers} with all designated sites
as observations. Take a minimum subject to
the requested predeletions and colors at the
given setting. Its actual statuses and surviving
colors meet those requirements. The lemma even
preserves all of them. We do not have to impose
the extra equalities on unknown hidden values
in a numerical verifier.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sl:outside}]
Expand integer costs and protections as in
Section~\ref{sl:point}, using every pair of
representatives for an owned request and one
representative if $x=v$. Restoring a partially
bought clique is valid since the requirement
already applied to its surviving copies whenever
the owner group had a survivor. Reserve a minimal
subhitter for the ordinary positive hits and apply
Lemma~\ref{sl:project} to the ordinary connected
records at the reference $X$. We work with the
resulting point lists. All sites are eligible.

\step{Find the parts that have owners}
For a pair $(x,v)$ use in Theorem~\ref{col:panel}
a singleton color list at $x$ with support
$\{x,v\}$. Include a second copy at $x$ with
support $\{x\}$, activated additionally by the
\emph{old} survival of $v$. A table for the label
gives one public singleton per possible entry,
with its Boolean guard. The reference is feasible
for all these tests. Include the ordinary lists
and enlarge the resulting panel $P$ by the whole
positive-hit offer. We will prescribe the old
purchases on $P$ and the old colors conditional
on survival there. This takes linearly many
controls. In particular the reserved hits persist.

At a held panel site $x$ with an owned request
contrary to its old color, require its owner
to be bought. These owners are old purchases,
so their union has a linear offer by
Lemma~\ref{S:lem:basis}. Write $D$ for the
required owners outside $P$. If $x$ was bought
in $P$ its requests cannot act. For an off-panel
site $x$ with owner in $P$ keep the ordinary
point copy guarded by the old survival of the
owner. This may be stronger than needed if the
owner is bought later.

Call a component $C$ of $G-P$ mixed if it has a
site $x$ with an owner outside $P$. This is a
public property. Call all other parts pure.
In a mixed $C$ take the color of the first such
pair in fixed order as its default $d_C$. All
off-panel pairs there prescribe that same color,
and every active ordinary list there permits it,
including at old buyers. This follows from the
two copies used for the panel, since one member
of every pair's table is active at every setting.
In particular no separate unknown is needed per
component.

\step{One fixed directed graph}
Let $M$ be the union of the mixed parts.
On $M$ bidirect the ordinary edges and add
\emph{one fixed arc} $x\to v$ for each owned
request with both positions in $M$. These arcs
are used only for locating purchases. They
do not require equality of colors. Use the
following two sets of ports.
\begin{enumerate}
\item For $x\in C$ in a mixed part, start at $x$
if it has a neighbor in $P-X$ of old color
different from $d_C$. Also start at all of $D\cap M$.
\item Target $D\cap M$ and every site in $M$
with some off-panel owner outside $X$, even
if that owner is in a pure part.
\end{enumerate}
Starts use the old panel flags and inequality
of colors. Targets use the corresponding old
survival polynomial or flags on the offer for $D$.

Let $A$ be the reachable sites after deleting
$X\cap M$. They miss all targets. Indeed ordinary
reachability from a surviving start stays in a
component of nondefault color. Every off-panel
owner of such a site must have been bought.
Thus no added arc can be traversed, and no
target survives in this reach.

\step{Two nested cuts}
Take the source-closest minimum separator $W_0$
with reachable sites $R_0$. Use Theorem~\ref{val:main}
to obtain a linear offer containing $W_0$.
Reachability in $R_0$ has ordinary guards on
linearly many controls. Introduce one bit per offered site. For the
coverage proof set it to the site's actual
reachability in the first cut. For a site off
the offer, use a path entirely off it from an
active start, or one last exit from a reachable
offered vertex followed by such a path. All
suffix tests are static in the fixed directed
graph. Take disjunctions by sums of squares.

Let $D'$ consist of the off-panel owners of
all sites in $R_0$. They belong to $X$ by
the target definition. Offer them by
Lemma~\ref{S:lem:basis}. Reserve the pure
members of $D'$ as purchases and add its mixed
members to the target set. Keep every first
target and leave the directed graph and all
starts unchanged. The old purchase still
separates. Use Theorem~\ref{val:main} again
to obtain the source-closest minimum cut $W$
and write $R$ for the new reachable sites.
Then
\begin{equation}\label{sl:reach}
 \begin{aligned}
              R&\subseteq R_0,\\
   x\in R,\ (x,v)\text{ an owned pair},\ v\notin P
     &\quad\Longrightarrow\quad
           v\in W\cap X\ \text{ or }\ v\in D'-M .
 \end{aligned}
\end{equation}
For the first inclusion take the closest source
shores in the split graph, imposing the target
outputs as forbidden positions. Their intersection
is feasible for the larger target set and their
union for the smaller one. Submodularity and
optimality make both minimum. Closestness of
the second shore proves the inclusion. For the
second implication a mixed owner $v$ is a new
target, but its input is reachable by $x\to v$.
Thus its gate is in $W$. A pure owner was reserved.

\step{Pay the second cut only where necessary}
Put $Q=M-(R\cup W)$. In the mixed parts take
\[
                       (X\cap R)\ \cup\
                                (W\cap(X\cup A)).
\]
Its cost is at most $|X\cap M|$. To see this take
$|W|$ disjoint paths from the starts to the final
targets. Each meets $W$ exactly once. For
$w\in W\cap A$ the suffix after $w$ is nonempty
and stays in $Q$, since a return to $R$ would
make a target reachable. It contains an old
buyer since the target was unreachable after
the old purchases. The suffixes are disjoint,
giving $|W\cap A|\le |X\cap Q|$. All sites of
$D\cap M$ are in $W\cap X$ by the trivial paths.

Keep the old colors on $A\cap R$ and use each
part's default on all other mixed survivors.
An old held neighbor in $R$ of a site in $A\cap R$
belongs to $A$, and such a held neighbor in $W$
has now been bought. There is no ordinary edge
from $R$ to $Q$. Any mixed site adjacent to a held
panel site of contrary color is a start. If it survives
in $R$, it survived at $X$ and belongs to $A$.
In $W$ it cannot survive. An old purchase there
is retained and an old surviving start belongs
to $A$. No start is in $Q$. These facts give
agreement across every surviving edge. Each ordinary
list is satisfied since either the old color was
retained or its default is permitted. Keep the old
payments and colors in pure parts and on $P$.

\step{Return to point lists}
On the original undirected graph retain all ordinary
lists including the copies for held panel owners.
Prescribe the panel statuses and colors as above.
Force the payments of $D$, $D'-M$ and
$W\cap(X\cup A)$, and prescribe the default on
the other sites of $W$ on survival. Do not impose
any remaining owned requests in this last call.
These are conditional prescriptions on a linear
set of possible names. For instance membership
in $W\cap(X\cup A)$ needs flags only on the
second cut offer. The preceding calculation gives
a witness through the original price. Apply
Lemma~\ref{sl:named}.

To lift any resulting answer, recolor by its
default each surviving component within a mixed
part that touches no surviving panel site.
The ordinary lists there permit it. Each
nondefault component must now contain a neighbor
of a surviving panel site of that nondefault
color. It contains a start and cannot meet $W$
because of the default prescriptions. Thus it
lies in $R$ and all its off-panel owners were
actually paid by~\eqref{sl:reach}. The remaining
requests hold by the default or by the panel
conditions. Extra panel purchases only relax
those conditions. This proves the structural
assertion.

On any offered purchase set the owner's actual
survival is either constant or a single literal.
Insert it into the Boolean trigger of each color
entry at the point. The proof of Lemma~\ref{sl:check}
then applies on the original graph. This proves
the stated search bound.
\end{proof}

\closingpiece{341pt}

\begin{corollary}[Repeated occurrences at protected anchors]\label{sl:anchors}
Allow a name to occur in several graphs in
Theorem~\ref{sl:main}, possibly many times in a
single graph. One purchase removes them all.
At most one occurrence of each name is unrestricted.
Each further occurrence is adjacent to a specified
protected anchor in its graph. The anchors are
separate protected vertices, each with an unconditional
short list, and there are $p$ anchors in total.
Then search, minimization and recovery take
deterministic $2^{o(k+m+p)}N^{O(1)}$ time. For a
fixed palette the anchor lists can be unrestricted.
\end{corollary}
\begin{proof}
Use a bounded number of Boolean controls per anchor
to specify its color from its list, forbidding
unused codes. An empty anchor list rejects.
Prescribe this color at the anchor. Remove every
further occurrence from its graph. A name lacking
an unrestricted occurrence gets one isolated purchase
location. On survival a removed occurrence has to
take its anchor's color.
\begin{enumerate}
\item For an edge between two removed occurrences
with contrary anchor colors require a hit on the
names of its ends.
\item For an edge from a removed occurrence to a
retained vertex $x$ put an owned request at $x$.
The owner is the removed occurrence's name and
the color is that of its anchor.
\item For a triggered record using a removed
occurrence, fix one such occurrence. Require
a hit on the support names if its anchor color
is outside the list. Keep all other records on
their original sites.
\end{enumerate}
Use each name only once per hit. These are
bounded-arity controls and conditions. A solution
of the original problem gives all the indicated
values. In reverse, restoration respects every
surviving edge. The color of an intact connected
support agrees throughout, so item~3 suffices.
Apply Theorem~\ref{sl:outside}.
\end{proof}

The assumption on the attached occurrences is
substantive. Two unrelated copies of each vertex
can already express the paired cut of
Theorem~\ref{pair:main}. Use two colors and pin
the protected terminals to opposite colors.

\closingpiece{264pt}

\begin{corollary}[An owner with a fixed compatibility matrix]\label{cr:owned}
The linear lists and the search assertion of
Theorem~\ref{sl:outside} hold also for the
compatibility matrices of Theorem~\ref{cr:main},
with their fixed rank bound. The additional
owned requests still prescribe single colors.
\end{corollary}
\begin{proof}
Represent each owned prescription of $w$ by
\eqref{cr:transmit} using the enlarged palette,
including the identifier coordinate before
enlargement. Expand each possible value of
the prescription by its bounded Boolean guard.
Use Lemma~\ref{cr:guard} for the two copies
of each owned instruction in the proof of
Theorem~\ref{sl:outside}. The designation of
the copy supported on $\{x,v\}$ is $x$. For
this panel argument alone the owner $v$ need
not be connected to $x$. The length inequality
charges the entire support but connects only
the designations to the center. An unhit active
tuple would impose conflicting rows at those
connected designations. Thus the proof of that
lemma applies unchanged to this use of the pairs.

Every mixed component still has a single
default, since its off-panel pairs give singleton
prescriptions. The two cuts use only the old
survivals and inequality of colors, now tested
by a sum of squared differences. After taking
the cuts, use Lemma~\ref{cr:offers} in place
of Lemma~\ref{sl:named}, observing the designated
statuses of a minimum satisfying those conditional
requirements. The proof of~\eqref{sl:reach} and
the price comparison are unchanged. On a final
domain add the owner's true survival to the
Boolean trigger of its point record. Verification
is the same component join as in
Theorem~\ref{cr:main}.
\end{proof}
\clearpage
\unit{subsetforest}{Hitting marked cycles by vertices or edges}
\section{A request for each marked edge}\label{sf:setup}

In \prob{Subset Feedback Vertex Set} a set of marked
vertices is specified. We may delete any vertices,
including marks. Every cycle meeting a mark must be
hit. Equivalently mark all edges incident to marked
vertices and hit cycles using a marked edge. We
solve the more general version with an arbitrary
set of marked edges. A cycle using no mark is allowed
regardless of its parity.

\begin{theorem}[Subset Feedback Vertex Set]\label{sf:main}
On arbitrary undirected graphs, finding a minimum-price
vertex set through $k$ hitting every cycle that uses a
marked edge takes deterministic $\rateK$ time. The same
bound holds for marked vertices. Arbitrary protection,
positive integer prices and positive clauses of fixed
width on the purchases are allowed.
\end{theorem}

A surviving marked edge has to be a bridge. This gives
two descriptions of the same condition. For finding a
list, give each marked edge its own power of two and
require every closed walk to have sum zero. For checking
the list, use two ordinary component counts. No large
integer label enters that verification. The same distinction
arose in Multiway Cut (\S\ref{multi:bridge}). Here the component
counts must detect a surviving marked edge on a cycle. Neither step
requires the randomized kernel of Hols and
Kratsch~\cite{mark:hols}.

We allow parallel edges, so two parallel edges form
a cycle. An unmarked loop can be discarded. A marked
loop forces the purchase of its vertex. Use a singleton
requirement and discard that loop.

\paragraph{Which arguments are needed?}
For the budget bound we need Lemma~\ref{sf:many} below
and the two ranks in Lemma~\ref{sf:domain}. The first
algorithm ends with the proof of Theorem~\ref{sf:main}.
The same ranks then give a quadratic graph reduction
for a prescribed set of possible purchases. In
Section~\ref{sf:scale} we allow a growing number of
arbitrary rules and give the more quantitative
verification this needs. Edge purchases have a
different kernel proof in Section~\ref{me:setup}.

\subsection{The structural calculation}\label{sf:pin}

\begin{lemma}[Potential differences on a prescribed boundary]
\label{sf:many}
Let $P$ be a set whose removal leaves no cycle through
a marked edge. At each fixed rate in $k+|P|+2$
one can offer deterministic linear lists of possible
buyers. For every affordable solution $X$ as in
Theorem~\ref{sf:main}, some list contains a solution
$Y$ with $c(Y)\le c(X)$ and $Y\cap P=X\cap P$.
\end{lemma}
\begin{proof}
Call $P$ public and $V(G)\setminus P$ private.
Write $c(Z)$ for the total price of $Z$ and
keep every protected site out of the purchase.
Number the marked edges. Give marked edge $i$ value
$2^i$ in a fixed direction and its negative in the
reverse direction. Give unmarked edges value zero.
Write $g(x,v)$ for the value on an oriented occurrence.
On a simple cycle containing a mark the largest power
cannot be canceled by the others. This applies also
to a two-edge cycle. Consequently the test is exactly
the existence on the survivor of a potential $\pi$
satisfying
\begin{equation}\label{sf:potential}
                       \pi(v)-\pi(x)=g(x,v)
                          \qquad(xv\text{ surviving}).
\end{equation}
Necessity follows by propagating from a root in each
tree of a spanning forest and checking fundamental
cycles. Sufficiency follows by summing around a cycle.
With $m$ marked edges the potentials obtained this way
have $O(m+1)$ bits.

Compute one such potential $b$ on $G-P$. In the analysis
fix the status of each $x\in P$ and its potential
$a_x=\pi(x)$ if it survives. In each surviving private
component $C$ the difference $\pi-b$ is constant.
Thus every edge from a held $x\in P$ to $v\in G-P$
prescribes the following value at $v$ if it survives.
\[
                       \pi(v)-b_v=a_x+g(x,v)-b_v .
\]
Use one status and one scalar per member of $P$ as
controls. A positive hit acts on its private members
when all its public members survive. This is a
product of at most a fixed number of status bits.
In particular, a hit entirely on $P$ is settled by
those bits. Apply
Theorem~\ref{pts:main} and include $P$ in each list.
The new private component values, added to $b$, extend
the same surviving public potentials. Edges inside
$P$ were already consistent. This proves the claim.
\end{proof}
\section{How many unmarked components matter?}\label{sf:rank}

For a multigraph $J$ with a set $M$ of marked edges
put
\[
              e(J)=|M|-\kappa(J-M)+\kappa(J),
              \qquad r(A)=|V(A)|-\kappa(A),
\]
where $\kappa$ counts components including isolates.
The quantity $e(J)$ is the cycle rank after contracting
unmarked components. In particular it is nonnegative
and vanishes precisely when every marked edge is a
bridge.

Partition a surviving graph into connected pieces.
Distinguish $h$ core pieces and call the rest satellites,
requiring that no two different satellites are adjacent.
A \emph{contact} is an edge between a satellite and a
core piece. A \emph{sector} is a component inside a
piece after removing
its internal marked edges. Check that each induced
piece has $e=0$, so a piece with $s$ sectors has
$s-1$ internal marks.

For a satellite $U$ group its edges to core pieces.
All unmarked contacts with their $U$ ends in one
sector are one group. Each marked edge gives a
separate group. Let $d_U$ count the groups with
a present edge. We can have $d_U=0$. A marked
contact belongs to a group of its own even if it
has the same ends as another contact. Let $m_*$ count the marked edges
between different core pieces. Form the following
graphs for connectivity.
\begin{itemize}
\item $A$ has the core sectors as vertices. Join
two by a direct unmarked cross-piece edge or by
two contacts of one unmarked satellite group.
\item $B$ has the $h$ core pieces as vertices.
Join two by any direct edge or by any contacts
to a common satellite.
\end{itemize}
Parallel edges and loops can be suppressed in
$A,B$ since only their ranks matter. Write
$(i)_+=\max(i,0)$.

\begin{lemma}[Counting contacts]\label{sf:contact}
For every such partition with $e=0$ on each induced piece,
\begin{equation}\label{sf:eq}
          e(J)= r(A)+m_*+\sum_U(d_U-1)_+-r(B).
\end{equation}
\end{lemma}
\begin{proof}
Write $s$ for the total core sectors,
$s_U$ for the sectors inside $U$, $u_U$ for
its groups of unmarked contacts and $m_U$
for its marked contacts. The three terms
in the definition of $e(J)$ satisfy
\[
\begin{aligned}
 |M|          &=s-h+m_*+\sum_U(s_U-1+m_U),\\
 \kappa(J-M)  &=s-r(A)+\sum_U(s_U-u_U),\\
 \kappa(J)    &=h-r(B)+|\{U:d_U=0\}|.
\end{aligned}
\]
For the second equality, the components of $J-M$
meeting a core sector are exactly the components
of $A$ after replacing each sector by its vertices
and adding the unmarked satellite sectors incident
to it. The $s_U-u_U$ untouched sectors of each
satellite remain separate. For the third equality
use the same argument with whole pieces.
Substitute $d_U=u_U+m_U$ to obtain~\eqref{sf:eq}.
\end{proof}

In particular on a
feasible mask the three nonnegative charges on
the right before subtracting $r(B)$ sum to at
most $h$. At most $2h$ sectors can be incident
with nonloop edges of $A$, since a component
on $a\ge2$ vertices contributes $a-1$ to rank.

\paragraph{Example.}
Let the core consist of isolated vertices $v,w$
and let the only satellite meet both at unmarked contacts
in distinct sectors. With no other edge between the
pieces we have $r(A)=0$, $d_U=2$ and $r(B)=1$,
so the marked edges are bridges. Adding the unmarked
edge $vw$ increases $r(A)$ by one and leaves $r(B)$
unchanged. The resulting cycle uses a marked edge
between the sectors. This explains why one ordinary
component count does not suffice for this test.

\subsection{Two ranks suffice on a linear list}\label{sf:small}

\begin{lemma}[Direct verification]\label{sf:domain}
Let $P$ be a prescribed domain of $p$ possible
vertex purchases. Allow arbitrary fixed-width
clauses on these bits. With unit prices we can
decide and recover a solution in deterministic
$2^{o(p)}N^{O(1)}$ time, and with positive integer
prices in $2^{o(k+p)}N^{O(1)}$ time. There is no
bound on the protected remainder.
\end{lemma}
\begin{proof}
\step{Two fixed graphs on the domain}
Protect everything outside $P$. Subdivide every
marked edge internal to $P$ by a fresh protected
vertex and mark both halves. This preserves the
test on every mask and ensures $m_*=0$. Reject a
component of the protected graph containing a
marked cycle. The protected components are now
the satellites in~\eqref{sf:eq}. Each surviving
vertex of $P$ is one core piece with one sector.

Before deciding which sites to buy, form graphs
$A_0,B_0$ on $P$. In both keep the direct unmarked
edges. In $A_0$ complete to a clique all contacts
of each unmarked group separately. In $B_0$ complete
all contacts of each satellite together. For
a purchase $X\subseteq P$ the two graphs in
\eqref{sf:eq} are precisely
\[
                 A=A_0[P\setminus X],\qquad
                 B=B_0[P\setminus X].
\]
There are no choices about paths in the protected graph.

\step{Count the surviving groups without enumerating them}
For each group $g$ of a satellite $U$ provide a flag
$f_{Ug}$. For each two contacts at $v,w\in P$ in
different groups $g,g'$ of $U$, require
\begin{equation}\label{sf:flags}
              x_v\lor x_w\lor f_{Ug}\lor f_{Ug'} .
\end{equation}
The case $v=w$ is allowed. Among the $d_U$ groups with
a surviving contact, at most one can have flag zero.
Conversely flagging all but one of them suffices.
Thus the minimum number of flags is
$\sum_U(d_U-1)_+$. The test is equivalent to the
clauses together with
\begin{equation}\label{sf:inequality}
                   r(A)+\sum_{U,g} f_{Ug}\le r(B).
\end{equation}
Indeed excess is nonnegative and~\eqref{sf:eq}
gives both directions, even if a branch sets
unnecessary flags.

A feasible choice uses at most $p$ flags, since
$r(B)\le p$. Apply Lemma~\ref{S:lem:positive} to
\eqref{sf:flags} only, at allowance $2p$ for the
flags and purchases together. At each fixed rate
we can restrict flags to a linear offer. A subhitter
is retained on one branch. Keep all original purchase
bits available, including any not on the offer. The
reference purchase and retained flags still satisfy
the clauses and~\eqref{sf:inequality}. Set every
unlisted flag to zero.

\step{Evaluate the two ranks}
Keep even the bought sites in the two graphs as
isolates, which does not change rank. Each potential
edge is governed by the survival of its two ends.
Theorem~\ref{active:thm} applies directly, with
no connectivity predicates in the guards. The two
component counts give the ranks by subtraction
from $p$. The flags, the unit budget and
\eqref{sf:inequality} need a linear-size circuit.
All extra clauses refer to the actual purchase bits.

\step{Charge each purchase once}
With integer prices guess the bought sites of price
above a fixed $D$, pin their statuses and subtract
their total price. There are at most $k/D$ of them,
at log cost $O(1+(p+k)\log(2+D)/D)$. Repeat each
other input at most $D$ times in the counter. Choose
$D$ large for the requested rate. Handle $p=0$ by
recognition and use Proposition~\ref{g:three}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sf:main}]
Start with the subgraph on the protected vertices.
If it contains a marked cycle, reject. Remove
protected names from the positive clauses, rejecting
an empty clause. Insert the other vertices one at
a time, activating each clause on insertion of its
last member. The previous solution and the new
vertex give $P$ in Lemma~\ref{sf:many}, with
$|P|\le k+1$ since prices are positive integers.
Use Lemma~\ref{sf:domain} to check each list on
the original prefix. Restriction of a full solution
to a prefix meets all its active requirements, so
a failed prefix justifies rejection. Minimize by
threshold tests and recover the purchased sites
from the final verifier. The fixed rates compose
by Proposition~\ref{g:three}.
\end{proof}

This proof uses Boolean contraction through
Theorem~\ref{active:thm}. The question whether
decision SAT alone suffices in~\cite[Section~13]{after}
is separate. The solution uses only the original
graph and its prefixes. In particular it does not
need a bound on the number of marked edges.

\subsection{Keeping the answer for every choice on the list}
\label{sf:shrink}

A linear list from Lemma~\ref{sf:many} is only a search
tool. If a domain of possible purchases is already
specified, the same decomposition gives a deterministic
graph reduction.

\begin{theorem}[A quadratic protected graph]\label{sf:quadratic}
For a marked multigraph $G$ and a prescribed set $P$
of $p$ possible vertex purchases, one can construct
in deterministic polynomial time a marked graph $G'$
with the same $P$ and $O(p^2+1)$ vertices and edges
such that
\[
 \forall X\subseteq P,\quad
  G-X\text{ has a marked cycle}
        \quad\Longleftrightarrow\quad
  G'-X\text{ has a marked cycle}.
\]
All introduced vertices are protected. Prices and
conditions on $P$ can be retained verbatim.
\end{theorem}
\begin{proof}
Use the subdivision of Lemma~\ref{sf:domain}. If a
marked cycle is wholly protected, give the output a
disjoint protected triangle with one marked edge.
Isolate the vertices of $P$ in this case. Marked
loops on $P$ instead force their own vertices. Discard
unmarked loops. Again the components outside $P$
are satellites with contact groups.

\step{Obstructions on one or two domain vertices}
If $v\in P$ meets two different groups of one satellite,
its survival gives a marked cycle. Indeed a path between
the two contacts inside that satellite uses a marked
edge if its ends lie in different unmarked sectors.
If either contact is marked that edge itself suffices.
This includes a two-edge cycle at coincident contact
positions. Force $v$ and put it aside. Among the
remaining sites each $v$ meets at most one group per
satellite.

Consider two distinct sites $v,w$ meeting different
groups of a satellite $U$. They have a path through
$U$ using a marked edge. If they also have a direct
edge or a passage through a different satellite,
the two paths are internally disjoint and form a
marked cycle. Forbid this pair from surviving together.
In particular any pair not forbidden this way meets
different groups of at most one satellite.

\step{The retained incidences}
Keep the unmarked graph $A_0$ of Lemma~\ref{sf:domain}
on the remaining sites. In satellite $U$ retain an
incidence of $v$ with group $g$ just when some
nonforbidden pair $v,w$ meets $g$ and a different
group of $U$, respectively. Each retained incidence
can be charged to one such ordered pair, and no ordered
pair can receive two charges, by uniqueness of the
satellite and of the group at $v$. There are at most
$p(p-1)$ incidences.

For each group with a retained incidence put a fresh
protected vertex adjacent by unmarked edges to all
its retained contacts. In each represented satellite
add a protected center with a marked spoke to every
one of its group vertices. Finally represent each
forced site by a triangle through it with two fresh
protected vertices. Represent each forbidden pair by
a four-cycle through its two members, opposite on
the cycle, with two fresh protected vertices. Mark
one edge in each of these cycles. The gadgets are
otherwise disjoint.

\step{Pointwise equivalence}
A violation of a force or pair is detected in both
graphs. On any other choice the gadgets add no cycle.
The graph $A$ in~\eqref{sf:eq} is unchanged because we
kept all the unmarked cliques. In a satellite with
at least two surviving groups every surviving contact
has a surviving partner in a different group. Their
pair is not forbidden, so all these incidences were
retained. The star therefore has the same $d_U$
and gives exactly the same joins in $B$. With at most
one surviving group, its charge is zero in both graphs
and all needed joins are already in $A$. Empty group
vertices are pendant at their center and contribute
no contact. Equation~\eqref{sf:eq} proves the claim.
The count of incidences, the simple graph $A_0$ and
the number of gadgets give the quadratic bound.
\end{proof}

\closingpiece{228pt}

\begin{corollary}[Local rules for marked cycles]\label{sf:rules}
With the local rules of Section~\ref{R:sec:rules}
on vertex purchases, a passing language retains
deterministic $\rateK$ search in Theorem~\ref{sf:main}.
A failing relation gives the two implications of
Theorem~\ref{R:thm:barriers}, already with unit prices
and all vertices marked.
\end{corollary}
\begin{proof}
First solve the problem with the formula omitted
and obtain a modulator of order at most $k$ or
reject. In~\eqref{R:eq:identity} take the linear
offers of Lemma~\ref{S:lem:positive}, since an
affordable set uses at most $k$ names. For each
offer enlarge the modulator by all its members
and protect the rigid sites outside the offer.
Lemma~\ref{sf:many} preserves every decision on
this enlarged modulator. Test the original formula
on each final list by substituting zero at all
unlisted sites. Its bounded truth tables give the
clauses of Lemma~\ref{sf:domain}. Coverage follows
from~\eqref{R:eq:identity} and soundness from
testing the actual purchase. For necessity use
disjoint cycles with protected padding to encode
disjoint positive demands. Unused names are isolates.
\end{proof}
\section{Deterministic preprocessing for marked vertices and edges}
\label{sf:pre}

In this section the purchases are vertices, in both
versions of the marking. The unweighted case has a
short proof from two known results. We then give
a second proof that allows prices, protected vertices
and Boolean rules. Both yield deterministic quasipolynomial kernels.
For unweighted vertex marks the stronger polynomial bound
is due to Hols and Kratsch~\cite{mark:hols} with randomness
and to Bai and Xiao~\cite{prior:bx} deterministically.

\begin{proposition}[Unweighted Subset Feedback Vertex Set]\label{sf:plain}
For the ordinary vertex deletion problem with
vertex marks or edge marks, there is a deterministic
kernel of $(k+2)^{O(\log(k+2))}$ bits. The budget
does not increase. The output needs no protected
vertices.
\end{proposition}
\begin{proof}
Mark incident edges for a vertex mark. Apply only
the deterministic preprocessing of Hols and
Kratsch~\cite[Section~4]{mark:hols}. It leaves
$O(k^4)$ marked edges with no budget increase for
$k\ge1$. Write $S$ for the resulting marked edges
and $T$ for their endpoints. In the graph without
the edges $S$ apply Lemma~\ref{multi:initial}, from
the construction of Eiben, Sharma and
Wahlstr\"om~\cite{mc:9}, with names $T$. Take the
torso on the returned vertices and put back $S$,
retaining a marked and an unmarked edge separately
if their ends coincide.

Indeed, take an affordable solution $X$ before
making the torso. Predelete $X\cap T$ and partition
the other terminals according to their components
after deleting $X$ and removing the marked edges.
The query has a minimum $Y$ on the retained set
with $|Y|\le |X|$. It can delete additional terminals.
Among the surviving endpoints the new unmarked
components only refine the old partition. Contracting
unmarked components originally left a forest of
marked edges. Removing edges and splitting vertices
of a forest preserves acyclicity. Thus $Y$ suffices.
For the reverse implication the torso represents the
exact unmarked connectivity after any purchase on
its ground, and all marked endpoints were retained.

The bound follows from $|T|=O(k^4)$. For the
vertex-marked output subdivide each marked edge
once, marking just the new vertex. A purchase of
that vertex can be replaced by a purchase of an
endpoint without increasing the price. For a simple
edge-marked output one can instead mark just one
half of each subdivision. Before subdividing,
discard unmarked loops and duplicate unmarked
edges and pay for forced loops. For zero
budget use recognition.
\end{proof}

\subsection{Prices, protection and additional rules}

We need a polynomial-size set whose removal
eliminates all marked cycles. This set is used
only as a boundary. It may contain protected
vertices, and its price is immaterial.

\begin{lemma}[A boundary for marked cycles]\label{sf:initial}
In deterministic polynomial time one can either
certify that more than $k$ vertices are necessary
or find a set of $O((k+1)^2)$ vertices meeting
every marked cycle.
\end{lemma}
\begin{proof}
Ignore prices, protections and rules. Handle
marked loops by putting their endpoints aside,
rejecting if they exceed the cap. For
$k\le\lceil\log_2(n+2)\rceil$, where $n$ is
the input order, use the prefix construction
of Theorem~\ref{sf:main} at one fixed rate.
Try all subsets of each linear list and check
the bridges directly. The time
$2^{O(k+1)}N^{O(1)}$ is polynomial in this range.

Otherwise find nonnegative vertex lengths $x_v$
of sum at most $k$ giving every marked cycle
length at least one. Give an edge $uv$ length
$\ell_{uv}=(x_u+x_v)/2$. For each marked edge
$e=uv$ require, in the graph with just $e$
removed,
\[
                 \operatorname{dist}_{G-e}(u,v)
                                      \ \ge\ 1-\ell_e .
\]
Use a separate set of distance variables in $[0,1]$
per marked edge, zero at $u$, at least $1-\ell_e$
at $v$ and differing by at most the edge length
on each remaining edge. Truncated distances
witness the converse, so this is a polynomial
linear program. A purchase meeting all marked
cycles gives a feasible integral assignment by
indicators, since each cycle counts its vertices
exactly once.

Apply the radius and center argument of
Lemma~\ref{grp:boundary} to these lengths.
The only property of the equations used there
is that a closed walk of length less than one
has identity product. Here assign the integer
differences~\eqref{sf:potential}. A closed walk
with nonzero sum contains a simple cycle with
nonzero sum, by splitting at repetitions and
discarding reversals. Such a cycle contains a mark
and has length at least one. Thus the same rounding
produces a boundary of order $O(k\log(n+2))$,
which is $O(k^2)$ in the remaining range.
\end{proof}

\begin{theorem}[A kernel with prescribed prices]\label{sf:quasi}
For Subset Feedback Vertex Set with positive integer
prices, possible protection and a Boolean formula
$\Phi$ of fixed arity on the purchases, put
$t=k+a(\Phi)+2$. There is a deterministic
polynomial-time kernel of $t^{O(\log t)}$ bits
with budget at most $k$. This includes $t=k+2$
for a passing language.
\end{theorem}
\begin{proof}
Return the input unchanged if shorter than $k$.
Use the single polynomial offer $A$ following
Lemma~\ref{R:hit}. Protect rigid objects outside
$A$ and evaluate the formula with zeros outside
$A$. Take the union $P$ of $A$ and the boundary
in Lemma~\ref{sf:initial}. This costs no budget.

Use the potential in Lemma~\ref{sf:many} on
$G-P$. The requests induced by public decisions
and values depend on $O(|P|)$ scalars, and the
values have polynomial encoding length. Replace
the last call in that lemma by
Theorem~\ref{pts:quasi}. Add $P$ to the resulting
domain $D$. We have $|D|\le t^{O(\log t)}$. For
each feasible input purchase through the cap,
some purchase in $D$ of no greater price preserves
the public decisions and respects the protections.
By~\eqref{R:eq:identity} it satisfies $\Phi$.

Use Theorem~\ref{sf:quadratic} for $D$ on the
original marked graph, keeping all protections.
Retain the prices capped at $k+1$ and the distinct
restricted rules on $A$. At fixed arity their
number is polynomial in $|A|+1$. Any output
solution lifts at its own price, by the pointwise
equivalence of the graph reduction and the reverse
implication of~\eqref{R:eq:identity}. One may replace
each marked edge by a path through a protected marked
vertex to return to vertex marks. The original
purchases are unchanged. The claimed bit bound
follows after renumbering.
\end{proof}

The polynomial step here constructs a boundary and
reduces the graph for any prescribed domain. The
quasipolynomial bound enters when a single set of
vertices must serve every terminal partition in
Theorem~\ref{pts:quasi}.

\paragraph{More general Boolean conditions.}
Suppose there are few conditions but we do not
restrict their truth tables. To preserve their
answers, we can keep the exact deletion bits
of all vertices they mention. This may be
many more than $k$ observations. The remaining
issue is whether the cost of finding and then
checking the resulting larger domain still
fits the original parameter. For this purpose
we give the dependence on the size of the
small domain explicitly.
\section{Few sites meeting the failures of the increase test}\label{sf:scale}

A rule such as $x_v+x_w\le1$ can make the general
problem hard. We ask how many sites need to be
observed individually to account for the failures
of the increase test. Recall the hitting number
$a(\Phi)$ in Section~\ref{R:exceptions}. We allow
both signs of every variable. Write $x_v=1$ for a
purchase. Throughout this section and the next take
$k\ge1$ and put
\[
 L=\lceil\log_2(k+16)\rceil,\qquad b=\lceil\log_2(L+2)\rceil .
\]
Use $F$ to denote an upper bound of the form
$2^{b^{O(1)}}$, enlarged a fixed number of times
as necessary. We have $L^{O(1)}\le F$ after such an
enlargement, $F=k^{o(1)}$, and even $F^{\log^{O(1)} F}$
has the same form.

\begin{theorem}[Arbitrary rules on purchases]\label{sf:scope}
Fix $c\ge 1$. On the purchase decisions impose
any number of Boolean constraints $\Phi$, each
given by a truth table on at most $b^c$ bits. Suppose
\[
                         a(\Phi)\le k\,2^{b^c}.
\]
The following problems with this additional condition
admit deterministic $\rateK$ decision, minimization
through the cap and recovery.
\begin{enumerate}
\item Hit the cycles containing a marked edge or
a marked vertex, by vertex or edge purchases.
\item Over a fixed finite group, buy vertices or edges
so that the remaining equations admit a potential
respecting the given lists, as in
Theorem~\ref{grp:listed}.
\end{enumerate}
The input graphs are unrestricted. We allow positive
integer prices and protection. In each problem use
one kind of purchase. A set meeting the violations
need not be supplied.
\end{theorem}

In particular one can impose arbitrary rules of
fixed arity on $k\log^{O(1)}(k+2)$ sites at once,
with passing rules everywhere else. There is no
bound on the number of occurrences. Even the union
of the scopes of the failing rules can be large.
For example, an arbitrary number of equalities
$x_i=x_0$ with the same $x_0$ contributes at most
one to the hitting number.

\begin{corollary}[Independence on a specified set]\label{sf:sparseoct}
In Odd Cycle Transversal require no two vertices
of the transversal to form an edge of a prescribed
conflict graph. If at most $k\,2^{b^c}$ vertices
are incident to conflicts, search takes deterministic
$\rateK$ time. In particular this solves Independent
OCT on graphs with at most $k\,2^{b^c}$ nonisolated
vertices.
\end{corollary}
\begin{proof}
Use the additive group of order two and gain one
on each edge of the OCT instance. Use $x_v+x_w\le1$
on each conflict. By the singleton example after
\eqref{R:viol} the hitting number is the number
of sites incident to conflicts. For Independent
OCT take the input graph itself as the conflict graph.
\end{proof}

The lower bound of Theorem~\ref{R:thm:barriers}
concerns the unrestricted number of affected sites.
The parameter in Corollary~\ref{sf:sparseoct} is
still the deletion budget. For example the number
of conflicts may be quadratic in the number of
nonisolated sites.

\paragraph{Two size changes.}
We first construct lists of at most $kF$ possible buyers
in $2^{o(k)}N^{O(1)}$ time. The cost of this step
must be measured in $k$, even when there are $kF$
observations. Section~\ref{sf:eval} deals with the
second change. It spends only $b^{O(1)}$ bits per
purchase on a domain of $kF$ vertices. Applying an
unspecified $2^{o(p)}$ algorithm with $p=kF$ would
give no such bound.

\subsection{One reduction of a partition query}

\begin{lemma}[One shrinking step]\label{sf:oneshrink}
Let an all-deletable graph have at most $kF$
named vertices. One family of
lists of size at most $kF$ contains a minimum
for every partition query of Theorem~\ref{mv:lists}(2),
including the prescribed deletions. The total deterministic time is
$2^{o(k)}N^{O(1)}$.
\end{lemma}
\begin{proof}
Let $K$ be the number of names plus one. Pad by
isolated names if needed, so $k\le K\le kF$. Their
placement in the query does not matter as long as
none is predeleted. Use the first reduction in
Section~\ref{module:M07}, obtaining order $n$ with
$\log(n+2)\le\log^{O(1)}(K+2)$. If $n\le2K$ use
the entire ground. Otherwise perform \emph{one}
round of Steps~2--6 there, using
\[
 u=\max\{\lceil\log_2(n+2)\rceil,\ L\lceil K/k\rceil\},
                 \qquad f=u^6 .
\]
We explain why the larger $u$ is permitted.
The estimates for missed neighborhoods, changes
along the layout and enumeration of sides and
cleaning choices use $n\le K2^u$. The factors
called small in that proof satisfy
\[
       2^{(\log(u+2))^{O(1)}}=2^{b^{O(1)}}=K^{o(1)}
\]
because $\log(K+2)=O(L)$ and $k\le K$. In
particular $gf\le K$ for the side bound
\eqref{mv:sides} at sufficiently large $k$.
All seed lengths and the cost in bits of listing
a side with a small number of transitions are at
most a small factor times $\log^{O(1)}(n+2)$.
The support parameters $\lfloor K/u^8\rfloor$
grow without bound. No estimate for this single
round requires the ratio $n/K$ to decrease by
a prescribed factor.

Thus the large-node estimate of Step~7 gives
logarithmic cost
\[
 O(K/u^4)+2^{(\log(u+2))^{O(1)}}\log^{O(1)}(n+2)
       =o(k)
\]
and at most $K\,2^{(\log(u+2))^{O(1)}}\le kF$
remaining sites per child, including the payment
record. There is no repetition to a fixed cutoff.
The coverage proof of a single node holds for
every query, as required.
\end{proof}

\subsection{From observations to a list of buyers}

\begin{lemma}[Larger sets of observations]\label{sf:more}
Suppose that in Theorem~\ref{pts:main} or
Theorem~\ref{lv:ordinary} the total number of
controls and observations is at most $kF$.
The same coverage conclusion holds with lists of
size at most $kF$ and deterministic total time
$2^{o(k)}N^{O(1)}$.
\end{lemma}
\begin{proof}
We give the parameters of each selection. Use level
\[
                   j=\max(1,\lfloor k/L^2\rfloor).
\]
At any intermediate scale $k\le t\le kF$,
\[
 j\log(2t/j)=O(1+kb^{O(1)}/L^2)=o(k),\qquad
              t(t/j)^{O(1)}\le k\,2^{b^{O(1)}} .
\]
Thus Lemmas~\ref{S:lem:basis} and~\ref{val:select}
at this level preserve this range of sizes and have
logarithmic cost $o(k)$ apart from input polynomials.
This includes taking a minimal subhitter of the
positive rows by Section~\ref{multi:defaults}.
Whenever exact transfers are used after the polynomial
reduction in Theorem~\ref{val:main} or in
Lemma~\ref{palette:offer}, their additional
quasipolynomial cost in $t$ is also $2^{o(k)}$.

\step{A fixed palette}
In Theorem~\ref{lv:ordinary}, first remove the
observed sites and the whole subhitter offer.
Use the polynomial reduction of
Theorem~\ref{palette:pool}. The initial order may
be polynomial in $t$, since the restriction to
$kF$ applies to the number of controls and
the output boundaries. Lemma~\ref{palette:offer}
uses precisely the selection just bounded, by
\eqref{palette:product}. Only the states on the
offered boundary need new controls in each round.
The palette has fixed size, so the induction can
enlarge $F$ only a bounded number of times.

\step{Unknown prescribed colors}
For Theorem~\ref{pts:main} we must first control
the cost of Theorem~\ref{col:panel}. In the path
filter of Lemma~\ref{ori:filter} at degree $d$,
use the same $j$ and take $m=O(t)$ counting the
current controls. The dimension satisfies
\[
 D_0=\binom{m+dj}{dj},\qquad
 \log D_0=O(j\log(2t/j)),\qquad D_0^{1/j}\le F .
\]
Choose a dyadic $\rho$ with $1/\rho\le F$ after
enlarging $F$
and $D_0\rho^j<1$, and $H=\lceil8/\rho\rceil$.
The path programs of Lemma~\ref{filt:paths}
work for this $H$. They return mass at most
$Ht$. The field trials and all linear algebra
are polynomial in the input, $D_0$ and $1/\rho$.
Hence the number $h$ of centers is at most
$kF$ and the logarithmic cost so far is
$o(k)$ apart from input polynomials.

In the prescribed-label part of
Theorem~\ref{col:panel} take
$\alpha=k/(16(k+h)L^2)$. Since
$\alpha h\le k/(16L^2)$ and $\log(2/\alpha)=b^{O(1)}$,
the subset enumeration has logarithmic cost $o(k)$.
The sum bound on the cuts is multiplied by
$O(1/\alpha)\le F$ after enlarging $F$. Use level $j$ in the final selection of
Theorem~\ref{val:main} as above,
both in the panel and in the subsequent cut of
Theorem~\ref{pts:main}. The resulting partition
query has at most $kF$ names. Apply
Lemma~\ref{sf:oneshrink} once. The coverage and
the projection through integer prices have not
changed. This gives the asserted $kF$ bound.
\end{proof}

\begin{corollary}[Preserving the formula]\label{sf:formula}
For vertex purchases in Theorem~\ref{sf:scope}
one can offer domains of size at most $kF$ in
deterministic total time $2^{o(k)}N^{O(1)}$.
If a feasible purchase exists, one domain contains
a minimum satisfying the formula.
\end{corollary}
\begin{proof}
\step{Select the observed decisions}
Write $r$ for the maximum arity, at most $b^c$.
Use the maximal disjoint family after
Lemma~\ref{R:hit}. Its union $W$ has size at most
$r a(\Phi)\le kF$. The new positive clauses of
that lemma have width at most $r$. In
Lemma~\ref{s:lem:positive} take
\[
       K=k+|W|,\qquad
       \alpha=\lceil(2+K/k)L^3\rceil .
\]
With $r$ increased to one if necessary, the
bounds are
\[
 \begin{aligned}
   r+r^2 K\log(2r\alpha)/\alpha
           &\le b^{O(1)}+k b^{O(1)}/L^3=o(k),\\
   K(4r\alpha)^{O(r)}&\le kF .
 \end{aligned}
\]
In each output family take all its objects as
the offer, adding $W$ and dropping the new symbols.
Every hitter through $K$ hits one output family,
and the restriction to the objects of that family
still hits every original clause. Hence
Lemma~\ref{R:hit} gives~\eqref{R:eq:identity}
on the resulting sets $A$.

\step{Select the other purchases}
Ignore the formula for a first call to
Theorem~\ref{sf:main} or Theorem~\ref{grp:listed}.
Reject on failure. For each $A$ prohibit purchases
of the rigid sites outside $A$. Take the union
of $A$ and the solution of the first call as the
public vertices. There are at most $k+kF$ of them.
Off these vertices the marked graph has a potential
by~\eqref{sf:potential}, or the group equations
have a potential in the fixed group.

Now consider a minimum satisfying the formula and
take its witnessing $A$. Fix the public decisions
and surviving values of that minimum in the proof
only. For marked cycles use the point requests
of Lemma~\ref{sf:many}. For a group use the
multiplier and translated lists of
Theorem~\ref{grp:listed}. Both reductions use
a constant number of controls per public site.
Apply Lemma~\ref{sf:more} to the private graph
and include every public site in the domain.
On a covering choice the bits on $A$ are unchanged,
the protections are respected and the price does
not increase. Thus the original formula holds
by~\eqref{R:eq:identity}. Only the bits on $A$
had to be fixed in the formula argument.

\end{proof}

\section{Reading small tables at a larger list size}\label{sf:eval}

The next observation lets us use the same numerical
argument as for Multiway Cut. A table can answer many
questions about one choice of local purchases. We
charge the bits specifying those purchases and
arrange for a signed term to request just the
answers it uses.

\begin{lemma}[Connectivity from local tables]\label{sf:tables}
Use $O(k)$ words of $b^{O(1)}$ bits as the primary
certificate. Partition these words into fixed blocks,
with between one and $F$ words apiece. Each block
may compute up to $F$
output bits by a polynomial-time calculation on its
own words. A block may also reject. Allow the
following tests.
\begin{enumerate}
\item Allow an arbitrary explicit family of clauses
of width $b^{O(1)}$ on primary and computed bits.
\item On $O(k)$ vertices in total there are
undirected graphs with at most $F$ possible
neighbors per vertex. For each possible edge
there are at most $F$ witnesses of its presence.
A witness reads a constant number of words of
$b^{O(1)}$ bits from specified primary or computed
positions. The edge is present if at least one
witness accepts.
\item One may compare the resulting component
counts and the primary bits by a Boolean
circuit of $O(k)$ bounded fan-in gates.
\end{enumerate}
Feasibility and recovery take deterministic
$2^{o(k)}N^{O(1)}$ time.
\end{lemma}
\begin{proof}
We give the size changes in Lemmas~\ref{num:tour}
and~\ref{num:digits}. All words here can be encoded
in binary. We use neither a bit per possible value
nor a bit per possible edge.

\step{First reduce the number of clauses}
There are $U\le kF$ primary and computed bits
in total. If $U=0$, handle constant clauses directly.
Otherwise give each bit two symbols and select
exactly the symbol of its value. Represent each
literal by the symbol making it true. Apply
Lemma~\ref{s:lem:positive} with $K=U$ and
$\alpha=\lceil(2+U/k)L^3\rceil$. At width
$b^{O(1)}$ the calculation in the proof of
Corollary~\ref{sf:formula} gives $kF$ clauses
per branch at logarithmic cost $o(k)$ apart
from input polynomials. Return each selected
symbol to its literal. Every admissible setting
passes some branch and every branch implies
the input clauses. No independence of the
computed bits is used.

\step{The graph tests}
As in Lemma~\ref{num:tour} choose a rooted
spanning forest, giving a parent and one actual
witness for each parent edge. Use the two positions
per vertex for the tour. Choosing a neighbor,
a sibling, or an edge witness costs $O(\log(F+2))$
bits. The possible lists in either direction
are bounded by a fixed power of $F$. The constraints
checking first and next children can be tested
one possible intervening child at a time.
For each actual edge require equality of the
two root identifiers, bit by bit, conditional
on each witness. A word test here is expanded
on its possible inputs. For any fixed number
of words this gives $2^{b^{O(1)}}$ clauses of
width $b^{O(1)}$, still within the stated form
after enlarging $F$. Thus the guessed trees
join only genuinely connected vertices and
each actual edge is within one tree. Counting
roots gives the actual component counts.
The circuit uses the usual gate variables
and bounded clauses.

Cut long tours into pieces of length $L^2$
as in Lemma~\ref{ori:wordtest}. Enumerating
the joins of the long pieces uses $o(k)$ bits.
Store $O(b^{O(1)})$ bits per step, including
the successor index and short reports.
At bisection scale $a$ the number of potential
addresses is at most
\[
                  O(k)\min\{O(k),(F+1)^{2a}\},
\]
enlarging $F$ to bound the neighbor lists.
At most $O(k/a)$ addresses are read. Thus
the bisection calculation uses $kb^{O(1)}$
wires per scale for address indices and replies.
There are $O(b)$ scales. As in the path
calculation we check ranks, sizes and actual
endpoints, including the order of the long
pieces. This supplies the root bits without
writing the full root fields as independent
input choices.

\step{The local calculations}
Group the positions and primary words into
$\lceil k^{1/4}\rceil$ bins, keeping whole
local blocks together. Allow one reference
copy of a primary bit with an equality wire
when its tour position and block are in
different bins. Each bin has $O(k^{3/4}+F)$
words or sites. Every local table is computed
at its own bin. The base assignments are
bounded by $2^P$ for $P=kb^{O(1)}$, since
the output bits and all intermediate word
records are determined by the initial fields
on a fixed segmentation. In particular the
$kF$ possible local outputs do not contribute
independent choices.

\step{Selecting the requested outputs}
Apply Lemma~\ref{ori:probe} to the clauses
after this expansion. Their number, the number
of possible readouts and the total number $I$
of potential incidences including all row
repetitions are at most $k\,2^{b^{O(1)}}$.
There are $O(P)$ selected occurrences per term
and $J\le Pb^{O(1)}$ selected incidences.
The bin calculation of Section~\ref{ori:markwires}
therefore uses at most
\[
            O(k^{1/2}+J\log(2+I/J))=k b^{O(1)}
\]
wires, interpreting zero incidences directly.
For a bit of incidence above $k^{1/20}$ pin
its value and check the pin at its real owner.
There are at most $k^{19/20+o(1)}$ pins.
A request to a computed bit is answered by
the block at its own bin. A requested root
bit is forwarded by the sorted lists of
Lemma~\ref{num:digits}. A record has a position
offset, a bit index and a value, with
$b^{O(1)}$ bits. The payload across the
scales still uses $kb^{O(1)}$ wires.

For clarity, a bin has at most $k^{3/4+o(1)}$
possible local readouts, including the block
tables. After pinning, its incident count is
at most $k^{4/5+o(1)}$. The same bound holds
for the other bin types by balanced allocation.
Profiles of lengths and counts on pairs of
bins and scales cost $o(k)$ bits. Impose the
same incidence caps on profiles. All local
computations have log cost at most $k^{4/5+o(1)}$
apart from a polynomial input factor. The
aggregate precision and wire scale is $kb^{O(1)}$.
At a fixed marked term the actual requests,
their compressed lists, the block answers
and the truthful pins are unique. Thus sum
over the marking-dependent profiles and pins
on each probe, keeping only the earlier
independent choices existential. Theorem~\ref{ori:btc}
gives exponent $O(k b^{O(1)}/\sqrt L)=o(k)$.
Successive restrictions of primary bits give
recovery.
\end{proof}
\subsection{A division for both verifiers}\label{sf:division}

The following layout makes the number of unknown
pieces small even if a single purchase separates
many components. Use a depth-first search forest
of the current undirected graph. Parallel edges
can be merged for the purpose of the traversal.

\begin{lemma}[Pieces in a depth-first forest]\label{sf:forest}
Suppose the graph has $n'\le kF$ vertices and
maximum degree at most $F$. There is a fixed
partition into $O(1+k/L^4)$ blocks of at most
$F$ sites each, after enlarging $F$. For each
purchase of at most $k$ vertices, using its local
bits alone each block can divide its survivors
into connected pieces and distinguish some of
them as core pieces. There are $O(k)$ core pieces
over all blocks. No two different remaining pieces
are adjacent.
\end{lemma}
\begin{proof}
Let $D=\lceil(1+n'/k)L^4\rceil$. Until all remaining
trees have fewer than $D$ vertices, choose a deepest
vertex whose remaining descendant subtree has at
least $D$ vertices. Make this subtree one block and
remove it. Its child subtrees each have fewer than $D$
vertices, so its size is at most $1+FD$. Accumulate
the final small trees into blocks, closing a block as
soon as it has size at least $D$. These blocks have
size less than $2D$. Each removed subtree leaves at most
one tree edge to be counted between blocks. Mark
both ends of each such edge. We get at most
$1+n'/D$ blocks and at most $2n'/D$ marked positions.
These marks concern the traversal only.

After the purchases, keep the forest edges internal
to each block on surviving vertices. The components
of these edges, including individual vertices, are
the pieces. A piece is core if it contains a marked
position or the surviving tree parent of a purchased
vertex. The second test need only examine local
children, since the parent on a cross-block tree
edge is already marked. Thus there are at most
$2n'/D+k$ core pieces.

Every other piece contains the full original
descendant subtree of its highest vertex. Indeed
at the first missing child the parent would be
marked or would have a purchased child. Distinct
such subtrees are incomparable. An edge of an
undirected graph joins comparable vertices in
a depth-first forest, so the subtrees are
pairwise anticomplete.
\end{proof}

\paragraph{Paying for the words in a block.}
Guess, for each block, the number of purchases,
their total price, and the number of core pieces.
Require the total count and price to fit the remaining
cap. We may guess a constant number of other counts
per block, each at most $kF$. The logarithmic cost is
\[
      O\big((1+k/L^4)\log(kF+2)\big)=o(k).
\]
The local primary words specify a sorted list of
distinct purchase positions of the guessed length.
Use a dummy word if a block has no words. The block
checks eligibility, price and its piece count. It
can output every individual purchase bit, including
zeros. Thus all additional clauses of width
$b^{O(1)}$ can be checked in Lemma~\ref{sf:tables},
even when a variable occurs in many of them. A
decision fixed earlier is substituted in all clauses.
The block price is computed from the original integers,
with prices above $k$ treated as protection. No word
has to encode a price.

\subsection{Checking the larger domain for marked cycles}\label{sf:large}

\begin{theorem}[Checking purchases against marked cycles]\label{sf:test}
On a prescribed domain of at most $kF$ possible
vertex purchases, with arbitrary protected remainder,
we can solve the marked-cycle problem in deterministic
$\rateK$ time. Positive integer prices and arbitrary
additional clauses of width $b^{O(1)}$ on the
purchases are allowed.
\end{theorem}
\begin{proof}
Let $P$ be the domain and $p=|P|$. Fix all other
purchase bits to zero. Charge forced payments at
once and reject if a protected vertex is required
or the available budget is exceeded. In every size
estimate keep $k$ at its original value. Handle
loops as in Section~\ref{sf:setup}. When a loop
forces a site, substitute that decision in the
clauses as well.

\step{Removing the protected bulk}
Reject a protected component with positive excess.
Regard the other protected components as satellites
and each retained eligible vertex as a singleton
core. If a site has contacts of two different
groups at one such satellite, it has to be bought.
Indeed a path in the satellite together with
the two contacts gives a marked cycle. Force
these payments, deleting the bought sites.
Represent a marked edge between eligible sites
as a new two-group satellite by subdividing
it with a protected middle vertex and marking
both edges. Retain direct unmarked edges.
Deduplicate unmarked memberships in a group.

For each two sites $u,v$ touching different
groups $g,g'$ of one satellite $C$, require
a purchase at $u$ or $v$ or a token for
$(C,g)$, using both orders. With a feasible
mask use tokens for all groups of satellites
with at least two surviving groups, restricted
to the groups still present. Their number is
at most $2p$ by~\eqref{sf:eq}, since
$d\le2(d-1)$ for $d\ge2$. Use
Lemma~\ref{S:lem:positive} at allowance
$k+2p$ and level $\max(1,\lfloor k/L^2\rfloor)$.
The cost is $2^{o(k)}$ apart from input
polynomials and the lists have size $kF$
after enlarging $F$. Every relevant token
is a sole hit in some clause. Indeed choose
a contact of that group and a contact of another
surviving group, and use the clause ordered with
the first group first.

Complete the eligible contacts of each group
to an unmarked clique. For each listed group
make a protected node with unmarked edges
to its contacts. For each represented satellite join all
its listed group nodes by marked spokes to one new
protected center. If two contacts of different
groups have at least one group unlisted, require
purchase of one of those contacts. These are
positive pairs. On a mask meeting them, any
satellite using several groups has all of them
represented. With just one surviving group
only its unmarked identifications matter,
and the added cliques express these. Equation
\eqref{sf:eq} therefore gives the same ranks
and group charges before and after this change.
An extra unused spoke is pendant. The new
graph has at most $kF$ sites and $kF$ marked
edges.

\step{Reducing large degrees}
Split each protected center into a protected
path of ports joined by unmarked edges, attaching
one spoke per port. Contraction of these unmarked
paths preserves the test. All marked degrees
are now bounded. Write $n$ for the current order
and take $H=\lceil(1+n/k)L^4\rceil$. Tags in
the following branches name the unmarked
components of a proposed solution, with distinct
tags for distinct components on the covering
branch. Use tags from $\{1,\ldots,n\}$, including
one possible name for each singleton component.
A tag constrains its site only on survival. An
explicit decision to keep a site forbids purchase
in all later stages. Use a fixed order to break ties.
\begin{enumerate}
\item While a vertex $v$ has more than $H$
untagged unmarked neighbors, either buy it or
keep it permanently. In the latter case give it
a consistent tag, assign the same tag to those
neighbors and buy any already tagged unmarked
neighbor with a different tag.
\item While an untagged vertex sees more than
$H$ tagged unmarked neighbors, give it their
most frequent tag or give it another tag and
buy all differently tagged neighbors. The
first choice also covers eventual deletion
of this vertex. The second spends more than
$H/2$.
\item For every unmarked edge joining two tagged
vertices remove the edge and impose a positive
pair if the tags differ. Connect all sites of
each tag to distinct ports of one protected
unmarked path, one edge per site. This imposes
all the old unmarked identifications of
survivors, possibly more. A cycle of distinct
marked edges survives any further identification
as a closed trail, so feasibility implies the
old test. On the correct tags only vertices
already connected by unmarked paths are joined.
\end{enumerate}
Here and below reduce only the positive pairs
introduced by the graph reduction. The additional
input clauses never enter the degree calculation.
Discard duplicate pairs. For a site with more
than $H$ distinct positive pair neighbors, buy
it or buy all those neighbors.
Drop satisfied pairs, enforce singletons and
reject a forced purchase of a protected site.
The first stage uses at most $n/H$ keep steps
and the second and last have $O(k/H)$ exceptional
choices. Guess their positions and tags. This
costs $O((1+n/H+k/H)\log(n+k+2))=o(k)$ bits.
To see this, record the iterations of the first
stage at which we keep a site, the second-stage
departures from the most frequent tag and the
last-stage decisions to buy all neighbors. All
other choices follow the fixed order. The number
of iterations is polynomial in $n+k$.

On the intended branch assign each survivor the
tag of its actual unmarked component. A vertex
tagged because of a kept neighbor and later bought
can be given that neighbor's tag. In the second
stage, buying a vertex later is compatible with
giving it the most frequent tag now. The other
choice for a survivor forces at least half the
tagged neighbors to be bought. After the first
stage every vertex has at most $H$ untagged
unmarked neighbors. After the second an untagged
vertex has at most $H$ tagged unmarked neighbors
as well. The new paths replace all edges between
tagged sites with at most one path contact per
site. Thus the graph degree and the number of
remaining positive pairs incident to a site
are $O(H+1)$, and the order $n'$ is at most $kF$.

Apply Lemma~\ref{sf:forest} and guess the counts
as described after that lemma. Call the noncore
pieces satellites. The lemma gives exactly the
nonadjacency required by Lemma~\ref{sf:contact}.

\closingpiece{225pt}
\step{Reading just the incident sectors}
Write $h$ for the sum of the guessed core counts.
Inside a block test each piece on its full
induced graph and compute the sectors, using
least local indices for identifiers. For each
block guess counts of the following records.
\begin{enumerate}
\item One position per core piece, in canonical order.
\item Positions for at most $2h$ registered core
sectors in total. Require both endpoints of
every nonloop adjacency of $A$ to be registered.
\item Flags for direct marked cross-core edges
and for satellite groups, at most $h$ flags in
total. Require a flag for every present marked
cross-core edge. For every two contacts in
different groups of a satellite require a
flag at one of their groups.
\end{enumerate}
Use the block of the satellite for a group flag
and the block of the lesser endpoint for a direct
edge flag. Store sorted distinct local indices.
Order all core positions by block and within
a block by the least site of a piece. Use the
analogous order on the registered sectors. Each satellite group
is specified by its satellite and sector or
its marked contact. Every count is bounded by
a fixed power of the block size and degree.
Thus the count guesses have logarithmic cost
$O((1+k/L^4)\log(n'+2))=o(k)$. The local
words, including all purchase positions,
number $O(k)$, with $b^{O(1)}$ bits apiece.

The first graph $A'$ on the registered positions
has exactly the same rank as $A$, the omissions
being isolated. If $f$ is the number of flags,
then
\[
                 f\ge m_*+\sum_U(d_U-1)_+ ,
\]
since at most one present group per satellite
can be unflagged. Equality is possible, and
extra flags can only make the test
\[
                        r(A')+f\le r(B)
\]
harder. This test is therefore exact by
\eqref{sf:eq} and nonnegativity.

\closingpiece{209pt}
To apply Lemma~\ref{sf:tables}, a block computes
the stated data on all its positions and
incident edges. Use a dummy input word at
an empty record table. A single edge or a
pair of satellite contacts is read on at
most three blocks. The pointers to pieces,
sectors, group flags and registered positions
are local indices with $b^{O(1)}$ bits. One
can test their values by expansion over
the possible local indices. This includes
edges between different pieces of one
block. A block is adjacent to at most $F$
other blocks and a witness uses blocks at
distance at most two. Thus the graphs on
registered sectors and on core pieces
have possible degree at most a fixed power
of $F$, with at most that many possible
witnesses per pair. The total number of
local comparisons, including positive
pairs, is at most $kF$ after enlarging
$F$. Add the input clauses on the resulting
purchase bits. The component counts give the
two ranks by subtraction from the sizes of
the two graphs. The number $f$ was fixed
by the block counts. Lemma~\ref{sf:tables}
now decides the inequality and recovers a
purchase on a successful branch.
\end{proof}
\subsection{Checking the larger domain for group equations}

An equation on an edge determines the value at
one end given the value at the other. The graph
of the equations can be dense even when the
original graph was sparse. We reduce its degree
before applying the same forest division.

\begin{lemma}[Permutation equations on a domain]\label{sf:groups}
In Theorem~\ref{sf:test} replace the marked-cycle
condition by the following requirement on survivors.
Values come from a fixed finite alphabet $\Sigma$.
Use a list $L_v\subseteq\Sigma$ at each vertex
and for each edge require
\[
             \pi(y)=\sigma_{xy}(\pi(x)),
\]
where $\sigma_{xy}$ is a given permutation and
$\sigma_{yx}=\sigma_{xy}^{-1}$. The same time bound
holds. This includes listed potentials in a fixed
group by taking $\sigma_{xy}(a)=ag_{xy}$.
\end{lemma}
\begin{proof}
\step{Removing the protected remainder}
On a connected piece $C$ choose a root and compute
permutations $\beta_v$ along a spanning tree from
the root. A proposed root value $a$ gives the
value $\beta_v(a)$ at every $v\in C$. Let $U_C$
be the set of root values passing all internal
edge and list tests. We can try all values since
the alphabet is fixed.

Do this on each protected component off the
domain $P$. An empty $U_C$ rejects. For a contact
$xv$, $x\in P$ and $v\in C$, put
$h_{xv}=\beta_v^{-1}\circ\sigma_{xv}$. On survival
of $x$ require $h_{xv}(\pi(x))\in U_C$. For two
contacts $xv,yw$ to $C$ require, on survival of
both,
\[
           \pi(y)=(h_{yw}^{-1}\circ h_{xv})(\pi(x)).
\]
This is again a permutation equation. With no
surviving contact take any element of $U_C$.
Otherwise the tests give a unique common element.
Thus the reduction is exact. Retain all original
conditions internal to $P$. Treat loops as unary
conditions by retaining the fixed points of the
permutation.

\step{Reducing the degree without guessing values}
The remaining graph can be dense. Use the state set
$\Sigma\cup\{\bot\}$, where $\bot$ means purchase.
For each state $a$ at $v$ provide a symbol for the
test that the state at $v$ differs from $a$. A
complete assignment selects exactly $|\Sigma|$
symbols per vertex. For each equation forbid every
inconsistent pair of surviving values by a
two-symbol positive clause. Keep the lists and
input formula separate.

Apply Lemma~\ref{s:lem:positive} at width two,
$K=\max(1,|P||\Sigma|)$ and
$\alpha=\lceil(2+K/k)L^3\rceil$. Again the
logarithmic cost apart from input polynomials is
$o(k)$. On each branch the new singleton clauses
just forbid states at individual sites. Keep
the original equations on a pair of sites if
any two-symbol clause on that pair remains.
Discard the other equations. Indeed all output
two-symbol clauses are original clauses, since
the branching rule only introduces proper subsets.
The retained equations therefore imply all output
pairs. Together with the singletons they imply
all original equations. Conversely each assignment
satisfying all original equations passes some
branch and its singletons.

At a leaf every symbol belongs to fewer than
$\theta_1=\alpha$ two-symbol clauses, by the
stopping rule of Lemma~\ref{s:lem:positive}.
Thus each site has at most $(|\Sigma|+1)\alpha$
remaining neighbors. Keep only distinct equations
on each pair, at most $|\Sigma|!$ in one direction.
This bounds even the incidence count by $F$. No
degree bound on the external formula is needed.
A forced or protected position can be tested in
its own block.

\step{One value per core piece}
Apply Lemma~\ref{sf:forest} to the remaining
equation graph. Use the block counts and the
sorted purchase positions of Section~\ref{sf:division}.
Each block checks the new singleton conditions and
computes $\beta_v,U_C$ on each piece $C$ as above,
rejecting an empty $U_C$. For each core piece
add one primary word specifying a member of
$U_C$. This fixes all its values. Test every
surviving edge between core pieces against those
values.

By Lemma~\ref{sf:forest} every surviving edge
entering a noncore piece $C$ comes from a core
piece. The edge $xv$ with $v\in C$ proposes
$h_{xv}(\pi(x))$ as root value. Require every
proposal to lie in $U_C$ and every two proposals
for $C$ to agree. This suffices by the very same
argument as for a protected component.

\step{Charge only the local inputs}
A block has at most $F$ sites with degree at
most $F$. It can output for each site its
survival, local piece identifier and the needed
values and lists, using $F$ output bits
after enlarging $F$. There are $O(k)$ primary
words in total. A test of a single edge, or of
two proposals, reads a constant number of
$b^{O(1)}$-bit records in at most three blocks.
Enumerating the possible words for each such test
gives at most $F$ clauses of width $b^{O(1)}$.
All candidate pairs of proposals can be generated
within each block's incident edges. Include
these clauses and all the input clauses on
the purchase bits. Apply
Lemma~\ref{sf:tables} with no component counts.
The words recover the purchase and the root choices
recover the values, including those in the
protected remainder.
\end{proof}

For arbitrary permutations the lemma concerns
a \emph{given} domain. The step finding such a
domain for group equations uses a further fact.
On any connected subgraph on which a group
potential exists, every left translate is
again a potential for the equations alone.
For general permutations a cycle can instead
permit some root values and forbid others.

\begin{proof}[Proof of Theorem~\ref{sf:scope}]
For vertex purchases apply Corollary~\ref{sf:formula}
and check each domain with Theorem~\ref{sf:test}
or Lemma~\ref{sf:groups}. Substitute zero for
unavailable purchases in the original formula.
Replace each remaining forbidden assignment by
one clause. This costs at most $2^{b^{O(1)}}$
per rule and needs no new variable. For edge purchases first protect the
original vertices and subdivide each edge by a
site with that edge's price and purchase bit.
Mark both halves of an originally marked edge.
Vertex marks may first be replaced by marks on
all their incident edges. In the group case give
the halves gains $g,1$ in order, and the new
vertex a full list. This also represents a loop
by two parallel edges. A surviving subdivision
is exactly the original test and buying its new
site removes the entire connection. No additional
formula variable is needed.

The construction of the domains and their
verification both take $2^{o(k)}N^{O(1)}$ time
in total, including enumeration of the block
counts. To minimize, lower the price threshold
while using the original $k$ in all size bounds.
The recovered sites specify the original
purchases. For $k=0$, simply recognize the
graph and evaluate the formula at all zeros.
\end{proof}
\section{Edge purchases and group labels}\label{me:setup}

We next use the deterministic cut theorem of Sheng
and Xiao~\cite{em:kernel} to handle two edge variants.
The connection between multicut-mimicking networks
and these two problems is due to
Wahlstr\"om~\cite[Corollary~4]{me:wahl}, who gave
randomized quasipolynomial kernels. We make the
terminal incidence bound explicit. For the marked
case we keep a graph of the same kind throughout,
so a proposed solution can also be lifted.

The \emph{trace} of a purchase $X$ on $D$ is $X\cap D$.
Preserving the minimum through $k$ at each trace means
the following. For each $T\subseteq D$, minimize over
purchases with $X\cap D=T$, using value $k+1$ if there
is no such solution of cost at most $k$. This entire
function of $T$ must be unchanged. The algorithm does
not enumerate its arguments.

\begin{theorem}[Two edge problems]\label{me:main}
The following deterministic polynomial-time reductions
are available for unit edge deletion, with protected
edges permitted.
\begin{enumerate}
\item For \prob{Group Feedback Edge Set} with a
fixed finite group, a supplied group table or
explicit permutations of degree $p$, the reduced graph
has $O(k^6\log^5(k+2))$ edges for $k\ge1$. This is
a polynomial kernel in $k$ for a fixed group, in
$k+|\Gamma|$ for a supplied table and in $k+p$ for
permutations.
\item In \prob{Subset Feedback Edge Set} we must
delete at most $k$ edges so every surviving marked
edge is a bridge. The marks may include protected
edges. There is a kernel with $O(k^6\log^5(k+2))$
edges for $k\ge1$.
\end{enumerate}
The budget does not increase. Both reductions
preserve the optimum through the budget and
permit recovery of an original solution. If $D$ is a
specified set of edges, both reductions can instead
retain its purchase decisions and preserve the minimum
price through $k$ for \emph{every} trace on $D$, using
$O((k+|D|+2)^{11})$ edges.
\end{theorem}

The first statement separates the number of edges
from the number of bits needed for the group and
the gains. In particular it does not bound the
encoding length of an arbitrary input permutation
by a polynomial in $k$. This distinction is essential
for the permutation lower bound in
Section~\ref{chap:barriers}.

\paragraph{Why an edge can pay for its own separation.}
Suppose for a moment that deleting $A$ leaves
only unmarked edges. For every edge of $A$ put
a new leaf at each of its ends. The cut reduction
may sever one of these leaves. We can then delete
the corresponding edge of $A$ with the unit we
just spent. To forbid this at a designated edge,
repeat its leaves $k+1$ times. Two steps will let
us use the same calculation in general. First
choose $A$ small enough for the leaf bound. Then
show that marked bridges outside $A$ do not
require leaves of their own.

\subsection{Getting the number of terminals down}

Cap $k$ initially by the number of input edges.
We use temporarily any loopless multigraph on
$n$ nonisolated sites. We handle loops separately
below. For $k=0$ use recognition. A record with
designated edges can keep them in this case as
disjoint edges, together with a fixed protected
failure if necessary.
A marked-cycle problem can be viewed as a gain
problem by giving each marked edge its own unit
vector over the field of two elements and each
other edge zero. A simple cycle has nonzero sum
precisely if it contains a mark. We shall use these
vectors for the proof, without expanding their
group table.

\closingpiece{145pt}

\begin{lemma}[A first set of edges]\label{me:approx}
In deterministic polynomial time either rule out
cost at most $k$ or find a deletion $A$ of at most
$(3+8H_n)k$ eligible edges making the graph pass,
where $H_n=\sum_{j=1}^n 1/j$. This holds for either
problem in Theorem~\ref{me:main}.
\end{lemma}
\begin{proof}
\step{The common linear program}
Use variables $0\le x_e\le1$, zero on protected
edges, of total at most $k$. Require length at least
one on each unbalanced simple cycle. These constraints
have polynomial size formulations in both cases.
For a group given by a table, use sites $(v,a)$ for
$v\in V$ and $a\in\Gamma$ and lifts from $(u,a)$
to $(v,ag_{uv})$ of length $x_{uv}$. For each root
$r$ require distance at least one from $(r,1)$
to every $(r,a)$ with $a\ne1$. Use distance variables
between zero and one, zero at the source and one
at the indicated targets, bounding the difference
along each arc by its length. Truncated distances
witness sufficiency. A nonidentity closed walk
contains a nonidentity simple cycle of no greater
length by splitting at repeated vertices and canceling
inverse traversals. Conversely every such cycle
lifts to a forbidden short walk when its length
is below one. For explicit permutations use the supplied action
on $[p]$, with $a\mapsto a g_{uv}$ denoting the image
of a point. For every $r$ and $a$ require distance
at least one from $(r,a)$ to every $(r,b)$ with
$b\ne a$. A permutation is nonidentity precisely
when it moves some point. This uses the degree of
the action without enumerating the generated group.
For marked edges $uv$ require instead
distance at least $1-x_{uv}$ between $u,v$ after
removing just this edge, using the same distance
variables. Thus no exponential group is needed.
A feasible deletion yields a feasible length vector.

\step{Rounding}
Remove every edge of length at least $1/3$. Take
shortest-path distances in the rest. For a common
radius in $[1/8,1/4]$ and an order of all sites,
assign each vertex to the earliest center within
that radius, and remove all crossing edges. Every
retained edge has consistent endpoints under the
potentials propagated along shortest paths from
their common center. The walk out along the first
path, across the edge and back along the second has
length less than one. It therefore has identity
product. These paths need not be confined to a
part. A zero-length edge always has both ends in
the same part, so protection holds.

\step{Making the choices deterministic}
Use a uniform radius and a uniform order independently.
For an edge of length $x$, sort possible centers by
the smaller of their distances to its two ends.
If the $j$th center is the first to cover either
end and separates them, the radius lies in an
interval of length at most $x$, and this center
precedes the first $j-1$ in the random order.
The probability is at most $8x/j$. Summing gives
the claimed cost in expectation. To attain it
deterministically try a radius in each open interval
between consecutive distance breakpoints. For a
fixed radius, order centers one at a time by
conditional expectation. If neither end has yet
been assigned, the separation probability is the
fraction of the remaining centers covering either
end that cover exactly one. Once the first end
has been assigned the answer is determined. All
computations have polynomial bit complexity.
\end{proof}

\subsection{Paying for a cut terminal incidence}\label{me:gain}

We need the freedom to leave some internal edges
uncontracted. The following version keeps the
count on the remaining edges.

\begin{lemma}[Contracting only selected edges]\label{me:restricted}
Add terminal leaves to an undirected unit multigraph
with $d\ge1$ leaf incidences. Fix any subset $S$ of
the internal edges. In deterministic polynomial time
we can contract edges only from $S$ until at most
$kd^5$ of its edges remain, ignoring loops.
For every partition of the leaves the minimum number
of edges separating different parts, truncated at
$k+1$, is unchanged. Edges outside $S$ may be
tracked individually.
\end{lemma}
\begin{proof}
Use the selection of Sheng and Xiao~\cite[Lemma~2.1]{em:kernel}
on $S$, as in their proof of Lemma~2.2. We use
the following property. The selection from a given
set of candidate edges has size at most $d^5$.
For any grouping of the terminals, if a candidate
is in every minimum cut, the selected set meets
every minimum cut. The selection needs the internal
graph and terminal incidences, independently of the
grouping.

Start each
contraction round with the current nonloop edges of
$S$. Up to $k$ times select at most $d^5$ edges
from the remaining set and remove them from consideration,
without changing the graph. For a fixed partition of
optimum at most $k$, identify leaves in each part for the
analysis only. The selections do not read their identities,
so they are unchanged. If an edge belonging to every
minimum cut for that partition remained unselected,
each selection would have met every minimum. These
$k$ disjoint selections and the remaining edge would
require at least $k+1$ payments. An empty selection
already excludes such an edge.

Consequently any unselected edge can be contracted.
For each affordable partition some minimum leaves
that edge intact and still works after contraction.
Every cut lifts by expanding the contracted edge.
Repeat whenever more than $kd^5$ candidate edges
remain. Loops outside the selected set are immaterial
for this cut calculation and can be recorded separately.
\end{proof}

\begin{lemma}[One leaf per payable incidence]\label{me:ports}
Write a graph as $H$ together with further edges $A$
on the same vertices, including a designated set
$D\subseteq A$. Edges in $A\setminus D$ are eligible
at unit price. Some internal edges of $H$ can be
protected. Specify which eligible edges of $H$
may be contracted. Any noncontractible edge may
still be cut unless it is protected. Set
\[
                  d=2|A\setminus D|+2(k+1)|D| .
\]
For $d>0$ one can contract only these chosen edges
until at most $kd^5$ of them remain. For every
affordable purchase $X$ there is a purchase $X'$
on the quotient with
\begin{equation}\label{me:incidences}
      |X'|\le |X|,\qquad X'\cap D=X\cap D,\qquad
                      X\cap A\subseteq X'\cap A ,
\end{equation}
such that two incidences of surviving edges of $A$
connected in the contracted remainder are connected
in $H-X$. Here the remainder excludes all of $A$,
and incidences are compared at their original endpoints.
\end{lemma}
\begin{proof}
Remove $A$. At each incidence put a fresh terminal
leaf, or $k+1$ leaves for a designated edge, even
when other incidences have the same endpoint.
For the cut calculation represent each protected
edge of $H$ by $k+1$ parallel copies outside the
contractible set. Use Lemma~\ref{me:restricted}
and discard the leaves, remembering the images
of their attachment vertices. Restore the protected
edges and all the edges of $A$ at the quotient
vertices. Preserve their individual identities.

For a fixed $X$ partition the leaves by connectivity
of their attachments in $H-X$. The purchase $X\cap E(H)$
separates different parts. The contracted graph has
a cut $Y$ of cost at most $|X\cap E(H)|$ for this
partition. Restore partial purchases in the protected
bundles. Include in $X'$ the internal purchases of $Y$,
the edges of $X\cap A$, and any edge of $A\setminus D$
whose leaf edge was cut at either incidence. Each new
payment uses a distinct paid leaf edge, so
\eqref{me:incidences} holds. At each surviving
incidence at least one leaf remains attached.
A connection would also connect those leaves in
the cut graph, proving the assertion.
\end{proof}

\paragraph{Preparing a pass.}
Discard harmless loops outside $D$. Every marked
loop or loop of nonidentity gain must be paid for.
Reject if one is protected or there are more than
$k$ such loops. Put them and all of $D$ in $A$.
On the remaining loopless graph use Lemma~\ref{me:approx}
and add its eligible edges to $A$. Thus for a current
graph with $m$ edges, after removing isolates,
\begin{equation}\label{me:contacts}
       |A|=O(k\log(m+2)+|D|),\qquad
       d=O\bigl(k\log(m+2)+(k+1)|D|\bigr).
\end{equation}
If $A$ is empty the entire graph passes and no
designated edge needs to be retained. In this case
the empty graph has the required value. For the group
problem we keep the given direction of each designated
gain and record changes of potential when lifting
a solution.

\begin{proof}[Proof of Theorem~\ref{me:main}, part 1]
Off $A$ find a potential $\beta$ by propagation.
Switch each gain on the entire graph to
$\beta(u)g_{uv}\beta(v)^{-1}$. Replacing a
potential $\pi(u)$ by $\pi(u)\beta(u)^{-1}$
shows equivalence. Every edge of $H=G-A$ now
has identity gain. Contract the protected edges
in $H$ first. This is exact, since their endpoints
must have equal potentials. Then use
Lemma~\ref{me:ports} on all remaining edges of $H$.

Given a feasible purchase $X$ and potential,
use $X'$ from that lemma. Give each surviving
component off $A$ the old potential of any
incident endpoint of a surviving edge of $A$,
or any value when there is none. The choice is
consistent, since two such old endpoints are
connected in $H-X$ and all gains there are
identity. Every restored edge not paid for in $A$
thus has the correct equation. Conversely lift a
solution by assigning to each preimage the potential
of its image, restoring the contracted identity
edges and undoing the switch. Every purchase on
$D$ is unchanged. The edge count per pass is
$kd^5+|A|$. The iteration below gives the stated bounds.
\end{proof}
\subsection{Keeping the marked edges as edges}\label{me:marked}

\begin{proof}[Proof of Theorem~\ref{me:main}, part 2]
Prepare $A$ as in~\eqref{me:contacts} and take it
out temporarily, retaining its endpoints. In $G-A$
contract all protected unmarked edges. This is exact
even after restoring $A$, because a surviving marked
edge $uv$ lies on a cycle precisely when its ends are
joined without it. Contracting an unmarked edge that
must survive preserves this test, including the case
that a marked loop is created.

In the remaining graph
contract each connected component of unmarked edges
\emph{only for the description}. Call these components
pieces, including singleton sites. The marked edges
between them form a forest, since they are all bridges.
Mark in this forest the pieces with endpoints of $A$,
prune branches containing none, and keep the marked
nodes and the branching nodes of their connecting
subtrees. We call these the retained pieces. A tree
with just one marked node keeps just that piece.
A pruned part has no incidence with $A$ and attaches
across at most one bridge. It is always safe to put
it back. The number of retained pieces and paths
between consecutive ones is $O(|A|)$ by the degree
sum of a forest.

\step{Replace a path of intermediate pieces}
For each path between consecutive retained pieces,
keep the actual end of its first and last bridge
in the retained pieces as its two ports. Its interior,
with those bridges, meets the rest only at the two
ports. For two consecutive retained pieces joined
directly this part consists of just their bridge. Every passage between them uses a marked
bridge, and all internal cycles are unmarked. Thus
in a solution this part either connects its ports
or it does not. In the first case undo all its
purchases. In the second pay a minimum separation
between the ports in this part. These changes are
valid because any simple cycle using an interior
edge and leaving the part must use a complete passage.
A disconnected part can have pieces at each port,
but each attaches only there. Compute the separation
price $c$ by edge flow, using $k+1$ on protected
edges and truncating the answer at $k+1$.

If $c=k+1$ represent the path by a protected marked
edge. For $c=1$ use an eligible marked edge. For
$1<c\le k$ use a protected marked edge in series
with $c$ parallel eligible unmarked edges, with
a private join. Only deleting the full bundle
disconnects the ports, so partial payments are
unnecessary. Save witnesses for finite separations.
If all input edges were eligible then every such
price is one, since an original bridge could be
bought. This version creates no protection on
an all-eligible instance.

\step{Contract globally while keeping the bridges}
Let $H$ be the entire remaining graph with the path
representations just constructed, still without $A$.
Every marked edge of $H$ is a bridge. There are
$O(|A|)$ such edges. In Lemma~\ref{me:ports} choose
\emph{all unmarked edges of $H$} as the contractible
set. Leave the bridges uncontracted, even when
eligible. In the auxiliary cut problem a protected
marked bridge has $k+1$ copies. In the actual quotient
it is again one protected marked edge.

The distinction between a leaf incidence and a
bridge is useful here. The leaves are needed only
at the incidences of $A$. No new terminal is needed
at an end of a bridge in $H$, even if that bridge
cannot be bought. To see why, for a bridge $e$ and
vertices $s,t$ in its tree of pieces we have
\begin{equation}\label{me:bridge-path}
  e\text{ occurs on a simple }s,t\text{ path}
       \quad\Longleftrightarrow\quad
          s,t\text{ lie on opposite sides of }H-e ,
\end{equation}
whenever the path exists. This remains true under
deletions and contractions of unmarked edges,
using the same original sides. No such contraction
can join the two sides.

\step{Check both directions}
Start with a feasible deletion $X$ after path
normalization. Use $X'$ of Lemma~\ref{me:ports}.
Suppose there is a surviving marked cycle on the
quotient. It must use $A$, since every remaining
mark off $A$ is still a bridge there. Split the
cycle at its edges of $A$. For each intervening
path, even one of length zero, the corresponding
original incidences are connected in $H-X$.
Replace the path by any simple path there.
It traverses exactly the same marked bridges
by~\eqref{me:bridge-path}. The edges of $A$ used
by the cycle also survived $X$. The resulting
closed walk traverses some old marked edge exactly
once. This is impossible in a feasible graph,
since every walk returning to its start crosses
the cut of a bridge an even number of times.

Conversely uncontract the unmarked edges, keeping
them present. A cycle through a mark before the
contractions would project to a closed walk
traversing that mark once. Undo partial purchases
in a bundle and replace any paid bundle or paid
representative edge by the stored separator of its
path. The two-port argument permits this lift.
Reattach all pruned branches. None of these steps
changes a decision on $D$. The edge count for one
pass is at most $kd^5+O(|A|)$, as required.
\end{proof}

\paragraph{Iteration, bit lengths and recovery.}
In both parts cap the original budget by the number
of edges at the outset, and keep one record of
the inverse operations per pass. Repeat while the
number of edges strictly decreases. There are at
most the original number of such passes. If no
smaller graph is obtained,~\eqref{me:contacts}
gives, for $k\ge1$,
\begin{equation}\label{me:iterate}
           m=O\left(k^6\bigl(\log(m+2)+|D|\bigr)^5\right).
\end{equation}
Using $\log^5(m+2)=O(\sqrt m)$ first gives a polynomial
bound on $m$ in $k+|D|+2$. Substituting back yields
$O(k^6\log^5(k+2))$ for $D=\emptyset$ and the asserted
polynomial bound otherwise. Remove isolated vertices.
The group table, if given, and the edge records use
$O((|\Gamma|^2+m+1)\log(|\Gamma|+m+k+2))$ bits.
Permutations require $O(p\log(p+2))$ bits per gain
in addition to the graph and budget. Products and
inverses are computed on the supplied points.

If a simple graph is required, replace each edge by
a path with fresh internal vertices, using a three-edge
cycle for a loop. Put the gain or mark on one segment,
give other segments the identity gain or no mark, and
make only the selected segment eligible when the edge
was eligible. The original identity is retained there.
For ordinary unprotected edges without designation one
can instead allow purchase of any one segment.
This costs only a constant factor in size. Neither
direction increases the cap. The inverse operations
recover a solution of no greater cost on the original
identities. This completes Theorem~\ref{me:main}.

\begin{corollary}\label{me:time}
\prob{Subset Feedback Edge Set} with arbitrary
protected edges admits deterministic $\rateK$ search.
The kernel and search conclusions also hold with
positive integer deletion costs and budget $k$.
\end{corollary}

\begin{proof}
For search subdivide each edge by a private site
and mark one half exactly when the original edge
was marked. Protect the old vertices and the new
sites representing protected edges. An original
cycle lifts to a cycle with the same marked status,
and a cycle in the subdivision projects to one in
the original graph. Removing a subdivision site
costs the price of its edge. Apply Theorem~\ref{sf:main}
directly, also for integer prices. Any local rule
on edge purchases is a rule on these same sites,
so Corollary~\ref{sf:rules} applies to the search
problem.

For the kernel use Theorem~\ref{me:main}. For
positive integer prices protect costs above $k$.
A marked edge of price $c\le k$ can use the same
series representation as in the kernel, with a
bundle of $c$ unmarked edges. An unmarked edge needs
just the bundle. If $k$ exceeds the number of edges,
truncating prices to $k+1$ and dropping isolates already
gives a polynomial kernel, so no expansion polynomial
only in the numeric value of $k$ is needed for
preprocessing. For the parameterized search the
expansion costs only a polynomial in $k$ and the
encoded input size.
\end{proof}

\closingpiece{390pt}

\begin{corollary}[Boolean rules on edges]\label{me:rules}
For Subset Feedback Edge Set and Group Feedback Edge
Set the kernel conclusions of Theorem~\ref{me:main}
extend to positive integer prices and to a passing
language on the edge purchases, with a polynomial
size bound and $k'\le k$. The group parameter for the
encoding is unchanged. In the marked problem and for
each fixed nontrivial group there is deterministic
$\rateK$ search for passing languages. For a failing
language the two implications of
Theorem~\ref{R:thm:barriers} hold already at unit prices.
\end{corollary}
\begin{proof}
For the kernel take the single polynomial offer $D$
of~\eqref{R:eq:identity}, prohibit rigid purchases
outside it and substitute zero outside $D$ in
the formula. The trace reduction of
Theorem~\ref{me:main} keeps both decisions on each
edge of $D$ whenever affordable. With unit prices
it therefore suffices to impose the restricted
formula, keeping distinct clauses or relation
applications only. The output still admits keep
pins on the new protected edges.

For integer prices return an input of length less
than $k$ unchanged. Protect prices above $k$.
Give each edge of $D$ temporary price one. At a
fixed trace $T\subseteq D$ the amount to add back is
\[
                          \sum_{e\in T}(c_e-1).
\]
It is nonnegative, so preserving the minimum at
that trace through the original cap suffices.
For prices $c\le k$ outside $D$ use the bundles
of Corollary~\ref{me:time} for marked cycles or
$c$ identical parallel copies of the gain edge
for group equations. In the latter case all
surviving copies impose the same equation.
Undo partial payments before projection.
Apply Theorem~\ref{me:main}, then restore the
original prices at the retained designated edges.
Protected designated edges keep their pins.

Search follows from Corollary~\ref{sf:rules} by
subdivision for the marked problem and from
Theorem~\ref{grp:listed} for fixed groups. Realize
disjoint demands on marked cycles or on cycles with
nonidentity product, respectively, for necessity.
\end{proof}

\closingpiece{230pt}

\begin{corollary}[A parameter for a failing language]\label{me:a}
For fixed arity, add $a(\Phi)$ to the parameter in
the polynomial kernels for the two edge problems
in Corollary~\ref{me:rules} and for the listed group
problems in Theorem~\ref{grp:listed}. They now hold
for arbitrary rules $\Phi$. The budget does not
increase. For the marked problems and for fixed
groups, both kinds of purchase admit deterministic
search in $2^{o(k+a(\Phi))}N^{O(1)}$ time.
\end{corollary}
\begin{proof}
Use the polynomial offer from Lemma~\ref{R:hit}
in place of the one for passing languages. The
remaining proofs keep the exact status on that
offer and rule out all other rigid purchases.
The new fixed-arity formula has polynomially many
sites. For search use the linear offers at fixed
rates with the same proof, or apply
the construction of Theorem~\ref{sf:scope}
with scale $k+|W|+1$ while keeping the original
cost threshold. Here $W$ is the polynomial-time
choice after Lemma~\ref{R:hit}. Its size is at
most the arity bound times $a(\Phi)$. The auxiliary
symbols used in that lemma carry no edge price.
\end{proof}
\clearpage
\unit{observations}{First differences and terminal connections}
\section{One deletion set tested by orders, paths and comparisons}
\label{side:top}

An answer about a deleted vertex can serve two unrelated purposes.
For example, take the rows of an adjacency matrix indexed by
distinguished vertices. In a fixed priority order on the columns,
ask which surviving vertex first distinguishes two of the rows.
Require that it be a particular vertex if two terminals in another
graph lose their connection. At the same time require a permutation
diagram of the main graph after deletion. The priority order is
specified. The diagram and the two orders defining it must be found.
A deletion costs one, however often any of the tests reads it.

Here is a way to add such questions. We state the precise input
from the main deletion problem. This makes the same proof applicable
to other problems in which changing a minimum is possible but
enumerating all its assignments is expensive.

\begin{definition}[Requirements on the primary problem]\label{side:def}
Let a problem have a finite set $V$ of unit-cost deletion decisions
and budget $k$. We use two properties.
\begin{enumerate}
\item For any specified $A\subseteq V$, at every fixed rate in
$k+|A|+1$, one can give linear-size lists preserving the minimum
price for every affordable trace $X\cap A$. A different list
can work for each trace. The algorithm receives $A$ alone in
addition to the instance.
\item For $p$ specified eligible names, restrict all purchases to these
names, setting other bits to zero. At scale $p+q+1$ the
verifier can also enforce bounded-width clauses on the
purchase bits and $q$ additional Boolean variables. For
the time assertion we require deterministic subexponential
evaluation at this scale for each fixed width, with
a common polynomial input exponent. The list assertion
requires only the first property.
\end{enumerate}
If protection or additional bounded positive clauses are required,
the first property is to hold with those requirements imposed.
\end{definition}

The first property is the condition of
Proposition~\ref{front:outside} for a set of observed vertices.
For example Theorem~\ref{hw:thm:struct} below gives it for the
bounded-width setting. The second property is deliberately
separate. A short list of deletion choices cannot in general be
searched by enumerating all of its subsets in the required time.

\begin{theorem}[Adding comparisons and connectivity]\label{side:main}
Permit both of the following types of data.
\begin{enumerate}
\item A matrix on $n$ rows with the names in $V$ as
columns, each once in a given order. The entries are
symbols from any explicitly given alphabet. For a fixed
$c\ge1$, report for each pair of rows the original
indices of their first $c$ surviving differences, padding
with a null symbol if there are fewer. For $c=1$ the
null answer means equality.
\item Any family of chordal bipartite graphs with specified
shores. Some vertices carry names from $V$. A name can
occur many times, even in one graph and on both shores.
A named vertex is removed exactly when its name is
deleted. All other vertices are protected. Specify $r$ connected
sets of protected vertices in total. Every deletable occurrence
has a neighbor in such a set of its graph. For $p$ terminal
occurrences ask for survival and connectivity within each graph.
A connection requires both ends present.
\end{enumerate}
Impose arbitrarily many relations of fixed bounded arity on
these answers and $q$ extra Boolean choices, with polynomial-time
membership tests. The relation model includes arbitrary
Boolean gate conditions on at most three inputs, and
we allow the fixed arity bound to be larger. Set
$t=k+n+r+p+q+1$.

In deterministic fixed-rate time in $t$ one can give branches
observing $O_\epsilon(t)$ deletion bits each. Every set of at most $k$ purchases
satisfies some branch. On each branch all answers
are functions of boundedly many observed bits per answer,
possibly with a different set of bits for every answer.
Branch conditions have bounded width on the observed bits.

With property~(1) of Definition~\ref{side:def}, one then has
linear lists for an optimum satisfying the extra tests.
With property~(2) and subexponential evaluation of the resulting
instances, decision and recovery take $2^{o(t)}N^{O(1)}$ time.
\end{theorem}

We prove the observation assertions separately. The number of
relations is unrestricted throughout. The constants controlling
the size of a table for one answer may depend on the rate.

\subsection{First differences in a given order}\label{side:matrix}

Encode the distinct symbols of each column separately
by distinct integers from $1$ to $n$. Regard column $j$
as a vector $v_j\in\mathbb Q^n$. For rows $x,y$ we
are interested in
\[
         \ell_{xy}(v_j)=(v_j)_x-(v_j)_y .
\]
Its nonzero evaluations are exactly the differences.
For binary matrices one may equivalently work over
$\mathbb F_2$. The first step works for all linear
functionals at once. The second uses the fact that we
are comparing pairs of rows.

\begin{lemma}[A scan of the columns]\label{side:linear}
For ordered columns of rank $r_0$ and an integer $B\ge 2$ there are branches
observing at most $Bk+r_0$ columns, with some of them required
to survive. Every set of at most $k$ deletions satisfies one
branch. Under its requirements the first surviving nonzero
evaluation of any functional is among the observed columns if
it exists. The binary logarithm of the number of branches is
\[
 O\left((k+r_0+1)\frac{\log(B+1)}B+\log(k+r_0+2)\right).
\]
\end{lemma}
\begin{proof}
Scan in the given order, collecting the next $B$ greedy independent
extensions of the committed columns, or the remaining shorter
block. Either commit this block, requiring survival, or set aside
its members without prescribing their statuses. In the second
case restart the scan immediately after the last committed column,
skipping the set-aside columns. In particular, reconsider dependent
columns skipped during a failed trial. Stop on an empty trial or
a shorter successful block. Record both committed
and set-aside columns as observed. A committed
column is pinned to survival. A column set aside can
still be used in the answer.

Following any specified deletion set, set aside a block exactly
when it contains a deletion. There are at most $k$ such steps
and at most $\lfloor r_0/B\rfloor$ full commitments. Terminate
histories exceeding either bound. The positions of the full
commitments among these steps and the termination point determine
the history. The binomial bound gives the displayed estimate.
Every unobserved
column is spanned by earlier committed columns in the final scan
through its position. A nonzero evaluation on it therefore
has an earlier surviving nonzero evaluation.
\end{proof}

A comparison restricted to the observed columns can still read
a long prefix. The following argument reduces the number of
\emph{unknown} bits in every comparison at once.

\begin{lemma}[Meeting the first differences]\label{side:sample}
Given $n$ strings of length $m$ over an arbitrary
alphabet, let $L\ge2$ be an integer and put $b=4L^4$.
In polynomial time we can select at most $2(n+m)/L$
positions meeting the first $b$ differences of every
pair having at least $b$ differences. For binary
strings one may take $b=L^4$.
\end{lemma}
\begin{proof}
Put $h=2L$ for a general alphabet and $h=L$ in the
binary case, so $b=h^2L^2$. Scan the columns once.
The selected columns partition the rows by equality
on all those columns. For a class $C$ and column $j$
put
\[
        d(C,j)=|C|-\max_{\gamma}
              |\{x\in C:\text{row }x\text{ has symbol }\gamma
                                                   \text{ at }j\}|.
\]
Fix ties for the largest symbol class. We call the
other rows the minority. Refining $C$ can only
decrease the sum of its contributions for any $j$.

\step{Large splits}
Select a new column at once if it splits at least
$L$ classes or if $d(C,j)\ge h$ for some current
class $C$. The first event occurs at most $n/L$
times by counting the classes. The second occurs
at most $n/L$ times by the potential
$\sum_C(|C|-L)_+$. Indeed let $a$ be the size of
the largest child. If $a\ge L$, the drop from the
other children is the sum of their sizes truncated
at $L$, at least $L$. If $a<L$ in the general case,
then $|C|\ge2L$ and the whole contribution vanishes.
The latter case cannot occur for binary strings
with $d(C,j)\ge L$.

\step{Pairs still together}
After processing column $j$ maintain
\[
                 \Psi=\sum_C\sum_{i=1}^j d(C,i).
\]
A column selected at once adds zero, and any other
arrival adds less than $Lh$. At any later refinement
the minority in a class at a processed column still
has size less than $h$. After each arrival, while
two rows in one class have $b$ or more processed
differences, choose such a pair. Some member $x$
lies on a minority side at least $b/2$ times.
Select one such column. The class of $x$ now has
fewer than $h$ rows. Select further processed columns
until every row still with $x$ agrees with it on
the entire processed prefix. This uses at most
$h$ selections in all.

Each of the indicated $b/2$ terms drops by at
least one. The final class of $x$ is constant
there, and the other descendants have lost at
least the minority row $x$ from the old count.
Thus the total number of additional selections is
at most $2mLh^2/b=2m/L$. At the first prefix with
$b$ differences the two rows have been separated
by a selected column in that prefix. This is
precisely the desired conclusion.
\end{proof}

\begin{proof}[Proof of the comparison assertion of Theorem~\ref{side:main}]
We first reduce the total number of positions
that any answer could name. We then bound the
number of unknown bits needed for each answer.

\step{Keep the first $c$ differences}
Apply Lemma~\ref{side:linear} in $c$ successive scans, each time
omitting only the previously observed columns.
Each run uses the same upper bound $k$. For an
unobserved nonzero evaluation each run supplies
an earlier surviving nonzero evaluation. These
are distinct. Thus all requested indices are among
the observed positions. Their number $a$ is at
most $c(Bk+n)$.

\step{Limit the number of undecided positions}
Guess up to $2c(n+a)/L$ of these $a$ positions
and require their survival. For coverage, apply
Lemma~\ref{side:sample} on the subsequence of
\emph{surviving} observed positions, then repeat
on the remaining subsequence after omitting the
chosen sample. Use the union of $c$ samples.
The branch guesses just that union.

For a pair of rows stop at its $c$th sampled
difference, or just past the end if it has fewer.
Consider the differences strictly before that
stop, including the last position when the stop
is past the end. On the intended branch this
prefix contains fewer than $b+c$ survivors.
Otherwise after removing any previously sampled
columns at most $c-1$ of those differences could
be lost. Each of the $c$ samples would therefore
hit another difference in the prefix, a contradiction.

Fix $D>2(b+c)$. Whenever such a prefix contains
at least $D$ undecided differences, take the first
such prefix and its first $D$ undecided differences.
Branch on their statuses with fewer than $b+c$
survivors. Each step decides $D$ fresh positions.
Thus the logarithmic cost is at most
\[
            O\big(a(b+c)\log(D+1)/D\big).
\]
On termination each answer reads fewer than $D$
undecided bits, since the sampled differences are
pinned. The conclusion holds under the pins of
every branch, whether or not the guessed union
was a correct sample. The bound on prefix survivors
was used only to retain the intended branch.

Choose $B$, then $L$ and finally $D$ sufficiently
large for the three rates. The logarithm of the
sample count is $O_c((n+a)\log(L+1)/L+1)$, which
is small enough after fixing $B$. This completes
the comparison proof.
\end{proof}

The same calculation permits a fixed number of
disjoint runs of columns per name. Regard each run
as one position and use its row substring as the
symbol, keeping the original columns for decoding.
The first $c$ surviving unequal runs contain all
the first $c$ surviving differences. Temporarily
count one deletion per run, increasing the cap by
at most a fixed factor. Substituting the common
bit for every run of the same name preserves every
actual deletion and gives the correct lookups.

\subsection{Many terminal questions on several graphs}\label{side:paths}

We next prove the connectivity assertion of Theorem~\ref{side:main}.
Regard sites whose survival is fixed in the input
as anonymous protected vertices. In particular no
purchase can remove a site in one of the specified
protected connected sets. We will distinguish
the \emph{site}, which is one vertex of one graph,
from its \emph{name}, which has one global purchase bit.
Counting sites as separate purchases could charge a
single decision arbitrarily often.

In each auxiliary graph turn each terminal into a protected probe
column. For a row attach a new leaf column. For a column attach a
path of length two ending in a new column. The new vertices are
protected. Observe the original terminal statuses, so that a
missing endpoint always gives a negative answer. These additions
create no cycle. Mark the probe columns, and one column in each
specified protected connected set, adding a protected leaf column
to a singleton row if necessary. Write $D$ for the union of
these protected sets, their added leaves and the protected
probe paths, omitting the original terminal from a probe path.
Every component of the induced graph on $D$ contains a marked
column. The probes of surviving terminals are connected
exactly when those terminals are connected. If a terminal
was deleted, its status bit will reject the connection
before inspecting the probes. Every deletable vertex touches $D$. Discard graphs with
no questions. There are at most $p+r$ original marks in total.

\subsubsection{One order for each end of a passage}
Consider two distinct components $A,C$ of $D$ in one graph.
Order all deletable rows touching $A$ as follows. In the graph
outside $N[A]$, take the component $J$ containing $C$ and fix
$z\in C$. For a candidate row $x$, put
\[
   R_x=\{v\in V(J): v\text{ is reachable from }z
                                      \text{ in }J-N(x)\},
\]
with $R_x=\emptyset$ when $z$ is removed. Use
increasing $|R_x|$, with ties broken by site index. Use the symmetric order on deletable
columns as well.

\begin{lemma}[A prefix for every connected continuation]\label{side:prefix}
For every connected set $K\subseteq J$ containing $C$, the rows
touching $K$ form a prefix in this order.
\end{lemma}
\begin{proof}
For two rows $x,y$ put $U=N(x)\cap V(J)$ and
$W=N(y)\cap V(J)$. No component of $J-(U\cap W)$ can meet
both $U\setminus W$ and $W\setminus U$. Otherwise take
a shortest path there between the two differences.
Its internal vertices see neither $x$ nor $y$, and
its distinct ends are on the same shore. Extending
by $x,y$ gives an induced path of length at least
four. A shortest return
from $y$ to $x$ with interior in $A$ closes an induced cycle of
length at least six, since $J$ is anticomplete to $A$.
This contradicts chordal bipartiteness.

The component of $z$ off the intersection, if present, thus
avoids one of $U,W$ entirely. It is the larger of $R_x,R_y$,
so these sets are nested. A connected $K$ missing $x$ lies in
$R_x$, hence misses every row whose root component contains
$R_x$. This includes ties and proves the assertion.
\end{proof}

\begin{lemma}[First surviving contacts]\label{side:detour}
Fix arbitrary statuses. For each ordered pair of
distinct components of $D$ and each shore retain
the first surviving site of its order, if any, and
also keep all protected sites. Temporarily omitting
the other deletable sites preserves the entire
connectivity partition of the marks.
\end{lemma}
\begin{proof}
Insert a detour to $D$ and back at every deletable vertex
of a walk. Between visits to components of $D$, the resulting
segments have deletable vertices only in their first and last
positions outside $D$. Inside one component a protected path
suffices. Between distinct components take a shortest path on
the segment and the two components. If its first vertex outside
$A$ is deletable, the remaining suffix together with the whole
last component $C$ is connected outside $N[A]$. Otherwise a
later contact would shorten the path. By Lemma~\ref{side:prefix}
we may replace this vertex by the first surviving candidate in
the appropriate order. Shorten again and argue from the other
end if necessary. A single vertex touching both components
is covered by taking $K=C$. The replacement at the second end, if still
necessary, leaves the first one retained or makes
it unnecessary. Indeed shortening uses only the
sites of the current passage and the end components.
If there is now only one intermediate site and it
was already selected, keep it. This constructs
a surviving walk on the retained sites. The
reverse implication follows by restriction.
\end{proof}

\subsubsection{Keeping the number of orders linear}
Applying the local argument to all pairs globally would cost a
quadratic number of orders. Instead use the column join tree of
Lemma~\ref{ib:join}. Each nonempty row neighborhood is a
subtree. This remains true on every restriction to a connected
part of the tree, and a new join tree is available after
any column deletion.

A part consists of columns and all rows incident with them, with
restricted incidences. Apply
Lemma~\ref{chain:split} with a large fixed cutoff $L$ to
all graphs together. At each deletion respect the
original physical names, so that a name is removed
in every graph at once. Include every shared junction
in the corresponding $D$. Compel each such junction
to stay. A part with no other mark needs no further
processing. A row seen on both sides of a split
sees the shared column, so gluing through this one
column preserves exactly the surviving connections.

Use the actual paid column removals when building
the parts. A paid row may stay in the layout with
its bit fixed to absence. It cannot be used in a
surviving walk. Within each part every component
of the retained $D$ still
contains a mark. To see this, follow an old path in $D$ to a
mark. At a first departure from the child, the row crossing
between column sets touches the shared centroid, now a mark.
A deletable row losing its protected neighbor in this way also
touches the centroid. A deletable column retains its neighboring
protected row. Hence both hypotheses of the local argument persist.
No protected vertex of $D$ is ever removed.

The lemma bounds the total number of final marks
in relevant parts by $O(p+r)$ and the log cost of
the branching by $O(t\log(L+1)/L+\log(t+1))$.

Each final part now needs only
$O(L^2)$ orders, and their total number $u$ is $O(L(p+r))$.

\paragraph{Reading a bounded number of positions per order.}
In each order keep only the earliest site of each
name. This does not change the first surviving
site, since all occurrences of a name have the same
status. Apply this rule \emph{within} each order.
A different occurrence of the same name may be
needed in another order.

Process the resulting orders in turn. Take the first $B$ entries whose
names were not already fixed as deleted. For a full block either
require some member to survive, by one width-$B$ clause, or
delete all its names everywhere and repeat this order. On a
shorter block permit the answer that none survives.
A full deletion event therefore pays for $B$ new
distinct names. Each is pinned to deletion in
every graph, including any orders already processed. There are at most $k/B$ full
deletion events and $u$ completions. The logarithm of the
number of histories is at most
$O((k+u+1)\log(B+1)/B+\log(k+u+2))$. Choose $B$ after $L$.
On the history of a given deletion set, take the first alternative
whenever possible. A later deletion cannot change the validity
of an earlier lookup without violating its clause.

Observe all prescribed names and the at most $B$ exposed names
per order. The local partition is now a table on $O(BL^2)$
bits. For each entry retain the first surviving site of
each order and all protected sites, then compute the
connections directly. Lemma~\ref{side:detour}
justifies this computation on the part. A held centroid in a part is treated as protected there.
An occurrence omitted from this computation is absent only
locally. The local calculation is exact on the graph with its
true statuses. Thus shared names impose no additional prices.

\paragraph{Combining the tables.}
The incidence graph of the final parts and their marked columns
is a forest, identifying copies of the same mark from a split.
Indeed splitting a part replaces its star by a tree of stars
sharing just the new central mark. Labels shared by different sites never connect their
marks. A query between two marks in different trees
is false. Within a tree it holds precisely when the local tests along their unique route hold.
An excursion off the route returns at the same mark. A row
used across parts can be routed through the common mark as
proved above.

Root each tree at a mark. For each other mark the step to its
parent mark reads one local table in the intervening part.
On a route through a common ancestor part, the two child marks
at the turn use their direct table entry in that part. The
rest consists of at most two upward chains. To read these
chains, group the mark depths modulo a large integer $J$.
Choose a least populated residue. At each nonroot mark of this
residue guess the conjunction of the steps to the preceding
mark of that residue on the path to the root, or to the root
if there is none. Check each guess by a bounded-width table
on at most $J$ local steps. This costs $O((p+r)/J)$ guessed
bits. Each chain needs at most two partial blocks of fewer than
$J$ steps and the already guessed complete blocks. It therefore
depends on boundedly many unfixed bits. Choose $J$ sufficiently
large. This proves the required observation bound.

\begin{proof}[Completion of the proof of Theorem~\ref{side:main}]
Use the comparison and connectivity procedures at successive
small rates. For each combined branch let $A$ be the union of
the observed names. All conditions on $A$ are checked, including
the guessed conjunctions. Each additional relation now reads only
a bounded number of bits and can be written as bounded-width
clauses by forbidding its failing assignments.

Follow a joint minimum $X$ on a covering branch. Apply the first
property of Definition~\ref{side:def} to the primary instance
with observation set $A$. A minimum with trace $X\cap A$ costs
no more and admits the same answers and extra choices. Thus
some offered list contains a joint optimum. Add $A$ to each list
if necessary. On that list use the second property with the new
clauses, charging each physical deletion just once. Choose the
rate for the primary procedure after bounding $|A|/t$. All relations can be compiled by enumerating
assignments to a bounded set of bits. Dependence
of this bound on the rate affects the multiplicative
constant, since each assignment uses only a fixed
number of calls to the original membership test.
The uniform simulation of Section~\ref{chap:guide} gives the time
claim. Fixing bits recovers a witness, and trying the affordable
budgets gives a minimum.
\end{proof}

With no primary condition, just retain the deleted members of $A$
and restore all other names. A linear-size Boolean addition circuit
counts the retained purchases. Theorem~\ref{hyp:sat} then
suffices for the time consequence. This last statement concerns
the comparisons and terminal questions without a hidden graph order.

\section{One record for every affordable purchase}
\label{side:single}

For search we guessed a small sample of surviving
columns and a few junctions. In preprocessing we
can keep more sites and avoid the guesses altogether.
The construction below does not use a numerical
solver. It is independent of the primary graph
condition.

\begin{lemma}[A simultaneous circuit]\label{side:circuit}
For the data in Theorem~\ref{side:main}, let
$t=k+n+r+p+q+1$. In deterministic polynomial time
we can choose a set $A$ of
\[
           O_c\big(n^2(k+1)+(p+r)^2(k+1)+p\big)
\]
names and give a circuit of size polynomial in $t$
on their purchase bits and the $q$ additional bits.
On every purchase of at most $k$ names the circuit
computes all answers, up to a fixed renumbering,
and whether all the additional relations hold.
\end{lemma}
\begin{proof}
\step{Columns}
Keep for each pair of rows the first $k+c$
differences or all of them if fewer. Put their
names in $A$. If we omitted any later difference,
at least $c$ of the retained differences survive.
Thus every reported index is in this set. A scan
with a counter stopping at $c$ gives the answer.
For a fixed bound $d$ on runs per name use the
first $dk+c$ differing runs and record at most
the first $c$ differences per such run. This
changes the implicit constant by a factor depending
on $d$.

\step{Contacts}
Use the probes and the protected set $D$ from
Section~\ref{side:paths}, adding all named terminal
statuses to $A$. Work on the whole auxiliary graphs.
There are at most $p+r$ components of the respective
sets $D$ in total. Use every order in
Lemma~\ref{side:prefix}, in both directions
and on both shores. Keep the first occurrence
in that order of each of its first $k+1$ distinct
names, or all the first occurrences if there are
fewer. Add these names to $A$. The retained sites
contain the first surviving contact of every order
that has one, on every affordable purchase.

Keep the retained sites at their actual statuses
and all protected vertices. By Lemma~\ref{side:detour}
this graph has exactly the required connections.
It contains the graph sufficient for the given
purchase and is contained in the original survivor.
Keeping a name on $A$ does not require keeping all
its occurrences in this calculation.

\step{Replace protected paths by edges}
In each auxiliary graph keep as positions the
selected contact sites and all marked columns,
including the probes. Join two positions if there
is a path between them having only protected
nonpositions internally. This includes direct
edges. There are polynomially many positions in
$t$. Paths shorten to walks on the surviving
positions and expand using protected vertices
only. The resulting graph need not be chordal
bipartite. It is used inside the circuit.
Compute reachability on it by the usual recurrence
allowing one further internal position at each step.
Mask the answers by the terminal survival bits.

\step{Compile the relations}
Number the possible output values at each answer,
including a null value where needed. The number
per answer is polynomial in $t$ since $c$ is fixed.
Use the original indices when evaluating a relation.
At a fixed arity there are only polynomially many
tuples of answer positions and Boolean inputs,
and polynomially many value tuples on each.
For each scope take the intersection of its relations
by evaluating the given tests on these tuples.
A table of the allowed tuples now suffices.
Neither the original alphabet nor the original
length of an index is needed in the circuit.
\end{proof}

\begin{corollary}[Comparisons and terminal questions alone]\label{side:alone}
With no primary condition there is a deterministic
polynomial kernel in $t$.
\end{corollary}
\begin{proof}
Restore every unobserved name. All answers persist
by Lemma~\ref{side:circuit}. Test the bound $k$
on the remaining bits by an addition circuit.
Represent this and the circuit of the lemma by
Boolean choices for inputs and gates and relations
of arity at most three. Require the accepting output.
The model permits these Boolean choices even with
no matrix rows and no terminal queries. They count
toward the new parameter.
\end{proof}

\section{One purchase for orders, paths and row comparisons}\label{side:masks}

\begin{theorem}[Orders with comparisons and terminal queries]\label{side:joint}
Use any family of ordered-triple tests from
Theorem~\ref{ori:batch}, including their protected
names, positive hits and constraints on $u$ designated
names. On the same purchase decisions allow all
the data and relations of Theorem~\ref{side:main}.
With $n$ matrix rows, $r$ marked connected sets,
$p$ terminal occurrences and $q$ further Boolean
choices, decision, minimization through $k$ and
recovery take deterministic time
\[
                     2^{o(k+s_a+u+n+r+p+q)}N^{O(1)} .
\]
The term $s_a$ counts only repetitions in the ordered
tests. Neither repetitions inside a connectivity
test nor the size of the comparison alphabet
enter this term. In particular a single graph with any of the
$256$ masks needs no overlap parameter.
\end{theorem}
\begin{proof}
Run the two observation procedures of
Theorem~\ref{side:main} without solving the primary
problem. The union of the observed names has linear
size at each fixed rate. Add them to the designated
set of Theorem~\ref{ori:batch}. Keep every branch
condition and each forbidden pattern of a relation
as a bounded-width clause on these names and the
extra Boolean bits. The width at this step can
depend on the rate. At a fixed rate the truth table
of a relation on the exposed bits costs a constant
times its original evaluation cost.

Use two new names per extra Boolean bit and require
exactly one of the two to be bought. Designate them
and increase the cap by $q$. Names with no ordered
occurrence can be left solely in the designated
conditions by~\eqref{ori:onecounter}, or be given
a single trivial test with no prohibitions. The
repetition excess has not increased. A mask with
its original choices on a covering branch extends
at this exact additional cost. Conversely the
branch conditions ensure that each of the tested
answers is the actual answer for the returned mask.
Remove the extra purchases.

In this use of Theorem~\ref{ori:batch}, the new
clauses enter only the fixed-width evaluation in
Section~\ref{ori:multiply}. The selection of
graph tests sees the additional designated set
and no new obstruction arity. In particular we
do not enumerate input tuples of an arity growing
with the rate. The fixed-width evaluation has a
uniform polynomial input exponent. Choosing the
graph algorithm's rate after the observation bounds
and interleaving now gives the assertion.
\end{proof}

\subsection{Candidate lists before numerical evaluation}
\label{side:allclaims}

\begin{theorem}[Lists from the input for all masks]\label{side:rawlsts}
In Theorem~\ref{side:joint} put
$w=k+s_a+u+n+r+p+q+2$. At every fixed rate in
$w$ we can deterministically offer linear lists of
original names. For every feasible reference through
the cap a list supports a solution of no greater price
with the same designated decisions and answers.
This construction requires no fast numerical solver.
In particular for each of the $256$ individual masks
the graph and budget alone suffice at scale $k+2$.
For masks acting on the very same graph, with the same
buyable names and no extra matrix or connection conditions,
Corollary~\ref{ws:intersect} omits the overlap term.
Constraints on designated decisions are preserved by the trace.
\end{theorem}
\begin{proof}
First ignore all the extra observations. Apply
Lemma~\ref{ori:active} and Section~\ref{ori:threegraphs}
to the input tests before any prefix insertion.
Use the actual designated set $U$, preserving it
even if no extra relation mentions it. Each discarded
test will be satisfied by hitting the indicated
bounded subsets of designated names. Simplify
all finite prohibitions on the original names,
before duplicating protected vertices. A restriction
to at most five survivors can also be written as
hits on six-sets and on all failing smaller subsets.
All the resulting bounded hits have a subhitter
of the reference on a further linear offer, whose
sites we designate too. For a forest use chordality
and triangle hits, so that no new buyable vertices
are required.

Write $D$ for the final designated set. It has
linearly many occurrences in the kept tests. Tag
the occurrences and take disjoint unions for the
single-orientation, permutation and chordal cases,
complementing individual tests as needed. With $b$
tagged designated occurrences the total tagged
purchase count is at most $K=k+b$. Use
Corollary~\ref{init:raw} on the first two unions
and Theorem~\ref{ws:lists} on the third, observing
every tagged member of $D$ in its union. Use $K+1$
twins per protected site for the orientation tests
as in Section~\ref{ori:threegraphs}. Partial twin
purchases can be undone freely. No consistency
condition on the designated names has been guessed.

For the reference trace select covering offers
in all three unions and include all of $D$,
including sites with no remaining occurrence.
Each replacement preserves its designated trace
and does not increase the tagged price, so the
number of private purchases cannot increase either.
Equation~\eqref{ori:onecounter} now gives the
physical price. The designated hits preserve all
discarded requirements. In particular the
construction covers one optimum whenever affordable,
even though an arbitrary selection of unrelated
local optima need not agree.

For the additional observations apply the two
procedures of Theorem~\ref{side:main} first, adding
the offered names to $U$. A covering choice
preserves all answers, and the extra Boolean
choices can keep their old values. Their relations
need not be solved to find the lists. Only a
fixed number of linear-scale selections were
used, so the rates compose as in
Theorem~\ref{ori:lists}.
\end{proof}

\paragraph{The difference between an initial and a final list.}
For any hereditary graph class with polynomial
recognition, a list theorem on the original input
also supplies a coarse modulator. Delete each
whole list and test membership. On a covering
list this works by heredity. Conversely a verified
modulator of size $O_\epsilon(k+1)$ suffices if
a list theorem with a given modulator is available
at scale $k+|M|+1$. Restore the whole input and
choose the second rate after the size bound on
$M$. This equivalence concerns the underlying
graph class. Positive connectivity requirements
need their own preservation argument, as in
Section~\ref{ot:main}.

\subsection{Prices, Boolean rules and a kernel}\label{side:prices}

\begin{theorem}[Adding the observations to a graph problem]\label{side:transfer}
Take any of the following primary problems.
\begin{enumerate}
\item The family of ordered-triple tests in Theorem~\ref{side:joint}.
\item Hitting marked cycles by vertex or by edge
purchases.
\item The listed equations in a fixed finite group,
with vertex or with edge purchases.
\item Deleting principal indices of a symmetric
binary matrix to total balance, or any of the
four problems of Corollary~\ref{tu:rule-targets}.
\end{enumerate}
Allow positive integer prices, protection and the
data and relations of Theorem~\ref{side:main}. Also
allow a formula $\Phi$ of arbitrary fixed-arity rules
on purchase bits. Put
\[
          z=k+n+r+p+q+a(\Phi)+1 ,
\]
adding $s_a+u$ in the first case. There is deterministic
$2^{o(z)}N^{O(1)}$ decision, minimization through the
cap and recovery. There is a deterministic polynomial
kernel in $z$, except that for vertex purchases
against marked cycles the size bound is
$z^{O(\log(z+2))}$ for $z\ge2$.

In the first case the lists of
Theorem~\ref{side:rawlsts} also hold at the new scale.
\end{theorem}

\begin{proof}
\step{Search}
Every purchase through $k$ removes at most $k$
names. Run the observation part of
Theorem~\ref{side:main}. For $\Phi$ use the linear
offers of Lemma~\ref{R:hit}, protecting the remaining
rigid names and using zeros outside the offer in
$\Phi$ alone. Add the names in this offer and
the observed names to the designated set. The new
clauses use only designated names and the additional
Boolean bits. A name outside the offer for $\Phi$
still uses its actual status in every other test.

For orders use Theorem~\ref{wp:main} on the primary
instance with this enlarged designated set, encoding
the extra bits by complementary unit-price purchases
as in Theorem~\ref{side:joint}. Apply the observations
on the original names before making any weighted
copies. A relation produced by the observation step
is applied only to actual designated bits, so
substituting a representative bit never expands its
scope over the copies. The original positive hits,
which may require all choices of representatives,
have fixed arity independent of the rate. The same
argument, omitting the extra Boolean bits, uses the
list assertion of Theorem~\ref{wp:main} and preserves
the designated trace. This proves the last assertion
without using a verifier.

For the matrix and its four applications use
the designated-index construction of
Lemma~\ref{tu:designated} with prices as in
Theorem~\ref{wp:main}. Keep the newly observed
sites in the initial modulator, then check the
clauses on the final bits in
Corollary~\ref{ib:circuits}. In the split case
use also the original fixed-size positive hits.
The graph and matrix constructions only see the
size of the designated set.

For marked cycles and group equations take a
first solution ignoring
the new clauses. Use the union of this solution and
the designated sites as boundary, subdividing for
edge purchases first. Now use the linear lists of
Lemma~\ref{sf:many} or the multiplier proof of
Theorem~\ref{grp:listed}. Every designated bit is
preserved on a covering choice. Verify on the list
by Lemma~\ref{sf:domain} or the prescribed-domain
test of Theorem~\ref{grp:listed}. Extra independent
bits can again use pairs of unit-price purchases at
isolated vertices, or equivalently be included as
ordinary variables at the same linear scale.
Thus the width depending on the first rate is used
only at evaluation. The successive choices of rates
and threshold search give the time assertion.

\step{Preprocessing}
This time take the single polynomial offer in
Lemma~\ref{R:hit} and the circuit of
Lemma~\ref{side:circuit}. Enlarge the designated set
by the offer and the input names of the circuit.
Use two new unit-price names per extra Boolean
variable or gate, with exactly one purchase required,
and increase the budget by the number of pairs.
For vertices use two isolates. For edges use two
disjoint unmarked or identity edges with fresh
ends and full lists where relevant. For orders one
trivial test per new name suffices. In a matrix
use zero rows with the corresponding zero columns
for principal deletion, and separate zero rows
for rectangular deletion. In the graph applications
use isolated vertices, which can join the independent
shore of a split graph. In particular
the repetition parameter does not increase.
Encode all gates by relations of arity at most
three and pin the output. We now have only a primary
instance with protections and additional rules
on polynomially many designated sites. The new
pairs fix their total expenditure exactly, so the
original names are still subject to the old cap.

For orders apply the weighted family kernel in
Theorem~\ref{wp:main}. For the matrix problems
and their graph versions apply the corresponding
designated kernel in that theorem. For marked cycles and
listed equations the hitting number of the
resulting formula is at most the number of
designated sites. Apply Theorem~\ref{sf:quasi}
or Corollary~\ref{me:a}. Return the reduced
primary problem with its rules and no additional
observations. The equivalences hold for every
setting of the original circuit inputs through
the old cap before the final kernel call. Sizes
and parameters have the asserted bounds.
\end{proof}

The polynomial kernel statement uses the whole
parameter $z$. In particular the extra Boolean
variables and the number of observed terminals
are part of the parameter. A general family
kernel may change the masks or increase the
budget, as in Theorem~\ref{ori:batchkernel}.
\clearpage
\unit{records}{One purchase for an order and several sets of records}
\section{What a deletion does to a matrix}
\label{rc:model}

Consider the four-cycle $a,b,c,d,a$. One vertex
deletion suffices for chordality and all four choices
work. Suppose the same payment erases the corresponding
coordinate of two one-row matrices at one protected
site. Require the two projected row spaces to be nested. For the rows
\[
                       (1,1,1,0),\qquad(0,1,1,0)
\]
over the rationals, in coordinate order $a,b,c,d$,
only deletion of $a$ works. It makes the rows equal.
The other three choices leave distinct lines. In a larger instance the
same coordinate may be used at every site of many
different graphs, and one can also pay to delete
a site and its records. We ask when an optimum
can still be found using a short list of names.

\begin{theorem}[Orders and projected spaces]\label{rc:matrices}
Give a graph with any ordered-triple mask and any
number of disjoint chordal bipartite graphs carrying
matrices at their sites. All names have unit price.
Buying a vertex of the ordered graph deletes it
there and erases its coordinate in every matrix.
Each site has a separate name. Buying it removes it
and its records. A record is one matrix. It
can also require a bounded set of coordinates to
survive. Fix $r,w$. Each matrix has rank at most
$r$. Use one common field, either the rationals or
a fixed finite field. A matrix is effective if its
site and its required coordinates survive. Project
a row space by retaining just the surviving coordinates.
In each surviving component of a graph carrying
records, require inclusion width at most $w$ among
the distinct projected row spaces of the effective
matrices. In other words, no $w+1$ of these spaces
may be pairwise incomparable.

With protection and bounded positive clauses,
minimum cost through $k$ and recovery take
deterministic $2^{o(k)}N^{O(1)}$ time. At each
fixed rate we can find linear lists supporting
an affordable optimum before any fast numerical
evaluation. With no ordered graph predicate,
fixed-width decision SAT suffices for evaluation.
With positive pair clauses permitted there is also
a deterministic kernel of $(k+2)^{O(\log(k+2))}$
bits, as shown in Theorem~\ref{rc:kernel}.
\end{theorem}

Here a graph carrying records is part of the input,
already chordal bipartite. The graph to be ordered
is arbitrary. There is no bound on its order,
the number of components, the number of matrices,
the number of appearances of a coordinate or
the sum of the matrix ranks. A hypergraph can
use its incidence graph when that graph is
chordal bipartite. A single price can then remove
a vertex or a whole hyperedge.

\subsection{Which information has to survive?}
\label{rc:rule}

There are two kinds of dependence in the example.
The graph determines which records are compared.
The later deletions of coordinates determine whether
these comparisons pass. We need to record just enough
of each comparison to keep it true when we change
the later purchases.

Partition the unit-price names into a fixed number
of sets $V_1,\ldots,V_l$ and a final set $V_{l+1}$.
Step $i$ changes purchases in $V_i$ while holding
all later purchases fixed. Write
\[
             Y=(V_{i+1}\cup\cdots\cup V_{l+1})-X
\]
for the current later survivors. The sites at step $i$
are graph vertices owned by names of $V_i$. A purchase
removes all sites of its name.
To enable a record at a site we may require a
specified bounded set of later names to be
contained in $Y$.
An explicit list of alternative enabling tests is
allowed, any one of which suffices. An enabled record
at a surviving site is effective.
Additional input bits can be used in bounded-arity
conditions. A bounded number of such bits can be
read by each enabling test or conflict witness.
An empty collection must be legal. Use any of the
following rules, or a fixed number of them together.
Use the same rule, including its definition of legality,
throughout each original connected graph.
\begin{enumerate}
\item \emph{Distinct values.} A record $i$ has a
value $v_i(Y)$ computable and comparable in
polynomial time, even when disabled. Equality
persists under further restriction. Whenever two
values differ there is a bounded subset of $Y$
on which they already differ. Thus, for a fixed $l_0$,
\[
 v_i(Y)=v_j(Y)
 \ \Longleftrightarrow\
 v_i(B)=v_j(B)\quad
        \text{for all }B\subseteq Y,\ |B|\le l_0 .
\]
The legal sets of
distinct values in a component are closed under
taking subsets, and every legal set has size at
most a fixed $D$.
\item \emph{A hierarchy.} Each record specifies
a node of one of a fixed number of input rooted
trees. In each tree the effective nodes of a
component must all lie on one root-to-leaf path.
Neither the height nor the branching of these
trees is bounded.
\item \emph{Rank.} Effective rational vectors
must span dimension at most a fixed $d$ per
component. Later names may erase their coordinates.
The input dimension and number of vectors are
unrestricted.
\end{enumerate}
For each rule require the following description
of failure. Use a polynomial list of bounded
tuples of records, each with a bounded additional
set of later names and possibly a bounded Boolean
condition. For each tuple and choice of enabling alternatives
write $F$ for the union of the required later names,
$S$ for the set of involved sites, and $\gamma$ for
the Boolean condition, including those of the alternatives.
The forbidden event is
\begin{equation}\label{rc:event}
      \gamma=1,\qquad F\subseteq Y,\qquad
      S\text{ lies in one surviving component}.
\end{equation}
A singleton $S$ tests survival. All bounds on
$|F|,|S|$ and the arity of $\gamma$ are fixed. These witnesses
must be necessary and sufficient for failure
on every collection of enabled records.
They can be generated from the data. We shall
do this explicitly in the applications.

\paragraph{The graphs.}
Choose one of the following types at each step.
\begin{enumerate}
\item A chordal bipartite graph with one site per
name and arbitrary protection.
\item A graph of occurrences of the current names,
at most $b$ sites per name. Take the graph on
names obtained by projecting each edge onto its
owners and ignoring loops. It must have a tree
decomposition with bags of size at most $p$.
If names are protected, each component of the
protected subgraph on names must have at most
$g$ distinct buyable neighbors. Here $b,p,g$
are fixed. The graph of occurrences need not
be bipartite. We can use a supplied decomposition
or find one at fixed width by~\cite{hw:bod}.
\item A graph with one site per name and a supplied
tree layout of bounded sim-width, as defined in
Section~\ref{rc:layout}. This type permits the
distinct-value and rank rules. Each record may in
this case use a nonempty connected support of
bounded size in place of a single site. Every site
of the support must survive. Use the union of the
supports in~\eqref{rc:event}. A record refers to
the common component of these sites.
\end{enumerate}
Disjoint unions can be taken throughout. A name
used as an outside coordinate can occur arbitrarily
often in earlier sets, regardless of the bound on
its own number of sites.

\begin{theorem}[Successive choices]\label{rc:all}
In this setting allow bounded positive purchase
clauses across all sets. On the final set allow
the tests of Theorem~\ref{ori:batch}, or no graph
test. We can also observe statuses and impose
bounded-arity Boolean conditions on the observed
decisions and the extra bits. Additional
observations of Theorem~\ref{side:main} on the
entire ground are allowed. Put
\[
                      s=k+s_a+u+2,
\]
where $s_a$ counts only the final graph tests
and $u$ counts the designated and individually
observed names, the extra Boolean bits, the matrix
rows and the protected sets and terminal occurrences
from Theorem~\ref{side:main}. No term is charged per
record, graph or use of an outside name.

At every fixed rate in $s$ we can offer linear
lists retaining, for every feasible solution,
one of no greater cost with the same observed
answers and extra bits. No fast numerical
assumption is required for this step. Deterministic
decision, optimization through $k$ and recovery
take $2^{o(s)}N^{O(1)}$ time. In the absence of
the final graph tests it suffices to use
fixed-width decision SAT. Theorem~\ref{rc:kernel}
gives deterministic preprocessing for the same
parameter.
\end{theorem}

The distinction between a name and an occurrence
is important. Two sites at one price can lie in
different components. Their surviving colors or
records need not agree. The only shared decision
is whether to buy the name.

\paragraph{Proof plan.}
At one step we have to do three things.
\begin{enumerate}
\item Find a small boundary outside of which
complete components are already legal at $Y$.
In a tree layout we mark positions of the tree
instead of vertices of the graph.
\item For each old component meeting the boundary
give a test for accepting a record. It must accept
every old effective record, and any collection it
accepts must be legal. The test may depend on
$Y$. A small palette then suffices to change the
purchases at this step.
\item Once the new purchases have been chosen,
replace~\eqref{rc:event} by positive clauses on
later names. These will continue to hold after
further changes. We need not keep the old tests.
\end{enumerate}
Sections~\ref{rc:veto}--\ref{rc:more} give the
first two constructions for the first two graph
types. Section~\ref{rc:layout} treats a tree layout.
Section~\ref{rc:pay} completes the proof. We return
to the matrix example in Section~\ref{rc:spaces}.
Section~\ref{rc:cuts} gives the resulting cut
reductions. For fixed records on arbitrary graphs
go directly to Section~\ref{rc:free}.
\section{A common color when purchases remove several sites}
\label{rc:veto}

The price calculation for the second kind of graph
will reduce to a fixed palette. Each veto forbids
a particular color at one site. On removing a set
of sites, each component must still have at least
one permissible color. We begin with a fact on
arbitrary graphs, including graphs whose edges
have no relation to a decomposition.

\begin{lemma}[A small sublist for all small deletions]\label{rc:core}
For an $a$-color palette and any family of deletions
of at most $\ell$ sites each, some sublist of at most
\[
                     a(\ell+1)^2\,4^{\ell+1}
\]
vetoes gives exactly the same feasible deletions
in the family.
\end{lemma}
\begin{proof}
Choose an inclusion-minimal equivalent sublist
$L$. For each $e\in L$ there is a deletion $X_e$
accepted on dropping $e$ and rejected with it.
A rejecting component $C_e$ must contain its
site, and $e$ is the only veto of its color
there. Assume $L$ is nonempty, fix $e_0$, and
put $P=X_{e_0}\cup\{\text{site of }e_0\}$.
Every $C_e$ meets $P$. Otherwise that connected
set would still reject every color after $X_{e_0}$
with $e_0$ dropped.

Fix $x\in P$ and a color $c$. For each veto $f$
of color $c$ in $L$ add a private vertex $z_f$
adjacent to its site and to a common new sink.
For $e$ of color $c$ with $x\in C_e$, the set
$X_e\cup\{z_e\}$ separates $x$ from the sink
and the site of $e$ is still reachable from $x$.
Apply Lemma~\ref{pg:sink} to this sink, $x$ and
the vertices $z_e$. There are at most $(\ell+1)4^{\ell+1}$
such vetoes for this $x$ and color. Sum over at most
$\ell+1$ choices of $x$ and $a$ colors.

\end{proof}

For the assertion about \emph{all} small deletions
the exponential dependence is necessary. In a
binary tree of height $\ell$ forbid red at the
root and blue at every leaf, with just two colors.
Deleting the sibling roots along a root-to-leaf
path leaves just that leaf in the root component.
Dropping its veto changes the answer. Thus all
$2^\ell$ leaf vetoes are indispensable.

\paragraph{Which optimum is selected?}
When each price owns at most $b$ sites and at most
$a_0$ names may be bought, for fixed $b,a_0$, set
$\ell=ba_0$. Break ties between purchases by a
fixed order after minimizing their size. For
each sublist within the bound of Lemma~\ref{rc:core}
compute its preferred feasible purchase through
$a_0$ by enumeration. Ignore infeasible sublists.
Activate the item for that purchase when all
vetoes in the sublist are active. Sort these
items with the \emph{least} preferred purchase
first. On a feasible setting every active sublist
has an optimum at least as good as the true one,
and one has exactly the true preferred optimum.
Thus the first active entry gives that optimum.
This reversed ordering uses only positive tests
of activity. All exponents of the input polynomial
depend on the fixed local cap, never on a rate.

\subsection{Marking a tree of prices}\label{rc:panel}

Call a set of distinguished names a \emph{panel}
at this step. It is used for the argument, and
its names may still be bought.
Here are two ways to isolate components on which
the data alone are legal. They will also apply
to the record rules of Section~\ref{rc:rule}.
For a fixed palette, failure is witnessed by
a tuple of vetoes, one per color. In general
let the tuple size be at most $a$. At this step
fix the intended outside values in the analysis.
Activate a conflict by its public tests and the
enabling of its records, before requiring survival
of the sites carrying them.

For each conflict require total length at least
one on every family of paths joining its first
site to the others, charging vertices inclusively
and with multiplicities. For a singleton take its
own site. At the intended controls every such
family meets an old bought occurrence. Apply
Lemma~\ref{filt:paths} to the graphs in series with
occurrence allowance $bk$, or $k$ in the first
kind of graph. For one conflict, minimum length
is computed by independent shortest paths. The
packing dual can be written with one common
amount per conflict and that many units of flow
to each of its other sites. Decompose each flow
and couple equal amounts to obtain path families.
With polynomial nonvanishings in $m$ controls
this supplies at every fixed rate a covering
branch with total length $O_\epsilon(k+m+2)$.
In~\eqref{rc:event} the condition $F\subseteq Y$
is a product of evaluations of~\eqref{pts:roots}.
The Boolean part uses literal products. The
layout uses the lengths before any deletion.

In the tree decomposition on names sum lengths
over occurrences of a name and give the result
to its highest bag in a rooting. Mark the root
and work upwards, marking a bag when unaccounted
mass in its subtree reaches $1/(2a+2)$ and
passing zero upwards at a mark. Include homes
of any prescribed observations and close the
marks under lowest common ancestors. The number
of marks is linear in the scale including the
observations. Use every name in the marked bags
as a panel.

All bag occurrences of a name outside the panel
are in a single open region of the decomposition
tree. Adjacent such names use the same region.
Each open region has mass below $1/(2a+2)$.
If a conflict occurred in a component of sites
off the panel, simple paths through that component
would have total length at most $a$ times the
mass of the region, less than one. Thus each raw
component off the panel is legal at the intended
settings, even if none of its sites is bought.
Each region sees at most two marked bags.
There are linearly many regions meeting two
marks. Group all regions incident just with the
same one mark. We call the resulting groups and
the individual two-mark regions parts. Distinct
parts have no edges between them. Each part sees
at most $2p$ panel names and at most $2bp$
panel sites.

In a chordal bipartite graph with distinct names
use the same fractional calculation, followed by
Lemma~\ref{pts:bands} with lengths multiplied
by $a+1$. In any component left, a conflict would
have paths of total length less than one in the
unscaled original metric, again impossible.
Include the prescribed observations. We have
obtained a linear panel on which to use the hub
construction of Section~\ref{chain:layout}.
Here we need no bound on the number of neighbors
of the panel.

\begin{theorem}[Vetoes at repeated names]\label{rc:colors}
In the second kind of graph in Section~\ref{rc:rule},
give a fixed palette, vetoes activated by bounded-degree
nonvanishings in $m$ hidden controls, bounded positive
hits and $u$ individual observations. At every fixed
rate in $k+m+u+2$ we can offer linear lists of names
supporting, for every feasible reference through
$k$, a solution of no greater price at the same
controls and observations. With bounded Boolean
activation tests the corresponding decision and
recovery take deterministic $2^{o(k+m+u)}N^{O(1)}$
time.
\end{theorem}
\begin{proof}
First reserve a subhitter of the positive hits.
Fix the decisions on the resulting offer and the
observations, using the true colors at their
surviving occurrences. Transmit each such color
to every remaining neighbor by forbidding the
other colors there. This costs only linearly
many hidden flags since the multiplicity is
bounded. Remove these observed names for the
rest of the price calculation.

\step{Remove the protected vertices}
For protected names take the components of
protected \emph{sites}. Transmit all their vetoes
to every neighboring buyable site and join those
neighbors into a clique. The protected component
is feasible by itself on the reference. If any
neighbor survives, its common color extends over
that component. This gives the exact remaining
question at the intended controls. In each bag
replace each protected name by the at most $g$
buyable neighbors of its entire protected
\emph{name} component. The bags meeting that
component form a connected subtree intersecting
the old bags of every such neighbor. Every new
edge is covered and the bag size is at most
$p'=p\max(1,g)$. This multiplication leaves the
multiplicity of occurrences unchanged.

\step{A constant local cap}
Apply the tree panel construction to the remaining
buyable names. Take a global minimum in this
residual problem with the intended controls.
In each part it pays at most $2p'$ names.
Otherwise buy every name of the boundary of
the part, restore the part and color it separately
using the panel property. No other part gains
a new connection. This would improve the minimum.
It matters that the panel is still buyable when
we make this comparison.

\step{Solve the parts at the fixed boundary}
Now fix the statuses and held colors of the
panel of this minimum, and transmit the colors
as above. The residual problems are independent
across parts. Use the reversed lists with
$a_0=2p'$ on every part and select the first
active answers by Corollary~\ref{val:first}.
There are linearly many lists and the activation
of an item is a product of constantly many
ordinary tests. The union of the offered purchases,
panels and earlier observations is linear and
supports the required solution.

\step{Verify the original choices}
For verification use the original occurrence
graph. On a proposed list take one purchase
bit per name and a color at each of its surviving
occurrences. Check adjacent listed sites and
their vetoes. A fixed component off the list
fails precisely when for each color there is a
reason to reject it, either an active veto or
a held listed neighbor of a different color.
Forbid these bounded tuples of reasons. No bit
per off-list component is needed. Use a single
counter and fixed-width SAT on the resulting
linear set of variables, then interleave rates
and recover the decisions.
\end{proof}
\section{What one component can report}\label{rc:read}

Fix an old feasible solution. For the moment hold
every later purchase fixed. Apply the construction
of Section~\ref{rc:panel} to the conflict witnesses
of the record rules, including all observed sites.
In a decomposition on names call the panel
occurrences the marked sites. Use the actual old
statuses on the panel. In a chordal bipartite
graph use the additional pendant columns and
the retained hubs of Section~\ref{chain:layout}.
Here the marked sites are the held hubs. We first
explain how one such site can refer to the old
component of any other.

\subsection{Looking up an old connection}\label{rc:connections}

\begin{lemma}[Connectivity at marked sites]\label{rc:lookup}
On a covering branch the indicator of old
connectivity of any two marked sites can be read
by a bounded-degree polynomial on linearly many
common hidden bits. Deleted endpoints give zero.
For the decomposition on names we can do the
same for $q$ specified sites at scale $q+2$.
When the only possible purchases are listed,
connections on the listed positions can also
be checked by bounded-width clauses on linear
bits, with a bounded lookup per answer at each
fixed rate.
\end{lemma}
\begin{proof}
For a chordal bipartite graph, use the construction
of Section~\ref{chain:layout}. Keep separate
occurrences of a shared hub in its incident
parts. They represent one physical site. The
large splitting hubs and the resulting small
parts form an incidence tree, with the large
splits gluing at their retained columns.
Ignore parts without any further mark or hub.
For each local layout give a table of hidden
bits on pairs of its hub occurrences, including
its large border hubs. These bits can be the
\emph{global} old connections. A small part
has constantly many such occurrences at the
chosen rates, and the total number of entries
is linear. Inactive occurrences can have zero
entries.

Root the incidence tree at a large splitting
hub if there is one. For every other large
splitting hub guess whether it is connected
to the preceding large splitting hub through
its parent part, using the global connection
bit. There are $O(1+q'/L_0)$ such guesses
for initial panel size $q'$ and cutoff $L_0$
in that construction. Choose $L_0$ after the
panel bound. A connection between two hubs
includes all intervening hubs by the row-trace
argument of Section~\ref{chain:three}. It is
therefore equivalent to the conjunction of the
successive connections. Every interior step
towards the root uses an already guessed bit.
At most two end steps and one turn between
children of the same part need local table
entries. For each such step sum the entry times
the selected-layout flag over that part's menu.
Within one part just use its table. These hidden
tables are needed only for discovery. The
verifiable lookup on a final offer follows
from Theorem~\ref{side:main}. Ask for the listed
sites as terminals. Attach a fresh protected
pendant to each listed site to supply the needed
connected sets. This changes no connection and
adds only linearly many parameters.

For the second kind of graph lift the decomposition
to sites, putting all occurrences of each name in
each of its bags, of size now at most $bp$.
Mark home bags of the $q$ specified sites and
the root, closing under lowest common ancestors.
Their union has size $O(q+1)$. Between sites
in one marked bag or in two consecutive marked
bags allow a step for an actual edge or a path
whose interior avoids the union of marked bags.
These are all the possible steps, since each
open region has at most two neighboring marks.
Here the skeleton joins each marked bag to its
nearest marked ancestor. Give each possible step
a hidden bit and each retained site
a survival bit. These bits can express the true
steps under any unknown deletion. If all possible
deletions were included in the marked bags,
the steps are fixed apart from endpoint survival.
The graph of possible steps has a decomposition
of bag size at most $2bp$. Keep the marked
bags and insert the union of the two ends of
each edge of the skeleton. This has linear
total size.

For clarity, subdivide this last decomposition
into small pieces. Give its nodes unit mass.
Mark at a large constant threshold $L$ by the
bottom-up rule of Section~\ref{rc:panel} and
include the root and the branching closure.
There are $O(1+(q+1)/L)$ marks. Each open
region has at most $L$ nodes. Group regions
with just one and the same border bag into
batches of at most $2L$ nodes, all but possibly
the last of size at least $L$. Include those
border bags in a piece. Edges assigned to a
marked bag can be treated in that bag alone.
Assign each possible step to a single bag
containing its ends. The total number of pieces
is $O(1+(q+1)/L)$, each with $O_{b,p}(L)$ sites
and only constantly many interface sites, namely
sites in the border bags.

Guess the survivals on these interfaces and the
connections each piece supplies between them.
The cost is $O_{b,p}(1+(q+1)/L)$ bits. With
steps determined by actual purchases, check each
summary by the constant local truth table.
The resulting graph of connections among the
interfaces is fixed. A noninterface site is
local to one piece by connectedness of its bags.
Thus a pair query uses just the local test if
both ends communicate inside one piece, or
the two local contacts with the fixed interface
graph and a connection in that graph. This is
a Boolean function on a bounded number of
unresolved bits. Expand its truth table to
obtain the claimed polynomial. The degree can
depend on an earlier fixed rate. The number
of inputs to a local truth table depends only
on these constants, so its construction does
not affect the uniform polynomial exponent.
\end{proof}

For either lookup a record outside the final
offer can use its fixed component off the offer.
Two such records there are already connected.
Otherwise enumerate a surviving listed neighbor
of that component at each end which needs one.
A listed endpoint uses its own position and
status. We obtain a polynomial list of positive
witnesses for a connection. Each witness needs
only a bounded number of bits on the branch.
Write $J(h,h')$ for the old indicator between
two marked sites on the branch used for discovery.

\subsection{Naming a value without guessing a record}
\label{rc:copies}

A surviving component can receive a large number of
copies of the same value. Even the identity of one
such copy could cost $\log N$ bits per mark. The
following argument stores just one scalar per value.
The scalars are used only as hidden parameters.

\begin{lemma}[Coding all restricted values]\label{rc:distinct}
In the distinct-value rule, for each record $i$ we
can construct a rational polynomial $P_i$ of bounded
degree in the coefficients of the purchase polynomial
\eqref{pts:roots}. At the specialization for any
purchase $X$ through the cap, with later survivors $Y$,
\[
                  P_i=P_j
            \quad\Longleftrightarrow\quad
                  v_i(Y)=v_j(Y).
\]
The construction takes polynomial time in the input
and $k+1$. The values have polynomial bit length.
\end{lemma}
\begin{proof}
Let $l$ bound the number of later names needed to
witness a difference. Give the later names distinct
positive identifiers at most $n$, the total number
of names, using a common numbering for all purchases.
Enumerate all sets $B$ of at most $l$ later names,
including the empty set, with distinct indices
$j(B)$ starting at zero. On each $B$ assign integers
$\gamma_i(B)$ from one to the number $m$ of records,
equal precisely on equal values $v_i(B)$. This uses
the ability to compare values even when a record
is disabled.

Use $M=2+(m+1)(n+1)^{kl}$. With $g$ denoting the
polynomial with hidden coefficients, put
\begin{equation}\label{rc:code}
        P_i=\sum_B M^{j(B)}\gamma_i(B)
                     \prod_{v\in B}g(\mathrm{id}(v)).
\end{equation}
The degree in the controls is at most $l$. At $g=g_X$
the product is nonzero exactly when $B\subseteq Y$.
Every coefficient of a power of $M$ in the difference
of two codes is an integer of absolute value less
than $M$. If the first nonzero coefficient has
index $j$, divide by $M^j$ and reduce modulo $M$.
The difference is nonzero. Thus the codes agree
exactly when the values agree on every such $B$
inside $Y$. Persistence and the bound on witnesses
give the equivalence. Both the number of terms and
the bit lengths are polynomial at fixed $l$.
\end{proof}

\paragraph{The acceptance test at a mark.}
For each old component meeting a marked site,
store its set of at most $D$ distinct effective
values using $D$ pairs $(b_j,c_j)$, with occupancy
bit $b_j$ and scalar code $c_j$. Use identical data
at all its marks. At a mark the rejection polynomial
for record $i$ is
\[
            \prod_{j=1}^{D}\big(1-b_j+b_j(P_i-c_j)\big).
\]
At the intended data this is nonzero exactly when
the value is missing. Each unused slot contributes
one. We can therefore reject a record with an
ordinary nonvanishing test and no reference to
the site where its value first occurred. Every
subset of accepted values is legal by heredity.
\subsection{Two other descriptions of the accepted records}
\label{rc:more}

\subsubsection{Hierarchies of unrestricted height}

A chain of requests can contain unboundedly many
distinct nodes. We will name one leaf below all
of them. The difficulty is to select such a leaf
without a hidden comparison against every possible
node. We give the construction for one input
tree, repeating it independently for each of the
fixed number of trees.

In the decomposition on names, let $C$ range over
the components of sites off the panel. It sees at
most $2bp$ panel occurrences. In the chordal
bipartite graph, remove the hubs and the rows seeing
a hub, called boundary rows. The resulting interior
components $C$ have at most two local bordering
hubs by Lemma~\ref{chain:borders}. Here columns
previously bought in the layout are already
removed. In both constructions $C$ misses the
initial panel. All enabled records in $C$ are
therefore consistent even before buying any site
of $C$.

\begin{lemma}[Finding a leaf]\label{rc:leaf}
At every fixed rate we can offer a linear total
number of candidate leaves, each at a marked site.
For every old surviving component meeting a mark
some offered leaf at one of its marks lies below
all its effective requests. The offers need to
work only on a covering choice of the earlier
constructions.
\end{lemma}
\begin{proof}
\step{Priority lists}
At each surviving mark $h$ order the following
records by decreasing depth, using a fixed order
for ties.
\begin{enumerate}
\item Use the enabled records of $h$ itself and,
in the chordal bipartite case, those of every
surviving boundary row seeing $h$.
\item Use the enabled records in $C$ whenever
the pair $(C,h)$ is unblocked and in contact.
On the decomposition, contact means adjacency
between $h$ and some site of $C$. In the chordal
bipartite case $h$ must be a local border and
a surviving boundary row seeing $h$ must meet
$C$. Repeat entries for the possible witnessing
rows. Do not require survival of the site carrying
the record inside $C$.
\end{enumerate}

\step{Release one entrance}
Initially block all pairs at every $C$ containing
an old purchase. There are at most $bk$ such
components, or $k$ for distinct names. Each
has only a bounded number of possible marks for
that layout. In each surviving component meeting
a mark and having a request, choose a deepest
effective request $r$. If it is in an interior
$C$, take the last entrance into $C$ on a surviving
path from a mark to $r$. On a decomposition the
entrance is from a mark $h$. In the bipartite
case the entering boundary row sees a local
border $h$ in the same old component. Unblock
$(C,h)$. This makes $r$ available on the list of
$h$. A request at a mark or a boundary row is
already on such a list.

The first entry of this list lies at or below
$r$. An entry at a mark or a held boundary row,
or supplied by an intact $C$, is effective in
the old component, so it cannot precede $r$
except at the same node. A newly released entry
comes from the component $C$ of $r$, since this
was the only release for this old component.
Its node is comparable with $r$ by raw consistency,
and its depth is at least the depth of $r$.
Thus a fixed leaf below the winner is suitable.

\step{Compute the offer}
The blocked pairs have a polynomial with their
identifiers as roots, with linearly many hidden
coefficients at the chosen rate. An unblocked
test evaluates this polynomial at a public
identifier. Use the old purchase polynomial for
the survival tests. Include a local layout flag
where needed. A row contact spanning several
parts still uses the same physical status. There
is one pair per component and border, independently
of the number of possible witnessing rows.
Use Corollary~\ref{val:first} on the resulting
lists. Include one arbitrary leaf per mark for
a component with no request.
\end{proof}

Choose one successful offered leaf per old component,
using a hidden bit for each offered candidate.
To veto a node at mark $h$, sum over the candidates
at all $h'$ whose leaf is not below that node,
multiplying each selection bit by $J(h,h')$
from Lemma~\ref{rc:lookup}. In the intended
setting there is exactly one selected leaf in
the component. Comparisons of specific nodes in
the input tree are public. No flag per ancestor
is needed. Two incomparable nodes are the bounded
witnesses of failure for this rule.

\subsubsection{Rational vectors after erasure}
For rank at most $d$, an independent
$(d+1)$-tuple of rows on surviving coordinates
witnesses failure. A choice of $d+1$ columns
giving a nonzero minor proves independence,
so this is a bounded conflict. In the following
construction the dimension of a common record
space can be arbitrarily large. We need just
$d+1$ numbers at a mark.

\begin{lemma}[One projection for all erasures]\label{rc:rank}
At any intended outside setting we can simultaneously
preserve independence of all tuples of at most $d+1$
records by a projection to $d+1$ coordinates.
One public choice of the projection parameter
suffices for all erasures, and the entries have
bounded degree in
the coefficients of the old purchase polynomial.
\end{lemma}
\begin{proof}
Write $m$ for the number of columns and first
multiply column $j$ by $g_X(\alpha_j)$ at
the identifier of its owner, using one if
it is always present. A lost column becomes
zero. Every retained column is scaled by a
nonzero number, which preserves all dependence
relations on the restricted rows. Multiply
this scaled matrix on the right by
\[
                V(z)_{ji}=z^{j(d+2-i)}
                \quad(1\le j\le m,\ 1\le i\le d+1).
\]
For an independent $l$-tuple consider the minor
of its first $l$ output columns as a polynomial
in $z$. In the expansion by sets of $l$ original
columns, take the first greedy basis of the
tuple's columns in increasing order. Its $a$th
index is at most the $a$th index of every other
basis, since each prefix contains as many
chosen columns as its rank. With the strictly
decreasing positive exponents $d+2-i$,
the unique lowest power for a fixed basis
pairs its increasing indices with those
decreasing exponents. Thus the greedy basis
gives a unique lowest term in the whole
expansion, with nonzero coefficient.

We can make the choice of $z$ independent of
the purchase. For the following bound only,
clear denominators in each row by multiplying
by a positive integer. Let $C\ge1$ bound the
absolute values of the resulting integer entries
before applying the survival factors. Number the
names from $1$ to $n$. Across all purchases through
the cap, every coefficient of every determinant
just used has absolute value at most
\[
       B=(d+1)!\,(m+1)^{d+1}
                        \big(C(n+1)^k\big)^{d+1}.
\]
This follows by expanding over the row permutations
and the input indices in each product. Use $z=B+2$.
After dividing by the lowest nonzero power of $z$,
the corresponding nonzero integer coefficient
survives modulo $z$. The row scalings can now
be undone. A dependence persists under any
projection. The largest exponent in an entry
of $V$ is $O_d(m)$, so the entries at this
public integer have polynomial bit length and
are linear in the purchase coefficients.

\end{proof}

At each held mark give a functional on the
projected coordinates annihilating the old
component span and nonzero on every projected
input vector outside it. In the annihilator
each such vector excludes a proper subspace.
The union of finitely many of these subspaces
does not cover it. For polynomial bit length
use an integer grid in a rational basis of
the annihilator with more points in each
coordinate than excluded subspaces. Lemma~\ref{rc:rank}
applied to a basis and one additional row
ensures that a vector outside the original
span remains outside. The same functional
can be used at all marks of the old component.
A nonzero evaluation rejects a proposed vector.
Hence every accepted collection lies in the
old span. This also allows fixed rational
vectors with a prescribed downward-closed
family of permissible spans of dimension
at most $d$, decidable on a basis in polynomial
time. In this last variant the coordinates
are fixed. Use forbidden bases of size at
most $d$ in addition to the rank tests,
with the zero space allowed.

\section{How many components can meet one tree position?}
\label{rc:layout}

A single tree node may be covered by the subtrees
of many vertices. The parameter we use
counts the number of components that may meet
one position of the tree \emph{after} deletion.
We first give the precise convention.

\begin{definition}[Tree representation]\label{rc:carrier}
Give a tree $T$ and a nonempty subtree $T_v$ for
each vertex $v$ of the graph $G$. An item is a vertex
or an actual edge. The carrier of a vertex is $T_v$.
For an edge $uv$ take the smallest subtree containing
$T_u$ and $T_v$. For a connected set $U$ of vertices
let $H(U)$ be the union of the carriers of its vertices
and internal edges. This is the smallest subtree
containing all $T_v$ with $v\in U$.

The representation has bound $b$ if, for every
$Z\subseteq V(G)$ and every tree node $t$,
\begin{equation}\label{rc:bound}
  \big|\{C\in\operatorname{cc}(G-Z):t\in H(C)\}\big|\le b .
\end{equation}
\end{definition}

For fixed $b$ this has a polynomial test. At a node
look for $b+1$ items whose carriers contain it and
whose vertex sets are pairwise disjoint and pairwise
anticomplete. From a failure of~\eqref{rc:bound}
choose one item per component there. Conversely
keep only the members of the exhibited items.
We can use a forest by treating each tree separately.

\paragraph{Examples.}
In a tree decomposition where every bag has
independence number at most $b$, take $T_v$ to
be the subtree of bags containing $v$. The two
subtrees of any edge meet. At a given node,
each component counted in~\eqref{rc:bound} has a
vertex in its bag. Thus the bound holds, in
particular with $b=1$ on a clique tree.
For an umbrella-free order put vertices at the
nodes of a path in that order. A vertex inside
the interval of an edge is adjacent to an endpoint
or is itself an endpoint. Two intersecting edge
intervals have an endpoint of one in the other.
This gives $b=1$ as well.

\begin{lemma}[Relation to sim-width]\label{rc:sim}
A supplied layout of sim-width $w$ gives a
representation of bound $\max(1,\lfloor3w/2\rfloor)$.
Conversely a representation of bound $b$ gives a
layout of sim-width at most $b$. Both conversions
take polynomial time.
\end{lemma}
\begin{proof}
In the definition of Kang et al.~\cite{rc:kang}
the vertices are the leaves of a tree of maximum
degree three. Each tree edge gives a cut of the
leaves. Among graph edges crossing a cut, measure
the maximum size of a matching induced in the
\emph{original} graph, so that additional adjacencies
on either side matter as well. The largest such
size is the width of the layout.

Use just the leaf of $v$ for $T_v$. At an internal
node each component counted there crosses at least
two incident cuts. At each such cut choose a crossing
edge of each contributing component. These edges
form an induced matching. Counting incidences at
the node gives twice the component count at most
$3w$. At a leaf only its own component can occur.

In reverse choose a home $t_v\in T_v$ for each
vertex. Replace each tree node by a subcubic tree
with attachments for its incident tree edges and a
new leaf for every vertex homed there. For any cut
inside this replacement every crossing graph edge
has a carrier through the original node. For a cut
on an old tree edge use either endpoint. Apply the
item test above. Prune unneeded leaves and suppress
degree-two nodes, creating no new leaf partitions.
A graph with a single vertex is immediate.
\end{proof}

\subsection{Marking only the paths with a conflict}

Use the third graph type in Section~\ref{rc:rule}.
Fix a reference $X$, the later choices and the extra
Boolean bits in the analysis. Give each record a
designated vertex of its support. Call a record old
if it is effective at this setting, including survival
of all its sites. A tuple in~\eqref{rc:event} is
active for the next lemma if its Boolean and later
conditions hold and all its records are old. We
have not tested whether the records are connected.

\begin{lemma}[Marks meeting the conflicting connections]\label{rc:pierce}
At each fixed rate in $s$ we can offer sets of
$O_\epsilon(s)$ tree nodes. On a covering choice
$M$, for every active tuple and every connected $U$
containing its designated vertices,
\[
                            H(U)\cap M\ne\emptyset .
\]
One polynomial-size set for all feasible settings
and purchases through $k$ can also be found in
deterministic polynomial time.
\end{lemma}
\begin{proof}
Every such $U$ meets $X$, since otherwise its
intact connected supports would belong to a common
surviving component. An activation is a product
of the tests in~\eqref{rc:event} and of the survival
factors~\eqref{pts:roots} on a bounded number of
sites.

Use the tuples as the items in Lemma~\ref{ori:filter}.
For each currently retained tuple consider all its
subtrees $H(U)$ as above. Root the tree. While some
subtree has not been hit, choose an unhit subtree
with deepest top node, mark that node and record
the witness. Here the top is the vertex nearest
the root. The witness subtrees are pairwise disjoint.
An unhit subtree meeting the last chosen one would
have its top no deeper, so it would contain the
chosen top. This is impossible after marking it.

If at most $Hs$ witnesses were obtained, accept
and keep the marks. Here $H$ is the filter threshold.
Otherwise distribute uniform weight on the witnesses
and sum the weights for each tuple. Disjoint witness
subtrees have disjoint vertex sets $U$, since each
contains $T_v$ for every member $v$ of its set.
At most $k$ witnesses can be active. Thus active
weight is at most $k/(Hs)\le1/H$.

To implement the greedy step, try each possible top
$t$ in a component of the unmarked tree. Intersect
that component with the descendant subtree of $t$.
Keep graph vertices whose entire subtrees lie in
this intersection. Test whether all designations
are connected there. The intersection is connected
when nonempty, so the hull of any such connection
stays inside. A deepest successful $t$ is the top
of a witness, since otherwise its true top would
succeed at greater depth. This also finds the
connection by graph search. There is no enumeration
of connected sets. For the simultaneous version
use Corollary~\ref{filt:pre} with the same test.
\end{proof}

Close $M$ under lowest common ancestors. The order
of magnitude is unchanged. An empty mark set needs no
skeleton or coloring. Otherwise take the tree
on the marks joining each mark to its nearest marked ancestor,
called the skeleton. Each component of $T-M$ has at
most two adjacent marks, and if there are two they
are consecutive in the skeleton. Indeed, three
would have an intervening branch point in that
component. The marks met by a connected subtree
form a connected set of skeleton nodes whenever
nonempty.

\begin{lemma}[Colors at neighboring marks]\label{rc:neighbor}
For any fixed purchase the components whose hulls
meet $M$ can be colored with $2b$ colors so that
different components meeting the same or adjacent
marks have different colors.
\end{lemma}
\begin{proof}
At the root of the skeleton color the at most
$b$ components there distinctly. At a child
retain the colors of components also at its parent.
Use distinct colors absent at the parent for all
new components. At most $b$ new colors are needed
and at least $b$ are available. The connectedness
of a component's set of marks ensures that a new
component has not been colored earlier.
\end{proof}

\closingpiece{182pt}
\begin{center}
\begin{minipage}{.95\linewidth}
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\draw[ink,line width=.8pt] (68,75)--(386,75);
\foreach \x/\i in {68/1,174/2,280/3,386/4}{
 \fill[ink] (\x,75) circle (2.1pt);
 \node[above=3pt] at (\x,75) {$t_{\i}$};
 \draw[mist,densely dotted] (\x,70)--(\x,1);
}
\foreach \y/\i/\col in {55/1/blue,33/2/ocean,11/3/rust}
 \node[text=\col,anchor=west] at (-5,\y) {color $\i$};
\draw[blue!12,line width=14pt,line cap=round] (59,55)--(183,55);
\draw[ocean!13,line width=14pt,line cap=round] (165,33)--(289,33);
\draw[rust!14,line width=14pt,line cap=round] (270,11)--(290,11);
\draw[blue!12,line width=14pt,line cap=round] (376,55)--(396,55);
\draw[blue!60] (68,55)--(174,55);
\draw[ocean!65] (174,33)--(280,33);
\foreach \x/\y/\letter/\col in {68/55/A/blue,174/55/A/blue,
  174/33/B/ocean,280/33/B/ocean,280/11/C/rust,386/55/D/blue}
  \node[text=\col,fill=\col!11,inner sep=1pt] at (\x,\y) {$\letter$};
\node[font=\footnotesize,text=dim] at (280,55) {absent};
\end{tikzpicture}

\smallskip
\raggedright\small
\textbf{Reusing a color.} Four marks lie on a path.
The letters name old components. At most two are
present at each mark. Color $1$ can be used again
for $D$, because it is absent at $t_3$. A connected
set carrying that color cannot run from $t_2$ to
$t_4$. It can run from $t_1$ to $t_2$, where the
two entries refer to the same component $A$.
\end{minipage}
\end{center}

\subsection{Charging and checking on a layout}

\begin{lemma}[Exchange with $2b+1$ colors]\label{rc:layoutprice}
At the fixed later settings we can offer linear
lists at every fixed rate for the third type of
graph, preserving the observed statuses and
supporting a purchase of no greater price.
A single polynomial-size set suffices at polynomial
scale. Both assertions allow positive integer prices.
\end{lemma}
\begin{proof}
Use Lemma~\ref{rc:pierce} on the reference and
color its components by Lemma~\ref{rc:neighbor}.
Use color zero for components missing every mark.
Write $D_t\subseteq\{1,\ldots,2b\}$ for the old
colors present at mark $t$. At that mark supply
one hidden presence bit per color and the
acceptance test of Section~\ref{rc:copies} or
Lemma~\ref{rc:rank} for the corresponding old
component. For rank use the functional following
that lemma. At all marks of the same old component
use the same data. These require a constant number
of scalars per mark in addition to the shared
controls for later choices. All tests of rejection
are bounded-degree nonvanishings.

\step{Components missing the marks}
For every tuple whose designations can be connected
with hull avoiding $M$, require a positive hit on
the union $S$ of its supports when $\gamma=1$
and $F\subseteq Y$ in~\eqref{rc:event}. Use the
unmarked tree components to test this possibility
as in Lemma~\ref{rc:pierce}. The hit is valid at
the reference, since otherwise the tuple would
have been active. These requirements ensure that
a new component missing $M$ cannot violate the
rule. Its own vertex set would supply the connection.

\step{Components that meet a mark}
Use the following two kinds of vetoes.
\begin{enumerate}
\item Whenever the carrier of a vertex or an
edge contains $t\in M$, veto every color outside
$D_t$, including zero, on that vertex or edge.
The veto applies only if the whole item survives.
\item Give a record a home in the subtree of
its designated vertex. If its home is marked,
use just that mark. Otherwise use the at most
two marks adjacent to the unmarked part containing
the home. At each mark $t$ so used, veto $c\in D_t$
on the record's support if it is enabled and
the acceptance test for $(t,c)$ rejects it.
\end{enumerate}

The first rule holds on the reference by construction.
For the second, consider an effective record whose
old component meets a mark. The route in its hull
from the home to a met mark first meets a mark $t$
used by the rule. Its color is present there. If
the same color is also present at the other mark
used by the rule, both entries refer to the same
old component by Lemma~\ref{rc:neighbor}. So the
record is accepted at every relevant test. Color
zero incurs no veto under the second rule.

Conversely let a new component meet a mark.
Its color $c$ is nonzero and present at every
mark in its hull, by the first rule and the
definition of the hull as a union of carriers.
Along the connected set of met marks all entries
for $c$ refer to one old component. For every
effective record in the new component the path
from its home to a met mark again passes through
a first mark used by the second rule. Thus the
record passes the test for this old component.
Any collection of such records is legal. This
argument needs no surviving path to a vertex
of the old component.

Apply Corollary~\ref{sl:fixed} to these vetoes
and hits, using either linear lists or its single
polynomial set. All extra controls were fixed
only in the proof. A price-$k$ reference uses
at most $k$ names. This accounts for integer
prices without putting copies in the layout.
\end{proof}

\begin{lemma}[Reading connections with the same colors]\label{rc:layread}
Suppose all possible purchases on a representation
of bound $b$ are restricted to a set $P$ of $p$
vertices. For each fixed rate in $p+2$ we can use
$O_b(p+1)$ bits and bounded-width clauses to give
a Boolean test $J(x,y)$ on a bounded number of
bits per pair $x,y\in P$, with the following properties.
\begin{enumerate}
\item Every passing assignment has $J(x,y)=1$
whenever $x,y$ survive and are connected.
\item Every purchase on $P$ has a branch and
a passing assignment giving the exact surviving
connection relation on all pairs.
\end{enumerate}
In discovery one can use the exact answers as
bounded-degree polynomials in hidden bits. In
verification one can forbid tuples using the
possibly larger relation of the first assertion.
\end{lemma}
\begin{proof}
Take a torso on $P$. Fix a home for each of its
vertices in its original subtree, mark all these
homes and close under lowest common ancestors.
Use the skeleton on these marks. The empty case
is immediate.

Give each surviving $x\in P$ a color in $[2b]$
and supply a subset of these colors at each mark.
Require the color of $x$ at its home. For each
surviving torso edge $xy$ require equal colors
and require that color at every mark along the
skeleton path between their homes. Define
\begin{equation}\label{rc:route}
  J(x,y)=1\quad\Longleftrightarrow\quad
  \begin{gathered}
    x,y\text{ survive with a common color present}\\
    \text{throughout the route between their homes}.
  \end{gathered}
\end{equation}
A walk in the torso covers the route between
the homes of its ends. Hence $J$ includes all
true connections. For equality, color the
components of the \emph{original} survivor as in
Lemma~\ref{rc:neighbor}. Report their actual
colors at each met mark. An edge of the torso
expands to a path in this survivor, so it passes
the requirements. A color present continuously
along a route always refers to the same old
component, proving equality.

For a bounded lookup use the depth residues
of Section~\ref{side:paths}. At every mark of
the least frequent residue modulo $L$ guess,
for each color, its presence throughout the
block up to the previous such ancestor or the
root. These are $O_b(1+p/L)$ bits. Check the
guesses on at most $L+1$ marks apiece. Each
route has two upward chains, each with at most
two partial blocks. The complete blocks have
fixed answers, so each remaining test reads
$O_b(L)$ bits. Choose $L$ sufficiently large
for the rate. The bit tables expand directly
into bounded-width clauses, or into multilinear
polynomials for the intended assignment.
\end{proof}

In particular the overestimate in~\eqref{rc:route}
is useful for one sign of a test. An active tuple
that really is connected must be forbidden. A
false positive might reject a particular coloring
but it never gives an incorrect solution, and the
exact coloring is available for every solution.
We do not use this overestimate to certify a
required connection.

\section{Paying the local costs in order}\label{rc:pay}

\begin{proof}[Proof of Theorem~\ref{rc:all}]
Let $X$ first denote a feasible reference of cost
at most $k$. We replace its decisions in the order
$V_1,\ldots,V_l,V_{l+1}$. Before processing $V_i$
the following assertions will hold.
\begin{enumerate}
\item The current purchase costs no more than the
reference, with all recorded individual decisions
and extra Boolean bits unchanged.
\item The earlier steps are legal, and their legality
continues under all further changes preserving the
recorded decisions. Steps $i$ and later still have
their original purchases.
\end{enumerate}
The changed part of the solution is used in the
proof only. Each construction must offer the relevant
names without reading those changes.

\step{Initial observations}
Start with the side observations if any.
Their procedures in Theorem~\ref{side:main}
supply a linear set of decisions to observe.
Reserve an old subhitter of all original
positive clauses. Include the entire offer
and all designated sites in the observations.
Use the old settings of the additional Boolean
choices, which remain fixed. These settings
and the observed statuses remain hidden.

At a given step use the still unchanged later
purchases for all tests on outside names.
For the first two graph types form the panel of
Section~\ref{rc:panel}, including all previously
observed sites at this step. In the bipartite case
make the local choices of Section~\ref{chain:layout}.
For every old component meeting the marked
sites we have the descriptions above. They
accept all its effective records, reject a
particular record by an ordinary nonvanishing,
and ensure compatibility of \emph{any} collection
of accepted records at these outside values.
For the distinct-value rule this is heredity
under removing values. For a hierarchy it
is containment on one root-to-leaf path.
For rank it is containment in the old span.
A fixed number of requirements can be imposed
at once by using any one violation as a veto.

\paragraph{The graph of occurrences.}
Keep the old panel statuses. In each raw component
off the panel use one local color for each old
component of the surviving panel neighbors
in the full occurrence graph. Here two panel
neighbors receive the same color when they
were connected on the old survivor, possibly
through nonpanel sites. There are at most
$2bp$ colors needed and one extra neutral
color. Order these classes by the first
neighbor representing them, using the bounded
table of Lemma~\ref{rc:lookup}. A surviving
neighbor of a held panel site must take its
class color. At a site forbid each class color
whose corresponding description rejects an
enabled record there. Leave the neutral color
available except for the requirements from
panel neighbors. Unused colors can be forbidden
throughout this raw component.

These instructions are feasible on the old
choice. A surviving component reaching the
panel can take its old class, and one missing
the panel can take the neutral color. Conversely
each passage through a recolored component can
join only members of the same old panel class.
All its effective records pass that class's
test. Components missing the panel are subsets
of legal raw components. This proves that the
panel can be restored. Apply Theorem~\ref{rc:colors}
once to the full graph off the panel with
the original identifications of names. The
name graph there is a subgraph of the original
one. After removal of whole panel names each
remaining protected component has its eligible
neighbors among the original eligible neighbors
of the larger protected component. The width
and multiplicity requirements thus persist.
Keep the original purchases on the panel and
pay at most the old cost outside it.

\paragraph{The chordal bipartite graph.}
Use colors $1,2$ on the hub tree, changing
color between consecutive hubs exactly at a
change of old component, as in
Section~\ref{chain:three}. Keep the structural
statuses of the layout. Every surviving boundary
row must take the color of each incident hub
and all its enabled records must pass the test
of each such hub. Enforce a necessary deletion
by vetoing every color. At a site in an interior
component forbid a bordering hub's color if
its test rejects an enabled record there.
Equal colors at its two borders mean equal
old components. Allow the third color in
the interior. These are ordinary vetoes,
with a flag for the local layout. A shared
boundary row remains one physical site.
As in Section~\ref{chain:three}, take out
the structural observations, fixing their
decisions and colors and transmitting the
held colors. Use Theorem~\ref{lv:palette} on
the remaining graph.

The union over a menu of possible purchases
and hubs in a part is known before the flag for
the chosen layout is set. The status and color
controls on the structural observations can
therefore be assigned one set of indices in
advance. None of the unselected layouts imposes
a constraint.

The old choices work, assigning color three
on components missing every hub. Conversely
every path between hubs reaches all the
intervening hubs. The coloring therefore
prevents a merger of old hub classes. A
component reaching a hub uses, at its last
entrance into an interior part, a row seeing
a local bordering hub of that class. Its
records are accepted by the same description.
A component missing all hubs contains no
held boundary row, and the raw interior
component was already legal. This proves
the assertion on this graph as well.

\paragraph{A supplied tree layout.}
For the third graph type apply
Lemma~\ref{rc:layoutprice}. This gives the same
price and observation guarantees, and also
handles records with connected supports.

\paragraph{Releasing the outside choices.}
On a covering offer fix in the proof the new
purchase $X_i'$ of current names. In the notation
of~\eqref{rc:event}, with $G_i$ the current site
graph and $O_i$ the sites of $X_i'$, impose
\begin{equation}\label{rc:release}
 \left[\gamma=1,\quad S\text{ lies in a component of }G_i-O_i\right]
               \quad\Longrightarrow\quad
                   X_{\rm later}\cap F\ne\emptyset .
\end{equation}
Here $X_{\rm later}$ is the purchase on the
remaining sets of names. When $F$ is empty,
the antecedent cannot hold on the intended
choice. Take every combination of alternative supports.
For a one-site tuple the connectivity condition
just means survival.

\step{The activation of a clause} The controls for imposing
these bounded hits are the true offered
decisions, the fixed extra bits and the
positive connection witnesses of
Lemma~\ref{rc:lookup}. For tree layouts use
Lemma~\ref{rc:layread} with its exact setting.
For any of the three graph types, an off-list
site can use the protected component it occupies
after removing the entire list. Within one such
component a connection is automatic. Otherwise
use a surviving listed contact at each off-list
end as after Lemma~\ref{rc:lookup}. A tuple needs
only the connections from one of its sites to
all others. Each choice of witnesses gives one
bounded-degree activation. The old later purchases
hit all the resulting active clauses since
the new solution works at those settings.
Select an old minimal subhitter and add its
whole offer to the subsequent observations.
Any later changes preserving those statuses
keep this step feasible. In particular it is
unnecessary to preserve the chosen description
of an old component through a later erasure.
This proves both assertions of the induction
for the next step.

Process the successive sets in this order,
then use Theorem~\ref{side:rawlsts} on the
final mask tests with the accumulated observations.
When there is no graph test on a set of remaining
names, keep just its observed purchases.
The costs have been compared on disjoint
grounds, with a single payment for all
occurrences of a name. A fixed number of
successive selections suffices, so their
rates can be chosen in order. Tables for
a bounded number of positions can depend
on the earlier fixed rates. Operations on
a linear set of controls taking $s^{O_\epsilon(1)}$
time are absorbed by a further arbitrarily
small fixed rate. Enumerations on the whole
input involve only fixed witness sizes,
palette sizes, bag sizes and occurrence bounds.

\paragraph{Checking the actual purchases.}
Take the original graphs and one Boolean
decision per offered name. Use the verified
connection lookups and forbid each effective
conflict on its connected sites. For the third
graph type it suffices that the computed relation
include every actual connection, because a
connection here occurs only in a forbidden event.
The exact setting of Lemma~\ref{rc:layread} proves
completeness. Each term
has bounded width on a fixed branch. Include
the observation predicates, extra Boolean
tests, positive hits and one counter. With
no final order tests use fixed-width decision
SAT on these linear-size sets of variables.
Otherwise share the decisions with the
prescribed tests in Sections~\ref{ori:ports}
and~\ref{ori:multiply}, designating the
offered names and protecting all unlisted
names. Boolean choices not representing a
purchase can equivalently be implemented
by pairs at a fixed offset as in
Theorem~\ref{side:joint}. This verifies the
original conflicts regardless of which
records or descriptions were used for
discovery. Interleaving, minimization through
the cap and pinning give the theorem.
\end{proof}
\closingpiece{275pt}

\section{One reduction before making any purchases}
\label{rc:pre}

We now want one small instance, simultaneously
for all choices of the later erasures. The
choices among surviving columns in the chordal
bipartite case are the only source of a
quasipolynomial factor.

\begin{theorem}[Kernels for the record problems]\label{rc:kernel}
Under the assumptions of Theorem~\ref{rc:all}
there is a deterministic kernel of
$(s+2)^{O(\log(s+2))}$ bits. If the only types
used for the record graphs are the decomposition
on names and the supplied tree representations,
the bound is polynomial in $s$. These statements
allow the final family of ordered-triple tests.
The kernel can change the budget.

For the problem of Theorem~\ref{rc:matrices}
with bounded positive clauses, the corresponding
kernel can return to the same mask. Here $s=k+2$
up to a constant factor.
\end{theorem}

We write $Q=(s+2)^{O(\log(s+2))}$, allowing fixed
powers of this quantity. The number of steps is
fixed. In the proof we first bound the work by
$Q$ times an input polynomial. We explain at
the end how to obtain polynomial preprocessing.

\subsection{What must be enumerated on a bipartite graph}
\label{rc:history}

Use the single length assignment from
Corollary~\ref{filt:pre} in Section~\ref{rc:panel}.
The powered survival tests use $k+1$ coefficients
for the later purchases and the original Boolean
bits. In particular we need no control per record.
After Lemma~\ref{pts:bands} there is a single
panel of polynomial size in $s$. At this point
do \emph{not} add observations passed on by earlier
steps. We will preserve their status in the final
color problem instead. The statement about legal
raw components only uses the conflict witnesses
of the present graph.

Make a protected pendant column for each panel
row as in Section~\ref{chain:layout}. The other
terminals are the actual panel columns. Let $m$
be the total number of terminals, polynomial
in $s$. Components with no panel sites satisfy
all tests at the intended settings before any
purchase. An isolated panel row has its pendant.

\begin{lemma}[All possible parts]\label{rc:parts}
In time $Q N^{O(1)}$ one can list at most $Q$
possible final parts with their surviving hubs
and separately list at most $Q$ potentially
prepaid columns. For every purchase of at most
$k$ sites there is a choice of parts and prepayments
agreeing with it, with the following properties.
\begin{enumerate}
\item All terminal columns are prepaid or held
as hubs. The parts glue at held hubs and each
has at most two hubs.
\item The interior components, their borders
and the incidences needed at the boundary rows
are determined locally in the chosen parts, as
in Lemma~\ref{chain:borders}.
\end{enumerate}
The number of combinations of parts need not
satisfy the bound on the list.
\end{lemma}
\begin{proof}
Work in one part of the column join tree and
use a fixed rule for constructing that tree
and choosing its centroid. The mass $a$ is the
number of terminal columns, including the junctions
inherited from previous splits.

\step{A sequence before the next split}
While $a>2$, choose a centroid for this mass.
For an intended purchase, if this column was
bought, remove it and rebuild the join tree.
Drop its mass if it had any. Otherwise use it
as a held hub and split at it. Every junction
inherited from a previous split is held.
The bought columns before this first split form
a deterministic sequence given its length. Thus
there are at most $k+1$ choices for the length.
Stop a sequence as soon as the mass drops to
at most two or the next column cannot be bought.
Discard inadmissible choices. Record the identities
of the possible prepayments.

\step{Store children separately}
For each splitting choice give each child the
same shared junction, now a terminal. Put all
branches having no other terminal together in
one child at that junction. Keep every other
child separately. They have disjoint column sets
apart from the junction, and rows crossing the
split see that junction. A column paid in one
child is not needed by any other child. As in
Lemma~\ref{chain:split}, keep the rows when
building the layout irrespective of their
purchase status.

At mass at most two, try the statuses of those
terminal columns, respecting all inherited
junctions and protection. Delete the paid ones
and rebuild the local join tree. The others
are held hubs. Store this individual part.
A component or remaining branch with no terminal
requires no further splitting.

\step{Bound the depth}
Each split at mass $a>2$ leaves at most $a/2$
old terminal columns other than the junction in
a child. Thus the potential $(a-2)_+$ on any
continuing path drops by a factor of at least
two at each split. Earlier terminal payments only
help. In particular a part has a description by
$O(\log(m+2))$ decisions, each giving a payment
count and the index of a child among at most
$m+1$. For $m=0$ keep no parts. For $m>0$ the
number of all partial descriptions over the graphs
with terminals, including the possible terminal
flags at a leaf, is at most
\[
                  (k+m+2)^{O(\log(m+2))}.
\]
Charging $k$ identities per payment sequence
still gives $Q$. This counts single descriptions
on root-to-part paths, without multiplying the
numbers of choices in different children.

The choices belonging to a given purchase glue
to a join tree after removing all its prepayments.
The subtree condition persists at each union
because every shared row sees the shared hub.
A row meeting columns on different sides is
therefore a boundary row on both sides. A
nonempty interior row is local to one part.
An isolated row left after removing all its
columns touches no hub and has no cross-part
connection. The two-border conclusion follows
as in Lemma~\ref{chain:borders}. No initial
panel site is internal, since a panel row sees
its own protected pendant.
\end{proof}

\paragraph{Using the individual parts.}
Here it matters that our final test at this step
is a color problem on the \emph{original} graph,
with the pendant columns included. We need not
guess the part descriptions in advance. Supply
a hidden bit per possible final part. In the
analysis set exactly the bits of a consistent
layout from Lemma~\ref{rc:parts}. Use the
coloring and vetoes of Section~\ref{rc:pay}.
Include in the observations every possible hub
and prepaid column and all the decisions passed
to us by earlier steps. Give them their actual
old statuses, and the surviving ones their colors
in the old feasible coloring. Fixing more decisions
in this calculation is harmless. It retains
the reference. A choice at a paid column is thus
a genuine deletion wherever it occurs.

Activate a local requirement by the bit of
its part. A row can have several such requirements
but still has one physical site. At an interior
site the two candidate bordering hubs and their
tests are determined within that part. Use a
scalar or a bit for every slot of the descriptions
in Sections~\ref{rc:copies} and~\ref{rc:more},
and one connection bit per pair of possible
hubs. The latter can be given the true global
answers. For a hierarchy, index a pair $(C,h)$
by the part description, the interior component
and the border. At the intended layout there are
at most $2k$ blocked pairs per tree, since a
bought interior site belongs to only one selected
part. The root polynomial therefore needs only
$2k+1$ coefficients, even though there may be
many possible interior components. Use the
single polynomial set of Corollary~\ref{val:first}
in Lemma~\ref{rc:leaf}. The number of lists
is bounded by the number of possible parts
times a fixed constant.

Each veto is a bounded-degree test on at most
$Q$ shared controls, enlarged by a fixed power
if necessary. In particular an activation does
not use a product of flags along the path of
a part description. One independent bit for
the part suffices, since we need coverage for
the consistent setting only. Apply the single-set
assertion of Corollary~\ref{sl:fixed}. This gives
at most $Q$ possible buyers. For each reference
the old choices of the hidden data are among
the settings covered. The proof in
Section~\ref{rc:pay} then gives a replacement
of no greater cost in the original graph.
Discard the auxiliary pendants afterwards.

\subsection{Keeping one set per step}
\label{rc:simultaneous}

We give the rest of the reduction first in terms
of sets of possible purchases. A statement about
the number of possible buyers by itself does not
bound the encoded input. The last step will also
remove long vectors, repeated tests and the parts
of the graphs that cannot be bought.

\begin{lemma}[Repeated names, one set]\label{rc:oneveto}
In Theorem~\ref{rc:colors} one polynomial-size
set works simultaneously, and can be found in
deterministic polynomial time.
\end{lemma}
\begin{proof}
At level one of Lemma~\ref{S:lem:basis} take the
single offer for a minimal subhitter. Keep this
offer with the initial observations and transmit
their surviving colors using one flag per possible
state. Apply the same reduction of the protected
components. Use Corollary~\ref{filt:pre} on the
paths of the conflicts. It gives a single length
assignment with polynomial total length in
$k+m+u+2$, so there are polynomially many marked
bags. The number of parts is still linear in the
number of marks, by grouping the one-border regions.

The bound $2p'$ on the number of local payments
depends only on the bag and neighborhood bounds.
In particular Lemma~\ref{rc:core} is used with
a constant, independently of the size of the
panel. Use the single-set form of
Corollary~\ref{val:first} on the lists in reverse
order of preference. This keeps a polynomial
number of local answers, each of bounded size.
Add their names and all the panels and observations.
The proof of Theorem~\ref{rc:colors} gives the
required simultaneous coverage.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rc:kernel}]
\step{The domains}
Start with all designated decisions and the single
observation set of Lemma~\ref{side:circuit}. Add
the level-one offer for all original positive
clauses from Lemma~\ref{S:lem:positive}. A hitting
subset of each affordable hitter is retained there.
For each successive set $V_i$ of names, prescribe
the decisions already observed on $V_i$.

For a decomposition on names, use
Corollary~\ref{filt:pre} also for the initial
panel of Section~\ref{rc:panel}. Its size is
polynomial in $s$ and the current observation
count. Give a hidden bit to each pair of marked
sites, using the true connectivity at the
reference. Use the same descriptions of the
old components as for bipartite graphs, now
using at most $2bp$ possible contacts per raw
component in Lemma~\ref{rc:leaf}. Apply
Lemma~\ref{rc:oneveto} off the panel with
the local palette of Section~\ref{rc:pay}.
Keep all names of the panel as well. This uses
only polynomial increases in the size bounds.

For a supplied tree representation use the
single-set part of Lemma~\ref{rc:layoutprice}.
For a chordal bipartite graph use
Section~\ref{rc:history}. Put all the observed
names of $V_i$ and the new offer in $D_i$.
All sites of the names outside $D_i$ can now
be kept. As before, the replacement works at
the unchanged later choices.

\step{What to remember for later purchases}
Use one bit per name of $D_i$ and one bit per
pair of its sites. Give the latter the true
connections after the chosen replacement. For
an off-domain site, its component in the graph
on sites of names outside $D_i$ is fixed. A
connection between two sites either holds
within such a component or uses a pair of
surviving domain sites as in Section~\ref{rc:connections}.
Use these witnesses in~\eqref{rc:release}.
The guards have fixed degree. The number of
bits is polynomial in the current domain size,
since multiplicities are bounded.

Use the root polynomial of an old minimal
subhitter of these active clauses, as in
Section~\ref{multi:defaults}, and apply
Lemma~\ref{S:lem:basis} at level one. Add every
name in the resulting set to the later observations.
This is one set for all possible true settings
of the bits. For each replacement at an intended
setting, the observations retain an actual hit
of every active clause.

Thus every step takes only a fixed power of
the incoming size bound and $s$, with a possible
additional factor $Q$ in Section~\ref{rc:history}.
The depth in Lemma~\ref{rc:parts} depends only
on the new panel, whose size is polynomial in
the \emph{original} $s$. This is why several
bipartite steps still give $Q$. Without these
steps all domains and observations are polynomial
in $s$.

\step{Representing every remaining conflict}
For each $V_i$ with records keep the purchase
bits of $D_i$. Let $D_{l+1}$ consist of all the
observed names on the final set. In the record
conditions and the original positive clauses
put every bit outside $\bigcup_i D_i$ to zero.
For the final graph tests unobserved names
remain buyable. This distinction is justified
in both directions.
\begin{itemize}
\item Following a feasible purchase through the
steps leaves an actual observed hit of every
active clause of~\eqref{rc:release}, and of
every original positive clause. The recorded
hits suffice even with the zero substitutions.
\item Conversely, later purchases outside the
observations can only turn a surviving-name
test $F\subseteq Y$ from true to false. They
cannot introduce an event of~\eqref{rc:event}
or destroy a positive hit. The other observations
are checked by their simultaneous circuit on
the actual observed bits.
\end{itemize}

For each record graph make the torso on sites
of the retained names. Use a Boolean circuit
for all surviving connections there, as in
Lemma~\ref{side:circuit}. In the expansion
of~\eqref{rc:release} use the actual output bits
of this circuit. Include survival of every site
in the tuple. Each witness refers to a bounded
number of purchase, control and connection bits.
Forbid it by a bounded-width clause. If all the
sites in a required connection lie in a single
component outside the torso, its answer is
constant. Otherwise enumerate contacts at
the required ends. Repeated contact descriptions
with the same literals need only one clause.

In this way all values and all records have
been replaced by clauses on a bounded ground.
Even if a graph or a matrix initially has length
much larger than $Q$, deduplication leaves only
polynomially many clauses in the number of
exposed bits. The same holds for the original
positive and Boolean conditions. No representation
of a large input field element or of an arbitrary
membership algorithm is needed in this circuit.

\step{The final tests and the output language}
Keep all final mask tests and their positive
requirements. Add the earlier purchase decisions
on their domains as designated names with no
substantive graph test, paying their original
unit costs. Represent the auxiliaries and gates
by pairs at a fixed offset in the cap as in
Theorem~\ref{side:transfer}. The resulting clauses
on designated bits have fixed arity. Giving new
names their own trivial tests leaves $s_a$ no
larger. Apply Theorem~\ref{ori:batchkernel}.
Its parameter before this call is polynomial in
the total retained size and $s$. The resulting
instance can already be returned in the general
model, with no further conditions on records.

For a return to one fixed mask and positive
clauses, encode this last small instance by
a polynomial-size Boolean verification circuit.
One may use one order relation per ordered
pair, check totality and transitivity on surviving
vertices and forbid each prohibited triple.
Add the budget and rule tests. Convert the circuit
to clauses of size at most three. The elementary
reduction to Vertex Cover uses an edge for each
variable, a clique for each clause and a link from
each clause position to its literal vertex. At
budget one per variable and all but one per clause,
an uncovered clause position requires its literal
vertex to be covered. This is equivalent to a
satisfying truth assignment. Deal directly with
an empty clause. Use an isolated site for each
cover vertex and a positive pair per cover edge.
Use no matrices and an empty graph with the
original ordered-triple mask. This last return
uses the permission to impose positive pair
clauses. It explains the possible budget change.

\step{Polynomial time}
For an operation with a quasipolynomial bound
we may abort and return the original instance
as soon as the number of descriptions would
exceed the input length $N$. At this point
$N<Q$. Generate the descriptions incrementally,
stopping at that limit, including internal
descriptions before their children. All remaining
operations are polynomial in the input and
the number of stored descriptions, with only
a fixed number of successive polynomial increases.
Return the input also if $k>N$. This gives the
claimed deterministic polynomial preprocessing.
\end{proof}

\begin{corollary}[Repeated prices and Boolean vetoes]\label{rc:vetokernel}
In the Boolean version of Theorem~\ref{rc:colors}
there is a deterministic polynomial kernel in
$k+m+u+2$, allowing triggers on at most a fixed
number of bits, at least three.
\end{corollary}
\begin{proof}
Use Lemma~\ref{rc:oneveto}. On its domain there
are polynomially many purchase and color bits
in the parameter. Use the direct verification at
the end of the proof of Theorem~\ref{rc:colors}.
Deduplicate the resulting bounded-width clauses
and add a circuit for the budget. Write the
whole circuit as clauses of size at most three.
Take their variables as new Boolean controls.
At one protected isolated site veto every color
under the falsifying pattern of each clause.
The site has a permissible color precisely for
a satisfying assignment. The number of controls
now counts in the output parameter.
\end{proof}

\begin{corollary}[Additional purchase rules]\label{rc:additional}
In Theorem~\ref{rc:all} and its kernel, suppose
that no step uses the second graph type, the
graph of occurrences on a decomposition.
We can impose an arbitrary formula $\Phi$ of fixed
arity on the purchases by adding $a(\Phi)$ to $s$.
The same holds with that graph type if the bound
on the eligible neighborhood of protected name
components persists when any further subset of
rigid names is protected.
\end{corollary}
\begin{proof}
Use the linear or polynomial offers following
Lemma~\ref{R:hit}. Each offer is included in the
individual observations. Keep the bits in the
formula on that offer, substitute zero elsewhere
in the formula and protect the remaining rigid
positions. This is~\eqref{R:eq:identity}. Protection
does not change an incidence graph or a supplied
tree representation. In a decomposition on names
it can join several protected regions, so there
we made the additional hypothesis explicitly.
\end{proof}

\section{Row spaces and the effect of repeated occurrences}
\label{rc:spaces}

\begin{proof}[Proof of Theorem~\ref{rc:matrices}]
Projection of coordinates preserves inclusion of
row spaces. Suppose on the surviving coordinates
a space $U$ is not contained in a space $V$ of
dimension at most $r$. Choose a basis from the
rows defining $V$ and one row defining $U$
outside it. A nonzero minor of their stack uses
at most $r+1$ coordinates. On just these
coordinates the selected rows are independent
and the projected basis still spans the
projection of $V$. Thus those coordinates
already witness noninclusion. A difference is
witnessed in at least one direction, and
incomparability in both directions by at most
$2r+2$ positions.

Forbid each $(w+1)$-tuple with all pairs
incomparable. List for each pair the two
witnesses just described, using the union of
the chosen coordinate sets as the extra survival
condition. All witnesses can be found by
enumerating constant-size restrictions and
testing the ranks there. In a legal component
there are at most $w$ distinct spaces at each
dimension, since distinct spaces of equal
dimension are incomparable. Consequently
$D=w(r+1)$ suffices in the distinct-value
rule. Apply Theorem~\ref{rc:all} with the
ordered graph last and one mask, for which
$s_a=0$. In~\eqref{rc:code} we assign integer codes
to the restricted spaces by comparing their
row-reduced bases. These comparisons and the
static rank tests can use the input field.
The selection algorithm itself still uses
rational polynomials.

The proof also permits the matrices to be
placed on either of the other two graph types
of Section~\ref{rc:rule}. In particular a supplied
layout of fixed sim-width permits a matrix on a
bounded connected support. There is no bound on
the number of matrices that can mention a
coordinate or contain a particular site.
\end{proof}

The same proof permits several coordinates
to be erased by one name. As another example
use records consisting of relations of fixed
arity on a common set of attributes. Requiring
at most $D$ distinct restricted records per
component has short witnesses. A single tuple
distinguishes two relations and one such tuple
per pair distinguishes $D+1$ of them. For these
examples the number of surviving values in a
legal component and the size of an individual
distinction have different roles. A bound on
distinction size is substantive. In dimension
$m$, the hyperplane $\sum_i x_i=0$ and the
entire space agree after projection to every
proper subset of the coordinates.

\subsection{Why the occurrence bound matters}
\label{rc:barrier}

The following examples separate three guarantees
about repeated purchases. The first concerns all
small masks, the second preserving the same
controls, and the third the decision problem.
Use just two colors.

\begin{proposition}\label{rc:lower}
With unrestricted multiplicity the following hold.
\begin{enumerate}
\item Even on a star of names, no bound in the
purchase cap and palette size alone suffices
in Lemma~\ref{rc:core} if the cap is measured
in names.
\item On disjoint cycles of names there is no
family of $2^{O(k)}N^{O(1)}$ lists of $O(k)$
names covering an optimum for each setting
of $k$ common scalar controls, even with
unit eligible prices and linear veto tests.
\item With one protected central name of
unbounded degree, Hitting Set reduces at the
same budget to a disjoint union of paths
whose graph of names is a star.
\end{enumerate}
\end{proposition}
\begin{proof}
Take names $x_1,\ldots,x_n,z$, $n\ge3$. Make
one path for each $i$ using each $x_j$ except
$x_i$ in increasing index order. Insert a new
occurrence of $z$ between successive sites.
Forbid red at one end and blue at the other.
Buying just $x_i$ breaks all paths except
the one omitting $x_i$. Either endpoint veto
of that path is necessary for this answer.
This proves the first assertion.

For the second omit $z$ and use the $n-1$
sites on path $i$ in cyclic order starting
after $x_i$. Activate both endpoint vetoes
by $\theta-i\ne0$. At $\theta=i$ the unique
purchase through one is $x_i$. Take $k$ disjoint
copies with separate parameters. All $n^k$
possible transversals occur as unique optima
at the various settings. A list of at most
$Ck$ names contains at most $C^k$ of them by
the arithmetic-geometric mean inequality on its
intersection sizes. Since the input size is
polynomial in $n,k$, first taking $k$ large
and then $n$ large excludes the claimed family.

Finally represent each nonempty input set by
a path of its members, separated and flanked
by fresh occurrences of the common protected
name $z$. Put contrary requirements at the two
ends. This path can be made consistent precisely
by buying a member of the set. An empty set
can be handled immediately. This proves the
last assertion. It drops both the multiplicity
bound and the bound on the boundary of a
protected component.
\end{proof}
\section{Vertex cuts on a supplied tree layout}\label{rc:cuts}

The exchange on a tree also gives graph reductions
for separation problems. Here the return to a graph
preserves the layout bound. In particular it avoids
coding the tests by a general satisfiability instance.

We use a supplied layout of sim-width at most $w$,
for fixed $w$. Chordal and cocomparability graphs
have polynomially constructible layouts of width
at most one~\cite[Section~3]{rc:kang}.
Misra et al.~\cite{rc:mprs} gave polynomial kernels
on chordal graphs for Multiway Cut in $k$ and for
Multicut in $k$ and the number of requests.
We give a simultaneous statement for a set of
terminals. We then remove the terminal count
for a single suitably represented demand relation.

\begin{lemma}[Restricting a layout]\label{rc:torso}
For $A\subseteq V(G)$, the torso on $A$ admits the
layout obtained by restricting to its leaves, with
no increase in sim-width.
\end{lemma}
\begin{proof}
Prune and suppress degree-two positions. Every
remaining cut is the restriction of some original
cut. Expand each edge of an induced matching
across that cut of the torso to an original path
with internal vertices outside $A$. Paths for
different matching edges are disjoint and
anticomplete. An intersection or a joining edge
would give an additional torso edge between
their endpoints by way of the two paths. Select
one crossing edge of each path in the original
cut. These edges are an induced matching there,
giving the result. The cases $|A|\le1$ need
no cut.
\end{proof}

\begin{theorem}[One graph for every terminal separation]\label{rc:mimic}
Let $Z$ be a set of $p$ terminals in a graph
with a supplied layout of sim-width at most $w$.
With positive integer prices and protection,
one can construct in deterministic polynomial
time a torso with at most $(k+p+2)^{O_w(1)}$
vertices including $Z$. It preserves the following
minimum values through $k$ simultaneously.
\begin{enumerate}
\item Specify the exact subset of terminals to
be bought, subject to the protections.
\item Specify any pairs of the remaining terminals
that must be disconnected.
\end{enumerate}
The same purchase on the torso lifts to the
original graph. Alternatively, linear lists of
original names at every fixed rate in $k+p+2$
give the same coverage, with one list per
witnessing choice if needed.
\end{theorem}
\begin{proof}
Mark a home of every terminal and close the
marks under lowest common ancestors. There are
$O(p+1)$ marks. Use the coloring of
Lemma~\ref{rc:neighbor} for any reference
purchase through the cap. As in
Lemma~\ref{rc:layoutprice}, a surviving vertex
or edge with a mark in its carrier must use a
color present there in the old coloring.
These are vetoes on supports of size at most
two with one hidden bit per color and mark.
Use the terminal statuses and surviving colors
as observations. The old purchase is feasible
for these requirements.

Apply Corollary~\ref{sl:fixed}. Any replacement
preserving the observations can only refine
the partition of surviving terminals. Indeed,
if it connects two terminals then they have
a common color continuously present along the
route between their homes. That color designates
the same old component all along the route by
Lemma~\ref{rc:neighbor}. The terminal observations
identify that component at both ends. Every
required separation therefore persists. The
single polynomial set gives the claimed vertex
set on adding $Z$. The linear offers have the
same proof. The torso preserves connectivity
exactly for each purchase confined to its
vertices. Apply Lemma~\ref{rc:torso} to retain
the layout.
\end{proof}

For a partition query require separation between
different parts, allowing further terminal payments
by taking the minimum over the corresponding traces.
The theorem therefore supplies a vertex
multicut-mimicking network through $k$. It does
not require terminals in the same part to be
connected. At unit prices with all terminals
deletable one may take $k=p$ for these queries.

\begin{corollary}[Vertex Multicut on the layout]\label{rc:multicut}
For $p$ terminal vertices, an arbitrary demand
relation admits deterministic search in
$2^{o(k+p)}N^{O(1)}$ time and a polynomial kernel
in $k+p$ without budget increase. This also holds
for exact prescribed terminal statuses.
\end{corollary}
\begin{proof}
Use the graph of Theorem~\ref{rc:mimic} for the
kernel, keeping the requests. Truncate prices at
$k+1$ and renumber the graph and layout. For search
include the terminals on each linear offer.
Lemma~\ref{rc:layread} suffices to forbid the
requested connections on that offer. Each true
connection is reported and an exact reporting
assignment exists. Add the terminal pins and a
counter. For positive integer prices use the heavy
choices of Section~\ref{wp:heavy} on the offer,
then bounded repetition in the counter. Fixed-width
decision SAT and the usual successive rates suffice.
\end{proof}

\subsection{Many terminals, one demand relation}
\label{rc:demand}

Suppose a terminal $i$ has two rational vectors
$u_i,v_i$ of dimension $d$, for fixed $d$. A
demand from $i$ to $j$ is present if and only if
\[
                   u_i^{\mathsf T}v_j\ne0 .
\]
For separation in an undirected graph a demand in
either direction suffices. Use zero diagonal for
ordinary pair demands. This is equivalent to giving
a matrix of rank at most $d$ realizing the nonzero
pattern, by rank factorization. In Multiway Cut
with distinct terminal identifiers $i$, use
$u_i=(i,1)$ and $v_i=(1,-i)$. The bound $d=2$
therefore imposes no bound on the number of
terminals of Multiway Cut.

\begin{theorem}[Demands given by a matrix of bounded rank]\label{rc:matrixcut}
In this setting with the supplied layout, decision,
minimization through $k$ and recovery take deterministic
$\rateK$ time. We allow positive integer prices,
protection and deletion of a terminal when it is
eligible. There is a polynomial compression in $k$
to a Vertex Multicut instance of the same width,
with the same budget and with protected terminals
when they were protected in the input. The remaining
demand relation is a restriction of the original
one. For Vertex Multiway Cut this gives a polynomial
kernel in $k$.
\end{theorem}
\begin{proof}
Give terminal $i$ the vector $(u_i,v_i)$. A
subspace is legal if
\[
             B((u,v),(u',v'))=u^{\mathsf T}v'
\]
vanishes on every pair in the subspace. By bilinearity
one can test this on any basis, and legality is
downward closed. Thus the fixed-vector case of
Section~\ref{rc:more} applies with dimension $2d$.
The forbidden pairs themselves give~\eqref{rc:event}.
Lemma~\ref{rc:layoutprice} gives linear offers and
a single polynomial set of possible buyers. For
verification, use the same off-domain contact
witnesses as in~\eqref{rc:release} and
Lemma~\ref{rc:layread}. An entirely protected
conflict rejects. One counter with the price
calculation of Corollary~\ref{rc:multicut} finishes
the proof of the search bound.

\step{Keep representative terminals}
Let $P$ be the single polynomial purchase domain.
Keep all terminals in $P$. For each component of
$G-P$ test the demands internal to it. If one
fails then no solution confined to $P$ is possible
and we can reject by coverage. For $x\in P$ take
the terminals in all components of $G-P$ touching
$x$. Choose terminals whose vectors give a basis
of this collection, at most $2d$ per $x$. Keep
their union $T'$ as protected terminals. Take the
torso on $P\cup T'$ and restrict the demands.

For any purchase $X\subseteq P$, a component of
$G-X$ meeting $P$ contains, along with each held
$x$ there, all the terminals used for the basis
at $x$. Conversely every terminal of this component
outside $P$ is in a component of $G-P$ touching
such an $x$. Hence the retained terminals span
exactly the old space in every component meeting
$P$. Components not meeting $P$ passed their own
test. This proves both directions, using exact
connectivity of the torso. Truncate the prices
and output the explicit demand pairs. There is
no need to encode a small rational factorization
on output. This is why we state a compression
for the represented matrix problem.

\step{Returning to Multiway Cut}
With all terminals protected the output already
has this form. For the version with every terminal
eligible, keep instead up to $k+2$ terminals
from distinct components touching each $x\in P$,
taking all if fewer exist. Each such component
contains at most one terminal by the internal
test. Leave the selected terminals eligible.
If a component containing an omitted terminal
touches $x$, then $k+2$ other terminal components
were retained for $x$. Even after $k$ purchases
at least two of these components and their contacts
are intact if $x$ survives. Thus every such $x$
must be bought in any feasible output purchase.
It follows that every component with an omitted
terminal is detached from all surviving sites of
$P$ on lifting. It cannot give a missed conflict.
The forward direction uses the solution confined
to $P$. This also proves a return without new
protections in the all-eligible case.
\end{proof}

\subsection{Many extensions of one transitive orientation}
\label{rc:affine}

The same linear algebra allows exponentially many
requests to be specified by a short input. We give
an application in which the purchase is common to
all requests but the answer in each surviving
component may depend on the request.

\begin{lemma}[Prescriptions on affine subspaces]\label{rc:prescribe}
Let $z\in\mathbb F_2^m$. A prescription specifies
a bit $c$ on the solutions of a linear system
$Az=b$ of rank at most $a$, for fixed $a$. An
arbitrary family of prescriptions admits a common
Boolean function of $z$ if and only if it has no
conflicting pair. Its pair conflict matrix has a
rational realization of rank bounded in terms of
$a$ only. A compatible family admits a decision
tree of depth at most $a^2$ testing linear forms
of $z$. The realization and a tree can be found
in polynomial time.
\end{lemma}
\begin{proof}
Discard inconsistent systems. A conflict means
that the two bits differ and the two affine
subspaces intersect. In the absence of conflicts
all prescriptions applying at any point agree.

For each system list all its implied equations
$\ell(z)=e$ with nonzero linear part. There are
at most $h=2^a-1$, obtained by taking sums of
basis rows. Give each form a distinct positive
integer identifier $\nu(\ell)$, for instance
the binary encoding of the nonzero coefficient
row. Use the signed code $(-1)^e\nu(\ell)$ and
pad to length $h$ with a positive integer larger
than every identifier. Two consistent systems
are disjoint exactly when one code in the first
is opposite to one in the second. Indeed a linear
combination proving $0=1$ in the stacked system
splits into opposite equations with the same
nonzero linear part. The converse is immediate.
For codes $p_i,q_j$ and bits $c,c'$ the conflict
test is thus
\[
                     (c-c')\prod_{i,j=1}^h(p_i+q_j)\ne0
\]
over the rationals. Expanding into monomials
in the first and second record separately
gives a sum of a bounded number of rank-one
matrices. The integer lengths are polynomial
in $m$.

For the decision tree restrict to the affine
space of the current branch. Drop empty events.
If at most one bit still occurs, return it,
using zero if neither occurs. Otherwise test
a basis of the equations of one of the remaining
one-events, relative to the branch. Use at most
$a$ queries. On its satisfying branch output one.
Each remaining nonempty zero-event on any other
branch has lost at least one unit of relative
codimension. Indeed, before branching it implied
an equation opposite to one implied by the
one-event, and that nonconstant form has now
been fixed. A zero-event of relative codimension
zero excludes all one-events. Hence there are at
most $a$ rounds, each of depth at most $a$.
\end{proof}

\begin{theorem}[Adding sinks after deletion]\label{rc:sinks}
Give a transitive orientation of $G$ and, for each
of a list of new sinks $s$ and each $v\in V(G)$,
an affine bit $\beta_{sv}(z)$ on $\mathbb F_2^m$.
Find a purchase of vertices through price $k$ such
that for every $z$ one can reverse whole surviving
components and add the sinks with arcs
\[
                 v\longrightarrow s
                 \quad\text{exactly if }\beta_{sv}(z)=1,
\]
obtaining a transitive orientation. The sinks
are pairwise nonadjacent. With a supplied layout
of bounded sim-width there is deterministic
$\rateK$ search with positive integer prices and
protection. A decision tree of depth at most four
per component gives the reversals. The number of
sinks and $m$ enter only the input polynomial.
\end{theorem}
\begin{proof}
On an original surviving arc $u\to v$, the new
implication at sink $s$ requires that a predecessor
of a neighbor of $s$ also be a neighbor. Write zero
for keeping a component's orientation and one for
reversing it. The following prescriptions on
the connected support $\{u,v\}$ suffice.
\[
\begin{array}{c|c}
 (\beta_{su},\beta_{sv}) & \text{required bit}\\ \hline
 (1,0)&0\\
 (0,1)&1
\end{array}
\]
Equal bits impose no condition. Deletion and
whole-component reversal preserve every old
transitivity implication, and a directed path
of length two involving a sink must end there.
Thus the prescriptions are necessary and
sufficient, including when the same reversal
must work for all the sinks at one value of $z$.

Each event has at most two equations. Use the
factorization of Lemma~\ref{rc:prescribe} for
its records, as in Theorem~\ref{rc:matrixcut}.
A record here lives on an edge, so include
survival of both endpoints in every witness.
Apply Lemmas~\ref{rc:layoutprice} and~\ref{rc:layread},
with the verification of Section~\ref{rc:pay}.
The price counter again uses heavy choices and
bounded repetition. Finally construct the
decision tree on the surviving prescriptions
in each component, with $a=2$.
\end{proof}

For instance take two orders of a permutation
graph. Orient inversions forward in the first
order. Two consecutive forward inversions imply
the inversion of their outer ends, giving a
transitive orientation. If an inversion spans
a vertex in the first order, that vertex must
form an inversion with at least one endpoint,
so the first order gives the required layout.
The problem fixes the original directions up
to reversing whole components. It does not assert
that all transitive orientations of an induced
subgraph arise in this manner.
\section{What changes when the graph is arbitrary?}
\label{rc:free}

The layout did two jobs. It let the record
requirements depend on other purchases, and it
gave a polynomial-size cut reduction. When the
vectors themselves are fixed, we can remove
the layout in several of the search results.
We may still switch individual records on or off. Here we use the compatibility matrix
of Theorem~\ref{cr:main}. The unrestricted
preprocessing below gives quasipolynomial size.

\begin{theorem}[A bounded span per component]\label{cr:vectors}
On an arbitrary undirected graph put rational
vectors of any common dimension on nonempty
connected supports of bounded size. An intact
support contributes its vector to its component.
Allow a component when the span of its contributed
vectors belongs to a given downward-closed family
of spaces of dimension at most $d$, for fixed $d$.
Assume that zero is allowed and that membership
can be checked on a basis in polynomial time. There is deterministic
$\rateK$ decision, minimization through $k$ and
recovery with positive integer prices, protection
and bounded positive clauses. With $m$ shared control
bits and bounded triggers on the records and clauses,
the time bound is $2^{o(k+m)}N^{O(1)}$.

In particular rank at most $d$ in each component
admits a deterministic quasipolynomial kernel
in $k+m$, even without extra clauses. The total
rank of all the vectors in the instance is
unrestricted.
\end{theorem}
\begin{proof}
Use as colors all allowed spaces $W$ spanned
by at most $d$ of the input vectors, including
the zero space. There are polynomially many
such choices. Let $\pi$ denote the projection
of Lemma~\ref{rc:rank} without coordinate
erasure, to dimension $d+1$. For each $W$
compute a rational matrix $A_W$ with kernel
$\pi(W)$. Define the matrix with vector rows
and space columns by
\[
                         M_{vW}=\|A_W\pi(v)\|_2^2 .
\]
An entry vanishes precisely for $v\in W$.
Indeed a basis of $W$ together with any vector
outside it remains independent under $\pi$.
All columns are evaluations of quadratic forms
on $d+1$ coordinates. Therefore the rank is at
most $\binom{d+2}{2}$. A component admits a
color exactly when its span is allowed.
List all these colors before evaluating any
trigger. Theorem~\ref{cr:main} gives the search result.

For the kernel use the circuit in the last proof
of Section~\ref{cr:linear}. It has quasipolynomial
size in $k$ and no longer uses the input vectors.
With the pure rank bound $d\ge1$ one can return
the resulting Vertex Cover instance to that very
bound. Put at vertex $i$ the $d-1$ common unit
vectors $e_1,\ldots,e_{d-1}$ and the vector
$e_d+i e_{d+1}$. One vertex gives rank $d$.
Two distinct surviving neighbors give rank
$d+1$. Thus the required purchases are exactly
the vertex covers. For $d=0$ without controls hit the supports
of nonzero vectors. This is bounded-width
Hitting Set. Use the single domain of
Lemma~\ref{S:lem:positive}, intersect each hit
with that domain and discard duplicates. Make
the domain a clique so that every nonempty hit
is a connected support for a nonzero vector.
A mandatory empty hit gives a fixed no-instance.
With controls one can instead realize each clause
of a small circuit on a protected singleton as
in Corollary~\ref{rc:vetokernel}, activating a
nonzero vector on its falsifying pattern. Here
the permitted fixed guard width is at least three.
\end{proof}

\paragraph{Examples.}
For affine equations in a fixed number of
unknowns per component use the augmented rows.
A span is allowed precisely when it contains
no row with zero left side and a nonzero constant.
The vectors have bounded dimension, and no
list of candidate solutions of the affine system
is needed in the input. For edge purchases one
can work on the subdivision graph. A measurement
that requires both endpoints and the original
edge uses the whole three-vertex support. On a
hypergraph, individual point and hyperedge
measurements can use singleton sites of the
incidence graph, without a bound on hyperedge size.

\begin{corollary}[Separation with a fixed-rank demand pattern]\label{cr:demands}
The search bound in Theorem~\ref{rc:matrixcut}
holds on arbitrary graphs. There is a deterministic
quasipolynomial kernel in $k$ for the represented
demand problem, including the version with all
terminals protected.
\end{corollary}
\begin{proof}
Use the same vectors $(u_i,v_i)$ and the subspaces
on which the bilinear form vanishes, now in
Theorem~\ref{cr:vectors}. For the return from
the small circuit to a demand graph of rank
bound at least two, take the graph of the
resulting Vertex Cover instance. Attach a private
terminal leaf to each vertex. Require every
two leaves to be separated, using the matrix
with entries $i-j$. A cover separates them.
If terminal purchases are allowed, replace
a purchased leaf by its neighbor. The remaining
purchases must cover every edge. This proves
both versions. With rank one and zero diagonal
the nonzero pattern is one rectangle on disjoint
sets of endpoints. This is a single minimum
vertex cut, with protected or eligible terminals
as appropriate. The empty pattern needs no cut.
\end{proof}

\begin{corollary}[Reversals and sinks without a layout]\label{cr:sinks}
For any transitively oriented graph, the problem
of Theorem~\ref{rc:sinks} admits deterministic
$\rateK$ search and a deterministic kernel of
$(k+2)^{O(\log(k+2))}$ bits. The search recovers
the reversal trees of depth at most four.
\end{corollary}
\begin{proof}
Use Lemma~\ref{rc:prescribe} for all the edge
prescriptions of all the sinks. The product in
that lemma gives a conflict matrix of bounded
rank. Give a prescription its two factor vectors
concatenated, and require the bilinear form of
Theorem~\ref{rc:matrixcut} to vanish on the span
in each component. Its support is still the
original edge. Apply Theorem~\ref{cr:vectors}.
The separate prescriptions and their pair tests
are polynomial in the input, with no enumeration
of the $2^m$ arguments. After finding the purchase
apply Lemma~\ref{rc:prescribe} in each component.

We give the return from the resulting small
circuit. Convert it to a graph $H$ for Vertex Cover.
Subdivide each edge once and attach a leaf $l_i$
to each original vertex $i$. Orient every edge
out of its original vertex. This is transitive,
since there is no directed path of length two.
Use one input bit $z_i$ and one new sink $s_i$
per original vertex. For $s_i$ set the contact
bit at every vertex to $z_i$ except at $l_i$,
where it is $1-z_i$.

Thus the arc $i\to l_i$, if present, forces
the reversal bit $1-z_i$. All other arcs impose
no condition for this sink. If an original edge
has both endpoints, its subdivision site and
both endpoint leaves present, there is an input
with contrary reversal bits in one component.
A vertex cover avoids every such conflict by
leaving at most one original vertex per component.
Conversely turn any purchased leaf into a purchase
of its parent and each purchased subdivision site
into a purchase of one of its two endpoints.
An uncovered original edge would have retained
all five sites just listed. This gives a cover
of no greater size, proving equivalence even
with all sites eligible. The return has only
polynomial overhead in the circuit size.
\end{proof}

\paragraph{Choosing the contacts before the input.}
In Corollary~\ref{cr:sinks}, $m'$ control bits may
first choose the affine functions. For each incidence
let a bounded number of bits select from a public
table of alternatives. Expand the prescriptions
on each edge over the possible choices at both
ends and activate each by its control pattern.
The proof of Theorem~\ref{cr:vectors} uses the
fixed factorization on \emph{all} alternatives.
It gives $2^{o(k+m')}N^{O(1)}$ search. Here the
controls and purchases are chosen before the
universal word $z$. Only the component reversals
can depend on $z$.

\subsection{Preprocessing with later erasures}\label{cr:later}

Suppose now that changing the later purchase can
change the vectors themselves. We first give a
preprocessing result for this situation. Then we
explain how to retain the search bound on an
arbitrary graph when later purchases control just
the activation.

\begin{theorem}[A kernel without a layout]\label{cr:dynamic}
For the kernel conclusion of Theorem~\ref{rc:all},
one may also use a record graph of arbitrary
structure with one site per name for either
the distinct-value or rank rule. Allow connected
supports of bounded size. Use the witness requirement
of~\eqref{rc:event} on every collection of enabled
records. With a fixed number of steps the kernel
has $2^{\log^{O(1)}(s+2)}$ bits. If there is only
one record step with the final order tests, the
bound is $(s+2)^{O(\log(s+2))}$. In particular
the latter holds for Theorem~\ref{rc:matrices}
on arbitrary record graphs.
\end{theorem}
\begin{proof}
Fix the true later decisions and their controls
for the argument. We show how to use
Corollary~\ref{cr:observe} with a constant
number of coordinates, allowing its palette
to depend on those decisions. Give each raw
connected graph its own admissible family
if necessary, as described below.

\step{Distinct values}
Take the codes $P_i$ of~\eqref{rc:code} and give
record $i$ the row $(1,P_i,\ldots,P_i^D)$.
For a legal set $A$ of at most $D$ distinct values
use as color the coefficient vector, padded to
length $D+1$, of
\[
                          \prod_{c\in A}(z-P_c),
\]
where $P_c$ is the code of any representative.
It suffices to take legal subsets of occurring
values, including the empty set. The dot product
vanishes exactly when the row value belongs to
$A$. Existence of a common color is equivalent
to legality by downward closure. The row entries
have bounded degree in the shared controls.

\step{Rank}
Use the projected vector $w_i$ in Lemma~\ref{rc:rank}
with its one common choice of projection. As in
the proof of Theorem~\ref{cr:vectors}, use as row
the quadratic monomials of $w_i$ and as colors
the coefficients of the quadratic forms
$\|A_W w\|_2^2$ for the allowed spans. The
diagonal scaling before projection is the same
for all rows and does not change dependence on
the surviving coordinates. Hence common color
again means exactly legality. Each entry is
a polynomial of bounded degree in the erasure
coefficients. The rank tests and the forbidden
witnesses in~\eqref{rc:event} are available
without knowing the setting.

For a fixed number of rules take the Cartesian
product of their palettes and pad each row by
zeros outside its own coordinates. For a
separate palette on each original component,
take their union and give every color the
additional coordinate of its component number.
We enforce membership in the appropriate palette
within each record test.

For a row $p$ on a component numbered $j$ and
a palette member $(z,h)$ use
\[
                    (p^{\mathsf T}z)^2+(h-j)^2 .
\]
This is a single dot product after using the
quadratic monomials, with constant dimension.
A component with no active row may use any
member of the union. A tuple
from different tags already has a two-row witness,
and on a common tag the original witnesses
apply. All these descriptions are for the proof.
The actual activation and row polynomials and
the forbidden tuples can be written in polynomial
time.

Use Corollary~\ref{cr:observe} for this step,
including the earlier observations. Impose
\eqref{rc:release} and finish as in the proof
of Theorem~\ref{rc:kernel}. If the current
size bound including the original parameter
is $t$, each such step replaces it by at most
$(t+2)^{O(\log(t+2))}$. Taking logarithms
gives only a fixed number of squarings.
The polynomial-time cutoff and the final
circuit return of Theorem~\ref{rc:kernel}
apply unchanged.
\end{proof}

\subsection{When later purchases switch the records on or off}
\label{cr:steps}

\begin{theorem}[An arbitrary graph at a step]\label{cr:any}
In Theorem~\ref{rc:all} one may also use a graph
of arbitrary structure with one site per name and
a fixed-rank compatibility matrix as in
Theorem~\ref{cr:main}. Keep the connected supports
of bounded size. Allow the enabling tests of
Section~\ref{rc:rule}, including dependence on
survival of bounded sets of later names. The rows
and palette are fixed at this step.
The linear-list and deterministic $2^{o(s)}N^{O(1)}$
search conclusions hold, as does a deterministic
kernel of $2^{\log^{O(1)}(s+2)}$ bits.
The verification here uses the listed-integer
theorem even in the absence of order tests.
\end{theorem}
\begin{proof}
For each matrix, forbidden collections are
witnessed by bases of bounded size. Retain every
original enabling alternative as a separate
record. A bounded number of these alternatives
can be required together by taking unions of the
needed later names. Thus the polynomial reduction
of Theorem~\ref{cr:dynamic} applies directly with
Lemma~\ref{cr:query}.

For search apply Lemma~\ref{cr:offers} to each
such step as in the induction of
Section~\ref{rc:pay}, using the root polynomial
of the later purchases and the flags for the
Boolean controls. Include all observations to
be retained on the current sites. The resulting
offer supports a solution at the unchanged later
purchases. We must allow those purchases to
change in the rest of the construction.

\step{One color at each surviving site of the offer}
Write $P$ for the entire offer at this step.
At the covering solution give each member of
$P$ one status bit and a color vector on survival.
These are hidden values at linearly many positions.
For each record meeting $P$, if all its sites in
$P$ survive but the color at a specified one
of them is forbidden, require a hit on the later
names of its enabling alternative whenever its
Boolean pattern holds. This activation has bounded
degree. The old later purchase already hits the
clause. Otherwise the record would have been
effective, since all sites off $P$ are held.

For a record inside a component $C$ of $G-P$
make the same test at every surviving neighbor
in $P$. Also impose the positive hits on later
names for all conflicting tuples contained in
$C$, conditional on their Boolean patterns.
The latter condition is necessary even when
no neighbor survives. All these activations use
only the same linear set of controls. Use the
minimal-subhitter offer of
Section~\ref{multi:defaults} to preserve the
resulting hits at all later steps.

In any later replacement the old coloring of
$P$ is still consistent with the surviving
connections, since this graph's purchases have
not changed. A component $C$ meeting a surviving
neighbor can use its old color. All active rows
there now allow that color. With no surviving
neighbor $C$ can choose a new color by the
bounded conflicts. Records meeting $P$ directly
pass by the first requirements. This proves
the induction without asking for pairwise
connectivity indicators on a general graph.

\step{One final set of bits}
For verification use the actual purchase bits
on the final lists, fixing all other purchases
to zero. Each record now has an ordinary
bounded Boolean guard, including survival of
its later names. For all the arbitrary graph
steps together use the torso argument of
Corollary~\ref{eg:domain} and the row spans
of Theorem~\ref{cr:main}. They give a single
call of Theorem~\ref{eg:joins}. Use separate
joins on the disjoint graphs. The checks from
the other record steps are bounded clauses on
the same bits and the extra verification fields.

For the final masks, use the assignment and
tabulation in the verification part of
Theorem~\ref{sc:overlay}. That construction
on a prescribed domain only needs bounded
clauses, component tests and elimination
orders, of linear total scale. It does not
use the present theorem. Theorem~\ref{eg:times}
handles these and the listed integers of
Theorem~\ref{eg:joins} together. One counter
charges each paid name once. Compose the fixed
rates and recover the purchases by pinning.
\end{proof}

For example, a single order problem can decide
which measurements are present in many independent
networks. Put the measurements on arbitrary
connected supports of bounded size. If the
surviving measurements must have rank at most
$d$ per component, Theorem~\ref{cr:vectors}
constructs the same compatibility matrix for
all choices of active measurements. Erasing
coordinates inside the measurement
vectors can change that matrix. The preprocessing
theorem covers this latter operation, while
Theorem~\ref{cr:any} requires fixed rows.
\clearpage
\unit{extremes}{Elimination orders, listed integers and shared chordality}
\section{One order test for two kinds of elimination}
\label{eg:start}

A chordal graph has a perfect elimination order.
A chordal bipartite graph has a $\beta$-order on
one shore. These orders assert different things,
but both can be used in the following form.
On seeing three marked positions on a path, forbid
the middle position from being the first of the
three. Whether the test is required can depend
on several purchase bits. We give a common way
to check such conditions, also when a single
bit affects many graphs. It gives a second proof
of the qualitative bound for checking an incidence
and will let us add many chordality tests to one
ordered graph.

Take $n$ symbols in total, each belonging to one
of a collection of disjoint lists to be ordered.
Allow $O(n)$ Boolean decisions, increasing $n$
to accommodate them if necessary. A symbol may
be absent according to such a decision. An
instruction has a bounded tuple of distinct symbols
of one list, a specified member $v$ and a guard
on a bounded number of decisions, including
the required presences. It can forbid $v$
to be first, or forbid $v$ to be last.
There is no bound on the number of instructions
per symbol. Each active instruction compares present symbols.
For a one-symbol tuple either prohibition rejects.
Use an explicit list of instructions
or one generated in a uniform polynomial in the
input length $N$. All arity bounds are fixed.
Also allow fixed-arity Boolean restrictions.

\begin{theorem}[First and last positions]\label{eg:main}
Decision, minimization of a cardinality on the
Boolean choices and recovery of the choices
and orders take deterministic $2^{o(n)}N^{O(1)}$
time. One can additionally give $n\log^{O(1)}(n+16)$
tests of arbitrary relative orders on bounded
tuples with Boolean conditions, and a fixed
number of component tests of
Definition~\ref{ori:format} at scale $n$
using the same Boolean choices.
\end{theorem}

\paragraph{Labels from long lists.}
In the proof of Theorem~\ref{eg:main} an order
will be represented by integer ranks. A second
application needs an integer value in a prescribed
list, with equality along a component. The lists
can have large gaps. We give one proof handling
both uses. Put $L=\lceil\log(n+16)\rceil$ and
$h=\lceil\log(L+2)\rceil$.

\begin{theorem}[Listed integers and order tests]\label{eg:times}
One can include the following additional data in
Theorem~\ref{eg:main} with the same time bound.
Give $O(n)$ integer variables, separate from the
symbols to be ordered. Each has a finite explicit
list of permitted values. A list can be selected by
a bounded tuple of Boolean choices at specified
addresses. List lengths are unrestricted. Integer
values, constants and delays use $L^{O(1)}$ bits.
Allow any number of guarded inequalities
\begin{equation}\label{eg:time}
     \sigma x_i \le
             \max\bigl(c,\max_{j\in T}(\sigma x_j-d_j)\bigr),
         \qquad \sigma\in\{-1,1\},\quad d_j\ge0 ,
\end{equation}
where $T$ has bounded size and the guard reads
a bounded number of Boolean choices. The number
of distinct shifted variable expressions on the
right must be $nL^{O(1)}$. The constant $c$ can
be $-\infty$. The maximum of an empty set
is $-\infty$.

We may also use $nL^{O(1)}$ further tests,
each a bounded disjunction of bounded conjunctions
of Boolean literals, unary upper or lower bounds
and comparisons $x_i+d\le x_j$ with $d\ge0$.
All these tests and the order instructions may
use the same Boolean decisions.
\end{theorem}

For weak comparisons, strict comparisons and
equalities the bound on distinct expressions
is automatic. For example $x_i=x_j$ needs two
weak comparisons, and $x_i<x_j$ means
$x_i+1\le x_j$. Repeated use of one integer
carries no cost per incidence in the parameter.
The variables are allowed to tie.

For instance, let $x$ have list $\{2,7\}$ and $y$
have list $\{3,7,9\}$. A pair of zero-delay
inequalities in opposite directions forces the
common value seven. Rounding two individual lower
bounds independently could miss it. The proof uses
the list intersection inside each equality class.
Allowing negative delays in both directions would
invalidate this step. With singleton lists $\{0\}$
and $\{1\}$ one can satisfy $x\le y+1$ and
$y\le x+1$ with empty intersection.

We use the public contraction theorem,
Theorem~\ref{ori:btc}, with $\ell=1$. Two issues
arise. An instruction can be relevant even at
a symbol receiving quadratically many of them.
Also, the binary ranks in a proposed order would
use $\Theta(n\log n)$ bits if written out.
We thin the instructions first, then describe
ranks by short paths and inspect only requested
digits of their values. The proof will bound
the wire count, maximum incidence, and time
and space to evaluate individual entries.

\subsection{Replacing many comparisons by a few thresholds}
\label{eg:thin}
The first lemma reduces systems with a common
left side. Its values need not be independent.
We will simultaneously substitute ranks, shifted
integers and indicators for failed guards.

\begin{lemma}[A common side of an inequality]\label{eg:threshold}
Take lists of source values $s_i$ and target
values $y_j$ with at most $nL^b$ entries
together. They are integers of at most
$L^a$ bits, for fixed $a,b\ge1$. They can
be functions of other unknown choices.
Give any number of inequalities
\begin{equation}\label{eg:max}
               s_i\le\max\big(c_e,\max_{j\in T_e}y_j\big),
                  \qquad |T_e|\le w,
\end{equation}
for fixed $w\ge1$ and given constants $c_e$,
including $-\infty$. Values of $c_e$ outside the
range of the possible sources can be replaced by
$-\infty$ or make a constraint vacuous. We can form in
deterministic $2^{o(n)}N^{O(1)}$ time a disjunction
of $2^{o(n)}$ systems of $nL^{O(1)}$ such
inequalities, allowing comparisons with constants.
The disjunction is equivalent on every assignment
and uses the same values.
\end{lemma}
\begin{proof}
In the coverage argument visit the sources
in nonincreasing order of their true values.
We will describe only certain visits, without
guessing the order. Write $m$ for the number
of targets. With no targets use the strongest
constant bound per source. A constraint with
$T_e=\emptyset$ is just $s_i\le c_e$. For the
remaining constraints think of a visit as a
test of whether the targets in each request
reach the level of its source.

\step{The table and its history}
During a visit of value $t$ we may insert
a nonempty set $B$ of at most $w$ targets,
requiring $\max_{j\in B}y_j\ge t$.
Insert only when no current set is contained
in $B$. Erase strict supersets from the table
but keep \emph{every} inserted inequality
with its original threshold in the output.
The current sets form an antichain. Call a target set covered if it contains a
current set. Once covered it stays covered.
For example a recorded $\max(y_2,y_5)\ge7$
covers $\{2,5,8\}$ for every later visit of
value at most seven. If the pair is replaced
in the table by the singleton $\{5\}$ at a
lower level, the old inequality at seven
must still hold. This is why we keep a history.

Put
\[
 A=\lceil L^{a+b+6}\rceil,\quad H=4wA,\quad
 \tau_j=AH^{j-1}\ (1\le j\le w),\qquad D=H^{w+2}.
\]
After an ordinary batch of insertions of disjoint
sets restore the following property. Among
current $i$-sets fewer than $\tau_j$ contain
any one fixed core of size $i-j$, for
$1\le j<i\le w$. At a violation take the
least $i$, then the least $j$, and by fixed
ties choose $\tau_j$ sets $C\cup P_r$ witnessing
it. Insert $C$, or insert all the $P_r$,
at the present threshold. One choice is valid
on the intended sweep. Either some core value
is at least $t$, or each petal has such a
value since the earlier thresholds were
at least $t$. The petals are distinct, of
one size, and need not be disjoint.
All these insertions are fresh by the
antichain property.

For a fixed nonempty $l$-subset the number
of containing $i$-sets for $l<i$ never exceeds
$2\tau_{i-l}$. An ordinary batch increases
such a count by at most one from stability.
A core insertion goes to a smaller stable
width. When a petal batch of width $i$ is
inserted, the parents of petals containing
the fixed subset have that subset in addition
to the common core. There were fewer than
$\tau_{i-l}$ such parents by minimality of
the chosen petal width at the parent level.
The smaller width receiving these insertions
was stable before the batch.

Let $N_i$ count all insertions of $i$-sets
up to any point. Count those left by their
one-element incidences, and charge those
removed to the smaller set removing them.
Then
\[
 N_1\le m,\qquad
 N_i\le 2m\tau_{i-1}
      +\sum_{l<i}2\tau_{i-l}N_l
     \le 6mH^{i-1}.
\]
The last bound follows by induction from
$H=4wA$. Thus the operations terminate,
including on incorrect guesses, and there
are at most $O_w(m/A)$ all-petal choices
by charging their $\tau_j$ fresh insertions.
The output history contains $O_w(mH^{w-1})$
inequalities.

\step{Recording the visits that change the table}
At source $i$ with actual value $t$ use
the uncovered requests with $c_e<t$.
For each core $C$ of size less than $w$,
including the empty core, take in fixed
order a maximal disjoint family of nonempty
differences $T_e-C$ for requests containing
$C$. When at least $D$ are found and all
core values are below $t$, announce $i,C,t$.
Insert the first $D$ differences as an
ordinary batch and stabilize as above.
Repeat until the visit makes no change.
The new sets contain no current set by
noncoverage. Each satisfies the announced
lower bound by~\eqref{eg:max}.

There are $O_w(mH^{w-1}/D)$ announcements.
The algorithm tries just these histories
in order of nonincreasing announced thresholds,
using the supplied values to reconstruct
the insertions and requiring $s_i=t$ at
each announcement. Reject a trial lacking
the indicated disjoint family. Use the core
insertion as the default and specify the
indices of all-petal choices among the
polynomially many steps. The description
length is
\[
 O_w\left((1+m/A)L+
       (1+mH^{w-1}/D)(L^a+L)\right)=o(n).
\]
There is no need to check that core values
were low on a speculative branch. Such a
branch may impose stronger conditions.

\step{The remaining requests at each source}
Raise $c_e$ to $c'_e$, the maximum of $c_e$
and the recorded thresholds of \emph{all}
inserted sets contained in $T_e$. In the
presence of the recorded inequalities,
this does not change~\eqref{eg:max}. Indeed each
raised term is already a lower bound on the
maximum of the targets in the request. On
the covering branch, for any $i,C$ with
all core values below $s_i$, the nonempty
differences from requests containing $C$
and with $c'_e<s_i$ have no disjoint
family of size $wD$. Indeed these requests
were uncovered at the end of that visit.
Its greedy maximal family would have met
all $wD$ disjoint sets and would therefore
have had size at least $D$. This would
have permitted another announcement.

Start a recursion per source with empty
core. At a call all requests contain the
current core $C$. Sort by nondecreasing
$c'_e$ and keep disjoint differences greedily.
Stop at the first empty difference or on
reaching $wD$ disjoint ones. At this stopping
request with raised constant $c'$ output
\[
                     s_i\le\max(c',\max_{j\in C}y_j)
\]
and discard this request and the entire
suffix. This bound implies the discarded
suffix. On coverage it holds by the stopping
request if the difference is empty. Otherwise
failure would contradict the disjointness
bound just proved. If the scan never stops
there is no such output. The kept differences
strictly before the stop, or all those kept
in a complete scan, have a union of size
at most $w^2D$ meeting every difference in
the remaining prefix. Assign each request
in this prefix to one meeting element and
recurse on each resulting list with that
element added to the core. There are at
most $(1+w^2D)^{w+1}$ calls per source.
Together with the history and the announced
equalities these are the required systems. A
bound in the history has a constant source in
\eqref{eg:max}. A guessed equality to a constant
can use both unary bounds. Every output system
implies the input, and the sweep gives a
satisfied output system for each input solution.
\end{proof}
\section{Checking comparisons a digit at a time}
\label{eg:parity}

We need the following version of the parity
argument of Section~\ref{ori:probes}. Besides
limiting the length of each row it limits
the number of rows in which one test occurs.
This lets us repeat the calculation for
the earlier equal digits of a comparison.

\begin{lemma}[Controlling occurrences]\label{eg:sample}
Consider a finite universe with at most $2^P$
objects, $n\le P\le nh^{O(1)}$. Every object
has a subset of violated tests among
$m\le nL^{O(1)}$ tests. Suppose we can count
objects for which a supplied list of rows
of tests each meets the violation set evenly.
We can count the objects with no violations
using $2^{o(n)}$ such calls and
$2^{o(n)}N^{O(1)}$ further work.
A row is a subset of the tests. A call returns
a count of objects, including objects with no
violations. Each call needs at most $O(P)$ rows, each
of length $L^{O(1)}$, and each test occurs
only $L^{O(1)}$ times.
\end{lemma}
\begin{proof}
For $m\le P$ take singleton rows. Otherwise
put $D=\lfloor n/L^3\rfloor$, handling bounded
orders directly. Draw $\lceil m/D\rceil$
independent uniform test indices, retaining
each by a fair coin and cancelling pairs of
repetitions. A support of size $j$ is hit
oddly with probability
\[
                \frac{1-(1-j/m)^{\lceil m/D\rceil}}2 .
\]
Indeed conditional on any draw in the support
the parity of the retained draws in it is
fair. Each index appears with probability
at most $2/D$. The entire experiment has
$2^{L^{O(1)}}$ outcomes and we may try them
all.

\step{Eliminate small violation sets}
For the small supports work in dyadic ranges
$[u,2u)$ truncated at $D$. Each support in
a range is excluded with probability at
least $\delta=u/(4D)$. Initially bound the
number of supports by $X_*=(2m)^{2u}$.
Let $X_i$ count supports in that range
which have survived all rows so far after
$i$ steps of the current phase. For each
test $f$ write $a_f$ for its number of
appearances during that phase. Use the
potential
\[
       \frac{X_i}{X_*(1-\delta)^i}
            +\frac{\sum_f2^{a_f}}{m(1+2/D)^i}.
\]
Choose a row minimizing the next potential.
Its expectation is no greater than the
present one, so the potential stays at most
two. After $O(D\log(2m))$ steps, with a
sufficiently large constant, $X_i<1$. Indeed
\[
             X_i\le 2(2m)^{2u}e^{-iu/(4D)} .
\]
We can enumerate the supports in these
calculations in time $m^{O(D)}=2^{o(n)}$.
All small phases together use
$O(D\log^2(2m))$ rows.

\step{Eliminate the remaining objects with violations}
For the last phase count bad \emph{objects}
passing the existing rows. Every nonempty
remaining support has size greater than $D$.
Use $X_*=2^P$ and $\delta=1/4$, since
$(1-e^{-1})/2>1/4$. We need
not know the number of good objects when
minimizing the next potential. Using the
total surviving count adds the same quantity
for each candidate at that step. After
$O(P)$ steps no bad object remains, so the
last total count is the required answer.
The second summand bounds each frequency
in a phase by $O(\log(2m)+i/D)$. Summing
over phases gives the claimed bound, also
when testing one further candidate row.
All rational comparisons use polynomially
many bits.
\end{proof}

\paragraph{Turning a parity call into selections.}
At each row choose a subset of its occurrences.
The empty choice has weight one. For a nonempty
choice of $j$ occurrences use weight
$(-1)^j2^{j-1}$ and require every chosen
occurrence violated. With $v$ violations
the sum at one row is $(1+(1-2)^v)/2$,
as desired. Across $r$ rows a selection of
$j$ occurrences in $b$ nonempty rows has
weight
\begin{equation}\label{eg:weight}
                             (-1)^j2^{j-b}.
\end{equation}
Use arithmetic modulo $2^{P+1}$. Only
$j\le P+r$ is needed since $b\le r$.
For each pair of totals $j,b$ we first
compute the \emph{unsigned} count of
valid selections, which can be larger
than $2^P$. Multiply by the displayed
weight and add before reading the
nonnegative total. Different rows can use
the same test independently.

\subsection{An additional test on a path description}
\label{eg:digits}

\begin{lemma}[Comparisons of computed integers]\label{eg:compare}
Use $O(n)$ short fields with $L^{O(1)}$ possible
values and $O(n)$ positions of the bounded
word calculation of Lemma~\ref{num:digits}.
The lengths and the in- and out-degrees of
possible steps are bounded by $L^{O(1)}$.
A complete word can return $L^{O(1)}$ bits
at each of its members. Inactive positions
have fixed outputs. Allow $nL^{O(1)}$ tests,
each a bounded Boolean combination of conditions
on a bounded number of short fields and of
comparisons between two such output integers
or with a constant. Integers and their
offsets have $L^{O(1)}$ bits. In a comparison
one may use a fixed offset, provided that
each position has only $L^{O(1)}$ listed
offsets. A position or ordinary field occurs
in at most $L^{O(1)}$ potential tests.
Then deterministic decision and recovery
take $2^{o(n)}N^{O(1)}$ time.
\end{lemma}
\begin{proof}
We will use Lemma~\ref{eg:sample} twice.
The first selection names a violated comparison
and its first unequal digit. The second selection
checks individual claims, including the equalities
on the preceding digits. This second use avoids
reading a long common prefix for every comparison.

Each position can output also the digits after
each of its listed additions, using a common
fixed-length representation with the signed
order translated to lexicographic order.
Pad by a constant as necessary to avoid
overflow. We count assignments to the short
fields with the word descriptions already
well defined as in Lemma~\ref{num:digits}.
The logarithm of their number is at most
$P=O(nh)$, increased to at least $n$.
Any local word constraints can be included
in this initial universe. Requirements on
relations between words are still to be tested.

Apply Lemma~\ref{eg:sample}. For one of its
parity calls and totals $j,b$, choose the
occurrences in~\eqref{eg:weight}. At a selected
occurrence encode a violation of the test as
follows. Give the truth values of its bounded
number of atomic tests. For each comparison
specify the first different digit and its two
values, or declare equality. These codes have
$O(h)$ bits. Check the resulting Boolean
combination at the occurrence. The remaining
conditions are that the short fields have
the indicated local properties, that specified
different digits have the stated values and
that all earlier digits match. In the equality
case check every digit. For a true violation
exactly one code succeeds. A false one has none.

\paragraph{A second count.}
Before imposing the remaining conditions
consider the enlarged universe consisting
of the original assignments, the selections
with the given totals, and the codes passing
their internal syntax and Boolean tests.
An unselected occurrence has just one,
empty code. Among $m'=nL^{O(1)}$ potential
occurrences at most $P+r$ are selected. This includes
repetitions of a single test in different rows.
An upper bound $P'$ on the new logarithm
satisfies
\[
       P'\ \le\ P+\log\left(
            \sum_{i=0}^{P+r}\binom{m'}i 2^{O(hi)}
                           \right)+O(1)
           =nh^{O(1)}.
\]
Take a known upper bound of this order and
increase it to at least $n$. All outstanding
conditions are a list of elementary tests,
conditional on the code of one occurrence.
Each reads that code, a bounded number of
short fields or digits, and fixed input data.
There are $nL^{O(1)}$ such tests and each
possible code position, field or output
position has $L^{O(1)}$ incidences by the
frequency bound in Lemma~\ref{eg:sample}.
The list is formed for all possible codes,
before choosing any.

Apply Lemma~\ref{eg:sample} to this enlarged
universe and expand its parity calls by
\eqref{eg:weight} at precision $P'+1$.
A selected violation of an elementary test
can now be checked directly. The second
calculation returns the exact unsigned count
needed at the first level by uniqueness of
the successful codes. We reduce at the
first precision only after this second
calculation. It remains to bound the cost
of all the elementary counts.
\paragraph{An elementary count with two selection levels.}
Put $g=\lceil n^{1/4}\rceil$. Distribute the
ordinary symbols, word positions and whole
parity rows at each level among $g$ groups.
Balance the numbers of potential occurrences
by adding one row at a time to a least loaded
group. The row lengths, symbol menus and
potential frequencies are polylogarithmic,
so each group has only $n^{3/4}L^{O(1)}$
private bits even if it explicitly writes
all its empty entries. Use the same grouping
of word positions throughout. A possible
word position can store copies of the bounded
number of short fields needed there, using
a local report for the copy. Equality with
a separate field, if required, is one of
the original tests. Use a separate field
for a copy repeated elsewhere and bound
its incidences by the stated hypothesis.

Guess the local contributions to $j,b$ at
each of the two levels and check the totals.
All occurrences of a parity row are together,
so a nonempty row is counted only once.
There are $o(n)$ bits of these guesses.
In the count a selected second-level test
needs the code of its first-level occurrence
and a bounded list of short fields and
output digits. Require the exact values of
these reads, including the empty code if
applicable. Verify locally that the test
is indeed violated. For cross-group reads
use a bin per ordered pair of groups.
A potential address is the occurrence
and operand number, so distinct requests
can be made for the same value. There
are $nL^{O(1)}$ possible addresses and
$nh^{O(1)}$ used ones. Guess the counts
in the bins, and transmit the ranked
subsets of addresses and their replies
of $O(h)$ bits each. For $U$ potential
addresses and $J$ selected ones, the
combined rank length is at most
\[
                O(g^2)+\log\binom UJ
                       =nh^{O(1)} .
\]
This follows by multiplying the binomial
coefficients of the bins. Both sender and
receiver know the public ordering in each
bin. The requester verifies exactly the
addresses its choices require. The owner
checks the values of all its requested
fields and codes.

For an output digit, transmit its requested
index and claimed value to the corresponding
position. Forward these claims along the
word computation of Lemma~\ref{num:digits}.
For precision, keep the step checks on active
positions, lengths and ranks independent of
these requests. Use the actual step addresses
and replies of that proof. A complete word
is bisected recursively. At scale $a$ the
$O(n/a)$ reads for parts of length between
$a$ and $2a$ have $O(ah)$ bits per reply.
The number of possible addresses is bounded
by
\[
                    O(n)\min\{O(n),(1+L^{O(1)})^{2a}\}.
\]
The step, rank and word costs summed over
$O(\log L)$ scales are $nh^{O(1)}$ wires.
A digit request takes $O(h)$ bits including
its offset in a part. On a scale a position
belongs to at most two parts. Send the sorted
request lists with delimiters per read,
using also a guess of the total length per
group pair and scale. Each requested bit
is checked at the complete word by recomputing
its output. These lists add $nh^{O(1)}$
wires as well.

All bin counts and length profiles together
cost $O(g^2\log n\log L)=o(n)$ guess bits.
Reject profiles exceeding the proved bounds.
Each position can be involved in only
$L^{O(1)}$ potential test occurrences.
For the word reads a position can start at
most one right child in its word, and the
word length is polylogarithmic. Consequently
the incidence and the logarithm of local
enumeration time at each group are at most
$n^{3/4}L^{O(1)}$, apart from polynomial
factors in the input for evaluations.
These bounds may be imposed also on the
guessed incoming and outgoing lengths.
The table for a group counts its locally
consistent private choices at the prescribed
incident wire settings. It can enumerate
these choices in polynomial space. The entry
count fits in polynomially many bits.

Use equality tables to subdivide cross-group
wires and handle same-group reads internally.
The result is bipartite, of wire and precision
scale $w=nh^{O(1)}$. The maximum incidence
and the logarithm of the nonpolynomial part
of entry time are below $w^{9/10}$ for large
$n$. Use Theorem~\ref{ori:btc}, with precision
at least $P'+1$ when required. One contraction
costs $2^{O(w/\sqrt{\log w})}N^{O(1)}
=2^{o(n)}N^{O(1)}$. This use of a truncated
ring needs no assumption on contraction of
general integer networks.

All truthful reads, counts and packing profiles
in an elementary count are determined by
the choices being counted, including the
selected occurrences at both levels. Require
canonical padding and valid subset ranks.
Sum over these profiles to compute the count.
Only the initial choices made outside the
counting calls are existential alternatives.
The adaptive queries at either level count
their own universes, without first restricting
a code by a condition that is still to be
tested. In particular the zero selection
in the second expansion simply counts the
enlarged universe. There are two successive
levels of $2^{o(n)}$ calls and polynomially
many pairs of totals per call. Pinning the
short fields successively recovers a witness.
\end{proof}

\subsection{Describing the ranks}\label{eg:ranks}
\begin{proof}[Proof of Theorems~\ref{eg:main} and~\ref{eg:times}]
We construct a short certificate for all integer
values. The ranks used to certify an order have
domain $\{1,\ldots,n\}$, and all other domains
are the supplied lists.

\step{First and last positions}
Give each symbol an integer $x_v$ between
$1$ and $n$. When an instruction on $v$
and a set $T$ of other symbols is active,
use respectively
\begin{equation}\label{eg:ranks-eq}
             -x_v\le\max_{u\in T}(-x_u-1),
      \qquad  x_v\le\max_{u\in T}(x_u-1)
\end{equation}
to forbid first or last position. For each satisfying assignment of a guard
make a copy of the instruction. Append one
target per literal of that pattern, equal to
a high value if the literal fails and a low
value otherwise. Use two values strictly
outside the range of the integer expressions,
after padding their bit lengths. This makes the
instruction vacuous except at the pattern.
Do the same for~\eqref{eg:time}. The high
and low targets depend on the literal alone,
so only two such expressions per bit are
needed however many guards mention it. For a Boolean clause use source zero and
a target $1$ for a true literal or $-1$ for
a false one. For a sparse arbitrary
order test require one of its acceptable
order types by \emph{strict} comparisons
on the tuple. A genuine order gives such
ranks. Conversely breaking ties within
each order preserves every required strict
precedence. No pairwise requirement that
all ranks differ is needed.

\paragraph{Including the component tests.}
Use the reduction of Lemma~\ref{ori:eval}
to a possible graph of polylogarithmic degree,
retaining the conditions on missing edges
and the pinned incidences. On that graph
use the entry and exit description of
Lemma~\ref{num:tour}. In this application
the component size is bounded by a
polylogarithm. The whole-word test can
therefore check the required predicate and
report the identifier of its root. Require
equality of identifiers along every enabled
edge. These checks have only polylogarithmic
total incidence per site and
$nL^{O(1)}$ occurrences. The required parent
and sibling checks are bounded-tuple conditions.
All remaining restrictions on short fields can
be written as prohibitions of bounded tuples
of values. A single field equality or inequality
with a given menu value is a Boolean test of
that field. There are only $nL^{O(1)}$ such
individual tests available as targets. Include
a linear-size cardinality circuit with ordinary
Boolean gates.

Apply Lemma~\ref{eg:threshold} separately to
each sign in~\eqref{eg:ranks-eq} and~\eqref{eg:time}
and to the bounded-tuple restrictions. The
ordered data supply only $O(n)$ ranks and
their shifts by one. For a Boolean condition
on ordinary short fields, expand each forbidden
tuple as a disjunction of inequalities to
fixed field values. Thus the number of distinct
expressions, including targets from such conditions,
is $nL^{O(1)}$. Keep the
sparse tests separately. Each remaining
constraint is a bounded Boolean combination
of conditions on individual fields, integer
comparisons, unary bounds and the sparse tests
of component identifiers. A required disjunction
on the integer variables uses comparisons of
the form $x_i+d\le x_j$ with $d\ge0$.
For the negative sign in~\eqref{eg:time},
interchange $i$ and $j$. Each order type in
an additional tuple test requires a conjunction
of strict comparisons, so it uses the same form
with delay one.
The new inequalities for recorded thresholds
compare the old targets with constants.
The lists have size $nL^b$ for some fixed
$b$. In all these steps branch alternatives
are existential. There is no counting across
different sparsification outputs.

\step{Pin the frequently read values}
Let $nL^b$ now bound the number of remaining
incidences, increasing $b$ if needed. Include a
local copy of each bit selecting an integer's
domain and require equality to the original bit.
This uses $O(n)$ copies. Let $L^a$ bound all
integer bit lengths, increasing $a$ to cover the
address length and the needed additions. Guess
and substitute the values of integers and short
fields with more than $L^{a+b+4}$ incidences.
This costs $O(n/L^4)$ bits. Check the value of
every pinned integer against its selected list,
and keep the pin at the owner of a field still
used inside a word. All identifier tests on
components already have low incidence.

\step{A canonical solution for a choice of alternatives}
For the proof fix a satisfying assignment of
a sparse system. Keep the short fields, all
Boolean choices and the pinned values fixed.
Choose one true alternative in each required
disjunction, retaining every comparison of a
chosen conjunction. In particular choose one
strict order type for each satisfied order
test. There is no algorithmic guess per
disjunction.

After the substitutions we have unary lower
and upper bounds and arcs $i\to j$ of delay
$d\ge0$ requiring $x_j\ge x_i+d$. Every arc
within a strongly connected component has
delay zero, by summing around a directed cycle.
All the variables in that component are equal.
Contract these components for the proof only.
Give each variable the common lower bound
$-2^{L^a+1}$ as well. In a topological order
of the contracted graph put
\begin{equation}\label{eg:earliest}
\begin{aligned}
 \ell_C &=
   \max\big(\{\text{unary lower bounds in } C\}
          \ \cup\
        \{z_D+d: D\to C\text{ has delay }d\}\big),\\
 z_C&=\min\left\{z\in\bigcap_{i\in C} L_i:
                              z\ge \ell_C\right\},
\end{aligned}
\end{equation}
where $L_i$ is the selected list for $x_i$.
By induction the old common value belongs to
this intersection and is at least $\ell_C$.
Thus the minimum exists and is no larger than
the old value. In particular it respects every
upper bound. The new values satisfy all retained
comparisons, hence all the disjunctions.

Choose just one attaining term in $\ell_C$,
using the actual endpoints of an incoming arc.
The chosen arcs form a directed forest after
contraction. Within $C$ take a spanning tree
of the zero-delay arcs, ignoring directions,
rooted at the vertex where the chosen bound
enters. Combining these trees and the chosen
arcs gives a forest on the \emph{individual}
variables. It may have large trees consisting
entirely of ties.

\step{Cut the forest at individual vertices}
Use $B=\lceil L^{a+4}\rceil$. In postorder
mark a vertex whenever more than $B$ unaccounted
vertices accumulate below it, counting the vertex
itself. Pass zero to its parent in that case.
There are $O(n/B)$ marks and every piece of
the remaining forest has at most $B$ vertices.
Guess the marked indices and their values from
\eqref{eg:earliest} at a cost of $O(nL^a/B)=o(n)$
bits. Check their lists as for earlier pins.

A tie tree cut by marks need not send a list
intersection to another piece. Each nonempty
remaining fragment has an edge of that very
tree to a marked vertex. Reroot the fragment
at such an edge and copy the marked value.
A tree with no mark lies wholly in a single
piece and uses~\eqref{eg:earliest} there.
An incoming arc still refers to its actual
source vertex, in that piece or at a mark.
In particular the source value is available
even if its own tie tree has been split.

\step{Evaluate and recover}
The algorithm can describe all these possibilities
using short fields. An equality-tree edge refers
to a zero-delay comparison in either direction.
An entering bound names an incident comparison,
an incident constant or the common lower bound.
A fragment copying a mark specifies the incident
edge to that mark. All choices are from the
sparse systems after pinning, so every position
has $L^{O(1)}$ possibilities.

Use the entry and exit traversal of
Lemma~\ref{num:tour} for the chosen edges within
each piece, with the equality edges distinguished.
Require a forest of order at most $B$ per tree.
A word checks the proposed partition into tie
trees, rejects cyclic dependencies between them,
and computes the values in dependency order.
For a copied value it checks membership in
every list of its fragment. For an intact tree
it intersects the lists and takes the least
common value meeting its reported bound.
An address to a mark already supplies a fixed
value. The word rejects a missing reference or
an empty choice. All computations are polynomial
in the input and the word length.

The resulting digits and the original sparse
comparisons now fit Lemma~\ref{eg:compare}, with
separate word positions for the component and
integer calculations. An arc test $x_i+d\le x_j$
reads the digits of the shifted value from $i$
and those of the unshifted value from $j$.
The list of needed offsets at each unpinned
position is bounded by its remaining incidence. Every reported value is in
its domain and every sparse condition is checked.
The algorithm need not verify that the proposed
equality trees were the true strongly connected
components or that each incoming bound was a
maximum. Those choices show existence of a
successful word description. Soundness follows
by evaluating all required comparisons and
breaking ties in the orders as above.

Minimize the cardinality by threshold tests
on the Boolean counter. Recover a successful
branch and short fields by fixing them successively,
evaluate its words, and sort each list of present
symbols by its resulting ranks.
\end{proof}
\section{Unbounded lists and a join within each component}
\label{eg:label}

Here is one use of the ability to impose equality
among listed integers. In the following graph test
the number of possible labels on a single edge
can be much larger than the order of the graph.

A \emph{join} is an associative, commutative and
idempotent operation $\vee$ with an identity
element $0$. Write $a\le b$ when $a\vee b=b$.
Then $a\vee b$ is the least common upper bound.
A fact is one element of this partially ordered
set. We can test on a list of facts whether
their join is allowed, and whether it dominates
a further fact, in polynomial input time. The
allowed elements form a downward-closed set
containing $0$. Suppose that along any sequence
of input facts the running join starting at $0$
changes strictly at most $r$ times, for a fixed
$r$. We need this bound only until rejection.
For instance, for the operation of taking the
sum of vector spaces we can reject as soon as
the dimension exceeds a fixed limit.

\begin{theorem}[Component joins]\label{eg:joins}
Give undirected graphs with $O(n)$ vertices in
total and $O(n)$ Boolean choices. Presence of a
vertex, an edge or a fact at a vertex may depend
on a bounded Boolean pattern, with the presence
of both ends required for an edge. We can use
any number of alternative patterns. Each graph
has its own join as above. Require the join in
each surviving component to be allowed. Deterministic
decision, optimization of a Boolean cardinality
and recovery take $2^{o(n)}N^{O(1)}$ time. These
tests may share the Boolean choices of
Theorem~\ref{eg:times}.
\end{theorem}
\begin{proof}
\step{A few facts at each position}
Split alternatives into separate occurrences and
include presence of the site in the guard of a fact.
In any fixed order at each vertex select the first
active fact increasing the join of the facts already
selected there. Use a dummy at the end when there
is no such fact. Repeat for $r+1$ rounds on taking
$r$ large enough to bound the number of strict
increases of a legal join. A vertex whose join is
legal has finished by then.

We describe how to obtain a linear number of
possible winners, and how to check the answers.
Use Corollary~\ref{val:first} on all vertices at
once. Give each offered winner a flag. After
earlier choices have been made, a new entry
requires its ordinary guard and nonredundancy
at that vertex. For each possible tuple of
earlier flagged entries, the latter condition
is known. Take the disjunction over those tuples
by sums of their flag products. This is a
bounded-degree activation at the intended choices.
Use a separate call at each round. There are
only constantly many successive rates.

In the verification require one chosen entry per
vertex and round, using linear total circuit size
for the exactly-one conditions. For each tuple
of choices at a vertex require that every chosen
real entry be active, that the local join be
allowed, and that every active input fact there
be dominated by the chosen join. Test the last
condition separately for each original occurrence.
For a fixed tuple dominance is a public test.
The resulting clauses use at most a constant
number of flags and input bits. A dummy requires
no fact. These checks suffice on every branch,
whether or not a proposed choice was really first.
They give exactly the local join, and the greedy
choices prove coverage for every accepting setting.

\step{Choose a common upper bound}
Within each graph index the allowed joins of at
most $r$ retained real occurrences, including the
empty join. Retain the representing tuples, so
we need not identify equal joins. The number of
indices is at most
\[
                    (1+O_\epsilon(n))^{O(r)} .
\]
Every allowed component join occurs, since it
is the join of the chosen local occurrences and
at most $r$ strict increases suffice. Give each
vertex an integer variable with this index list
as its domain. Across every enabled surviving
edge require equality. At each retained real
occurrence introduce another integer variable
whose list consists of the indices dominating
that fact. Give it a private dummy value in
addition. When the occurrence is selected require
equality to its vertex's variable. A dummy value
can then never witness this equality.

Each surviving component is thus given one
allowed upper bound for all its facts. Its actual
join is allowed by downward closure. Conversely
the actual join supplies the indices on a feasible
solution. Use Theorem~\ref{eg:times}. The numbers
of variables and auxiliary flags are linear at
each fixed rate and the indices have logarithmic
length. The calls for the original order tests
and for these labels can be made in one instance.
Interleaving rates gives the claimed bound.
\end{proof}

\begin{corollary}[A prescribed purchase domain]\label{eg:domain}
In an arbitrary undirected graph restrict purchases
to $p$ vertices. A fact may be put on a nonempty
connected support of fixed bounded size. It applies
when its guard holds and the whole support survives.
Use $m$ Boolean controls, bounded Boolean patterns
and the join test of Theorem~\ref{eg:joins}. With
unit prices the time bound is deterministic
$2^{o(p+m)}N^{O(1)}$. With positive integer prices
it is $2^{o(k+p+m)}N^{O(1)}$.
\end{corollary}
\begin{proof}
Form the torso on the possible buyers. For a fact
meeting them include survival of its full support
in its guard and place it at one member in the
torso. A fact outside the domain belongs to a
single permanently held component. Check the
facts of that component also by themselves.
An illegal join has a witness of at most $r+1$
active facts, by taking the strict increases
up to the first failure. Forbid each such tuple
by a clause. Send copies of all facts in the
component to all its torso neighbors.
If a neighbor survives, the surviving neighbors
lie together in the torso. Repetitions have
no effect by idempotence. This gives exactly the
required joins. Add the budget and use
Theorem~\ref{eg:joins}, with the heavy choices
of Section~\ref{wp:heavy} for integer prices.
\end{proof}

For a matrix of bounded rank representing
compatibility by its zero entries, take the join
of rows to be their linear span. Declare a span
allowed when some column functional vanishes
on it. For a componentwise dimension bound $d$
in an arbitrary vector space, take the same
join and stop after the first $d+1$ independent
vectors. The availability of a small purchase
domain is a separate question. In particular
Theorem~\ref{eg:joins} uses no hypothesis on
induced paths or on a layout of the input.

\section{Adding arbitrarily many chordality requirements}
\label{eg:overlay}

Let $R$ be a ground of primary names. Take any
number of graphs $G_i$ on subsets of a common
ground containing $R$, each with its own adjacency
relation. In each $G_i$ specify a set $A_i$ of
shared vertices, including every occurrence of
a primary name and of a name used by another
graph. There is no repeated name inside one
graph. We ask for one purchase $X$ through
the unit budget $k$ making every $G_i-X$
chordal. Fix a constant $a$. We require
\begin{equation}\label{eg:alpha}
                         \alpha(G_i[A_i-X])\le a
                            \quad\text{for every }i .
\end{equation}
If the bound holds on the input there is
nothing further to impose. In general we
add bounded hits on the independent
$(a+1)$-sets. There may be protection and
further bounded positive clauses on any
names.

\begin{theorem}[Shared vertices of bounded independence]
\label{eg:joint}
On one arbitrary graph on $R$ impose any family
of the $256$ masks, with a separate order for
each. Together with the secondary conditions
above, this takes deterministic $\rateK$ time, including minimization through $k$ and
recovery. The primary test can be omitted.
The preliminary lists for this result can
be constructed at every fixed rate without
a fast numerical solver.

Alternatively, on $R$ impose principal deletion
to total balance for the fixed number of matrices
of Theorem~\ref{tu:main}. The search bound
becomes $2^{o(k+r)}N^{O(1)}$ with its exception
parameter $r$. Neither time bound charges for
the sum of the sizes of the shared sets. The common-graph
mask case and the case of one symmetric matrix admit
polynomial kernels by Corollary~\ref{si:matrix}.
With distance heredity as primary predicate,
deterministic $\rateK$ search and a polynomial
kernel also hold.
\end{theorem}

\subsection{A common verifier}

\begin{lemma}[One order on each private part]\label{eg:holes}
On a prescribed purchase domain of order $p$,
all the secondary conditions have an equivalent
description by bounded-width clauses and first-position
instructions with at most $p$ order symbols in
total. It uses one purchase bit per eligible
name and is constructible in polynomial time
for fixed $a$.
\end{lemma}
\begin{proof}
Suppose the purchase domain has size $p$. All other names
stay. Use one Boolean bit per possible
purchase. We only need an order on eligible
\emph{unshared} vertices, whose total number
is at most $p$. Call them the marks. Keep
every unlisted position as protected in the
following tests.

\step{Holes with few marks}
Include the clauses for~\eqref{eg:alpha}, setting
each unlisted bit to zero. A surviving hole
then contains at most $2a+1$
eligible shared positions. Indeed any subset
of $s$ positions of an induced cycle contains
an independent set of size at least
$\lfloor s/2\rfloor$. For each graph forbid
every choice of up to three marks and up to
$2a+1$ eligible shared positions which, when
put with all protected sites of that graph,
induces a nonchordal graph. This includes
zero choices on either side.

\step{Forbidding a first position}
For three distinct marks $u,v,w$ and each
such set of eligible shared positions, test
whether there is an induced $u,w$ path through
$v$ on the protected vertices and the chosen
positions, including the three marks. Omit
contexts already forbidden. In a chordal
context this is a polynomial test. Walk on
ordered adjacent pairs, remembering passage
through $v$, requiring that each consecutive
triple induces a path. Every such walk is
induced. Inductively, if a newly appended
vertex had an earlier contact besides the
preceding vertex, its last such contact would
give a triangle at a turn or close a hole.
Returning to an earlier vertex gives a
reversal, triangle or a cycle contradicting
inducedness of the preceding path. Thus the
walk test is exact.

Whenever a path exists forbid $v$ to be first
of the three marks, guarded by the presence
of the indicated sites. In symbols require
\[
  u,v,w\text{ and the indicated shared vertices survive}
           \quad\Longrightarrow\quad u<v\ \lor\ w<v ,
\]
where $<$ is the order of the marks in that
graph. The restriction of a perfect elimination
order works on every
successful assignment. A minimum interior
position earlier than both endpoints would
have two later nonadjacent neighbors on the
path. Conversely on a remaining hole with
at least four marks take its earliest mark
and the nearest mark on either side. The
arc through the earliest one is induced,
since the opposite arc has another mark.
The shared positions of the hole give one
of the tested choices, a contradiction.
This proves the equivalence with one
order per graph and at most $p$ symbols
in total. In particular a graph with no
marks needs only the bounded hits. Enumerating
the contexts costs polynomial time for fixed
$a$, including the reachability tests on ordered
pairs inside each chordal context.
\end{proof}

\begin{corollary}[Two elimination tests together]\label{eg:both}
On a prescribed set of $p$ eligible names the
secondary conditions above, a fixed number of
transitive orientation tests and a fixed number
of the bipartite incidence tests of
Theorem~\ref{ib:main} can be checked together
in deterministic $2^{o(p)}N^{O(1)}$ time
with one purchase bit per name.
\end{corollary}
\begin{proof}
Use Lemma~\ref{eg:holes} for the chordal layers.
For the incidence use Lemma~\ref{ib:extreme}
with $q=4$. Its small-hole clauses involve
at most eight eligible names. The remaining
instructions~\eqref{ib:flanks} forbid the
middle of three symbols to come first,
conditional on at most nine survival bits.
Thus both elimination tests have exactly the
form required by Theorem~\ref{eg:main}.
No order among the protected positions has
to be encoded.

For each orientation use the component
tests of Theorem~\ref{ori:prescribed} on
these same bits. Each primary mask can include
one chordal test in either polarity with
no shared set within that test, using all
eligible sites as marks. There are only a
fixed number of these additional orders.
Use Theorem~\ref{eg:main} with the bounded
Boolean clauses, a single counter and the
shared variables. Combine the fixed rates.
Every positive branch is checked on its
actual purchase, and each valid purchase
is covered on some branch.
\end{proof}

\subsection{One comparison of the prices}\label{eg:moving}

\begin{proof}[Proof of Theorem~\ref{eg:joint}]
Write $I_i=V(G_i)-A_i$. The $I_i$ are
pairwise disjoint and disjoint from $R$.
Follow a feasible reference $X$ in the
proof. First restrict the number of
secondary graphs needing a private decision.

\paragraph{Selecting the graphs.}
Give graph $i$ one token. For every
$J\subseteq A_i$ of size at most $2a+1$
for which $G_i[I_i\cup J]$ is nonchordal,
require a purchase among $J$ or the token.
The original purchases plus tokens of
graphs with a purchase in $I_i$ suffice
at cost at most $2k$. Include all positive
hits and the independence clauses. Apply
Lemma~\ref{S:lem:positive}. Keep graphs
with offered tokens. Restrict all original
positive hits and independence clauses to
the offered physical sites. For discarded
graphs retain each token clause restricted
to its offered physical sites alone. On a
covering branch all these requirements still
hold at $X$. They suffice for the discarded
graphs under any future decisions. A hole
would use a set $J$ of the indicated size
and would have existed with all of $I_i$
restored.

\paragraph{Finding private graphs which are chordal.}
There are now $O_\epsilon(k+1)$ retained
graphs. On the disjoint union of their
$G_i[I_i]$ use Theorem~\ref{ws:lists} at
cap $k$, ignoring protection for this one
calculation. The reference suffices for
this task. Delete an entire offered list
temporarily and check chordality. Keep
any successful list as a preliminary
modulator, or reject this branch if there
is none. Promote each of its sites to
the public part of its own graph. The new
private graphs on grounds $F_i$ are chordal,
and still disjoint from each other and $R$.
The sum of the public independence numbers
on choices satisfying the retained clauses
is bounded by $a$ times the number of
retained graphs plus the total number of
promotions. This is linear at the chosen
rate.

\closingpiece{338pt}
\paragraph{Paying once.}
Apply Corollary~\ref{shore:plus} to the retained tests.
Use all the restricted hits, including those standing
for discarded tests, and take the physical names offered
in the selection step as the observation set $D$. The
ground $R$ is disjoint from the remaining private sets.
If there is no primary predicate use
Theorem~\ref{shore:overlap} alone.

For any family of masks on one graph,
Corollary~\ref{ws:intersect} provides the required
lists on $R$ with observations $U$. This construction
needs no fast numerical solver. For distance heredity take the lists of
Theorem~\ref{dh:record} with the same observations.
For matrices use Theorem~\ref{tu:main} first to find a preliminary
repair through $k$ on the primary instance alone.
Add the at most $2r$ exceptional names of
Section~\ref{wp:heavy} and the observations $U$.
By Theorem~\ref{tu:compression} this gives the
required lists at scale $k+r+|U|+2$. This preliminary
call may use the numerical solver.

In all cases the combined list covers a joint
repair of no greater physical price. Its size is
$O_\epsilon(k+1)$ or $O_\epsilon(k+r+1)$, respectively.

Verify each list on the \emph{original} graphs
by Corollary~\ref{eg:both}. For a matrix use
one incidence per layer, sharing the bit of
each index between both shores. For graph
orders translate the primary masks by
Theorem~\ref{ord:dict}. Identical masks need
only one test, so there are at most $256$
primary orders on $R$.
Use triangle hits with chordality in the
forest case. For the distance-hereditary primary
test add the clauses and one further order of
Lemma~\ref{dh:domain} to the call to
Theorem~\ref{eg:main}. The number of successive list
selections and rate allocations is fixed.
Threshold search and pinning give the
remaining conclusions.
\end{proof}
\clearpage
\unit{landmarks}{Preserving every minimal repair with path landmarks}
\section{When the list must keep the given repair}\label{lm:intro}

There is a difference between finding \emph{a} cheapest set
and preserving \emph{every} minimal set. Consider $k$ disjoint
odd holes, each of length $m\ge5$. Comparability deletion has
$m^k$ minimum solutions on this graph. A list of at most $Ck$
vertices contains at most $C^k$ of them, by multiplying the
list sizes on the holes. Even $2^{\epsilon k}N^c$ such lists
will fail for large $m$ if $k$ exceeds the degree in $m$ of
the input polynomial. The exchanges of Section~\ref{chap:ordprice}
allow us to choose which solution to keep.

We give a different answer when each long path comes with
a few specified positions. Two applications of the same
local description will be useful. One encodes a repair by
rational equations. The other checks repairs on a list
without solving a general system of rational equations.

For example, suppose deleting the landmarks leaves
a disjoint union of cliques in each layer. Neither a disjoint union of cliques
nor its complement contains an induced path on
four vertices. Thus every such path before deletion
meets a landmark in either polarity. There is no restriction on how
many of the same names the cliques in different
layers may use.

\paragraph{The input.}
Take any number of graphs on subsets of a common set of
names. A name occurs at most once in each graph. Some names
are protected. The other names form a set $E$ and have
positive integer prices. A set $X\subseteq E$ of price at
most $k$ removes its members in all graphs, paying once
for each name. Each graph has its own ordered triple mask.
We also allow positive purchase clauses of fixed width.

Use Theorem~\ref{ord:dict} to make three kinds of requirements.
For each bounded prohibition require a hit on its eligible
names. This includes all failures on at most six vertices
for the masks with at most five survivors. Use a chordality
test in its required polarity, adding triangle hits for a
forest. Finally use one or two transitive orientation tests
in the required polarities. We call each chordality or
orientation test a layer. A graph requiring both orientations
gives two layers.

Fix an integer $\ell\ge 1$. In each layer supply a set of vertices
called \emph{landmarks}. A protected vertex can be a
landmark. In the graph to
be tested every induced path with at least $\ell$ eligible
vertices must contain a landmark. For an orientation layer
require this also in the complement. An eligible
landmark may be bought. The path condition refers
to the graph before the purchase. Between two eligible vertices the path may contain
arbitrarily many protected vertices. Put
\[
 h=\sum_{\text{layers }i} \#\{\text{landmarks in }i\},
 \qquad t=k+h+16 .
\]
We count landmark occurrences. We charge nothing for
repetitions of the other names.

\begin{theorem}[A common system for all the masks]\label{lm:main}
For fixed $\ell$ and clause width the following hold.
\begin{enumerate}
\item In polynomial time one can construct a single system
of the form in Section~\ref{lm:erase}, with $O(t)$ scalar
controls and order symbols in total and at most $h$ unknown
vector rows. For every purchase $X$ through the cap the
system on that same $X$ is feasible if and only if $X$
meets all requirements.
\item At each fixed $\epsilon>0$, deterministic
$O_\epsilon(2^{\epsilon t}N^c)$ time gives lists of
$O_\epsilon(t)$ names. For \emph{each} inclusion-minimal
repair of price at most $k$, one list contains the entire
repair. The exponent $c$ is independent of $\epsilon$.
There is also a single polynomial-size list in polynomial time.
\item There is a deterministic polynomial decision compression
into $\mathsf{NP}$, and a polynomial kernel for the family
problem.
\end{enumerate}
\end{theorem}

\begin{theorem}[Searching on shared names]\label{lm:fast}
Under the same hypotheses, decision, minimization through
$k$ and recovery take deterministic $2^{o(t)}N^{O(1)}$ time.
\end{theorem}

For example, without protection we can take a maximal packing
of disjoint induced paths on $\ell$ vertices, in each required
polarity separately. Use the union of their vertices in the
layer. These are landmarks, found by enumeration. If $\pi$
is the sum of the corresponding maximum packing numbers,
both theorems apply at scale $k+\pi+1$ without supplied sets.
No maximum packing is needed. Below in
Proposition~\ref{lm:packing} we give a construction
when protected vertices are present as well, with
a different packing parameter.
Corollary~\ref{lm:incidence} also permits tests of total
balance on the same names. We will count distinct repairs
in Theorem~\ref{lc:allcounts}. The parameter differs from the
deficit in~\eqref{ori:excess}. Even the same large set of
eligible names in every layer costs nothing here if the
specified paths are absent.

\begin{proposition}[Finding landmarks around protected sites]\label{lm:packing}
In each required graph and polarity consider the following
ordered $\ell$-tuples of distinct eligible names.
\begin{enumerate}
\item Nonconsecutive entries are nonadjacent.
\item Consecutive entries can be joined by a path with
protected interior. No internal vertex of that path
is adjacent to any other entry of the tuple.
\end{enumerate}
If $\pi'$ is the sum over graph layers and required
polarities of the maximum numbers of disjoint tuples,
one can find valid landmarks of total size at most
$\ell\pi'$ in polynomial time for fixed $\ell$.
In the absence of protection these tuples are
precisely induced paths on $\ell$ vertices.
\end{proposition}
\begin{proof}
For each consecutive pair discard all other eligible
vertices and every protected neighbor of a different
tuple entry. Test reachability between the pair.
These tests are independent. A single induced path
containing at least $\ell$ eligible vertices supplies
a passing tuple by taking $\ell$ consecutive eligible
vertices in path order. Its internal segments have
the two properties. Thus a maximal disjoint family
of passing tuples in each polarity suffices. We
need no converse about joining separately found
segments through protected vertices.
\end{proof}

\paragraph{Plan of proof.}
We first explain why erasing columns can be analyzed by
looking at two supports. We then describe a test for each
orientation. It compares two locally defined rows, without
assigning absolute values to them. We normalize these rows
to prove Theorem~\ref{lm:main}. Section~\ref{chap:landsearch}
returns to the differences themselves and proves
Theorem~\ref{lm:fast}. In particular, there is no assumption
of a fast algorithm for general rational feasibility.
\section{Which erased columns must be remembered?}\label{lm:erase}

A purchase can affect an equation in two ways.
It can deactivate the entire equation and it can erase
a column from every other equation. A column whose
restoration causes no new constraint can still make
the old equations inconsistent.

There is one data column per eligible name and any
number of permanent columns. Write $D$ for all columns. On a purchase $X$, the
unknowns are a tuple $\theta$ of rational numbers, some
total orders on disjoint sets of symbols, and a rational
matrix $Z$ with $p$ rows and column set $D-X$.
A record has a guard $J\subseteq E$ of bounded size.
The record is active if $J\cap X=\varnothing$.
Each active record requires one of the following,
specified by the record.
\begin{enumerate}
\item A scalar identity $f(\theta)=0$.
\item A vector identity
\begin{equation}\label{lm:row}
             A_i(\theta) Z=B_i(\theta)|_{D-X},
\end{equation}
where $A_i$ is a row of length $p$ and $B_i$ is
a row of length $|D|$. The right side retains just
the currently surviving columns.
\item A specified symbol is forbidden to come first
or forbidden to come last in a bounded tuple of
distinct symbols of one order.
\end{enumerate}
All polynomial entries have bounded degree. In particular
$f=1$ forbids the guard. Symbols may stay in an order even
when all records mentioning them are disabled.

For example, take one unknown row and the two
unconditional equations
\[
     Z=(1,0)|_{D-X},\qquad Z=(1,1)|_{D-X}.
\]
The second column must be erased. No guard detects
its restoration. Conversely a name occurring in
a singleton guard with $f=1$ must be bought even
when its column is identically zero.

\begin{lemma}[Two supports]\label{lm:two}
If $p$, the number of controls and the number of order
symbols are $O(t)$ and $k\le t$, the list assertions of
Theorem~\ref{lm:main} hold for every inclusion-minimal
feasible purchase in this system.
\end{lemma}
\begin{proof}
Fix such a purchase $X$ and a witness. Write $L=D-X$.
Give the columns distinct integer identifiers and let $g_X$
be the monic polynomial with precisely the identifiers of
$X$ as roots. Its at most $k+1$ coefficients are hidden
controls, as usual capping the degree at $|E|$. In the
following polynomials we write $g_X(v)$ for evaluation at
the identifier of $v$. Let $g_X(J)=\prod_{v\in J}g_X(v)$.

\step{First support, columns outside the span}
Stack the rows $g_X(J_i)B_i(\theta)$ of all vector records
in a matrix $W$, with \emph{all} columns. On $L$ its rank
is at most $p$ by~\eqref{lm:row}. On $D$ it is at most
$r=p+\min(k,|E|)$. Put
\[
 H=\{v\in D: W_{\cdot v}\notin
             \operatorname{span}\{W_{\cdot w}:w\in L\}\}.
\]
In particular $H\subseteq X$. We show how to cover $H$
without guessing any records.

On the column space of $W$ take a functional
vanishing on the span of the columns of $L$
and nonzero on every column outside that span.
In the annihilator, the excluded choices lie
in finitely many proper subspaces. If $H$ is
empty take the zero functional. Applying it to
$W$ produces a row with support exactly $H$.
We cannot afford one hidden coefficient per
input record. Apply the projection of
Section~\ref{val:projection} on the left of $W$,
to $r$ rows over $\mathbb Q(u)$ with $u$ a
public indeterminate. Write $P$ for the projection.
Since $\operatorname{rank}W\le r$, the row spans
of $PW$ and $W$ agree over $\mathbb Q(u)$.
Hence with just $r$ hidden coefficients in a row
$\lambda$ we have
\[
                       \operatorname{supp}(\lambda PW)=H .
\]

These are bounded-degree tests in $O(t)$ controls. Their
support has size at most $k$. Apply Lemma~\ref{S:lem:basis}.
The coefficient calculations there also work over
$\mathbb Q(u)$, by the same exterior products. The public
degrees of the entries are polynomial in the input length.
At level $j$ the degrees of products grow by at most a
factor $j$. One can use the rational function elimination
of Lemma~\ref{val:pivot} or fraction-free elimination with
the usual minor bounds. There is only one public variable
here.

\step{A common extension}
For each $v\in X-H$ choose rational coefficients
and extend the witness by
\[
   W_{\cdot v}=\sum_{w\in L}c_{wv}W_{\cdot w},
   \qquad Z_{\cdot v}:=\sum_{w\in L}c_{wv}Z_{\cdot w}.
\] The extended $Z$ satisfies \emph{every previously
active} vector record on $D-H$, by linearity and the nonzero
guard factor. This works simultaneously for all the columns
being restored.

\step{Second support, newly enabled records}
If $v\in X-H$ is restored by itself, the fixed controls,
orders and extended rows must fail a record. The preceding
paragraph implies that it has $v\in J$ and no other purchase
in $J$. We need only test the same rows, orders
and scalars against such a guard. Use, for each
$v\in J$, a test with multiplier
$g_X(J-\{v\})$. For a scalar failure multiply it by $f$.
For a vector failure number the columns from zero and set
\[
       \omega_w=g_H(w)u^{\operatorname{index}(w)},\qquad
       y=Z\omega|_{D-H}.
\]
Use the coefficients of $g_H$ and the $p$ entries of $y$
as additional hidden controls. The test multiplies the
guard multiplier by
\[
 \begin{aligned}
 A_i(\theta)y-B_i(\theta)\omega
      &=\sum_{w\in D-H}\!
           \big(A_i(\theta)Z_{\cdot w}-B_{iw}(\theta)\big)
                     g_H(w)\,u^{\operatorname{index}(w)} .
 \end{aligned}
\]
With the intended controls this detects a failure anywhere
on $D-H$. Distinct powers cannot cancel, since the witness
and its extension were rational and independent of $u$.
In particular it detects the failure on $L\cup\{v\}$.
For a name outside $X$, a nonzero guard multiplier would
mean the record was already active. The extension rules out
a failed test there.

For an order record require in addition to the nonzero guard
multiplier that the prohibited extreme occur. Use~\eqref{ib:extreme-monomial}
with $c=1$ and a second pair of controls in reverse
order for a last-position test. Multiply an ordinary
nonzero test by $z^{-1}$. Apply
Lemma~\ref{ib:valuation} over $\mathbb Q(u)$.
The auxiliary indeterminate $u$ distinguishes
the coordinates above and is independent of $z$.

This second support lies in $X$ and contains $X-H$. Taking
unions over pairs of lists from the two calculations at
half the rate proves the assertion. At level one take just
the two polynomial lists. Both choices give subsets of
the physical ground. Neither uses an oracle for
feasibility of rational polynomial equations.
\end{proof}
\section{Differences read on a prime quotient}\label{lm:local}

Consider one orientation layer. Write $G$ for the graph to
be oriented, $H=\overline G$, and $F$ for the protected
vertices. In this section $E$ refers to the eligible names
of this layer. A context $G_J=G[F\cup J]$ keeps \emph{all}
of $F$. We use
\[
                   b=10(\ell+6),\qquad C=100b .
\]
Even the number of contexts through $C+b+1$ eligible names
is polynomial for fixed $\ell$.

\subsection{A reference and what it determines}
A reference will reduce a local orientation choice to
a single sign. Use the modular decomposition recalled in
Section~\ref{ori:slots}. An induced prime graph $P$ of
order at least four meets distinct children of its least
containing strong module, one vertex per used child. Indeed
two or more vertices in one child would give a proper
nonsingleton module of $P$. The quotient contains $P$,
so is neither complete nor empty. In particular any two
distinct vertices of $P$ determine that prime node by
their least common ancestor.

In each $G_J$ with $|J|\le b$ consider every pair of
distinct landmarks in $F\cup J$. When their least common ancestor
is prime, take one transversal of its children containing
the pair, by a fixed rule. We call this induced prime
graph with its pair and guard $J$ a \emph{reference}.
Fix a directed version $f_P$ of one edge of each reference.
The sign of the reference is $+1$ if that direction is used
and $-1$ otherwise. A reference is active if its guard
survives.

Two induced prime graphs are \emph{linked} if they have the
same prime node. This relation on graphs already present
persists on adding vertices. Indeed the members of a
transversal of the original node still meet distinct
children of a common prime node. Change the transversal
one representative at a time. Successive transversals
share at least two sites and hence determine the same
node in the enlargement. Every choice of two sites in
different original children occurs on some transversal.
This proves persistence, including for prime graphs that
use just a subset of the children.

\paragraph{Comparing sets.}
It is useful to read a reference as a whole. Take nonempty
sets inducing connected graphs in $H$, allowing singletons.
For such sets $W,P$, in a transitive orientation of $G$ put
\[
 c(W,P)=
 \begin{cases}
   1 &\text{if every member of $W$ is below every member of $P$},\\
  -1 &\text{if every member of $P$ is below every member of $W$},\\
   0 &\text{otherwise}.
 \end{cases}
\]
The first two cases together mean precisely a disjoint
complete join in $G$. At a fixed vertex the direction of
a complete join propagates along nonedges on the other
side. Apply this in both sets. Moreover the strict relation
so obtained on the sets is transitive, even if some sets
intersect. Indeed all comparisons propagate through any
member of the middle set. Prime graphs of order at least
four are connected in both polarities, so they supply
positions of this order.

In particular $c(\{w\},P)=0$ whenever $w\in P$.
If $w$ lies strictly above all of $P$ and strictly
below all of $Q$, then
$c(\{w\},Q)-c(\{w\},P)=2$. The sum around a rim in Section~\ref{lm:rebuild}
will use the actual integer differences.

\begin{lemma}[A determined difference]\label{lm:reading}
Let $P,Q$ be linked in a context, and enlarge it by
a set $W$ as above. Among transitive orientations
of the enlargement, fixing the sign on $P$ determines
both the sign on $Q$ and the difference
$c(W,Q)-c(W,P)$. These two signs need not be equal.
Reversing the first sign negates both outputs.
\end{lemma}
\begin{proof}
The sign fixes the orientation of the common prime quotient
in the enlargement~\cite{spinrad,mrs:orient}. Let $M$
be its strong module. If $W$ misses $M$, every point of
$W$ either misses $M$ or sees it entirely. In the latter
case its direction is uniform on $M$. Thus the difference
is zero. Otherwise take $w\in W\cap M$. If $c(W,P)$ is
nonzero, its direction can be read on an edge from $w$
to a member of $P$ in another child. There is such a
member since $P$ crosses children. Whether the value is
zero follows from the graph alone. This determines both
terms separately.
\end{proof}

For a context containing the guards of linked references
$P,Q$, tabulate
\begin{equation}\label{lm:tab}
       d_{J;P,Q}(W)=c(W,Q)-c(W,P)
             \quad\text{with the sign of $P$ positive}
\end{equation}
in $G_J$ enlarged by $W$. Use zero if there is no such
orientation. Each table entry is computable in polynomial
time by transitive orientation and reversal. A negative
sign on $P$ negates the answer. The notation also
applies when $W$ meets the old context. The
enlargement takes the union of the vertex sets.

\subsection{The local test}\label{lm:tests}
Give every active reference $P$ a sign $s_P$ and an
arbitrary rational row $Y_P$ on the surviving vertices.
Use the following requirements on each surviving context.
\begin{enumerate}
\item For $|J|\le C+1$, $G_J$ must have a transitive
orientation respecting every reference sign whose guard
is contained in $J$.
\item For $|J|\le C$ and two such references linked in
$G_J$, require
\begin{equation}\label{lm:diff}
         Y_Q(w)-Y_P(w)=s_P d_{J;P,Q}(\{w\})
               \qquad\text{for every surviving }w .
\end{equation}
\end{enumerate}
The first test is local even if a context has many
references. Check orientability, then check sign
compatibility in pairs on the same prime quotient.
Each sign fixes just the reversal of one quotient.
The other prime choices and all orders at complete
quotients can be made independently.

A transitive orientation gives the signs and the rows
$Y_P(w)=c(\{w\},P)$ by restriction and
Lemma~\ref{lm:reading}. Conversely whenever the tests
pass, the difference in~\eqref{lm:diff} is the actual
difference in \emph{any} orientation supplied by the
first test after adjoining $w$. The absolute values
of the unknown rows need not be the actual comparisons.
We next show why differences suffice.
\section{Testing a long obstruction by short pieces}\label{lm:rebuild}

We state the converse also for a subcollection of references.
We will need this freedom when testing the purchase bits.

\begin{lemma}[Local reconstruction]\label{lm:converse}
The two tests of Section~\ref{lm:tests} characterize transitive
orientability of the survivor. More generally, fix any set $S$
of eligible vertices required to stay, and include $S$ in
every tested context without charging it against $C$.
Use any subcollection of the original references, counting
a guard as present when it is contained in $J\cup S$.
Suppose that for each active original reference with guard
$U$ there is an active selected reference with guard in
$U\cup S$ linked to it in $G_{U\cup S}$. Then the two
tests using the selected references alone are exact.
\end{lemma}
\begin{proof}
Take $S=\varnothing$ and all references for the first
assertion. Necessity in both cases was proved above.
For sufficiency suppose a minimal forbidden induced
subgraph survives. The local orientation tests ensure
that it has more than $C$ eligible vertices outside $S$.
Use the obstruction description in~\cite[Definitions~4.8
and~4.16, Theorems~4.9 and~4.15--4.17]{JK}, with the
spines of Table~\ref{C:tab:templates}.
\begin{itemize}
\item In $G$ we have an odd hole or a Gamma graph.
Cut a hole at one vertex and keep it as an exception.
In the Gamma graphs the centers are the exceptions.
Each exception sees all or none of the internal path
vertices, with the two tips treated separately.
\item In $H$ we have a hole or an asteroidal witness.
In the latter case the top $z$ misses the entire spine
and sees the one or two centers. These have the end
contacts of Table~\ref{C:tab:templates}.
\end{itemize}
In particular we do not use a parity condition on the
length of a hole in $H$.

\step{One reference inside a block}
Divide the path or the intact rim into consecutive blocks
of $b$ to $2b-1$ eligible vertices, absorbing a final short
remainder. Count $S$ here and leave the protected vertices
in place. Include both tips of a path. There are more
than four blocks. Each block has an interior subpath with
at least four vertices, at most $b$ eligible vertices and
two landmarks. Indeed leave two positions at each end,
take consecutive runs of $\ell$ eligible vertices twice
and extend within the margins if necessary. The two runs are vertex-disjoint, and each
meets the landmark condition, even when its
landmark is protected. Take the subpath from
the first run to the last, extending to four
vertices if needed. The chosen margins and
$b=10(\ell+6)$ leave room for this extension.

Write $P_i$ for this window as an induced graph in $G$.
It is prime. In a path on at least four vertices a proper
nonsingleton module would have an outside neighbor and so
could only be the two neighbors of that vertex. They have
distinct adjacencies elsewhere. Complementation preserves
modules. Thus in the context of the eligible vertices
$U_i$ of $P_i$, the two landmarks of $P_i$, both
in $F\cup U_i$, give an original
reference linked to $P_i$. By hypothesis choose a selected
reference $R_i$ linked there after adjoining $S$.

Use its sign to fix the direction of the window, and set
\[
 \widetilde Y_i(w)=Y_{R_i}(w)
              +\big(c(\{w\},P_i)-c(\{w\},R_i)\big),
\]
where the correction is computed in the context of
$U_i\cup S$ enlarged by $w$ with this sign. It is unique
by Lemma~\ref{lm:reading}. When two windows are linked in
a tested union of their blocks, possibly with exceptions,
persistence and~\eqref{lm:diff} imply
\begin{equation}\label{lm:correct}
 \widetilde Y_j(w)-\widetilde Y_i(w)
              =c(\{w\},P_j)-c(\{w\},P_i).
\end{equation}
Use one orientation of that union with $w$ adjoined.
Its restrictions supply both corrections. If $R_i=R_j$ the difference
of the two reference rows vanishes and the
corrections alone give~\eqref{lm:correct}. All these unions,
including the end blocks together with the exceptions,
cost fewer than $C$ eligible sites before adjoining $w$.

\step{A spine in $G$}
The edges of an induced path alternate in every transitive
orientation. The whole block is prime and contains its
window. Its alternation is therefore fixed by the selected
sign. Two successive blocks in a common context force
agreement through their joining edge. This gives one
alternation along the whole path.

Keep the two end blocks and the exceptions in their
joint orientation. Reinsert the middle path using the
forced alternation. An exception complete to the internal
vertices has one direction to all retained internal vertices,
since their complement is connected. Give it that same
direction to the new ones. To check a triple with two
exceptions replace a new vertex by a retained internal
vertex. For one exception and two internal vertices it is
a source, a sink or isolated on them. For one exception,
a tip and a new vertex use a retained internal vertex
missing the tip. All path triples pass by alternation.
This orients the forbidden graph, a contradiction.

\step{A rim in $H$}
On consecutive blocks in $H$, all comparisons of
nonconsecutive path sites go forward in path order or
all go backward. Indeed the complement of the path has
the forward transitive orientation and is prime. Consecutive
pairs of blocks have the same choice by their common
signed window. Use cyclic indices and take $w$ inside
$P_1$. At coordinate $w$ its own reading is zero. The
readings against the two neighboring windows are
opposite units. More explicitly, if the forward
choice has sign $\sigma$, then $w$ reads $\sigma$
against $P_2$ in the first pair and $-\sigma$
against $P_m$ in the last pair, where $m$ counts
the blocks. In every other consecutive pair, $w$
sees their entire path in $G$ and its two readings
agree by propagation along the path in $H$.
Summing~\eqref{lm:correct} around the rim, with
indices modulo $m$, therefore gives
\[
  0=\sum_{i=1}^{m}\big(\widetilde Y_{i+1}(w)
                   -\widetilde Y_i(w)\big)
                  =(\sigma-0)+(0-(-\sigma))=2\sigma .
\]
This is the place where we use the same coordinate
of the unknown rows in different contexts. The
right sides come from local orientations and need
not admit one global orientation.

\step{A spine with a top in $H$}
At coordinate $z$ all successive differences in
\eqref{lm:correct} vanish, since $z$ sees the whole spine
in $G$. The first and last windows are also linked on
the two end blocks and the centers. To check this, the
two arms and the centers, omitting $z$, are prime in $H$.
Each arm is a path with at least six vertices. A module
meeting an arm and its exterior cannot meet the arm in
just one vertex. That vertex has one or two neighbors
on the rest of the arm, whereas an outside vertex has
none or all but at most one. Primeness of the arm now
forces the whole arm. A center distinguishing its tip
from its interior is forced, then the interior of the
other arm, the whole other arm and every center. An arm
alone fails at its tip and two centers alone are
distinguished by a tip.

Finally the tips $a,b'$ must bracket $z$ in the orientation
of this last context with the top. Here is why. In $H$ there is a path
from $a$ to $z$ avoiding the closed neighborhood of $b'$,
and conversely. Use the appropriate center, passing
through the neighbor of the tip on its arm in the
one-center case. Propagation in $G$ gives $a,z$ the
same comparison to $b'$, and $b',z$ the same comparison
to $a$. Along either arm, comparison with $z$ is
constant by propagation on consecutive nonedges
in $G$. Thus the readings from $z$ to the two
end windows are opposite. Equation~\eqref{lm:correct} gives
a difference of magnitude two where the sum along the
spine gave zero. This last contradiction proves the lemma.
\end{proof}
\section{One normalization for all reference signs}\label{lm:normal}

There may be far more than $h$ active references. A separate
sign and a separate unknown row per reference would lose
the parameter. We derive all their signs from one vector
of controls. Our table will retain the information needed
to check \emph{every} reference, including those absent
from the sums that define the vector.

The goal is to give each reference a nonzero row
$v_P$ on landmark occurrences with the following
feature. An inner product $v_Pv_Q^{\mathsf T}$ can
contribute to the computation only when a small
context already relates the two signs. Then a
weighted sum over a basis can recover the signs
and differences of \emph{all} references. The
basis is chosen before the deletion. Its weights
will be unknowns in the system.

\subsection{Two sets of copies}
Use one coordinate for every orientation landmark occurrence,
padding by zero on the other layers. Denote their total number
by $q\le h$. For every such occurrence introduce a bit
$\eta_j$, enforce $\eta_j^2=\eta_j$, and enforce $\eta_j=1$
if the landmark is held. For a protected landmark
the latter equation is unconditional. For an eligible
one it has the one-name guard. We do not require a
converse.

Let $a,a'$ be the two landmarks defining reference $P$.
A site copies $a$ if it agrees with $a$ on all adjacencies
to $P-\{a\}$. This includes $a$ itself. The two copy
sets are disjoint, since a prime graph has no twins.
A copy outside $P$ is mixed on $P$, as a vertex of a
prime graph has both a neighbor and a nonneighbor among
the other vertices. Let $U_P,V_P$ be the respective
sets of copies among the landmarks of the layer, before
any purchases. With unit rows $e_j$ put
\[
 v_P=\sum_{i\in U_P,\ j\in V_P}
                 \eta_i\eta_j(e_i-e_j).
\]
This row has sum zero, integer entries of magnitude at
most $q$ and, at every active reference, two nonempty
sides. In particular $v_P\ne0$ even if too many bits
were set to one.

\begin{lemma}[Detecting a link]\label{lm:copies}
In a context containing $P,Q$, set the bits precisely
on its landmarks. If $v_Pv_Q^{\mathsf T}\ne0$, the
references are linked there.
\end{lemma}
\begin{proof}
Every member of either support belongs to the corresponding
prime node by modularity. The supports meet. The nodes are
therefore nested or equal. The entries of $v_P$ are constant
on the landmarks in each child of its node. If the child has
a representative on $P$, its members copy that representative
and cannot copy another. Indeed two representatives are
distinguished off their pair. In a child with no representative, all vertices have
the same adjacency vector on $P$. Thus either all
its landmarks copy a particular representative or
none do.
If the node of $Q$ lay strictly inside that of $P$, its
support would be in one such child. The dot product would
vanish by the zero sum of $v_Q$. The opposite nesting is
excluded in the same way.
\end{proof}

\paragraph{What can be tabulated.}
Our intended setting uses exactly the surviving landmark
bits and a true transitive orientation. Write $s_P$ for
its sign at $P$ and $H_P$ for its row of comparisons
$c(\{w\},P)$. Use one column per physical name, padding
by zero outside the layer and using separate permanent
columns when needed. For two references in one layer
we want bounded-degree polynomials $b_{PR}$ and $d_{PR}$
which, on active pairs and surviving columns, give
\begin{align}
 b_{PR}&=(v_Pv_R^{\mathsf T})s_Ps_R,\label{lm:pair}\\
 d_{PR}&=(v_Pv_R^{\mathsf T})s_R(H_R-H_P).\notag
\end{align}
For different layers use zero.

In the dot product set to one all bits of protected
landmarks of the layer and all bits of landmarks in
the two guards. Replace repeated powers of the other bits
by first powers and expand as $\sum_T\alpha_T\eta_T$, where
$\eta_T=\prod_{j\in T}\eta_j$ and $|T|\le4$.
For $\alpha_T\ne0$ some subset of $T$, with the forced
bits, gives a nonzero value with all other bits zero.
Otherwise inclusion--exclusion gives zero coefficient.
Lemma~\ref{lm:copies} and persistence give a link in
the context of the two guards together with $T$.

In this last context take $\sigma_T$ to be the sign of $R$
when $P$ is positive. Take $\Delta_T$ to be the row in
\eqref{lm:tab} on singletons for this ordered pair.
Use zero entries on a failed orientation test.
In particular set $\sigma_T=0$ when the context
itself has no orientation. Set
\[
 b_{PR}=\sum_T\alpha_T\eta_T\sigma_T,\qquad
 d_{PR}=\sum_T\alpha_T\eta_T\sigma_T\Delta_T .
\]
On the intended setting every contributing context
survives, so $\sigma_T=s_Ps_R$ and
$\Delta_T=s_P(H_R-H_P)$ on the surviving columns.
This proves~\eqref{lm:pair}, even when the dot product
is zero by cancellation.

Notice why the coefficient $\alpha_T$ cannot be
used alone as evidence of a link at an arbitrary
assignment. Different monomials may cancel.
The argument gives a specific small context for
the term indexed by $T$. Only this context is
used for its relative sign and comparison row.

\subsection{A small set of summands}
Give the eligible names distinct integer identifiers.
Consider a formal polynomial $g$ of degree at most
$\min(k,|E|)$ on the common ground. For each reference
$R$ form the coefficient array in $\eta$ and the
coefficients of $g$ of the row
\[
              v_R\prod_{w\in J_R} g(\operatorname{id}(w)).
\]
Keep a rational row basis of these arrays, indexed by
$\mathcal R$. Their degree is bounded and there are
$O(t)$ variables, so $m=|\mathcal R|\le t^D$ for a fixed
$D$. At any specialization the evaluated basis spans all
evaluated rows. In particular, taking roots exactly at
the purchased sites shows that the active members of
$\mathcal R$ span all active vectors, for the intended
bits. This is a statement about the vectors without the
nonzero multipliers.

In the actual system renumber just the sites in the
guards of $\mathcal R$ by consecutive positive integers.
There are at most $bm$ of them. Introduce fresh controls
for a polynomial $g$ of the same degree bound and put
$g_R=\prod_{w\in J_R}g(\operatorname{id}'(w))$ using these
short identifiers. For necessity take the monic polynomial
with roots at precisely the renumbered purchases. The
span assertion still applies since the set of nonzero
multipliers has not changed.

\paragraph{Weights with few controls.}
Number $\mathcal R$ from $1$ to $m$ and express each index
$i_R$ in base $t$ with $D+1$ digits. Give each digit
place and possible digit one control. Form $u_R$ by
multiplying $g_R$ by the $D+1$ indicated controls. We can
realize $u_R=g_R z^{i_R}$ by putting $z^{a t^j}$ at place
$j$ and digit $a$. Here $z$ will be a small positive
integer. These power relations will never be required
of a proposed witness.

Let $B$ consist of a basis of the active rows $v_R$.
For some $1\le z\le qm+1$ the matrix
\[
         B A B^{\mathsf T}\quad\text{is nonsingular},
     \qquad A=\sum_{R\in\mathcal R\ \mathrm{active}}
                       u_R s_R v_R^{\mathsf T}v_R .
\]
Indeed $B$ is injective on the transposed row span by
positive definiteness. Expand the determinant by
Cauchy--Binet, with $z$ now formal. The first power
comes from the unique greedy basis in index order.
It has as many elements as possible in each prefix,
so its sorted indices are coordinatewise minimal and
their sum is uniquely least. Its coefficient is a
nonzero squared minor times nonzero signed multipliers.
The degree is at most $qm$. This proves the assertion,
including the empty basis convention.

\subsection{Decoding without guessing a direction per row}
Fix the column $e$ with $e_j=(q+2)^{j-1}$ and put
$l_P=v_Pe$. The last nonzero digit dominates all earlier
ones, so $l_P\ne0$ on every active reference for \emph{all}
permitted flags. Use an unknown column $x$ of length $q$
and a single matrix $Z$ of $q$ unknown rows. Define
\[
 a_R=u_R(v_Rx),\qquad
 C_P=\sum_{R\in\mathcal R}a_R b_{PR},\qquad
 D_P=\sum_{R\in\mathcal R}a_R d_{PR}.
\]
For every active reference impose $C_P^2=l_P^2$.
The sign and row we will read are
\begin{equation}\label{lm:decode}
           s_P=C_P/l_P,\qquad Y_P=(v_P Z-D_P)/l_P .
\end{equation}
There is no division in the records. A locally forbidden
tuple of signs $\sigma_P$ is excluded by setting the product
of $C_P+\sigma_P l_P$ over the tuple to zero.
Use the local orientability checks and sign pairs in
Section~\ref{lm:tests}. For the difference in a linked
pair use the record
\begin{equation}\label{lm:actual}
 (l_Pv_Q-l_Qv_P)Z
       =l_PD_Q-l_QD_P+C_P l_Q\,d_{J;P,Q}
\end{equation}
on singleton columns, with restriction to held columns
understood. Here the guard is $J$. The equation follows by
multiplying~\eqref{lm:diff} by $l_P l_Q$ and using
\eqref{lm:decode}.
Equation~\eqref{lm:actual} has the form~\eqref{lm:row}.

\begin{lemma}[Correctness of the normalization]\label{lm:normalize}
The constructed records are exact for every physical
purchase through the cap.
\end{lemma}
\begin{proof}
On a true orientation choose the intended flags and weights.
Take
\[
 x=B^{\mathsf T}(B A B^{\mathsf T})^{-1}Be,\qquad
 Z=\sum_{R\in\mathcal R\ \mathrm{active}}
                     a_R s_R v_R^{\mathsf T}H_R .
\]
Thus $vAx=ve$ on the active span. Formula~\eqref{lm:pair}
gives, for every active $P$,
\[
 C_P=s_Pv_PAx=s_Pl_P,\qquad
 v_PZ-D_P=\sum_R a_R(v_Pv_R^{\mathsf T})s_R H_P
                           =l_P H_P ,
\]
where the sum uses active members of $\mathcal R$.
An inactive member has $g_R=0$ at the intended
setting. Thus the decoded sign and row equal
$s_P$ and $H_P$ on the survivor. All records
therefore hold.

Conversely, for any witness, read~\eqref{lm:decode} at
\emph{every} active reference. All denominators are
nonzero, so the local records and~\eqref{lm:actual}
give precisely the two tests of Lemma~\ref{lm:converse}
with $S=\varnothing$. Thus the survivor is transitively
orientable. This direction uses no assertion about the
roots of $g$, the power table or the truth of
\eqref{lm:pair} on a speculative assignment.
\end{proof}
\section{The same first-position rule on two kinds of paths}
\label{lm:turns}

Besides the chordality layers consider a bipartite incidence
with one chosen shore, called the rows. The test is total
balance, so its holes have length at least six. For ordinary
chordality, holes have length at least four. In either test
we can let a name pay for any number of occurrences within
one layer. This extra freedom will only be used for these
two kinds of tests.

Place the landmarks on vertices for chordality and on rows
for total balance. Here a protected position can also be
marked. It suffices that every induced path containing at
least $\ell$ \emph{distinct eligible names} meet a landmark.
Form contexts by keeping all protected positions and all
occurrences of a set of at most $3\ell+3$ eligible names.
Forbid survival of any such set whose context contains a
hole of the corresponding kind.

\begin{lemma}[The test at a turn]\label{lm:turn}
Each of these layers can be specified by bounded hits
and prohibitions on the first of three landmarks, with
one order symbol per landmark. All records are constructible
in polynomial time for fixed $\ell$.
\end{lemma}
\begin{proof}
Use the following walks inside the contexts.
\begin{itemize}
\item For chordality require each three successive
vertices to induce a path in the stated order.
\item For an incidence alternate rows and columns, starting
and ending at rows. In every segment
$r,c,s,c',t$ with $r,s,t$ rows require $r$ to miss
$c'$ and $t$ to miss $c$. Consecutive rows must differ.
\end{itemize}
For three distinct landmarks $a,v,b'$ forbid $v$ first
if such a walk goes from $a$ to $b'$ through $v$.
Use the context as guard. The comparison is
between the \emph{landmark positions}. Different
positions can have the same purchase bit. The
guard still uses each name at most once.
The walk test requires only
the last four positions and a flag for the visit to $v$.
Reachability on these states is polynomial, with no
restriction on distant repetitions.

In a perfect elimination order, no interior position
of a walk of the first kind is a local minimum. In a
$\beta$-order of the rows the same holds at interior
rows of the second walk. The two incident columns would
have incomparable traces on the still present rows,
witnessed by $r,t$. See Section~\ref{ib:beta}. Since
successive ranks are distinct, an interior rank below
both end ranks would give a local minimum. Restrict
the corresponding order to the surviving landmarks
and insert unused symbols arbitrarily.

Conversely, on a surviving hole each open arc between
successive landmarks contains fewer than $\ell$
distinct eligible names. It is an induced path if
nonempty. With two or three landmarks this
gives at most $3(\ell-1)+3$ distinct names on
the hole, counting the landmark names themselves.
With one landmark remove it first, and with none
remove an arbitrary position. The remaining
induced path avoids the landmarks, so these
cases have at most $\ell$ distinct names. Thus a hole
with at most three landmarks is already caught by a
context hit. Otherwise use the earliest landmark and
its nearest landmark on each side. The arc through
the earliest has at most $2(\ell-1)+3$ eligible names
and is an allowed walk. Its guard survives. This
contradicts the order rule. The same proof would
work with just the stated gap bound on holes and
the small-hole condition.
\end{proof}

The short calculation here is available because the
marks are supplied. Section~\ref{ib:marking} explains
how to obtain suitable marks on a prescribed purchase
domain without a path promise.
\section{Joining the equations and bounding the output}\label{lm:bits}

\begin{proof}[Proof of Theorem~\ref{lm:main}]
Use the orientation construction with disjoint coordinates
for its layers and the same purchase in every guard and
every erased column. Use a forbidden guard for each bounded
positive hit.

For chordality use Lemma~\ref{lm:turn}. The markers
there are just the supplied landmarks. A record
guard contains every eligible name of the context,
including the names of all its eligible landmarks.

This proves the pointwise equivalence, by
Lemma~\ref{lm:normalize}. All polynomials have fixed
degree, including products over the bounded sign tuples.
All the constructions use polynomial time. In constructing
the equations and lists we can everywhere use
$\min(k,|E|)+h+16$ in place of $t$, with $E$ again
the common ground. Keep the original price cap on the
purchases. Positivity bounds their cardinality by
$\min(k,|E|)$. The list assertion follows from
Lemma~\ref{lm:two}, since any feasible proper subset
would also pass the graph tests at price through
the cap.

\paragraph{Why the numbers are small.}
Only the number of variables and their necessary
bit lengths must be bounded before selecting
equations. The number of initial data columns
can be much larger. The initial long identifiers used for choosing
$\mathcal R$ do not occur in the equations. The degree
bounds, short identifiers, $m\le t^D$ summands, integer
copy counts and the displayed powers of $q+2$ bound the
bit lengths of all input coefficients by a polynomial
in $t$. Each singleton entry of a comparison difference
is an integer of magnitude at most two. No summation over
the protected vertices enters a coefficient. On a true
purchase the intended root polynomial, digit values and
bits also have polynomial bit length in $t$. The same
holds for $x$ by the determinant bound in dimension $q$.

\paragraph{A basis of the left-hand sides.}
First restrict purchases to the single polynomial list.
Use Boolean purchase bits there, with all other names
fixed held. For a vector record let $a_i$ denote the
product of the survival bits of its guard. Form a basis
$\mathcal I$ of the coefficient arrays of the
\emph{left} rows $a_i A_i(\theta)$ in the scalar and
purchase variables. It has polynomial size in $t$,
even though $D$ can be much larger.

On a true witness these evaluated arrays give rows
spanning all active left sides. Take an independent
subset of the active basis rows spanning them and solve
those equations by an invertible column minor, setting
free rows of $Z$ to zero. This solves all active rows
on held columns, since the original system was consistent.
Consequently we may write on those columns
\[
                           Z=U B_{\mathcal I}(\theta)
\]
where $B_{\mathcal I}$ stacks the corresponding right
rows of the entire basis. Here $U$ has $q$ rows in the orientation construction
and one column per member of $\mathcal I$. To see
the formula explicitly, let $I'\subseteq\mathcal I$
be the chosen independent rows and $J$ the chosen
columns of their left matrix. Put
\[
       U[J,I']=A[I',J]^{-1},\qquad
       U_{ji}=0\quad\text{outside }J\times I' ,
\]
where $A$ here denotes the evaluated matrix of
left rows. At rank zero take $U=0$. The entries
have polynomial bit length by the same minor bound. Zero
columns of $U$ ignore unused basis members. This step
bounds the number of unknowns without choosing a
representative set of data columns.

\closingpiece{350pt}
\paragraph{Compressing the records.}
Substitute that expression for $Z$. Multiply each scalar
residual by its guard product and each vector entry by
both the guard product and the survival bit of the column.
Use comparison bits with totality and transitivity for
the landmark orders. An extreme test uses a bounded
product of comparison bits. Use Boolean gate equations
for the budget, first capping each price at $k+1$.
All these are bounded-degree polynomial identities on
polynomially many variables in $t$. Keep original
equations whose coefficient rows form a rational basis.
They imply every omitted identity and keep the coefficient
bit bound.

Ask for a rational witness with the polynomial bit bound
above, supplying the bound in unary. One can use the
determinant bound $d!M^d$ for each cleared $d$ by $d$
minor with entries of magnitude at most $M$, clearing
denominators by row products first. This gives an
effective polynomial cap using only the retained sizes
and the preceding bounds on degree, powers and dimensions.
Verification is polynomial. A true instance has an
inclusion-minimal affordable repair on the list and the
bounded witness just constructed. A witness for the
compressed instance gives an actual repair by substitution.

\step{Returning to the family of graph problems}
For a kernel of the family problem reduce this
$\mathsf{NP}$ language to Vertex Cover by the usual
polynomial reductions. With budget $K$ capped by the
number of vertices, represent each edge $uv$ by $K+1$
graphs on triples $\{u,v,w\}$ with distinct private $w$,
forbidding all eight types. Each triple needs a purchase,
so at least one of $u,v$ must be bought. A vertex cover
suffices. This output has unit prices, no protected
vertices, no extra clauses and no structural layer.
Its parameter can be polynomially larger than the
original one.
\end{proof}

\begin{corollary}[All choices on a specified set]\label{lm:all}
For a fixed number of ordered-triple tests with $p$ distinct
eligible names one can produce, in deterministic polynomial
time, a verification circuit $C(x,w)$ of size polynomial
in $p+1$. At \emph{every} purchase word $x\in\{0,1\}^p$
the tests pass if and only if $\exists w\ C(x,w)=1$. There is
no path condition on the protected graph.
\end{corollary}
\begin{proof}
Make all eligible occurrences landmarks. Use unit costs
and cap $p$, omit the list restriction and leave all
$p$ purchase bits as inputs. Both implications in the
basis and substitution steps hold at each setting of
these bits. The bounded rational witness
and the polynomial verification give the circuit
by unrolling its computation.
\end{proof}
\clearpage
\unit{landsearch}{Testing many orientations on the same purchases}
\section{One reference per prime node}\label{ls:begin}

We prove Theorem~\ref{lm:fast}. On a list of $p$ names
all other vertices must stay. A single eligible
name can still appear in an arbitrary number of layers. Applying
the prescribed-set verifier independently to each layer
would charge for all those occurrences. We will sample
the \emph{names} first. In one layer it will suffice
to keep one sign per relevant prime node in the sample
and its small extensions. Later we reduce the comparison
equations before giving each occurrence its own position.

\subsection{Keeping a short list with checkable omissions}

Each object $i$ in a fixed sequence has a consistent guard
$J_i$ of at most $a$ literals on $m$ Boolean variables, for
fixed $a$. The positive and negative literals are distinct objects.
A consistent set contains at most one of them per
variable. A full word $A$ contains one true literal
per variable.
On a consistent set $U$ let $P(U)=\{i:J_i\subseteq U\}$.
A polynomial-time rule marks $D(U)\subseteq P(U)$.
Assume that an unmarked present object stays unmarked on
extension, i.e.,
\[
          U\subseteq U' \quad\Longrightarrow\quad
          D(U')\cap P(U)\subseteq D(U).
\]

\begin{lemma}[Sampling the guards]\label{ls:sample}
At every fixed rate in $n=m+r+1$ we can construct branches
$(\Phi,L)$ with $\Phi$ of bounded clause width and
$|L|=O_\epsilon(n)$. Every word $A$ with $|D(U)|\le r$
for all $U\subseteq A$ satisfies some $\Phi$. On every
branch, $A\models\Phi$ implies $D(A)\subseteq L$.
\end{lemma}
\begin{proof}
The algorithm sees the guards and the rule for
$D$. It does not know the full word. For a
consistent sample $S$, impose its literals. Keep $i$
provisionally if $U=S\cup J_i$ is consistent and $i\in D(U)$.
Persistence keeps all of $D(A)$ whenever $S\subseteq A$.

Fix $A$ satisfying the bound on $|D(U)|$. Sample each
literal of $A$ independently with probability $0<\rho\le1/2$.
Write $p(S)$ for the probability of sample $S$ and $Z(S)$
for the number of provisional objects present on $A$.
Charge $(S,i)$ to $(U,i)$ with $U=S\cup J_i$. Each charge has
at most $2^a$ preimages, and $i\in D(U)$. Thus
\[
 p(S)\le \rho^{-a}p(U),\qquad
 \mathbb E Z(S)\le (2/\rho)^a
        \sum_{U\subseteq A}p(U)|D(U)|\le(2/\rho)^a r .
\]
By Markov's inequality some
sample satisfies $|S|\le4\rho m$ and $Z(S)\le4(2/\rho)^a r$,
with $Z(S)=0$ identically when $r=0$.

Enumerate all consistent $S$ with $|S|\le4\rho m$ in $2^{O(\rho\log(2/\rho)m)}$
time up to polynomial factors. For each $S$ apply
Lemma~\ref{S:lem:basis} to the provisional guard products
with the above support cap. For each list $L$ complete $\Phi$ by adding
$\bigvee_{\ell\in J_i}\neg\ell$ for each unlisted provisional
object $i$. Evaluate each literal by the bit or its complement.
The support is exactly the set of present provisional
objects. The good sample admits a list covering that
support, and these clauses
enforce that property on every passing branch. Choose $\rho$
first and the list rate second.
\end{proof}

We use two special cases. In each, ties are settled by a
fixed order on occurrences.
\begin{enumerate}
\item Give each present object an equivalence class such
that two equivalent objects stay equivalent on adding
literals. Mark the first member of each class. The bound
$r$ counts classes. More precisely, for any present $i$
there is a listed representative already equivalent to it
on $S\cup J_i$. Indeed the first member $j$ of its class
there satisfies $S\cup J_j\subseteq S\cup J_i$, so
$j$ is itself provisional.
\item Give each object a fixed vector and mark the greedy
basis, taking an object when it is independent of the
earlier present vectors. The bound $r$ can be the rank
on $A$. On every passing word the listed present
vectors span exactly the same space as all present
vectors, also at every prefix. This remains true after
applying one common linear map depending on that word.
\end{enumerate}
For example the vectors $e_i-e_j$ for guarded undirected
edges preserve the whole connected component partition,
since a difference belongs to the edge span exactly when
its endpoints are connected. In the first case the classes
themselves may change with the sample.

\subsection{Application to references}\label{ls:links}

On a fixed purchase list regard the other names as protected.
Retain the original landmarks, even if some of them are now
protected. For the moment define references on the
\emph{original} contexts as in Section~\ref{lm:local}.
A guard now tests just its listed names. One can do this
because the omitted names are required to stay.
Use the first case with the literal for survival of
each listed name. On a partial word put in all originally
protected vertices, all names outside the list and all
listed names with that literal in the partial word.
A listed name with only a negative literal or with
neither literal does not enter the graph used at
this partial word. A reference with empty remaining
guard is always present.
Take the equivalence classes of the present references
under linkage in this graph, separately in each layer.
The relation persists by Section~\ref{lm:local}.

In a tree with $d$ distinguished leaves, at most $d-1$
nodes have distinguished leaves in two or more children
when $d>0$. Restrict to the tree on these leaves and
suppress nodes with a single child. Each reference
crosses such a node for the landmark leaves. Thus
$h$ is a bound on the number of classes over all
layers, on every partial word. This is where the
path landmarks pay for the orientation signs.

Use Lemma~\ref{ls:sample}, with $m=p$ and $r=h$.
For a passing word let $S'$ be the originally eligible
names outside the list and those required to stay by
the sample. With layer restrictions understood, every
active original reference has a listed active representative
linked to it in its original context enlarged by $S'$.
This is exactly the strengthened hypothesis of
Lemma~\ref{lm:converse}. Take all its tests with $S'$
and the listed references. One bit per listed reference
suffices for the signs. Orientability failures and
incompatible sign pairs are bounded-width prohibitions
by Section~\ref{lm:tests}. Contexts can be enumerated
by adding at most $C+1$ sites to the fixed part, with
a polynomial exponent independent of the rate.
\section{Separating occurrences after reducing the rows}
\label{ls:separate}

We next reduce~\eqref{lm:diff}. Here the order of two
linear algebra operations matters. We first reduce
the number of equations, leaving each physical
column intact. Only then do we create separate
columns for the occurrences in different layers.
Write $q$ for the
number of listed references over all layers, increasing
constants in $O_\epsilon(p+h+1)$ at successive rates.

\paragraph{One column per name.}
Use $D$ for the set of physical singleton columns.
For each possible equation in~\eqref{lm:diff} use
the row
\[
       (a_i,b_i)=(e_Q-e_P,\,-s_Pd_{J;P,Q})
                  \ \in\ \mathbb Q^q\times\mathbb Q^D .
\]
Use two copies for the two signs and include the sign
condition in the guard. The last part is recorded on
\emph{all} singleton names in the original input, padded
by zeros outside the layer. The same physical name in any
number of layers still has only one column. The first
part is on the $q$ references, whose indices are separate
in the different layers.

For a genuine solution the active rows have rank at most
$q+p$ on this full ground. Indeed, after the purchased
columns are omitted, the last entries are determined
linearly by the first $q$ entries through the matrix
of true comparison rows. Restoring at most $p$ columns
gives the bound. In matrix notation, if $A,B$
stack the active left and right parts and $Y$ stacks
the true comparison rows padded outside their layer,
then
\[
            B|_{D-X}=-A Y|_{D-X},\qquad
            \operatorname{rank}[A\ B]\le q+|X|\le q+p .
\]
Every partial word of a true assignment uses only
a subset of the active rows. Apply the vector case of
Lemma~\ref{ls:sample} to the purchase and sign bits.
We obtain $O_\epsilon(p+h+1)$ possible equations.
On every passing word it suffices to realize the
listed active equations on held singleton columns.
This implication holds for \emph{arbitrary} comparison
rows, since restriction to those columns is a common
projection.

\paragraph{One position per selected occurrence.}
We can now separate the layers. For layer $i$ take the
matrix of right sides of its listed equations, including
the inactive ones, on all its singleton columns. Give
each singleton occurrence a vector, its column in this
matrix padded by zero on equations in other layers.
Its guard is survival of that name. Even treating all
these occurrences separately the rank is at most the
total number of listed equations. Apply the vector case
of Lemma~\ref{ls:sample} again. Only $O_\epsilon(p+h+1)$
possible singleton positions remain.

For any passing word, a solution of the listed equations
on the selected surviving columns extends to all surviving
singleton columns. Indeed restrict the spanning relation
to each layer and to its active equations. Use the same
linear combinations on the unknown rows. Zeros outside
a layer are supplied independently. The extended entries
need not be comparisons. Now the preceding row reduction
and Lemma~\ref{lm:converse} apply. Selecting occurrences
before reducing the rows would lack this rank bound.

For example, if one bought name occurs in $m$
layers, undoing its erasure in the first calculation
adds at most one to the rank. Splitting that column
first could add $m$. After the first selection the
number of rows bounds the column rank regardless
of how many times we split a column.

\paragraph{A graph of comparisons.}
In each layer use as positions the selected singletons
and the sets of the listed references. A reference set
is present precisely when its guard survives. Join
two positions if they are disjoint and completely joined
in $G$. Take the disjoint union of these comparison
graphs. All incidences are fixed in advance.
Write $c(w,i)$ for $1,-1,0$ according as position $w$
is below $i$, above $i$ or incomparable to or equal
to $i$ in a proposed transitive orientation.
On each listed active equation between $P,Q$ require
\begin{equation}\label{ls:changes}
           c(w,Q)-c(w,P)=s_P d_{J;P,Q}(W)
             \qquad\text{at every present position }w ,
\end{equation}
where $W$ is the set represented by $w$. In~\eqref{ls:whole} below the ordered endpoints
of this record are $(Q,P)$. Use zero on
other layers. For a reference position the right side
is computed by adjoining that reference set in
\eqref{lm:tab}. This is just one more polynomial table
calculation. Its entries are integers between $-2$ and $2$.

A true survivor gives an orientation of this graph by
the order of sets in Section~\ref{lm:local}. The entries
on reference sets as well as singletons are then correct
by Lemma~\ref{lm:reading}. Conversely, take a solution
of~\eqref{ls:changes} and keep only its singleton columns.
The two span arguments give all required differences
on the original ground. The local tests now give true
orientability in every layer. In particular, requiring
the extra entries on the reference sets costs no true
word. It lets us check differences of \emph{entire}
rows in the next section.
\section{Prescribing differences of whole comparison rows}
\label{ls:pairs}

Here is the order problem just obtained. On a graph with
$n$ possible positions take $O(n)$ Boolean controls, including
presence bits. Give bounded-width Boolean restrictions and
records $(i,j,d)$ with bounded-width guards in the controls,
active only at present endpoints. The data specify an integer
$d(w)\in[-2,2]$ at \emph{each} possible position. We require
a transitive orientation of the graph on present positions with
\begin{equation}\label{ls:whole}
                    c(w,i)-c(w,j)=d(w)
            \quad\text{at each present }w
\end{equation}
for every active record. We take $c(w,i)=1$
when $w<i$, $-1$ when $i<w$ and zero when
$w$ and $i$ are incomparable or equal. In
particular a requested zero at
a common neighbor requires equality of two directions without
specifying either. Expand a disjunction of short guards into
separate occurrences.

\begin{theorem}[Whole comparison rows]\label{ls:rowtest}
At every fixed rate in $n+1$ this problem reduces to a
disjunction of component tests of Definition~\ref{ori:format}
at scale $O_\epsilon(n+1)$. For each setting of the controls
the disjunction has an extension exactly when the required
orientation exists. In particular decision and recovery take
deterministic $2^{o(n)}N^{O(1)}$ time.
\end{theorem}

We use the sample and slots of Sections~\ref{ori:slots}
and~\ref{ori:menus}. There are two new issues. A zero
difference may require us to keep a whole group together
in a slot. Also moving a group changes the positions at which
other records read their entries. We give the details of
both operations.

\subsection{Reducing the records and menus}
\step{One active record per pair}
Use Lemma~\ref{ls:sample} on $(e_i-e_j,-d)$ with rank
bound $2n$. This leaves only $O_\epsilon(n+1)$ possible
records and preserves the requirements on every proposed
comparison table. Treat loops by checking zero and order
the endpoints of each remaining pair canonically, negating
$d$ on a reversal. When two records on the pair are active
require equal entries on all present columns, by local
prohibitions. Keep the first active record on each pair
using prefix disjunctions. These require a linear number
of Boolean gates over all lists.

\step{First active entries with short reports}
We will also use the following menu operation a constant
number of times. For $O(n)$ lists of entries activated by
bounded conjunctions of literals, obtain the first active
entry of each, with a last default. Corollary~\ref{val:first}
gives linear total menu size at every fixed rate. Require
a chosen entry active and each earlier entry inactive by
bounded tests, even for earlier entries omitted from the
menu. To make the remaining menus constant, guess publicly
the answer in each menu of length $>D$. If the total size
is $Cn$ and there are $m$ such menus, the log cost is at
most $m\log(Cn/m)$ by the arithmetic--geometric mean.
This is $O(Cn\log(D)/D)$ for large $D$. Choose $D$ after
$C$. Encode short-menu choices by one-hot bits with
linear-size disjunction gates. Later entries can test a
given earlier answer by a literal. A bounded tuple of
earlier answers can therefore be used in another call.
Here and below the constants in linear bounds can depend
on the previous rates. All polynomial exponents are
independent of those rates.

\subsection{Which comparisons force a group?}\label{ls:ties}

Fix a realizing orientation for coverage. As in
Section~\ref{ori:slots}, take $L=\lceil\log(n+16)\rceil$,
$h_0=8L^4$ and $d_0=h_0+2$. Guess the sample $P$, of
at most $\lceil 2n/L^3\rceil$ present vertices, and its
order. On a covering choice it meets every open interval
and every set of adjacency distinguishers of size greater
than $h_0$. A nonsample site has a signature, its unoriented
neighborhood on $P$, and a pattern, the directions there.
With both patterns known, an edge between different
signatures is oriented by a distinguishing sample vertex.
In one signature, different patterns force the order and
equal patterns admit height labels in $[h_0+2]$ on a true
solution.

By Lemma~\ref{ori:movable} and the guesses following it,
only the split signature classes $C$ need long pattern
lists. For each such $C$ we have a chain of representatives
$b_1,\ldots,b_q$ in $P$. A site in slot $g$ is above the
first $g$ representatives and below the rest. The sum of
the slot counts is $O(|P|)$. On the covering branch each
slot holds at most
\[
                      B=6d_0+(3d_0+1)(h_0+2)
\]
sites by Lemma~\ref{ori:slotbound}. The sample and class
guesses use $o(n)$ bits. A pattern in any nonsplit class
is already explicit with at most two choices per site.

Call a record \emph{internal to $C$} if both endpoints
are in $C$ and its entries on this entire chain are zero.
Its ends must occupy one slot. All other records are
external, including a pair in $C$ with different slots.
In that case the signed nonzero interval on the chain
determines both slots. These tests use the actual sample
columns of the record.

In each split class make the following undirected ties
on present positions.
\begin{enumerate}
\item Tie the ends of each nonedge in the class.
\item Tie the ends of each active internal record.
\item For such a record tie every $w\in C$ at which
$d(w)\ne0$ to both ends, ignoring loops.
\end{enumerate}

\begin{lemma}[Groups forced into one slot]\label{ls:groups}
On the true assignment every connected component of ties
lies in one slot. Different components of the class are
completely joined and each such join has a single direction.
\end{lemma}
\begin{proof}
Different slots are completely joined in order. In
particular a position in another slot cannot give a
nonzero difference between the two ends of an internal
record. This proves the first assertion.

A position $v$ in another component sees every member
of the component under consideration. Its spokes to the
two ends of a nonedge agree. Its spokes to the endpoints
of an internal record agree too, since a nonzero entry
at $v$ would have tied it to them. A third position tied
by that record either misses an endpoint, giving a
nonedge tie, or sees both. In the latter case the nonzero
entry puts it strictly between the ends, so $v$ has the
same direction to it. Propagate along ties and interchange
the two components.
\end{proof}

\paragraph{Representing the components.}
Apply Lemma~\ref{ls:sample} to the guarded incidence
vectors of ties, of rank at most $n$. The listed active
ties have precisely the original components on every
passing word. Combine triggers on the same edge by
Boolean gates. There are now $O_\epsilon(n+1)$ possible
pairs. For vertices of possible degree greater than
$BL^3$ guess the at most $B-1$ active neighbors, enforcing
all the corresponding presences and absences of edges.
This costs $O_\epsilon((1+n/(BL^3))B\log(n+2))=o(n)$
bits. Thus a public graph of polylogarithmic maximum
degree suffices for all the retained active ties.

A group in the verifier is a component of this retained
graph with its active edges. To realize it in
Definition~\ref{ori:format}, insert an auxiliary position
on each possible edge, present exactly when the edge
is active. Also put one position for each possible
internal record, present when active and joined to
its two ends. This does not merge groups by the
component guarantee. Require at most $B$ original sites
per group. At most $\binom B2$ edge positions and as
many record positions can be present there. A component
can now read the entire table of each internal record
of the group on its own sites. It has no access to the
choices of absent positions or to the fields of other
components.
\subsection{Reading the required slots}\label{ls:slots}

We give the menu construction for a split class $C$.
It is executed simultaneously in all classes. For any
position $y$ write
\[
 b_1,\ldots,b_{a_y}<y,\qquad
 b_{a_y+1},\ldots,b_{e_y}\ \text{incomparable or equal to }y,
 \qquad y<b_{e_y+1},\ldots,b_q .
\]
With a nonempty missing interval its endpoints follow
from adjacency on the chain. Otherwise $a_y=e_y$.
For a site outside $C$ this last index has at most two
possibilities by the projection argument after
Lemma~\ref{ori:movable}. For $y\in C$ it is the slot
of $y$. On the sample the comparisons are given.

For $w\in C$ at slot $g$ we have
\begin{align}
 wy\notin E &\ \Longrightarrow\ a_y\le g\le e_y,
   &a_y<g<e_y&\ \Longrightarrow\ wy\notin E,\label{ls:gap}\\
 w<y &\ \Longrightarrow\ g\le a_y,
   &g<a_y&\ \Longrightarrow\ w<y,\notag\\
 y<w &\ \Longrightarrow\ e_y\le g,
   &e_y<g&\ \Longrightarrow\ y<w.\notag
\end{align}
For instance if $w<y$ the first $g$ representatives are
below $y$, and for $g<a_y$ a representative intervenes.
The other implications follow in the same way.

\paragraph{Initial menus.}
At $w$ include $0,q$ and the strongest lower and upper
bounds of the first line from present outside nonneighbors
with a nonempty missing interval. For an outside nonneighbor
seeing the entire chain there is a point requirement.
Select the first such nonneighbor and include its at most
two possible slots. These are menu operations as above. Forbid presence of
a position with a noncontiguous missing set on this
chain. Check bounds only on present positions.
On the true assignment a position at an end, at a tight
bound or with a point requirement can now report its
slot. All other positions in one slot have identical
outside adjacencies. Indeed outside the sample their
nonneighbors are exactly the positions with $a_y<g<e_y$,
and sample adjacencies agree by definition. They also
have identical comparisons outside $C$, by their pattern
and the distinguishing sample vertex rule.

\paragraph{Which entries need both endpoints?}
Call the following entries of active records visible.
\begin{itemize}
\item All entries of external records.
\item For a record internal to $C$, an entry at $w$
outside $C$ where the adjacencies to the two ends differ.
\end{itemize}
For the other entries outside $C$ of an internal record
require zero. Both trits there are zero or the two
directions agree by equal patterns and the distinguishing
sample vertex rule. These tests are direct prohibitions. Only entries
at present positions need checking. For example,
if $w$ sees both ends $i,j$ then
\[
 \begin{array}{c|ccc}
   d(w)&-2&0&2\\ \hline
   \text{required relation}
       & i<w<j& w\text{ on the same side of }i,j& j<w<i .
 \end{array}
\]
If $w$ sees just $i$, its entry is $c(w,i)$.
If it sees neither end, its entry must be zero.

Each endpoint of a visible entry can be given a short
menu containing its slot. For an external endpoint in
$C$ select one incident active external record. If both
ends are in $C$ the entries on the chain determine their
slots. Otherwise the other endpoint has at most two
possible comparison vectors on that chain. Adding or
subtracting the changes gives at most two possibilities
for our endpoint. For a site incident with a visible
entry of an internal record select one such record
together with a witnessing outside position. Both ends
share a slot. Since their outside adjacencies differ,
one must have been able to report its initial slot.
Include both initial menus at the choosing site.
All these selections refer only to bounded conjunctions
of the early bits. In the verifier flag every endpoint
of a visible entry, with a separate flag for external
endpoints. Require these implications and explicit
reports for the flagged sites. On coverage use the exact
flags. For nonsplit sites the pattern already suffices.

\paragraph{Final bounds.}
For a nonzero visible entry at $w$, the value of each
of the two trits at $w$ is determined by the difference
and the two adjacencies. Indeed at an edge the possibilities
are $1,-1$ and elsewhere only $0$. Reject inconsistent
data. Each determined nonzero trit with endpoint $y$
supplies a bound in the last two lines of~\eqref{ls:gap}.
Its value is now readable using the endpoint's short
report. Also take a point requirement for a nonedge
from $w$ to an external endpoint in its own $C$.
Select the strongest bounds including the initial ones,
and a point witness if one is needed. These are still
a constant number of menu operations, using only earlier
constant menus.

In a true solution call a split site \emph{fixed} if
flagged, at an end, attaining one of its strongest
bounds or subject to a point requirement. The others
are \emph{free}. Fixed sites have their slots in the
menus. Add the constant menus at neighbors in the
public possible tie graph to the menus at their sites.
Only polylogarithmic size is needed. In particular a
free site next to a fixed site on a retained tie can
report their common slot. No further menu operation
needs a choice from these enlarged menus.

\begin{lemma}[What a free site can see]\label{ls:profile}
Free sites in one slot of $C$ have identical comparisons
and adjacencies to positions outside $C$. They have
equal entries on every active record except those
internal to $C$. In their own group they have the same
trits against every external endpoint.
\end{lemma}
\begin{proof}
The initial menus give the outside assertion and hence
the assertion for records internal to other classes.
For an external record with nonzero change at one free
site, any endpoint in $C$ sees that site by the absence
of point requirements and is in a different slot by
strictness of the new comparison bounds. Its trit is
therefore the same at the other site. For an endpoint
outside $C$ the first assertion suffices. Interchanging
the sites handles zero changes too. Finally at an
external endpoint of their own group, the other end
is either outside $C$ or in another slot. Its trit is
common, so equality of the changes gives equality of
the remaining trit.
\end{proof}

\subsection{Groups without a fixed member}\label{ls:shift}

Call a group with a fixed site ordinary, and the other
groups movable, for the coverage argument. An ordinary
group can keep its true slot. It has a reporter there
and, if it has free sites, a free reporter on a retained
tie to a fixed site. The algorithm still needs a short
menu for a group all of whose members are free.

Guess, for each class, which slots have movable groups.
In each such slot consider a representative from one
movable group. Its profile consists of its nonsample
outside nonneighbors and its entries on the active
records other than those internal to this class. By
Lemma~\ref{ls:profile} the profile depends only on the
slot among free sites. Order the guessed slots by the
number of nonneighbors in this profile plus the number
of nonzero entries, in nondecreasing order. Guess just
this permutation and the actual priority of the chosen
group in the order of groups of that slot. The sum of
the slot counts is $O(|P|)$, so this costs $o(n)$ bits.

For each pair of final bounds in the constant menus,
offer the first guessed slot in the size order strictly
between those bounds, if any. A member of a movable group can use its own slot
as a candidate. At any candidate, every former outside
nonneighbor of this member still misses the representative,
by the strict interior in the first line of~\eqref{ls:gap}.
Each nonzero record change in the profile persists with
its sign. Indeed the strict bounds force both required
nonzero trits there. A required zero trit comes from an
outside nonneighbor, or a missed endpoint in the same
class. The latter would be an external endpoint and
would have given a point requirement. All nonzero
changes under consideration are visible. For clarity, let $D_g$ be the set of outside
nonneighbors off the sample and $R_g$ the set of
active records in this profile having nonzero
entry. At the old and proposed slots $g,g'$ we
have
\[
    D_g\subseteq D_{g'},\qquad R_g\subseteq R_{g'},\qquad
    |D_{g'}|+|R_{g'}|\le |D_g|+|R_g|.
\]
The last inequality follows from the guessed size
order and the availability of the original slot.
Both inclusions are equalities, and the nonzero
entries also have the old signs and magnitudes
by the trit tests. Thus the chosen
representative has exactly the old profile. The members
of the group have identical bounds for this lookup.
Their outside nonneighbors and relevant entries agree,
and an external endpoint in the class sees every free
site. Hence all members choose the same target.

This reassignment can be made simultaneously. Keep
the sample, the nonsplit vertices, the ordinary groups
and one representative at each used target in the
original poset. Substitute for each such representative
the ordered complete join of the movable groups assigned
to it, retaining their internal orders. Distinct groups
of a class are completely joined. Outside the class,
profile equality gives the required adjacencies, applied
twice for two replacements in different classes. Thus
substitution gives a transitive orientation of the
required graph. The ends of visible entries stayed in
place. A moved coordinate has the changes of its
representative on their records, except for records
internal to its own class. For those records, different
groups give zero entries by the ties and uniform joins.
Within a group its order is unchanged. For a record
internal to a moved group and a coordinate outside
the class the change is zero, since otherwise the
group would have a flagged endpoint. These checks
prove preservation of~\eqref{ls:whole}.
\subsection{Checks on an arbitrary branch}\label{ls:pass}

\begin{proof}[Proof of Theorem~\ref{ls:rowtest}]
A sample need not hit all large intervals on an
arbitrary assignment. We specify the actual checks and
reconstruct the required orientation from their answers. Use the components constructed
in Section~\ref{ls:ties}. The component computation sees
all its own sites, ranks, roles and reported slots, and
the identities of its active internal records.

\step{Local orders}
Each group declares itself ordinary or movable. In both
cases it has at least one reported slot and all reports
there agree. Use distinct ranks in $[B]$ within a group.
Check transitivity of the forward edge orientation on
its sites. Check~\eqref{ls:whole} for each of its internal
records on all its sites. At other present sites of the
same class the prescribed change is zero by the ties.

The component test sees only its own members.
To compare two groups in a bounded tuple we need
to know whether two reporters belong to the same
one. Give a group a common priority in $[B]$ in its slot. An
ordinary group has one reporting leader. Forbid equal
class, slot and priority at different ordinary leaders or
at an ordinary leader and any movable reporter. Movable
groups may share a priority in a slot. All their members
report. All flagged sites of split classes are in ordinary
groups and report. Thus for ordinary reporters
equality of class, slot and priority is equivalent
to membership in one group. At a shared movable
priority we will instead use uniformity.
These checks use the components and
bounded tuples of reports. On the covering branch take
the ranks of a linear extension within each group. Keep
the original priorities in ordinary groups and use those
of the target representatives for movable groups, as in
Section~\ref{ls:shift}.

\step{Checking the displayed positions}
Display the sample, all nonsplit positions and all
reporters. The remaining present sites are called
floating. Read directions on the displayed positions
by the sample and patterns for different signatures.
Within a nonsplit signature use the ordered patterns,
then height and vertex identifier. Within a split class
use slot, then priority, then rank in an ordinary group.
Check the sample patterns and all forced comparisons,
including the complete joins between different slots.
For a fixed class, slot and movable priority require
identical outside-class adjacencies throughout that
movable set. Check transitivity on the displayed
triples with at most one member from each such set.
This is sufficient. Any two different groups of the
class are completely joined by the nonedge ties.
The members of a common movable set have identical
comparisons to displayed outsiders, by the common
pattern and adjacencies outside the class and the
priority rule inside. The group orders within that
set can thus be joined in any order. On displayed
columns check every visible entry of~\eqref{ls:whole}.
Its endpoints are displayed and neither endpoint is
in a movable group.

\step{Restoring floating sites}
An ordinary group with floating sites designates one
reporting position as their proxy. Tag the proxy and
all floating sites and optionally other reporters of
the group. In the component require every floating
site to reach a reporting tag along retained ties
through tags. Require equality of outside-class
adjacencies and of all changes except those internal
to this class across every retained tie with both
ends tagged. Require the same equalities between
reporting tags with equal class, slot and ordinary
priority. This uses one bounded test per outside
position or per active record. In particular the
equalities hold from each floating site to its
proxy. For coverage tag the free members. Each
connected region of free sites has a free neighbor
of a fixed site, which can report by the enlarged
menu. Lemma~\ref{ls:profile} gives all the equalities.
Within the component also check that floating sites
have the proxy's trits against all flagged external
endpoints there.

Use the component order within a group. To every
position outside the group a floating site has the
same relation as its proxy. This gives the correct
adjacency by the checked equalities and the complete
joins within a class, applying the equalities twice
if both sites float. A triple using at most one site
per ordinary group reduces to a displayed triple.
A triple inside one group has been checked. Two
floating members of one group have identical outside
relations. It remains to handle a displayed member $x$
and one floating member of its group against an
outsider. Supply three Boolean fields at $x$, checked
by the component, specifying which of the three trits
at $x$ occur among its floating group members. Check
the triple for each indicated trit and each displayed
outsider, using the proxy for the missing outside
relation. The proxy is identified by its flag and
the same class, slot and ordinary priority as $x$.
A floating outsider can itself be replaced by its
proxy. This completes the transitivity check.

\step{Checking every entry}
At a floating column the entries on records external
or internal to another class equal those at the proxy.
For external records, an endpoint in the same group
has the required trit by the explicit component check.
Every other endpoint has the proxy's relation by
construction. For a record internal to this class the
component calculation already gives the entries in
its group. They are zero at the other groups of the
class by the ties and the uniform joins. Outside the
class, entries with different adjacencies were visible.
With equal adjacencies the imposed zero is correct by
the common pattern, also after restoring floating sites.
This exhausts~\eqref{ls:whole}.

\step{Size of the instance}
All checks outside the components use bounded tuples
of fields. In particular a profile is compared one entry
at a time. Earlier control choices are copied to a
component only when explicitly represented, as for the
edge and record positions. There are linearly many
positions and fields at any fixed rate and their menus
have polylogarithmic size. The number of successive
rate choices is fixed. The proof reconstructs an order
on every passing assignment, and the covering choices
were available at every realizing word. Apply
Lemma~\ref{ori:eval}.
\end{proof}

\section{The shared price and the running time}\label{ls:price}
\begin{proof}[Proof of Theorem~\ref{lm:fast}]
Use the lists of Theorem~\ref{lm:main}. If a repair is
affordable, a minimum one is inclusion-minimal by
positivity of the prices. On a covering list there are
$p=O_\epsilon(t)$ possible purchases and we have
one Boolean choice per name. Apply
Sections~\ref{ls:begin} and~\ref{ls:separate} and
Theorem~\ref{ls:rowtest}. The resulting comparison
graph has $O_\epsilon(t)$ positions in total. All
the local orientation conditions are on bounded
tuples of Boolean choices. The chordality and finite
conditions of Section~\ref{lm:bits} are first-position
instructions and bounded clauses on these choices,
with at most $h$ order symbols, independently of $p$.

For unit prices use the common cardinality counter
of Theorem~\ref{eg:main}. For arbitrary positive
integer prices, fix a large constant $D$ after the
list rate. Guess the paid names of price greater
than $D$ on the list and fix the bits of \emph{all}
such names. There are at most $\lfloor k/D\rfloor$
paid ones. Since $p\le C_\epsilon t$, the log cost
is $O((t/D)\log(2+C_\epsilon D))$ for large $D$,
using the sum of binomial coefficients. Subtract
their total price and count a price $d\le D$ by
$d$ equal bits. This still uses linearly many fields
at the chosen constants.

Now Theorem~\ref{eg:main} checks everything together.
Each stage with a fixed rate can be run after the
previous size constants have been set, so the sum of
the exponents can be made arbitrarily small relative
to $t$, with a common polynomial input factor.
Interleave the effective rates as in the earlier
search proofs. Thresholds and pinning of the purchase
bits give minimization and recovery. The actual tests
use the same bits for all occurrences, so each price
has been charged exactly once.
\end{proof}
\begin{corollary}[Adding incidence matrices]\label{lm:incidence}
In Theorems~\ref{lm:main} and~\ref{lm:fast}, allow also
an arbitrary number of chordality and total balance
requirements as in Lemma~\ref{lm:turn}. A single
purchase may remove any number of rows and columns
in any of these matrices. Count all their supplied
landmarks in $h$. The polynomial kernel here is for
the combined family problem.
\end{corollary}
\begin{proof}
The new tests supply just bounded hits and first-position
records. They need no extra data columns or vector rows.
Use Lemma~\ref{lm:two} and Section~\ref{lm:bits} for
the lists and kernel and Theorem~\ref{eg:main} for
evaluation. One purchase bit controls all occurrences.
For instance we can take the ordinary incidence of a
bipartite input or the closed-neighborhood matrix of a
graph for strong chordality as in Corollary~\ref{tu:both}.
The paths for the latter application are in the
incidence of that matrix.
\end{proof}
\clearpage
\unit{sharedgraphs}{Sharing a price across interval and chordal graphs}
\section{Which shared vertices can ever be necessary?}
\label{si:main}

We study interval and chordal graphs on overlapping
vertex sets. Each graph has its own edges and its own
test. In graph $G_i$ let the public set $A_i$ contain
all eligible names also used in another graph.
Other eligible vertices are private. There are
no repeated names within one graph. A purchase
removes a name everywhere and incurs its price
once. Prices are positive integers. To require
a co-interval or co-chordal graph, complement that
input before defining any graph parameters.

Theorem~\ref{ori:maskfamily} uses bounds on the
crossing rank and the length of induced paths in
the public graph. Here there is no restriction on
the crossing edges. For a fixed $a\ge1$ we require
\begin{equation}\label{si:alpha}
                      \alpha(G_i[A_i-X])\le a
\end{equation}
for the common purchase $X$. This imposes no new
restriction when the bound holds at the outset. A clique
of shared names may have arbitrarily many different
neighborhoods in the private graph.

\begin{theorem}[Shared interval and chordal deletion]\label{si:kernel}
At budget $k$, any number of these tests admits
deterministic $\rateK$ decision, minimization
through $k$ and recovery. There is a deterministic
polynomial kernel. The kernel can
return a single ordinary interval deletion instance
or a single ordinary chordal deletion instance.
The output budget may increase.

More generally, start with the family of Theorem~\ref{ori:batch}, of parameter
$t=k+s_b+u+1$ for fixed $b$. Add any number of
interval and chordality tests under~\eqref{si:alpha},
including in each $A_i$ every eligible name occurring
also in the starting family. Compute $s_b$ on the
starting family alone. Protection, bounded positive
hits on any names and the designated Boolean
restrictions are allowed. There is a deterministic
polynomial kernel in $t$ and deterministic
$2^{o(t)}N^{O(1)}$ decision, minimization through
$k$ and recovery.

\end{theorem}

There are two useful questions about a purchase.
\begin{enumerate}
\item If we restore one public site, can we
invalidate a given repair? A polynomial set
of sites covers every such restoration in
every affordable repair. Sections~\ref{si:poolbuild}
and~\ref{sc:public} answer this question for
interval and chordal graphs respectively.
\item Which occurrences of the shared names
should the different graph algorithms see?
For intervals at every fixed rate we limit
the total number of public occurrences to a
linear bound. For chordality we will only have
to expose the bits of the distinct public buyers
on a linear list. The construction for intervals
begins in
Section~\ref{si:slots}.
\end{enumerate}
Both arguments for intervals use the same geometric
lemma. Its input is one fixed graph, for example
the survivor of an unknown purchase. In the algorithm we find the representatives
without being given that survivor.
\section{Splitting a public clique at one private vertex}
\label{si:geometry}

For a clique $K$, say that $B_K\subseteq K$
\emph{represents its contacts} if for every
vertex $x$ the following implications hold
\begin{equation}\label{si:contacts}
\begin{aligned}
 K\cap N[x]\ne\emptyset&\ \Longrightarrow\
                            B_K\cap N[x]\ne\emptyset,\\
 K-N[x]\ne\emptyset&\ \Longrightarrow\
                            B_K-N[x]\ne\emptyset .
\end{aligned}
\end{equation}
Here $N[x]$ is the closed neighborhood. A vertex
can witness contact with itself. We allow the empty
clique, represented by the empty set.

\paragraph{An example.}
Take a long hole with vertex $v$, add a universal
vertex $b$ and add $c$ adjacent just to $v,b$.
In $K=\{v,b,c\}$, retaining $b,c$ represents every
contact. Yet deleting $v$ destroys the hole and
leaves an interval graph. For a distant position
$d$ of the hole consider instead
$K-N[d]=\{v,c\}$. Either neighbor of $v$ on
the hole meets just $v$ in this smaller clique.
The second question forces us to keep $v$.

Partition a public set $A$ into cliques $C$ and
a disjoint private set into marked cliques $D$.
Some vertices may be in neither set. For this
section only, the \emph{weight} of a set is the
number of distinct marked cliques it meets.

\begin{lemma}[One private reference]\label{si:witness}
Suppose every induced subgraph of weight at most
fifteen is interval. In each marked clique $D$
choose $R_D$ representing its contacts. Let
$R_*=\bigcup_D R_D$. Suppose $B\subseteq A$
represents, by intersection, the contacts of
each public clique $C$ and of both sets
\[
                  C\cap N[d],\qquad C-N[d]
                              \qquad(d\in R_*).
\]
Then $G$ is interval if and only if $G-(A-B)$
is interval. With $g$ public and $m$ marked
cliques one can take $|R_*|\le4m$ and
$|B|\le4g(1+8m)$.
\end{lemma}

\paragraph{The size estimate.}
In an interval graph the closed contacts on a
clique form two chains under inclusion. Fix a
point common to the clique intervals. An interval
to its left sees a nested set determined by its
right endpoint. An interval to its right gives
the other chain. Any interval containing the
point meets the whole clique. The same width
bound holds after complementing the contact
sets in $K$. Under the hypothesis of the lemma
three incomparable sets would already be witnessed
by three vertices and a column from each ordered
difference, at most nine sites. Thus each kind
of contact has at most two distinct minimal
nonempty sets. Choosing one member of each
gives the estimate.

\begin{proof}[Proof of the equivalence in Lemma~\ref{si:witness}]
Only the restoration direction needs proof.
Suppose the restriction is interval and the
whole graph fails. Choose a minimal induced
failure $H$, minimizing first its weight $m$
and then $|V(H)\cap(A-B)|$. Thus $m\ge16$.
Take $v\in V(H)\cap(A-B)$ and let $C$ be its
public clique. Write $D(H)$ for the union of
all marked cliques meeting $H$. We have two
sources of interval models.
\begin{enumerate}
\item Every vertex set of weight smaller than
$m$ induces an interval graph.
\item The graph
\[
           W=G[(V(H)-\{v\})\cup B\cup D(H)]
\]
is interval. Any failure would use fewer marked
cliques, or at most the same ones and fewer
omitted public vertices.
\end{enumerate}
In particular $W$ contains all the representatives
of a marked clique used by $H$, even those
outside $H$.

We will use a local observation about an induced
five-vertex path. Its middle interval lies between
the two disjoint outer ones, by the path order
of disjoint intervals in an interval model.
Indeed their consecutive intersection points
run in one direction, since nonconsecutive
vertices are disjoint. A vertex meeting both
outer ends therefore contains the middle interval.
It meets every vertex meeting that middle vertex.
This implication concerns at most seven vertices,
so it holds in $G$.

\step{A hole}
Go around the hole from $v$ and choose $t$ in the
eighth marked clique encountered. Each marked clique
occupies one or two consecutive positions. Both
arcs from $v$ to $t$ omit an entire marked clique,
and $t$ misses $v$. Some representative $d$ of
the marked clique of $t$ misses $v$. Put
$K=C-N[d]$, so $v\in K$.

Every member of $K$ misses $t$. Indeed a member
$x$ of $C$ meeting $t$ is off the hole and sees
$v$. Each arc together with $x$ induces an
interval graph by its smaller weight. A gap
between consecutive contacts of $x$ on an arc
would give a hole. Thus $x$ meets both positions
two steps from $t$ and by the five-vertex
observation it meets $d$.

Both neighbors of $v$ have contacts in $B\cap K$
by~\eqref{si:contacts}. Bypass $v$ through these
contacts in the clique. In $W$ this gives a walk
between the two nonadjacent neighbors of $t$ with
interior avoiding $N[t]$. A shortest such path
closes a hole with $t$. This contradiction also
covers coincident contacts, since we can suppress
consecutive repetitions.

\step{A path and its frame}
By the interval obstruction list~\cite[Definition~4.8
and Theorem~4.9]{JK}, every other failure this large
has an induced base
\[
                      L,p_1,\ldots,p_z,R,
\]
a top $u$ missing the base and one or two centers
seeing $u$ and every internal base vertex. A
single center misses both ends. With two centers
each meets a different end, and they are adjacent,
since otherwise they give a four-hole with
$u,p_1$. Write $c_L$ for the center missing $R$
and $c_R$ for the one missing $L$, possibly the
same center.

The frame consists of $L,p_1,p_z,R,u$ and the
centers. In any interval model containing the
frame, $u$ lies between $L,R$. Indeed the route
$L,p_1,c_L,u$ avoids $N[R]$ and the other
short route avoids $N[L]$. Of three disjoint
intervals the middle one separates the other
two on removal of its closed neighborhood.
Consequently $p_1,p_z$ are on opposite sides
of $u$ and each center contains the entire
interval of $u$. The full base supplies the
third route for the asteroidal triple $L,R,u$.

Call a marked clique meeting $H$ clean if all
its members in $H$ are on the base. There are
at least thirteen clean cliques. Each occupies
one or two consecutive positions on the base.

\step{The top}
Let $v=u$. By the frame argument with one extra
vertex, each member of $B\cap C$ meets the
centers. It must touch the base in $W$. Otherwise
it can replace the top in the asteroidal triple.
The connected union of the base intervals in $W$
meets each interval of the clique $B\cap C$.
By the common-point property some base vertex
meets all of that clique. It misses $v$, contrary
to~\eqref{si:contacts} for $C$.

\step{A center}
Let $v$ be a center. Choose $t_1,t_2$ in the fourth
clean clique from each end, respectively. There
are two further internal positions in both
directions from each $t_i$. In the marked clique
of $t_i$ choose a representative $d_i$ missing
$u$. Since $v$ sees both positions at distance two
from $t_i$, it sees $d_i$. Put $K_i=C\cap N[d_i]$.

For some $i$ every member of $K_i$ meets $u$.
Otherwise pick $x_i\in K_i-N[u]$ for both $i$.
Replace the middle of the base by the walk
\begin{equation}\label{si:bypass}
                   t_1,d_1,x_1,x_2,d_2,t_2 .
\end{equation}
It avoids $N[u]$ and leaves both short routes
of the frame intact. This witnesses an asteroidal
triple at smaller weight, since an entire clean
clique between the $t_i$ is omitted and no new
marked clique is introduced.

Both $d_i$ miss $L$ and $R$. If one met an
end, shortcut the base from that end to $t_i$
through $d_i$. Again a whole clean clique is
omitted. There are at least three strictly
before $t_i$ from that end and the short frame
routes use at most two of them. This would
give the same contradiction.

Fix the successful $i$. In $W$ the interval of
$u$ is disjoint from the whole connected union
of the base intervals. One end $e$ lies between
$u$ and $t_i$. The interval of $d_i$ meets $t_i$
and misses $e$, so lies beyond $e$ from $u$.
Every member of $B\cap K_i$ meets $u,d_i$ and
therefore $e$. With one center, $v$ misses $e$.
With two centers, the other one is in $W$ and
meets $u,t_i$, so meets $e$. Again $v$ misses
$e$. This contradicts~\eqref{si:contacts} on
$K_i$.

\step{A vertex on the base}
Choose $t$ in one of the sixth, seventh and eighth
clean cliques from $L$ such that $t$ misses $v$.
At most two of these cliques contain a neighbor
of $v$. There are at least five entire clean
cliques on either side of $t$.

We claim that every $x\in C$ meeting $u$ meets
every base position having at least three entire
clean cliques strictly on either side. Such an $x$
lies off the base and sees $v$. First, it sees an
immediate base neighbor of $v$. To prove this take
the frame, $x,v$ and two base steps from $v$ in
each available direction. These have smaller weight.
In an interval model $x$ covers the end of $v$
toward $u$. If two steps exist on both sides,
the immediate neighbors extend past opposite
ends of $v$. At $v=L$ the neighbor $p_1$ reaches
$c_R$, which misses $L$ and meets $u$. At $v=p_1$
put $L$ to the left of $u$. Both $p_2,p_3$ miss
$L$ and meet $c_R$, so lie to its right. Also
$p_3$ misses $p_1$, forcing $p_2$ to extend
past $p_1$ toward $u$. The other end is symmetric.

Let $J$ be the maximal consecutive run of contacts
of $x$ containing $v$. It has at least two sites.
Suppose a position as in the claim is missing
from $J$. Keep $J$, its immediate outside neighbors,
$x$ and the frame. Beyond the missing position
on the far side are three entire clean cliques,
of which the frame uses at most two and the
outside neighbor uses none. The retained graph
must be interval, yet it has an asteroidal triple.
\begin{itemize}
\item If $J$ reaches neither tip, take its two
outside neighbors and $u$. The run joins those
neighbors avoiding $u$. Each reaches $u$ via
its end of $J$ and $x$, avoiding the other.
\item If $J$ starts at $L$, take $L$, the next
position $w$ after $J$ and $u$. Use the base
prefix, $L,x,u$ and $w,c_R,u$, using
$R,p_z,c_R,u$ for the last route when $w=R$.
The other one-ended case is symmetric.
\end{itemize}
This proves the claim. In particular such an $x$
meets both sites two steps from $t$, hence every
vertex of the marked clique of $t$ by the
five-vertex observation. Take a representative $d$
of that clique missing $v$ and put $K=C-N[d]$.
Then $v\in K$ and all of $K$ misses $u$.

If $v$ is internal, in $W$ some route for the
triple $L,R,u$ must have been lost. Its original
route used $v$. For the base route, $K$ avoids
$N[u]$. For the short route at $L$ we must have
$v=p_1$. In a model of the frame with one further
member of $K$, that member meets $p_1$ and misses
$u$, so is on the $L$ side and misses $R$. The
opposite short route is symmetric. In each case
the two neighbors of $v$ on the lost route have
contacts in $B\cap K$. Passing through that clique
restores the connection, a contradiction.

Finally let $v=L$. The same frame argument shows
that $K$ misses $p_z,R,u$. Choose $y,w\in B\cap K$
with $y$ meeting $p_1$ and $w$ missing $c_R$.
Both exist by~\eqref{si:contacts}. In $W$ we
have an asteroidal triple $w,R,u$. From $w$ go
through $y$ to $p_1$, then along the base to $R$
avoiding $N[u]$, or through $c_L$ to $u$ avoiding
$N[R]$. The walk $R,p_z,c_R,u$ avoids $N[w]$.
The case $v=R$ is symmetric. This exhausts the
roles of $v$ and proves the equivalent tests.
\end{proof}

\subsection{One public set for every interval repair}
\label{si:poolbuild}

\begin{theorem}[All potentially needed public vertices]\label{si:pool}
For a graph $G$ and $A\subseteq V(G)$ one can,
in deterministic polynomial time, either certify
that $G$ has no interval repair through $k$ or
find $B\subseteq A$ with
\[
                 |B|=O\big(\alpha(G[A])(k+1)^{33}\big)
\]
such that for \emph{every} $X\subseteq V(G)$ of
size at most $k$,
\begin{equation}\label{si:restore}
 G-X\text{ is interval}\quad\Longleftrightarrow\quad
 G-\bigl(X-(A-B)\bigr)\text{ is interval}.
\end{equation}
\end{theorem}
\begin{proof}
If $A$ is empty return the empty set. For $k=0$
use recognition. Use the redundant solution of
Agrawal, Misra, Saurabh and Zehavi~\cite{cbkernel:ivd},
Definition~3.1 and Lemma~3.1 of the
\href{https://akanksha-agrawal.weebly.com/uploads/1/2/2/2/122276497/ivd-kernel.pdf}{full version}.
With redundancy fifteen it gives a rejection or
a set $M$ of size $O((k+1)^{16})$ with $G-M$
interval. There is a family of subsets of $M$
hit by every repair through $k$ such that each
obstruction meeting $M$ in at most fifteen
vertices contains one of those subsets. Thus
for every repair $X$ through $k$ we have
\begin{equation}\label{si:reference}
        G-(M-Z)\text{ is interval}
      \qquad (Z\subseteq M-X,\ |Z|\le15).
\end{equation}
Otherwise the obstruction would contain a
required set disjoint from $X$.

\step{A table computed before $X$ is known}
Start $B$ with $A\cap M$. Partition $A-M$
into cliques, using at most $\alpha(G[A])$
of them. Indeed, in an interval model of
$G[A-M]$ repeatedly take a vertex with earliest
right endpoint and remove its closed neighborhood,
which is a clique. The chosen vertices are
independent.

For each resulting clique $C$ there are at most
$1+2|M|$ choices in the following family of sets $K$.
\[
             C,\qquad C\cap N[d],\qquad C-N[d]
                         \qquad(d\in M).
\]
For every $x\in V(G)$ and each such $K$ add to
$B$ each of
\[
                      K\cap N[x],\qquad K-N[x]
\]
whose size is at most $k+1$. For $x\notin M$
the two chains on $K$ in $G-M$ show that at
most $4(k+1)$ vertices are added per choice
of $K$. Each chain of small sets is covered by
its largest member. For $x\in M$ use the bound
$2|M|(k+1)$. Thus
\[
 |B|\le |A\cap M|+
    \alpha(G[A])(1+2|M|)(4+2|M|)(k+1),
\]
as asserted.

\step{One restoration at a time}
Fix an interval repair $X$ and restore
$v\in X\cap(A-B)$ in its clique $C$. In
$G'=G-(X-\{v\})$ use just the public clique
$C'=C-(X-\{v\})$. Use every member of $M-X$
as a singleton marked clique and as its own
representative. Equation~\eqref{si:reference}
gives exactly the small-weight hypothesis of
Lemma~\ref{si:witness} on $G'$.

The set $C'-\{v\}$ represents all the required
contacts. Otherwise one of the two signs for
some $x$ and some original $K$ above would have
$v$ as its sole remaining witness. The original
sign set then has size at most $1+|X-\{v\}|$,
so $v$ would have been kept in $B$. By
Lemma~\ref{si:witness}, since $G'-v$ is interval,
$G'$ is interval. Repeat at the current purchase
until every site in $X\cap(A-B)$ has been
restored. The converse follows by heredity.
\end{proof}
\closingpiece{194pt}
\section{Public purchases in a chordal layer}\label{sc:public}

The interval argument uses the two chains of contacts
on a clique. There need be no such chains in a chordal
graph. We will use the paths of Section~\ref{dt:gates}
twice, once to reduce the number of connections we
must reproduce and once to detect the vertex that a
repair cannot put back.

\begin{theorem}[Every essential public vertex for chordality]
\label{sc:pool}
In polynomial time, given a graph $G$, a set $A$ of
public vertices and $k$, one can either certify that
$G$ has no chordal repair of size at most $k$ or find a set $B\subseteq A$
of size polynomial in $k+\alpha(G[A])+1$ such that
for every $X\subseteq V(G)$ through cardinality $k$,
\begin{equation}\label{sc:restore}
 G-X\text{ is chordal}
       \quad\Longleftrightarrow\quad
 G-\bigl(X-(A-B)\bigr)\text{ is chordal}.
\end{equation}
No bound on the independence number is needed as input.
\end{theorem}

The conclusion concerns the \emph{same} $X$ on all
other vertices. We temporarily replace the private
part of $X$ to obtain a small domain of relevant
decisions. Once the necessary public vertices have been
located, we discard this temporary repair.

\subsection{Preparing for all repairs at once}\label{sc:packing}

The filter here must cover all affordable
repairs simultaneously. Use the weighted bases of
Corollary~\ref{filt:pre} over the rationals.
For any one application let $D$ be the dimension
of the coefficient rows through the degree used
there and take $H=16D$.

Cap $k$ at the graph order. Use Theorem~2 of Jansen and
Pilipczuk~\cite{JP} to reject or find a set $M$ of size
polynomial in $k+1$ with $G-M$ chordal. Start with
public set $A\cup M$ and put
\[
                 q=|M|+\alpha(G[A-M])+1 .
\]
The second term can be computed on a chordal graph.
Thus $q$ bounds the independence number of the initial
public set and is polynomial in the desired parameter.

Apply the preparation of Section~\ref{shore:prepare}
to this single graph. Use Corollary~\ref{filt:pre} in place
of a fixed-rate choice at each filtering step. In detail,
an item with guard $J$ is represented by
$\prod_{x\in J}g(\operatorname{id}(x))$ in the $k+1$
coefficients of $g$. At an intended repair take the
roots to be the purchased identifiers. Each guard size
is bounded. For the contact step an active disjoint
packing has size at most $k+2q$, by the three-contact
argument of Section~\ref{shore:prepare}. Use a threshold
$H(k+2q+1)$ with $H>D$. For the hole rounds the active
mass is at most $k$ as in Section~\ref{dt:prepare}.
Use threshold $H(k+1)$ and the same rounding of bag
lengths. These are polynomial thresholds. The
nine rounds for $d=8$ suffice here. The stronger
threshold of Section~\ref{dt:prepare} is used for
the additional orientation requirements there. All active
items for \emph{all} through-budget chordal repairs
are retained. Each stage promotes only polynomially
many bags, including the branching nodes.

Write $P$ for the resulting public set, $F=G-P$,
and $Q$ for $q$ plus the number of promoted bags.
There is a family of necessary bounded hits on $P$.
We detail the invariants used below.
\begin{itemize}
\item At every actual repair, $P-X$ has a cover by
at most $Q$ cliques. Cover the original public part in
the chordal survivor as in Section~\ref{shore:prepare}
and add the promoted cliques.
\item Whenever the public purchases meet the hits, the
remaining public contacts of any raw component $C$ of
$F$ are covered by at most four cliques. The old contacts
have no independent triple and no four- or five-hole,
and the promoted contacts lie in two border bags.
\item On those public statuses the raw private graph
with any at most $d$ surviving public vertices is
chordal. Each raw hole would otherwise have gained a
public vertex in every round. Include the explicit hits
on failing sets of at most $d$ public names. In particular
$C$ together with its remaining public contacts is chordal,
since a hole would use at most eight contacts.
\end{itemize}
An impossible necessary hit certifies rejection. From
now on all polynomial size estimates are in $k+Q+1$,
except for input-polynomial work and the sizes of the
raw sets of records.
\subsection{A different exclusion set for each pair}
\label{sc:record}

For a component $C$ of $F$ call a vertex of $P$
meeting $C$ a contact. Take nonadjacent contacts
$u,v$ with $C+\{u,v\}$ chordal. The predicate
$\phi_{uv}(Y)$ asks whether $u,v$ are joined
by a path with interior in $Y\subseteq C$. It
is evaluated on the vertices we keep. Use
\eqref{dt:imply} to group pairs by equality of
their predicates on every subset. Call a class
simple if removing all common private neighbors
of the ends makes its predicate false. Those
neighbors are determined by its true singleton
evaluations, so the definition is independent
of the representative. On a set $Y$ a simple
predicate holds precisely when $Y$ contains at
least one such neighbor.

A record consists of this pair and three pairwise
nonadjacent public witnesses, possibly including
the ends. We recall the two tests of
Section~\ref{dt:gateproof} in a form suited to
polynomial preprocessing. Make the following list
of violations for each record, before any purchase.
\begin{enumerate}
\item Include $\{x\}$ if $x\in P$ sees both
$u,v$ but misses at least one witness.
\item Replace either or both ends. A substitute
for $u$ must be a public contact adjacent to
$u$ and nonadjacent to $v$, and symmetrically
for $v$. For resulting distinct nonadjacent
ends $u',v'$ with
\[
      \phi_{uv}\Rightarrow\phi_{u'v'}
                  \quad\text{but}\quad
      \phi_{u'v'}\not\Rightarrow\phi_{uv},
\]
include the set of the one or two substitutes used.
\end{enumerate}
As in the original tests these lists are made
within the indicated private component. Each
comparison uses at most four connectivity queries
by~\eqref{dt:imply}.

Take a maximal pairwise disjoint family of listed
sets. If it has more than $k$ members, discard
the record. Otherwise let $Z$ be their union.
Then $|Z|\le2k$ and all violations meet $Z$.
Both tests pass when restricted to $P-Z$ and
continue to pass on every subset of $P-Z$.
The exclusions $Z$ may differ from one record
to the next. We use them to count the classes.

\paragraph{Why the remaining records suffice.}
For any public purchase $B'\subseteq P$ of size
at most $k$ meeting the necessary hits, the kept
records suffice in Lemma~\ref{dt:gate}. In a first
failure, the bridge pair and witnesses supplied
by that proof pass both tests on \emph{all} of
$P-B'$. Thus $B'$ hits every listed violation
for that record and it was not discarded. This
also applies when just one public purchase has
been restored, as long as the hits still hold.

\begin{lemma}[A bound on the relevant classes]\label{sc:rect}
Fix a repair $X$ and consider the kept records whose
ends and three witnesses survive. Count the nonsimple
classes and those simple classes whose predicates hold
on $C-X$, as in Section~\ref{dt:rectangles}. Their total
number is polynomial in $k+Q+1$.
\end{lemma}
\begin{proof}
Put $W=P-X$ and $f=2k+1$. We explain why the rectangle
argument of Section~\ref{dt:rectangles} works with
prefixes of length $f$, with no common sample.

\step{A rectangle at one tree edge}
Partition the surviving contacts $N\subseteq W$
of $C$ into at most four cliques. A rectangle
between two such cliques is a product of subsets
with no adjacency across the product. For instance,
take the contacts whose subtrees lie on opposite
sides of a tree edge in the clique tree of $C+N$.
Order each side by decreasing
reach toward the other side in the clique tree. If an
end of a kept pair is after the first $f$ entries, replace
it by an entry of this prefix outside its own record's
$Z$. Do this on both sides when needed. Each replacement
lies in the same clique, the cross pairs remain nonedges,
and the gap only shrinks. Thus the old predicate implies
the new one. The second test rules out strict weakening.
The rectangle accounts for at most $f^2$ predicates.

\step{A connection that survives}
For a true connection use the marked hull of the
$Q$ home cliques in a clique forest of $G-X$. Mark
also the branch nodes. A gap used by a private path
is on the hull, and each of its edges is crossed by a
surviving vertex of the corresponding raw component,
so the edge determines that component. Select the
hull edges incident with marks. For a gap strictly
inside a corridor between marks use the two lists
of Section~\ref{dt:rectangles}, from the left and the
right, in decreasing order of reach. Select the first
edge beyond the reach of \emph{each} of the first
$f$ entries on each side, taking shorter lists in full.

These edges meet the gap. Otherwise consider the first
entry outside $Z$ on each side. If an end occurs in
the prefix its own next edge is already selected.
Thus both lists have such an entry in their prefixes,
reaching at least as far as the corresponding end.
If one fails to reach the opposite end, its next edge
meets the gap. If both reach, they give two common
neighbors whose intersection lies strictly inside
the corridor with its unmarked branches. Each of the
three independent witnesses must meet that intersection
by the first test and the subtree Helly property.
To reach their own home marks their subtrees must
then pass one of the two borders, which cannot
accommodate three independent vertices.

There are $O(Qf)$ selected edges. At each take opposite
sides for the pairs of contact cliques in the determined
component, giving constantly many rectangles.

\step{A broken nonsimple connection}
For a broken nonsimple predicate use the first or last
edge crossed by a purchased vertex on one of the at most
six routes in the raw tree of $C+N$. Indeed on a broken
gap edge all private crossing vertices were purchased.
One is outside the common neighborhood of the ends,
since deleting only that neighborhood does not break
a nonsimple predicate. That vertex cannot cross the
entire gap. The corresponding extreme lies in the
gap and gives the rectangle as in Section~\ref{dt:rectangles}.
This adds $O(k)$ rectangles. All counts hold for the
fixed repair although the exclusions vary per record.
For instance $300(Q+k+1)f^3$ bounds the count.
Indeed branch closure gives at most $2Q$ marks
and fewer than $2Q$ corridors. Their incident edges
and the two sets of at most $f$ further edges per
corridor give at most $4Q(1+f)$ choices. The
six local routes add at most $12k$ further edge
choices. Use at most twelve ordered pairs of
contact cliques per edge and at most $f^2$
predicates per rectangle.
\end{proof}

\paragraph{Which connections to keep.}
As in Section~\ref{dt:rectangles}, give each class a
token. For a nonsimple record require one of the five
public names or its token. For a simple record add the
further alternative of buying a common private neighbor,
one clause per such neighbor. Include the necessary
public hits. At every repair $X$, the set $X$ together
with the counted tokens is a hitter of polynomial size
by Lemma~\ref{sc:rect}. Use the polynomial list of
Lemma~\ref{S:lem:positive} at this size bound to
obtain a set $L$ of sites and tokens. For every such
hitter, intersection with $L$ is still a hitter.

Consider now any public purchase with
\begin{equation}\label{sc:range}
                     X\cap P\cap L\ \subseteq\ B'\
                                      \subseteq\ X\cap P .
\end{equation}
A live kept record without its token in $L$ is simple
and all its common private neighbors are in $X\cap L$.
Otherwise the restricted hitter misses a clause.
Consequently it suffices to preserve the statuses of
private sites in $L$ and the answers to predicates
of classes with tokens in $L$. Under these conditions,
for every $B'$ in~\eqref{sc:range}, the old and new
private decisions give chordality together or failure
together. Apply Lemma~\ref{dt:gate} starting with
whichever side is chordal, using the sufficiency of the
kept records just proved. The public hits still hold
by the same restricted hitter.
\subsection{Reproducing a partition without increasing the price}
\label{sc:copy}

An arbitrary representative of a cut on a tree might
be too expensive. We show that the cost comparisons
can be made separately on short pieces of the tree
even though one vertex can cross many pieces.

\begin{lemma}[Crossings of a marked forest]\label{sc:cross}
Let $H$ be chordal with protected terminals $T$, observed
vertices $D$ and positive integer prices $p$. In polynomial
time one can find a set $U$ of size
$O(|D|+k|T|(k|T|+|D|+1))$ such that every permitted
deletion $X$ of price at most $k$ has a permitted replacement
$Y\subseteq U$ with
\[
  p(Y)\le p(X),\qquad Y\cap D=X\cap D,\qquad
  \Pi_T(H-Y)=\Pi_T(H-X),
\]
where $\Pi_T$ partitions the terminals by connectivity.
\end{lemma}
\begin{proof}
In a clique forest mark one home bag per terminal and
the branch nodes of their hull in each tree.
The paths between successive marks form $O(|T|)$
\emph{corridors}. For an edge $e$ let $C_e$ be the
intersection of its bags. A vertex crosses $e$ if it belongs
to $C_e$. A deletion $X$ breaks a corridor
if $C_e\subseteq X$ for some edge on it. Thus we
care only whether the corridor breaks, and we
can change the location of the break.
Two terminals in one tree remain connected exactly when no
corridor between their homes breaks. Consecutive surviving
crossings meet in a bag, and any connecting walk covers the
tree path.

At each corridor end order the vertices crossing its first
edge by decreasing reach along the corridor. Take the first
$k$ vertices, or all of them if fewer.
Together with $D$ they form the probe set $P$.
An edge $e$ is affordable if $C_e$ is deletable at price
at most $k$. A vertex of $C_e$ that also crosses another
corridor belongs to $P$. Indeed it crosses the first edge
at one end, and every predecessor there also crosses $e$.
Positivity gives $|C_e|\le k$.

Group affordable edges by corridor and label $C_e\cap P$.
Each probe crosses an interval, so a corridor has at most
$2|P|+1$ labels. Retain a cheapest crossing set per group
and add $D$ to get $U$. This gives the size bound since
$|P|\le |D|+O(k|T|)$.

In each broken corridor choose $e$ with $C_e\subseteq X$.
Take the union of the corresponding representatives and
$X\cap D$ as $Y$. The labels give $Y\cap P\subseteq X\cap P$.
The price off $P$ cannot increase on a chosen edge, since
the two crossing sets agree on $P$ and we took a cheapest
representative. Different corridors charge disjoint sets
off $P$ by the crossing property. Thus $p(Y)\le p(X)$. Each broken
corridor remains broken, and an intact one cannot lose a
surviving crossing to another corridor, since that vertex
would be a probe.
\end{proof}

\closingpiece{158pt}
\begin{center}
\begin{tikzpicture}[x=1pt,y=-.87pt]
\draw[line width=1pt,ink] (27,520)--(435,520);
\foreach \x/\v in {27/0,95/1,163/2,231/3,299/4,367/5,435/6}{
 \node[circle,draw=ink,fill=white,minimum size=11pt,inner sep=0pt] at (\x,520) {};
}
\foreach \x in {27,435}
 \fill[ocean] (\x,520) circle (5pt);
\foreach \x/\y/\cost in {61/520/1,129/520/2,197/520/1,265/520/2,333/520/2,401/520/1}{
 \node[font=\small] at (\x,501) {$\cost$};
}
\draw[line width=2pt,ocean] (34,532)--(88,532) (374,532)--(428,532);
\draw[line width=1.7pt,rust] (194,513)--(200,526) (199,513)--(205,526);
\node[anchor=north west,text width=457pt,font=\small,inner sep=0pt] at (0,553)
  {Numbers give the cost of cutting a tree edge. Suppose each
   crossing vertex uses only its one edge. Keep the two end
   crossings under observation. Among the four interior edges
   with the same empty set of probes, the cheapest cut costs
   one. The first would cost two.};
\end{tikzpicture}
\end{center}

For each token in $L$ take a representative pair of its
class and use the two gate cliques of
Section~\ref{dt:rectangles}. In $F$ add a distinct
protected simplicial terminal on each gate, adjacent
only to that clique. The two terminals are connected
precisely when the predicate is true. Additional terminals
cannot create a new connection between private vertices,
since a path through such a terminal can be shortened
inside its clique.

Apply Lemma~\ref{sc:cross} with $D=L\cap V(F)$.
Discard the new terminals from the purchase
domain, writing $U\subseteq V(F)$ for the result.
For each actual $X$ we now have temporary private
purchases $Y\subseteq U$ preserving the equivalence
after~\eqref{sc:range} for every indicated $B'$.
The existence of $Y$ is enough. No guess of this
private purchase is needed.

\subsection{A small cut instead of a common sample}
\label{sc:nine}

In $G$ take $P\cup U$ as temporarily eligible, protecting
the other vertices. An original repair $X$ has given
a temporary repair $X_0=(X\cap P)\cup Y$ of size at
most $r=k$, since $|Y|\le |X\cap V(F)|$. The surviving eligible vertices have
a cover by at most $Q+|U|$ cliques. For $v\in X\cap(P-L)$
we also have
\[
     G-(X-\{v\})\text{ chordal}
           \quad\Longleftrightarrow\quad
     G-(X_0-\{v\})\text{ chordal}.
\]
Here is how to find a polynomial set of all possible
essential vertices on the temporary ground.

Use the contexts of at most nine eligible sites in
Section~\ref{shore:nine}. Forbid each nonchordal context
by a hit. In a passing context consider the same
induced paths with nine eligible positions in order
\[
                         a,*,p,*,x,*,q',*,b .
\]
Fix their actual neighbors $u,w$ of $x$. The polynomial
path test is the one in that section. We want a set
$S$ of eligible positions excluding $x$ for which the
following components are disjoint and anticomplete.
\begin{itemize}
\item The component of $u$ on $S\cup\{u\}$ outside $N[a]$.
\item The component of $w$ on $S\cup\{w\}$ outside $N[b]$.
\end{itemize}
The set may depend on this one path record.

\paragraph{Deciding which records to keep.}
Start with all eligible vertices except $x$ in $S$.
Build the two indicated graphs on disjoint copies,
with edges in both directions. Add arcs from left to
right for equality or adjacency of original sites.
A directed path from the left $u$ to the right $w$
exists exactly when the test fails. Protect $u,w$
wherever present. Take a minimum directed vertex
cut between these copies with unit prices on the
other copies. Discard the record if it exceeds $2r$.
Otherwise exclude the names of the cut copies from
both sides. This gives a working $S$ missing at most
$2r+1$ eligible vertices including $x$.

\paragraph{Coverage of a necessary purchase.}
Suppose restoring $x\in X_0$ creates a hole.
A short failure or a failing nine-site context gives
a hit met solely at $x$. Otherwise take the four
eligible positions on either side of $x$ on the
hole, as in Section~\ref{shore:nine}. With all
surviving eligible vertices as $S$, the two components
pass the test by the two bridges through $a,b$ on
the rest of the hole. In particular removing both
copies of the other purchases is a feasible cut.
Thus this record was kept.

\paragraph{Few possible surviving centers.}
In the current temporary survivor consider the kept
records whose nine named sites all survive. In each
record restrict its working $S$ further to the surviving
eligible vertices. The test still passes. The proof
in Section~\ref{shore:nine} puts the center in a prefix
of one of two lists per corridor of the marked hull
in this survivor. To recall the point of that proof,
orient the route so that the first gap edge without
an available crossing outside $N[a]$ is traversed
upwards. For the last mark before the center and
its parent use the list ordered by reach toward the
lower mark if the edge is between the marks, and by
highest occurrence otherwise. All predecessors of
$x$ cross that edge and miss $a$. They are therefore
absent from this particular $S$. At most $2r+1$
surviving eligible vertices are absent. The lists
depend on the survivor and its home cliques alone.
Hence the first $2r+2$ entries of each suffice
simultaneously, even though the exclusions vary.
There are $O((Q+|U|)(r+1))$ such centers.

\begin{proof}[Proof of Theorem~\ref{sc:pool}]
Give each possible center one token. For each kept
record require one of its nine sites or its center
token. The temporary purchases and the tokens for
the surviving centers just counted hit these clauses
and the small failures. Their number is polynomial.
Every essential temporary purchase is a sole hit,
since its own token is absent. The polynomial version
of Lemma~\ref{S:lem:positive} gives one set containing
all such sole hits over all the temporary repairs
used in the argument.

Intersect the union of this set and $L$ with $A$,
discarding all tokens. Every originally essential
public purchase outside $L$ was essential also at
its temporary repair. Thus the union covers every
one-site failure. Restore any purchases outside the
union in $A$ successively, applying the same guarantee
to the current through-budget repair at each step.
This proves~\eqref{sc:restore}.
\end{proof}
\section{How often can one shared name matter?}\label{si:sharing}

\begin{proof}[Kernel for unit prices in Theorem~\ref{si:kernel}]
Turn~\eqref{si:alpha} into positive hits on the independent
$(a+1)$-sets of each $A_i$. A feasible instance has
$\alpha(G_i[A_i])\le a+k$. Apply
Theorem~\ref{si:pool} or~\ref{sc:pool} to each added
graph in its required polarity. Each construction
begins with a set $M$ of polynomial size whose removal
leaves a chordal graph. Compute the independence number
on $A_i-M$. If this exceeds $a+k$, reject. Otherwise
$\alpha(G_i[A_i])\le a+k+|M|$ and the returned sets
$B_i$ are polynomial in $k+1$. In the interval case
the clique partition uses at most $a+k$ cliques,
giving $|B_i|=O_a((k+1)^{34})$.

\step{Keep only polynomially many extra graphs}
Let $F_i=V(G_i)-A_i$. The eligible parts of these sets
are disjoint from one another and from the original
graph tests. Give the $i$th added graph a temporary
token $t_i$. For every $J\subseteq A_i$ with
$|J|\le 2a+12$ for which $G_i[F_i\cup J]$ fails its target
test, form the clause
\[
                            J\cup\{t_i\}.
\]
A solution satisfies these clauses by adding the token
for each graph with a private purchase. There are at
most $k$ such tokens. Apply the saturation calculation
of Lemma~\ref{ori:screenkernel} at hitter size $2k$
to these clauses together with \emph{all} positive
hits, including those of the original problem.
Keep the token-free retained hits and the full
additional tests whose tokens occur among the retained
clauses. The tokens themselves disappear.

For any solution on the retained instance add tokens
for the retained graphs with a private purchase.
The resulting set hits every retained clause and
so every original one. In particular~\eqref{si:alpha}
holds everywhere. Any remaining minimal
obstruction uses at most $2a+12$ public names.
On a path or a hole, $s$ designated positions
contain an independent set of size at least
$\lfloor s/2\rfloor$, and the large obstructions
have at most three further vertices. Thus an omitted
graph would fail already on $F_i$ together with a set
$J$ of that size disjoint from the purchases.
Its clause was missed, since its token was not
added. This contradiction also shows that an omitted
graph already passes with its private vertices restored.
Keep the original ground available for constraints,
even at names no longer tested by any graph.

\step{Restrict the occurrences}
In a remaining extra graph replace each occurrence of
a name in $A_i-B_i$ by a fresh protected vertex with
the same incidences. For every physical purchase
through the cap this has exactly the effect of the
restoration in~\eqref{si:restore} or~\eqref{sc:restore}.
The original name
is still available in other graphs and in the hits.
The remaining public occurrences in the added graphs
are polynomially many in $k+1$.

Each remaining graph test is now one of the masks in
Theorem~\ref{ord:dict}. For any subfamily
the increase in~\eqref{ori:excess} is at most the number
of new public occurrences, because new private occurrences
add distinct names to the union. Apply
Theorem~\ref{ori:batchkernel} to obtain a polynomial
kernel in $t$. Its output may change the graph targets.

For a return to a single graph reduce the resulting
instance, whose language is in $\mathsf{NP}$, to Vertex
Cover. Cap its new budget $K$ at the number of vertices.
For every input edge $uv$ add $K+2$ new common neighbors
of $u,v$ private to that edge. Use just these incidences.
An uncovered edge leaves two of its common neighbors
and hence an induced square. Deleting
a cover leaves a disjoint union of stars and isolated
vertices, an interval graph and thus chordal as
well. There are no shared names in this output.
For the complementary targets take
the complement.

This proves the kernel assertion at unit price.
The polynomial set of all the retained shared
names could also be used for search. Guessing
up to $k$ purchases there would, however, cost
$O(k\log(k+2))$ bits. For the sharper time bound
we will restrict the \emph{sum} of the public
set sizes at a chosen rate, in
Theorem~\ref{si:cases}.

\end{proof}

\subsection{Combining the added tests with one more price record}
\label{si:record}

In this subsection prices are unit. There is a
version of the kernel argument in which the first
predicate need not itself be an ordered graph test.
On a set of names $R$ write $p_R(A)$ for the minimum
number of purchases passing the predicate and respecting
protection with trace $A$ on a specified $D_R\subseteq R$.
Truncate above $k$ to infinity. By a \emph{price record}
we mean a polynomial-time construction of a string of
length polynomial in $k+|D_R|+r+1$, for some parameter $r$,
on which the relation $p_R(A)\le j$ for $j\le k$ has a
polynomial-time witness verifier. One record must serve
all traces and thresholds. A kernel preserving only the
answer at one budget would not suffice.

\begin{lemma}[Adding interval and chordal tests to a price record]
\label{si:join}
Suppose the first predicate has a price record. Add the
tests of Theorem~\ref{si:kernel}, including every occurrence
of a buyable name of $R$ in the corresponding public set.
Allow bounded positive hits on all names and fixed-arity
relations on $u$ designated names. The combined problem
has a deterministic polynomial compression to an
$\mathsf{NP}$ language in $k+r+u+1$. If one unrestricted
private chordal or interval test and a fixed passing
primary instance on protected names are allowed, it has a
polynomial kernel.
\end{lemma}
\begin{proof}
Perform the screening and occurrence restrictions of
Section~\ref{si:sharing}. Neither step used the form
of the primary test. Put in $D$ all remaining buyable
public names of the added tests, the names in retained
positive clauses and all designated names. Remove
protected choices from clauses and substitute their
known bits in other relations. Deduplicate the relations.
The size of $D$ and the number of retained clauses and
relations are polynomial in $k+u+1$.

Index the primary predicate by $0$ and the retained
additional tests by $i>0$. Let $D_i$ be the members of
$D$ occurring in test $i$, with $D_0=D\cap R$. Every
name outside $D$ is used in at most one test.
For $A\subseteq D$ satisfying all remaining constraints
on these names, the minimum joint price at this trace
is, through the cap,
\begin{equation}\label{si:sum}
            |A|+\sum_{i\ge0}
                \bigl(p_i(A\cap D_i)-|A\cap D_i|\bigr).
\end{equation}
Indeed the $|A|$ payments are made once. After fixing
them, the remaining choices are disjoint, as
in~\eqref{ori:sum-traces}. A term of infinite price
rejects the trace.

The primary record is supplied by hypothesis.
For each additional test use the construction in the
proof of Theorem~\ref{ori:batchkernel} on that single
mask, retaining $D_i$ as designated names before the
final many-one reduction. Chordality is handled by
Lemma~\ref{ori:markedch}. For an interval test take
the cocomparability predicate and the positive hits
on induced squares by Lemma~\ref{ord:interval}.
The saturated hits add only polynomially many local
observations in the proof of Theorem~\ref{ck:kernel}.
The local verifier may guess these extra bits, charging
them locally unless they already belong to $D_i$.
Keep forced bits and price offsets as in
Section~\ref{ori:marked}. This gives precisely the
required threshold records, including for complementary
targets in their chosen polarity.

Output the records, the remaining constraints and the
incidences of the $D_i$. Guess $A$, a local threshold
$j_i\le k$ and a witness for each record. Check the
constraints and~\eqref{si:sum} with $j_i$ in place of
the minima. Upper bounds suffice and the true minima
witness every affordable trace. For the kernel use the
single private test of Section~\ref{si:sharing}, giving
the primary part a fixed empty passing instance in the
applications below.
\end{proof}

\begin{corollary}[Three choices of primary predicate]\label{si:matrix}
The kernel of Lemma~\ref{si:join} applies with parameter
$k+u+1$ to any of the following primary predicates.
\begin{enumerate}
\item Principal deletion to total balance on one symmetric
binary matrix with arbitrary diagonal.
\item Simultaneous membership in any family of ordered-triple
masks on one original graph, with a separate order for each.
\item Distance heredity of an arbitrary graph.
\end{enumerate}
These include the single symmetric case and the common-graph
mask case of Theorem~\ref{eg:joint}.
\end{corollary}
\begin{proof}
For distance heredity use Theorem~\ref{dh:record}.
For the first case use the swap of Lemma~\ref{tu:designated}
and the record of Corollary~\ref{orb:trace}, before the
conversion to an ordinary graph.

For the second use the reductions of
Corollary~\ref{dt:intersection}. Form all bounded
prohibitions on the original names first. Saturate their
positive clauses and add their retained names to the
observations. If at most one mask remains, its record is
the single-test construction used in Lemma~\ref{si:join}.
With just bounded clauses keep their observed bits.

The remaining case, up to complementation, is simultaneous
chordality and comparability. Apply the polynomial part of
Lemma~\ref{dt:offer} with all these observations, using
the polynomial modulator of Section~\ref{dt:scales}.
Represent protected vertices by $k+1$ adjacent twins in
the tested polarity after taking out the bounded
prohibitions, as in Corollary~\ref{ws:intersect}.
Discard artificial names from the offer, restoring their
groups, and include the observations. The resulting
polynomial set contains a minimum repair at each affordable
trace. Restrict all purchases to this set and designate
every candidate bit. Take two records on the restricted
domain, one for chordality and one for comparability, using
Lemma~\ref{ori:markedch} and Theorem~\ref{ck:kernel} as
above. All other names are protected. Guess the same
candidate bits in both records and charge them only once.
Testing both records at the number of chosen bits checks
exactly that purchase. This supplies the primary record.
\end{proof}

\closingpiece{285pt}

\begin{corollary}[A boundary without crossing rank]\label{si:lower}
For interval deletion or chordal deletion on an
arbitrary number of layers, restrict the input graphs
on the shared vertices to a fixed hereditary family,
without imposing~\eqref{si:alpha} on the survivor.
Bounded independence number in that family suffices
for the kernel and search above. With unbounded
independence number the problem is $\mathsf{W[2]}$-hard.
\end{corollary}
\begin{proof}
In the latter case all independent sets are available.
Reduce from Hitting Set as in the lower bound of
Theorem~\ref{ori:maskfamily}. Give each element two
public names. For a nonempty row with $m$ such names,
place them at alternate positions of a cycle on
$2m+1$ vertices, leaving the other $m+1$ positions
private. Here $m\ge2$. Use $k+2$ copies with fresh
private names. The budget is capped first at the
universe size. A missed row requires a private
purchase in every copy. A public hit leaves a linear
forest in each copy. Project paid names to elements
in one direction and buy one name per chosen element
in the other. An empty row gives a fixed no-instance.
The public graph in each test is independent.
\end{proof}

\subsection{A reduction at the original budget}\label{si:faster}

\begin{corollary}[A fixed private budget]\label{si:cap}
Fix $a$ and $b$. For any mixture of interval and
chordality tests with a common budget
add the requirement of at most $b$ private purchases
in each graph. Allow protection and bounded positive
clauses on public names. With~\eqref{si:alpha} the
problem reduces to bounded-width Hitting Set at the
same budget. It has deterministic $\rateK$ search
and a polynomial kernel.
\end{corollary}
\begin{proof}
For $S\subseteq A_i$ let $p_i(S)$ be the least number
of eligible private deletions making $G_i[F_i\cup S]$
pass its graph test, possibly infinite. It is nondecreasing under
inclusion of $S$. Fix $1\le j\le b+1$ and suppose
$S$ is minimal with $p_i(S)\ge j$, with
$\alpha(G_i[S])\le a$. For each $v\in S$, removing
$v$ and at most $j-1$ private vertices works, and
restoring $v$ alone fails. Apply Theorem~\ref{si:pool} or~\ref{sc:pool}
to this \emph{one graph} with public set $S$ and
cap $j$. If $S$ is nonempty there is a repair and
all its public vertices must be in the returned
set. Thus $|S|$ is polynomial in $a+j$, in particular
$O_a((j+1)^{33})$ for interval graphs. Minimal witnesses
therefore have bounded size for fixed $a,b$. Use the
bound obtained by counting the retained vertices
at each step of the corresponding construction.

Enumerate subsets through this bound. Test
$p_i(S)\ge j$ by trying up to $j-1$ private deletions.
On success require a hit in $S$ or on the $j$th
unit token of this graph. For $j=b+1$ require a hit
in $S$ alone. Retain the independence and public
hits. On any remaining public choice all minimal
witnesses are covered by the enumeration. Thus if
the private budget suffices, precisely the first
$p_i(A_i-X)$ tokens are necessary in a minimum
completion. Otherwise the last level fails.
The private grounds are disjoint and the actual
repairs can be recovered by the same local enumeration.

Use the positive case of Theorem~\ref{ori:batch}
and saturation for the kernel. For a return respecting
the private bound, reduce to Vertex Cover as before,
now using $K+1$ separate four-cycles per edge $uv$
with $u,v$ \emph{adjacent} on each. Use fresh private
vertices on each cycle. The two shared vertices
form a clique. A cover still suffices without any
private purchases, and an uncovered edge still needs
more than the total budget.
\end{proof}
\section{Choosing the contacts without the survivor}
\label{si:slots}

In the kernel proof we could afford polynomially
many public vertices in each retained layer. To
obtain subexponential search we will keep linearly
many public \emph{occurrences} in total at each
fixed rate. The first step is a selection rule for
binary matrices. We will use two matrices per
clique, for contacts and for noncontacts.

\paragraph{The questions.}
A question gives a binary matrix. Both its rows
and its columns are labeled by physical names,
with no repetition on either shore. A name may
label both a row and a column. There are no
restrictions on reuse in different questions.
A purchase $X$ removes all rows and columns
whose names it contains. A \emph{cover} consists
of surviving columns meeting every nonempty
surviving row at a one. A permutation submatrix
of order $j$ has $j$ distinct rows and $j$
distinct columns and, after suitable ordering,
ones exactly on the diagonal. Some questions
can have several versions, each enabled by
a bounded pattern of earlier visible bits.
Require at most one active version per question.

For the applications, a matrix into a clique
$K$ has entry one when $y\in K\cap N[x]$,
or in a second matrix when $y\in K-N[x]$.
A permutation submatrix of order three would
give three incomparable rows. By the two-chain
argument after Lemma~\ref{si:witness}, this
cannot occur on a surviving interval graph.
Thus a bound of two suffices on each actual
surviving matrix. The input matrix before the
purchases can have arbitrarily large permutation
submatrices.

\begin{lemma}[Covering the nonempty rows]\label{si:unique}
Let $s\ge k+1$. Suppose there are $O(s)$ questions
and $O(s)$ earlier visible bits. At any fixed rate
in $s$ there are deterministic cases offering
$O_\epsilon(s)$ column occurrences in total.
A case uses linearly many further Boolean fields,
tests on visible fields and conditional hits
of the form~\eqref{sr:conditional}. The following
hold for each purchase through $k$ with the earlier
bits fixed.
\begin{enumerate}
\item If every active surviving matrix has no
permutation submatrix of order $w+1$, for fixed
$w$, exactly one case and one setting of the new
fields pass. They specify a cover of each active
matrix among the offered columns.
\item Otherwise no case passes.
\end{enumerate}
The input exponent is uniform in the rate.
\end{lemma}
\begin{proof}
For each raw permutation submatrix of order $w+1$
require a hit on the names of its rows and columns,
conditional on the version. Include as additional
tokens the values disagreeing with its pattern as
after Corollary~\ref{sr:positive}. Denote this
set of disagreeing tokens by $D$ for that version.
The combined budget is $k$ plus the number of earlier
fields, increased to one if necessary. Apply
Corollary~\ref{sr:positive} to all the clauses of
all versions together. Retain its clauses and pins.
Write $d$ for the initial clause width and
$\Delta$ for the resulting degree bound, a constant
once this rate has been fixed.

\step{First remove impossible entries}
Within a sparse case call a token set clean if it
contains no retained clause. For the current version
replace the raw matrix $M$ by the public matrix
\begin{equation}\label{si:thin}
     M'_{xy}=1\quad\Longleftrightarrow\quad
       M_{xy}=1\quad\text{and}\quad
                D\cup\{x,y\}\text{ is clean}.
\end{equation}
Here $x,y$ denote the physical names attached to
the entry. On two surviving sites of an active
version all these tokens are unselected, so on
every passing word~\eqref{si:thin} keeps their
entry unchanged.

We claim the \emph{entire} $M'$ has no permutation
submatrix of order greater than
\begin{equation}\label{si:matching}
                       L=w\big(3+4(d-1)\Delta\big).
\end{equation}
Deleting entries can create a permutation submatrix,
so this claim requires proof.

Take its diagonal positions $(x_i,y_i)$ and put
$P_i=\{x_i,y_i\}-D$. Join indices whenever their
$P_i$ intersect or a retained clause contains a
token from each. A name belongs to at most two
$P_i$, once as a row and once as a column.
Hence the degree is at most
\[
                  2+2\Delta(d-1)\cdot2 .
\]
If there were more than $L$ positions, greedy
selection would give $w+1$ independent indices.
The union of their $P_i$ together with $D$ is
clean. A clause in this union would already
be contained in one of the diagonal tests or
would join two selected indices. In particular
every cross entry on these indices has its
\emph{original} value. Thus we have a raw
permutation submatrix of order $w+1$. Its
original clause contains a retained clause by
Corollary~\ref{sr:positive}, contradicting
cleanness.

\step{Limit the column universe}
Find an inclusion-minimal cover of all nonempty
rows of $M'$ by starting with all columns and
deleting redundant ones. Each retained column
has a row on which it is the only retained one.
These rows and columns form a permutation
submatrix, so the cover has size at most $L$.
Remove the cover from consideration and repeat
on the remaining matrix, ignoring newly empty
rows, for $k+1$ rounds. Take the union $P$,
of size at most $(k+1)L$.

Every row of $M'$ with a surviving one has one
in a surviving column of $P$. A surviving one
outside the pool makes that row nonempty at
every round. To miss all selected columns on
the row would require $k+1$ different purchases.
This holds even for a row whose own name was
bought.

\step{A score independent of the live rows}
Order the subsets $Y$ of $P$ of size at most
$L$, including the empty set, by decreasing
score
\[
              \big|\{x:\exists y\in Y,\ M'_{xy}=1\}\big| ,
\]
with fixed ties. A subcover among the surviving
columns of $P$ of size at most $L$ meets
every raw row having a surviving one, by
minimality and~\eqref{si:matching}. No live
tuple can score higher or cover a row outside
this set. Thus the first surviving tuple meets
every such row. In particular it covers the
live rows of the active version in the original
matrix by~\eqref{si:thin}.

Concatenate versions in a fixed order in each
question, using the version pattern and survival
of the tuple as guard. Apply Lemma~\ref{sr:winners},
including its tests for the exact first record.
Use all columns of all offered tuples as the
column offer. Expose their purchase bits.
For each active question the chosen tuple is
now unique, as is the sparse case. If the live
matrix violated the bound, an original clause
would have been missed and no sparse case could
pass.

\step{Rate and input exponent}
Enumerating subsets of the entire input matrix
of size $L$ would use an input exponent depending
on the rate. The intermediate pool is needed
here. Enumerating its subsets costs at most
$((k+1)L+1)^{O(L)}$ per version. For a fixed first
rate this is a polynomial in $s$ absorbed in a
further arbitrarily small rate, times a constant.
Enumeration of the original permutation submatrices
has exponent depending only on $w$. The earlier
sparsification uses subsets of bounded-width
clauses, and the remaining calculations operate
on explicit lists. The degree bound on the
guards can be used in choosing the next rate
without changing the input exponent.
\end{proof}
\subsection{How to mark the private cliques}\label{si:mark}

For the moment take a collection of interval tests
$G_i$ with public sets $A_i$. Let $F_i=V(G_i)-A_i$.
Among their private vertices we may have already
marked some singleton cliques. Require that the
remaining buyable private sets be pairwise disjoint.
A remaining private name may also occur in a
public or previously marked position of another
graph. The hypothesis concerns only where we
charge the following path positions. Set $s\ge k+1$.
Assume there are $O(s)$ retained graphs and $O(s)$
initial singleton marks.

\begin{lemma}[A linear number of private cliques]\label{si:marking}
At every fixed rate in $s$ one can produce cases
giving $O_\epsilon(s)$ disjoint marked private
cliques in total, with disjointness required
within each graph. A case can impose bounded
positive hits and pin $O_\epsilon(s)$ names
to survival. For each purchase through $k$
meeting the interval requirements there is
exactly one passing case. On any word satisfying
the case conditions and~\eqref{si:alpha}, every
surviving induced subgraph meeting at most
fifteen marked cliques is interval.
\end{lemma}
\begin{proof}
Use the factor-eight approximation of
Cao~\cite[Theorem~7.4]{si:cao} separately in
the remaining private graphs, ignoring protection
for this calculation. Reject a sum of more than
$8k$ returned vertices. Indeed the actual private
purchases on these graphs cost at most $k$ in
total, and give interval graphs. Mark each returned
vertex as a singleton, without buying it. Thus
every private graph outside the marks is interval.
All algorithms here use fixed tie rules.

\step{The demands on one line}
Put $d=2a+40$, where $a$ is the public independence
bound. In each graph let $P$ consist of its public
and currently marked vertices and let $F$ be its
remainder. Take an interval model on a line of
ordered maximal cliques of $G[F]$. Write $I_v$
for the interval of positions of $v\in F$.
Enumerate
\[
         U\subseteq P,\quad |U|\le d,\qquad
         Y\text{ a union of at most }d+7
                      \text{ intervals of positions}.
\]
Allow the empty union. Test the graph induced by
\[
                     U\cup\{v\in F:I_v\subseteq Y\}.
\]
If it is noninterval, give $Y$ a demand for one
selected position, with guard $U$ surviving.
This description uses polynomial time for fixed
$a$. It is important that the entire interval
of a tested vertex lies in $Y$.

For a feasible purchase $X$, fix one position
from $I_v$ for every $v\in F\cap X$. Across
the lines this uses at most $k$ positions.
They meet every active demand, since otherwise
all vertices of the failing graph would survive.
Conversely take any minimal failure whose part in
$P$ survives and has order at most $d$. Its own
remaining intervals have union with at most $d+7$
pieces. Indeed removing $d$ vertices cuts a path
or a hole into at most $d+1$ parts. There are at
most three further exceptional vertices in the
large obstructions, and at most seven sites in
a small one. Connected sets have connected
interval unions. The exact union therefore occurs
in the enumeration and gives an active demand.

\step{Choose the positions}
Use Lemma~\ref{ori:filter}. The activation of $U$
is the product of $g_X(\mathrm{id}(v))$ over
all its buyable members.
Use disjoint lines in one call. On the proposed
demands minimize total nonnegative mass on the
positions subject to mass at least one on each
demand. An empty demand can be given weight one
in a rejection. Otherwise, if the optimum exceeds
$Hs$ for the filter threshold $H$, normalize
the dual packing. The active weight is at most
$k/(Hs)$, since a selection of $k$ positions hits
every active demand. This is the required oracle.

Here the filter can be made disjoint. One prime
larger than all name identifiers and the field-size
bound of Lemma~\ref{ori:filter} works for every
purchase. All activations are products of
survival factors. In a two-child step impose
the exact answer to the guard. For the nonzero
branch pin the guard to survival. For the other
branch require a hit. The number of nonzero
branches along a history is less than the level
$j$ of that proof, so the number of pins is linear.
All other steps are deterministic. Require a hit
on every guard omitted from the accepted set
as well. A solution follows just one history
and loses no active demand. On any passing word,
even one not yet known to be a solution, the
accepted set contains every active demand.

At acceptance sweep each line, selecting a point
whenever accumulated mass since the preceding
selection reaches $1/(d+7)$. Reset to zero
afterwards. Each demand has a constituent
interval of at least that mass, so it is hit.
There are at most $(d+7)Hs$ selected positions
in total. Mark the whole clique at each, putting
a site covered more than once in just the first
such clique.

\step{Repeat $d+1$ times}
Every indicated failure with at most $d$ sites
in $P$ gains a new marked site in that round.
After the last round require a hit on every set
of at most $d$ final public or marked sites that
induces a noninterval graph together with the
\emph{entire} remaining private graph. These hits
hold on a feasible purchase. Otherwise an
induced-minimal failure in this last graph
would have had at most $d$ distinguished sites
throughout, all surviving. Each of the $d+1$
rounds would have marked another of its sites.

Finally consider any surviving failure meeting
at most fifteen marked cliques. A minimal one
inside it uses at most $2a+7$ public sites by
\eqref{si:alpha} and the obstruction list.
On its path or hole each marked clique occupies
at most two positions. There are at most three
extra positions in the large cases. Thus at
most $33$ marked sites suffice, also for the
bounded cases. The failure contradicts one of
the final hits because $2a+7+33=d$.
All calculations use a fixed number of successive
rates. The clauses themselves can still be numerous
at this stage.
\end{proof}
\section{One description per set of purchased names}
\label{si:disjoint}

We can now reduce the number of public occurrences
of an interval instance at any fixed rate. We include
a second, simpler kind of layer for the classification
in Section~\ref{si:allmasks}.

\paragraph{Two kinds of layers.}
Each layer has a public set $A_i$ of buyable names
and a remaining set $F_i$. A layer of the first
kind must become interval and satisfy~\eqref{si:alpha}.
For the second kind choose any polynomial-time
recognizable hereditary target and require
$|A_i-X|\le a'$ for a fixed $a'$. These size and
independence bounds can be input promises or
requirements on the survivor, imposed by bounded
positive hits. Use the graphs in their tested
polarities. A name occurs at most once in a layer.

Usually the buyable sets $F_i^+$ within the $F_i$
are pairwise disjoint. More generally for a fixed
$c\ge0$ put
\begin{equation}\label{si:private}
 \sigma_c=\max_I\left(
    \sum_{i\in I}|F_i^+|-\left|\bigcup_{i\in I}F_i^+\right|
                                                -c|I|\right),
 \qquad s=k+\sigma_c+1 .
\end{equation}
Use the empty subfamily as well. A name in one
$F_i^+$ can appear in the public sets of any
number of other layers. In particular $\sigma_c=0$
for disjoint $F_i^+$, independently of those public
appearances.

\begin{theorem}[Linear total public occurrences]\label{si:cases}
Allow also protection and bounded positive clauses.
For every fixed $\epsilon>0$, in deterministic
$O_\epsilon(2^{\epsilon s}N^d)$ time one can
construct cases $\lambda$ consisting of
\begin{enumerate}
\item a set $I_\lambda$ of layers and the restrictions
$H_{\lambda i}=G_i[F_i\cup B_{\lambda i}]$ for
explicit $B_{\lambda i}\subseteq A_i$,
\item a Boolean circuit $C_\lambda$ on the actual
purchase bits of a set $Q_\lambda$ and auxiliary
bits $z$.
\end{enumerate}
The input exponent $d$ is independent of the rate.
The sets can satisfy
\begin{equation}\label{si:field}
       |I_\lambda|+\sum_{i\in I_\lambda}|B_{\lambda i}|
                     +|Q_\lambda|+|z|+|C_\lambda|
                             =O_\epsilon(s).
\end{equation}
They include in $Q_\lambda$ every retained public
name and every name with more than one remaining
buyable occurrence. For each physical purchase $X$
of at most $k$ names respecting protection,
\begin{equation}\label{si:identity}
  [X\text{ passes}]=
     \sum_\lambda\sum_z [C_\lambda(X|_{Q_\lambda},z)]
              \prod_{i\in I_\lambda}
                       [H_{\lambda i}-X\text{ passes its target}].
\end{equation}
The brackets denote zero or one. The product uses
just the graph predicates. All additional tests
are in the circuit. A single case of polynomial
size in $s$ apart from the retained private graphs
can instead be constructed in polynomial time.
\end{theorem}

The equality in~\eqref{si:identity} is over the
integers, for the same word on both sides. Even
the purchases in an omitted graph are decisions
of that word. They cannot be dropped from a count.

\begin{proof}
Use the assignment of Lemma~\ref{ori:deficiency}
on the $F_i^+$, so there is at most one assigned
occurrence per name. If $E_i$ denotes the unassigned
occurrences in layer $i$, we have
\[
                    \sum_i (|E_i|-c)_+=\sigma_c .
\]
Keep all layers with $|E_i|>c$. There are at most
$\sigma_c$ of them.

\step{Which other layers need a private purchase?}
In another layer regard $A_i\cup E_i$ as public
just for this step. Make a list of all sets
$J\subseteq A_i\cup E_i$ of size at most
$2a+7+c$ for an interval layer or $a'+c$ for
a layer of the second kind, such that
\[
                   G_i[(F_i-E_i)\cup J]
                        \text{ fails its target}.
\]
Order the list arbitrarily and activate an entry
if $J$ survives. An active layer needs an actual
purchase in its assigned private set. Thus at
most $k$ lists are active on a solution. Apply
Lemma~\ref{sr:winners} and keep every layer
with an occurrence in the upper offer. Require
the tests for the exact first records, including
the absence test on omitted lists.

On any passing word, an omitted layer passes even
after restoring all its assigned private sites.
For intervals a minimal obstruction would use at
most $2a+7$ surviving public vertices by the
path shapes used in Lemma~\ref{si:marking}. For
the second kind take all surviving public vertices.
There are at most $c$ further members of $E_i$.
This gives an active entry, a contradiction.
In particular the actual deletion passes by
heredity. For the retained collection $I$,
\[
                  |I|=O_\epsilon(s),\qquad
                  \sum_{i\in I}|E_i|\le c|I|+\sigma_c .
\]
Include these $E_i$ in the exposed names. They
remain on the private side of $H_i$.

\step{Small surviving public sets}
In each retained layer of the second kind make
a one-entry list for each public occurrence,
activated by its survival. Use Lemma~\ref{sr:winners}
at total allowance $a'|I|$, including its tests.
Keep in $B_i$ all public sites offered in this
layer. Every unoffered public site must have
been bought. Thus the layer is checked exactly.

\step{Private cliques and public cliques for intervals}
In the retained interval layers mark each member
of $E_i$ as a singleton private clique. Now
Lemma~\ref{si:marking} applies. It supplies
linearly many marked cliques and ensures that
every failure in a passing case would use
at least sixteen of them. Use both contact
questions of Lemma~\ref{si:unique}, with $w=2$,
on each marked clique. The questions use all
sites as rows, with the two closed-contact
conventions of~\eqref{si:contacts}. Let $R_i$
be the union of their offered columns in this
layer. The surviving part of $R_i$ represents
the surviving marked cliques on every passing
word.

For each layer use a list of the independent
subsets of $A_i$ of size at most $a$, ordered
by decreasing size with fixed ties. Include
the empty set. Use Lemma~\ref{sr:winners}.
The chosen tuple is a maximum independent set
of the surviving public graph. Classify each
surviving public vertex by the subset of these
anchors it meets in its closed neighborhood.
There are at most $2^a-1$ nonempty class indices,
since every surviving public vertex meets an anchor.

Each class is a clique. If two nonadjacent
members have just one anchor in their pattern,
replace that anchor by the pair to increase
the independent set. If they have two common
anchors the four sites induce a square, forbidden
by the small tests. These statements also handle
an anchor itself, whose pattern contains just
that anchor.

\step{Only one reference at a time}
For each class index make a pair of questions
about its clique, and two more pairs per
$d\in R_i$, using the two sides of the split
by $N[d]$. There is a version for each offered
anchor tuple, enabled by its winner bit. Given
that tuple, class membership before erasing
vertices is public. We may ask the questions
at all $d$ in the offer even when some are
bought, since each split is still a subclique
on the survivor. Use empty classes for unused
indices. The total number of questions is
\[
                   O_a\left(|I|+\sum_{i\in I}|R_i|\right).
\]
A pair of reference vertices per split could
give a quadratic bound here. Apply
Lemma~\ref{si:unique} once more. For $B_i$
keep every public column offered in this layer,
including those from inactive versions if offered.
On the surviving graph these sets meet exactly
the contact requirements of Lemma~\ref{si:witness}.
The original graph test is therefore equivalent
to the test on $H_i-X$.

\step{Enforce the conditions on physical names}
Expose every retained public occurrence's name.
Include every physical bit used in the earlier
explicit fields, in any pins and in the sparse
clauses already retained. What remains is a
family of conditional hits~\eqref{sr:conditional},
including the original positive clauses, the
public bounds, the small tests and the tests
on skipped entries. Apply Corollary~\ref{sr:positive}
jointly with one token per physical purchase and
two tokens per previous Boolean field. Expose
all names in the resulting clauses and pins.
The number of token purchases is bounded by
$k$ plus the earlier field count. Forced gate
equations and these last bounded clauses form
a linear-size circuit at the fixed rates.

The only remaining occurrences outside the exposed
names are assigned private occurrences. They have
unique owners. Any original solution follows one
history of the marking procedure. The sparse
clauses partition its choices and the first
records are unique by Lemma~\ref{sr:winners}.
All auxiliary gates are forced. Conversely,
from any accepting case the conditional hits
and the contacts hold on the actual physical
word. The omitted layers pass as shown above,
and Lemma~\ref{si:witness} restores the omitted
public vertices in the retained interval layers.
For any word that passes these checks, the sparse
branches, reported winners and marking decisions
are uniquely determined by the word. This proves
\eqref{si:identity} in both directions. The
fixed number of successive choices of rates
gives~\eqref{si:field}.

\step{The polynomial version}
Use the singleton unions in
Lemma~\ref{sr:winners} and the polynomial
choices of Corollaries~\ref{filt:pre}
and~\ref{sr:positive}. The marking has only
one choice and the number of line positions
selected is polynomial in $s$.
For contacts, the bound $L$ in~\eqref{si:matching}
can now be polynomial in $s$. Do not enumerate
its tuples. Take the entire pool of at most
$(k+1)L$ columns per version and use every
surviving member as a representative. The proof
of Lemma~\ref{si:unique} shows that these suffice.
There are only polynomially many possible anchor
tuples in the upper offers and only polynomially
many columns from the first contact questions.
This also bounds the number of versions in the
second call. No new tuple choice is required,
and all remaining patterns have fixed width.
Use the one sparse case in the last step. This
gives the stated single description. A detected
contradiction can be represented by a circuit
that always rejects.
\end{proof}

\section{When all added tests are chordal}\label{sc:fast}

We first handle extra chordal layers. We then
use the disjoint descriptions of
Theorem~\ref{si:cases} to include interval layers
in the same bound.

\begin{theorem}[Chordal layers over an ordered family]\label{sc:overlay}
Take the starting family of Theorem~\ref{ori:batch}
with $t=k+s_b+u+1$. Add arbitrarily many chordality
tests under~\eqref{si:alpha}, complementing individual
inputs when required. Forest tests can be included.
With positive integer prices there is deterministic
$2^{o(t)}N^{O(1)}$ search with minimization through
$k$ and recovery, and a polynomial kernel in $t$.

For search one may also have one further test on
a ground $R_0$, of one of the following forms.
\begin{enumerate}
\item Any family of masks on the same graph, with
independent orders, or distance heredity on one graph.
\item Principal deletion to total balance for the
fixed number of matrices of Theorem~\ref{tu:main}.
In this case add its exception parameter $r$ to $t$.
\end{enumerate}
For this last assertion use unit prices, designate
all names shared between $R_0$ and the starting
family and include the names of $R_0$ in the public
parts of any added graphs in which they occur.
\end{theorem}
\begin{proof}
For the kernel with no further test, repeat the
proof in Section~\ref{si:sharing} at cardinality
cap $\min(k,|E|)$ for eligible ground $E$.
Both the essential-site statements and the
token screening hold pointwise at this larger
set of admissible purchases. Retain the original
prices and use the weighted family kernel of
Theorem~\ref{wp:main}. For forests include the
triangle hits before any restriction.

\step{A list for the chordal tests}
Let $R$ contain just the eligible names appearing
in the starting graphs and in $R_0$. Any other
name used only in designated Boolean conditions
can stay outside $R$. Use the selection of
Section~\ref{eg:moving} with all original positive
hits and independence clauses. The token bound
uses only the number of purchases, at most $k$.
Prepare the retained graphs with the coarse
private chordal modulators of that section.
Their total cardinality is linear at the fixed
rate even with prices, since for this preliminary
calculation we can ignore prices and protections.
The private sets left are chordal, disjoint from
$R$ and pairwise disjoint, making fresh copies
of protected sites when needed. On the retained
requirements the sum bound~\eqref{shore:independence}
is $O_\epsilon(t)$.

Let $D$ include the $u$ designated sites and all
physical names in the offer of the token selection.
It has size $O_\epsilon(t)$. First consider unit
prices. Theorem~\ref{shore:overlap} with observations
$D$ now gives linear lists $L$ containing $D$.
For each joint reference $X$ a covering list contains
a repair $Y$ of the chordal tests and hits, with
\begin{equation}\label{sc:physical}
       Y\cap D=X\cap D,\qquad
       Y\cap R\subseteq X\cap R,\qquad
       c(Y-R)\le c(X-R).
\end{equation}
Here $c$ denotes total physical price. Off the
added graphs the theorem can still keep all
decisions of $D$ on the common ground.

\step{Why the same inequalities hold with prices}
Apply the heavy-site enumeration of
Section~\ref{wp:heavy} to $D$ at a threshold
chosen after its linear bound. Prepay the
guessed heavy purchases, protect the others
in that heavy set and substitute their bits.
This only restricts the prepared graphs, leaving
the private graphs chordal. Expand each remaining
buyable name of price $c$ to $\min(c,k+1)$
adjacent true twins, using the same copy names
in each tested polarity. Expand the positive hits
on all choices of representatives. There are
only linearly many copies to observe since all
remaining observed purchases have bounded price.
The private sets are still disjoint. On any
partial purchase of a group at least one twin
stays. Projecting to the fully bought names
therefore preserves all hits and leaves the
independence number in each public part unchanged.
Thus the sum bound used by
Theorem~\ref{shore:overlap} applies on the
expanded ground too.

Use~\eqref{shore:public} there for the copies of
$R$. A true purchase buys whole groups, and the
replacement preserves all observed copy statuses.
Restore partial groups, which preserves chordality
by duplicating the subtree of a surviving twin
in a clique tree. Project to the physical names
and add the prepaid sites. The three assertions
of~\eqref{sc:physical} follow, since the total
price outside $R$ is at most the number of
copies bought there plus the common prepayment.
The projected list need only mention each name
once. No copies have been made in the starting
graph tests.

\step{The second use of the list}
Now observe $L\cap R$ when solving for the
starting tests on $R$. Use Theorem~\ref{side:rawlsts}
or its weighted version in Theorem~\ref{wp:main}.
When $R_0$ is present use also
Corollary~\ref{ws:intersect}, Theorem~\ref{dh:record}
or the matrix construction in Section~\ref{eg:moving},
respectively, with the observations on that ground.
In particular the matrix case may first require
a numerical call to obtain a modulator.
All names in both calculations belong to $D$
if shared between them, so their fixed charge
can be subtracted from both comparisons before
taking the union. Conditions on designated
names remain valid at the preserved statuses.

Consequently the second offer supports a purchase
$Z\subseteq R$ of price at most $c(X\cap R)$
with $Z\cap L=X\cap L\cap R$. Use
\[
                    (Y-R)\ \cup\ Z .
\]
Every purchase of $Y$ in $R$ is retained, since
$Y\subseteq L$ and $Y\cap R\subseteq X\cap R$.
Further deletions preserve the chordal tests and
positive hits. The original designated bits
agree, and~\eqref{sc:physical} bounds the cost by
$c(X)$. This proves coverage at linear scale.
For the ordinary family of masks this construction
uses no fast numerical algorithm.

\step{Verify on the original graphs}
Let $p$ be the number of offered physical names.
For the starting family use the assignment of
Lemma~\ref{ori:deficiency} with bound $b$ on the
original names. If a test has no payable assigned
name and at most $b$ other payable names, tabulate
its answer directly at each of these assignments.
Among the other tests at most $p$ have a payable
assigned name and at most $s_b$ more have over
$b$ payable unassigned occurrences. Their total
number of payable occurrences is bounded by
\[
                            p+b(p+s_b)+s_b .
\]
The original assignment had at most $s_b$ excess
occurrences in total, which proves this estimate.

Translate by Theorem~\ref{ord:dict}. Use bounded
hits for finite prohibitions. Take the disjoint
union of all required orientation graphs, in the
corresponding polarities. Use separate copies
with the same physical bit and apply
Theorem~\ref{ori:prescribed}. For each primary
chordality test mark every payable occurrence
and apply Lemma~\ref{lm:turn} with $\ell=1$.
For the added chordal graphs use
Lemma~\ref{eg:holes}, which needs just one
order symbol per payable unshared vertex.
There are at most $p$ such symbols in total.
For $R_0$ add the checks of
Corollary~\ref{eg:both} or Lemma~\ref{dh:domain}
as in Section~\ref{eg:moving}.

Use Theorem~\ref{eg:main} with all designated
conditions and one counter. For integer prices
use the heavy-site calculation once more on
this final list, then count small prices by
bounded repetition. Each list has $p=O_\epsilon(t)$,
including the extra parameter when present.
There are constantly many successive rate choices.
Choose each after bounding the earlier sizes and
apply Proposition~\ref{g:three}. Thresholds and
pinning give the remaining claims.
\end{proof}

\subsection{Keeping the decisions in the interval cases}
\label{si:fast}

\begin{proof}[Completion of the proof of Theorem~\ref{si:kernel}]
The sole remaining difficulty for the time bound is
the number of interval occurrences. We reduce it
before choosing any purchase.

\step{Merge the main and interval tests}
Apply Theorem~\ref{si:cases}
to the additional interval layers alone. Their
buyable private sets are disjoint from each other
and from the starting family and the private
sets of the chordal layers. Thus $s=k+1$ with
$c=0$ in~\eqref{si:private}. Take one case and
write $I,B_i,Q,z,C$ for its data. Keep all original
positive and designated constraints, including
those crossing different kinds of tests.

Append to the starting family the interval masks
on $F_i\cup B_i$ for $i\in I$. Every eligible name
in $F_i$ is new to the starting family and occurs
in just one such $F_i$. Thus the repetition excess
on the enlarged family is at most
\[
                        s_b+\sum_{i\in I}|B_i| .
\]
Indeed the private additions to the occurrence
count also increase the size of the union, for
every subfamily in~\eqref{ori:excess}. Use $Q$
as additional designated sites. Test $C$ by
bounded clauses on these bits, its gates and $z$.
Represent every new Boolean variable by a pair
of new designated names of which exactly one
must be bought. Add the number of pairs to the
cap. Use isolated trivial tests when needed.
These pairs leave the physical cap exactly $k$.

\step{Add the chordal tests}
Keep the original public sets for the chordal
layers, even if some names have fewer occurrences
than before. A name used in the case only as a
Boolean input can be designated without adding
a graph incidence. If it was private to a chordal
graph, it is preserved in $D$ and need not
be included in $R$ in the proof of
Theorem~\ref{sc:overlay}.

By~\eqref{si:field} the new parameter for
Theorem~\ref{sc:overlay} is $O_\epsilon(t)$.
The surviving graph tests of the case and its
circuit are equivalent to the original interval
requirements at every purchase through the cap
by~\eqref{si:identity}. This proves both coverage
and soundness on the original names. Only the
bounded gates enter the enlarged designated
constraints. Choose the rate in
Theorem~\ref{sc:overlay} after bounding the new
parameter. Threshold tests and pinning give a
minimum and the actual purchases.

\step{Prices and the polynomial case}
Everything above is valid at the actual integer
prices. Indeed the case reduction needs only the
cardinality bound $|X|\le k$, and each additional
Boolean pair costs exactly one. For a kernel use
the single polynomial case, then the weighted
kernel assertion of Theorem~\ref{sc:overlay}.
Reduce to a single graph when requested as in
Section~\ref{si:sharing}. For a cap larger than
the input length this last polynomial reduction
can be applied directly to the input. This avoids
a pseudopolynomial cost in the kernel construction.

\end{proof}

\begin{corollary}[An elementary search for the interval family]\label{si:single}
With just the interval layers the time bound
$2^{O_a(k+1)}N^{O(1)}$ can be obtained without
the fast evaluation theorems. This includes
protection, positive integer prices and bounded
positive hits.
\end{corollary}
\begin{proof}
Replace a name of price $p$ by $\min(p,k+1)$
common adjacent true twins in each tested polarity
and use all choices of representatives in the hits.
As in the chordal case, partial purchases can be
restored, now by duplicating an interval.
Take one fixed rate in Theorem~\ref{si:cases}. Enumerate the
$O_a(k+1)$ physical and auxiliary bits in
each circuit. Pay for the chosen physical names
once and protect all the other observed names.
After substituting these decisions, the remaining
buyable parts are disjoint. Minimize in each
retained graph through the remaining budget by
Cao and Marx~\cite[Theorem~1.1]{prior:interval}.
A protected site can be represented by $k+1$
adjacent true twins. An affordable purchase leaves
one representative. Copying its interval undoes
any partial payment. Add the private minima,
making no further purchases. Equation~\eqref{si:identity}
justifies the return to all original graphs.
\end{proof}

\closingpiece{175pt}

\begin{corollary}[Several layers and one more test]\label{si:jnext}
At unit prices the instances of Corollary~\ref{si:matrix}
have deterministic $2^{o(k+u)}N^{O(1)}$ search,
minimization and recovery. With a fixed number of
matrices as in Theorem~\ref{tu:main}, the search
conclusion holds at scale $k+u+r+1$.
\end{corollary}
\begin{proof}
Use the further ground $R_0$ in
Theorem~\ref{sc:overlay} for the primary test.
First apply Theorem~\ref{si:cases} to the interval
layers. Use their retained graphs as the starting
family. Every remaining occurrence shared with
$R_0$ is public and is therefore among the
designated names. The interval case and its
gates use $O_\epsilon(k+1)$ such names in
addition to the original designations. The
same estimate bounds the new repetition excess.
Theorem~\ref{sc:overlay} now permits all the
chordal layers, and the return is exact by
\eqref{si:identity}.
\end{proof}

\closingpiece{210pt}

\begin{corollary}[Overlap of private occurrences]\label{si:deficit}
For interval tests as in Theorem~\ref{si:cases}
the private sets may overlap. With positive
integer prices and protection, search takes
deterministic $2^{o(k+\sigma_c)}N^{O(1)}$ time
and there is a polynomial kernel in $k+\sigma_c+1$.
\end{corollary}
\begin{proof}
In one case use only the retained interval
graphs as a family of masks, with the circuit
and its pairs of additional names. Every
unassigned buyable occurrence is accounted
for by either $E_i$ or $B_i$. Hence the excess
at allowance zero is at most
\[
                  \sum_{i\in I}(|E_i|+|B_i|).
\]
For fixed-rate search this is linear, and
for the single case it is polynomial, in
$k+\sigma_c+1$. Use Theorem~\ref{wp:main}.
For the kernel the single-graph return from
Section~\ref{si:sharing} makes all vertices
private to one graph, so $\sigma_c=0$ there.
\end{proof}

\section{All masks without a restriction on crossing edges}
\label{si:allmasks}

We now return to the question of
Theorem~\ref{ori:maskfamily}, dropping its
cut-rank assumption. For each mask specify a
nonempty hereditary family $\mathcal A$ of
graphs permitted on the shared names of an
input layer. Each graph has its own order
and each name occurs at most once in a graph.
A layer may have any private part and arbitrary
edges from it to the shared graph. As before,
sharing means occurrence in at least two
graphs. We allow positive integer prices.

\begin{theorem}[The boundary without cut rank]\label{si:classification}
For a fixed nonempty menu of masks, the conditions in
the last column suffice for deterministic
$\rateK$ search and a deterministic polynomial
kernel in $k$. If a required condition fails
for any allowed mask, the problem is
$\mathsf{W[2]}$-hard in $k$. The positive results
also permit protection and bounded positive
requirements on the shared names.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}rZ{.54\linewidth}Z{.33\linewidth}@{}}
\toprule
Masks & Target & Bound throughout $\mathcal A$\\
\midrule
223 & All graphs, bounded order or finite prohibitions & None\\
15 & Chordal, interval, proper interval, bipartite,
bipartite permutation, forest, caterpillar forest or
linear forest & Independence number\\
15 & Complements of the preceding classes & Clique number\\
3 & Comparability, cocomparability or permutation & Number of vertices\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
\step{Separate the requirements}
Use the dictionary of Theorem~\ref{ord:dict}
and the codes on p.~\pageref{ori:codes}. The
first row uses only bounded positive hits, taking
at most six sites for the bounded-order cases.
For the middle two rows complement the indicated
inputs first and let $a$ bound independence in
the tested polarity. Replace proper interval
by interval and claw exclusions, caterpillar
forest by interval and triangle exclusions,
and linear forest by both exclusions together
with interval membership. A forest requires
chordality and the triangle exclusions. Use all
these hits on the original physical names.

The surviving public sites in a bipartite or
bipartite permutation layer must have order at
most $2a$, since either shore is independent.
Impose this by positive hits on all $(2a+1)$-sets.
The last row already has a constant bound on
the number of public sites.

\step{The cases}
Use Theorem~\ref{si:cases} for the interval
layers and the layers with a constant bound
on surviving public order. Use the second
kind for bipartite, bipartite permutation and
the three masks in the last row. The private
eligible sets are disjoint. Every retained
layer is an ordered-triple test and the total
number of retained public occurrences is
linear at each fixed rate. Designate the
visible names, add the pairs implementing
the circuit and keep all the original
bounded hits. For search add the remaining
chordality tests by Theorem~\ref{sc:overlay},
as in Section~\ref{si:fast}. Their public
sets contain every name shared with another
graph in the original instance.

For the kernel use the single polynomial
case of Theorem~\ref{si:cases}. The remaining
public occurrence count and designated set
are now polynomial in $k$. Apply the kernel
in Theorem~\ref{sc:overlay}. For a return to
a prescribed menu containing a proper infinite
class use Lewis and Yannakakis~\cite{hw:ly}
to reduce the small instance in $\mathsf{NP}$
to one deletion problem for that class.
All its vertices are private and the empty
shared graph is permitted. With only universal
or bounded-order targets use the saturated
clauses and singleton tests of
Theorem~\ref{ori:maskfamily}. This handles
the possible change in which names are shared.

\step{Necessity}
If independence is unbounded, heredity supplies
every edgeless graph on shared sites. Use the
repeated odd holes of Corollary~\ref{si:lower}.
Every target in the second row contains all
linear forests and excludes every odd hole
of order at least five. Thus the identical
reduction from Hitting Set works for each.
If clique number is unbounded use the complements
of the entire layers for the third row.
For the last row an unbounded hereditary family
in order has arbitrarily large cliques or
arbitrarily large independent sets, by Ramsey's
theorem. Both odd holes and their complements
of order at least five fail the three targets.
Their proper induced subgraphs and the complements
of those subgraphs are permutation graphs.
Either reduction therefore works. A single
mask violating its condition suffices.
\end{proof}

At bounded crossing rank the relevant restrictions
were on induced paths. Here they are size or
independence bounds in a specified polarity.
For instance a large independent shared set has
no long induced path, yet suffices for the
unrestricted crossing construction for interval
graphs. The two theorems address different
classes of input.

%% file: part07.tex
\articlegroup{EC}{Connectivity and marked cycles}
\unit{active}{Connectivity constraints with many potential edges}
\section{Connectivity with sparse and dense edge sets}\label{active:setup}

Suppose two vertices of a torso are adjacent when
some protected path still connects them. Many different
paths may give the same edge. In a second calculation
we may instead need that two specified sites be
separated. We give a test in which an edge in one
graph may depend on a separation in another.

In particular, a small vertex set can carry a quadratic
number of possible edges. Charging a variable for every edge would
lose the parameter. We give a reduction to sparse graphs in which the
clauses testing connectivity may remain dense. The distinction is
important. In this section $a$ is a bound on the \emph{total} number of
sites and Boolean variables, including copies. It need not be a bound
on the number of deletions.

\paragraph{The sparse evaluation problem.}
Take $O(a)$ Boolean
variables and undirected graphs on $O(a)$ vertices and $O(a)$ possible
edges in total. Different graphs have distinct copies of their sites.
Each edge has an enabling bit. An isolated site counts as a component.
We allow the following tests.
\begin{enumerate}
\item There are polynomially many bounded-width clauses. Each literal
is a Boolean literal or a \emph{positive} requirement that a specified
pair belong to the same component of one of the enabled graphs.
\item For $O(a)$ designated pairs one can use a Boolean variable equal
to the truth value of the connectivity test. These bits can occur with
either sign.
\item The component counts and the Boolean variables may be inputs to
a Boolean circuit of $O(a)$ bounded-fan-in gates. Counts are binary.
A forest test is available by comparing the number of enabled edges
to the order minus the component count.
\end{enumerate}
Corollary~\ref{num:sparse} solves precisely this
problem, including arbitrary pins, in deterministic
$2^{o(a)}N^{O(1)}$ time. We briefly recall the asymmetry
of the two types of request. For a positive equality of
component names we can require equality at every digit.
For a negative test we select a differing digit, using
one polylogarithmic field per designated pair. This is why
the bound on the number of negative readouts enters.

\paragraph{The dense problem.}
Allow polynomially many potential edges, including parallel edges.
For an edge $e$ let $\chi_e$ be a fixed-arity Boolean test and let
$D_e$ be a bounded list of site pairs, each in some specified graph.
The edge is present precisely when
\begin{equation}\label{active:guard}
       \chi_e(x)=1 \quad\text{and}\quad
       u,v\text{ are disconnected for every }(u,v)\in D_e.
\end{equation}
All components in these conditions are components of the actual
graphs. We ask whether there is a simultaneous solution, including
when dependencies between graphs are cyclic. The remaining tests
are as above, including an optional forest requirement
on each whole graph. In the dense input a circuit
may read a status of an individual edge only if
we charge a separate Boolean variable for it. It
has no free input for the total number of active
edges. An omitted active edge may be needed in
computing that number.

For example take two graphs each consisting of
a single potential edge. Require each edge to be
present exactly when the other graph is disconnected.
There are two consistent settings. A single edge
controlled in this way by its \emph{own} graph
would instead admit no solution. All equations
are simultaneous.

\begin{theorem}[Selecting a spanning forest before testing the guards]\label{active:thm}
For each fixed $\epsilon>0$, the dense problem reduces deterministically
in total time $O_\epsilon(2^{\epsilon a}N^c)$ to a disjunction of
sparse problems of scale $O_\epsilon(a+1)$. The exponent $c$
is independent of $\epsilon$. By Corollary~\ref{num:sparse} this gives deterministic $2^{o(a)}N^{O(1)}$ decision
and recovery.
\end{theorem}
\begin{proof}
\step{Cover one spanning forest}
Write $b_e$ for a signed incidence column of $e$ in the disjoint union
of the graphs. Give each site $v$ a formal variable $z_v$. Express
$\chi_e$ by its multilinear polynomial and put
\[
       f_e(x,z)=\chi_e(x)\prod_{(u,v)\in D_e}(z_u-z_v).
\]
At any solution assign distinct integers to the components within
each graph and set $z_v$ to the number of its component. The support
of the $f_e$ is exactly the active edge set. This support may be large.
We seek only a spanning forest of each of the active graphs.

Order the edge sets by sums of distinct powers of two. At each
cardinality $i$ form the greedy basis of
\[
      \left(\bigwedge_{e\in F} b_e\right)
                  \otimes\prod_{e\in F} f_e(x,z),\qquad |F|=i,
\]
using the formal coefficient vector in the second factor. Use a fixed
edge order in every exterior product. As in Lemma~\ref{S:lem:basis}
a dependence on earlier rows extends to all supersets. At the
evaluation determined by a fixed solution, take $i$ equal to the
total graphic rank. The first active spanning forest has a nonzero
row and all earlier rows vanish at this evaluation. It is retained.

For $m=O(a)$ sites and at most $m'=O(a)$ variables, the dimension
is at most
$\binom mi\binom{m'+Di}{Di}$ for a constant degree bound $D$.
The small levels can be generated by extensions and exact linear
algebra as in Lemma~\ref{S:lem:basis}. Apply the direct case of
Theorem~\ref{lc:theorem}. At the desired rate we get lists of
$O_\epsilon(a+1)$ edge names. For every solution one list contains
a spanning forest of its active edges.

\step{Check each omission by one positive clause}
Include in each list also the explicitly observed
edges. Their number is $O(a)$. Give each listed
edge a Boolean bit and impose both
directions of~\eqref{active:guard} using designated connectivity bits.
Only linearly many such readouts are needed. For every omitted edge
$e=uv$ impose the clause
\[
     \neg\chi_e(x)\ \lor\
       \bigvee_{(w,y)\in D_e}[w\text{ connected to }y]\
       \lor\ [u\text{ connected to }v].
\]
A constant-arity test here can be expanded by its forbidden rows.
When the graph must be a forest remove the last disjunct, so
every omitted edge must be inactive. The additional connectivity
tests in this large collection of clauses are all positive.

\closingpiece{272pt}

\step{Check the two interpretations}
A genuine solution restricts to a list containing a spanning forest.
In a graph required to be a forest this list contains every active
edge. All components and all guards retain their values. Conversely
add back every omitted edge whose guard holds. It joins vertices
already connected and changes no component. Consequently all guards
still have their tested values, which also proves correctness with
cyclic dependencies. Assignment recovery uses pins in the sparse
instance, followed by the same insertion operation. Apply
Proposition~\ref{g:three} for the time bound.
\end{proof}

\closingpiece{145pt}

\paragraph{Connected color classes.}
For a fixed palette one may require a proper coloring of a graph
$G$ and require each color class to induce a connected graph in a
second graph $H$ on the same vertex set. Use one copy of $H$ per
color. An edge is active exactly when both endpoints have that color.
If the class has size $b>0$, its copy must have $|V(H)|-b+1$
components, accounting for all unused sites. Adding a forest test
makes the class induce a tree. Here the number of potential edges
can be quadratic, but the scale is linear in the order of the two
graphs.
\clearpage
\unit{terminal}{Terminal partitions and Node Multiway Cut-Uncut}
\section{How to keep the terminal classes connected}
\label{module:B05}

A separation condition survives extra deletions. A connection
condition may be destroyed by just one. In \prob{Node Multiway
Cut-Uncut}, the protected terminals have a prescribed equivalence
relation. After deleting nonterminals of total price
at most $k$, the components
must induce exactly this relation on the terminals. We allow positive integer prices,
additional protected vertices and positive clauses
of bounded width on the deletion decisions. All graphs here are
undirected.

\begin{theorem}[Prescribed terminal classes]\label{uncut:time}
The following deterministic bounds hold for decision, optimization
through the budget and recovery, with a polynomial factor in the
bit length suppressed.
\begin{enumerate}
\item On chordal bipartite graphs the time is $2^{o(k)}$
by Theorem~\ref{hyp:sat}.
\item Suppose every induced cycle has length at most five
and a proper coloring of the eligible vertices with a fixed
number of colors is supplied. The time is $2^{o(k)}$.
It suffices to supply the coloring for each candidate list.
\item For any fixed $h$, on graphs with no induced cycle
longer than $h$ the time is $2^{o(k+|T|)}$, where $T$ is the terminal set.
\end{enumerate}
\end{theorem}

\begin{proof}
Use Corollary~\ref{old:given} with the prescribed partition. The group identifiers are given, so the parameter
of the construction is $k+O(1)$ even with an unbounded number
of terminals. At each fixed rate we get lists of $O_\epsilon(k+1)$
eligible vertices. On one such list we can attain the original
minimum when affordable. The positive clauses are retained.
We show how to search a list $L$ of size $p$. Set unlisted
deletion bits to false. At unit prices cap the
residual budget by $p$. For integer prices guess
the heavy purchases on this list as in
Section~\ref{wp:heavy} and then count the remaining
prices by bounded repetition. All occurrences of a
terminal are protected.

\paragraph{Counting terminals.}
For the third assertion, take the torso on $L\cup T$,
turning the neighborhood of each outside component into a
clique. Its connectivity on surviving vertices is exact under
any deletion from $L$. Give each edge the conjunction of the
survival conditions of its endpoints. Require connectivity for
the edges of an arbitrary spanning tree on each
prescribed group, for instance a star on its members. Add a second copy of
the graph and one new vertex joined to all terminals.
By Lemma~\ref{multi:star} the difference of counts, with the
extra one, is the number of components meeting terminals.
Require this number to be the number of groups. Since all
members of a group are connected, equality prevents any merger.
Isolated sites representing deleted vertices cancel in the
difference. Theorem~\ref{active:thm} applies at scale $p+|T|+1$.

\paragraph{Reading all outside neighborhoods.}
For the other assertions work on $L$ alone. Take the components
$C$ of $G-L$. Reject a component with terminals of different
groups. Partition $L$ into the fixed number of independent
sets $L_i$ of the coloring, using the two shores in the
bipartite case.

For each $i$ the nonempty sets $N(C)\cap L_i$ can be partitioned into at
most $|L_i|$ inclusion chains in polynomial time.
Indeed their incidence graph is chordal bipartite. An induced
cycle of length at least six there lifts by shortest paths
through the indicated components. There are no chords between
different components, between vertices of $L_i$, or from
another chosen vertex to a component to which the incidence
cycle gives it no edge. The lifted induced cycle has length
at least six, a contradiction. Repeatedly remove a position
of $L_i$ whose incident sets are nested on the remaining
positions. Such a position exists by the weakly simplicial
vertex property~\cite[Proposition~1]{weaksimplicial}. Assign
each set to its first removed position. At that step each
assigned set is still intact, proving the chain bound.

Order the union of each chain so that every set in it is
a prefix, appending an always-present dummy. Knowing the first
survivor in this order tells us both whether \emph{each} set
has a survivor and, if so, one such vertex. There are at most
$p$ orders over all colors. Apply Corollary~\ref{val:first}
to these orders on the $p$ deletion bits. At every fixed rate
one branch supplies the correct first survivors among menus
of linear total length. In each menu insist on exactly one
flag. A flagged entry must survive, and each earlier entry of
the original order must be deleted. These implications use
bounded width even for long prefixes, with linear total
additional bits for the flags and counters. An incorrect menu
can fail but cannot certify an incorrect first survivor.

\paragraph{Chordal bipartite inputs.}
We need to answer connectivity for every pair of sites in $L$.
Apply the observation part of Theorem~\ref{side:main} to the
single graph with these $p$ sites as the named terminal
occurrences. Attach to each one a new protected leaf and use
the singleton leaves as the specified protected connected
sets. This preserves chordal bipartiteness, makes every eligible
site adjacent to such a set, and changes no old connectivity.
There are no matrix rows. The scale is $O(p+1)$ regardless of
the number of original terminals. Thus, on a covering branch,
each query on $L$ is answered by a bounded number of bits.
We have used only the observation construction, so no further
hypothesis on a primary graph problem is needed.

Two terminals in the same outside component are connected.
For two different outside components choose the first positive
response at each of the two components, in the order of the
shores. No response at one end means disconnection. Otherwise
use the query between the two selected surviving neighbors.
All possible surviving neighbors of one outside component are
connected through it, so this answer is exact. Expand over the
menu flags for the at most four relevant orders. Forbid the
wrong answer to each terminal question by bounded-width clauses
on those flags and the corresponding observation bits.
The number of clauses is polynomial even when every pair is
queried. No separate bit per outside component is needed.
This proves the first assertion by Theorem~\ref{hyp:sat}
and a linear-size budget circuit.

\paragraph{A fixed number of independent sets.}
For the second assertion take the torso on $L$. A listed site
adjacent to outside components of two different groups must
be deleted. Otherwise give it the unique group identifier if
one occurs, or leave it unnamed. A report of an identifier
is present exactly when its site survives. When a group
occupies two or more outside components require a surviving
attachment at \emph{each} such component, using the order flags
above. A group confined to one outside component needs no
such requirement.

In the torso require that two live reports of the same
identifier are connected. This is a positive connectivity
condition guarded by two bits. Forbid mergers as follows.
In a second copy add one vertex joined exactly to live reports.
Require the difference of component counts, with the extra
one, to equal the number of distinct identifiers reported.
Compute that number by one disjunction for each identifier
followed by a sum. Keep disjunctions only for identifiers appearing at
some site of $L$. Each site contributes to at most
one disjunction, so the circuit has linear size. Every identifier
with a live report is connected by the positive tests.
The count condition therefore separates the distinct
identifiers. A group with no report must already have all
its terminals in one isolated outside component. Restoring
those components proves equivalence. This is an instance
of Theorem~\ref{active:thm} of scale $O_\epsilon(p+1)$.

Choose the rate of each subsequent construction after the
preceding linear bound is fixed and use Proposition~\ref{g:three}.
Fix the purchase bits to recover a witness, and search the
affordable budgets for a minimum. The result can be checked
by connectivity in the original graph.
\end{proof}

Both restrictions matter for the chain argument. Subdivide
each edge of a clique on $p$ vertices once and use the old
vertices as $L$. They form an independent set, but the outside
neighborhoods are all $\binom p2$ pairs. There are induced
six-cycles. Conversely one can make $L$ a clique and add one
independent vertex with each pair as neighborhood. The graph is
then chordal and gives the same antichain, now without a bounded
coloring of $L$. These examples concern the chain argument alone.
\section{A kernel for prescribed terminal groups}\label{module:B04}

\begin{prooftext}{B04}

\bstep{B04}{1}{The result}

We again require the exact partition of the protected
terminals. First we restrict the possible buyers,
then we shorten the parts of the graph where no
purchase is needed. Both reductions preserve a
solution in the original graph at the same price
or less.

\begin{theorem}[Node Multiway Cut-Uncut]\label{uncut:kernel}
On chordal bipartite graphs there is a deterministic
polynomial kernel in $k$, with no bound on the
number of terminals. At unit prices the output
can be an ordinary unweighted instance of the
same problem on a chordal bipartite graph, with
budget at most $k$. An optimum through the cap
and a witnessing purchase lift to the original
instance. For singleton groups this gives a
kernel for Vertex Multiway Cut with protected
terminals.

The corresponding reduction with positive integer
prices and protection can retain those features.
In this version, if $Z$ is a set of observed
eligible vertices, the size is polynomial in
$k+|Z|+1$ and we can preserve the minimum price
through the cap for every trace on $Z$.
\end{theorem}

In the version with $Z$ a forced site has a known
purchase and a fixed price offset, which we record.
In particular an incompatible trace is infeasible.
The records for lifting a solution to original
identifiers are kept by the preprocessing algorithm,
separately from the reduced instance. All sets
in the output can be renumbered.

\bstep{B04}{2}{First bound the number of relevant groups}

Reject if a group occupies two connected components
of the input. Discard components containing at most
one group and no observation. Their optimum is
zero. Apply these rules again after forced purchases.
With budget zero use recognition. Let
$K=\min(k,|V(G)|)$, an upper bound on the cardinality
of a purchase, and protect prices above $k$. Record any resulting
fixed statuses in $Z$ and remove those positions
from the observation set.

\step{A relaxation ignoring connections within a group}
Give vertices nonnegative lengths $x_v$, zero at
protected sites, of total at most $K$. Require
length at least one on every path between different
groups, counting both endpoints. These constraints
use the usual distance linear program, with one
source set per group. An eligible deletion of size
at most $K$ separating the groups supplies a
feasible length vector. Reject if none exists.

For a group $i$ let $d_i(v)$ be its inclusive
distance to $v$. With a uniform radius $\rho$ in
$(0,1/2)$ take the set $S$ of sites satisfying
\[
                    d_i(v)-x_v\le\rho<d_i(v)
                          \quad\text{for some }i .
\]
Every path between different groups has a first
crossing of this radius from its initial group.
No protected site is selected. For fixed $v$ the
union of the radius intervals has length at most
$x_v$. Indeed
\[
                   d_i(v)+d_j(v)-x_v\ge1
                                    \qquad(i\ne j).
\]
If one distance is below $1/2$, no other interval
meets the radius range. Otherwise all nonempty
intervals there reach the right endpoint. Thus
$\mathbb E|S|\le2K$. Try one radius between
consecutive thresholds to get $|S|\le2K$.
This is only a separator of distinct groups.
It can split a prescribed group. We use it
for counting, with no commitment to buying it.

\step{Which members of the separator must be paid for?}
For $v\in S$ count the distinct groups in components
of $G-S$ touching $v$. If there are more than $K+1$,
every solution must buy $v$. Otherwise take a path
from $v$ into a terminal of each such group, using
a separate component for each path. All but one
of the paths must meet a payment away from $v$.
There are too many for the cap.

Pay for all these forced vertices, reduce the price
cap and substitute the known statuses. Continue
to write $Z$ for the remaining observations. Reject an
overrun. Let $q$ count the groups after the elementary
rules have been applied again. A group in a component
with another group must still touch an unbought
member of $S$ via some component of $G-S$. Otherwise
it could not reach that other group. A retained
component with just one group has an observation.
Consequently
\begin{equation}\label{uncut:groups}
                      q\le2K(K+1)+|Z| .
\end{equation}
One group can still have arbitrarily many terminals.

\bstep{B04}{3}{Use one representative per group}

Use $k'$ for the remaining price cap and
$b=\min(k',|V(G)|)$ for the cardinality cap.
Choose one representative terminal per group.
Reject adjacent representatives of different
groups. For each pair of representatives in
the same connected component enumerate the
inclusion-minimal separators of the pair in the
\emph{full} graph. Retain only eligible separators
of price at most $k'$ that do not split any single
group. A subset of a solution never splits a
group. Section~\ref{orbp:3} gives polynomial
enumeration and at most $b+1$ chains for each
pair, also after this restriction.

\step{Data at the ends of a run}
Write $C(S),D(S)$ for the components of the first
and second end after deleting separator $S$.
Along a chain $C(S)$ increases and $D(S)$ decreases.
Split the chain into runs with the two sets of
representatives in these components unchanged.
There are at most $2q+1$ runs. For a run with
first and last members $L,R$ use the sets
$E_b(L),E_b(R)$ of~\eqref{orb:crossbound}.
In particular an inclusion-minimal separator
of size at most $b$ meeting two components of
$G-L$ is contained in $E_b(L)$.

Let $P_0$ contain $Z$ and all the eligible
members of these two sets for every run of every
pair. This includes both end separators. Split
each run further according to $S\cap P_0$. Keep
one minimum-price separator per resulting
subrun. Call it the representative separator.
The subrun includes the same members of $P_0$
at each position, so this also minimizes price
outside $P_0$. Let $P$ be $P_0$ together with
all representative separators. If $m$ is the total number of runs,
\[
\begin{aligned}
 m&\le \binom q2 (b+1)(2q+1),\\
 |P_0|&\le |Z|+2m(b+b^3),\\
 |P|&\le |P_0|+m(2|P_0|+1)b .
\end{aligned}
\]
The last line uses interval occurrence of a
vertex along a separator chain. A vertex can
enter and leave just once.

\begin{lemma}[Preserving the nonrepresentative terminals]\label{uncut:run}
Every separator in a run induces the same partition
on \emph{all} terminals. Let $S$ be in that run
and let $Q$ be any eligible minimal separator of
a terminal pair with $|Q|\le b$. If
$(S\cap Q)-P_0\ne\emptyset$, every terminal
pair separated by $Q$ is separated by $S$.
Here $Q$ itself may split a group.
\end{lemma}
\begin{proof}
Let $L,R$ be the ends of the run. If a terminal
lies in $C(S)$, so does its representative, since
$S$ does not split that group. This representative
lies in $C(L)$ and $L$ does not split the group
either. Thus every such terminal is in $C(L)$.
On the other side use $D(R)$. Any two terminals
in one of these sides can be joined inside the
corresponding end region, avoiding all the
separators in the run.

Let $J$ be a third component of $G-S$ containing
a terminal. It avoids $R-S\subseteq D(S)$. If it
touched $S-R\subseteq C(R)$ it would join $C(R)$,
changing the flag of its representative. Hence
$J$ remains a component at $R$. The reverse argument
at $L$ is identical. Its neighbors therefore
belong to $L\cap R$ and it persists throughout
the run. This accounts for all connected pairs
after $S$. Interchanging the two compared members
of a run proves equality of their terminal partitions.

Take $v\in(S\cap Q)-P_0$. The chain inclusions
in Section~\ref{orbp:3} give
$v\in D(L)\cap C(R)$. If $Q$ met $C(L)$ or one
of the persistent third components, it would
cross two components at $L$, putting $v$ in
$E_b(L)\subseteq P_0$ on eligible vertices.
Likewise $Q$ avoids $D(R)$. The paths just given
for all connected terminal pairs after $S$
therefore survive $Q$. This is the implication
in the statement.
\end{proof}

\step{Choose the cuts to replace}
Fix an affordable solution $X$. For each initially
connected pair of distinct group representatives
take one minimal separator contained in $X$.
Its signature is the set of initially connected
representative pairs it separates. Among these
signatures keep one separator per distinct
inclusion-maximal signature. Denote the selected
separators by $S_i$ and the representative of
each corresponding subrun by $R_i$.
By Lemma~\ref{uncut:run} the sets $S_i-P_0$ are
pairwise disjoint. An intersection would imply
containment of their signatures in both directions.
Use
\[
                    Y=(X\cap P_0)\cup\bigcup_i R_i .
\]
The paid set on $P_0$ is unchanged. With $c$
denoting total price we have
\[
       c(Y-P_0)\le\sum_i c(R_i-P_0)
                   \le\sum_i c(S_i-P_0)\le c(X-P_0) .
\]
The middle inequality uses the equal intersections
with $P_0$. The new purchase separates all different
representatives. If two members of one group
become disconnected, take a minimal separator
for that pair inside $Y$. It cannot be contained
in $X\cap P_0$. It therefore shares a site of
$R_i-P_0$ with some representative separator.
Lemma~\ref{uncut:run} says that $R_i$ itself
splits that group, a contradiction. Hence $Y$
has exactly the required partition. In particular
$P$ suffices at every observed trace.

\bstep{B04}{4}{Shorten the protected components}

Fix all sites outside $P$ as present and put $p=|P|$.
If a component $C$ of $G-P$ contains terminals of
two groups, reject by Step~3. Define its type as
\[
                 (N_G(C)\cap P,\ \lambda(C)),
\]
where $\lambda(C)$ is its one terminal group or
a symbol for no terminal.

\step{Two copies suffice}
There are $O((p+1)^4)$ possible neighborhoods.
On either shore of $P$ the nonempty neighborhoods
are partitioned into at most $p$ chains by the
proof of Theorem~\ref{uncut:time}. Each chain
has at most $p$ distinct nonempty sets. Take the
product of the two bounds, allowing empty sets.

Retain one component per type without terminals,
and up to two for a type with terminals. This is
exact for each subset of $P$. With a surviving
neighbor all copies attach to the same component.
With none, two terminal-bearing copies already
witness a prohibited split. Within a retained
component keep one terminal designation if it
has any, removing the other designations there.
All these terminals were joined by protected
paths.

\step{A bounded number of contacts}
In each remaining $C$ choose one site adjacent
to each of its neighbors in $P$, together with
the representative terminal when present. Call
these at most $p+1$ vertices targets. Drop a
component having none. Otherwise repeatedly
remove nontarget vertices while keeping a
connected subgraph on all targets. This keeps
the external contacts and the represented
terminal. Use the following reduction as well,
returning to the removal step after it.

\begin{lemma}[A shortcut preserving chordal bipartiteness]\label{uncut:shortcut}
Let $u,x,y,v$ be four consecutive nontargets of
an induced path in $C$, each of degree two in $C$.
If
\[
                  N_P(u)=N_P(y),\qquad
                  N_P(x)=N_P(v),
\]
remove $x,y$ and add the edge $uv$. The graph
remains chordal bipartite and $C$ is connected
with unchanged external contacts.
\end{lemma}
\begin{proof}
The new edge joins opposite shores. A new induced
cycle of length at least six must use this edge.
If its next vertex after $v$, going from $u$ to
$v$, is outside $C$, replace $v$ by $x$. The
result is an induced cycle of the same length
in the old graph. Indeed $x$ sees $u$, has
the external contacts of $v$, and its only
other neighbor in $C$ was $y$. For an external
continuation at $u$ replace $u$ by $y$.

When both continuations are internal, insert
$x,y$ between $u,v$. They have no further
internal neighbors. Any external vertex of
the cycle meeting one of them would already
supply a chord at $u$ or $v$. This again
gives a forbidden induced cycle. Connectivity
and the chosen contacts persist directly.
\end{proof}

\step{Size after all reductions}
Take a spanning tree of the final component $C$.
Each leaf is a target. The targets and tree
vertices of degree at least three therefore
number $O(p+1)$. On suppressing all other
tree-degree-two vertices there are $O(p+1)$
tree edges. Each corresponds to a path of the
original tree. No nontarget of tree degree two
can be internal to a tree path bypassed by a
nontree edge. Otherwise removing that nontarget
would have left the graph connected. Thus in
each chain of suppressed vertices, all except
possibly the two ends have graph degree two
within $C$. A nontree edge there would bypass
the next suppressed vertex along its tree path.

On each such induced degree-two path, a vertex
of $P$ sees an interval of the positions of the
opposite shore. A gap of at least four edges
between successive neighbors would give an
induced cycle of length at least six. Consequently,
over the path, at most $2p$ indices have an
external neighborhood different from the one
two steps earlier. A path of more than
$O(p+1)$ positions would have four successive
vertices satisfying Lemma~\ref{uncut:shortcut}.
This bounds $|C|$ by $O((p+1)^2)$, including
the case of a single target.

\bstep{B04}{5}{Finish the kernel}

\begin{proof}[Completion of the proof of Theorem~\ref{uncut:kernel}]
There are $O((q+1)(p+1)^4)$ retained components.
The size and bit bounds follow from Steps~2--4
and relabeling. In a priced output retain the
prices through the remaining cap and protect
more expensive choices. In particular if $k$
exceeds the input length we may return the
original priced instance.

For unit prices cap $k$ initially by the number
of vertices. Replace every protected nonterminal
of the resulting instance by $k'+1$ independent
twins, with complete joins for adjacent groups.
A long induced cycle cannot contain two twins
of this kind, so chordal bipartiteness persists.
An affordable payment leaves at least one
representative and undoing partial payments
preserves the terminal partition. Do not copy
the terminals themselves.

All reductions after the construction of $P$
are exact on its subsets. A purchase in the
reduced instance projects to the same decisions
in $P$. Restore the forced payments of Step~2
and no other payments. This gives a solution of
the claimed price in the input instance. The
construction preserved a choice attaining the
old minimum through the cap, also at each
prescribed trace. This proves the theorem.
\end{proof}

\begin{corollary}[Conditions on the deleted nonterminals]\label{uncut:rules}
On chordal bipartite graphs add any fixed-arity
formula $\Phi$ of Section~\ref{R:sec:rules}
on purchases. With $t=k+a(\Phi)+1$, there is a
deterministic polynomial kernel in $t$ without
a budget increase and deterministic
$2^{o(t)}N^{O(1)}$ search. Positive integer
prices and protection are allowed.
\end{corollary}
\begin{proof}
Use the two choices following Lemma~\ref{R:hit}.
Keep each offer $A$ as observed sites, prohibit
rigid purchases outside it and put zero outside
it only in the formula. In preprocessing the
single offer has polynomial size. Apply
Theorem~\ref{uncut:kernel} preserving the trace
on $A$, substituting forced decisions and
deduplicating the remaining rules. In search
each offer is linear. Use Corollary~\ref{old:given}
with $A$ observed, then the list verification
of Theorem~\ref{uncut:time}, now also checking
the original bits of $A$ by bounded clauses.
Equation~\eqref{R:eq:identity} proves the two
directions.
\end{proof}

\end{prooftext}
\section{Arbitrary questions about a surviving partition}
\label{term:questions}

For a prescribed partition we had to prove the separation
of different groups and connectivity within each group.
Sometimes the partition itself must satisfy a formula.
The next argument permits a question to occur with either
sign any number of times.

\begin{theorem}[Terminal answers]\label{term:answers}
Fix $h\ge3$. Suppose every induced cycle of a graph
has length at most $h$. Allow vertex deletions of
total price at most $k$, with positive integer prices,
a terminal set $T$ and $m$ additional
Boolean choices. A terminal need not be protected.
Impose arbitrary fixed-arity Boolean constraints on
the choices, survival of terminals and connectivity
of terminal pairs. A connection is false at a deleted
endpoint. Allow protections and bounded positive
purchase clauses with bounded Boolean guards on the
choices. Decision, minimization through $k$ and
recovery take deterministic
$2^{o(k+|T|+m)}N^{O_h(1)}$ time.
\end{theorem}

\begin{proof}
Use Theorem~\ref{old:charge} with the choice bits as
controls. On a covering offer of possible purchases,
the exact terminal partition and the statuses are
preserved. Take the torso on the offer and $T$, of
order $p=O_\epsilon(k+|T|+m+1)$. Connectivity among
these vertices is exact after any allowed purchase.
The torso has chordality at most $h$. A longer induced
cycle would lift by shortest paths in the removed
components, since each boundary is a clique and
no two fills of the cycle can use the same component.
Write $L=\lceil\log(p+16)\rceil$, $B=L^4$ and
$J=B^2$.

\paragraph{Separating small pieces.}
Guess $O(1+p\log(p+2)/B)$ surviving vertices meeting
the surviving neighborhood of every survivor of degree
at least $B$. Such a sample exists by uniform sampling
and a union bound. Call the sample and its raw neighbors
public. Assign each such neighbor a fixed sample center
adjacent to it, using each sample vertex as its own
center. The remaining private graph has surviving
degree below $B$ on the intended branch. While a
vertex has possible private degree greater than $J$,
remove it as bought or keep it, guessing fewer than
$B$ surviving private neighbors and buying the others.
Respect previous decisions. A keep step removes at
least $J-B$ vertices. The scanned vertex is determined
by the history. The positions of the keep steps and
their neighbor lists thus use
$O((1+p/(J-B))B\log(p+2))=o(p)$ bits. The sample
also costs $o(p)$ bits. The remaining possible
private graph is an induced subgraph of the torso.

Apply Lemma~\ref{jump:groups} to this possible
private graph. In each tree of breadth-first groups
an edge stays within a node or goes to its parent,
and every group has diameter at most $h$ measured
in the possible graph. Its vertices therefore fit
in one ball of radius $h$. With maximum degree at
most $J$ this bounds the group size by
$D=(1+J)^h$.

In the tree of groups mark a node in postorder
whenever the accumulated unremoved weight in
vertices reaches $D L^4$, passing zero upwards
at a mark. The marked groups contain at most
$p/L^4$ vertices in total. Make these vertices
public too, guess their statuses and give each
survivor its own center. Each remaining private
component is now a fixed block of at most $DL^4$
positions, before their unknown purchases.
There are $s=O(1+p/L^3)$ centers.

\closingpiece{341pt}
\paragraph{A short report at each position.}
Guess a partition of the centers into classes.
Require every surviving public edge to have equal
classes at its ends. At each surviving private
vertex select the first surviving public neighbor
in a fixed order, or none. Use
Corollary~\ref{val:first} and
Lemma~\ref{ori:boundedmenu}. Verify the choice by
requiring survival of the selected neighbor and
absence of each earlier one, or absence of all
for the empty choice. Require every surviving
public neighbor to have the selected class.
These are bounded-arity tests. The menus have
constant size at fixed rates.

For a block allow as reports the absence symbol,
each of its own vertex names and the center
classes in the contact menus of all its vertices.
This is a polylogarithmic domain. Use distinct
namespaces for vertex names and center classes.
A single component test per block reads its
fields. It finds all actual surviving components
inside the block. Each must see at most one
reported center class. If it sees one, all
its members report that class. Otherwise they
report the minimum vertex name in the component.
Bought positions report absence. A public vertex
reports its class or absence according to its bit.

\paragraph{Certifying the guessed partition.}
For each class guess a tree on its centers.
For each tree edge specify a surviving public
edge between the indicated stars, or two public
vertices of the two stars with neighbors in
the same surviving component of one block.
These neighbors may coincide. Guess the
endpoints and require the indicated incidences
and survivals. The block test checks the required
local connections. The cost including the
partition is $O((s+1)\log(p+2))=o(p)$ bits.
The correct trees exist by contracting the
public stars and the private components.

Every actual surviving edge now has equal
reports at its ends. Conversely equal nonempty
reports imply a genuine connection, either
through the same private minimum or by the
verified tree of stars. Thus all terminal
questions reduce to bounded-arity restrictions
on the fields. Each block test is an instance
of Definition~\ref{ori:format}, using a fixed
connected graph on the block positions and
reading the purchases on those positions.
Only polylogarithmic component sizes and
$O(p+m+1)$ fields are used. Apply
Lemma~\ref{ori:eval} with a linear budget
counter at unit prices. For integer prices take
the heavy-site choices of Section~\ref{wp:heavy}
on the offer and count small prices by bounded
repetition. Combine the rates as in
Proposition~\ref{g:three} and recover witnesses
by fixing bits.
\end{proof}

\subsection{One kernel for all the terminal questions}
\label{term:pre}

\begin{theorem}[Keeping the same terminal answers]\label{term:kernel}
In Theorem~\ref{term:answers}, with
$t=k+|T|+m+2$, one can construct a deterministic
kernel of $t^{O_h(\log t)}$ bits, with no budget
increase. For chordal graphs and for chordal
bipartite graphs one gets polynomial size in $t$.
The output stays in the respective graph class.
For each feasible pattern of terminal answers and
control values they preserve the minimum through
the cap. Purchases lift to the input graph.
\end{theorem}
\begin{proof}
In each construction we need the following
guarantee. For every control setting and every
affordable purchase with that setting, some purchase
of no greater price on a computed set gives exactly
the same terminal statuses and connections and
satisfies the same required positive clauses.
Reserve hits by the single polynomial set of
Lemma~\ref{S:lem:basis} applied as in
Section~\ref{multi:defaults}. Include this set
and all eligible terminals in the observations $D$.
All fixed-arity constraints on terminal answers
are retained literally, removing duplicates.

\step{Bounded chordality}
Apply Corollary~\ref{old:all} and include $T\cup D$
in the returned domain. Take the torso on this
set. It preserves the bound on induced cycle
length by the lifting argument at the beginning
of this section. Restrict the positive hits to
the domain and truncate prices at $k+1$. This
preserves an actual payment in each required
row. A solution of the torso uses only original
positions, hence lifts to a solution at the same
price. All Boolean and hit conditions can be
deduplicated on the retained bits.

\step{Chordal graphs}
To each original terminal attach a new protected
leaf. Use these leaves as the protected terminals
of Lemma~\ref{sc:cross}, observing $D$. The operation
preserves chordality. Connectivity of two leaves is
equivalent to survival and connection of their original
sites, for distinct terminals. The statuses are kept
separately by $D$. Take the resulting polynomial set,
add $T\cup D$ and use the torso on the original
graph, which remains chordal.

\step{Chordal bipartite graphs}
A torso could create a triangle, so use a different
return. Attach the same protected leaves and use one
representative per leaf in Step~3 of Section~\ref{module:B04}.
Do not discard separators on account of splitting
groups. Include $D$ in $P_0$. The proof of
Lemma~\ref{uncut:run} applies since every
designated leaf represents itself. The flags keep
the whole partition of the leaves on each run.

For a reference $X$, choose minimal separators
in $X$ only for those initially connected leaf
pairs separated by $X$. Again use one per
inclusion-maximal signature. The same price
inequality applies. If a pair connected after $X$
became disconnected, a minimal separator for this
pair inside the new purchase would share a site
outside $P_0$ with a representative separator.
The latter alone would then separate the pair,
contrary to equality of signatures. Thus all
leaf answers agree. A leaf is never needed as
a purchased site. Remove the added leaves and
put the original terminals in $P$, protected or
eligible as prescribed.

Use Step~4 of Section~\ref{module:B04} with this
$P$ and its original edges. Now there are no
terminals in $G-P$. Keep one component per
neighborhood, with one target per contact.
All connections on $P$ are preserved for each
of its subsets of purchases. The shortcuts keep
the graph chordal bipartite. This gives polynomial
size and the same lifting guarantee. The
additional marked leaves, the sets of observations
and the prices are all polynomially bounded in
$t$ after truncation and relabeling.
\end{proof}

\begin{corollary}[A bounded coloring of the deletable sites]\label{uncut:colored}
For the prescribed partition in part~2 of
Theorem~\ref{uncut:time} suppose the entire
eligible set has the stated coloring. There
is a deterministic compression of
$(k+2)^{O(\log(k+2))}$ bits to a Boolean circuit,
even when the number of terminals is not bounded
in $k$. Positive integer prices and bounded
positive hits are allowed.
\end{corollary}
\begin{proof}
Use the prescribed version of Corollary~\ref{old:all}
to get a domain $L$ of the indicated order.
Let the number of color classes be $d$.
By the chain argument in
Theorem~\ref{uncut:time}, each independent
class sees at most $|L|^2+1$ distinct outside
neighborhoods. Thus at most
$(|L|^2+1)^d$ different neighborhoods occur.

Reject an outside component with two group
labels. If a site in $L$ touches components
of different groups it is forced to be bought.
Among the remaining sites there are at most
$|L|$ group labels they can report. For every
component of a group occupying at least two
outside components require at least one
surviving neighbor. Duplicate neighborhood
requirements can be dropped. A group without
reports can be ignored if confined to one
component, and otherwise fails one of these
requirements. In the torso on $L$ require that
any two sites with surviving reports be connected
exactly when the reports agree. This is precisely
the verification in Theorem~\ref{uncut:time}.
A Boolean reachability circuit and the truncated
price counter have polynomial size in $|L|+k+1$.
Use the original bits on $L$ in the restricted
positive clauses and remove duplicates.
\end{proof}
\closingpiece{390pt}
\section{Terminal groups in the graph being repaired}
\label{ot:main}

Suppose we want to delete vertices to a permutation
graph and, in the very same graph, require two given
terminals to remain connected and a third to lie
elsewhere. An extra test on a disjoint graph would
not express this requirement. Using a second copy of
every vertex in an intersection theorem could cost
us the entire order of the graph in the parameter.
Here we pay for the terminals.

For a polarity $J$ of $G$, specify protected terminals
and a partition of them into nonempty groups. Require
that two terminals be connected in $J-X$ if and only
if they are in the same group. The two polarities
may have different terminals and different partitions.
Let $t$ be the total number of terminal occurrences.
Other sites may be protected too. Allow bounded positive
clauses on purchases.

\begin{theorem}[Exact terminal groups]\label{ot:groups}
One can decide feasibility, minimize through the cap
and recover a deletion set in deterministic time
$2^{o(k+t)}N^{O(1)}$ in each of the following cases.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ll@{}}
\toprule
Required class of $G-X$ & Terminal groups allowed in\\
\midrule
Chordal or permutation & $G$ and $\overline G$ simultaneously\\
Comparability & $\overline G$\\
Cocomparability & $G$\\
\bottomrule
\end{tabular}
\end{center}
For the mask convention of Section~\ref{chap:dictionary}
the following are sufficient conditions.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}rll@{}}
\toprule
Count & Decimal masks & Terminal groups allowed in\\
\midrule
249 & All except the seven below & Both polarities\\
3 & $1,4,5$ & $G$\\
3 & $32,128,160$ & $\overline G$\\
1 & $0$ & No extra assertion\\
\bottomrule
\end{tabular}
\end{center}
The table gives sufficient conditions. The same
bounds hold with positive integer prices by
Theorem~\ref{wp:main}. All the indicated cases
also have polynomial kernels in $k+t$ by
Theorem~\ref{ot:kernel}.
\end{theorem}

A restriction to a prefix can lose a required connection.
For example, insert the middle vertex of a three-vertex
path last and put both ends in one group. Thus when we
need a preliminary modulator we solve only the hereditary
membership problem. We return to the whole input before
looking for a repair that also respects the partition.

We first verify a purchase restricted to a short list.
Sections~\ref{ot:views} and~\ref{ot:chordal} construct
these lists by witnessing an old connection and
preventing a new one. The proof of the time bound
ends in Section~\ref{ot:dictionary}. For the kernel
we need one polynomial set working before any
terminal answers are known. Sections~\ref{ot:diagram}
and~\ref{ot:piece} supply the permutation case, and
Section~\ref{ot:single} gives the common return.

\subsection{Only the successful survivor needs short holes}
\label{ot:check}

\begin{lemma}\label{ot:verify}
Fix $h$. Let $E$ be a prescribed set of possible
purchases and put $p=|E|+|T|+2$ for a protected
terminal set $T$. At each fixed rate in $p$ one can
produce a disjunction of component tests of scale
$O_\epsilon(p)$ on the shared purchase bits. Acceptance
implies the specified terminal partition. Every purchase
meeting that partition and leaving no induced cycle
longer than $h$ has an accepting certificate.
\end{lemma}
\begin{proof}
Form the torso on $E\cup T$, joining the neighbors of
each removed component into a clique. Only sites of
$E$ can be bought. Surviving paths between retained
sites correspond exactly to torso connections. On
a successful purchase the surviving torso has no
induced cycle longer than $h$ by the lifting argument
of Theorem~\ref{term:answers}. The raw torso need
not have this property.

\paragraph{A few centers on a successful purchase.}
Put $L=\lceil\log(p+16)\rceil$ and $B=L^4$.
Guess $O(1+p\log(p+2)/B)$ surviving centers meeting
the surviving neighborhood of every survivor of
degree at least $B$. Uniform sampling and the union
bound give such a set. Make the centers and their
raw neighbors public. Each public site has a fixed
incident center, with each center using itself.
The private survivor now has degree less than $B$.

Apply Lemma~\ref{jump:groups} to this \emph{surviving}
private graph. Each group has at most
$D=(1+B)^h$ sites. In each tree of groups mark
a node in postorder when its residual weight reaches
$D L^4$, using group sizes as weights and passing
zero up at a mark. Marked groups are charged
disjoint sets of at least $DL^4$ vertices each.
Consequently they have at most $p/L^4$ sites in
total. Removing them leaves components of size
at most $DL^4$. Guess just those marked vertices,
make them additional public centers, and require
all centers to survive. The number of centers is
$s=O(1+p/L^3)$. All these guesses cost $o(p)$
bits. We do not guess the groups, the layers, or
the members of the small components.

\paragraph{Certifying the partition on the centers.}
Guess a partition of the centers, specifying for
each class either one terminal group or none.
No real group may occur at two classes. Require
a surviving public terminal to have the group
of its center class and every surviving public
edge to respect the partition. For each surviving
private site use the first surviving public
neighbor, or none, with the menus and the local
checks of Theorem~\ref{term:answers}. Keep the
choice as a field there. All public neighbors of
that site which survive must have the same class.

Guess a tree on each class of centers. Certify an
edge of the tree either by a surviving public edge
between the two stars or by two surviving public
sites of the stars adjacent to specified survivors
in the same private component. Guess these sites
and check their incidences and survival. The two
private witnesses may coincide. For a demand that
$u,v$ lie together, the test of the actual private
component containing $u$ must see $v$. The number
of bits in the partition, group assignments and
tree witnesses is $O((1+s)\log(p+2))=o(p)$.
The required trees exist for a genuine solution
by contracting the public stars and private components.

\paragraph{The remaining test is local to one component.}
Use the surviving private sites as the active positions
of Definition~\ref{ori:format}, with the torso edges
and cap $DL^4$. Reject any component whose reported
public contacts mention two different classes or
whose terminals belong to two different groups.
Fix one representative terminal per prescribed group.
If a component containing a terminal sees a public
class, that class must bear the terminal's group.
If it sees none, the group must occur at no public
class and its representative must be present in this
very component. All membership and contact tests
read only the actual component, the public guesses
and the local fields. In particular the test need
not convey an arbitrary component identifier through
a field.

Surviving edges and contacts prohibit a merger of
classes. The trees prove the reverse inclusion.
Each group assigned to a class is connected there,
and any unassigned group lies in the unique private
component containing its representative. These facts
prove soundness even on an unsuccessful guess of
the degree sample. For completeness make the choices
on the true survivor as above. The component cap
is a fixed power of $L$, so the first-neighbor
menus are the only step using a positive fixed
rate. This proves the lemma.
\end{proof}
\subsection{Two split edges and a forest of witnesses}
\label{ot:views}

In the orientation application we must preserve
public connections on a private graph with a given
umbrella-free order. This means that a vertex between
the ends of an edge sees an end. The order of the
final graph is unknown and need not agree with this
order anywhere.

\begin{lemma}\label{ot:forest}
Let $J$ have public sites $P$ and a given umbrella-free
order on $F=V(J)-P$. Suppose $J-X$ is cocomparability,
$|X|\le k$. At every fixed rate in $k+|P|+2$ one
can offer linear sets of private sites as landmarks.
On a covering offer, preserving the statuses on $P$
and the landmarks, and the connections of surviving
landmarks in $J[F-X]$ on the common private survivors,
keeps every old connection between surviving public
sites on the common survivors of $J$.
\end{lemma}
\begin{proof}
A public survivor $a$ is mixed on a component
of $J[F-X]$ if it has both a neighbor and a
nonneighbor there. It is mixed on at most two.
Orient the complement of $J-X$ transitively.
Two distinct private components are entirely
comparable across them in one direction. A vertex
comparable to the two ends of an incomparability
edge cannot lie strictly between them. Propagate
this observation along paths in both components.
The components are therefore linearly ordered.
If $a$ has a contact with each of two of them,
every vertex of an intervening component must be
incomparable with $a$, by transitivity. Only the
two extreme contacted components can be mixed.

In each mixed component some surviving edge is
split by the neighborhood of $a$. In the given
raw private order, list all such possible edges by
their left endpoints, breaking ties arbitrarily.
Select the first and last live entries for each
surviving $a$ by Corollary~\ref{val:first} with
the old survival polynomials. Distinct components
occupy disjoint intervals in this raw order.
Thus the two selected edges witness every mixed
component, even if their order in the transitive
orientation just used was different. Mark all
offered endpoints as landmarks. In a component
having a mixed public contact, every other mixed
contact has its own witness there, and each
complete contact sees every witness. Hence all
its surviving public neighbors remain connected
on common vertices.

It remains to handle components with no mixed
contact. Any two of their surviving public neighbors
have a common private neighbor. Use all possible
triples $u,x,v$ with public $u,v$ having a common
private neighbor $x$. Take columns
\[
     (e_u-e_v)\,g_X(\alpha_u)g_X(\alpha_v)g_X(\alpha_x)
\]
in a fixed order. By the greedy-basis observation
following Corollary~\ref{val:first}, a linear
offer contains the greedy basis of the active
columns. Indeed multiply successive columns by
distinct increasing powers of the valuation parameter.
Every later dependent column is then a combination
of earlier basis columns with coefficients divisible
by that parameter. The selected edges form a
spanning forest of the graph of live triples on
$P$. Add the private sites of the whole offer as
landmarks. The forest paths join each required
pair via common vertices, possibly using more than
one public edge of the forest. Since public edges
themselves are unchanged, replacing successive
private passages proves the lemma.
\end{proof}

\paragraph{Keeping a partition in the negative views.}
Start with a modulator for the required transitive
test or tests, ignoring the terminal requirements.
Include all terminals in the initial public set
of Section~\ref{ori:tidy}. Apply the construction of
Lemma~\ref{ori:seen} with the following additions.
For each transitive requirement include its actual
complement on the real private sites as an additional
negative view. Keep the formal isolate isolated,
by toggling its switch bit after complementation.
This is a view of~\eqref{ori:view}. Its private
graph has an umbrella-free order by transitivity
on the opposite side. With two requirements we
have both real graphs. These additional views
need no detecting triples and are used only for
the observations.

Insert the extra views before sampling the common
basis in Section~\ref{ori:banks}, identifying
coincident private graphs. This adds at most two
columns and at most $2|R|$ components on the held
basis. The argument that a site can miss the basis
in only one distinct view uses just the switch
columns and remains valid. Make the short connectors
in these views too. We have the same disjoint free
graphs $Q_i$, protected banks and linear total
number of bank components as there. Apply
Lemma~\ref{ot:forest} on the real graph with the
\emph{final} public set $P$. Preserve the resulting
landmark connections on common private vertices
by Corollary~\ref{ori:landmarks}, with the full
private graph of this view as $N_i$. The isolate
cannot create a connection between real sites.

\paragraph{Preventing a new merger.}
In such a view group each component of its protected
bank with its off-bank neighbors, as in
Section~\ref{ori:banks}. Add one group per actual
public site. This partitions the exterior of $Q_i$.
At $X$ all surviving sites of a bank group are
connected to its protected core. Assign each group
the name of its component in the entire old graph,
using a distinct integer per component and arbitrary
values for empty groups. This uses a linear number
of hidden scalars.

For every edge between exterior groups with different
names require a purchase of an endpoint. At a free
site $v$ adjacent to an exterior site $w$, request
the name of the group of $w$ on the singleton $v$,
guarded by survival of $w$. These are precisely the
additional requests of Corollary~\ref{ori:more},
placing each point at the corresponding position
on the free line. They hold at $X$. On a replacement
an edge between surviving exterior sites and a
passage through a free component both link equal
names. Thus no two formerly separate surviving
public sites can merge.

Use all these conditions together with the original
sign requests in the single application of
Theorem~\ref{ori:price} in the proof of
Theorem~\ref{ori:lists}. The old obstruction arguments
continue to apply and Lemma~\ref{ot:forest} prevents
a split. There is no subsequent exchange in a second
polarity. We obtain an offer of linear size at each
fixed rate in $k+t+2$ supporting a solution of no
greater cost.

For protection one may replace each protected real
name by $k+1$ adjacent twins in one tested graph,
hence independent twins on the opposite side.
Generate the extra bounded hits first on the original
names, removing protected buyers from each clause.
Each transitive orientation extends over the twins
by a chain or an antichain. Designate one copy of
each protected terminal as the terminal, observing
its held status. Other protected groups have a
surviving representative since the cap is $k$.
Keeping one representative per group preserves
connectivity between the designated terminals.
Indeed every walk through a twin group projects
to a walk through its representative after removing
repetitions. Conversely all representative paths
were already present. Thus the offers project to
the original names without changing the terminal
partition or increasing the cost.
\subsection{Which clique gates also preserve connections?}
\label{ot:chordal}

The proof for a chordal survivor needs two steps.
First fix all public statuses while replacing the
private purchases. Then release some public purchases.
The first step can change both sides of a path.
In the second step an old path can only gain vertices
in its component, so it suffices to forbid mergers.

\paragraph{The short side.}
We shall also use the following device separately.
If a target guarantees that every connected pair
in one polarity has a path of at most three edges,
fix a spanning tree on the terminal names of each
prescribed group. For every tree edge offer the
first old surviving path of at most three edges
by Corollary~\ref{val:first}. There are at most
$t$ lists. Preserve the statuses of the offered
vertices during any exchange. For every path of
at most three edges between terminals of different
groups require a hit. These bounded positive clauses
and the preserved witnesses suffice once the target
predicate is verified.

The complement of a chordal graph contains no induced
pair of disjoint edges, since these would give a
four-hole in the graph. The first and last edges
of any induced five-vertex path would give such a
pair. Thus we may use the device in the complement.
It also works in a graph with no independent triple,
since the same path would have three independent
vertices.

\paragraph{Changing the private purchases.}
Use Theorem~\ref{ws:lists} for ordinary chordality,
setting aside for this call all protections and additional
requirements. Delete each whole list in turn and check
chordality. If none succeeds the joint problem has no
affordable repair. Any success gives a modulator of
$O_\epsilon(k+1)$ sites. Restore the whole instance and
put the modulator, the terminals
and the short-side offers in the initial public
set. Add three further protected isolated public sites. The latter are used only
on the chordal side. Start the single-graph proof
of Theorem~\ref{shore:overlap} with this public set.
Use $q$ equal to the public set size and keep all the protections
and positive hits. Write $P$ for the promoted public
set and $F$ for its private complement. The entire
$P$ is covered by $O_\epsilon(k+t+2)$ cliques,
using singletons for the initial public sites and
the promoted bags for the others.

Fix a reference $X$ satisfying all requirements.
With the old public choices kept, let $Z$ be the
replacement on $F$ given by Lemma~\ref{shore:swap}.
It costs at most $|X\cap F|$ and keeps the required
private hits. The graph after
\[
                          X'=(X\cap P)\cup Z
\]
is chordal. We claim that the change also preserves
the partition of \emph{all} held public sites.

\begin{lemma}\label{ot:bridge}
At the fixed public choices, every connection of
two public survivors after either $X$ or $X'$ holds
also after $X\cup X'$.
\end{lemma}
\begin{proof}
Take a private passage in either graph. Let $C$
be the raw private component and $B$ its surviving
public neighbors. The graph $C+B$ is chordal by
Section~\ref{shore:prepare}. If the two ends of
the passage are connected in $B$, use that path.
Otherwise consider the two corresponding components
of $B$. In a clique tree of $C+B$ their unions of
occurrence subtrees are disjoint connected subtrees.
Choose $a,b$ in the two components covering the
ends of the bridge between the subtrees. These
sites are nonadjacent. Every connected private
set touching both components covers the bridge
and touches both $a$ and $b$.

There is no surviving public common neighbor of
$a,b$. Inside $B$ it would connect the components.
Outside $B$ it misses $C$, so with a shortest
$a,b$ path through $C$ it would form an induced
hole using just three public sites. The preparation
excluded every such raw hole. Thus the three isolated
sites are independent witnesses for the first
record test in Section~\ref{dt:gateproof}.
For the second test, any shifted ends are contacts
in $B$ on the same two sides. A private path joining
them also touches $a,b$, by the bridge property.
Hence a shift cannot strictly weaken the predicate.
We have a live record for $a,b$.

If its class was offered, its two protected gate
terminals have the same connection on the common
survivors by Theorem~\ref{ori:price}. The added
simplicial terminals can be removed from the
interior of a path by shortcutting their clique
neighbors. If the class was unoffered it is simple
and every common private neighbor remains bought
on both masks by the observed hits. The latter
case is impossible since we started with a passage.
The common private path for $a,b$ and the two
unchanged public paths in $B$ therefore replace
the passage. Repeating this argument proves the
lemma. In particular, equality of the two public
partitions by itself uses only equality of the gate
predicates at $X,X'$. We use this weaker sufficient
condition in Lemma~\ref{ot:two}.
\end{proof}

\paragraph{Releasing public purchases safely.}
Let $L$ be the entire offer on $F$ containing $Z$.
Now take $P\cup L$ as eligible and protect everything
else. We are in one graph, so no private copy is
needed. Cover the eligible sites by the public
cliques and singletons for $L$, assigning a site
to just one covering clique. In the graph after
$X'$ give each clique with surviving members
the name of their component, distinct for different
components. Give every empty clique its own unused
name. These are hidden controls, one per clique.

Take the torso on $P\cup L$. For every edge between
differently named cliques require a purchase of an
endpoint. This includes edges through components
outside $P\cup L$, all of which are fully retained.
The new hits hold at $X'$ and use only inequality
of two controls. Reserve an old subhitter inside
$X'$ for these hits and for the original positive
clauses, including those on the short side. There
is a linear offer for it. Also retain the purchases
on $L$.

Choose an inclusion-minimal subset $X''$ of $X'$
that retains these purchases and gives a chordal
graph. Such a set exists since $X'$ itself qualifies.
Restoring sites keeps every required connection.
Along a surviving torso path the clique name cannot
change, so two previously separate public terminals
stay apart. The short-side hits are still satisfied
and their positive witnesses remain. Every buyer
of $X''$ not already reserved is individually needed
for chordality, so Lemma~\ref{shore:centers} on this eligible ground
puts all these buyers on a linear offer. Its independence
bound follows from the same clique cover, which also
covers all the restored eligible sites. Take the union
of the three offers for $L$, the subhitter and these
remaining buyers. Its covering member supports
$X''$ of cost at most $|X|$. Remove the three
artificial isolates.
\subsection{From the dictionary to the terminal table}
\label{ot:dictionary}

\begin{proof}[Proof of the search bound in Theorem~\ref{ot:groups}]
Bounded induced prohibitions give bounded positive
clauses on the original names. The preceding two
sections handle chordality, one transitive test
and both transitive tests. In a finite refinement
keep all the extra prohibitions. Where the short
side argument is used with a transitive test, add
all its offered sites to the observed public set.

\paragraph{Masks with a chordal implication.}
Forbidding type $3$ or $6$ gives a perfect elimination
order or its reverse. Forbidding type $1$ or $4$ gives
the same implication on the complement. For a class
of bounded obstructions in Theorem~\ref{ord:dict}
we can therefore add the implied chordal predicate
to the bounded clauses. Use the two-sided chordal
construction. The same applies directly to the
forest and chordal rows. For the interval refinements
in the table on p.~\pageref{ori:codes}, the description is
a transitive test on the opposite side together with
bounded prohibitions. The chordal side uses
Section~\ref{ot:views}. The other side has short
paths by the chordal implication. The dual rows
follow by complementation. This uses an actual
description of the target class from the dictionary.
Imposing two order tests independently would not
in general give a single order avoiding their union.

\paragraph{Masks using only types $0,2,5,7$.}
Forbidding both $0$ and $7$ leaves at most five
vertices and permits direct enumeration. Forbidding
both $2$ and $5$ gives the permutation test with any
remaining homogeneous bans. Masks $33$ and $132$
also admit the permutation test with the indicated
ban. For instance $33$ gives comparability and no
independent triple. Its complement is triangle-free
and cocomparability, hence bipartite and therefore
comparable. To see the middle implication, on an
induced cycle of length at least five in a
cocomparability graph the nonneighbors of any
cycle vertex form a path along the cycle. In
a transitive orientation of the complement they
must all be on the same side of that vertex.
Thus the complement of the cycle would be bipartite,
although it is a five-cycle or contains a triangle.
A shortest odd cycle in the triangle-free graph
is consequently impossible. This also proves the
needed induced-cycle bound for cocomparability.
The remaining masks are $0,1,4,5,32,128,160$.
Masks $1$ and $128$ have the short-side property
on the indicated side. Use first path witnesses
and bounded hits, then a minimal subhitter of
the feasible purchases. Masks $4,5$ use a transitive
test on the complement, and $32,160$ on the graph
itself. This proves the listed counts.

\paragraph{One test of the offered purchases.}
On each offer use the actual terminals, both
partitions if requested, the original graph and
the original bounded hits. Set unlisted purchase
bits to zero. For each requested side apply
Lemma~\ref{ot:verify}. The only survivor bounds
needed for completeness are three for a chordal
graph, four for cocomparability and five on the
short sides above. Indeed an induced cycle of
length at least six contains both an independent
triple and an induced pair of disjoint edges.

Use Theorem~\ref{ori:prescribed} for each transitive
test, sharing the purchase bits with these component
tests. In the chordal case designate every offered
position and protect all others in the chordal
calculation of Section~\ref{ori:ports}. Every
affordable assignment is then preserved on its
entire domain, and the product of
Section~\ref{ori:multiply} equates its bits with
those of the component tests. There is no need
to preserve the terminal connections in a graph
obtained by preprocessing. They are checked on
the original torso. Bounded clauses, protection
and one budget counter use the same bits throughout.

Apply Lemmas~\ref{ori:eval} and~\ref{ori:product}
with the respective numerical calculations.
There are only constantly many tests at linear
scale for any fixed rates. Choose the checking
rates after fixing the list bounds, use
Proposition~\ref{g:three}, and recover purchases
on a successful offer by fixing bits. Trying
successive budgets gives minimization. For positive
integer prices use part~3 of Theorem~\ref{wp:main}.
\end{proof}
\subsection{Keeping paths in one permutation diagram}\label{ot:diagram}

For a polynomial kernel we will have to replace
many short lists by one set. The most delicate case
is the permutation test. Two orders are available in
one piece, and a replacement must protect connections
in both polarities at once. The orders used to do this
need only be orders of the original piece.

For points in a diagram let $P$ be the terminals
of the rectangle calculation. This is local notation.
These points need not be protected. Enlarge $P$ by
the first and last $k+1$ points on each line, taking
a shorter list in full. On every affordable deletion,
the extreme surviving points are then in $P$.

\begin{lemma}[Two distances from each end]\label{ot:diagramlemma}
Use the two rectangles $I_E^-,I_E^+$ per attainable
nonempty trace $E$ of the proof of
Proposition~\ref{pvdkernel:prop:piece}. One can enlarge
the polynomial domain of Lemma~\ref{pvdkernel:lem:pool}
so that the same replacement also preserves the
connectivity partition on the surviving members of
$P$ in each polarity.
\end{lemma}
\begin{proof}
Run the rectangle construction with its original
families of bands. Add the following points to the
public set $A$ used for projecting cuts. Do this
\emph{after} refining the bands, before computing
the private prices. In both polarities use
Lemma~\ref{ck:first} with $k$ faults to retain
the supports in these lists.
\begin{enumerate}
\item For each pair of members of $P$ take the paths
of length at most nine between them, in any fixed
order.
\item From each member of $P$ take the paths of
length at most $j$ for $j=2,5$. For each line
order these lists by the last point's rank, in
both directions separately.
\end{enumerate}
A support consists of the points of a path.
These are polynomial lists of bounded-size sets.
All retained supports go into $A$, without becoming
new trace requirements. The status of every point
of $A$ is fixed during the price comparison. Enlarging
$A$ only refines the projections used in the tables.
The old normalized cuts still supply their comparison
entries and the proof of the price inequality is
unchanged.

Write $S,S^*$ for the old and new purchases. We
use the following consequence of the tables. Consider
an old survivor $v$ such that, on each line, a public
projection fixes its comparison with every normalized
cut. Then $v$ survives $S^*$. For $v\notin A$ the
two comparisons defining each membership still agree
and its old normalized pattern was allowed. In a
shared cell each distinct cut pair used in its table
is used by some rectangle, so its slot too is
unchanged. Thus no table buys $v$.

\step{No merger}
Fix one polarity, reversing the bottom line for the
complement. Common intervals are unchanged. The
components in the old restricted diagram occur in
the same order on both working lines. Indeed a
vertex missing a connected set is entirely on one
side of it on both lines. For two separated surviving
members of $P$, take the prefix through the earlier
component. Its trace $E$ contains one of the two
points and omits the other. The replacement rectangle
for $I_E^+$ still has this trace. On each working line
it contains the first survivor, since this survivor
is in $P$ and the statuses on $P$ are fixed. It is
therefore a common prefix, across which no edge
passes.

\step{An old path that could split}
Among the pairs in $P$ joined before but separated
afterwards, take one at minimum old distance $d$.
Write
\[
               a=p_0,p_1,\ldots,p_d=b
\]
for a shortest old path. We have $d\ge10$, since
otherwise the first surviving short path was frozen.
Reverse both working lines if necessary so $a$
precedes $b$. On both lines $p_i$ precedes $p_j$
for $j\ge i+2$, as in Section~\ref{price:shorten}.

No surviving point of $P$ is on the interior of
this path. Neither can such a point see any of
$p_2,\ldots,p_{d-2}$. In either situation it would
have old distance strictly below $d$ to both ends,
so both connections would still hold. Consider
any normalized common rectangle on the old survivors.
It has a surviving point of $P$. Its intersection
with the path is a module of the path, because a
common interval is a module. A path on at least
four vertices has no proper nonsingleton module.
For instance a vertex outside and adjacent to such
a module would have to see its two members as its
two neighbors, and the path has a further vertex
distinguishing them. A singleton intersection at
an internal point is also impossible. A terminal
of the rectangle would see both its path neighbors
and so have old distance less than $d$ to both ends.

Consequently the rectangle either contains the
whole path or misses its interior. In the latter
case every point of the rectangle misses
$p_2,\ldots,p_{d-2}$ by the module property and
the contact restriction for $P$. This is a connected
set. The rectangle lies wholly before or wholly
after it on the two lines. It cannot straddle it
since it is an interval.

\step{Why the middle stays}
Take $v=p_j$ with $5\le j\le d-5$. For a rectangle
containing the path, its comparisons at $v$ are
fixed by those at $a,b$. Suppose it lies before
the indicated connected set. On either working
line the furthest old position reachable from $a$
within two edges is at least as far as $p_2$.
This position is public. It precedes $v$, since
the entire two-edge walk misses $v$ by the distance
bound and starts before $v$. Thus a public position
between the rectangle and $v$ fixes the comparison
at $v$. Use $b$ in reverse for a rectangle after
the connected set. These arguments concern the
\emph{normalized} rectangles, which are still common
on old survivors and have the same nonempty traces.
The projection observation proves
\[
                     p_5,\ldots,p_{d-5}\notin S^*.
\]

Finally the five-edge list from $a$ on the working
top line supplies a surviving path reaching at least
as far as $p_5$. The path is public and connected.
If $p_5$ were outside and missed it, $p_5$ would
have to lie entirely on one side of it. Hence $a$
is still joined to $p_5$. From $b$ we reach $p_{d-5}$
in the same way. This joins the ends even when the
two middle positions coincide, a contradiction.
All supports for both polarities were fixed before
making the one replacement.
\end{proof}

\subsection{Which extra data does a permutation piece need?}
\label{ot:piece}

Say a replacement inside $B$ keeps the exterior partition
if every two fixed surviving vertices outside $B$ are
connected afterwards exactly when they were connected
before. We want this in both polarities. It suffices to
keep the relation of having a path with nonempty interior
in $B$ and no other outside vertices. The full partition
then follows by concatenation with the exterior edges.

\begin{lemma}[Contacts of a piece]\label{ot:piecelemma}
The polynomial candidate set of
Proposition~\ref{pvdkernel:prop:piece} and the
constant-size list of Lemma~\ref{price:main} can
both be constructed to keep the exterior partition
in both polarities. More precisely, for any old
affordable purchase giving a permutation graph
with the fixed exterior, a replacement of no greater
cost is available. The candidate set contains it
in the first case. It is one of the listed purchases
in the second.
\end{lemma}
\begin{proof}
\step{Polynomially many exterior neighborhoods}
In the first case, for each polarity make the
following additions to $P$ before the rectangle
calculation. For each possible exterior neighborhood,
order the edges it splits in the raw piece by their
left ends in the working top order. In each direction
take the supports given by Lemma~\ref{ck:first}.
For each pair of possible neighborhoods, allowing
repetition, take such supports for the list of their
common neighbors in $B$. These are sets of two
points or singletons. Include all these points
and the extreme points used in
Lemma~\ref{ot:diagramlemma}. The guards of
Proposition~\ref{pvdkernel:prop:piece} are still
present, and that proof works with this larger $P$.
Use the extra public projections of
Lemma~\ref{ot:diagramlemma}.

For either purchase, all connections through $B$
are detected by the surviving points of $P$ and
their component partition inside the piece.
Indeed, if one of the two exterior contacts is
mixed in the component used, the first and last
split edges witness the mixed components by the
proof of Lemma~\ref{ot:forest}. Each mixed contact
then sees a marked point in this component and
each complete contact sees that same point.
If both contacts are complete there, their common
neighbor list supplies a surviving point, possibly
in a different component. Conversely the indicated
connections between surviving marked points give
real paths. This argument applies twice since the
two whole survivors are permutation. The marked
statuses and the two partitions agree by
Lemma~\ref{ot:diagramlemma}.

\step{A constant number of colors}
In the second case let $r$ be the fixed number of
colors. For any selected set $U$ use the record
\[
       \bigl(M(U),R_0(U),R_1(U)\bigr),\qquad
       R_i(U)=\bigcup_{C\in\operatorname{cc}(B_i[U])}M(C)^2 ,
\]
where $M(C)$ is the set of colors present in $C$,
$B_0=B$ and $B_1=\overline B$. The square denotes
the Cartesian square, including its diagonal.
The relation need not be transitive. For example
two components with color sets $\{1,2\}$ and
$\{2,3\}$ do not certify a passage from $1$ to $3$.
Each exterior vertex sees a union of colors in
each polarity. Thus the two relations determine
all passages with interior in the piece.

In the common optimization of Lemma~\ref{price:dp}
store a best weight for each record at each state.
There are at most $2^{r+2r^2}$ records. When
combining nonempty blocks with uniform adjacency
between every two blocks, the record is determined
by the child records and the quotient. In the
quotient of either polarity a connected component
of at least two blocks joins all points of those
blocks. Use the full square of their combined
color set. A singleton quotient component contributes
its internal relation. Empty blocks are left out.

In the first transition enumerate the allowable
color set for the ordinary points. Keep every point
of an allowed color passing the gap tests. Compute
the actual resulting record, treating each retained
ordinary point as a singleton block. In the second
transition enumerate such a color set separately
at each candidate ordinary rectangle. Compute the
record of the retained points directly. In the
longest-path calculation retain a maximum for each
record of a chain, updating by disjoint union or
complete join. The same update inserts the special
children. Thus we do not enumerate a tuple of color
sets along an unbounded chain.

\step{Why adding ordinary points is safe}
Apply the coverage proof of Lemma~\ref{price:dp}
to an optimum at a specified record. Special children
are replaced at their own records. For zero or one
selected point, use no ordinary color or just that
point's color. Any nonempty set of the latter color
has the same two relations as a singleton.

At a prime quotient both the graph and its complement
on the chosen points are connected. Allow precisely
the colors of its ordinary points. Each old ordinary
point is still available, and the nonempty special
children retain their color sets. The original blocks
therefore already witness both full squares. Any
additional retained points use colors already seen,
so both relations remain the same.

At a union or join node with at least two children,
work on the side on which the children are pairwise
anticomplete. Each original child is connected on
this side, by maximality of the component decomposition.
In its individual ordinary rectangle allow just the
colors of the child. The old points already witness
the full square on this side, so the extra points
cannot change it. The opposite side is connected
across the at least two blocks. This establishes
coverage for the second transition. It does not
require an arbitrary transition produced by the
algorithm to have connected ordinary blocks.

Finally in the proof of Lemma~\ref{price:main}
save a best purchase for each subset of the
small tests and each attainable record. For the
old purchase use its passing subset and its actual
record. The implication from the small tests still
ensures permutation membership, and the record
keeps the exterior passages. The extra factor in
the list size depends only on $r$.
\end{proof}

\begin{corollary}[A permutation graph with marked vertices]
\label{ot:permkernel}
For permutation deletion and a set $D$ of specified
vertices one can find in polynomial time a set of
$(k+|D|+2)^{O(1)}$ vertices containing $D$ and
supporting a replacement for every deletion through
$k$ that leaves a permutation graph. The replacement
costs no more, agrees on $D$ and keeps the partition
on the surviving part of $D$ in both polarities.
\end{corollary}
\begin{proof}
Add $D$ to the modulator as in
Lemma~\ref{ori:markedperm}. Include any compulsory
singleton payments in the returned set. No vertex
of $D$ lies in the remaining modular pieces. Use
the same contraction and expansion of unmarked
children as in Section~\ref{chap:pvdkernel}.
Any retained child is uniform to its exterior,
so one surviving representative realizes exactly
the same passages between outside vertices as
all its surviving points. This holds on both
sides. At a linear node restoring a twin of a
survivor preserves outside connections by the
same argument.

Use Lemma~\ref{ot:piecelemma} at differences and
at prime nodes. The purchases still have positive
integer weights on the contracted representatives.
As before each affordable listed purchase costs
at most $k$ original vertices to expand. At every
step the surviving part of $D$ belongs to the
fixed exterior. Composition gives the two partition
equalities. All increases in the sizes of the
tables are polynomial at fixed arity.
\end{proof}

\subsection{A single set for all answers}\label{ot:single}

The kernel will preserve more information than the
answer to a prescribed partition. At a deleted terminal
read every incident connectivity bit as false.
A polarity allowed in Theorem~\ref{ot:groups} is a
side on which its table permits terminal groups.

\begin{theorem}[Terminal questions under an order constraint]
\label{ot:kernel}
For each target in Theorem~\ref{ot:groups} with an
allowed polarity there is a deterministic polynomial
kernel in $k+t$ for the stated problem. This includes
positive integer prices.

More generally, permit terminal purchases, $m$ Boolean
controls, bounded positive purchase clauses activated
by bounded patterns of the controls, and fixed-arity
constraints on the controls, terminal survival bits and
terminal connectivity bits in the allowed polarities.
Put $s=k+t+m+2$. In deterministic polynomial time one
can produce the following objects.
\begin{enumerate}
\item A set of $s^{O(1)}$ original sites containing
the terminals. For every control setting and every
solution through $k$, this set supports a solution of
no greater cost at the same setting and with all
the same terminal answers.
\item A verification circuit of $s^{O(1)}$ bits on
the control bits and purchases in the set, with
auxiliary witness bits. It tests each such choice
exactly.
\end{enumerate}
Thus this extension also has a polynomial kernel
in $s$. Returning to an ordinary deletion problem
may increase the budget.
\end{theorem}

We first give two more constructions of candidate
sets with prescribed decisions. Here costs are
unit, $D$ is any set of designated vertices and
$d=k+|D|+2$.

\begin{lemma}[One orientation or one clique tree]\label{ot:two}
For deletion to either of the following classes,
a set of size $d^{O(1)}$ can be found in polynomial
time. It contains $D$ and supports a replacement of
no greater size for every successful deletion through
$k$. The replacement respects the old statuses on
$D$ and the old partition of its survivors in the
indicated graph.
\begin{center}\normalfont\small
\begin{tabular}{@{}ll@{}}
\toprule
Class required in $G-X$ & Graph for the partition\\
\midrule
Comparability & $\overline G-X$\\
Chordal & $G-X$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
\step{One orientation}
Use Theorem~\ref{ck:kernel} with $D$ in the
initial public set $P_0$. After separating the
positive switches and before the path packings of
Section~\ref{ck:packing}, include the negative view
\[
             e=1,\qquad s(v)=[v=o]
\]
of~\eqref{ori:view}. It is the actual complement
on real vertices, with the formal isolate $o$
still isolated. It needs no detecting triple and
no test for an isolated top. Its private graph is
cocomparability by the raw test at the root of
Section~\ref{ck:extend}. Use it in the comparisons
of switches and in the path constructions, taking
the same packing for equal private graphs. These
steps require only~\eqref{ori:relative} and the
specified private orders. In particular, adding
this view leaves the promotion of positive switches
unchanged. Equal nonempty regions still have owners
of just one polarity, and on a negative region we
still make only one purchase in the common graph.

Write $X,Y$ for the old and new deletions.
If the additional view is short, split a shortest
private passage between public sites at the frozen
packing. The frozen short paths of
Section~\ref{ck:packing} replace every segment
on common survivors. This applies starting with
either deletion.

If the view is long, use its boundary groups in
Section~\ref{ck:links}. We spell out the symmetry
needed here. A direct edge is reproduced by the
frozen supports. In a passage across $W$, follow
the recursion whenever a used endpoint is on
the chosen cut. At a large cut a passage avoids
$X\cup Y$. Otherwise a surviving internal cut
vertex $q$ is frozen. The nearest available
contacts on the two indicated sides of $q$ are
also frozen, with their endpoint witnesses. They
are connected on common vertices by
Lemma~\ref{ck:band}. That lemma gives equality of
the two partitions, so this works whichever
purchase supplied the original passage. Consecutive
steps can be joined at a singleton, through the
surviving root, or through a common sample neighbor.
The last choice is possible since there are more
than $8k$ candidates. Thus every connection between
surviving public sites under either purchase has a
common realization. The price proof in
Section~\ref{ck:pool} already charges all owners of
one region just once and allows the extra frozen
statuses. This proves the first row.

\step{One clique tree}
Add three protected isolates. Use $D$ and these
isolates for the starting public set in
Section~\ref{sc:packing}, adjoining the polynomial
modulator there. Retain the resulting notation
$P,F,L$. The entire raw $P$ has a known cover by
$d^{O(1)}$ cliques, one singleton per initial
public site and the promoted clique bags. Make
this a partition by assigning each vertex to its
first covering clique.

For any solution $X$ the gate construction of
Section~\ref{sc:copy} produces
\[
               X_0=(X\cap P)\cup Y,\qquad
               Y\subseteq U\subseteq V(F),
               \qquad |X_0|\le |X|,
\]
where $U$ is a fixed polynomial set. The choice
$B'=X\cap P$ in~\eqref{sc:range} gives chordality.
To see that the public partition agrees, use the
bridge $a,b$ of Lemma~\ref{ot:bridge} for a passage
on either side. Its record with the three isolates
passes both tests on the surviving public vertices,
so its violation list is hit by $X\cap P$. The
record is retained. Its predicate holds on the
side with the passage. If the token were outside
$L$, the record would be simple with all common
neighbors bought in both purchases, a contradiction.
The token is therefore in $L$. By
Lemma~\ref{sc:cross} the gate terminals are joined
at the other purchase as well. This replaces the
passage, using unchanged public paths at the ends.
Here we use equality of answers, without needing
a single private path common to both choices.

\step{Restoring vertices of the public cliques}
Apply Theorem~\ref{sc:pool} to the original graph
with $A=P\cup U$. Its independence number on $A$
is polynomial in $d$ by the cover and $|U|$.
Obtain the set $B$ of that theorem. Partition $A$
by the public cliques above and by individual
singletons for $U$ and $D$, separating the latter
from the cliques. Take the torso on $A$. For every
two parts use Lemma~\ref{ck:first} with $k$ faults
on the two-element supports of the torso edges
between them. Let $H$ contain their retained
endpoints, $D$ and $U$. Use the polynomial domain
$B\cup H$.

Restore all purchases of $X_0$ outside this domain.
The result is chordal by~\eqref{sc:restore} and
heredity, since we may keep additional purchases
in $H$. For each pair of parts the existence of a
surviving edge is unchanged. Within each part all
survivors are joined. The graph of parts with
these edges therefore gives exactly the same
connections between surviving singletons in $D$.
A previously empty part has no new incident edge.
Torso connectivity is exact since nothing outside
$A$ is purchased. Delete the artificial isolates
from the construction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ot:kernel}]
\step{Which answers have to survive?}
Use the same decomposition of each mask as in
Section~\ref{ot:dictionary}. There is a base test,
possibly empty, together with bounded positive
clauses. A side is either covered directly by
Lemma~\ref{ot:two} or Corollary~\ref{ot:permkernel},
or every connected pair of a successful survivor
on that side is joined by a path of length at
most three. The latter case includes the side
of a homogeneous ban used by itself. In the
bounded-order cases take the whole input ground
if $|V(G)|\le k+5$ and reject otherwise.

The designated set $D$ starts with all terminals.
For each ordered pair of distinct terminals on
a short side, list its paths of length at most
three and designate the points of the supports
in Lemma~\ref{ck:first} with $k$ faults. Agreement
on $D$ preserves existence and absence of a short
path. Both survivors will satisfy the target, so
this suffices.

For each control pattern activating a family of
positive clauses, remove protected buyers from the
clauses and apply Lemma~\ref{S:lem:positive} at
$j=1$. Designate the union of its lists. There
are polynomially many patterns in $m+1$ and
polynomially many lists in $k+1$. If there is no
list, that pattern is forbidden. At $k=0$ evaluate
the graph directly. At any setting a satisfying
purchase through $k$ hits the active clauses even
on restriction to the resulting $D$. Agreement
on $D$ is therefore enough to keep every required
hit, including the bounded prohibitions. These
choices of $D$ precede all replacements.

\step{Prices and protection}
If the cap exceeds the input length take the whole
ground. Otherwise, before applying the base test
make $c$ copies of a buyer of price $c\le k$ and
$k+1$ copies of a protected or more expensive site.
Use cliques in the chordal graph and the permissible
twin substitutions of Theorem~\ref{wp:main} in
the orientation tests. Copy every designated site
into the designated set with all its copies. Work
only with the base test on the expansion. Clauses
and terminal observations refer to original sites.

Expand an old purchase by taking all its copies.
Use the indicated lemma or corollary, taking
only designated sites if no base test is needed.
In the latter case this means restricting the
old purchase to $D$. Project a new purchase by
buying only the original sites whose entire
groups were bought. The price cannot increase.
The base test passes by heredity on one surviving
copy per retained group. Paths between distinct
retained groups project to walks between their
representatives, and paths on representatives lift.
This is true in each polarity, so the observed
partitions are preserved. The other answers and
the clauses were secured by the original $D$.
All constructions use a polynomial number of
sites in $s$. Take the original sites represented
in the resulting set and include $D$.

\step{Pointwise verification and return}
Use Corollary~\ref{lm:all} on the input graph
with precisely this ground of potential purchases.
For each allowed polarity separately store the
torso on the ground, formed \emph{before} taking
any purchase. The two torsos need not be complementary.
A reachability circuit on each surviving torso
gives all its terminal bits. Include the control
bits, the truncated price sum, protection and
all bounded-arity conditions, discarding duplicate
conditions after fixing unlisted purchases to
zero. These are polynomial-size data. The test is
exact at every setting. In particular no edge
added in making a torso enters the order test.

For each proper infinite target the unconstrained
deletion problem is NP-complete by Lewis and
Yannakakis~\cite{hw:ly}. Apply the polynomial
reduction from existence of an accepting setting
of the circuit and use no extra requirements in
the returned instance. Use unit prices there.
For a bounded-order target the earlier bound on
the input ground already suffices, after truncating
prices and discarding duplicate conditions.
This proves both kernel assertions.
\end{proof}

\section{A different temporary exclusion for every path query}
\label{te:start}

A permanent purchase must work for every query. We
may also lose a different set of sites temporarily
while answering each query, even if those sites were
protected against purchase. We give a case where the
parameter need not count the number of queries or
the total number of temporarily unavailable sites.

In a chordal bipartite graph $H$ take a nonempty
connected protected set $D$. Write
\[
                W=N_H(D),\qquad
                F=V(H)-(D\cup W),
\]
using the exterior neighborhood. We also write $F$
for the graph it induces. Specify $t$ distant
terminals $T\subseteq F$. They can be bought unless
explicitly protected. The permanent purchase is
$X\subseteq V(H)-D$ with $|X|\le k$. An event has
two ends $x,y\in D\cup W\cup T$ and its own
temporary exclusion $U\subseteq D\cup W$. Write
\[
      E_X(x,y,U)=[x,y\text{ are connected in }H-X-U].
\]
A missing endpoint gives a negative answer. For
each input tuple $(A,(x_j,y_j,U_j)_{j=1}^q)$ impose
\begin{equation}\label{te:request}
     \bigvee_{v\in A}[v\in X]\ \lor\
     \bigvee_{j=1}^q\neg E_X(x_j,y_j,U_j).
\end{equation}
Here $A\subseteq D\cup W$ and both $|A|$ and $q$
are bounded by constants. Thus the conjunction of
the events is forbidden whenever the extra sites
of $A$ survive the permanent purchase. Allow further
protection and bounded positive clauses on the
purchase. Fix an integer $b\ge1$ throughout.

\paragraph{Two parameters of the remaining boundary.}
For an exclusion $U$ let $A_U$ consist of the vertices
of $W-U$ with a neighbor in $D-U$, and call
$Z_U=(W-U)-A_U$ the detached vertices. On $A_U$
take the graph $J_U$ with its original edges and
make the neighbors of each component of $H[D-U]$
a clique. Define
\[
 \begin{aligned}
    c(U)&=\alpha(J_U),\\
    e(U)&=\operatorname{width}_{\subseteq}
                  \{N_{H-U}(z):z\in Z_U\}.
 \end{aligned}
\]
The second number is the maximum number of pairwise
incomparable open neighborhoods. Both values are
zero on an empty family. These tests concern the
input before the permanent purchases. A fixed bound
can be checked by enumerating tuples of bounded size.

\begin{theorem}[A different loss at each query]\label{te:main}
Suppose every temporary exclusion satisfies
\begin{equation}\label{te:bound}
                          c(U)+e(U)\le b.
\end{equation}
At every fixed rate in $k+t+2$ one can offer
linear lists supporting an affordable optimum
when one exists. Decision, minimization through
$k$ and recovery take deterministic
$2^{o(k+t)}N^{O(1)}$ time. The last step needs
only decision SAT at fixed widths. These bounds
also hold with positive integer prices and a
cap on the sum of prices.
\end{theorem}

For example it suffices to bound the number of
components of $H[D-U]$ and the number of detached
vertices. Two independent members of $A_U$ in
$J_U$ cannot touch the same such component.
The theorem also permits arbitrarily many of
both kinds. If all components have the same
neighbors in $W-U$ then $c(U)\le1$, and if the
detached neighborhoods are nested then $e(U)\le1$.
Either bound alone is insufficient even for
a single pair of distant terminals with many
different exclusions (Proposition~\ref{te:barrier}).

We prove the result first for unit prices.

We decompose a path into a middle part between
boundary contacts and up to two approaches from
distant terminals. The middle part has a witness
of bounded size outside $D$. Each approach can
be long, and $W$ can be arbitrarily large. The key
property of $W$ is that the contacts of a connected
subset of $F$ with each shore of $W$ are already
realized by one vertex.

\subsection{Short witnesses at the boundary}\label{te:near}

The following argument does not require bipartiteness.
If all induced cycles have length at most $h$,
any shortest passage through allowed sites of $F$
between two nonadjacent members of $W$ has at most
$h-2$ edges. Close it by a shortest path through
the original connected $D$. The two induced paths
have anticomplete interiors and give an induced
cycle. The use of $D$ here is independent of the
temporary exclusion.

\begin{lemma}[The middle part]\label{te:short}
For endpoints in $D\cup W$ a positive event has
a witness using $D-U$ and at most
$(2b+2)(h-2)$ surviving vertices outside $D$,
where $h\ge3$.
Here one may even allow temporary losses in $F$,
different protected regions for different queries,
and any graph with the above induced-cycle bound.
\end{lemma}
\begin{proof}
In $H-X-U$ take the torso that eliminates
$D-U$. For an endpoint in $D-U$ retain a marker
for its component, adjacent to all surviving
outside neighbors of that component. Identify
markers for the same component. Every path in
this graph lifts using only vertices of $D-U$
in addition, and every positive event has such
a path.

Take a shortest path between the indicated ends.
Of the visits to $A_U$ at most $c(U)$ are at even
positions and at most $c(U)$ are at odd positions.
Indeed each parity class is independent in $J_U$.
Two internal detached vertices on the path cannot
have comparable neighborhoods. If one neighborhood
contained the other, the larger would see both
path neighbors of the smaller, impossible on an
induced path. No fill is incident to a detached
vertex, and removing $X$ preserves every old
inclusion. Thus at most $e(U)+2$ detached sites
occur, allowing the two ends.

With $s$ visits to $W-U$ there are at most $s-1$
nonempty intervening passages through $F$ when
$s>0$. The markers have no neighbor in $F$.
Each such passage uses at most $h-3$ internal
vertices by the preceding argument. For $s=0$
the path needs no vertex outside $D$. Otherwise
the total is at most
\[
          s+(s-1)(h-3)\le (2b+2)(h-2).
\]

\end{proof}

Enumerating these sets and testing paths in their
union with $D-U$ gives an exact reduction of the
near-end case to bounded-width positive clauses.
Use one set per factor in a forbidden conjunction,
include the additional survival guards and delete
protected positions from each hit. An empty hit
rejects. The feasible purchases are unchanged.
The saturation argument of Lemma~\ref{ori:screenkernel}
gives a polynomial compression to bounded-rank Hitting
Set, by retaining the resulting bounded clauses and
their names.
For a distant terminal we have to find the part
of the path up to its first boundary contact.
That part may be arbitrarily long.

\subsection{Many boundary contacts from one site}
\label{te:maximum}
Return to the chordal bipartite case, so $h=4$.

\begin{lemma}[One contact per shore]\label{te:peak}
Suppose $A,D$ are anticomplete connected sets.
Consider the vertices outside them touching both.
Vertices of this collection on opposite shores
are adjacent. On either nonempty shore all its
members have a common neighbor in $A$ and a
common neighbor in $D$.
\end{lemma}
\begin{proof}
Let $Z$ be the indicated collection. If $Z$ is
empty there is nothing to prove. In the subgraph
on $A\cup D\cup Z$ the set $Z$ is a minimal
separator between any chosen $a\in A$ and $d\in D$.
Indeed restoring any one member joins the two
connected sides. Apply Lemma~\ref{orb:biclique}
to these two full components.
\end{proof}

Write $W_1,W_2$ for the two shores of $W$. For
a connected $A\subseteq F$ and either index $i$
some $v\in A$ satisfies
\begin{equation}\label{te:maximum-eq}
         N(v)\cap W_i=\bigcup_{u\in A}N(u)\cap W_i .
\end{equation}
Indeed the lemma gives a common neighbor when the
right hand side is nonempty. Thus a vertex maximizing
$|N(v)\cap W_i|$ works, with any fixed tie order.
The same two orders of $F$ work for every connected
set.

\paragraph{Reading all short contacts at once.}
Suppose $a$ is a held site in $F$. For a fixed
bound $\ell$ take the ball through distance
$\ell-1$ from $a$ on any specified allowed
interior together with $a$, after purchases.
It is connected. To test a route of length at
most $\ell$ from $a$ to every surviving member
of $W_i$, it suffices to read the one maximizer
in~\eqref{te:maximum-eq} on this ball. Order
all candidate paths of length at most $\ell-1$
by decreasing raw score of their last site,
with a zero-length path allowed. Use the first
surviving path. Its activation is the product of
the old survival tests of its members. For a
linear number of starts and fixed lengths
Corollary~\ref{val:first} gives menus of linear
total length. On the true winner flags one
sums the flags of entries whose last vertex
sees the queried boundary site, or those missing
it for the opposite answer. Both tests work
without spending an individual bit on every
boundary site. This argument also works with
private pendant leaves carrying no contacts
to $W$.
\subsection{Exchanging the approaches to the boundary}
\label{te:interior}

\begin{lemma}[No new approach]\label{te:move}
Fix a reference $X$ respecting protection and
of cost at most $k$. Allow
another $O(k+t+2)$ individual status observations.
At every fixed rate in $k+t+2$ we can offer linear
lists supporting a purchase $Y$ in $F$ of cost at
most $|X\cap F|$. It preserves the observed and
terminal statuses there. With $X\cap W$ still bought
it has the following properties for surviving ends.
\begin{enumerate}
\item A connection between two terminals inside
$F-Y$ implies their connection in $F-X$.
\item A path from a terminal to a site of $W-X$
with interior in $F-Y$ implies such a path through
$F-X$.
\end{enumerate}
The algorithm receives only the observation set
and the input graph with its protections, $D,T,k$.
In particular $X\cap W$ is unknown.
\end{lemma}
\begin{proof}
Apply the path construction of
Sections~\ref{raw:passage}--\ref{raw:end} to
the public ends $T\cup W$, with private ground
$F-T$. Keep the statuses on $T$, adding $T$
to the output. We stop at the path transfer
before the signed square calculation. We have
to remove three possible charges for $|W|$.
These arise in packing the stars, reserving
short paths and counting the regions where an
additional record is necessary.
The full graph, and hence every restriction
used here, is chordal bipartite. There is no
need for separate voltage types of two routes
from the same end through a given raw private
component. Such routes coincide modulo squares
by chord splitting. We require only existence
of the route.

\paragraph{Packing the stars.}
In Corollary~\ref{arms:pair} a disjoint
anticomplete family of active supports contributes
at most $k$ meeting a purchase. For paths between
two ends of $T$ use the same charge to a terminal
as there. Two members of $W$ cannot be nonadjacent
ends of an induced path of length at least three
through the private ground, by closing through
$D$. For a fixed $a\in T$ at most one intact
support can give such a path from $a$ to a
member of $W_i$, for each $i$.

Indeed, suppose there are two such paths.
Their interiors are disjoint and anticomplete.
Together with $a$ they form a connected set
missing $D$ and its neighborhood. By
Lemma~\ref{te:peak} the two boundary ends have
a common neighbor there, also when the ends
coincide. This cannot be $a$, since both paths
are induced. Hence one of the two boundary
ends touches both interiors. Join it to $a$
via each interior, retaining the original induced
path through its own interior and taking a shortest
path through the other. These paths give an induced
cycle of length at least five and hence at least
six, a contradiction. The packing bound is thus
$k+3t$. The private pendant convention of
Corollary~\ref{arms:pair} does not affect the
argument.

\paragraph{Short reservations and the count of regions.}
For every possible hub and every distant terminal
use Section~\ref{te:maximum} with the appropriate
private interiors for lengths through five.
For two counted ends use Theorem~\ref{arms:distance}.
This supplies all negative short tests in
Section~\ref{raw:types} except pairs entirely in
$W$, for which no reservation is needed here.
As before reserve hits of paths that would change
a required negative answer. A boundary site's
old survival is tested by~\eqref{ori:rootpoly}.
Only private positions can be charged at this step.
For these activated clauses use the subhitter
from Section~\ref{multi:defaults}. Include all further observations
in the set $L$ of Section~\ref{raw:regions}.

In Lemma~\ref{raw:triggers} the components meeting
a buyer and the triggers from $T$ retain their
old bounds. For a fixed held hub $f$ consider
an intact triggered component $I$ witnessed
by a boundary row $r$ adjacent to $f$ and
a site $w\in W_i$. Here a boundary row is a
\emph{private} row of the layout, distinct from
the sites in $W$. The witness has no old route
from $f$ to $w$ through four edges. There cannot
be two such components $I_1,I_2$ for the same
$f,i$. In fact use Lemma~\ref{te:peak} on
$\{f,r_1,r_2\}\cup I_1\cup I_2$. It is connected,
anticomplete to $D$, and both witnesses $w_1,w_2$
miss $f,r_1,r_2$ by the short tests. Consequently
some $w$ among them touches both components.

If a row adjacent to $f$ among $r_1,r_2$ touches
both, take two shortest paths from that row to
$w$ through the two components. Each has length
at least four. Otherwise the rows are distinct
and neither has a cross contact. Join $f$ to $w$
via each corresponding row and component by a
shortest path on those sites. These paths have
length at least five and $f$ misses the interiors
beyond the two rows. In either case the interiors
are anticomplete, since the two rows are on one
shore and $I_1,I_2$ are anticomplete. This
contradicts chordal bipartiteness. Write $\mathcal H$ for the set of hubs. Thus
the number of indexed components needed at this
step is at most
\[
             k+t+|\mathcal H|+2|\mathcal H| .
\]
The first three terms are the former bound for
$T$ alone, and the last term counts one extra
component per hub and shore.

\paragraph{Which parts of the price proof remain unchanged.}
Use the two shores of the held contacts in
Section~\ref{raw:profile}. The nesting argument
uses absence of a long induced passage between
nonadjacent public ends in a raw interior component.
That condition was obtained above for all the
needed pairs, including those entirely in $W$.
For opposite shores touching the same interior
component the ends must be adjacent. All first
maximizations there choose a record per indexed
region or hub, with ordinary activations for
survival of its boundedly many public names.
The two profile thresholds at an entrance cost
one scalar per shore, independent of the number
of names tested against them. Consequently
Section~\ref{raw:end} and Lemma~\ref{arms:price}
still apply at linear scale.

A new passage with private interior between
public ends, at least one in $T$, can now be
transferred to the old graph. At each layout
boundary row insert a visit to its incident held
hub and back. Sections~\ref{raw:profile}
and~\ref{raw:end} supply the old paths from
each hub to the prescribed public contact, and
between successive hubs. With no such visit
the passage gives a direct edge or a length-two
connection by Corollary~\ref{arms:pair}, kept
by the short reservation. Splitting a longer
route at intervening terminals proves the two
assertions. The price is compared on $F-T$ only,
to which the unchanged purchases in $T$ are added.
\end{proof}
\subsection{Postponing the cost of boundary passages}
\label{te:postpone}

\begin{proof}[Proof of Theorem~\ref{te:main} at unit prices]
Fix a feasible reference $X$. For each shore
$W_i$ build a rooted forest on $F$. In each raw
component choose the first maximum
in~\eqref{te:maximum-eq} as its root. Remove the
root and recurse on the components left. In
each forest follow the path from the root to
each terminal, retaining its initial segment of
purchases up to, but excluding, the first survivor.
Also retain all bought terminals.

\paragraph{Offering the prefixes.}
The union of the specified purchases has size at
most $k$. To offer it without knowing $X$, prune
away the parts with no terminal descendant.
Split the remaining forest at terminals and branch
vertices into $O(t+1)$ disjoint chains, allowing
singletons. Each chain meets the required union
for that forest in an initial segment, before
adding the separate terminal purchases. Fix a
large integer $B$. Specify the number of full
blocks of length $B$ in the segment on each
chain, and include those blocks and at most
one more. The sum of the numbers specified on
both forests is at most $2k/B$. The weak
composition bound gives logarithm
$O((k+t+1)\log(B+2)/B+\log(k+t+2))$
for the number of choices. The size offered
is $O(k+B(t+1))$.

Take $P$ to include these offers, $T$ and an
offer of an old minimal subhitter for the
original positive clauses. Write
\[
    Q=X\cap P\cap F,\qquad
    K=\bigcup\{V(C):C\in\operatorname{cc}(H[F-Q]),
                                 \ V(C)\cap T\ne\emptyset\}.
\]
Since $T\subseteq P$, every terminal in $K$
survives $X$. Each such component $C$
has the following property. For each $W_i$
touching $C$, some site of $F-X$ sees \emph{all}
members of $W_i$ touching $C$.
Indeed take a surviving terminal there and in
the forest for $W_i$ go to the first surviving
ancestor on the path from the root, allowing
the terminal itself. All preceding ancestors
are in $Q$. Hence $C$ lies in the recursive
component at that ancestor, where the ancestor
was chosen as maximum. It need not belong to
$C$ after the other forest's purchases have
been included. Its survival in $F-X$ suffices.

\paragraph{Two different references.}
Put
\[
           R=(X\cap F)-(Q\cup K),\qquad X^0=X-R.
\]
Restoring $R$ cannot add a connection in $F$
between terminals, nor a passage from a terminal
to its first boundary site with interior in $F$.
Such a passage stays in a terminal component of
$F-Q$ up to the boundary. Use $X^0$ in
Lemma~\ref{te:move} observing $P\cap F$. This
gives an offer $L$ supporting $Y\supseteq Q$,
where $|Y|\le |X^0\cap F|$. Keep the old choices
in $W$ during this comparison.

We claim that
\begin{equation}\label{te:three}
                      Y\cup R\cup(X\cap W)
\end{equation}
preserves every old negative answer, even without
condition~\eqref{te:bound}. Replace the end
passages and any wholly interior path by old
ones as just proved. Split the rest at visits
to $D\cup W$. For a private passage between
members of $W$ use a direct edge or one common
private neighbor as in Section~\ref{te:near}.
If this neighbor is outside $K$, it survived
$X$ since $Q$ and $R$ are paid. Inside $K$
its two boundary ends are on one shore, and
the preceding maximum property supplies an old
surviving common neighbor. All these replacements
avoid the temporary exclusion in their interiors.
The boundary and $D$ sites of the path are
unchanged. This proves the claim. The price
in~\eqref{te:three} is at most $|X|$, but so
far only $Y$ is on a known offer.

\paragraph{Locating the postponed purchases.}
It remains to locate a subset of $R\cup(X\cap W)$
that suffices together with $Y$. The construction
of the next list has $L$ but need not know $Y$,
$R$ or $K$.

For the intermediate solution $Y$ use the lookup
in the proof of Theorem~\ref{chain:main} on $F$
with $L$ as the only eligible sites. This gives
bounded positive witnesses of any connection
inside $F-Y$ on linearly many control bits. For
a terminal's approach to a boundary site take
the union over its actual neighbors in $F$.
The boundary site itself must also be present.

Expand a positive event either as a wholly
interior connection or by two approaches and
a middle witness of Lemma~\ref{te:short}. An
endpoint already in $D\cup W$ needs no approach.
Include the first and last boundary sites and
every additional physical survival condition.
Use only witnesses avoiding the corresponding
temporary exclusion. For a tuple of~\eqref{te:request} combine one
expansion per event. Let $M_j$ be all the sites
outside $D$ used in the middle witness for event
$j$, including its boundary ends. Use $M_j=\emptyset$
for a wholly interior path. The required hit is
\[
                         A\cup\bigcup_{j=1}^q M_j .
\]
Activate it
when the approaches and wholly interior paths
hold and all proposed middle sites in $F$ are
present under $Y$. Remove protected sites from
the hit. Use the survival controls on $L$
and the bounded positive witnesses above.
Keep the reserved purchases of $X$ on $P\cap W$
as additional requirements.

The set $R\cup(X\cap W)$ hits every active
clause. Indeed, reimposing $R$ cannot destroy
a positive approach through $F-Y$ or a wholly
interior terminal path there, since $Q\subseteq Y$.
Every such path lies in $K$. If the clause were
missed, the entire conjunction would hold
under~\eqref{te:three}, contradicting the claim.
Apply the activated-row construction of
Section~\ref{multi:defaults} to put a minimal
subhitter on a linear list. Add just its purchases
to $Y$. No new positive approach can be created
by these additional purchases. Every putative
violation would therefore have an active expansion
whose hit was missed. The price is at most
$|Y|+|R|+|X\cap W|\le |X|$. The initial
reservations retain all original positive clauses.

For the final test repeat the same lookup with
the actual offer in $F$. Test the actual survival
bits on both shores. Each forbidden expansion
uses boundedly many answers, each a function
of boundedly many bits on that branch. Forbid
its true tuples by bounded-width clauses and
include one cardinality counter for the original
names. The number of possible witnesses uses
only the fixed bound $b$ and the input arities
in its polynomial exponent. Constants from the
successive rates affect only menu sizes and
Boolean widths. Use fixed-width decision SAT
as supplied by Theorem~\ref{hyp:sat}, then
interleave the rates and fix bits for recovery.
\end{proof}

\begin{proof}[Positive integer prices in Theorem~\ref{te:main}]
Choose a large constant $B$. For terminals in
$T$ of price above $B$, decide which are bought
as in Section~\ref{wp:heavy}. Prepay these sites
and remove them, dropping every request with an
event thereby made false. Fix the other heavy
terminals as protected. This restriction in $F$
cannot increase either parameter in~\eqref{te:bound}.

Represent each remaining buyer of price $p\le k$
by $p$ independent twins, with joins between the
groups of adjacent sites. Keep one representative
per protected or unaffordable site. There are now
at most $Bt$ distant terminal copies. The graph
remains chordal bipartite, since an induced cycle
of length at least six cannot use two false twins.
A temporary exclusion removes all copies of each
excluded site. In $J_U$ copies of one attached
site form a clique since they touch a common
component of $D-U$. For a detached site the
open neighborhood is just the union of the
corresponding copy sets. Thus neither independence
nor inclusion width increases.

Expand each forbidden conjunction over all choices
of a representative for each named end and each
extra survival guard, respecting equality of
repeated names. Translate positive clauses as in
Theorem~\ref{wp:main}. The expansion uses boundedly
many names per tuple even when $U$ is large.
All copies of one group have the same availability
under the temporary exclusions. If some copies
remain after permanent purchases, any one surviving
representative can be used for each required
passage. Projection of a path gives a walk and
every original path lifts on surviving representatives.
This also handles equal ends. A tuple is therefore
violated in the projected instance exactly when
some expansion is violated. Charges for partly
bought groups can be undone.

Apply the unit-price algorithm and take the original
names of its offered sites, together with the prepaid
purchases. Verification works on the
actual copy lists before projection. An old
optimum expands to whole groups and projection
cannot increase price, so the best feasible list
has exactly the old optimum value. The copy count contributes only
a polynomial in $k+1$ to the work. Choose the rate
for the unit call after $B$ is fixed. Use binary
search for the minimum affordable price.
\end{proof}

\closingpiece{388pt}

\subsection{Why both terms count}\label{te:hard}

\begin{proposition}[Hardness at two terminals]\label{te:barrier}
With either term of~\eqref{te:bound} unrestricted
and the other at most one, the problem includes
Hitting Set at the same budget. In particular it is
$\mathsf{W[2]}$-hard in $k$. Two protected
distant terminals and only pairwise disconnection
requests suffice.
\end{proposition}
\begin{proof}
For a universe $[n]$, $n\ge1$, take protected
columns $p_0,\ldots,p_n,d$. Between consecutive
columns $p_{i-1},p_i$ put two rows $x_i,y_i$
seeing both. Only $x_i$ is buyable. Join $d$
to every row. The terminals are $p_0,p_n$.

First make $D$ consist of $d$ and one new
pendant row at $d$. For the second construction
use instead, for each $i$, a new protected column
$h_i$ seeing $x_i,y_i$ and a new protected row
$z_i$ seeing $h_i,d$. Put $d$ and all $h_i,z_i$
in $D$. In both graphs $W$ consists of the
$x_i,y_i$. No induced cycle of length at least
six uses $d$, which sees every row. Without $d$
the pieces meet at separating columns and each
is a complete bipartite graph with two rows,
apart from possible leaves and isolated vertices.
Thus both graphs are chordal bipartite.

For each set $S$ require disconnection of the
same two terminals under the exclusion
\[
                      U_S=\{d\}\cup\{y_i:i\in S\}.
\]
Passage at $i$ is possible precisely when at
least one of $x_i,y_i$ remains. Hence the
terminals are disconnected exactly when some
$x_i$ with $i\in S$ was bought. This also
handles an empty $S$. In the first graph one
protected component remains and every available
boundary site is detached. Hence $c(U_S)=0$,
whereas the $x_i$ have pairwise incomparable
neighborhoods, so $e(U_S)\ge n$. In the second
graph each $h_i,z_i$ forms its own remaining
component. Now $e(U_S)=0$ and the $x_i$ are
independent in $J_{U_S}$, so $c(U_S)\ge n$.
The feasible purchases are exactly the hitting
sets in both constructions.
\end{proof}
\clearpage
\unit{blockmenu}{A choice of group constraint in each block}
\section{A different constraint in each block}\label{bl:setup}

An odd cycle disjoint from a prescribed set of vertices
is harmless in \prob{Subset Odd Cycle Transversal}. What
can such a cycle touch? It can share a cut vertex with
a marked cycle, but it cannot belong to a block containing
a surviving mark. In the first case each block is free
to make its own choice. In the second, even the edges
far from the mark must respect a bipartition. We study
this distinction with a finite list of choices in place
of the two choices \emph{bipartite} and \emph{unmarked}.

This affects what an exchange must preserve. When an interior
path is restored it may put edges from several former blocks
in a single block. A separate certificate in each old block
does not guarantee a common choice in the new one. We first
specify what these certificates must report to one another.

Use undirected loopless graphs. We allow parallel
edges, with two such edges forming a cycle. Each edge
has its own data. A \emph{block} is a maximal
biconnected subgraph, including a pair of endpoints
with parallel edges, or a bridge with its ends.
A simple path does not repeat a vertex. We distinguish
parallel edges when specifying a path.

Fix $q\ge 1$ and finite groups $\Gamma_i$ for $i\in[q]$.
We need no commutativity. Each edge $uv$ has a list
$L_{uv}\subseteq[q]$ of types, and for each listed $i$
a gain $g_i(u,v)\in\Gamma_i$
with $g_i(v,u)=g_i(u,v)^{-1}$. A subgraph \emph{admits}
$i$ if it is listed everywhere on the subgraph and there
is a potential $z_i:V\to\Gamma_i$ on its vertices satisfying
\[
              z_i(v)=z_i(u)g_i(u,v)
\]
on every edge. Equivalently, all edges allow $i$ and every
cycle has product one in its traversal order. Indeed,
having fixed one value per component, propagate on a tree
and check the fundamental cycles. All choices on a component
differ by a common left multiplication.

A graph \emph{passes} if each of its blocks admits some
one type. Isolates are free.
This property is hereditary since each subgraph block
with edges lies in a single original block. Consider
three internally disjoint paths between the same two
ends, with no further edges. Give the three paths constant lists $\{1,2\},\{1,3\},\{2,3\}$, with
trivial groups. Each cycle admits a type, yet the only
nontrivial block fails. Thus a test of individual cycles
would already give the wrong problem for three types.

\begin{theorem}[A fixed menu of block rules]\label{bl:main}
Given the edge data on an arbitrary graph, ask for at
most $k$ vertices whose deletion makes the graph pass.
All vertices are deletable. For every fixed menu of
finite groups the following assertions hold.
\begin{enumerate}
\item Search takes one-sided randomized $\rateK$ time.
A set returned is always checked.
\item There is a randomized polynomial kernel in $k$.
A no-instance always reduces to a no-instance.
\item There is a deterministic polynomial-time
$O_q(\log(k+2)\log\log(k+4))$-approximation at
budget $k$, allowing a correct report that more
than $k$ purchases are necessary.
\end{enumerate}
In the first two assertions success probability on
a positive instance is at least $2/3$.
\end{theorem}

\begin{corollary}[Nonidentity cycles meeting a mark]\label{bl:marked}
For \prob{Subset Odd Cycle Transversal} and \prob{Subset Group
Feedback Vertex Set} over a fixed finite group we have deterministic
$\rateK$ search and deterministic polynomial kernels. The kernels
keep or lower the budget and admit solution lifting. A target cycle
has odd length, respectively nonidentity product, and contains a
marked vertex or edge. The number of marks is unrestricted.
\end{corollary}

\begin{proof}
Use the given gains in one type, and a trivial second
type forbidden on marked edges and on edges
incident to marked vertices. This is the
block characterization of Marx, Misra, Neuen and
Tale~\cite[Lemma~3.6]{block:MMNT}. To see it, suppose a
block with a surviving mark contains a cycle of nonidentity
product. If the mark misses that cycle, take two internally
disjoint arms from the mark to different cycle vertices,
meeting the cycle only at their ends. For a marked
edge $e$ off the cycle, subdivide $e$ at a new mark,
factoring its gain as the original gain followed by
the identity. The new block is still biconnected and
a cycle through the new mark uses the whole subdivision. The two arcs between
these ends have different products in the same direction.
At least one closes with the arms to a nonidentity cycle.
Conversely a nonidentity cycle meeting a mark prevents
either type on its block. The nonzero gain on every edge
in the group of order two gives the odd-cycle case.
This encoding preserves each deletion set. For search apply
Theorem~\ref{md:thm:main}. For the kernel apply
Theorem~\ref{dk:th:main}, which uses just the block equivalence
proved here and returns to the given marked problem.
\end{proof}

Singleton lists in two trivial groups give the problem of
hitting all cycles with both colors. Corollary~\ref{bl:forced} proves this case independently
of the general choice of lists. It is used as a subroutine
in Lemma~\ref{bl:round}. We first
work with nonempty lists. To eliminate an empty list on
$uv$, replace the edge by $k+2$ internally disjoint
two-edge paths. Force the first and second edges into two
different new trivial types, used only for these replacements.
If both ends survive, two paths survive and form a mixed
cycle. If either end is bought, the remainder attaches by
leaves. Use the same two new types for all replacements,
capping $k$ at the input order first. This invokes the
nonempty-list theorem with a fixed larger menu only after
its proof is complete.

\paragraph{Plan of the proof.}
A block can admit several types before it meets the
rest of the graph. An optimum may need to use a type
that works only on a proper subgraph of that block.
The two scales of the construction differ in how
they locate the edges at which this happens.

\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}Z{.23\linewidth}Z{.32\linewidth}Z{.38\linewidth}@{}}
\toprule
Task & Search & Polynomial kernel\\
\midrule
Initial set leaving a passing graph &
Insert one more vertex, using at most $k+1$ sites &
Cut between two parts of a cycle
(Theorem~\ref{bl:approx})\\
Find the local pieces &
\multicolumn{2}{l}{Select subtrees in the block forest
(Lemma~\ref{bl:localize}).}\\
Identify a type change &
\multicolumn{2}{l}{Test ranks in a common network
(Lemma~\ref{bl:recognize}).}\\
Make the common list larger &
Use smaller menus and mixed cycles
(Lemma~\ref{bl:round}) &
Use a fractional packing or a small deletion
(Lemma~\ref{bl:polyround})\\
Final domain of $p$ positions &
Deterministic $2^{o(p)}$ verification &
A polynomial record for every purchase on the domain\\
\bottomrule
\end{tabular}
\end{center}

The last row is proved first. We give both proofs
of domain reduction after the common rank argument.
The approximation and the kernel need no accelerated
numerical subroutine. The table describes the general menu.
For the two marked problems, Section~\ref{dk:sec:result}
gives deterministic selection in both rows involving type
changes. For search we first kernelize, then move the sites
where the two types meet (\S\ref{md:sec:switch}).

\section{The forest of type components}\label{bl:forest}

Choose a listed type for each edge of $H$. Let $H_i$
be the spanning subgraph of type $i$. For the edges of $H_i$ the only admissible potentials
are those satisfying the equations for $i$. Values at
vertices isolated in $H_i$ are free.
A \emph{name} at type $i$ is a connected component
of $H_i$, including singleton components. Join each
site to its $q$ names in an incidence graph $F$.
Throughout this proof $c(J)$ counts the components
of $J$, including isolated vertices. The names of
different types are distinct even if their vertex
sets coincide. An assignment of listed types which
is constant on each block, together with consistent
potentials for those types, will be called a
\emph{certificate}.

\begin{lemma}[A forest certificate]\label{bl:count}
The choice is constant on every block precisely when
$F$ is a forest, or equivalently when
\[
          \sum_i c(H_i)=(q-1)|V(H)|+c(H).
\]
With the potential equations this is an exact certificate
for passing.
\end{lemma}
\begin{proof}
Write $\mu(J)=|E(J)|-|V(J)|+c(J)$ for cycle
rank. Every original edge joins two sites with a
common name, and every such pair is connected in
the original graph. Thus $c(F)=c(H)$. There are
$q|V(H)|$ incidences, so
\[
   \mu(F)=(q-1)|V(H)|+c(H)-\sum_i c(H_i)
                         =\mu(H)-\sum_i\mu(H_i).
\] If every cycle has a single
type this difference vanishes, by disjointness of edge
sets. A cycle with a change of type gives a nonempty closed
trail in $F$, by going through the name of each maximal
run between successive changes. The change sites are
distinct. Finally, any two different edges in a nontrivial
block lie on a common cycle. If types are chosen by block,
potentials can be aligned at cut vertices by common left
multiplications along the block forest.
\end{proof}

For example, with two types, contracting the two
incidences through each site to a single edge
leaves a bipartite forest on the two sets of names.
A pair of sites sharing both names would give
parallel edges in that forest.

In general two distinct sites of a passing certificate
share at most one name. Whenever they
share one, say at $i$, we may add a link of that type with
gain $z_i(u)^{-1}z_i(v)$, even in parallel, without changing
the certificate. Hence every simple path between them uses
$i$ throughout and has the same product. We call the added
links \emph{virtual links}. We may keep all such links on
a specified boundary. Later deletions can discard sites
of the boundary without losing the relations between those
retained. Only relative potentials have to persist.

For fixed $i$ we will also use the forest obtained by
contracting everything except the incidences with $i$-names.
Every site now represents one edge between its $i$-name
and its component of types other than $i$. The latter
component need not have one type. Removing a site may
split a contracted node. Thus separation after simply
dropping that edge implies separation in the actual forest,
which is the direction we will use.

\closingpiece{292pt}
\begin{lemma}[Testing a path requirement]\label{bl:path}
In polynomial time one can test whether every simple
path between specified ends in a connected graph permits
$i$ throughout and has prescribed product $h$.
\end{lemma}
\begin{proof}
Here and below the block forest has one node for
each vertex, one for each block, and an incidence for
each membership. For equal ends use only the empty path. Otherwise follow
the block route between the ends. In each block on it
every edge can occur on a path between the entry and
exit. This follows by adding a temporary edge between
them and taking a common cycle, with bridges immediate.
If all edges allow $i$ but a cycle is unbalanced, take
disjoint arms from entry and exit to distinct vertices
of the cycle, allowing arms of length zero. They exist
by two-connectivity. Substituting the two arcs gives
different ordered products, even after extending the path
through the other blocks. It therefore suffices to test
admission on each route block and compare the product
on any one path with $h$.
\end{proof}

\section{Restoring a connected part}\label{bl:raw}

Let a connected passing graph $C$ meet an already
certified exterior only by edges, called contacts,
to exterior vertices called owners. Discard contacts
to absent owners. Consider the following \emph{restoration
test}.
\begin{enumerate}
\item With any one live owner and its contacts, $C$ must pass.
\item Distinct live owners with contacts must share a name,
say at $i$. Every path between them with interior in $C$
must allow $i$ with product $z_i(x)^{-1}z_i(y)$.
\end{enumerate}
In the second test use all pairs of contacts, and apply
Lemma~\ref{bl:path} inside $C$ after removing the first
and last factors from the required product.

\begin{lemma}[Extending a fixed exterior certificate]\label{bl:restore}
If the restoration test passes, we can insert $C$ preserving
the exterior certificate, including the exterior names and
their relative potentials. If all live owners incident with
$C$ lie in one connected component of the certified exterior,
the test is also necessary for such an extension.
\end{lemma}
\begin{proof}
For necessity, keep the given exterior edge types. For distinct
owners $x,y$, close any $x,y$ path through $C$ by a simple
exterior path. The resulting cycle must use one type $i$.
Its exterior path therefore puts $x,y$ in the same $i$-name.
Balance fixes the product along the interior path from $x$ to $y$
to be $z_i(x)^{-1}z_i(y)$. Restriction to $C$ and a single
owner gives the other test.

For sufficiency, zero or one neighbor allows direct
attachment. With at least two neighbors, their stars
in $F$ are pairwise intersecting subtrees. They have a
common node, by the Helly property for subtrees, necessarily
a name of one type $i$. In the block tree of $C$ take
the minimal subtree spanning the interior contact sites.
Each block node on this subtree lies on a route between
contacts of different owners. Indeed a separation of the
contacts into two nonempty sides always admits such
a pair when there are at least two owners in total.
All these blocks admit $i$ by Lemma~\ref{bl:path}.
Use their full vertex sets. Propagate one labeling there,
or start at the sole contact site if the tree is trivial.
The multiple needed to fit each contact is the same
for two different owners by the product test, and for
two contacts of one owner by comparison with another
owner. Thus the whole attachment fits into the old
$i$-name. Remaining blocks hang at single vertices.
\end{proof}

\paragraph{Why the certificate is fixed.}
Take trivial groups and a single exterior edge permitting
types $1,2$, already assigned type $1$. Add a two-edge
path between its ends allowing only type $2$. The triangle
passes if we can reassign the exterior edge. It does not
extend the specified certificate.

For later use, failure is a disjunction of nonvanishing
tests of bounded degree in $O(|A|)$ scalar variables
for an owner set $A$. Give each owner a live bit,
a distinct numerical code for each different name in
each type, and one-hot indicators of its potentials.
The failure to share any name uses the product of the
$q$ differences of codes. For a wrong path at type $i$
use instead the product over $j\ne i$, multiplied by the
indicator of the offending potential pair. Multiply by
the live bits in both cases. In the second case, if
the owners also differ at $i$ then the first failure
already holds. The one-owner test uses just a live bit
and a public recognition test. These tests detect failure
at a given hidden certificate. They do not prescribe
variables for the vertices of $C$.
\section{Verifying a prescribed domain}\label{bl:domain}

\begin{theorem}[Purchases on a specified set]\label{bl:verify}
Given $P$ of size $p$ we have the following two
deterministic constructions.
\begin{enumerate}
\item In time $2^{o(p)}N^{O(1)}$ find a deletion of
size at most $k$ contained in $P$ making the graph
pass, or report that none exists.
\item In polynomial time construct a circuit $C(x,w)$
of size $(p+1)^{O(1)}$ for which, for every
$X\subseteq P$,
\[
             G-X\text{ passes}\quad\Longleftrightarrow\quad
                \exists w\quad C(\mathbf 1_X,w)=1 .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
A star of $n$ protected edges can meet one possible
buyer. Even there a type per edge would cost too much.
Our sparse graph will record the choices needed to
connect the surviving members of $P$. The other edges
will only ask for positive comparisons of names.

\paragraph{A small set of contacts.}
Require $G-P$ to pass. On $P$ form the simple torso
by retaining all original edges and making the
neighborhood of each component $C$ of $G-P$ a clique.
For each torso edge fix one realization, either the
original edge or two contacts with the same $C$.
The following edge selection is needed only for
the time bound. For the circuit use every torso edge.
Fix an edge order. For $W\subseteq P$ let $K(W)$ be
the greedy spanning forest on the induced torso on $W$.

The family of edge sets $J\subseteq K(V(J))$ is
downward closed. A selected edge stays selected when
we discard sites other than its ends, since no earlier
path between them is created. In particular the family
contains every $K(W)$. Through size $j$ it has at most
\[
        \sum_{s\le 2j}\binom ps 2^s
           \le (C_0p/j)^{2j}\qquad(1\le j\le p)
\]
members, enumerable by support and subset of the greedy
forest. By Lemma~\ref{lc:containers} with $j=\lceil\delta p\rceil$
we can offer $O_\delta(p)$ torso edges at any fixed
positive rate in $p$, choosing $\delta$ small. Handle
$p=0$ directly.

Keep the offered realizations, calling all their
edges from $P$ to protected sites \emph{distinguished
contacts}. The base contains $G-P$, the sites of $P$
surviving the chosen purchases and the surviving edges
of the realizations. Each distinguished contact is
included whenever its own end in $P$ is present,
even if the other contact of the same realization
has lost its end. If $W$ is the
surviving set in a solution, some offer realizes $K(W)$.
On this offer the base connects every pair of $W$ connected
in the solution. In particular every omitted live direct
edge within $P$ must fit an existing type component.
Require for it a disjunction over allowed $i$ of
\[
 \text{same $i$-name}\quad\text{and}\quad
 z_i(y)=z_i(x)g_i(x,y).
\]
These requirements suffice simultaneously by
Lemma~\ref{bl:count}. Necessity uses the covering offer. On it
the ends already have a base path, so in any
certificate of the full graph that path together
with the omitted edge must have the edge's type
and identity product.

\paragraph{Shortening the protected trees.}
Replace each block of a protected component $C$ by
a star on its members with new center $B$. Each admitted
type $i$ is a choice for the whole star. The gain outward
on its arm to $v$ is a fixed labeling $\beta_i(v)$ of
that block. This has exactly the same effect in every
exterior. Each type connects the same old sites, and
the center is isolated in the other $q-1$ types.
Thus the count in Lemma~\ref{bl:count} is preserved,
and the center potential gives the common left multiplier.
The result is a tree on the sites and block nodes of $C$.

When there is a distinguished contact, form the minimal
subtree containing all their protected ends, including
ends of contacts that may later disappear. Keep those
ends and the branching nodes of this subtree as junctions.
At every junction block also keep all its neighbors in
the subtree as junctions. The number kept is linear in
the number of distinguished contacts, by summing the
degrees at the original branch nodes. Use explicit
arms with one common type at each junction block.
Every remaining segment between junctions has original
sites as its ends $a,b$. The sequence of its internal block nodes gives
lists of allowed types. A word chooses one from
each list, in order from $a$ to $b$. There are two possibilities.
\begin{itemize}
\item For a constant word use one edge of that type with
the ordered product from $a$ to $b$.
\item For a mixed word specify the first and last types
and require a permitted mixed word with these ends.
Represent it by a path of two edges of those types
when they differ. If equal, use three edges with an
arbitrary different middle type. Use identity gains
on the dummy path.
\end{itemize}
Testing a word, including prescribed prefixes and
suffixes, takes a scan of the allowed sets, recording
the first type and whether a change has occurred.
No mixed case is possible for $q=1$.

In a passing base, a mixed path consists entirely of
bridges. Its internal sites have no exit in the shortened
base, and another route between its ends would close
a mixed cycle. The same holds for the unshortened
segment after ignoring pendant trees. Removing all
mixed paths leaves parts related by a forest. In either
direction of the replacement, propagate along this
forest, translating potentials by left multiplication
in each part as needed. No pure path between retained
sites can cross a mixed path. Hence all the required
within-type comparisons on those sites are preserved.

\paragraph{Omitted contacts.}
Compute one flag for each represented $C$ saying whether
it still has a distinguished contact. If none survives
(or none was distinguished), discard its isolated
representation at expansion. Apply the restoration
test of Section~\ref{bl:raw} to $C$ with all its live
contacts. It is necessary on the covering offer because
the live neighbors are connected outside $C$.

Otherwise, for an omitted live contact $xv$ with $v\in C$,
let $w$ be the first node of the retained subtree
reached from $v$. The \emph{stem} consists of $xv$ and
the tree path from $v$ to $w$. An option prescribes
a single type $i$ on the stem, respecting the lists,
including the common mode at any block used. It requires
$x$ to share an $i$-name with a reference $r$ in the
short base, with product $z_i(x)^{-1}z_i(r)$ along the
following route.
\begin{enumerate}
\item For a junction $w$, take $r=w$ and respect its
mode if it is a block.
\item Inside a constant segment, continue to $r=a$
in the type of the segment.
\item Inside a mixed segment, continue either to $a$
in the first type or to $b$ in the last type. Require
the corresponding prefix or suffix to be constant
through $w$, including its mode when $w$ is a block.
\end{enumerate}
For example, on the path through block centers from
$a$ to $b$, a block entered at $u$ and left at $v$
contributes $\beta_i(u)^{-1}\beta_i(v)$. At a
junction center the last factor entering from $u$
is just $\beta_i(u)^{-1}$. Multiply in traversal
order. These products and the admissibility of each
required prefix and suffix can be tabulated before
the search.
For a constant segment, continuation to $a$ is valid
even if the base path approached $w$ from $b$.

At most one option passes. At a junction two distinct
sites share at most one name. The junction block
mode, if relevant, is a field of the base. In a mixed segment $x$
is external to the bridge path and can reach at most
one end without crossing it. Require an option for
each live contact. For each pair require simultaneous
options agreeing at all shared off-subtree blocks and
jointly feasible in every affected word. Check single
requirements as well. Pair tests suffice because the
options are unique and in each word the longest required
prefix and longest required suffix imply all the others.

\closingpiece{355pt}
For necessity on the covering offer, the stem closes
with a base path from $w$ to $x$ since $C$ has a live
distinguished contact. That cycle has one type and
product one. Its path out of an internal segment
uses one of the prescribed ends. For sufficiency,
expand the words and restore the pendant trees, choosing
their required modes and any admitted mode elsewhere.
Propagate from each attachment. In the resulting tree
the path from $v$ to its reference is pure in the specified
type. The verified reference equation puts $x,v$ in
one such component with the correct product. Insert
all these edges at once. This also handles stems which
share a long path.

\closingpiece{250pt}
\paragraph{Cost.}
We use one graph for each type and one for their union
on a common set of $O_\delta(p)$ sites. Unused dummy
sites and purchased sites can be left as isolates in
all graphs. There are $O_\delta(p)$ potential edges
in total. The number of live distinguished contacts
need only be tested for positivity, using a linear
size circuit over all components. Types, potentials
and edge flags have constant cost per represented
item. The budget and Lemma~\ref{bl:count} use linear
size addition and comparison circuits. Every remaining
test is a bounded disjunction of options of bounded
size. On expanding into clauses, every comparison of
names is \emph{positive}. Even an incompatible pair of
options is handled by listing the compatible pairs.
Corollary~\ref{num:sparse} therefore applies. Recover
the live set by the same test with pinned bits.
Take arbitrarily small rates for the first assertion.

\step{A circuit for all purchases}
With one realization for \emph{every} torso edge
the covering condition holds for every surviving
$W$. There are at most $\binom p2$ realizations.
Use the same construction with $O((p+1)^2)$ junctions,
segments, represented components and edges. Components
without any distinguished contact have constant flag
zero and use only the restoration test. Check connectivity
in each of the $q+1$ represented graphs by Boolean
reachability, including on unused isolated sites.
The stored modes, values of the fixed finite groups
and all partition comparisons now use polynomially
many Boolean signals in $p+1$.

There can still be many omitted contacts. For each
contact and each pair of contacts tabulate its test
on the indicated signals. A test mentions only a
bounded number of references, segment choices,
connection bits, potential values and flags. Even
for a long stem its internal data have already been
evaluated, including the check of simultaneous
prefixes and suffixes for a pair. In a discarded
component the one- and two-owner tests have the
same arity bound. Store each distinct tuple and
truth table only once. There are polynomially many
such tables for a fixed menu. Rename all positions
consecutively. Use the $p$ purchase bits as inputs
and all mode and potential guesses as witnesses.
The two directions just proved hold separately at
each $X$. This proves the circuit assertion.
\end{proof}

\section{Finding a cheap failing block}\label{bl:witness}

A \emph{failing block subgraph} is a subgraph which
is a single block as a graph in its own right and
admits no type. It need not be a maximal block of
the input. Its weight is the sum of the weights of
its distinct vertices.

\begin{lemma}[Cycles through a common edge]\label{bl:weighted}
For $q$ types and positive integer vertex weights one
can recognize a passing graph or find in polynomial
time a failing block subgraph of weight at most $2q$
times minimum. With nonempty lists the witness can
be taken biconnected.
\end{lemma}
\begin{proof}
Fix a root edge $e$. For every other edge $f$ find
a lightest cycle through $e$ and $f$ if one exists.
For adjacent edges delete the common end and take
a shortest path between the remaining ends, charging
also the common end. For disjoint edges remove both
and use a two-unit minimum cost flow from the first
pair of ends to the second, splitting vertices at unit
capacity and charging their weights there. Either
pairing works. A parallel pair gives a two-cycle.

Sweep these cycles in order of weight, testing their
union. Every nonempty union is biconnected since all
cycles share $e$. For a minimum failing block of weight
$W$ and $e$ in that block, all its edges are covered
at threshold $W$ by the common-cycle property. The
union therefore fails by then.

At the first failure take, for each type, one cycle
with a forbidden edge or inconsistent gains if one
exists. Otherwise all the cycles admit this type.
Normalize their labelings at the same end of $e$.
Two must disagree on a common vertex, since agreement
would give one labeling of the union. Keep these two.
The union of the at most $2q$ retained cycles still
fails and is biconnected. Take the cheapest answer
over root edges. For an empty list always consider
its edge alone as a further candidate, even when
it is on a cycle.
\end{proof}

\begin{lemma}[Packing or fractional cover]\label{bl:fraction}
For any positive polynomially bounded integer $b$
there is a deterministic polynomial-time algorithm
with the following two possible outputs.
\begin{enumerate}
\item An explicit collection of failing block subgraphs
with nonnegative weights of total at least $b$ and
total weight at any vertex at most one.
\item Nonnegative rational lengths $x_v$, of sum at most
$8qb$, such that every failing block subgraph has total
length at least one.
\end{enumerate}
\end{lemma}
\begin{proof}
Start with weights one on the $n$ vertices. Recognition
handles the case of a passing graph with lengths zero.
Write $W$ for total weight. If the witness of
Lemma~\ref{bl:weighted} has weight at least $W/(4b)$,
every witness weighs at least $W/(8qb)$. Take
$x_v=8qb\,w_v/W$. Otherwise record the witness and
double the weights of its vertices. Stop when some
vertex has been doubled $2l$ times, where
$l=\lceil\log_2\max(2,n)\rceil$. At this stop the
number $m$ of recorded witnesses satisfies
\[
       2^{2l}\le n(1+1/(4b))^m,\qquad
       m/(2l)\ge 2b\ln 2>b.
\]
Give each record weight $1/(2l)$. Every vertex
has load at most one. There are at most $2ln$
updates and the weights have polynomial bit length.
\end{proof}

\subsection{A separator from a long minimum cycle}\label{bl:cyclecut}

The fractional lengths need to pay for an actual
deletion. A single short path is of little use here.
It could meet the opposite side of the cycle and
destroy the connections to the two specified edges.
Two internally disjoint paths suffice, even if
\emph{both} meet that opposite side.

\begin{lemma}[Two replacement paths]\label{bl:twopath}
Let $x$ have the second property of
Lemma~\ref{bl:fraction}. Put $\eta=1/(32q)$.
In any failing induced subgraph in which all vertices
have length less than $\eta$ one can find disjoint
connected sets $A,B$ with
\[
          \eta\le x(A),x(B)<2\eta
\]
such that every two internally vertex-disjoint
$A,B$ paths have total interior length at least
$4\eta$. Paths here have no internal vertex in
$A\cup B$ and may share ends. The sets are
nonadjacent and computable in polynomial time.
\end{lemma}
\begin{proof}
No edge with an empty list remains. In a failing
block fix an edge $e$. There is some other edge
$f$ for which the lightest common cycle weighs
at least $1/(2q)=16\eta$. Otherwise the cycles
through $e$ and the other edges would cover the
block, and the argument of Lemma~\ref{bl:weighted}
would give a failing union of at most $2q$ cycles
of length below $16\eta$ each. This contradicts
the fractional cover. The minimum cycles are
computed by the same shortest-path and flow
calculations, after clearing denominators.

Take such a minimum cycle. Removing $e,f$ leaves
two paths $P,Q$, allowing a single vertex as one
path for adjacent edges. Parallel edges cannot
give this weight. The heavier path, say $P$, has
length at least $8\eta$. Read it from $e$ to $f$.
Let $A$ and $B$ be the shortest prefix and suffix
of length at least $\eta$, respectively, measuring
length on vertices. The omitted middle has length
at least $4\eta$. A direct edge between $A,B$
would shorten the cycle.

Suppose $R_1,R_2$ are two paths of the indicated
kind. Keep the two end portions $A,B$ of $P$,
all of $Q$ and both paths, leaving out $e,f$.
After the loss of any one vertex this graph still
connects an endpoint of $e$ to an endpoint of $f$.
For a loss off $Q$ use $Q$. For a loss on $Q$
use the two intact portions of $P$ and an
unaffected $R_i$. For disjoint $e,f$ vertex
Menger, allowing the end vertices themselves in
the separator, gives two vertex-disjoint paths
between the endpoint sets. With $e,f$ these form
a cycle. For adjacent edges use the path after
the loss of the common vertex and close through
that vertex. In both cases the new cycle costs
at most
\[
             x(Q)+x(A)+x(B)
                   +x(\operatorname{int}R_1)
                   +x(\operatorname{int}R_2).
\]
Minimality pays for the omitted middle, proving
the bound.
\end{proof}

\closingpiece{191pt}
\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt]
\draw[ink,line width=1pt] (12,6) -- (12,84)
   (232,6) -- (232,84);
\draw[ink,line width=1pt] (12,6)--(232,6);
\draw[ocean,line width=2.4pt] (12,84)--(69,84)
   (175,84)--(232,84);
\draw[dim,dashed,line width=1pt] (69,84)--(175,84);
\draw[rust,line width=1.3pt] (33,84)--(83,6)--(190,84);
\draw[rust,line width=1.3pt] (55,84)--(161,6)--(211,84);
\foreach \x in {12,33,55,69,175,190,211,232}
  \fill[ocean] (\x,84) circle (2.9pt);
\foreach \x in {12,83,161,232}
  \fill[ink] (\x,6) circle (2.9pt);
\node[above] at (42,88) {$A$};
\node[above] at (202,88) {$B$};
\node[above,dim,font=\small] at (122,88) {omitted};
\node[below] at (122,4) {$Q$};
\node[left] at (12,44) {$e$};
\node[right] at (232,44) {$f$};
\node[right,rust,font=\small] at (29,40) {$R_1$};
\node[left,rust,font=\small] at (214,40) {$R_2$};
\node[anchor=north west,text width=195pt,font=\small,inner sep=0pt]
 at (263,97) {The two replacement paths may
 both use $Q$. The crossing of the two drawn
 paths is not a vertex. Even after the loss of
 a vertex of $Q$, one replacement still joins
 the upper portions. This is the hypothesis
 needed to apply Menger's theorem.};
\end{tikzpicture}
\end{center}

\paragraph{A quadratic bound by counting paths.}
If all we need is a polynomial deletion bound, take
a minimum separator outside $A\cup B$. By Menger
it has size at most $1+x(V)/(2\eta)$, since any
two internally disjoint paths together cost at
least $4\eta$ in their interiors. Recurse on
the two sides, placing entire components on one
side or the other and keeping $A,B$ apart. Each
child has length at least $\eta$. Thus at most
$x(V)/\eta$ splits are possible. This already
gives a deletion set of $O_q((b+1)^2)$ vertices
after first paying for the vertices of length
at least $\eta$. We will use the same split with
a sharper price comparison.

\subsection{Charging a cut to the smaller side}\label{bl:grow}

\begin{lemma}[A split with an explicit price]\label{bl:charge}
Under the hypotheses of Lemma~\ref{bl:twopath} write
$m$ for the total length of the current graph. We
can find in polynomial time a partition into $L,C,R$
with no edge from $L$ to $R$, satisfying
\[
 \eta\le x(L)\le m/2,\qquad x(R)\ge\eta .
\]
Writing $u=x(L)+x(C)$, we can ensure
\begin{equation}\label{bl:bound}
      |C|\le O_q\bigl(1+\ln(1+\ln(m/\eta))\bigr)
                              \,u\bigl(1+\ln(m/u)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The original cycle gives two internally disjoint
$A,B$ paths, along the middle of $P$ and via
$e,Q,f$. Take a minimum-cost flow of value two
from $A$ to $B$. Only the internal vertices
have capacity one and cost $x_v$. Let $\mathcal P$
be all the allowed paths. The path formulation and
its dual are
\[
\begin{aligned}
 \min\ &\sum_{P\in\mathcal P} f_P x(\operatorname{int}P)
 \qquad\qquad &\max\ & 2d-\sum_v y_v\\
 \text{s.t. }&\sum_P f_P=2,\quad f_P\ge0
 &\text{s.t. }&y_v\ge0,\\
 &\sum_{P:\ v\in\operatorname{int}P} f_P\le1
 &&d\le\sum_{v\in\operatorname{int}P}(x_v+y_v)
                                      \quad(P\in\mathcal P).
\end{aligned}
\]
Use the constraints and variables indexed by $v$
only off $A\cup B$. Splitting the internal vertices
gives the ordinary integral minimum-cost flow problem.
An optimal dual solution of polynomial bit length is
available from its flow dual, or by shortest-path
separation. By integrality and Lemma~\ref{bl:twopath},
\begin{equation}\label{bl:dual}
         2d-\sum_v y_v\ge 4\eta,\qquad d\ge2\eta.
\end{equation}

Use inclusive vertex distances with lengths $x_v+y_v$
off $A\cup B$ and zero at their vertices. The open
balls of radius $d/2$ about $A$ and $B$ are disjoint.
Choose the ball of smaller $x$-mass. Suppose its center
set is $A$ and write $d_v$ for distance from this set.
For $0<z<d/2$, away from all threshold values, set
\[
 \begin{aligned}
 L(z)&=\{v:d_v<z\},\\
 C(z)&=\{v\notin A\cup B:d_v-x_v-y_v<z<d_v\}.
 \end{aligned}
\]
Unreachable sites are in neither set. Every neighbor
outside $L(z)$ of a vertex in it belongs to $C(z)$.
The required side bounds hold since $A\subseteq L(z)$,
$B$ remains outside both sets and $L(z)$ lies in the
chosen ball.

\step{The cost along the radius}
Split the interval of each boundary site into an
initial part of length $y_v$ and a final part of
length $x_v$. Let $n_y(z)$ and $n_x(z)$ count the
respective parts containing $z$. Define
\[
 V(z)=x(A)+\int_0^z n_x(w)\,dw,\qquad
 g(v)=v(1+\ln(m/v))\quad(0<v\le m).
\]
The volume counts all of the length on the inside
and at most the length of the current boundary
in addition. Thus
\[
       \eta\le V(z)\le x(L(z))+x(C(z))\le m .
\]
The function $g$ is increasing on this range.
Equation~\eqref{bl:dual} gives
\[
 \begin{aligned}
 \int_0^{d/2}\frac{n_y(z)}{g(V(z))}\,dz
     &\le \frac{1}{\eta}\sum_v y_v \le 2d/\eta,\\
 \int_0^{d/2}\frac{n_x(z)}{g(V(z))}\,dz
     &=\int_{V(0)}^{V(d/2)}\frac{dv}{v(1+\ln(m/v))}
       \le\ln(1+\ln(m/\eta)).
 \end{aligned}
\]
Since $|C(z)|=n_y(z)+n_x(z)$, averaging gives
\eqref{bl:bound} at some radius, using $2/d\le1/\eta$.
For the algorithm try one rational radius between
successive thresholds. Minimize the ratio of $|C(z)|$
to $u(1+\lceil\log_2(m/u)\rceil)$ there. This
approximates the indicated ratio within an absolute
constant and avoids real-number comparisons.
\end{proof}

\begin{theorem}[Deleting to a passing graph]\label{bl:approx}
There is a deterministic polynomial-time algorithm
which, given $b\ge1$, either returns a fractional
packing of failing block subgraphs of mass greater
than $b$ with unit vertex loads, or finds a set of
\[
              O_q(b\log(b+2)\log\log(b+4))
\]
vertices whose deletion makes the graph pass. In
particular we obtain the approximation in
Theorem~\ref{bl:main}.
\end{theorem}
\begin{proof}
If $b$ is at least the graph order, take all vertices.
Otherwise apply Lemma~\ref{bl:fraction} with $b+1$.
The packing outcome certifies that every solution
costs more than $b$, by summing the loads on a
solution. In the other outcome put $M=x(V)$, so
$M\le8q(b+1)$. Remove vertices with $x_v\ge\eta$,
at cost at most $M/\eta$.

As long as an induced piece fails, split it by
Lemma~\ref{bl:charge}, buy $C$ and recurse separately
on $L$ and $R$. The same length vector restricted to
a piece covers all failing subgraphs there. There are
at most $M/\eta$ nonempty leaves if any split is made,
since their vertex sets are disjoint and each has
mass at least $\eta$. The final graph passes because
no edge crosses between leaves.

For the sum of~\eqref{bl:bound} put $l=x(L)$ at
each split. Charge $1+\ln(m/l)$ per unit of length
in $C$ and $L$. This pays for $u(1+\ln(m/u))$ since
$u\ge l$. A vertex is charged in $C$ at most once.
At each charge in $L$ the mass of its containing
piece drops from $m$ to $l\le m/2$. Hence there are
at most $\log_2(M/\eta)$ such charges and their
logarithmic terms telescope to at most $\ln(M/\eta)$,
even if there are uncharged decreases between them.
The total price is therefore
\[
 O_q\left(M(1+\ln(M/\eta))
                   (1+\ln(1+\ln(M/\eta)))\right)
\]
when a split is made. This proves the bound. To
approximate in terms of the actual optimum, test
zero by recognition and try successive positive
budgets until a deletion set is returned.
\end{proof}
\clearpage
\unit{blockowners}{Selecting the contacts of a passing block}
\section{Isolating portions of blocks}\label{bl:local}

We now turn to finding a domain. Fix an arbitrarily small
rate in $k+1$. For search, \emph{linear} means
$O(k+1)$ with a constant allowed to depend on this rate
and the fixed groups. In Section~\ref{bl:pre} the same
decomposition starts with a polynomial-size deletion
set. There all the structural bounds will count the
current number of owners as well as $k$. We may apply a fixed number of
linear selections in sequence, choosing the next rate
after the previous size bound is known. A covering
choice refers to one fixed solution, or to a replacement
whose existence has been proved. The algorithm never
receives the names in its certificate.

Insert vertices one at a time. The solution at the
previous prefix together with the new vertex is a set
$P$ of size at most $k+1$ such that $G-P$ passes.
We must bring the cost back to $k$, with purchases
inside $P$ also counted. The following description of
the graph will be used for this one step.

\paragraph{Owners, networks and remaining pieces.}
The owner set $A$ is a collection of boundary vertices,
all still eligible for purchase. An \emph{owner} is
just one of these vertices. In the search construction
$|A|$ is linear. A description partitions the other
vertices as
\[
           V(G)=A\ \dot\cup\ E\
              \dot\cup\ \bigcup_{v\in E} I_v\
              \dot\cup\ \bigcup_{C\in\mathcal B}V(C)
\]
with disjoint summands throughout. Besides edges inside
$A$ we have the following.
\begin{enumerate}
\item Disjoint graphs called networks, on a union $E$
of sites, have no edges to one another. Each has a known
nonempty set $D$ of types admitted on the entire network,
with fixed labelings $\beta_i$ for $i\in D$. Lists may
contain additional types. A site $v\in E$ can have direct
contacts with $A$.
\item At $v$ there can also be private components with
union $I_v$, meeting the rest only at $v$ and $A$.
The \emph{decoration} at its host $v$ is the graph
on $\{v\}\cup I_v$. It passes before adding
owners. We seek a solution buying no site of $I_v$.
Each component
of $I_v$ alone passes the restoration test at $A$
without $v$, even if $v$ is retained.
\item The collection $\mathcal B$ of remaining connected
parts forms the base. Each such
$C$ passes in isolation and meets only $A$. It can
have up to two specified owners called poles. On
contacts to all the other owners, $C$ passes the
restoration test \emph{before} any purchases in $C$.
Purchases there are allowed.
\end{enumerate}
In the second and third conditions the restoration tests
of Section~\ref{bl:raw} are promises about the hidden
solution, using its surviving owners and their names.
For instance, a component with poles $u,w$ must pass
the restoration test on its full vertex set when we
ignore contacts to $u,w$. It need not pass that test
with both poles present. For every type we keep virtual links between the
surviving owners that share a name in this certificate.
These links are implicit in the analysis. We can buy more owners and preserve these promises
by keeping the links with surviving ends. The potential
comparisons in the tests use only the relative gains on
such links. Purchases outside the private components are
initially unrestricted.

\begin{lemma}[Localization]\label{bl:localize}
At any fixed rate we can offer descriptions of this form,
one of which admits a solution of cost at most $k$ whenever
one exists. Starting with such a description, we can
also promote a linear set $W$ of network sites to owners
and repeat the selection within the remaining networks.
Each new network lies in one block of an old network
minus $W$. This holds after restricting lists if the
hidden solution still works and a common type is retained
on each old network.
\end{lemma}

\begin{proof}
In the first application start with owners $A_0=P$
and the passing body $G-P$. In the repeated application
take $A_0=A\cup W$, move the edges meeting $W$ to
contacts or owner edges, and put each private component
at $w\in W$ into the base with pole $w$. Other base
components keep their poles. Use as bodies the remaining
networks, each with its private components. A body passes
without $A_0$, since its network has a common type and
each decoration attaches at one site.

\step{Map witnesses to subtrees}
Use the block incidence forest of the body, in the
repeated case of the network alone. In the latter case
place a whole decoration at its host. A path between
contacts with internal vertices in the body projects to
the site nodes used, including hosts of private vertices,
and the block nodes of traversed network edges. In the
first application use the original sites and traversed
blocks. This is a connected nonempty projection. More
generally use the same convention for a connected
interior subgraph. Disjoint projections have disjoint
physical interiors.

Use all two-owner paths witnessing failure of the
restoration test, with the guards of Section~\ref{bl:raw}.
For a one-owner failure use a failing block after
attaching that owner, with the live bit as guard.
The failing block contains the owner, and deleting the
owner from it leaves a connected interior. This includes
the case of a single prohibited edge. Using the block
here matters, since one cycle need not witness failure.

For a guard and a permitted forest region, keep the
indicated sites including their decorations, and only
body edges whose block node is permitted. Take all
contacts to the specified owners. For a one-owner guard
apply block recognition. For distinct owners, test
existence of a path, or failure of the prescribed type
and product on at least one path, according to the guard.
Lemma~\ref{bl:path} implements the latter query over
pairs of contacts. Its proof finds a violating path
when needed. Thus we can scan rooted subtrees from
deepest to shallowest after excluding forbidden nodes,
as required by Lemma~\ref{hw:lem:pierce}. The codes
and live and potential indicators use $O(|A_0|)$
variables. We can use a prime larger than the number
of sites for the distinct codes.

\step{Bound a packing without naming the solution}
Among disjoint active projections, at most $k$ can
contain a purchase. An untouched one-owner failure
contradicts validity. For every other untouched witness
draw its edge on $A_0$. A cycle, including a pair of
parallel edges, would lift along the disjoint interiors
to a simple cycle. Its common type and gains contradict
the failure on each of those paths. This gives the joint
packing bound $k+|A_0|$. Apply Lemma~\ref{hw:lem:pierce}
to obtain a linear set of selected nodes meeting all
active projections on the covering offer.

\step{Form the next description}
In each tree close the selected nodes under the branch
nodes of their minimal connecting subtree. For each
selected block also select the site nodes next to it on
this subtree. This costs only a linear increase, by
suppressing the unselected degree-two nodes and counting
incident edges. Add the selected site nodes $Z$ to
$A_0$ as owners. Their old private components can enter
the base with the host as pole. Each remaining site of
a selected block belongs to just one such block.
If it belonged to two, the path of length two between
the selected block nodes would have selected it. Use
these sites with the induced block edges as a network.
Inherit a common labeling from the old block. Split off
edges to $Z$ as contacts or owner edges.

Delete the selected nodes from the incidence forest.
Call each remaining tree open. An open tree has at most two selected neighbors. Three
would force an unselected branch node on their hull.
One adjacent to a selected block has no other selected
neighbor, since the site towards any other selected
node was selected. Such a tree starts at a remaining
site $v$ of the block. Its other sites and all the
private pieces there, including the old ones at $v$,
give the new private pieces at $v$. The other open
trees give base components with at most two poles in
$Z$. Use connected components if the resulting graph
splits. Empty interiors contribute nothing.

All restoration tests with $A_0$ alone on an open
tree hold, since a failure would project away from
the selected nodes. This holds also after removing
the host of a private part. No new owner other than
its host meets that part. \step{Pay at the hosts}
Let $X$ be the original purchase. With the new
decorations $I_v$ set
\[
 B_X=\{v:X\cap I_v\ne\emptyset\},\qquad
 X'=\Bigl(X-\bigcup_{v\in B_X}I_v\Bigr)\cup B_X.
\]
Each added host replaces at least one purchase from a
different interior. First delete the indicated hosts.
For $v\in B_X$ restore all of $I_v$ at $A_0$ by
Lemma~\ref{bl:restore}, keeping the original links on
$A_0$ during these simultaneous operations. Each
restoration maintains the same forest certificate
on the exterior and uses only the original relative
potentials at the links. All other purchases can stay.
Thus $|X'|\le |X|$, proving the assertion.
\end{proof}

\begin{lemma}[Components that need attention]\label{bl:few}
Take disjoint connected passing interiors meeting the
exterior only at a set $B$ of reference vertices, with
no edges between interiors. At the names of a solution
of cost at most $k$, at most $k+|B|$ interiors fail
the restoration test at $B$ before their purchases.
At any fixed rate one can offer linear lists containing
all of them when $B$ is linear.
\end{lemma}
\begin{proof}
Charge touched interiors to purchases. On surviving
references make a clique for each untouched interior
on its adjacent vertices and choose a spanning forest
of the union, retaining the contributing interior for
each edge. At most $\max(0,|B|-1)$ interiors are used by
this forest. Any untouched interior contributing
no edge has all its live neighbors connected
outside it, by replacing the forest edges with
passages in their contributing interiors. Restrict
the solution certificate to that exterior, retaining its
edge types and relative potentials. The original certificate
extends this restriction. Thus the interior passes by Lemma~\ref{bl:restore}. For the list use
the failure guards with isolated nodes for the interiors
in Lemma~\ref{hw:lem:pierce}. Different guards may
use the same isolated node.
\end{proof}
\section{Which terminal names survive failures?}\label{bl:queries}

A pole of a base component may see every vertex of the
component. Even a single purchase may separate arbitrarily
many of these neighbors. We first give a selection
lemma that looks from a source towards a set of owners.

\begin{lemma}[Keeping one or two reachable owners]\label{bl:reach}
Fix $r$. Give an undirected graph a permanent source $s$.
Terminal occurrences are pairs of a vertex and an owner.
Each owner has an unknown live bit. In a bounded number
of queries asking for the first live occurrence of an
ordered sublist, one can select a bounded number of live
owners with the following guarantee. After any at most
$r$ vertex failures outside $s$, if $s$ reaches occurrences
of at least $j$ distinct live owners, it reaches occurrences
of at least $j$ selected owners, for $j=1,2$. All bounds
depend only on $r$. A failed vertex removes all
its occurrences. A live owner may still have
occurrences at other vertices.
\end{lemma}
\begin{proof}
\step{Determine all minimum cuts with few queries}
First consider $j=1$. Return a live occurrence at the
source immediately if one exists. All other vertices,
including terminals, have unit capacity. Write $T$ for
the unknown set of live terminal vertices. Grow a set
$T_0$ linkable from $s$ by paths disjoint except at $s$.
Ask for the first live occurrence whose addition increases
the linkage rank, testing each candidate by flow. Stop
after $r+1$ successes or on exhaustion. Keep the owners
found. In the first case at least one path survives.
Otherwise $T_0$ is a basis for $T$ by linkage matroid
augmentation. Write $\lambda=|T_0|\le r$. For $\lambda=0$
there is nothing more to do.

We need the actual furthest minimum cut to $T$. The
basis so far only determines the minimum cost. Fix the
$\lambda$ paths to $T_0$ and let $H$ be their vertex
set with $s$. Along each path, starting at $s$, list at
each position $u$ the occurrences reachable by a suffix
from $u$ with no further vertex in $H$. Allow the empty
suffix. Ask for the first live occurrence in each such
concatenated list and keep its owner. Let $T_1$ augment
$T_0$ with the answers' vertices.

Every minimum cut to $T_1$ also separates $T$. Indeed
it uses exactly one vertex on each path. If a terminal
of $T$ remains reachable, consider the last vertex $u$
of $H$ on a surviving route. On a path containing $u$,
this vertex is before its cut, since otherwise one
could continue to the end in $T_0$. The first live
answer for this path therefore has an intact prefix
and a suffix avoiding the cuts, a contradiction.
Both minimum prices are $\lambda$, so the minimum cuts
coincide.

\step{Recurse above the minimum value}
Take the minimum cut $Y_0$ with largest reachable set.
For each $y\in Y_0$ recurse identifying $y$ with the
permanent source, allowing this identification even for
nonadjacent vertices. The minimum price strictly increases
unless a target is now at the source. To see this, split
vertices with a unit input-to-output arc and an infinite
reverse arc. Give the adjacency and terminal arcs infinite
capacity, taking infinity larger than the order plus
$r+1$. Minimum source shores are closed under union by
submodularity. The largest shore is obtained by excluding
vertices that can reach the sink in a maximum-flow
residual graph. It contains all the reachable paths of
every minimum separator. Equivalently take the canonical
shore of its cut, consisting of the reachable vertices
and the cut inputs. Each cut vertex has a reachable
predecessor by minimality. A child of the same price
would give an original minimum shore containing the
output of $y$. Uniting it with the canonical shore
makes $y$ genuinely reachable and retains all former
reachable paths, a contradiction.

A surviving path to $T$ meets $Y_0$ at a reachable
vertex. Its child is valid for these failures, and any
terminal reachable there is reachable before the
identification. This proves the claim by induction.
Depth and branching are bounded in terms of $r$.
For $j=2$, repeat the one-owner procedure for each
first-round answer, omitting every occurrence of that
owner. When two owners can be reached, one first-round
answer remains visible and its repetition supplies
a different visible owner.
\end{proof}

\paragraph{How to answer the queries without the live bits.}
A linear number of these searches, each of bounded depth,
can be made simultaneously on a linear set of owners.
For each search enumerate its full transcripts in order
of the first differing answer. Include a permanently live
last occurrence for the empty answer and pad short runs.
The product of the indicated live bits has bounded degree.
The real transcript is the first with nonzero product,
since any earlier one first deviates at a dead answer.
There are polynomially many transcripts per search.
Apply Lemma~\ref{s:lem:first} with one list per search.
This offers a linear total number of whole transcripts,
including all the correct ones on some offer. A bounded
sequence of adaptive searches per component can be
treated as a single search.

\section{Two poles and an arbitrary number of contacts}\label{bl:poles}

\begin{lemma}[Base purchases]\label{bl:base}
Suppose a linear list contains the network purchases
of an affordable solution in the description of
Lemma~\ref{bl:localize}. At any fixed rate we can extend
it to linear lists of vertices of the original graph,
one of which contains an affordable deletion.
\end{lemma}

\begin{proof}
Include all owners. Apply Lemma~\ref{bl:few} at $A$
to the base components and offer a linear list containing
the failures. Every unlisted component can be restored
whole. In a listed component $C$ let $Z$ be its poles
and $P$ its other owners. If its interior cost is at
least $|Z|$, we can pay the poles and restore $C$ at
$P$ alone. Delay these payments until all other
replacements are made. We need only handle the case
of at most $r=1$ interior purchases. We give the argument
for any fixed $r$. The test at $P$ holds in the original
$C$ by hypothesis. This division into cases is
only for coverage. The algorithm includes all
owners, so it need not decide where the purchases
should be deferred.

\paragraph{The common part.}
Find a first live contact to $P$ and, if possible, another
with a different owner by two queries. If there are
fewer than two live owners, retain all contacts of the
one found, if any. Otherwise the live neighbors in $P$
share a name $h$ of some type $i$. Keep their virtual
links. In $C$ keep the edges of all blocks admitting $i$
and take the component $J$ containing the first contact
site, allowing an isolate. Fix a labeling $\beta$ there.
All live contact sites to $P$ belong to $J$ and for one
common multiplier $a$ every such contact $vx$ satisfies
\begin{equation}\label{bl:sector}
                  z_i(x)=a\beta(v)g_i(v,x).
\end{equation}
This follows from the proof of Lemma~\ref{bl:restore}.
Every path in $C$ between two sites of $J$ stays there,
and every component outside $J$ attaches at exactly one
site of $J$, by the block tree. The algorithm tries
every type for the construction of $J$, taking the union
of its answers. In the intended choice, for any path
entering $J$ at $w$ and leaving it by a contact to $x$,
the product from $w$ to $x$ is
$\beta(w)^{-1}a^{-1}z_i(x)$. This follows by cancelling
the potential at the contact site in~\eqref{bl:sector}.

\paragraph{Which owners to retain.}
In addition to the first two owners retain the answers
to two families of queries. A retained owner keeps
\emph{all} its contacts.
\begin{enumerate}
\item For each pole $z$ run Lemma~\ref{bl:reach} from
a permanent source adjacent to all its neighbors in $C$,
using $P$ contacts as terminal occurrences and failure
bound $r+2$. Use both the one- and two-owner guarantees.
\item For each $z,J$ and each $c\in\Gamma_i$ mark a
site $w\in J$ if some path from $z$ first entering $J$
at $w$ forbids $i$ or has product different from
$c^{-1}\beta(w)$. Use Lemma~\ref{bl:path} with the
interior restricted to $C-J$, including direct entries.
On $J$ attach a new source with a private two-edge
path $s b_w w$ to each marked $w$. Run the one-owner
test with failure bound $r$ and all $P$ contacts in $J$.
\end{enumerate}
Call the resulting bounded set of owners $U$. In the
reduced piece retain all pole edges and the contacts
of $U$ only. We show that after \emph{any} purchases
$Y\subseteq C$ of size at most $r$ giving a valid reduced
certificate with the old owner links, the omitted live
contacts can be restored. The case of at most one live
owner in $P$ is immediate. In the remaining case interpret
$a$ in~\eqref{bl:sector} in the current frame of $h$,
which is possible by the virtual links.

\paragraph{Paths from a pole already in $h$.}
For any surviving pole $z$ in $h$, put $c=a^{-1}z_i(z)$.
Every path through $C-Y$ from $z$ to a live $P$ owner
must allow $i$ and have the required product, even
using omitted contacts. Indeed the suffix from the
first site $w$ of $J$ stays in $J$ until the final
contact. By~\eqref{bl:sector} a violation means that
the entry at $w$ is bad for this $c$. In the second
search fail $Y\cap J$ and also $b_u$ whenever $u$
survives but all bad entries there were destroyed.
A bad direct entry survives whenever $u$ survives.
If a longer bad entry is lost, it has a bought vertex
in the component of $C-J$ attached at $u$. Distinct
attachment sites use disjoint components. Hence
\[
  |Y\cap J|+\#\{\text{failed auxiliary sites }b_u\}
        \le |Y\cap J|+|Y-J|\le r .
\]
A surviving violation would make a live terminal reachable
and hence a retained one. Expanding its surviving entry
gives a bad path to a retained owner, impossible since
both ends share $h$.

\paragraph{Forcing membership in $h$.}
Let $Q$ be a component of $C-Y$, possibly after removing
one further site $g$. Suppose $Q$ has an omitted live
contact and no retained live contact. Every surviving
pole $z$ adjacent to $Q$ is in $h$. Indeed the first
search with these exclusions gives a path from $z$
to a retained owner outside $Q$. If $z$ is outside $h$,
consider the unique route in the incidence forest from
the site $z$ to the name $h$. Its last site $u$ before
$h$ occurs on every path from $z$ to a retained owner,
since each such path with the final incidence to $h$
contains that route. We have $u\ne z$. The path just
found puts $u$ either inside $C$ outside $Q$ or at
the retained owner itself. In the former case fail $u$
also. The omitted contact remains reachable, so a
retained one must still be reachable, a contradiction.
In the latter case two distinct owners are reachable,
so a retained one other than $u$ is reachable with
interior in $C$, again impossible. This explains both
extra failures and the second name in the first search.

\paragraph{Inserting the missing contacts.}
Consider each component $D'$ of $C-Y$ with omitted
live contacts.
\begin{itemize}
\item With no retained live owner, all incident surviving
poles are in $h$ by the preceding paragraph. With exactly
one retained live owner $y$, a pole touching $D'$ can
reach both $y$ and an omitted owner. Thus it can reach
a different retained owner through another component.
The path between the two retained owners via the pole
puts the pole in $h$ as well. The two interior parts
of this path lie in distinct components of $C-Y$. In either case discard
$D'$ and restore it by Lemma~\ref{bl:restore}. Use the
old tests for $P$ pairs, the entry argument for pole
to $P$ pairs, and the reduced certificate for pole pairs.
The one-neighbor conditions follow by restriction.
\item With two or more retained live owners take the hull
of their contact sites in the block tree of $D'$, including
the full vertex sets of its blocks. Denote this connected
subgraph by $L$. All its vertices belong to $h$ since
each route between different retained owners has type
$i$ and every hull edge occurs on such a route. This
also covers the single-site hull. Insert omitted contacts
on $L$ directly by comparing with a different retained
owner along $L$ and using the original product test.
Each component $Q$ outside $L$ attaches at just one
site $g$ of $L$. It is a component after excluding $Y$
and $g$, so if it has omitted live contacts all incident
surviving poles are in $h$. Restore $Q$ as above with
$g$ as an additional boundary site. For a path from $g$
to a live $P$ owner continue the other way inside $L$
to a distinct retained owner and cancel the known product.
Paths to $g$ from poles were already present.
\end{itemize}
During these operations keep the links with their
current gains among surviving anchors in $h$, including
the poles and attachment sites used. None of these
anchors is discarded in a later operation.

\paragraph{Choosing actual purchases.}
For each transcript enumerate the pole masks and at
most $r$ interior purchases. With boundary $B$ consisting
of the retained live owners and surviving poles, record
all attainable signatures of the reduced piece. Include
all of $B$, even isolates, but no edges internal to $B$.
A signature gives the $q$ potentials on $B$ and the
$q+1$ partitions of $B$ by connectivity in the types
and their union. There are constantly many signatures.
Keep one cheapest deletion per signature.

To verify sufficiency, when two pieces meet on $B$,
in any of these graphs the glued component count is
\[
  c_1+c_2-|\pi_1|-|\pi_2|+|\pi_1\vee\pi_2|,
\]
where the join takes transitive closure of both partitions.
The order is the sum of the orders less $|B|$.
Substitution in Lemma~\ref{bl:count} cancels the two
individual equalities, leaving only the boundary data.
The potentials glue literally. Thus a replacement of
equal signature preserves validity with the exterior.
In particular the interior vertex counts need not
be equal. With $j=0$ indexing the union put
$r_j=|\pi_{1,j}|+|\pi_{2,j}|-|\pi_{1,j}\vee\pi_{2,j}|$.
The only new condition left by Lemma~\ref{bl:count} is
\[
                     \sum_{i=1}^q r_i=(q-1)|B|+r_0 .
\]

Compute signatures up the block forest. At a site
combine children successively, retaining the site as
extra boundary and joining partitions before forgetting
it. At a block try an admitted type and a multiplier
of its fixed labeling. Keep the parent site, the boundary
members and the child sites leading to boundary descendants.
There are at most $2|B|+1$ sites to remember. The block
connects its members in its type and in the union,
leaving the other types separate. At remembered sites
try the remaining potentials freely and match child
tables. A child with no boundary can be aligned by
independent left multiplication in every type. Isolates
are immediate. This is polynomial for fixed $|B|$ and $r$.

Reduce all the required pieces, substitute equal signatures,
then reinsert all missing contacts as above. Pay the
deferred poles and remove auxiliary links. The transcripts
are simultaneous by Lemma~\ref{bl:reach} and the paragraph
following it, with a bounded computation per listed
component. Their total length per offer is linear, so
including all the indicated purchases proves the claim.
\end{proof}
\clearpage
\unit{blockrank}{One rank calculation for many block choices}
\section{An edge question and a vertex question}\label{bl:frame}

We have reduced the search for a domain to finding the
purchases in networks. Two uses of the same exchange will
be needed. A site $v$ has an \emph{exposure} to a live
owner $x$ if there is a contact $vx$ or a path from $v$
to $x$ with interior in $I_v$. Exposures are defined
even at a purchased $v$, using its original decoration.
To test all paths to a given owner, enumerate their
last contacts and apply Lemma~\ref{bl:path} inside
the decoration, treating a direct contact separately.
A site is \emph{held} if it is not bought. The references
are the vertices whose old relations must be preserved
when we change a purchase. They can themselves be
bought. Between still held references we keep all
virtual links of the old certificate with their gains.
An earlier compulsory absence must also persist.

There are two uses of a linkage test. In both we
consider only certificates obeying the inherited
requirements of Section~\ref{bl:local}. In particular
the private interiors $I_v$ cost nothing and are
retained in full. A \emph{minimum} minimizes the
total number of purchased vertices in the entire
description subject to the requirements in effect.

\paragraph{The edge question.}
The references here are the owners $A$. Every network
site is eligible. An edge is held when both ends are
held. Call a held network edge \emph{exceptional} if its chosen type lies outside the common
set $D$ of its network. Let $d(v)$ be the number of
distinct types at $v$ on held network edges. Compare
certificates lexicographically by
\[
 \left(\text{total purchases},\
       \text{exceptional edge count},\
       \sum_{v\in E}\max\{0,d(v)-1\}\right).
\]
Choose one minimizing this triple.
Use all held network edges as active edges.
We seek a nonvanishing test for \emph{exactly} the
exceptional edges, including when $D$ has several types.

\paragraph{The vertex question.}
Here the lists inside each network have become exactly
$D$. A linear set $S\subseteq E$ is reserved. Both owners
and reserved sites are references. They remain eligible
and may be subject to the requirement that some of them
stay absent and that certain virtual links be retained
on those surviving. No other site has a prescribed
absence. Count a held reserved site as exposed in its
own right. Inside each held network use as active graph
$K$ the union of simple paths between \emph{distinct}
exposed sites. This graph is empty in a component with
at most one exposed site. Otherwise all exposed sites
are on it. In the block tree it consists of the blocks
on their connecting subtree. Every path between two
of its sites stays on it. Other portions attach at
one point and carry no exposures away from that point.

A held site $v$ outside $S$ has a \emph{defect} if
any of the following occurs.
\begin{enumerate}
\item The decoration including $v$, with all contacts
to $A$ but no network edges, fails the restoration test
at $A$.
\item At least two types occur on active edges at $v$.
\item An active edge at $v$ uses type $i$ and some
exposure at $v$ leads to an owner with a different
$i$-name from $v$.
\end{enumerate}
In the first condition use the whole decoration
including its host. A held unreserved site with no
defect is \emph{clear}. Require purchases and defects in the network to be
eligible. An eligible set always includes $S$. Other
sites in the network are called protected. A site
outside $S$ is essential if all minimum certificates
under consideration require it as a purchase or defect.
For one compatible choice of the hidden scalars
we want the support $R$ of the site tests to satisfy
\begin{equation}\label{bl:levels}
   \{\text{essential sites}\}\ \subseteq\ R\
       \subseteq\ \{\text{purchases or defects in a chosen minimum}\}.
\end{equation}
Only sites outside $S$ occur in this display. We
will bound the right-hand side by a linear function. The distinction
between this and an exact test of one fixed minimum is
the reason for using Theorem~\ref{lc:theorem}(\ref{lc:indirect}).

There will be one further promise in the vertex question.
At a site outside $S$ with exposures, it must be possible
to choose $i\in D$ and $z\in\Gamma_i$ such that all its
exposed owners share one $i$-name and all exposure paths
to them permit $i$ with products $z^{-1}z_i(x)$. We
call failure of this local condition a \emph{conflict}.
In particular the compatibility test is
\[
 \exists i\in D,\ z\in\Gamma_i:\quad
 h_i(x)=h_i(y)\quad(x,y\text{ exposed at }v),
 \qquad z\,g_i(P)=z_i(x)\quad(P:v\to x),
\]
where $h_i(x)$ denotes the $i$-name of $x$ and
the last equality requires admission of every edge
and is tested on every exposure path $P$.
This tests no network edges. We establish the promise
before using the vertex test.

\paragraph{Normalizing the chosen certificate.}
Keep virtual links between references sharing a name,
with their relative gains. In the edge question take
$S=\varnothing$. In the vertex question a monochromatic
connected component of active edges meeting another
active type may be required to have an exit of its
own type. An exit is a site of $S$ or a path from
a site of the component to an owner through its own
decoration or by a direct contact, all in the given type.

Indeed, first put aside the hanging parts outside $K$.
If there is no exit, recolor this entire monochromatic
component into the type of a differently colored neighbor.
A cycle using a changed edge was pure before the change.
It could leave the component only by an exit, also
when virtual links are present. Internal cycles are
balanced in the new type since it is common to the
network. Thus the new choice passes with the same
reference links. A formerly clear site incident with
a changed edge had no exposure, since agreement of
its name with an owner would supply the missing exit.
All its active edges change together. Other clear sites
retain their pure contact paths, and a successful
restoration test persists by the reference links. The
sum of incident type excesses on $K$ strictly decreases.
Repeating gives the promised normalization without
introducing any new defect. Hanging parts can use
a common type and be aligned at their attachment.
We use all minimum certificates so normalized, rather
than optimizing a new objective at every restriction.

For the edge question fix $i\in D$. In that network a connected component
of held edges of types different from $i$ which meets an $i$
edge or contains an exceptional edge has a route to an
owner using no $i$ edge, first in the component and then
by an exposure. Otherwise recolor all its edges to $i$.
The same cycle argument applies. Either an exceptional
edge is lost, or the type excess strictly decreases at
a meeting and increases nowhere. In the vertex question
we obtain the analogous exit for a meeting on $K$ by
the preceding normalization. Components of several
non-$i$ types are allowed in this assertion.

\begin{lemma}[The number of defects]\label{bl:framebound}
Put $a=k+|A|+|S|+1$. In the vertex question, the
number of defects in a normalized certificate of
cost at most $k$ is $O_q(a)$, uniformly over the
eligible set.
\end{lemma}
\begin{proof}
Distinguish the type names of all held references in
the incidence forest $F$. The hull joining the distinguished
names in their respective trees has $O_q(a)$ incidences
at those names, by suppressing undistinguished nodes
of degree two. Every name on an active edge lies in
this hull, including the possibility of a singleton
distinguished name. Extend a witnessing path at its
two ends to references using the disjoint decorations
or stopping at reserved sites. Equal references close
a pure cycle. For distinct references, consecutive
runs of the same name give a trail in the forest
between distinguished names, using distinct transition
sites. Thus every active name is accounted for.

At a change of type the incident names are distinguished
by the exits. Each such site lies between distinct
distinguished names, giving a linear number of changes.
For a mismatch between an active type-$i$ name and an
owner's $i$-name follow the forest route along the
exposure. Its last site other than the owner is $v$
or private to $v$. It is incident to a distinguished
name, either the final name or a name at which the
route reaches the owner. The route is on the hull.
Distinct sites $v$ give distinct such charges. Finally
for the decoration tests apply Lemma~\ref{bl:few} with
$B=A$, ignoring network edges but retaining virtual
owner links. This also bounds failures when the tests
are evaluated at purchased sites.
\end{proof}

Here and below, in using Lemma~\ref{bl:few} on a
subgraph we keep the names induced at the reference
set by the original certificate. This is legitimate
by adding its virtual links before taking the subgraph.

\section{One linkage calculation per prescription}\label{bl:linkage}

Fix $i$ and use together all networks with $i\in D$.
For $b\in\Gamma_i$ prescribe
\[
                          z_i(v)=b\beta_i(v)
\]
on them, with their own fixed labelings. Other networks
stay in the exterior. Write $X$ for the network purchases
in the tested family, $\ell=|X|$. In the vertex question
we work with a viable eligibility restriction and one
normalized minimum in it. The same minimum is used for
all prescriptions.

The linkage graph uses the \emph{original} sites of
these networks, including $X$. Use both directions
of the physical network edges, with unit capacity at
eligible sites and large capacity at protected sites.
There is no vertex for any private interior $I_v$.
We represent its contacts at its host. The sources
are as follows.
\begin{itemize}
\item For each possible $i$-potential of an owner make
a unit source, called a pin. Activate just the correct
one for a held owner. Give this pin arcs to every site
$v$ exposed to it where all exposure paths permit $i$
with product $(b\beta_i(v))^{-1}z_i(x)$. These arcs
are public, using the potential specified on the pin.
\item A site exposed to a live owner incompatible with
this prescription is a direct source. So is every
reserved site, whether held or bought.
\end{itemize}
A direct source means access to the input of the site,
still subject to its capacity. The only unknowns needed
to enable sources are the owner flags and potential
indicators. In particular no source rule asks if an
unknown network purchase was made.

For each actual $i$-name $h$ let $Q_h$ consist of the
active pins at owners with this name and the held sites
with this name that have the prescribed potential and
are incident with an active type-$i$ edge. Let $P_h$
consist of those pins and the following members of
$Q_h$ among sites.
\begin{itemize}
\item Reserved sites and sites also incident to an
active non-$i$ edge.
\item Sites with an exposure to an owner of different
$i$-name.
\end{itemize}
Write $d_h=|P_h|$, independently of the earlier
notation $d(v)$. All positions of $P_h$ have unit
capacity. Indeed in the vertex question a listed
physical site is reserved or has a defect. In contrast
$Q_h$ may also contain protected sites. We use $Q_h$
as targets and $P_h$ to bound the price of a cut. A direct source in $Q_h$ is in $P_h$ since
a shared name forces the type and product of every
exposure path.

\begin{lemma}[Total excess over one site per name]\label{bl:excess}
For each prescription, in either question,
$\sum_h\max(0,d_h-1)=O_q(a)$.
\end{lemma}
\begin{proof}
Pins and reserved sites add only $O(a)$. In the
contracted two-shore forest for $i$, distinguish both
ends of each held reference edge. For a site $v$
meeting both types at $h$ take its own incidence edge.
The opposite end is distinguished by the non-$i$ exit.
For any other contribution take the first edge from
$h$ towards the disagreeing owner's $i$-name along
the private route. This edge belongs to $v$ or $I_v$,
since the route starts at a different $i$-name from
the owner's. All the first edges at $h$ are distinct.
Outside the hull of distinguished ends there is just
one direction towards the hull. For $h$ on the hull
the first kind uses an incidence at a distinguished
end. For the second kind instead charge the last
nonowner edge of the route, incident to a distinguished
end. These latter edges still belong to their respective
decorations. Suppression of undistinguished degree-two
nodes gives the bound.
\end{proof}

The constants in both counts can be fixed before
seeing a certificate. For example a forest hull on
$m$ distinguished nodes has at most $2m$ edges after
suppression and at most $4m$ incidences there. One can
use $64(q+1)a$ for either bound. In particular, the
number of classes can be unbounded while the sum of
their excesses is small.
\section{The simultaneous price inequalities}\label{bl:prices}

Let $r$ denote vertex linkage rank from the active
sources, allowing a path of length zero at a pin.
A protected site is a bundle of identical copies,
all used when it is a target. Choose the number of
copies strictly above the rank thresholds below,
for example $k+64(q+1)a+4$. Join all copies across
each incident edge. A cheaper minimum separator need
never take part of a bundle, since a remaining twin
can take its place on a path.

Write $\ell=|X|$ for the purchases in just the
tested networks. The price of a rank comparison
will be measured relative to these $\ell$ purchases
while all other old payments remain charged.
For a set $\mathcal J$ of names with $d_h\ge 2$ put
\[
       U=\bigcup_{h\in\mathcal J} Q_h,\qquad
       p=\sum_{h\in\mathcal J}(d_h-1).
\]
The following lemma is the main exchange. It is important
that we pay $p$ once for a union of classes and have
one unit left over.

\begin{lemma}[Ranks of the name sets and of an additional target]\label{bl:price}
In either question, fix one prescription $(i,b)$.
The following assertions hold simultaneously.
\begin{align}
 r(X)&=\ell, \label{bl:rx}\\
 r(X\cup Q_h)&\le\ell+d_h\quad\text{for every }h, \label{bl:rh}\\
 r(X\cup U)&\ge\ell+p+1\quad(\mathcal J\ne\varnothing),\label{bl:ru}\\
 r(X\cup U\cup Z)&\ge\ell+p+2 .\label{bl:rz}
\end{align}
In the edge question take $Z$ to be the two ends of
an exceptional edge. In the vertex question take any
essential site $v\notin S$ that is not a direct source,
and use for $Z$ its closed network neighborhood together
with every pin with an arc to $v$. In the last inequality
$\mathcal J$ may be empty.
\end{lemma}

\begin{proof}
\step{The two upper bounds}
The upper bound in~\eqref{bl:rx} follows from target
cardinality. For~\eqref{bl:rh}, the set $X\cup P_h$
separates all targets in $X\cup Q_h$. An approach along
an active type-$i$ edge to a prescribed site of name
$h$ stays among such sites, by consistency with $\beta_i$.
A change of type, a different pin name, or direct access
requires a position in $P_h$. In the vertex question
all sources reaching a component with active edges
after removal of $X$ enter at exposures on $K$.
An approach through an off-hull branch would have to
return to its attachment.

\paragraph{Reading a cheap cut.}
Take a minimum separator $Y$ from the sources to
the designated targets, allowing a target itself
in the separator. By Menger $|Y|$ is the rank in
question. Suppose that one of the three lower
bounds fails. The corresponding case is
\[
\begin{array}{ccl}
  \text{targets}&\text{upper bound on }|Y|&\text{required improvement}\\
  X&\ell-1&\text{lower total price}\\
  X\cup U&\ell+p&\text{lower total price}\\
  X\cup U\cup Z&\ell+p+1&\text{remove the tested exception or defect}.
\end{array}
\]
The middle row has $\mathcal J\ne\emptyset$, and in
the first row use $\mathcal J=\emptyset$ and $p=0$. We use only physical
sites and active pins as cut positions. Direct source
access can be given more copies than the price bound.
Let $R$ be the reachable network sites, and $L$ the
remaining network sites outside $Y$ and $R$. We have
\[
   R\cap (X\cup U)=\varnothing,\qquad
   L\cap S=\varnothing.
\]
No edge joins $L$ to $R$. Every exposure of a site
of $L$ to a live owner has a compatible pin in $Y$.
A cut pin stands for buying its owner. There is just
one active pin per live owner. In the last inequality
$R$ also avoids $Z$. For a closed neighborhood target,
$v\in L$ since every possible predecessor is a target
and $v$ has no direct access. If $v$ were cut, releasing
it could only create a first new route through a
predecessor outside the cut. That predecessor was
already a target, contradicting separation.

We will put all sites of $L$ back using type $i$,
including purchases in $X\cap L$. Thus the price paid
by $Y$ and any extra separations replaces the old price
$\ell$. First suppose $\mathcal J=\varnothing$. Paying
all of $Y$ suffices, since $L$ then has neither an
outside network neighbor nor a surviving exposure.
This gives $r(X)\ge\ell$. If we need the last inequality
and $|Y|=\ell+1$, we can save any one position of
$Y$ outside $X$. For a site, attach at this single site
using a common translation of the new labeling if needed.
For a pin, use its owner's $i$-name and the prescribed
values. With the site saving there is no surviving
exposure in $L$, and with the pin saving there is no
physical connection to $R$. Details of the attachments
and the improvement are given below.

\paragraph{Which positions of $Y$ can be saved?}
Assume $\mathcal J\ne\varnothing$. Save all cut
positions in $U$. With
\[
                 M=L\cap\bigcup_{h\in\mathcal J}P_h
\]
this saves at least $\sum_{h\in\mathcal J}d_h-|M|$
positions. Indeed active pins in $U$ must be cut
and no physical member of $U$ is in $R$.

In the contracted forest for $i$ of the old certificate,
each physical site is an edge. Its ends are its
$i$-name and its component using the other types.
The latter will be called its complementary end.
For every $g\in M$ choose one edge $e_g$ incident to
its selected name $h\in\mathcal J$, as follows.
\begin{enumerate}
\item If $g$ has an active non-$i$ edge, take the
edge representing $g$ itself. From $g$ follow non-$i$
edges to an exit at a reserved site or through a
non-$i$ exposure to an owner. This route exists by
normalization and stays in the same complementary node.
\item Otherwise $g$ has an exposure to an owner $x$
of different $i$-name. Take the first edge from $h$
towards that name. It represents $g$ or a site in
$I_g$. The route uses only $g$, its private vertices
and $x$. The compatible pin of $x$ was cut.
\end{enumerate}
These edges are distinct and disappear when we take
out $L$ with its decorations. Delete them in the
contracted forest, marking each selected name and
placing a token at the far end of each deleted edge.
For a resulting tree $C$ write $h_C$ for its number
of selected names and $m_C$ for its token count.
In each original tree containing a selected name
and $m'$ deleted edges there are $m'+1$ resulting
trees. Every resulting tree has a marked name or
a token. Indeed each nontrivial split left either
the selected end or the token of its incident cut
edge on that side. The total number of nonempty
trees in this count is therefore at least $|M|+1$.
Consequently
\begin{equation}\label{bl:tokens}
     \sum_{C:\,h_C+m_C>0}(h_C+m_C-1)
                       \le |\mathcal J|-1 .
\end{equation}

In each tree with a token and no selected name we
save one more position of $Y$. For the second kind
of token, the pin at $x$ is available. Its owner is
in this tree, since the remainder of the private
route uses no other deleted edge. For the first kind,
follow the exit route to the first cut site, if any. It lies
in this tree by its complementary end, and in the
vertex question it is an old active site. If no such
site occurs, the entire network portion is in $L$,
so the exit cannot be a reserved site. Its owner has
a compatible cut pin and the same complementary node.
In each case use the indicated site or pin. Its $i$-name
is unselected, so this is an additional saving. Different
trees give different savings. This argument uses the
old contracted nodes only for accounting, even when
a complementary part later splits.

\paragraph{Separating the selected names.}
Pay the remaining positions of $Y$ and remove $L$
and its private pieces temporarily. Remove also
the private pieces of bought sites, keeping all
required links between surviving references. Within
each tree it is enough to pay at most
$\max(0,h_C-1)$ further purchases to put the selected
names in different trees. Here are the details that
ensure the purchases are allowed.

In the edge question every network site is eligible.
In the vertex question temporarily discard the hanging
parts outside the old $K$, keeping their attachments.
In a component with a single exposure keep just the
exposed site and its decoration if reserved or failing
the decoration test. Otherwise the decoration itself
can be restored at the owners and the rest hangs
from it. A component with no exposures is free. Make
these reductions also in other networks, preserving
all active edges still present.

At a protected site on $K$, all incident active edges
have one type and all live exposures agree in that
name. Before dropping its private part, retain virtual
links to these owners of the appropriate gains.
They suffice for restoration, by purity of every
path to the same name and the tests on the private
pieces without the host. Give this site fresh leaf
names in all unused types. This only splits incidences.
In the two-shore forest one end of its site edge is
now a fresh leaf distinct from \emph{every} selected
node, even if the active type differs from $i$.
Hence that edge lies on no path between selected
nodes. The case with a single saved site off the hull
occurs only for the empty collection, where no further
separation is needed.

On any remaining route between two selected nodes take
a site edge of that route. Owners, reserved sites,
eligible network sites and base vertices can be bought.
If the site is private, buy its host instead and discard
the whole decoration. Its host is eligible since the
protected decorations have been put aside. Pieces
whose hosts are bought can be restored at the surviving
owners alone. The operation cuts the chosen route
and never reconnects separated names. Repeat until
no tree has two selected nodes. Lost savings are
charged to these extra purchases. To make the accounting
literal one may keep the old name nodes as placeholders
when incidences disappear. Connectivity in the actual
forest can only split further. A type component split
by deletions can keep its old equalities via consistent
links inside its old name.

\paragraph{Putting the graph back.}
Identify the separated $i$-names. This joins different
trees of the incidence forest and preserves the potentials
of the selected names. The first savings already have
the required values, since saved sites belong to $Q_h$
and saved pins specify the old owner potentials.
Each extra saving is from a different tree with no
selected node. Join its $i$-name to the merged node
as well, translating the potentials in that tree to
give the saved site its prescribed value, or keeping
the pin owner's value. No old relative gain changes.
Attach every site of $L$ to this name with the prescribed
potential and fresh leaves for the other types. All
edges inside $L$ and from $L$ to saved sites fit.
For the empty collection use the analogous single
attachment or a new name as described earlier.

A live owner with an exposure at $v\in L$ has a saved
compatible pin. All paths to it in the decoration
permit the chosen type and product. To restore a private
piece, pairs of owners obey the old restoration tests,
pairs involving $v$ obey these exposure tests, and
attachment to $v$ alone is valid by the original decoration.
Thus Lemma~\ref{bl:restore} applies. The same argument
restores the protected decorations put aside. A restored
site of $L$ has no defect. In particular its full
decoration passes the owner test since all its live
owners share the prescribed name and paths via the site
concatenate compatible segments. A formerly absent
reserved site is both source and target and stays absent.

\paragraph{Eligibility after the change.}
In the vertex question a new active path traversing
retained network edges has its retained portions between
old exposures or saved physical sites on the old $K$.
Such portions cannot leave $K$. With a single physical
saving off $K$, the added part has no exposures and
attaches only there. With just a pin saving there is
no physical join. In other networks purchases can
only shrink the active paths. Hence the hanging parts
can be restored by a common type at one attachment,
and no clear protected site is made defective. To
see this even when the removal of $L$ cuts a hanging
part, observe that each remaining piece still has at
most its old single attachment. All newly used network
edges from $L$ end at saved cut sites. The preserved
reference links suffice for the old restoration tests
and the local compatibility promise. Renormalization
introduces no defect.

\paragraph{Price and strictness.}
For nonempty $\mathcal J$, with sums over selected
names, the replacement price is at most
\[
 |Y|-\sum_h d_h+|M|-\#\{C:m_C>0,\ h_C=0\}
        +\sum_{C:h_C>0}(h_C-1)
 \ \le\ |Y|-p-1
\]
by~\eqref{bl:tokens}. Indeed $|M|=\sum_C m_C$ and
$\sum_h d_h=p+|\mathcal J|$. The total new payment
adds at most this quantity to the old cost outside
$X$. It is strictly cheaper in the middle row of
the table, proving~\eqref{bl:ru}.
For the last, the replacement would cost at most $\ell$
also for the empty collection. At a star the site $v$
is now held without defect, contradicting essentiality
at equal total price. In the edge question both endpoints
are outside $R$. If either is bought the exceptional
edge is lost. Otherwise both are put in the merged
$i$-name, so a retained edge between them cannot have
a different type. In the empty case at most one cut
position is saved and any surviving edge in question
meets $L$. No new exceptional edge is introduced.
This contradicts the tie break, completing the proof.
\end{proof}
\section{Two forms shared by all names}\label{bl:forms}

One pair of forms per type and multiplier will suffice
to distinguish every exceptional edge or every essential
site in the corresponding test. There is no variable
for each of the possibly many network components.

\begin{lemma}[Simultaneous projection to two rows]\label{bl:planes}
In a rational vector space let $V_h$ have dimension
$d_h\ge 2$ and let $M_j$ be other subspaces, all from
finite families. For every subfamily $\mathcal J$ write
$p=\sum_{h\in\mathcal J}(d_h-1)$ and $V=\sum_{h\in\mathcal J}V_h$.
Suppose
\[
 \dim V\ge p+1\quad(\mathcal J\ne\varnothing),
 \qquad \dim(V+M_j)\ge p+2\quad\text{for every }j.
\]
There are two linear forms whose joint map has rank
at most one on each $V_h$ and rank two on every $M_j$.
If bases are supplied, forms of polynomial bit length
in the combined description suffice.
\end{lemma}
\begin{proof}
Seek a hyperplane $H$ for which the $V_h\cap H$ are
in direct sum and their sum does not contain $M_j\cap H$,
for every $j$. Fix one $j$. Demand $d_h-1$ vectors from
each $V_h$ and one from $M_j$. In every nonempty
subfamily the dimension exceeds the total demand by
at least one. Consequently one can meet the demands
by independent vectors even after increasing any one
demand by one.

For the last assertion, repeat each space for its
demand. A list admits independent representatives
when every sublist spans at least its length. Indeed
for a proper nonempty tight sublist solve there and
then in the quotient by its span. In the absence of
such a sublist take any nonzero first representative
and use induction in the quotient by it. The empty
list starts the induction. Thus for each separate
increase a suitable minor is nonzero. Generic choices
for the original demands therefore extend separately
in each space. Their span contains none of the spaces
in full.

A hyperplane through that span avoiding containment
of each space witnesses the assertion for the fixed
$j$. It also holds generically. For a functional $u$
defining $H$, a basis $v_1,\ldots,v_d$ of a space
with $u(v_1)\ne0$ gives intersection vectors
$u(v_1)v_s-u(v_s)v_1$ for $2\le s\le d$. Use pivots
valid at the witness. The required independence and
one extra dimension are nonvanishing minors. Finitely
many such conditions hold together over the rationals.
Choose this common $u$ and a second form annihilating
$\sum_h(V_h\cap H)$ but not the whole of any $M_j\cap H$.
Let $w$ denote this second form. On $V_h$ it
vanishes on the kernel of $u$, so $w$ restricts
to a multiple of $u$. On each $M_j$ there is a
vector killed by $u$ but not by $w$, and $u$ is
nonzero on that space. This gives the two required
ranks. With no $M_j$ the zero map already suffices.

For the bit bound fix one set of the witnessing
pivots and minors for each $j$. Their product
in $u$ has polynomial total degree in the combined
description. In particular there is one choice
of a minor per target space, with no product
over all subfamilies $\mathcal J$. An integer
grid with side larger than the degree contains
a nonzero evaluation. Compute a rational basis
for the annihilator of $\sum_h(V_h\cap H)$ by
elimination. In this basis a product of at most
one nonzero linear test per $M_j$ gives the same
grid bound for $w$. All the bases used here
have polynomial bit size by the minor bounds.
Only existence of these short coefficients will
be needed.
\end{proof}

\paragraph{Public matrix, private evaluation.}
We give details of the randomized implementation because
the networks can be much larger than the parameter.
Use a rational linkage representation from all possible
sources, including the pins themselves. Give each direct
input enough source-only copies to exceed the largest
threshold. Normalize the source columns to the identity.
Multiplying each source row by an activation scalar,
nonzero just when active, represents linkage from
the active sources. Indeed contracting inactive source
columns deletes their rows. Since no arcs enter those
sources they would be reached only by trivial paths
and cannot be needed for any other linkage. Their own
columns become zero.

For completeness one implementation of this familiar
gammoid construction~\cite{cover} takes the rows of
$(I-B)^{-1}$ at the sources, where $B$ has a separate
indeterminate for every directed arc. For equally many
specified beginnings and ends the complementary minor
of $I-B$ deletes the end rows and beginning columns.
A determinant term gives vertex-disjoint routes from
the beginnings to the ends, allowing coincident ends
and beginnings to be trivial paths. Unused vertices
supply fixed points or cycles. Conversely, if routes
exist set just their arc weights to one and all others
to zero. The resulting inverse minor is a permutation
determinant. Thus the minor is generically nonzero
precisely for a linkage. Random integer substitutions
with polynomial bit length preserve all minors with
arbitrarily small failure probability. On $m$ vertices
there are at most $4^m$ choices of minors, each
complementary determinant has degree at most $m$,
and the denominator has constant term one. For
failure allowance $\delta$ sample the entries
independently from an integer range of size
at least $2(4^m+1)m/\delta$. The polynomial
zero bound, including the denominator, spends
at most $\delta/2$. A singular sample counts as
failure.

For a pin use the owner's live bit times its potential
indicator as activation. At a direct source use a sum
of these indicators over incompatible owner choices,
or one at a reserved site. These are rational
polynomials of bounded degree in $O(a)$ variables.
After masking, multiply on the left by a public random
matrix with $k+64(q+1)a+3$ rows. For any fixed hidden
certificate this preserves all ranks up to this cap,
truncating larger ranks there, with arbitrarily high
probability. Each desired independent subset has a
nonzero minor in the entries of the projection, and
we may again use polynomially many random bits per
entry even after a union bound over all subsets.
For instance there are at most $2^m$ subsets, each
needing just one minor of degree at most $m$.
A range of size at least $2^{m+1}m/\delta$ spends
at most the remaining $\delta/2$. Rounding range
sizes up to powers of two gives fixed-length draws.
All computations use polynomial bit lengths in $N$
and $\log(1/\delta)$ by the determinant bound. Only
one hidden setting is needed on each followed
restriction.

\begin{lemma}[Two tests from the same ranks]\label{bl:recognize}
At a common setting of $O_q(a)$ scalars the following
events have bounded-degree nonvanishing tests, with
arbitrarily high probability over the public matrices.
\begin{enumerate}
\item In the edge question, the support is exactly the
exceptional edges.
\item In the vertex question, assuming no conflict
outside $S$, the support contains the essential sites
outside $S$ and contains no held, clear site outside $S$.
\end{enumerate}
The constants in the degrees and dimensions may also
depend on the fixed groups. The coefficients of
the polynomials and the intended assignments have
polynomial bit length.
\end{lemma}
\begin{proof}
In each projected space quotient by the columns of
$X$. For $d_h\ge 2$ the image span of $Q_h$ has dimension
$d_h$ by Lemma~\ref{bl:price} with one name.
Apply Lemma~\ref{bl:planes} to these spans and the
spans of the targets $Z$ modulo $X$. The hypotheses
are precisely the last two inequalities after subtracting
$\ell$. All other $Q_h$ already have rank at most one.
Pull the two forms back to the projected rows. Their
coefficients are the only further unknowns. The bit
bound in Lemma~\ref{bl:planes} applies since the
quotient and a basis of each of the indicated
spaces have descriptions of polynomial length. They
annihilate $X$, give each $Q_h$ rank at most one and
give every required $Z$ rank two.

\step{Edge test}
Let $c_{i,b}(v)$ denote the resulting two-entry
column of a site in this prescription. Both sites
of an edge have unit capacity in the edge question.
Use the polynomial
\[
   F_{uv}=\prod_{i\in D}\prod_{b\in\Gamma_i}
            \det\!\left[c_{i,b}(u)\ \ c_{i,b}(v)\right].
\] All factors are nonzero on an exceptional
edge. A purchase gives a zero column. On an edge of
actual type $i\in D$ the two ends have one common
multiplier relative to $\beta_i$, so they lie in one
$Q_h$ for that prescription and the product vanishes.

\step{Vertex test}
For a site $v$ outside $S$ let $Z_{i,b}(v)$ be
its closed network neighborhood with its pin
predecessors, taking all copies of a bundle.
Use $a_{i,b}(v)$ for the direct-source activation.
The corresponding polynomial is
\[
 G_v=\prod_{i\in D}\prod_{b\in\Gamma_i}
  \left(
       a_{i,b}(v)^2+
       \sum_{\{u,w\}\subseteq Z_{i,b}(v)}
           \det\!\left[c_{i,b}(u)\ \ c_{i,b}(w)\right]^2
  \right).
\]
Here $u,w$ denote individual represented elements.
Use the full public list of possible pin predecessors.
Inactive pins already give zero columns. Every essential
site passes. We verify that a clear held site fails
at least one factor.
\begin{itemize}
\item At an active edge use its type and the site's
actual multiplier. All held active neighbors and
active pin predecessors there are in the same $Q_h$
as the site. It has no direct access. The other held
neighbors hang from it. Modulo $X$ their columns lie
in the span of its bundle since all source access is
through that bundle or $X$.
\item Off the hull of a component with active edges,
all access to the closed neighborhood goes through
its unique attachment or $X$. If the attachment has
unit capacity this suffices. If protected it is clear,
and the preceding prescription at the attachment
gives the required rank bound. There is no direct
access or active pin at the off-hull site.
\item In a component with no exposures the columns
vanish modulo $X$. With a sole exposure in $S$ all
access passes through that one unit site or $X$.
For one exposed site outside $S$, use its conflict-free
choice of type and value, converting the latter to
a multiplier. There is no direct source there in
this prescription. Every entering pin lies in the
same $Q_h$, even if that set contains no physical
site. Thus every closed neighborhood here has rank
at most one.
\end{itemize}
The span assertions use the following elementary cut
fact. If every source path to a set meets a family
of columns $B'$, then linkage rank does not increase
on adding that set to $B'$. Truncate disjoint routes
at their first visits to $B'$. A projection and a
quotient preserve the resulting span containment.

A disjunction of polynomially many nonzero tests over
the rationals can use the sum of their squares.
Conjunction uses multiplication, here over a fixed
number of prescriptions. Hence both the degree and
the number of variables have the asserted bounds.
\end{proof}

Thus $R=\{v\notin S:G_v\ne0\}$ at this setting
satisfies~\eqref{bl:levels}. Lemma~\ref{bl:framebound}
bounds even the union of the purchases and defects
of the chosen witness. At each viable restriction the
greedy coefficient basis of Lemma~\ref{S:lem:basis}
retains this nonzero support and all its subsets.
Here one uses the actual support of the polynomial
test, which may be smaller than the set of purchases
and defects. This is the small-level description
needed in Theorem~\ref{lc:theorem}.
\clearpage
\unit{blockchoice}{Block rules and deterministic kernels for marked cycles}
\section{Two applications of the packing filter}\label{bl:sample}

We can do both selections in this section by
Lemma~\ref{ori:filter}. In one application the items
are incompatible vertices. In the other we also have
edges. Stating the oracle in terms of a probability
distribution makes the two applications comparable.
The distribution is given explicitly, so we need
no random draw from it.

\begin{lemma}[Possible vertices and possible edges]\label{bl:zero}
Suppose that vertex and edge items have bounded-degree
rational activation polynomials in $O(t)$ common
variables. The intended points have polynomial bit
length and an active edge always has active ends.
On a candidate set $I$, use the proposed vertices
$Q$ and the proposed edges with both ends in $Q$.
For all sufficiently large fixed $B$, suppose a
procedure either accepts these sets or produces a
rational probability distribution on these items.
Whenever $I$ contains every item active at an intended
point, the mass of its active items must be at most
$2/B$.

If the procedure runs at any fixed positive rate
in $t$ then at each such rate we can offer accepted
sets. Some offer contains all active vertices and
edges at any one intended point. If the procedure
is polynomial for $B=32D_0$, where $D_0$ is the
number of monomials through the activation degree,
one polynomial-time offer suffices simultaneously
for all intended points.
\end{lemma}
\begin{proof}
Apply the proof of Lemma~\ref{ori:filter} with
$B\ge2H$. In its calls all items active at a
represented point are still present, since their
multiplication maps are nonzero. Removing candidate
edges with missing endpoints loses none at such a
point. A returned distribution may give all other
items zero weight. In the defect inequality
\eqref{pts:defect} it therefore suffices to check
the mass bound for these represented points. The
same argument for the last-basis step of
Corollary~\ref{filt:pre} uses just the intended
points still covered by the current list. Initially
all of them are covered.

In the fixed-rate version choose the rate for the
number of calls first and the rate per call second.
If the procedure uses a randomized subroutine we
use its advertised distribution only on correct
calls. Amplify the subroutine against the public
bound on the number of calls and take a conditional
union bound. This extra error concerns computing
the distribution or the result of acceptance.
\end{proof}

\section{Isolating an unknown terminal set}\label{bl:isolate}

\begin{lemma}[Separating terminals given by polynomial tests]\label{bl:terminal}
Let vertex activations be as in Lemma~\ref{bl:zero}.
Suppose that at the point of interest a set of at most
$t$ vertices separates the active terminals, leaving at
most one in each component. Terminal deletion is
allowed. At any fixed rate in $t$ one can deterministically
offer sets of $O(t)$ vertices, one giving this
separation. In polynomial time one can give a single
set of $(t+1)^{O(1)}$ vertices working simultaneously
for all such points.
\end{lemma}

\begin{proof}
Use Lemma~\ref{bl:zero} with vertex items only. All
sites outside the current possible set $Q$ stay in
the graph for connectivity.
Write $B\ge 3$ for the fixed sampling constant and
suppose $t\ge1$. We either pack connected subgraphs
with $B$ specified distinct possible terminals, to
fractional mass at least $Bt$ with unit vertex loads,
or find a set of $O_B(t)$ sites leaving fewer than
$B$ possible terminals per component.

Give all vertices weight one and write $W$ for total
weight. For every center take shortest paths to its
$B$ nearest distinct possible terminals, counting both
ends in vertex distances. Use a union of least weight
over the centers. If no center reaches $B$ possible terminals,
accept with no removals. This procedure is a factor $B$ approximation
to the lightest connected subgraph in question, by
centering in an optimum. If the chosen weight is at
least $W/(4Bt)$, the scaled weights
$x_v=4B^2t\,w_v/W$ sum to $4B^2t$ and give every
such subgraph weight at least one. Otherwise record
the union and its $B$ terminals and double its vertex
weights. Put $L=\lceil\log_2\max(2,n)\rceil$, where
$n$ is the order. Stop if any vertex has been doubled
$2L$ times. For $m$ recordings at that stop,
\[
        2^{2L}\le n\exp(m/(4Bt)).
\]
Giving each recording weight $1/(2L)$ gives the
required mass and unit loads. There are at most
$2Ln$ doublings of sets.

In the packing case return the distribution obtained
by choosing a recording uniformly and then one of
its $B$ specified terminals uniformly.
The probability of meeting the hidden separator is
at most $1/B$. Otherwise at most one of the $B$ is
active, proving the $2/B$ mass bound.

In the scaled-weight case remove vertices with
$x_v\ge 1/(8B)$. In the remainder use inclusive
vertex distances in $x$. Choose a common radius
uniformly in $[1/(4B),1/(2B)]$. From each remaining
$u\in Q$ remove $v$ if this radius belongs to
\[
                  [\operatorname{dist}(u,v)-x_v,
                    \operatorname{dist}(u,v)] .
\]
Compute all distances before these removals. For a
given $v$ fewer than $B$ centers can contribute even
over the entire interval of radii. Otherwise their
paths to $v$ have total weight at most
$B(1/(2B)+1/(8B))<1$. Thus the probability of losing
$v$ is at most $4B^2x_v$. Including vertices removed
at the start, the expected size is at most
$(8B+4B^2)4B^2t$. Any remaining component
containing $u\in Q$ stays within the radius from $u$,
since the first step across the radius would lose its
endpoint. Such a ball has fewer than $B$ possible
terminals by the same path bound. This proves the
required size in expectation including the heavy sites.
Use a cheapest open interval between consecutive
critical radii to obtain that size deterministically.

Accept with this cut and the given $Q$. In each
accepted outcome, at most $t$ remaining components
can contain two active terminals, since each meets
the unknown separator. Test a component by summing
the squares of the products of two distinct possible
terminal tests in it. Lemma~\ref{S:lem:basis} offers
a linear list containing every positive component.
Add all its possible terminals, fewer than $B$ per
listed component, to the sites already removed.
At polynomial size use $B=32D_0$ in the same
procedure. Finding the nearest $B$ vertices uses
a sort of distances and no $B$-tuple enumeration.
Use the single level-$1$ set for the last support
selection. For $t=0$ no separation is needed.
\end{proof}

\section{Networks with a common list}\label{bl:uniform}

\begin{proposition}\label{bl:finish}
If the lists in each network equal its common admitted
set $D$, one can finish the compression step in
one-sided randomized $\rateK$ time. The lists elsewhere
may be arbitrary.
\end{proposition}

\begin{proof}
To start the vertex question we must secure its local
compatibility promise. A conflict has a positive test
in the owner data. For a fixed $i\in D$ and proposed
potential at $v$, failure uses either a live owner with
a forbidden path or incorrect product, or two live
owners with different $i$-names. Use the predicates of
Section~\ref{bl:raw} and multiply these failure tests
over the constantly many choices. With no exposures
the site is compatible. Compatibility persists if
owners are lost and the old name equalities and relative
gains on survivors are retained. The value at $v$
can be translated with that common name.

Take a normalized minimum with $S=\varnothing$ and
full eligibility. This normalization and the bound in
Lemma~\ref{bl:framebound} require no conflict promise.
If two conflicts survive in a network component, each
is exposed and on the active hull. Every clear exposed
site there can use the type and potential of its active
edges, so both conflicts are defects. Removing the
purchases and all defects therefore separates conflicts.
Use Lemma~\ref{bl:terminal} on the original networks
to obtain a linear set $S_0$ leaving at most one true
conflict per component, before any purchases.

Each component outside $S_0$ with its private pieces
passes alone. Apply Lemma~\ref{bl:few} with reference
set $A\cup S_0$. On a covering offer set aside all
unlisted components. They can be restored at no cost
by their tests. Retain the references, their virtual
links, all listed components and all network edges
between retained sites. At sites in $S_0$ keep their
own decorations. From each listed component ask for
the first conflict, with a last always-active record.
By Lemma~\ref{s:lem:first} all such first records
are covered in a linear total list. Add every proposed
site to $S_0$ to form $S$. All true conflicts still
present are now reserved. Keep the current links and
absences on $A\cup S$ as analytic restrictions, allowing
further purchases. This preserves the restorations
and the compatibility at all other network sites.
The old solution, with unnecessary purchases dropped,
shows affordability.

For clarity, fix the family of all normalized minimum
certificates on the retained instance with these
restrictions. Its targets consist of $S$, the network
purchases and the defects. By Lemma~\ref{bl:framebound}
each target has linear size. Restricting eligibility
to a set containing $S$ means intersecting this fixed
family with the condition that the entire target be
included. At any viable restriction the minimum cost
is unchanged. The exchange of Lemma~\ref{bl:price}
can be followed by normalization without creating
a defect, so its essential sites are precisely the
required intersection outside $S$.

On the ground set outside $S$ use
Lemma~\ref{bl:recognize} at each restriction, followed
by the basis construction there and
Theorem~\ref{lc:theorem}(\ref{lc:indirect}). These
operations need only the public network, the reserved
set and the remaining eligible sites. They never
enumerate the implicit restrictions. Use fresh matrices
for a witness fixed before each followed call, with
errors summed over the thinning steps. The result
is a family of linear lists, one containing the network
purchases of an affordable certificate with constant
success probability. Add $S$ and restore the set-aside
components using the retained links. Lemma~\ref{bl:base}
now covers the base purchases. Verify the resulting
lists on the original input by Theorem~\ref{bl:verify}.
\end{proof}

\begin{corollary}\label{bl:forced}
Theorem~\ref{bl:main} holds for singleton lists. In
particular we can compute up to a cap $k$ the minimum
number of vertices hitting all cycles using both colors
in a graph with edges colored in two colors. Parallel
edges of different colors give a mixed two-cycle.
Hitting all cycles using both colors also has a
randomized polynomial kernel by Section~\ref{bl:return}.
\end{corollary}
\begin{proof}
Use vertex insertion and Lemma~\ref{bl:localize}.
Every selected block already has a common forced type,
so Proposition~\ref{bl:finish} applies immediately.
For two colors use two trivial groups. The incidence,
path and block arguments include parallel edges, with
two parallel edges forming a cycle. Compute the optimum
by testing budgets through the cap and amplifying.
No call to a solver for arbitrary lists has been used.
\end{proof}

\closingpiece{292pt}
\begin{corollary}[Two colors for marked cycles]\label{bl:two-colors}
The forced-color case gives a second, one-sided randomized
$\rateK$ algorithm for \prob{Subset Feedback Vertex Set}
with both vertex and edge marks.
\end{corollary}
\begin{proof}
Subdivide every edge once. Give its path two different
colors if the edge is marked or has a marked end,
and two blue edges otherwise. Every path uses blue.
A cycle is mixed exactly when it projects to a cycle
meeting a mark. Both old and new vertices may be bought.
Replace a bought subdivision site by either of the old
endpoints, taking the union. Every original cycle
avoiding that union lifts to a surviving cycle.
Conversely an old solution suffices on the subdivision,
so the optima are equal. Theorem~\ref{sf:main} gives
the deterministic bound by another argument.
\end{proof}
\section{Making the exceptional edges visible}\label{bl:aux}

We return to networks whose lists can be larger than
their common set $D$. Apply the edge question of
Lemma~\ref{bl:recognize} to one minimum with its two
tie breaks. Call its exceptional edges red, and let $T$
be their endpoints. All other edges, including ones
incident to purchases, have zero test. The set $T$ may
be arbitrarily large. We need a second test that also
sees a small repair of the graph around $T$.

\begin{lemma}[Exposing the exceptional endpoints]\label{bl:two}
In the union $H$ of the original networks there is a
linear set $Y$ such that every simple path in $H-Y$
between two distinct surviving sites of $T$ uses only
red edges. Moreover $L=T\cup Y$ has bounded-degree
nonvanishing tests in linearly many variables with
arbitrarily high probability for the chosen minimum.
\end{lemma}
\begin{proof}
For a type $i\in D$ consider a connected component
of held type-$i$ edges with at least two sites incident
to held non-$i$ edges. Count all such sites of this
component. They have a common $i$-name and one common
multiplier relative to $\beta_i$, so are all counted
in the same $d_h$ of Lemma~\ref{bl:excess}. Even
if several components use one name, their counted
sites for this prescription are distinct. Charging
at most $2(d_h-1)$ when $d_h\ge2$ and summing over
types and multipliers gives a linear total.

Buy the old network purchases and all these counted
sites. A surviving path as in the statement using
a type in $D$ has a maximal run of one such type.
Each end of the run is incident to a different type,
either along the path or at its original red edge
at a terminal. Both ends would have been bought.
This proves a public linear upper bound $b\ge1$.

Choose a minimum such $Y$, of size $s$, breaking
ties by lexicographically minimizing
\[
  \left(\left|\{v\in V(H)-Y:
          \operatorname{dist}_{H-Y}(T-Y,v)=d\}\right|
                                  \right)_{d=0}^{|V(H)|-1}.
\]
Ignore unreachable vertices. The first coordinate
counts the surviving terminals. Use the linkage
rank $r$ from $T$ in $H$ with unit capacities, including
ends. We claim
\begin{equation}\label{bl:twoeq}
 r(Y)=s,\qquad
 v\notin T\ \Longrightarrow\
 \bigl(v\in Y\ \Longleftrightarrow\
          r(Y\cup N_H(v))\ge s+2\bigr).
\end{equation}
Any separator from $T$ to $Y$ is an alternative
repair since its restored purchases are unreachable.
This proves the first equality. More generally let
$C$ separate $T$ from $Y$ and possibly other targets.
At price $s+1$ we may spare any one $u\in C-Y$.
Every route to a restored purchase must pass through
$u$, so no such purchase is a terminal and neither
can it occur on a simple path between surviving
terminals. Both arms would have to use $u$. Hence
the replacement still works.

In fact no such separator at price at most $s+1$
can omit a member of $Y$. Otherwise some member of
$C-Y$ has finite distance from $T-Y$ in $H-Y$.
Indeed a lost purchase is reachable from $T$ avoiding
the other purchases by minimality, and its prefix
meets $C-Y$. If $|C|=s+1$, there are at least two
members of $C-Y$ and we spare one leaving a closest
member bought. If $|C|=s$ spare none. Write $d$
for that closest distance. A route first reaching
a restored purchase must already have passed through
the spared member, if there is one. Thus no distance
at most $d$ can be newly attained using a restored
purchase. At least one site at distance $d$ is lost.
This contradicts the distance tie break.

For $v\in Y-T$ a minimum separator to $Y\cup N_H(v)$
cannot contain $v$ since every approach first uses
a neighbor. Its price is therefore at least $s+2$.
Conversely every component of $H-(Y\cup T)$ has at
most one neighbor in $T-Y$, since a path through it
has a nonred edge. For $v$ in such a component, $Y$
and this possible neighbor separate $T$ from
$Y\cup N_H(v)$. This proves~\eqref{bl:twoeq}.

Use the masked source representation of
Section~\ref{bl:forms}, with one source leaf per site
activated by the sum of squares of incident red-edge
tests. Project to $b+2$ rows. Two generic forms killing
the columns of $Y$ preserve rank two in the quotient
on every required neighborhood simultaneously, by
the nonzero minors. The forms have polynomial bit
length by Lemma~\ref{bl:planes} with no spaces $V_h$. The test for $T$ or such a minor
therefore gives $L$. This uses the coefficients of
the two forms, with no variable for each member of
$T$ and no guess of $Y$.
\end{proof}
\section{Increasing the common set of types}\label{bl:induction}

We finish the search proof of Theorem~\ref{bl:main}.
Induct on the number of types, simultaneously for
all submenus of the fixed menu. A single type and,
independently, any number with singleton lists are
covered by Corollary~\ref{bl:forced}.

\begin{lemma}[One round]\label{bl:round}
Suppose the theorem holds for smaller menus. In the
unresolved networks we can offer linear sets $W$ of
sites and restrictions on edges outside $W$ with the
following properties.
\begin{enumerate}
\item Each block of a network minus $W$ either has
all lists restricted to $D$ or admits an additional
common type outside $D$.
\item With constant success probability some offer
preserves an affordable certificate, including the
previous restoration requirements.
\end{enumerate}
The cost is arbitrarily small in the exponent of $k$
at any fixed rate, with constants depending on that rate.
\end{lemma}

\begin{proof}
Take the common hidden edge tests and the tests of
$L=T\cup Y$ from Lemma~\ref{bl:two}. Treat all networks
with the same $D$ together, using their disjoint union
$H$. There are at most $2^q$ families. Throughout this
proof an edge being red means that its actual held
type lies outside $D$. Write $b\ge1$ for the public
linear upper bound on $|Y|$.

Apply Lemma~\ref{bl:zero}. At a call of the
procedure let $Q$ be the possible vertices. Among the edges with both ends in
$Q$ call the possible edges \emph{candidates}, discarding
from candidacy any edge whose list is contained in $D$.
We test two graphs, both on $Q$.
\begin{enumerate}
\item In $H_1$ keep just the candidate edges, each
with its original list restricted to types outside
$D$. This uses strictly fewer than $q$ types.
\item In $H_2$ color each edge within $Q$ according
to whether or not it is a candidate. Project each
component of $H-Q$ to a clique of noncandidate edges
on its neighbors in $Q$. Keep opposite-colored parallel
edges. Use the two forced colors as types with trivial
groups. A failure here contains a mixed cycle.
\end{enumerate}
Both are ordinary instances with all vertices deletable.
For $H_1$ use the induction hypothesis. For $H_2$
use Corollary~\ref{bl:forced}.

For any deletions in $Q$, the two-color test on
$H_2$ is exact for the coloring of $H$ in which
all edges meeting $H-Q$ are noncandidate. Indeed
the projection preserves both component partitions
on surviving sites of $Q$. In the two-shore incidence
forest test, every site outside $Q$ is a leaf edge
since its candidate component is a singleton. Removing
these leaf edges and isolated nodes does not change
acyclicity. This argument does not require independent
paths realizing the clique edges.

\paragraph{Where a failure can occur.}
Consider a step still covering the hidden point.
All remaining members of $L$ lie in $Q$ and all
remaining red edges are candidates. Remove $Y$ for
the analysis. Every edge between surviving members
of $T$ is red, and each component outside $T$ has at
most one neighbor in $T$, by Lemma~\ref{bl:two}.
These properties persist on $H_1-Y$ and $H_2-Y$.
In the second graph no projected component includes
a site of $Y$ or $T$. A projected noncandidate edge
between distinct surviving terminals or a path through
outside sites connecting them would lift to a forbidden
connection in the original graph.

On the surviving $T$ sites the first graph passes by
the actual exceptional types and the second uses only
the candidate color. Consequently in either graph
any failing biconnected witness avoiding $Y$ contains
no red edge and at most one vertex of $T$. Witnesses
through distinct surviving terminals are vertex-disjoint,
since the portions off the terminals attach singly.
All these statements hold also in induced prefixes.
Every failing witness has a candidate edge, by definition
in the first graph and by mixedness in the second.

\paragraph{The distribution for the filter.}
Use Lemma~\ref{bl:fraction} with threshold $Bb$ in
each graph. In the packing case assign each record's
weight to any one candidate edge of the record, then
normalize. At most $b$ weight meets $Y$ by the load
bound. On records missing $Y$ the selected edge has
zero activation. This gives active mass at most $1/B$.

In the remaining case the largest vertex-disjoint
packing of failures in either graph has size at
most $CBb$ for $C=8(q+2)$, by summing the fractional
lengths on its members. In any induced prefix let $Z$ be a
minimum deletion making the prefix pass. At most
$b$ sites of $Z$ lie on no failing block subgraph
of the prefix minus $Y$. Otherwise replace those
sites together by $Y$ in the prefix. Every failure
remaining would avoid $Y$ and have required one of
the replaced sites, a contradiction. Every other
member of $Z$ active for the vertex test lies in
$T-Y$ on a surviving failing witness. Such witnesses
at different active members are disjoint. Thus
\[
                        |Z\cap L|\le(1+CB)b .
\]
Compute minima up to $M=\lceil B(1+CB)b\rceil$.
If either graph has optimum larger than $M$, some
vertex-induced prefix has optimum exactly $M$, since
inserting one vertex increases the optimum by at
most one. Find such a prefix and
return the uniform distribution on a minimum there.
Its support is in $Q$ and its active mass is at
most $1/B$.

If both prices are at most $M$, accept and take
the union of the two deletions as $W$. Off $W$
each block is monochromatic by the second test. In a
candidate block the first test supplies a common
admitted type outside $D$, with the old types in $D$
still admitted. Keep its original lists. In every
other block restrict all edges to $D$. No true
exceptional edge is lost on the covered branch.
There is no restriction at $W$. We can check the
block properties directly. The minimum calls have
a linear cap at fixed $B$, so the induction and the
forced-list algorithm meet the cost requirement of
Lemma~\ref{bl:zero}. This proves the lemma.
\end{proof}

\closingpiece{292pt}
\paragraph{Termination and probability.}
Promote $W$ to owners and apply Lemma~\ref{bl:localize}
again to the unresolved networks, carrying their private
components with them. Each descendant lies in one block
covered by Lemma~\ref{bl:round}. In the first alternative
the lists are now uniform. In the second the common
set grows by at least one, since the old and new
labelings restrict to subgraphs. Already uniform
networks can be left alone. Previously imposed
requirements use only the surviving owner relations.
Each round may use a fresh minimum subject to them.
The process therefore ends within $q$ rounds, after
which Proposition~\ref{bl:finish} completes the step.

The same argument works on the identical graph throughout
a compression step. A site put aside is promoted, never
charged as a compulsory purchase. The search is verified
on the original lists, including when an earlier more
restrictive choice helped to locate a domain. For a
fixed menu the number of stages along a compression
step and the recursion depth are bounded in terms of
the menu alone. At any requested positive rate allocate
a fraction to each stage, choosing the rates in later
calls after the earlier linear factors have been fixed.
The minimum calls of the filter use either a
strictly smaller menu or the independent forced-list
case. Polynomial factors remain of degree independent
of the rate.

Amplify the selection steps for one followed branch,
and the whole compression step to failure probability
at most $1/(10(n+1))$ per vertex prefix. Internal
minimum computations can be amplified against their
capped number of calls. Test every positive answer
by block recognition. Union bounds and effective
interleaving of the fixed rates, with summable error
over the indices of the interleaving, prove
the time and success bounds in Theorem~\ref{bl:main}.

\section{A polynomial kernel for the block rules}\label{bl:pre}

For preprocessing we cannot afford even the recursive
minimum calls of Lemma~\ref{bl:round}. In exchange
we may promote polynomially many sites. This changes
the role of the edge test. Instead of trying to locate
the vertices incident with the exceptional edges we
can run the two auxiliary tests on the whole network.
The only information we need about $Y$ in
Lemma~\ref{bl:two} is its existence and size.

\begin{lemma}[A polynomial round]\label{bl:polyround}
Suppose the number of owners in
Section~\ref{bl:local} is polynomial in $k+1$.
In polynomial time one can construct a single set
$W$ of polynomial size in $k+1$ and one restriction
of the lists as in Lemma~\ref{bl:round}. If the
current description has an affordable certificate
obeying its inherited requirements, the result
preserves one with high probability. This construction
does not call a solver for any deletion problem.
\end{lemma}
\begin{proof}
Use one preferred certificate for the edge question
as in Section~\ref{bl:frame}. Form the public edge
polynomials of Lemma~\ref{bl:recognize} for all
networks. Condition on their support being realizable
as the actual exceptional edges. As before call these
edges red. In each family of networks with the same
common list $D$, take the whole union $H$. By the
first part of Lemma~\ref{bl:two} there is a set $Y$ of
size at most $b$, with $b$ polynomial in $k+1$.
Every path of $H-Y$ between two distinct surviving
ends of red edges uses only red edges. Here the
linear bound of that lemma is in $k+|A|+1$ for
the current owner set $A$. Take $b\ge1$.

Apply Corollary~\ref{filt:pre} to the edge activations
with threshold $h=16D_0$, where $D_0$ is the dimension
of the coefficient rows at their fixed degree. This
is polynomial in $k+1$. At a trial set $I$ of
candidate edges discard those with lists contained
in $D$, which can never be red. Form
\begin{enumerate}
\item the graph of the remaining candidates with
lists restricted to the types outside $D$,
\item the network graph $H$ with the two forced
colors candidate and noncandidate.
\end{enumerate}
No vertex is omitted. With $D$ the full menu
one may finish immediately. In the two tests
use Theorem~\ref{bl:approx} with budget $hb$.
Both times this costs polynomial time.

\step{The distribution when a test returns a packing}
Assume the candidate set still contains every red
edge. Any failing block subgraph in either test
that avoids $Y$ contains no red edge. Indeed in
$H-Y$ put $T'$ equal to the surviving ends of the
original red edges. Edges between sites of $T'$
are red. A component off $T'$ has at most one
neighbor in $T'$, since a path through it cannot
use red edges. Thus any block containing a red edge
lies wholly on $T'$. The original certificate gives
a common allowed type and gains on that block of
the first graph. In the second graph all its edges
have the candidate color.

Each failing subgraph contains a candidate edge.
Assign the subgraph's packing weight to any one
such edge. Total weight assigned to red edges is
at most $|Y|$, by the unit loads. Normalizing by
the mass greater than $hb$ gives the required
active fraction, at most $1/h$. The proof applies
to every intended setting still covered at the
current step. This is precisely the last-basis
calculation in Corollary~\ref{filt:pre}.

\step{The accepted lists}
If both tests yield deletions, take their union
for $W$ in this family. The second surviving graph
has monochromatic blocks. Each candidate block
therefore admits an additional common type by
the first test. Retain the old lists in these
blocks. Elsewhere, off $W$, restrict to $D$.
No red edge has been restricted. The union over
the at most $2^q$ families has polynomial size.
The only possible failure was in the public
rank representations.
\end{proof}

\subsection{From a modulator to one purchase set}\label{bl:prepool}

\begin{theorem}[A polynomial domain for a block certificate]\label{bl:set}
For a fixed menu there is a randomized polynomial-time
algorithm returning a set $P^\star$ of $(k+1)^{O(1)}$
vertices. On a positive instance, with probability
at least $2/3$ this set contains a minimum deletion.
\end{theorem}
\begin{proof}
Cap $k$ by the order of the input and test zero
directly. Assume first all lists nonempty. At each step
we preserve some minimum through $k$ subject to the
current conditions. Start with Theorem~\ref{bl:approx}
at $b=k$. Its packing certifies a negative answer,
in which case any domain suffices. Otherwise take
the returned deletion set as the initial owner set.
There is no vertex insertion in this construction.

\step{Localize with polynomially many owners}
In Lemma~\ref{bl:localize} there are now only
polynomially many different guards in $k+1$.
A guard specifies one owner, or two owners with
a possible type and relative product, or a pair
which must share a name. For one guard repeatedly
choose a deepest available projected subtree,
select its top and exclude that top. All the
chosen subtrees for this guard are disjoint,
by the rooted-tree argument of
Lemma~\ref{hw:lem:pierce}. If the number would
exceed $k+|A_0|$, ignore this guard. It cannot be
active. Take the union of the selections for all
other guards. It hits all required projections,
without any knowledge of the live owners or their
potentials. The branch closure and promotions
of Lemma~\ref{bl:localize} are still polynomial.
For Lemma~\ref{bl:few} use the identical test on
the isolated component nodes.

Apply Lemma~\ref{bl:polyround}, promote $W$ and
localize again. As in Section~\ref{bl:induction}
each descendant is finished or gains a common
type. We reach uniform lists after at most $q$
rounds. At each step the number of owners is at
most a fixed polynomial in the previous number
plus $k+1$. The bounded number of compositions
is essential for the final size bound.

\step{Find the reserved sites}
Use Proposition~\ref{bl:finish} up to the construction
of $S$, with the single-set version of
Lemma~\ref{bl:terminal}. The parameter for that
lemma is the polynomial bound on purchases plus
defects from Lemma~\ref{bl:framebound}, increased
if necessary to count the owner data. There is
at most one true conflict in each remaining
component. The single-set version of
Lemma~\ref{bl:few} leaves polynomially many
components to inspect. For each, use the first
conflict test as before, taking the union of
the level-one offers. There is also a direct
implementation. In the order of candidate sites
keep the first coefficient row increasing the
span, and repeat whenever the span grows. All
rows before the first true conflict vanish on the
hidden point, so its row must have been kept.
This gives polynomially many reserved sites.

\step{Make sites ineligible one by one}
Now keep the same implicit family of normalized
minimum certificates as in
Proposition~\ref{bl:finish}. At every viable
restriction compute the polynomials of
Lemma~\ref{bl:recognize} for the vertex question.
Their common support contains every essential
site outside $S$ and has the polynomial bound
of Lemma~\ref{bl:framebound} plus $k$. Use the
level-one construction of Lemma~\ref{S:lem:basis}
with this bound. The union of its offers is
polynomial in $k+1$. If a still eligible site
outside $S$ is omitted, make one such site
ineligible and repeat. Some minimum certificate
avoids both a purchase and a defect at this site.
This is the single-set argument in
Theorem~\ref{lc:theorem}(\ref{lc:indirect}).
It stops with polynomially many eligible sites.
None of the imposed constraints at the references
has to be guessed. Restore the components set aside
in Proposition~\ref{bl:finish}.

\step{Include the base payments}
Keep all owners as well. For the base components
use the polynomial selection for
Lemma~\ref{bl:few}. Within each selected component,
Lemma~\ref{bl:base} uses a bounded number of
first-live-contact queries, adaptively. In one
query only the first occurrence of each owner can
be the answer. Enumerate the polynomially many
possible answers and the empty answer at each node
of this bounded-depth computation. For each
resulting transcript include the payments of the
cheapest representatives of all signatures, as
in that lemma. Each costs at most one interior
vertex. This completes $P^\star$. Every replacement
used at most the old cost, and solving the original
problem on $P^\star$ only removes options. Thus the
old minimum is attained on the domain.

For initially empty lists use the gadget in
Section~\ref{bl:setup} and retain just the original
sites of the resulting domain. At least two intact
paths would remain if neither end were paid for,
and after an end is bought all payments on the
interiors can be undone.

Use fresh randomness in each application of the
rank representation. Conditional on the preceding
successful steps, one witness can be fixed before
the current matrices are drawn. There are at most
$q$ rounds and at most the input order plus one
eligibility calculations on the expanded graph.
Use failure probability below the reciprocal of
three times an upper bound on the number of calls.
On any failed public check one can return an empty
domain. All time and size caps hold also on
unfavorable samples. A union bound proves the
probability assertion.
\end{proof}

\subsection{Returning to the original menu or marked problem}
\label{bl:return}

\begin{proof}[Kernel assertion of Theorem~\ref{bl:main}]
Make the circuit of Theorem~\ref{bl:verify} on
$P^\star$. Conjoin the bound on the number of
purchases, capping it by $|P^\star|$. Existence
of an accepting input is a problem in $\mathsf{NP}$
of length polynomial in $k+1$. Whatever the random
matrices, every accepting choice corresponds to a
deletion set in the original graph. On a positive
instance Theorem~\ref{bl:set} supplies a domain
supporting a solution with probability at least $2/3$.

For clarity we give the last reductions. Use the
usual polynomial reduction to \prob{Vertex Cover}.
For the resulting graph and budget $K$ cap $K$
by the graph order. A positive instance recognized
from the cap alone can be returned directly.
\begin{enumerate}
\item For arbitrary lists on the fixed menu, give
every edge the empty list. An edge must then lose
an end. If nonempty lists are required and two
types are available, use $K+2$ two-edge paths per
edge, with singleton lists of two distinct types
and identity gains as in Section~\ref{bl:setup}.
This also returns an instance of hitting all cycles
using both colors.
\item For a single nontrivial group, replace each
edge by a triangle construction. Retain the edge
and add $K+1$ private common neighbors of its ends.
Give the retained edge a nonidentity gain in one
direction and its inverse in reverse, and all new
edges identity gains. Two surviving ends leave a
nonidentity triangle through an unbought neighbor.
A vertex cover leaves a forest. For the subset
version mark all vertices, or all edges if only
edge marks are used.
\item For Subset Odd Cycle Transversal take the
same graph with all sites marked. A surviving
triangle is odd, while a forest passes. The case
of a trivial group alone and no prohibitions always
passes and has a constant return.
\end{enumerate}
All these returns are polynomial in the size of the
circuit. The budget after the reduction to Vertex
Cover can be larger than the input budget. This
proves the randomized kernel bound for the general menu
and Corollary~\ref{bl:forced}. For the marked problems the
direct return of Section~\ref{dk:sec:return} also keeps the
original budget bound.
\end{proof}

\paragraph{Sources of randomness.}
The circuit, the approximation and the selection
of owner contacts are deterministic. For the general
menu, the kernel uses random matrices in the two rank
tests. Its search algorithm also uses the random restrictions of
Theorem~\ref{lc:theorem}(\ref{lc:indirect}) and
calls to the smaller search problems. In both
constructions the final test is on original
purchase decisions. For example, even a failed
rank calculation cannot certify a false positive
instance of Subset Odd Cycle Transversal.

\section{Deterministic search for two types}\label{md:start}

In a marked instance each surviving block must avoid all marks
or balance the gains. We can postpone this choice when building
the list of possible purchases. A cut vertex may carry both
choices, one on each side. We call such a vertex a
\emph{switch}. A replacement may move a switch without buying it.
Preserving how the two sides meet will allow many replacements
to be made independently.

\begin{theorem}[Deterministic search with two types]\label{md:thm:main}
For arbitrary lists on two fixed types, decision and recovery take
deterministic $\rateK$ time. This includes \prob{Subset Odd Cycle
Transversal}, \prob{Subset Group Feedback Vertex Set} over a fixed
finite group, and hitting all cycles using both colors in a
two-colored graph.
\end{theorem}

\paragraph{Two ways to reach polynomial order.}
On a graph of order polynomial in $k+2$ we can afford the
exact path matrices of Section~\ref{val:matrix}. We still have
to shorten the lists, since naming $k$ arbitrary vertices of a
polynomial kernel can cost $\Theta(k\log k)$ bits. We do this
for all two-type inputs in Sections~\ref{md:sec:switch}
and~\ref{md:sec:small}, then use Theorem~\ref{bl:verify}.

For the two marked problems, start with the polynomial kernel
of Theorem~\ref{dk:th:main} and go directly to
Section~\ref{md:sec:switch}. Its construction uses the contact
reductions of Section~\ref{md:sec:contact} but needs none of
the large-graph search procedure.

For arbitrary lists we give a separate reduction to polynomial
order. Either a long path lies mostly in one block after any
allowed losses, or there is a small region with a short boundary.
In the first case we remove one held position. In the second we
compute exact matrices just within the region and replace it,
retaining contacts that survive one interior purchase. This
route can spend $2^{O(\log^2(k+2))}N^{O(1)}$ time.

\step{Conventions for the reduction}
Use the loopless multigraph convention of Section~\ref{bl:setup}.
In particular, two parallel edges form a cycle. For the marked
problems use the given group and a trivial group. Identical parallel requirements
can be collapsed. Read path products on actual edges, using the
underlying simple graph only for unlabelled connectivity.
We keep empty lists as pair constraints during the descent.
With two types the certificate of Lemma~\ref{bl:count} can
be drawn as a bipartite forest. Each vertex is an edge between
its two component names, including isolated names. A name admits
a common left translation of its potentials. A virtual link
records a shared name and relative gain. Retain such links on
surviving ends throughout each comparison.

We use Lemmas~\ref{bl:path} and~\ref{bl:restore} to summarize
a passing piece by single-contact tests and path tests between
different live contacts. When testing extension of an exterior,
its edge types and the virtual links just specified are fixed.
Only the deterministic parts of the preceding constructions are needed.

\subsection{A path with many surviving positions}\label{md:sec:path}

\begin{lemma}[A small boundary or a persistent block]\label{md:lem:path}
For \(s\ge2\) take \(b\) a sufficiently large polynomial in \(s+2\).
Put
\[
 L=10^5\lceil\log_2(b+2)\rceil,\quad m=\lfloor b/(16L)\rfloor,\quad
 t=(L+2)(s+1),\quad e=(2s+4)t+s.
\]
Given a graph \(H\) of order greater than \(2D+b\), where \(D\ge b\),
one can find in deterministic polynomial time either
\begin{enumerate}
\item a set \(I\) with \(D<|I|\le2D+b\) and \(|N_H(I)|\le b\),
where the neighborhood is external, or
\item a simple path with \(m\) designated positions \(W\) such that
after at most \(s\) vertex losses, a block of the remaining graph
contains all but at most \(e\) of \(W\), counting the lost positions.
\end{enumerate}
\end{lemma}

\begin{proof}
First test a graph \(J\) with \(b\) terminals \(T\). Seek a partition
\(U,C,V\) with no \(U,V\) edge and
\begin{equation}\label{md:eq:split}
|U\cap T|>|C|,\qquad |V\cap T|>|C|.
\end{equation}
Alternatively we certify that after every \(|C|\le b/(4L)\) deletions
one component contains at least \(b-L|C|\) terminals. If two components
meet \(T\) take the zero separator. Otherwise work in the component
with terminals.

Give sites lengths \(x_v\ge0\) summing to one. Use inclusive vertex
distances \(d(u,v)\), with \(d(v,v)=x_v\). Maximize
\(D_*=b^{-2}\sum_{u,v\in T}d(u,v)\) by linear programming. For each
start \(u\in T\) take one distance variable per site, fix its value
at \(u\), and use \(d(u,v)\le d(u,w)+x_v\) for each orientation of an
edge \(wv\). Use actual shortest distances at the resulting lengths.

If \(D_*\le4096\lceil\log_2(b+2)\rceil/b\), assign length \(1/|C|\)
to each member of a nonempty set \(C\) and zero elsewhere. For \(r\)
surviving terminals and largest surviving count \(a\), at least
\(r(r-a)\) ordered pairs have distance at least \(1/|C|\). The claimed
bound follows since \(r\ge b-|C|\). At zero use connectivity.

Otherwise, suppose a ball of radius \(D_*/8\) about a terminal \(u\)
has at least \(b/2\) terminals. At a radius \(\rho\ge D_*/8\) cut all
sites with \(d(u,v)-x_v\le\rho<d(u,v)\). This separates the inner
sites from the surviving outer ones. The integral of the cut size
is at most one. By summing the triangle inequality the integral of
the number of terminals at distance greater than \(\rho\) is at least
\(3bD_*/8\). At some radius the cut is smaller than one quarter of
that outer count. The two sides satisfy \eqref{md:eq:split}.

In the other case take a uniform radius in \([D_*/32,D_*/16]\) and
a random permutation of the terminals. At \(v\) take the first
center \(u\) with \(d(u,v)-x_v\le\rho\), if any. Cut \(v\) if
\(d(u,v)>\rho\), otherwise assign it to \(u\). A surviving assigned
site has no unassigned neighbor or neighbor in a different cell,
by considering the earlier center and the distance inequality.
Surviving terminals are assigned and every cell has fewer than
\(b/2\) terminals. In distance order the \(j\)-th center, when
qualifying, has probability at most \(1/j\) of being first.
Its cutting interval has length at most \(x_v\). The expected cut
has size at most \(32(1+\ln b)/D_*< b/16\).
Choose the best interval between critical radii, then fix the
permutation by conditional expectations. When the prefix has no
qualifying center, the first is uniform among the remaining
qualifying centers. These are polynomial rational calculations.
Combine cells until at least \(b/5\) terminals are included. There
are fewer than \(7b/10\) on this side and \eqref{md:eq:split} holds.

\step{Descent}
Start with \(I=V(H)\), \(B=N_H(I)\). While \(|I|>2D+b\), test
\(J=H[I\cup B]\), padding \(B\) to \(b\) terminals from \(I\).
After \eqref{md:eq:split} choose a larger of \(I\cap U,I\cap V\). Its order exceeds
$D$ since the split uses at most $b$ separator vertices. On the \(U\) side its new boundary lies in \(C\cup(B\cap U)\),
of size less than \(b\). If the interior had not shrunk then the
opposite terminals were all old boundary vertices, forcing a smaller
actual boundary for an unchanged interior. Hence we progress.

\step{From the stack to one block}
In the connectivity case run depth-first search in the component
containing \(T\). When \(\lfloor b/3\rfloor\) terminals have finished,
the current stack is a simple path separating finished from
undiscovered vertices. Use \(m\) terminals on the stack if possible.
Otherwise there are more than \(b/4\) terminals on each side, so a
separator of fewer than \(m\) vertices from \(T\) to the stack,
allowing endpoints, would contradict the guarantee. Take a linkage
to \(m\) distinct stack positions \(W\). After \(s+1\) losses at
most \(t\) of \(W\) can miss the major component, by the surviving
linkage.

After fixing at most \(s\) losses, in the block incidence tree of
the large component orient each site toward the incident block
leading to the large side after one further loss of that site.
Orient the other incidences toward the site. At a sink block each
branch beyond an attachment has at most \(t\) positions. A surviving
path segment meets at most two outside branches if it meets the
block, and at most one otherwise. There are at most \(s+1\) segments,
at most \(t\) positions in other components and at most \(s\) lost.
This gives the bound \(e\).
\end{proof}

\subsection{Removing one site on the path}\label{md:sec:large}

Start by taking both ends of a maximal matching of empty-list
pairs into $A$. Reject if the matching has more than $k$ edges.
On the remaining graph use Theorem~\ref{bl:approx}. Its packing
also justifies rejection. Otherwise add the returned vertices to
$A$, leaving a passing graph $H=G-A$. Thus $|A|$ is bounded
by an effective polynomial in $k+1$.

Take the path outcome of Lemma~\ref{md:lem:path}. The position
to remove must be chosen before we know which type is used in
the large surviving block. We first determine the types for
which we need to perform this calculation. The choices of
the polynomial thresholds are given in Section~\ref{md:sec:finish}.

\step{Which type can the large block use?}
Take the block \(B_0\) in \(H\) containing all but \(e\) of \(W\).
Choose a type \(i\) admitted by \(B_0\). If the other type \(j\)
is admitted too, put \(Z=\varnothing\), \(J=B_0\) and allow both
types for the removal below. Otherwise take the positions of
\(W\cap B_0\) in path order, in full groups of \(2e+4\) consecutive
positions, dropping a short remainder. The spans are vertex-disjoint
and stay in \(B_0\).

Try each group whose span permits \(j\) on every edge. Use the gains
along the span to assign relative values on the group. In a temporary
copy of \(B_0\) add a clique there forced to \(j\) with these relative
gains. Use the approximation at budget \(k\). A packing rejects only
this trial. On the first returned deletion \(Z\), take the large block
\(J\) of \(H-Z\). Both blocks contain at least $m-e$ positions of $W$.
They share at least two, so $J\subseteq B_0$ by containment
of each new block in one old block.
At least two group positions lie in \(J\). The forced link between
them puts \(J\) in a block admitting \(j\) in the augmented survivor.
It still admits $i$ in the original graph, so we can allow both
types. Discard all temporary edges. We use $Z$ only as an
additional modulator. Its size may exceed $k$.

If all trials fail, put \(Z=\varnothing\) and \(J=B_0\), allowing only
\(i\) for the removal. Indeed in any solution \(X\) through the budget,
the large block of \(H-X\) cannot use \(j\). There are more than
\(e+k\) full groups. At most \(e\) miss a position of that block and
at most \(k\) spans meet a purchase. A remaining span lies in the
block, so if it had type \(j\) all its proposed links would be valid
virtual links. The corresponding trial could not have failed. This
reasoning imposes no type on the other edges of the network.

\step{A small set of references}
Put \(A'=A\cup Z\). Every component off \(J\) in \(G-A'\) incident
to \(J\) attaches to it at one host. Its other contacts go to \(A'\).
In a witnessing optimum keep virtual links on \(A'\). Temporarily
drop the host contacts before applying Lemma~\ref{bl:few}. At most
\(k\) interiors meet a purchase. For the untouched ones take a
spanning forest of the owner connections they supply, using at most
\(|A'|\) interiors to realize its edges. Each remaining untouched
interior has all its live neighbors connected outside it, so passes
the owner-only test. A polynomial set of hosts \(S\)
covers every owner-only failure. For each possible failure guard, keep all
its hosts if its number of failing components is within the bound.
If larger, this guard cannot be active. In fact the bound for an active guard is $k+|A'|$ by the
purchased interiors and the spanning forest just counted.
The guards use one or two
owner IDs, a type and a finite product, or a missing name equality.
The algorithm does not know the active guards.

At every host outside $S$, move any private payments to the host
and restore the private interiors at \(A'\) alone. This costs no
more. Keep \(S\) and all its material in the exterior. The network
is \(J-S\) with references \(R=A'\cup S\). An \emph{exposure} from
a site is a direct contact to a live reference or a path to it through
the site's private material. Read these paths even at bought hosts.
All owner-only tests here are promises preserved on keeping the old
links among surviving references.

Among minima keeping the reference links and absences, with no
private purchase at any remaining host, prefer the fewest held
non-\(i\) network edges in the
one-type outcome. In the two-type outcome minimize the number of
sites meeting both network types. For either permitted default \(a\),
a nonempty component of the held network edges of the
opposite type meeting an $a$-edge has
an exit in its own type to a live reference. Otherwise recolor it
to \(a\). Every cycle using a changed edge was pure, and it could
leave that component only through a corresponding exit. Internal
cycles work in the new type. This removes an opposite edge or a
meeting without creating a new meeting.

The large block remaining after removal of \(Z,S\) and the actual
purchases in \(H\) lies in \(J\) by overlap on \(W\). Its actual type
\(a\) is permitted, also in the one-type outcome by containment in
the large block of \(H-X\). Choose its name \(h\) and multiplier
\(c\) relative to the public labeling \(\beta_a\) of \(J\).
Write \(z=(a,h,c)\) for this hidden label.

\begin{lemma}[One target per position]\label{md:lem:one}
One can find a position \(v\in W\cap V(J-S)\) that on a positive
input can be kept in an optimum with a single permitted type and
value on every surviving network edge at \(v\) and every exposure
from \(v\).
\end{lemma}
\begin{proof}
An exposure to \(x\) is contrary if \(x\) does not have name \(h\)
at \(a\), or some exposure path to \(x\) does not permit type \(a\)
with product \((c\beta_a(v))^{-1}z_a(x)\) at its host \(v\).
Give each contrary site direct source access. Write \(X_L\) for
the network purchases. Let \(M_z\) consist of held sites on edges of
label \(z\) which also have an opposite network edge or a contrary
exposure. Put \(F_z=X_L\cup M_z\).

There are at most \(|R|\) members of \(M_z\). At a meeting take its
site edge from \(h\) to the opposite name, which reaches a reference
by the exit property. At a remaining disagreement the owner has a
different name, since a common name would force the correct path.
Take the first edge away from \(h\) along its private route. That
edge belongs to the host or its private part. These edges are distinct
and lead to different branches of the forest off \(h\), each with a
reference.

Bidirect the network with unit site capacities. Give each tested
position \(v\) a sink-only shadow \(v^*\) reached from its closed
neighborhood, with direct access also at a contrary position.
We claim that
\begin{equation}\label{md:eq:one}
\begin{aligned}
 \operatorname{rk}(F_z)&=|F_z|,\\
 \operatorname{rk}(F_z\cup\{v^*\})&=|F_z|
       &&\text{on an ordinary site of the large block outside }M_z,\\
 \operatorname{rk}(F_z\cup\{v^*\})&>|F_z|
       &&\text{if the removal described below is impossible.}
 \end{aligned}
\end{equation}
Here the second line concerns sites in the surviving large block.
Such a site uses \(z\) on all held network edges and has no contrary
access. Every approach to its closed neighborhood meets \(F_z\).

\step{Paying for a cut}
For a failure of the first line take a cheaper cut \(Y\) to
\(F_z\). For the third take a cut of size \(|F_z|\) to \(F_z\)
and the shadow. The first line rules out paying the shadow itself.
At direct access there is a separate route to the shadow. Otherwise
the cut separates the entire closed neighborhood, and cannot include
\(v\) by minimality, since all predecessors are targets.
Let \(D'\) be the sites neither reachable nor cut. No old purchase
is reachable. In the shadow case \(v\in D'\).

Restore \(D'\) at \(z\), provisionally buying \(Y\). Spare every
member of \(M_z\cap Y\) at its old labels. Each \(g\in M_z\cap D'\)
meets the opposite type, since a contrary position cannot lie in
\(D'\). Follow the opposite run to an exit in that type. Its final
site is contrary, as the owner cannot share both names with \(g\).
Thus this run hits \(Y\). Spare its first cut site. It was held and
cannot be a second member of \(M_z\), since two such sites on this
run would have the same two names.

In the incidence forest remove the old edges at these switches
\(g\). Set aside \(D'\) and the decorations of its sites and of
newly purchased hosts, retaining the old
name nodes and the virtual links on the surviving exterior.
The additional savings are in distinct resulting trees away
from \(h\). Join the \(a\)-name of each such site to \(h\), translating
its tree to fit at that one site. Restore \(D'\) with fresh opposite
names. This introduces no cycle. Every surviving network edge leaving
\(D'\) fits, since it goes to a saved site. The exposures
there are compatible, and the owner-only tests restore the decorations,
including at bought hosts. We have paid at most \(|Y|-|M_z|\) in
place of \(|X_L|\). At equality the tested site can be restored
at one label. This proves \eqref{md:eq:one}.

\step{Making the choice publicly}
The bound in~\eqref{md:eq:one} refers to a fixed hidden label
$z$. We can make the selection without knowing the name $h$.
Use a separate calculation for each permitted type and multiplier.
For each reference one possible bundle of source-only vertices
serves all its exposures if it is live with a different name.
For a live reference of the same name use one possible bundle per
potential, serving the sites of path violations. Use
\(k+|R|+4\) sources per bundle, including arcs to the direct shadows.
Contract all disabled sources in the hidden query by their trivial
paths. The public rank $r_0$ is bounded by the source count
$O_\Gamma((k+|R|+1)^2)$.
Only one element per item, the shadow, is used in this gammoid.

All positions at which removal is impossible extend the hidden query
of \eqref{md:eq:one}. At most \(e+|R|\) positions in the tested set do so.
In a uniform summand of rank \(e+|R|+1\), add a distinct element for
each item. Exclude all other successful items in this summand to make
any one of them a unique extension. The deterministic selection
of Koana and Kumabe~\cite[Theorem~1.5]{cover} retains all such items. Represent the
uniform summand by complete bipartite routing and use Corollary~1.4
there on the disjoint union, with common scale and error at most
\(1/(8(r+1))\) for \(r=\max\{r_0,e+|R|+1\}\). Pad by loops if
needed. This uses at most
\(2\max\{r_0,e+|R|+1\}^2\) per case. The union over the constant
number of cases misses a tested position by our choice of constants.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=.92cm,y=.83cm,every node/.style={font=\small}]
 \foreach \i in {0,...,11}{
  \ifnum\i<11 \draw[mist,thick] (\i,0)--(\i+1,0);\fi
  \fill[ink] (\i,0) circle (1.8pt);}
 \foreach \i in {1,5,9}{
  \draw[ocean,very thick] (\i,0)--(\i+2,0);
  \foreach \j in {0,1,2}\fill[ocean] (\i+\j,0) circle (2.4pt);}
 \draw[ocean,thick,dashed] (5,0)..controls(5.55,1.2)and(6.45,1.2)..(7,0);
 \node[ocean,above] at (6,.95) {temporary forced link};
 \node[below] at (2,-.08){first span};
 \node[below] at (6,-.08){tested span};
 \node[below] at (10,-.08){next span};
\end{tikzpicture}
\parbox{.93\linewidth}{\small\itshape
Only the trial graph receives the extra links. On an intact span in
the surviving block, their relative gains are already forced if that
block uses the tested type.}
\end{center}
\step{The graph operation}
Take an unretained position \(v\). Impose the owner-only restoration
tests on the private pieces at \(v\). A failed one-owner test forces the owner to be bought. For a pair use an edge listing exactly the types working
on all its paths with one common product. These conditions suffice
by Lemma~\ref{bl:restore}.

For every possible neighbor \(x\) through the decoration or by a
direct edge, including network neighbors, retain the permitted types
working on every such path from \(v\) to \(x\) with one product
\(g_{x,a}\). An empty list forces \(x\) absent. Between distinct
neighbors \(x,y\) put the common types with gain
\(g_{x,a}^{-1}g_{y,a}\). Remove \(v\) and its private material.
Lemma~\ref{md:lem:one} gives a witnessing solution in which the new
edges are virtual links.

Conversely each live neighbor proposes the pairs consisting of its
type-name and the implied value \(z_a(x)g_{x,a}^{-1}\) at \(v\).
The added edges give pairwise intersection. Such lists have size
at most two and are bipartite by type. They have a common member
since the only pairwise intersecting two-element obstruction would
be the three pairs of a triangle. Use this member at \(v\), giving it a
fresh name in the unused type. With no live neighbor restore it alone.
Restore the private pieces by the owner tests and the prescribed
paths with \(v\). In both directions retain the synthetic links
through the last private insertion. This lifts with no new payment.
\section{A small region and its exterior}\label{md:region}
\subsection{Contact edges under one failure}\label{md:sec:contact}

To return a small graph at the same budget, an interior vertex
retained in that graph may itself be bought. We will need a reduction
valid under one such failure, even at very large degrees.

\begin{lemma}[Six contacts]\label{md:lem:six}
Let \(D\) be a graph with root \(s\), and let contact edges \(tx\)
go to a new vertex \(x\). Fix a type and a requested product.
A simple path in \(D\) from \(s\) followed by a contact is bad if
it forbids the type or gives another product. At most six contacts
preserve the existence of a bad path after at most one vertex
failure in \(D-s\). An inclusion-minimal preserving set works and
can be found in polynomial time.
\end{lemma}
\begin{proof}
In a minimal set of \(m\ge7\) contacts, each \(e_i\) has a failure
\(y_i\) after which it alone can end a bad path. An empty failure
cannot distinguish one member since deletion creates no bad path.
All \(y_i\) are distinct. Every bad path ending through \(e_i\)
visits all \(y_j\) for \(j\ne i\).

Take the portion \(P\) in \(D\) of a bad path to \(e_1=t_1x\)
avoiding \(y_1\). List the other \(r=m-1\) failures along \(P\)
as \(v_1,\dots,v_r\). Possibly \(v_r=t_1\). A detour between two
positions of \(P\) has its interior off \(P\). It bypasses the
positions strictly between its ends.

\step{A detour bypasses three listed failures}
For each \(j<r\), deleting \(v_j\) still connects \(s\) to \(v_r\)
because the bad path distinguishing \(v_j\) visits \(v_r\). Therefore
it connects \(s\) to \(t_1\), giving a detour around \(v_j\).
If none bypasses three failures, take detours around \(v_1\)
and \(v_{r-1}\). The first ends no later than \(v_3\) and the second
starts no earlier than \(v_{r-3}\). Their intervals share at most
one endpoint. If the interiors intersect, their union off \(P\)
gives a detour between the two extreme ends. Otherwise make the
two replacements independently. Each single replacement and their
combination followed by \(e_1\) must be good, since they avoid a
different contact's distinguishing failure. Compare the double
replacement with each single one, cancelling equal prefixes and
suffixes on their respective sides. Both original subpaths must
admit the type with the replacement products. This makes the original
path good, a contradiction.

\begin{center}
\begin{tikzpicture}[x=.93cm,y=.78cm,every node/.style={font=\small}]
 \draw[ink,thick] (0,0)--(10,0);
 \draw[ocean,very thick] (1.4,0)..controls(2.3,1.65)and(7.7,1.65)..(8.6,0);
 \node[ocean,above] at (5,1.2) {one detour};
 \foreach \x/\lab in {0/{s},3/{v_j},5/{v_l},7/{v_q},10/{t_1}}{
   \fill[ink] (\x,0) circle (2.2pt);
   \node[below] at (\x,-.08) {\(\lab\)};}
 \draw[ocean,line width=1.3pt] (4.86,-.17)--(5.14,.17) (4.86,.17)--(5.14,-.17);
 \foreach \x in {1.4,8.6}\fill[ocean] (\x,0) circle (2.5pt);
\end{tikzpicture}
\end{center}
\step{The three failures are impossible}
Delete the middle of three bypassed failures \(v_j,v_l,v_q\)
in that order. The detour connects \(s\) to \(t_1\) avoiding both
outer failures. All \(s,t_1\) paths must give the requested product
when followed by \(e_1\). Hence their full block route \(H\) admits
the type with consistent potentials. Each outside branch in that
component attaches at one site.

A surviving bad path to the contact distinguished by \(v_l\) visits
both outer failures. Let \(w\) be its endpoint before the contact.
Use \(a=w\) if \(w\in H\), and otherwise use the attachment of its
branch. The path up to \(a\) lies in \(H\) and the rest before the
contact avoids \(H\). Neither outer failure is in \(H-\{a\}\).
Indeed a vertex of that block route avoided by an \(s,t_1\) path
cannot disconnect \(s\) from another remaining site on the route.
One could replace the prefix to \(a\) with the same product avoiding
that failure, still ending at a bad contact, a contradiction.
Thus both outer failures equal \(a\) or lie in its one branch
containing \(w\). The original prefix from \(s\) to \(v_j\) and
the suffix from \(v_q\) to \(t_1\) still exist. Both must contain
\(a\), although they are disjoint.

The path test of Lemma~\ref{bl:path} checks every contact after each of the
possible failures. Remove redundant contacts successively.
\end{proof}

\begin{lemma}[Sparsifying contacts]\label{md:lem:bundle}
Let \(C\) be passing, and \(U\) a set of \(q\) terminals outside it,
with no edges among the terminals in this local graph. Assume
\(C+x\) with its contacts passes for each \(x\in U\). In polynomial
time one can keep \(O_\Gamma(q^2)\) actual contacts preserving
extension after at most one deletion in $C$ to any exterior
on the held terminals. Fix the exterior edge types and keep any
required equalities of exterior names with their relative gains
as virtual links. Distinct names may merge and each disconnected
type component may be translated. The graph $C$ may be disconnected.
\end{lemma}
\begin{proof}
Handle the terminals in succession. When reducing \(x\), put
\(D=C+(U-\{x\})\) with the current contacts. For each other terminal
\(s\), take the contacts of Lemma~\ref{md:lem:six} for each type and
product. Also preserve whether \(s\) can reach an \(x\)-contact
under at most two vertex losses in \(D-s\). This uses a constant
number of contacts by Lemma~\ref{bl:reach}, treating the occurrences
as distinct always-live identifiers. Keep the union for \(x\).
If it is the only terminal, the hypothesis allows dropping all its
contacts.

Fix an internal deletion or no deletion. Connectivity on the terminal
positions is unchanged even after one more vertex loss. With \(x\)
lost the two interiors coincide. Otherwise use the reachability
guarantee from each surviving terminal. If the old graph fails
and the new one passes, a failing block contains \(x\) and some
other terminal \(s\), since \(C+x\) passes alone. Those two terminals
remain in a common block, by connectivity and the additional-failure
test. Every type and product had a violating \(s,x\) path. All these
violations persist by Lemma~\ref{md:lem:six}, which is impossible on
a passing block.

When both graphs pass, for every connected terminal pair all universal
path requirements agree. For pairs involving \(x\) this follows from
Lemma~\ref{md:lem:six}. For another pair \(s,t\), any lost path uses
\(x\). Whether \(x\) belongs to the block route hull from \(s\)
to \(t\) is unchanged. Outside it a single attachment separates \(x\)
from both remaining ends, allowing loss of an end, whereas inside
there are two arms meeting only at \(x\). If the smaller graph has
a universal type and product on \(s,t\), the labeling of that hull
supplies compatible universal conditions on \(s,x\) and \(x,t\).
They hold in the larger graph and cover the lost paths.

The additional-failure information also says which terminal-pair
routes share a block. For two routes in one component, their sets
of block nodes are disjoint exactly when deleting one site, possibly
an end, leaves no component containing a remaining end of each pair.
Use the block incidence tree. A shared block retains a connected
remainder reaching an end of each pair, and disjoint block routes
have a separating site.

To see sufficiency replace one connected component at a time, keeping
the rest as exterior. Freeze the exterior edge types by singleton
lists. First insert virtual links for any old name equalities that
must persist, with their relative gains. Distinct old names may
merge. Absolute potential frames are free. Use a demand for each direct exterior edge on
its contact terminals and for each pair adjacent to one component of
the exterior with those terminals removed. The corresponding exterior
path forces its own type and product on the entire interior route.
The overlap data prevent assigning conflicting types to one block.
The universal path data ensure admission and the prescribed products.
Choose the other block types freely and propagate on the block tree.
In each exterior component with two or more such contacts, the
block hull joining them fits in one type with the old relative gains.
The hanging branches keep their prescribed types by
Lemma~\ref{bl:restore} with singleton exterior lists. Single attachments are free.
This lifts with the exterior types fixed, since attachment uses only
translations of disconnected parts. Apply the lifts in reverse order.
\end{proof}

\step{Many ordinary owners and two poles}
In a base piece of Section~\ref{bl:poles} impose the owner-only restoration
tests by synthetic edges and unary requirements. Let \(A\) be the
ordinary owners incident to this piece before losses and \(Z\)
its at most two poles. Let $A_0\subseteq A$ consist of the
owners passing their unary tests. All others are forced absent.
Each pole passes individually since it came from a passing body.
Apply Lemma~\ref{md:lem:bundle} to $U\cup V$ for each
$U\subseteq A_0$ with $|U|\le 2$ and each $V\subseteq Z$.
The union has size $O_\Gamma((|A|+1)^2)$.

After at most one interior loss, fix a successful exterior certificate
including the synthetic links. By the lemma it extends when we
restore all contacts at the surviving poles and at any set of at
most two live ordinary owners. A failing block upon restoring everything
would therefore use contacts from at least three ordinary owners.
Their synthetic clique is in the block and has one prescribed type
with consistent products. A failure of that type on the block gives
a violating path between two such owners. Split at intermediate
ordinary owners. Some segment violates its required type or product,
and closes with the synthetic link at its ends. That violation already
used contacts of at most two ordinary owners, a contradiction.

When a solution pays for two or more interior sites, buy all poles
instead and use the imposed restoration test at the ordinary owners.
This explains why one interior loss in Lemma~\ref{md:lem:bundle} suffices.

\subsection{Replacing a small region at the same budget}\label{md:sec:local}

\begin{lemma}[Replacement with deletable exterior vertices]\label{md:lem:local}
Let \(I\) induce a passing graph and have all its outside neighbors
in \(B\). Put \(p=k+|B|+16\). Using only the interior and its
incidences to \(B\), one can replace it by a graph on \(p^{O(1)}\)
sites in time \(2^{O(\log^2(|I|+p))}\) in addition to reading
the input. For every exterior with
all sites buyable, the answer through budget \(k\) is preserved,
and an accepting solution lifts at no greater price.
\end{lemma}

\begin{proof}
First retain one copy of each identical parallel record, charging
separately the time to read the local input. This preserves all
deletion sets since an omitted copy can use its representative's
type and product. Edges within $B$ belong to the exterior.
Replace an empty interface list by $k+2$ internally disjoint
two-edge paths. On each path force the existing types $1$ then $2$,
with identity gains. Removing the owners leaves only pendant edges.

\step{The local domain}
Follow the proof of Theorem~\ref{bl:set}, starting with \(B\) as owners in place of
the initial approximation, with exact scalar representations on
the local graph. We spell out the relative use of that argument.
Fix a minimum through budget in the full graph for the proof.
The subtree guards use only one or two owners and the finite type
and product data. The disjoint projections, promotions, private
restorations and base with at most two poles are those of
Lemma~\ref{bl:localize}. Retain the reference links on surviving ends.
For a nonuniform network use the polynomial-size packing filter
in Lemma~\ref{bl:polyround}. For two types one promotion and relocalization
suffice. The conflict and reserve selection is unchanged.

In the uniform vertex step retain the whole final eligible set,
including all sites where a defect is still permitted. At each
restriction only one omitted permission is removed. The price
inequalities of Section~\ref{bl:prices} can be applied to an optimum in the
whole graph. Any site of an unexamined exterior route between
selected names can be bought in a price comparison. The hidden
reference links survive on remaining ends. The computations
need none of those routes, operating only on the local networks
and their contacts. In particular the argument would require
revision for a protected exterior.

For both steps use the interpolation of Gurjar et al.~\cite{gammoid}
with the specialization and rank truncation of
Sections~\ref{val:matrix}--\ref{val:projection}. All dimensions of
the coefficient selections are polynomial in \(p\). For $n=|I|+p$, all auxiliary networks have order
$n^{O(1)}$ and the construction of the matrices takes
$n^{O(\log n)}$ bit operations. Use a separate projection
for each successive family of tests, as specified in
Section~\ref{md:sec:small}. The remaining linear algebra is
polynomial in these dimensions and bit lengths.
No linear-list thinning is needed here.
For the base use the polynomial component selection and bounded-depth
transcripts of Lemmas~\ref{bl:few}--\ref{bl:base} and Section~\ref{bl:prepool}. Retain the
cheapest placements for the indicated signatures. The number
of transcripts is polynomial since at each stage an answer is an
owner ID or the empty answer.

\step{Making the unlisted sites pure}
A clear site on the active hull in Section~\ref{bl:frame} already has one
incident type and agrees with its live exposures. Give each hanging
part at such a site the same type, aligning with the common network
labeling. At a listed site use any incident mode. A component with
only one exposure uses its compatible type, or a common type aligned
at a sole reserved site. A component with no exposure is free.
Use the exposure normalization in Section~\ref{md:sec:switch} at
unreserved hosts. The same normalization works at a forced type,
since the first edge out of a host into the network is then forced.
Keep old equalities at clear sites. Each unlisted network site
now has one label. At every held unreserved host we retain links
to all its live exposed owners. A final pole purchase in a base
only removes requirements.

\step{Turning the domain into a graph}
Keep the references and the eligible sites. Impose the restoration
tests of all set-aside components. For each unreserved host impose
the owner-only tests of its private components, and use the symbolic
edge to each exposed owner listing the types and gains working on
every exposure path. Each such edge with both ends held is a
valid virtual link in the witness. Conversely these links give
exactly the pair tests involving
the host. The original decoration alone passes. A private piece
at a reserved or promoted host can be treated as a base with that
one pole.

A connected component of unlisted uniform sites must take a common
label. For each neighbor \(x\), intersect the allowed types of all
its incidences, keeping type \(i\) only if they require the same
multiplier \(z_i(x)\delta_{x,i}\). With a contact of product \(g\)
from \(v\) to \(x\), the offset is
\(\delta_{x,i}=g^{-1}\beta_i(v)^{-1}\). Restrict a forced network
to its one type. An empty list forces \(x\) absent. For a pair \(x,y\)
add the edge with common types and gain
\(\delta_{x,i}\delta_{y,i}^{-1}\). The pairwise intersection argument
of Section~\ref{md:sec:large} gives the common label in every reduced
solution. This restores the component and then its decorations.
At one or zero neighbors the pair tests are vacuous.

For each of the polynomially many explicit base pieces retain the
contacts from Section~\ref{md:sec:contact}. Let \(D_1\) consist of their
interior ends and all the proposed interior purchase sites of that
base. In the passing graph of the base itself apply
Lemma~\ref{md:lem:bundle} again, using \(D_1\) as terminals and the rest
as interior. Edges within \(D_1\) stay. Run the lemma for no lost
terminal and for each of the \(|D_1|\) single losses, taking the
union. This uses \(O_\Gamma((|D_1|+1)^3)\) incidences even though
an interior candidate can have arbitrarily high degree.

\step{The remaining block trees}
In each passing component off \(D_1\), prune the block incidence
tree to the subtree spanning its contact sites. Retain the contact
sites, the branch nodes and all subtree neighbors of a retained block
node. Replace each retained block by a clique on its retained sites
with precisely the full block's admitted types and products. Between
retained sites a chain of nonbranching blocks with common types
becomes an edge with those types and the products in order. Without
a common type use a two-edge path of distinct forced types and
arbitrary gains. Keep as its middle vertex one real internal
articulation, which exists in this case. The number of retained
positions is linear in the contact count by the tree degree sum.

The covered optimum buys only positions of \(D_1\) here. Intact
blocks give their clique labels. A segment on a surviving cycle
has one common type. A segment with no alternative end-to-end path
can take arbitrary admitted modes on its blocks. Conversely every
payment in the shortened graph has an original ID. A surviving
clique of size at least two dictates an admitted type on the original
block after deleting the paid sites. At most one remaining site gives
a single attachment. Expand edges in their assigned types. An intact
mixed segment is a bridge connection. When broken at the retained
articulation its two parts attach separately. The same applies
to a chain with a missing end. Reinsert all pruned material at its
old attachment when present.

With at most one base payment the second contact selection now
lifts, then the first one. With more payments use the pole substitution
instead. Restore all other omitted material while keeping the
synthetic links, then remove those links. All added unary requirements
and empty pair lists can use the budget gadgets of Section~\ref{md:sec:finish}.
This bounds the returned order by a fixed polynomial in \(p\) and
proves the two implications.
\end{proof}
\section{Two labels at a cut vertex}\label{md:sec:switch}

We turn to the remaining task, deterministic search when the order
is polynomial in \(k+1\). We first describe a local exchange. Its
scope is the two-type vertex question of Proposition~\ref{bl:finish},
after the reserve has been chosen. The compatibility promise
holds even at a bought unreserved site.

Fix one minimum under the inherited requirements, preferring first
more bought references and then more pairs of surviving references
sharing a name, summed over types. In the second preference allow
any additional virtual reference links consistent with a certificate.
Call a name at a surviving reference \emph{distinguished}. The
preferences compare global solutions, before the later restrictions
on local payments. Include virtual links between all pairs of
surviving references that share a name. At strict improvement we
may disregard the later restrictions. At equality, a replacement
used to avoid a necessity must still obey them.

\step{States}
For each network with common type set \(D\), fix potentials
\(\beta_i\) for each \(i\in D\). Remove reserved sites to the exterior,
keeping incident edges as instructions. A label \((i,h,b)\) means
name \(h\) and potential \(b\beta_i(v)\) at site \(v\). A held site
takes one label, or two labels of different types. We call the latter
a switch and put an edge between its names in the incidence forest.
A single label contributes just a leaf. Adjacent held sites must
share a label. Each active instruction must have a label present
at its site if held.

At an unreserved host, survival of an exposed owner
activates its list.
For each possible type with common product \(g\) on all the exposure
paths to \(x\), its option is
\[
               (i,h_i(x),\,z_i(x)g^{-1}\beta_i(v)^{-1}).
\]
Use one instruction per original owner at a host. Treat each edge
to a reserved site separately. A two-label instruction always has
its underlying names joined in the forest by its exterior transmitting
site. Later, when freezing another network site, its labels give an
instruction on every neighbor.

\step{Exposure normalization}
Fix a held unreserved host $v$ with a live exposure. By
compatibility all its live exposed owners share the name of a
common option. Set aside the private pieces and direct owner
contacts of $v$. The retained virtual links for that name connect
the owners in the remaining exterior, even across different pieces.
If \(v\) is disconnected from them, join it by one compatible link and
translate to fit. Otherwise close an exterior path to an exposed
owner by each of its exposure paths. This forces a common type
and product at that owner. With multiple owners, their incidence
stars and that of \(v\) pairwise intersect and hence share a name.
Use the resulting links and restore the pieces by Lemma~\ref{bl:restore}.
Repeat at all such hosts. The old reference links and their
relative gains persist. A forced network edge at the start of an
exterior path forces its type. Conversely, the label description
and the private restoration tests lift by the same argument.

Choose one realizing label for each held adjacency and each active
instruction at a held site. Drop unused switch incidences. A run is
a connected set of sites sharing one label, maximal for that property.
We can require every run meeting a switch to have an instruction
using its label. Otherwise use the opposite type throughout the run,
keeping the opposite names at the switches. These names are in
different trees after removing the old switch edges. Identify them,
translating to fit a common network multiplier. This removes a switch
without creating any and preserves old demands. The global preference
precludes a merger of two distinguished names. Thus at termination
all switch endpoints are distinguished. A pure component with no
instruction can use any distinguished name of its type. With no
surviving reference the networks can simply be restored.

After freezing an exterior the same normalization applies to a run
in a piece, using the new instructions. Since the labels now have
distinguished names, an exitless run cannot meet two switches.
At a single switch use its other label. This only drops an edge of
the forest. This local observation permits restrictions on the old
switch pairs themselves.

\step{Torso}
The record is the set of purchases and switches. It has size at
most \(k+2|R|\), where \(R\) is the reference set. Forbid a site
by requiring it to stay at a single label. For each connected set
of forbidden sites that forms a component of the forbidden subgraph,
complete its neighborhood to a clique and transmit its instructions
to all remaining neighbors. This is exact on viable restrictions.
The old live instructions there admit one common label. The remaining live
neighbors' sets intersect each other by the clique, and intersect
each instruction by transmission. The bipartite pairwise
intersection rule supplies a common label. It restores the omitted
component without adding a switch. Deduplicate copies of each
instruction at a site. When comparing with an exterior reassignment,
an entire name translates together and a removed transmitter loses
its requests. Earlier common labels remain available.

\subsection{A local necessity and its price}\label{md:sec:price}

Freeze a core and consider one remaining piece, turning contacts to
the core into instructions. Give the piece its old price and permit
only its own former pairs of switch names, with no repetition.
Different pieces use disjoint sets of edges in the same forest. Their
local realizations therefore combine. Call a site \emph{locally necessary} if every realization
obeying the current restrictions buys it or uses it as a switch.
We call these sites the local necessities.
Work after the torso operation. Use one normalized realization, with
purchases \(X\), \(\ell=|X|\), and at most \(m\) switches.

For each type and multiplier \((i,b)\) use one unit source \(p_h\)
per distinguished \(i\)-name. Give it access to sites receiving
the option \((i,h,b)\). A site with any active instruction lacking
an option at this type and multiplier gets direct access, still
subject to its own capacity. Bidirect the physical edges. Set
\[
 Q_h=\{p_h\}\cup\{v:(i,h,b)\text{ is present at }v\},\qquad
 M_h=\{\text{switches in }Q_h\},\qquad m_h=|M_h|.
\]
Take \(J\) from the names with \(m_h>0\), write \(Q_J=\bigcup_{h\in J}Q_h\)
and \(p=\sum_{h\in J}m_h\). For a local necessity \(v\) with no direct
access use \(Z=N[v]\cup\{p_h:p_h\to v\}\), taking only pins entering
\(v\) itself.

\begin{lemma}[The cost of a compulsory switch or purchase]\label{md:lem:localprice}
In this one-pin graph the ranks satisfy
\begin{equation}\label{md:eq:price}
\begin{aligned}
 \operatorname{rk}(X)&=\ell,&\qquad \operatorname{rk}(X\cup Q_h)&\le\ell+1+m_h,\\
 \operatorname{rk}(X\cup Q_J)&\ge\ell+p+1\quad(J\ne\varnothing),&
 \operatorname{rk}(X\cup Q_J\cup Z)&\ge\ell+p+2 .
\end{aligned}
\end{equation}
The last inequality permits empty $J$ and concerns a local
necessity $v$ without direct access in this prescription.
\end{lemma}
\begin{proof}
For the upper bound use \(X\cup M_h\cup\{p_h\}\) as separator.
Consider a minimum cut \(Y\) witnessing any lower-bound failure.
Its price is at most \(\ell-1,\ell+p,\ell+p+1\), respectively,
with \(J=\varnothing\) for the first. Let \(L\) be the sites neither
reachable nor cut. No old payment is reachable and the tested site
in the last case is in \(L\), since all possible predecessors are
targets. Indeed, releasing $v$ from a minimum cut could
give a first new approach only through such a predecessor.
Call all names in \(K'=\{h:p_h\in Y\}\supseteq J\) \emph{selected},
including those outside \(J\). Thus \(K'\) may be nonempty when
\(J=\varnothing\). Every active instruction in \(L\) offers a
selected name in this prescription.

When \(K'\) is empty restore \(L\) uniformly. If the cut costs
\(\ell+1\), spare one site of \(Y-X\) and use one of its labels
throughout \(L\). No instruction acts inside and no switch is
introduced. Otherwise pay the whole cut. This gives an improvement
or avoids the necessity.

Suppose \(K'\) is nonempty. Save the cut pins and all cut members of
the \(M_h\) with \(h\in J\). For \(M=L\cap\bigcup_{h\in J}M_h\)
this saves \(|K'|+p-|M|\) positions. In the global incidence
forest remove the switch edges of \(M\), leaving tokens at their
opposite ends. Write \(h_C,t_C\) for the selected-name and token
counts in each resulting tree. At least \(|M|+1\) trees contain a
selected name or a token, since each removed edge has such an end
on each side.

For each tree with tokens but no selected name save another site.
Take an associated switch in \(M\) and follow its opposite run
toward an instruction using that label. Spare the first cut site
there. If the instruction were reached within \(L\), it would also
offer a selected name, joined to that opposite name by its exterior
transmitter. This contradicts the choice of tree. The extra savings
are distinct, and none has a selected old \(i\)-name.

Temporarily remove \(L\) and pay the rest of \(Y\). Within a tree
with selected names spend up to \(h_C-1\) more positions to put
them in different trees, retaining name nodes as placeholders.
Take a site edge on a connecting route. Owners, reserve sites,
base vertices and exterior network sites can all be bought in the
global comparison. For a private site buy its host and set aside the
private part for restoration at the owners. Bypassed pure sites are
leaves and are unnecessary for separating distinguished names.
This comparison can disregard frozen placements. If a saved site
is subsequently bought it is charged here.

Identify the separated selected names, preserving potentials.
Join to them the \(i\)-name of each extra saving in its separate
tree, translating so that the saved site fits the prescribed
multiplier. If the site had no \(i\)-label simply add one there.
Give the entire restored part \(L\) the merged label. Its instructions
and surviving adjacencies fit. The price replacing \(\ell\) is at most
\[
 |Y|-|K'|-p+|M|-\#\{C:t_C>0,\ h_C=0\}
                    +\sum_{C:h_C>0}(h_C-1)
       \ \le\ |Y|-p-1 .
\]
The middle failure is impossible. The last forces equality,
so the first preference rules out buying another reference.
Virtual links preserve all old same-name reference pairs.
Merging distinct distinguished names would strictly increase
the pair count. Thus \(K'=\{h\}\) and no extra saving has another
old \(i\)-label. No further separation is needed. The switch edges
of \(M\), if any, form a star at \(h\). Removing them leaves their
opposite ends in distinct trees away from \(h\). Each token thus
restores its own old pair at a pure site on the same opposite run.
The exterior is unchanged and \(v\) is held and pure, a contradiction.
\end{proof}

\step{Few controls for many pieces}
Suppose each piece has at most \(t\) payments and switches together.
There are \(l\) pieces. The transmitting sites use \(M\) symbols with
one state per symbol, including reference data and the actual states
of the frozen sites that use individual symbols. The symbols and
their occurrences are public and their values are hidden. We claim
that \(O(t(M+l))\) hidden scalars suffice for simultaneous tests
of fixed degree whose support contains all local necessities and
lies within one record per piece.

Use an exact transfer on a universal graph. For each prescription
use a public range of name indices, with a source per possible
name, and one entry vertex per symbol shared across the pieces.
Include every possible name-to-symbol arc. After that entry, arcs
lead to the physical positions of its options in the pieces.
Use separate direct source leaves for contrary finite flags.
Subdivide each controlled entrance arc privately so disabling it
amounts to omitting a vertex. There are no arcs back from a piece
to the symbol layer.

Use the scalar construction after Lemma~\ref{val:ranks}
on the diagonal and arc pattern. Its single evaluation preserves
every matched square minor, including those in all induced
subgraphs. Normalize the diagonal to one. In each such subgraph
the matrix is invertible by the diagonal matching, and its inverse
has the linkage property by the complementary-minor argument
of Section~\ref{bl:forms}. Deleting controlled entrance vertices
thus selects a subgraph of one public matrix.

\step{A common integer projection}
Project the source rows to $2t+3$ rows, enough for
\eqref{md:eq:price} since $\ell+p\le t$. We need a single
specialization valid at every mask, also when an earlier rank test
supplies the mask. Consider a rational matrix with both dimensions
at most $s$ and at most $B$ bits per numerator and denominator.
Clear denominators by their product. Each entry now has magnitude
at most $2^{(s^2+1)B}$. In the projection
$P_{ij}=(j+1)^i w^j$ of Section~\ref{val:projection}, any independent
set of $d$ columns survives on the first $d$ rows as a polynomial
in $w$, by the unique least-weight row basis. In Cauchy--Binet
there are at most $2^s$ terms. Expanding both determinants in a
term gives the uniform coefficient bound
\[
           C=2^s(s!)^2(s+1)^{s^2}2^{s(s^2+1)B}.
\]
Take $w=C+2$. The leading term dominates, independently of the
cleared denominators. This takes polynomially many bits in $s,B$.
Applying this projection to the common graph lets every piece read
the same vector for a symbol.

At the hidden setting a symbol's vector is its name's projected
column times the nonzero weight through its enabled entrance.
Two symbols with the same name give proportional vectors. The
algorithm uses one unknown vector of length \(2t+3\) per symbol.
Physical columns are public linear combinations of these vectors
times the finite option flags, plus the direct-source contributions
times their flags. The latter flags check whether the type and
multiplier occur in each active instruction. No unknown name-code
equality is needed for them. For a pin predecessor supply the
corresponding symbol vector times its flag. Only spans are used,
so the scalar multiples do not matter. There is no hidden loss of capacity at a symbol.
Its only enabled entrance comes from a single pin, which could
supply at most one disjoint path even without the shared entry.
No path traverses two pieces. Restricting the targets to one
piece and the pins therefore implements exactly the required
one-pin graph.

Quotient by $X$ separately in each piece.
For $m_h>0$ the upper bound and the singleton lower bound
in~\eqref{md:eq:price} give dimension $1+m_h$ for the span
of $Q_h$ after taking the quotient. If $m_h=0$, the upper bound
alone gives dimension at most one.
Apply Lemma~\ref{bl:planes} using \eqref{md:eq:price}. Two forms per prescription give rank at
most one to each \(Q_h\) and rank two to every required \(Z\).
Their \(O(t)\) coefficients per piece are the remaining variables.
At each site multiply over the prescriptions the sums of squares
of the direct-access flags and all two-row minors on the closed
neighborhood and the site's own pin predecessors. A pure site fails at its
own label, since the held neighbors and active predecessor pins are
in its class and the paid columns vanish. Every necessity passes.
This proves the claimed support and control bounds.
\section{Thinning by small independent choices}\label{md:sec:small}

Here \(K=O(k+|R|+1)\) bounds the number of reference controls and
the size of a record, with constant rescalings. Fix the allowed
switch pairs of one normalized preferred realization. At each stage
we preserve a record at that price and those reference data, allowing
any subset of its pairs. We use a fixed arbitrarily small positive
rate in \(K\). The independent restrictions follow the approach
of Lemma~\ref{tc:alternative}. A list has to contain one realization. The algorithm
is not asked to recognize it.

\step{Available tools}
A support of size \(O(a)\) given by fixed-degree nonvanishings in
\(O(a)\) variables can be covered at level \(j\) by lists of length
\(a(a/j)^{O(1)}\), with log work and log list count
\(O(j\log(2a/j))\) apart from input polynomials, by Section~\ref{chap:support}.
For a fixed-size row of sites triggered by such a nonvanishing, a
minimal subhitter of a hitter of size \(a\) is covered the same way.
Use the degree-\(a\) root polynomial vanishing on its IDs, and test
for a single hit by multiplying the trigger by evaluations at the
other members. These are fixed-degree tests in the shared coefficients.

Initially, if needed, use the one-piece support of
Section~\ref{md:sec:price} on the union of the uniform networks with
the same menu. A constant number of charts for the menus suffices since
the public labelings supply their own offsets. Take \(t=O(K)\).
Use level one and remove just one unrepresented permission, then
recompute, until the eligible ground has polynomial order in \(K\).
The number of support variables is polynomial in \(K\) for this
use. Rebuild the global torso from the original reference instructions
before freezing. After freezing, local restrictions act on a second
torso inside each piece. Lift the local torsos first, then the global
one. Identical instructions can be deduplicated at a destination.

In a round let \(n\) be the remaining eligible count and
\(u=\lceil\log_2(n/K)\rceil\), above a sufficiently large constant
cutoff. Thus \(u\le\log^{O(1)}(K+2)\). One round reduces the count to
\(K u^{O(1)}\) with log work and branching bounded by
\begin{equation}\label{md:eq:cost}
O(K/u^4)+\log^{O(1)}(K+2).
\end{equation}
Input polynomials are understood. The exact transfer computations
on graphs of polynomial or quasipolynomial order in \(K\) fit
the second term.

\subsection{A bound on the number of marks in each piece}

Apply the deferred layout of Section~\ref{mv:delay} with marks \(F\)
consisting of the purchases and switches. Components outside \(F\)
have one label. A public offer has a set \(Z\) of at most \(K\)
sites and a core \(W\) off \(Z\). On a covering choice \(Z\subseteq F\).
We freeze these sites in their old states, without charging a
deletion for a switch. A symbol at each core site predicts its label.
Split symbols by the constant number of menus so that their defaults
are admitted. The symbol count and the number of errors off \(F\) are
\(K u^{O(1)}\).
Each component \(I\) off \(W\cup Z\), called a piece, has at most
\(b=u^{O(1)}\) neighbors in \(W\). Adjacencies to \(Z\) give instructions.
A dummy vertex adjacent to the graph, counted as a mark and a name
for this layout and then dropped, handles disconnected inputs.

We need one strengthening of that layout,
\begin{equation}\label{md:eq:light}
|F\cap I|\le t_0=u^{O(1)}
\end{equation}
on every piece. This follows from two extra guesses. Put
\(s_0=\lceil u^8\rceil\). In the initial depth-first tree of the
layout, name one vertex of each inclusion-minimal light child subtree
containing more than \(s_0\) marks. They are disjoint. Enumerate all
sets of at most \(K/s_0\) names, on the same fixed tree. Each omitted
peripheral subtree now has at most \(s_0\) marks and the old bound
\(d=u^{O(1)}\) on contacts to unpaid positions.

In the original path order before any identifications give a position
one unit for its own mark, plus \(|F\cap C|\) for each adjacent
peripheral \(C\). Total weight is at most \(K(d+1)\). Scan the path,
marking a position and resetting the counter whenever its inclusion
brings the count since the previous mark to at least \((d+1)s_0\).
Guess these at most \(K/s_0\) positions. Before routing, add their
quotient vertices as roots. The claims for sides missing the roots
only strengthen, and the root count grows by at most \(K/s_0\).

A root-free region of link boundary at most \(g=u^{O(1)}\) in the
quotient occupies at most \(g+1\) intervals of the original path.
It therefore has weight at most \((g+1)(d+1)s_0\). In the physical
separation of Section~\ref{mv:delay}, a final piece with an old core
position uses only positions of one region and peripherals adjacent
to those positions. Our weights counted the marks of a peripheral
at \emph{every} such contact. A piece with no old position lies
inside a single peripheral. This proves \eqref{md:eq:light}. The binomial cost of
both guesses is \(O((K/s_0)(u+\log(2s_0)))\) in the logarithm, within
\eqref{md:eq:cost}. Empty guesses suffice when the cap rounds to zero.

\subsection{Putting the core at its proposed labels}

Follow the two positive hitting steps of Section~\ref{sl:snapshot}. On a core
edge \(\{v,w\}\) with different proposals require a hit on its ends.
For two core contacts of a piece \(I\), use \(\{v,w,I\}\) with the
same guard. The core marks, wrong proposals and pieces containing
a mark hit these rows. Offer a minimal subhitter. Freeze the offered
core sites and all contacts of the offered pieces in a set \(A_0\).
Put those pieces aside temporarily. Every remaining component with
a core site now has a common proposal \(z\). Leave components without
a core site unchanged at this step.

Transmit the actual states of the held sites of \(A_0\) as instructions.
An active instruction excluding \(z\) is contrary. At a residual core
site require a hit there. For a contrary instruction in a residual
piece require a hit on \(\{v,I\}\) for every residual core contact \(v\).
An intact piece without a mark would force every pure core contact
to disagree with the proposal. The same size bound applies.
Let \(Y,\mathcal D\) be the second offers of core and piece indices.
All these tests use bounded-degree nonvanishings. In an inequality
of labels use type and multiplier flags and a difference of numerical
name codes.

As source sites use \(Y\), the pieces of \(\mathcal D\) and all pieces
with no residual contacts outside \(Y\). This includes every contrary
instruction. The rank to the residual core is at most
\(r=|Y|+b|\mathcal D|\) by cutting \(Y\) and the contacts of the
named pieces. Split vertices into input and output with unit forward
gates and unbounded reverse arcs. Adjacencies go from outputs to
inputs with unbounded capacity. Sources enter at inputs.

By the disjoint basis sampler of Lemma~\ref{edge:rank-sample},
applied as in Lemma~\ref{em:default} to the residual core
with exception allowance \(e_0=K u^{O(1)}\) for marks and errors, one
offer \((D_0,Q)\) uses only correct pure core sites in \(D_0\).
Every core output in the smallest minimum source shore \(V\)
for the sinks \(D_0^+\) belongs to \(Q\). The size of \(Q\) plus
the number of cut gates is at most \((H+1)r+e_0\) for the sampler
parameter \(H=\lceil u^8(2+(e_0+r)/K)^2\rceil\). This choice spends
at most \(K/u^8\) exceptional guesses in the sampler and fits \eqref{md:eq:cost}.
Use the actual public bounds for these parameters.

\step{The switch savings}
In a residual component with proposal \(z\), define a shore \(U\).
Include both copies of survivors lacking \(z\), and just the inputs
of purchases and switches carrying \(z\). A pure \(z\)-site is outside.
No unbounded arc leaves \(U\). Contrary inputs are inside it. If
\(m_z\) switches carry \(z\) and \(X\) is the local payment set,
the union $U\cup V$ is feasible for the cut to $D_0^+$.
Indeed $V$ contains the source inputs, and $U$ contains no
output of the correctly predicted sites in $D_0$.
Minimality of $V$ holds component by component. Submodularity
therefore gives
\begin{equation}\label{md:eq:shift}
|\delta(U\cap V)|\le |X|+m_z,
\end{equation}
where \(\delta\) denotes the sites with leaving unit gates.

Provisionally buy these gates. Retain the old states of sites with
output inside and use \(z\) everywhere else outside. For each old
switch \(g\) carrying \(z\), follow its opposite run to an instruction
using that label, stopping also at a frozen transmitting neighbor.
This instruction excludes \(z\), since otherwise its transmitter and
\(g\) give parallel forest edges. Its input lies in \(U\cap V\).
Walk back toward \(g\), whose output is outside. Save the first
leaving gate \(y\), possibly \(g\) itself. Give it \(z\) and keep
its opposite label.

These \(y\)'s are distinct by their opposite names. If \(y\ne g\)
was already mixed, its other name is different from the name in
\(z\). Removing the old switch edges at \(g\) leaves the opposite
branches in distinct trees away from that name. We can join the
extra names, translating to fit, just as in the price proof.
All inside outputs keep the needed adjacencies and every new edge
to the default side is through a saved gate. A site assigned only
the default has no contrary instruction. Thus \eqref{md:eq:shift} yields a solution
of no greater price. A merger of distinguished names is impossible
by preference. Hence every genuine move is to a pure site and uses
the old pair. This comparison may first be made for one component
with the others fixed. The favorable moves combine since the pairs
are unchanged.

All new core marks or nondefault survivors are in \(Q\) or on the
cut of \(V\). Add those core sites and \(A_0\) to the offer \(L\).
Restore the temporarily omitted pieces in their old states.

\step{Local bound after the move}
For a residual piece \(I\), change \(V\) inside \(I\) to \(U\cup V\),
adding the inputs of its at most \(b\) residual core contacts as
needed. This is feasible since it adds no forbidden output. The
additional cost outside \(I\) is at most \(b\). By minimality,
\[
       |\delta(V)\cap I|\le |\delta(U\cup V)\cap I|+b.
\]
Use submodularity on the gates of \(I\) alone. Its leaving gates
in \(U\cap V\) number at most \(t_0+b\) by \eqref{md:eq:light}. At most \(t_0\)
other switches were retained. Thus each piece has at most
\(t=2t_0+b\) new marks, even though the total estimate \eqref{md:eq:shift} alone
would allow them to concentrate in just one piece.

\subsection{Independent restrictions}

Fix the resulting core states. At \(W-L\) use their default symbols
and at \(Z\cup L\) individual symbols. There are at most \(Ku^{O(1)}\)
symbols. Test each piece for the absence of a label common to all
its live instructions, including its contacts to the frozen core.
One list and an exclusion for each of its at most two members
witness an empty intersection using at most three lists. This
is a bounded-degree nonvanishing test. Multiply the active flags
and the appropriate inequalities, using sums of squares for choices.
At most \(K\) pieces can fail because each failure needs a mark.
Offer this support. Restore every other piece whole at one label,
adding only leaves to the forest.

There are \(l\le Ku^c\) offered pieces with at most \(t\le u^c\)
marks each. Increase \(c\) to bound the controls and support in
Section~\ref{md:sec:price} by \(Ku^c\). In each piece permit only
its old pairs of switch names and its old price. Removal of
permissions cannot increase the record size. Use the local necessity
test on every viable restriction and the simultaneous support at
level \(\max(1,\lfloor K/u^D\rfloor)\) for a fixed large \(D\).
Each offer has length \(Ku^{O_{c,D}(1)}\) and its log cost is
\(O(Ku^{-D}\log(u+2))+\log^{O(1)}(K+2)\).

Let \(B_0\ge K\) bound the length of one offer. While the number
\(n'\) of remaining positions exceeds \(\max(2B_0,64/\rho)\),
try each offer \(O\), with \(\rho\) as below.
For the analysis fix an \(O\) containing all local necessities.
In each piece fix a current record \(A\) and, for every
\(x\in A\setminus O\), a current record \(A_x\) avoiding \(x\).
A sample outside \(O\) can be forbidden unless it contains an ordered pair
\[
             x\in A\setminus O,\qquad y\in(A-\{x\})\cup A_x .
\]
Indeed if the sample hits only \(x\) in \(A\) and no such pair,
\(A_x\) works. There are at most \(2lt^2\) pairs in total.

Enumerate a pairwise independent affine sample of the remaining sites
outside \(O\) with dyadic density \(\rho\) between \(u^{-E}/2\) and \(u^{-E}\).
By expectation and the variance of its size some seed samples at
least a \(\rho/4\) fraction of the remaining ground and hits pairs
in at most \(8lt^2\rho^2\) pieces. The sample size has mean at
least \(\rho n'/2\) and variance at most its mean. The two failure
probabilities are at most \(8/(\rho n')\) and \(1/4\), respectively.
Guess those exceptional pieces and
one entire current record per exception. End their processing,
keeping the guessed positions. In all other pieces forbid the
sample and recompute the torso. The proof of Lemma~\ref{md:lem:localprice}
is what allows independent changes in the other pieces.

There are \(O(u/\rho)\) rounds since the initial ground has order
at most \(K2^u\). Specify the guessed records by one subset of that
ground, of size at most \(8Ku^{4c}\rho^2\) per round. The subdivision
into pieces is public. The binomial bound, also for the piece indices,
gives total logarithmic cost \(O(K/u^4)+\log^{O(1)}(K+2)\) for
\(E>4c+12\). Use only the empty guess if the cap is below one.
Take \(D>E+10\) for the level costs and charge the polylogarithmic
seeds to \eqref{md:eq:cost}. Enforce the caps on all branches.

The union of \(Z,L\), finished records and final eligible sites has
size \(Ku^{O(1)}\). It contains the purchases and switches of a
preferred solution. Forget the frozen states, keep the eligibility
restriction and repeat globally. The new logarithmic ratio is
\(O(\log(u+2))\), at most \(u/2\) above a fixed cutoff \(u_0\).
Summing \eqref{md:eq:cost} backwards gives \(O(K/u_0^4)+\log^{O(1)}(K+2)\) in the
exponent. Taking the cutoff after the desired rate gives linear
lists at every fixed positive rate.

\step{The other stages of search}
Use the insertion and localization of
Sections~\ref{chap:blockowners} and~\ref{bl:induction}.
On polynomial order all edge and endpoint tests in
Section~\ref{bl:aux} can use the exact matrices of \cite{gammoid}. For the
endpoint test, activation weights can be sums of squares of the
preceding edge tests. First fix the deterministic projection for
the edge calculation. The bit bound of Section~\ref{bl:forms} then bounds
those weights by an effective quasipolynomial number of bits.
Apply the Vandermonde construction of Section~\ref{md:sec:price} again
with a fresh integer exceeding a cleared coefficient bound for every
endpoint minor at every mask of that bit length. This choice does not
require the mask. The number of stages is constant.
With two types the first auxiliary graph in Section~\ref{bl:induction} uses at most one
remaining type. The second has forced colors. Both use the
uniform-list construction directly after localization, so no
circular call is made. For singleton lists there are no switches
in the network and the zero-demand case of \eqref{md:eq:price} applies with its
one permitted type. Alternatively use the partition-cut proof
below. The packing filter is deterministic when its subroutines
are. At each stage the fixed rate can be chosen sufficiently small
for the linear bounds supplied by preceding stages. The deterministic
base offers and prescribed-domain verifier complete the algorithm.

\step{Forced types as a terminal partition}
Fix the forced type $i$. Only exposures at unreserved hosts
give edges to owner aliases. For an exposure from $v$ to $x$,
if the paths admit no common product in type $i$, compatibility
forces $x$ absent, so omit that incidence. Otherwise let $g$
be their product and join $v$ to the terminal for $x$ and offset
$\delta=g^{-1}\beta_i(v)^{-1}$. Use one terminal per such pair.
Reserved sites remain terminals
with their network edges. Leave their owner contacts and private
decorations in the exterior. The hidden partition uses
\((h_i(x),z_i(x)\delta)\), and at a reserved site \(v\) uses
\((h_i(v),z_i(v)\beta_i(v)^{-1})\). Predelete absent reserve
terminals and the aliases of absent owners. Normalization shows
that the old payments
separate distinct labels. A minimum for this query can buy additional
terminals. Buy the corresponding references once, and reattach
each remaining component at its one label. The additional query
cost after the predeletions is bounded by the old interior price.
Thus the deterministic simultaneous partition-cut
lists of Theorem~\ref{mv:lists} suffice as well.

\section{Deterministic search on the reduced graph}\label{md:sec:finish}

\begin{proof}[Proof of Theorem~\ref{md:thm:main}]
\step{The common search step}
On a two-type graph of polynomial order in $k+2$ with nonempty
lists, use Section~\ref{md:sec:small} and the verifier of
Theorem~\ref{bl:verify}. At every fixed rate we have linear lists
in the current budget plus one. The exact matrix calculations on
the reduced graph contribute only $2^{\log^{O(1)}(k+2)}$ to the
running time. Use the uniform simulation of
Proposition~\ref{g:three}(ii), charging initialization and taking
the first answer. The input exponent is fixed. If the residual
budget is smaller, the subexponential estimate still holds in
$k$ by taking the maximum over budgets at most $k$.

\step{Marked instances}
Apply Theorem~\ref{dk:th:main} and encode the reduced marks by the
two types of Corollary~\ref{bl:marked}. Every edge allows the
balancing type, so the common search step applies immediately.
Lift its answer through the kernel. The proof of the kernel uses
the forest, contact and exposure arguments independently of
this search algorithm.

\step{Arbitrary lists}
Fix an effective bound $a(k)=O((k+1)^2)$ on the first modulator,
including the matched endpoints, and on the modulator returned
in one trial with a forced clique. This follows from the
quadratic version of Section~\ref{bl:cyclecut} and is independent
of the clique size. Bound $|S|$ by the number of guards times
$k+2a(k)$ as in Section~\ref{md:sec:large}, and take $s$ above
$2a(k)+|S|+k+4$, using the public upper bounds. This covers
simultaneous losses of the extra modulator, the selected hosts
and all payments. In Lemma~\ref{md:lem:path} choose $b$ so large
that its estimates hold, $m-2e\ge 2$ and
\[
 \left\lfloor\frac{m-e}{2e+4}\right\rfloor>e+k,\qquad
 m-e-|S|>\sum_{a,c}2\max\{r_0,e+|R|+1\}^2 .
\]
The sum runs over the possible types and multipliers.
Since $m=\Theta(b/\log b)$, $r_0=O_\Gamma(s^2)$ and
$e=O(s^2\log b)$, a sufficiently large constant times
$(s+2)^5$ suffices for $b$.

Finally choose \(D\)
larger than \(b\) and the polynomial upper bound on new vertices in
Lemma~\ref{md:lem:local} at boundary size \(b+a(k)\).

If $k\ge |V(G)|$, return the empty graph at budget zero.
For search, deleting all original vertices gives a witness
regardless of edge multiplicities. The lifting guarantee of
Theorem~\ref{dk:th:main} uses a different convention at this cap.
Test budget
zero by recognition. During descent keep empty pair lists
symbolic. Pay each forced site immediately, remove it, decrease
the budget and record the payment for lifting. Reject on
overspend. These steps add no gadget vertices.

As long as \(|G-A|>2D+b\), apply Lemma~\ref{md:lem:path}. Its first
outcome gives a passing interior with boundary at most \(b+a(k)\).
Replace it by Lemma~\ref{md:lem:local}, strictly reducing the order.
In the other outcome Section~\ref{md:sec:large} removes at least
the selected host and adds only symbolic constraints on the
remaining sites. Recompute the modulator and parameters as needed.
Each lift costs at most the residual price plus the decrease in
budget.
There are polynomially many steps. Only the region $I$ and its boundary $B$ enter the exact local
calculation. Their combined order is at most $2D+2b+a(k)$,
a polynomial in $k+1$, even if the full instance is large.
At termination, collapse identical parallel requirements and
number the vertices locally, keeping the inverse map for lifting.
The fixed menu gives only constantly many records per pair,
so the encoding has polynomial size in $k+1$.

Put \(h=\lceil\log_2(k+2)\rceil\). Every graph used for the scalar
construction in Lemma~\ref{md:lem:local} has order \(n=(k+2)^{O(1)}\).
Both construction time and entry lengths are \(n^{O(\log n)}\).
All remaining reduction operations use a fixed polynomial in these dimensions
and lengths. Each new call starts from a graph with finite labels, so
matrix entries from one call are never inputs to the next.
Thus the reduction takes $2^{O(h^2)}N^{O(1)}$ time.

Represent each surviving empty list by $k+2$ two-edge paths,
forcing the two existing types in order, as in
Section~\ref{md:sec:realize}. Apply the common search step,
lift in reverse order, restore the recorded payments and check
the input. For two trivial groups with singleton lists this
also proves the assertion on mixed cycles.
\end{proof}

\subsection{Realizing the constraints by marked paths}\label{md:sec:realize}

Here are the budget-preserving gadgets used in the reductions.
Start with old sites unmarked, since the lists encode the old marks.
For immediate rejection use a marked triangle of nonidentity product
at budget zero in a nontrivial group, or the ordinary marked triangle
for odd cycles.
For an empty pair list use $k+2$ internally disjoint two-edge
paths. On every path force the two existing types in order,
first $1$ and then $2$, with identity gains. If both ends survive,
two intact paths give a mixed cycle. With an end deleted, only
leaves remain. For a symbolic forced site in a single replacement,
attach $k+1$ private neighbors, each joined to it by two parallel
edges forced to types $1$ and $2$ respectively.
In the large-graph search descent we instead pay for the site
and record the payment. For a nontrivial balancing group realize
a symbolic edge with the balancing option by \(k+2\) internally
disjoint paths with the indicated product. Mark each path internally,
or on one of its edges, exactly when the trivial unmarked option
is absent. For an unmarked-only edge use \(k+2\) unmarked paths
of each of two different products. The intact bundle has exactly
the allowed choices. At least two copies of each kind survive
any $k$ interior purchases. Conversely their common block
forces an allowed type on each bundle with two live ends.
Deleting extra interior purchases is harmless once we have
read the endpoint choices. Restore remnants at a deleted endpoint
as hanging paths. For odd cycles use length two for the identity
and three for the other gain. The case of a trivial balancing
group in the raw marked problem always passes.

\paragraph{Two independent bounds.}
The reduction for arbitrary lists also gives the following
preprocessing for the marked problems without the selection
argument of Section~\ref{dk:sec:result}. After returning to a
marked graph, split according to the input length $N$.
Put $h=\lceil\log_2(k+2)\rceil$. If $N\ge 2^{h^2}$ the reduction takes polynomial time
in $N$ and gives polynomial size in $k+2$. Otherwise return
the input. This gives a deterministic kernel of
$2^{O(\log^2(k+2))}$ bits.

With the initial modulator as \(B\), apply Lemma~\ref{md:lem:local}
once to \(G-B\) using the original randomized matrices of
Section~\ref{bl:forms}. Use the same return to a marked graph. Only forward coverage
uses probability, as in Section~\ref{bl:pre}, since all reverse
steps use the explicit constraints and retained contacts.
This gives a randomized polynomial kernel without increasing
the budget. Every accepting solution still lifts.

\clearpage
\begingroup
\def\rank{\operatorname{rk}}
\def\Span{\operatorname{span}}
\def\reach{\operatorname{Reach}}
\def\D{\mathbb D}
\colorlet{fade}{tint}
\colorlet{grey}{dim}
\colorlet{ochre}{rust}
\colorlet{lightorange}{sand}
\setlength{\emergencystretch}{2.5em}
\linespread{1.06}\selectfont
\renewcommand{\step}[1]{\par\addvspace{.52\baselineskip}\noindent
  \textbf{#1.}\enspace}
\section{Deterministic polynomial kernels for marked cycles}\label{dk:sec:result}

Consider a block of a graph with edge gains in a fixed finite
group. In the presence of a mark, every cycle in the block must
balance. A block that avoids all marks may instead use the
unmarked type. The two choices may coexist at a cut vertex.
Our kernel has to keep enough positions for such a change of
type, even when the cut vertex itself is never deleted.

\begin{theorem}[Marked cycles at the original budget]\label{dk:th:main}
For \prob{Subset Odd Cycle Transversal} and \prob{Subset Group
Feedback Vertex Set} over any fixed finite group $\Gamma$,
there is a deterministic polynomial-time kernel on arbitrary
graphs with vertex or edge marks, or both. Its output is an
equivalent instance of the same problem, with budget $k'\le k$
and $(k+2)^{O_\Gamma(1)}$ bits. Every solution of size at most
$k'$ lifts in polynomial time to a solution of the input of no
greater size. There is no degree bound or bound on the number
of marks.
\end{theorem}

\paragraph{Where the two selections enter.}
In the proof of Theorem~\ref{bl:set} we used random path
representations twice. First we had to identify edges on which
a block might change type. Then we had to locate the vertices
that might be bought or carry two types. Here we solve both
selection problems deterministically. We test a large collection
of disjoint pieces at once. Outside a short list, each piece
can be made cheap by a suitable change of the solution. We
may need a different change for every piece. It suffices to
choose one unlisted piece and continue the search inside it.

This is an exchange before the solution is known. For the edge
question fix the preferred set of exceptional edges. For the
vertex question allow switches to move, keeping the pairs of
labels they join. In either case we obtain one position to
exclude, then repeat. The final list is polynomial in $k+2$.
The two contact reductions of Section~\ref{md:sec:contact} let
us turn this list back into a graph without increasing the
budget. In particular we can dispense with the reduction to
\prob{Vertex Cover} in Section~\ref{bl:return}.

\paragraph{Reading the proof.}
Sections~\ref{dk:sec:model}--\ref{dk:sec:cuts} set up the two questions
and control the number of relevant branches at unbounded degree.
The price argument of Sections~\ref{dk:sec:flag}--\ref{dk:sec:raw}
allows paths to restart in Section~\ref{dk:sec:pieces}.
The descent in Sections~\ref{dk:sec:recursion}--\ref{dk:sec:size}
uses this to reduce the boundary. Section~\ref{dk:sec:return}
assembles the kernel and proves the lifting guarantee.
We use the regional approach of Bai and Xiao~\cite{prior:bx}
and the ideas on partition cuts of Eiben, Sharma and
Wahlstr\"om~\cite{mc:9}. All comparisons here allow purchases
at exterior sites. The kernel uses no subexponential verifier.

\closingpiece{148pt}
\section{Physical sites, names and witnesses}\label{dk:sec:model}

The two types are balancing the given gains and avoiding the marks.
The latter is a trivial group type forbidden on every marked edge
and every edge incident with a marked vertex. A surviving graph
passes if each block admits a single type, including its gain
requirements. We use the block equivalence of Corollary~\ref{bl:marked}.
For Subset OCT give every edge the nonzero gain in the group
of order two. We follow Section~\ref{bl:setup}, allowing
parallel edges and cycles of length two. Until the return to
the original problem we use the two types as block rules.

In a certificate each held edge chooses an allowed type. A name of
type \(i\) is a component in that type, allowing singleton names
and the virtual equalities used by the proof. At a vertex \(v\)
with name \(h\) the potential is \(z_i(v)\), with
\(z_i(w)=z_i(v)g_i(v,w)\) on a chosen edge \(vw\). By Lemma~\ref{bl:count}, the graph on
the names of the two types with a site edge between the names of
each surviving vertex is a forest. Equivalently all cycles are
monochromatic and balanced for their type. Suppress unused leaf
names. Distinct surviving sites cannot join the same two names.
Names can be translated independently on the left. Two names in
separate trees can be identified after any desired such translations.

\step{What the localization supplies}
Apply the decomposition in Section~\ref{bl:local}, using the
single set of guards from the proof of Theorem~\ref{bl:set}.
There are polynomially many owners. The physical sites form
networks, each with a nonempty set of types admitted on the
entire network. For an admitted type \(i\) fix public potentials
\(\beta_i\), called its chart. An owner \(p\) has an \emph{exposure}
at \(v\) if it is adjacent to \(v\) or can be reached through the
private material of \(v\). All private material is retained in the
witness, and is disjoint at distinct sites. In particular, a
connection through two distinct hosts can be expanded to a simple
path, or a cycle when the two owner ends coincide. A host can be
bought and its private material restored at the owners alone.
Other portions of the description are kept in the exterior.

All prices count actual vertices. We may purchase additional owners,
hosts or other physical vertices for a comparison with global minimum
price. We retain prescribed absences and all required virtual links
on surviving ends. Adding a purchase never activates a transmitter.
For a replacement used at equal price to move a local choice we
will say explicitly which states remain fixed. An improved
\emph{global} price may ignore later eligibility restrictions. This
distinction is particularly important at the physical boundary of
a subproblem.

\step{First selection, edges}
On a network with a single common type call that type blue, and
the other red. A red edge is a held network edge using red.
Among global certificates satisfying the inherited conditions
minimize the price, then the number of red edges, then their
incidence vector in a fixed order. This last tie break ensures
that an interior improvement must preserve the precise preferred
red set at equality. In the two-type case recoloring a non-blue
component without an exit strictly reduces the red count. This
gives the exit property used in Lemmas~\ref{bl:excess}
and~\ref{bl:price}. With one non-blue type its loss already
improves the red count, before any further tie break.

Here a \emph{physical blue component} uses the actual blue network
edges, without virtual links or owner exposures. A mixed position is
incident to both red and blue network edges. Every connected
nonempty blue edge set has a single label
\[
                       z=(i,h,d),\qquad z_i(v)=d\beta_i(v).
\]
The name \(h\) can include several such components with possibly
different multipliers \(d\). These may be incompatible for a
simultaneous restoration. A \emph{prescription} \(S\) fixes \(i,d\)
and leaves \(h\) free. There are only constantly many prescriptions.

For the current family let \(K\ge2\) be a polynomial upper bound on
the budget, number of controls and initial network data used at
the owners. Use a separate family for each choice of blue type. We do not include the number of exposed physical sites
in \(K\). We are given nonnegative rational target weights on the
edges, of incident sum at most one at every site. Every witness
under consideration has red weight at most \(P\), where \(P\ge1\)
is public. Zero weight leaves the physical edge in place. We prove
that either
\begin{equation}\label{dk:eq:edgegoal}
         W\le(P+1)(K+2)^{O_\Gamma(1)}
\end{equation}
for the total weight \(W\), or a positive edge can be found which is
red on none of these witnesses. This is the only operation the
polynomial packing round needs.

\step{Second selection, sites}
After the first selection and relocalization, lists are uniform
within each remaining network. Some networks admit just one type
and the others admit both. We use the retained graph after the
deterministic reserve construction in Section~\ref{bl:prepool}.
In particular, the
components set aside with their decorations after the preliminary
reserve \(S_0\) are excluded from this step. The references are
the owners and the final reserved sites, and their total number
is polynomial. Every unreserved host in the retained graph
has a compatible option for all its live owner exposures, also
when bought.

For this step choose a global minimum, preferring more bought
references and then more pairs of held references sharing a name,
summed over types. Allow additional virtual reference links
consistent with the certificate when comparing these preferences.
Keep the resulting links and relative gains. A name at a held
reference is \emph{distinguished}. Remove the reserved sites to the
exterior. A held interior site has one label (it is pure) or two
labels of different admitted types (it is a \emph{switch}). A
purchase carries no label. Neighboring held sites must share a label.
For a live owner \(p\) at a host \(v\), offer
\[
                   (i,h_i(p),z_i(p) g^{-1}\beta_i(v)^{-1})
\]
if all the corresponding exposure paths admit the network type
\(i\) with common product \(g\) from \(v\) to \(p\). These options
form one list. A live edge to a reserved site uses the same
formula with its own data. A held host meets each list. A two-option
list has its names joined by its actual transmitting site. An
inactive transmitter offers no constraint. In a fixed chart the
public signatures are the transmitter and the finite permitted
offset data, so their number is polynomial even for arbitrarily
many occurrences.

We use the exposure normalization of Section~\ref{md:sec:switch}.
In brief,
temporarily remove the private material and owner contacts of the
host. If already connected to an exposed owner, closing that route
with the exposure forces a common type and gain. The stars of the
relevant sites in the name forest intersect at the common name
when there is more than one compatible owner. If disconnected one
may attach at a common option by joining separate trees. This gives
the host-to-owner links needed for the private restoration. When
there is just one admitted type, any exterior path leaving the
newly stripped host first uses a forced network edge or a link
already installed in that type. Thus this normalization applies
also to forced networks. In them all held sites are pure and
there are no switches. The reverse construction chooses a common
label on each adjacency and exposure and restores the private
pieces using the original tests.

\step{Runs and normalization}
A run is a connected part using one label, maximal for that label.
At a switch each of its two runs may be required to reach an
instruction using that label. Indeed an unsupported run can be
recolored in the opposite type, identifying the opposite names
at its switches after translating to agree with the chart. These
names are in separate branches after the switch edges are removed.
Its pure sites have no live instruction. No new switch is created.
Iterating gives the requirement, and every switching name is then
distinguished. An entirely free component can take an arbitrary
distinguished label or a fresh one if none is needed elsewhere.
There are at most twice as many switches as references.

Now freeze the exterior of a region, treating each held neighbor's
labels as a new instruction. When all switching names are
distinguished an unsupported run cannot have two switches. The
operation above would merge distinct distinguished names at equal
price. With just one switch it can be recolored in the other label
of that switch, dropping the switch. Thus normalization inside a
region keeps the exterior fixed and only drops pairs within it.
We take full old label pairs as the allowed switches in that
region, each usable at most once. No pair already used in its
exterior is available. In particular moving a switch never moves
a different label into the frozen exterior.

The record consists of purchases and switches, together called
\emph{marks on sites} in the rest of the proof. These marks are
auxiliary and distinct from the input marks on cycles. At each
restriction certain sites must be held and pure. The others are
eligible. A viable family has the given price, reference data and
eligibility and uses a subset of the allowed pairs. We include
placements with redundant switches. A site is necessary for
the family if every viable realization marks it. Since dropping
an unsupported switch introduces no mark, the same necessity
test results from first normalizing the entire placement.
We find either a polynomial bound on the number of
eligible positions or one position necessary for no family being
preserved. Forbid just that position and start again. A local
alternative for any one family suffices. Distinct families need
not have the same alternative.
\closingpiece{148pt}
\section{Public columns and hidden projections}\label{dk:sec:rank}

A public computation gives every item a list of columns in a common
space. For a proof we may apply any common linear map. If all lists
except one vanish and that one has positive rank, a column basis of
the public list must use the exceptional item. More generally if
some list survives, a basis uses some surviving item. We never
have to find the maps witnessing these statements.

\step{Arithmetic}
We use right column spaces over the multipartite rational function
skew field \(\D\) over \(\mathbb Q\) of Klep, Vinnikov and
Vol\v ci\v c~\cite[Theorems 3.7 and 4.8]{dk:kvv}. Variables in each class
are free, and variables in different classes commute. The number
of classes in a computation is fixed independently of the input.
Use the deterministic bit algorithm of Arvind, Chatterjee and
Mukhopadhyay~\cite[Theorem 50]{dk:acm} for linear matrix rank over this
field. Our use of independent copies and linearization follows the
method in Sheng and Xiao~\cite[\S7]{em:kernel}. We give details as we
need to compose transfers.

For lists in independent variable classes take all Kronecker
products of one column per list. This is again a list. Its rank
is the product of the ranks, by tensoring invertible reductions
in the separate classes. Their entries commute across copies,
including inverses, so operations on each copy can be pulled
through the product. If \(V\) is a list, write \(V^{[r]}\) for
this product in \(r\) independent copies. Even the row maps used
just for the proof are formed within the corresponding copies
before combining them. A joint projection on a product may then
use the whole field of that product.

\step{Transfer from possibly dependent inputs}
For a directed graph give each arc \(ij\) a different variable
\(x_{ij}\) in a fresh class. Use the matrix
\[
                     H=(I-A)^{-1},\qquad A_{ij}=x_{ij}
\]
with zeros on missing arcs and sums for parallel arcs. Each
principal inverse exists, by setting the variables to zero. Use
an input matrix \(L\) over the earlier classes and take the
columns of \(LH\). We place \emph{all} nonzero inputs at private
starts of indegree zero. Every other input column is zero.
For each ordinary source \(p\) use a private start with a unit
input and one arc to \(p\). The physical \(p\) still has unit
capacity and can be a target or a separator position.
The column at \(j\) satisfies
\[
                         v_j=L_j+\sum_{i\to j}v_i x_{ij}.
\]
A linear map of the earlier input rows thus acts at every vertex
at once. A vertex separator from nonzero inputs to a target set
spans those targets by solving these equations on the vertices
unreachable off the separator. If the input columns at \(r\)
distinct private starts are independent and they have disjoint
routes to distinct targets, those targets have rank at least
\(r\). Set just the route arcs to one and all others to zero.
Each chosen target receives exactly the vector at its own start.
No other private start is internal to a route, and no later
vertex contributes a term that could cancel the input.
For example, with inputs $1,-1$ at the two ends $p,v$ of a
single arc, the target column would be $x_{pv}-1$. Setting the
arc to one would kill it. Private starts let us silence every
unselected input by setting just its first arc to zero.
For ordinary source sets the private first arcs extend all
disjoint paths, including trivial paths at physical sources.
Deleting these arcs from a linkage recovers the original paths.
A cut at a private unit start can be moved to its unique physical
successor at no extra cost. Thus Menger's theorem and the separator
bound give exactly the ordinary linkage rank.

For the specialization just used, replace the fresh tuple \(x\)
by \(c+t(x-c)\), where \(c\) is the proposed rational assignment
and \(t\) is central. At nonzero rational \(t\) this is an invertible
affine change preserving rational identities, as follows by
evaluating the change and its inverse on matrix tuples. At zero
the route matrix is regular. An invertible square submatrix there
stays invertible over \(\D(t)\) by elimination with pivots regular
and nonzero at zero. Only finitely many rational values can spoil
these pivots, since a nonzero polynomial in a central variable over
a division ring has only finitely many rational roots. This proves
the public lower bound even after a projection of the earlier inputs.

\step{Algorithmic size}
Each public entry below is a sum of polynomially many products of
a fixed number of entries of inverses of explicit rational affine
pencils. A product is a corner entry of an inverse of a block upper
triangular pencil with signed matrix units between successive
diagonal pencils. Use direct sums and constant row and column maps
for sums. Taking a direct sum over requested entries and then the
Schur complement recovers their matrix rank as a pencil rank less
a known order. For a homogeneous pencil multiply constants by a
fresh central variable in one extra class. Scaling all the other
variables by its inverse over the central function field preserves
rank. Equivalently specialize this variable to nonzero rationals.
Pad by zeros for matrix size and number of variables. All rational
coefficients have polynomial bit length. Thus greedy basis selection
uses polynomially many deterministic polynomial-time rank tests.
No expression for a hidden projection is constructed.

\step{Signatures and two-way cuts}
Vetoes below are sets of physical sites specified by arbitrary
unions of public occurrence sets. With a threshold \(h\) use
\(h+1\) private sources per signature pointing to its occurrences.
Keep all source rows publicly. In the proof retain only enabled
rows. Below the threshold a separator cannot benefit from paying
for sources in such a bundle. Similarly replace a site forbidden
to a cut by \(h+1\) identical copies. Use all incoming and outgoing
incidences at every copy, and all pairs across an adjacency.
A minimum separator of price at most \(h\) never needs part of a
protected bundle. These copies are purely auxiliary.

For a list of \(m\) public subsets of sites we also need a
polynomial set containing some minimum separator of each ordered
pair of unions of these subsets whenever its order is at most
\(h\). Make \(h+1\) fresh input terminals and \(h+1\) output
terminals per subset, with arcs to or from all its sites. Invoke
Koana and Kumabe~\cite[Theorem 1.2]{cover}, whose deterministic
directed cut cover has size cubic in the terminal count. The
terminal groups are disjoint even for overlapping sets. Unused
terminal copies have indegree zero or outdegree zero. A covered
minimum below the cap is physical. A prescribed eligible deletion
can be put on both sides using a singleton subset, charging it
once to the cap. The residual separator is minimum after those
deletions. A deleted position which was a held switch may still
send instructions to its neighbors in this calculation.

\step{Two ways to exclude exceptions}
For at most \(e\) exceptional items on an unweighted list append
a Vandermonde column in dimension \(e+1\) to each item by taking
a product. A linear map can kill all other exceptions while
retaining the desired one. This costs just a factor of \(e+1\).
For nonnegative weights at most one, suppose that all but mass
\(f\) is killed by a hidden map, and all targets that must be
kept survive that map. Write \(L\) for the public height. Take a
column basis among the positive residual items. Subtract the least
weight of a supplying item once from each supplying item. Mark
the exhausted items and repeat until the sum of the subtracted
levels exceeds \(f\), or no candidate remains. An identically
zero item needs no marking. Each level has at most \(L\) suppliers
and at least one exception while a required positive item remains.
Consequently the marks cover all required items and have original
weight at most \(L(f+1)\). At least one item is exhausted per
level. Rational weights can use a common denominator of polynomial
bit length. The map can vary from witness to witness.
\closingpiece{148pt}
\section{How many hanging branches can matter?}\label{dk:sec:branch}

This section concerns the edge question of Section~\ref{dk:sec:model}. One deletion can
leave arbitrarily many blue branches, each attached to the red
part at one mixed site. We need to count the branches carrying
candidate weight. The main device will be to test a red edge from
its two ends, first allowing every possible physical vertex to
serve as an anchor.

Let \(D\) denote either the whole initial family of networks of
one common type, or a physical region from which all previous live
contacts have been excluded. In the first case \(B\) is the set of
owners and \(A_p\) the sites exposing owner \(p\). In the second,
\(B\) consists of the actual exterior neighbors which have not
already been shown absent on every witness of interest, with
\(A_p=N(p)\cap D\). Excluded transmissions stay absent throughout
our regional comparisons. Use temporary links \(pv\) for
\(v\in A_p\), but keep \(B\) out of the interior graph. Put \(b=K\)
initially and \(b=\max(2,|B|)\) in a region, with \(k_0\le b\) a
bound on payments in \(D\). The regional bound follows by buying
the boundary and restoring the region at blue. All physical sites
may be bought for this comparison.

\step{Two facts about a red edge}
First, every red edge is on a simple path in the held network
between distinct hosts with live transmissions. Append one
transmission at each end. The two transmitters can be the same,
giving a cycle. Indeed the union of paths between distinct hosts
is the subtree of blocks joining them. Every part off that subtree
hangs at one vertex and has no live contact away from the attachment.
It can all use blue, translated to fit at its only attachment.
The same holds for a component with only one exposed host. A red
edge there contradicts the red-count preference. Call the appended
path or cycle a supporting route. Its two arms from the ends of
the tested edge are disjoint on physical sites in \(D\).

Second, a public list of height \(L=b^{O_\Gamma(1)}\) has a
projection passing every red edge and killing every blue edge
of any one specified actual blue name. In a region it will suffice
to kill a single physical blue component. We give the initial
test now and its simpler regional proof in
Section~\ref{dk:sec:flag}. A list for an edge uses the two ordinary
site columns as alternatives, of which just one has to survive.

\step{The initial one-name test}
For a fixed prescription use the sources of Section~\ref{bl:linkage}. One pin of capacity one per live
owner goes to the sites at which all its exposure paths fit the
prescribed potential. Incompatible exposures give direct access to
their hosts. The public version uses each possible potential of
each owner with its enabled bit. Use shared bundles for direct
access as in Section~\ref{dk:sec:rank}. The active pin is common to
all compatible occurrences at its owner. In notation local to
this paragraph, \(Q_h\) comprises the active pins of name \(h\)
and held sites at that blue name and multiplier incident with a
blue edge. Write \(d_h\) for the number of pins there plus the
number of its sites that are mixed or have an exposure to a
different blue name. Charge a site just once. Lemmas~\ref{bl:excess}
and~\ref{bl:price} give, with \(\ell=|X|\) purchases and
\(e\) the ends of a red edge,
\[
 \sum_h(d_h-1)_+=O_\Gamma(b),\qquad
 r(X\cup Q_h)\le\ell+d_h,\qquad
 r(X\cup Q_h\cup e)\ge\ell+\max(2,d_h+1).
\]
For \(d_h\le1\) the last inequality uses the empty selection.
All thresholds are polynomial in \(b\), so truncating the direct
source bundles above them suffices. Quotient by \(X\cup Q_h\).
Take one factor per multiplier, with all choices of endpoints in
the different factors. The desired red list survives and every
blue edge at that name vanishes. Allow also the constant list
for an empty class. This is a one-column extension in each copy.

\begin{lemma}[Conditional separators]\label{dk:le:anchor}
For any anchor \(x\in D\cup B\) one can compute a set \(Q_x\) of
\(b^{O_\Gamma(1)}\) vertices of \(D-\{x\}\) and an exceptional set
\(E_x\) of target edges of weight \(b^{O_\Gamma(1)}P\). Outside \(E_x\),
if \(e\) can be red with \(x\) held, every simple cycle through
\(x,e\) with all other vertices in \(D\) meets \(Q_x\).
For distinct anchors \(x,y\) the analogous sets \(Q_{xy},E_{xy}\)
hit all simple \(x,y\) paths through \(e\) with internal vertices
in \(D-\{x,y\}\) whenever \(e\) can be red with both anchors held.
No anchor is in its own separator.
\end{lemma}

\begin{proof}
The objects to pack are the indicated cycles or paths each with
one designated target edge \(e\). First set aside the targets incident with an
anchor, of weight at most two. The physical graph
is left unchanged. Use capacity \(P\) on each nonanchor vertex
and capacity \(w_e\) on the designation of \(e\). A path using
other target edges does not charge their designation capacity.
Use maximum fractional packing.

Here is a polynomial linear program. For the cycle test split
the anchor into two end ports with the same neighbors. For the
path test the two ends are the ports. Both ports are sinks with
no outgoing arcs. Ignore a possible direct edge between them.
For each designation send one unit scaled by
\(a_e\) from each end of \(e\) to the ports, sending \(a_e\) into
each port. Omit \(e\) on these routes. Give each internal site,
including the starting sites of the two arms, capacity \(a_e\)
on this commodity. Use ordinary vertex splitting. Require
\(0\le a_e\le w_e\) and total internal load at most \(P\).
Maximize \(\sum_e a_e\). For a positive designation, division
by \(a_e\) and flow integrality give a convex combination of
two disjoint arms, either pairing permitted. Remove unused
circulations. Conversely the indicated objects give such a flow.

\step{When the packing is large}
Suppose the anchors are held. At most \(k_0P\) mass meets an
internal purchase. In the singleton test every intact cycle is
red on its network edges or blue at the name of \(x\). In a region
the blue edges are in the same physical component through \(x\).
In the pair test, if intact mass exceeds \(P\) the union of the
intact paths contains two internally disjoint paths between
the anchors by Menger's theorem. They give a cycle through both
anchors. Every intact path lies in its block, since its successive
excursions from that block would be ears with two different ends
in the block.

For original owners the end links must be expanded. At distinct
hosts they use disjoint private material. A whole intact designated
path between two owners uses different first and last hosts because
it has an internal designated edge. In two disjoint paths obtained
by recombination, a path using just one host between owners can be
shortened to a simple owner-to-owner path in its decoration. The
other path avoids this host. Their expansions therefore still
give a cycle. Each intact designated path expands to a simple
path between the same two anchors in the actual certificate.
This also proves the single-anchor assertion, since the two
neighbors of the split anchor on the cycle are distinct.
Consequently all blue designations of the intact pair family
are covered by the one-name test, with the regional interpretation
above. If the intact mass is at most \(P\), count it all as
exceptional.

There is thus a projection killing all but at most
\(f=(k_0+2)P\) weight with respect to the new weights \(a_e\),
and keeping every red target. We used \(\sum_{e\ {\rm red}}a_e
\le P\). If the packing exceeds \(L(f+1)\), the weighted procedure
of Section~\ref{dk:sec:rank} leaves an unmarked positive designation.
Remove it from this test's pool and compute the packing again.
It cannot be red with the indicated anchors held. This is only
a conditional exclusion. It changes no other test and removes
no physical edge.

\step{When the packing is small}
There are at most the original number of removals. The dual at
termination gives lengths \(\ell_v\ge0\) on the internal graph and
penalties \(p_e\ge0\) with
\[
  P\sum_v\ell_v+\sum_e w_ep_e\le L(f+1),\qquad
  p_e+\sum_{v\ {\rm internal\ in}\ R}\ell_v\ge1
\]
for every object \(R\) designating \(e\) still in the pool.
This is the ordinary packing dual, available also by separation
with a lightest pair of disjoint arms. Set aside targets with
\(p_e\ge1/2\), at total weight at most \(2L(f+1)\). The lengths
\(2\ell_v\) cover all remaining objects with total length
\(O(L(k_0+3))\), independently of \(P\).

\step{Rounding while leaving both ports available}
Use the two-replacement-path argument of Lemma~\ref{bl:twopath}
on the internal graph. Here are the details
for the protected ends. Buy positions of length at least
\(\eta=1/64\). Whenever an indicated object remains, take a lightest
path between the ports through its designated edge. One arm has
length at least \(1/2\). Its shortest prefix and suffix of length
at least \(\eta\), ignoring the port itself, form two sets of
internal vertices each of length less than \(2\eta\). The omitted
middle costs at least \(4\eta\). The sets are nonadjacent, and
two internally disjoint routes between them in the internal graph,
trimmed to have interiors off both sets and possibly sharing
ends, have total interior cost at least
\(4\eta\). Indeed keep the short portions and their connection
to the port, the other arm and the two routes. After loss of any
one vertex a designated endpoint still reaches a port. For a
loss on the other arm use an unaffected route. For any other loss
use that arm. Menger gives two disjoint arms and neither needs
to traverse the designated edge, since its two ends are the two
starts. A smaller cost would shorten the chosen path.

By Menger and pairing internally disjoint routes, an internal
separator outside the two sets has order at most one plus the
total length divided by \(2\eta\). Buy it and split the internal
graph, keeping the two sets on different sides. Leave the ports
available on both sides. The internal vertices of any surviving
object are connected and contained on one side. Each side has
length at least \(\eta\), so only linearly many splits in the
original total length plus one occur. This gives a quadratic
separator bound. Penalty exceptions together with the initially
excepted incident targets give the required weight bound.
\end{proof}

\par\addvspace{.52\baselineskip}\noindent\textbf{Which anchors need to be tested together?}\enspace
Run the singleton test for every \(x\), then for this \(x\) run
the pair test only with
\(y\in(B\cup Q_x)-\{x\}\). Put
\[
           Z_x=Q_x\cup\bigcup_y Q_{xy},\qquad
           F_x=E_x\cup\bigcup_y E_{xy}
                   \cup\{e:e\text{ meets }Z_x\}.
\]
There is a polynomial \(q=q(b)\) bounding both \(|Z_x|\) and
\(w(F_x)/P\), separately for every \(x\). We used incident sum
at most one. We have made polynomially many calculations, but have
yet to charge any union over all the interior anchors.

In \(D-Q_x\) adjoin \(x\) with its incidence edges if \(x\in B\).
Consider its component. Call \(x\) and all cycles through it the
central part. Each component outside the central part attaches at
a single site of it, by the block tree. Call it a branch, including
its edges to that attachment. Flag a branch if its off-central
vertex set meets \(Z_x\). There are at most \(q\) flagged branches.
A target \(e\) is called open at \(x\) if it is in \(F_x\) or is an
edge of a flagged branch. All other targets, including ones outside
the \(x\)-component unless excepted, are closed there.

\begin{center}
\begin{tikzpicture}[x=.95cm,y=.86cm,rounded corners=1.5pt,
  dot/.style={circle,fill=ink,inner sep=2.3pt},
  pad/.style={circle,draw=sea,fill=white,inner sep=2.6pt}]
  \fill[fade,rounded corners=9pt] (-.55,-1.12) rectangle (3.7,1.1);
  \draw[line width=1.05pt,sea] (0,0)--(1.3,.7)--(3,0)--(1.3,-.7)--cycle;
  \draw[ink,line width=.95pt] (3,0)--(4.1,0)--(5.4,0)--(6.7,0)--(8,0)--(9.3,0);
  \draw[ochre,very thick] (5.4,0)--(6.7,0);
  \foreach \x/\y in {0/0,1.3/.7,1.3/-.7,3/0,4.1/0,5.4/0,6.7/0,8/0}
     \node[dot] at (\x,\y) {};
  \node[pad] at (9.3,0) {};
  \node[above=4pt] at (0,0) {\(x\)};
  \node[above=4pt] at (3,0) {\(g\)};
  \node[above=2pt,ochre] at (6.05,0) {\(e\)};
  \node[above=4pt] at (9.3,0) {\(y\)};
  \node[below,sea] at (1.55,-1.17) {central part};
  \node[below] at (6.15,-.23) {one attachment at \(g\)};
  \draw[->,>=Stealth,thick,sea] (6.93,.77)--(9.16,.77);
  \node[above,sea] at (8.03,.77) {continuation};
  \node[below,align=center,grey] at (9.85,-.22) {\(B\) or \(Q_x\)};
\end{tikzpicture}
\end{center}
\noindent
If a route comes from \(x\) through \(e\) without hitting \(Z_x\),
the required pair separator must be met beyond \(e\) and before
\(y\). That would flag the branch.

\begin{lemma}[A necessary predecessor]\label{dk:le:arm}
On either arm, traversed from a red target \(e\)
towards a transmitter along a supporting route, if the target is
closed at a position \(x\), an
earlier physical position of that arm lies in \(Z_x\).
\end{lemma}
\begin{proof}
Otherwise the segment from \(x\) through \(e\) avoids \(Z_x\),
including both ends of \(e\) by the incident exceptions. The edge
is in the component of \(x\) and cannot be central by the singleton
test. It is therefore in an unflagged branch. Continue from \(e\)
to the first \(y\) in \(Q_x\) or the other end transmitter. Until
this happens the continuation cannot leave the branch, since that
would repeat its attachment. A closure at \(x\) itself already
contradicts the singleton test. Otherwise \(x,y\) are distinct and
held. Their path through \(e\) must meet \(Q_{xy}\). It has avoided
that set through \(e\), and every later interior position is in the
off-central part of the branch. This would flag it.
\end{proof}

For each currently positive target \(e\) and each single forbidden
physical site \(g\in D\), also
allowing no forbidden site, start at the ends of \(e\) other than
\(g\). Repeatedly add an adjacent physical position \(x\ne g\) if
\(e\) is open there or some position in \(Z_x\) has been reached.
Apply the same rule to reach a transmitter and stop at the first one.
Never traverse a transmitter. Failure proves that \(e\) cannot be red,
since one of its two actual arms avoids \(g\). We need no converse.
In particular, successful tests may use different routes. On a
failure discard this one edge and restart the outer filter.
Zero-weight edges may occur on the routes but never trigger a
discard in this call.

\begin{lemma}[Counting branches with one free exit]\label{dk:le:count}
Suppose every test succeeds. Fix a set \(S\) of anchors containing
\(B\). Let \(U_i\) be disjoint sets of physical sites outside \(S\).
Each may have one designated site \(g_i\) of its own. Every incidence
leaving \(U_i\) either ends in \(S\) or leaves at \(g_i\).
Apart from at most \(2q|S|\) of the sets, their combined internal
target weight is at most \(q|S|P\).
\end{lemma}
\begin{proof}
Ignore the targets in \(\bigcup_{x\in S} F_x\) at the indicated
weight cost. For any remaining internal target run its test forbidding
\(g_i\), or none if there is no designation. The first site reached
outside \(U_i\) must be some \(x\in S\). If \(Z_x\) meets \(U_i\),
charge a distinct site of \(Z_x\). Otherwise this target must be in
a flagged branch at \(x\). The exploration gives a connection inside
\(U_i\cup\{x\}\) from \(x\) to its edge, using the edge itself if
necessary. This avoids \(Q_x\). Two different sets charged to the
same branch would share its attachment if the attachment differs
from \(x\). When it equals \(x\), only one distinct first neighbor
of \(x\) can lie in that branch. A path between two such neighbors
would put them on a cycle through \(x\). This too forces a shared
site. There are at most \(q\) charges of each kind per \(x\).
\end{proof}

In particular, after removing any physical set \(J\), take
\(S=B\cup J\) and the components off \(J\). Apart from at most
\begin{equation}\label{dk:eq:pieces}
                    |J|+q(b)(|B|+|J|)P
\end{equation}
weight, at most \(2q(b)(|B|+|J|)\) components suffice. This also
holds for any subsequent decrease of the weights. The polynomial
depends on the price scale at the current call only.

\step{Visible blue components}
For a region, apply Lemma~\ref{dk:le:count} with \(S=B\cup X\) for
one witness. Count monochromatic components of the
\emph{whole held physical network}, including the edges crossing
the boundary. Count mixed positions only in the interior.
For example, many red paths with the same two boundary ends
can split into arbitrarily many pieces when the boundary is
removed, yet they are in one physical red component.
Every red component touching the interior has a red route to
a live boundary site. Without one it could be recolored blue.
Thus at most \(|B|\) red components occur there. At most
\(|B|\) physical blue components
use a blue edge across the boundary. The incidence forest of the
physical red and blue components bounds the number of other blue
components with at least two mixed sites, and their total mixed
incidences, by \(2|B|\). For each remaining blue component take
its vertex set and designate its only mixed site, if any. All other
exits use a purchase or the boundary. The lemma supplies polynomially
many further components. A component leaving the interior using
blue has already met the boundary.

At the root use the initial charges of the one-name test. Include
all labels of actual owner names, in all multipliers, and all
labels with at least two charges. There are polynomially many of
these with polynomial total charge, by the excess inequality.
In every other physical blue component there is no compatible pin
and there is at most one position with a live exposure or a mixed
incidence. Indeed agreement with a live owner's blue name forces
the correct product and gives a pin. Use that position as the free
exit. Apply the counting lemma to obtain polynomially many further
labels. Physical components sharing one label are harmless here.

In either case there are fixed polynomials \(d(b),g_0(b)\) with
the following property, for every witness including any replacement
preserving the minimum price and the preferred red set. All but
\(dP\) weight is blue
in at most \(g_0\) visible components in the regional case, or
visible labels at the root. The purchases and mixed or disagreeing
sites at these groups have total size at most \(d\). To see the
mixed-site bound for the components meeting the boundary, use the
same incidence forest on these components and the red components.
The error term includes red weight and weight incident with
purchases. The visible groups are used only for the proof. This is
where accounting for just the anchors in \(B\cup X\), even though
the algorithm tested every anchor, removes the dependence on
physical degree.
\closingpiece{148pt}
\section{Two cuts for arbitrary degree}\label{dk:sec:cuts}

A repeated instruction can occur at far more sites than we can
afford to list. The first cut keeps a small set of physical
positions and bounds how much weight can lose contact with that
instruction. The second either splits weight into smaller parts or
guarantees one dominant connected component under all small failures.

\begin{lemma}[Paying for reachable weight]\label{dk:le:penalty}
In \(D\) use nonnegative rational weights of total \(W>0\). For any
set \(A\) and positive integer \(a\), one can find a set \(Q\) of
at most \(a\) sites so that, writing \(R=\reach_{D-Q}(A-Q)\),
\[
              w\big(R-\reach_{D-F}(A-F)\big)\le W|F|/a
                   \qquad(F\subseteq V(D)).
\]
\end{lemma}
\begin{proof}
Minimize \(|Q|+(a/W)w(\reach_{D-Q}(A-Q))\). Use a unit gate per
site, source access at the inputs of \(A\), large adjacency arcs
from outputs to inputs, and arcs of capacity \(aw(v)/W\) from
outputs to a sink. Cut sites are excluded from the reachable
weight. The empty set bounds the optimum by \(a\). Compare \(Q\)
to \(Q\cup F\). Its reach is in the intersection of the two reaches
in the statement. All sites have unit cost in this auxiliary test.
\end{proof}

\par\addvspace{.52\baselineskip}\noindent\textbf{Which targets can keep a live instruction?}\enspace
Suppose the current domain \(D\) has \(m\) external signatures
with occurrence sets \(A_p\). In a region these are the actual
neighboring transmitters. At the original uniform step include the
finite offset data. At the original edge step a signature is an
owner with all its exposures. Use the lemma separately for each
\(A_p\), obtaining \(Q_p,R_p\). In this paragraph a common
parameter bounds \(m\) and all local prices polynomially. In a
later regional call this parameter will be the \emph{parent}
boundary size. We explain why none of these controls accumulate
in a child.

In the uniform problem use unit weight on the current target sites
and zero elsewhere. Let \(t\) bound the number of marks in the
domain for a realization of each family under consideration. If
\(p\) is live, off these marks every site reaching \(A_p\) is pure
in one of the at most two transmitted labels. In \(R_p\) at most
\(Wt/a\) positive sites are exceptions. By the one-label test
of Section~\ref{dk:sec:flag}, one factor per allowed label and an
extra Vandermonde factor mark every necessary site among them at
cost at most
\[
                            L(Wt/a+1),
\]
where \(L\) is polynomial in \(m+t+2\). Use integer floor for
the number of exceptional positions. The zero-label case needs
only the last factor. Only a necessity for the entire currently
viable family matters. A change with its exterior frozen and
only its current pairs allowed would already refute necessity.

In the edge problem assign each internal edge weight to one of its
ends. For a live \(p\), all but at most
\begin{equation}\label{dk:eq:core}
                          dP+d+Wd/a
\end{equation}
weight of the edges internal to \(R_p\) is in the one blue name
of \(p\), or its one physical blue component for a region. Indeed,
ignore invisible edge weight and remove the \(d\) counted positions
from Section~\ref{dk:sec:branch}. An edge not meeting a removal
and still reaching \(A_p\) stays in its blue component along the
route. A first red edge would have required a mixed position.
At the last site an incompatible exposure would have been charged,
or in a region a red edge to \(p\) would make that site mixed.
The lemma bounds the weight of sites that lost reach. Use the
one-name selection and weighted peeling with~\eqref{dk:eq:core}.
When \(D\) is a piece of a larger physical region the visible
bounds and the one-component test are those for the entire parent.
A change inside the piece must keep its red vector.

In either case choose \(a\) a sufficiently large polynomial,
for instance at least \(8(m+1)(L+1)(t+d+1)\), using zeros for
irrelevant parameters and increasing \(L\) for the fixed choices
of list size. Unless \(W\) already has a polynomial bound, with
factor \(P+1\) for edges, all the marked exceptions cost at most
\(W/4\). Set their weights to zero and put
\[
                              Q=\bigcup_p Q_p .
\]
Set weight at sites of \(Q\), or edges incident with \(Q\), to
zero. Only \(Q\), of order at most \(ma\), is used as a separator.
Do not add the possibly many zeroed targets to it.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 dot/.style={circle,fill=ink,inner sep=2.2pt},
 gate/.style={rectangle,fill=ochre,inner sep=3pt}]
 \fill[fade,rounded corners=8pt] (.1,-.91) rectangle (4.45,.91);
 \fill[lightorange,rounded corners=6pt] (4.68,-.91) rectangle (5.61,.91);
 \draw[grey,line width=.9pt] (-.82,0)--(.7,.47)--(2,.1)--(3.67,.47)--(5.15,.47)--(6.65,.12)--(8,.48)--(9,.07)
 (-.82,0)--(.7,-.48)--(2,.1)--(3.67,-.47)--(5.15,-.47)--(6.65,.12)--(8,-.48)--(9,.07);
 \foreach \x/\y in {-.82/0,.7/.47,.7/-.48,2/.1,3.67/.47,3.67/-.47,6.65/.12,8/.48,8/-.48,9/.07}
   \node[dot] at (\x,\y) {};
 \foreach \y in {.47,-.47}\node[gate] at (5.15,\y) {};
 \node[above=4pt] at (-.82,0) {\(p\)};
 \node[above,sea] at (2.25,.93) {reachable set \(R_p\)};
 \node[above,ochre] at (5.15,.93) {\(Q_p\)};
 \node[above] at (7.88,.93) {separated side};
\end{tikzpicture}
\end{center}

\noindent
The key consequence is conditional. For a remaining positive site
which is necessary, or a remaining positive edge which is red,
\begin{equation}\label{dk:eq:absent}
 \text{every old transmitter reachable from the target in \(D-Q\)
 is absent.}
\end{equation}
Indeed otherwise the target lies in \(R_p\) for a live transmitter
and was marked. This reach is computed \emph{before} witness
deletions. The conclusion persists for any connected child avoiding
\(Q\) and containing that target. The algorithm can therefore
ignore those old instructions for such a child, retaining weight
only on the targets for which~\eqref{dk:eq:absent} was proved.

\begin{lemma}[Split or large surviving component]\label{dk:le:split}
In a connected graph use nonnegative rational weights of total \(W>0\).
For budget \(h\) and rational \(0<\epsilon<1/4\), one can certify that every
set of at most \(h\) failures leaves a component of weight greater
than \((1-\epsilon)W\), or find a set of
\(O((1+h/\epsilon)^2)\) vertices whose removal leaves each
component of weight at most \((1-\epsilon/4)W\).
\end{lemma}
\begin{proof}
Seek nonnegative lengths \(\ell_v\) of sum at most \(h\) and
\(d_{uv}\in[0,1]\) bounded above by the inclusive length of every
\(u,v\) path, including the one-site path when \(u=v\). Impose
\(\sum_{u,v} w_u w_v d_{uv}\ge\epsilon W^2\). This linear program
has shortest-path separation. Equivalently use one set of
shortest-path inequalities per source. A failure set ruling out
the large component gives a feasible metric with unit lengths at
failures, since the sum of the squared surviving component weights
is at most \((1-\epsilon)W^2\). Infeasibility thus certifies the
first outcome.

Put \(\delta=\epsilon/20\) and remove sites of length at least
\(\delta/20\). In each remaining component of inclusive diameter
greater than \(3\delta\) take a maximal set of centers at pairwise
distance greater than \(\delta\). The balls of radius \(\delta/2\)
are disjoint. Following a shortest path to a sufficiently far
site gives each ball length mass at least
\(\delta/2-\delta/20\). There are \(O(h/\delta)\) centers in total.
For each center choose a radius in \((\delta,2\delta)\) cutting
at most \(h/\delta\) sites, by averaging the intervals from the
distance minus the endpoint length to the inclusive distance.
Avoid critical endpoints. Use all distances before the ball cuts.
A surviving component containing a site at distance at most
\(\delta\) from a center lies in its \(2\delta\)-ball. A first
step leaving the ball of the chosen radius would meet a cut site.

Within each final component the original LP distances are at most
\(4\delta\). A component of weight exceeding \((1-\epsilon/4)W\)
would give
\[
 \sum_{u,v} w_uw_vd_{uv}
 \le W^2\big(1-(1-4\delta)(1-\epsilon/4)^2\big)<\epsilon W^2,
\]
a contradiction. The total number of cuts has the stated bound.
\end{proof}
\closingpiece{148pt}
\section{One preferred placement for each prescription}\label{dk:sec:flag}

Let \(I\) be an interior with frozen exterior. In the uniform
problem we allow arbitrary live instructions. In the edge problem
we use a physical boundary \(B\) and no other live instruction.
All former exterior contacts which were dropped are absent for
the witnesses in this comparison. Sites of \(B\) keep their states.
Edges within \(B\) belong to the exterior. If necessary retain a
name as a placeholder after some of its old connections disappear.
It records a permissible virtual equality.

\step{The regional mark bound}
Suppose first that only \(B\) can transmit. Write \(X\) for
interior purchases, \(X_B\) for the bought sites of \(B\) and
\(M\) for the switches in \(I\). A normalized uniform placement
satisfies
\begin{equation}\label{dk:eq:r1}
                         |X|+|M|+|X_B|\le |B|.
\end{equation}
Delete its interior switch edges from the old name forest.
Each resulting tree incident with such an edge has a live site of
\(B\), by following the corresponding run to a boundary instruction.
At other removed switches the run stays on the same name node.
For \(|M|>0\) at least \(|M|+1\) resulting trees are incident.
Save one boundary site in each of \(|M|\) of these trees and
buy the other live boundary sites. Restore all of \(I\) with
one common admitted type. At each saving use the old name of
that type, translating to fit the chart, or add a label when
there was none. Only distinct trees are joined. The price
comparison gives~\eqref{dk:eq:r1}. With no switch just buy the
boundary. This calculation is global and can buy a previously
protected site.

In the edge problem write \(M_C\) for interior mixed sites of
a physical blue component \(C\). Then
\begin{equation}\label{dk:eq:e1}
                     |X|+|M_C|+|X_B|\le |B|.
\end{equation}
Delete the indicated mixed edges from the forest, marking the
blue name of \(C\). Every red end has a red route to \(B\).
Thus at least \(|M_C|\) trees away from the marked name give
savings. Restore the interior in blue. The proof also works for
all mixed sites at one blue label together.

\step{A flag for one label}
For a label \(z\) in the uniform problem, a site has a veto
when an active instruction there does not offer \(z\). Put unit
capacity at eligible sites and high capacity at protected sites.
Use sources at vetoes. Supply a private sink \(v^*\) with incoming
arcs from the closed neighborhood of each \(v\) in \(I\), and
direct access also to \(v^*\) for every veto at \(v\). Define
\[
                  M_z=\{v\in M:z\text{ occurs at }v\},\qquad
                  F_z=X\cup M_z .
\]
For a normalized placement, \(F_z\) is independent in this
transfer. The columns at \(v^*\) modulo \(F_z\) vanish for a
pure \(z\)-site and are nonzero for a necessity. We call the
projected list on any set \(E\) of sites \(L_z(E)\). This is
a test on a common public matrix, using the veto rows and the
specified quotient. With \(m\) signatures and mark cap \(t\)
use \(2t+3\) source copies per signature and that same capacity
at protected sites. All relevant threshold comparisons fit
below these capacities.

Here is the exchange, including the stronger version that we
will need. Fix a normalized base. In a prescription \(S\)
consider the set of positions
\[
            O(C)=\{v\in I:\text{some label in placement \(C\)
                                     at \(v\) is outside \(S\)}\}.
\]
A purchase has no label. Restrict to equal-price placements
using subsets of the base's switch pairs with their full labels
and keeping the exterior and eligibility. Among those with
\(O(C)\subseteq O(\mathrm{base})\) minimize \(|O(C)|\), then the
number of switches. Denote the result by \(C_S\). Make this
choice \emph{before} insisting that the runs with a label in
\(S\) be supported. A two-type network permits both admitted
types everywhere. For an unsupported run meeting a switch,
consider the effect of the normalization of Section~\ref{dk:sec:model}.
With distinguished
switch ends the run has at most one switch. If its label were
outside \(S\), dropping it would not enlarge \(O\), and would
decrease its size or the number of switches. Thus at every
\(z\)-switch of \(C_S\), \(z\in S\), the opposite run has an
exit. This uses the last tie break even if both labels at some
other switch were outside \(S\).

\begin{lemma}[Simultaneous vetoes]\label{dk:le:dir}
For every \(z\in S\), use \(C_S\) in the flag. The resulting list
vanishes at a pure \(z\)-site and is nonzero at every member of
\(O(C_S)\). It is nonzero on every piece which cannot be entirely
unmarked in any viable normalized alternative. For just a
necessity and a pure-site zero one may use the original normalized
placement.
\end{lemma}
\begin{proof}
A path to the neighborhood of a pure \(z\)-site from a veto must
meet \(F_z\). For the lower bounds take a physical separator \(Y\)
to \(F_z\) of price at most \(|F_z|\). Let \(L\) be the unreached
uncut side. There is no veto there. Buy the cut provisionally,
restore \(L\) at \(z\), and save the \(z\)-switches in \(Y\).
For each \(z\)-switch in \(L\) follow its opposite run to its
first cut site. The run leads to a veto since the transmitter
of the opposite label cannot also offer \(z\). Its site edge
would repeat the switch pair. The first cut site was held.
It cannot be another \(z\)-switch on the same opposite run.
These first cut sites are distinct because the opposite names
occur in separate branches after removing the switches at \(z\).

Save each such first cut site by adding \(z\). If one were already
mixed it would require merging its existing name of that type
with the name of \(z\). They are different distinguished names.
After the indicated removals their trees can be joined, translating
the old name to fit at the saving. All its old relative gains
and the options in its name translate together. This would
improve the global preferences at no greater price. Thus in
an equality case a pure recipient gets exactly the old pair
of full labels. A protected site could not be in \(Y\).
All other switches of \(L\) may disappear. The resulting
price in place of \(X\) is at most \(|Y|-|M_z|\).
This proves independence since \(F_z\) itself is a cut.

Direct access to a tested shadow immediately raises the rank.
Otherwise, if adding all tested shadows gives no increase,
some minimum separator of size \(|F_z|\) also blocks them.
It contains no shadow or private source. Releasing any tested
physical site from it cannot expose a target, since its first
reached predecessor would already reach a shadow. Therefore all
tested sites lie in \(L\). The restoration makes them pure.
No previously inside-\(S\) site acquires an outside label.
The only moves to a recipient use its old opposite label and
the new label \(z\), so \(O\) strictly decreases if a tested
site was in \(O\). Alternatively, any tested piece is entirely
free of marks and subsequent normalization only drops marks.
This proves the assertions, including the one-label test at a
normalized placement.
\end{proof}

Drop the unsupported \(S\)-runs of \(C_S\) that meet a switch
to obtain \(A_S\). Leave free pure components unchanged.
Each dropped part has a single old switch as attachment, with
no live contact elsewhere on it. Its formerly pure sites may now
carry a label outside \(S\). They are separated from the rest of
the survivor by that one attachment. Dropping the run cannot
destroy an exit at another switch, since no other switch on the
run existed. In the one-type case there are no dropped parts.

\step{The blue version}
With no other live contacts, take \(C\) a physical blue component,
or take all physical blue components at one label \(z\).
Mark every interior neighbor of a live boundary position outside
that class as a veto. In the latter interpretation use the actual
blue label recorded at the boundary. Sites with no such label
are outside the class. Set \(F_z\) to the interior purchases and
the mixed sites of that class. All positions are eligible.
Each opposite run has a red path to \(B\). It cannot end there in
the same class, since that would connect two distinct sites of
the same blue name by a red path. Thus the same cut calculation
saves the mixed cut sites and one site on each red exit from a
removed mixed position. The latter sites may have blue names of
their own. Align these in the different trees separated by the
removals. Again the cut must have size at least \(|F_z|\).

\step{Endpoints and shadows have different roles}
For the regional one-component test use the \emph{ordinary site
columns} of both endpoints, reduced modulo \(F_z\). For a blue
edge of the class both columns vanish by the veto separator.
For a red edge both endpoints cannot
belong to that span. Otherwise the same cut blocks both. An end in
\(L\) loses the red edge on restoration. An end paid in the cut
does so too. Two saved cut ends of the same red edge are impossible,
since the savings on the opposite runs lie in distinct branches
and the savings at mixed positions of the class have different
red names. An extra saving and a retained mixed site of the class
cannot share a red name either. Thus the red count decreases
without added price. This proves the regional endpoint test used
in Section~\ref{dk:sec:branch}. A mixed endpoint in \(F_z\) may
itself have a veto, giving its shadow direct access even though
its ordinary column vanishes. For example, in Subset OCT take
a square $xaypx$ and a triangle $abca$, with only $p$ marked.
At price zero the square forces balancing and the triangle forces
the unmarked type. Take $I=\{a,b,c\}$ and $B=\{x,y\}$, with the
unmarked type blue. For the blue class we have $F_z=\{a\}$.
Both ordinary columns of $ab$ vanish modulo $F_z$. The shadow
$a^*$ survives by direct veto access.

For the stronger flag fix the same global minimum price, preferred
red vector and exterior, including the actual labels at the
boundary. For each
blue prescription \(S\), minimize by inclusion, below the base
set, the set of \emph{held blue edges} with an end in \(I\)
whose multiplier is outside \(S\). Denote this solution by
\(C_S=A_S\). For every \(z\in S\) the shadow flag vanishes
at a pure \(z\)-site. It is positive at every interior endpoint
of an outside edge. Indeed an equal-price restoration cannot
contain a mixed site on its unreached side because its incident
red edge would disappear. No red edge may disappear anywhere.
Thus there is no need to translate a surviving blue component at
an extra saving in this equality case. Every new blue edge can
use \(z\), including at the frozen boundary. Old labels on
surviving edges can be retained even where a component splits.
A zero at an outside edge would remove that edge from the
minimized set. A zero on a whole piece would restore it entirely
without purchases or mixed positions. This is the analogue of
Lemma~\ref{dk:le:dir} needed below.

\closingpiece{148pt}
\section{Charging the entrances of a piece}\label{dk:sec:raw}

Assume now that \(B\) is a genuine physical boundary with no other
live contact. There are no owners or references among the two
sides of the edges used for these charges. Physical boundary sites
can be bought in a global comparison. An arbitrary terminal with
a prescribed list would not justify the same savings.

Take the normalized placement \(A_S\). Use a different transfer
on \(I\cup B\), omitting edges internal to \(B\), with unit site
capacities even at previously protected sites and ordinary sources
at all \(B\). Let \(X'=X\cup X_B\). Write \(P_z\) for the held
boundary sites carrying label \(z\) together with the interior
switches at \(z\), or the mixed sites at \(z\) in the edge problem.
Include all components using that label. For \(J\) a selection of
labels of a single prescription write \(P_J=\bigcup_{z\in J}P_z\),
\(j=|J|\). These sets are disjoint within a prescription and
there is at most one multiplier per selected name.

In the uniform problem the score on a connected piece \(D\subset I\)
is \(|(X\cup M)\cap D|\). In the edge problem use
\begin{equation}\label{dk:eq:score}
                       |X\cap D|+\max_C |M_C\cap D|
\end{equation}
over all physical blue components, allowing the empty component.
Put \(t=|(M-P_J)\cap D|\) in the first case and
\(t=|(M_C-P_J)\cap D|\) for a maximizing component in the second.
For this proof only, add a set $Z_D$ of $t$ new sinks,
each entered from every outside neighbor of $D$.

\begin{lemma}[Joint price]\label{dk:le:joint}
In the unit transfer,
\begin{align}
 r(X')&=|X'|,\qquad r(X'\cup P_z)=|X'|+|P_z|,\label{dk:eq:single}\\
 r(X'\cup P_J\cup Z_D)&\ge |X'|+|P_J|+t-j .\label{dk:eq:joint}
\end{align}
Without the extra sinks the loss can be taken to be
\(\max(0,j-1)\).
\end{lemma}
\begin{proof}
Use a minimum separator \(Y\) to the ordinary targets and, when
required, the entrance sinks. All identical sinks are cut or
none is. If all are cut, use the no-sink calculation and add \(t\).
Otherwise the separator is physical. The unreached uncut side
\(L\) contains no site of \(B\), since \(B\) consists of sources.
If \(t>0\) no outside neighbor of \(D\) can remain reachable.
A cut site inside \(D\) could be released without exposing any
target, by first entry. Thus \(D\subseteq L\). All targets are
in \(Y\cup L\).

Save the cut positions of \(P_J\). Mark the selected names in
the old name forest. In the uniform case remove all switches of
\(L\) from that forest. In the edge case remove the selected
mixed edges in \(L\) and also the \(t\) extra mixed edges of the
maximizing component when the sinks are blocked for free. Mark
its blue name as well in that last case, for accounting only.
The number \(m\) of removed edges is at least
\[
                  |P_J-Y|+t
\]
in the free entrance case, and at least \(|P_J-Y|\) without
the extra demand.

Count the resulting trees containing a marked name or incident
with a removed edge. If any removal or mark exists there are
\(n\ge m+1\) such trees. In the uniform case each end of each
removed edge has a live cut position in its tree, by following its
run to a boundary transmission. In the edge case the blue end
is marked and the red end gives such a position by the red exit.
All routes use old held sites until reaching the cut. Keep old
name nodes as placeholders. Save one further live position from
each tree without a marked name. Such a saving is distinct from
the positions already saved.

If a tree contains \(j_C\) distinct selected names, at most
\(\max(0,j_C-1)\) additional actual purchases separate them.
Cut site edges in the minimal subtree between the names.
Charge a private site to its host as in the proof of
Lemma~\ref{bl:price}, restoring the owner-only part. Removed interior sites are already absent
for the comparison. A saved position subsequently bought is
charged here as well. The accounting name need not be separated.
For the count let \(a\) be the number of trees with selected
names, and \(e_0\le1\) the number having only the additional
accounting name among the marks. The separation price less the
additional savings is at most
\[
                (j-a)-(n-a-e_0)=j+e_0-n .
\]
Here \(e_0=0\) if the accounting name shares a tree with a
selected name, even if their multipliers differ.

Join the separated selected names using the common multiplier.
At each additional saving use its name of this type translated to
fit, or add the type there if unused. For a saved site \(v\)
the left translation of its old name is multiplication by
\(d\beta_i(v)z_i(v)^{-1}\). This keeps all previous relative
gains in that name. These are different trees
with no marked name. Restore \(L\) uniformly with the resulting
label. The accounting name imposes no constraint. With no selected
name take a fresh one. Other requirements on the remaining sites
and all old relative gains persist. The cost replacing \(X'\)
is at most
\[
            |Y|-|P_J\cap Y|-m+j
\]
in the free entrance case and one less when there is no accounting
name and \(j>0\). If \(j=m=0\) simply buy the cut. Global minimum
price gives all the stated ranks, including boundary purchases
which are already targeted sources.
\end{proof}

Write \(V(E)\) for the list of site columns of \(E\) in this
transfer modulo \(X'\), without the auxiliary sinks. Write
\(H_z=\Span V(P_z)\). A pure piece of label \(z\) is in this
space by the separator \(X'\cup P_z\). By Lemma~\ref{dk:le:joint},
\begin{equation}\label{dk:eq:deficiency}
   \dim H_z=|P_z|,\qquad
   \sum_{z\in J}\dim H_z-\dim\sum_{z\in J} H_z\le j .
\end{equation}
Since the source dimension is at most \(b\), taking the positive
terms of a prescription also gives
\(\sum_z(|P_z|-1)_+\le b\).

\step{The rank of a visit}
Take a linkage from~\eqref{dk:eq:joint} and stop at first hits of any
of its targets. It misses at most \(j\) targets in total. If \(d\)
paths visit a pure piece of label \(w\) before stopping, then the
piece has rank at least \(d\) modulo \(X'\). Indeed take a linkage
saturating \(X'\cup P_w\) from~\eqref{dk:eq:single}. It cannot
traverse pure \(w\) internally, since its first entrance already
meets a target. On the \(d\) visits take the prefixes to the piece
and keep the suffixes from the last charged \(w\)-sites. They
begin at distinct members of \(P_w\) and thereafter stay in pure
\(w\), since a change needs a switch and purchases cannot be
internal. Append them to the saturating linkage, discarding its
other routes to \(P_w\). This proves the assertion. Use this
argument for blue pieces only in the edge case. A set hanging
by one site without live contact has rank at most one by that
separator together with \(X'\).
\closingpiece{148pt}
\section{Selecting pieces by restarting paths}\label{dk:sec:pieces}

We can now state the common selection. Put \(b=\max(2,|B|)\).
In the uniform case every connected piece is eligible for this
lemma. For edges give each piece internal target weight greater
than \(d(b)P\), using the parent bound from Section~\ref{dk:sec:branch}.
We consider only witnesses with red mass at most \(P\).
The underlying graph always contains the zero-weight edges.

\begin{lemma}[Light alternatives]\label{dk:le:light}
Given disjoint connected pieces in the physical interior \(I\),
one can deterministically mark \(b^{O_\Gamma(1)}\) of them in
polynomial input time. For every unmarked piece and every relevant
base witness, normalized in \(I\) in the uniform case, there
is an alternative with score on that piece \(D\)
less than \(s=4\lceil C b^{11/12}\rceil\). The alternative
keeps the exterior of \(I\) and the same global minimum price in
both problems. It respects eligibility and the allowed switch pairs
in the uniform problem and keeps the same red vector in the edge
problem. Positions in \(I-D\) may change.
The alternatives can depend on the piece \(D\).
\end{lemma}

\begin{proof}
Fix a base and a piece \(D\) admitting no such alternative. We
prove that \(D\) is marked. For every prescription use the two
placements \(C_S,A_S\) from Section~\ref{dk:sec:flag}. All of them
are selected in the proof only. In the uniform case the total
number of positions marked in these placements and the base is
\(O_\Gamma(b)\), by~\eqref{dk:eq:r1} and the cap on switch pairs.
For edges use the purchases and all mixed sites of the visible
components in each placement. Their number is \(b^{O_\Gamma(1)}\).
The conclusions of Section~\ref{dk:sec:branch} apply to each changed
placement because neither the price nor the red vector changed.

First take a bucket of pieces containing \(D\) such that all
its other pieces avoid the indicated positions. Each competitor
is pure in all the placements. For edges a competitor has an
internal visible blue edge by its weight. The first red edge
met in a walk from that edge would have required a mixed site
of its visible component. Thus the whole competitor is pure
blue, even in a graph with arbitrarily many invisible components.

\par\addvspace{.52\baselineskip}\noindent\textbf{Which competitors does a prescription have to kill?}\enspace
Assign each competitor to the prescription of its base label.
Fix \(S\). A competitor assigned to \(S\) is still pure at a
label in \(S\) in \(C_S\), since the outside set has only
shrunk. For edges, use an internal edge of the competitor for this
conclusion. In the uniform case a competitor may lie in a dropped
part between \(C_S\) and \(A_S\). Then it lies entirely in one
such part since the old switch is avoided. These parts have rank
at most one in \(V\), at most one attachment each and there
are at most \(b\) of them. All other competitors assigned to
\(S\) have a common label \(z\in S\) in both placements.

For this calculation also group any competitor which is pure in
\(S\) in \(C_S\), and any competitor in a dropped part, even if
the base assigned it elsewhere. Use
\[
                 c_0=\lceil b^{2/3}\rceil,\qquad
                 u=\lceil C b^{11/12}\rceil .
\]
Take \(J\) to consist of the labels in \(S\) with \(|P_z|>c_0\)
among the visible labels of \(A_S\). In the uniform problem use
all labels. Always include all charges of a selected label.
By~\eqref{dk:eq:deficiency} we have \(j=|J|\le b^{1/3}\).
Call the unchanged groups at \(z\in J\) large and the remaining
groups, including the dropped ones, small. The number of small
groups of positive rank is bounded by a fixed polynomial \(G(b)\).
For the uniform case count boundary sites and at most \(b\)
switches and dropped parts. For edges use \(g_0(b)\).
An unchanged label group of zero charge vanishes. Dropped parts
have their separate rank-one bound. Fix an integer \(r\ge8\) with
\(r>4\deg G\), then choose \(C\) large enough that
\begin{equation}\label{dk:eq:power}
           j^2<u,\qquad G(b)(2c_0+2)^r<u^r .
\end{equation}
The gap \(11/12-2/3=1/4\) allows this for every fixed polynomial
\(G\), in particular independently of the later splitting
parameters. The union of the \(r\)-fold products of the small
groups has dimension at most \(G(b)(c_0+1)^r\). This bound uses
the rank of the \emph{whole group} in each copy.

\step{First case, \(\rank V(D)\ge u\)}
The public list includes the \(r\)-fold product of the unprojected
site list. Project modulo the purchases in each copy. By
\eqref{dk:eq:power} the target survives a quotient by the sum of
the small-group products. It remains to kill the large groups
without losing the target.

If the sum of their spaces \(H_z\) does not contain the target,
one ordinary projection suffices. Otherwise choose an
inclusion-minimal subfamily whose sum contains \(V(D)\).
If it contains two or more members, partition it into two nonempty
proper subfamilies. Neither sum contains the target. Use a fresh
ordinary copy modulo each sum. For a singleton use the flag
\(L_z(D)\) of its one label instead. This is nonzero by
Section~\ref{dk:sec:flag} because a restoration free of marks on
\(D\) would have score zero. Finally the sum of the remaining
large groups cannot contain the target either, since its
intersection with the minimal subfamily's sum has dimension at
most \(j\) by~\eqref{dk:eq:deficiency}. Kill the remaining groups by
one further projection. Thus three ordinary factors and one
shadow factor, with constant padding for unused factors, suffice.
All copies used in the product have independent variable classes.

\step{Second case, \(\rank V(D)<u\)}
We first build a public list whose projected columns can supply
new inputs at pieces that would otherwise have to carry many
paths. Those inputs must be disabled both on \(D\) and on the
groups this prescription is to kill.

There is a linear map losing at most \(j^2\) dimensions which
sends the spaces \(H_z\), \(z\in J\), into separate coordinate
blocks. For each \(z\) take the quotient by the sum of the other
spaces, restricted to their common total span. Its kernel on
\(H_z\) has dimension at most \(j\). A vector in the joint kernel,
written as a sum of vectors in the \(H_z\), has each summand in
the corresponding kernel. Keep a complement of the total span
as an additional block. This proves the bound.

On a piece \(E\) take the product of the raw site list and the
unprojected shadow list in an independent copy. Apply the
preceding map after the raw quotient. On block \(z\) apply the
one-label flag map for \(z\) in the second list. On the complement
keep the whole second list, including a constant padding column.
The resulting common linear map kills every unchanged large
group. On the label blocks ignore the constant padding. This
operation does not use one new variable class per label. The
second list has a single public transfer and each coordinate
block can use its own row map on that same list.

Use the paths of Lemma~\ref{dk:le:joint} stopped at their first
targets. Call a competitor overloaded if visited by more than
\(2u\) distinct paths. Its raw rank is greater than \(2u\),
so the block map cannot kill it. An overloaded competitor cannot
be a dropped part or a small group. It cannot be pure at a
selected label of \(A_S\), since an entrance to that label
already meets a target at which a path must stop. Consequently
it has a site outside the prescription in \(C_S\), or for edges
an internal blue edge of a different multiplier there.
By Lemma~\ref{dk:le:dir} and its edge version \emph{every} label
flag used on the blocks is nonzero on that competitor. Thus the
product survives in any nonzero first block. This is why the
same placement \(C_S\) was chosen for all names of a prescription.

Multiply by a further independent factor, the \(r\)-fold product
of the raw list projected modulo the sum of the products for
the small groups and the target. This kills \(D\) and the
small groups. At an overloaded piece it survives since
\[
                        (2u)^r>u^r+G(b)(c_0+1)^r.
\]
Call the product before applying the hidden row maps \(T(E)\).
There is one common map killing the target, every unchanged
\(S\)-group and all dropped parts and retaining a nonzero
column at each overloaded competitor. In particular if a
competitor is pure in \(S\) in \(A_S\), its restart is disabled.
A normalization changed a label only on a dropped part.

\step{The second transfer}
In a new digraph replace each bucket piece by \(2u\) transit
gates and \(b\) entrance sinks. An entering arc goes to every
gate and sink, and a leaving arc can leave every gate. Remove
internal arcs. Use both conventions on arcs between bucket pieces.
Nonbucket positions remain actual vertices. Use one private
unit start with a single arc to each \(p\in B\) as in
Section~\ref{dk:sec:rank}, and \(b\) further disjoint coordinate
slots. For every piece \(E\), slot, and
column of \(T(E)\), provide a private start with that column in
that slot alone. Connect it to all the exits of \(E\), bypassing
its gates. If the exit enters a compressed piece, point to
all its gates and sinks as before. These private starts are the
only inputs. In particular the physical boundary vertices have
zero input. Use fresh arc variables.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.94cm,>=Stealth,
  vertex/.style={circle,draw=ink,fill=white,minimum size=5pt,inner sep=0pt},
  transit/.style={rectangle,draw=sea,fill=fade,minimum width=13pt,minimum height=6pt,inner sep=0pt}]
 \fill[fade,rounded corners=8pt] (1.35,-1.04) rectangle (3.64,1.04);
 \fill[lightorange,rounded corners=8pt] (7.05,-1.04) rectangle (9.67,1.04);
 \foreach \y in {-.55,.55}{
  \draw[->,grey] (.3,\y)--(2.18,\y);
  \draw[->,grey] (2.8,\y)--(4.51,\y);
  \node[transit] at (2.5,\y) {};
  \node[vertex] at (.3,\y) {};
  \node[vertex] at (4.65,\y) {};
  \draw[->,sea,thick] (4.78,\y)--(6.32,\y);
  \node[vertex] at (6.45,\y) {};
  \draw[->,sea,thick] (6.57,\y)--(7.55,\y);
  \node[circle,fill=ochre,inner sep=2.5pt] at (7.67,\y) {};
  \node[transit] at (9.05,\y) {};
 }
 \node at (2.5,0) {\(\vdots\)};
 \node[above,sea] at (2.5,1.04) {competitor \(E\)};
 \node[above,ochre] at (8.36,1.04) {target \(D\)};
 \node[below] at (7.67,-1.05) {sinks};
 \node[below] at (9.05,-1.05) {gates};
 \node[draw=sea,fill=white,rounded corners=2pt,inner sep=4pt] (p) at (2.48,-1.77) {\(T(E)\) in a fresh slot};
 \draw[->,thick,sea] (p.east) to[out=0,in=-90] (4.65,-.68);
\end{tikzpicture}
\end{center}
\noindent
A restarted route takes its old suffix from an exit of \(E\).
At \(D\) it stops before using a transit gate.

Apply the hidden map in each of the \(b\) slots and retain the
ordinary inputs. Quotient the new transfer by
\[
                   ((X'\cup P_J)-D)\ \cup\
                         \{\text{all transit gates of }D\}.
\]
These physical targets remain outside the other bucket pieces.
Indeed competitors are pure. In the original linkage stop each
route on entering \(D\) at a separate new sink. A route to an
extra sink in Lemma~\ref{dk:le:joint} can use the same last step,
or stop earlier on its first entrance. On each resulting route
restart just beyond its last overloaded piece, if any, using a
separate slot. If that exit enters \(D\), arrive directly at
its sink. No remaining route traverses an overloaded piece.
Use one gate per visiting route on all other pieces, shortcut
between the first visit and last exit, and erase loops. These
walks can be shortened to disjoint paths. The remaining ordinary
starts and the new slot inputs are independent. The rank gain
on the entrance sinks of \(D\) is at least
\begin{align*}
 |X'|+|P_J|+t-j-\big(|(X'\cup P_J)-D|+2u\big)
   &=|(X'\cup P_J)\cap D|+t-j-2u\\
   &\ge s-j-2u\ge u .
\end{align*}
The first inequality on the second line uses the score in
the uniform case or~\eqref{dk:eq:score} for the maximizing physical
component. That component may be invisible.

\step{Upper bounds after restarting}
A walk avoiding the quotient positions cannot traverse \(D\).
A traversal through any other bucket piece expands to a physical
walk in that pure piece. A restart at a different piece expands
at its exit edge. It cannot begin within an unchanged \(S\)-group
or a dropped part. Hence the entrance sinks of a selected group
are separated from all nonzero inputs by the quotient positions.
To enter any other unchanged \(S\)-group a walk must pass one of
the at most \(c_0\) charged positions for that label, outside
\(D\). A dropped part has its single attachment, or no access
at all if it was cut off by \(D\). This proves the rank bounds
on those \emph{unions} of sinks by the transfer recurrence.
Take the \(r\)-fold product of the sink list in independent copies
of this entire construction. By~\eqref{dk:eq:power} the target
survives a quotient by all small groups. The large ones have
already vanished.

\step{Which columns to keep}
For each prescription use both alternatives as a direct sum of
lists, each available with zeros in the other coordinates.
Use a constant entry for optional ordinary or flag factors.
The proof projects away unused alternatives and padding. Multiply
across the fixed number of prescriptions. Each other competitor
is killed by its base prescription. The target survives all
factors. A basis must take a column from that piece. All
heights are polynomial in \(b\), and the explicit column lists,
starts and pencils are polynomial in the input.

\step{Public size}
Let \(h\le b(2b+3)\) be the shadow height. Each optional
factor has one extra constant column in its own extra coordinate.
The first alternative has height at most
\(b^r(b+1)^3(h+1)\). The list \(T(E)\) has height
\(h_T\le b^{r+1}(h+1)\), with at most
\(|E|^{r+1}(|E|+1)\) columns. The second transfer uses
\(b+b h_T\) rows or fewer. The \(b\) input slots reuse
the same public lists for all pieces in a bucket. Each of the
\(r\) independent copies of the second transfer gets its own
complete set of earlier variables. With \(p\) prescriptions,
the two alternatives and homogenization together use at most
\[
                  p\big((r+4)+r(r+3)\big)+1=p(r+2)^2+1
\]
variable classes. In particular no factor is indexed by
all the individual names. Each new region starts a separate
computation.

Finally hash the pieces pairwise independently into a power of
two between four and eight times an upper bound on the number
of pieces meeting the forbidden positions in this proof. Enumerate
affine maps over a binary field of order a power of two large
enough for the pieces and buckets, projecting onto the required
number of bits. This is a polynomial family. In at least three
quarters of the maps the desired piece is isolated for its
witnesses by a union bound. Run the basis calculation in every
bucket. Retain the indices selected in at least half the maps.
Double counting bounds the number retained by twice the number
of buckets times the height. This proves the lemma.
\end{proof}
\closingpiece{148pt}
\section{A descent through physical boundaries}\label{dk:sec:recursion}

We describe the complete region algorithm. At every stage only
one child is needed. Its weight is supported on targets retained
from its parent. Zero weight is distinct from a prohibition on
a purchase. The physical graph remains available throughout
a descent.

\step{Invariant}
In the uniform case monitor witnesses making a remaining target
necessary. In the edge case monitor witnesses with a remaining
red edge. A loss of weight in a call means that we continue
testing only the other targets. An algorithmic conclusion that
a remaining target can be forbidden or discarded is safe since
any contrary witness would be among the ones still monitored.
For a particular target all omitted earlier contacts in its
current interior are inactive on that witness by~\eqref{dk:eq:absent}.
Each omitted transmitter is outside the child. After freezing
its current exterior, every favorable replacement retains those
absences. A global improvement may buy additional
sites, which also preserves the absences. In the uniform case
we can further restrict the allowed switch pairs to the ones
in the placement now used inside the frozen boundary. Necessity
in the original family implies necessity under these restrictions.

\step{Where normalization applies}
Inside the frozen boundary require exits only for switches
in the interior. A path to a boundary instruction is enough.
The frozen switches outside may lose their old exits. Keep their
labels as permitted incidences during the comparison. The result
is still a feasible placement, since the incidence forest only
lost edges or moved old ones. After accepting a move we can
unfreeze the exterior and drop redundant switches globally.
This never introduces a new mark. In a nested comparison one
can instead defer global normalization until that comparison
has ended.

\step{Why a frozen switch may lose its exit}
Take the path \(0,1,3,4\) with a leaf \(2\) at \(1\) and
interior \(\{1,2,3\}\). Sites \(1,2\) request \(a\), site \(3\)
requests \(b\) and \(4\) requests \(c\), where \(a,b\) use
different multipliers at one name and \(c\) has the other type.
Buy \(1\), use \(a\) at \(0,2\), \(b\) at \(3\), and switch
between \(b,c\) at \(4\). Moving the payment to \(3\) and
restoring \(1\) at \(a\) leaves the exterior switch feasible
but without its old \(b\)-exit. Drop the redundant incidence
only after unfreezing. Requiring global normalization while also
fixing that switch would wrongly exclude the move.

\step{The initial call}
In the edge problem apply Section~\ref{dk:sec:branch} with the
initial controls. Stop if one target fails the necessary test.
Otherwise apply the contact step of Section~\ref{dk:sec:cuts} to
the entire family and use~\eqref{dk:eq:pieces} with \(J=Q\).
Either~\eqref{dk:eq:edgegoal} holds or a heaviest component off
\(Q\) retains at least \(W/\poly(K+2)\) edge mass. Take that
component with actual neighboring boundary in \(Q\). Only this
physical boundary can now be active for a monitored witness.

For uniform networks take one chart per initial network. One can
start with polynomially many connected networks. To see this
even for disconnected descriptions, group networks of the same
admitted types and encode the finite path offsets in their
signatures. If the active instructions of a connected component
have a common label, it can be restored entirely pure, dropping
its purchases and switches. A failure is witnessed by two
disjoint lists, counting an empty list against itself. Indeed a
pairwise intersecting family of sets of size at most two with
no common element contains the three pairs of a triangle, and
two-option lists are bipartite by type. Each failure costs at
least one mark. For every pair of public signatures keep up
to the total mark bound many components containing both.
If more occurred, that pair could not be active and disjoint.
Thus all others can be made pure. An empty component of the
network data with no eligible site needs no target.

Apply the uniform contact step of Section~\ref{dk:sec:cuts} at
the original mark bound \(t=k+2|R|\), with \(R\) the references.
Use the local uniform cut argument below immediately, treating
the original network as its piece \(D\). This produces the first
physical region, a polynomial size outcome or a site to forbid.
This initial step does not require any bound on the number of
actual exposed vertices or a piece selection before a suitable
boundary exists.

\step{Many components after a public split}
For the uniform problem, after removing a public set \(J\) in
a region with \(m\) external signatures, each component has
instructions from at most \(m+|J|\) signatures including its
held neighbors in \(J\). The preceding disjoint-pair argument
shows that, for a mark cap \(t\), at most
\[
                           t(m+|J|+1)^2
\]
positive components need to be examined. If there are more,
forbid a positive site of an omitted one. This applies also
after taking an arbitrary cut cover in the piece. For the edge
problem use~\eqref{dk:eq:pieces}, applied anew in the current
parent region. In any smaller domain include its physical outside
neighbors in the deleted set when counting components. We can
keep using that estimate on any reduced subweights in this call.

\step{Splitting a region}
Now \(I\) is connected and only its physical boundary can
transmit. Put \(b=\max(2,|B|)\). For edges run
Section~\ref{dk:sec:branch} anew with these transmitters. The
parameter in that proof is now \(b\). For the uniform problem
let \(d=b\) by~\eqref{dk:eq:r1}. In the edge case \(d\) is the
polynomial of Section~\ref{dk:sec:branch}. Let \(l\) be one
greater than the piece bound in Lemma~\ref{dk:le:light} and put
\(P=1\) in the uniform case for size estimates.

Work with a largest component of remaining internal weight
\(W_0\) after earlier splits, assigning internal edge weights
to an endpoint when appropriate. Use Lemma~\ref{dk:le:split}
with budget \(d\) and \(\epsilon=1/\poly(b)\) chosen below.
If every \(d\) failures leave a large component, apply this to
the uniform marks, or to the purchases and mixed positions
at the visible blue components. In the uniform case the
large component is pure in one label. In the edge case all but
at most \(\epsilon W_0+d\) edge weight is inside the component.
For \(W_0\) above \(b^{O_\Gamma(1)}(P+1)\) it contains a visible
blue edge, so is entirely in one blue component. In each case
use the corresponding one-label or one-component test on the
targets of the component being split, computed in the whole
parent region. For sites append the uniform factor of rank
\(\lfloor\epsilon W_0\rfloor+1\). For edges use weighted peeling
with the indicated exception bound. Taking \(\epsilon<1/(4L)\)
for the local one-label height \(L\) leaves a positive target
to forbid or discard, unless \(W_0\) has the stated polynomial
bound. The identity of the dominant class is never guessed.

Otherwise the splitter removes \(b^{O_\Gamma(1)}\) sites and
each new component has weight at most
\((1-\epsilon/4)W_0\). Use at most \(l\) such splits. Their
cumulative set has a fixed polynomial bound \(K'\).
By the component estimates there are numbers
\[
              N=b^{O_\Gamma(1)},\qquad
              H=(P+1)b^{O_\Gamma(1)}
\]
such that the heaviest \(N\) components carry all but \(H\)
of the original call's weight \(W\), or a site can already
be forbidden. Include the cost of every incident edge in \(H\).
In particular \(W_0\ge(W-H)/N\). If \(W\) is above a sufficiently
large polynomial in \(b\) times \(P+1\), the two heaviest new
components each have weight at least
\((\epsilon W_0/4-H)/N\ge\epsilon W/(16N^2)\).
Only a largest component is split, so the number of components
above this last threshold increases. A small \(W_0\) bounds \(W\)
as well. Otherwise obtain \(l\) connected pieces of weight
\(W/\poly(b)\) or more, greater than \(dP\) in the edge case.

Take an unselected piece \(D\) of Lemma~\ref{dk:le:light}. Its
actual exterior positions lie in the parent boundary and the
split set. For each monitored witness it admits a light placement
with score at most \(s\). Freeze the exterior of this placement.
In the edge case the placement still has the same red vector.
Repeat the contact step of Section~\ref{dk:sec:cuts} inside \(D\),
now with these neighboring transmitters and the parent's
polynomial bounds. We obtain a set \(Q\) of order polynomial
in \(b\). Unless there is a size outcome, the remaining weight
is a polynomial fraction of the parent weight. It remains to
reduce the boundary from \(\poly(b)\) to \(O(s)\). We do this
separately for the two applications.

\closingpiece{148pt}
\section{The uniform cut argument}\label{dk:sec:uniform}

Write \(t=s\) in a light piece and use the original mark cap at
the initial uniform call. Make the cut cover of
Section~\ref{dk:sec:rank} in \(D\) with price cap \(2t\).
Use the individual sites of \(Q\), the original transmitter sets
and the neighborhoods of individual members of \(Q\) as its public
subsets. Forbidden sites have high capacity. Enlarge \(Q\) to
\(M_0\) by this cover. Set weights in \(M_0\) to zero. Choose a
largest positive component \(U\) off \(M_0\) by the component
bound above. Its weight is a reciprocal polynomial fraction
of the parent weight or we have a size outcome or a site to
forbid.

\begin{lemma}[A separator for a necessary site]\label{dk:le:three}
If \(U\) contains a positive necessary site \(v\), there is
a separator of \(U\) from \(Q\) in \(D\) of size at most \(3t\)
avoiding \(U\).
\end{lemma}
\begin{proof}
Take the light placement for that witness, or the initial
placement. At fixed exterior, fixed local price, and using
subsets of its switch pairs, minimize the number of marks
outside \(M_0\) in a realization normalized inside \(D\). This retains
the cap \(t\). Put \(Z\) equal to the marks in \(Q\). Work
in \(D-Z\), with the held switches of \(Z\) still transmitting
their lists. Partition \(Q-Z\) by the pure components left
after removing all remaining marks.

\step{A single part}
For a pure component \(V\) of label \(z\) with \(V\cap Q\ne
\varnothing\), separate \(V\cap Q\) from the other parts and
all vetoes of \(z\), including those from the old exterior
and the switches of \(Z\). The remaining purchases and switches
at \(z\), denoted \(F_z\), separate these sides. Every exit from
\(V\) in \(D-Z\) must go through \(F_z\). Let \(Y\) be the
covered minimum cut and \(J\) the reach of the surviving
source side off \(Y\). Another feasible separator is
\[
                 (Y\cap(V\cup F_z))\cup(J\cap F_z).
\]
Indeed a path avoiding this separator must leave \(V\) before
meeting \(Y\), via a reached member of \(F_z\). Hence
\(|Y-(V\cup F_z)|\le |J\cap F_z|\).

Restore \(J\cup V\) at \(z\), provisionally buying
\(Y-(V\cup F_z)\). Keep any other old purchases outside this
union. For each \(z\)-switch removed from \(J\) follow its
opposite run to the first cut site. Its exit is contrary,
including when the exit ends at a switch of \(Z\). Its first
cut site lies outside \(V\cup F_z\), and the sites so obtained
are distinct. Save them by the same move as in
Lemma~\ref{dk:le:dir}. An already mixed recipient would improve
the reference preferences. The price cannot increase.
All adjacencies to the outside agree, since an exit from \(J\)
uses \(Y\) and an exit from \(V\) uses \(F_z\). All original
instructions inside the region were included as possible vetoes.
New marks occur only in the cover. Normalization can only drop
marks. Thus \(v\) cannot be reached, by the secondary choice.

\step{Unions of parts}
For a union of at least two parts use an ordinary covered minimum
binary cut between the union and the remaining parts. Its price
is at most \(t-|Z|\). For a singleton use the preceding cut
including vetoes, with the same upper bound. If some union
leaves \(v\) connected to a surviving source, take a minimal
one. It has at least two parts. Its cut separates \(v\) from the
complement, and the cuts for a split into two nonempty proper
subunions separate \(v\) from the union itself. Otherwise take
the full-union cut, or no cut for an empty family. Add \(Z\).
All the positions belong to \(M_0\), the price is at most
\(3(t-|Z|)+|Z|\), and the cuts therefore separate the entire
component \(U\). This proof uses an arbitrary physical set
\(Q\), with no degree condition on its members.
\end{proof}

Test the separator by a flow which cannot buy \(U\). On failure
forbid a positive site of \(U\). On success descend to the
component containing \(U\) off that separator in \(D\), with
positive weight retained on \(U\) only. This component avoids
\(Q\), so~\eqref{dk:eq:absent} leaves only the new physical
boundary for a witness to necessity. This is also the argument
at the initial call, with only a polynomial overhead.

\closingpiece{148pt}
\section{The cut argument for exceptional edges}\label{dk:sec:edge}

In a light edge piece \(D\) with contact set \(Q\), enlarge it to
\(M_0\) by the two-way cut cover at cap \(2s\). Use arbitrary
predeletions of sites in \(Q\), individual members of \(Q\) and
all vetoes transmitted from the immediate exterior. Choose a
heaviest component \(U\) off \(M_0\) with its retained internal
weight \(W_U\). For~\eqref{dk:eq:pieces} include the split set and
\(M_0\). Again \(W_U\ge W/\poly(b)\) unless the parent size
bound holds.

Suppose some remaining positive edge of \(U\) is red. Use its
light realization with the same red vector. For every physical
blue component \(C\) let \(V_C\) be its pure sites, \(M_C\)
its mixed sites. We claim that
\begin{equation}\label{dk:eq:shield}
    U\cap V_C\text{ can be separated from }Q\text{ in }D
                       \text{ by at most }2s\text{ sites}.
\end{equation}
Let \(F=(X\cup M_C)\cap D\) and \(Z=F\cap Q\).
Separate \(V_C\cap Q\) in \(D-Z\) from the other members of
\(Q-Z\) and the positions with a live exterior neighbor outside
\(C\). A held member of \(Z\) is in \(C\). The cost is at most
\(|F-Z|\), since an exit from \(V_C\) within \(D\) must meet
\(F\). Let \(Y\) be a covered minimum cut and \(J\) the survivor
reach of its first side. As in Lemma~\ref{dk:le:three},
\[
                   |Y-(V_C\cup F)|\le |J\cap(F-Z)|.
\]
Restore \(J\cup(V_C\cap D)\) blue and provisionally buy the
positions on the left. A switch of \(C\) in \(J\) has a red exit.
A live exterior site of \(C\) cannot end this exit, since two
distinct sites of \(C\) would then be joined by a red path. Any
other exterior departure from \(J\) would start at a veto.
Nor can the exit run through a different mixed site of \(C\) in
\(Z\). It meets a first cut position outside \(V_C\cup F\).
Save these positions, aligning their different trees as in the
regional endpoint test. Price cannot increase. If \(J\) met
\(U\) it would contain \(U\), since the cut belongs to \(M_0\).
The red edge would then have disappeared without a new one.
This is impossible. Now \(Y\cup F\) gives~\eqref{dk:eq:shield}.
An unblocked path to \(Q\) starting in \(U\cap V_C\) would stay
pure in \(C\) up to that set and reach its source side.

\step{Finding a large child}
We do not know the blue component or the cut in~\eqref{dk:eq:shield}.
Apply Lemma~\ref{dk:le:split} in \(U\) with budget \(d+2s+2\) and
\(\epsilon_0=1/32\). Split only components of current internal
weight greater than \(\theta W_U\), with
\[
                    \theta=\frac1{100(g_0+1)(d+2s+2)}.
\]
Use internal edge weights assigned to one endpoint. Each
successful split decreases the sum of squared component weights
by at least \((\epsilon_0/4)\theta^2W_U^2\). Thus there are only
polynomially many splits and split sites. All costs of order
\((P+1)\poly(b)\) below can be absorbed by increasing the parent
size threshold once. The threshold does not determine any of
the polynomials used to construct these sets.

\step{A large component survives all the failures}
Suppose the splitter certifies this on a component of internal
weight \(w>\theta W_U\). After the purchases and visible mixed
sites fail, the large component contains a visible blue edge,
as all but at most \(\epsilon_0 w+d\) edge weight is in it and
at most \(dP\) weight is invisible. Hence the component is
entirely pure in one \(C\). At least \((1-\epsilon_0)w\) of
the assigned site weight is in \(U\cap V_C\). By
\eqref{dk:eq:shield} a cut of size \(2s\) from \(Q\) can leave
reachable weight at most \(\epsilon_0 w\). Apply
Lemma~\ref{dk:le:penalty} in all of \(D\), using \(Q\) as sources,
weight just from this component and \(a=8s\). The optimal
objective is at most \(2s+8s\epsilon_0<3s\). Its cut has
order at most \(3s\) and its reach has weight below \(3w/8\).
Thus components off the cut avoiding \(Q\) keep in total at
least \(5w/8-3s\) internal edge weight. By~\eqref{dk:eq:pieces}
one of them keeps a reciprocal polynomial fraction, counting
only targets of the indicated heavy component. The earlier splits
inside \(U\) were auxiliary. They do not have to remain deleted
in \(D\). If the public value or mass test fails, the red
supposition was false.

\step{All final components are small}
Use~\eqref{dk:eq:pieces} with both split sets and \(M_0\). Keep a
polynomial number of the heaviest components, accounting for all
but \((P+1)\poly(b)\) of \(W_U\). Sample one site per retained
component. Take a cut cover in \(D\) from arbitrary subsets of
the sample to \(Q\), at cap \(2s\).

Some visible component \(C\) has weight at least
\(W_U/(2(g_0+1))\) on edges with pure ends in \(U\), after
allowing the bounded incident and invisible losses. For its pure
sample sites there exists a covered cut of size at most \(2s\)
by~\eqref{dk:eq:shield}. Components touched by the purchases,
the mixed sites of \(C\) or this particular cut account for
at most \((d+2s)\theta W_U\) weight. Each untouched sampled
component containing the indicated pure edges is entirely
pure at \(C\) and reaches its sample off that cut. After removing
the whole new cover a reciprocal polynomial fraction of the
weight remains behind a separator of size \(2s\) avoiding
the corresponding component. To see this, take the components
in \(U\) off the new split sites and cover. Those inside the
untouched components just considered are disjoint from the
particular covered cut and separated from \(Q\) by it. Only
the incident weight of the new cover is lost. Apply
\eqref{dk:eq:pieces} with these additional deletions and test
the resulting components by flows in \(D\), forbidding the
component being tested. A heaviest success retains at least
\(W_U/\poly(b)\) weight or the parent size outcome holds.

The algorithm tests only the public cut and weight bounds.
Above the size threshold, if either construction in its applicable
case fails to provide a child of the promised weight and boundary
order, no positive edge of \(U\) can be red. Discard any one.
On success descend to the connected side in \(D\) of the
cut, keeping the selected target weights from \(U\).
In the large-component case use the selected component of the
penalty cut. Each child avoids \(Q\), so~\eqref{dk:eq:absent} again
leaves only the new physical boundary.

\closingpiece{148pt}
\section{Base cases and multiplication of bounds}\label{dk:sec:size}
When the boundary is constant, try all its absences, type names
up to renaming, relative group data and the relevant incidences.
In the uniform case a scenario specifies the boundary data, the
available full switch pairs in the interior and the local price.
For this scenario try all choices of at most \(|B|\) eligible
marked positions and their states, allowing a subset of the
available pairs without repetition. For coverage we can restrict
the allowance to pairs used by a normalized realization. Every
label at one of its switches has a run to a boundary transmitter.
Remaining pure components independently use
a common option of the lists at their boundary, or a fresh label
if there are none. For each feasible scenario keep just one
realizing record across all choices of positions. A subset of
the actual allowed pairs cannot introduce a new forest edge.
The number and total size of the retained records are bounded.
An omitted positive site is unnecessary. The number of components
of the graph is immaterial.

For edges enumerate the possible records of the frozen exterior
after deleting the interior.
Use ordinary connectivity on held boundary sites, together with
their pure equivalence relations and relative gains. Virtual
links of the exterior are included. Realize the latter relations
by spanning trees of forced edges of the indicated type and
product within each class. Within each ordinary component connect
the remaining pieces by a tree of two-edge paths on fresh middle
vertices, using the two forced types in order. These links create
no pure equality between different pieces. Test and ignore
inconsistent records. For actual exterior data this construction
preserves the extension test. Indeed the increments in cycle
rank on gluing depend just on the connectivity partitions on the
overlap, for each type and for the union. Their equality is the
forest condition of Lemma~\ref{bl:count}. The prescribed relative gains give
precisely the further consistency test in each type.

For each record try all sets of at most \(|B|\) purchases in
the interior. At fixed payments test the blocks, using blue
whenever available and red only where necessary. Count just
physical network edges with an end in the interior, in the
restricted global order. Take the least tuple of local price,
red count and ordered red incidence vector \emph{over all}
feasible payment sets for the record. Keep only this one winning
vector per feasible record. For actual exterior data any better
tuple would improve the global choice with that exterior.
Discard winners of weight exceeding \(P\). The remaining union
has weight \(O_\Gamma(P)\) since the number of records is
constant. This gives a discard or a size outcome. An empty
boundary is immediate in both problems.

Every noninitial descent has the estimates
\[
  W\le b^{O_\Gamma(1)}(1+P+W'),\qquad
  b'\le3s=O_\Gamma(b^{11/12}).
\]
Take \(P=1\) for uniform sites. Above a sufficiently large
fixed threshold \(b'\le b^{23/24}\). Thus the sum of the
logarithms is \(O(\log(b+2))\) and the products of the factors
are polynomial. The initial call uses a polynomial overhead
only once. There is one child per step. Failure of a necessary
condition ends the descent with an actual site prohibition or
an edge discard. Restarting upon this single change costs at most
the number of original sites or edges respectively. This proves
both selection goals.

\step{An explicit order of choices}
For a check on polynomial dependence in the physical edge case,
take \(L=10b^2\) for the one-component height. The packing dual
gives doubled length at most \(2L(b+3)\le50b^3\). Rounding with
\(\eta=1/64\) costs less than \(10^8b^6\) sites. At most this
many sites and the boundary are tested as second anchors for a
given first anchor. Thus \(q=10^{18}b^{12}\) suffices for both
the combined set and the exception weight divided by \(P\).
With \(S=B\cup X\), Lemma~\ref{dk:le:count} allows \(10^{19}b^{13}\)
visible components. One may use \(G=10^{21}b^{13}\) for the group
count in~\eqref{dk:eq:power}, covering also the uniform case.
Then \(r=64\) and \(C=100\) suffice since
\[
       G(2c_0+2)^r/u^r \le 10^{21}(6/100)^{64}b^{-3}<1.
\]
Only after this choice are the piece count, split sizes and
contact covers fixed. At \(b\ge(12\cdot101)^{24}\) the new
boundary is at most \(b^{23/24}\). The initial one-name height
may have an exponent depending on the groups. That cost is paid
only once per descent. These estimates illustrate the size
recurrence and make no claim to useful practical exponents.
\closingpiece{148pt}
\section{Returning to a marked graph}\label{dk:sec:return}

\begin{proof}[Proof of Theorem~\ref{dk:th:main}]
Write $k_0$ for the input budget and set $k=\min\{k_0,|V(G)|\}$.
For the trivial balancing group the empty deletion suffices.
At budget zero test the blocks directly. In either of these cases
return the empty graph at budget zero if the input already passes.
For rejection, here or at a packing test below, return a marked
triangle at budget zero with nonidentity product, or a marked
triangle for parity. In all other cases keep budget $k$.
In particular, even when $k_0\ge |V(G)|$, a lift must account
for the actual cost of the output solution.

Encode the marks as in Corollary~\ref{bl:marked}. Start with
Theorem~\ref{bl:approx} at budget $k$. A packing of mass above
$k$ certifies rejection. Otherwise the returned vertices are
polynomially many initial owners. Localize the passing graph by
Lemma~\ref{bl:localize}, using the deterministic single-set guard
construction in the proof of Theorem~\ref{bl:set}.
At the first edge question use the preferred red certificate
from Section~\ref{dk:sec:model}.

\step{Promoting the exceptional part}
For a family with one common type start with all candidates
that allow red. In each of the two tests of the polynomial
round of Lemma~\ref{bl:polyround} use a packing threshold
above the bound in~\eqref{dk:eq:edgegoal}.
The first test restricts candidates to red. The second asks that
every surviving block be monochromatic in the two colors
candidate and noncandidate. Both use the deterministic packing
or deletion procedure. Every failing block has a candidate edge.
Give its packing weight to any such edge. The incident sum bound
is one at each physical site. As long as the candidates contain
the preferred red set, at most a fixed polynomial \(P\) in the
initial parameter is assigned to red edges.

For this last assertion, remove the purchases and the mixed
positions in blue components having at least two such positions.
Their total is polynomial by Lemma~\ref{bl:excess}. Indeed
each such component contributes at least two mixed positions
to one name and multiplier. Summing those charges costs at most
twice the excess, even when components share a name. In the
remaining graph a path between two distinct surviving red-edge
ends uses only red edges. Any maximal blue run on such a path
would otherwise have two distinct mixed ends. Thus a block
containing a red edge off this removal consists entirely of red
edges. It passes each test in which it occurs. The unit loads
give the asserted bound on the total red allocation. Only this
existence argument for the removal set is needed.

When the packing exceeds the threshold, the edge selection
therefore discards one positive candidate and we restart the tests.
If both tests produce deletion sets, promote their union. Outside it retain
the old lists on candidate blocks and restrict the others to blue.
The first test makes both types available throughout every
candidate block. The second ensures no block mixes the two cases.
No preferred red edge has been restricted. By the localization
induction of Section~\ref{bl:induction}, all remaining
networks have uniform lists after
this one round for two types. If both types were common to start
with, this operation was unnecessary.

\step{Finding a domain}
Use the deterministic preliminary reserve $S_0$ of
Section~\ref{bl:prepool}, obtained by the single-set version
of Lemma~\ref{bl:terminal}.
Each component off \(S_0\) has at most one true conflict. With
\(A\) the owners, apply the single-set component test on
\(A\cup S_0\) to these components \emph{with their decorations}.
Impose the full restoration tests of every unlisted component on
these references and set it aside whole. Keep the earlier links
and absences on surviving ends. Only on retained components
select the first conflicts by the coefficient-row test in
Section~\ref{bl:prepool}, extending $S_0$ to the
final reserve. This gives compatibility at the remaining
unreserved hosts even if bought.
Select the new reference preferences of Section~\ref{dk:sec:model}.
Keep the old inherited links and absences. Run the uniform
selection on the retained unreserved networks, including networks of
one forced type with no switches. In either kind of network, a
forbidden site is required to stay present and pure. A favorable
move uses a subset of the same full switch pairs locally.
No pair in use elsewhere can be repeated. Thus the local
realizations can be chosen successively on one global witness.
We obtain a polynomial set of eligible sites containing every
network purchase and switch of that witness. Include all owners and
reserved sites.

\par\addvspace{.52\baselineskip}\noindent\textbf{How many base pieces remain?}\enspace
Put the private components of each reserved host into the base
with that host as their single pole, just as for a promoted host.
Their ordinary-owner tests hold by localization. Take the full
reference set \(R\) of owners and reserved sites for this operation.
All these base components are disjoint passing interiors meeting
the rest only at $R$. Apply Lemma~\ref{bl:few} and the
deterministic single-set construction of Section~\ref{bl:prepool}
to their entire union.
At the current reference data at most \(k+|R|\) components can
fail their restoration tests before interior purchases. For each
one- or two-reference failure guard, more than this many occurrences
would exclude the guard. Keeping up to this bound per guard therefore
retains every failure in polynomially many explicit components.
Impose the full restoration tests for the others on their references
and set their interiors aside. In the listed pieces include the
base offers in Lemma~\ref{bl:base}, obtained by enumerating
the bounded-depth
transcripts of first surviving contacts. A subsequent purchase of a
pole drops its instructions. The retained links on surviving ends
keep earlier restoration tests valid.

\step{Which return argument is used}
Use the structural return in the proof of
Lemma~\ref{md:lem:local} on the whole passing body, with the
domain just found. We need only the contact reductions of
Section~\ref{md:sec:contact} and the block-tree shortening.
The construction of a local domain by exact scalar matrices
plays no part here. We spell out which tests and payments survive.

Impose the restoration tests for discarded parts by unary tests
and edges on the references. In particular the components set
aside at \(S_0\) never enter the pure-label compression.
For the private components at a retained unreserved host
keep the owner-only tests and impose the symbolic
edge for every owner exposure with its allowed types and common
path gains. These are legitimate links on the covered solution.
Conversely they give the pair tests involving the host.
An unlisted connected part of a uniform network uses one label.
For every retained neighbor \(x\) intersect the types on all
its contacts, keeping \(i\) only when every incidence has the
same offset \(\delta_{x,i}=g^{-1}\beta_i(v)^{-1}\) from its
interior host \(v\). Use only the admitted type in a forced
network. An empty list forces \(x\) absent. Between two neighbors
\(x,y\) give the common types with gain
\(\delta_{x,i}\delta_{y,i}^{-1}\) in type \(i\). On any surviving
solution the actual lists of labels they offer now intersect
pairwise. The bipartite argument of Section~\ref{dk:sec:recursion}
gives one common label for the removed part. A single surviving
neighbor needs just its unary test, and a part with no surviving
neighbors can use any admitted label. Restore the part and then
its private material.

A base piece has at most two poles. Keep the ordinary-owner
tests independently of the poles. Apply Lemma~\ref{md:lem:bundle} for each set of at most
two ordinary owners passing their unary tests and each subset of
the poles. Take the union, allowing one interior failure as in
Section~\ref{md:sec:contact}. Take the retained contact
ends and all candidate interior payments of the base as terminals
of a second contact selection on the passing body, for no terminal
loss and for each one-terminal loss. This is the double application
of Lemma~\ref{md:lem:bundle}. Shorten the remaining block trees,
retaining contact sites and branch positions, with cliques for
retained blocks and common-type edges for chains. A chain without
a common type uses two different forced types with a real internal
articulation as the middle site. The forward witness buys only
listed sites in the base. Every vertex of the shortening has a real original identifier.
Lift any purchases there by the block-tree argument in
Section~\ref{md:sec:local}.
With at most one base payment undo the second contact reduction
and then the first. With two or more buy the at most two poles
instead and restore at the owners alone. None of these operations
requires knowing an intended assignment of the old labels.

\step{Ordinary edges and budget}
Collapse identical parallel constraints and renumber the remaining
vertices, keeping their original identifiers for the lift. There
are constantly many records per pair. Return to the given marked
problem by the construction in Section~\ref{md:sec:realize}. All
original vertices of the output start unmarked. A balancing option
of gain $g$ uses $k+2$ paths of product $g$, marked internally
exactly when the unmarked type is forbidden. An unmarked-only
edge uses $k+2$ unmarked paths of each of two distinct products.
For parity use lengths two and three. Encode a mark on an internal
vertex or an edge of the path as appropriate.

In particular the two-edge paths for an empty list use the two
\emph{existing} types in order. For a forced vertex attach $k+1$
private neighbors with conflicting parallel edges, then expand the
edges by the same bundles. We leave these forced purchases in the
output. The reduced solution already pays for them.

\step{Lifting a solution}
Here $k'=k$. Let $Y$ be any solution of the output of size
at most $k'$. Each surviving pair of ends retains at least two intact
paths of each required kind. Their block imposes a legal choice.
With a missing end the remnants hang freely. Forget payments
internal to the bundles and on the private neighbors of forced
sites. A forced site itself must be in $Y$, since at least one
of its $k+1$ neighbors remains. Write $Y_0$ for the payments
on original identifiers.

For each explicit base interior $C$ put $t_C=|Y_0\cap C|$.
First buy the union of poles for all $C$ with $t_C\ge2$ and
restore those interiors. Undo both contact selections for $t_C\le1$.
Restore the omitted uniform parts, their decorations and the
components set aside at $S_0$. Drop the synthetic edges and undo
the list restrictions and promotions. The resulting set $X$ in
the input satisfies
\[
 |X|\le |Y_0|-\sum_C t_C+\sum_C\min\{t_C,2\}
       \le |Y|\le k'\le k_0 .
\]
All lifting operations use stored original identifiers and take
polynomial time. Conversely the covered minimum uses only listed
positions and extends through the bundles. The number of retained
positions, the expansions and the encoding length after local
renumbering are polynomial in $k+2$.
\end{proof}
\endgroup

%% file: part08.tex
\articlegroup{ET}{Bounded treewidth and excluded minors}
\unit{hereditary}{Deletion to classes of bounded treewidth and their flips}
\begingroup
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\cc}{\mathcal C}
\renewcommand{\F}{\mathbb F_2}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\euler}{\mathrm e}

Deleting vertices to obtain a tree illustrates a
difficulty with a replacement argument. Restoring
a vertex might create a cycle. Deleting a further
vertex might disconnect the survivor. To avoid
both changes we will match the number of occurrences
of each relevant piece, up to an equivalence that
works in every exterior.

\keybox{\lab{Main result.}
Fix a class $\cc$ of finite simple graphs of
bounded treewidth defined by a fixed
$\mathrm{CMSO}_2$ sentence. On an arbitrary input
graph, vertex deletion into $\cc$ has deterministic
$2^{o(k)}N^{O(1)}$ decision and recovery and a
deterministic polynomial kernel. Positive integer
prices and protected vertices are allowed. The cap
$k$ is on total price and $N$ is the input bit length.
The target need not be hereditary. In this same
time one can count all repairs at every price
through $k$.}

\noindent
The width bound is on the \emph{survivor}. Examples
include forests, outerplanar graphs, graphs of
treewidth at most two, a single nonempty tree, a
single path, and a disjoint union of an even number
of cycles. In the last three examples the family
need not contain induced subgraphs of its members.
We will also handle a class of dense survivors in
Section~\ref{hw:flip}.

Two distinctions from the overview matter here. As in
Section~\ref{ov:first}, we can locate candidates at two scales,
one polynomial set for the kernel or a family of linear sets
at every fixed rate for search. Both use the same description
of a repaired piece. The polynomial reduction needs no fast
numerical routine. A separate choice is what to preserve at
each boundary. The table follows the exchange of
Section~\ref{ov:multiplicity} through the computation of a
minimum and the computation of all counts.

\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}Z{.23\linewidth}Z{.32\linewidth}Z{.38\linewidth}@{}}
\toprule
Object & One optimum & Every price and its count\\
\midrule
Private component & Cheapest option per outcome
& Polynomial of all choices, \eqref{hw:private}\\
Equal intact descriptions & Move a payment to an earlier
copy, Lemma~\ref{hw:lem:menu} & Multiply the conditional
factors, Lemma~\ref{hw:product}\\
Unknown separator & \multicolumn{2}{l}{Check the first
balanced choice by Lemma~\ref{hw:protocol}.}\\
Unknown flip & \multicolumn{2}{l}{One transcript per
deletion by Lemma~\ref{hw:recover}.}\\
Return to a graph & Corollary~\ref{hw:poly} &
Minimum count under the hypotheses of Theorem~\ref{hw:minimum}\\
\bottomrule
\end{tabular}
\end{center}

\section{What the reduction preserves}\label{hw:sec:statement}

Fix $w\ge1$ such that every member of $\cc$ has treewidth at
most $w$. A class is \emph{hereditary} if it is closed
under induced subgraphs. We will point out a simplification
when this holds. A fixed finite palette of vertex colors
is allowed throughout the structural reduction and its
verification, with unary color predicates in the sentence.
The ordinary kernel return will concern uncolored targets. Constants may depend on the fixed
class and sentence. Logarithms are binary unless marked $\ln$.

Let $G$ have positive integer vertex prices in binary, with
some vertices optionally protected against deletion. Write $N$ for
the input bit length. An affordable
repair $X$ avoids protected vertices, costs at most $k$ and leaves
$G-X\in\cc$. Choose any set $O$ of observed vertices, without
prescribing their statuses. Set $t=k+|O|+1$. For $U\subseteq O$
define the \emph{trace cost}
\[
 c_G(U)=\min\{\operatorname{price}(X): X\text{ affordable},\quad
                                      X\cap O=U\},
\]
with an empty minimum equal to infinity. Keeping the entire
function implicitly is useful when another problem reads those
same deletion bits.

\paragraph{Reduced instance.}
Use a fixed host graph with a Boolean presence bit per vertex,
additional bits, bounded-fan-in gates and fixed-width clauses.
A setting must satisfy these tests and induce a member of $\cc$
on the present vertices. Inactive vertices disappear, even when
isolated. The instance records the bits on $O$ and the total
price of its selected options. Define $c_I(U)$ by the same minimum
over accepted settings at trace $U$. There is a decoding table
into the original graph, used only for witness recovery. All
interactions with the original graph must be settled before the
numerical solver is called.

\closingpiece{244pt}
\begin{theorem}[Structural reduction]\label{hw:thm:struct}
In each of the following deterministic modes one can construct
a family $\mathcal I$ with
\begin{equation}\label{hw:trace}
c_G(U)=\min_{I\in\mathcal I} c_I(U)
                       \qquad\text{for all }U\subseteq O.
\end{equation}
Every accepted setting decodes to a repair of the same price and trace.
\begin{enumerate}
\item In polynomial time construct one instance of $(t+1)^{O_{\cc}(1)}$
bits, with a polynomial-size set of possible original purchases.
\item For every rational $0<\eps\le1$, in
$O_{\cc,\eps}(2^{\eps t}N^{c_{\cc}})$ total time, construct instances
with $O_{\cc,\eps}(t)$ host vertices, edges, variables and gates,
and polynomially many fixed-width clauses in $t$. Here
$c_{\cc}$ is independent of $\eps$. The possible names in the
decoding table of each instance can also be limited to
$O_{\cc,\eps}(t)$.
\end{enumerate}
\end{theorem}

The two modes preserve one cheapest completion per trace.
Different traces may use different instances. Neither the
complete set of optimum repairs nor their multiplicity is
preserved by this exchange. For all choices we will
use different private tables in Section~\ref{hw:all}. In the polynomial mode the price test may be stored
as a binary sum instead of a circuit.

\paragraph{Relation to other results.}
Prior work includes polynomial kernels for planar forbidden-minor
deletion~\cite{hw:flms} and a constructive kernel for width two~\cite{hw:schols}.
The algorithm of Lokshtanov et al.~\cite{hw:lokshtanov} addresses
$H$-induced-minor-free inputs, with a quantitative time bound.
Here the original graph can be arbitrary. We fix the target and allow a condition such as
connectedness in addition to the width bound.
The time result uses signed network evaluation in the spirit
of~\cite{hw:claude}, with the required boundary-preserving version in
Section~\ref{hw:sec:open}.

\subsection{The example to keep in mind}

Let the target be maximum degree at most two. Place $u$ on
the boundary and let four private leaves be its neighbors.
If $u$ is held, a single leaf contributes one unit to the
degree at $u$. The first three matter. More than three have
the same effect as three in every outside context.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,every node/.style={font=\small}]
\foreach \off/\titletext/\remaining/\tint in {0/Original star/4/warn,132/Delete one leaf/3/warn,264/Delete two leaves/2/teal}{
  \begin{scope}[xshift=\off pt]
    \node[ink] at (0,40) {\titletext};
    \foreach \x/\y/\j in {-21/21/1,21/21/2,-21/-21/3,21/-21/4}{
      \ifnum\j>\remaining
        \draw[warn] (\x,\y) circle (3pt);
      \else
        \draw[ink,line width=0.7pt] (0,0)--(\x,\y);
        \fill[teal] (\x,\y) circle (3.1pt);
      \fi
    }
    \fill[ink] (0,0) circle (3.9pt);
    \node[ink] at (12,0) {$u$};
    \node[\tint] at (0,-37) {degree \remaining};
  \end{scope}
}
\end{tikzpicture}
\end{center}

\noindent
With $u$ protected and budget one, the correct answer is no.
Capping first and subtracting later gives $\min(3,4)-1=2$,
a false positive. The correct computation is $\min(3,4-1)=3$.
This order of operations is the reason for the correction bit
in Section~\ref{hw:sec:compile}. Even correct truncation
can fail for a target that tests parity. In that case we
will also keep a residue of the untruncated count.

There is a second issue. A private site adjacent to $u$ and $v$
when both survive has a different interface when $v$ is deleted.
Even counting correctly at the wrong interface can invalidate
a replacement. If the only possible neighbors are $u,v$, the
indicator for seeing exactly $\{u\}$ is $x_u-x_{\{u,v\}}$,
where $x_u$ means held and $x_{\{u,v\}}=x_ux_v$.
Section~\ref{hw:sec:structure} generalizes this identity without
using a variable for each component.

\paragraph{Proof order.}
First find a boundary whose surviving neighborhoods
have bounded size and a short list of possible names.
Next, for each intact type and each possible new type,
offer the cheapest opportunities to change between them.
Account for the untouched pieces by a linear form.
This gives the structural reduction. We then verify the
small hosts, give the return to the original problem,
and treat Boolean rules and flips.
\section{Piercing subtrees with polynomial guards}\label{hw:sec:select}

Call an object \emph{active} if its polynomial, called its guard,
is nonzero at a hidden common point. The algorithm knows
the polynomials. It need not find that point. We use the following
form of the guarded subtree argument. In particular, the two
applications to lists below need no separate container theorem.

\begin{lemma}[Guarded piercing]\label{hw:lem:pierce}
Fix $c,d$. In a rooted forest consider connected, nonempty sets
of nodes. Each carries one of polynomially many guards of degree
at most $d$ in $m\le ct$ common field variables. Use a finite field whose
elements have polynomial bit length and whose arithmetic is
polynomial time. The applications here use Boolean points in $\F$.
Given a guard and forbidden nodes, suppose we can find a set
with that guard avoiding those nodes whose top is deepest, or
report none, in polynomial time. The top is the node closest
to its tree's root.

For every fixed $\delta_0>0$ there is a deterministic procedure
of total cost $O_{\delta_0}(2^{\delta_0 t}\operatorname{poly}(N))$
offering sets of $O_{\delta_0}(t)$ nodes. For every common point
with at most $t$ pairwise disjoint active sets, some offer meets
all its active sets. The degree of the input polynomial is
independent of $\delta_0$.
\end{lemma}

\begin{proof}
Take $d\ge1$, a small fixed rational $\delta>0$ and
$\ell=\max\{1,\lfloor\delta t\rfloor\}$. Use the same
procedure for bounded $t$, increasing the constant to cover
the finitely many possible dimensions. This avoids enumerating
field points even when the field is large.

\step{Small rank}
Use formal polynomials of degree at most $j$ in the space $V_j$.
A node of the search stores chosen forest nodes $K$, a degree
$j$ and a nonzero subspace $W\subseteq V_j^*$. Initially $K$
is empty, $j=d\ell$ and $W=V_j^*$, of dimension
$D=\binom{m+d\ell}{d\ell}$. On the branch for a point $x$,
evaluation at $x$ on $V_j$ lies in $W$.
With $a=\dim W$, form the maps
\[
   M_f:W\longrightarrow V_{j-d}^*,\qquad
   (M_f u)(g)=u(fg),\qquad a_f=\operatorname{rank}M_f .
\]
Ignore sets hitting $K$ and zero-rank guards. A zero-rank
guard vanishes on a covered point by testing $g=1$.

Choose $0<\rho<1/2$ with $D\rho^\ell<1$ uniformly in this range.
Such a fixed $\rho$ exists since $\log D/\ell=O_{c,d}(\log(2/\delta))$.
If a remaining guard satisfies $0<a_f\le\rho a$, take two children.
The zero child uses $\ker M_f$. The nonzero child uses
$\operatorname{im}M_f$, reduces $j$ by $d$ and adds to $K$ the
top of one uncovered set carrying $f$. The two new dimensions
sum to $a$. Evaluation at $x$ is preserved in the appropriate
child because the image of evaluation is $f(x)$ times evaluation
at the lower degree. Each degree drop reduces dimension by a
factor at most $\rho$. Fewer than $\ell$ drops can occur on
a live path, so $j\ge d$ whenever the maps are needed.

\step{Large rank}
Otherwise fix a large integer $s$ and put $H=\lceil 2s/\rho\rceil$.
Choose a remaining set of deepest top over all eligible guards,
temporarily forbid its top and repeat up to $H$ times. The
chosen sets are disjoint. A later intersecting subtree with top
no deeper than the earlier top must contain the earlier top.
If fewer than $H$ choices are made, add these tops to $K$,
output it and stop. With $H$ choices and guards $f_i$, branch in two ways.
\begin{enumerate}
\item Keep $K,j$ and replace $W$ by
\[
 W'=\sum_{\substack{J\subseteq[H]\\|J|<s}}
         \bigcap_{i\notin J}\ker M_{f_i}.
\]
Skip an empty space. A covered point with fewer than $s$
active selections remains covered.
\item Add all $H$ tops to $K$ without changing $W,j$. Allow
at most $\lfloor t/s\rfloor$ such moves on a path.
\end{enumerate}
A basis of $W'$ can be chosen from the union of the summands.
Each basis vector has nonzero image under fewer than $s$ maps.
Thus the sum of the restricted ranks is at most $s\dim W'$.
Some restricted rank is at most $sa/H\le\rho a/2$.
The original rank exceeded $\rho a$ and restricting loses at
most the codimension. Hence $\dim W'\le(1-\rho/2)a$.

For coverage take the second child only when at least $s$
selections are active. Any active set later still avoiding $K$
was eligible throughout this earlier greedy scan. Its top
was no deeper than each selected top when selected. If it
intersected a selection it would now hit $K$. Thus all the
charged active sets from different second moves are disjoint.
These disjoint charges number at most $t$,
so there are at most $\lfloor t/s\rfloor$
such moves on the followed path. The final size is at most
$\ell+H(1+t/s)$.

\step{Time}
The first batch move occurs at most $B=\lceil2\ln(D)/\rho\rceil+1$
times. Record just the word of batch moves, including its
possible prefixes. By counting positions for at most $t/s$
second moves, there are at most
\[
 2^{O(\log(t+2)+(t/s)\log(2+sB/t))}
\]
such words. For any fixed word force its successive choices.
Only small-rank splits then branch, and their dimension sums
are additive. There are at most $D$ live leaves and depth at
most $D+B+t/s+1$. This bounds the total work by summing over
words. Per node, Gaussian elimination and the oracle calls
take $O_H(D^{O(1)}\operatorname{poly}(N))$ time. In particular
we enumerate subsets of the \emph{fixed} $H$ selected guards,
never $H$-tuples of input objects. First make
$\log D=O_{c,d}(\delta\log(2/\delta)t)$ small compared to the
rate, then fix $\rho$, then increase $s$ since $B/t$ is now
bounded. All choices can be made effectively.
\end{proof}

\begin{corollary}[Sparse support]\label{hw:cor:support}
For polynomially many named indices with fixed-degree Boolean
guards in $O(t)$ variables, one can offer $O_\eps(t)$ names
at any fixed small rate, covering the entire active support
at every point where it has size $O(t)$.
\end{corollary}
\begin{proof}
Use a forest consisting of one isolated node per index and
rescale $t$ by the known constant in the support bound.
The active singletons are exactly a disjoint packing.
\end{proof}

The same proof permits integer guards at integral points if a
polynomial public bound on the absolute values of all guard
evaluations of interest is available. Reduce modulo a prime
above the bound, found by trial division in the next doubled
interval, so zero and nonzero are unchanged.

For the counting applications here the Boolean form suffices. In particular
indicator formulas that later count integer multiplicities may
be evaluated modulo two during selection provided their intended
values are zero and one. We return to integer arithmetic before
computing any count.
\section{How many interfaces can matter?}\label{hw:sec:structure}

\subsection{Finite descriptions and repeated pieces}

A piece is a graph with at most $b$ ordered boundary
names on distinct vertices. Its other vertices are private.
Two pieces with the same boundary are glued by identifying the
names, keeping their interiors disjoint. Allocate shared edges
to just one operand. A description records boundary adjacency
and is interchangeable under gluing, forgetting and introducing
names, adding named edges and relabeling. At empty boundary it
determines acceptance. For fixed $b$ there are finitely many
descriptions with a computable bound. The details below also
explain the time needed at larger constant boundaries.

\paragraph{An explicit choice of descriptions.}
Use the incidence vocabulary of vertices, edges, incidence
and equality, with the color predicates when present.
A $\mathrm{CMSO}_2$ sentence can quantify vertices,
edges and sets of either sort, with membership and tests of
cardinality modulo fixed integers. Use the fixed quantifier
depth $a$ of the sentence after rewriting adjacency and set
equality with this vocabulary. Include a separate
record of all edges between named vertices and their
colors. The names must have identical colors in
operands to be glued. At depth zero record all atomic
truths on the constants, named sets and the fixed moduli.
At depth $j+1$, retain the depth-$j$ information and the four
sets of attainable depth-$j$ records on extending the structure
by one vertex name, edge name, vertex set or edge set.
These records determine truth by induction on formulas.

For a gluing, keep the membership of each element name in the
two operands. A private element appears in only one. Atomic
incidences between different private sides are false.
Cardinalities add modulo each fixed modulus, subtracting each
shared boundary member once. In the extension step, a named
element is either an identified boundary vertex in both children
or a private element on one side. For the latter choice use
the unextended lower type on the other side and require the
element distinct from every shared name. Edges are private
by construction. New sets correspond exactly to pairs of
sets agreeing at the shared vertices. These rules compute the
set of extensions from the two children and prove the composition
claim by induction. Forgetting a constant projects the records
recursively. Adding a fresh isolated vertex is a disjoint
union and adding a named edge is a gluing with one new edge.
This is the finite-type principle underlying CMSO methods
such as~\cite{hw:cms}.

It follows that a decomposition of bounded width computes the
description in polynomial time for bounded $b$, including when
the input piece itself fails the target property. Add the
external names to every bag and apply the operations above.
At bounded $b$, a bounded graph realizing any type that occurs
can be obtained by enumerating simple graphs in increasing
size and matching the complete description. Termination follows
from the input piece. The maximum time over the finitely many
realized types is a constant at fixed parameters. One can
instead close the finite state tables on the bounded bag size,
retaining a realizing expression for every state reached.
For later use an arbitrary piece with $v$ vertices and $e$
edges can also be evaluated in
$f(b)2^{O_a(v+e)}(v+e+1)^{O(1)}$ time by brute force over at
most $a$ nested quantifiers. The exponent coefficient is
independent of $b$.

\begin{lemma}[Repeated pieces]\label{hw:lem:saturation}
For each fixed boundary cap $r$ there are computable
constants $M,P\ge1$ with the following property. Consider
$j$ pieces with identical description on the same boundary
of size at most $r$, with no edges internal to the boundary.
In any outside context we may retain just
\begin{equation}\label{hw:period}
 \rho(j)=
 \begin{cases}
       j,&j<M,\\
       M+((j-M)\bmod P),&j\ge M
 \end{cases}
\end{equation}
copies without changing acceptance. For a hereditary
target we may take $P=1$.
\end{lemma}
\begin{proof}
Take $M$ at least the maximum number of descriptions
at any of the given boundary sizes. The powers of one
description under gluing at multiplicities
$1,\ldots,M+1$ repeat. Since gluing is an operation on
descriptions, the sequence is periodic from $M$ on with
period dividing $P=M!$. This proves~\eqref{hw:period}
by interchangeability, including for different
realizations of the same description.

For a hereditary target and a fixed exterior,
acceptance as a function of multiplicity is also
nonincreasing. Removing one copy's private vertices
takes an induced subgraph. A periodic nonincreasing
binary sequence is constant. Only the answer has to
stabilize. The descriptions themselves can still
alternate.
\end{proof}

\subsection{Finding a boundary before the solution is known}

Fix a hidden affordable $X$ for the coverage proof. Ignore prices
and protections to find a set $A$ of size $O_w(t)$ with
$\tw(G-A)\le w$. Use the deterministic constant approximation
for this minor-closed target~\cite[Corollary 2]{hw:gupta}, rejecting
if its size exceeds the approximation bound for budget $k$.
Add $O$ and compute a decomposition of $G-A$ with bags of
size at most $w+1$~\cite{hw:bod}. We need only the width bound on
this remainder. It need not be in $\cc$.

Write $x_v=\ind{v\notin X}$ for the \emph{presence}
bit. A vertex is called live when this bit is one. For every nonempty connected
set of vertices $C$ in $G-A$, take the subtree of bags meeting
$C$. For each set $J$ of $w+1$ distinct neighbors in $A$
assign a copy of this subtree the guard $\prod_{v\in J}x_v$.

\closingpiece{112pt}
\begin{lemma}[Boundary]\label{hw:lem:boundary}
In either mode of Theorem~\ref{hw:thm:struct} we can offer sets
$B\supseteq A$ so that for each affordable $X$ some offer
satisfies
\begin{equation}\label{hw:boundary}
|S_D|\le r:=3w+2,\qquad S_D=N_G(D)\cap (B-X)
              \quad\text{for every component }D\text{ of }G-B.
\end{equation}
The polynomial mode has one $B$ of size $O_w(t^{w+2})$.
The fixed-rate version has $|B|=O_{w,\eps}(t)$ per offer.
\end{lemma}
\begin{proof}
Disjoint projections come from disjoint sets. At most $k$ of
them can meet $X$. Contract each of the other $h$ active sets
to a point, retaining the $w+1$ indicated adjacencies per point.
The resulting simple bipartite graph is a minor of the survivor.
Every nonempty subgraph of a width-$w$ graph has a vertex of degree at
most $w$, by using a leaf of a reduced decomposition.
Hence $(w+1)h\le w(h+|A|)$, so the packing bound is $k+w|A|$.

Although there are many connected sets, there are only
$\binom{|A|}{w+1}$ guard labels. For Lemma~\ref{hw:lem:pierce}
try possible tops in decreasing depth. At a candidate top
outside the forbidden nodes, take its descendant region reachable
without crossing one. Retain the vertices whose \emph{whole}
occurrence subtrees lie there. Some induced component must see
all of $J$ if a witness exists there, since the condition
persists on connected supersets. At the deepest successful
node, such a component has that top. This implements the oracle.

The fixed-rate version follows by piercing. For the polynomial
mode run the same deepest-top greedy procedure separately
on each guard, forbidding each chosen top in turn. If the
packing bound is exceeded, this guard is inactive at every
affordable solution. Otherwise keep all its tops.
In either mode close the chosen nodes under lowest common
ancestors, at most doubling their number, and add the vertices
of the chosen bags to $A$ to form $B$.

An unchosen tree region has at most two adjacent chosen nodes.
Two incomparable lower neighbors would force their common
ancestor to be marked in the region. The projection of a
component $D$ of $G-B$ is connected and avoids all chosen nodes.
Each neighbor in $B-A$ occurs both in that region and at a
chosen node, hence in one of the two adjacent bags. There are
at most $w$ neighbors in $A-X$ by piercing. This gives
$2(w+1)+w$ as claimed.
\end{proof}

\subsection{Few distinct neighborhoods, including all subsets}

\begin{lemma}[Dictionary]\label{hw:lem:dict}
In a covering choice of $B$, the number of distinct subsets
of the sets $S_D$ in \eqref{hw:boundary}, together with all live edges inside
$B$, is $O_w(k+|B|+1)$.
\end{lemma}
\begin{proof}
At most $k$ touched components, those meeting $X$, contribute
at most $k2^r$ sets. Order the live neighbors of each untouched
component arbitrarily. For each pair of positions $i<j\le r$
make a simple graph on $B-X$ of the corresponding pairs.
There is one path per contributing component, with disjoint
interiors, so after ignoring duplicate pairs this graph is
a minor of $G-X$.

In the union of these $\binom r2$ graphs and the direct graph,
every $p$-vertex induced subgraph has at most
$w(1+\binom r2)p$ edges. Remove low-degree vertices successively
to get an ordering with at most $d=2w(1+\binom r2)$ later
neighbors per vertex. Each nonempty clique is specified by
its first vertex and a subset of those neighbors. There are
at most $|B|2^d$ of them. Every nonempty subset from an untouched
component is such a clique.
\end{proof}

Let $\mathcal T$ contain all distinct subsets of size at most $r$
of the sets $N_D=N_G(D)\cap B$, the empty set and the direct
edges in $B$. In polynomial mode take $\mathcal L=\mathcal T$.
In list mode apply Corollary~\ref{hw:cor:support} with the monomials
$z_T=\prod_{v\in T}x_v$ for $T\in\mathcal T$. By the dictionary
lemma one of the linear lists $\mathcal L$ contains every true
monomial. Always include the empty set. On each branch require
\eqref{hw:boundary} by fixed-width clauses, and forbid every omitted $T$ from
being wholly held. These tests are mandatory for soundness
on branches other than the covering branch.
Explicitly, for each $D$ forbid every set of $r+1$
neighbors in $B$ from being simultaneously present.
For each omitted $T$ impose $\bigvee_{v\in T}\neg x_v$.
Construct the $z_T$ for $T\in\mathcal L$ by AND gates,
setting $z_\emptyset=1$. All these tests are on listed
boundary bits. We never try to check the packing
hypothesis at a proposed setting.
\section{One reduction for both outputs}\label{hw:sec:compile}

For $S\in\mathcal L$ with $S\subseteq N_D$, let $J(D,S)$
consist of $D$, the named sites $S$ and their contacts into $D$.
Keep all edges inside $D$ and none inside $S$. Compute the
description $\sigma(D,S)$ of this intact piece. This uses
a decomposition of $G-A$ restricted to $D$, with $S$ added
to every bag. Group the occurrences $(D,S)$ by the pair
$g=(S,\sigma(D,S))$. The number of groups is at most a
constant times $|\mathcal L|$.

\subsection{Which occurrences need individual choices?}

Give each $T\in\mathcal L$ its own formal coordinate $z_T$.
Define an integer linear form for each occurrence,
\begin{equation}\label{hw:mobius}
a_{D,S}(z)=
       \sum_{\substack{T\in\mathcal L\\S\subseteq T\subseteq N_D}}
                       (-1)^{|T|-|S|} z_T .
\end{equation}
\begin{lemma}[Exact neighborhood]\label{hw:lem:exact}
On any setting passing the boundary and omission tests, with
$z_T=\prod_{v\in T}x_v$, the value of \eqref{hw:mobius} is $\ind{S_D=S}$.
\end{lemma}
\begin{proof}
If $S$ contains a deleted site every term vanishes. Otherwise
every subset between $S$ and $S_D$ is in $\mathcal L$, since
it is true and its size is at most $r$. These are precisely
the contributing terms. Sum their signs by the binomial theorem.
\end{proof}

An occurrence $(D,S)$ is \emph{active} when its
row evaluates to one. Thus each component has exactly
one active occurrence. For group $g$ write $m_g$ for
its active multiplicity. Suppose a solution changes
the interiors of $j_g$ of these occurrences by
nonempty purchases. Then
\[
                 0\le j_g\le m_g,\qquad
                 \sum_g j_g\le k.
\]
We shall use only the second inequality in constructing
offers. The numbers themselves are unknown.

\subsection{The price of changing a description}

For each occurrence $(D,S)$ form a menu indexed by
resulting descriptions $\tau$. A menu entry is a
cheapest permitted \emph{nonempty} purchase in $D$
of price at most $k$ which leaves description $\tau$
with $S$ held. If none exists that option is missing.
The intact case is always handled separately. There
are constantly many possible outcomes per occurrence,
since $r$ and the sentence are fixed.

Use a tree decomposition of $D$ with $S$ in every
bag, ending with bag $S$. Introduce and forget one
vertex at a time, introduce each edge once and make
binary joins at equal bags. In each state store
the bag deletion mask, the description on the
surviving bag and a bit recording whether any
deletion has been charged. Minimize the price.
Prohibit deletion of protected vertices, omit edges
incident with deleted vertices and charge a deletion
when its site is forgotten. At a join require the
same bag mask, glue descriptions and add the prices,
taking the OR of the two charged bits. The two parts
overlap just on their bag and have disjoint edge
sets. Induction using the composition rules proves
the recurrence. At the root use the states with
charged bit one. Store the actual deleted set for
each minimum. We may compute all menus in polynomial
input time. Only a small number will enter the host.

\begin{lemma}[Moving an outcome to a cheaper occurrence]\label{hw:lem:menu}
In either mode of Theorem~\ref{hw:thm:struct} we can
offer sets $R$ of occurrences with the following
guarantee. Every affordable repair $X$ covered by
the boundary choices has a replacement, at no
greater price and with the same purchases on $B$,
using only menu entries of active occurrences in
some $R$. In polynomial mode one set of size
$O_{\cc}((k+1)|\mathcal L|)$ suffices. In the
fixed-rate mode the size per offer is linear in $t$.
\end{lemma}
\begin{proof}
\step{How many alternatives do we need?}
For each pair $(g,\tau)$ order the occurrences
in $g$ admitting the option $\tau$ by increasing
option price, breaking ties by their identifiers.
We claim that the first $j_g$ active occurrences
in each such list suffice, using an entire shorter
list. Replace every nonempty private purchase by
the minimum for its outcome. Now suppose a purchase
giving $\tau$ uses a later occurrence. At most
$j_g-1$ other occurrences of this group are
occupied. Among the first $j_g$ active ones for
$\tau$ there is therefore an unoccupied occurrence
which can supply it no more expensively. Exchange
these two contributions,
\[
    (\tau,\sigma)\longmapsto(\sigma,\tau),
                         \qquad g=(S,\sigma).
\]
The boundaries are identically named and the two
private sets are disjoint. The multiset of descriptions
on $S$ is unchanged. Congruence, applied to their
union, proves acceptance. In particular this step
needs no closure under induced subgraphs. Fixing
one late choice does not disturb any earlier one,
so the exchanges terminate.

\step{One polynomial set}
In one price list take the first basis of the rows
of \eqref{hw:mobius} over $\mathbb F_2$ in that order. Delete
the selected rows and repeat $k$ times, stopping
on exhaustion. The first active row remaining
at any round extends the span of its predecessors,
since evaluation modulo two is zero on those
predecessors and one on the row. Thus the first
$k$ active rows are covered for all settings of
interest. For a list on boundary $S$ the row
dimension is at most
\[
               d_S=|\{T\in\mathcal L:S\subseteq T\}|.
\]
A given $T$ contributes at most $2^r$ times, apart
from the fixed number of pairs of descriptions
per $S$. Hence the total over lists is
$O_{\cc}(|\mathcal L|)$. This gives the stated bound.

\step{Linear sets at fixed rates}
Let $p$ be the number of groups, $p\le Ct$ for a
constant $C$ fixed by the boundary selection.
For a large fixed integer $b$ guess just
$u_g=\lfloor j_g/b\rfloor$ for each group. The
logarithm of the number of choices is at most
\[
       \log\binom{p+\lfloor k/b\rfloor}{\lfloor k/b\rfloor}
                =O\!\left(\frac{t}{b}\log(2+Cb)\right).
\]
Ask for $h_g=b(u_g+1)$ active positions from each
price list in that group. The sum of these quotas
is $O_{\cc}(k+bp)$.

Use the greedy-basis argument of
Corollary~\ref{val:first}. In the block of rows
for a price list give its entry of index $i$ the
column
\[
          a_{D,S}(z)\,y^i(1,i,\ldots,i^{h_g-1})^{\mathsf T}.
\]
Take a direct sum over lists, with successive
disjoint index ranges. The hidden coordinates
$z_T$ are shared and independent of the valuation
variable $y$. Over the rationals at the intended
point, Vandermonde independence picks precisely
the first $h_g$ active positions, or all active
positions when there are fewer. Each remaining
column is a combination of the chosen ones with
coefficients divisible by $y$. Lemma~\ref{val:select}
therefore offers these positions together at
linear scale. Use every occurrence of the offer
with all its options. Choose $b$ large after $C$
is known and the selection rate after $b$. The
quota guess is only for coverage and need not
be checked in the host.
\end{proof}

\begin{lemma}[Clipped counts]\label{hw:lem:clip}
Let $f_i$ be integer linear forms and let $a\ge 0$ be an integer.
Consider integer input vectors $z$ on which every $f_i(z)$
is zero or one. Take a maximal independent set of the coefficient
rows over $\mathbb F_2$, remove these rows and
repeat for $a$ rounds, stopping earlier if exhausted. Let $R$
contain the retained row indices. For every such setting,
\[
       \min\!\left(a,\sum_i f_i\right)
                     =\min\!\left(a,\sum_{i\in R} f_i\right).
\]
If fewer than $a$ rows evaluate to one, all such rows are retained.
\end{lemma}
\begin{proof}
For an integer input $z$, reduction modulo two commutes with
evaluation. With $r_i$ the reduced coefficient row, the active
indices are exactly those with $r_i\cdot(z\bmod2)\ne0$,
since the integer values are zero or one. Apply
Lemma~\ref{filt:copies}(2) to this linear functional.
Repeated identical rows retain separate indices.

\end{proof}

This use of integrality is essential. For example,
the form $2z$ takes value one at $z=1/2$ but its
coefficient vanishes modulo two. Our coordinates
$z_T$ and the option bits below are Boolean.

\subsection{Subtract first, then reduce the count}

Write $R_g=R\cap g$. Each offered row has an option bit $b_{D,S}$ meaning that a
specific menu entry is used instead of the intact piece. Set
unoffered row bits to the constant zero. An enabled bit requires
exactly one menu choice and, by individual implications on
the neighbors of $D$, $N_D\cap U=S$ for the held set $U$ in
$B$. Different layouts of the same component are mutually
exclusive. Charge the chosen price and the prices in $B$.
Enforce all pins and the price cap.

\keybox{\lab{The accounting identity.}
For each group $g$ use
\begin{equation}\label{hw:count}
n_g=\sum_{(D,S)\in g}\big(a_{D,S}(z)-b_{D,S}\big),
                         \qquad c_g=\rho(n_g).
\end{equation}
Every corrected summand is zero or one on every permitted
setting, even away from a covering branch. A selected replacement
is represented separately.}

Treat each $b_{D,S}$ as a fresh column confined to its one group.
With $d_S$ as in Lemma~\ref{hw:lem:menu}
put $D_g=d_S+|R_g|$. No corrected row in $g$ uses more than
these $D_g$ available columns. More importantly,
\begin{equation}\label{hw:dimension}
\sum_g D_g\le C_{\cc,r}2^r|\mathcal L|+|R|.
\end{equation}
Indeed each $T$ has at most $2^r$ subsets, each with constantly
many possible descriptions. This bounds the number of inputs to
one aggregate form per group, even when a component table is dense.

Both the boundary coordinates $z_T$ and the correction bits
$b_{D,S}$ are integral. Apply Lemma~\ref{hw:lem:clip} to the
\emph{corrected} rows at depth
$M$. At most $MD_g$ rows remain in $g$. Sum their original signed
coefficient vectors in polynomial preprocessing of this case.
Each resulting integer has magnitude at most $MD_g$. This gives $\min(n_g,M)$. Separately sum
\emph{all} the corrected coefficient vectors modulo $P$.
The resulting linear form gives $n_g\bmod P$. The two
values together determine $c_g$ by~\eqref{hw:period}.
No individual row of an unoffered component needs
its own variable.

\paragraph{Counter size.}
A signed linear form on $d$ bits with coefficients of magnitude
$O(d)$ can be thresholded using $O(d+1)$ Boolean gates.
Separate the signs and use a constant number of digits in a
power-of-two base of order $\sqrt{d+1}$, at least two.
At each digit place, count selected bits separately for
each digit value. Balanced binary addition on $a$ unit bits
costs $O(a)$ gates, since level $i$ costs $O((i+1)a/2^i)$.
There are $O(\sqrt{d+1})$ distinct digit values. Multiplying
counts by their digits and summing costs
$O(\sqrt{d+1}\log^2(d+2))=O(d+1)$ gates. Apply this argument
with $d=D_g$ to test $n_g\ge j$ for $1\le j\le M$.
For the residue a running sum modulo the fixed $P$
costs $O_{\cc}(D_g+1)$ gates. Use one fixed table
to test $c_g\ge j$ through $M+P-1$. Sum over groups
using \eqref{hw:dimension}. The same construction with padding to at
least $k+1$ bits tests the budget on a linear list. Positive
prices above $k$ can be treated as protection. In polynomial
mode keep the binary price test as a sum.

\par
\subsection{The graph and correctness}

Create the following fixed host graph in each case.
\begin{enumerate}
\item Give $B$ one vertex per site with presence bit $x_v$.
Include every direct edge with its pair in $\mathcal L$.
No omitted direct edge may have two surviving ends.
\item For each group attach $M+P-1$ disjoint copies of its intact
representative, identifying only the boundary names. Copy $j$
has all its interior vertices enabled exactly when $c_g\ge j$.
\item For each available menu entry attach its own representative.
Enable its interior exactly when this entry is selected.
\end{enumerate}
All representatives are edge-free on their boundary, which was
recorded in the descriptions. Each enabled piece has all its
named ports present. A representative with no private vertices
adds nothing. Outside $B$ take fresh names for every realization.

For soundness fix any accepted setting. The implications and
Lemma~\ref{hw:lem:exact} assign each original component exactly
one active layout. If selected for replacement, perform its
actual purchases. Its survivor can be substituted for the enabled
menu representative in the current context. The remaining
components of each group are present in exactly the reduced
multiplicity \eqref{hw:count}. Undo this reduction and substitution one group
at a time using Lemma~\ref{hw:lem:saturation}. All original live
edges are accounted for. The resulting repair has the indicated
price and observed trace. For completeness take the replacement
of Lemma~\ref{hw:lem:menu} and apply the same equivalences
forward. It gives a feasible setting of no higher price on some
branch. This proves \eqref{hw:trace}, before any further thinning of menus.

\paragraph{Sizes and original names.}
At fixed rates all the displayed counts of sites, variables and
gates are linear in $t$. The possibly long lists of implications
are fixed-width clauses and can be deduplicated on this small
dictionary. The decoder can store long lists of original names
outside the numerical routine.

For linear name pools there are at most $Ct$ menu entries at
the preceding rates. Include all purchasable names of $B$ and
all names from entries using at most $L$ deletions. Guess the
set of larger entries to be used, discarding guesses of total
size above $k$ and disabling every unguessed large entry.
The total number needed is at most $k/(L+1)$ by positivity and
disjointness of the selected interiors. The number of guesses is
at most
\[
 \sum_{j\le t/(L+1)}\binom{\lceil Ct\rceil}{j}
        \le 2^{O(t\log(2+C(L+1))/(L+1))},
\]
for $C,L\ge1$. Take $L$ large after $C$ is fixed. The resulting
pool has size $|B|+LCt+k$ at most. This last branching step
can be omitted when only the reduced instances are wanted.

In polynomial mode write $a=w+2$. Then $|B|=O_w(t^a)$,
$|\mathcal L|=O_w(t^{ar})$ and $|R|=O_{\cc}(t^{ar+1})$
by the price lists of Lemma~\ref{hw:lem:menu}. Thus $O_{\cc}(t^{ar+2})$ original names suffice.
The reduced description excluding the decoder uses at most
$O_{\cc}(t^{a(r+1)+1}\log(t+2))$ bits. The largest clause lists
come from forbidding $r+1$ held neighbors and testing the
exact layout against each offered row. Renumber the reduced
objects. All selection and basis counts can be capped by the
actual ground size when $k$ is large in binary. If
$k\ge |V(G)|^2$, use the original graph as the host with
all original names. Its edges already number $O(k)$.
A direct binary adder for the truncated prices uses
$O(|V(G)|\log(k+2))=O(k+1)$ gates in this range. Thus
no construction needs to materialize $k$ positions for a
budget exponential in the input length.

Choose rates for piercing, the dictionary, price lists and large
options successively, after each previous size coefficient is
known. Each can cost an arbitrarily small fixed fraction of
the target exponent. No input-polynomial degree depends on
these choices. Theorem~\ref{hw:thm:struct} follows.
\section{From small descriptions to exact sums}\label{hw:sec:verify}

For search it would be enough to certify a convenient
small separator of each successful graph. If we count
solutions, every choice of separator and every packing
of components could introduce multiplicity. We prove
one verification theorem for both problems. The
separator is chosen by a deterministic rule. We guess
its output, then check the rule using the components
it claims to separate.

\begin{theorem}[Exact verification on a sparse host]\label{hw:thm:host}
For a fixed $\cc$ as in Theorem~\ref{hw:thm:struct},
consider a host with $O(m)$ vertices and edges, a
presence bit per vertex, $O(m)$ bits and deterministic
bounded-fan-in gates, and polynomially many clauses of
fixed width. Fixed unary colors are allowed. The weight
of a setting is a product of integer factors of
polynomial bit length in $m$. Suppose their total
incidence is $O(m)$, each reads $O(\sqrt m)$ bits
and entries can be evaluated in polynomial time.
Then one can compute
\[
          \sum_{x\ \mathrm{valid}}
             [\,H(x)\in\cc\,]\prod_i f_i(x)
\]
deterministically in $2^{o(m)}$ time up to a polynomial
in the supplied input length. Here $H(x)$ is the graph
induced by the present vertices, and validity refers
to the gates and clauses. In particular one can decide
existence and recover a setting.
\end{theorem}

For the last conclusion use unit weights and pin bits.
No decomposition of the host is supplied. The host
may have arbitrarily large treewidth. Only a successful
induced graph is required to have width at most $w$.

\subsection{Choosing the separator on the actual graph}
\label{hw:choice}

Fix a public order on the host. Rescale $m$ so that
the order of the host is at most $m$. Fix a small rate
$\eta>0$, choose an integer $b\ge2$ later and put
$l=\lfloor m/b\rfloor$. We work at sufficiently large
$m$ that $l\ge\lceil\log_2(b+2)\rceil$.
For a fixed setting write $H=H(x)$. Consider the
following rule, depending only on $H$.
\begin{enumerate}
\item Start at $P=\emptyset$. If every component of
$H-P$ has size at most $l$, return $P$. Otherwise
take the largest component $W$, breaking ties by the
least vertex. Set $a=|W|$, $c=\lfloor3a/4\rfloor$.
\item In $W$ seek a set $Z$ of size at most $w+1$
such that $W-Z$ splits into two anticomplete sets
of size at most $c$ each. Reject on failure.
Minimize $|Z|$, then its increasing list in
lexicographic order. Add $Z$ to $P$ and repeat.
\end{enumerate}
We never output a partition into two sides.

\begin{lemma}[A uniquely specified separator]\label{hw:canon}
The rule succeeds if $\tw(H)\le w$. On any successful
run the final set has size at most
$K=O_w(b\log(b+2))$.
\end{lemma}
\begin{proof}
Assign the vertices of $W$ to bags containing them
in a width-$w$ decomposition. At a weighted centroid
bag, each remaining component has size at most $a/2$.
Pack the components into two sets by always adding
the next to a lighter set. The final difference is
at most $a/2$, so each set has size at most $3a/4$.

Each step processes more than $l$ vertices and
reduces each resulting component to at most three
quarters of its former size. Each vertex participates
in at most $1+\lceil\log_{4/3}(m/l)\rceil$ steps.
Thus we may take
$K=(w+1)2b(1+\lceil\log_{4/3}(2b)\rceil)$.
\end{proof}

\subsection{Checking the guess, including better competitors}
\label{hw:replay}

Enumerate each candidate output $Q$ of size at most
$K$ once, requiring its vertices present. Suppose that
all components of $H-Q$ have order at most $l$. We
will distribute them among $O_{b,\eta}(\sqrt m)$
parts. Each part contains whole components and has a
local test that can read them, their original names
and every contact to $Q$. There are no edges between
the parts. The graph on $Q$ is public.

\begin{lemma}[Checking the deterministic choices]\label{hw:protocol}
The local tests can certify that the rule returns $Q$
using $O_{w,b,\eta}(\sqrt m\log^2(m+2))$ bits of
replies in total. The replies are uniquely determined.
One part on $u$ vertices needs
$O_{w,b,\eta}(3^u m^{O_{w,b}(1)})$ work.
Checking the combined replies takes
$2^{O_{w,b,\eta}(\sqrt m)}m^{O_{w,b}(1)}$ time.
\end{lemma}
\begin{proof}
\step{Which component is processed next?}
Start with $P=\emptyset$ and insist that $P\subseteq Q$
throughout. Each part groups its components by their
current neighborhood $S\subseteq Q-P$. For each
nonempty $S$ report total order and least vertex,
or an empty symbol. Join the known edges inside
$Q-P$ and complete every reported nonempty contact
set to a clique. These are the true connections on
$Q-P$. Add each report's order once to the component
of its $S$ and update its least vertex. Components
missing $Q-P$ have size at most $l$. Hence the next
$W$, its order and the tie break are determined.
Each local test recognizes its own contribution to
$W$ by its contacts. At termination require $P=Q$.

\step{Which separator is first?}
Try exact sizes $1\le p\le\min(a,w+1)$. For the
first feasible size determine the next member
of the list by binary search. Force the prefix
already chosen, forbid skipped positions up to its
last member, and ask whether some further member
lies in the interval from the next position through
a trial endpoint. This question is monotone in the
endpoint. We must allow competitors anywhere in $W$,
including inside the parts. Only the winner has
to be in $Q-P$. There are $O_{w,b}(\log(m+2))$
calls altogether.

\step{How to certify a negative answer as well}
For a call enumerate all assignments of left,
right or removed to $W\cap Q$, checking the internal
edges and forced statuses. Each part independently
enumerates the same three labels on its sites in
$W$. Check its edges, including those to $W\cap Q$,
as well as the forced and forbidden positions.
Group feasible local labelings by the number of
removed sites, at most $p$, and a bit for hitting
the requested interval. The total left count must
belong to
\[
                     [L,U]=[a-p-c,c].
\]
For a nonempty interval split local left counts
$0,\ldots,a$ into consecutive bins of $U-L+1$
integers. There are constantly many since
$U-L\ge a/2-2$. For every local group and bin,
report the smallest and largest attained counts,
or an empty symbol. The replies include all
assignments on $W\cap Q$.

Enumerate one nonempty bin with its group per part,
including the boundary counts just once. Check that
there are exactly $p$ removals and the interval is
hit if requested. A combination works precisely when
the sum using the minima is at most $U$ and the sum
using the maxima is at least $L$. For sufficiency,
start with all minima and replace them by the maxima
one at a time. Each change is at most $U-L$, so
the sum enters the required interval. Every
intermediate combination is attainable because
all tests use the same fixed labeling of $W\cap Q$.
Necessity follows by reading the bins in a valid
solution. The argument uses no assumption that
all intermediate local values are attainable.

Thus a part returns $O_{w,b}(\log(m+2))$ bits
per call. The number of combinations is a constant
to the power of the number of parts. Guess the
entire sequence of replies publicly and check each
part's entries by its local test. The first replies
are forced and each later question is determined by
the earlier replies. Fix unused fields to zero,
also after early termination. There is no charge
in multiplicity for the number of feasible splits.
\end{proof}

\subsection{Making the parts without overcounting}
\label{hw:parts}

Use the high-degree threshold $D$ of
Lemma~\ref{hw:lem:send} in the public host outside
$Q$. A component of $H-Q$ is \emph{local} when
it has fewer than $h=\lceil\log_2(b+2)\rceil$
vertices and all have public degree at most $D$.
The remaining components will be sent to receivers.

\step{Local sets}
A present low-degree site can name an explicit
connected low-degree set of order below $h$ containing
it. There are only constantly many possibilities
per site at fixed $b,\eta$. All its members must
be present with the same label. On each host edge
with both ends present off $Q$ require the same
local set or the same receiving destination.
These checks make each named set a whole component.
Absent sites use a unique inactive label.

Divide the public order into batches of
$\lceil\sqrt m\rceil$ sites. Assign a local set
to the batch of its least vertex. The label at
this vertex lists every member, so a batch can
recover the actual sets and their contacts from
its own labels. Each batch forms one part of
Lemma~\ref{hw:protocol}, with
$O_{b,\eta}(\sqrt m)$ vertices and incident bits.

\step{A unique packing for the other components}
Use $b+1$ receivers. Order the nonlocal components
by their least vertices. Fill a receiver until
its load first exceeds $l$, then start the next
one if needed. All components have size at most
$l$, so loads are at most $2l$ and at most $b+1$
receivers are needed. Each receiver is a part for
the protocol.

A receiver decodes its vertices and reconstructs
their induced graph using the host. Reject local
components, components larger than $l$ or a total
load above $2l$. Present edges cannot cross between
parts. Report the first and last component keys,
total size and size of the final component, with
a unique empty report. Require a prefix of occupied
receivers with strictly ordered key ranges. The
load less the last size is at most $l$ in every
occupied receiver. Every occupied receiver except
the last has load greater than $l$. These conditions
force exactly the stated packing.

\step{A unique message}
Use Lemma~\ref{hw:lem:send} with $a$ large enough
for the host size and these capacities. Every present
high site off $Q$ must be sent. Give the others
their unique unsent status. Impose deterministic
choices in the lemma. After removing high sites
at a receiver, use the first incident high edge
for each small low component. On each larger
component take the breadth-first tree from its
least vertex with fixed neighbor order. Cut off
qualifying subtrees in postorder and append a
small remainder to the first adjacent piece.
Use the least point of a large piece and the
specified low endpoint of a small piece as their
roots. Serialize a deterministic breadth-first
tree on each piece from its root.

The receiver recomputes all these choices from
the decoded set and requires exactly that message,
including the profiles of its cells. An address
denotes a rooted tree by its actual edges or a
single unused symbol. The rank fixes the addresses
and the child masks fix the trees. Reject extra
bits and out-of-range ranks. This removes the
choice of a representation even for a singleton
whose payload has length zero.

\step{One description per part}
Each part reports its description on $Q$ with its
contacts, omitting all edges inside $Q$. Before
evaluating a description reject more than
$w(u+|Q|)$ edges in that local graph on $u$ private
vertices. A successful survivor satisfies this
by degeneracy. The test bounds also the number
of edge-set choices in computing the description.
Combine all descriptions with the induced graph
on $Q$ once, then forget $Q$ and test acceptance.
Guess and check the descriptions uniquely, even
for empty parts. They cost constant length at
fixed $w,b$ and sentence.

On any accepting computation all components are
whole and Lemma~\ref{hw:protocol} forces the true
choice of $Q$. Conversely a member of $\cc$ has
the unique separator of Lemma~\ref{hw:canon}.
That set forces the local labels, the packing,
all messages and all replies, in that order.
Each accepted original assignment has exactly
one extension before numerical expansion.

\subsection{Why the order of evaluation matters}

Represent each Boolean choice by a wire with deterministic
equality trees for copies. Each check contributes its
indicator, and a weight factor contributes its supplied
integer. Include the original fixed-width clauses by
\emph{disjoint} sparsification at rate $\eta$ before making
copies. To do this, give the two literals of each primary
bit separate tokens with exactly one required true. Apply
Corollary~\ref{sr:positive} with budget the number of such
bits, interpreting tokens by their literals at the end.
Every satisfying word has exactly one branch. Pin unused
auxiliary fields to their fixed defaults.

The guesses of $Q$, size profiles, descriptions and
deterministic replies outside the transmission cost
$o_{w,b,\eta}(m)$ bits. All questions can be reconstructed
from these guesses. Each part computes its replies inside
one local entry. In particular we do not add a copy
of its wires per trial separator. The combinations of replies in
Lemma~\ref{hw:protocol} are checked centrally before
building the network.

There are two families of factors.
Lemma~\ref{hw:lem:send} gives a constant $A$ independent
of $b$. The constant $B$ for the other factors may grow
arbitrarily with $b$. Their bounds are as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Family & Total degree & Maximum degree & Entry exponent\\
\midrule
Receivers & $Am$ & $Am\log(b+2)/b$ & $O_{\cc}(m/b)+o_b(m)$\\
Other checks & $Bm$ & $O_{\cc,b,\eta}(\sqrt m)$ & $o_{\cc,b,\eta}(m)$\\
\bottomrule
\end{tabular}
\end{center}
The receiver bound includes the $3^{2l}$ work for
a replay and the description calculation on at most
$2l$ private vertices and $w(2l+K)$ edges. Thus its
leading constant in the exponent is independent of
$b$. The batches on $O_{b,\eta}(\sqrt m)$ vertices,
the weights and the transmission checks meet the
second bound. In particular a factor can inspect
all its incident bits in the course of evaluating
one entry.

Fix an accuracy $\eta$ in the following order.
\begin{enumerate}
\item Plan the final closed use of Lemma~\ref{hw:lem:open} at
$(C,E,\xi,\beta,\tau)=(1+A,1,\eta,1,\eta)$.
Obtain its input degree threshold $\gamma m$.
\item Choose $b$ so the receiver degree is at most $\gamma m$
and its entry exponent at most $\eta m$. This fixes $B$.
\item Plan the open use of the lemma on the other checks
at $(B,A,1,\gamma,\eta)$, increasing constants to at least one
where needed. Its input threshold is met for large $m$ since
the maximum degree of those checks is sublinear.
\end{enumerate}
Run the open transformation first. It preserves the entire
function of the receiver ports. Each term has at most $m$
internal wires and the required degree bound. Close with the
receivers, then apply the planned final reduction. There are
at most $\eta m$ internal wires to sum directly per final term.
The entry costs, two transformations and direct sum
cost at most $4\eta m+o_{\cc,b,\eta}(m)$ in the
exponent, apart from polynomial factors. Add all
coefficients and signed values exactly. The uniqueness
argument of Section~\ref{hw:parts} and the disjoint
sparsification allow summation also across the outer
choices. Routing and sparsification together give
total time $2^{O(\eta m)+o_{\cc,b,\eta}(m)}$ up
to the input polynomial. Choosing $\eta$ arbitrarily
small proves Theorem~\ref{hw:thm:host} by
effective interleaving.

\paragraph{Search at the original budget.}
Fix a desired exponent. Spend a sufficiently small part on the
structural family, then choose the verification rate after its
linear size coefficient is known. This gives, for every
$\eps>0$, time at most $2^{\eps t}t^{O_{\cc,\eps}(1)}N^{c_{\cc}}$
up to an effective constant. The original graph appears only in
structural preprocessing, decoding and the final witness test.
Interleave the deterministic procedures at rates $1/j$,
$1\le j\le\lfloor\log(t+2)\rfloor$, including parameter
generation in the simulation. Every fixed $j$ is eventually
present and the first finish costs at most a logarithmic
scheduling overhead up to a fixed simulation polynomial.
Use direct search for exceptional small sizes. Pinning the
ordinary bits and repeating the test recovers a solution in
a successful instance, which is decoded and checked on the
original graph. Take $O=\varnothing$ for the ordinary result.
\section{Sending selected vertices}\label{hw:sec:send}

The following calculation groups sites by rooted trees. We also
use the method of transmitting a selected set in the count of
minimum separators in Section~\ref{sch:5}. The aim is to avoid a
$\log b$ cost per vertex for naming its receiver.

\begin{lemma}[Rooted-tree transmission]\label{hw:lem:send}
Fix $a\ge2$ and $0<\eta<1$. Let a public graph have at most
$am$ vertices and $am$ edges. A selection assigns some of the
vertices to at most $ab$ destinations, at most $am/b$ per
destination, where $b\ge2$ is fixed. Put
\[
     h=\lceil\log(b+2)\rceil,\qquad
     D=\lceil 4a\log(ab+2)/\eta\rceil .
\]
A high vertex has degree greater than $D$. Suppose each connected
component at each destination has at least $h$ vertices or contains
a high vertex. Then a Boolean network can send the sets of
selected vertices to their destinations using at most
$2^{\eta m+o(m)}$ outer choices. For some effective $A=A(a,\eta)$
the receivers have total degree at most $Am$ and maximum degree
at most $Am\log(b+2)/b$. The other factors have total degree
$O_{a,b,\eta}(m)$, maximum degree $O_{a,b,\eta}(\sqrt m)$
and polynomial-time entries. Any accepted transmission is
accurate, even without the component promise.
\end{lemma}

\begin{proof}
For each high vertex guess a destination or that it is unsent.
Enforce the guess. There are at most $2am/D$ such sites, so
these guesses use at most $\eta m$ bits. Receivers know their
high sites.

On deleting the high sites at a destination, every low component
of order below $h$ touches a high site there. Designate one
incident high--low edge and use its low end as root. For a
larger component choose a rooted spanning tree. Cut off deepest
subtrees with at least $h$ vertices, leaving at most $h-1$
as remainder. Each piece before adding the remainder has size
at most $1+D(h-1)$, because every child subtree is smaller than
$h$. Append a nonempty remainder to an adjacent piece.
Thus each of these larger pieces has size between $h$ and
$(D+1)h$.

\step{Which addresses does the decoder need?}
The possible addresses for a large piece are all pairs of a
destination and a low vertex. At most $am/(bh)$ are used for
one destination. An address for a small piece is a high--low
edge, whose high end already specifies the destination. There
are at most $am$ such addresses overall and at most $am/b$
selected per destination. Each address offers no tree or a
bounded rooted tree in the low graph. The number of choices
at an address and the number of possible trees through any
low vertex are bounded at fixed $a,b,\eta$, since all roots
are at bounded low-graph distance and a low vertex has at
most $D$ incident high edges. At each low vertex check that
it is used exactly once with the correct destination if sent,
and not used otherwise.

\step{Encode the nonempty addresses}
For each address kind and destination, partition its public
list into cells of at most $\lceil\sqrt m\rceil$ addresses.
Guess the selected count and total payload length per cell.
There are $O_{a,b,\eta}(\sqrt m\log m)=o(m)$ profile bits.
A cell of $u$ addresses using $j$ sends the subset rank on
$\lceil\log\binom uj\rceil$ bits. The ordered payload is a
depth-first traversal for each selected root, writing one bit
per public low neighbor at a visited site to mark children,
in fixed order. The decoder knows the root, hence each next
site and its list length. Each cell checks the actual choices,
guessed totals, ranks and payloads. Reject malformed codes
and duplicate vertices.

\step{Count bits arriving at a receiver}
Disjointness bounds the total payload by $2am$, and the
payload at a destination by $Dam/b$. The product of the
binomial counts of cells is at most the binomial count
on the totals. Up to $O_{a,b,\eta}(\sqrt m)$ rounding bits,
the large-piece ranks at one destination cost at most
\[
                     \frac{am}{bh}\log(\euler b h).
\]
Summing over at most $ab$ destinations gives $O(a^2m)$.
Small-piece ranks cost at most $am$ in total by the size
of the address universe, and at most
$(am/b)\log(\euler b)$ per destination. These estimates give
the asserted bounds with, for example,
$A=1000(a+1)^3/\eta$ for sufficiently large $m$. Reject guessed
profiles above the stated bounds before creating wires.
Indeed the payload and rank lengths have been fixed
by the profile. The receiver therefore knows how to
split its input into cells. A cell factor reads its
own address choices and checks this code by direct
ranking or decoding. Each address takes a bounded
number of bits at fixed $a,b,\eta$. Each is consulted
at only a bounded number of sites, as all possible
trees there have bounded size. Thus the cell and
coverage factors satisfy the other degree bounds.
Only the construction of a successful description used the
component promise.
\end{proof}
\section{Preserving all exterior assignments}\label{hw:sec:open}

We give the exact summation lemma with arbitrary exterior
assignments, used again in Section~\ref{sch:2}. The rectangle calculation is
the integer crossing argument of Claude~\cite[Sections 4--5]{hw:claude}.
The part needed here is simultaneous validity for every assignment
on ports left outside the calculation.

\begin{lemma}[Free indices]\label{hw:lem:open}
Fix positive rationals $C,E,\xi,\beta,\tau$. There are
effective constants $\gamma>0$ and $m_0$ such that
the following holds for every $m\ge m_0$. Take polynomially many integer factors
with at most $Cm$ internal Boolean wires, $Em$ boundary ports
and maximum degree at most $\gamma m$, counting both kinds
of ports. With the boundary values fixed the network sums over
the internal wires. Its function on the boundary has an exact
representation as a rational linear combination of polynomially
many networks with the same boundary ports, at most $\xi m$
internal wires and maximum degree at most $\beta m$.

For integer entries of polynomial bit length computable in
time $T(m)\ge1$, new entries cost $2^{\tau m}m^{O(1)}T(m)$
up to the fixed input polynomial. They and the scalar
coefficients have polynomial bit length.
The descriptions of the new networks and their implicit entry
routines can be generated in polynomial time at fixed constants.
\end{lemma}

\subsection{One rectangle}

On triples of bits use addition $\oplus$ in $\F^3$. Set
\[
 \phi(p,q)=\sum_{i\le j}p_iq_j+q_1p_2p_3+p_1q_2p_3+p_1p_2q_3,
 \qquad \sigma(p,q)=(-1)^{\phi(p,q)}.
\]
Begin with one triple per corner, $(x,y)$ above
$(u,v)$. A crossing wire joins $x$ to $v$ and
a second joins $y$ to $u$.
Set
\begin{align*}
 R&=\ind{x\oplus y=v\oplus u}\sigma(x,y)\sigma(v,u),\\
 S&=\ind{x\oplus u=v\oplus y}\sigma(x,u)\sigma(v,y).
\end{align*}
Then $R+S=2\ind{x=v}\ind{y=u}$. Indeed the two indicators
coincide. When both are one put $a=x\oplus v=y\oplus u$.
Expanding the sum of the four sign exponents over $\F$ gives
$\sum_i a_i+\sum_{i<j}a_ia_j+a_1a_2a_3
=1+\prod_i(1+a_i)$. The signs cancel for $a\ne0$ and
both products of signs are one for $a=0$.

A factorization across two sides through $c$ bits means a sum
of products of one integer entry at each side with a common
$c$-bit index. Across the rows $R$ needs only $x\oplus y$,
and across the columns $S$ needs only $x\oplus u$.
For example the upper half of the row
factorization at index $z$ is
$\ind{x\oplus y=z}\sigma(x,y)$, and the lower
half is $\ind{v\oplus u=z}\sigma(v,u)$. Summing
the product over $z$ gives $R$. Either expression
can use six bits in the other direction, transmitting
a whole side. For $\lambda=3t$ bits per corner, group the
terms of the product over $t$ triples by the number $i$ of
$S$ choices. Their grouped sums $A_i$ satisfy
\[
            2^t\ind{x=v}\ind{y=u}=\sum_{i=0}^t A_i .
\]
Send a $t$-bit mask for those choices and reject wrong mask
weight. The row cost is then $t+3(t-i)+6i$, the column cost
$t+6(t-i)+3i$. One may always send a full side and compute
$A_i$ as a coefficient of $\prod_j(R_j+zS_j)$. Hence
\begin{align*}
 c_i^{\rm row}&=\min(2\lambda,4t+3i),&
 c_i^{\rm col}&=\min(2\lambda,7t-3i),\\
 c_i^{\rm row}+c_i^{\rm col}&\le 11\lambda/3 .
\end{align*}
Half entries take polynomial time and have magnitude at most $2^t$.

\subsection{Reducing one internal wire bound}

Suppose the internal bound is $cm$, with boundary bound $Em$.
Fix an integer $g\ge200$. We reduce $c$ to $0.95c$ provided
the old degree cap $\gamma_*m$ is sufficiently small. We give
the details to keep track of the cost paid on exterior pins.

Assign whole factors independently to the cells of a $g$ by $g$
grid. The expected total degree at a cell is at most
$(2c+E)m/g^2$, and the expected number of internal wires between
a specified unordered pair of distinct cells is at most
$2cm/g^4$. Each variance is at most
$\sum_v\deg(v)^2\le(2c+E)\gamma_*m^2$. For the second variance
only ordered pairs of wires that share a factor can contribute.
This includes repetitions and parallel wires. Self-indices stay
in one cell and may be summed locally.

There are fewer than $g^4$ quantities in all. Choose
$g^4(2c+E)\gamma_* < (0.01c/g^4)^2$. The expected sum of
squared deviations from the respective means is then below
$(0.01cm/g^4)^2$. Place factors successively without increasing
this conditional expectation, using rational arithmetic on
moments involving at most four assignments. Each cell has
total degree at most $2(2c+E)m/g^2$ and each pair has at most
$2.02cm/g^4$ internal wires.

Pad every pair to length $\lambda$, the least multiple of three
at least $2.02cm/g^4$, fixing both copies of padding bits to zero.
Every pair of cells in different rows and different columns is
a diagonal of exactly one rectangle. Order the wires of
each pair consistently at its two ends. The two diagonals
of one rectangle now carry the four $\lambda$-bit strings
of the preceding identity. Use the two-diagonal
identity on all $R_0=\binom g2^2$ rectangles. This gives
$(t+1)^{R_0}$ terms, with common multiplier $2^{-tR_0}$.
Keep straight pairs as equalities.

In each term merge either all rows or all columns. A rectangle
uses the corresponding factorization between the two merged
groups. A straight pair crossing groups retains its $\lambda$
wires, while a straight pair within a group is tested locally.
Choose the direction with smaller total wire count. The average
bound gives at most
\[
 g\binom g2\lambda+\frac{11}{6}\lambda\binom g2^2
 \ \le\ \frac{g^4\lambda}{2}\left(\frac1g+\frac{11}{12}\right)
 \ \le\ 0.95cm
\]
for sufficiently large $m$, since
$\lambda<2.02cm/g^4+3$ and $g\ge200$.

A new factor inherits at most $2(2c+E)m/g$ old exterior ports.
Its internal degree is at most $g^3\lambda$ by counting
$g$ straight pairs and $\binom g2$ rectangles per opposite
group, each rectangle costing at most $2\lambda$.
To evaluate its entry enumerate only the old internal port
copies in its cells, at most $2(2c+E)m/g$ bits. Test within-cell
equalities, straight pairs inside the merge and the chosen
halves of the rectangle identities. Crossing straight bits
and new factorization indices are supplied. Exterior bits
are always fixed by the caller. Thus both total degree and
the additive entry exponent are at most $20(1+c+E)m/g$ for
large $m$. Each product and sum uses polynomial-bit integers
by the bounds on the number of factors, summands and coefficients.

\subsection{Iteration}

\begin{proof}[Proof of Lemma~\ref{hw:lem:open}]
Choose a constant $J\ge1$ with $0.95^J C\le\xi$ and put
$\beta_J=\beta$. Plan steps backwards. For $j=J-1,\ldots,0$
set $c=0.95^j C$ and choose $g\ge200$ large enough that
\[
          20(1+c+E)/g\le\min(\beta_{j+1},\tau/J).
\]
Let $\beta_j$ be an admissible $\gamma_*$ for that step.
The input cap is $\gamma=\beta_0$. Execute forwards. Each
degree bound meets the next threshold and entry exponents
sum to at most $\tau m$. Each expansion has polynomially
many terms for its fixed grid size. A constant number of
expansions preserves polynomially many terms and polynomial
bit lengths. Every grouping and merge-direction choice is
made independently of the exterior values. Hence the identity
holds as a function of every exterior bit, and may be substituted
inside any later contraction by linearity.
\end{proof}
\section{Counting every price, including nonminimum repairs}
\label{hw:all}

The exchange in Lemma~\ref{hw:lem:menu} loses
multiplicity. Consider a star with a protected center
and $n$ leaves of unit price. For the forest target
all $n$ choices of a single leaf work. A single cheapest
representative cannot supply this count. We keep the
whole distribution of private choices, including for
components too numerous to be given their own bits.

\begin{theorem}[The deletion polynomial]\label{hw:allprices}
Let $\cc$ have bounded treewidth and a fixed
$\mathrm{CMSO}_2$ definition. The input graph may
be arbitrary, with positive integer prices and
protection. For an observed set $O$ and a prescribed
$U\subseteq O$, put $t=k+|O|+1$. In deterministic
$2^{o(t)}N^{O(1)}$ time we can compute the coefficients of
\begin{equation}\label{hw:hist}
  P_U(Z)=\sum_{\substack{X\ \mathrm{affordable}\\X\cap O=U}}
                            Z^{\operatorname{price}(X)} .
\end{equation}
This counts distinct subsets of the original vertex
set. Fixed unary colors are permitted. The same bounds
hold with a fixed-arity formula $\Phi$ on the purchases
on adding $a(\Phi)$ to $t$.
\end{theorem}

For example this counts every size through $k$ for
Feedback Vertex Set, Cactus Vertex Deletion, deletion
to fixed treewidth, and deletion to one tree or one
path. A fixed planar forbidden-minor family also
works, in the sense that some forbidden graph is
planar~\cite{hw:flms}. The first nonzero coefficient
counts minimum solutions when any are affordable.
The theorem is for a prescribed trace. Listing all
$2^{|O|}$ possible answers is a different task.

\subsection{A unique boundary and a unique dictionary}\label{hw:unique}

Use the same $A,B,\mathcal L$ as in
Section~\ref{hw:sec:structure}, with deterministic
tie breaks. Give the boundary and dictionary procedures
the following interpretation. Keep their complete
transcripts, even when two transcripts give the
same output set. In Lemma~\ref{hw:lem:pierce},
label the kernel and image children by the tests
that their guard is zero and one respectively.
In the large-rank step label the two children by
fewer than $s$ active selections and at least $s$.
The first test refers to the whole sum of subspaces
in that step. No summand is selected as a witness.

Every assignment follows at most one transcript.
The proof of coverage follows exactly these tests,
so every successful assignment has one. For the
boundary, every guard reads boundedly many bits on
$A$. For the dictionary its monomial is on $B$.
At a fixed rate each batch uses only constantly
many guards. Thus all these transcript conditions
are fixed-width tests. The boundary and omission
checks in Section~\ref{hw:sec:structure} still apply.
The single polynomial-size construction needs no
transcript.

\subsection{Multiplication of private choices}\label{hw:algebra}

Fix a group $g=(S,\sigma)$ in Section~\ref{hw:sec:compile}.
All pieces here have the same named boundary $S$ with
no edges internal to it. In the colored case the
boundary colors are fixed too. Their descriptions
form a finite commutative monoid under gluing.
Use the description of the empty interior as identity.
It suffices to close the realized descriptions and
this identity under gluing, saving one representative
of each new type. The size of this closure is bounded
by a constant depending only on the fixed data.
Write $e_\tau$ for a formal basis element for each
description. Extend gluing bilinearly by
\[
                   e_\tau e_\mu=e_{\tau\oplus\mu}
\]
where $\oplus$ denotes gluing on $S$. Coefficients
may be signed integers. The identity is denoted by $1$.

In this algebra use a variable $Y$ for the number
of touched components, $Z$ for price, keeping both
degrees through $k$. For row $i=(D,S)$ take
\begin{equation}\label{hw:private}
 F_i=1+Y\sum_\tau f_{i,\tau}(Z)e_\tau,\qquad
 f_{i,\tau}(Z)=
  \sum_{\substack{\emptyset\ne X_D\subseteq D\ \mathrm{permitted}\\
     \operatorname{price}(X_D)\le k,\ \sigma(J(D,S)-X_D)=\tau}}
                          Z^{\operatorname{price}(X_D)} .
\end{equation}
Here $1$ means that we postpone the contribution
of an intact piece. The cost of each marked purchase
is positive. Compute these polynomials by the menu
algorithm preceding Lemma~\ref{hw:lem:menu}. In place
of the minimum use addition on alternatives,
multiplication at joins and multiplication by
$Z^{p_v}$ on forgetting a bought vertex of price $p_v$.
The decomposition is fixed. At a join the two private
subsets are uniquely determined by their union,
and each consistent pair gives one union. Induction
therefore counts labeled purchases once even when
many have identical descriptions.

\begin{lemma}[A product with one factor per dictionary coordinate]
\label{hw:product}
For $g=(S,\sigma)$ let $\mathcal L_S$ consist of
the $d_S$ dictionary entries containing $S$.
Write $\lambda_{iT}\in\{0,1,-1\}$ for the coefficient
of $z_T$ in~\eqref{hw:mobius}. In polynomial time
in $N+k$ form
\[
               B_{g,T}=\prod_{i\in g}F_i^{\lambda_{iT}}
                        \pmod{Y^{k+1},Z^{k+1}} .
\]
For any setting of the boundary passing the checks,
put $n_g=\sum_{i\in g}a_i(z)$ and
\[
              A_g(Y,Z)=\prod_{T\in\mathcal L_S} B_{g,T}^{\,z_T}.
\]
Then the generating function for the resulting
description of the entire group is
\begin{equation}\label{hw:sumproduct}
       W_g(Z)=
       \sum_{j=0}^{\min(k,n_g)} e_\sigma^{\,n_g-j}
                              [Y^j]A_g(Y,Z) \pmod{Z^{k+1}} .
\end{equation}
Only $d_S$ input bits are read. Across all groups
the sum of these arities is $O_{\cc}(|\mathcal L|)$.
\end{lemma}
\begin{proof}
Since $F_i-1$ is divisible by $Y$, a negative exponent
uses the finite geometric series
\[
                       F_i^{-1}=\sum_{a=0}^k(1-F_i)^a .
\]
In the truncated algebra we have
\[
 A_g=\prod_{i\in g}F_i^{\,\sum_T\lambda_{iT}z_T}
          =\prod_{i:\,a_i(z)=1}F_i
\]
by Lemma~\ref{hw:lem:exact}. In a term of degree $j$
exactly $j$ distinct active components supply a
nonempty purchase. The other $n_g-j$ pieces have
intact description $\sigma$. Their contribution is
the missing power in~\eqref{hw:sumproduct}.
In particular we have never inverted $e_\sigma$.
It need not be invertible. All final coefficients
are nonnegative, even though individual $B_{g,T}$
can have negative coefficients. The arity sum
follows from~\eqref{hw:dimension} without the
option columns.
\end{proof}

\paragraph{One row with two possible layouts.}
If $N_D=\{u,v\}$, the occurrence with $S=\{u\}$
has row $z_{\{u\}}-z_{\{u,v\}}$. Its factor
$F_i$ occurs in the first dictionary product and
$F_i^{-1}$ in the second. If both boundary vertices
survive, the factors cancel. If only $u$ survives,
the entire price distribution at this layout is
available. This cancellation occurs before interpreting
the coefficient of a private description.

\paragraph{Bit sizes.}
At any fixed class and rate the numbers of rows
and factors are polynomial in $N+k$. Each coefficient
in~\eqref{hw:private} is at most $(N+1)^{k+1}$ by
positivity. In a product of the finite geometric
series at most $k$ nonconstant factors can contribute
to a retained $Y$-degree, counting repetitions.
Their indices, degrees and labels take
$O_{\cc}((k+1)\log(N+k+2))$ bits. The triangle
inequality thus gives a polynomial bound in
$k+\log(N+2)$ on the bit length of every intermediate
coefficient. The finite multiplications and
truncations take polynomial time in $N+k$.

\subsection{How to evaluate a group with many inputs}
\label{hw:large}

\begin{proof}[Proof of Theorem~\ref{hw:allprices}]
First suppose no extra formula is present.
Use a variable field for the resulting description
of each group, with one code per possible value.
In the host, in addition to the surviving boundary
and its direct edges, attach just one representative
for the selected description of each group. Its
weight is the coordinate of $W_g$ at that description.
When $n_g=0$ use the identity, with no vertices
added, whether or not the boundary is fully held.
If $n_g>0$ the names of $S$ all survive. We use the
period $P=M!$ from Lemma~\ref{hw:lem:saturation}
even on hereditary targets so that the powers in
\eqref{hw:sumproduct} preserve the full description.

Charge $Z^{p_v}$ at each bought boundary vertex.
Enforce protection, the observed trace, the boundary
tests and their unique transcripts. One active row
per component now counts its private purchases, and
the resulting descriptions compose by gluing.
It follows that the weighted sum over accepted
assignments through degree $k$ is exactly
\eqref{hw:hist}. In particular no additional
guess of which copies were touched is needed.
This description so far allows a single group
weight to read all its $d_S$ bits. We must limit
the number read by a single factor.

\step{Small and large groups}
In the fixed-rate mode the sums of group counts
and of the $d_S$ are $O(t)$ at the chosen rates.
For $d_S\le\sqrt t$ compute~\eqref{hw:sumproduct}
directly inside one factor. Store the coefficients
of $n_g$ as column sums, which have $O(\log(N+2))$
bits. The remaining groups are called large.
There are $O(\sqrt t)$ of them. For these groups
we use only
\[
            \min(n_g,k+M)\quad\text{and}\quad n_g\bmod P .
\]
These determine whether $j\le n_g$ and the power
$e_\sigma^{n_g-j}$ for any $0\le j\le k$. If
$n_g\ge k+M$ the exponent is already in the periodic
range. To compute the first quantity use
Lemma~\ref{hw:lem:clip} with depth $k+M$ on the
uncorrected rows. The retained sum has coefficients
of magnitude at most $(k+M)d_S=O_{\cc}(d_S^3)$
since $k\le t<d_S^2$. The digit calculation of
Section~\ref{hw:sec:compile} still uses only
constantly many digits and $O_{\cc}(d_S+1)$ gates,
including the comparison with a guessed $j$.
The residue uses the original column sums modulo
the fixed $P$. Thus all these circuits together
use linearly many gates.

\step{One coefficient request per large group}
For each large group sum over $j\in\{0,\ldots,k\}$,
discarding $j>n_g$. Use ordinary polynomial
representatives of the stored $B_{g,T}$. Their product
has degree at most $k d_S$ in $Y$. Thus
\[
 [Y^j]A_g(Y,Z)=
   \sum_{h=0}^{k d_S}\lambda_{g,j,h}
      \prod_{T\in\mathcal L_S} B_{g,T}(h,Z)^{z_T}
                           \pmod{Z^{k+1}},
\]
where $\lambda_{g,j,h}$ extracts the indicated
coefficient by interpolation at the displayed
integers. Only the stored factors are evaluated.
We do not evaluate the relation $Y^{k+1}=0$ at
an integer. For all large groups the tuples of
$j,h$ require $O(\sqrt t\log(t+2))=o(t)$ bits.
Keep the rational coefficients outside the network.

At fixed $h$, use a leaf for each $T$ returning
the identity if $z_T=0$ and the coordinates of
$B_{g,T}(h,Z)$ otherwise. At a binary node multiply
the two description indices by the finite gluing
table. Require the parent index to be the product.
Contraction over the child indices performs exactly
bilinear multiplication. Finish by multiplying by
the indicated intact power and equating the result
to the selected group description. This uses
$O_{\cc}(d_S+1)$ wires and bounded-size tables.
The power can be given by its constant-size
reduced exponent, computed using the count and
residue above.

\step{The price variable}
After these operations the ordinary degree in $Z$
is $O(tk)$ at the fixed rates. This includes
the small groups at degree at most $k$ each and
the large groups at degree at most $kd_S$ each.
Protect prices greater than $k$. Evaluate at one
more distinct integer than the total degree bound,
using consecutive integers starting at zero.
For each value the remaining computation is
Theorem~\ref{hw:thm:host}. The only factors of
growing arity added by the groups are the small
group tables, reading at most $\sqrt t$ bits plus
a bounded number for the description. All other
gates and tables together have linear incidence.
Add the results with the indicated rational
coefficients, interpolate and keep degrees through
$k$. Truncation anywhere in the construction
discards only higher powers, which cannot affect
these coefficients.

If $t\ge\log(N+2)$, the stored data needed by a
factor and the interpolated values have polynomial
bit length in $t$ at fixed rates. Indeed each
interpolation has polynomial degree, integer
arguments of polynomial magnitude and factorial
denominators of polynomial bit length. For each
degree bound a common denominator is its factorial,
so adding the terms also has polynomial bit cost.
If $t<\log(N+2)$ use a single fixed rate and
enumerate all $2^{O_{\cc}(t)}$ assignments of
each linear instance, using~\eqref{hw:sumproduct}
directly. The resulting time is polynomial in $N$.
A budget larger than the square of the original
order permits direct enumeration of all vertex
subsets in $2^{O(\sqrt k)}\operatorname{poly}(N+k)$
time. These conventions also handle small scales.

\step{Extra rules}
Use the two symbols per member of $W$ in
Lemma~\ref{R:hit}, with $|W|=O(a(\Phi))$.
Apply Corollary~\ref{sr:positive} to its positive
clauses at cardinality cap $k+|W|$, using
direct evaluation at cap zero. Observe $W$ and
all original sites referred to by the reduced
clauses or the extra pins in the current branch.
Include the previously observed $O$. Protect
the rigid sites outside this enlarged set.
Check the reduced clauses and pins on the
true symbols and test $\Phi$ with every outside
purchase bit set to zero, exactly as in
\eqref{R:eq:identity}.

A satisfying deletion determines one literal
setting of the symbols. This setting has exactly
one branch of the disjoint sparsification. In it,
keeping the symbols and the observed purchases
still hits all original positive clauses, since
each contains a reduced clause. Thus all rigid
decisions are observed or equal to zero and
the restricted formula passes. Conversely each
represented deletion satisfies $\Phi$ by the
same identity. Its branch must be the unique
one of its token setting. Sum over observed
decisions not pinned by $U$ inside the host.
No additional multiplicity is introduced.

At each fixed rate fix the sparsification
constant first, then choose the rates for the
boundary and the dictionary, then the verification
rate after the linear size coefficient is known.
All arithmetic outside the small instances
has fixed polynomial input exponent. Effective
interleaving proves the theorem.
\end{proof}

\section{Finding a sparse graph when the survivor is dense}
\label{hw:flip}

We can also use the reduction when a sparse representation
of the survivor is promised only by the target. Neither
the representation nor its vertex labels are supplied.
For a labeling $\lambda:V\to[q]$ and a symmetric binary
matrix $M$ of order $q$, a \emph{flip} changes the graph
on distinct pairs by
\begin{equation}\label{hw:toggle}
                R(u,v)=G(u,v)\oplus M_{\lambda(u),\lambda(v)} .
\end{equation}
A diagonal one complements a class internally. Empty
classes are allowed. This is the partition form of a flip
used by Toru\'nczyk~\cite{hw:flipref}.

\begin{definition}[Targets specified after a flip]\label{hw:flipped}
Fix $q,w$, a finite set of allowed matrices $M$ and,
for each $M$, a fixed $\mathrm{CMSO}_2$ sentence
$\psi_M$ on graphs with vertex labels in $[q]$.
A graph belongs to the target if it has a labeling
and an allowed matrix such that the graph $R$ in
\eqref{hw:toggle} has treewidth at most $w$ and
$(R,\lambda)\models\psi_M$.
\end{definition}

Taking a single label and the zero table gives back
a bounded-treewidth target. Taking two labels with
only the off-diagonal entries one lets us complement
all edges across an unknown cut. For example, the
resulting graph may be required to be a single tree
with a perfect matching. The matching can be specified
by a set of edges of the resulting graph.

There can be many successful flips on the same
survivor. We want to count that survivor just once.
We give a deterministic rule on the surviving set.
It chooses its own approximate table, without
choosing a witness for the target condition.

\begin{lemma}[A single transcript for each survivor]\label{hw:recover}
Fix $q,w$. In polynomial time at cardinality cap
$k$ one can list $(k+1)^{O_{q,w}(1)}$ cases, each
specifying a flip on the entire input with a
bounded number of labels. Each case has protection
conditions and bounded positive purchase clauses.
Every $X$ of size at most $k$ satisfies exactly
one case's conditions.

Suppose a flip with $q$ labels gives a $w$-degenerate
graph on $U=V(G)-X$. The flip of that unique case
agrees with it on every pair of $U-Z$ for a set
$Z\subseteq U$ of size at most a constant $c(q,w)$.
In particular, if the given flip on $U$ gives
treewidth at most $w$, the selected one gives
treewidth at most $w+c(q,w)$ on $U$.
\end{lemma}
\begin{proof}
Fix a vertex order, also used to break ties among
tuples. First describe the rule as if we knew $U$.
Use constants
\[
 \begin{aligned}
     r&=2w+1, & E&=qr(w+1), & L&=E+q(r-1)+1,\\
     s&=4(w+1)^2, & H&=2s+r .
 \end{aligned}
\]

\step{Refine by all the sampled vertices}
At first every vertex has the same empty word.
Perform $q+1$ rounds. In one round form a set $P$
of surviving sites as follows.
\begin{enumerate}
\item Take the first $L$ survivors in each word
class, or all of them if fewer.
\item For every pair of word classes, possibly equal,
and each bit $d$, greedily pack disjoint rectangles.
A rectangle has disjoint sides of $w+1$ surviving
vertices in the respective classes and every cross
adjacency in $G$ equals $d$. Take the first
available one, stopping at $L$ or on exhaustion.
Use a fresh packing per pair and bit. Include all
used vertices in $P$.
\end{enumerate}
Append to the word of every input vertex its
adjacency vector to $P$ in the fixed order, using
zero on the diagonal. Keep all previous coordinates.
If there were $m$ word classes, we used at most
$L(m+4(w+1)m^2)$ positions. Thus iterating
\[
             m\longmapsto m\,2^{L(m+4(w+1)m^2)}
\]
from one for $q+1$ steps gives a constant $m_0$
bounding every class count.

\step{Which hidden types have been distinguished?}
Fix any witnessing flip on $U$. Call its labels
types. For the proof call a type revealed when
at least $r$ of its vertices occur in a single
round's $P$. From that first round remember
$r$ of them. The algorithm need not identify
any of these types.

For an outside survivor a majority vote on a
remembered sample of type $j$ gives its table
bit against $j$ unless it has at least $w+1$
neighbors there in the residual graph. If $b$
outside survivors do, degeneracy gives
$(w+1)b\le w(b+r)$, so $b\le wr$. Treat the
sample members themselves as exceptions too.
Over all revealed types this costs at most $E$
exceptions. At the start of a round call a
survivor good if it avoids all exceptions for
types already revealed. Two good vertices with
the same word must have equal table bits against
every previously revealed type, since the word
contains every earlier sample coordinate.

\step{A round with no new type}
There is a round revealing no new type. Fix one
for the analysis and use the classes and goodness
at its start. Call a type large within a class if
at least $H$ good vertices of that type belong
to it. Consider classes $A,B$ each with a large
type. The first $L$ survivors in each include
$r$ good vertices of a common type, by the bound
on exceptions. If the class was exhausted use its
large type. Write $a,b$ for the types thus found.
Both were revealed before this round.

Put $d_0=M_{ab}$. If $i,j$ occur on good vertices
in $A,B$ respectively, then $M_{ib}=M_{aj}=d_0$.
Moreover $M_{ij}=d_0$ whenever either $i$ or $j$
was previously revealed, by symmetry and equality
of the majority bits. Suppose two large types in
these classes have $M_{ij}=d\ne d_0$. Neither
was revealed. Consider the packing for $A,B,d$.
\begin{itemize}
\item If it reached $L$, at most $E$ rectangles
meet exceptions and at most $q(r-1)$ meet types
not previously revealed. Indeed all their vertices
belong to $P$ and the round revealed no new type.
A remaining rectangle has cross bit $d$ and table
bit $d_0$ everywhere. Its residual graph contains
$K_{w+1,w+1}$, contrary to degeneracy.
\item Otherwise $i$ and $j$ each have at least
$H-(r-1)\ge2s$ good members in their respective
classes outside $P$. Take disjoint $s$-sets there,
even if the classes and types coincide. At most
$2ws$ residual edges cross. At least half of the
first side has at most $4w$ neighbors on the
second. Take $w+1$ such vertices. At least
$s-4w(w+1)\ge w+1$ common nonneighbors remain
on the second side. This gives a further rectangle
with actual cross bit $d$, contradicting maximality.
\end{itemize}
Consequently after excluding at most
$C=E+m_0 q(H-1)$ survivors, namely the exceptions
and the small populations within their respective
classes, the true table depends only on the words
of this round. This remains so under every later
refinement, regardless of what is sampled.

\step{Recover the table without knowing the successful round}
Use the following sharper computable upper bound in
place of $C$, where the sum is over the final word
classes on the \emph{whole input}.
\[
          C'=E+\sum_A\min\{|A|,q(H-1)\}.
\]
Indeed in each class of the round in the proof we
discarded at most its size or $q(H-1)$ for small
populations, whichever is less. Refining classes
can only increase the sum of these minima. Also
$C'\le C$. Put $h=4(C'+w)+1$. Test exactly the final
word classes $A$ with $|A\cap U|\ge 2h$, sampling their
first $2h$ survivors. In each shorter class sample all
survivors. For two distinct tested classes use the
majority cross bit on the first $h$ survivors of each.
Within one tested class use its first $h$ survivors
against the next $h$. Set entries involving a shorter
class to zero.

On each tested square at most $2C'h$ pairs meet
exceptions, and at most $2wh$ pairs are residual
edges. This accounts for fewer than $h^2/2$ wrong
votes. The majority is therefore the true common
bit off the exceptions. Adding all survivors of shorter
classes to the exceptional set raises its size to at most
$c=C+2(4(C+w)+1)m_0$. Adding these vertices to every bag of
a decomposition of the sparse remainder proves
the width assertion. Use one bag if that remainder
is empty.

\step{Constructing the cases before $X$ is known}
Each next choice of a site or rectangle asks for
the first live support of a list of sets of size
at most $2(w+1)$. Conditional on earlier answers,
the list is public. In a packing exclude the
previously used vertices of that packing. Use
Lemma~\ref{ck:first} with $k$ faults, preserving
the order and the first occurrence of each tied
support. There are polynomially many possible
answers in $k+1$, including absence. For a
proposed first support, protect all its vertices
and require every earlier retained support hit.
For absence require every retained support hit.
Thus exactly one answer works on each purchase.
Even if a majority is tied on an unsuccessful
sparse representation use a fixed tie break.

There are constantly many adaptive queries, with
constants depending only on $q,w$. Enumerating
the resulting bounded-depth tree gives the claimed
number of cases and the required uniqueness.
\end{proof}

\subsection{Checking a candidate with an imperfect table}
\label{hw:checkflip}

\begin{theorem}[A hidden sparse representation]\label{hw:fliptheorem}
The two structural bounds of Theorem~\ref{hw:thm:struct},
the counting bound of Theorem~\ref{hw:allprices} and
deterministic $2^{o(t)}N^{O(1)}$ minimum search
through the cap hold for the targets of
Definition~\ref{hw:flipped}. In polynomial mode the
output is a disjunction of polynomially many colored
instances of total polynomial length. In particular
this applies to any fixed $\mathrm{CMSO}_1$ target
every member of which admits a $q$-flip of treewidth
at most $w$, at fixed $q,w$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{hw:recover} to the input graph.
For one candidate let $K$ be the flipped graph
with the computed words as vertex colors and $D$
its table. On $K$ require the following fixed
colored property.
\begin{enumerate}
\item The graph has treewidth at most $w+c$.
\item For some allowed $M$, a labeling $\lambda$
and a set $Z$ of at most $c$ named vertices,
the two tables agree on all distinct pairs outside
$Z$. On undoing $D$ and applying $M$ to this
graph, the result has treewidth at most $w$ and
satisfies $\psi_M$ with labels $\lambda$.
\end{enumerate}
These requirements are evaluated on the purchased
instance's \emph{survivor}. Width bounds have
fixed minor obstructions~\cite{minors}, each
testable by connected disjoint branch sets. Guess
the labeling by $q$ vertex sets forming a partition.
Guess the size of $Z$ by a finite disjunction and
its members by individual vertex quantifiers.

We detail the edge quantifiers in the last test.
Write $R$ for the desired graph. On distinct $u,v$
the predicate is
\[
 R(u,v)=K(u,v)\oplus D_{\operatorname{col}(u),\operatorname{col}(v)}
                    \oplus M_{\lambda(u),\lambda(v)} .
\]
Outside $Z$, edges of $R$ are exactly those of $K$.
Order the names
$z_1,\ldots,z_j$ of $Z$ and divide edges into
those outside $Z$ and $j$ classes, assigning each
remaining edge to its first named endpoint.
An edge of the latter class is specified by its
other endpoint. An edge-set variable of $R$ can
therefore use one edge set of $K$ off $Z$ and
$j$ vertex sets, each restricted to the allowed
other endpoints for that class. An individual
edge uses the corresponding finite case distinction.
Incidence, membership and equality are now explicit.
Cardinality modulo a fixed integer is the sum of the
residues of the disjoint parts. This translates the
entire test to $\mathrm{CMSO}_2$ on the colored
graph $K$. A mere adjacency substitution would not
by itself translate edge-set quantification.

For every repair the unique transcript of
Lemma~\ref{hw:recover} supplies a candidate with
the stated exception bound. Conversely the
colored test reconstructs a permitted flip of the
original survivor. The quantified witnesses are
used to decide the fixed sentence. They contribute
no multiplicity.

For the structural conclusions enforce the
transcript's protection conditions. Take the
offers of Lemma~\ref{S:lem:positive} on its
bounded hits and add each offer to the observations.
On that branch test the hits restricted to the
offer. This preserves the trace minimum by taking
the minimum over all branches, with the same size
bounds. Use the union of the polynomial domains
and keep the linear offers separate.

For exact counts apply Theorem~\ref{hw:allprices}
directly to each colored instance with the
transcript conditions. Positive clauses add no
violation to~\eqref{R:viol}. Add the answers.
Uniqueness of the transcript gives the multiplicity
of each deletion set, independent of the number
of sparse representations it admits.

Finally a $\mathrm{CMSO}_1$ test uses no edge-set
quantifiers. Evaluate it on the dense graph by
substituting~\eqref{hw:toggle} in the sparse graph,
including the distinctness test. This gives the
required $\psi_M$ for each possible table.
\end{proof}

\section{Returning to the original target}\label{hw:return}

We have polynomial descriptions of the deletion
problem. When the target is hereditary and nontrivial,
Lewis and Yannakakis~\cite{hw:ly} give the hardness
needed for a polynomial return to the same problem.
For example, their hypothesis applies to the forests.
It does not apply to the class of single trees.
We give one direct argument covering all infinite
targets considered here.

\begin{lemma}[An unweighted return]\label{hw:hard}
For every infinite class of the form in
Definition~\ref{hw:flipped}, unweighted vertex
deletion to the class is NP-complete. This includes
the infinite classes of Theorem~\ref{hw:thm:struct}
without vertex colors.
\end{lemma}
\begin{proof}
Recognition is polynomial. One can guess the
labels and table for NP membership, or use the
recovery algorithm at budget zero and the colored
test of Section~\ref{hw:checkflip}. At fixed
width we can compute a decomposition or reject
by~\cite{hw:bod}. Thus the deletion problem is
in $\mathsf{NP}$.

\step{Construct sufficiently large members}
There are fixed integers $n_0,p$ with $p\ge1$
such that we can construct a member of order
$n_0+ip$ in time polynomial in $i+1$ for
every $i\ge0$. Fix a table $M$ giving arbitrarily
large members. Use bounded-width expressions for
their labeled sparse representations, with empty
root boundary. The operations in
Section~\ref{hw:sec:structure} suffice, on at most
$w+1$ labels for the current bag, separate from
the vertex colors. A state records the active
bag labels, their colors and adjacencies and
the finite description for $\psi_M$. Use empty
leaves, introduce or forget one vertex, introduce
an edge between present labels or join at identical
bags with disjoint edges. Legality of the operations
is visible in the states. Each such expression
automatically constructs a graph of width at most
$w$, as the active bags give a decomposition.
Conversely refine a width-$w$ decomposition of a
member into this form.

Count one unit at each forget node and zero at
all others. The sum is the order at the empty root,
since the occurrence bags of each vertex are
connected. In an expression of sufficiently large
order there are comparable nodes with identical
state and strictly different sums in their subtrees.
Indeed keep the forget nodes and the binary nodes
whose two children both have positive sum, suppressing
the other nodes. On every downward step of the
remaining tree the sum strictly decreases. If no
state repeated there on a branch, the height, and
therefore the number of forget nodes, would be
bounded. Fix one such pair in an accepted expression.
The intervening context preserves the state and adds
a fixed positive number $p$ of forgotten vertices.
Repeat it $i$ more times with fresh private vertices.
Acceptance persists, and applying the same table $M$
gives the claimed graphs. The initial finite witness
can also be found by enumeration since the target
is fixed and infinite.

\step{Make two incompatible choices too costly}
Take an instance $J$ of \prob{3-Coloring} with $s\ge1$
vertices. Let $m$ be the smallest power of four for
which $\sqrt m\ge 32q(w+1)(s+1)$ and set
\[
                         L=8q(w+1)\sqrt m .
\]
Use the $m$ by $m$ sign matrix $H$ indexed by
binary words of length $\log_2 m$, with
$H_{uv}=(-1)^{u\cdot v}$. Its rows are orthogonal
with squared norm $m$, by cancellation on a
coordinate where two words differ. Thus every
$a$ by $b$ submatrix has entry sum of absolute
value at most $\sqrt{mab}$ by Cauchy--Schwarz.

If two disjoint $m$-sets use exactly the positive
entries of $H$ as cross edges, a target survivor
cannot keep $L$ or more points on both sides.
Otherwise take the most frequent flip label on
each retained side. Their numbers $a,b$ are at
least $8(w+1)\sqrt m$. All cross bits on this
submatrix undergo the same toggle. The residual
graph would have at least
\[
                 (ab-\sqrt{mab})/2 > w(a+b)
\]
edges between the sets, impossible at treewidth
$w$. For the strict inequality use
$\sqrt{mab}\le ab/8$ and $w/a+w/b\le1/4$.

\step{The reduction}
Construct a member $G_0$ of order $n\ge sm$
using the first term of the progression large
enough. Then $n\le sm+n_0+p$. Assign each vertex
$v$ of $J$ a disjoint set of $m$ vertices of
$G_0$. Replace its set by three copies
$V_{v,1},V_{v,2},V_{v,3}$. Vertices not assigned
are represented once. Initially inherit all
adjacencies between representatives of distinct
vertices of $G_0$. Put no edges between copies
of the same vertex. Now overwrite the edges
between each of the following pairs of sets
using the sign matrix just described.
\begin{itemize}
\item $V_{v,i},V_{v,j}$ for $i\ne j$.
\item $V_{u,i},V_{v,i}$ for $uv\in E(J)$.
\end{itemize}
The pairs of sets use disjoint pairs of positions,
so the overwrites are consistent. Use budget $2sm$.
A proper coloring keeps just its own copy at each
vertex, leaving exactly $G_0$. Conversely at least
$n$ vertices have to survive. At most one copy per
vertex can retain $L$ or more positions. If any
vertex has no such copy then the total retained is
at most
\[
             n-sm+(s-1)(m+2L)+3L<n,
\]
since $m>(2s+1)L$. Thus the unique large copies
give a proper coloring. This proves NP-hardness
by a polynomial reduction.
\end{proof}

\begin{corollary}[Polynomial kernels]\label{hw:poly}
For every fixed uncolored target of
Definition~\ref{hw:flipped}, including the
bounded-width case without flips, there is a
deterministic polynomial kernel for vertex deletion
in $k$. Positive integer prices and protection
are allowed.
\end{corollary}
\begin{proof}
Take $O=\emptyset$. The polynomial disjunction is
in $\mathsf{NP}$. Guess the bits and check the
fixed width and the sentence on the induced
colored host. Use Lemma~\ref{hw:hard} to reduce
the disjunction to ordinary deletion for this
same target. Cap the returned budget by the new
order. Use unit prices in the weighted version.
This return may increase the budget. For a finite
target enumerate the surviving set up to its fixed
order bound, obtaining a constant return.
\end{proof}
\section{A counting return at the minimum}\label{hw:countkernel}

We now ask for the number of minimum-price deletions
if the minimum is at most $k$, and zero otherwise.
We use the convention of Jansen and van der Steenhoven
\cite{hw:JS}, who obtain a counting kernel in particular
for minimum Feedback Vertex Set. A preprocessing
algorithm may return the answer directly or one
instance of the same counting problem with exactly
the same answer. A direct answer matters. On an
$n$-cycle there are $n$ minimum feedback vertex sets
even though the budget is one.

\begin{theorem}[Preserving the number of minimum repairs]\label{hw:minimum}
For every target of Definition~\ref{hw:flipped},
the minimum-count problem has a deterministic
polynomial kernel in this sense if positive integer
prices or protected vertices are allowed. With
unit prices and no protection the same holds when
the target is closed under disjoint union.
This includes the corresponding bounded-treewidth
targets with no flip. No fast numerical algorithm
is needed.
\end{theorem}

The proof has three steps. First we produce a
polynomial-size Boolean optimization problem
with the correct multiplicities. Next we find
a member of the target with many small sets on
which we can control the possible neighborhoods
of an extra vertex. Finally we use this member
to implement choices without admitting unintended
ties. A many-one reduction for decision would
give no such control over ties.

\subsection{A small Boolean problem with the right multiplicities}
\label{hw:circuit}

\begin{lemma}[Preserving multiplicities at each price]\label{hw:counters}
In polynomial time we can answer the minimum-count
question, return a price-truncated input of polynomial
size in $k+1$, or produce a Boolean circuit of size
polynomial in $k+1$ with an integer cost output in
$[0,k]$ on accepted assignments. In the circuit case
the number of accepting assignments of cost $j$ is
exactly the number of repairs of price $j$,
simultaneously for all $0\le j\le k$.
\end{lemma}
\begin{proof}
Take $O=\emptyset$. When $k>|V(G)|^2$, truncate
prices at $k+1$ and use the input itself. When
$k+1<\log(N+2)$ use the direct polynomial-time
calculation in Theorem~\ref{hw:allprices}, summing
over the polynomial list of disjoint cases of
Lemma~\ref{hw:recover} when a flip is present.

In the remaining range both $k$ and the order
of the boundary construction are polynomially
bounded in the input length, and $\log(N+2)\le k+1$.
For each case use the single polynomial-size
boundary and dictionary, including the single
polynomial branch of the positive clause calculation
for the transcript. Store the products $B_{g,T}$ of
Lemma~\ref{hw:product} and the column sums for $n_g$.
There are polynomially many entries in $k+1$,
each of polynomial bit length in $k+1$. All sizes
and costs here are independent of any names in the
original graph after renumbering.

For a boundary assignment compute the integers
\[
                 m_{g,\tau,j}=[Z^j e_\tau]W_g(Z)
\]
by deterministic arithmetic on these data, using
the ordinary truncated products. Reject assignments
violating the boundary conditions first. For each
group guess a resulting description $\tau$, a price
$j$ and one binary integer in $[0,m_{g,\tau,j}-1]$.
Use a fixed sufficient field length with leading
zeros and accept nothing for a zero multiplicity.
Use a single code for each description. Test the
composed host by a deterministic width test and
evaluation of the fixed sentence. Sum the chosen
prices and the boundary purchases and enforce
the cap.

All these computations have polynomial-size
circuits in $k+1$. Use one case index and fix
every unused input to zero. Enforce every gate
in both directions. Thus no choice of a tree
decomposition, a type derivation or a witness for
the flip contributes multiplicity. Disjointness
of the transcripts and~\eqref{hw:sumproduct}
give the stated coefficient for each price.
\end{proof}

\paragraph{One query for all prices.}
In the circuit case a single counting-SAT query
with arithmetic decoding suffices for the whole
histogram. For $p$ original circuit input bits
use base $B=2^{p+1}$. At output cost $j$ leave
the first $(p+1)j$ of $k(p+1)$ additional bits
free and pin the rest to zero. With uniquely
determined gate bits the answer is
$\sum_j [Z^j]P_\emptyset(Z)\,B^j$.
All digits are smaller than $B$. This is an
encoding of the histogram. The rest of the
argument returns a graph with the same
\emph{minimum count}.

\paragraph{Alternatives and conflicts.}
For each circuit bit form one group of its two
values. For each gate and required output test
make another group of its satisfying tuples.
Join inconsistent values and tuples by conflicts.
Add one group with alternatives $0,\ldots,k$
for the recorded cost, each conflicting with
the wrong cost bit values. Require one choice
per group and regard two alternatives of the
same group as conflicting. If a group is empty
the answer is zero. There are $g$ nonempty groups
with $a$ alternatives in total. Compatible full
choices are in bijection with accepting assignments,
and one distinguished group states the cost.
All these numbers are polynomial in $k+1$.
\subsection{A bound on the number of patterns}\label{hw:profiles}

The remaining lemmas concern the target graphs
themselves. For an ordered tuple $\mathbf v$ of
$s$ distinct vertices write
\[
       \Pi_G(\mathbf v)
       =\{([xv_i\in E(G)])_{i=1}^s : x\in V(G)\}.
\]
This includes the patterns of the tuple vertices.
A \emph{witness} of a pattern is any vertex giving
it. When using disjoint tuples we require their
vertex sets to be disjoint. Different tuples may
use the same witnesses.

\begin{lemma}[Few patterns and many disjoint tuples]\label{hw:profilesize}
For a fixed target of Definition~\ref{hw:flipped}
and fixed $s$, every member satisfies
\[
          |\Pi_G(\mathbf v)|\le R
             :=s+ws+q\sum_{i=0}^{w}\binom si .
\]
Given $n,t$ and $r\le R$ we can in time polynomial
in $n+t+1$ find a member of order at most $n$
with $t$ disjoint $s$-tuples each having at
least $r$ patterns, or report that none exists.
\end{lemma}
\begin{proof}
For the bound fix a sparse representation.
At most $ws$ outside vertices have more than
$w$ residual neighbors in the tuple, by counting
edges between them and the tuple as in
Lemma~\ref{hw:recover}. For each remaining
outside vertex its label and at most $w$
exceptions determine its pattern.

For the construction use the finite expressions
in Lemma~\ref{hw:hard}. Fix a table and a quantifier
depth large enough also to ask for $r$ distinct
patterns on a named tuple. This is a fixed first-order
test on the labeled sparse graph. Name $r$ witnesses
and check pairwise disagreement in some position,
computing each adjacency by~\eqref{hw:toggle}.

In a partial expression one tuple is described by
the set of its coordinates used so far and the
finite description with those vertices named,
as well as the current bag. Equality with a bag
name is recorded. Forgetting the bag label of a
tuple member leaves its tuple name in place.
There are constantly many such records. Instead
of $t$ named copies store the number of tuples
at each record, including the empty one. Also
store the ordinary state, and the number of
forgotten vertices through $n$. The following
rules generate exactly the attainable states.
\begin{enumerate}
\item At an empty leaf all $t$ records are empty.
An introduced vertex may remain unused or fill one
unused coordinate of one tuple. Apply the ordinary
update to every other record. Forgetting a bag
position and introducing an edge act separately
on all records.
\item At a join enumerate nonnegative integer
matrices with the two child histograms as row
and column sums. Each entry specifies how many
tuples of those records to match. In a used
pair, all marked positions in the shared bag
must agree, including their coordinates.
A coordinate present on both sides must denote
the same shared vertex. Join the descriptions
of matched records and add the counts at the
resulting records.
\end{enumerate}
For completeness a real collection of tuples
specifies such a matching. For soundness give
the two child collections arbitrary temporary
indices and pair them according to the matrix.
Shared sites have identical roles by the bag
check. Every other vertex is private to a single
child, so no two tuples come to share a vertex.
All other requirements follow by composition.

The histogram length and the matrix dimensions are
constant. Starting from leaves, close under the
operations until no new state is found. Store an
actual labeled graph and tuple collection for each
new state. Each stored graph has at most $n+w+1$
vertices. There are polynomially many states and
transitions. At the empty root require acceptance
and a histogram supported on full tuples passing
the pattern test. Try all allowed tables.
\end{proof}

\subsection{Changing the order while keeping specified vertices}
\label{hw:pump}

We want a higher observed cost to mean a smaller
number of surviving vertices. For a target such as
a single cycle, simply dropping arbitrary vertices
from a member would not work.

\begin{lemma}[A variable part away from marked vertices]\label{hw:repeat}
For a fixed target there is a constant $C$ with the
following property. Given a member $G_0$ with a sparse
representation and $l$ marked vertices, suppose
$|V(G_0)|>C(l+1)$. In time polynomial in the input
and output orders we can form members $G_j$ for $j\ge0$
on a common induced graph $F$ containing all marks
and a variable part $D_j$, with
\[
    |D_j|=|D_0|+pj,\qquad 1\le p\le C,\qquad
                            |D_j|\le C(j+1).
\]
The edges between $D_j$ and $F$ may depend on $j$.
\end{lemma}
\begin{proof}
Use the expression for the sparse representation,
including in each state the subset of bag positions
that belong to marked vertices. There are at most
$h$ states for a fixed constant $h$. We seek an upper
and lower node of the same state whose intervening
context forgets a positive bounded number of vertices
and forgets no mark. A context includes the side
branches and excludes the subtree at the lower node.

\step{Find a short repetition}
Give each forget node weight one and all others
zero, marking the $l$ nodes forgetting a mark.
Use the reduced tree of Lemma~\ref{hw:hard},
so subtree weights strictly decrease along paths.
A subtree with no marked nodes and weight above
$B=2^{h+2}$ has the desired repetition. Take an
inclusion-minimal such subtree. Its weight is at
most $2B+1$ and a longest path has more than $h$
nodes.

Otherwise take the union of root paths to the
marked nodes. It has $O(l+1)$ marked or branching
nodes and $O(l+1)$ chains between these nodes,
including any initial chain at the root. On a
chain each successive reduction in weight is at
most $B+1$, since any side subtree is unmarked.
So $h+1$ consecutive unmarked nonbranching nodes
give a repetition costing at most $h(B+1)$.
If all chains are shorter, counting their nodes
and incident subtrees gives total weight at most
$O_h(l+1)$. For $l=0$ the first argument applies.
Increasing $C$ excludes the last possibility.

\step{Which vertices can change?}
Repeat the context $j$ extra times as in
Lemma~\ref{hw:hard}. Each copy forgets $p>0$
vertices. Every marked vertex of the lower bag
persists to the upper one because none is forgotten.
Equality of the marked bag positions implies that
there are no other marked vertices in the upper
bag. A mark introduced in a side branch must also
be present in the upper bag, since otherwise
it was forgotten.

Let $G_j$ be the result with the original table applied.
For $D_j$ take the sites forgotten in the consecutive
copies, together with those upper bag vertices that
do not persist from the lower bag. This adds at most
$w+1$ sites to $(j+1)p$. The persistent positions
are identical in each copy, since labels stay fixed
until forgotten. A position lost between the two
bags is lost already in the first copy. Everything
outside $D_j$ belongs to the unchanged portions
above or below, with just the persistent bag sites
identified. No edge is added between two persistent
sites by a copy, since the two states record the same
adjacencies and no operation deletes an edge.
The labels and the flip table agree on this common
part, so it is the same induced graph also after
undoing the flip. Increasing $C$ proves the bounds.
\end{proof}
\subsection{Ensuring that a second choice cannot survive}
\label{hw:strict}

The reduction of Lemma~\ref{hw:hard} forces one
large choice in each group. For counting, a second
choice contributing even one vertex could change
the optimum or introduce a tie. We now exclude
such vertices. Choose $s$ so large that
\[
                      4s R<2^s
\]
for the polynomial $R$ in Lemma~\ref{hw:profilesize}.
All constants below are fixed before the input.
Recall the $g$ groups, $a$ alternatives in total
and cost limit $k$ of Section~\ref{hw:circuit}.

\begin{lemma}[A common set of missing patterns]\label{hw:template}
If the target is infinite, in polynomial time we can
obtain members $G_0,\ldots,G_k$ as in
Lemma~\ref{hw:repeat}, and positive integers $m,t,n$
and a set $\mathcal P$ of $r\le R$ binary patterns
of length $s$, with the following properties.
\begin{enumerate}
\item The common part $F$ contains $gm$ disjoint
ordered $s$-tuples. For every tuple each pattern
in $\mathcal P$ has a witness in the tuple itself
or in $F$ outside all the tuples.
\item No target graph of order at most $n$ has
$t$ disjoint $s$-tuples each with more than $r$
patterns.
\item The number $m$ is a power of four. With
$h=8qs(w+1)\sqrt m$ we have
\begin{equation}\label{hw:slack}
       m>t+ah+\sum_{j=0}^k |D_j|,\qquad
       |V(G_0)|+asm+\sum_{j=0}^k |D_j|\le n .
\end{equation}
\end{enumerate}
If the target is closed under disjoint union, the
witnesses outside the tuples can be chosen disjoint
for different tuples.
\end{lemma}
\begin{proof}
\step{How to choose the scales}
Use the constant $C$ of Lemma~\ref{hw:repeat}. Given
$t$, take $m=m(t)$ the first power of four with
\[
              m>t+8aqs(w+1)\sqrt m+C(k+1)^2 .
\]
This is polynomial in $a,k,t$. Put $t_0=1$ and
$t_{i+1}=K g m(t_i)$ for $0\le i\le R$, with a
sufficiently large fixed $K$ specified below.
There are only constantly many steps. Using
Lemma~\ref{hw:hard} take an order $n_{R+1}$
of a target member at least $st_{R+1}$ and
polynomial in it. Going backwards put
\[
                n_i=n_{i+1}+as m(t_i)+C(k+1)^2.
\]

By Lemma~\ref{hw:profilesize} find the largest $r_i$
for which some target graph of order at most $n_i$
has $t_i$ disjoint tuples each with at least $r_i$
patterns. The order $n_{R+1}$ ensures feasibility
at zero. The $R+2$ numbers $r_i$ are nonincreasing
integers between zero and $R$. Choose $i$ with
$r_i=r_{i+1}=r$ and set $m=m(t_i)$, $t=t_i$ and
$n=n_i$. Use a witnessing graph for $r_{i+1}$ as
$G_0$. The upper bound at scale $i$ already gives
part 2. Using two successive scales leaves room
for all copies of the choices in the final graph.

\step{Choose the tuples and their witnesses}
At most $t-1$ of the $t_{i+1}$ disjoint tuples have
more than $r$ patterns. Among the others retain a
largest collection having one and the same pattern
set $\mathcal P$. There are at most $2^{2^s}$ sets.
For each retained tuple choose one witness of every
pattern. Draw an arc to any other retained tuple
containing such a witness. The outdegree is at
most $R$. Every induced subgraph has average
undirected degree at most $2R$, so greedily keep
an independent set of at least a $1/(2R+1)$
fraction by deleting a minimum-degree vertex
and its neighbors at each step. Select $gm$ of
these tuples and mark them and their witnesses.

For instance choose
\[
          K> 4\cdot 2^{2^s}(2R+1)+4C(s+R+1).
\]
Since $t<m$, the selection is possible. At most
$gm(s+R)$ vertices are marked and the starting
order is at least $st_{i+1}$. Apply
Lemma~\ref{hw:repeat}. Every marked pattern persists
on $F$. The two estimates of~\eqref{hw:slack}
follow from the definitions of $m$ and $n_i$.

\step{Disjoint witnesses under union closure}
In this case a simpler construction works. Take
one fixed member with a tuple of maximum possible
pattern count $r$, using the same finite descriptions
with $s$ distinguished vertices. Reachability of
a state with the required pattern count is decidable
by the finite closure, without a size bound. Set
$t=1$ and take $gm$ disjoint copies of this member
for $F$. The witnesses for each tuple lie in its
own copy. For $D_j$ take $j$ further separate
copies, using the same positive order increment.
Increase $C$ first to cover this fixed member,
choose $m$ as above and take $n$ as large as
the right-hand requirement in~\eqref{hw:slack}.
The maximum defining $r$ holds at all orders.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hw:minimum}]
If the target is finite we can enumerate all
possible survivors and return the exact count.
Otherwise apply Lemma~\ref{hw:counters}. It remains
to treat the circuit outcome. Take the groups of
alternatives from Section~\ref{hw:circuit} and the
family of target graphs in Lemma~\ref{hw:template}.
We first give the construction at unit prices with
protection. We specify
below when those protections can be omitted.

\step{A graph for each possible cost}
Assign $m$ of the ordered tuples of $F$ to each
group. Make one copy of these $sm$ positions for
each alternative of the group. In addition, the
alternative reporting cost $j$ carries the whole
part $D_{k-j}$. The sites of $F$ outside the tuples
remain single and are protected. They will be
called the fixed sites. Use the original adjacencies
on all choices that can occur together. That is,
inherit the edges of $F$ between representatives
of distinct original vertices and within each copy.
A cost alternative supplies exactly the remaining
vertices and edges of $G_{k-j}$, including its edges
to the respective representatives in $F$.

\step{Edges between conflicting alternatives}
Choose an $s$ by $s$ binary matrix $A$ none of
whose rows, columns or their complements belongs
to $\mathcal P$. It exists because for a uniform
matrix the union bound on these $4s$ events gives
probability at most $4sR/2^s<1$. Find one by constant
enumeration. For each pair of conflicting alternatives,
independently of their underlying vertices, overwrite
their cross edges as follows. Index both sets of
tuples from $1$ to $m$ and take the sign matrix $H$
of Lemma~\ref{hw:hard}. Between tuples $i,j$ use
$A$ when $H_{ij}=1$ and its complement otherwise.
The row side is fixed by an arbitrary ordering of
the two alternatives. A vertex of a variable part
$D_{k-j}$ is joined to each opposing tuple by one
fixed pattern outside $\mathcal P$. Edges between
two conflicting variable parts can be omitted.

Every compatible choice, taking its alternatives
in full along with the fixed sites, gives the
intended $G_{k-j}$. If the constructed graph has
order $N'$, use budget $N'-|V(G_0)|$. This number
is nonnegative since all groups are nonempty and
the cost alternatives include $D_0$. The order
$N'$ is at most $n$ by~\eqref{hw:slack}.

\step{Recover a full choice}
Consider any target survivor of order at least
$|V(G_0)|$. Call an alternative large if it retains
at least $h$ tuple vertices, not counting its
variable part. Two conflicting alternatives cannot
both be large. In a sparse representation, on each
side at least $h/(qs)$ surviving vertices have
one common label and one common position within
their tuples. On these positions the cross matrix
is the indicated submatrix of $H$ up to complementation.
The discrepancy calculation of Lemma~\ref{hw:hard}
contradicts the width bound.

Thus there is at most one large alternative per
group. If one group lacks such an alternative,
the number of survivors is at most
\[
   |V(F)|-gsm+(g-1)sm+ah+\sum_{j=0}^k|D_j|
                                   <|V(G_0)|.
\]
So there is exactly one per group and they are
compatible. Among the fixed sites and the tuple
positions of these large alternatives at most
\[
                        ah+\sum_{j=0}^k |D_j|
\]
vertices in total can be missing. This follows by
the same count, now allowing all $gsm$ positions.

\step{Exclude even one extra vertex}
In each large alternative at least $t$ of its
$m$ tuples retain all their vertices and all their
patterns from $\mathcal P$. Indeed a missing position
spoils at most one tuple since the outside witnesses
are protected. In the union-closed construction they
are disjoint across the tuples, so this conclusion
holds also without protection, counting missing
witnesses among the missing fixed sites.
Use~\eqref{hw:slack}.

If \emph{any} vertex survives in another alternative
of this group, it supplies a new pattern on each of
those $t$ tuples by construction. This contradicts
part 2 of Lemma~\ref{hw:template} at order at most
$n$. Thus only the large alternatives contribute.
This conclusion includes any vertices in an
unchosen cost alternative's variable part.

\step{Count the optima}
A survivor with chosen cost $j$ has order at most
$|V(G_0)|+p(k-j)$. The full choice attains this
order, and any missing vertex strictly decreases it.
Since $p>0$, maximum-order survivors correspond
bijectively to minimum-cost accepting assignments.
If there are no accepting assignments none meet
the budget. Protections can be implemented instead
by prices one above the returned budget. In the
case of disjoint-union closure the same proof works
with all sites deletable at unit price. Every size
bound is polynomial in the circuit size and $k+1$
for the fixed target. This proves the theorem.
\end{proof}

\section{Local rules on the deleted set}\label{hw:sec:rules}

An application of the extra observations in
Theorem~\ref{hw:thm:struct} is to formulas
restricting the deletion set. The transfer uses
the same identity as the cut kernel in
Section~\ref{A:sec:kernel}. There the response
was a cut cover. Here it is stored by a host
graph with presence bits.

\begin{theorem}[Transfer through trace costs]\label{hw:thm:rules}
For any fixed target of Definition~\ref{hw:flipped},
including fixed $\mathrm{CMSO}_2$ targets of bounded
treewidth, impose a fixed-arity formula $\Phi$
on the deletion bits as in Section~\ref{R:sec:rules}.
With positive integer prices, protection and
$t=k+a(\Phi)+1$, there is a deterministic
polynomial kernel in $t$ and deterministic
$2^{o(t)}N^{O(1)}$ search. In particular the
parameter is $k+1$ for a language passing the
increase test.
\end{theorem}
\begin{proof}
Use Lemma~\ref{R:hit}, taking a maximal packing
of the violating differences in~\eqref{R:viol}
and the union of the packed sets as $W$. For
arity bound $r$ we have $|W|\le r a(\Phi)$.
Positivity of prices bounds the cardinality
of every affordable purchase by $k$. Use the
offers following Lemma~\ref{R:hit} at this
cardinality bound. They have size $O_{r,\epsilon}(t)$
at each fixed rate, or polynomial size for the
single offer at level one.

With $B$ the rigid sites and $A$ the current
offer including $W$, protect $B-A$ in addition
to all originally protected vertices. Use $O=A$
for the structural reduction. Test $\Phi$ on
the observed purchases with all arguments
outside $A$ set to zero. The bit for deletion
is the complement of a site's presence bit.
On a covering offer,~\eqref{R:eq:identity}
ensures that the true solution respects the
added protection and passes this test. At the
same trace the reduction attains no greater
cost. Conversely any accepted setting decodes
to an actual target survivor, and all additional
purchases are outside $B$. The same identity
proves $\Phi$ for the decoded purchase. This
argument uses no monotonicity of the target.

Fixed-arity tests can be deduplicated on $A$ in
polynomial mode. Use the same NP return as in
Corollary~\ref{hw:poly}. In a finite class each
enumerated survivor determines every deletion bit,
so the extra tests can be evaluated directly.
In list mode they are fixed-width clauses on
bits already present. Choose the structural
rate after the size bound on $A$ and the rate of
Theorem~\ref{hw:thm:host} after the linear
instance size is known. Pinning bits, decoding
the chosen options and interleaving rates as in
Proposition~\ref{g:three} gives the stated search
bound.
\end{proof}

\closingpiece{362pt}
\begin{corollary}[Long choices inside small-width classes]
\label{hw:cor:families}
The same test has the two complementary implications of
Theorem~\ref{R:thm:barriers} for each of the following targets.
For the positive side apply
Theorem~\ref{hw:thm:rules}.
\begin{itemize}
\item Every connected component has cycle rank at most $q$,
for fixed $q\ge0$. This includes forests and pseudoforests.
\item Every block has cycle rank at most $q$, for fixed $q\ge1$.
The case $q=1$ gives cacti.
\item Treewidth is at most $w$, for any fixed $w\ge1$.
\end{itemize}
\end{corollary}
\begin{proof}
A connected graph has cycle rank $|E|-|V|+1$. At most $q$ edges
outside a spanning tree give a decomposition of width at most
$q+1$ by adding one endpoint of each extra edge to every bag.
Block decompositions can be joined at their cut vertices. The
rank conditions are hereditary, and a fixed sentence can ask
for each component or each maximal block whether some at most
$q$ edges leave a forest. A fixed treewidth bound is minor closed
and has a finite obstruction set~\cite{minors}. Containment of
each fixed minor is expressible by connected disjoint branch sets.

For either rank condition, make one graph per demand. Between
two vertices use $q+2$ internally disjoint paths, all of length
at least two. Put the bits on distinct internal vertices of one
sufficiently long path and protect everything else. The original
block has rank $q+1$. Breaking the long path leaves $q+1$ intact
paths of total cycle rank $q$, with possibly some trees attached
or detached. Further deletions cannot harm the property.

For treewidth, replace one edge $uv$ of $K_{w+2}$ by a path with
the desired number of internal vertices. This graph has a
$K_{w+2}$ minor. Deleting any designated internal vertex leaves
$K_{w+2}-uv$ with attached paths. Two bags omitting $u$ and $v$
respectively give width $w$ for the core. Ordinary two-vertex
bags suffice for the paths. These constructions work component
by component, so they realize disjoint positive demands. Apply
Theorem~\ref{R:thm:barriers}.
\end{proof}

The test in the corollary classifies a pair of conditional
implications. It makes no claim that every language failing the
test is hard for ordinary parameterized tractability. A bound on
the number of occurrences can change the classification, as we
will see in Section~\ref{chap:actions}.
\endgroup
\section{A square-root exponent when the input excludes a minor}
\label{sparse:section}

There is a different use of the finite descriptions above. In
this section the width of an acceptable graph need only be bounded
\emph{inside the input class}. We use the excluded-grid theorem and
dynamic programming directly. The calculation is purely combinatorial.

\begin{theorem}[Width inside the input class]\label{sparse:main}
Fix a graph $H$ and a target class $\mathcal D$ defined by a
fixed $\mathrm{CMSO}_2$ sentence. Suppose the $H$-minor-free
members of $\mathcal D$ have treewidth at most a fixed $d$.
On an $H$-minor-free graph $J$, deleting vertices of total
positive integer price at most $k$ into $\mathcal D$ admits
deterministic decision and recovery, also with protection, in
\[
           2^{O_{H,\mathcal D}(\sqrt{k+1}\log(k+2))}N^{O(1)} .
\]
Suppose also that the width bound holds for members of
$\mathcal D$ excluding $H$ as a topological minor. If
$\mathcal D$ is hereditary, closed under disjoint union and
contains the empty graph, ordinary unweighted deletion on
that larger input class has a kernel with $O_{H,\mathcal D}(k+1)$
vertices.
\end{theorem}

\begin{proof}
Let $w=\operatorname{tw}(J)$. On $H$-minor-free graphs, the
grid-minor theorem of Demaine and Hajiaghayi~\cite[Theorem~2]{linGrid}
gives a grid of side $\Omega_H(w)$ as a minor. Partition it into
disjoint squares of side $d+3$, discarding the leftover strips.
The branch sets belonging to distinct squares are disjoint.
Every repair must buy a vertex in the branch sets
of each square, since an untouched
one leaves a minor of treewidth greater than $d$. Consequently
$w=O_{H,d}(\sqrt{k+1})$ on positive inputs. Run the treewidth
approximation of~\cite{korhonen} at this bound. A valid certificate
that the width exceeds it rejects. Otherwise use the returned
decomposition of width $O_{H,d}(\sqrt{k+1})$.

\paragraph{Why the number of states is small.}
Put $\rho$ equal to the quantifier rank of the target sentence.
A graph of treewidth at most $d$ with $b$ distinct named vertices
has a representative of the same rank-$\rho$ type with at most
$C(b+1)$ vertices \emph{and edges}. The constant $C$ depends
on $d,\rho$ and the fixed vocabulary and moduli of the sentence.
The named vertices are individual constants. We give the
argument since bounding the order alone would leave too many
adjacency matrices.

Root a binary width-$d$ decomposition, mark the root and one bag
per name, and close the marks under lowest common ancestors.
There are $O(b+1)$ marked bags. Their union $Y$ contains all
names and induces $O_d(b+1)$ edges. Each component left in the
decomposition tree after removing marked nodes has at most two
adjacent marked bags. Otherwise a branching node separating
two marked descendants would itself be marked. There are only
$O(b+1)$ such components since the tree is binary.
A vertex outside $Y$ belongs to just one component and can have
neighbors in $Y$ only in the adjacent marked bags. Hence each
private piece has an interface of at most $2(d+1)$ vertices.
Replace the piece by a constant-size representative with that
interface and the same rank-$\rho$ type. Preserve the edges on
$Y$ separately. The gluing argument of
Section~\ref{hw:sec:structure} proves the claimed bound.

For effectiveness one can add the constant number of interface
names to all bags of each small-width decomposition. At that fixed
width close a finite table of representatives under introduction,
forgetting, adding a named edge and joining. Store the first
witness for each type. The recursive description by point and
subset moves gives a finite bound on the number of types, and
direct comparison at fixed rank is decidable. The resulting
table bounds $C$ independently of the eventual input width.

\paragraph{The algorithm.}
At a bag keep the subset deleted in the bag and a representative
of the surviving partial graph with the remaining bag vertices
named. Minimize the price of deletions strictly below the bag,
forbidding deletion of a protected vertex. Store only values
through the cap.
Introduce each vertex with its status, add each edge where both
ends are present, charge a deletion when forgetting its vertex
and add prices at a join with consistent statuses. For each
operation on representatives seek a rank-equivalent graph within
the linear vertex and edge bounds just proved. Discard the state
if none exists. Keep a pointer to a minimizing choice.

For a bag of size at most $b$, enumerating endpoints of $O(b+1)$
edges, the names and the deletion bits costs
$2^{O((b+1)\log(b+2))}$. A combined graph has $O(b+1)$ vertices.
Checking rank equivalence directly by $\rho$ rounds of
element and set choices, allowing choices of edges as
well as vertices and testing residues in the atomic
records, takes $2^{O_\rho(b+1)}$ times a polynomial in
$b+1$. State pairs and all transitions thus fit the asserted
time. Congruence ensures that each state represents a real
partial solution. For coverage, the surviving partial graphs of
an actual repair are subgraphs of a graph of width at most $d$.
Their types therefore always have small representatives, even
if a stored representative itself has larger width. At the empty
root evaluate the target sentence and recover the original
choices. The time assertion used no closure property of
$\mathcal D$.

\paragraph{The kernel.}
On the topological-minor-free class, a solution is itself a
modulator to width at most $d$. We check finite integer index to
apply Kim et al.~\cite[Theorem~I]{topk}. For a fixed interface of
size $b$ let $p$ be the minimum cost to repair the private interior
in isolation. In every gluing, each piece must spend at least its
own $p$ on private vertices by heredity. Removing the whole
interface and repairing both interiors separately is feasible by
disjoint-union closure. Thus the private price of a piece in an
optimum lies between $p$ and $p+b$.

Record for each deleted subset of the interface and each of these
$b+1$ offsets the attainable rank-$\rho$ types. Equality of two
tables preserves the optimum in every context up to the difference
of the two baselines. There are finitely many tables at fixed $b$.
One can also record the type of the undeleted input for the fixed
test excluding a subdivision of $H$, so that gluing respects the
input restriction. This proves finite integer index and gives
the stated application of the kernel theorem.
\end{proof}

\subsection{Sparse complements and bounded induced cycles}

\begin{lemma}[A path decomposition from the complement order]\label{sparse:umbrella}
For every fixed $a$ the cocomparability graphs containing no
$K_{a,a}$ as a subgraph have bounded pathwidth.
\end{lemma}
\begin{proof}
Take a linear extension of a transitive orientation of the
complement. If $u<v<w$ and $uw$ is an edge, at least one of
$uv,vw$ is an edge. At a prefix cut take a matching of crossing
edges $u_iv_i$ with their left ends $u_i$ in increasing order.
For $i<j$ either $u_iu_j$ or $v_i u_j$ is an edge.
Color each pair according to whether the first edge exists.
A homogeneous set of size $2a$ gives a clique on its left ends
or a complete bipartite graph between the first $a$ right ends
and the last $a$ left ends. Both contain a $K_{a,a}$.
Thus each crossing matching has size less than $m=R(2a,2a)$.

For the cut after position $i$ take a minimum-order separation
$(A_i,B_i)$ containing the prefix in $A_i$ and the suffix in
$B_i$. The intersection is a minimum cover of the crossing
bipartite graph, of size at most $m$ by K\"onig's theorem.
Take the largest optimum in the order increasing $A_i$ and
decreasing $B_i$. Such a choice exists by taking joins. For
$i<j$, the meet of the two separations is feasible at $i$ and
the join at $j$. Submodularity of separation order forces both
to be optimal. Maximality at $j$ makes the choices nested.
With $S_i=A_i\cap B_i$ and $x_i$ the vertex in position $i$,
use bags $S_{i-1}\cup\{x_i\}\cup S_i$. Each name occurs
consecutively by nesting. Disjoint bag intervals for two adjacent
vertices would put them on opposite exclusive sides of a
separation. This proves the width bound $2m$.
\end{proof}

\closingpiece{336pt}
\begin{corollary}[The side on which to exclude a minor]\label{sparse:applications}
The time bound of Theorem~\ref{sparse:main} applies to the following
problems with the indicated $H$-minor-free graph $J$.
\begin{enumerate}
\item Comparability Vertex Deletion on $G$ with $J=\overline G$,
and Cocomparability Vertex Deletion with $J=G$.
\item Permutation Vertex Deletion with either $J=G$ or
$J=\overline G$.
\item Chordal, Strongly Chordal and Chordal Bipartite Vertex
Deletion with $J=G$.
\end{enumerate}
The ordinary unweighted versions have linear-vertex kernels
when the indicated graph excludes $H$ as a topological minor.
For Chordal Vertex Deletion this kernel is already among
the applications of Kim et al.~\cite{topk}.
\end{corollary}
\begin{proof}
All $H$-topological-minor-free graphs exclude a fixed $K_{a,a}$
as a subgraph. For sufficiently large $a$ use one side to
represent the vertices of $H$ and one distinct vertex of the
other side for every subdivided edge. For (1) apply
Lemma~\ref{sparse:umbrella} on the cocomparability side.
Comparability is definable in monadic second-order logic
with vertex-set quantifiers by Courcelle~\cite[Lemma~5.1]{courc}.
Complementation substitutes a test of distinctness and
nonadjacency. For (2) use both tests and closure of permutation
graphs under complementation. Deletion commutes with complementation.
When necessary complement the output back to the original problem.

For (3), Wei\ss auer's theorem~\cite[Theorem~1]{noholes} bounds treewidth
when both a fixed biclique and induced cycles longer than a
fixed constant are excluded. An induced cycle is specified by
a connected induced set of degree two. For chordal bipartite
graphs require also a bipartition and permit length four.
For strong chordality use the same bipartite test on two copies
with closed-neighborhood incidence~\cite{ex:Farber}. A quantified
set there is specified by two sets of original vertices and a
point by an original vertex and a choice of copy. All the targets
on the chosen side are hereditary and closed under disjoint unions.
\end{proof}

\paragraph{Why the choice of side matters.}
Consider a square grid of arbitrary side length. Orienting all
edges from one shore to the other gives a transitive orientation
because there is no directed path of length two. Thus a planar
comparability graph can have arbitrarily large treewidth even
at budget zero. In the first application we use sparsity of the
\emph{complement}. There it constrains the width of every
acceptable survivor by the preceding lemma. For a permutation
graph both polarities are cocomparability graphs.

\paragraph{Excluding a biclique alone.}
There is also a subexponential bound for inputs containing no
$K_{a,a}$, without excluding any fixed minor. Intersect the target
in each case above with the class excluding $K_{a,a}$ as a
subgraph. This is a hereditary bounded-treewidth target by the
same proof. For $a\ge2$ it is infinite and has the required
logical description. Apply Theorem~\ref{hw:thm:rules} with the
empty language. This gives deterministic $2^{o(k)}N^{O_a(1)}$
search for the intersection on arbitrary inputs, and for the
original target on inputs already excluding that biclique.
In particular the chordal bipartite conclusion includes bipartite
inputs on which every vertex of one shore has degree at most
three, by taking $a=4$.
\clearpage
\unit{minorclosed}{Vertex Planarization and fixed excluded minors}
\begingroup
\definecolor{teal}{HTML}{006158}
\def\tw{\operatorname{tw}}
\def\cC{\mathcal C}
\def\cF{\mathcal F}
\def\ind#1{[\,#1\,]}
\noindent
Deleting vertices to leave a forest is covered by the preceding
section. What changes if we ask to leave a planar graph? Already
with budget zero the survivor can contain an arbitrarily large
grid. A large grid in the protected graph can be useful, however.
Deep inside it we can sometimes erase a vertex for free, without
affecting any obstruction that the exterior could complete.
The distinction between erasing a vertex in this sense and
paying for a vertex of a solution will be important.

\section{The deletion budget and the permitted set}
\label{mc:sec:start}

Recall that $F$ is a \emph{minor} of $G$ if we can assign to
each vertex of $F$ a nonempty connected vertex set of $G$,
the \emph{branch set}, so that these sets are pairwise disjoint
and each edge of $F$ is realized by an edge between the
corresponding sets. Such a choice is a \emph{model} of $F$.
A class $\cC$ is minor-closed if every minor of a graph in
$\cC$ also belongs to $\cC$. By the Graph Minor
Theorem~\cite{minors}, there is a fixed finite family
$\cF$ with $\cC=\operatorname{Excl}(\cF)$, the class
excluding every member of $\cF$ as a minor. We fix $\cF$
in the algorithm. Its members may be disconnected.

\begin{theorem}[Vertex deletion to a fixed minor-closed class]
\label{mc:thm:target}
Fix a minor-closed graph class $\cC$. On an arbitrary
undirected graph $G$ and integer $k\ge0$ we can find a
minimum vertex set $X$ with $|X|\le k$ and $G-X\in\cC$,
or report that no such set exists, in deterministic
$2^{o(k)}N^{O(1)}$ time.
\end{theorem}

\noindent
The parameter is the number of vertices deleted. We assume
unit prices. For now every vertex is eligible.
Theorem~\ref{mc:mixed} extends the result to protected vertices
and edge purchases. Constants may depend on the fixed class. We make no uniform claim for
a forbidden family supplied as input. Loops and repeated
edges can be dropped. The empty class and the class of all
graphs are immediate, so below $\cF$ is nonempty and does
not contain the empty graph.

\begin{corollary}[Vertex Planarization]\label{mc:cor:planar}
A minimum planarizing set through budget $k$ can be found
in deterministic $\rateK$ time, including detection of an
insufficient budget.
\end{corollary}
\begin{proof}
Planarity is preserved by vertex and edge deletions and
by edge contractions. Apply Theorem~\ref{mc:thm:target}
to this fixed class. Equivalently its forbidden minors
are $K_5$ and $K_{3,3}$~\cite{mc:graph}.
\end{proof}

\paragraph{Which parameter is small?}
Suppose we already know a set $A$ of $p$ vertices from which
the deletions must be chosen. Outside $A$ the graph may be
much larger. Theorem~\ref{mc:thm:verifier} evaluates the
choices on $A$ in time $2^{o(p+1)}N^{O(1)}$. The rest of
the proof explains how to reach $p=O_\eta(k+1)$ within
time $2^{\eta(k+1)+o_\eta(k+1)}N^{O(1)}$, for arbitrarily
small fixed $\eta>0$.

It is useful to compare the two statements with the polynomial
kernel of Koana and Kumabe~\cite{mc:planarkernel} for Vertex
Planarization. Even a bound $p\le k^D$ for a single candidate
set would give only a $2^{o(k^D)}$ factor by the prescribed-set
test. We construct a family of shorter lists instead. Its union
need not be small. Section~\ref{mc:sec:onepool} encodes a single
prescribed set. Section~\ref{mk:sec:road} constructs such a set
for unit-cost vertex deletion.

\paragraph{What the exchange must preserve.}
Give a piece of a graph a set of labeled boundary vertices.
An exterior intersects the piece only at these vertices.
Gluing means taking the union after matching the labels.
A \emph{mask} specifies which boundary vertices survive.
A private payment deletes one eligible vertex off the boundary.
A protected private vertex must stay. The exterior and the mask
can both be unknown when we make a list.

A path between two boundary vertices can be part of a branch
set, or it can realize one of the required adjacencies of a
minor. Several such paths may have to coexist. We therefore
compare two private responses by the forbidden minors that an
arbitrary exterior can complete. Sometimes it suffices to
preserve membership in $\cC$ alone. For example, when replacing
the private part of a minimum solution, it suffices to find a
response of no greater cost that works in its actual exterior.
When we thin a protected band before choosing that exterior,
we will preserve all the minor tests at once.

\paragraph{How to read the proof.}
The \hyperref[road:minor]{proof map on page~\pageref*{road:minor}}
separates the two constructions.
\begin{enumerate}
\item Theorem~\ref{mc:thm:band} changes an intact region without
moving a payment into it. Lemma~\ref{mc:lem:wall} permits a
different operation when up to $r$ further payments are still
allowed. These operations let us bound the information at a
boundary and the width away from it.
\item Sections~\ref{mc:sec:protected} and~\ref{mc:sec:verification}
give the prescribed-set algorithm. They reuse the clipped
counts, transmission and exact arithmetic of
Section~\ref{chap:hereditary}. This part can be read before
the construction of the lists.
\item Section~\ref{mc:sec:transfer} states a local sufficient
condition $\mathsf L$. It permits a local choice to settle
$j$ payments at a cost of about $\theta j$ bits beyond a
sublinear allowance. The same payment can finance such a
choice only once. Theorem~\ref{mc:thm:transfer} turns those
local choices into linear lists.
\item Sections~\ref{mc:sec:attained}--\ref{mc:sec:structure}
prove $\mathsf L$. The disk and plane arguments come first.
The remaining work concerns repeated labels, vortices and
the locations of attachments when a surface is cut open.
The final step of Section~\ref{mc:sec:structure} returns
to the original graph.
\end{enumerate}
\section{An intact sequence of connected separators}\label{mc:sec:band}
Fix a finite set $\cF$ of graphs and an integer $a\ge 0$.
All constants here may depend on these parameters.
Write $\cC=\operatorname{Excl}(\cF)$ for exclusion under the minor
relation. The obstructions need not be connected.

A \emph{band} has two ends and a set $U$ of at most $a$ extra
vertices. Apart from $U$ it consists of ordered disjoint nonempty
connected vertex sets $R_1,\ldots,R_m$ called rows, with arbitrary
intervening graphs. Vertices have positions $i$ on $R_i$ and
$i+1/2$ in the intervening graph between $R_i$ and $R_{i+1}$.
No edge jumps over a row. Edges may join consecutive rows.
An exterior may connect the ends to each other in any way and
may attach to $R_1,R_m$ and $U$. Vertices in $U$ have arbitrary
incidences. Open intervals $(i,j)$ exclude $U$. We measure
separation of the ends inside the band without $U$.

\begin{theorem}[Intact band]\label{mc:thm:band}
There are constants $m_0,c$ and a deterministic polynomial-time
procedure on bands with at least $m_0$ rows. It deletes edges in
the interior, leaving a separator of order at most $c$ between
the ends. The separator avoids both end rows. For every exterior,
after any vertex deletions on $U$ and the two end rows, the
resulting union contains exactly the same members of $\cF$ as
minors as before the procedure.
\end{theorem}

There is no assertion about subsequent deletions inside the band.
No drawing or bound on the lengths of the rows is needed.
The restriction on later payments has content. For example
take eleven consecutive $5$-cycles in a cylinder joined by
the five straight columns. In the middle row leave only
three straight columns through it, removing all horizontal
edges of that row. Paying the three retained middle
vertices now separates the two halves. With one additional
exterior edge between the extreme rows the modified
graph after payment is planar. The original after the
same payment has a surviving column and the exterior
edge. In an intact block of three rows near the top,
three columns and the middle row give a triangle between
the two contracted extreme rows of that block. A path
outside the block joins those two rows through the
surviving column and the exterior edge. These give a
$K_5$ minor. This example illustrates the danger of
reopening the interior of a thinned band.

\subsection{Keeping few traversals}

A traversal of $[i,j]$ in a linkage is a subpath between the rows
using only band edges, with internal vertices in $(i,j)$. Count both
directions together. Traversals are edge-disjoint but two may share an end.
Traversals of a larger interval induce distinct traversals of
each strictly internal interval.

We use the Unique Linkage Theorem~\cite{mc:ult}. If a spanning
collection of at most $p$ disjoint paths is the unique linkage
for its endpoint pairs, the treewidth is bounded by a function
of $p$. Here is a detail about the spanning hypothesis.

\begin{lemma}[Free edges in a forest]\label{mc:lem:forest}
Let $P$ be a linkage of at most $p$ paths with prescribed distinct
ends. Take a forest $T$ and require $E(P)\setminus E(T)$ to be
inclusion-minimal among such linkages. Suppose each internal row
of an interval has a spanning tree which is a separate component
of $T$. If the interval has sufficiently many rows, $P$ has at
most $u(p)$ traversals of it, for a constant $u(p)$.
\end{lemma}

\begin{proof}
In $P\cup T$ any alternative linkage must use exactly the same
edges off the forest. Its edge symmetric difference with $P$ has
even degrees everywhere, and a forest has no nonempty even
subgraph. Discard forest components missing $P$. Contract the
remaining trees towards their vertices on $P$ without identifying
any two such vertices, by growing a forest with those vertices
as separate roots. In the resulting simple graph the linkage
is spanning and still unique. A different linkage lifts through
the disjoint contracted trees and uses an edge absent from the
original linkage. The treewidth is therefore at most some $w(p)$.

All internal rows hit by a traversal still have connected,
pairwise disjoint images containing their vertices on $P$.
If there are at least $w(p)+2$ internal rows and that many
traversals, take the unions of one such row and the part of one
traversal between the first and last internal rows. These unions
pairwise intersect. Their traces in a tree decomposition have a
common bag, which must hit all those rows or all those disjoint
path parts. This is impossible. Take $u(p)=w(p)+1$.
\end{proof}

For a model of a fixed minor, take one edge per requested
adjacency and minimal trees in the branch sets spanning the
chosen ends, retaining an isolated representative if needed.
Mark the chosen ends, tree junctions, isolated representatives
and all used vertices of $U$. There are boundedly many and
the maximum degree of the witness is bounded. Fix these vertices
and their incident witness edges. The unmarked remainder consists
of disjoint paths and isolated vertices. Fix the latter as well.
Remove unused vertices of $U$ from the routing graph. The
original paths remain available. Reroute with the prescribed
ends, avoiding all fixed vertices. This preserves the model. Use as free
forest one spanning tree in each row disjoint from the fixed
vertices. Minimize as in Lemma~\ref{mc:lem:forest}. Only a bounded
number of rows or intervening positions are affected by the
fixed vertices and the ends. This argument works in the union
with any exterior. Edges there cannot enter the open band
except via $U$, and all used incidences with $U$ are fixed.
Hence in every sufficiently long internal interval avoiding
the exceptional positions the number of traversals is at most
a constant $d\ge 1$ common to all members of $\cF$.

\subsection{Confining several models at once}\label{mc:sec:confine}

Let $q$ be a fixed number of models. The necessary length
may depend on $q$. The cut size below is independent of $q$.

Take a long internal window of rows. Use a vertex flow, including
capacities at the ends, to find $d$ disjoint paths across this
window without $U$. If this fails there is already an internal
separator of order less than $d$, with no change needed.
Otherwise fix the endpoints and pairing. Take one spanning tree
per internal row as free edges. Greedily discard other edges
whenever feasible for this pairing, using fixed Disjoint
Paths~\cite{mc:dp}. Recover a linkage $P$ in the remaining graph
by further edge deletion with all edges now eligible. The free
forest is retained for the minimality argument only. Thus $P$
has at most $d'=\max\{d,u(d)\}$ traversals of every sufficiently
long internal interval.

Build a list of options without seeing any model. For two
internal rows $i<j$, keep only the edges of $P$ among all edges
incident to $(i,j)$, discarding the others, including edges to
$U$. Change nothing else. Use only intervals with an internal
row and long enough for the bound $d'$. The cut in each option
has size at most $d'$ since we can block each traversal of $P$
at one strictly internal vertex. Use just a constant number of
rows for the window, so the list has constant size.

\begin{lemma}[Common option]\label{mc:lem:options}
For fixed $q$ a sufficiently long constant window admits the list
above such that for any $q$ true minor tests in arbitrary
exteriors, some one option retains them all. Each test may have
a different mask on $U$ and the end rows.
\end{lemma}

\begin{proof}
Take the rerouted models just described. Choose a long subinterval
avoiding all exceptional positions for all models. Consider the
vector of traversal counts of the $q$ linkages and $P$. Each
count is nondecreasing on passing to a strictly internal subinterval,
and their sum is bounded by $qd+d'$ on all sufficiently long
intervals here.

For any fixed $s$ we can find an interval $I$ and $s$ separated
blocks of consecutive rows strictly inside it, all longer than
the thresholds, each having the count vector of $I$. Indeed,
put $s$ such blocks inside the interval. If a count increases
on a block, repeat inside that block. There are at most $qd+d'$
descents. Choose all initial lengths backwards, with spare rows
between blocks. The list construction needs no knowledge of
the models.

Orient each traversal of $I$ from left to right. In each block
there is precisely one traversal from each of these strands
and no other traversal. No strand can go backwards across a
whole block. No other part of the linkage can reach the middle
blocks from either end of $I$ since this would give an extra
traversal of an intervening block. There are no endpoints or
fixed parts inside $I$.

For one model let $e\le d$ be its number of strands. Choose $e$
strands of $P$ across $I$, possible since there are at least $d$.
We describe a switch from the model strands to these chosen
strands. In the middle block of five successive blocks choose
rows $x<y$ with at least $e$ intermediate rows. Keep each incoming
strand up to its first hit of $x$ and each outgoing strand from
its last hit of $y$ onwards. Use the continuations of the incoming
strands from those hits to their first hits of the last intermediate
row, the reverse continuations of the outgoing strands to their
last hits of the first intermediate row, and spanning trees of
all intermediate rows. This union gives $e$ disjoint connections
between the two sets of hits in some order. Indeed deleting fewer
than $e$ vertices leaves an entire continuation from each family
and a whole intermediate row connecting them. Apply Menger's
theorem. The union avoids the retained prefixes and suffixes
except at the intended ends. On its own family this follows
from disjointness and simplicity. For the other family it follows
from stopping strictly before $y$, or strictly after $x$ in
reverse. Continuations cannot retreat across a full block on
either side. The same construction switches in the opposite
direction.

Call each group of five blocks a box. Switches stay strictly
between the first and fifth blocks of their boxes. Between
consecutive switches keep the portions of the current strands
from the preceding last hits to the next first hits. These occur
in the required order since a backward passage across a block
is impossible. A later retained portion cannot revisit an earlier
switch across a spare block. Thus all splices are disjoint.

Use many pairs of boxes with a long gap between the two boxes
of each pair. In a pair switch to the selected strands of $P$,
follow them through the gap and switch back. This induces a
permutation of the model strands. For $e=0$ take the empty
permutation and do nothing. Choose the switches for each model
independently. Each pair has one vector of permutations, with
at most $(d!)^q$ possibilities. Choose $d!$ pairs with identical
vector by taking enough pairs. Perform just those pairs. In
each model the product is the identity. The original connections
are restored, including those traversed in reverse by the
original paths. In a gap of any selected pair all model edges
sufficiently far from both boxes now lie on $P$. Taking $i,j$
well inside that gap with a full spare block on each side proves
the claim. All requirements on $s$ and the starting length are
constants depending only on $q,\cF,a$.
\end{proof}

\subsection{One reduction for all exteriors}\label{mc:sec:permanentband}

We recall a useful test. For two graphs on the same $b$ boundary
labels, preservation of a fixed minor under every gluing can be
tested on exteriors with $O_{\cF}(b+1)$ private vertices and
edges apart from edges on the labels. In a distinguishing union
take the witness with one edge per adjacency and minimal branch
trees as above. Keep the exterior part of this witness and all
labels. Split the trees at the labels, at junctions and at the
chosen ends, and suppress unmarked exterior-private degree-two
vertices along the resulting chains, retaining one subdivision
if needed to avoid changing edges between labels. The smaller
exterior is a minor fixing the labels and still works on the
positive side. It cannot create the minor on the negative side.
The argument includes isolated branch sets. If deletions of
labels are allowed, also enumerate their masks.

\begin{proof}[Proof of Theorem~\ref{mc:thm:band}]
Choose three successive disjoint windows well inside the band.
On the first and third construct the lists of
Lemma~\ref{mc:lem:options} for $q=1$. If an unchanged small cut is
found we are done. For any true exterior test, some option on
the left retains that test and then some option on the right
retains it in the resulting graph. For the latter application
the left modification is just part of the exterior of the
right window.

For each pair of options take a cut in each modified window.
The part between these cuts has a boundary of at most $2d'+a$
vertices, including $U$. To specify the part, assign components
off the left cut in its window that reach the left end to the
left, with the reverse assignment at the right cut. Include all
other middle material. Edges on the boundary can be assigned
to the exterior. The middle window is wholly inside this part.
List all bounded exterior tests above on this boundary with
all masks on $U$. The number of tests over \emph{all} pairs of
options and all requested minors is bounded by a constant $q_*$
independent of the middle window.

Construct the list for $q_*$ on the middle window. A single
option retains every positive test by Lemma~\ref{mc:lem:options}.
Find one by direct fixed-minor testing~\cite{mc:dp}. Apply
\emph{only this middle option} to the original band. For any
true exterior test the two temporary outer options above give
a positive subgraph. Its middle still works in the actual
exterior by the bounded tests. Restoring the edges of the two
temporary options cannot destroy the model. Conversely all
changes only remove edges. This gives the uniform claim with
$c=d'$.
\end{proof}
\closingpiece{164pt}
\section{Reducing treewidth without reducing the budget}\label{mc:sec:width}

This section uses existing graph-minor results. We give the details
because a dependence exponential in a \emph{variable} wall height in
the preprocessing would defeat the later application. A graph with
boundary $B$ may be glued to arbitrary material at $B$, and a
specified subset of private vertices may be protected. No new
private deletions are forced by the reductions.

\begin{lemma}[Local reduction]\label{mc:lem:wall}
Fix $h$. Let $J$ exclude $K_h$, let $b=|B|$, and let $r\ge 0$.
In deterministic polynomial time one can remove private vertices
for free to produce a subgraph $J'$ with the following properties.
\begin{enumerate}
\item In any exterior, after any mask on $B$ and at most $r$
private deletions among remaining vertices, membership in
$\cC$ agrees before and after the removals. An old solution
may simply drop removed vertices from its list of payments.
\item There is a supplied set $M$ containing $B$, of size
$O(b+1)$, with a supplied decomposition of $J'-M$ of width
$(r+2)^{O(1)}$.
\end{enumerate}
The exponent of the input polynomial is independent of $r$.
\end{lemma}

\subsection{A vertex chosen before the exterior}\label{mc:wallconstruction}

Write $D$ for the boundary of a current induced part.
We will find a private vertex $v$ such that, for every
exterior and mask giving a graph $G$ and every set $X$
of at most $r$ other private vertices,
\begin{equation}\label{mc:eq:restorewall}
             G-X-v\in\cC\quad\Longrightarrow\quad G-X\in\cC .
\end{equation}
The other direction follows by minor closure. We allow a
fixed number of additional vertices with prescribed incidences
to the part and arbitrary survival decisions. We will include
these among the apices.

We obtain a disk drawing in which every cell has at most
three contacts with disjoint paths to the rim. We use the
wall terminology of~\cite{mc:flat,mc:sst} and the idea of
recording flap types by rooted folios from Baste, Sau and
Thilikos~\cite{mc:bst}. Our argument keeps the exceptional
cells of a minor model separate and routes only the forest
connecting their contacts. We prove the local irrelevance
property directly in one drawing, without a general tilt
or irrelevance theorem for flatness pairs.

\paragraph{Walls.}
An elementary wall of odd height $z\ge3$ has columns
$1,\ldots,2z$ and rows $1,\ldots,z$. Keep all horizontal edges
and the edges from $(x,y)$ to $(x,y+1)$ with $x+y$ even, then
prune the two leaves. A wall is a subdivision of this graph.
Its vertical paths, called rails here, alternate between the
columns $2i-1,2i$. The outer cycle is its rim. The bounded
elementary faces are bricks. An internal brick misses the rim.
Removing the rim and pruning leaves gives the next layer,
and iterating gives nested cycles.

\paragraph{Private connectors.}
We will need a private way to join the contacts of an edge,
even when that edge has no internal vertex. Write
$F\preccurlyeq G$ for the minor relation. Obtain $G^+$ by
subdividing any subset of the host edges once and attaching
three new leaves to each original vertex. Form $F^\star$ by
adding three leaves per vertex to $F$, leaving its edges
intact. For every set $S$ of original vertices,
\begin{equation}\label{mc:eq:markedminor}
        F\preccurlyeq G-S
         \quad\Longleftrightarrow\quad
        F^\star\preccurlyeq G^+-S .
\end{equation}
For the forward implication extend each branch tree along
subdivided edges, assigning a midpoint on an edge between
trees to one of its ends. One original vertex of each tree
supplies the leaves, even for an isolated pattern vertex.
Conversely, a branch set for an original vertex of $F^\star$
has at least three distinct neighbors. Off the surviving
originals there is only an independent set of vertices of
degree at most two. Hence each such set contains an original.
Discard the leaf branch sets and restrict the others to their
originals. Suppressing internal midpoints preserves connectivity.
An adjacency through a midpoint has original endpoints in the
corresponding sets, since the set containing the midpoint
must be connected to an original. This also covers stubs
left by $S$. Subdivision alone would not work, as subdividing
$K_2$ creates a $P_3$ minor.

For our use subdivide each edge off the apices once.
The expanded graph is auxiliary. Only an original vertex
will be erased.

\paragraph{Reaching the corner test.}
Work first in the original $K_h$-minor-free part, increasing
$h$ to at least five if necessary. By Demaine, Hajiaghayi
and Kawarabayashi~\cite[Theorems~3.9--3.11]{mc:dhk}, we can
compute a constant-factor width approximation and, at large
width, a grid minor of side linear in the width. A wall lifts
from the grid by connecting at most three ports by a tree in
each branch set.

We follow the arrangement of candidate walls in Kawarabayashi,
Thomas and Wollan~\cite[proofs of Theorems~5.2 and~7.7]{mc:ktw}
up to the four-corner test. We give the wall-path argument in
Section~\ref{mc:wallpaths} and stop before their Lemma~7.6. See Arnon~\cite[Appendix~A]{mc:arnon} for the
distinction concerning the subwall in the original conclusion.
Here are the details of the intermediate outcome we need.

In the natural grid contraction of the starting wall $W$,
let $\delta(u)$ be one plus the distance of the grid image
of $u$ from the nearest side. The mesh distance of~\cite{mc:ktw}
is the smaller of the maximum coordinate difference and
$\delta(u)+\delta(v)-1$. Apply the alternative of
Section~\ref{mc:wallpaths} with $t=h$. The clique outcome is
excluded, so we obtain sets $A_0$ of vertices and $Z$ of wall
vertices, both of size bounded in terms of $h$.
A path in the graph minus $A_0$ with ends on $W$ and interior
off $W$ has ends at distance less than $20h(h-1)$, unless
both ends are within $10h(h-1)-1$ of $Z$.

Place $h(h-1)$ disjoint candidate walls along a common
horizontal strip as in that construction. Reserve at least
$20h(h-1)+3$ grid layers at \emph{each} of the four sides
of the starting grid, between candidates, and between each
candidate and the images of $Z\cup(A_0\cap V(W))$. One may
exclude padded rows of the exceptional points before choosing
the strip, and leave margins at both ends of the strip.
Thus neither term of the mesh distance gives a shortcut.
This costs only a linear factor in the requested height
for fixed $h$.

For each candidate add a cycle through its four corners
in rim order. Include each bridge of $W-A_0$ in the graph
minus $A_0$ meeting the candidate, dropping its attachments
outside the candidate. Here a bridge consists of an off-wall
component with its incident edges, or an extra edge between
wall vertices. A cross consists of two disjoint paths joining
opposite corners. The auxiliary graphs are disjoint by the
distance bound. Crosses in all candidates yield a $K_h$ minor
by the crossed-grid construction of~\cite[Theorem~5.2]{mc:ktw}
and the last step of Section~\ref{mc:wallpaths}. Thus we find
a candidate $V$ without a cross
using the test of Theorem~7.5 there. Write $C$ for its corner
cycle.

Now omit each bridge with an attachment outside $V$, obtaining
a graph $P$ still without a cross. A vertex incident with an
omitted edge lies in a bounded strip along the rim of $V$.
Indeed feet of a bridge inside and outside $V$ are linked
off the wall. The inner foot is far from $Z$ and from all
four sides of the starting grid, so the feet are close in
grid coordinates. Wall edges themselves can leave only at
the rim. Choose a concentric wall $V_0$ beyond this strip,
allowing a few extra layers for the contraction and parity. Each possible exit has a path along $V$ to a
corner avoiding $V_0$. Use only the component of $P$ containing $V$.

\paragraph{The disk and its contacts.}
While a separator of order at most three leaves a component
disjoint from $C$, remove such a component and complete its
neighborhood to a clique. This creates no cross. Two disjoint
paths cannot both use new edges on at most three contacts.
If one uses two, the three contacts are consecutive on it.
In either case route through the removed connected component
between the first and last contacts. At termination no proper
$C$-reduction is possible. Theorem~1.3 of~\cite{mc:ktw}
gives a plane drawing of the torso with $C$ outer. Find
the drawing by adjoining a vertex adjacent to the four corners,
testing planarity and removing this vertex. The four
spokes separate that side of $C$ into sectors. Any further
vertex in a sector would be cut off from the other corners
by its two ends, contrary to termination.

Call the retained vertices ground vertices. Each original
component off them has a clique of at most three contacts in
the torso. Indeed if a later elimination meets one of its
contacts, all its remaining contacts lie in the later separator
by the clique property. Every contact triple bounds an empty
face on its inside, since a vertex strictly inside would be
separated from $C$ by that triple.

Group the components by their contact sets, using a cell
inside each such triangle, along an edge for two contacts
and at a vertex for one. Group a direct ground edge with
the components on its two ends. Use thin disks meeting
only at ground contacts. In the expansion put each midpoint
in the cell of its edge. Put the leaves of a private original
in its cell and those of a ground original together in its
one-contact cell. The corner cycle is auxiliary and will
be outside the cuts. Each private component of a cell meets
all its contacts. Any $j\le3$ ground vertices have $j$
vertex-disjoint paths to $C$ by Menger's theorem and the
stopping condition. The paths lift through the eliminated
components, since two disjoint paths cannot both need a
given component.

\paragraph{Projecting the inner wall.}
Let $L$ be the plane bipartite graph with the ground points
and one center per cell, joined to its contacts. To project the subdivided $V_0$ into
this plane incidence graph, consider the edges carried by
one cell. They contain no cycle. Indeed each cycle of $V_0$
has four disjoint paths to the four corners of $V$. In the
elementary wall the highest and lowest rows of the cycle
each contain a horizontal run since the vertical edges form
a matching. Follow those rows outwards from their extreme
cycle points and then follow the two sides to the respective
upper and lower corners. The buffer separates the turns.
The paths lift under subdivision. A cycle in one cell could
leave it only through at most three contacts.

The nonempty trace in a cell is therefore a tree. Each leaf
is a contact, so two nonempty components would need at least
four contacts. Represent a two-ended path through the cell
center. If the path passes through a third contact, bypass
that contact when no other wall edge uses it. Otherwise move
its junction to the center and use a third arm to the contact
for the outgoing edge. For a three-leaf tree use all three
arms. Different cells meet only at the indicated contacts,
so this is a plane drawing of the same wall up to subdivision.

Internal elementary bricks are faces of the drawn wall.
Each such cycle is chordless and the rest of the wall is
connected to the perimeter off that cycle. Indeed it meets
two rows in intervals, leaving the other rows intact and
the remaining pieces of the two rows connected to the sides.
All off-cycle material lies on one side. Avoid the possible
unbounded brick and the perimeter by taking a rectangle of
constant-fraction height and width. Inside it the closed
brick disks tile the corresponding boxes in the grid order.

Keep an extra surrounding wall cycle outside all subsequent
cuts. An exit to the omitted material cannot occur deep inside.
Its path to a corner avoiding $V_0$ avoids the ground vertices
of the projected cycle and cannot cross at a cell center, since
two disjoint passages need four contacts. If the exit starts
privately in a cell, use the path from its center and choose
the surrounding cycle strictly farther out. This also keeps
the auxiliary corner edges away from all the cuts.

\paragraph{The display inside the disk.}
We summarize what has been obtained. Each cell $F$ has
$d\in\{1,2,3\}$ distinct ground contacts. In the actual graph
off the apices its private vertices have no incidences
outside that cell, and every private component meets all
$d$ contacts. There is at least one such component, using
the midpoint for a ground edge. Every ground vertex in
the working region is a contact, if only through its leaf
cell. Different cells have disjoint private vertices.

For a center strictly inside a buffered wall cycle there
are $d$ paths in $L$ to that cycle, disjoint apart from
the center. Start with its $d$ contacts and their disjoint
paths to the corners of $V$ in the torso. End the paths on
first reaching a corner, so no auxiliary corner edge is
needed. Replace each torso edge by a two-edge walk through
a cell center and simplify. Two paths cannot use the same
center since that would require four contacts. Nor can a
path use the starting cell to reach another of the starting
contacts. Prepend the $d$ incidences of the center and
truncate on first hitting the cycle. We will use this
access property even for a cell with only one used contact.

For a drawn wall cycle $C$ write $\Delta(C)$ for its closed
disk and let
\begin{equation}\label{mc:eq:wallregion}
 V_C=\{\text{grounds in }\Delta(C)\}
       \ \cup\!\!\bigcup_{c_F\in\Delta(C)} V(F),
\end{equation}
where $c_F$ is the center of $F$. We call this set the
support of $C$. It includes even a contact outside the
disk of a cell centered on $C$. The incidence graph on
the disk, including the rim, is connected. Indeed any path
from inside to the rest of the drawing first hits the rim.
As all private components meet their contacts, the support
is connected off the apices. Projecting it to its original
vertices gives a connected set in the original graph:
suppress the intervening midpoints and discard pendant leaves.

\paragraph{Packing before coloring.}
Reserve $|D|+1$ boxes in a square array in the inner wall,
leaving at least six disjoint surrounding wall cycles
in each box around its chosen support. The factor in height
is $O(\sqrt{|D|+1})$. The projections to original vertices
have disjoint closed neighborhoods off the common apices.
Map a ground vertex to its point and a private original
to the center of its cell. Each projected vertex is within
one incidence step of its disk. Adjacent originals are at
distance at most two in $L$, and no omitted bridge has
a foot here. A common neighbor would give a walk of at
most four steps between the images, impossible across
the spare cycles. Hence a support avoids all nonapex labels
and their neighbors. More generally we can pack $j$ such
supports with a factor $O(\sqrt j)$ in height and choose
one before including its additional apices.

\subsection{Routing through a terminal-free annulus}\label{mc:wallrouting}

A linkage is a family of vertex-disjoint paths with distinct
prescribed ends. Two linkages are equivalent if they join
the same pairs. We need the following special case of the
annular routing theorem of Golovach, Stamoulis and
Thilikos~\cite[Theorem~5 and Corollary~1]{mc:gst}.
We include a proof for a wall, following the method of
\cite[Section~4]{mc:gst}, to specify the room required for
drawing the replacement.

\begin{quote}
\textbf{Routing claim.}
For each bound $k_0$ on the number of paths, there is an
effective number $q=q(k_0)$ of tracks. We may then prescribe an
arbitrarily long middle band of consecutive layers of
a wall, with the $q$ vertical tracks widely spaced on
their common top side. Allow sufficiently many spare
layers and columns on either side. The annulus contains
no terminal. Its graph is drawn there, and the two
complementary parts attach only to their respective rims.
An equivalent linkage can be chosen that uses only these
tracks in the middle band, without using any new edges
outside the annulus.
\end{quote}

\step{A width bound for a minimum}
Use the vertex-set formulation of Unique Linkage
\cite[Theorem~1]{mc:kwlink}. Fix $M\ge2$ bounding the
treewidth of a graph with a linkage of size at most $k_0$
for which every equivalent linkage uses every vertex.
This is the hypothesis of that formulation, even if the
paths themselves are not unique.

Given a linkage $J_0$, let $B_0$ be a union of pairwise
disjoint paths or cycles in the annulus. In $J_0\cup B_0$
take an equivalent linkage $J$ minimizing
$|E(J)\setminus E(B_0)|$. In $Q=J\cup B_0$ every equivalent
linkage must use every edge outside $B_0$. Otherwise it
uses a proper subset of those edges, contradicting minimality.
Thus the terminals and ends of all these edges are mandatory.
Other vertices have degree at most two. Suppress chains
of them between mandatory vertices, discarding loose ends,
cycles attached at one vertex and components without mandatory
vertices. Simplify parallel edges. The pairing still exists,
and every linkage for it lifts along paths with disjoint
interiors. Omitting a remaining vertex would omit a mandatory
vertex in $Q$. Thus the reduced width is at most $M$.
Restoring the chains and cycles uses bags of size at most
three attached at their ends, or at a bag of the shortcut
edge. Hence $\tw(Q)\le M$.

Put $b_0=M+2$. As in Lemma~\ref{mc:lem:forest}, $Q$ cannot
contain two families of $b_0$ connected subgraphs, disjoint
within each family, with every member of one meeting every
member of the other. Their pairwise unions would force a bag
of size at least $b_0$.

\step{No deep returns}
Apply the minimum argument with $B_0$ consisting either of
nested cycles in a terminal-free disk or of disjoint rows
across a terminal-free rectangular strip. In the strip the
linkage avoids the two vertical sides. Take the outer cycle
or the top row as level zero. Consider a subpath $P$ with
both ends on level zero and interior strictly inside,
meeting no other border. It cuts off a disk $E$ against
an arc of level zero. In the strip use the top-row interval.

If $P$ reaches level $j+1$, $j\ge1$, an open arc of level
$j$ inside $E$ joins two different components of its
intersection with $P$. Indeed $E$ has interior points
on both sides of level $j$, near the base and near the
deep part of $P$. Level $j$ misses the base and in the
strip has its ends outside $E$. In the cycle case there
are at least two intersection components since $P$ goes
deeper and returns. Thus an intervening arc inside $E$
has the claimed ends.

If this open arc misses the linkage, shortcut $P$ along it.
The discarded subpath uses an edge outside $B_0$, as the
levels are disjoint and the ends belong to different
intersection components. Otherwise follow a blocking
linkage segment through the open arc in both directions
until it leaves the interior of $E$. It has no terminal
there and cannot meet the interior of $P$, which already
uses both linkage incidences. It therefore returns to the
base, reaching level $j$ and cutting off a smaller disk.

No return reaches depth $2b_0$. Otherwise repeat at levels
$2b_0-1,\ldots,b_0+1$ to obtain $b_0$ nested returns
including the first. Trim their ends at the base.
Their pairwise disjoint interiors give subpaths all meeting
levels $1,\ldots,b_0$, contrary to the width bound.
In the strip this also works from any intermediate row,
in either direction.

\step{Clearing a rectangle}
Take $q=4b_0$ vertical tracks in the common top part of the
wall. Enclose the desired rectangle, including those tracks
and a free vertical zigzag on each side, in $2b_0+1$ nested
wall rectangles strictly in the terminal-free annulus.
Allow the corresponding extra rows and columns on all
sides. Use their cycles as $B_0$. A path reaching the
innermost rectangle must enter from and return to the
outer cycle. Between consecutive contacts with that cycle
it makes a forbidden deep return. Thus the rectangle is clear.

Cut the annulus open at the gap between the two free
zigzags and unroll the rest as a strip. The long complementary
arcs of the layers are the rows, ending at their first
contacts with the sides. Minimize again with these rows
as $B_0$. Their ends on the sides are now nonterminal
vertices of degree one in the allowed union. Hence the gap
and sides stay clear. Inside the strip we have only returns
at the two end rows and crossings between them. Returns
have depth less than $2b_0$, and there are fewer than
$b_0$ crossings by the width bound applied to their interiors
and $b_0$ interior rows.

\step{Joining the crossings}
For a desired middle height $s'$ number the rows $0,\ldots,N'$
and take
\[
     a_0=2b_0+2,\qquad N'\ge 2(b_0+1)a_0+s'+4 .
\]
Place the prescribed band within rows
$[(b_0+1)a_0,N'-(b_0+1)a_0]$.
Order the crossings from one side of the gap, nearest first.
Planarity gives the same order at both ends, splitting any
shared end infinitesimally for this order. For crossing $i$
use rows $ia_0$ and $N'-ia_0$. On each row choose the first
point of that crossing \emph{along the row from the chosen
side}. Keep the two tails to those points. They are in the
required order along the crossing, since a visit to the
lower row before the chosen upper point gives a deep return
based on the upper row.

The row segments from the chosen points to the gap miss
all retained tails except at their own ends. An earlier
upper tail, say $j<i$, cannot reach row $ia_0$ and return
to its end on row $ja_0$. The bottom argument is symmetric.
A later crossing is separated from the chosen side by
crossing $i$. The first-point rule excludes a second meeting
with the same crossing, and end returns are too shallow.

Assign the crossings to distinct prescribed tracks in the
gap, farthest first from the chosen side. Extend the two row
segments to the assigned track and join them vertically.
A later pair of segments stops before the earlier tracks,
and its vertical part starts below and stops above the
earlier segments. If a row and a track share a path, use
just the required part of it at the turn. These disjoint
replacements give the claim. The first rectangle surrounds
the gap for the full height used in the second minimum.
The long row arcs run around the rest of the annulus.
Thus the number of tracks was fixed before the width and
height of the rectangle.

\begin{center}
\begin{tikzpicture}[x=.81cm,y=.28cm,line join=round,line cap=round,font=\footnotesize\sffamily]
\fill[ocean!7] (0,0) rectangle (6,10);
\draw[dim!80,dashed] (6,0)--(6,10);
\foreach \x in {1,3,5,7,9,11}{\draw[dim!40,densely dotted] (\x,0)--(\x,10);}
\foreach \x/\y/\X/\col in {7/1/1/ocean,9/2/3/rust,11/3/5/ink}{
\draw[\col,line width=1.35pt] (\x,10)--(\x,10-\y)--(\X,10-\y)--(\X,\y)--(\x,\y)--(\x,0);
\fill[\col] (\x,0) circle(1.55pt) (\x,10) circle(1.55pt);
\node[above,\col] at (\x,10){$\y$};}
\node[ocean,below] at (3,0){Cleared gap};
\node[dim,below] at (9,0){Cut strip};
\end{tikzpicture}
\end{center}

\step{Effectivity}
For completeness we give a way to compute $M$ from $k_0$.
For increasing $j\ge2$, ask whether some graph with such a
mandatory linkage has a $j$ by $j$ grid minor. Minimize its
edge set subject to retaining that linkage and a grid minor.
The mandatory property persists. An edge off the linkage
exists, since a collection of paths has no grid cycle as a
minor. Removing it destroys all such grids. A computable
grid-minor bound~\cite{chekgrid} gives width at most $g(j)$
after removal and at most $g(j)+1$ before. Existence of the
linkage, its pairing, the grid minor, and the absence of any
equivalent linkage missing a vertex are expressible in
$\mathrm{MSO}_2$ for fixed $j,k_0$. Thus the question is
decidable by bounded-treewidth satisfiability
\cite[Theorem~3.32]{mc:seese}. Unique Linkage guarantees a
negative answer eventually. Its grid bound suffices for $M$.

\subsection{Moving a minor model in the incidence drawing}\label{mc:wallmove}

We now explain why it was important to draw the cell centers
and to give every contact access to the rim. Let $H$ range
over the marked patterns $F^\star$. Fix upper bounds $n_0,m_0$
on their orders and sizes and $a$ on the number of apices.
We first work with a particular set $A$ of surviving apices.

\paragraph{The data at a cell.}
Give every center a fixed counterclockwise order of its
$d\le3$ contacts, including a start. Take the graph consisting
of the cell's own edges and the edges from its vertices to
$A$. Keep every apex and every contact as a distinctly labeled
root, in that order. The color consists of $d$ and its rooted
topological minor folio at detail
\[
                    b_* = n_0+5m_0+a+3 .
\]
This folio records which graphs with all these roots, at most
$b_*$ edges and at most $b_*$ nonroots admit a subdivision
fixing the roots. In particular an isolated root of a test
is still reserved. The palette of a brick is the set of
colors of centers on or inside its cycle.

\begin{quote}
\textbf{Local irrelevance claim.}
Suppose a wall $Z$ in $L$ has identical palettes on all
internal bricks. Take two nested layer cycles $C_{\rm out}$
and $C_{\rm in}$ well inside $Z$. No exterior edge off
$A$ may meet a ground strictly inside $C_{\rm out}$.
Every center there has the contact paths to $C_{\rm out}$
proved in Section~\ref{mc:wallconstruction}. With sufficiently
many intervening layers and a sufficiently long common top
side, every model of $H$ in the host can be replaced by a
model avoiding $V_{C_{\rm in}}$. The dimensions are effective
constants depending only on $n_0,m_0,a$.
\end{quote}

Here the host consists of the displayed cells, an exterior
meeting them only at ground vertices, and the apices with
their edges. We may restrict the display to a larger
buffered disk as long as these conditions hold. We prove the
claim in several steps.

\step{Exceptional cells}
Use one branch name per vertex of $H$. Select one witness
edge per adjacency and a minimal tree for each name spanning
the required ends, using a single vertex for an isolated
name. Mark one representative of each name, all witness
ends and all vertices of tree-degree at least three.
Every leaf of a nonsingleton tree is a witness end, so
there are at most $n_0+4m_0$ marks. A model vertex has
degree at most $2m_0+2$. At most $u=a(2m_0+2)$ used edges
are incident with apices.

Assign each nonapex edge to its cell or to the exterior.
Assign an edge from an apex to a private vertex to its
cell. At a ground vertex assign a used apex edge to any
one incident cell if possible, and otherwise to the exterior.
Assign the remaining apex edges to the exterior.
Since every ground in the working disk has a cell,
no exterior obligation touches a ground strictly inside it.

A cell is exceptional if it contains a private mark,
owns a witness edge or owns a used edge incident with
an apex. There are at most $D_*=n_0+5m_0+u$ exceptional
cells. Record separately the assigned model edges, their
ends, any private marks, and all roots of each such cell.
Keep the branch names and distinguish tree edges from
witnesses. Include unused roots as isolated placeholders.

An unmarked private vertex used in this record has degree
two in its branch tree, with both edges assigned here.
Suppress these vertices. The remaining tree edges form a
forest. Suppression cannot create a parallel edge of a tree
or duplicate a witness between different names. Thus the
record has at most $n_0+4m_0+a+3$ vertices and at most
$b_*$ edges, counting witnesses. A cell of the same color
can realize the record by a rooted subdivision. Give each
tree path its name. On each witness path use one edge as
witness and extend the two names up to it. All nonroots of
the realization are private to that cell.

\step{The ordinary forest}
In a nonexceptional cell only tree edges need be routed.
Their private ends have degree two there. Every nonempty
component of this trace uses at least two distinct contacts.
There are at most three contacts, so there is at most one
nonempty component, carrying just one name. Replace it in
$L$ by the star to its \emph{used} contacts alone. Thus if
two portions of one tree meet at a third contact, a star
of degree three is allowed. We require a connected branch
set. No path representation at this center is needed.

Keep the nonapex exterior tree edges, the ground and exterior
nonapex vertices of the model and the ordinary stars.
Reserve the exterior witnesses, the apices and their exterior
edges separately. Pin three kinds of vertices of the ordinary graph.
Retain singletons when necessary.
\begin{enumerate}
\item the marked ground and exterior nonapex vertices,
\item the contacts used by exceptional records,
\item the nonapex ends of exterior model edges incident with apices.
\end{enumerate}
There are at most $P_*=n_0+4m_0+3D_*+u$ distinct pins.
For each name and each connected component take a tree
spanning its pins, pruning unpinned leaves and dropping
components without pins. Every exterior witness end off the
apices is marked. All connections to records and fixed data
are pinned, and every name has a representative. Thus it
suffices to restore the connections of these trees.

Fix their pins and remaining junctions. There are at most
$2P_*$ fixed vertices and at most $2P_*$ maximal paths
between them. In the drawing keep a symbol at every
exceptional center, with an arm for each used contact.
Label that arm by the contact index and its branch name.
The stars meet the forest only at pins. Several arms may
end at one pin. A symbol with no used contacts is isolated.
Its contents are kept in its record.

\step{A band without fixed vertices}
Split the available layers into $2P_*+4D_*+1$ disjoint
bands with spare layers on both sides. At most $2P_*+4D_*$
points are forbidden, counting the fixed vertices,
exceptional centers and all their contacts. Select a band missing them
in its closed region, including the spare layers. Each
exceptional arm is one incidence edge and cannot cross
an intervening layer without an end there. Thus the working
annulus inside the band is free of these arms as well.

Split each fixed forest vertex into a separate terminal
for each incident maximal path, remembering isolated
vertices separately. This gives a linkage of at most
$k_0=2P_*+1$ paths. In the annulus allow the whole plane
incidence graph. Outside it allow just the old linkage
edges. The apices, witnesses and exceptional records are
absent from this routing problem. The two complementary
parts attach only at the respective rims because the exterior
avoids the working disk. All terminals are outside the annulus.
Use Section~\ref{mc:wallrouting}. Restore the terminal copies
to their original vertices. Give each rerouted path the name
of its prescribed pair. No new outside edge was used, and
no internal vertex of an ordinary path has an independent
name obligation.

In the middle strip cut transversally across the rails
between two layers. Each used rail passes straight through
this strip, since the linkage there is confined to disjoint
tracks and has no terminal there. We get at most $q$ crossings in prescribed
slots. Retain the outside drawing. We next realize the
connections on the inside in a rectangle in the cleared
strip, leaving room between it and $C_{\rm in}$.

\step{Indexed contact paths in a small box}
First consider a moved exceptional symbol. We must realize
its record with the same contact indices. Take a brick in
the middle of a reserved wall rectangle. By homogeneity a
center $c$ of the required color lies on or inside the brick.
It has $d\le3$ contacts. Prepare paths for all $d$ indices,
with temporary outlets for unused ones.

Surround the brick by three disjoint wall cycles strictly
inside a larger rectangular rim in the box. Provide $2d$
disjoint vertical tracks crossing the common top side of
these cycles, the rim and several further surrounding layers.
Number the tracks $0,\ldots,2d-1$. On each even track take
as an exit its last vertex on the rim when traveling outwards.

Inside the rim there are $d$ paths from $c$ to these exits,
disjoint except at $c$. To check Menger's condition remove
fewer than $d$ vertices other than $c$. Some arm of the
original fan from $c$ to $C_{\rm out}$ survives to its first
hit of the rim. At least one of the three cycles survives intact,
as does an even track from its exit to the innermost cycle.
The arm and track both meet the intact cycle. This proves
the condition, allowing even deletion of exits. A full fan
uses all $d$ incidences of $c$, one per contact.

Continue the exits outwards on their tracks. As they leave
the rim immediately, planarity gives the cyclic order of
the contacts up to a shift. On a fresh surrounding cycle
advance every occupied track to the next empty one. These
arcs are disjoint, including the wraparound arc. At a track
intersection that is a path, take the needed segment at the
turn. Two such moves advance each arm to the next even track.
At most four moves realize any prescribed cyclic shift.

\begin{center}
\begin{tikzpicture}[x=1.02cm,y=.59cm,line cap=round,font=\small]
\foreach \i in {0,...,5}{\draw[dim!45] (\i,0)--(\i,3);
\node[above] at (\i,3){$\i$};}
\foreach \j in {1,2}{\draw[dim!45] (-.5,\j)--(5.5,\j);}
\foreach \i in {0,2,4}{
\draw[ocean,line width=1.4pt] (\i,0)--(\i,1)--(\i+1,1)--(\i+1,2);}
\foreach \i in {1,3}{
\draw[rust,line width=1.4pt] (\i,2)--(\i+1,2)--(\i+1,3);}
\draw[rust,line width=1.4pt] (5,2)--(5.55,2) (-.55,2)--(0,2)--(0,3);
\foreach \i in {0,2,4}{\fill[ocean] (\i,0) circle(2pt);
\fill[rust] (\i,3) circle(2pt);}
\node[anchor=west,align=left] at (6.05,1.6)
 {Two moves send $0,2,4$ to $2,4,0$.\\
  The ends of the upper move\\join around the same cycle.};
\end{tikzpicture}
\end{center}

\step{Drawing the remaining connections}
Keep the inner forest, the pins and junctions, the exceptional
symbols with their indexed arms and the cut points. Suppress
unmarked degree-two vertices on ordinary paths. This graph
is plane in the cut disk. Apex incidences and the contents of
records are kept separately. Before dummy outlets it has at
most $2P_*+D_*+q$ vertices and at most $2P_*+3D_*+2q$ edges.
Each crossing splits one path. The only boundary vertices are
leaves in their prescribed order.

Map the disk to a rectangle with these leaves in order
on its top side. Reserve all $q$ slots, even unused ones.
Give each vertex a small box and each edge a disjoint narrow
corridor between its boxes. Respect the rotation at each
symbol, placing all its outlets on the top side of its box
in cyclic order. Insert any missing outlets before choosing
their positions. The preceding construction aligns the fan
with these indexed outlets. Ordinary boxes need only contain
a connected set of a single branch name.

For a fixed drawing, use polygonal arcs with positive
clearance between disjoint features. A sufficiently fine
square grid then gives disjoint paths in the corridors.
Use straight ends perpendicular to the boxes and resolve
diagonal contacts of grid squares inside each corridor.
Each horizontal pair in a row of an elementary wall is
connected, adjacent pairs have a horizontal edge and each
pair connects vertically to its counterpart on the next
row. Thus the grid paths and boxes lift to the wall, even
after subdivision. Place the rectangle below the crossing
points, with its top leads following the prescribed tracks
and at least four spare layers above $C_{\rm in}$.

The space needed is effective. The bounds on vertices, edges,
rotations and slots give a finite list of types. Test plane
realizability by enumerating rotation systems with an outer
frame in the given order. For disconnected drawings permit
temporary joins across faces, subdividing an edge at either
end if needed. Each join decreases the component count, and
these edges can be forgotten. For each feasible type search
grid refinements with the $q$ slots at equally spaced rational
positions and room for the local fans. Positive clearance
gives termination. Take a common refinement. Thus $k_0$
determines $q$, then the types determine the width and depth
needed in the middle strip, and finally the routing claim
determines the overall dimensions of a band. A sufficiently
large central reserve supplies the required common top side
in all bands. No choice depends on the size of the host.

\step{Lifting the model}
Splice the leads at the original cut edges. Keep the outside
records. Realize each moved record at the matching center.
A used contact inherits its arm's branch name. Remove the
dummy arms and unused isolated roots of the record. For each
ordinary center in the drawing connect its used contacts
through a private connected subgraph in its cell, giving it
the common name. A lone center can use one private vertex.
Different cells have disjoint private interiors. At a ground
point shared by several arms the drawing has one name.
Conversely an old shared contact may now be represented by
several contacts joined within one connected branch set.

Together with the fixed exterior and apex data, every old
connection within a branch is restored. Each witness is
retained or realized along a recorded path. Every name
survives because it has a representative. Hence these sets
give a minor model, discarding excess edges if necessary.
The spare layers keep every used center and ground more
than one incidence away from $\Delta(C_{\rm in})$, so even
the far contacts in~\eqref{mc:eq:wallregion} are avoided.
This proves the local irrelevance claim.

\subsection{One drawing for all masks and all payments}\label{mc:wallrings}

Fix $a,n_0,m_0$ as above. In the selected box take the
tuple of colors of each cell for every surviving subset of
the apices and every allowed partition of the surviving
boundary apices. Order the classes consistently. Each
inherits the union of its incidences. Edges among apices
are exterior data. Orient the plane once, so that the
contact order at each center has a fixed direction.
For fixed parameters the number of colors has an effective
upper bound $w$.

To reserve the images of isolated test vertices, attach
a leaf with a fresh, distinct root label to each isolate,
including each unrooted one. In the cell graph add one
vertex with each new label and join it to all old vertices.
Retain all old roots. Each vertex is now on a test edge,
so no other edge path can pass through its image. The
added roots are occupied. Drop the auxiliary paths while
retaining the images of the old isolates to recover the
desired subdivision. Conversely any such subdivision
extends by the indicated single edges. These additions
are confined to the oracle call.

Use Grohe et al.~\cite[Theorem~3.1]{mc:gkmw} at detail
$2b_*+a+3$, taking the entry with no further root edges.
The padded test has at most $b_*$ old edges and at most
$b_*+a+3$ new ones and has no isolates. The root count
is bounded in the same parameters. The exponent of the
input polynomial is independent of these parameters.

\paragraph{Descent with odd gaps.}
For an odd target height $z$ put
\[
 H_1=9+9(z-1),\qquad H_j=9+(z-1)(H_{j-1}+8)
                 \quad(2\le j\le w).
\]
In a contiguous $H_j$ block with at most $j$ available colors
use both row and rail indices
\[
            5,5+d,\ldots,5+(z-1)d,\qquad
       d=\begin{cases}9&j=1,\\H_{j-1}+8&j>1.\end{cases}
\]
All gaps are odd. To see the subdivision explicitly, map the
two sites of pair $i$ on row $y$ to the pair on the $i$th selected
rail at the $y$th selected row, in their left-to-right order.
Use the intervening row segments and zigzags. The first and
last vertical steps in a run use the same side since $d$ is
odd. Consecutive runs alternate sides. Hence the horizontal
and vertical paths have disjoint interiors, after trimming
the corner tails. An even step would lose this alternation.

Read the sets of colors on or inside the internal bricks
in the original incidence drawing. If they agree, stop.
Otherwise take a brick missing a color of another brick.
For $j>1$ put a contiguous $H_{j-1}$ block strictly inside
this brick. Start four rail indices in and at the first
odd row at least four rows in. The eight spare steps
suffice even after adjusting the row parity. All descendant
palettes are subsets of the deficient one. Every brick
uses a cell, so at one color the palettes must agree.
We follow one child at each step, never recoloring or
cutting the drawing in this descent. The required height is
$H_w=O_w((z+1)^w)$.

\paragraph{Choosing the vertex}
Reserve $r+2$ disjoint thick rings in this homogeneous
wall, from the center out. Each contains all the bands
needed for the local irrelevance claim. Leave unused
layers between successive rings and a central rectangle
wider than the common top side needed by the routing
argument. All rings lie strictly among internal bricks.
Each ring and its buffers take a fixed number of layers,
so an odd height $z=O_{a,\cF}(r+1)$ suffices.

For each ring take $U_i=V_{C_{\rm in}}$ and take $T_i$
to be the support of a perimeter at least eight layers
\emph{outside} its working cycle $C_{\rm out}$. Leave at
least four layers between that perimeter and the next
inner cycle. A contact of a rim cell lies at most one
incidence beyond the rim, so
\[
              U_i\subseteq T_i\subseteq U_{i+1}
                     \quad (1\le i< r+2).
\]
Also $U_{r+2}\subseteq T_{r+2}$. Choose a ground vertex
$v$ on the wall in the common core. It is an original
private vertex. This completes the algorithmic choice.
None of the models, fans or reroutings in the local
irrelevance argument need be found.

\paragraph{Restoration}
Fix the exterior, boundary decisions and any permitted
identifications, applying them to the original labels
before expanding $G$. A nonapex label merged into an apex
adds no incidence in the chosen region since it has no
neighbor there. The surviving apices select one coordinate
of the tuples, even with arbitrary edges among them.

For a payment $X$ in~\eqref{mc:eq:restorewall} let
$S=X\cup\{v\}$. Since $|S|\le r+1$, some ring
$T_i\setminus U_i$ misses $S$. Set $S_o=S\setminus T_i$.
Then $S_o\subseteq X$ and $S\subseteq S_o\cup U_i$.
In $G^+-S_o$ keep as display the full cells centered
on or inside the perimeter of $T_i$, with their contacts.
Treat all other material off the remaining apices as
exterior. No vertex of $T_i$ has been deleted. Any cell
incident to a ground strictly inside $C_{\rm out}$ is
retained, by the outer buffer. The consecutive subwall
there is intact and its internal bricks have the common
palette for the surviving coordinate. The contact paths
stop at their first hit of $C_{\rm out}$. Thus we need
nothing from the damaged part of the larger wall.

For any $F\in\cF$ the local irrelevance claim now gives
the middle implication in
\[
 \begin{aligned}
  F\preccurlyeq G-X
   &\ \Longrightarrow\ F^\star\preccurlyeq G^+-S_o\\
   &\ \Longrightarrow\ F^\star\preccurlyeq G^+-(S_o\cup U_i)\\
   &\ \Longrightarrow\ F^\star\preccurlyeq G^+-S
       \ \Longrightarrow\ F\preccurlyeq G-S .
 \end{aligned}
\]
The first and last steps use~\eqref{mc:eq:markedminor}.
This proves~\eqref{mc:eq:restorewall} by contraposition.
Only the choice of ring depends on the test.

\paragraph{Width and time.}
In a part with boundary $D$, compare the width returned
by the approximation to
\[
                       P(r)\sqrt{|D|+1}.
\]
A sufficiently large fixed polynomial $P$ absorbs the
approximation factor, the corner construction, all
buffers and the height $H_w$. Above this threshold the
construction finds $v$ and erases it for free. The grid
and wall routines have fixed polynomial degree. We may
enumerate all separators of order at most three. The
folio calls have fixed polynomial degree too. The palette
descent follows one child per level. The number of additional
apices affects the constants and the required height.
If this height is too large for the part the approximation
already meets the threshold.

\paragraph{Accounting for separators.}
Here is the recursion estimate used twice below. At a node with
$m$ marks, divide into two sides balanced on the marks using a
separator of size $z\le L\sqrt{m+1}$. Make the separator marks
of both children and distribute all other marks according to
side. A centroid bag followed by grouping the components gives
balance $2/3$ before copying the separator. Thus
\[
 m+z\le m_1+m_2\le m+2z,\qquad m_i\le 2m/3+z .
\]
If splitting stops at $m\le T$ with $T\ge C L^2$ for sufficiently
large $C$, the total size of separators is $O(Lm_{\rm root}/\sqrt T)$.
Indeed at every split the child counts are at most $5m/6$.
The ratio of the sum of leaf counts to the root count is at most
the maximum over paths of the product of $1+2L\sqrt{m+1}/m$
over split nodes. The logarithm of this product is $O(L/\sqrt T)$
by summing backwards. Telescope the lower bound on $m_1+m_2$.
If the bound on $z$ has an additional $\log(m+2)$ factor, the
same proof gives $O(Lm_{\rm root}\log(T+2)/\sqrt T)$ for
sufficiently large $T$ with $L\log(T+2)/\sqrt T$ small.

\begin{proof}[Proof of Lemma~\ref{mc:lem:wall}]
Start with marks $B$. At each node try the decomposition described
above. If too wide, perform the safe removal and restart at the
root. Otherwise, while the number of marks exceeds $C(P(r)+1)^2$,
use a centroid bag to split, taking the marks as boundary.
The two children overlap only on their separator. Thus material
outside either child is a permissible exterior. If no removal
occurs, the separator estimate gives total size $O(b+1)$.
Take the union of all separators with $B$ as $M$. Each final
private component lies in a leaf of width $(r+2)^{O(1)}$.
There are at most $|V(J)|$ restarts. Cap the computational
parameter $r$ at the input order whenever necessary. All
reductions preserve the claimed tests under composition.
\end{proof}

\paragraph{Turning the modulator into small interfaces.}
We will use this elementary consequence. Let $t$ be the bag
size off $M$. One can partition those private vertices into
$O(t(|M|+1))$ parts together with $O(t(|M|+1))$ additional public
vertices. Each part has at most $2t+O_h(1)$ neighbors in the
enlarged public set and there are no edges between parts.
To see this, fix $c$ bounding the edges per vertex in all
$K_h$-minor-free graphs. Project each connected set seeing
$2c+1$ vertices of $M$ to the given decomposition. At most
$|M|$ such subtrees are disjoint, since contraction would
otherwise violate the density bound. Greedily take a subtree
with deepest top, record its top and remove all subtrees hit,
as in Section~\ref{hw:sec:select}. Later selected subtrees
are disjoint from the first one, since any intersection
would force the later subtree through its top. Test each potential
top by retaining vertices whose entire trace is in the
descendant subtree and avoids recorded nodes, then inspecting
the connected components. Add the recorded bags and their
lowest common ancestor closure to the public set. The
remaining tree regions have at most two neighboring chosen
nodes, so each remaining graph component has at most $2t$
contacts there. Group components by identical neighborhoods on the entire
enlarged public set. There are only linearly many different
neighborhoods on a set $D$ in a fixed-minor-free graph. Indeed
if some component sees a missing pair on $D$, contract it into
one endpoint, creating at least one edge. This can happen at most
$c|D|$ times. All other neighborhoods are cliques in the resulting
bounded-degeneracy graph, which has $O_h(|D|+1)$ cliques by
counting at their first vertex in a degeneracy ordering. A
part can be disconnected. Adding its contacts to all its bags
keeps the bag size $O_h(t+1)$.

\closingpiece{175pt}
\subsection{Wall paths and the four-corner test}\label{mc:wallpaths}

In Section~\ref{mc:wallconstruction} a path leaving the wall
and returning far away could join two candidate walls.
We prove the alternative needed to prevent this. The argument
follows the augmentation and crossed grids of Kawarabayashi,
Thomas and Wollan~\cite[Sections~2--4 and Lemma~7.4]{mc:ktw}.
We need an ordinary clique minor. When we pass to a smaller
grid we estimate distances only between the selected endpoints,
avoiding the all-pairs estimate in~\cite[proof of Lemma~4.5,
equation~(2)]{mc:ktw}.

\noindent\textbf{Wall-path alternative.} Let $t\ge5$, $d=t(t-1)$
and $m=12288d^{12}$. Given a subdivided wall $W$ of height
$N>20d$ in $G$, in deterministic time polynomial in $|G|+t$
one can find a $K_t$ minor or two sets
\[
 A\subseteq V(G),\quad Z\subseteq V(W),\qquad
 |A|\le m-1,\quad |Z|\le 3m-3
\]
such that every wall path of $G-A$ spanning mesh distance at
least $20d$ has both ends within distance $10d-1$ of $Z$.
A wall path has distinct ends on $W$ and interior off $W$.

\begin{proof}
Contract horizontal pairs on each row to obtain the natural
$N\times N$ grid. At a pruned end use the remaining vertex of
the pair. Assign the internal vertices of each subdivided edge
to one end before contracting. The preimage of each grid point
is a connected set, called its fiber. Write $\delta(u)$ for the
depth of the image of $u$ and set
\[
  \rho(u,v)=\min\{\|f(u)-f(v)\|_\infty,\ \delta(u)+\delta(v)-1\},
\]
where $f$ is the grid map. We use the triangle inequality for
this distance. Indeed one may move one unit in either or both
coordinates at cost one, or go through an extra vertex joined
to each grid point $x$ at cost $\delta(x)-1/2$. The shortest
distances are exactly those displayed.

\step{Disjoint paths or exceptions}
Adapt the augmentation of~\cite[Lemma~2.1]{mc:ktw} with
$\ell=10d$. Keep $a$
disjoint wall paths $P_i=x_i\ldots y_i$ with $\rho(x_i,y_i)\ge\ell$ and
all $x_i$ pairwise at distance at least $\ell$. Attach auxiliary paths to
$b\le a$ different $P_i$, one apiece, from a vertex $v_i$ of $P_i$ to
another wall point $w_i$. They are mutually disjoint, have interiors off
the wall and avoid all maintained paths except at the attachments. The
$w_i$ are at distance at least $\ell$ from one another and all $x_j,y_j$.
Begin with no paths. Put
\[
 A=\{v_i\},\qquad Z=\{x_i,y_i:1\le i\le a\}\cup\{w_i\}.
\]
For $a<m$ seek a wall path in $G-A$ of span at least $\ell$ with first end
$x$ at distance at least $\ell$ from all of $Z$. Test edges and all pairs
of wall neighbors of each component off the wall. If none exists, both ends of every path of span at least
$\ell$ are within $\ell-1$ of $Z$, since either end could
serve as $x$. Otherwise follow the path from $x$ up to its
first hit on the maintained paths or their auxiliaries.

\emph{No hit or first hit on an auxiliary path.} Add the whole path in
the first case. In the second case continue to $w_i$ along that auxiliary
path. This gives a fresh wall path anchored at $x$.

\emph{First hit on a path $P_i$ with an attachment.} The hit differs
from $v_i$. Follow the two disjoint outer portions of $P_i$ from the hit
and $v_i$ towards opposite ends. Attach the search prefix and the
auxiliary path respectively. Replace $P_i$ by these two paths anchored at
$x,w_i$. The anchors are far from all old endpoints and each other by
construction. If the hit or the attachment is an endpoint, its outer
portion may be trivial.

\emph{First hit on an unattached $P_i$.} Install the prefix as its
auxiliary path.

Discard all auxiliaries whenever $a$ increases. Otherwise $b$ increases.
The process takes $O(m^2)$ iterations. At $a=m$ set $k_0=32d^6$, so
$m=12k_0^2$. We will obtain $k_0$ well-separated chords.

Greedily select a maximal subfamily of the $m$ paths with all endpoints
mutually at distance at least $2d$. If it has at least $k_0$ members, take
$k_0$ of them, contract the grid fibers and turn the paths into chords.
Otherwise every path, including a selected one, has an end within distance
strictly less than $2d$ of a selected end. Each such ball contains at most
one $x_i$. Some center $z$ therefore has at least
\[
       \frac{m-2(k_0-1)}{2(k_0-1)}\ \ge\ 4k_0
\]
of the other ends $y_i$ within that distance. Keep the associated paths.
The alternative with $k_0$ separated chords already in hand can skip the
crop.

\step{Retain whole fibers on the surviving lines} Write $s=\delta(z)$ and $w=\max(0,2d-s)$. The \emph{strict} ball
$\rho(\cdot,z)<2d$ is the union of the outer strip of depth $w$ and the
clipped square of coordinate radius $2d-1$ about $z$. Its preimage in $W$
is connected. Indeed the square meets the strip whenever it is nonempty,
and adjacent grid points have adjacent connected fibers. In each axis
remove the end strips of width $w$ and the interval within $2d-1$ of the
corresponding coordinate of $z$. Use the remaining lines clipped at the
first and last remaining perpendicular lines, retaining whole fibers along
them. This mesh misses the ball.

For each retained path $\rho(x_i,z)\ge 10d-(2d-1)=8d+1$.
This puts $x_i$ in the mesh. Indeed one
coordinate misses the local interval. If $s>2d$ the extreme lines on all
four sides survive. Otherwise $\delta(x_i)\ge8d+2-s=w+6d+2$. Since at most
$w+4d-1$ consecutive lines disappear from either end, both coordinates are
within the clipped range.

\step{Check both terms of the distance} Contract
the fibers. Along each retained line contract each skipped run to the
preceding retained index. This gives a rectangular grid. Each anchor on
just one retained line moves with its skipped run. On each axis the new coordinate is the rank of the last
retained line at or before the old coordinate. Removing the end
strips translates both coordinates by the same amount. The additional skipped interval has length
at most $4d-1$, so the maximum coordinate difference falls by at most $4d-1$.
Depth can fall by $w+4d-1$, since it also counts the end
strip. To control the shortcut through the outer face we
distinguish two cases.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item For $s>2d$ the sum of depths minus one falls by at most $8d-2$.
\item For $s\le2d$ each new depth is at least $(w+6d+2)-(w+4d-1)=2d+3$.
\end{itemize}
Thus the old separation $10d$ gives new separation at least $2d$ for every
pair of retained $x_i$.

\step{Pair the clustered ends} Take a spanning
tree of the ball preimage in the subcubic wall, rooted at a leaf.
Repeatedly take a deepest vertex with at least two remaining
ends $y_i$ in its subtree. There are at most three, since
each of its at most two child subtrees has at most one and the
vertex itself can be an end. Connect
two there and discard the subtree. At most one end remains at termination.
Starting with at least $4k_0$ ends, this yields at least $k_0$
disjoint pairs. Each join and its two original
paths give one chord after contraction. Their interiors avoid the retained
mesh, and the new ends are all distinct by the distance bound.

\step{Separated chords} Discard at most one
chord with an endpoint of depth at most $d$. Two such endpoints would
violate the $2d$ distance condition. One of the four sets of coordinate
minima or maxima over the remaining chords has at least $4d^3$ distinct
values. Otherwise the endpoints occupy at most $(8d^3-2)^2<2(k_0-1)$ grid
points. Reflect and interchange axes so the chosen set comprises
horizontal minima. Take $4d^3$ chords with distinct minima. Write the ends
as $(x,y),(u,v)$ with $x\le u$.

\step{Make room for $d-1$ crosses} If $d-1$
closed intervals $[x-2,u+2]$ are disjoint, keep their chords. Otherwise
repeatedly choose the smallest remaining right endpoint and remove the
intervals it meets. This uses at most $d-2$ points since each pivot
interval misses the preceding ones. At least $4d^3/(d-2)$ intervals share
one point $z$. Put $w=z-2$. Then $u\ge w$ and $x\le w+4$. Discard the at
most eight starts with $x>w-4$. There remain more than $4d^2-8$, enough
for $d-1$ blocks of $d$ starts in increasing order of $x$, skipping four
starts between blocks.

The retained starts are all in columns at most $w-4$, while
their other ends are in columns at least $w$. Traverse a
serpentine spanning path of the subgrid of columns $\ge w$.
Read the right ends of the chosen chords in this order, coloring
each by the block of its left end. Scan up to the first repeated unfinished color. Join its two
occurrences along the intervening subpath, consume this prefix and ignore
this color henceforth. Each other unfinished color loses at most one
occurrence. With $j$ unfinished colors, each still has at least $j+1$
occurrences. Thus every color finishes. These disjoint joins, with the two
chords of each pair, give disjoint paths with ends in the left grid and
interiors outside it. Contract to new chords in the left grid. Their
horizontal intervals are separated by the skipped columns. The left ends
retain their vertical margins and pairwise maximum coordinate separation
at least $2d$.

\step{Build a row of crossed boxes} In either
case the $d-1$ boxes over columns $[x-1,u+1]$ have a spare gap column
between successive boxes and on both outer sides. Put the top and bottom
sides at rows $d/2+1$ and $R-d/2$ for grid height $R$. Both chord ends are
strictly between these rows.

For $u-x\ge2$ go from the top left along the top to column $x$, down to
the chord, across it, down column $u$ and along the bottom to the bottom
right. From the top right go along the top to column $x+1$, straight down
and along the bottom to the bottom left. For $u-x\le1$ reflect just this
box vertically if needed so $v-y\ge2d$. Use the same chord path. The other
path follows the right edge to row $y+1$, crosses that row and follows the
left edge down. These paths are disjoint even if $x=u$.

\begin{center}
\begin{tikzpicture}[x=13pt,y=7.7pt,
  frame/.style={draw=mist,line width=.65pt},
  first/.style={draw=ocean,line width=1.45pt,line join=round},
  second/.style={draw=rust,line width=1.45pt,line join=round},
  chord/.style={first,dash pattern=on 3.3pt off 1.4pt,
      preaction={draw=white,line width=4pt,solid}},
  every node/.style={font=\small}]
\foreach \X/\U/\W/\captext in {0/6/7/{u-x\ge2},11/2/3/{u=x+1},20/1/2/{u=x}}{
 \begin{scope}[shift={(\X,0)}]
  \draw[frame] (0,0) rectangle (\W,6);
  \ifnum\U=6
    \draw[second] (\W,6)--(2,6)--(2,0)--(0,0);
  \else
    \draw[second] (\W,6)--(\W,3.7)--(0,3.7)--(0,0);
  \fi
  \draw[first] (0,6)--(1,6)--(1,4.7);
  \draw[first] (\U,1.3)--(\U,0)--(\W,0);
  \draw[chord] (1,4.7)--(\U,1.3);
  \fill[ocean] (1,4.7) circle (2pt) (\U,1.3) circle (2pt);
  \fill[ink] (0,0) circle (1.7pt) (0,6) circle (1.7pt)
             (\W,0) circle (1.7pt) (\W,6) circle (1.7pt);
  \node[below] at ({\W/2},-.22) {$\captext$};
 \end{scope}
}
\end{tikzpicture}
\par\small The dashed chord passes over the other path.
Its only vertices are the two marked ends.
\end{center}

Keep the $d/2$ rows above the boxes and the $d/2$ rows
below, contracting each horizontally to the $d$ gap tracks. Run one vertical track in each gap and split it at a
middle edge. Attach adjacent top corners to the upper half along the top
side rows outside the boxes, and do the same below. The two cross paths
inside each box now supply both diagonals of a middle square. This gives
the $d\times d$ grid with both diagonals in all squares between the two
middle rows.

\step{Read the clique} Inductively find $K_t$
with a top contact in every branch set. For $t=2$ take the
two top vertices. For the induction put
$e=(t-1)(t-2)$ and $B=(t-1)^2$. Use the reflected $K_{t-1}$ construction
on columns $1,\ldots,e$ and rows $t,\ldots,B$. This subgrid has height $B-t+1=e$ and its two middle
rows coincide with the two crossed rows, since $t-1+e/2=d/2$. Order the bottom contacts $x_1>\cdots>x_{t-1}$. Extend
contact $i$ down to row $B+i$, right to column $e+2i-1$, up to row
$d/2+1$, diagonally to column $e+2i$ in row $d/2$, then up to the top. The
descending order keeps these extensions disjoint. In the new columns join
the opposite diagonals by the intervening diagonals as one zigzag. Extend
its first upper vertex to the top. A middle-row edge joins this new branch
to each old branch. This completes the construction. All searches,
contractions and lifts of the branch sets are polynomial.
\end{proof}
\clearpage
\section{Counting responses in a prescribed order}\label{mc:sec:order}

A response consists of a boundary mask, an actual set of private
payments and the graph left after applying both. We drop responses
that already contain a forbidden minor. For two survivors with
the same mask we need only equality of their membership tests
after any gluing along the remaining boundary. We call this
equivalence. In this section the payment set is \emph{not} part
of the code. Among equal codes keep one least-cost witness.

The next observation avoids a factorial charge when the labels
can be read along a few curves. All codes can depend on the
fixed input. There is no requirement that equivalent graphs be
given identical codes.

\begin{lemma}[Ordered labels]\label{mc:lem:ordered}
Suppose the surviving graph has $b$ prescribed boundary labels,
including the missing labels as isolated placeholders. Give the
label set a fixed partition into $p$ ordered lists, allowing
singletons. Add edges between consecutive labels in each list.
Suppose this augmented graph excludes a fixed clique for every
response under consideration. In deterministic polynomial time
one can give each actual response a code of length
\[
                 O(b+1+p\log(b+2))
\]
such that equal codes imply equivalence with the same mask.
It suffices to permit the added edges to be represented by paths
with a total of $O(b+1)$ extra vertices, disjoint from the
survivor except at their designated labels. The paths in this
version are internally disjoint.
\end{lemma}

\begin{proof}
Keep the added edges separate throughout. On the actual graph,
with isolated missing labels, use the zero-budget version of
Lemma~\ref{mc:lem:wall} and the division following it. For this use
a missing label could instead be marked protected and isolated
and omitted from all tests by imposing its absent mask.
The graph still has the same tests on the live labels. There are
$O(b+1)$ public vertices and $O(b+1)$ groups of private components.
Each group has a bounded set of contacts and each of its components
sees exactly that set. Save the public graph. For each group save
one additional vertex adjacent to those contacts. Decorate this
star by an order of its incidences and the constant table of tests
of the actual group in this order. The table uses the small
exteriors of Section~\ref{mc:sec:permanentband}. For an empty contact
set the extra vertex is isolated. Membership equivalence suffices
for the decoration, since the groups can be replaced one at a time.

Including the marked order edges, the undecorated graph so
obtained is a minor of the augmented graph. For each group
contract just one component to its star center, dropping the
others. Suppress the permitted subdivisions of order edges.
Keep separate flags for actual and order edges when they coincide.
No assertion that a graph realizing the table is a minor is needed.

Here are coding details for an unlabelled graph of order $m$
excluding a fixed clique. It has $O(m)$ edges. Recursively take
a balanced separator of order $O(\sqrt m)$, copy it into both
children and record the matching of the copies by their indices
in the decoded children. This takes $O(\sqrt m\log(m+2))$
bits including the sizes and the tree syntax. Take induced
children. On decoding, identify the copies and discard duplicate
edges. For bounded $m$ use a direct code. Such separators can
be found by the width approximation of Section~\ref{mc:sec:width}
and the grid bound, since a grid uses quadratically many vertices.
The total is $O(m)$ bits. Indeed the leaf orders sum to $O(m)$
by the separator estimate, and the charge per vertex at an
ancestor of order $u$ is $O(\log(u+2)/\sqrt u)$. The sum along
a path is bounded by geometric decrease down to a fixed threshold.
The decoding supplies an order of all vertices and edges.
Finite colors and orientations cost $O(m)$ more bits.

Use this code with colors distinguishing public vertices,
labels, absent placeholders and table vertices. Star decorations
have bounded size. Mark the oriented order edges and specify the
first label of each list using $O(p\log(b+2))$ bits. This recovers
all label names. Equality of codes now suffices by the gluing
test argument.
\end{proof}

\paragraph{Use in a computation.}
The code can be computed from the actual survivor of a witness
in the current subgraph. Replacing subanswers with equal-code
witnesses preserves all subsequent tests. One can therefore
perform a join by taking pairs of entries, checking the masks,
bringing together the original witnesses and encoding their
union anew. This avoids the cost of deciding equivalence at a
large boundary and avoids an assumption that a particular
small representative still admits the given drawing.

\paragraph{A useful convention on the order.}
When a small number of additional unstructured labels is present,
use a singleton for each. For a piece in a disk, consecutive
vertices on a simple incidence path can be joined through its
faces. Disjoint such paths or boundary arcs can be used when the
joining curves avoid one another and the drawing. Omitting a
label from this \emph{graph} never requires omitting its place
in the order. For a missing label the order edges can be drawn
through its old position. These observations concern the
augmentation used in counting only.
\section{Two selection tools}\label{mc:sec:select}
Here $s$ is any positive integer and $2\le r\le 2s$.
We use $s=k+1$ in list construction and $s=p+1$ in
prescribed-list verification. A guard requires the simultaneous
presence of at most $d$ specified names, for a fixed $d$.

\begin{lemma}[Few missing names]\label{mc:lem:lopsided}
On a universe of any size polynomial in the input length $N$,
let $Y$ be unknown with at most $s$ missing names. Suppose a
polynomial-time check accepts all subsets of $Y$. In time
\[
                  2^{O_d((1+s/r)\log(2r))}N^{O(1)}
\]
one can produce cases, each with a set of eligible guards. In
each case there is a distribution on passing samples under
which every eligible guard occurs with probability at least
$r^{-O_d(1)}$. Some case makes every guard true on $Y$ eligible.
The number of cases is bounded by the exponential factor alone.
\end{lemma}

\begin{proof}
Put $\ell=\lceil s/r\rceil$ and $p=d\ell$. Use a distribution on
samples such that for any $p$ positive and $s$ negative specifications
on disjoint names, the probability of satisfying them all is
at least $D^{-1}$, with $D=(C_d r)^{C_d\ell}$.
First hash to $O_d(s^2)$ places with probability at least $1/2$
of being injective on the specified names. Pairwise independent
hashing with polynomial support suffices. For example use
affine maps over a binary field of size a power of two above
both universe sizes followed by truncation to a power of two
at least $2(p+s)^2$. In the small universe take a uniform
member of the lopsided universal family of
Gabizon, Lokshtanov and Pilipczuk~\cite[Theorem 13]{mc:glp}.
Its size and construction time are at most
\[
       s^{O_d(1)}\,((p+s)/p)^{2p}\,2^{O(p)}
                  \le D/2
\]
after increasing $C_d$. Smaller specifications can be padded
there. Pull the sample back by the hash. Giving equal probabilities
to seeds, with repetition, permits explicit finite lists and
the promised input polynomial.

Discard samples that fail the check. While some guard has
conditional frequency in $(0,\rho]$ with
$\rho=(2C_d r)^{-2C_d}$, split by its occurrence. Follow truth
on $Y$. With $i$ positive replies all samples inside $Y$
containing the union of the $i$ guards remain. At $i\le\ell$
these samples have initial mass at least $D^{-1}$, whereas
$\rho^\ell<D^{-1}$. So fewer than $\ell$ positive replies
are possible. At every step all true guards still have
positive frequency. At a leaf take the positive-frequency
guards. To bound the number of cases without an input
polynomial in the exponent, prune children of initial mass
below $D^{-1}$. This preserves the path just proved. At most
$D$ final leaves remain, and the depth is polynomial in the
number of guards.
\end{proof}

A sum of nonnegative costs activated by eligible guards is
at most $1/\rho$ times the corresponding upper bound on a
passing sample. Assign one witnessing guard to each event
and average. In particular this bounds the size of unions,
without any promise that all eligible guards hold jointly.

\paragraph{One sample computation through many stages.}
On the fixed universe $A$ with $|A|\le s$ we can use a single
computation of this kind at any fixed large $r_0$, with
$\rho$ now constant, through adaptively chosen checks. The
hidden set $Y\subseteq A$ must remain the same. Each new check
must pass on all subsets of $Y$ along the desired path.
Whenever a check removes samples, split low-frequency guards
again before using the current distribution. Earlier negative
answers are respected and the same mass proof works for
the entire path. Other enumerations may intervene. If the
product of their arities along any path is at most $L$, give
their children equal shares of probability independently of
the current sample. Every retained terminal path has mass at
least $1/(DL)$ in the joint experiment, so there are at most
$DL$ such paths. The same bound holds on any frontier before
the next pruning. This also charges failed trials if pruned
children are tested at their parent. Checks and unary steps
only introduce a polynomial cost for polynomial path length.

\begin{lemma}[Sparse support of linear forms]\label{mc:lem:linear}
For $m$ common rational variables and any polynomial list of
linear forms with polynomial bit size, let $K\ge1$ bound the
number simultaneously nonzero at a point of interest.
For $1\le j\le K$ we can cover every such support by lists
of $O(K(m+j)/j)$ row indices each, with both number and
construction time, apart from a polynomial for the latter,
bounded by
\[
             2^{O(j\log(2K(m+j)/j^2))}.
\]
\end{lemma}

\begin{proof}
We give the linear version of the construction of
Lemma~\ref{S:lem:basis} with the two dimensions kept separate. Give index $i$ a distinct Vandermonde
column $v_i$ of height $K$. At level $u$ consider coefficient
vectors of the expressions
\[
           \Bigl(\bigwedge_{i\in S}v_i\Bigr)
                    \otimes \prod_{i\in S}L_i,\qquad |S|=u,
\]
where $L_i$ is form $i$. Use a greedy basis in order of
increasing $\sum_{i\in S}2^i$. The retained sets are
downward closed. Indeed a dependence on earlier sets propagates
on extension by wedging and multiplying by the additional
factors. Overlaps vanish and disjoint earlier sets stay earlier.
At a point with support $S$ of size at most $K$, just its row
evaluates nonzero at level $|S|$. Consequently every subset
of $S$ is retained. Construct only levels up to $j$ by
extending retained sets one index at a time. The dimensions
are at most $\binom Ku\binom{m+u}u$. Explicit exact elimination
has polynomial complexity in the input and these dimensions
by minor bounds on intermediate bit sizes.

Include all retained sets of size less than $j$ as lists.
The level-$j$ family has size at most $D^j$ where
$D=C K(m+j)/j^2$. Use the elementary container argument
of~\cite[Lemma 3.1]{containers}. Start with uniform weights on this
level. Split on the occurrence of any index of current
frequency in $(0,1/(2D)]$. Follow truth on a support of size
at least $j$. Any $j$-subset of the support containing the
positively required indices is still present, so $j$ positive
replies are impossible. Every support index remains possible.
At a leaf the union has size at most $2Dj$ by averaging.
There are at most $D^j$ such leaves.
\end{proof}

\paragraph{Why the two parameters are separate.}
In Lemma~\ref{mc:lem:linear} the dimension can greatly exceed the
budget. Replacing $K$ by the dimension in both factors would
make the number of cases too large. In Lemma~\ref{mc:lem:lopsided}
only the missing names count. A bound using the whole universe
in the frequency estimate would erase the saving from separators.
\section{A protected graph with few eligible vertices}
\label{mc:sec:protected}

There are two reasons to protect a vertex. In a test on a
prescribed list it is forbidden to delete any other vertex.
In the search for a shorter list we can temporarily impose
the same restriction, provided some optimum already lies on
the old list. We will use the following reduction for both
purposes.

\paragraph{A density bound.}
Choose $q\ge 3$ so that $\cC$ excludes $K_q$. Put $c=3^{q-2}$.
Every $K_q$-minor-free graph on $u$ vertices has at most $cu$
edges. For completeness, induct on $q$, starting at $q=2$.
In a smallest counterexample the ends of every edge have
at least $c$ common neighbors, since otherwise contraction
loses at most $c$ edges. A nonempty neighborhood has minimum
degree at least $c$, so its number of edges exceeds the bound
for $q-1$. A clique minor there together with the center
gives the contradiction.

Two consequences will be useful. For any vertex set $B$, the
components off $B$ have $O_q(|B|+1)$ distinct neighborhoods
on $B$, by the contraction argument at the end of
Section~\ref{mc:sec:width}. Also, if $j$ disjoint connected
sets outside $B$ each have more than $2c$ neighbors in $B$,
then the sum $e$ of these neighborhood sizes satisfies
\begin{equation}\label{mc:eq:density}
      2cj<e\le c(j+|B|),\qquad
      j<|B|,\qquad e\le 2c|B|
\end{equation}
when $j>0$. Contract the sets separately and retain the
incidences with $B$.

\closingpiece{188pt}

\begin{lemma}[Protected remainder]\label{mc:lem:protected}
Let $H\in\cC$, let $L\subseteq V(H)$, and give a set $W$
of at most $s$ further vertices with their actual incidences.
Suppose we have a distribution on $S\subseteq W$ such that
\[
    (H-L)+S\in\cC,\qquad
    \Pr[v\in S]\ge\rho>0\quad(v\in W)
\]
for fixed $\rho$, where the membership requirement holds on
the support. There is a deterministic polynomial-time reduction
to an induced subgraph $H'$ of $H$ containing $L$ and a marked
set $M\supseteq L$ in $H'$ of size $O_\rho(s+|L|+1)$. It supplies
a constant-width decomposition of $H'-M$ and satisfies
\begin{equation}\label{mc:eq:lift}
 (H-D)+Y\in\cC\quad\Longleftrightarrow\quad(H'-D)+Y\in\cC
 \qquad(D\subseteq L,\ Y\subseteq W).
\end{equation}
The width may depend on $\rho$. The degree of the input
polynomial is independent of $\rho$. The distribution is used
only to justify the bound.
\end{lemma}
\begin{proof}
Consider $j$ disjoint connected sets in $H-L$. In a sample
their contractions have at most $c(j+s)$ incidences with
the sampled vertices. By averaging, the sum of their numbers
of different neighbors in $W$ is at most $c(j+s)/\rho$.
Call a set rich if it has more than
$d=\lceil 2c/\rho\rceil$ such neighbors. At most $s$ disjoint
sets can be rich. The same estimates hold in any induced
subgraph obtained by removing protected vertices.

\step{What can be done in a component}
Let $C$ be a connected set in $H-L$ with boundary
$B_C=N_H(C)$ and at most $d$ contacts $D_C$ in $W$.
Apply the argument of Lemma~\ref{mc:lem:wall} at private cap
zero to $H[C\cup B_C]$, with $D_C$ as additional apices.
The width approximation and the wall search still take place
in the original $K_q$-minor-free graph. Treat $D_C$ as extra apices only after choosing the
region. Include their survival masks and the possible edges
among all apices in the color tuple of
Section~\ref{mc:wallrings}. There are boundedly many
for fixed $\rho$. The same deletion
of an irrelevant private vertex now works for every surviving
subset of $B_C\cup D_C$, with arbitrary material outside.
In particular it preserves~\eqref{mc:eq:lift}. We never
enumerate masks on an unbounded $B_C$.

If this procedure makes no removal, we have a set of
$O_\rho(|B_C|+1)$ marks leaving bounded width. When
$|B_C|\le 2c$ we may put all these boundedly many marks
in every bag and need no marks at all. Thus, increasing a
constant $t_0$ if necessary, at most $L_0|B_C|$ marks
suffice for width $t_0$ when $|B_C|>2c$, and zero otherwise.
The constants $t_0,L_0$ are independent of the splitting
threshold used below.

\step{Reducing the number of marks}
Initially mark all vertices of $H$. Maintain $M\supseteq L$
with $\tw(H-M)\le t_0$. A $K_q$-minor-free graph with $m$
such marks has width $O_{q,t_0}(\sqrt{m+1})$. Otherwise a
linear grid minor~\cite{mc:dhk} would contain $m+1$ disjoint
subgrids of width greater than $t_0$. At least one would
avoid all marks. This bound also applies to each induced part
when its inherited marks include all previously marked vertices
it contains.

Apply the separator recursion of Section~\ref{mc:sec:width}
to $m=|M|$ marks. Stop at a constant $T_0$ large enough that
the total separator size is $z\le\alpha m$, with
$\alpha(1+2cL_0)\le 1/4$. Let $Z_0$ be the union of the
separators and $L$. A component $C$ off $Z_0$ lies in a
single leaf, has at most $T_0$ old marks and has all its
neighbors in $Z_0$ among that leaf's marks. For each rich
component retain the old marks there. In every other
component apply the preceding step. If a vertex is removed,
restart with all remaining vertices marked. Otherwise use
the resulting local marks together with $Z_0$ and the retained
marks in rich components. By~\eqref{mc:eq:density} the new
number of marks is at most
\[
    (1+2cL_0)(|L|+z)+sT_0
    \ \le\ m/4+(1+2cL_0)|L|+sT_0 .
\]
Deleting the new marks leaves disjoint graphs of width at
most $t_0$. Stop as soon as
$m\le4((1+2cL_0)|L|+sT_0+1)$. Before stopping, a round
without a restart at least halves $m$. Every restart removes
a vertex. Local decompositions can be restricted to the
remaining vertices, or found at fixed width by~\cite{hw:bod}.
All free removals preserve~\eqref{mc:eq:lift} under composition.
\end{proof}
\section{Evaluating a prescribed list of vertices}
\label{mc:sec:verification}

The next theorem is the evaluation step. Its input includes the
list, but need not include a decomposition, an embedding or a
deletion set. The construction follows the method for bounded
treewidth in Section~\ref{chap:hereditary}. The difficult change
is that a successful graph may have separators of unbounded order.

\begin{theorem}[Deletion among specified vertices]\label{mc:thm:verifier}
Given $G$, a set $A$ of $p$ permitted vertices and a budget $k$,
one can find a minimum $X\subseteq A$ with $G-X\in\cC$ and
$|X|\le k$, or correctly report infeasibility, in deterministic
time $2^{o(p+1)}N^{O(1)}$.
\end{theorem}

We distinguish two interfaces. In compiling the graph we can
afford only constantly many live contacts per private component.
When evaluating the resulting graph we can afford a separator
of order $O(\sqrt{p+1})$, but need short descriptions of everything
sent across it.

\subsection{From a list to a sparse host}\label{mc:sec:compile}

Set $s=p+1$ and cap $k$ at $p$. For a constant $a$, a host
consists of a graph on at most $as$ vertices with at most $as$
edges, Boolean presence bits for the vertices, and a circuit of
at most $as$ bounded-fan-in gates on at most $as$ bits. We may
also impose clauses of width at most $a$. A setting must satisfy
the circuit and clauses, and the graph induced by its present
vertices must belong to $\cC$.

\begin{lemma}[Compilation]\label{mc:lem:host}
For each fixed $\delta>0$, in total deterministic time
$2^{\delta s+o_\delta(s)}N^{O(1)}$ one can produce a family of
hosts with $a=a(\cF,\delta)$. Each feasible deletion from $A$
occurs in at least one host, and every accepted setting decodes
to a feasible deletion of the same size on the original names.
\end{lemma}

\begin{proof}
We will use Lemma~\ref{mc:lem:lopsided} three times. At each
use, take the sampling parameter sufficiently large after the
previous constants have been fixed. Since at most $s$ names
are missing, each use can have arbitrarily small fixed rate
in $s$. Spend at most $\delta/3$ on each use, including the
cost of its sample checks. Bounded values of $s$ can be
handled directly. For coverage fix $X\subseteq A$ feasible
and write $Y=A-X$. The algorithm does not know either set.

\step{The protected graph}
Put $H=G-A$ and reject if $H\notin\cC$. For singleton guards
on $A$, check that $H+S\in\cC$ for the sample $S$. Every
subset of $Y$ passes. In one case the union $W$ of remaining
samples includes $Y$, and all its members have marginal at
least a fixed $\rho>0$. Charge $A-W$ to the budget. Apply
Lemma~\ref{mc:lem:protected} with $L=\varnothing$. This gives
$H'$ and a set $M$ of $O_\delta(s)$ protected vertices such
that $H'-M$ has a supplied decomposition of constant bag
size $t$. All masks on $W$ are valid for lifting the answer.

\step{Bounding the number of live contacts}
Let $U=M\cup W$ and $J=H'+W$. A connected set off $U$ that
sees $2c+1$ surviving vertices of $U$ has to be hit by the
new boundary. To locate such sets, use as guards the tuples
of $2c+1$ distinct neighbors in $U$. Test a sample $S\subseteq U$
by $H'+(S\cap W)\in\cC$. All subsets of $M\cup Y$ pass by
\eqref{mc:eq:lift}. Again at most $s$ names are missing.

Project each connected set carrying an eligible guard to its
subtree in the decomposition. In a disjoint packing of these
subtrees the underlying sets are vertex-disjoint. Choose one
eligible guard per member. In a passing sample, at most $|U|$
members have their chosen guards present, by~\eqref{mc:eq:density}.
Averaging bounds the entire packing by $O_\delta(s)$. Use the
deepest-top procedure of Section~\ref{mc:sec:width}. For a
specified tuple and proposed top, find components of the graph
on the vertices whose traces lie below or at the top and miss
all previously selected nodes. A component seeing the tuple
witnesses a possible choice there or lower down. Thus trying
the deepest successful top implements the procedure even for
an implicit family of sets.

Add the selected bags and the bags of their lowest common
ancestor closure to $U$, obtaining $B$ of size $O_\delta(s)$.
Use an empty root to join decomposition trees if necessary.
For a component $D$ of $J-B$ write $N_D=N_J(D)\cap B$ and let
$S_D$ be its surviving contacts. At most $2c$ of them can
be in $U$, since a connected set witnessing more would have
met a selected bag. A remaining tree region has at most two
neighboring selected nodes after closure. Hence
\[
                         |S_D|\le d=2c+2t .
\]
Use survival bits $x_v$ on $B$, pin all protected vertices,
and forbid every $(d+1)$-subset of $N_D$ to survive together.
A balanced adder tree checks the remaining budget.

\step{Compiling the live subsets}
Consider the empty set, all subsets of the $N_D$ of size at
most $d$, and all endpoint pairs of edges in $J[B]$. On the
intended mask only $O_\delta(s)$ distinct such sets are live.
Indeed the components have only linearly many distinct live
neighborhoods, each of bounded size, and the live edges satisfy
the density bound. This estimate continues to hold on subsets
of the intended mask. Apply Lemma~\ref{mc:lem:lopsided} a third
time on $B$, with this count as the check. On the desired branch
the resulting dictionary $\mathcal D$ has size $O_\delta(s)$
and contains all the live sets. Forbid each omitted guard to
pass, and form
\[
            z_T=\prod_{v\in T}x_v\quad(T\in\mathcal D),
                      \qquad z_\varnothing=1 .
\]
Keep only listed edges inside $B$. Missing edges cannot have
both endpoints present.

\step{A constant number of copies per outcome}
For $S\in\mathcal D$ contained in $N_D$, consider $D$ together
with $S$ and its incident edges, excluding edges inside $S$.
Give this piece its class under all exterior tests for
membership in $\cC$ at that boundary, as in
Section~\ref{mc:sec:permanentband}. Allow arbitrary extra edges
on $S$. A test distinguishing membership can be shortened
using a model of one offending minor. There are constantly
many classes for each fixed $S$ size. Choose a representative
of every encountered class with a connected nonempty private
part, all contacts adjacent to it and no edges on the contacts.
Enumeration by increasing order terminates because the given
piece is a witness. Its cost per class is bounded for fixed $d$.
The representative need not belong to $\cC$ in isolation.

Group the pairs $(D,S)$ by $S$ and class. A group only needs
a bounded number $u$ of copies. To see this, let $h_0$ bound
the order and size of each obstruction. A model with minimal
branch trees and one chosen edge per adjacency has degree
at most $2h_0+2$ at each contact. At most $(2h_0+2)d$
copies of this group are used by edges of the model incident
with the contacts. Each further used copy contains a whole
connected component of the model, accounting for at most
$h_0$ more. Thus $u=(2h_0+2)d+h_0+1$ suffices. After gluing
equivalent representatives, move the used copies onto retained
ones if necessary. Conversely, discarding excess copies can
create no minor. A group with $S=\varnothing$ must be treated
by the same rule. For example, with obstruction $2K_2$ an
isolated edge in a private component can complete a second
edge supplied entirely by the exterior.

\step{Computing the multiplicities}
For a group at $S$ put $\mathcal D_S=\{T\in\mathcal D:S\subseteq T\}$.
As in Lemma~\ref{hw:lem:exact}, the following linear form is
a zero-one indicator whenever the clauses hold.
\begin{equation}\label{mc:eq:mobius}
 f_{D,S}(z)=\sum_{\substack{T\in\mathcal D_S\\T\subseteq N_D}}
        (-1)^{|T|-|S|}z_T=[S_D=S].
\end{equation}
Indeed every missing product vanishes, and when $S$ survives
the sum is the alternating subset sum on $S_D-S$. Apply
Lemma~\ref{hw:lem:clip} to these integral rows at depth $u$.
At most $u|\mathcal D_S|$ rows remain in a group. Add their
coefficient vectors before building the circuit. The resulting
form has coefficients of magnitude at most $u|\mathcal D_S|$.
The digit calculation following~\eqref{hw:dimension} computes
its first $u$ thresholds with $O_u(|\mathcal D_S|)$ gates.
Summing over groups costs $O_\delta(s)$, since there are a
bounded number of classes per $S$ and
\[
             \sum_{S\in\mathcal D}|\mathcal D_S|
                       \le 2^d|\mathcal D| .
\]
Include the interior of copy $i$ exactly when threshold $i$
is reached. All its contacts then survive. The resulting
induced graph tests the original mask by the equivalences
above. The family covers every feasible choice by following
its three sampling branches.

All enumerations whose degree depends on the sampling rates
range over $O_\delta(s)$ names or bounded tests. Operations
on the original graph use a fixed polynomial exponent.
Factors $s^{O_\delta(1)}$ are absorbed in $2^{o_\delta(s)}$.
\end{proof}

\subsection{Testing the host across a growing separator}
\label{mc:sec:receivers}

\begin{lemma}[Host test]\label{mc:lem:receiver}
For fixed $a$ one can decide host feasibility and recover
a satisfying setting in deterministic $2^{o(s)}N^{O(1)}$
time. This holds with arbitrary pins on the supplied bits.
\end{lemma}
\begin{proof}
Fix a small positive rational $\eta$. Use fixed-width
sparsification~\cite{ipz} at rate at most $\eta s$ in the
exponent. Each resulting clause list has $O_{a,\eta}(s)$
literal occurrences. There is no need to count assignments
across these disjuncts. Gates, clauses, pins and copies
can now be enforced by factors of bounded degree on a
linear number of Boolean wires.

\step{Guessing the separator}
Fix an integer $b\ge2$, to be chosen after $\eta$. Write $J$
for the host. Deal with the empty selected graph separately
by requiring all presence bits to vanish and testing the
Boolean conditions. For a nonempty successful setting,
the selected graph has treewidth $O_{\cF,a}(\sqrt{s})$
by the grid bound of Section~\ref{mc:sec:width}. Choose
balanced separator bags recursively to constant depth
depending on $a,b$, until every remaining component has
order at most $s/(2b)$. Indeed at each split we may group
the components into two sides of order at most two thirds
the original order. The union of the bags, with one selected
vertex added if necessary, is a nonempty separator $S$ of
size $O_{\cF,a,b}(\sqrt{s})$. Guess its vertices, require them
present, and test $J[S]\in\cC$. All these guesses together
cost $2^{O_{\cF,a,b}(\sqrt{s}\log(s+2))}$. We use the separator
only to show coverage. A purported answer will be checked
on the whole union.

\step{Small components}
Use Lemma~\ref{hw:lem:send} on the full public host $J$ with
$m=s$ and $a'=4a+4$ in place of $a$. Every receiver knows
$S$. Its vertices are present and unsent. Measure degrees
in $J$, including edges to $S$. Put
\[
    h=\lceil\log(b+2)\rceil,\qquad
    D=\lceil4a'\log(a'b+2)/\eta\rceil.
\]
A high vertex has degree greater than $D$.

Keep locally every selected component off $S$ of order
less than $h$ consisting only of low vertices. Describe
it by its actual graph and its incidences to $S$, up to
isomorphism fixing $S$. It sees at most $hD$ labels.
The distinct-neighborhood bound of
Section~\ref{mc:sec:protected} shows that on a successful
setting there are only $O_{\cF,a,b,\eta}(|S|+1)$ distinct
descriptions, including the ones with no neighbor in $S$.
Guess these descriptions and their exact multiplicities.
Discard guesses whose total order exceeds the host order.
For fixed parameters the guesses use $O(\sqrt{s}\log(s+2))$
bits. No labels of private vertices need be sent.

Only vertices in $V(J)\setminus S$ make declarations.
Each may declare absence or a destination. A low vertex
may instead name a local set. At each low vertex enumerate
the connected sets of fewer than $h$ low vertices in $J-S$
containing it, boundedly many for fixed $D,h$.
Require agreement with the presence bit. A declared local set must have the same
declaration at every member, and an edge off $S$ between
present vertices requires identical destinations or identical
local sets. Check the description at the least vertex of
each declared set. For each guessed description count these
reports by a balanced adder tree and compare with the guessed
multiplicity. A possible report belongs to a unique description,
so the sum of the numbers of inputs to these trees is linear.
In particular we pay no logarithmic factor per vertex for a
description's index. Rejection of unlisted descriptions
and all consistency checks have total size
$O_{\cF,a,b,\eta}(s)$.

\step{Sending the remaining components}
Pack the other components into bins of capacity $s/b$.
When the next component does not fit, close the bin. Each
closed bin except possibly the last then has more than
$s/(2b)$ vertices, so $a'b$ bins suffice. At its destination
each component has order at least $h$ or contains a high
vertex. Apply Lemma~\ref{hw:lem:send} with the destinations
just declared. The high vertices have already been guessed
in that lemma. For fixed $a,\eta$ the total number of ports
at receivers is at most $As$, \emph{independent of $b$},
and any one receiver has at most $As\log(b+2)/b$ ports.
Here $A$ depends on $a',\eta$. Other factors have total degree
$O_{\cF,a,b,\eta}(s)$ and maximum degree
$O_{\cF,a,b,\eta}(\sqrt{s})$. Transmission uses at most
$2^{\eta s+o(s)}$ outer guesses. Its soundness does not
require the component size promise.

\step{What the receiver must check}
The graph at one bin consists of its vertices together with
$S$ and all induced host edges. Guess a representative on
the same labels and the same graph $J[S]$. It suffices to
preserve membership in $\cC$ after every compatible gluing,
that is, when the exterior induces $J[S]$.

Here is why a guess with $O_{\cF}(|S|+1)$ vertices and edges
suffices. On a successful setting each bin graph lies in $\cC$
and excludes $K_q$. Apply Lemma~\ref{mc:lem:wall} with boundary
$S$ and budget zero. The modulator and then the division at
the end of Section~\ref{mc:sec:width} give $O_{\cF}(|S|+1)$
public vertices and as many private groups with bounded
contact sets. Keep the public edges, including $J[S]$.
There are linearly many by clique exclusion. For each group
without its contact edges, choose a constant-size representative
with no contact edges and the same membership tests under all
gluings. Such a choice exists by the finite test of
Section~\ref{mc:sec:permanentband}, also for disconnected
groups. Substitute one group at a time. This proves existence
without needing the actual bin graph before the guess.

The receiver reconstructs the actual bin graph and checks
membership equivalence with the guess by the tests of
Section~\ref{mc:sec:permanentband}. Here compatible exteriors
agree on $J[S]$ and this boundary graph is sparse. In
particular, a shortened distinguishing test keeps the fixed
boundary edges and uses only $O_{\cF}(|S|+1)$ further edges.
Enumeration and fixed-minor testing cost
$2^{O_{\cF,a,b}(\sqrt{s}\log(s+2))}N^{O(1)}$ per entry.
The guesses of the representatives cost the same exponential
factor in total for fixed $b$.

Before evaluating any receiver, glue the guesses and local
copies to $J[S]$ and test membership in $\cC$. Keep this copy
of $J[S]$ when substituting the actual bin graphs one at a
time. Every exterior then induces exactly $J[S]$, even with
only one bin. The local descriptions give the remaining
components, so acceptance implies membership. Conversely
a successful setting supplies the separator, packing and
representatives of an accepting case.

\step{Order of the numerical choices}
We spell out the two uses of Lemma~\ref{hw:lem:open}.
The receiver degrees just bounded are the reason we can
make the choices in this order.
\begin{enumerate}
\item Plan the final, closed application at
$(C,E,\xi,\beta,\tau)=(1+A,1,\eta,1,\eta)$.
Let $\gamma s$ be its input degree threshold.
\item Take $b$ large enough that $A\log(b+2)/b\le\gamma$.
This fixes a constant $B\ge1$ bounding the wire count
away from the receivers by $Bs$.
\item First perform the open application on those other
factors with $(C,E,\xi,\beta,\tau)=(B,A,1,\gamma,\eta)$,
leaving all receiver ports free. Its degree threshold holds
for sufficiently large $s$. Each output term has at most
$s$ internal wires and maximum degree at most $\gamma s$.
\end{enumerate}
Reconnect the receivers and use the planned closed
application on each term. Sum directly over the at most
$\eta s$ wires that remain. The two entry overheads and
this last summation cost at most $3\eta s+o(s)$ in the
exponent at fixed settings. Entries within the reductions
are integers, with rational coefficients outside the
networks. All have polynomial bit length by
Section~\ref{hw:sec:open}. Only the final sum for a case
is interpreted as a number of certificates. It is positive
exactly when that case is feasible. This reasoning also
applies to the empty selected graph with no receivers.
The combined exponent is at most $5\eta s+o(s)$ including
sparsification and transmission. For any small exceptional
sizes one can test all bit assignments. Pins allow recovery
by self-reduction. Effective interleaving over the rates
gives the stated time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mc:thm:verifier}]
Fix the rate of Lemma~\ref{mc:lem:host} first. After its
size constant is fixed choose the rate per host in
Lemma~\ref{mc:lem:receiver}. Test the original graph on
the returned vertices. Use caps $0,\ldots,\min(k,p)$ to
recover a minimum. All choices within a host use a fixed
input exponent, and the simulation of
Proposition~\ref{g:three} gives a single algorithm.
\end{proof}
\section{A sufficient local statement for the budget bound}\label{mc:sec:transfer}

We know how to search among $p$ permitted vertices. To return
to the deletion budget it remains to locate a small set of
permitted vertices without knowing the answer. We do this in
rounds. A \emph{pool} is the current set of permitted vertices.
A payment made permanent is recorded by its original name and
removed from subsequent rounds. In contrast, the vertices
erased for free in a protected reduction return between rounds.

Here is the local hypothesis. The boundary mask and the
exterior are quantified \emph{after} the family of options
has been constructed.

\begin{quote}
\textbf{Local selection condition $\mathsf L$.}
Fix $h$ and $D$. Consider a $K_h$-minor-free graph $J$ with
a boundary of at most $(r+2)^D$ labels and a supplied decomposition
of width at most $(r+2)^D$. Any private vertices may be protected.
For every fixed $\theta>0$ there is a $\delta>0$ and a
deterministic algorithm producing pairs $(F,L)$ of disjoint
sets of allowed private vertices in time
$2^{\theta r+O((r+2)^{1-\delta})}N^{O(1)}$ with the
following guarantees.
\begin{enumerate}
\item Each $L$ has at most $2^{O((r+2)^{1-\delta})}$ names.
For each $0\le j\le r$ at most
$2^{\theta j+O((r+2)^{1-\delta})}$ pairs have $|F|=j$.
\item In every exterior, with every mask on the boundary,
if at most $r$ allowed private deletions suffice for membership
in $\cC$, some cheapest such choice contains $F$ and is
contained in $F\cup L$ for some pair. Exterior decisions,
including the entire boundary mask, are unchanged.
\end{enumerate}
All constants may depend on $\cF,h,D,\theta$, but the input
exponent must be fixed independently of $D,\theta$. One may
also impose an arbitrary subset of private vertices as the
only ones eligible for payment, which is the same protection
convention.
\end{quote}

A single list of $2^{O(r^{1-\delta})}$ sites, found in the
same time bound, would suffice with $F=\varnothing$. The
allowance for $F$ permits a larger menu if choosing an entry
settles many payments permanently. It also allows a small
number of joint choices for the entire piece.

\begin{theorem}[From local choices to linear lists]\label{mc:thm:transfer}
Assume the local selection condition $\mathsf L$. For every
$\eta>0$ there is a deterministic construction in
$2^{\eta(k+1)+o_\eta(k+1)}N^{O(1)}$ total time of lists
of $O_\eta(k+1)$ original vertices for a compression instance
with a supplied modulator of size at most $k+1$ to $\cC$.
Some list contains an optimum if one costs at most $k$.
The construction works without evaluating a prescribed list.
\end{theorem}

\paragraph{Invariant of a successful branch.}
Write $P$ for the payments already made permanent and $L$
for the pool outside the supplied modulator $A$. Starting
from an optimum $X_0$ through the budget, we follow a branch
on which there is a current optimum $X$ of the original input
satisfying
\[
     P\subseteq X\subseteq P\cup A\cup L,\qquad
     X\cap A=X_0\cap A,\qquad P\cap(A\cup L)=\varnothing .
\]
At first $P=\varnothing$ and all private vertices are
permitted. The first round replaces this unrestricted pool.
A later round may keep $X$ or exchange it for a new optimum.
We never have to make this replacement algorithmically. It
suffices to prove that some branch maintains the invariant.

\subsection{Conventions and a fixed sample on the modulator}

Assume a nonempty finite obstruction family without the empty
graph, the trivial cases being immediate. Fix $h_0\ge3$ so that $\cC$ excludes $K_{h_0}$ and
take the density constant $c$ of Section~\ref{mc:sec:protected}
for this choice. Set $s=k+1$. Let $A$ be the given
modulator and $H=G-A$.

Reserve a small
fixed exponential rate for the adaptive computation of
Lemma~\ref{mc:lem:lopsided} on $A$, with singleton guards.
Keep the surviving mask $Y=A-X$ of one unknown affordable
optimum $X$ fixed throughout the construction. All changes
to the optimum will keep that mask. Let $W$ be the union
of current samples, with marginal probability at least
$\rho>0$ per name. On the desired path $Y\subseteq W$.

We describe the two uses of this sample. Pay permanently
fixed vertices by removing them from the current graph,
keeping a record for the final list. These vertices will
always lie off $A$. Write $H$ also for the resulting graph
off $A$. In a later round, $L$ denotes the previous pool
of eligible vertices in $H$. It contains the remaining
private payments of a current optimum. Temporarily protect
every vertex of $H-L$. Check each sample $S$ by requiring
$(H-L)+S\in\cC$ with the original incidences. Every subset
of $Y$ passes. Ignore $A-W$ for this round.

\paragraph{Protected reduction in a later round.}
Lemma~\ref{mc:lem:protected} applies with $s=k+1$, the current
$W$ and the pool $L$. It produces a subgraph $H'$ of $H$
containing $L$ and marks $M\supseteq L$ of size $O(|L|+s)$
with a constant-width decomposition off $M$. This reduction
is used only within the round and only for deletions from $L$.
In particular, an unlisted vertex lost during this reduction
is restored when we lift the replacement to the graph on
which this round started.

\paragraph{Initialization without a pool.}
For the first round no labels of $H$ are protected. We
explain how to obtain width $s^{O(1)}$ off $A$, with
constants depending on $\rho$, preserving the optimum with
the fixed mask. Whenever the width is too large, use the
packing of Section~\ref{mc:wallconstruction} in $H$ before coloring.
Take the projected original vertices of $J_0$ preliminary
supports of sufficient polynomial height. These sets are
connected and disjoint off the common apices. Use the
projections for the following incidence count. We can take
$J_0=C_\rho(s+1)^2$, with $C_\rho$ sufficiently large.
For the current family of projected supports check that the sum
of their numbers of different neighbors in a sample is
at most
\[
                        c(J_0+s)+s^2.
\]
For a subset of $Y$, at most $k$ projected supports meet the remaining
payments. The other projected supports can be contracted in the
survivor, proving the check. Repeat the low-frequency splits
as necessary. By averaging, some projected support sees at most
$\lceil(2c+2)/\rho\rceil$ names of $W$. Use these as extra
apices together with the common apex set. The rest of $W$
does not touch the projected support and can be put outside it.
Now color the selected region, use the nested rings
at cap $k$ and remove the common central vertex. The same argument works at each iteration.
An original feasible solution restricts by dropping removed
vertices. Any feasible choice of at most $k$ with mask $Y$
lifts, in reverse order, by restoring all reductions for
free. The height needed depends polynomially on $s$ by
the fixed-color argument. All grid and width computations
are on graphs excluding the original fixed clique, so their
input exponent is independent of $\rho$.

On reaching width $s^{O(1)}$, use a decomposition of the
remaining graph off $A$ to pierce connected sets seeing
$2c+1$ different specified names of $A$, separately for
every such tuple. If a tuple permits a disjoint packing of
more than $k+s$ projected subtrees, skip the tuple. It
cannot all survive, since at most $k$ members of its
packing are paid in and the rest violate the incidence
bound. Otherwise add a hitting set of at most $k+s$ bags
by the greedy procedure of Section~\ref{mc:sec:width}.
Add the lowest common ancestor closure. Include all these
bag vertices as candidates in the first pool. Their number
is polynomial in $s$. The remaining
components see at most $2c$ true names and have polynomially
many contacts among the added vertices. To avoid a dependence
on the number of components, use the selection argument in
the next subsection with $Z$ equal to these added vertices
and $r=2s$. For this first use we may list all small contact
tuples, omitting the skipped all-$A$ tuples and their
supersets. They number $s^{O(1)}$. All powers in the tuple
enumerations are fixed independently of the rate, since the
arity is bounded in terms of $c$.

\subsection{Selecting the private components}\label{mc:sec:private}

In a later round let $Q$ be an upper bound on $|L|/s$, with
$Q$ large. In $H'$ use the $O(|L|+s)$ marks above and the
separator recursion to threshold $T=\lceil\sqrt Q\rceil$.
Let $Z$ be the union of its separators. Then
\[
 |Z|=O(s Q^{3/4}),\qquad |L\cap C|\le T
                   \quad(C\text{ a component of }H'-Z).
\]
Indeed the constant-width modulator still works in each
child, and $L$ is marked. Include $Z\cap L$ in the next
pool. Set $B_C=N(C)\cap Z$ and $b_C=|B_C|$.
Call $C$ touched if its private vertices include a payment.

Guess the components with more than $r$ private payments,
retaining all their old candidates. There are at most $k/r$
such components and at most $sQ$ components with a candidate.
The logarithm of the number of choices is
$O((1+s/r)\log(2rQ))$. Also retain all old candidates in
every component with more than $2c$ surviving neighbors in
$A$. To find a superset of these components use
Lemma~\ref{mc:lem:lopsided} on $A$ for this round, with guards
of size $2c+1$. Test that at most $k+s$ components have a
passing guard. This holds on subsets of $Y$ by contraction
after ignoring the touched components. The number retained
in this step is $O(sr^{O(1)})$ components. These two steps
cost $O(sTr^{O(1)})$ candidates. In the first round the
piercing already rules out excess neighbors, and no
component exceeds the cap, so these two steps are omitted.

In what follows the first round uses the reduced graph of
initialization and all remaining private vertices as possible
sites. Write $P_C=N(C)\cap Y$ for the unknown set at a component
still under consideration. It has size at most $2c$.

\paragraph{Many separator contacts.}
For $b_C>2c$ the sum of $b_C$ is at most $2c|Z|$. We require
an offer of $(C,P_C)$ for each such component. Use the guards
$P\subseteq N(C)\cap A$ of size at most $2c$, with weight
$b_C+1$ each. On subsets of $Y$ the total weight is at most
$2^{2c}\sum_{b_C>2c}(b_C+1)$. Apply
Lemma~\ref{mc:lem:lopsided}, obtaining offers of total weight
$O((|Z|+s)r^{O(1)})$. For an offer the local graph consists
of $C$ with contacts $B_C\cup P$, omitting edges within the
contacts. Include no other outside vertex.

\paragraph{Few separator contacts.}
For $b_C\le 2c$ we want just the touched components, with
their exact live contacts $S_C$ on $A\cup Z$. Each $S_C$
has size at most $4c$. The total number of distinct sets
among these and their subsets is $O(|Z|+s)$. Indeed ignore
the at most $k$ touched components and apply the distinct
neighborhood bound of Section~\ref{mc:sec:width} to the
survivor on the live public vertices and the remaining
components. The bound on subsets also holds if further
public names are removed. Apply Lemma~\ref{mc:lem:lopsided}
on $A\cup Z$ with this count as check, using subsets of
at most $4c$ neighbors at these components as guards.
This gives a dictionary $\mathcal D$ of
$O((|Z|+s)r^{O(1)})$ sets including the empty set. On
the desired case it includes all required subsets.
For the initialization the polynomial enumeration already
described suffices for both kinds of offers.

Use one variable $z_T$ per dictionary set, with intended value
one precisely when all members of $T$ survive. For every
$S\in\mathcal D$ contained in the public neighborhood of
$C$ form the row
\[
  a_{C,S}(z)=\sum_{S\subseteq T\subseteq N(C)\cap(A\cup Z),
                       \ T\in\mathcal D}
                    (-1)^{|T-S|}z_T .
\]
At the intended point this equals $[S=S_C]$ by inclusion
and exclusion. Group rows by $S$ and by the fixed-minor
gluing tests of the \emph{unpaid} piece on $C\cup S$
with no contact edges. There are a bounded number of
types per $S$. For each group $g$ let $d_g$ be the
number of coordinate positions available to its rows.
Then $\sum_g d_g=O(|\mathcal D|)$ because each coordinate
is available only for its constantly many subsets and
the bounded number of types at each.

Call a row active if it evaluates to one. Every group with
a touched active member has fewer than a fixed number $u$ of
untouched active members. Indeed a minimal obstruction model
as in Section~\ref{mc:sec:permanentband} uses only constantly
many copies at a fixed set of at most $4c$ contacts. The
degree at a contact in that model is bounded. A used copy not
incident with a model edge at a contact contains an entire
connected component of the model, of which there are also
boundedly many. With more untouched copies, one could erase
the residual interior of the touched member and insert the
entire original copy for free. A new model could be tested
with every used copy replaced by an equivalent untouched one,
by gluing equivalence, and would have been present before.
This contradicts optimality. This reasoning also handles
$S=\varnothing$.

In each group take $r+u$ successive row bases, removing each
from the family before taking the next. This costs
$O((r+u)|\mathcal D|)$ indices. Any active row left over
requires a different active basis row in every round.
Thus the bases cover all touched active rows in groups
with at most $r$ touched active rows. Guess the groups
with more, at most $k/r$ group identities. On the correct
guess the total number of active rows there is at most
$k+uk/r$. Apply Lemma~\ref{mc:lem:linear} just to these groups
with $K=(u+1)s$, $j=\lceil s/r\rceil$ and
$m=|\mathcal D|$. This gives $O((|\mathcal D|+s)r)$
additional row indices per case. Each selected row offers
the piece on $C\cup S$ with the contacts $S$. In total,
\begin{equation}\label{mc:eq:offers}
 \sum_{\text{offers}}(1+\text{boundary size})
                 \le (s+|Z|)r^{O(1)}
\end{equation}
in later rounds, and the initialization costs $s^{O(1)}$.
The logarithm of the number of cases in a later round
is $O((1+s/r)\log(2rQ))$, and it is $O(\log(2s))$ in the
initialization, in addition to the one adaptive computation.
The construction uses only subsets of bounded arity and
the stated linear algebra. In particular it does not guess
$k$ identities among arbitrarily many narrow components.

\subsection{Using the local statement}

Discard offers with more than $2c$ contacts in $A$.
This never removes a required offer since $|P_C|\le 2c$.
Each remaining graph excludes $K_{h_0+2c}$ since deleting
these contacts leaves a subgraph of $H$. Use
Lemma~\ref{mc:lem:wall} on each offer with the private cap $r$,
marking the whole boundary. Split by the last paragraph of
Section~\ref{mc:sec:width}. Include all eligible new public
vertices. The resulting private problems have width and
boundary bounded by $(r+2)^D$ for a fixed $D$ and number
at most $(s+|Z|)r^{O(1)}$, or $s^{O(1)}$ initially.
They meet the hypotheses of $\mathsf L$ with $h=h_0+2c$.
The initial increase in width depending on the fixed sample
rate need not enter $h$ or $D$, since each offer has just
been reduced with this fixed excluded clique.
Only vertices of the old pool are permitted, except in the
initialization.

Use a small constant $\theta$ in $\mathsf L$. Put
$x=\log Q$ and take a large constant $B_*>1$, unrelated
to vertex boundaries. For every local problem include
the union of $F\cup L$ over its options with
$|F|\le B_*x$. In addition guess the identities of those
local problems where one larger option is needed and guess
the option itself, charging its entire $F$ permanently,
and including its $L$. Reject conflicts, in particular
overlaps between charged sets $F$ even from different
offers, and charges exceeding the residual budget.
Remove each newly charged name from the outgoing pool
even if listed elsewhere. Do the same
at initialization with $r=2s$ and with $x=s^\beta$ for a
constant $\beta<1$ specified below. Each unit permanently
charged can be charged only once along a path.

For coverage consider the correct offer for each initially
touched component not set aside. The pieces meet the actual
rest of the graph only at their stated live contacts. At
a large boundary the deleted contacts are simply absent in
the mask. Restrict the current solution through the local
wall reductions. Process the resulting private parts in
order, leaving the public decisions unchanged. A cheaper
local solution would lift to a cheaper global one, so
the cost in each part never increases. Take a suitable pair
from $\mathsf L$ in each. This keeps all decisions outside
the part and in particular those on the boundaries of
other parts. The total cap $r$ of the offer is preserved,
so the wall reductions lift. The optimum keeps its choices
on $A$. Untouched components require no offer. Finally
lift through the round's preliminary reduction, which is
valid because later rounds used only the current allowed
names. In the initialization use its separate lifting
guarantee for $Y$. All candidates and charges have original
identities. Each new round starts from the original graph
less the permanent payments. These claims concern one path
of the construction. All final lists will be tested on the
original input, so no meanings assigned to the speculative
choices are needed for soundness.

\subsection{The rates}\label{mc:sec:rates}

First choose the rate for the adaptive sample on $A$.
Next choose $B_*$ sufficiently large in terms of the desired
rate $\eta$, and then $\theta$ sufficiently small that
$\theta B_*<1/32$. Decrease $\delta$ from $\mathsf L$
if necessary, so $0<\delta<1$. Take
\[
  1-\delta<\beta<1,\qquad
  1<1+\gamma<1/\beta .
\]
At initialization the number of local problems is polynomial
in $s$ and $r^{1-\delta}=o(s^\beta)$. The next pool, apart
from permanently charged vertices, has size at most
$s\,2^{s^\beta}$ for large $s$. Start subsequent rounds at
$x=s^\beta$, set $Q=2^x$, and take $r=\lceil x^{1+\gamma}\rceil$.
Then $r\le 2s$ and $r^{1-\delta}=o(x)$. The total number of
local problems is at most $s\,2^{3x/4+o(x)}$ by \eqref{mc:eq:offers}.
The union of small options costs at most
$2^{\theta B_*x+o(x)}$ per problem. A single large option
has an $L$ of size $2^{o(x)}$. The candidates in the
set-aside components and public sets fit the same bound
on the total. Hence the next pool has size at most
$s\,2^{7x/8}$ once $x$ is large enough. Replace $x$ by $7x/8$
and repeat to a sufficiently large fixed threshold $x_0$.

The nonadaptive case logarithms before choosing large options
sum to
\[
 O_\eta\left(\log(2s)+\sum_{x\ge x_0}
             (x+s/x^\gamma)\right)
      =o_\eta(s)+O_\eta(s/x_0^\gamma).
\]
The sum is over the geometric progression just given. There
is a useful detail in the cost of the large options. Let $J$
be the number of newly charged vertices in a round. At most
$J/(B_*x)$ local problem identities need be guessed. The
bound on their universe is $s2^{O(x)}$ with an absolute
leading constant for all sufficiently large $x$, also at
initialization. The binomial bound gives logarithmic cost
\[
 O\left(\frac{J}{B_*}+
 \frac{J}{B_*x}\log\left(\frac{2sB_*x}{J}\right)
   +\log(2s)\right).
\]
Skip the fractions for $J=0$. Guessing the sizes costs
another $O((J/(B_*x))\log(2r))$. Given the sizes, specifying
the options costs at most
$\theta J+O(Jr^{1-\delta}/(B_*x))$ bits up to rounding.
Use $\sum J\le k$ and $J\log(2s/J)=O(s)$.
The sum of $1/x$ over the rounds is $O(1/x_0)$.
The total is therefore at most
\[
        O(k/B_*)+\theta k+o_\eta(s)
              + o_{x_0\to\infty,\eta}(1)s .
\]
The last expression means a coefficient going to zero as
the stopping threshold increases, after the other constants
are fixed. One may guess all per-round values of $J$ first,
at cost $O_\eta(\log^2(2s))$ bits. Thus the estimates bound
the number of cases even for uneven branching.

Preparing the local lists at a node costs at most
$2^{2\theta s+o_\eta(s)}N^{O(1)}$ times the cost for the
other local constructions. It is a sum over local problems,
not a product of their running times. With the rate choices
above and large $x_0$, this proves the asserted time and
size bounds. For bounded $s$ we may use a fixed-parameter
algorithm~\cite{mc:msst} and offer the solution itself.

\begin{proof}[Conclusion of Theorem~\ref{mc:thm:transfer}]
In each final case include $A$ and the permanently charged
vertices in the remaining pool. This adds at most $2k+1$ names.
By the coverage argument, one of these lists contains an
optimum whenever the budget suffices. The calculation above
bounds the total construction time and the size per list.
\end{proof}
\section{Which local instances can be handled?}\label{mc:sec:attained}
For this section the cap is $r$ and the prescribed boundary
may have size polynomial in $r$. An exterior glues on some
or all of that boundary, with an arbitrary graph of its own.
All statements respect arbitrary protected private vertices.

\begin{proposition}[Small remaining width]\label{mc:prop:low}
The local requirement holds, with no permanently settled
payments, if one is given at most $2^{O(r^{1-\lambda})}$
vertices whose removal leaves a supplied decomposition of
width $O((r+2)^{1-\lambda})$, for fixed $\lambda>0$.
\end{proposition}
\begin{proof}
Include the boundary with the supplied vertices and use the
last paragraph of Section~\ref{mc:sec:width}. Mark all eligible
public vertices. Each remaining piece has boundary and width
at most $t=O((r+2)^{1-\lambda}+1)$. There are at most
$2^{O(r^{1-\lambda})}r^{O(1)}$ pieces.

Put the contacts of a piece in every bag of a nice
decomposition and make them the root bag. An exterior may
add edges on the live labels, whereas the gluings in
Lemma~\ref{mc:lem:receiver} are compatible. Apply
Lemma~\ref{mc:lem:ordered} with one singleton list per
label. No order edges are added, so the partial survivors
still exclude $K_h$. A state records the bag mask and
the code of the actual survivor. With $O(t+1)$ labels
this costs $O((t+1)\log(t+2))$ bits, including the sparse
graph on the live labels.

Introduce a vertex with its survival bit, respecting
protection. Insert each edge at its assigned bag if both
ends survive. Charge a deleted private vertex at forgetting.
At joins match masks and add costs. Discard costs above $r$
and, by minor closure, survivors outside $\cC$.

Encode each new witness afresh and keep a cheapest one per
state. Inductively, every completable response has an
equivalent retained witness of no greater cost. Introductions
are exterior additions, and after forgetting, the exterior
leaves that label unused. At a join substitute one child at
a time with the other in the exterior. The new code may
differ from the original one, but equality within the new
state preserves every exterior test.

The time per piece is $2^{O((t+1)\log(t+2))}N^{O(1)}$,
including joins. List the payments of every root witness,
at most $r$ per state. Replace the private parts in turn,
preserving feasibility without increasing cost. Sum over
the pieces and decrease $\lambda$ to absorb the logarithm.
\end{proof}

\paragraph{Wider pieces.}
A simple way to use Theorem~\ref{mc:thm:band} is to choose
$r+1$ disjoint bands in series with no contacts in their
interiors. One is untouched in every solution of cost at
most $r$. Try the bands, forbidding payments in the chosen
interior, and apply the corresponding reduction. For a
single such choice the cut is small in the resulting graph.
If the rest is a union of pieces with small interfaces one
can apply Proposition~\ref{mc:prop:low}. One must forbid
later payments in the reduced interior. Otherwise the
restoration direction has no justification.

\begin{proposition}[A small list of admissible reductions]\label{mc:prop:list}
Suppose we can list $2^{O(r^{1-\lambda})}$ descriptions,
each giving a set of private payments, a protected set,
and any number of intact-band reductions on the graph
with those payments removed. Assume the bands avoid all
boundary labels except at their ends or among their extra
vertices, and each modified interior is protected. Suppose
some description fits each affordable optimum, with its
payments contained in the optimum and no other payment
protected. If the final graphs satisfy
Proposition~\ref{mc:prop:low} with a common fixed excluded
clique, the local requirement holds. It suffices that the
descriptions and decompositions be generated within the
same subexponential power bound times an input polynomial.
\end{proposition}
\begin{proof}
Include the specified payments in the list of sites of each
description. Use Proposition~\ref{mc:prop:low} on the remainder.
For a fitting optimum every step preserves membership under
its remaining payments. Replacing these by a cheapest response
in the smaller graph still permits reversing every reduction
because the modified interiors are protected. Take the union
of the lists.
\end{proof}

\paragraph{An elementary cost estimate for layers.}
Let $D_i$ be pairwise disjoint sets for $1\le i\le R$.
Suppose the number of possible payment positions in $D_i$
is at most $2^{C(i+\log(r+2))}$. Take
$r^{\alpha}\le i\le r^{\beta}$ with $0<\alpha<\beta<1$
and $R\ge r^\beta$. For each solution with at most $r$
payments write $x_i$ for the number in $D_i$. Then some
level permits naming all of them in $O(r/\log(r+2))$
bits, in addition to an $O(\log r)$ header. Indeed
$\sum_i x_i\le r$ and the sum of $1/i$ over this range is
$\Omega(\log r)$. The same holds with any fixed number of
adjacent layers grouped together at the outset.

A refinement explains the charge for settled payments.
Let $T_i=\sum_{j\ge i}x_j$. For any fixed $0<\xi<1$, either
$i x_i\le \xi T_i$ somewhere in the indicated range or
\[
 T_{\lfloor r^\beta\rfloor+1}\le
 r\prod_{i=\lceil r^\alpha\rceil}^{\lfloor r^\beta\rfloor}
       (1-\xi/i)
       =O(r^{1-\xi(\beta-\alpha)}) .
\]
In the first case the bit cost is $O(\xi T_i+\log r)$.
Using this for transfer would require actually resolving
the tail, so that costs counted in $T_i$ can be settled.
The plain averaging bound $O(r/\log r)$ alone does not
give $O(r^{1-\delta})$ for any $\delta>0$.

\paragraph{Why these estimates alone are insufficient.}
There is no general bound on the length of a layer in terms
of its depth and the treewidth. For instance a rectangular
grid of height $4r+1$ and arbitrary length can have all of
its first $r$ outer-face layers arbitrarily long, even at
width $O(r)$. The same example with one payment in each
of those layers defeats any argument requiring an untouched
one of just those layers. A choice of another direction
can help on that grid. In Section~\ref{mc:sec:disk} we
instead name whole sectors of a layer. The length of
the affected arc will play no role.
\section{A cut in a disk with many names}\label{mc:sec:disk}

We first give the argument for a connected graph drawn in a
closed disk, meeting its rim in $b$ distinct vertices, called
ports. There may also be a fixed number of extra vertices with
arbitrary incidences, treated as additional public names. They
are omitted from the drawing. No bounds are assumed on the
perimeters of inner faces or the number of vertices. Ports
cannot be paid for privately. A mask on the ports and the
extra vertices is part of the exterior. Throughout we allow
arbitrary protections of private vertices.

Fix an integer $s$ sufficiently large and constants
$0<\alpha<\beta<1$. Use a maximum depth $D=\lceil s^\beta\rceil$.
Constant factors in the thresholds below are immaterial, but
the thickness $w$ of a band is fixed \emph{before} $s$.
We use a version of the band argument where the two sides of
a rectangle are also exposed.

\subsection{Open sides of a band}\label{mc:sec:sides}

\begin{lemma}[Four exposed sides]\label{mc:lem:rectangle}
In a rectangle suppose we are given $w$ disjoint arcs of a
plane graph crossing from left to right in order, including the
top and bottom. Between these rows the graph may have arbitrary
additional material. The two lateral sides meet the graph at
most once per row, at its endpoints. The rim may be glued to
arbitrary graphs and any of its vertices may be absent. There
may also be a bounded number of extra vertices as before.
For sufficiently large constant $w$ we can delete edges strictly
inside the rectangle, preserving every test of
Theorem~\ref{mc:thm:band}, so that top and bottom are separated
by a constant number of vertices. The separator may use the
lateral contacts and the extra vertices but need not touch
the top or bottom.
\end{lemma}

\begin{proof}
The issue is that applying Theorem~\ref{mc:thm:band} with every
lateral vertex as an extra vertex would make the required
length depend on itself. We apply it to \emph{closed} rings
inside the rectangle.

For clarity, here is the ring construction used also below.
On the sphere join a new point $x$ to every rim contact by
spokes outside the disk in their given order. Omit components
missing the rim temporarily. In the resulting connected map
give a vertex its distance from $x$ in steps between vertices
sharing a face. Give a face the minimum distance of any
incident vertex. Vertices of a face have values differing by
at most one. For $j\ge1$, faces of value less than $j$ are
connected in the edge dual. They are the union of the cyclic
face stars of vertices of value less than $j$, connected by
the descending steps. The boundary of any dual component of
faces of value at least $j$ is thus a bond in the dual,
hence a simple cycle in the primal. Its vertices have value
$j$. Its high side avoids $x$. A vertex of value greater than
$j$ and all its incident faces lie on the high side of one
such cycle. The same holds for a connected path of such
vertices. The components nest with increasing $j$, so their
cycles enclosing this path are nested and vertex-disjoint.
We use a simple plane graph here. A temporary parallel edge
can also be subdivided or a two-edge cycle retained.

Take $l$ larger by at least four than the length threshold in
Theorem~\ref{mc:thm:band} for the given extra vertices alone.
Use a middle row $P$ with at least $3l+3$ rows on either
side. Mark the vertices on $P$ of value at most $l$.
Each has a route through faces to the rim meeting only
$O(l)$ vertices. Stop at the first rim encounter, allowing
the end to lie in an open rim interval. Such a route cannot
reach the top or bottom, since it would have to meet all
intermediate rows. Assign the mark to a side it can reach,
using its own side at the two ends of $P$. Routes may be
chosen in the disk, since a route to $x$ first exits there.

Take consecutive marks in row order assigned left and right.
If they are adjacent, their approaches and that edge give a
left-to-right curve meeting only constantly many vertices.
Count both endpoints of the edge and perturb its interior
within a thin neighborhood. Otherwise the open subpath
between the two marks consists of vertices of value greater
than $l$. It is enclosed by the rings at levels from $2$
through $l-1$ just constructed. Apply Theorem~\ref{mc:thm:band}
on these rings, including all intervening material. The rim
and any exterior are outside the annulus. The omitted
components can be put on the appropriate side or in the
intervening material, since apart from the extra vertices they
are disjoint. The modified graph has a constant cut separating
the open subpath from the rim, apart from the extra vertices.

Take this cut, the extra vertices, all lateral contacts other
than the four corners, and the vertices met by the two short
approaches, including the marks. In the original drawing
the approaches and the subpath give a trace from left to
right. Every top-to-bottom path avoiding the lateral contacts
must meet it, by planar separation. A meeting away from the
approaches would have to use the now separated inner subpath.
This proves the cut claim. All modifications are away from the
rim, so arbitrary masks there are allowed. The distances, routes,
rings and separators are computable in polynomial time.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.83cm,y=.77cm,
 every node/.style={font=\footnotesize},line cap=round,line join=round]
\fill[pale] (0,0) rectangle (12.5,4.35);
\draw[ink,thick] (0,0) rectangle (12.5,4.35);
\foreach \h in {.42,.85,1.28,1.72,2.62,3.06,3.5,3.93}{
\draw[ink!25!white] (0,\h)--(12.5,\h);
\foreach \u in {0,12.5}{\fill[ink] (\u,\h) circle(1.25pt);}
}
\draw[ink!65!white] (0,2.175) -- (12.5,2.175);
\foreach \m in {0,.28,.56}{
 \draw[teal,line width=.85pt,rounded corners=10pt]
   (2.38+\m,.72+\m) rectangle (10.12-\m,3.63-\m);
}
\draw[teal!60!black,line width=1.45pt] (3.47,2.175)--(9.03,2.175);
\draw[rust,line width=1.23pt] (0,1.28)--(1,1.55)--(1.35,2.175)--(2.01,2.175)--(2.55,1.92)--(3.47,2.175);
\draw[rust,line width=1.23pt] (12.5,3.06)--(11.69,2.57)--(11.29,2.175)--(10.81,2.175)--(10.07,2.45)--(9.03,2.175);
\foreach \u in {3.47,9.03}{\fill[rust] (\u,2.175) circle(2pt);}
\foreach \u in {0,12.5}{\fill[ink] (\u,2.175) circle(1.25pt);}
\node[above,text=ink] at (6.25,4.36) {top row};
\node[below,text=ink] at (6.25,-.01) {bottom row};
\node[text=teal!65!black,fill=pale,inner sep=2pt] at (6.25,2.54) {deep part of the row};
\node[text=rust,anchor=west,fill=pale,inner sep=2pt] at (.25,2.76) {short route};
\node[text=rust,anchor=east,fill=pale,inner sep=2pt] at (12.25,1.57) {short route};
\end{tikzpicture}
\caption{The cut with four exposed sides. Red routes reach
the last mark assigned left and the next assigned right.
The open part between these marks is behind closed rings.
Only the subpath between the two marked vertices requires
the intact-band argument. The number of rows is schematic.}
\label{mc:fig:trace}
\end{figure}

\subsection{Short paths and the central rings}

Use the incidence drawing in the disk. Its vertices are the
original vertices and points in the faces, and each corner
supplies an incidence edge. There is an outer cycle of length
$p=2b$ through the ports and the gap faces alternately for
$b\ge2$. The gap faces are distinct by connectedness, since
an arc joining two gaps across the disk would separate ports.
At each port use the two outermost incidences, one to
each adjoining gap face. Their cyclic sequence gives the
claimed simple cycle in the incidence graph.

As long as $p>K_0D$ split at any path of length
\begin{equation}\label{mc:eq:shortcut}
        1\le l\le 20D,\qquad
        100 l \le \text{length of the shorter rim interval}
\end{equation}
between rim points of the incidence graph, otherwise avoiding
the rim. Take $K_0$ a sufficiently large absolute constant,
say $10^6$. Use shortest paths for each pair with other rim
vertices forbidden. The two resulting simple cycles have
lengths $p_1,p_2$ obtained by adding $l$ to the two interval
lengths. Mark all private vertices of the splitting path as
public. Process connected pieces separately, retaining just
the subsequence of their ports if needed. A component
separated by the cut touches some port by connectedness.
The sum of the perimeters for one side is at most its cycle
length. The inequality $p_1^2+p_2^2<p^2$ shows that only
polynomially many pieces and split vertices arise. A single
port or a component without ports just gives a small piece.

In an unsplit large disk a rim-to-rim walk of length $\ell\le20D$
has rim distance at most $100\ell$. Split at rim visits and apply
the triangle inequality. Use the levels from the outside point
$x$ of Lemma~\ref{mc:lem:rectangle}. Fix a shortest-path forest
rooted at all gap faces. At each port break ties by taking either
outermost incidence as its parent edge. Both lead directly to
adjoining gaps. From level $j\ge1$ the path to the root has length
$2j-1$ and visits levels $j,j-1,\ldots,1$ once each. The step
from $t$ to $t-1$ uses a face of value $t-1$.

\begin{lemma}[Central chain]\label{mc:lem:central}
There are disjoint nested cycles $C_2,\ldots,C_D$ of the
plane graph, one at each indicated level. For each $j$ there
is a family of internally disjoint descending paths from
$C_j$ to distinct gap faces, with successive feet at distance
$O(j)$ in circular order on the rim. They meet all preceding
cycles once each. All the choices are independent of payments.
\end{lemma}

\begin{proof}
Give each vertex of level at most $D$ its gap label in the
forest, with the coordinate modulo $p$ along the rim. For
any two such vertices on a common face, their labels have
circular distance at most $400D$ by the walk bound. For
levels at most $j$ the same proof gives $400j$.
On each directed edge with both ends labelled use the signed
shorter increment of the labels. On a face avoiding $x$ of
value below $D$ the increments sum to zero, since all labels
there lie on one short interval.

At the outer spokes there is a small convention. Each gap
has its own outer face containing $x$ in the augmented map.
Along the part of its boundary between the two consecutive
ports, off the spokes, every label is within $200$ rim steps
of that gap. Thus the increment sum along that walk is the
difference of the two port labels in coordinates local to
the gap. On going around all gaps these differences sum to
$p$ up to sign, since a port label is within $200$ of either
adjacent gap and the same lift occurs at a shared port.
This argument allows repeated vertices and edges in the
facial walks. Cancellation over the low faces now shows that
some high-component cycle at level $D$ has nonzero winding
of its labels. Take it for $C_D$ and use its ancestor
components for the other $C_j$.

Descending paths from $C_D$ meet each ancestor cycle at
the corresponding level. To see this, the face of a
descending step between levels $t$ and $t-1$ has value
$t-1$. Consecutive such faces are connected at the lower
threshold through the cyclic star of their common vertex.
At the step leaving a high component the common vertex
lies on its boundary cycle. There are no other visits to
that level. The same argument applies starting at $C_j$.
The labels on $C_D$ have no circular gap larger than $400D$
by nonzero winding. They persist on every ancestor. On
$C_j$ no two consecutive vertices have labels at circular
distance more than $400j$. A gap larger than $400j$ would
therefore allow the labels of $C_j$ to be read in a linear
interval, using the complement of the gap. To bound its
size more directly, choose one descending path for every
distinct label of $C_j$. Different labels use disjoint
forest paths and their cyclic order agrees with that of
their feet. The same order property applies to any choice
of representatives of distinct labels. Hence occurrences
of distinct labels form consecutive circular blocks. Otherwise
an occurrence of one label separated from another of its
occurrences on both sides by other labels would separate
those other paths from their feet on one side of the
resulting fork. Equivalently, a tree joining both occurrences
and the common foot cuts off the intervening interval on
one side from the outer rim. Thus successive feet are
adjacent labels somewhere on $C_j$ and their shorter
distance is at most $400j$. A gap using the longer distance
is excluded by the $400D$ bound already proved. There
are at least three feet by the choice of $K_0$.
\end{proof}

\subsection{One set of guesses at a level}

Choose regularly spaced start levels $i$ between
$\lceil s^\alpha\rceil$ and $D/2$ with spacing $w+2$,
where $w$ is a constant large enough for
Lemma~\ref{mc:lem:rectangle}. Use the closed annulus between
$C_i$ and $C_{i+w-1}$, including every side branch in
that annulus. Distinct chosen annuli are vertex-disjoint.
Use the descending paths from $C_{i+w-1}$ as spokes,
stopping at the first rim contact. Truncation at a port
removes just the last edge, one rim step by the tie rule.
The parts of the spokes outside the inner cycle
divide the surrounding disk into sectors. Each has two
spoke sides of length $O(i)$ and an outer interval with
$O(i)$ ports. The inner arc of a sector may be arbitrarily
long.

For a set $X$ of private payments, let $x_i$ be its number
in this annulus. Flag every sector whose closed portion of
the annulus meets $X$. There are at most $2x_i$ flags. For
a trial of $i,x_i$ and the flags forbid all payments in
the closed annular portion of each unflagged sector.
Discard incompatible trials. Each maximal consecutive run
of unflagged sectors forms a rectangle in the annulus,
using two spokes for its sides and the corresponding arcs
on all the cycles as rows. Its side portions meet the
drawing just at the stated levels. Use
Lemma~\ref{mc:lem:rectangle}. With no flags use the closed
Theorem~\ref{mc:thm:band} instead. With every sector flagged
there is no reduction.

Cut the modified graph at the separators obtained in
the runs and at the two full spokes bordering each run,
and omit the fixed extra vertices from the separation.
Put the material inside and on $C_{i+w-1}$, and the entire
flagged sectors, on the far side. In each run assign the
part reachable from its outer row off the cut to the near
side. Assign the rest of the rectangle to the far side.
Material outside the annulus in unflagged sectors is near.
Contacts on the rim belonging to the far side are exposed
there. Common vertices of the sides are exposed everywhere
they occur. At a run end one can simply expose the entire
spoke, including the vertex on the inner cycle. If all
sectors are flagged the far side includes the whole disk.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.03cm,y=1.03cm, line cap=round,
 every node/.style={font=\footnotesize}]
\begin{scope}[shift={(3.35,3.25)}]
\fill[teal!6] (0,0) circle (2.92);
\fill[teal!13] (0,0) circle (1.92);
\fill[rust!20] (0,0) circle (1.47);
\foreach \a/\b in {18/51,183/239}{
  \fill[rust!20] (\a:1.45)--(\a:2.92) arc(\a:\b:2.92)--(\b:1.45) arc(\b:\a:1.45);
}
\foreach \r in {1.47,1.62,1.77,1.92}
  \draw[teal!65!black,line width=.45pt](0,0)circle(\r);
\foreach \a in {18,51,88,117,139,183,207,239,262,308,340}{
  \draw[ink!55,thin] (\a:1.47)--(\a:2.92);
}
\foreach \a in {18,51,183,239}{
  \draw[rust,line width=1.25pt] (\a:1.47)--(\a:2.92);
}
\draw[ink,thick](0,0)circle(2.92);
\foreach \a in {0,9,...,351} \fill[ink](\a:2.92)circle(1.18pt);
\foreach \a in {30,215,228}{
 \fill[white] (\a:1.7) circle(4pt);
 \draw[rust,line width=1.05pt] (\a:1.7) ++(-2.4pt,-2.4pt) -- ++(4.8pt,4.8pt)
   (\a:1.7) ++(-2.4pt,2.4pt) -- ++(4.8pt,-4.8pt);
}
\node[text=rust] at (0,0) {far};
\node[text=teal!70!black] at (102:2.41) {near};
\end{scope}
\draw[rust,very thick] (7,5.38)--(7.5,5.38);
\node[anchor=west] at (7.68,5.38) {exposed spoke};
\draw[rust,line width=1.05pt] (7.25,4.57) ++(-2.4pt,-2.4pt)--++(4.8pt,4.8pt)
 (7.25,4.57) ++(-2.4pt,2.4pt)--++(4.8pt,-4.8pt);
\node[anchor=west] at (7.68,4.57) {annular payment};
\fill[teal!13] (7,3.58) rectangle(7.5,3.90);
\draw[teal,thin] (7,3.58) rectangle(7.5,3.90);
\node[anchor=west] at (7.68,3.74) {intact arc};
\fill[rust!20] (7,2.75) rectangle(7.5,3.07);
\draw[rust,thin] (7,2.75) rectangle(7.5,3.07);
\node[anchor=west] at (7.68,2.91) {far side};
\node[align=left,anchor=west,text width=5.36cm,text=ink]
at (6.97,1.42) {Two flagged runs expose four full spokes.
All other spokes are used only for joining nearby sectors.};
\end{tikzpicture}
\caption{A trial at depth $i$. Only the indices of the
flagged sectors are guessed. The crosses illustrate one
solution giving these flags. Each intact run contributes
a bounded cut in addition to its two full spoke sides.}
\label{mc:fig:sectors}
\end{figure}

We record three properties.
\begin{enumerate}
\item The far side has $O(i(1+x_i))$ exposed names,
including the extra vertices. Its names can be read in
$O(1+x_i)$ lists from Lemma~\ref{mc:lem:ordered}. Use the
outer port intervals of the flagged sectors, the spokes
at the run ends and a singleton for each remaining cut
vertex. Assign duplicated endpoints only once. Edges for
the lists can be drawn along the rim and the disjoint
incidence paths. Hence the augmentation is planar apart
from the fixed extra vertices. All gates of a run not on
a side count only constantly many singletons.
\item The near side splits further along all its spokes.
Each single sector has only $O(i)$ exposed vertices, counting
its two spokes, its ports and the constant gate set of
its run. Indeed the full inner cycle was assigned far.
All remaining edges still lie in the original drawing.
There are $O(b+1)$ sectors, independently of the length
of a single annulus. In particular one does not need a
bound on the depth of any side branch.
\item For a fitting trial $X$ remains feasible with exactly
the old exterior and boundary mask. Every feasible replacement
obeying the protections lifts with the same payments.
All changes in a run were in its protected material.
Other runs have disjoint interiors, and the tests in
Lemma~\ref{mc:lem:rectangle} allow all material outside.
\end{enumerate}

These properties include the possibility of a vertex on
a separator that originally could be paid for. In a split
we treat it as a common name. A payment there is recorded
only once. Edges on a common set may be assigned to either
side. The extra vertices are always declared public.
For $b\le s^{O(1)}$, describing the trial requires
$O((1+x_i)\log s)$ bits and no vertex identities in
the long arcs. The code for one far response needs
\[
          O\bigl(i(1+x_i)+(1+x_i)\log s\bigr)
\]
bits by Lemma~\ref{mc:lem:ordered}. The constants are
independent of $s$. This bound concerns the number of
different codes. Computing witnesses of all required
kinds is a separate task.

\subsection{How many original sites does a disk need?}

\begin{theorem}[Disk menus]\label{mc:thm:diskmenus}
In the setting of this section let $s=r+2$ and
$b\le s^{O(1)}$. For any $\theta>0$ the \emph{size and
coverage} requirements of $\mathsf L$ hold for disks.
If the width is polynomial in $s$, such menus can be found
in $2^{s^{O(1)}}N^{O(1)}$ time. For the stronger time
requirement in $\mathsf L$ it suffices to compute the following
tables efficiently. On the single-sector and far subgraphs
above and the small unsplit disks, for all exposed masks return
actual witnesses sufficient to replace each affordable
response by an equivalent one of no greater cost. It suffices
to have a table procedure with time $2^{o(s)}N^{O(1)}$.
The call on the far side will only use
$O(s/\log s)$ names in $O(1+s^{1-\alpha})$ lists.
\end{theorem}

\begin{proof}
After the splits in \eqref{mc:eq:shortcut} retain all public vertices as possible
sites when eligible. There are polynomially many terminal disks.
Payments on a shared vertex are fixed when processing those disks.
On a small disk take all the witness sites after keeping the
cheapest response per code. There are only $2^{O(D\log s)}$
codes even using singleton lists. The same applies to
a single near sector for each trial. We will take a union
of these sets over all tried descriptions. The only
choices needing more care are the far responses.

For each of the disjoint annuli in a single terminal disk let
$T_i$ count the private payments on or inside $C_i$. In
particular $T_i-T_{i+w+2}\ge x_i$ when both indices occur.
The following two choices of rate are useful.
\begin{enumerate}
\item A first list, with no settlements, has size
$2^{O(s/\log s)}$. Use a level with
$i x_i\le C s/\log s$, by summing $x_i$ and using
$\sum_i 1/i=\Omega(\log s)$. There are
$2^{O(s^{1-\alpha}\log s)}$ possible descriptions.
Take all far witnesses, one cheapest per code. This gives
the stated size by the bound on ordered labels.
\item To get the more restrictive menu, choose a small
constant $\xi>0$. For explicit control of the running time,
use levels only with $i x_i\le C_\xi s/\log s$.
Among these try all levels with this bound, and all their
flag patterns. There is either a tried level satisfying
\[
                        i x_i\le \xi T_i
\]
or a tried level with $i x_i=O(s^{1-\nu})$ for a fixed
$\nu>0$. Indeed the untried levels have total reciprocal
weight at most $\log s/C_\xi$. Choose $C_\xi$ large enough
that in each of the two ranges split at
$s^{(\alpha+\beta)/2}$ the tried levels still have
reciprocal weight $\Omega(\log s)$. If the first inequality
always fails then at tried levels the remaining mass
decreases by at least the factor $1-\xi/i$. Through the
first range the product is $O(s^{-\nu})$ for a constant
$\nu>0$. In the second range averaging gives the second
alternative.
\end{enumerate}

For each tried far response count in $j$ all its payments
private to the terminal disk, including payments on its
shared names. Include these payments in an option as a
settled set. Rim and extra names are never in that set.
Keep the trial for this cost only when
\[
             i x_i\le 2\xi j+O(s^{1-\nu})
\]
with a sufficiently large fixed constant. For coverage
use a cheapest response for the actual exterior. A sector
or far table may replace its private part without changing
the mask at common names. Any strict saving would lift
through the protected modifications, contradicting minimality.
All payments counted by $T_i$ except possibly the $x_i$
in the closed annulus are on the far side. Consequently
$j\ge T_i-x_i$, which proves the cost filter for the
first alternative, and the second is immediate.

At every $j$ this gives at most
$2^{O(\xi j)+O(s^{1-\lambda})}$ choices in a terminal disk,
for some $\lambda>0$. This uses $\alpha>0$, $\beta<1$,
the description bound and the ordered-label codes.
Take $\xi$ sufficiently small compared to $\theta$.
Keep all sites of the options with $j\le s^{1-\lambda/2}$
in one common pool, together with the public sites and
all single-sector and small-disk witnesses. Its logarithmic
size is $O(s^{1-\lambda/2})$ after decreasing $\lambda$
if needed. At most $O(s^{\lambda/2})$ terminal disks can
use a larger option. Guess their indices and costs, and
choose one such response in each. Their settled sets
are disjoint. The index and cost guesses take
$O(s^{\lambda/2}\log s)$ bits. The total additive
$O(s^{1-\lambda})$ terms for the chosen options are
$O(s^{1-\lambda/2})$. Delete settled sites from the common
pool for the resulting pair. Processing the disks successively
preserves coverage because all shared decisions stay fixed.
This proves both cardinality bounds with some $\delta>0$.

Only the first, unfiltered bound $C_\xi s/\log s$ is needed
on the tables requested, even when counting a smaller set
of surviving entries. The number of calls is polynomial
times $2^{O(s^{1-\alpha}\log s)}$. A supplied polynomial
width allows the elementary dynamic program of
Proposition~\ref{mc:prop:low}, with its ordinary, larger exponent,
on each subgraph. It suffices to encode the returned actual
witnesses by Lemma~\ref{mc:lem:ordered} and prune equal codes.
This proves the stated computation and the faster conditional
version.
\end{proof}
\section{From scattered labels to disks}\label{mc:sec:scatter}

Here the drawn graph is planar, possibly with a fixed number
of extra public vertices. The planar labels can be anywhere.
In this section and the next we allow the cap $t$ to range
from zero to $s$ for one common large $s$. All degrees of
polynomials in $s$ are fixed. Keep the same $\alpha,\beta$
in every call, with $0<\alpha<\beta<1/8$. Write
\[
          L=\log s,\qquad U=s^{1-\alpha/3}.
\]
A table is \emph{sufficient} if for every mask and every
private response within the cap whose survivor is in $\cC$,
it contains an equivalent response costing no more. We use
equivalence for membership under all gluings with that
same mask.

\begin{lemma}[Preliminary list]\label{mc:lem:prelim}
On a plane graph with polynomially many scattered labels
and fixed extra public vertices, a list of at most
\[
                 M_t=2^{C(t/L+U)}
\]
eligible vertices suffices to preserve a no-more-expensive
equivalent response for every mask and every response within
the cap with survivor in $\cC$. It can be obtained by
$2^{O(U)}$ calls to sufficient tables on subgraphs with
the same cap, plus work polynomial in $N$ and $M_t$.
Each call retains only previously eligible private vertices.
Its boundary consists of $O(t/L+U)$ names in $O(U)$ ordered
lists with simultaneously drawable order edges in the plane,
apart from the fixed extra vertices. Here and below a bound
on the number of calls is independent of $N$.
\end{lemma}

\begin{proof}
Group components without a label into one problem with
just the fixed extra vertices. There are only polynomially
many other components. First work in a connected component
with labels. Use one label as the root $x$ for the face
levels in Lemma~\ref{mc:lem:rectangle}, without adding spokes.
The high components give a rooted tree by containment.
Mark the root and, for each label of level $j>0$, the
component at level $j-1$ containing all its incident faces.
These faces are connected at that threshold. Keep the
subtree leading to these marks. Split at the marks and
branching points. There are polynomially many chains of
unmarked unary nodes. Ignore a constant number of levels
at each end of a chain to avoid any label on its cycles.
Different chains now have disjoint closed annular regions.
Indeed the two sides of a chain are bounded by its
first and last retained level cycles. Distinct branches
have disjoint high sides at the first level where they
separate. Successive chains on a branch have an unused
level between them.

For each chain longer than a sufficiently large multiple
of $t+1$, reserve $t+1$ disjoint constant-length bands at
\emph{each} end, with a gap between the two reserves.
Use just one common index in $\{1,\ldots,t+1\}$ for all
reserves on all chains. Each payment spoils at most one
index. Hence one trial forbids no actual payment when the
selected closed bands are protected. Use
Theorem~\ref{mc:thm:band} on all selected bands. At each cut
take an inclusion-minimal separator between the two end
rings, off the extra vertices. All its vertices have
neighbors in each of the two components containing the
rings, by minimality. If the order is zero no contacts
are needed. The portion between the two cuts of any long
chain is treated as a separate table problem with constantly
many contacts. Retain every eligible separator vertex as
a public candidate. The same construction works with
disconnected components left off the two ring sides,
assigning these consistently, for example to the middle.
No attached component off a cut has a neighbor in another
component except through the cut and the extra vertices.

In the remaining pieces the labels and cut contacts can
be linked by incidence walks of polynomial total length.
Here are details relevant to very long side branches.
Use a shortest descending walk from each label to $x$.
Its visit to a level follows the ancestor chain of its
mark. Each skipped chain thus has one of these walks
crossing its two selected bands. In the component retained
at one end of the chain, the opposite ring and its
component up to the separating cut have been removed.
The cut vertices lie along a common face there, by the
neighbor property just proved. The original walk up to
that removed side reaches the same face, since erasing
connected material merges its incident faces. For this
assertion use the walk from the retained extreme ring
towards the other extreme of the selected constant-length
band. Every visit to removed material can be projected
onto the merged faces, and every erased edge is a
permissible shortcut in the incidence drawing. One can
stop at the first visit to the opposite ring's component.
For an inner retained piece use the walk backwards.
Consequently each retained stretch between successive
cuts, or between a cut and a label, uses only polynomially
many levels on these walks. At a branching point use the
common descending forest of the original labels, so walks
coincide after merging. Detached components can be
considered separately by projecting the walks to each
component. This gives the claimed polynomial bound,
with no bound on the lengths of rings.

Cut along a plane tree of incidence walks joining the
remaining contacts in a component, marking its graph
vertices. A spanning tree of the union suffices.
Use a pendant arc for a lone contact. The resulting disk
has polynomially many ports, including the copies made
by the cut. Repeated ports denote one actual vertex.
All splitting and protected modifications in the disk
argument take place before gluing back the rim. The
interiors modified in the proof are away from all port
occurrences. Use actual names for common vertices in
every table. Equivalently, take the corresponding
subgraphs of the original sphere after the edge deletions.
The identification at the rim occurs in the exterior
of every modified band.

Use the first list in Theorem~\ref{mc:thm:diskmenus} with
$i x_i\le C' t/L$ and the same absolute range of levels
in terms of $s$. If $t=0$ no eligible vertex is needed.
There are $2^{O(s^{1-\alpha}\log s)}$ descriptions. A
far table has $O(t/L+D)$ names in $O(1+t/s^\alpha)$
ordered intervals and singletons. In the present construction
a rim interval may revisit the same vertex. The order
coding for this case is given in
Lemma~\ref{mc:lem:walkcode} below. The descriptors in this
use have just one layer of walks. The near table sizes
are $2^{O(D\log s)}$. The polynomial factors in $s$,
the number of descriptions and the witness lengths fit
the bound $M_t$ for a sufficiently large fixed $C$.
Use the union over all descriptions and common indices.
A fitting trial preserves all tests. Replace responses
one piece at a time with the same common decisions and
lift through the protected modifications. This gives the
stronger assertion for each original equivalence class.
\end{proof}

\subsection{Encoding a walk that returns to a label}

\begin{lemma}[Plane walk code]\label{mc:lem:walkcode}
In the planar case of Lemma~\ref{mc:lem:ordered} allow repeated
visits to a label and layers of walks. Let $z$ bound the
total number of vertex occurrences in the walks, including
all singletons, and $p$ the number of walks. Use $d$ layers.
Represent the consecutive steps by auxiliary plane edges
drawn together with the actual plane graph. Parallel copies
are allowed. At each vertex within a layer the consecutive
entering and leaving edge ends are paired without crossing
in their cyclic order. Assume the prescribed lists of
label occurrences recover all labels, including absent ones.
Then the code bound is
\[
             O\bigl((z+1)\log(d+2)+p\log(z+2)\bigr).
\]
A fixed number of extra public vertices with arbitrary
incidences off the plane is allowed.
\end{lemma}

\begin{proof}
Use the star description in Lemma~\ref{mc:lem:ordered}.
For the planar part do the contractions in the given
drawing, retaining the auxiliary edges and their order.
The extra vertices are public and can be included among
the contacts throughout. Their edges to public vertices
and stars take a constant number of flags per vertex.
The star graph in the plane has size $O(z+1)$, counting
all copies of the auxiliary edges.

An embedded plane multigraph with $m$ vertices and edges
in total can be described in $O(m+1)$ bits, including a
rotation at each vertex. In each connected component mark
a spanning tree, encode it as an ordered rooted tree and
take a thin neighborhood of it. Record the counts of the
other edge ends in the successive corners of its tour in
unary. The other edges pair those ends without crossing
in the complementary disk, so balanced parentheses suffice.
Isolated vertices and component breaks cost linear space.
The original tree corners and these pairs determine the
rotations. This is also a polynomial-time encoder. Use
edge colors for layers and directions. For each rotation
restricted to a layer encode the partial noncrossing matching
by parentheses and unmatched symbols with a fixed first
position. Specify the first oriented edge of each walk or
the vertex index of a singleton. Reading these walks assigns
the prescribed names. This proves the bound.

In particular, the rim walks of separate cut disks can be
drawn one just inside each respective disk along its cut,
passing through its boundary vertices. For consecutive
visits around a boundary the pairing is within the corresponding
sector at each vertex. Spoke lists can be put in a separate
layer, using the same incidence arcs, with parallel copies
if needed. Shared endpoints do not require matching two
walks to each other. A previously drawn auxiliary edge
can be used as a boundary by drawing a new edge alongside.
\end{proof}

\subsection{Why a bound on the number of active sites helps}

\begin{lemma}[Merging lists]\label{mc:lem:merge}
Suppose a polynomial-width decomposition in terms of $s$
is given and there are $m$ currently eligible sites.
The construction of Lemma~\ref{mc:lem:prelim} can be performed
with $O((m+1)2^{O(U)})$ requests to tables with at most
$3M_t$ eligible sites each. All calls still have cap $t$.
The resulting list has size at most $M_t$.
\end{lemma}
\begin{proof}
Root and binarize the decomposition. Give each eligible
vertex its highest bag as home. Retain the root, the home
nodes and their lowest common ancestors. There are $O(m+1)$
retained nodes, each with at most two nearest retained
descendants. At a retained node take the subgraph below
it with its adhesion to the parent in the original tree
as boundary and all the original labels present there
also public. At the root only the original labels are
public. The home assignment makes the private sites a
disjoint union of the private sites at the two nearest
retained descendants and sites homed at this node.
Indeed no other node between has any home, and a vertex
present above the subtree is on its adhesion. The extra
vertices, if any, are always public.

From the bottom up retain eligibility just on the two
previous lists and the newly homed sites. Apply
Lemma~\ref{mc:lem:prelim} once at this node. There are at
most $2M_t$ old names and a polynomial number in the
current bag, hence at most $3M_t$ for large $s$.
Replacements at a child keep the whole adhesion fixed and
preserve equivalence in every exterior, hence also in
every exterior of the parent. The stronger coverage
claimed in Lemma~\ref{mc:lem:prelim} therefore composes.
All subgraphs are actual subgraphs with the old edge
restrictions. In applying this preliminary list construction
we may ignore any auxiliary order edges from a previous
request, keeping their labelled vertices as boundary
where present. Only the actual graph and the names matter
for its replacements.
\end{proof}
\section{A plane table calculation}\label{mc:sec:plane}

We give the recursive calculation for the plane drawing used in
Section~\ref{mc:sec:scatter}. This section does not assume that
a general excluded-minor graph has such a drawing. In particular
the treatment of an arbitrary number of vertices in a vortex
is not a consequence of the calculation.

\begin{theorem}[Plane pieces]\label{mc:thm:planetables}
Suppose deleting a fixed set of extra public vertices leaves a
given plane drawing. Allow arbitrary protected vertices. For
a supplied decomposition of polynomial width in $s=r+2$ and
polynomially many public labels anywhere in that drawing, the
requirements of $\mathsf L$ hold. A sufficient table with
a fixed number of labels can be found in
$2^{O(s\log\log(s+2)/\log(s+2))} N^{O(1)}$ time.
\end{theorem}

The aim is to implement the table requests of
Lemma~\ref{mc:lem:prelim}. Keep $s,L,U$ there unchanged through
the recursion. A call has cap $t$, and its old names, including
absent placeholders, are described by the walks of
Lemma~\ref{mc:lem:walkcode}. Write $z$ for their total length in
occurrences. Keep the walk edges in the drawing for geometric
purposes, with parallel copies if needed. They are \emph{never}
used to test the forbidden minors. A constant number of extra
vertices are always outside this convention and included in
every table. We balance just the actual private payments,
not the number of old labels. We shall bound the effect of
copying these labels separately.

\subsection{Choosing three paths}\label{mc:sec:tripod}

First use Lemma~\ref{mc:lem:merge} if the number of eligible sites
exceeds $3M_t$. Its requests are made directly to the following
restricted calculation on at most $3M_t$ sites, at the same cap.
Thus at this stage no same-cap request has to do list merging
again. The main calculation can also be run on the resulting
list. The cases $t\le 1$ are immediate by enumerating the
private choices and masks and keeping the cheapest actual
response per code. In each calculation ignore loops in
the auxiliary walks by omitting consecutive equal names.
Work separately on the connected components of the augmented
plane graph. Each old walk belongs to one component. Join
the component answers at the fixed extra vertices, using
the old names as boundary and retaining only costs within
the cap. A component with no eligible site needs only
the masks, and causes no recursive request.

Fix a connected component containing eligible sites. Choose
any root vertex $x$. In its vertex--face incidence map take a
shortest-path tree rooted at $x$. Include all corner incidences,
also at repeated visits to the same face. Adding the original
edges gives a triangulation with one triangle on either side
of each original edge, with face points as additional vertices.
The case of an isolated vertex is immediate. The duals of the
edges outside the tree form a tree on the triangles. Indeed
there are just enough edges by Euler's formula and no dual
cut avoids them, as such a cut would give a primal cycle in
the tree.

Home each eligible vertex at an incident triangle. Give a
triangle the number of homed payments of a response we seek.
A centroid triangle $\tau$ in the dual tree leaves at most
$\lfloor t/2\rfloor$ payments in every component. We need
try only $O(M_t)$ possibilities for $\tau$. Root the dual
tree anywhere and take the homes of all eligible vertices
and their lowest common ancestors. Some weighted centroid
belongs to this set. A centroid off the spanned subtree
can be moved to it, and one internal to a suppressed
unweighted path can move to an endpoint, since the two
directions along that path had equal weight. For zero
total weight any home works.

Draw the three paths in the incidence tree from $x$ to
the corners of $\tau$ and include its three edges. Call
their union the cut drawing. Each path uses at most one
original vertex at each distance level. Cutting the sphere
there gives disks, retaining repeated occurrences of vertices.
Apart from $\tau$ their open triangles are the components
of the dual tree minus $\tau$. To check this, all dual-tree
edges inside each component avoid the cut drawing. All
primal tree edges outside the drawing are in hanging trees,
so crossing one cannot join distinct regions, as one can
go around its hanging subtree. A counting check gives
the same statement by Euler's formula. Thus a vertex
strictly in a disk accounts only for payments homed in
that component. Vertices on the cuts will be handled by
a joint calculation.

\subsection{Very long paths}\label{mc:sec:trim}

The paths could have length of order $N$. We explain how
to keep only $O(s+z+1)$ levels of them. Along the path of
high components containing the face point of $\tau$, use
the nested cycles defined in Lemma~\ref{mc:lem:rectangle}.
Omit a constant number of levels at both ends. Each of
the three paths crosses each retained cycle in one vertex
and otherwise stays on its respective sides. This follows
from the descending-step argument of Lemma~\ref{mc:lem:central}.
The three vertices of $\tau$ differ in level by at most one,
using the minimum incident level at a face point.

Give each eligible site a position in this chain according
to the last cycle on or inside which it lies. Include
also positions before and after the chain. Let $j$ be
the first cycle with at most $\lfloor t/2\rfloor$ payments
on or inside, allowing a formal last position if necessary.
Changes occur only at eligible sites. Thus there are only
$O(M_t+1)$ guesses for $j$, even when most levels have
no possible payments.

Immediately before $j$ take a reserve of $s+z+1$ disjoint
bands of fixed sufficient length and immediately at or after
$j$ another such reserve. If too few levels exist on one
side use no cut there and keep the whole short side.
Try one band per available reserve avoiding all old labels,
protecting its closed annulus. A choice also missing all
payments exists. It contains no auxiliary order edge because
the ends of every such edge are old labels and no edge
can cross a rim cycle. Apply Theorem~\ref{mc:thm:band} there.
Use a minimal constant cut and separate the part towards
the root in the first band and the part towards $\tau$
in the second band. Each separated side has at most
$\lfloor t/2\rfloor$ private payments on the desired trial.
This uses the strict inequality before $j$, and the
fact that there is no payment anywhere in a selected
closed annulus. Give each separated side a recursive
table request with this reduced cap, including the cut
vertices as additional singleton labels. Keep just the
old walks belonging to that side. There are no old names
in the buffer annuli. The cuts and their masks are
handled at the join.

For precision, each separated side contains its entire
extreme ring and everything beyond it. In the selected
band put with this side the components reaching that
ring off the cut. Put the rest with the middle and
include the cut on both sides. Omit the extra vertices
in this definition. All edges in the middle calculation
belong to the closed region between the two \emph{removed}
extreme rings, with no vertices on either removed ring.
Keep the original cut drawing as a topological subdivision
of this region, continuing its rays through the empty caps.
These continuations introduce no ports. Equivalently, keep
the original disks between the three paths and erase
from each disk all the separated material. Keep ports only
where the retained drawing actually meets a ray, with a
constant number of empty corners if needed. Every private
payment off the rays in a resulting disk still belongs
to its old dual component. In particular a joint calculation
is not needed on an unbounded number of old levels.

We give a detail on distances needed for the next step.
There is an integer coordinate on the remaining drawing
with the following properties.
\begin{enumerate}
\item There are $O(1)$ initial rim occurrences at any
one coordinate, counting all the disks together.
\item Consecutive rim occurrences, and two vertices incident
to a common region within any disk, differ in coordinate
by at most a fixed constant.
\end{enumerate}
Use the original level, clamped to the interval between
the retained ends of the two modified bands. Where a cut
was not needed use the corresponding original end of the
paths, allowing a constant extra margin at $\tau$.
In the annulus at a trimmed end, all of its material can
instead be assigned the coordinate of the retained ring.
This latter convention includes deep side branches of
that annulus. The intact retained ring separates this
material and the emptied cap from all other levels.
Elsewhere a face has span at most one. Cutting a face
by the paths cannot increase its span. Along each path
only constantly many levels lie in a modified annulus,
so only constantly many ray occurrences can be collapsed
by this assignment. The original rays traverse consecutive
levels. If a port is missing along a ray, this happened
only in a modified constant-length band or in the deleted
prefix or suffix. The two sides of the latter meet through
the same empty cap, at the same clamped level. This proves
both properties, including the cases of zero or one trim.

\subsection{The joint calculation on the remaining rays}\label{mc:sec:joint}

The disks now have polynomially many ports. The elementary
splits \eqref{mc:eq:shortcut} can be used even if only a few old vertices are
paid for near the rays. We need control on the \emph{arrangement}
of the resulting problems. An arbitrary partition with small
individual interfaces would not suffice.

Keep the full sequences of port occurrences on the rays.
For this use one may close a disk along its rim by temporary
edges connecting consecutive occurrences. These edges are
drawn in a free rim strip. They serve only for distances
and connectedness, are incident only to ports and are never
used as actual edges. When cutting again, keep the full
sequence along each cut. Components missing the entire
rim can be handled separately by a single recursive call
per disk on their union, with cap $\lfloor t/2\rfloor$,
since no private site there lies on a ray. They are disjoint
also in the drawing with the old order edges present.
They can be inserted as separate components for coding.
All other components of a child meet its boundary, since
vertices leaving the previous drawing are accessible
only there. A disk with fewer than three port occurrences
can go directly to the small-disk case. Graph vertices
that occur repeatedly on rims retain their common actual
name. A face of the incidence drawing at a cut can be
split into sectors, using a different occurrence in each
resulting disk.

Give a new point on a cut its original vertex coordinate,
or an incident coordinate if it is a face point. The
change along any incidence edge or consecutive rim step
is bounded by an absolute constant $c_0$. In fact before
the splits, draw the cut paths along the incidence
corners of the full map. The new faces are restrictions
of old faces, except for the rim strip, where successive
corners have bounded difference. At subsequent splits
one can work in the same incidence map restricted to the
closed sides of the splitting paths, duplicating face
points along the paths. To see why no accumulated error
is necessary, a face point on a simple cutting cycle
has one interval of corners on each side. Each nonempty
interval remains a sector at the same face point, with
its same coordinate. No step merges two different old
faces. Temporary rim edges can also be drawn along the
two corner arcs of a new gap without changing the sector
inside that gap. Thus for a new rim interval of length
two the difference of its endpoint coordinates is bounded
by two original incidence steps. The temporary edges
themselves can be omitted from the incidence map once
the boundary cycle has been specified. This reasoning
retains the bound independently of the number of splits.

\begin{lemma}[Local count]\label{mc:lem:localcount}
In an interval of $O(D)$ successive coordinates, all terminal
rims from \eqref{mc:eq:shortcut} have a total of $O(D^2)$ occurrences.
The same bound holds for the splitting paths counted at
creation.
\end{lemma}
\begin{proof}
For an integer $q$ give an occurrence of coordinate $v$
weight $\exp(-|v-q|/(A D))$ with $A$ a sufficiently large
constant compared with $c_0$. The original rims have
total weight $O(D)$ by the first coordinate property.
For a split of length $l\le20D$ write $a,b$ for the two
old interval weights with the endpoints divided equally.
Write $c$ for the new path weight counting its endpoints
at half weight. The two child weights are $a+c,b+c$.
Within the first $20l$ steps of either interval from an
endpoint, the weights are within a factor two of its
weight, by the bound on changes. The new path weights
obey the same comparison. Use the endpoint of greater
weight. By \eqref{mc:eq:shortcut} both intervals have at least $100l$
steps, so $a,b\ge4c$. Therefore
\[
       (a+b)^2-(a+c)^2-(b+c)^2
                   =2ab-2c(a+b)-2c^2\ \ge\ c^2.
\]
Sum over the recursion. The sum of the squared final
weights plus the squared path weights is $O(D^2)$.
Every occurrence within $O(D)$ of $q$ has weight bounded
below by a positive constant, also at half weight.
Hence the number in question is $O(D^2)$.
\end{proof}

Use Section~\ref{mc:sec:disk} on all large terminal disks.
Count as damage every old name in addition to each actual
payment. Include also the bounded cut vertices of the
trimming step. For each level $i$ sum the number $x_i$
of damaged positions in the indicated annuli across
\emph{all} these disks. They are disjoint away from rims
and contain no rim positions. Hence
$\sum_i x_i\le t+z+O(1)$. Try a common $i$ and all
flags satisfying
\begin{equation}\label{mc:eq:flags}
            i x_i\le C_0(t+z+1)/L,\qquad
            \#\text{flags}\le 2x_i.
\end{equation}
Some such trial fits. Use a large enough constant $C_0$.
In particular a reduction through an unflagged rectangle
or a completely unflagged annulus never uses a fictitious
edge on a fitting trial. Explicitly reject a trial with
any old label in its protected annular material.
There are $2^{O(U)}$ trials whenever $z=O(s)$.
The disk operations do not interfere with the additional
labels or the earlier protections.

The following names are carried throughout the calculation.
\begin{itemize}
\item Keep all old labels with their auxiliary walks, the
trim cut vertices and the fixed extra vertices.
\item In each disk with a flag keep all exposed names of
its far problem, including the rim intervals of its flagged
sectors, the spokes at the ends of runs and the gates.
\end{itemize}
The added description has $O((t+z+1)/L+1)$ occurrences
and $O(1+x_i)$ walks. Use the drawing conventions of
Lemma~\ref{mc:lem:walkcode}. In particular the flagged rim
intervals in the terminal disks can be read along the
actual cut sides in their respective sectors. The sum is
over disks \emph{with} flags, so no term proportional to
the total number of terminal disks occurs here.
These auxiliary edges avoid the old auxiliary edges,
which participated in the incidence drawing. Keep their
respective layers distinct. The new walks can be included
even when only a subset of their labels is used by a
particular subgraph. The others can be carried as isolated
placeholders.

Each small disk, each near sector and each far piece is
now one table problem. Give it the actual edges belonging
to it, the common names and its own boundary. Other than
the common names it has $O(D)$ boundary occurrences, coming from
a small rim, the two spokes and short outer interval of a
sector, or a constant number of gates in an entirely
unflagged disk. Give these new names singleton walks.
Every private payment is off the original rays, and in
one of the original open disks. It follows that the
tables can all be requested with cap $\lfloor t/2\rfloor$.
A payment at an exposed vertex is handled by the joint
calculation. In a flagged sector the two adjacent flagged
sectors, if any, belong to the same far problem, so their
internal spoke need not be exposed.

Here is a path decomposition for joining these tables.
A table is processed at a point where all its exposed
names are present. Common names are always present.
For an entirely unflagged disk carry its constant gate
set over the coordinate span of its rim, enlarged by
$O(D)$ on each end. At a given coordinate only $O(D^2)$
such disks occur. Indeed the rim has an occurrence within
$O(D)$ of that coordinate by bounded coordinate changes,
so use Lemma~\ref{mc:lem:localcount}. The far table of that
disk can be joined anywhere in this span. A far table
with flags needs only common names.

Every remaining small disk or near sector has its non-gate
interface on paths of total length $O(D)$ from a single
rim occurrence of that disk. Process its table at this
occurrence's coordinate. Positions of a given exposed
vertex are within $O(D)$ of its own coordinate. Thus
we can keep the vertex for the interval of those positions.
A terminal rim occurrence accounts for only constantly
many spokes and each has $O(D)$ vertices. There are
$O(D^3)$ noncommon names present anywhere, by the local
count. If a name also occurs as a gate, take the union
of these intervals. In a completely unflagged disk the
internal gates can be chosen on the modified paths in
the protected annulus. Their incidence as shared names
is confined to that disk. A gate also used on a spoke
has a position in the enlarged span of the rim.
Handle any edges along the original cuts at their
endpoints' levels and include an isolated name if
required. These additions obey the same bounds.

Enumerate masks and join by gluing the actual survivors,
recording cost and a witness. Charge a newly erased
private vertex exactly when its common decision is
finished. Ignore costs above $t$ and disallow erasures
of protected sites. Keep the cheapest entry for each
code of Lemma~\ref{mc:lem:walkcode} and mask. The $O(D^3)$
transient names can be singletons. It is essential here
that the table calls were made for \emph{all} masks.
No recursive call is made inside an enumeration of table
entries. Attach the trimmed parts on their constant cuts,
restore the protected edge deletions and drop the temporary
order edges. Encode again on the original old names.
The band equivalences hold for every exterior of these
names. The choices fitted to a particular response thus
preserve it up to equivalence and possible cost decrease.
Every retained answer is an actual witness on the original
graph. This proves the induction step for sufficiency.

\subsection{The recurrence and the input exponent}\label{mc:sec:planerate}

We give the estimates since recursively using a new polynomial
in $N$ at every level would not prove an FPT result.

At entry to the restricted calculation there are at most
$3M_t$ active names. The number of component, centroid,
position, reserve and flag choices, including all table
parts and all lower calls, is at most
\[
                        2^{O(t/L+U)} .
\]
Components without active sites do not cause calls. The
number of ray positions, split disks and table interfaces
per trimmed trial is polynomial in $s$. In particular it
does not depend on the length of a contour or the number
of vertices without eligibility. A lower call has private
cap at most $t/2$, and at most $3M_t$ candidates. Applying
Lemma~\ref{mc:lem:merge} to it costs at most a further
$2^{O(t/L+U)}$ in the number of calls. Each such request
to the restricted calculation uses the new cap. At the top
only, an arbitrary original candidate count may cost a factor
$O(N+1)$ for the merging procedure.

For a direct chain of calls with retained labels, the
occurrence and walk counts $z,p$ satisfy
\begin{equation}\label{mc:eq:layers}
 \begin{split}
 z'&\le z+C_1\bigl((t+z+1)/L+U\bigr),\\
 p'&\le p+C_1U .
 \end{split}
\end{equation}
The new walk layers number at most a constant more than
the old ones. Requests in the preliminary list construction
start afresh with $z=O(t/L+U)$ and $p=O(U)$. For \eqref{mc:eq:layers} note
first that, as long as $z\le s$, \eqref{mc:eq:flags} bounds the number of
flags by $O(s^{1-\alpha})$. The occurrence estimate follows
from \eqref{mc:eq:flags}, with the additional singleton labels absorbed by
$U$. Now on a path the product of the factors $1+C_1/L$
is bounded, since there are at most $L+2$ steps and the
caps halve. The sum of the caps is at most $2s$. It follows
that $z=O(s/L+UL)=O(s/L)$, which also verifies $z\le s$
for all sufficiently large $s$ by a first-violation argument.
Furthermore $p=O(UL)$ and the number of walk layers is
$O(L+1)$. The $O(D^3)$ transient names do not affect the
bounds. The logarithmic size of a table, even in the
middle of a join, is therefore
\[
             O\bigl((s/L)\log(L+2)+UL^2\bigr)
                    =O\bigl(s\log(L+2)/L\bigr).
\]
At a request with just one fresh layer the tighter
$O(t/L+U)$ bound for a returned preliminary table follows
directly from its actual $O(t/s^\alpha+1)$ nonsingleton
intervals and $O(D+t/s^\alpha+1)$ other names. One may
always discard duplicate codes at its return.

Multiply the bounds on the numbers of recursive calls
down a path, using $\sum t\le2s$ and $UL=o(s/L)$.
This gives $2^{O(s/L)}$ calls times the top input
polynomial. All processing within each call, including
computing the codes on actual subgraphs, is polynomial
in $N,s$ and the table bounds. Intermediate graphs are
subgraphs of the original actual graph with isolated
placeholders, and polynomially many auxiliary edges.
One can store the original vertex indices and restrict
the initial decomposition, adding any isolated vertices
separately. In particular the input length at successive
calls does not undergo repeated polynomial expansion.
Below a fixed threshold on $s$ use the supplied decomposition
and the bounded-width table calculation of
Proposition~\ref{mc:prop:low}. When needed use all boundary
partitions too, as below. The width and the boundary
size are then constants. This fallback can be applied
at the original local input before the geometric steps.
Its parameter-dependent factor is absorbed in the
multiplicative constant. We never enumerate arbitrary
sets of $s$ vertices in an unbounded host at this threshold.
The input exponent is independent of the chosen rates.

\begin{proof}[Conclusion of Theorem~\ref{mc:thm:planetables}]
The argument gives sufficient tables with the stated
subexponential time. For the stronger menus apply
Section~\ref{mc:sec:scatter} once to the initial scattered
labels. Use the second construction in
Theorem~\ref{mc:thm:diskmenus} on the resulting disks.
The contour trials cost only a polynomial factor. In
the middle regions with a constant number of contacts
include the union of witnesses for their constant tables.
All initial labels, splitting names and separator masks
are kept fixed in local replacements. Repeated labels
on a cut rim use the plane walk code with a constant
number of layers. The small/large cost accounting is
over the polynomially many terminal disks together.
This costs $2^{\theta j+O(s^{1-\delta})}$ options at
cost $j$, after reserving a sufficiently small fraction
of the requested $\theta$ for the settled terms. The
table time above is at most $2^{\theta s/2}$ for all
sufficiently large $s$. The arithmetic and witness
enumerations therefore fit the time in $\mathsf L$.
\end{proof}

The auxiliary public vertices in this statement may also
be initially eligible. With their number fixed, try their
masks and include all their eligible identities in every
pool. The use of the word public throughout the proof
refers to the calculations after fixing such a mask.
\section{Tables with identifications and attached graphs}\label{mc:sec:atoms}

We now give the extensions needed to use the calculation on
a graph-minor decomposition. The three operations are
cutting a drawing at existing vertices, replacing a subgraph at
a bounded attachment by one response of a table, and deleting
edges in a protected band. Only the third operation uses
intactness.

\subsection{Identifications}

A cut vertex may have several occurrences. A table on a cut
piece must therefore be sufficient even when some labels
are identified outside the piece. We use the following
stronger convention in the rest of the proof.
\begin{itemize}
\item For each mask, equivalence requires the same membership
answer in every exterior, also after every identification
of live labels. Loops are dropped and multiple edges merged.
For absent labels use the mask before joining. The convention
can include identifications either among extra vertices or
between those and ordinary labels.
\item Retain all classes, including those whose unglued
survivor already contains an obstruction. The unglued
survivor before identification is not required to be in
$\cC$. We require exclusion of a fixed clique \emph{before}
identification for the structural coding argument.
\end{itemize}
For a join, fix the final mask and partition, including
identifications forced through other pieces. Restrict this
partition to the live contacts of one child. All remaining
material is an exterior there. Replace that child and then
the other with the updated exterior. Forgetting restricts
the possible tests. At bounded order one can enumerate the
partitions, masks and small exterior tests.

For Lemma~\ref{mc:lem:ordered} use the zero-budget reduction
of Lemma~\ref{mc:lem:wall} on the actual graph with distinct
labels. In each exterior test first mask and identify the
original labels, and only then expand the graph as in
Section~\ref{mc:sec:width}. The tuple of colors includes all
partitions of live boundary apices. Edges among the resulting
classes stay in the exterior. A nonapex label merged into
an apex contributes no edge to the chosen region since it
has no neighbor there. The other identifications affect only
the exterior. Each final bounded group needs just the
induced partition of its own contacts. Hence the strengthened
tables have the same asymptotic code length.

In the band argument choose bands avoiding all labelled
vertices except permitted extra vertices. If two of these
extra vertices are identified, the fixed-edge proof still
has a bounded number of exceptional positions. In the
bounded tests of Section~\ref{mc:sec:permanentband} include
also the finitely many partitions of the extra vertices.
The same common-option proof applies. No assertion that
arbitrary vertex splitting preserves membership is needed.

For example, take two labels on a $K_5$ and compare it
with the same graph together with a second, disjoint
$K_5$. For a fixed live mask these both fail every
planarity test before identification. Identifying the
two labels leaves the first graph planar and the second
nonplanar. This is why in the strengthened calculation
one must also retain responses failing the unglued test.
Hence in Proposition~\ref{mc:prop:low} and
Sections~\ref{mc:sec:disk}--\ref{mc:sec:plane} we omit the
membership pruning when identifications are allowed.
Use the strengthened codes on actual survivors before
identification. The fixed excluded clique is required there,
and the code lengths are unchanged.

\subsection{What a piece may contain}\label{mc:sec:model}

Take an embedded base with a bounded number of extra vertices
$A$. The vortex disks have pairwise disjoint closures,
each meeting the embedded base only in the cyclic list of
society vertices on its rim. The vortices are pairwise
vertex-disjoint. Each has
a path decomposition of bounded bag size indexed by a
linearization of this list, with a society vertex present
at its own position. It covers the edges assigned to the
vortex and has the usual interval condition for every
vertex. The base and the vortex meet just at their society
vertices. Cutting an interval of positions exposes the
bags at its ends. One can also expose the bag at the
fixed start when using cyclic intervals.

An \emph{attachment} is a subgraph meeting the rest only at
extra vertices and a bounded set of other vertices, its \emph{scope}.
The scope lies in one vortex bag or consists of at most three
contacts on the rim of a small closed surface cell. Surface
attachment cells have pairwise disjoint interiors free of the base
drawing. They lie outside the open vortex disks and meet their
rims only at shared contacts. An attachment is
specified by a default graph and a bounded list of possible
replacements, each a subgraph obtained by actual private
payments in the default. An option records its cost and
an actual original witness. Every nondefault option costs
at least one, and cost zero leaves the original attachment.
Ordinary links can be left as ordinary links. Incidences
to $A$ need no drawing. The private graphs of the attachments
are disjoint and all exclude a common fixed clique.
An attachment with no nonextra contact may be handled
directly at $A$.

In a surface cell first group the components of the
default off its contacts. If one connects all three
contacts, use the triangle on the three as its projection.
If all components have smaller neighborhoods, separate
them by neighborhood before giving options, using a
two-ended cell along the appropriate side, or a one-ended
attachment. For a two-ended cell require a connection
between its ends off $A$ through the cell in the default.
Represent it by its edge, using parallel copies to delimit
a lens when convenient. A one-ended attachment needs only
a position at its contact. The projection on a cell of
size two or three is a clique. In particular every edge
used for connectivity has a realization in the default
without passing through another contact or $A$.
A bounded number of tests suffices to group arbitrarily
many components in a single cell. For fixed scope and
$A$, compute a table by successive gluing, keeping the
least cost and its actual witness for each equivalence
class and contact mask. Take the union over these constant
tables as the list of allowed options, together with
the unchanged default. A recorded private payment is a
permitted choice even with a different contact mask,
since its actual subgraph can be used for that mask.
Separate raw components by scope \emph{before} computing
options. Projecting an existing menu independently onto two
scopes could combine choices that never occur together.
Assign each attachment to one cell or bag. Carry it intact
there, process it once on an exposed scope, or, in a
protected band, use its fixed graph with no further choices.

\paragraph{Which graph is encoded at a join?}
Use the names of the enclosing drawing. Within a disk keep
inherited slit occurrences distinct. When undoing the current
cut, identify \emph{all} copies of each enclosing name present
in the partial union, with one mask decision. At the surface
join these are the original surface names. Recode the actual
witnesses at this level. Arbitrary partitions occur only in
exterior tests. A partial quotient chosen by such a test need
not exclude any fixed clique.

Indeed a split assigns incident edges by sectors, keeping
each cell together at a corner. A split vortex uses restrictions
of its old bags, with shared vertices exposed and the society
position on the spoke side. A disk can concatenate the
restricted intervals. On return restore the original orders
and bags on represented vertices, retaining unused positions
as placeholders. The number of vortices and the geometric
enlargement in Section~\ref{mc:sec:vortexcode} therefore refer
to the present drawing. A child contributes its actual graph
without its temporary fans or completion edges.

\paragraph{Counting choices and payments.}
A paid individual vertex or a nondefault attachment uses
one active site. We may protect an entire site. For each
code and mask retain a witness for every attained pair of
counts, active sites and actual payments, each at most $s$.
This costs a polynomial factor. Add counts on disjoint
private sites, charging an exposed decision at its unique
home when it becomes private. The activation count is local
to this surface calculation. When forming a parent's menu
one may minimize the true private cost first. Each nondefault
entry then uses one activation in the parent and carries its
full private cost.
In a preliminary list keep the identities of the sites,
with their bounded option lists. Preserve both counts
when using that list. For genuine settled sets and pools
expand all chosen options back to actual vertices. For
one site this costs only a polynomial factor in $s$.
Expanding a settled set counts all its actual payments.
The inequalities charging a large option continue to
hold, since the number of active sites it buys is a
lower bound on that number of payments.

\subsection{Lifting a protected cut}\label{mc:sec:lift}

Use the projection in preparing paths and rings. A cut
through a cell face can be drawn with the cell to one
side whenever some scope vertex is strictly on that
side, since the clique prevents two scope vertices from lying
on opposite open sides. For a triangle the cut through
the face between two corners can run next to the
corresponding edge, leaving the third corner and the
whole cell together. For a lens either side works. If
all its vertices lie on cuts, an attachment can instead
be processed on their common names. The same description
applies to several arcs through a face point. A branch
point there can be continued to all three corners at
constant cost. In a piece retaining the cell, draw its
missing boundary edge just along the cut if necessary.
This only duplicates a rim step. It does not give an
extra actual edge.

For a trial of annuli or rectangles count damage at
the contacts of each nondefault cell as well as at paid
vertices. A single activation accounts for at most three
positions. Thus all the averaging arguments apply with
constant factors. Protect the cells touching the material
to be changed. A cell used by two adjacent sectors can
be handled in the sector containing its private portion,
or on exposed names if wholly on the common boundary.
Use a constant number of spare levels at the ends of
a protected band. This keeps all cells incident to
a modified row in the protected material. On the sides
of a rectangle the inner closed rings used in its proof
are away from its lateral contacts.

To apply Theorem~\ref{mc:thm:band} lift its disjoint connected
rows to the actual graph. For each row edge in a cell use
the connecting private component, including it in the row.
Two rows using the same component would require four
distinct scope vertices. If all three vertices lie on a
row, use the common connected component. The other private
components can be put between the appropriate rows, or
adjoined to a row they touch if needed. Indeed the scope
clique cannot jump over any row. If two of its vertices
are in one row, its third is on that row, in an adjacent
row or on just one intervening side. If it sees consecutive
rows put the unused material between them. This gives the
ordered connected separators of the actual graph, with $A$
as extra vertices. The presence or absence of a contact
outside the protected area does not remove the internal
connection used on a row.

The operation may change an attachment internally. Keep
its resulting graph, now with no further options, and
redraw the projection by splitting its remaining components
according to their contacts as above. This uses a subgraph
of the old projected clique, with repeated copies allowed.
If a cut vertex found by the operation lies inside an
attachment, expose the entire bounded scope instead and
put the attachment itself on that interface as a fixed
factor. It causes no transmission off the exposed set.
This gives a constant cut in the revised projection as
well. Any surviving projected path off these enlarged
cuts would give a walk between the same ends in the actual
graph. In Lemma~\ref{mc:lem:rectangle} the transverse trace
is in the original projection, and any such walk in
the new projection still has to meet that trace. Thus
the proof there is unchanged. When an extreme ring is
used for trimming retain an additional unmodified buffer
of rows before it. The projection outside the selected
closed band remains the old one.
\section{One vortex along the rim}\label{mc:sec:vortex}

In this section keep the surface of the base a sphere.
A single disk carries a vortex of fixed bag size. Several
successive intervals on the boundary can use one such
description, by concatenating their decompositions and
declaring the exposed bag vertices public. The geometric
calculation works with this one disk present throughout.
We spell out the changes, including how to avoid charging
its full perimeter.

\subsection{A rim with many unmarked positions}\label{mc:sec:weightedrim}

In a disk calculation distinguish \emph{positions} along
the physical rim from \emph{marks} there. A position is
a base vertex occurrence. Mark ordinary ports and the ends of the new
vortex intervals. In the preliminary list also mark the
home positions of the specified vortex names. In a recursive
table call inherited names stay public without requiring
new geometric marks. There may be arbitrarily many other society
positions between successive marks. A mark on a vortex
interval allows the constant number of labels in the
bag there as public decisions. A vortex vertex has
one home position, chosen in its interval, with the
society vertex homed at its own position. Use a position
of its bag for a vortex attachment or link. Cutting an
interval at a society vertex exposes its bag. If a vertex
occurs on both sides then it belongs to that bag by
the interval condition. Multiple cuts are consistent
by using the same name. Keep the start of the linear
order marked when necessary. When there are few positions
one can treat them all as marks.

Here are precise variants of the two disk estimates.
Temporarily draw the polygon through \emph{all} positions,
using a thin empty strip. This just closes gaps at the
physical rim. It has no edges available to a minor test.
An auxiliary outside hub joined to all positions now gives
exactly the rim vertices at level one. A component not
touching the polygon has no vortex incidences and can be
processed separately. For two or fewer positions use
the small case or subdivide the temporary rim. Measure a
rim interval by its number of marks, giving half credit
at an endpoint, and write $p$ for the total. When needed
add a constant number of marks at the beginning. Use the
vertex--face incidence graph \emph{inside} the polygon.
A path for a split has distinct physical endpoints, is
otherwise off the polygon and has length $l\le 20D$.
Require both rim intervals to have weight at least
$1000l$. Mark its endpoints and all its graph vertices.
Each new perimeter is at most the weight of its old
interval plus $l+2$. Thus the sum of the squares again
decreases. Use the small case for $p\le 10^7D$. Searches
can use shortest paths for all pairs of physical endpoints,
a polynomial in the input independent of the number of
marks and the rates.

On failure of a split, any incidence walk of length at
most $20D$ between two positions has shorter marked
rim distance at most $1000$ times its length. Split at
each intermediate physical rim visit, also at unmarked
positions. The half weights make these distances additive
along an interval. The coordinate circle may identify
consecutive unmarked positions. Assign each vertex at
level $j$ its position at the end of a descending forest
path, of incidence length $2(j-1)$. Adjacent labels at
levels at most $j\le D$ have shorter marked distance
$O(j)$. On each face of value below $D$ away from the
hub the labels lie in one short interval. Along the
polygon the total signed increment is $p$. The proof
of Lemma~\ref{mc:lem:central} gives a central chain and
cyclically ordered feet with gaps of weight $O(j)$.
Select just one foot for each distinct coordinate,
at most $2p+1$ feet. Their sectors have $O(i)$ marked
positions on the rim at scale $i$, even if they contain
arbitrarily many unmarked positions. The connected rows
at the selected levels use no temporary polygon edges.
All the vortex data in a sector's interval belong to
that sector. At a spoke end expose the bag at its foot,
a constant cost. In particular an unbroken long interval
is not an exposed list of society vertices.

In the local count of Lemma~\ref{mc:lem:localcount} sum only
over marked occurrences. Initial unmarked intervals along
the vortex have constant coordinate, up to a bounded
change at the ends. A new cut leaves no unmarked interval
except on a previous such interval. A walk through an
interval between consecutive marks therefore changes
coordinate by a bounded amount between the marks.
In the potential proof, the two old interval weights
include half the endpoint weights only for old marks.
The new contribution, including newly marked endpoints,
is at most $(l+2)$ times the largest weight on the
cut. The first $100l$ marks on either side now suffice
for the comparison $a,b\ge4c$, increasing $A$ if needed.
These marks exist by the larger constant in the splitting
rule. The same telescoping estimate follows. If different
foot positions with the same coordinate could be chosen,
use a fixed first one in the drawing. The number of spokes
charged near a coordinate remains $O(D^2)$.

\paragraph{Joining the intervals.}
Only intersection positions at actual cuts require a
shared vortex bag. Private vortex positions in a near
sector, a small disk, or a far piece belong to its own
table problem. When several such problems are joined,
the common bag vertices are exposed. A vertex appearing
in many such bags still counts as just one name. At
the top cut into disks use the bounded number of split
positions there as persistent names. In the coordinate
calculation for a vortex all of its rim positions have
the same coordinate up to a fixed constant. All table
parts touching one of these intervals, except far
tables with persistent names only, can be joined in
the window about this coordinate, since their other short
sides have length $O(D)$. A far table without flags
has no rim interval. Hence the number of additional
transient names is $O(D^3)$ as before. A small disk
containing an unbounded vortex interval is a recursive
request, not a brute force computation on the interval.

\subsection{Codes with one vortex}\label{mc:sec:vortexcode}

There are two reasons to revisit the coding argument.
Private material in cells need not be planar. Also,
a flagged interval of the rim can run past any number
of unmarked society positions. We give details of how
to retain the code length of Lemma~\ref{mc:lem:walkcode}.

Use walks in the surface outside the vortex disk. A step
along the society order across an interval of unmarked
positions is represented symbolically by its two endpoints.
Within one new layer these intervals have disjoint interiors
along the society order, since they come from disjoint
chosen rim intervals. Use separate layers for the two
sides of any doubled cut. The position of a marked vortex
name is a known bag containing it. For a fixed calculation
the order of these positions along the vortex is known,
including an order within a common bag. Every required
vortex or society label can thus be listed in one order.
Use this whole list for them, counting each name once.
A walk on the surface may also meet the society at a
vertex with a specified gap step to its next position.
Keep those steps in its description.

Here is a coding construction using the proof of
Lemma~\ref{mc:lem:ordered}. On the actual graph find the
small public graph with its bounded-contact stars. We
claim it has an enlargement of size $O(z+1)$ excluding
a fixed clique, in which all auxiliary incidences at a
labelled plane vertex can be read in their drawn order.
The following construction also explains the minor claim.
Perform the geometric enlargement before contracting
the stars. At every labelled base vertex with order edge
ends, replace a small disk about the vertex by a wheel.
Use one rim vertex for each auxiliary edge end and one
between successive ends when needed for all the actual
incidences in that sector. Retain a central vertex.
An actual group of incidences from a single cell can
use the same rim vertex, since the cell occupies one
corner and its interior contains no auxiliary edge.
An edge of an auxiliary walk along a cell lies just
outside it. At a society vertex put all vortex incidences
in its vortex sector, using the corresponding rim vertex
as the new society position. A fan with a path for its
rim suffices here, leaving the vortex disk free. Mark
the wheel or fan edges. Valencies zero, one and two
can use a constant number of additional rim vertices.
Contraction to the center recovers the actual vertex.
The number of added vertices is linear in the number
of specified occurrences. Absent labels have the same
reserved positions.

To read the vortex order add a separate path in the
vortex along the positions, visiting one auxiliary
vertex for each listed name at its specified bag.
Join that vertex to the named vertex, or its designated
fan position. Positions with no listed name can use
temporary path vertices which are suppressed afterwards.
This raises the vortex bag size by only a constant,
including the bounded number of marks at a single
position. Equivalently carry just the previous path end
to the next position. The symbolic gaps do not require
any additional edges crossing the plane. Leave a marked
stub at the appropriate place in the fan order for each
end of such a step. They can be paired by consecutive
intervals in the society order in each layer. If several
ends meet the same position, use their order along the
rim side of its fan, with direction and a start at the
break of a cyclic order. Equivalently use the noncrossing
parenthesis description for those ends in this linearized
order, recording a step across its break separately.

For the excluded-clique bound complete every attachment
scope on the base or in its bag, together with the
fixed extra vertices. The base with its enlarged vortex
and the extra vertices excludes a fixed clique by
Joret and Wood~\cite[Theorem~1.1]{mc:jw}. If an attachment
interior excludes $K_h$ and its full contact set has size
at most $a$, the completion excludes $K_{h+a}$. At most
$a$ branch sets meet the contacts. Gluing along cliques
takes the maximum of the two exclusion bounds. Indeed in a model of a larger
clique only one side can contain branch sets missing the
adhesion. Project every other branch set onto that side,
using the clique for all its excursions. If all branch
sets meet the adhesion their number is already bounded.
The operations on fixed apex incidences cost only a
bounded increase of the bound.

Keep the marked wheels, fans, order edges and the extra
vortex path, contracting just the chosen private components
to the bounded stars as in Lemma~\ref{mc:lem:ordered}. This
is a minor of the enlarged graph. In decoding contract
the wheel and fan edges back, keeping the indicated
distinctions of incidences until then. The star tables
remain the ones before enlargement. Use the unlabelled
separator code of Lemma~\ref{mc:lem:ordered} with edge
and vertex flags, allowing bounded multiplicity flags
or subdivision vertices. The recovered rim orders now
allow the partial matching encoding of
Lemma~\ref{mc:lem:walkcode}. This gives
$O((z+1)\log(d+2)+p\log(z+2))$ bits with $d$ layers
and $p$ starting walks, without paying a permutation
charge at any high-degree vertex. A single fresh layer
costs only $O(z+1+p\log(z+2))$. For the calculation it
suffices that the auxiliary edges of the walks lie in
the drawing, except for the society steps just described.
They can be kept as geometric edges in recursive calls.
The extra path and the fans are used only in the encoder.

\subsection{The list and table recursions for a vortex}\label{mc:sec:vorrec}

Assume that the graph on the individual vertices in which
each scope is completed to a clique has a supplied decomposition
of width polynomial in $s$. We do not need this assumption
for the graph obtained by adding a long artificial order path.
At a decomposition node assign each attachment to a home bag
containing its scope, which exists by the subtree intersection
property. Assign the actual links to bags in the same way.
The fixed extra vertices can be included everywhere. When
using Lemma~\ref{mc:lem:merge}, the homes to be marked include
these active attachment homes. If many eligible attachments
have the same home, distribute them along a binary tree of
copies of the bag with one attachment home per leaf. No
new eligibility is created. A subtree owns its assigned
data and the vertices homed there. The boundary includes
the adhesion. Inactive data can just stay at their assigned
nodes. One can retain the path order of the vortex in every
subproblem, with empty positions or isolated placeholders.
A missing society vertex still indexes a position. A
break in an interval at which an assignment is shared can
use the original bag restricted to the surviving data.
Use of this convention creates no new individual choices.
In particular the estimate $3M_t$ in the merging lemma
still applies.

For the preliminary list put an auxiliary hub $x$ in the vortex
disk and join it to every position. If necessary draw temporary
rim edges too. In the construction of Section~\ref{mc:sec:scatter}
root at $x$. No long annulus uses any hub or rim edge since
these are all at levels zero and one. Mark the required
vortex labels at their home positions. Use the reservation
argument with a constant multiple of $t+1$ indices to
allow the at most three charged positions of one surface
attachment. An attachment with just one real contact can
be homed there. All vortex choices are at the rim, outside
the annuli. In the component containing the hub, cut along
the forest of short incidence paths reaching the perimeter
from the remaining ordinary labels and gate contacts.
One can use a shortest path forest with all perimeter
positions as sources. Each of its pruned trees has just
one foot there. The bound on the total length follows
from the projected paths of Section~\ref{mc:sec:scatter}.
No incidence step through the hub region is needed once
a path has met the perimeter. The cuts along these trees
open one disk, with the vortex intervals in their original
order interspersed with cut walks. Mark the feet, exposing
their bags, and all new ordinary port occurrences.
Use the weighted rim rule of Section~\ref{mc:sec:weightedrim}.
The other components are ordinary surface-cell problems
in the sphere. If no marked position had been needed one
can introduce a constant number of marked positions and
include their eligible vertices. This proves the preliminary
list with the same form of $M_t$. All label order steps
introduced here are either drawn in the plane or lie along
the society order as in Section~\ref{mc:sec:vortexcode}.

For the restricted table calculation again root at $x$
with the auxiliary polygon present. Keep inherited labels
and their orders in the persistent interface charged to $z$.
At the society rim mark only the new ray contacts, boundedly
many new junctions and the start when needed. Preserve the
old indexing through omitted stretches with empty positions.
A gap or an old singleton does not create a new interval end.
Expose the bag at each genuine new cut. A symbolic step may
skip inherited names in another layer since that layer still
records their order. Thus at level one we charge only
constantly many new marks, even for a long public interval.
No deep protected annulus uses a society position. Consider the triangulated
incidence map of the projection. Give an individual surface
vertex an incident home triangle. Give a cell site a triangle
in its cell and group single-contact data at the contact.
Use one of the triangles in the exterior wedge at a position
for sites of the vortex assigned there. A small disk about
the hub can be divided by the spokes into exactly these
wedges. The number of homes to be considered for a centroid
is still linear in the number of active sites.

The three-path drawing of Section~\ref{mc:sec:tripod} meets
only constantly many exterior wedges, since a path meets
level one only once and all wedge faces are incident to
the root. Cut the path order at their endpoints, exposing
the corresponding bags. Process the data at those positions
in the joint calculation. Arbitrarily many attachments with
all contacts there can be joined successively. Include the
constant number of additional positions incident with
$\tau$ if it is in this region. The other positions occur
in intervals, each assigned to the open disk containing its
home wedges. The portion of an interval on the boundary
becomes a physical rim with unmarked positions. Its endpoints
and the bounded start bag can be made persistent common
labels. The coordinate at the perimeter is constant.
The long-path trimming is unchanged, omitting a few more
initial levels. If a trim separates off the root end, the
whole vortex belongs to that end.

There is one further detail about a home in a surface cell.
Whenever a ray or the centroid triangle goes through a
cell face, continue its cut to the at most three corners
inside that face and process the cell on its corner
vertices. This only refines the old regions. It uses
constantly many positions at each retained ray level,
since each visited face has boundedly many corners
\emph{when it is a cell}. In a lens use its two ends.
Ordinary faces of arbitrary size need no such operation.
The added corner edges inside a cell can be drawn as a
star. If a corner is a vertex of the existing cut, use
its appropriate occurrence. If applying this convention
after trimming, omit the removed cells in the two empty
caps. A changed cell in a protected band has no active
site. The coordinate bounds and the local counts hold in
sum over the refined disks, since each extra corner contributes
constant incidence and has coordinate within a constant
of the ray point. For an initial disk with no marks or
few positions its table is already small-boundary. Every
active site not handled on the joint interface is still
homed in its original open component of the dual tree
and is thus subject to the half cap. A site at one
contact of a cell that has no other ordinary contact
can always be processed with that contact.

These conventions ensure that the weighted calculation
has all the features used in \eqref{mc:eq:flags} and \eqref{mc:eq:layers}. In particular
a nondefault surface attachment is charged at most three
times, and the sum of charges over disjoint annuli is
bounded by three times the activation cap plus the number
of old names. For the filter in Theorem~\ref{mc:thm:diskmenus}
use as $T_i$ the number of active sites on or inside
$C_i$, using a fixed home contact for each surface
attachment. In the product argument use the number
of \emph{homes} passed for the decrease in $T_i$.
If a charged contact is in an annulus and the home is
not, the home can be only just across an extreme row, since
a projected clique cannot jump over any row. Accordingly
use disjoint blocks with one additional row on either
side, take $T_i$ at the first row of the block and
count $x_i$ by all site homes in that closed block.
At most a constant times $x_i$ flags are needed and
$T_i-T_{i+\mathrm{spacing}}\ge x_i$. A home strictly
behind the block belongs to the far problem. No interval
on the vortex is behind such a block except for entire
flagged sectors already assigned far.
This verifies the cost filter with a constant change.
At the end use the actual cost of each settled option.

We conclude that the plane calculation, including the
scattered-label list and the sufficient tables with a
fixed number of labels, extends to the model in
Section~\ref{mc:sec:model} on a sphere with one vortex.
In recursive subproblems the remaining part of the
original linear order is always available. Several
intervals selected in a single subproblem use the
original order restricted to them, retaining old bags
if a vertex occurs on both sides of a gap. Cut occurrences
can keep their common actual names when working in
the original disk. If a slit is retained with separate
copies, these are public boundary names of the request.
Thus one may restrict the old decomposition and add
all split occurrences occurring in the request to its
bags. The original augmented order edges are not part
of the required decomposition. The number of additional
copies is bounded by the sum of the label counts on
a chain of calls, polynomial in $s$ by \eqref{mc:eq:layers}. In particular
the bag-size bound does not multiply down the recursion.
Artificial order steps introduced by prior calls are
kept geometrically in the restricted calculation and
are discarded on beginning a fresh preliminary list,
as in Lemma~\ref{mc:lem:merge}.
\section{Opening a fixed surface}\label{mc:sec:surface}

Consider the model of Section~\ref{mc:sec:model}, now in bounded
Euler genus with a bounded number of vortices. Assume that
the graph on the individual vertices with completed scopes
has polynomial width in $s$. Surface cells with three
contacts are represented by empty triangular faces as before.
We need two conclusions. For the local menus we can expose
polynomially many additional names. For a table with originally
only constantly many names, the price of \emph{joining} along
long cuts must also be controlled. We give the metric details
for the latter purpose.

\subsection{Short curves, using only the given width}

Place an artificial hub in each vortex disk with a spoke
to each society vertex. Ignore the actual contents of the
vortex for the moment. Work on each connected component of
the resulting projection. Use the closed cellular surface
obtained by taking a regular neighborhood of the map and
capping its boundary circles. Keep the cyclic orders and
edge twists. This does not increase the total Euler genus.
Indeed the regular neighborhoods are disjoint subsurfaces
of the original surface, and gluing their complementary
surfaces back adds their nonnegative Euler genera and
twice the cycle rank of the gluing graph. The fixed stars
still give their indicated disks by taking thin neighborhoods.
To bound the width of the map with hubs, ignore the
internal vortex vertices and add the boundedly many hubs
to every bag. No entire polygon through the society has
to be added for this argument.

\begin{lemma}[A radial curve from a bag]\label{mc:lem:noose}
In a connected cellular map on a closed surface of positive
Euler genus, with a tree decomposition of bag size $w$,
there is a simple closed curve of nonzero mod-two homology
in the vertex--face incidence map with at most $2w$ edges.
One can find a shortest such curve in polynomial time for
bounded genus. Each shorter arc of a shortest curve is a
shortest path between its ends in that map.
\end{lemma}
\begin{proof}
Write $V$ for the first homology of the surface over
$\mathbb F_2$, of dimension $g>0$. We use the nondegenerate
mod-two intersection pairing on a closed surface, valid
also for nonorientable surfaces. Concretely, the cycles in
a cellular graph modulo the face boundaries give $V$.
They pair with cycles in its dual by crossing parity. Here the orthogonal complement of the primal cycle space is the
cut space, generated by boundaries of dual faces, and
conversely. This gives nondegeneracy under the identification
with surface cycles, and the dimension follows from Euler's
formula.

Some bag $B$ has the property that cycles of the map
avoiding $B$ fail to span $V$. Suppose otherwise. At a
tree node, each branch provides the subspace spanned
by cycles entirely off the bag in that branch. These
spaces are pairwise orthogonal, since they have disjoint
drawings, and together span $V$ by assumption. Hence
their sum is direct because a vector common to one and the sum
of the others is orthogonal to every space. The incident
dimensions at each node therefore sum to $g$.
For a tree edge the two spaces contributed from opposite
ends are orthogonal as well. Their cycles lie on strictly
opposite sides of its adhesion. Their dimensions sum to
at most $g$. Summing over nodes and then over edges gives
$g|V(T)|\le g|E(T)|$, impossible.

Choose a nonzero linear functional on $V$ vanishing on
the cycles avoiding this bag. Represent it by edge weights
modulo two that sum to zero on every facial boundary.
Its restriction off $B$ is a cut, by the cycle condition.
Subtract that cut extended by arbitrary potentials on $B$.
The resulting cocycle is supported on edges incident
to $B$. Its dual is a nonzero homology class. Replace
each used dual edge by its two corner arcs via an endpoint
in $B$. The replacement is homologous in the two incident
triangles. The resulting closed chains use only the
vertices of $B$ and face points. Splitting into simple
cycles gives a nonzero one of length at most $2|B|$.

All of this is ordinary binary elimination on the incidence
matrices. To minimize, assign to incidence edges $g$ bits
giving homology on cycles, by choosing a basis modulo
the facial boundaries and extending linearly. For each
start, a shortest walk returning with nonzero sum is
found by breadth-first search on the vertex and current
sum. A shortest such walk is a simple cycle, since a
nontrivial splitting leaves a shorter nonzero part.
If one of its shorter arcs admitted a strictly shorter
path, closing that path with each of the two arcs would
give two shorter walks whose classes sum to the nonzero
class. This proves the last assertion.
\end{proof}

Cut along such a curve, cap, and at each new boundary
circle put a new auxiliary hub with a spoke to every
vertex occurrence on the circle. In the one-sided case
use the double traversal. The curve is nonseparating, as
a separating curve bounds a mod-two chain. The Euler genus
falls by one or two. A real vertex on the cut becomes
public, with all its occurrences carrying its original
name. If an old hub was cut, its cyclic list splits into
intervals, with the constant end bags of a real vortex
exposed. A vertex on the cut but with its vortex spoke
uncut retains the society occurrence on the spoke side.
A cut through the center of a surface cell is handled
as in Section~\ref{mc:sec:lift}. Keep any superfluous
copies of edges along a cut as geometric edges on the
opened side. They join public occurrences and have
no role in a minor test.

Write $M_0,\ldots,M_q$ for the successive maps, ending on
the sphere. The cut from $M_{i-1}$ to $M_i$ uses a shortest
nonzero radial circuit $C_i$. An old edge stays on its side
of the cut. Each passage of $C_i$ through a face divides
it into sectors. The new cap wedge between successive
spokes belongs to the sector at that passage. Thus each
new face is a disk with a single parent face. Keep corner
occurrences distinct, also on the double traversal of a
one-sided cut. A circuit of length two can use two corners
at the same vertex. A single spoke then has two sides.
Parallel copies of a cell side can be drawn within its face.
The width remains polynomial. Replace each split vertex
in every bag by its two copies and put the new hubs in all
bags. Each completed cell still has a bag for its contacts.

\paragraph{Projecting without shortcuts.}
Let $I(M)$ be the vertex--face incidence graph, with one
edge per corner. From $I(M)$ delete the artificial cap
centers and all their split copies to obtain $P(M)$.
Keep the true vortex centers. Deleting vertices at this
stage leaves the face vertices distinct. Deleting the
centers from the drawing first could merge faces.
There are length-nonincreasing maps
\[
             P(M_q)\longrightarrow\cdots\longrightarrow P(M_0).
\]
At each step send a vertex to its old vertex and a face
to its parent. Every remaining corner gives an old incidence.
In particular the two tips of a new wedge were incident
with that same parent face. Neither a new cap center nor
a split copy of an earlier one is available for a passage.
The maps therefore compose even when a later cut goes
through an earlier hub.

We also need distances in the \emph{full} graph $I(M_i)$.
Each copy of a real vertex of $C_i$ has a cap spoke.
At a later split the old spoke goes to one side, but both
new copies receive a new spoke. Thus every descendant of
that vertex stays within two incidences of some cap center.
There are only boundedly many cuts and hubs, counting all
split copies. By Lemma~\ref{mc:lem:noose}, a ball of radius
$r$ in $I(M_{i-1})$ contains $O(r+1)$ positions of $C_i$.
Indeed two such positions have shorter arc length at most
$2r$. We always measure an index on $C_i$ in radial edges.

\subsection{Joining the hubs without charging the lengths of tubes}
\label{mc:sec:connecthubs}

Use the radial component tree of Section~\ref{mc:sec:scatter}
with the hubs as terminals. With no surface cuts and at
most one vortex use Section~\ref{mc:sec:vortex} directly.
Split also at all hub levels and their neighboring levels,
giving constantly many chains.

For menus let $B$ count nonextra public occurrences
after the genus cuts, counting copies but counting each
position only once across bags. The label and curve bounds
give $B=s^{O(1)}$. For tables count just the constantly
many original labels, since cap copies stay next to hubs.

Allow $100(s+1)^2$ buffer levels and $B+3s+1$ bands per
end, including spare levels protecting cell scopes
(\S\ref{mc:sec:lift}). Keep a chain intact unless
both reserves, their buffers and a separating gap fit.
Take disjoint closed bands. Before choosing a mask, discard
in each reserve the bands meeting public occurrences. This
costs at most $B$ bands per reserve. Number any $3s+1$
remaining bands in each reserve.

For each index, try its band in all reserves at once.
For each fixed response
at most $s$ activations spoil at most three indices each,
through a paid position or the contacts of a cell.
Split vertices are public. Hence one trial works for that
response. Retained lengths stay polynomial in $s=r+2$.

At the chosen index use the two protected reductions of
Section~\ref{mc:sec:scatter} and take minimal cuts in the
resulting projection. The cut names and gate scopes
transferred to fixed factors number $O(1)$ in total.

\step{Guard rings}
Keep a level cycle in the middle of each buffer intact,
outside all modified bands and exposed scopes. In the original
$I(M_q)$ each guard is farther than $8s+2$ from \emph{every}
hub, by the difference of levels. No reserve splits a star.
For each part containing hubs retain the entire drawing on
its side of the incident guards, including the cycles. This
region stays connected in the primal graph. The disks beyond
the incident guards have disjoint interiors by the chain
construction, so replace each excursion of a path into such
a disk by an arc of its guard. A face cannot cross an intact
cycle. Hence a walk in the incidence graph starting on the
retained side uses only old incidences up to its first visit
to a guard vertex. The buffers have polynomial length.

Within each retained part the hubs have pairwise incidence
distances polynomial in $s$, by the descending walks and
projections of Lemma~\ref{mc:lem:prelim}. Keep the constantly
many cut contacts as original names. Group the plane
components without a hub, including detached middle portions,
in one plane input, retaining their old labels and the same
extra vertices. This also
works at the outset since only boundedly many components
have positive Euler genus or a hub. Combining answers on
the shared names allows disconnected forbidden minors
without multiplying the list bound by the number of
components. No new payment sites are needed on erased edges.

In each remaining part take a breadth-first tree of its
full incidence graph rooted at one hub. Keep the root
paths to the other hubs as the \emph{connecting tree}.
They have polynomial total length. Index their vertices by their distance from the root.
Use these incidence paths to measure distances even
when the cut follows a side of a cell face. Expose the constant end
bags wherever a true vortex is split. The paths visit only
constantly many positions within any fixed distance of any
hub, by shortestness. With a single hub it suffices to
choose where to open its order.

Cut open this connecting drawing and all spokes of
the \emph{cap} hubs. Keep a true vortex as an interval
or intervals on the resulting boundary, opening its
star at just the cuts through it. More explicitly,
take a thin neighborhood of each star. The order of
its tips on the boundary of the neighborhood is its
rotation. At a cap slit each wedge has two neighboring
tips and can be replaced on the boundary by the step
between them through the corresponding face. At a real
vortex retain the whole interval of tips between cuts.
If a spoke meets a hub of a different star, use the
prescribed sectors at both ends. This concerns only
boundedly many hub--hub incidences, as each cut visits
each old hub at most once. Small perturbations at a
corner distinguish separate occurrences. A radial
tree arc incident to a hub enters in one of its wedges.
Subdivide the wedge there. Nothing may pass between
two nonconsecutive wedges of an opened cap through
its erased hub. These conventions are equivalently
obtained by taking the boundary walks of the connected
cut drawing on the sphere, with the indicated disks
for the true vortices removed. The complementary
pieces are disks. The total number of positions on
their boundary walks, other than the unmarked true
society intervals, is polynomial in $s$. At a repeated
real vertex count its occurrences, bounded by a constant
depending on the number of original curves and paths.
The dummy centers of the cap stars are omitted. Empty
corners between consecutive real positions need no
real labels. In a component having only a true vortex
one may use a constant number of marks as in
Section~\ref{mc:sec:weightedrim}.

A linear order along the rim now suffices for the
vortex data. For precision, restrict each old path
decomposition to its interval, exposing the endpoint
bags. Reverse intervals when necessary. If a vertex
occurs in several intervals, it is among the exposed
vertices. Use separate labelled copies of the exposed
vertices, identifying them when the disks are rejoined.
The same applies at the break of a cyclic list. Concatenate
the disjoint restricted decompositions and use singleton
bags at intermediate ordinary rim positions. A name
needed as a society vertex is present at its own index.
This has bounded bag size. No edge between two old
vertices is inferred from concatenation.

We may now already conclude the \emph{menu} assertion of
$\mathsf L$ for a single surface piece of our model.
Keep all eligible names at the cuts and the gates.
Use the sphere menus of Section~\ref{mc:sec:vortex} on
the resulting pieces, with each occurrence of a cut
name a public label. The other original labels can be
anywhere. The tests in Section~\ref{mc:sec:atoms} permit
the identifications. A bounded number of trials per
polynomial index, or polynomially many indices to a
fixed power, are harmless. Use the small/large accounting
of Theorem~\ref{mc:thm:diskmenus} over the polynomially many
pieces together. Small exponents there may be decreased.
The actual private sites of different pieces are
disjoint. The cut and gate names are never used to
justify a settlement in two pieces.

\subsection{A metric estimate for joining the disks}\label{mc:sec:metrics}

For the table calculation the number of original names
is bounded. Guessing all decisions on the new seams could
still be too expensive. We control how many must be kept
simultaneously.

In each disk of the final opening call the marked rim
occurrences \emph{initial marks}. Retain all physical positions,
even the unmarked ones. Mark both ends of each nonempty
true vortex interval. Use incidence distance \emph{inside}
the rim polygon, excluding the exterior face. Allow a unit
step between consecutive physical rim positions and even
between any two positions of the same surviving true vortex
interval. Concatenating unrelated intervals creates no such
step. A physical name refers to an original vertex before any
exterior identifications. Measure distances before adding
edges between copies of a name.

\begin{lemma}[Interaction of initial marks]\label{mc:lem:metric}
For $1\le R\le s$, join two initial marks if they are
within distance $R$ in one disk or are copies of the same
physical vertex. This graph admits a path decomposition of
width $O(R+1)$ computable in polynomial time. A ball of
radius $R$ in one disk contains $O(R+1)$ initial marks.
The constants may depend on the fixed surface and the
number of vortices.
\end{lemma}
\begin{proof}
Work in one original connected map at a time.

\step{Projecting disk walks}
Let $T$ be a trimmed spherical part with hubs. A disk walk
of length $\ell$ between real positions gives a walk of
length at most $4\ell$ in $P(T)$. Indeed each disk face
lies in one face of $T$. In the corner drawing each old
edge remains, runs along a slit or lies in a removed star
neighborhood. At a cap we slit every spoke. A boundary
passage through its center stays in a single wedge.
An arc between consecutive real rim positions can thus be
pushed just inside the disk through a single old face,
even across several dummy corners. It costs at most two
incidences. A true interval step costs at most four, via
the true center and a face incident with each of the two
spokes.

If an endpoint descends from a circuit tip and $\ell\le2R$,
start at that end. The walk in $P(T)$ cannot reach a guard.
Otherwise its prefix to the first guard vertex, together with
the two incidences to a cap center, would give distance at
most $8R+2$ in $I(M_q)$. Thus we can use the walk in $P(M_q)$
and project it back to any earlier map. For two positions
of the connecting tree alone we use $I(T)$ throughout.

\step{Assigning one position to every copy}
Assign each real vertex first cut by $C_i$ to its index
on $C_i$ in $M_{i-1}$. Use this index for \emph{all} its
descendants. The vertex was unsplit in $M_{i-1}$, so all copies project
to that position. A later circuit may meet two of the copies
at different indices. Assign
the remaining tree marks to their connecting tree, indexed
by distance from its root in $I(T)$. These circuits and
trees are the families. Keep the bounded extra marks and
all their copies in every bag. They include the true interval
junctions, prescribed names, gates and exposed end bags.

Each index has bounded multiplicity. A cut at most doubles
the copies of a vertex and adds at most one spoke at each
new copy. Only boundedly many cuts and tree paths are used.
Each root path has just one vertex at any level it visits.
Moreover each circuit or path has boundedly many positions
near a true center at the time of its creation, so only
boundedly many interval ends are exposed.

\step{Distances within and between families}
For a distance edge within one circuit family, project to
$M_{i-1}$. The shorter cyclic span is at most $4R$ by
Lemma~\ref{mc:lem:noose}. Tree levels likewise differ by
at most $4R$. In a disk ball fix one mark from each family
present. Every other mark of that family is within $2R$
of it, so the corresponding spans are at most $8R$.
Bounded multiplicity proves the ball bound.

For a distance edge between families take its later end.
Project to the map just before the later cut, or use $T$
for a tree. The earlier end is then a tip within two
incidences of a cap center. In the full incidence graph the
later end is therefore within $4R+2$ of that center. Each
such ball meets a shortest circuit or root path in $O(R+1)$
positions by the shorter-arc property or by shortestness of
the path. There are boundedly many centers, circuits and
paths. Distinct trees lie in separate parts. Hence all
these later ends together number $O(R+1)$. Apart from the
extra marks, copies of a common name have the same family
and index.

\step{The bags}
Keep those later ends in every bag. Sweep each family in
turn with a sliding window of span $\lceil4R\rceil$.
For a circuit keep the positions of index at most
$\lceil4R\rceil$ throughout its sweep to cover wraparound.
Each window takes all marks at the indices it covers, so
copies of a name occur together. Concatenate the sweeps.
Every edge has a bag and each mark occurs in consecutive
bags. Each bag has size $O(R+1)$. The recorded origins
and breadth-first searches in the disks suffice to construct
the bags.
\end{proof}

\begin{lemma}[Small joint interfaces]\label{mc:lem:jointinterfaces}
Consider the calculation after the short splits and the
constant-thickness annuli, with a common trial as in \eqref{mc:eq:flags}.
In addition to the names kept throughout that calculation,
the tables for the small disks, individual near sectors
and unflagged far pieces can be joined with
$O(D^4\log^3 s)$ transient labels at a time.
\end{lemma}

\begin{proof}
Work first inside one original disk of the cut drawing.
A useful form of Lemma~\ref{mc:lem:localcount} allows an
arbitrary function $f$ on positions whose variation in
a single incidence or rim step is bounded by a constant.
The proof uses only this bound. Use the disk metric of
Lemma~\ref{mc:lem:metric} before any further splits. A step
across an unmarked interval, even after splitting a track,
stays within one original true vortex interval. Thus its
endpoints are already at distance at most one.

Take $f$ to be distance to the set of initial marks and
use weights $\exp(f/(A D))$. The squared-weight decrease
of Lemma~\ref{mc:lem:localcount} still holds, since only
ratios of nearby weights were used. The initial weight
is polynomial in $s$. Thus every new marked position
has distance at most $R=C_2 D\log s$ from some initial
mark, for fixed $C_2$. Since $D=\lceil s^\beta\rceil$
with $\beta<1/8$, any fixed multiple of $R$ is below $s$
for large $s$. Next fix one initial mark $a$.
Use $f$ equal to distance to $a$ and weights
$\exp(-f/(A R))$. To obtain the initial weight bound $O(R)$,
sum the ball bounds of Lemma~\ref{mc:lem:metric} in
annuli of width $R$, using the polynomial total for
distances beyond $s$. The same potential proof, with
$R\ge D$, shows that only $O(R^2)$ final marked
occurrences are within any fixed multiple of $R$ of
$a$. These estimates apply also to paths at creation.
All distances here are taken in the original disk before
the splits. An incidence in a later part lies in the
same original face, and a new closing arc follows the
old incidence through that face. Thus the Lipschitz
bound did not have to be iterated.

Assign each final rim occurrence to a nearest initial mark.
Use Lemma~\ref{mc:lem:metric} at a sufficiently large constant
multiple of $R$. Charge a small disk to one of its marked
occurrences and a near sector to its first foot, using the
next mark if that foot is unmarked. Each mark receives
$O(1)$ charges since we retain just one foot per coordinate
and an unmarked gap has constant coordinate
(\S\ref{mc:sec:weightedrim}). For a rim without marks use the initial
marks provided there. Each such table exposes
$O(D)$ noncommon names, all within $O(D)$ of the charging mark.
Count marked rim steps and the allowed jumps over
unmarked intervals.

Place the table at the assigned initial mark and include its
noncommon interface in every bag containing that mark. Thus
$O(R^2)$ final occurrences cost $O(R^2D)$ labels per initial
mark.
Two uses of the same physical point of one original disk
are placed at initial marks within $O(R)$ of each other.
Their bags therefore touch. For distinct occurrences of
one cut vertex, even in a single disk, first use the
bags of their initial copies and the edge for equal names.
In detail add the cut name also to all bags of its
initial occurrences. A use in one disk is at distance
$O(R)$ from its initial occurrence there. The same
argument applies to bag names of a vortex with an
interval reaching several split positions. Within
one true vortex interval the positions have bounded
distance by the hub convention. At a break between
original disks or different true intervals include
the constant end bags among the common names.

For an entirely unflagged disk there are also constantly
many gates, possibly far from their sector tables.
Put these gates in all bags of the initial marks assigned
to any of its terminal rim occurrences. These bags are
connected in union, since consecutive marked occurrences
on that rim use adjacent initial marks or the same one.
This costs $O(R^2)$ more names per initial mark.
It allows the unflagged far table to join anywhere
along this connected union. A gate that is also a
short-side label already has a use in this union.
The far tables with flags have only common interfaces.
Original cut links and bounded cells on a cut may
be processed at their incident positions, enlarging
the interaction distance by a constant if required.
All other bounded factors at gates are handled at
the gate names. Empty cases need only constantly many
extra bags. With $O(R)$ initial marks per bag by
Lemma~\ref{mc:lem:metric}, we use $O(R^3D)=O(D^4\log^3 s)$
transient labels per bag.
\end{proof}

\subsection{The two uses of a surface piece}\label{mc:sec:surfaceend}

\begin{proposition}[One surface piece]\label{mc:prop:surface}
For the model of Section~\ref{mc:sec:model} with the width
assumption of this section, the local menu requirements hold.
With a constant number of original labels one can also
compute sufficient tables in deterministic time
$2^{O(s\log\log(s+2)/\log(s+2))}N^{O(1)}$.
\end{proposition}
\begin{proof}
The menu construction was given in
Section~\ref{mc:sec:connecthubs}. For the table calculation
apply the same opening, but process all pieces on the
cut drawing jointly. The original labels and the bounded
number of gates between long tubes can be common names.
Use the weighted rim splitting argument on the opened
disks followed by the simultaneous trials \eqref{mc:eq:flags}, counting
also original labels as damage. There are polynomially
many initial marks, and at most three charges per
surface-cell activation in disjoint blocks. In the
resulting table requests the geometry is that of the
one-vortex calculation. We can use the full activation cap $s$ in these requests.
The surface opening is done just once before calling
the one-vortex algorithm. In an individual disk use
the port occurrences as distinct names when needed,
including the labelled copies at any cut. Only their
prescribed masks can agree in the subsequent joins.
The stronger equivalence of Section~\ref{mc:sec:atoms}
allows the identifications. Use only the common names
that actually belong to a subproblem when requesting
its table. Exposed labels of the near and small pieces
number $O(D)$ apart from original labels and a bounded
number of local gates. In particular one does not have
to draw the entire global system of order edges in any
one such disk. For a flagged far piece its intervals
and side walks are in its own cut disk. Its initial
walk account is the fresh one from \eqref{mc:eq:flags}. Empty intervals
between several true vortices can be concatenated by
the convention of Section~\ref{mc:sec:connecthubs}.

Combine the returned tables with Lemma~\ref{mc:lem:jointinterfaces}.
Use the names of this surface for every piece already
present, undoing all current copies of a name together
as in Section~\ref{mc:sec:model}. Count its payment once. The common names have $O(s/L+U)$ occurrences
in the order description, with $O(U)$ starts. The
auxiliary curves for this final join follow the
drawn sides of cuts in the original surface, with
separate sector copies, taking a step along a true
vortex only for the unmarked intervals. Between
consecutive physical tip positions on an opened
cap the required edge uses the old face corner.
Within an old cut face place parallel tracks in the
order of the slit sides. This is the inverse of the
sector operation in Lemma~\ref{mc:lem:metric}. Equivalently
keep each original slit as a thin strip with one
track on either side until all walks are drawn.
At the boundedly many intersections or breaks one
may end the lists and start again. The matching
convention is that of Lemma~\ref{mc:lem:walkcode}.
The fan encoding of Section~\ref{mc:sec:vortexcode}
works in the same way on the fixed surface, with
a separate order path for each of the boundedly
many true vortices. Joret and Wood~\cite{mc:jw} allow
all of these parameters fixed. Thus the joint table
codes have length $O(s/L+U\log s+D^4\log^4 s)$, using
singletons for transient labels. With $D=\lceil s^\beta\rceil$
and $\beta<1/8$ as in Section~\ref{mc:sec:scatter},
$D^4\log^4 s=o(s/L)$.

Each request and each join has the stated time bound.
The number of trials is $2^{O(U)}$ times a polynomial,
and the number of table calls per trial is polynomial.
Lift through the protected bands and use the actual
original graphs to re-encode on the constant boundary.
This proves sufficiency and the time bound.
\end{proof}
\section{Passing through the structural decomposition}\label{mc:sec:structure}

We use the constructive surface splitting result of Hajiaghayi
and JafariRaviz~\cite{mc:gmst}. It matters which representation
of an adhesion is supplied. A clique in a drawing does not
itself guarantee an empty triangular face. We record the
specific part of their construction used below.

\paragraph{A split with attachment locations.}
For weights on the vertices of a graph excluding a fixed
clique, use Lemma~5.1 and Algorithm~2 of~\cite{mc:gmst},
with an incoming set of bounded size as there. The central
set $P$ includes that set. Each component left off $P$
has at most a fixed number $a$ of neighbors in $P$ and at
most half the input weight. The center can be of bounded
order. In the other case, retain the rendition used in
forming $K_0$ in Lemma~6.1 of that paper, before erasing
the unused parts of its map. Its closed vortex disks are pairwise disjoint,
as required in Lemma~6.1. The associated vortex graphs
are disjoint off the extra vertices. We use two features.
\begin{enumerate}
\item Off boundedly many apices it keeps all nodes of
the rendition and the consecutive bag overlaps in the
vortices. Every omitted component of the old split is
inside a nonvortex cell with at most three incident
nodes, or has its nonapex neighbors in one retained
vortex bag. The actual edges are assigned to these
cells or bags. A separate cell of two or three nodes
has its own disk in the rendition.
\item Algorithm~2 then adds only the incoming set and
a bounded set $Y$ to this center. Put \emph{all} these
added vertices among the extra vertices for the present
computation. Every new component is a subcomponent of
one of the preceding ones. Its other contacts remain
at the same cell or bag. Edges to added vertices are
arbitrary extra incidences. If a retained node is
itself treated as extra, one can keep its location as
an unused position. The fixed number of omitted society
positions can be left as empty indices.
\end{enumerate}
In particular there is no need to infer cell locations
from the exact completed torso alone. The boundary
completions themselves are not edges in the minor test.
Use actual edges on $P$ and actual interior components
with their incident edges. If several components are
at the same cell, group those with the same nonextra
scope. A common three-scope group supplies the connected
realization of the projection. Other two-scope groups
can be put in thin separate lenses along the appropriate
sides. One-ended groups are local to their contact.
If a component was deliberately set aside for a separate
problem, do not insert its removed connections in the
projection.

For clarity, a supplied width $W$ for the input gives
width $O_a(W+1)$ on the individual vertices with the
remaining component scopes completed. In each bag replace
any occurrence of a vertex in such a component by its
entire contact set. The trace of a component is connected
and touches the trace of each of its neighbors by edge
coverage. Thus the new traces are connected and each
scope is covered. Only scopes of actual components
are used, along with the individual edges. In particular
this argument need not bound the width of the graph
obtained by completing every bag of a vortex path
decomposition.

\begin{lemma}[Constant-boundary tables]\label{mc:lem:globaltables}
For a fixed excluded clique, polynomial supplied width
and a fixed number of prescribed names, sufficient tables
with budget $r$ can be computed in deterministic time
\[
           2^{O((r+2)\log\log(r+4)/\log(r+2))}N^{O(1)} .
\]
Protections are arbitrary. All table witnesses are sets
of original private vertices.
\end{lemma}
\begin{proof}
Use Algorithm~1 of~\cite{mc:gmst} on the graph off the
prescribed names and retain those names as additional
extra vertices. Their actual incidences can be assigned
at the home of the opposite endpoint. Use the attachment
locations just described in each call. The child
interiors are connected components off the center,
with a bounded incoming set. At each call include its
incoming set among the extra vertices. It is public
in that call. Edges between incoming vertices need
be assigned only in the parent. Other extra vertices
introduced by this local representation have only
constantly many masks. Pay for the eligible ones
homed here only, and include their true costs when
returning the table. They are ordinary named contacts
in child calls when incident there.

From the leaves up, replace each child by the default
and the bounded list of its actual witnesses, one
cheapest per mask and strengthened class on the
bounded boundary. We minimize the true number of
payments, since the internal activation count is used
only within one surface calculation. One may group
several attachments by repeated gluing on a fixed
boundary. The resulting default is still the original
unpaid graph. This gives exactly the model of
Section~\ref{mc:sec:model} with a bounded number of
extra vertices and bounded genus and vortex parameters.
The individual attached graphs exclude a fixed clique
before identifications because they are subgraphs of the
input with incident edges, allowing boundedly many
added contacts. The enlarged graph in the code
argument has a fixed bound independent of the height
of the recursion, because we use actual witnesses
rather than successively enlarging the children.
Use Proposition~\ref{mc:prop:surface} on the center,
or direct computation on a bounded center. At a
bounded center many attachments can be joined
successively. A feasible response restricts to child
responses with compatible masks. Replacing the
private part of each by its table answer gives
no greater cost and preserves equivalence. Conversely
every recorded option has its actual private witness,
so each center witness expands. This proves sufficiency
inductively.

The tree has polynomial size. Its child tables are
computed once before the calculation at a parent.
The surface calculation uses the actual graph and the
stored witnesses, so it never recomputes a child table.
All widths follow from the given decomposition and
the contact replacement argument. This proves the
bound, including a fixed input exponent.
\end{proof}

\begin{theorem}[Local selection]\label{mc:thm:local}
The local selection condition $\mathsf L$ of
Section~\ref{mc:sec:transfer} holds for every fixed
excluded clique and polynomial width bound.
\end{theorem}
\begin{proof}
Apply the constructive split of~\cite[Lemma~5.1 and
Algorithm~2]{mc:gmst} to the current graph with empty
incoming set. Give its $b$ boundary labels weight one and
all other vertices weight zero. If $b$ is at most a sufficiently
large constant, use Lemma~\ref{mc:lem:globaltables} and
retain all witness sites. Otherwise, for each component
containing an old label, reserve that component for a
separate subproblem. Expose its at most $a$ contacts at
the center. Its own labels consist of those contacts
and its old labels. Include all eligible exposed
vertices in a common pool. Omit edges within the
contacts in the separate subproblem. Every other
component is an attachment for which
Lemma~\ref{mc:lem:globaltables} supplies the choices.
Use the surface menu at the center with the old
labels there and all exposed contacts public. Use a
constant-boundary table or continue the weighted
splits on the separate subproblems.

For the separate subproblems $b_i\le b/2+a$ and
$\sum_i b_i\le(a+1)b$. At $b>4a$ choose a fixed $d$ with
$(3/4)^{d-1}(a+1)\le1/2$. Then $\sum_i b_i^d\le b^d/2$,
so only polynomially many centers arise. For disconnected
inputs split componentwise, grouping unlabeled components
in one table. Restrict the supplied decomposition to each
original subgraph.

Use local rate $\theta/4$ and let $\delta_0>0$ be a common
saving in the menu bounds. Pool all sites of options settling
at most $s^{1-\delta_0/2}$ payments. At most $s^{\delta_0/2}$
other choices need be specified. Their locations and sizes
cost $O(s^{\delta_0/2}\log s)$ bits. At total settled cost $j$
the choices themselves use at most
$\theta j/4+O(s^{1-\delta_0/2})$ bits. The pool and additional
lists have logarithmic size $O(s^{1-\delta_0/2})$.

The paid parts are disjoint. With the public decisions fixed,
each private response of an optimum must be cheapest for
its current exterior. Replace the responses in turn and remove
the settled vertices from the pool. This gives the pairs of
$\mathsf L$ in time $2^{\theta r+O(s^{1-\delta})}N^{O(1)}$
for a possibly smaller $\delta>0$. Only the fixed excluded
clique enters the structural routines. The width exponent
and rates can affect powers of $s$ without changing the
exponent of $N$.
\end{proof}

\closingpiece{204pt}
\subsection{Returning to the original graph}\label{mc:sec:finish}

\begin{corollary}[Lists at the deletion budget]\label{mc:cor:lists}
Let $A$ be a supplied set of at most $k+1$ vertices with
$G-A\in\cC$. For every fixed $\eta>0$ we can produce lists
of $O_\eta(k+1)$ vertices of $G$ in total deterministic time
$2^{\eta(k+1)+o_\eta(k+1)}N^{O(1)}$. If a solution of size
at most $k$ exists then one list contains a minimum solution.
\end{corollary}
\begin{proof}
Theorem~\ref{mc:thm:local} supplies $\mathsf L$ for
Theorem~\ref{mc:thm:transfer}. Local payments refer to original
vertices and lifting reverses all free removals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mc:thm:target}]
Insert the vertices in any order. At each step the old solution
and the new vertex give the set $A$ of Corollary~\ref{mc:cor:lists}.
Minor closure permits rejection at any failed prefix. Keep one
solution through budget $k$ until the last step, when we minimize
over the lists.

Enumerating subsets at one fixed rate and testing the original
graph for the excluded minors~\cite{mc:dp} already gives time
$2^{O(k)}N^{O(1)}$. For the claimed bound generate the lists
at rate $\eta$ first. Once their length bound $C_\eta(k+1)$
is fixed, use Theorem~\ref{mc:thm:verifier} at rate
$\eta/(C_\eta+1)$. Including all prefixes, the cost is
$2^{2\eta(k+1)+o_\eta(k+1)}N^{O(1)}$ with the exponent of $N$
independent of $\eta$. Rate-dependent powers of $k+1$ enter
the lower-order term. Apply Proposition~\ref{g:three} to
interleave the algorithms, including construction of the
constants, with the obstruction family fixed.
\end{proof}

\section{Protecting vertices and deleting edges}\label{mc:sec:mixed}

The modulator in Corollary~\ref{mc:cor:lists} has two roles.
Removing it gives a graph in $\cC$. In the original application
its vertices are also possible purchases. We separate these roles
to handle edges, which we will represent by new vertices while
protecting the rest of the construction.

\begin{theorem}[Mixed deletion to a fixed minor-closed class]\label{mc:mixed}
Fix a minor-closed class $\cC$. In a simple undirected graph $G$
specify the vertices and edges eligible for deletion. In deterministic
$\rateK$ time we can find eligible sets $X\subseteq V(G)$ and
$Y\subseteq E(G)$ of minimum total size with $(G-Y)-X\in\cC$
and $|X|+|Y|\le k$, or report that none exist.
\end{theorem}
\begin{proof}
\step{An initial modulator}
First allow purchases only at a specified set $P_0$ of vertices.
We can assume $k>0$ and a nontrivial class. Run
Theorem~\ref{mc:thm:target} once with all vertices eligible.
Failure rules out a legal solution. Otherwise the returned set
$A$ has size at most $k$ and $H=G-A$ belongs to $\cC$.
We do not charge $A$ or require $A\subseteq P_0$.

\step{Preserving eligibility}
Follow a minimum legal solution through
Theorem~\ref{mc:thm:transfer}, with its fixed surviving mask on
$A$. Initialize the pool off $A$ to $P_0-A$. The following details
explain why eligibility can be enforced even in the first round.

\begin{enumerate}
\item Use all of $H$ in the initial width reduction.
The incidence count still loses at most $k$ supports to
purchases. Free wall removals are reversible for every surviving
payment set, even when a removed vertex is protected. Restricting
the optimum cannot strictly reduce its cost, since restoration
would then give a cheaper legal solution.
\item Use whole bags, separators and contact sets for the
decompositions. Offer only their eligible vertices. In each local
problem of Section~\ref{mc:sec:private}, allow only the initial
eligible sites in the first round and only the current pool in
later rounds. Unlisted vertices remain in the graph being tested.
\item In the argument with interchangeable components, restoring a
touched copy introduces no purchase. It therefore contradicts
minimality among legal solutions just as before. With the boundary
decisions fixed, condition $\mathsf L$ permits arbitrary private
protections by Theorem~\ref{mc:thm:local}. All permanent purchases
and all replacements stay eligible.
\end{enumerate}

At bounded scales in Section~\ref{mc:sec:rates} we also need the
input exponent independent of the rate. Here $|A|\le k$ is bounded.
Use the initial wall reduction on $H$, taking all of $A$ as extra
apices and using cap $k$. Add $A$ to every bag of the resulting
bounded-width decomposition. For each legal mask on $A$ use the
bounded-width calculation of Section~\ref{mc:sec:attained},
retaining protections and unit costs. Restore the erased vertices
for free. The cost is $f(k+1)N^{O(1)}$ with a common input exponent,
since the excluded clique off $A$ stays fixed.

Finally intersect each list, including its part in $A$, with $P_0$
and apply Theorem~\ref{mc:thm:verifier} on the original graph.
One list contains a legal optimum whenever the budget suffices.
The same rate choices as in Theorem~\ref{mc:thm:target} apply.

\closingpiece{232pt}
\step{One vertex per edge}
Write $\cC=\operatorname{Excl}(\cF)$. Form $G^+$ by subdividing
every edge once, with new vertex $m_e$ on edge $e$, and attaching
three protected leaves to each original vertex.
For $F\in\cF$ attach three leaves at each vertex to obtain
$F^\star$, leaving its edges intact. Put $m(Y)=\{m_e:e\in Y\}$.
Deleting the midpoints first gives $G^+-m(Y)=(G-Y)^+$.
Consequently~\eqref{mc:eq:markedminor} applied to $G-Y$ gives
\[
 F\preccurlyeq (G-Y)-X
 \quad\Longleftrightarrow\quad
 F^\star\preccurlyeq G^+-m(Y)-X .
\]
The protected leaves force every original branch set of the
pattern to contain an original host vertex. This is why the
identity also works for patterns with isolated vertices or
several components. Give each original vertex and each midpoint
the eligibility of the object it represents. Apply the vertex
algorithm just proved to the fixed class excluding the $F^\star$.
The construction has linear size and preserves the cost of every
choice. Reading off the original objects completes the proof.
\end{proof}

\paragraph{Edge Planarization.}\label{mc:edge-planar}
Here even the leaves are unnecessary. Subdivide each edge once
and permit only midpoints. The surviving graph is a subdivision
of the graph after the corresponding edge deletions, and planarity
is invariant under subdivision. This gives the same search bound
on arbitrary graphs, with no maximum-degree assumption. Subdivision
alone would fail for general targets, since subdividing one edge of
$K_2$ already creates a $P_3$ minor.
\clearpage
\section{Encoding one prescribed set of vertices}\label{mc:sec:onepool}

Theorem~\ref{mc:thm:verifier} tests a prescribed set of $p$
vertices in subexponential time. We now ask what we can store
about the graph in polynomial time, before any of the $p$
decisions are known. We do not yet have to find the set.

\begin{theorem}[Encoding all choices on a given set]\label{mc:thm:onepool}
Fix a minor-closed class $\cC$. Given a graph $G$ and $p$ distinct
named vertices $L$, in deterministic polynomial time one can write a
description of $(p+2)^{O_{\cC}(1)}$ bits with the following property.
For each set $Y\subseteq L$ of surviving names, a decoder
either rejects or produces a graph $R_Y$ of order polynomial
in $p+2$ with the names $Y$.
For every graph $E$ meeting $G$ just on $L$, put $E_Y=E-(L\setminus Y)$.
Then
\[
 (G\cup E)-(L\setminus Y)\in\cC
 \quad\Longleftrightarrow\quad
 R_Y\text{ is returned and }R_Y\cup E_Y\in\cC .
\]
The decoder runs in polynomial time in the description and the mask.
Private vertices of $R_Y$ are fresh. No two distinct surviving names are
identified. We allow arbitrary edges among the names in $E$.
\end{theorem}

One description must work for every mask. Invoking
Lemma~\ref{mc:lem:wall} separately for each mask could erase
a different vertex each time. We first find a common vertex.

\begin{lemma}[One row in a plane wall]\label{mc:lem:foldedrow}
Fix an odd $r\ge 3$. In the plane display of
Section~\ref{mc:wallconstruction}, take a wall box of height $g$,
with the usual brick drawing and enough space for $r+1$ rows above
and below a middle row. Choose one ground vertex on the horizontal
path of each internal pair of that row. From any $2r^2$ marked
pairs one can draw an $r$-wall in the box so that at every
degree-three vertex of the new wall, the segment up to, but
excluding, the next branch vertices contains the chosen ground
of a marked pair. Here we take all three segments at the branch.
\end{lemma}
\begin{proof}
In the plane incidence graph each horizontal pair path contains
a ground vertex, since the two classes are grounds and cell centers.
Treat a pair as a grid point for the construction. Use the $2r^2$
positions from left to right in blocks of $2r$, one per row of
the new elementary wall, reversing alternate rows. Skip the two
pruned positions. Join successive positions of a row horizontally.
For each pair of consecutive blocks the $r$ vertical edges of the
elementary wall have nested endpoint intervals. Draw these edges
with two vertical legs and a horizontal segment at offsets
$1,\ldots,r$ from the middle row, innermost first. Alternate the
side of the row from one gap to the next. Inner legs stop before
outer horizontal segments. No position has two legs, and gaps
on the same side use disjoint intervals.

Lift this drawing through the pairs of the original wall.
The four directions at an internal pair use two ports at each
end of its horizontal path. Two directions need just their connecting
subpath. Three directions force the whole path and give exactly one
branch vertex. The rest of that path has degree two. The construction
preserves the cyclic order at each grid point. The leftmost used
point belongs to the first row and can be reached from the outside.
Consequently the internal bricks have their ordinary inside in the
display. Indeed each misses that first row and its complementary
wall material is connected, as in Section~\ref{mc:wallconstruction}.
\end{proof}

\begin{lemma}[Width for all masks]\label{mc:lem:onepoolwidth}
Put $H=G-L$. If $H\in\cC$ and $\cC$ excludes a fixed clique, we
can remove vertices of $H$ in deterministic polynomial time until
the graph remaining in $H$ has a supplied tree decomposition of bag
size $(p+2)^{O_{\cC}(1)}$. Every removal preserves the membership
test in Theorem~\ref{mc:thm:onepool} for every $Y,E$.
\end{lemma}
\begin{proof}
Choose a fixed $h\ge 8$ with $K_h\notin\cC$. Work with the current
$H$. Use the width and display construction of
Section~\ref{mc:wallconstruction} in this $K_h$-minor-free graph.
Request
\[
        1+h\binom{p}{h}\quad\text{disjoint buffered supports}
\]
with a wall box of height $g$ inside each. Their projections in
$H$ are disjoint connected sets. The common set of structural
apices has bounded size. The required width is polynomial in $p+g+2$,
so below that threshold use the supplied decomposition and stop.

For each $h$-subset of $L$ count the supports adjacent in $G$
to all its members. If the count is at most $h$, strike all the
supports counted for it. At least one unstruck support $D$ remains.
If $v\in D$ and the test is positive after erasing $v$, then
\[
                       |N_G(D)\cap Y|\le h-1 .
\]
Otherwise at least $h+1$ supports saw the same $h$ surviving
vertices. At least $h$ of those supports are intact even after the
erasure. Contracting them gives a $K_{h,h}$ minor and hence a
$K_h$ minor. We count the ground vertices and private originals
of the full support when taking its neighborhood.

Consider all
\[
                   q\le \sum_{i=0}^{h-1}\binom pi
\]
possibilities $S$ for $N_G(D)\cap Y$. For a fixed possibility add
$S$ to the structural apices. The other surviving names have no
edge to the displayed interior. Use the colors of
Section~\ref{mc:wallmove} for this bounded set of apices.
All exterior data, including edges among the apices, are left free.
The incidence drawing was made in $H$ and is common to the choices.
In particular edges to the added apices are handled as apex
incidences in the expansion of Section~\ref{mc:wallconstruction}.

For this one choice a fixed odd height $r$ suffices for the following
operation on any wall supplied by Lemma~\ref{mc:lem:foldedrow}.
Use the descent with odd gaps of Section~\ref{mc:wallrings} to find
a homogeneous wall large enough for the local irrelevance claim
of Section~\ref{mc:wallmove}, at private cap zero. The height is
constant because the color bound for this choice is constant.
These arguments use the brick drawing in the fixed plane incidence
graph. In particular the contact paths to any new surrounding
cycle are obtained by truncating the original paths to the corners
at their first visits to the cycle. All new cycles lie in the
buffered support. No exterior edge off the apices reaches a ground
in the working interior.

Choose a branch well inside the central cycle, with its incident
wall segments still inside. Reserve two extra layers if needed.
It is a branch of the supplied wall,
since we only took subdivisions inside it. Each incident segment
must continue through the degree-two vertices of that wall.
Thus the central support contains the chosen ground of a marked
pair. The local irrelevance claim and~\eqref{mc:eq:markedminor}
allow this original vertex to be erased for this choice under
every exterior. More explicitly, each forbidden model can be
moved off the entire central support. The reverse implication
follows by taking a subgraph.

For each $S$ begin again with all candidate pairs. As long as
$2r^2$ remain unclassified, apply the operation to that many
of them and certify one more pair for $S$. Leave the graph
unchanged during certification. At most $2r^2-1$ pairs are
uncertified for each $S$. Choose $g$ large enough to have
more than $q(2r^2-1)$ candidates and the indicated margins. Use the
upper bound on $q$ to choose this height before finding $D$.
One ground vertex is certified for every $S$. Erase just that
vertex and restart. Masks with more surviving neighbors were
already ruled out even after that erasure. There are at most
$|V(H)|$ restarts, with polynomial work per restart.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mc:thm:onepool}]
For the universal class output only the surviving names. Otherwise
fix $h$ as in the width lemma. Reject every mask if $H=G-L\notin\cC$.
Apply Lemma~\ref{mc:lem:onepoolwidth} and keep the notation $G,H$
for the reduced graphs. Let $w$ be the supplied bag bound.

\paragraph{Limiting the number of surviving names.}
For each $h$-subset $T$ of $L$, consider the connected sets of $H$
adjacent to every member of $T$. Use the deepest-top procedure at
the end of Section~\ref{mc:sec:width} on the subtrees of bags
meeting these sets. Either find $h$ disjoint subtrees, or hit all
of them with fewer than $h$ nodes. The procedure is polynomial.
For a proposed top, retain the vertices whose entire bag subtrees
lie below or at that node and avoid earlier hitting nodes, and
test the resulting components for adjacency to $T$. A deepest
successful node is the top of such a component's subtree.
Any remaining subtree meeting it must contain this top.

In the packing case forbid the joint survival of $T$, again by
$K_{h,h}$. Otherwise add the hitting bags to $B$, initially empty.
We have $|B|\le (h-1)w\binom ph$. In a mask passing the prohibitions
each component of $H-B$ is adjacent to fewer than $h$ members of
$Y$. This bound counts neighbors of the original whole component.

\paragraph{Limiting the number of components.}
Write $W=B\cup L$. For each $T\subseteq W$ of size at most $h$,
including the empty set, consider all components $D$ of $G-W$
seeing at least $T$. Group them by their class under all exterior
membership tests on $T$, using the graph on $D\cup T$ without
edges inside $T$. There are a constant number of classes at this
boundary size by Section~\ref{mc:sec:permanentband}. Retain the
union of the following selections over all $T$ and all classes.
Keep all components of a class if possible, up to
\[
                      h+1+\Delta |W|+f .
\]
Here $f$ bounds the number of connected components of each forbidden
graph, and $\Delta$ bounds the maximum degree in a minimal witness.
Such a constant follows by using one edge per adjacency, minimal
trees connecting their ends and a single vertex for each isolate.

Fix a mask and exterior for which the retained graph passes.
An omitted component cannot have $h$ surviving neighbors in $W$,
by the same contraction argument using its retained copies.
Restore components one at a time. If adding $D$ creates a forbidden
minor, let $T$ be its exact surviving neighborhood in $W$ and
choose a minimal witness. It meets at most $\Delta |W|+f$
components off $W$ from $H-B$. Each such component either uses
a witness edge at $W$ or contains a whole connected component
of the witness. There is an entirely unused retained copy at $T$.
Remove this unused copy temporarily, then replace $D$ by that
copy restricted to $T$. The class equality preserves failure.
The resulting graph is a subgraph of the graph before restoring
$D$, contradicting membership. Extra contacts of the copy do
not invalidate this argument. The converse is by restriction.

The dependence on the whole public set has a reason. For the
target excluding $K_3\sqcup K_1$, take a chordless cycle alternating
between public and private vertices, together with one more private
vertex that is isolated. At the empty contact set every private
component has the same one-vertex type. Keeping just a constant
number of arbitrary copies there can discard the isolate while
all cycle vertices are retained by the other selections. The cycle
alone passes, since every model of $K_3$ uses every vertex of it.
Restoring the isolate makes the test fail.

\paragraph{Encoding the retained components.}
Store the graph on $W$, the prohibitions and the original
neighborhood in $L$ of each retained component. For such a
component $D$ put $B_D=N_H(D)\cap B$. For every
$S\subseteq N_G(D)\cap L$ of order below $h$, use the piece
on $D\cup B_D\cup S$, with boundary $B_D\cup S$ and all
edges within that boundary omitted. This piece excludes
$K_{2h}$, since removing $S$ destroys at most $h-1$ branch
sets and leaves a subgraph of $H$.

Apply Lemma~\ref{mc:lem:wall} to this piece at private cap zero.
The final partition of Section~\ref{mc:sec:width} has
$O(|B_D|+1)$ public vertices and parts, with constantly many
contacts per part. Keep the public graph and replace each part
by a constant-order graph of its class under exterior membership
tests on the contacts. For example enumerate graphs on the
same contacts by increasing order, using the bounded tests of
Section~\ref{mc:sec:permanentband}. The old part is a witness
and there are only finitely many classes, so the search cost
apart from testing the input is bounded for fixed data. All
contacts in this use survive. Store the assembled representative.

For a mask $Y$ check the prohibitions, keep the public graph on
$B\cup Y$ and at each retained component select the representative
for $S=N_G(D)\cap Y$. The exterior of each substitution consists
of everything else, including the actual exterior on the surviving
names. Thus sequential substitution proves the equivalence.
The dictionary has polynomially many entries of polynomial order.
Use consecutive integer labels for the $p$ original names and
renumber the private vertices. This proves the bit and time bounds.
\end{proof}

\begin{corollary}[From one set to a kernel]\label{mc:cor:onepool}
Suppose a deterministic polynomial-time procedure on $(G,k)$
rejects correctly or supplies a set $L$ of at most
$(k+2)^{O_{\cC}(1)}$ vertices containing a solution of size
at most $k$ whenever one exists. Then ordinary unit-cost vertex
deletion to $\cC$ has a deterministic polynomial kernel in $k$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{mc:thm:onepool} with no additional exterior.
Cap the budget at $|L|$. The small description and this budget
define a fixed language in NP. Guess $Y$, check
$|L\setminus Y|$ against the budget, decode and test the
resulting graph for the fixed forbidden minors. Use explicit
graphs in the dictionary and reject malformed descriptions.
For a proper class of unbounded order, ordinary vertex deletion
to the class is NP-complete by Lewis and Yannakakis~\cite{hw:ly}.
The class is hereditary under induced subgraphs and has polynomial
membership testing. A fixed polynomial many-one reduction back to
the ordinary problem gives one equivalent instance. Cap its
budget at its order. Bounded-order targets are decidable by
enumerating the retained set. The universal and empty targets
are immediate.
\end{proof}

The many-one reduction may change both graph and budget.
For the hypothesis we need a single polynomial-size set in
polynomial time. The family of short lists in
Corollary~\ref{mc:cor:lists} can have a large union.
\begingroup
\colorlet{pale}{tint}
\setlength{\emergencystretch}{3em}
\def\eps{\varepsilon}
\def\excl{\operatorname{Excl}}
\def\dist{\operatorname{dist}}
\def\wt{\operatorname{wt}}
\def\inter{\operatorname{int}}
\def\full{\Gamma^+}
\def\base{\Gamma_0}
\def\ch{\Gamma_X}
\def\lab{\operatorname{lab}}
\def\budget{(k+2)^{O(1)}}
\clearpage
\section{One list for unit-cost vertex deletion}\label{mk:sec:road}

\noindent\textbf{From a prescribed set to a kernel.}
Sections~\ref{mk:sec:road}--\ref{mk:sec:end} construct the single set
required by Corollary~\ref{mc:cor:onepool}. The search algorithm
of Theorem~\ref{mc:mixed} and the prescribed-set encoding of
Theorem~\ref{mc:thm:onepool} are independent of this construction.

We return to unit-cost vertex deletion. All vertices may be
deleted. For a finite simple graph $G$ and $k\ge0$ we ask whether $G-X\in\cC$ for some $X\subseteq V(G)$
of size at most $k$. We say that $X$ is \emph{affordable} if
it satisfies this condition. We call deleting one vertex
a payment. An optimum always means a set of minimum cardinality.
We can cap $k$ at $|V(G)|$.

\begin{theorem}[Polynomial kernel for unit-cost vertex deletion]\label{mk:thm:main}
For every fixed minor-closed class $\cC$ there is a deterministic
polynomial-time algorithm producing an equivalent instance
$(G',k')$ of the same problem with encoding length and $k'$
at most $(k+2)^{O_{\cC}(1)}$. There is no restriction on $G$.
\end{theorem}

By the graph minor theorem~\cite{minors} we may fix a finite
list $\cF$ such that $\cC=\excl(\cF)$. We use this nonuniform
convention also for structure and finiteness constants. We can
decide the problem directly for the empty class, the class of
all graphs and classes of bounded order, in the last case
by enumerating the retained vertices. For a constant decision
one can output a fixed instance with that answer. Henceforth
we assume a proper class with members of arbitrarily large
order. We fix $h\ge8$ so that $K_h\notin\cC$, for instance
at least the maximum order of the listed graphs. A \emph{test}
asks for a specified member of $\cF$ as a minor. We also use
smaller auxiliary families of rooted tests. A single model
of a disconnected graph is required to use disjoint branch sets
for all its components simultaneously.

\paragraph{Forbidding a deletion while keeping the vertex.}
Write $\tau(G)$ for the unrestricted optimum. We first make
the reductions of Theorem~\ref{mk:thm:width} and
Proposition~\ref{mk:prop:pieces}. From then on we work with a
fixed graph. Start with every vertex eligible. While the set
$L$ of eligible vertices is too large, find one $x\in L$
and replace $L$ by $L-\{x\}$, keeping the invariant
\[
 \tau(G)\le k\quad\Longrightarrow\quad
 \exists X\subseteq L\quad |X|=\tau(G),\qquad G-X\in\cC .
\]
Call such a step a \emph{safe omission}. Each iteration must be
polynomial in the order of the input, even if $\tau(G)>k$.
Only the final number of eligible vertices must be polynomial
in $k+2$.

There are two uses of optimality. To prove that a region contains
few paid vertices, we may compare with \emph{any} cheaper solution
in the true graph, even one deleting a vertex no longer eligible.
For an actual replacement of equal cost we must respect eligibility
and every fixed exterior decision. For example, take $t$ triangles
sharing one vertex $v$ and otherwise disjoint. To leave a forest,
one unrestricted payment suffices. If $v$ must stay, each triangle
needs its own payment. This comparison uses the freedom to delete
$v$. Section~\ref{mk:lpe:section} explains how to preserve
the decisions on a set of vertices specified in advance
when its size is included in the parameter.

\paragraph{The earlier list algorithm.}
Even a polynomial kernel can leave $\Theta(k\log k)$ bits just
to name a solution. Conversely the short lists used for search
can have a large union. The proof below uses neither fast SAT
nor the running time of Theorem~\ref{mc:thm:target}.
The common ingredients are the incidence drawing, irrelevance
under exterior tests, and replacement of parts through their
actual interfaces.

\clearpage
\subsection{How the proof finds one vertex to omit}\label{mk:sec:how}
After the width reduction, use a public set to separate the
graph into polynomially many pieces. For any one piece we can
try all possibilities for the bounded number of its surviving
neighbors in the modulator. Each trial is a problem on a graph
excluding a fixed clique, with a supplied polynomial bound on
bag size. Section~\ref{mk:sec:trial} explains how to combine these
trials without guessing the public decisions simultaneously.

\begin{center}
\begingroup
\tikzset{mkbox/.style={rounded corners=2pt,draw=ink!65,fill=tint,
  minimum height=1.15cm,align=center,inner sep=3pt,text width=4.22cm,font=\small},
 mkarr/.style={->,>=stealth,draw=dim,thick}}
\newcommand{\mkplace}[3]{\hyperref[mk:#1]{\textbf{#2}}\\[-1pt]\hyperref[mk:#1]{#3}}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[mkbox] (a) at (0,0) {\mkplace{prop:pieces}{Few pieces}{Bound the public set}};
 \node[mkbox] (b) at (5.10,0) {\mkplace{prop:surface}{Surface piece}{Work off local apices}};
 \node[mkbox] (c) at (10.2,0) {\mkplace{lem:install}{Disk with guards}{Place one token per block}};
 \node[mkbox,draw=ocean,fill=ocean!4] (d) at (0,-1.96) {\mkplace{thm:loc}{One contour}{Bounded private cost}};
 \node[mkbox,draw=ocean,fill=ocean!4] (e) at (5.1,-1.96) {\mkplace{thm:two}{Two contours}{Locate their union}};
 \node[mkbox,draw=rust,fill=rust!4] (f) at (10.2,-1.96) {\mkplace{prop:path}{One interval}{Exchange one payment}};
 \node[mkbox] (g) at (0,-3.79) {\mkplace{lem:cap}{First list}{Cover the bounded cost}};
 \node[mkbox] (i) at (10.2,-3.79) {\mkplace{cor:cap}{Second list}{Cover the remainder}};
 \node[mkbox,draw=ocean,fill=ocean!7] (x) at (5.10,-3.79) {\mkplace{sec:end}{Omit one candidate}{Outside both lists}};
 \draw[mkarr] (a)--(b);\draw[mkarr] (b)--(c);
 \draw[mkarr] (c.south)--++(0,-.37)-|(d.north);
 \draw[mkarr] (c.south)--++(0,-.37)-|(e.north);
 \draw[mkarr] (e)--(f);\draw[mkarr] (d)--(g);\draw[mkarr] (f)--(i);
 \draw[mkarr] (g)--(x);\draw[mkarr] (i)--(x);
\end{tikzpicture}
\endgroup
\end{center}

The central geometric difficulty is that a vortex of bounded
width may have arbitrarily many positions along the boundary.
We use a plane drawing with an auxiliary point recording their
order. Long sequences of connected rows allow the exchange of
Section~\ref{mk:sec:bands}. Otherwise we reach disks in which the
vortex meets the rim in at most one interval. Each of many
separated blocks in such a disk carries a \emph{token},
representing one eligible original vertex. A bounded list of
rooted tests describes what a block can supply to an exterior
through a planar collar (\S\ref{mk:sec:collars}).

\paragraph{Two drawings.}
Following a geometric idea of Koana and Kumabe~\cite{mc:planarkernel},
we analyze the faces determined by an optimum. Here even a
payment inside a piece with three contacts may change the drawing.
The algorithm sees a fixed refinement instead. It runs both
searches in that refinement, before seeing the optimum. Each
search covers at least nine tenths of the tokens in the large
case. An unlisted token covered by both gives the candidate $x$.

\paragraph{One comparison suffices.}
Fix the disk $R$ containing this token in the second search and
its list $L_R$ \emph{before} adding any sites for a bounded
remainder. Among compatible unrestricted optima with the required
exterior held fixed minimize $|X\setminus L_R|$, counting original
vertices. In the two-contour case an unlisted payment matched to
the common path would admit the exchange of
Proposition~\ref{mk:prop:path}. A cheaper choice contradicts optimality.
At equal cost the exchange removes an unlisted payment and adds
only listed payments. This contradicts the secondary minimum.
The path is needed only for this one comparison. At most a constant
number of unmatched private payments remain to be covered.
Section~\ref{mk:sec:end} gives the full argument for both cases.
\clearpage
\section{Tests under gluing}\label{mk:sec:interfaces}

\paragraph{Conventions.}
In a connected plane map a face means an open region. We use
the dual with edge multiplicities, distinguish occurrences
of a repeated corner and allow digons. At a simple cycle
the inside is the side missing the specified outside face.
A disk includes its boundary. We may view the sphere with a
point of the outside face removed as the plane. Incidence
lengths count edges unless a weight is specified. A linkage
uses vertex-disjoint paths. A path between two sets can consist
of one vertex of their intersection, and separators can contain
ends unless otherwise stated. Polynomial bounds on sizes of
lists and perimeters concern numbers of positions, independently
of the order of the original graph. Running times are
polynomial in the original input size for fixed targets.

\paragraph{Interfaces.}
A piece has a set of named boundary vertices. We glue by
union, identifying the same names. A \emph{mask} fixes which names survive on both sides.
We can specify it by the survivors, as in Theorem~\ref{mc:thm:onepool},
or by their complement, the names already paid for. An exterior may introduce
arbitrary edges among the names. Some constructions distinguish
several boundary occurrences of a vertex and prescribe their
identification. For actual substitutions we identify these
occurrences by their prescribed names. Distinct names remain
distinct. A \emph{type} at a fixed mask gives all minor test
answers under every gluing along the surviving names. There
are no further deletions or identifications of those names
during such a test. When expressly needed at a bounded
interface we may keep the tuple of these types for all
masks or even for all partitions and masks of the resulting
classes. Masks are always imposed on both sides of a gluing.

\begin{lemma}[Minor and linkage tests on a bounded boundary]\label{mk:lem:type}
For fixed bounds on the number of names and on the test
graphs, there are finitely many types. They can be tested
for equality in deterministic polynomial time. Equality
is preserved by gluing and forgetting names. The same holds
if we include the answer to every prescribed disjoint paths
query of bounded order with terminals in the exterior,
including named vertices.
\end{lemma}
\begin{proof}
Suppose two pieces are distinguished. Fix a mask and exterior witnessing this,
first imposing any prescribed partition. For a minor take a model with
one chosen edge per required adjacency and a minimal tree
in each branch set joining the chosen ends, using a single
representative for an isolated vertex. Mark all names, the
ends of chosen edges, the junctions of the trees and isolated
representatives. The number of marks and the maximum degree
in this witness are bounded. Keep its parts in the exterior
and all boundary names. Suppress unmarked private chains there,
retaining one subdivision if needed to keep different edges
separate or to avoid joining two names by a new edge.
Use only contractions away from named vertices. The resulting
exterior is a minor fixing the surviving names. It still gives
a positive test and by minor closure cannot change the negative
answer. It has bounded size. For the path queries keep the
terminals and split the exterior paths also at names.
A solution on the abbreviated exterior lifts along disjoint
chain interiors. Thus a bounded list of exteriors suffices.
All tests are polynomial by fixed disjoint paths and minor
testing~\cite{mc:dp}. For composition, all the rest of an
assembly and an eventual exterior form an exterior at the
current names. In the linkage version the tests after gluing
still have all their terminals in this exterior.
\end{proof}

We also test for bounded minor models with specified roots,
each root required in a designated branch. To see the algorithm
directly, mark the required root positions as well as the
previous marked vertices. Enumerate the bounded tree shapes
and their mark images. For each tree path to realize, either
take a direct edge or reserve its first and last internal
vertices, with their incident edges, permitting a common
internal vertex for a two-edge path. The remaining nontrivial
paths must link disjoint pairs avoiding all other reservations
and marked positions. Use~\cite{mc:dp}. This also implements
bounded rooted subdivision tests. It only gives a polynomial
whose exponent can depend on the fixed data, which suffices.

\begin{lemma}[Two constant-interface operations]\label{mk:lem:static}
Let $B$ be a bounded interface.
\begin{enumerate}
\item Given a constant bound $c$ on the private payments in
a solution, one can mark a constant number of currently
eligible sites so those payments can be moved to marked
sites, respecting the actual exterior and mask and preserving
each test at no increase of cost.
\item If there are already only constantly many eligible
private sites one can temporarily replace the piece by one
of bounded order. Every subset of eligible sites and every
boundary mask give the same tests in any exterior as before.
The eligible sites retain their original identities.
\end{enumerate}
Both operations are deterministic and polynomial.
\end{lemma}
\begin{proof}
For the first operation enumerate sets of at most $c$ payments.
Keep one cheapest eligible realization per attainable type
and mask. Include its sites. For the second operation name
all eligible sites and keep the static type with every
mask on this enlarged set. Only the designated sites are
eligible after replacement.

One can prescribe in addition any fixed finite set of
polynomial-time Boolean conditions on the piece with its names,
including the edges owned among names, nonemptiness of
the interior and whether each of its components sees every
member of a specified subset of $B$. Enumerate graphs on the
same names and increasing numbers of additional vertices
until the type and all conditions agree. The old piece is
a witness that the search terminates. There are finitely
many combinations of type and truth values, so for the
fixed bounds the number of graphs examined is bounded
by a constant, independently of the input.
\end{proof}

In particular we can demand the following in the second
operation. A group of private vertices at a fixed set of
ordinary roots can have many components. If each component
touches each ordinary root in the old graph, the same is
true in the substitute, and a nonempty group stays nonempty.
In this use the components are of the graph on all the
group vertices, including the temporarily named eligible ones.
We do not need the substitute to be a minor of the old piece.
We apply the operation only for computing types and possible
sites. We undo it before using any claim that the host excludes
a fixed clique or any comparison allowing new unrestricted
private payments.
\closingpiece{150pt}
\section{A polynomial bound on treewidth}\label{mk:sec:width}

The first step needs no candidate list. We reduce the width while
preserving \emph{every} solution on the remaining vertices of size
at most $k$. Throughout, $h$ is the fixed excluded clique order of
Section~\ref{mk:sec:road}.

\begin{theorem}[Width reduction under the deletion promise]\label{mk:thm:width}
In deterministic polynomial time we can reject correctly or
return an induced subgraph $G'$ of the input $G$ with a tree
decomposition of width $(k+2)^{O_{\mathcal F}(1)}$. For every
$X\subseteq V(G')$ of size at most $k$,
\[
             G'-X\in\mathcal C \ \Longleftrightarrow\
             G-X\in\mathcal C .
\]
Every affordable solution in $G$ restricts to one in $G'$.
The family may contain disconnected graphs.
\end{theorem}

The proof has two parts. The first uses the promise implied by
an affordable solution only to find a large grid. The second
works in the original graph, including all edges incident with
that grid. No approximate solution or branching step is required.

\subsection{An elementary deterministic width procedure}

Here is a coarse approximation sufficient for the unrestricted
input. We give the details to keep the deterministic part
explicit.

\begin{lemma}[Balancing specified terminals]\label{mk:lem:spread}
For $t\ge1$ and a nonempty set of $m$ terminals, one can find
a vertex separator of size at most $4t(1+\ln m)$ with at most
$2m/3$ terminals per component, or certify that the graph
has no tree decomposition of bag size at most $t$.
The time is deterministic polynomial.
\end{lemma}
\begin{proof}
Let $x_z\in[0,1]$ be vertex lengths of sum at most $t$.
For terminals $a,b$ use shortest-path distance counting both
ends, capped at one, denoted $d_x(a,b)$. Require
\[
                 \sum_{b}d_x(a,b)\ \ge\ m/2 \qquad\text{for every }a.
\]
This is polynomial linear feasibility. Use a variable
$0\le d_a(z)\le1$ for each terminal and vertex, constrain
$d_a(a)\le x_a$ and $d_a(z)\le d_a(y)+x_z$ at every oriented
edge $yz$, and use the variables on the terminals for the
lower sums. At a feasible solution actual capped distances
are at least these variables. A centroid bag in a decomposition
of bag size $t$ gives feasibility by its characteristic
function. Assign each terminal weight one at one of its
bags. Removing a weighted centroid separates the remaining
vertices into components each with at most $m/2$ terminals.
Thus infeasibility certifies the stated conclusion.

For a feasible solution use uncapped distances $d(a,z)$.
For each terminal $a$ put $b(a,z)=d(a,z)-x_z$, with
infinity if unreachable. With a common radius
$\rho\in(0,1/4)$, process the terminals in a permutation.
A vertex $z$ is considered only at the first terminal with
$b(a,z)\le\rho$, if any. Assign it to $a$ when
$d(a,z)\le\rho$, and put it in the separator otherwise.
Leave vertices never considered unassigned.
For an edge $yz$ we have $b(a,z)\le d(a,y)$, and conversely
with the roles interchanged. Thus the first terminal assigning
a surviving vertex considers each neighbor still undecided.
No edge between surviving vertices joins two different classes,
including the unassigned class. Every terminal has been
considered at latest at its own turn. At most $2m/3$ terminals
can have $d(a,z)\le \rho$ for one $a$, by the lower sum.

For the size estimate take a uniform radius and a uniform
permutation. Sort the values $b(a,z)$ at a vertex $z$.
The $i$-th terminal in this order can cause a cut only
on an interval of radii of length at most $x_z$, and
then only if it comes first among at least $i$ available
terminals. The expected total is at most
$4\sum_z x_z\sum_{i\le m}1/i$.
To attain the bound, try a rational interior point of each
interval between successive distance thresholds, including
both $b$ and $d$ values. For a fixed radius the expected
contribution of any undecided vertex is the fraction of
its available terminals which would cut it, or zero if
there are none. Choose each next terminal to minimize
the conditional expectation, recomputing that sum.
All these operations take polynomial time with rational
numbers of polynomial bit length.
\end{proof}

Taking a sufficiently large integer $m=O((t+1)^2)$ so that
$4t(1+\ln m)+1\le m/4$, the procedure gives a tree
decomposition of bag size $O(m)$ or a certificate of
failure at $t$. For example $m=10^5(t+1)^2$ suffices.
In a call take the inherited boundary of at most $m$
vertices, and fill it to $m$ terminals arbitrarily, stopping
with one bag if the part has at most $m$ vertices. Find the
separator on this induced part, adding any one interior
vertex if needed to ensure progress. Use the terminals and
separator as a bag. The components off it recurse with
their neighbors in this bag, at most $2m/3+m/4<m$ since
the neighbors off the separator lie in one component
after the separator alone is removed. Child boundaries
are contained in the parent bag, so the result is a tree
decomposition. The strict interiors of siblings are disjoint
and each nontrivial call consumes a new private vertex.
By using a leaf only for a nonempty remaining component
there are polynomially many calls.

\subsection{A deterministic grid under the deletion promise}

\begin{lemma}[A grid or a decomposition]\label{mk:lem:grid}
Given $g\ge 2$, in deterministic polynomial time one can produce
a tree decomposition of width $(g+k)^{O_h(1)}$, produce a
$g$-by-$g$ grid model, or certify that no deletion of at most
$k$ vertices makes $G$ exclude $K_h$.
\end{lemma}

\begin{proof}
We use the deterministic model version
of~\cite[Theorem~6.5]{mk:rats}. For our fixed excluded clique
and any $g\ge2$, in a $K_h$-minor-free graph this returns
a $g$-grid model or a branch decomposition of width
$O_h(g)$ in deterministic polynomial time. The latter yields
a tree decomposition of bag size $O_h(g)$. At an internal
node of the branch decomposition take the union of the
at most three incident cuts' middle sets, at a leaf the
ends of its edge. The bags of a vertex cover the subtree
between its incident edges and are connected. Add singleton
bags for isolated vertices. Thus for a sufficiently large
constant integer $C_h$, treewidth at least $s-1$ with
$s=C_h g$ forces the grid outcome.

Put $m=2s(2k+1)$. Use the preceding width
procedure with bag threshold $\lceil c_3m^7\rceil+1$
from~\cite[Theorem~5.3(iii)]{mk:kt}. Return a decomposition
if obtained. Otherwise the deterministic
perfect bramble algorithm gives at least $m$ pairwise intersecting
connected subgraphs with every vertex in at most two of them.
Here we request order $m$ to avoid a factor-of-two convention
about the number of members.

Partition $m$ of the members into $2k+1$ groups of $2s$.
In a group the union has treewidth at least $s-1$. Indeed,
in any tree decomposition the subtrees of bags meeting the
members pairwise intersect. A common bag must meet every member,
and each vertex covers at most two. Test the union in each group
for the fixed clique minor~\cite{mc:dp}. If a test is negative,
compute the grid there. If all are positive, any $k$ vertices
meet members in at most $2k$ groups and leave one clique model
untouched. This certifies rejection.
\end{proof}

\subsection{The corner test with a variable clique order}
\label{mk:sec:corners}
The grid lemma calls the algorithm of~\cite{mk:rats} only on a
graph excluding a \emph{fixed} clique. A different parameter
enters the corner construction in Section~\ref{mc:wallconstruction}.
There we worked under a fixed clique exclusion. Here we need
a polynomial bound on the dimensions for $t=k+h$.

We use the four-corner test of Kawarabayashi, Thomas and
Wollan~\cite{mc:ktw} with the wall-path argument of
Section~\ref{mc:wallpaths}. We do not use their
Lemma~7.6 or the subwall conclusion of Theorem~5.2.
See Arnon~\cite[Appendix A]{mc:arnon} for the distinction.

Put $d=t(t-1)$, $D_1=20d$ and $B_1=12288d^{12}$.
In the natural grid contraction of the starting wall $W$, the
depth of a point is one plus its grid distance to the nearest side.
The mesh distance in~\cite{mc:ktw} is the smaller of the maximum
coordinate difference and the sum of the two depths minus one.
Apply Section~\ref{mc:wallpaths}, whose time is polynomial
also in $t$. It gives a $K_t$ model or sets $A_0$ of vertices
and $Z$ of wall vertices of sizes at
most $B_1$ and $3B_1$ respectively. Any path in the graph off
$A_0$ with ends on $W$ and interior off it has ends at mesh
distance less than $D_1$ unless each is within $D_1/2-1$ of $Z$.

Use a common strip of rows for $d$ candidate walls of height $b_1$,
keeping at least $D_1+4$ grid layers between candidates and at
all four outer sides. Reserve another $d+4$ rows above and below
the candidates. Exclude rows within $D_1+4$ of the images of
$Z\cup(A_0\cap V(W))$ when choosing this strip. For example a
starting wall height
\[
              100(4B_1+2)(d+2)(b_1+D_1+10)
\]
rounded up to the next odd integer suffices. The forbidden rows
from the points form at most $4B_1$ intervals of length at most
$2D_1+9$ each. The remaining gaps fit the strip even with a
parity adjustment. The estimate is linear in $b_1$ for fixed $t$.

For each candidate add a four-cycle through its four corners in
rim order. Include each bridge of $W-A_0$ off $A_0$ meeting the
candidate, dropping its feet outside that candidate. A bridge
is an off-wall component with incident edges or an extra edge
between wall vertices. No bridge meets two candidates since for
such a pair of feet both terms of the mesh distance would be
large, far from $Z$. The auxiliary graphs are therefore disjoint.
Test each for a cross joining opposite corners by two disjoint
paths~\cite{mc:dp}. A cross uses no auxiliary four-cycle edge
since all four corners are endpoints.

Suppose all candidates have crosses. Use $d-1$ consecutive
candidates and one vertical track in each of the $d$ gaps,
including the two end gaps. Take $d/2$ untouched horizontal
rows just above and $d/2$ just below. Horizontal pairs contract
to grid points. For the facing rows extend the branch sets on
their respective gap tracks towards each other, splitting
the track at one edge. Use the row of the upper corners to
attach the nearest upper corner on either side of a gap when
present. Do the same below. In a terminal pair the corner is
the unique site with a vertical edge into the box. If the other
site lies outward from it, that site was pruned in the candidate
but remains available in the host. Thus each lead avoids every
other vertex of the candidate. The crosses use only candidate
vertices and private bridge interiors. They supply both diagonals
of each square between the two facing rows. This gives the graph
$H^1_d$ of~\cite[Lemma 3.2]{mc:ktw} as a minor and hence $K_t$.
Only the existence of this model is needed.

Otherwise take a candidate $V$ without a cross. Write $C$ for
its corner cycle. Omit each bridge with a foot outside $V$,
obtaining a graph $P$ still without a cross. An inside foot
of an omitted bridge is at grid distance less than $D_1$
from an outside one by the mesh bound and the margins. Wall
edges themselves can leave only at the rim. Choose a concentric
wall $V_0$ beyond that strip, allowing a few spare layers for
contraction and parity. Every possible exit has a path along
$V$ to a corner avoiding $V_0$. Use only the component of $P$
containing $V$. The projection and packing below therefore
require $b_1=O(D_1+(g+1)\lceil\sqrt j\rceil)$ for $j$ buffered
supports with wall height $g$, with a sufficiently large
absolute constant.

From this point on the disk reduction, the projection to the
incidence drawing and the packing of the $j$ supports are exactly
those of Section~\ref{mc:wallconstruction}. In particular the
four-corner test uses a fixed number of paths regardless of $t$.
All later folio computations will use a bounded set of surviving
apices, one choice at a time. A tuple over subsets of a set of
size $B_1$ would give no such polynomial bound.

\subsection{Choosing one original vertex for all apex choices}

\begin{proof}[Proof of Theorem~\ref{mk:thm:width}]
We will now apply the variable-order corner test and the
incidence construction of Section~\ref{mc:wallconstruction}.
As in Lemma~\ref{mc:lem:onepoolwidth}, the same vertex must
work for all choices of surviving apices. Here it must also
work for all sets of up to $k$ private payments.

Put $t=k+h$, take $B=B_1=12288(t(t-1))^{12}$ and request
\[
       j=1+(k+h)\binom Bh \quad\text{supports},\qquad
       q=\sum_{i=0}^{h-1}\binom Bi .
\]
Here $k$ may be capped initially at the order of the input.
Use Lemma~\ref{mk:lem:grid} with grid side twice the starting wall
height specified in Section~\ref{mk:sec:corners}. We specify
the height $g$ of the inner wall in each support below. It
depends only on $k$ and the fixed data. A decomposition or
a correct rejection ends this step. Otherwise lift the wall
from the grid by joining at most three ports in each branch set.

Use the whole current graph for the corner test in
Section~\ref{mk:sec:corners} with this $t$. A $K_t$ minor
gives a correct rejection, since $k$ deletions destroy at most
$k$ of its branch sets. Otherwise we get the disjoint buffered
supports off a common set $A$ of size at most $B$. Use their
projections to the original vertices, including private originals,
for counting. For each $h$-subset of $A$ seen by at most $k+h$
supports, strike all those supports. One unstruck support $U$
remains.

For every $v\in U$ and any $X\subseteq V(G)\setminus\{v\}$ of size at most
$k$ with $G-X-v\in\cC$ we have
\[
                  |(N_G(U)\cap A)\setminus X|<h .
\]
Otherwise $k+h+1$ disjoint supports see a common $h$-tuple of
surviving apices. At most $k+1$ meet $X\cup\{v\}$. Contracting
$h$ intact ones gives $K_{h,h}$ and hence $K_h$.

For each possible $S\subseteq N_G(U)\cap A$ with $|S|<h$
temporarily remove $D_S=(N_G(U)\cap A)\setminus S$. Treat
only $S$ as apices in the working display. The remaining
vertices of $A$ have no incidence to $U$ and are exterior.
Use the expansion on the graph after the advance removals.
The incidence drawing made off $A$ stays fixed. Edges to $S$
are apex incidences, and edges among $S$ are exterior data.
Thus Section~\ref{mc:wallmove} uses only a constant number
of colors in this one choice.

\paragraph{What depends on the budget?}
The number of possible sets $S$ and the number of layers depend
on $k$. For each $S$ the folio detail $b_*$ is fixed since
only $|S|<h$ apices enter a cell test. We can even compute the
folio by the direct subdivision test in Section~\ref{mk:sec:interfaces}.
Enumerate distinct images of all pattern vertices, reserving
isolates and fixing the specified roots. For each edge use a
direct edge or choose its first and last internal vertices with
the incident end edges. They coincide only for a two-edge
path. Reservations for different edges are disjoint and avoid
all images. Delete the images and the single reservations for
two-edge paths. Fixed Disjoint Paths~\cite{mc:dp} links the
remaining prescribed pairs, if possible. The enumerations and
the number of paths per call use only the fixed detail.

\paragraph{One row for all choices.}
Reserve $k+2$ buffered rings and spare central layers in an odd
height $z=O_{\cF,h}(k+1)$ homogeneous wall. The descent in
Section~\ref{mc:wallrings} needs a wall of odd height
$r=(k+2)^{O_{\cF,h}(1)}$ to obtain this. Use the largest color
bound for any one choice. Choose $g$ to give a row of more than
$q(2r^2-1)$ internal pairs with at least $r+1$ rows on both sides
in the buffered interior. All these dimensions precede the grid
call and are polynomial in $k+2$.

Mark one original ground vertex on each of these pair paths.
From any $2r^2$ of the pairs Lemma~\ref{mc:lem:foldedrow}
gives an $r$-wall. Perform the descent there. A branch well
inside the central rectangle is a branch of the supplied wall.
Its incident paths continue through the degree-two portions
there. Leave spare layers so these portions stay inside the
innermost cycle. This puts a marked ground vertex $v$ in the
central support. All contact paths needed at a new cycle
truncate at its first visit. The entire certification takes
place in the fixed incidence drawing.

For this $S$ the restoration argument of
Section~\ref{mc:wallrings} applies whenever
$S=(N_G(U)\cap A)\setminus X$. Indeed $D_S\subseteq X$.
Work in $G-D_S$ with payment $X\setminus D_S$. One of the
$k+2$ disjoint working rings misses that payment together with
$v$. Inside the intact region the apices are exactly $S$.
The marked-minor equivalence and the local claim restore $v$
for that same payment. In particular the removals made in
advance were all paid in the original test.

For this choice certify one pair at a time, withdrawing it only
from the working list, until fewer than $2r^2$ remain. Repeat
from the full list for each choice. At most $q(2r^2-1)$ pairs
lack some certificate. Erase just one vertex certified for every
choice and restart without changing the budget. Every passing
test after the erasure has one of the choices already handled.
The other implication follows by restriction. Lifting through
all restarts proves the statement. Each restart consumes one
original vertex and every dimension and running time above is
polynomial for the fixed class.
\end{proof}
\closingpiece{150pt}
\section{Completing a list with a bounded remainder}\label{mk:sec:cap}

Here and later we can rejoin fixed boundary copies before
using the following result. Its clique hypothesis concerns
the resulting piece with real vertices. Edges on outside
contacts can be left to the exterior.

\begin{lemma}[An arbitrary exterior and bounded private cost]\label{mk:lem:cap}
Fix an excluded clique for a piece $J$, a test list $\cF$
and a nonnegative integer $u$. Let $B$ be $b$ named vertices
of $J$. Other vertices can have arbitrary eligibility.
There is a deterministic polynomial-time construction of
a list of $O(b+1)$ eligible private sites with the
following property. For every exterior on the names, every
mask on them and every feasible choice with at most $u$
private payments, the choice can be moved to the list
at no greater cost, keeping all exterior and name decisions.
With $u=0$ one can instead output an explicit graph with
the same names and order $O(b+1)$ preserving all
minor tests under all gluings and masks.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{mc:lem:wall} with boundary $B$ at cap $u$.
Two features of its proof matter here. First, in the restoration
step of Section~\ref{mc:wallrings} the implications are proved
separately for each $F\in\cF$, using~\eqref{mc:eq:markedminor}.
Thus erasing the chosen vertex preserves every individual test
on the remaining private decisions, even with a disconnected $F$.

Second, keep the final splitting tree from that proof. The sum
of its leaf boundary sizes and the total separator size are
$O(b+1)$, with constants independent of the cap. Indeed, the
product bound in Section~\ref{mc:sec:width} gives the first estimate,
and telescoping the two-child lower bound gives the second.
After a split each child has a positive mark count. Counting a
possible single leaf separately, there are $O(b+1)$ leaves.
The boundary and bag size at a leaf are polynomial in $u+2$,
hence bounded here.

Keep the eligible separator vertices and use
Lemma~\ref{mk:lem:static}(1) at cap $u$ in each leaf. The actual
choices can be moved one leaf at a time with all shared masks
fixed and then lifted through the free removals. Earlier
removals can have deleted a paid vertex, whose payment is
simply dropped. Decisions prescribed on $B$ never change.
The list has size $O(b+1)$.

For $u=0$ use Lemma~\ref{mk:lem:static}(2) instead with no private
sites named in the leaves. Glue the bounded representatives
at the actual separator and boundary names, assigning common
edges once or using identical copies. The local restoration
proof works for each forbidden test separately under arbitrary
masks. Substitution at these named interfaces therefore gives
the required explicit graph.
\end{proof}

\begin{corollary}[Completion after naming the list]\label{mk:cor:cap}
For a given pool $L$ of possible sites, one can add
$O(b+|L|+1)$ eligible sites to cover the case
where all but $u$ private payments in a feasible choice
are on $L$. The cost does not increase and the mask
on $B\cup L$ can be fixed.
\end{corollary}
\begin{proof}
Use the lemma with $B\cup L$ named.
\end{proof}

Only a constant $u$ is allowed in this step. Keeping
all choices on a polynomially sized interface as a
list of masks would not be a polynomial construction.
The algorithm determines the additional sites without
enumerating those masks.
\closingpiece{150pt}
\section{Polynomially many pieces}\label{mk:sec:pieces}
In this section $G$ denotes the reduced graph and $w$ its
supplied bag size. Write $p=k+2$. In particular $w=p^{O(1)}$.
All algorithms in this section are deterministic and polynomial.

\paragraph{Piercing connected subgraphs.}
Use a polynomial predicate on connected vertex sets that is
preserved by connected enlargement. Each qualifying set traces
a subtree of bags meeting it. In a rooted decomposition take a
deepest possible top of a remaining trace. Record that node
and remove all traces through it. Any remaining trace meeting
the chosen trace would have contained its top. Thus we either
obtain $s$ vertex-disjoint witnesses or fewer than $s$ bags
hitting every witness. To implement the deepest-top step,
at each candidate node keep vertices whose entire trace is
in the descendant subtree and avoids all recorded nodes.
Test the connected components of the remaining induced graph.
This works by the enlargement property. Stop at $s$ witnesses.

\begin{lemma}[A modulator to a fixed clique exclusion]\label{mk:lem:mod}
One can reject correctly or find $A$ of size at most $kw$
such that $G-A$ excludes $K_h$ as a minor.
\end{lemma}
\begin{proof}
Pierce the connected sets containing a $K_h$ minor,
with $s=k+1$. Such sets can be tested in polynomial
time~\cite{mc:dp}. A packing gives a correct rejection
since $k$ vertices cannot meet every set. Otherwise
take the union of the at most $k$ hitting bags.
A model of the clique off that union would give a
connected set missed by all those bags. This is
all that is needed even for disconnected obstructions.
\end{proof}

This lemma concerns the reduced instance. The lifting guarantee
in Theorem~\ref{mk:thm:width} only applies to solutions of size at
most $k$. In particular we make no claim that the larger
modulator just found works unchanged in the original graph.
If a modulator to the class is already supplied, it is
also a modulator to the required clique exclusion.

\subsection{Keeping only polynomially many components}

\begin{lemma}[Arbitrary public set]\label{mk:lem:discard}
For any public set $W$, one may keep $W$ and only
$(|W|+k+2)^{O_{\mathcal F}(1)}$ entire components off it.
Every affordable solution of the retained graph lifts by
restoring all omitted components for free.
\end{lemma}
\begin{proof}
For each subset $S\subseteq W$ of size at most $h$,
consider every component seeing \emph{at least} $S$.
Group them by the type of the piece on $D\cup S$ with
edges within $S$ omitted. Keep
\[
                k+u(|W|+1)
\]
components per group, or all if fewer, for a sufficiently
large constant $u\ge h$. Take the union of all selections.

Take any affordable solution of the retained graph. If an
omitted component sees $h$ live vertices of $W$, use just
those $h$ as $S$. At least $h$ members of its group are
retained intact, giving a $K_{h,h}$ minor and hence a $K_h$
minor. Thus every omitted component has fewer than $h$
live neighbors, even though components may have arbitrarily
many neighbors in the original graph.

Restore omitted components one at a time. If adding $D$ creates
a forbidden model, take a minimal model and let $S$ be the
exact set of surviving neighbors of $D$. The model uses only
$O_{\mathcal F}(|W|+1)$ components off the public set.
Indeed every public vertex has bounded degree in the model
by the minimal branch-tree convention, and a used component
without an incident model edge to the public set contains
an entire connected component of the model. Take $u$ larger
than the implicit constant. There is an intact retained copy
of the type of $D$ on $S$ entirely unused by this model,
even counting uses through contacts outside $S$. Omit that
copy temporarily. The model remains. Now replace $D$ by
the copy restricted to $S$, using type equality. The resulting
positive graph is a subgraph of the graph before restoration,
a contradiction. Using the entire public set in the copy
count is what permits extra live contacts at a chosen copy.
\end{proof}

The cycle and isolated vertex in Section~\ref{mc:sec:onepool}
explain the dependence on $|W|$. The additional $k$ copies
pay for the possibility that private vertices of retained
components are themselves deleted.

\begin{proposition}[Bounded public set and component count]\label{mk:prop:pieces}
One can keep an equivalent induced subgraph consisting of
a public set $A\cup Z$ of size $p^{O(1)}$ and $p^{O(1)}$
components off it, with the following properties.
\begin{enumerate}
\item The graph off $A$ excludes $K_h$ as a minor.
\item Each remaining component $D$ sees fewer than $h$
surviving names in $A$ in every affordable solution of
the retained graph, even counting all original neighbors
of $D$ before private deletions.
\item Every affordable solution in the retained graph
lifts by restoring all omitted components for free.
\end{enumerate}
\end{proposition}

\begin{proof}
Use Lemma~\ref{mk:lem:mod}. For each $h$-subset $T$ of $A$
apply piercing in $G-A$ to connected sets seeing all of $T$,
at threshold $k+h$. A packing forbids the joint survival
of $T$, by the $K_{h,h}$ minor argument. In the cases without
a packing add to $Z$ all vertices off $A$ in the hitting bags.
Take these unions simultaneously. Thus in the full graph no
component off $A\cup Z$ can see $h$ surviving names in $A$.
Use Lemma~\ref{mk:lem:discard} at $W=A\cup Z$. Every solution
in the retained graph lifts, so the same neighbor bound holds
there. Restriction gives the converse.
\end{proof}
\closingpiece{150pt}
\section{Bounding payments despite disconnected obstructions}
\label{mk:sec:price}

Write $N_J(D)$ for the vertices of $J$ outside $D$ with
a neighbor in $D$. We compute a set of exceptional vertices
without knowing a solution. The next statement allows
some vertices to be excluded from the search for copies.
The graph $J$ can be part of a larger instance.

\begin{theorem}[Local payment bound]\label{mk:thm:price}
Let $b\ge0$ be fixed, $k\ge0$ and $Z\subseteq V(J)$. There is a deterministic
polynomial-time procedure returning a set
$Q\subseteq V(J)\setminus Z$ of size
$O_{\cF}((k+b+1)(b+1))$ with the following property.

Suppose $J$ is an induced subgraph of $G$, $X$ is an
optimum for $G$ of size at most $k$, and all vertices
of $J-Z$ together see at most $u$ surviving neighbors in
$G-V(J)$. For \emph{every} $D\subseteq V(J)\setminus(Z\cup Q)$
with $|N_J(D)|\le b$,
\[
                  |X\cap D|\le c_{\cF} b+u .
\]
There is no connectedness assumption on $D$.
The set $Q$ depends on $J,Z,b,k$ only.
\end{theorem}

For example, take $J=G$ and $Z=\varnothing$. For fixed
$b$ there are $O(k+1)$ exceptional vertices, outside which
every region of this kind receives only a constant number
of payments in \emph{every} affordable optimum. For connected
obstructions a region that already belongs to $\cC$ can be
restored after erasing its neighbors. With disconnected
obstructions a newly restored component may complete an
obstruction elsewhere. We arrange disjoint replacements
for just the components of the obstruction that could need
them.

\subsection{Packing connected regions}

Let $\mathcal T$ be the set of isomorphism types of the
connected components of the members of $\cF$, let $f$ be
the maximum number of components of one member, and put
\[
     s=f|\mathcal T|,\qquad
     m=k+b+s(b+1)+1,\qquad c_{\cF}=1+s .
\]
For each $T\in\mathcal T$ separately pack pairwise disjoint
nonempty connected sets $E$ outside $Z$ for which
\[
            |N_J(E)|\le b,\qquad T\preceq J[E],
\]
where $\preceq$ denotes the minor relation. Choose each new
set inclusion-minimal among the sets avoiding those already
chosen. Stop at $m$ or when no more can be found.

If fewer than $m$ were found, add to $Q$ one vertex of
each chosen $E$ and all of $N_J(E)\setminus Z$. Every
connected set of the required kind meets this $Q$.
Indeed, by maximality it meets a chosen $E$. A connected
set meeting $E$ and avoiding $N_J(E)$ is contained in $E$.
By minimality it must be $E$ itself and hence contains the
chosen vertex. Taking unions over $T$ gives the size bound.

\paragraph{Finding a set.}
For constant $b$ simply try each set of at most $b$ vertices
as boundary and examine the components after its removal.
Every connected set
with its full neighborhood guessed is one of these
components. To get inclusion-minimality either enumerate
all these sets first or choose a smallest possible
one avoiding the previously chosen sets.\par

\subsection{Using a constant number of copies}

\begin{proof}[Proof of Theorem~\ref{mk:thm:price}]
Fix $G,X,D$ as in the statement. For each $T\in\mathcal T$
that occurs as a minor of $J[D]$, the packing reached $m$.
Indeed a model of a connected $T$ lies in one connected
component of $J[D]$. That component itself has neighborhood
contained in $N_J(D)$ and avoids $Q\cup Z$.

From each of these packings we can select $f$ sets so
that all selected sets together are disjoint, are pairwise
nonadjacent and avoid $X\cup N_J(D)$. Initially discard
those hit by $X\cup N_J(D)$, at most $k+b$ per packing.
While there is an unfilled quota, choose an inclusion-minimal
set $E$ among the remaining sets of packings still needed.
Erase from all those packings every set meeting or adjacent
to $E$. Any such connected set either equals $E$ or hits
$N_J(E)$, since it cannot be strictly contained in $E$.
Thus at most $b+1$ sets are lost per packing at each choice.
At most $s$ choices are needed and the initial counts suffice.
This step is important because the different packings need
not have been disjoint from one another.

Write $\mathcal E$ for the selected sets and $U$ for the
surviving external neighbors in the hypothesis. Consider
the deletion set
\[
 Y=(X\setminus D)\ \cup\ U\ \cup\ N_J(D)\
                   \cup\ \bigcup_{E\in\mathcal E}N_J(E).
\]
It costs at most $|X|-|X\cap D|+u+(s+1)b$.
Both $D$ and every selected $E$ are separated from
their respective complements in the survivor, interpreting
$D$ on its surviving vertices. Each $E$ is intact and
lies wholly in $D$ or wholly outside it, since it is
connected and avoids $N_J(D)$.

Suppose $G-Y$ contains a forbidden minor $F$. Keep all
connected component models of $F$ outside $D$. These
already exist in $G-X$. If $j$ component models lie
inside $D$, the kept models can meet at most $f-j$
selected sets, since those sets are isolated. For each
of the $j$ remaining component models take an unused
selected set of its type, different for every choice.
There were $f$ available for each such type, and each
is intact also in $G-X$. This gives disjoint models
of all components of $F$ in $G-X$. Extra edges between
them are immaterial. We have a contradiction, so $Y$
is feasible. Optimality of $X$ proves the bound.
\end{proof}

The improvement used to prove the bound may pay on any
vertex. Later we restrict eligibility, but only while
retaining an optimum of the \emph{original} graph. The
bound continues to hold for that optimum whether or not
the comparison set $Y$ would obey the new restrictions.
\closingpiece{150pt}
\section{Which local lists must we find?}\label{mk:sec:interface}

Once the allowed vertices have been found we can use
Section~\ref{mc:sec:onepool} directly.

\begin{corollary}[Decision on a given set of eligible vertices]\label{mk:thm:eligible}
Given a graph, a budget and a set of $q$ vertices from which
deletions must be chosen, one can in deterministic polynomial
time return an equivalent ordinary instance for the same fixed
minor-closed class. Its encoding length and budget are at most
$(q+2)^{O_{\cC}(1)}$.
\end{corollary}
\begin{proof}
Use the eligible vertices as the names of Theorem~\ref{mc:thm:onepool}.
With no additional exterior, the fixed NP test and the return
to the ordinary problem in the proof of Corollary~\ref{mc:cor:onepool}
apply verbatim. The budget for the test is at most $q$.
\end{proof}

\subsection{The instances to be marked}\label{mk:sec:trial}

Return to the graph of Proposition~\ref{mk:prop:pieces}.
Rename the modulator $A$ there to $U$. Include
$U\cup Z$ in the final list.
For each retained component $D$ put $B=N(D)\cap Z$
and use the induced graph $J=G[D\cup B]$.
Apply Theorem~\ref{mk:thm:price} with $B$ excluded from
the search for copies and with a sufficiently large
fixed bound $d_0$ on neighborhood size. The exceptional
set $Q$ has order $O(k+1)$. Include it as public too.
For every affordable unrestricted optimum $X$ we have
\begin{equation}\label{mk:eq:local}
 |X\cap Y|\ \le\ c_{\cF}d_0+h-1
 \qquad
 \bigl(Y\subseteq D-Q,\ |N_J(Y)|\le d_0\bigr).
\end{equation}
Indeed the surviving outside neighbors of $D$ lie in $U$
and number at most $h-1$. The graph $J$ is an induced
subgraph off $U$ and in particular excludes $K_h$.
Edges among public vertices may later be assigned
to the exterior.

Try each subset of at most $h-1$ of the neighbors
in $U$ as exactly the survivors. They are extra
vertices with fixed status and unrestricted incidences.
In each trial start with full private eligibility and
use the local omissions, assuming the existence of a
compatible optimum only in the verification. If the
assumption fails the algorithm still has to produce
a polynomial list. All our searches use only graph
data, integer thresholds, and affirmative structural
tests. For instance a list covering a geometric
possibility is computed even if no actual solution
has that geometry. At a geometrically impossible
alternative an arbitrary omission is safe if the
verification already excludes that alternative.

Take the union of the lists of the trials, separately
for each $D$. Given an affordable optimum, use in each
component the trial agreeing with the actual exterior.
No transfer changes a decision at $U\cup Z$. Sequential
application in the true exterior therefore yields an
optimum on the union. In a comparison for a strict
saving we can also erase further vertices in $U$,
keeping the original erasures in every other component.
The union has polynomial order as soon as the local
lists do. Corollary~\ref{mk:thm:eligible} then gives a
single ordinary instance.
\clearpage
\section{Moving payments through connected rows}\label{mk:sec:bands}

We prove a statement for the full test list, allowing
disconnected minors. It is independent of the width
and separation reductions.
\paragraph{Bands.}
A band has pairwise disjoint nonempty connected rows
$R_1,\ldots,R_n$, and a set $U$ of at most a fixed number $a$
of extra vertices disjoint from all rows. The other vertices
lie in disjoint sets $D_i$ between $R_i$ and $R_{i+1}$.
The $D_i$ can be empty and need not be connected. Off $U$
all edges lie within a row or within some
$R_i\cup D_i\cup R_{i+1}$. The vertices in $U$ have
unrestricted incidences. Edges within $U$ may be kept in
the exterior. The exterior can meet the band only at
$R_1,R_n,U$ and can add edges among them. We use $[i,j]$
for the rows from $i$ to $j$ and all intervening vertices,
and $(i,j)$ for the same set minus the two end rows.
These sets exclude $U$. For a local operation we include
all relevant edges to $U$. At a common row we can assign
row edges to either side, or keep two copies and identify
them on gluing.

\paragraph{Solutions.}
Some vertices, chosen arbitrarily, may be protected.
We can pay for the deletion of any other vertex at unit cost.
On an interface we specify a mask by listing the absent vertices. The exterior and the masks on $U$ and the end
rows are fixed when using the reduction. The interior
payments can change. A choice $X$ of interior payments is
feasible when the assembled graph after all these deletions
lies in $\cC$. We will preserve each individual exclusion.

\begin{theorem}[Moving payments]\label{mk:thm:move}
Fix $\cF$ and $a$. For integers $k\ge0$ and $m\ge1$
there is a polynomial $P(k+m+2)$ with the following property.
In a supplied band with at least this many rows, in deterministic
polynomial time one can find an internal interval $J$ of at
least $m$ rows and a list $L$ of $O_{\cF,a}((k+1)^3)$
eligible vertices such that the following holds.

For every mask, exterior and eligible interior payment set $X$
of size at most $k$, there is an eligible set $Y$ with
\[
       |Y|\le |X|,\qquad Y\cap J\subseteq L,\qquad
       Y\setminus X\subseteq L .
\]
Every member of $\cF$ occurring after $Y$ also occurs after
$X$. The new set can be chosen independently of the exterior
and end masks, even of the surviving subset of $U$.
The algorithm uses the band, the eligibility bits and $k,m$.
\end{theorem}

Thus previously excluded sites stay excluded. The interval is
found by the algorithm, and only the new payment choices may
depend on $X$. The proof also gives a polynomial-time procedure
for moving a given choice. It will often be convenient to take
$m$ much larger than the list size.

A vertex in an unlisted position of this middle interval
may be made ineligible, provided no fixed public vertex
is changed. The final application uses eligible marks
in distinct gaps. We will also need the following intact
version during a table computation. It permits arbitrary
masks on the ends but prohibits any private payment
in the band under comparison.
\closingpiece{150pt}
\section{Intact bands with prescribed paths}\label{mk:sec:intact}

For a fixed number $b$ we also allow a query asking for
a linkage of at most $b$ disjoint paths joining prescribed
pairs of distinct terminals. All terminals are in the
exterior, possibly on the end rows or in $U$. Each query
is made after the specified mask. A missing terminal fails
its query. The exterior may supply new vertices of its own.
Masks off the displayed interfaces can be incorporated
into the exterior itself.

\begin{theorem}[Keeping minor and linkage tests simultaneously]\label{mk:thm:band}
There are constants $m_0,c\ge1$ depending only on
$\cF,a,b$, and a deterministic polynomial-time procedure
on bands of at least $m_0$ rows. It deletes edges in
the interior, leaving a separator of order at most $c$
between the ends off $U$. This separator avoids both
end rows. Under every exterior, with arbitrary masks on
the two end rows and $U$, the answers to all $\cF$-minor
and linkage queries agree before and after the change.
No vertex of the open band is deleted in a query.
\end{theorem}

\begin{proof}
Use the construction of Theorem~\ref{mc:thm:band}. We give the
changes needed to cover both kinds of tests with the same option.

\step{Traversals}
In a model fix the branch vertices, the ends of the chosen
adjacencies, isolated representatives, the used vertices of $U$
and their incident witness edges, as in Section~\ref{mc:sec:band}.
For a linkage start from its prescribed paths. Fix the terminals,
every used vertex of $U$ and the path edges incident with the
fixed vertices. In either case only a bounded number of positions
are fixed. Fix isolated remaining vertices too. Reroute the
remaining nontrivial paths with their prescribed ends, avoiding
the fixed vertices and \emph{all} of $U$, including the unused
extra vertices. Use a spanning tree of each intact row avoiding
the fixed vertices as the free forest of Lemma~\ref{mc:lem:forest}.
This gives the same constant bound $d$ on traversals in every
sufficiently long internal interval away from the exceptional
positions, increasing $d$ to cover the bounded number of paths.

\step{A common option for a fixed number of tests}
The construction of Section~\ref{mc:sec:confine} first obtains
$d$ disjoint crossings in a window off $U$, or finds a smaller
separator immediately. The proof of Lemma~\ref{mc:lem:options}
uses the rerouted witnesses only through their exceptional
positions and the traversal counts of the residual linkages.
It keeps their paired ends. Consequently the same proof applies
to a mixture of $q$ true tests, each with its own exterior and
mask. The bound on the cut is independent of $q$.

\step{One option chosen before the exterior}
Use the first and last windows of Section~\ref{mc:sec:permanentband}
temporarily, in each case with one test. Between the two resulting
cuts the boundary has bounded size, including $U$. All original
linkage terminals are exterior to this middle part. By
Lemma~\ref{mk:lem:type} a bounded collection of exterior tests on
each such boundary suffices for both kinds of query. Take their
union over all pairs of temporary options, including all masks
on $U$. Its size is bounded independently of the middle window.
The common-option argument in that window therefore gives one
change preserving all the positive tests. Find it by testing
the options with fixed minor and disjoint paths algorithms~\cite{mc:dp}.
Apply only this middle change. For a true original query the two
temporary changes can be chosen to retain its witness. The middle
change preserves it in this exterior. Restoring the temporarily
omitted edges cannot destroy a witness. The converse follows
because the construction only deletes edges.
\end{proof}
\closingpiece{150pt}
\section{Finding repeated interfaces}\label{mk:sec:word}

All constructions in this section precede the choice of
private payments. The only role of a long band is to
produce a subsequence of positions with the same finite
test results on every interval between two of them.

\subsection{Three operations with different purposes}

Use Theorem~\ref{mk:thm:band} first with no extra linkage
tests. Let $d\ge1$ bound the resulting separator order
and let $w$ be its length requirement. Use it a second
time with up to $d$ prescribed paths, obtaining constants
$e,w'$ for the separator order and the length, taking
$e\ge d$ by increasing the bound as needed. In particular
$d$ is chosen \emph{before} this second invocation.

Split the input into a word of disjoint consecutive units
of the same sufficiently large constant length, leaving
spare rows at both ends. Each unit has two designated
internal rows $B_i$ on the left and $T_i$ on the right.
Between them place two disjoint windows, in order from
left to right, as follows.
\begin{enumerate}
\item In an $A$ window of length $w$ we may perform the
first intact reduction and take its separator as a labeled
interface $A_i$ of size at most $d$. Split the reduced graph
there, with the left end on the left, the right end on the
right, and arbitrary assignment of any floating components.
Both halves keep the vertices of $U$. Use a fixed rule for
assigning edges on a common set. Such a split is possible
by the separator property. The same convention applies to
the other interfaces below.
\item A $P$ window provides ports through which we will
route paths. In its middle make the second intact reduction
of length $w'$. Around this middle use nested intervals
$I_0\subset I_1\subset\cdots\subset I_{e+1}$, with $I_0$
the reduced window and each step adding $d+1$ untouched
rows at each end. Use the entire $I_{e+1}$ as the $P$
window. Work off $U$. Measure capacity by the maximum
number of vertex-disjoint paths between the two end rows,
counting the ends in the capacities. After the reduction
these capacities are nonincreasing with the interval
and lie in $\{0,\ldots,e\}$. Thus two consecutive intervals
$I_j,I_{j+1}$ have the same capacity $p$. Compute a minimum
vertex cut $P_i$ of size $p$ in $I_j$ and $p$ disjoint
paths across $I_{j+1}$ by integral flow. Each path uses
exactly one vertex of $P_i$, and they use all of them.
The cut separates the ends of the whole window, since a
path crossing it must contain a crossing of $I_j$.

Label the cut vertices in an arbitrary fixed order. Keep
at each of them only its two path edges, dropping all
other incident edges, also those to $U$. The unchanged
parts of each path are its two legs to the ends of
$I_{j+1}$. They lie on opposite sides of the cut. Indeed
each end row of $I_{j+1}$ is connected, and a bypass
between those rows even using the rest of the window
would cross $I_j$ off the cut. Assign the components
reaching these rows to the corresponding sides and any
floating components consistently. The $p$ ports of $P_i$
now have degree one per half. On each side each leg
meets all $d+1$ fresh connected rows of $I_{j+1}-I_j$
on that side. This access to intact rows is important.
Arbitrary trimmed paths across a window need not extend
simultaneously past a single end row. We only use this
operation to obtain a subgraph.
\end{enumerate}
Leave at least $3d+3$ spare rows between windows and
between each window and the nearer designated row. Leave
at least $3d+w+4$ further rows on each side of $[B_i,T_i]$
in the unit. Between consecutive units reserve a separate
window of $w'$ rows. In this window perform the second
intact reduction to give an auxiliary interface $D$
of order at most $e$ off $U$. These auxiliary reductions
serve only to prove existence of repetitions and to find
them. Here $D$ denotes an interface, unrelated to the
intervening vertex sets $D_i$ of the input.

For the $A$ operation, or the auxiliary one, we may
insist that the cut separates the end rows in the window
itself. All possible bypasses around that window are
then in its exterior. If both $A$ and $P$ are mentioned
at one position, they denote alternative operations
at that unit. We will not use both at the same position
in one graph.

\subsection{What must agree}

For $i<j$ write $E_{VW}(i,j)$, for $V,W\in\{A,P\}$,
for the graph between the selected interfaces of types
$V_i,W_j$. Make just these endpoint operations and use
the right half at $i$ and left half at $j$. Keep everything
strictly between the two windows in its original state,
and keep $U$. No auxiliary reduction is made here.
A type for this graph records all minor and linkage tests
of Section~\ref{mk:sec:intact}, with at most $d$ paths,
in any exterior along the labeled interfaces and $U$,
with all their masks. In particular, when we only need
the minor tests, equality of types permits substitution
even in the presence of exterior vertices shared with
other segments. Only the labeled vertices may be shared.

Write $K(i,j)$ for the unmodified interval from $T_i$
through $B_j$, off $U$. Its \emph{capacity} $\lambda(i,j)$
is the maximum number of vertex-disjoint paths joining
these rows, including the end vertices in the capacities.
Write $\bar\lambda(i,j)=\min(d,\lambda(i,j))$.

\begin{lemma}[Equal interface data on many ordered sections]\label{mk:lem:repeat}
Given $s\ge 3$ and at least $(s+2)^{O_{\cF,a}(1)}$ rows,
with a sufficiently large exponent, we can find $s$ units
in increasing order, in polynomial time, with the following
properties.
\begin{enumerate}
\item The interface sizes of each kind $A,P$ are constant
on the selected units.
\item The type of $E_{VW}(i,j)$ is independent of the
chosen ordered pair $i<j$ for each fixed $V,W$.
\item The value $\bar\lambda(i,j)$ is independent of the
pair. Denote its common value by $\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
The bounded exterior tests at the end of
Section~\ref{mk:sec:intact} make the number of types at any
fixed number of names finite, with a polynomial-time test
for equality. Types compose. In fact, if one part is
replaced when forming an interval, the other parts and
every eventual test are an exterior of the replaced part.
The terminals of any such linkage test belong to that
exterior. Forgetting a name restricts subsequent tests,
and identifying copies of a common name when gluing is
part of the convention. Thus labeled two-ended intervals,
with up to $e$ labels on each side besides $U$, give a
finite semigroup of types under concatenation. Keep $U$
permanently named, match consecutive interfaces by their
ordered labels, and use a zero product for incompatible
sizes. We can include an identity for empty products.

Read the word of units between successive auxiliary
$D$ cuts, ignoring the incomplete ends. In each unit
record its ordinary type with the auxiliary ends. Also
record the types of its two halves for each of the $A,P$
operations, between an auxiliary end and that interface.
For computing the capacity record two more half types.
For the portion starting at $T_i$ and running right to
its auxiliary end, adjoin $d$ named new vertices each
joined to every vertex of $T_i$. Do the symmetric operation
at $B_i$ in the left half. After gluing these halves through
an intervening word and removing $U$, the first $r$ new
vertices on either side can be paired by $r$ disjoint
paths exactly when capacity is at least $r$, for $r\le d$.
In this test erase all unused new vertices. The paths
then trim to disjoint row-to-row paths. In the other
direction order the paths and attach the prescribed ends.
All auxiliary names for these tests lie outside the
intermediate $D$ windows.

For any two units the product of the right half type,
the intervening ordinary word and the left half type
determines the desired answer. Indeed this is the interval
with all intermediate auxiliary reductions. Each such
reduction preserves all relevant tests, including queries
after $U$ is erased. Undoing them one at a time proves that
the product computes the tests on the unmodified middle.
This last step is why one may later allow arbitrary
payments \emph{between} selected units.

For completeness, apply the factorization forest theorem
of Simon in the form of~\cite{mk:kuf}. For a fixed finite
semigroup the factorization tree has bounded height $h$,
and a node of arity at least three has children whose
products are the same idempotent. Write $c_0$ for the
constant number of possible records of the unit halves
and the ordinary product. If the length exceeds
$(2c_0 s+2)^h$, some node has more than $2c_0s+2$
children. Choose the first unit in every other child.
Take $s$ of these choices with the same records and
also the same product of the suffix of their own child
after that first unit, including the possibility of an
empty suffix. Enlarge $c_0$ by the number of suffix
products for this count. The intervening product for
each ordered pair is this common suffix followed by
a positive number of copies of one idempotent. This
gives all three conclusions.

There is no need to know a presentation of the semigroup
or to construct a factorization tree. Compute the ordinary
products of all intervals using their actual graphs.
Two products can be compared by the bounded tests.
Enumerate the constant-many product values that occur
and use interval dynamic programming to find consecutive
nonempty factors of one idempotent value. Idempotence
is tested by gluing two copies. A longest such run
suffices. Equivalently, for each value find a longest
path in the directed acyclic graph of intervals with
that value. The polynomial threshold follows.
\end{proof}

We henceforth number the selected units consecutively.
The gaps between selected units are part of the supplied
graph and may be arbitrarily large. A \emph{clean run}
will always mean a whole interval from the beginning of
its first selected unit to the end of its last one, gaps
included. It has no private payment in the choice under
discussion.
\closingpiece{150pt}
\section{Transferring the paths}\label{mk:sec:route}

We use two elementary consequences of the repeated
interfaces. The first uses only the fact that each row
is connected. The second permits us to prescribe the
permutation of a few paths without assuming planarity.

\subsection{Access to the ports}

Choose $i<j$ with earlier and later selected positions
available. Abbreviate $K=K(i,j)$. Its first and last
$d+1$ rows, with intervening material there, will be kept
unchanged. Take $u\le i$ and $v\ge j$, with at least
one earlier selected position than $u$ and a later one than
$v$. We use the $P$ interfaces at $u,v$ with no change
between the windows and the core $K$.

\begin{lemma}\label{mk:lem:access}
Replace the interior of $K$ by any subgraph obtained by
deleting vertices or edges away from those two margins.
Suppose the new capacity of $K$ is at least $r$, where
$0\le r\le\delta$. In the resulting $E_{PP}(u,v)$ off $U$,
any prescribed $r$ ports on each side can be joined
in some order by $r$ disjoint paths.
\end{lemma}
\begin{proof}
The case $r=0$ is immediate. In the original graph take
$\delta$ disjoint crossings from a position before $u$
to one after $v$, available by Lemma~\ref{mk:lem:repeat}.
Each $P$ window in use had at least $\delta$ crossings.
Its middle reduction preserves that lower bound. To see
this attach $\delta$ fresh terminals to each outer end
row as in the proof of Lemma~\ref{mk:lem:repeat} and test a
prescribed pairing off $U$. Since $\delta\le d$, the
second intact reduction preserves this test. Hence the
two port sets each have size at least $\delta$.

Remove any set $Z$ of fewer than $r$ vertices in the
modified graph. A crossing of the modified core survives.
On the left, one prescribed port has its entire right leg
intact. This leg visits the $d+1$ fresh rows on the
right of the smaller interval used in constructing that
port set. Some such row is untouched by $Z$. From the
first of these fresh rows to the $(d+1)$st row of the
core we have at least $\delta$ disjoint paths obtained
by trimming the original long crossings to this unchanged
interval. In particular one path survives $Z$. It meets
the leg's untouched row and an untouched one of the
$d+1$ initial rows of the core. Each of those two rows
is connected. Thus a prescribed port reaches the surviving
core crossing. The right side works the same way.
The paths from the two sides need only give connectivity
after each such $Z$. Menger's theorem gives the required
$r$ paths. No unchosen port can be internal on one,
since it has degree one in the indicated half.
\end{proof}

\subsection{Restoring the order}

For $0\le r\le\delta$ take the first $r$ ports at
each $P$ position in use. For two such positions $u<v$
let $\Sigma_r$ be the set of permutations on $[r]$ realized
by disjoint paths in $E_{PP}(u,v)$ off $U$ between those
two lists, ordered from left to right. We use internal
positions only, with a selected position to spare at each
end of the entire sequence. By Lemma~\ref{mk:lem:repeat} the
set is independent of the pair. We use the empty permutation
when $r=0$.

\begin{lemma}\label{mk:lem:group}
As soon as there are sufficiently many selected positions,
$\Sigma_r$ is a group. If a subgraph in one interval
allows a permutation $\mu$ on these ports, adding one
adjacent intact interval on the left allows us to realize
any $\sigma\in\Sigma_r$ through the two intervals together.
\end{lemma}
\begin{proof}
Lemma~\ref{mk:lem:access} on an unchanged core gives nonemptiness.
For closure take three positions $x<y<z$. Realize two
permutations in $E_{PP}(x,y)$ and $E_{PP}(y,z)$.
Their paths concatenate at the chosen $r$ vertices of $P_y$,
without conflicts on unused ports. Undoing the restriction
at $y$ only adds material to this graph. Thus the product
is realized in $E_{PP}(x,z)$. A nonempty finite set of
permutations closed under multiplication contains the identity
and inverses by taking powers. In particular $\mu$ belongs to
this group by inclusion. Choose the permutation
$\mu^{-1}\circ\sigma$ in the preceding interval.
\end{proof}

In this argument the middle $P$ operation only needs to
produce a subgraph. We never infer equality of general
minor tests when replacing that subgraph by the unmodified
interval.
\closingpiece{108pt}
\section{Moving the payments}\label{mk:sec:move}

Find the sequence of Lemma~\ref{mk:lem:repeat} with at least
\[
                    5(k+1)+m+4(k+1)+2
\]
selected positions. Reserve the first and last as spares.
Take $k+1$ disjoint runs of five positions on the left
and $k+1$ disjoint runs of four positions on the right,
leaving at least $m$ consecutive selected positions in
between. Use whole units and include the gaps within each
run. Let $J$ be the interval covering the middle positions
between the two collections of runs, from the beginning
of the first such unit to the end of the last.

\subsection{The list and its cost}

For each pair of runs take $i$ to be the last selected
position of the left run and $j$ the first of the right
run. Work on the true interval $K=K(i,j)$ off $U$.
Protect its first and last $d+1$ rows and the intervening
material of these margins. Keep all existing protections.

The index records capacity truncated at $d$. When $\delta=d$
save $\varnothing$ for $r=d$, regardless of the actual capacity
of $K$. For $0\le r\le\delta$ with $r<d$, find a cheapest
allowed payment set leaving capacity at most $r$, if one exists.
Enumerate sets $S_0$ of at most $r$ vertices, allowed to
include protected ones. Temporarily remove $S_0$ and find
a minimum cut between the surviving end rows using only
eligible vertices. Use vertex splitting, with unit capacities
on eligible vertices and capacities larger than the order
of the graph on all other vertices and on linking edges.
The end rows are subject to the same vertex capacities.
Discard infeasible cuts. Only the cut is charged, and
$S_0$ is restored. This gives a feasible payment set
since $S_0$ then separates. Conversely any payment set
leaving capacity at most $r$ gives such a choice of $S_0$
by Menger's theorem. In the corresponding cut calculation
the paid vertices form a feasible cut. This proves
optimality, including when all affordable cuts leave some
paths alive.

Include one saved set per feasible index whenever its cost
is at most $k$. Their union $L$ has size at most
$(k+1)^2(\delta+1)k$. No payment is computed on an
artificially narrowed interval.

\subsection{Why the cheapest cut suffices}

Fix any $X$ in Theorem~\ref{mk:thm:move}. Take a clean run
on each side, possible by disjointness. Denote their
selected positions as follows, in order.
\[
        a_0<i'<p<u<i \quad<\quad
        j<v<j'<b_0 .
\]
All positions between $i$ and $j$ in the word, other
than the two clean units at their ends, may have damage.
Take $r=\min(d,\lambda(K-X))$, where we remove only
the private payments in $K$. Then $r\le\delta$. Take
the corresponding saved set $Y_K$ and put
\[
                 Y=(X\setminus K)\cup Y_K.
\]
Here and below we use an interval also for its vertex
set. If $r<d$, the original payments in $K$ respect both
margins and attain capacity $r$. Thus $|Y_K|\le |X\cap K|$
and the new capacity is at most $r$. If $r=d$, then
$\delta=d$ and the same price bound holds since $Y_K$ is
empty. We need no upper bound on the original capacity in
this case. In both cases $J\subseteq K$.

Suppose a member $F$ of $\cF$ is a minor after $Y$.
Temporarily make the $A$ reductions at $a_0,i,j,b_0$.
They preserve the test since their windows are unchanged.
The two exterior runs between $a_0,i$ and between $j,b_0$
are pristine except for these endpoint operations. In the
middle piece between $A_i$ and $A_j$ the only payments
are $Y_K$. If $r=d$, also apply the first intact reduction
inside $K$, away from its two margins. There is room by
the spare rows of a unit, and $Y_K$ is empty. This
temporary operation preserves the test and makes the
capacity at most $d$. It will have no role in the price
of a cut.

In either case let $K^*$ be the resulting core and
$s=\lambda(K^*)\le r$. In $K^*$ choose a minimum
separator $S$ of size $s$, possibly meeting an end
row. Work off $U$ for the separation. Partition
$K^*-S$ into left and right parts, assigning the components
meeting the first row to the left and those meeting
the last row to the right. The other components can be
assigned arbitrarily. Each side includes $S$ as its
boundary. Attach the remainder of the interval to the
corresponding side. Edges on $S$ can be assigned either
way and $U$ is shared. Call these two sides $B_L,B_R$.

\begin{lemma}\label{mk:lem:copy}
For some permutation $\tau\in\Sigma_s$, the following
graph contains the middle piece between $A_i$ and $A_j$
just obtained as a minor fixing $A_i,A_j$ and the surviving
vertices in $U$.
\begin{enumerate}
\item Take separate copies of $E_{AP}(i,j)$ and
$E_{PA}(i,j)$, sharing just $U$ before applying its mask.
\item Connect the first $s$ ports on the right of the
first copy to the first $s$ ports on the left of the
second copy by new single edges according
to $\tau^{-1}$.
\end{enumerate}
The unused ports may be omitted in this construction.
\end{lemma}
\begin{proof}
In the auxiliary interval $E_{PP}(i,j)$ make only the
changes of $K^*$ in the core. The reserved margins remain.
By Lemma~\ref{mk:lem:access}, there are $s$ disjoint paths
off $U$ between the first $s$ ports at $P_i$ and $P_j$.
The paths induce a permutation $\tau$ which belongs to
$\Sigma_s$ since the auxiliary graph is a subgraph of
the intact one. Each path must visit $S$, and hence visits
it in exactly one vertex. The part before this vertex
is on the left and the part after it is on the right.
This follows from separation and does not require a
monotone path in the row indices.

In the first copy keep $B_L$ with the $A_i$ end and,
on the unused right, the tails from $S$ to $P_j$ of
these paths. In the second copy keep $B_R$ with the
$A_j$ end and the prefixes from $P_i$ to $S$ on the
unused left. This uses only subgraphs, as all changes
in $K^*$ were deletions. In each copy the added paths
avoid the retained half except at $S$. When a path through
$S$ went from index $t$ to index $\tau(t)$, the new
connection from $\tau(t)$ to $t$ joins the two copies of
the \emph{same} vertex of $S$. Contracting these disjoint
connections, including their tails and prefixes, recovers
the original middle piece. None uses $U$ or either outer
interface. The argument also works at $s=0$.
\end{proof}

By the lemma the minor $F$ still exists when using those
two copies and their prescribed connections. Keep the
exterior beyond $A_{a_0},A_{b_0}$ fixed. Now make the
following substitutions of intact intervals, each justified
by Lemma~\ref{mk:lem:repeat}.
\[
\begin{array}{r@{\quad\longmapsto\quad}l}
 E_{AA}(a_0,i)&E_{AA}(a_0,i')\\
 E_{AP}(i,j)&E_{AP}(i',p)\\
 E_{PA}(i,j)&E_{PA}(v,j')\\
 E_{AA}(j,b_0)&E_{AA}(j',b_0).
\end{array}
\]
The boundary names are consistently renamed. At a shared
interface the two labels are the same vertex, including
when it is not used by the model. All unused ports may
be kept as well. The type tests allow arbitrary masks on
$U$. The desired minor still occurs with the prescribed
connections from $P_p$ to $P_v$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
 \node[anchor=west,text=ink,font=\footnotesize\bfseries] at (0,1.45)
        {Two intact copies joined in the required order};
 \foreach \a/\b/\lab/\col in {0/1.6/AA/ink,1.6/4/AP/teal,8.3/10.7/PA/teal,10.7/12.3/AA/ink} {
  \fill[\col!8] (\a,.15) rectangle (\b,.94);
  \draw[\col] (\a,.15) rectangle (\b,.94);
  \node[text=\col] at ({(\a+\b)/2},.545) {$E_{\lab}$};
 }
 \draw[->,rust,thick] (4.1,.545)--(8.2,.545)
      node[midway,above] {$\tau^{-1}$};
 \foreach \a/\lab in {0/A_{a_0},1.6/A_i,4/P_j,8.3/P_i,10.7/A_j,12.3/A_{b_0}}{
   \node[below] at (\a,.1) {$\lab$};
 }
 \node[anchor=west,text=ink,font=\footnotesize\bfseries] at (0,-.95)
        {The same test realized under the original payments};
 \foreach \a/\b/\lab/\col in {0/1.6/AA/ink,1.6/4/AP/teal,8.3/10.7/PA/teal,10.7/12.3/AA/ink} {
  \fill[\col!8] (\a,-2.25) rectangle (\b,-1.46);
  \draw[\col] (\a,-2.25) rectangle (\b,-1.46);
  \node[text=\col] at ({(\a+\b)/2},-1.855) {$E_{\lab}$};
 }
 \fill[rust!9] (6.12,-2.25) rectangle (8.3,-1.46);
 \draw[rust] (4,-1.46)--(8.3,-1.46) (4,-2.25)--(8.3,-2.25)
          (6.12,-2.25)--(6.12,-1.46);
 \node[text=rust,font=\footnotesize] at (5.06,-1.855)
          {$\mu^{-1}\circ\tau^{-1}$};
 \node[text=rust] at (7.21,-1.855) {$\mu$};
 \foreach \a/\lab in {0/A_{a_0},1.6/A_{i'},4/P_p,6.12/P_u,8.3/P_v,10.7/A_{j'},12.3/A_{b_0}}{
   \node[below] at (\a,-2.29) {$\lab$};
 }
 \draw[decorate,decoration={brace,amplitude=3pt,mirror},rust] (6.15,-2.94)--(8.27,-2.94);
 \node[below,text=rust,font=\footnotesize] at (7.21,-3.04) {contains $K-X$};
\end{tikzpicture}
\parbox{.95\linewidth}{\small\emph{Why the inverse appears.}
The upper row uses the exit from one copy and the entry to
another. The lower row uses a spare section before the damaged
one. Vertices in $U$ are shared throughout and are invisible
to the two permutations.}
\end{center}

It remains to realize those connections under the original
payments $X$. In $E_{PP}(u,v)$ the original payments are
confined to $K$ and keep capacity at least $s$. By
Lemma~\ref{mk:lem:access}, some permutation $\mu$ on the
chosen ports is available off $U$. By Lemma~\ref{mk:lem:group}
the intact $E_{PP}(p,u)$ supplies
$\mu^{-1}\circ\tau^{-1}$. Together they give $\tau^{-1}$,
as required. They meet the rest of the construction only
at the prescribed ports. The abstract connections used in
Lemma~\ref{mk:lem:copy} can thus be realized by actual paths, by contracting
all but one edge of each such path.

After the substitutions every used interval is in its
original place, with disjoint interiors. The only changes
besides $X$ are restrictions to subgraphs in the clean
windows. In particular the temporary reduction that might
have been used inside $K^*$ is absent. Undoing the clean
restrictions preserves $F$ as a minor. This proves that $F$
occurs under $X$ and finishes Theorem~\ref{mk:thm:move}.
The common $Y$ was chosen before $F$, the exterior and
the masks entered the argument.
\section{Additional vertices at the ends of a row}\label{mk:sec:bypasses}

In a surface piece an ordinary separating path can be
accompanied by a few vertices of a vortex. In general
these need not connect to the path. Some can occur in
many consecutive separators. The next result will allow
this application of Theorem~\ref{mk:thm:move}.

Work off a bounded set $U$ of extra vertices.
Use nested separations $(L_i,T_i)$, $1\le i\le n$,
where the left sides increase and the right sides
decrease, with
\[
 L_i\cap T_i=S_i=R_i\mathbin{\dot\cup} A_i,\qquad |A_i|\le c.
\]
Here $R_i$ is nonempty and connected, the $R_i$ are
pairwise disjoint and $c$ is fixed. Each separation
covers the graph and has no edge between its strict
sides. Allow a separate arbitrary exterior at the
two ends. A mark between successive separators is a
vertex strictly right of one and strictly left of the
next. Assume at least one such mark in each gap.

\begin{lemma}\label{mk:lem:bypass}
For $t,z\ge2$, at $n\ge(t+z+2)^{O_c(1)}$ one can
find in deterministic polynomial time one of the following.
\begin{enumerate}
\item A band with $t$ connected rows and a mark strictly
between each two successive rows, with at most $c$
additional extra vertices.
\item A private set of vertices with at least $z$ marks
and at most $3c$ outside neighbors off $U$.
\end{enumerate}
All original exterior interactions occur at the ends or
at the extra vertices. The private set in the second case
is strictly between two of the original separators.
\end{lemma}

\begin{proof}
First assume all $S_i$ disjoint. The strict sides then
define the usual gaps, with no edge jumping over a separator.
We prove the statement in this case with no new extras
and neighbor bound $2c$. Put
\[
 f_0=t,\qquad m_c=f_{c-1}+z+2,\qquad f_c=2m_c t \quad(c\ge1).
\]
The case $c=0$ is immediate. For $c\ge1$ take $t$ disjoint
windows of $2m_c$ consecutive separators, leaving the gaps
between windows out of them. In each induced window call a
component crossing if it meets both extreme separators.

Suppose a crossing component $K$ misses $R_i$ on at least
$m_c$ indices of this window. Take $m_c$ such indices in order.
Each time, $K$ meets $A_i$. Between the two extreme selected
separators, the strict middle part of $K$ has outside
neighbors only at the vertices of $K$ on those two separators
and in $U$. A count of at least $z$ marks there suffices.

Otherwise delete $K$ from this interval for purposes of
the induction. Keep the other vertices between and on
these selected separators. Each $R_i$ is unchanged and
each selected $A_i$ has shrunk. At least $m_c-z$ of
the selected gaps still have a mark, since among one
original gap mark per selected gap at most $z-1$
were in $K$. Take the first separator and the right
separator of every good gap. This suffices for the
induction at $c-1$. No vertex of $K$ has an edge
to the retained vertices in the window. Hence putting
$K$ in the exterior gives the conclusion in the original
graph, also for the neighborhood bound.

In the remaining case every window has at most one
crossing component. Two different crossing components
would both have to meet more than half its connected
$R_i$, impossible. Use the whole crossing component
as a row or, when none exists, any one $R_i$ in
the window. With this row removed there is no connection
between the two extreme separators in the window.
Assign each remaining component reaching an extreme to
that side, and floating components arbitrarily. These
give the band, since any passage across the window would
have to meet its chosen row. The intervening gaps
between windows retain their marks.

For the general case thin the sets $A_i$ to a sunflower
of $N$ members, counting repeated sets with their indices.
A polynomial number in $N$ suffices. Indeed, greedily
take disjoint sets, accepting empty sets separately.
If there are fewer than $N$, their union of size below
$cN$ hits all unchosen sets. Pass to sets containing
one frequent vertex, remove it and induct on $c$.
Put the common core of the sunflower into $U$,
and discard indices where $R_i$ meets this core,
at most $c$ indices. Join two remaining indices if
one petal meets the other's $R_i$. Every induced
subgraph of this conflict graph has at most $c$
times its order in edges, by the disjointness of
the $R_i$. Greedy coloring gives an independent
subfamily of size at least a $1/(2c+1)$ fraction.
Its separators are disjoint off the core. Between
any two consecutive retained ones an original
intervening mark is strictly between them by
nestedness, and avoids the core. Take
$N\ge(2c+1)f_c+c$ and use the disjoint case.
\end{proof}

\begin{corollary}\label{mk:cor:banddrop}
Suppose the marks are currently eligible sites, there are
no private public names, and on every private set of
the second kind the followed optimum makes at most a
fixed $p_0$ payments. A polynomial number of marked
gaps in $k+2$ suffices for a safe omission.
\end{corollary}
\begin{proof}
Choose $z$ larger than the constant list from
Lemma~\ref{mk:lem:static}(1) with the bounded neighborhood
and $p_0$. For a connected band take $m$ larger by
at least two than the cubic list bound of
Theorem~\ref{mk:thm:move} and use its polynomial
row threshold for $t$. Even if the middle interval
begins and ends at chosen rows it contains more
marks than the list. Every actual change is feasible
and at no increase in cost. A strict improvement would
contradict optimality.
\end{proof}

When applying the corollary we reserve spare separators
at the two ends, so the actual decisions at the original
exterior are fixed. To use~\eqref{mk:eq:local} one counts
the original outside neighbors, including all real
extras in $J$. The at most $h-1$ surviving neighbors
outside $J$ are already allowed for in that bound.
\closingpiece{150pt}
\section{Bounded use of a free collar}\label{mk:sec:collars}

A fixed graph $T$ has distinct designated positions in order
on a bounded number of boundary circles of a planar region.
The graph is abstract. It can have arbitrary edges between
the lists. A \emph{free filling} is any finite graph drawn
without crossings in this region, meeting $T$ only at
designated positions. Unused positions are allowed. We count
a contact only when the filling uses it. We may also prescribe
the available positions on a bounded number of intervals of
the circles, with fixed cuts. In the two applications the
region is an annulus or a rectangle. In the latter the two
orders on opposite long sides cannot wrap around.

\begin{theorem}[Bounded contacts in a free filling]\label{mk:thm:collar}
Fix a graph $H$ and a bound on the number of boundary
circles and cuts. If $H$ is a minor of $T$ together
with some free filling, then it is a minor with a
filling using only a bounded number of contacts.
The filling can have bounded order. A bounded number
of prescribed root occurrences may also be required in
given branch sets. All bounds depend only on the fixed data.
\end{theorem}

This bounds both interfaces of a collar between arbitrary
graphs, since they can form one $T$. It concerns a filling
that can be chosen freely. It does not bound the number
of contacts needed in a given host drawing.

\subsection{An alternating linkage}

We first prove a combinatorial fact. Consider a spanning
linkage of at most $h_0$ paths. On the nonterminals
$V_0$ use a perfect matching $N$ of free edges. The
other edges of the linkage form a matching $M$ of fixed
edges meeting every vertex, including a fixed pendant
edge at each terminal. Thus the linkage alternates.
On $V_0$ there is a forest $F$ containing $N$, of
maximum degree at most three and with at most $c$
components. We assume that two kinds of changes are
permitted.
\begin{enumerate}
\item Reroute using $M\cup F$ with the same terminal pairs.
\item Select disjoint sets of vertices, each a union
of pairs of $N$. In each tree of $F$ induced on each
selected set, connect equally many arriving and departing
fixed edge ends by disjoint routes in some pairing.
Here each end is at a distinct vertex. The operation
may use a neighborhood of the tree with no other required
route in it. The changes on these different trees can
coexist. Unused fixed and free material can be omitted.
\end{enumerate}
The second operation specifies the directions, leaving
the pairing free. A change is successful if the final
terminal pairs agree with the given ones.

\begin{lemma}[Shortening an alternating linkage]\label{mk:lem:alternating}
If no successful change can omit a nonpendant edge
of $M$, then $|V_0|$ is bounded in terms of $h_0,c$.
\end{lemma}
\begin{proof}
The spanning linkage in $M\cup F$ is unique. Every
alternative uses all of $M$ by assumption and by the
pendants. The symmetric difference would be even and
contained in a forest. A free edge parallel to an
internal fixed edge already allows us to omit that fixed
edge, since it cannot itself belong to $N$. Use
the Unique Linkage Theorem~\cite{mc:ult} to bound treewidth
in terms of $h_0$. Contract the pairs of $N$.
The resulting graph has bounded bag size $w_0$ and
maximum degree at most eight, counting multiplicities.

\step{Many sets with a bounded number of leaving edges}
For any fixed $m,n$ and sufficiently many vertices there
are $n$ disjoint pairwise nonadjacent sets of at least $m$
contracted vertices each, containing no terminals and with
at most $a_0=16w_0+2$ leaving edges each. The bound on
leaving edges is independent of $m,n$.

Indeed use a binary rooted tree decomposition and assign
each vertex to one bag containing it. Mark a node when
the residual weight of its subtree reaches
$R=20(w_0+1)(m+1)$ in a bottom-up scan, passing no
weight from it. Mark the root and close under least
common ancestors. With $N_0$ vertices we have at most
$2(N_0/R+1)$ marked nodes. Each tree component off them
has fewer than $R$ assigned vertices and at most two
neighboring marked nodes. There are at most three times
the number of marked nodes plus one such components.
Discard vertices present at any marked node. Group
the others by the component of their traces. Leaving
edges have their other ends in the at most two adjacent
marked bags. There are no edges between groups. The
discarded vertices and groups of size below $m$ account
for at most half the vertices for large $N_0$.
Only boundedly many groups contain terminals and
each has fewer than $R$ vertices. This proves the claim.

Expand the sets to unions $Z$ of pairs of $N$.
The forest $F[Z]$ has at most $a_0+c$ components since
each has a leaving forest edge or is a whole tree.
There are at most $a_0$ visits of the linkage to $Z$,
meaning maximal path intervals in $Z$. Each visit
uses at least one pair of $N$ and enters and leaves
along fixed edges.

\step{Order of the visits}
Read the paths in arbitrarily fixed directions.
From sufficiently many sets choose as many as a
prescribed constant, indexed in order, so that all
have the same number of visits on each path and every
pair has the same shuffle of visits on every path,
with the earlier index first in the comparison.
Use pigeonhole and the finite Ramsey theorem for pairs.

On one path number the visits to each selected set by slots
$1,\ldots,p$ in path order. Use at least three selected indices.
For two indices $a<b$ write $j_a$ for the visit in slot $j$
of set $a$. Thus $j_a<(j+1)_a$ in path order. Homogeneity
makes each single slot increasing or decreasing in the indices.
For consecutive slots $j,j+1$ there are exactly three possibilities.
\begin{enumerate}
\item $(j+1)_a<j_b$ for every $a<b$.
\item $(j+1)_b<j_a$ for every $a<b$.
\item Every visit in slot $j$ precedes every visit in slot $j+1$.
\end{enumerate}
Indeed each comparison is fixed across pairs, the first two
are incompatible, and their joint failure gives the third.

Join the slots in the first two cases. A run of joins has a common
direction, since two joins sharing a slot must agree on its order.
Read the indices in this direction. In a run $i,\ldots,j$ the last
visit of one index precedes the first visit of every later index.
To extend this assertion by one slot take three indices $a,b,c$
in this order. We have $(j+1)_a<j_b<i_c$ by the new join and the
induction hypothesis (with the single-slot case given by monotonicity).
Pair homogeneity transfers the comparison from $a,c$ to every pair.
This proves the assertion for any run length. At each break, all
the earlier slots precede all the later slots. The argument applies
separately on each path, skipping paths with no visits.

Thus there are $g\le a_0$ groups of visits in all.
Each group lies on one path and consists of one block of
visits per set, in increasing or decreasing order. This
description ignores unselected material. Orient each
group separately so the sets are read in increasing order.

\step{Shortening at one set}
At $Z$ write $p_Z$ for the number of visits. Its $2p_Z$
inputs and outputs are distinct ends of crossing fixed
edges. Contract each component of $F[Z]$ conceptually
to a node. The oriented visits give a directed flow on
internal fixed edges, with net demands given by these
inputs and outputs. Drop directed cycles, including loops.
The remaining internal fixed edges number at most
$p_Z(a_0+c-1)$, by decomposing the acyclic integral
flow into at most $p_Z$ paths. All prescribed boundary
ends are retained. At each tree match the arriving
ends to the departing ends by operation 2. They are
distinct by the matching condition. We obtain disjoint
directed connections in some permutation, with irrelevant
cycles discarded. Originally there were at least $m-p_Z$
internal fixed edges, one between successive pairs of
$N$ in each visit. Take $m>a_0(a_0+c+1)+1$.
At least one internal fixed edge has disappeared.

Continue each output to the next input in its own
block except at the last visit of the block, using the
original intervening path. This gives a permutation
$\sigma_Z$ between the $g$ first inputs and the $g$
last outputs, again dropping directed cycles. Intervening
paths within distinct blocks are disjoint and meet no
other selected set.

\step{Restoring the original pairs}
Use more than $g!$ selected sets. In the sequence of
permutations, two prefix products, allowing the empty
one, agree. Change the sets of this nonempty consecutive
interval of indices. The block-to-block continuations in
each group go in the common increasing order. To see the order of composition explicitly, write
$\pi_i=\sigma_{Z_i}\circ\cdots\circ\sigma_{Z_1}$ and
$\pi_0=1$. For $\pi_i=\pi_j$ with $i<j$ we have
\[
        \sigma_{Z_j}\circ\cdots\circ\sigma_{Z_{i+1}}
                   =\pi_j\circ\pi_i^{-1}=1.
\]
These permutations act on blocks, after their internal
continuations have been reinstated. Thus every group returns
to its own exit. Reverse
groups if needed and keep all remaining portions of
the original linkage. The paths are disjoint and have
the old terminal pairs with fewer internal fixed edges,
a contradiction.
\end{proof}

\subsection{Drawing the changes}

\begin{proof}[Proof of Theorem~\ref{mk:thm:collar}]
Choose a witness minimizing the contacts used by the
filling. Retain minimal branch trees, chosen adjacency
edges and isolated representatives. Keep any prescribed
roots as well. Distinguish these roots, adjacency ends,
tree junctions and isolated representatives. There are
boundedly many, with bounded degree in the witness.
The remaining path segments are within individual
branch trees. Distinct paths have disjoint interiors.
At a vertex used only in the filling and with no
distinguished role, push the drawing into the open
region. A listed point used only on the fixed side
can stay where it is.

On these paths an ordinary change of side has one
incident free segment and one incident fixed segment.
Each free segment between two ordinary changes is one
edge of $N$. Other free segments have at least one
distinguished end, so are bounded in number. The
ordinary changes not paired by $N$ are also bounded.
Take just the ends of $N$ for the nonterminals in
Lemma~\ref{mk:lem:alternating}. They occur in alternating
stretches. Between consecutive pairs of $N$ in a
stretch the fixed segment gives one edge of $M$.
At either end retain the fixed attachment as a pendant
to a fresh bookkeeping terminal, keeping all the
rest of the path unchanged. Different attachments
to a common distinguished vertex are kept separately.
There are boundedly many terminal pairs.

Draw $N$ by its original arcs with unmarked interiors
suppressed. Along the boundary circles add arcs
between consecutive nonterminals, breaking at
exceptional contacts and at prescribed cuts.
Use a thin inside neighborhood of each open boundary
interval. These arcs can miss all the other free
material. They need not visit other boundary points
even when these are used by fixed paths. The resulting
graph on the nonterminals has boundedly many components
and degree at most three. Extend $N$ to a spanning
forest $F$ of this graph.

A rerouting in $M\cup F$ with the same pairs retains
the distinguished roles. Expand fixed segments as
given and use the drawing of the free arcs. No other
fixed segment has an internal visit at a change
vertex on a different segment. If an internal fixed
edge is omitted, its two ends cease to be needed as
contacts. Any free path using them can be pushed
off the boundary there.

For the second operation use disjoint small regular
neighborhoods of the trees induced by the selected
sets. Since no pair of $N$ is split, these trees miss
all unchanged free arcs and also the exceptional
free material. A neighborhood of a tree is a disk,
even for a tree joining different boundary circles.
One may push the tree just inside the region and
retain disjoint short stubs to its required boundary
vertices. Each stub carries one arriving or departing
end. On the little disk boundary match consecutive
unlike ends successively. This gives a noncrossing
pairing between the two equal-sized classes, hence
the permitted second operation. The disjoint disk
neighborhoods permit the simultaneous changes in
the lemma. An omitted fixed edge again reduces the
number of required contacts.

Minimality and Lemma~\ref{mk:lem:alternating} bound the
number of pairs of $N$ and hence all the contacts.
Suppress undistinguished chains in the free drawing,
retaining subdivisions whenever necessary to keep
a chosen role, parallel routes or a distinct branch
position. This bounds its order.
\end{proof}

\clearpage
\subsection{A bounded record on each side}\label{mk:sec:record}

Use disjoint fixed graphs $T,J$ with ordered lists of
distinct contacts on the outside and inside of a free
annulus, respectively. We also allow a rectangle with
two linear orders read from the same cut. For an ordered
set of $r$ roots a \emph{record} is a bounded graph with
$r$ distinct vertices carrying the root labels.
A rooted minor requires the corresponding contacts
in the prescribed branch sets. A graph may have
other vertices with no role as contacts. Empty lists
and records with no roots are allowed.

\begin{corollary}[Two records for a minor model]\label{mk:cor:record}
If some free collar between $T$ and $J$ permits a
forbidden minor, there is a bounded record $M_0$
as a rooted minor of $J$ at a bounded number of its
contacts, and a bounded record $N_0$ at a bounded
number of contacts of $T$, with the following properties.
\begin{enumerate}
\item $N_0$ is a rooted minor of $M_0$ and a plain
collar in the specified order, with the latter
contacts as its outer roots.
\item Gluing $N_0$ to $T$ on just these distinct
outer contacts gives a forbidden minor.
\end{enumerate}
The sets of inner and outer contacts can differ.
\end{corollary}
\begin{proof}
Use Theorem~\ref{mk:thm:collar} with the two graphs as
one fixed side. In the $J$ part of the witness trim
and suppress as in Lemma~\ref{mk:lem:type}, keeping
the used inner contacts as separate named vertices.
This gives $M_0$. Retain isolated representatives and
also any used contact vertices needed only at one
of the sides. Trim the combined $M_0$ and free part
in the same fashion with the outer contacts named.
This gives $N_0$. These operations keep the chosen
minor, since they contract only within unmarked
stretches of the branch trees. Further gluing on
the specified vertices thus suffices.
\end{proof}

In particular we can start with direct gluing of two
pieces along a boundary. Split a common exterior
name into a separate pendant leaf at that name for
each occurrence, place these leaves at the outside
of a free collar and use separate edges to the inner
contacts. Contracting gives the original gluing.
For the converse use of the corollary below the
implementation of $N_0$ will have a separate
positive-length lead for each specified occurrence
to the actual exterior vertex. The rooted branch
of $N_0$ can then end strictly before that name,
and the last edge to the name gives the pendant
adjacency. This also works for several used occurrences
of one name, with disjoint lead interiors.

Count as required also any artificial outer leaf
used only on the fixed side of the witness after
minimizing contacts. In a minimal witness such
a vertex of degree at most one must be an isolated
representative, a chosen adjacency end or a
prescribed root. An unmarked tree leaf would
be removable. Hence there are boundedly many
such occurrences. Include them in the outer record
as additional isolated named positions, increasing
the fixed bound in Corollary~\ref{mk:cor:record}
accordingly. These positions can be isolated points
of the free collar. All artificial leaves unused
by the witness may be deleted. Thus no extra pendant
vertex in the exterior is assumed available when
implementing the record on the original graph.
In using disjoint copies for this step, any earlier
paid name remains absent at all of its occurrences.

\subsection{Repeated names and simultaneous realizations}
\label{mk:sec:abstract}
A record replaces the inside of a disk in an arbitrary exterior.
Two such replacements can be performed successively on abstract
graphs. To obtain a contradiction in the old graph we must still
show that the two resulting records can be realized \emph{together}.

\begin{lemma}[Several replacements with repeated names]\label{mk:lem:manycollars}
Let $T$ be a graph and let $J_1,\ldots,J_s$ be initially disjoint
graphs with ordered sets of distinct contact vertices $I_i$. Associate
to each $a\in I_i$ an actual name $\lambda_i(a)\in V(T)$. The maps
$\lambda_i$ may repeat values, both within and between sets. Glue each
$a$ to $\lambda_i(a)$, making no further identifications. Fix a
forbidden graph $F$ and use the bound $u$ of Corollary~\ref{mk:cor:record},
including the allowance for pendant leaves used only on the fixed
side of the witness.

For each $i$ let $\mathcal P_i$ be a list of ordered rooted graphs.
Assume that for each rooted minor $M$ of $J_i$ on at most $u$ vertices
rooted at any ordered subset of $I_i$, every rooted graph $N$ on at
most $u$ vertices obtainable from $M$ with a free collar belongs to
$\mathcal P_i$. The roots of $N$ are the new outer positions of the
collar. Use either the cyclic or the linear convention at each piece,
consistently for that piece. Empty root sets are allowed.

If the glued graph has an $F$ minor, then for each $i$ we can choose
a record $N_i\in\mathcal P_i$ and an ordered subset $U_i\subseteq I_i$
indexing its roots so that the following graph has an $F$ minor.
Take $T$ and fresh, disjoint copies of the $N_i$. For each $a\in U_i$
add an edge from the corresponding root of $N_i$ to $\lambda_i(a)$.
No root is identified with its name.
\end{lemma}
\begin{proof}
Process the pieces one at a time. Before processing $J_i$, treat the
already chosen records with their added edges and all still-glued
pieces other than $J_i$ as part of one fixed exterior $T'$. It still
contains the original names. Attach to $\lambda_i(a)$ a private leaf
$p_a$ for each $a\in I_i$. Across a narrow collar use disjoint edges
$p_a a$ to the separate occurrences in $J_i$. Contracting these paths
restores the previous graph, so the expanded graph has an $F$ minor.

Apply Corollary~\ref{mk:cor:record}, including the pendant leaf convention.
It gives a small rooted minor $M$ in $J_i$, a record $N_i$ obtained
from it with a free collar, and a subset of the outer leaves sufficient
for the violation. Keep also every artificial leaf used just on the
fixed side of the witness, as an isolated named position of $N_i$.
There are boundedly many, since after pruning a degree-one vertex
used only there is an adjacency end or an isolated representative.
The other artificial leaves are unnecessary. The two sets of positions
selected on the two sides of the collar can differ.

By the hypothesis $N_i\in\mathcal P_i$. The retained leaves are
exactly its distinct roots with one edge each to their true names
in $T'$. Taking a fresh copy of this record gives the induction
step. Iterate with the same forbidden graph, including all its
components. This proves the assertion.
\end{proof}

\begin{corollary}[Realizing the records]\label{mk:cor:oldrecords}
Suppose that an old graph contains $T$, and that each simultaneous
choice of these records and ordered contacts can be realized in it
by pairwise disjoint minor models off $T$, with a positive-length
lead from each root branch to the prescribed actual name. The lead
interiors are pairwise disjoint and avoid $T$ and all the models.
Only the final names may coincide. Then a forbidden minor in the
new glued graph already occurs in the old graph.
\end{corollary}
\begin{proof}
Use Lemma~\ref{mk:lem:manycollars}. Enlarge each root branch along its
lead, stopping just before the actual name. The last edge gives the
required adjacency to that name. The branches stay disjoint, even for
repeated names, so the graph in the conclusion of the lemma is a
minor of the old graph. Apply transitivity.
\end{proof}

For example, take two pieces consisting of one edge each and
the forbidden graph $2K_2$. One old edge could realize either
one-edge record separately. It cannot realize both at once.
This is the distinction used in Section~\ref{mk:sec:join}.
\clearpage
\section{Which graph is almost embedded?}\label{mk:sec:split}

The input graph need not be close to one surface by a
constant number of vertex deletions. The decomposition
applies to the piece $J$ of Section~\ref{mk:sec:trial}.
It has no $K_h$ minor. We use the following constructive
form of the Robertson--Seymour structure theorem. All
bounds in this paragraph are constants depending on $h$.

\begin{proposition}[Weighted split]\label{mk:prop:split}
Given a $K_h$-minor-free graph $J$ with nonnegative unit
or zero vertex weights, one can find in polynomial time
a central set $P$ such that each component of $J-P$
has at most $a_0$ neighbors and at most half the total
weight. Either $P$ has bounded order or it has the following
description.
\begin{enumerate}
\item Remove a bounded set $A$ of local apex vertices from
$P$ for drawing. There is a surface of bounded Euler genus,
an embedded set of ordinary vertex positions, nonvortex cells
with disjoint open interiors and at most three incident
ordinary positions each, and boundedly many disjoint vortex
disks. Nonvortex cells meet the closed vortex disks only at
shared contacts. Each vortex has an ordered list of ordinary
vertices on its boundary, called the society, with a linear
start in the cyclic order.
\item Each vortex has a bag of bounded order at each society
vertex, containing that vertex. The union of its bags meets
the ordinary positions precisely in its society. Each nonapex
vertex of $P$ without an ordinary position occurs in the bags
of just one vortex.
The indices containing any vertex of that vortex form an
interval. Each actual edge on $P-A$ belongs to a cell or
has both ends in one bag.
\item Each component off $P$ has its entire neighborhood
apart from $A$ at the at most three contacts of a single
cell or in a single retained vortex bag. Edges to $A$
are unrestricted.
\end{enumerate}
\end{proposition}
\begin{proof}[Derivation from the cited construction]
Use Lemma~5.1 and Algorithm~2 of~\cite{mc:gmst} with excluded
graph $K_h$ and empty incoming set. Retain the rendition
before passing to the exact torso. In the large case
the set $K_0$ of their Lemma~6.1 contains the old apices,
all nodes of the rendition and the consecutive overlaps of
the ordered vortex bags. At position $i$ the retained
bag consists of the society vertex and the two adjacent
overlaps. In their notation its order is at most $2\sigma+1$.
The cell interiors meet other material off the apices only
at incident nodes. By the path decomposition every omitted
vortex vertex is in a single old bag, so a whole omitted
component there has its other neighbors in one retained
bag. This also locates every actual edge on the retained
nonapices.

The possible adjustment $Y$ made for weight balance in
Algorithm~2 is bounded. Include all these additional
vertices with the local apices. An omitted component is
now a subset of an earlier one. All its new contacts are
among the added vertices and its other contacts are still
at the same cell or bag. The bounded neighborhood and
balance follow from that algorithm. No inference about
uncrossed cell locations from a drawing of the completed
torso is necessary.
\end{proof}

\begin{proof}[A second derivation from a local structure theorem]
Here are the details of an alternative that needs only an algorithm
for a single large mesh. Write $X$ for the marked vertices of $J$.
We use Proposition~2.5, Section~3.7 and Theorem~15.4 of
Gorsky, Seweryn and Wiederrecht~\cite{mk:gsw}. We can increase
$h$ to at least five. Fix the landscape detail at five. The bounds $a$
on the number of apices and $d$ on the vortex depth are independent
of the requested residual mesh order $r$. Choose
\[
 r>a+\max\{3,2d+1\}+3.
\]
Let $m$ be the mesh order required in that theorem, increasing the
available order if necessary, and let $s$ be at least both the
linkedness threshold in Proposition~2.5 for an $m$-wall and $3m$.
These are constants.

\paragraph{First suppose no separator of order at most $s$ balances
$X$ to two thirds.}
This can be checked by enumeration. Proposition~2.5 gives an
$m$-wall $M$ in $J$, regarded as a mesh. Its tangle is a truncation
of the one induced by $X$. Concretely, in every separation of order
less than $m$ the side containing a full row and a full column of $M$
off the separator contains more than $2|X|/3$ marks.

The clique outcome of Theorem~15.4 is impossible. Use its surface
layout of Euler genus at most $h^2$, with apex set $A$, a bounded
number of vortices and a grounded submesh $M'$ of $M$ of order at
least $r$. 
The following direct construction gives the interval
property behind Lemma~9.6 of~\cite{mk:gsw} for all vertices,
including those outside the society.

\paragraph{From depth to ordered bags.}
Use the depth bound for the vortex societies at the end of the
construction of Theorem~15.4 of~\cite{mk:gsw}. We spell out
the interval property needed below. Let $V$ be the vertex set of
one vortex graph, and read its nonempty society as $s_1,\ldots,s_n$ from
any fixed start. For $0<i<n$ take a minimum-order separation
$(L_i,R_i)$ between $s_1,\ldots,s_i$ and $s_{i+1},\ldots,s_n$,
in that order. The two sets of terminals are disjoint segments
of the cyclic order. By Menger's theorem the order is at most $d$,
since a larger linkage, trimmed to avoid further society
vertices, would give a transaction of order greater than $d$.
Terminals can be in the separator.

Use the largest minimum separation in the order of increasing
$L$ and decreasing $R$. Indeed for $i\le j$ the meet and join
\[
 (L_i\cap L_j,R_i\cup R_j),\qquad (L_i\cup L_j,R_i\cap R_j)
\]
are feasible for $i,j$, respectively. Their orders sum to the
old sum by counting memberships, so both are minimum. Taking
$i=j$ with two minimizers proves existence of a largest one.
For $i<j$ the join must equal the chosen separation at $j$.
These choices are computable even by enumerating sets of at most
$d$ vertices as separators. For each minimum separator put every component
not meeting the surviving suffix on the left, retaining the
separator on both sides. Take the join of the resulting minimum
separations.

Set $(L_0,R_0)=(\varnothing,V)$ and
$(L_n,R_n)=(V,\varnothing)$. The bags
$X_i=L_i\cap R_{i-1}$ contain $s_i$ and satisfy
$X_i\cap X_{i+1}=L_i\cap R_i$. For \emph{every} vertex its
indices form a nonempty interval, starting at its first
membership in $L_i$ and ending just after its last membership
in $R_i$. Two disjoint such intervals force their vertices
onto opposite strict sides of a separation, so every edge has
a bag. This proves the required path decomposition of adhesion
at most $d$, without placing any bound on the sizes of these
initial bags.

\paragraph{Separating the vortex disks.}
The closed vortex disks are disjoint. Indeed, by the landscape
conditions L2, L6 and L7, the innermost nest cycles of the distinct
vortex segments have disjoint traces. The cycles are vertex-disjoint
and grounded, and two such cycles cannot both traverse one
nonvortex cell with at most three contacts. The traces use the
compatible perturbations of Section~3.3 of~\cite{mk:gsw}.
Each trace bounds a disk containing its own vortex cell and no other
vortex cell. A cell with its incident nodes removed is connected and
misses every trace. If two closed vortex disks shared a node, that
node would therefore have to lie on both of their separating traces.

Put in $P$ the apices, the nodes of the surface decomposition and
all overlaps of consecutive vortex bags. At index $i$ keep the
indexed society vertex and both adjacent overlaps, using empty end
overlaps. This gives exactly the restriction of the old bag to $P$.
Indeed, any other retained vertex in that bag occurs also at a
different index, hence at an adjacent one. The size is at most $2d+1$.
Every component $D$ of $J-P$ lies within one cell. In a vortex, each
omitted vertex occurs in just one bag, and adjacent omitted vertices
must use the same one. This proves the two assertions about edges
and attachments, and $Y=N_J(D)$ has size at most $a+\max\{3,2d+1\}$.

\paragraph{Which side contains the mesh?}
The rows of $M'$ are subpaths of distinct parent rows of $M$, and
likewise for columns. Indeed, if two disjoint rows came from one
parent, each column meeting both would contain the gap between them
on that parent, since a parent row and column intersect in a path.
Two disjoint columns would then be impossible. Choose two rows and
two columns of $M'$ whose entire parent paths miss $Y$. All four
parents are in one component of $J-Y$. That component contains a
cycle of $M'$. It cannot be $D$, since every cycle of the grounded
mesh uses edges of at least two cells. Thus the mesh points to
$V(J)\setminus D$ in the separation
$(D\cup Y,V(J)\setminus D)$, and $|X\cap D|<|X|/3$.
This argument uses the tangle in the original graph throughout.

\paragraph{If a small separator exists.}
Take a two-thirds separator $S$ of order at most $s$. If every
component is already balanced to one half, use $P=S$. Otherwise
there is a unique component $F$ with more than half the marks.
Test for such a separator once more in $J[F]$ with marks $X\cap F$.
If found, adjoin it to $S$. The remaining components in $F$ have
at most $4|X|/9$ marks. If none exists, apply the preceding mesh
argument inside $F$ and add $S$ to its set of apices and to $P$.
Components outside $F$ have contacts only in $S$, and all new
contacts from inside $F$ are in $S$ as well. Empty nonapex
attachments require no cell. Taking $a_0$ large enough for both
constructions gives the stated half balance and neighborhood bound
in polynomial time.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line cap=round,line join=round,scale=.94]
\draw[ink,fill=ink!3,rounded corners=7pt] (-.55,-1.57) rectangle (7.22,2.35);
\node[ink,anchor=west] at (-.36,2.03) {One surface piece};
\fill[pale] (1.46,.23) circle (1.13);
\draw[teal,thick] (1.46,.23) circle (1.13);
\foreach \a/\lab in {90/a,210/b,330/c}{
 \draw[teal] (1.46,.23) -- +(\a:1.13);
 \fill[ink] (1.46,.23) ++(\a:1.13) circle(2pt);
 \ifnum\a=330
  \node at ($(1.46,.23)+(314:1.46)$) {$\lab$};
 \else
  \node at ($(1.46,.23)+(\a:1.40)$) {$\lab$};
 \fi
}
\fill[teal] (1.46,.23) circle(2.7pt);
\node[ink] at (1.46,-1.24) {Cell};
\fill[rust!7] (5.17,.23) circle(1.27);
\draw[rust,thick] (5.17,.23) circle(1.27);
\foreach \a/\t in {155/1,108/2,61/3,14/4,-33/5,-80/6,-127/7}{
 \fill[ink] (5.17,.23) ++(\a:1.27) circle(2pt);
 \ifnum\t=1
  \node[font=\scriptsize] at ($(5.17,.23)+(174:1.51)$) {$s_{\t}$};
 \else
  \ifnum\t=7
   \node[font=\scriptsize] at ($(5.17,.23)+(-115:1.56)$) {$s_{\t}$};
  \else
   \node[font=\scriptsize] at ($(5.17,.23)+(\a:1.54)$) {$s_{\t}$};
  \fi
 \fi
}
\foreach \x/\y in {4.65/.3,5.1/-.23,5.47/.65,5.88/.14}{\fill[rust] (\x,\y) circle(1.7pt);}
\draw[rust] ($(5.17,.23)+(155:1.27)$)--(4.65,.3)--(5.47,.65)--(5.88,.14)--($(5.17,.23)+(-33:1.27)$);
\draw[rust] ($(5.17,.23)+(108:1.27)$)--(5.1,-.23)--($(5.17,.23)+(14:1.27)$);
\node[rust,fill=rust!7,inner sep=1pt] at (5.17,-.6) {Vortex};
\draw[ink] (1.46,1.36) to[bend left=22] ($(5.17,.23)+(155:1.27)$);
\draw[ink] ($(1.46,.23)+(330:1.13)$) to[bend right=16] ($(5.17,.23)+(-127:1.27)$);
\node[draw=ink,fill=white,rounded corners=2pt] at (9.73,1.85) {Local apices $A$};
\draw[dashed,ink] (8.39,1.85)--(7.22,1.85);
\foreach \i in {1,...,7}{\draw[teal,fill=pale] ({7.50+.50*\i},-.05) rectangle ++(.46,.84);
\node[font=\footnotesize] at ({7.73+.50*\i},.37) {$B_{\i}$};}
\draw[-{Latex},ink] (6.48,.27)--(7.82,.27);
\node[text=ink] at (9.73,-.45) {Retained bags};
\draw[rust,thick] (8.72,1.02)--(10.54,1.02);
\node[anchor=north,align=center,font=\footnotesize] at (9.6,-.76) {A vertex can occur in\\many successive bags.};
\end{tikzpicture}
\caption{Local structure. The surface is represented by a
patch. Each cell has at most three nonapex contacts. The
vortex need not be plane. Its society length is unbounded
even though each retained bag has constant size. The apices
can change at the next application of the split.}
\label{mk:fig:split}
\end{figure}

\subsection{Applying the split only where necessary}

For one trial give weight one to $B\cup Q$ and zero to
the other vertices. Let $b$ be the current number of
public positions. For $b\le 4a_0+4$ use
\eqref{mk:eq:local} and Lemma~\ref{mk:lem:static}(1)
on the whole private part. Otherwise use the proposition.
Expose the old public vertices of $P$. For each
component containing an old public vertex off $P$
set it aside and expose its contacts in $P$. Use it
as a separate subproblem, with these contacts and its
own public vertices. Assign edges among the new contacts
to the exterior. Keep all eligible exposed vertices in
the final list. In the centre omit the material set
aside for these subproblems, leaving all its contacts
fixed. In particular one cannot traverse a missing
component in a linkage in the centre.

If the subproblems have counts $b_i$ then
\[
 b_i\le b/2+a_0,\qquad \sum_i b_i\le(a_0+1)b .
\]
For a fixed large power $d$ the sum of $b_i^d$ is
at most $b^d/2$ above the stopping threshold. The
total number of calls and the total number of exposed
contacts are polynomial. Each recursive piece is an
actual subgraph with all earlier outside interactions
through its inherited contacts. No apex from a parent
needs to be added as a fresh extra in every descendant.
A neighboring apex of the child is already one of its
bounded contacts. The surviving neighbors of the
original $D$ in $U$ are kept outside as the same bounded
extra set throughout. An original neighbor in $J$ of
a private set in a small comparison must be in that
comparison or among its true contacts. Thus the
neighborhood in~\eqref{mk:eq:local} has exactly the
required bound whenever these contacts have bounded order.
An old edge omitted between public vertices cannot add
a neighbor at a private vertex.

For a bounded centre fix all its vertices. Its
remaining unreserved components together use only
this bounded interface and the surviving external
neighbors. Again use~\eqref{mk:eq:local} and
Lemma~\ref{mk:lem:static}(1). In the other case keep
the local apices fixed, together with those external
neighbors. In the local surface arguments we denote
this whole extra set by $A$. At most polynomially
many ordinary or vortex positions are now public.

\subsection{The actual material at a position}\label{mk:sec:cell}

Use only the actual edges. Group remaining components
off $P$ by their nonextra neighborhoods at a cell or
in a vortex bag. Group those with no nonextra contact
together and handle them at $A$ by
Lemma~\ref{mk:lem:static}(1). A whole attachment to a
vortex bag has its own private vertices, with that
one index as home. This convention does not increase
the order of the retained bags.

In a nonvortex cell draw a star for a group with
three ordinary roots. Pair groups fit along the sides
and singleton groups at corners. Include any actual
ordinary edges separately. We can collect all groups
with identical ordinary scope in one original position
of that scope, since the drawing records only the
attachments, with all incidences to $A$ held separately.
Thus a singleton can occur only once per ordinary
vertex and a pair only once per ordinary pair, in addition
to a possible actual edge. No group already set aside
for independent processing is reinserted. The
following operation refines this drawing.

\begin{lemma}[Rooted cliques in the ordinary groups]\label{mk:lem:splitcell}
We may require every ordinary group to have a rooted
clique minor at its roots and every one of its private
components to touch every root. Only actual vertices
are exposed in achieving this. The restrictions
on multiplicity above and the bound three on scope
are retained.
\end{lemma}
\begin{proof}
Each initial private component sees every root of
its own group. For two or three roots, if deletion
of a single private vertex $x$ leaves no private
component meeting all the roots, expose $x$ as an
ordinary vertex, retaining its eligibility.
Keep its edges to the old roots as ordinary edges.
Every remaining private component sees $x$, since
a component independent of $x$ already saw all the
old roots. Its new scope is $x$ and a proper subset
of the old roots. Group components with the same
new scope, and repeat. All edges to $A$ remain at
their true incidences. This terminates in polynomial
time since each step exposes a different vertex.

Place $x$ at the star centre. Each new triple uses
a different sector between two spokes. A pair at
$x$ fits along one spoke beside the actual edge
if present, and a singleton fits in a corner. In
a pair cell use a strip for the same construction.
Every new group uses $x$, so it cannot duplicate
a scope elsewhere.

At a pair the original common component gives
the required path. For a terminal triple with
roots $a,b,c$ there are two paths from $a$ to
$\{b,c\}$ disjoint except at $a$. No private
vertex can hit both by the stopping rule, and
deleting $b$ or $c$ leaves connectivity to
the other root. Apply Menger. In the group
off $a$ the two arms are connected to each
other, since $b,c$ see a common component.
Join the arms by a shortest connector. Split
it across one edge to obtain the rooted triangle
with singleton branch $a$. The one-root
condition is automatic.
\end{proof}

Every private group, including that at one vortex bag,
now has a bounded neighborhood. Apply~\eqref{mk:eq:local}
and Lemma~\ref{mk:lem:static}(1) to bound its eligible list
by a constant. At a singleton keep the group at its root.
A group can remain arbitrarily large. In particular
none of its private payments has yet been projected
to a cheaper artificial vertex. We may require all
nonextra names at a group to be distinct before
performing any geometric cut. Subsequent copies carry
their original identities.

The auxiliary \emph{projection} uses the clique on
the roots of each ordinary group. Linkages of ordinary
vertices can be implemented at all groups in parallel
by the rooted minors, even after erasing specified
ordinary vertices. A vertex erased as a root simply
loses its entire branch set in the projection model.
For joint use of linkage and other tests we specify
the used sides of the cells below.

In a width calculation add one new hub in each vortex
disk and a spoke to each society position, without
adding any edge of the vortex. These are only drawing
devices. The star drawing before adding hubs has a
decomposition of the supplied bag bound by keeping
a connected private component for each star and
contracting it. Replacing occurrences of a star centre
in bags by its at most three roots bounds the bag size
of the clique projection. Each added root trace meets
the old one by edge coverage. Include the bounded
set of hubs everywhere. In particular this argument
never completes the bags of a vortex for the width
bound.

\begin{proposition}[Surface marking task]\label{mk:prop:surface}
In the surface piece just described, let $b$ count
public positions and $w$ bound the supplied bag sizes.
If there are more than $(k+b+w+2)^{O(1)}$ eligible
private vertices, one can make a safe omission
in deterministic polynomial time.
\end{proposition}
We prove this proposition in the remaining parts.
The required small-order threshold $d_0$ in
\eqref{mk:eq:local} is fixed using the target and structural
bounds. In particular it is independent of the number
of surviving eligible sites per group obtained using it.
\closingpiece{150pt}
\section{Opening the surface and keeping the order}\label{mk:sec:sphere}

Here and until the introduction of prices all curves
refer to the drawing before any payment. Red vertices
are the ordinary positions and the auxiliary vortex
hubs, the latter with one spoke to each society
position. For this opening use the stars of the groups.
Work on a connected component of that drawing at a time.
Replace the surface by the regular neighborhood of the
component with its boundary circles capped. This gives
a cellular drawing preserving rotations and twists.
The sum of the new Euler genera is no larger than the
original one. Gluing the complementary surfaces back
adds their nonnegative Euler genera and twice the
cycle rank of the connected gluing graph, by Euler
characteristic. Retain the stars with their local
disk neighborhoods.

In the radial map there is a blue vertex in each face
and a separate incidence edge at each corner, including
repeated visits. Initially the star centres too can
be visited as vertices of the drawing. We include the
short surface argument since using a possibly very
long order around a vortex as a separator here could
invalidate the polynomial bound.

\begin{lemma}[A radial curve from a bag]\label{mk:lem:noose}
In a connected cellular map on a closed surface of positive
Euler genus, with a tree decomposition of bag size $w$,
there is a simple closed curve of nonzero mod-two homology
in the vertex--face incidence map with at most $2w$ edges.
One can find a shortest such curve in polynomial time for
bounded genus. Each shorter arc of a shortest curve is a
shortest path between its ends in that map.
\end{lemma}
\begin{proof}
Write $V$ for the first homology of the surface over
$\mathbb F_2$, of dimension $g>0$. We use the nondegenerate
mod-two intersection pairing on a closed surface, valid
also for nonorientable surfaces. Concretely, the cycles in
a cellular graph modulo the face boundaries give $V$.
They pair with cycles in its dual by crossing parity:
the orthogonal complement of the primal cycle space is the
cut space, generated by boundaries of dual faces, and
conversely. This gives nondegeneracy under the identification
with surface cycles, and the dimension follows from Euler's
formula.

Some bag $B$ has the property that cycles of the map
avoiding $B$ fail to span $V$. Suppose otherwise. At a
tree node, each branch provides the subspace spanned
by cycles entirely off the bag in that branch. These
spaces are pairwise orthogonal, since they have disjoint
drawings, and together span $V$ by assumption. Hence
their sum is direct: a vector common to one and the sum
of the others is orthogonal to every space. The incident
dimensions at each node therefore sum to $g$.
For a tree edge the two spaces contributed from opposite
ends are orthogonal as well. Their cycles lie on strictly
opposite sides of its adhesion. Their dimensions sum to
at most $g$. Summing over nodes and then over edges gives
$g|V(T)|\le g|E(T)|$, impossible.

Choose a nonzero linear functional on $V$ vanishing on
the cycles avoiding this bag. Represent it by edge weights
modulo two that sum to zero on every facial boundary.
Its restriction off $B$ is a cut, by the cycle condition.
Subtract that cut extended by arbitrary potentials on $B$.
The resulting cocycle is supported on edges incident
to $B$. Its dual is a nonzero homology class. Replace
each used dual edge by its two corner arcs via an endpoint
in $B$. The replacement is homologous in the two incident
triangles. The resulting closed chains use only the
vertices of $B$ and face points. Splitting into simple
cycles gives a nonzero one of length at most $2|B|$.

All of this is ordinary binary elimination on the incidence
matrices. To minimize, assign to incidence edges $g$ bits
giving homology on cycles, by choosing a basis modulo
the facial boundaries and extending linearly. For each
start, a shortest walk returning with nonzero sum is
found by breadth-first search on the vertex and current
sum. A shortest such walk is a simple cycle, since a
nontrivial splitting leaves a shorter nonzero part.
If one of its shorter arcs admitted a strictly shorter
path, closing that path with each of the two arcs would
give two shorter walks whose classes sum to the nonzero
class. This proves the last assertion.
\end{proof}

\begin{lemma}[Opening the surface]\label{mk:lem:open}
It suffices to prove Proposition~\ref{mk:prop:surface}
on a connected sphere drawing with polynomially many
public positions, a polynomial bag bound on the
projection, and a bounded number of vortex hubs.
Each hub carries a linearly ordered list, allowing
marked breaks. Duplicated names are public.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{mk:lem:noose}. A turn at a star centre
uses two different corners. At degree at most three
they border a common spoke. Replace the turn by the
other two incidence edges of the radial quadrangle
for this spoke. This moves it to the ordinary root
and preserves homology. Repeated edges or visits
cause no difficulty. Split the resulting closed
chain and take a simple constituent of nonzero
class. This does not increase length. Hence we have
a simple cut visiting only ordinary positions, hubs
and blue vertices. No private cell is divided.

Cut along it and cap the new boundary circles. A
nonzero curve is nonseparating, since a separating
curve bounds a mod-two chain. Capping decreases the
Euler genus by one for a one-sided curve and by two
for a two-sided one. Use two occurrences along the
doubled boundary in the one-sided case too. Split the
rotation at each visited red and keep every group and
edge on its indicated side. Make both occurrences of
a split ordinary position public, with its old name.
A split hub yields two angular lists. Use two hub
occurrences and retain linear starts as breaks wherever
necessary. Expose the actual names in the bags at the
cuts of the society order. A society vertex split as an
ordinary vertex keeps its society role on the side with
its spoke. A vertex of a vortex used across a cut belongs
to a bag at the cut by the interval property. Assign each
vortex edge to one covering bag and each private group
to its home bag.

After each step take the connected components with
their regular neighborhoods again. No new cap hub
is needed. Replacing each split vertex throughout the
decomposition by both occurrences at most doubles the
bag bound per step. Deleting empty material or restricting
to a component can only reduce it. The total number
of positive-genus steps is bounded by the initial
total Euler genus. A cut visits a given hub at most
once, so even the number of angular lists remains
bounded. Every occurrence of a shared name is recorded
as public, using the interval ends for shared vortex
names. Only a polynomial number of new ordinary or
shared names is introduced.

Any components with no public occurrences and no
hub, taken together, have just the bounded extras as
possible neighbors. Apply~\eqref{mk:eq:local} and
Lemma~\ref{mk:lem:static}(1) there. The remaining
components number at most the number of public
occurrences plus the number of hubs. Isolated ordinary
vertices and empty lists can be treated directly.
A change private to one remaining component is valid
with all duplicated public positions rejoined in its
exterior. This proves the reduction.
\end{proof}

\subsection{The incidence map}

Draw the stars with the hub spokes and ordinary edges
on the sphere. In their radial map erase the star
centres and all their incidence edges. Call the result
$\base$. An open face, also called a polygon, of
$\base$ is one of the following.
\begin{itemize}
\item A quadrangle for an ordinary edge or a hub spoke.
\item A $2j$-gon for a group with $j$ ordinary contacts,
$1\le j\le3$. It is obtained by merging its spoke
quadrangles around the erased centre.
\end{itemize}
Keep all occurrences in boundary walks. A red position
of a polygon occurs once among its $j$ corners.
Blue corners can repeat. Every polygon with ordinary
contacts supplies a clique on them in the projection.
In a triple draw the triangle close to the boundary of
the polygon in its open face, and similarly a single
edge in a pair or an ordinary edge cell. The spoke of
a hub can be drawn in its quadrangle. The artificial
spokes are used just for order, distance and separation.
The incidence graph with these polygons is connected.
For instance an ordinary edge of the projection can
be followed along its polygon boundary and every
remaining corner is incident with such a polygon
or with a singleton. The case with no edges or
groups is immediate.

A \emph{contour} is a simple incidence cycle.
A designated exterior fixes its closed disk.
For calculations on such a disk the rim is its own
simple contour, of length $2b$ with $b$ red positions.
All its inside polygons are retained. An exterior
centre joined to every rim red can be used to make
the projection connected for counting. Every projection
component inside has a rim red. Indeed a projected
path to the outside must first hit the rim at a red.
If there is no outside projection vertex, use a path
to any rim red. One may add the exterior centre to
every bag. It and its edges play no role in the tests.
For estimates we write $w$ for the current upper bound
on bag size, increasing it by fixed factors when
necessary.

Add to $\base$ a new centre in each polygon and one
spoke to each corner occurrence to obtain a triangulated
map $\Lambda$. Do this on the inside only in a disk.
We measure auxiliary distances in this map. A passage
through an added centre can be replaced by at most three
old edges. After removing any one specified corner,
passages between other corners in $\Lambda$ are still
available through the centre. We do not assert a
three-edge replacement in the punctured old map.

\subsection{Positions and true contacts}\label{mk:sec:locations}

The following conventions apply also when all groups
are large. In each list a vortex vertex has a designated
home index, its own if it is in the society. A group
attached at an index is entirely homed there. Other
uses of a retained vortex vertex are recorded by its
interval of bags. A portion taken between two cuts of
an angular order uses precisely the indicated bag
indices. All edges and groups at the taken indices
come with the portion. At a cut between indices include
the common bag names on both sides, or use the two
adjacent bags for a bound. Only the original retained
bags need be counted for this purpose. The private
vertices of a whole group homed at a single index
are never required as crossing names.

More generally keep the whole ordinary material
of each taken polygon, its ordinary corners, and
the ordinary vertices in the chosen closed region.
At a contour expose the red ordinary vertices on it.
If a sector is cut at a vortex hub, expose the
crossing names at the two ends of the indicated
interval in addition. The same applies to each of
a bounded number of intervals. For a society vertex
the use at its own position agrees with the base
location, since the spoke cannot cross a contour.
A use elsewhere on another side therefore involves
either an ordinary boundary contact or a crossing
bag. These are all the possible interactions off
the fixed extras. Even when one name appears many
times count it once in a payment set. The private
sets in small comparisons exclude every such contact.

Call the following positions \emph{landmarks}.
Use all ordinary public occurrences, all hubs,
linear starts and breaks, and the home positions
of public vortex names. At marked vortex indices
include the society end and a point of the open
spoke polygon. Include both sides at a break.
For a shared name homed outside a clipped list one
can mark the appropriate end, since further uses
are detectable in the crossing bags. For a disk
include the entire rim vertex set. Thus the numbers
remain polynomial. The open parts of the regions
we select avoid landmarks. When a rim is changed,
keep all true old contacts still used as just
described. We do not mark every index of a long
interval of bags containing a named vertex.

A \emph{token} represents one distinct currently
eligible site offered for omission. Use one token
per such site under consideration, excluding public
or fixed names. Place an ordinary vertex token
in an incident open polygon with a short approach
to that vertex. Put group tokens in their polygon,
and vortex-only tokens and tokens of groups at
a bag in the home spoke polygon. For a vertex in
more than one role choose the ordinary role when
available. Only a bounded number of tokens is placed
per polygon, by Lemma~\ref{mk:lem:static}(1) at each
group, the original retained bag size and the number
of corners. For different tokens in a polygon use
distinct points in its open interior. In the proofs
using a path from a token centre take the auxiliary
centre of its polygon and use at most one token in
that polygon. We can locate a token away from any
fixed further subdivisions. All identities remain
those of actual vertices. If a token is inside a
region but its vertex is a contact, discard that
token from the private count. This loses at most
the number of contacts.
\closingpiece{150pt}
\section{Separating arcs with true rows}\label{mk:sec:arcs}

Here we justify use of Corollary~\ref{mk:cor:banddrop}
in the drawing. The parameter $a=k+b+w+2$ can include
the number of current landmarks in $b$. We allow a
fixed power increase in these parameters. A marked
gap or layer contains at least one token. When a
mark is initially on one of a sequence of arcs we
can skip that arc and use the mark in the resulting
gap, keeping spare levels on both sides.

\begin{lemma}[Ordered layers]\label{mk:lem:layers}
A sufficiently long sequence of any of the following
kinds, of length polynomial in $a$, gives a safe
omission in polynomial time.
\begin{enumerate}
\item Nested simple incidence contours, with a token
in each layer, such that the first and third of
any three have at most a fixed $s$ common vertices.
\item Ordered simple incidence arcs between two
fixed ends, pairwise disjoint except at those ends,
with marked gaps. The two ends may be separate
sectors of the same point, with the arcs ordered
between the sectors.
\item Disjoint nested projected circles, or
internally disjoint projected arcs as in item 2,
with marked gaps. Hub spokes may occur just as
end approaches. In this case the marks are off
the chosen separating paths and stay in their
respective gaps when the paths are drawn in
their polygons. It suffices to have one mark
located between each pair of consecutive paths
after constant spacing.
\end{enumerate}
The ordinary contacts of a cell used for a projected
passage need not all be used by that passage.
\end{lemma}

\begin{proof}
\step{Reduction to an annulus or a sector}
From $(2t)^{s+2}$ contours in item 1 extract $t$
with the same pairwise vertex intersection $S$.
Maintain a set common to the whole current sequence.
Partition into $2t$ long consecutive intervals.
If the extremes of some interval share an additional
vertex, it belongs to all the intervening boundaries
by nesting. Recurse there with it added. Otherwise
choose one member of every other interval. Any
further intersection would have been common to a
skipped interval. Each interval tested has at least
three members until the last selection, and there
can be at most $s$ additions. With $s$ additions
one may simply take every other member, so the
stated bound suffices.

If $S$ is empty use the annulus of the whole
contours. Otherwise the points of $S$ occur in
the same cyclic order on each contour oriented
with its inside on the left. Indeed the order
of visits of a simple boundary inside another
to common points agrees by nonalternation in
the larger disk. For two points distinguish
the two directions. At each common point the
interior angular intervals are nested, so arcs
from one common point to the next are ordered
in the sector between the extreme arcs, with
no internal intersections. A common edge gives
an empty portion. At one common point split
the pinched sector with two end positions there.
Choose one of at most $|S|$ sectors with marks
in a largest number of layers. Keeping its
arcs at the marked gaps gives item 2. For the
cyclic arrangement of parallel arcs split the
order at the designated exterior.

Omit the levels and gaps with a landmark, except
for the two fixed ends. A landmark away from
the ends has only one place in the order, with
at most two incident gaps. Landmarks strictly
inside all the disks or outside all of them
do not matter. At a vortex hub avoid the marked
starts, breaks and public home polygons in
the retained interval. The two end sectors of
a pinched annulus have separate cuts. Thus we
can use a longest interval free of these events
at a loss of a factor $O(b+1)$. Reserve spare
levels on both sides for the exterior. The
real end vertices, if any, are extras, as is $A$.

\step{From incidence arcs to connected rows}
In an annulus take an intermediate circle. Its
red vertices separate the earlier and later
sides of the projection. For consecutive reds
at a blue corner, join them by walking around
the blue vertex through the succession of
polygons on the chosen inside of the circle.
Consecutive red neighbors in this rotation
are joined in their polygon, with a trivial
step allowed at a repetition. Include the
ordinary vertices and the private material
of every group used to join them. Each private
component touches every ordinary root of its
group. Thus the resulting row is connected.
The entire operation stays between the previous
and next levels, allowing a contact on those
levels. The central blue vertex is on neither
of them. No open incidence at that vertex or
intervening open polygon can cross either
neighboring level.

In a sector first remove small corners at the
two ends to regard the arcs as crosscuts.
A walk joining ordinary vertices must avoid a
red end, in particular an artificial hub. If
a blue vertex between two nonend reds of a
middle crosscut is incident to a red end,
shorten to the single incidence from that end
and keep the remaining portion toward the other
side. The incidence lies in the strip of the two
neighbor levels up to its end. In the pinched
case use the side on which it arrives. This
again gives a crosscut, with its middle a
subarc of the original one, and removes at
least one nonend red. Continue until no such
incidence exists. Join successive nonend reds
as before. The blue rotations now miss the
red ends, and no other hub is in the strip.
The resulting row, if nonempty, is connected
off the extras. Its removal separates the two
sides in the base off the extras. A crosscut
with no such red gives an empty base separator.

For projected paths or circles we can use
their ordinary vertices directly, including
the material of connecting groups as above.
Omit the ends of an arc and any artificial
end spokes. If a blue end was used via an
incidence to the first ordinary vertex, omit
just this approach. In every case the open
ordinary portion is connected if nonempty.
To verify separation, any two nonend ordinary
roots of a cell are adjacent in the projection.
A projected edge cannot cross a chosen path.
If a path uses a side between two roots of a
triple, only one other root remains. Thus no
cell can communicate across the separator
off its row and ends. Whole groups used by
a row can be added on both sides of that row.
An unused group can be assigned to the side of
its nonseparator roots, or to either adjacent
side when all are in the separator. The same
rule works for a singleton. With spare levels,
a cell used by a row cannot reach a distant
level off the fixed ends. For projected paths
this follows also by noting that the polygon
off its end corners is connected and can meet
only boundedly many disjoint paths in their
edge or corner occurrences. We keep a constant
spacing greater than these bounds.

\step{Adding the vortex intervals}
Take the closed strip with its two outermost
levels as end separators. A cut between bag
indices creates a bounded number of crossing
names. Include those at the outer ends as
fixed extras. At a separating end spoke used
by a projected arc include its ordinary tip
in the separator and use the cuts on either
side of this index. Its group can be assigned
to one side, keeping the retained bag there
and its other uses at the indicated separators.
For an end level one may take a cut beside that
spoke and expose the entire retained bag.
The first and last levels themselves stay in
the exterior or in the fixed ends of the band.
If a new extra vertex occurs on a connected
row skip this row, at most a bounded number
of rows by disjointness. No other public
name is a private site of the strip. In
particular a public name with home outside
the strip and a use inside is present in
the end cuts.

Here is a calculation of the overlap in
terms of actual identities. For a retained
crosscut $i$ let $P^-_i,P^+_i$ be the two
ordinary sides, including the row in both
and assigning the private cell material as
above. They have intersection $R_i$. The
minus sets increase and the plus sets decrease,
since the enlargement of one row stays within
its spare levels. At a hub use the bag indices
on the two sides, giving an index on the cut
to its earlier side and its retained bag to
both. In a pinched sector do this separately
on the two boundary intervals. Every such
interval is part of an original linear order,
possibly read backwards. Write $V^-_i,V^+_i$
for the unions of the corresponding bag
vertices and of the private material assigned
to those indices, assigning every private
group to just one side of a cut. These sets
too are monotone. Use
\[
                (P^-_i\cup V^-_i,\ P^+_i\cup V^+_i)
\]
off the fixed extras. This covers every real
edge on one of the sides.

Let $B_i$ contain the retained bags at each
cut, using the bags just before and after it
when it falls between indices. If a name in
the intersection is not in $R_i$, it is in
$B_i$. For two vortex uses this follows from
the interval property. Uses on separate
boundary intervals of the same original
vortex are either connected by their bag
interval through a current cut or already
exposed at an outer end. In the mixed case,
say $x\in P^-_i-R_i$ has a vortex use on
the plus side. Then $x$ is a society vertex.
Its own spoke is on the minus side, since
it cannot cross the crosscut and its tip
is not in the row. Its own bag contains
$x$, so the same interval argument applies.
A spoke of the crosscut itself has its tip
in the row. This accounts also for a vertex
whose support extends over many separators.
In particular the separator has the form
$R_i\cup A_i$ of Section~\ref{mk:sec:bypasses},
where $A_i\subseteq B_i$ has bounded size
$c$ independent of the length of the vortex,
even for an empty ordinary separator.
Only the order of the original retained bags
is used here. A bag need not be connected.

\step{Keeping marks}
Take sufficiently widely spaced levels with
at least $4c+10$ distinct marked sites between
their spare neighborhoods, retaining margins
also at the ends. A token here belongs to the
strict gap unless its actual name is in an
additional separator or among the extras.
Its polygon and nonend corners are between
the selected levels by spacing, and a longer
support in the vortex is accounted for by the
bag rule. In a sequence of $n$ rows, at most
$cn+O(1)$ distinct names are lost in this
way. Hence a constant fraction of the gaps
have a strict mark for all sufficiently large
$n$. Retain the first level and the right
level of every good gap. The mark stays
strict under this thinning.

Between two empty base separators with
sufficiently many intervening marks apply
the small comparison with their two bounded
additional sets and the extras as contacts.
If this does not apply, the interval from
first to last empty separator has bounded
length. A long run of nonempty rows remains.
Apply Corollary~\ref{mk:cor:banddrop}, using
\eqref{mk:eq:local} on the bounded interfaces.
This concludes all cases of the lemma.
\end{proof}

\begin{lemma}[Two common points]\label{mk:lem:twoends}
Suppose there are many incidence disks with
disjoint open interiors and a token in each.
If two distinct incidence vertices $u,v$
are on all their boundaries, a fixed polynomial
number in $a$ suffices for a safe omission.

The same holds if there are simple $u,v$-paths
in $\Lambda$, disjoint except at the ends,
one for each disk, meeting their own disk off
the ends and missing the other closed disks off
the ends.
\end{lemma}
\begin{proof}
In the first case take an arc inside each disk.
For a precise drawing subdivide each interior
incidence edge at a midpoint and join that
midpoint to the two incident polygon centres
with the appropriate occurrences. The open
polygons in the disk are connected through
interior edges by face adjacency. Hence use
a simple path through centres and midpoints
with the first and last approaches at the
two prescribed ends. The refinement still
has bounded complexity in each polygon.

Read the paths in their sphere order. A
disk without its two end points is connected,
meets its own path and misses the others.
Thus its token lies on that path or in an
adjacent sector. We convert a spaced selection
of paths to incidence arcs. Replace each
passage through a polygon centre by a walk
around the polygon between the same corners
or midpoints. Trim to the last visit to $u$
before the first visit to $v$, erase loops,
and suppress remaining midpoints. This
changes order by at most a bounded number
of sectors in the following precise sense.

A closed polygon off the two poles is connected
by approaches through its interior, with
repeated corners allowed. It meets only boundedly
many original paths off the poles. Each such
visit uses one of its boundedly many refined
vertices or a direct edge between the poles.
Consequently the sectors accessible within it
are a bounded consecutive interval. Every
modified portion except for its pole ends
therefore lies within a bounded number of
sectors of the original path. This applies
to a passage beginning or ending at a pole
since the centre is a nonpole position. A
direct untouched incidence edge between poles
is already a desired path. Trimmed paths
stay within these same neighborhoods. Reserving
untouched paths on both sides shows that
sufficiently spaced new paths have disjoint
interiors and the indicated order. With a
further constant spacing there are entire
marked open polygons in the intervening gaps,
by the same bounded-visit argument for the
token polygons. Use Lemma~\ref{mk:lem:layers}.
\end{proof}
\closingpiece{150pt}
\section{Many disjoint occupied disks}\label{mk:sec:occupy}

The next estimate is insensitive to the order of the
vortex. In this section $a=k+b+w+2$, allowing $b$
to count both the public positions and landmarks.
We work on a connected sphere drawing or in a disk
with the exterior convention of
Section~\ref{mk:sec:locations}. A token stands for
an actual eligible site, not merely an incidence.

\begin{proposition}[Many disks with bounded perimeters]\label{mk:prop:occupied}
For positive integers $m,T$, after offering
$(a+m+T)^{O(1)}$ tokens, one can find a safe
omission or $m$ incidence disks of pairwise
disjoint open interiors, each with at least $T$
private tokens. Their perimeters are bounded by
a polynomial in $a$ alone. They can avoid every
landmark in their open interiors. On a sphere
one can first designate an open face toward
infinity. All operations are deterministic and
polynomial-time.
\end{proposition}

\subsection{What can hang from one hub?}

A hub need not be an actual vertex of any
connected component after the drawing devices
are removed. We need an estimate for the
pieces which see just that hub in a separator.
For the next two paragraphs the projection
includes the hub spokes. At a disk count also
the outside centre as a landmark. Its neighbors
are all rim vertices and will all be included
in the separator.

Fix a vortex hub $v$. In the cyclic order about
$v$ read the component of the projection minus
$v$ containing each spoke tip. The components
partition the positions noncrossingly. Removing
a small disk about $v$ leaves a disk, in which
paths in two components cannot reach alternating
positions. Distinguish the first position, all
breaks and marked positions, and a representative
spoke for every component off $v$ containing a
landmark, including any other hub. Every component
has an incident spoke by connectedness. At a
restriction to a disk use just the available sector
with the outside gap distinguished, treating
any rim contacts of the hub separately. Equivalently
include the outside centre spoke to $v$ and
distinguish it. At a marked open polygon we
can mark its ordinary ends as well. Make the
distinguished ordinary ends landmarks. There
is only polynomial growth. Do this for all
hubs. A component ignored at one hub has no
incidence at any other hub, so no later choice
at another hub adds a landmark inside it.

Call a component \emph{principal at $v$} if it
contains a distinguished position or occurs in
two different open intervals between distinguished
positions. Temporarily ignore all other components
in the order. Each ignored component lies in one
gap between successive retained symbols. Indeed
between two occurrences in one distinguished
interval any intervening principal symbol has
another occurrence outside that subinterval,
contrary to nonalternation. The ignored components
of such a gap, with all their cell material, and
the vortex portion of the gap have just the extras
and the two end cuts as possible outside contacts.
There is no other public position, hub or break
there. If there are more than a constant number
of tokens, exclude those on crossing names and
apply~\eqref{mk:eq:local} and
Lemma~\ref{mk:lem:static}(1). Otherwise charge
the tokens of this gap, for counting only, to
the preceding retained ordinary society position.
At a linear end with a formal outside spoke use
the other adjacent position. If necessary the two
extreme positions of the retained order can be
distinguished in advance. This adds bounded load
per position, since there are boundedly many
hubs. No token needs to move twice. The ignored
component meets only this hub, and a recipient
at this hub is in a component containing a landmark
when a different hub is removed. Always keep
a pointer to the original site.

\begin{lemma}\label{mk:lem:principal}
Either a safe omission is found or the number of
principal components with assigned tokens at any
one hub is bounded by a polynomial in $a$.
\end{lemma}
\begin{proof}
It suffices to bound components with no
distinguished position and with occurrences
in a fixed pair of distinguished intervals.
Choose in each such component a simple path
joining two of its occurrences, one in each
interval. The paths extended by their two
spokes meet only at $v$. None uses any other
hub. After puncturing $v$ these paths join
two arcs of the boundary of a disk, so their
orders on the two arcs are opposite. This
is the case of a sector with two ends at $v$
in Lemma~\ref{mk:lem:layers}.

An unused component with its token lies
between the paths bracketing its own path.
Indeed the component off the hub is connected.
Private tokens are in its incident polygons.
A passage in one of these polygons by a
different component would use a root of
the component or an adjacent vertex off $v$,
which is impossible. A charge from an ignored
gap can be at the immediately following
sector, since no other retained spoke occurs
between its recipient and the gap. Its actual
component or home position is on that side,
using no other selected path. Thus constant
spacing supplies gaps marked by actual tokens.
Excessive length gives a safe omission by the
lemma. The number of distinguished intervals
was polynomial beforehand. This proves the
claim.
\end{proof}

For each such principal component choose
one ordinary vertex for a set $S_0$ used only
in counting. A component containing just hubs
and no ordinary vertex needs no choice.
Include the ordinary landmarks, all hubs and
in a disk the outside centre and every red
on the rim. Add one ordinary vertex if the set
would be empty. The size is polynomial in $a$.
After including $S_0$ in a separator, an
off-separator component with only the hub
$v$ as neighbor has no assigned token. It is
an entire component off $v$, so it was either
ignored or represented in $S_0$.

\subsection{Using a tree decomposition}

Let $n$ be the number of offered tokens.
The \emph{scope} of a counting charge is a
single ordinary vertex for an ordinary token
or a reassigned charge, all the ordinary roots
for a group, and the society end of a spoke
for a token at its index. Each scope is a
clique in the projection. Assign it to a bag
containing the whole scope, by the Helly
property for subtrees. Let $a_0$ be a polynomial
in $a$ bounding $|S_0|+w+1$, including any
earlier width increases. Neither $a_0$ nor
$S_0$ depends on the following thresholds.

For a positive integer $R$ collect weight up
the rooted tree and mark a node when the
residual weight in its subtree reaches $R$,
returning zero at a mark. Mark also the root
and close under least common ancestors. There
are at most $2(n/R+1)$ marked nodes, since
new branching nodes are fewer than the original
marks. Each unmarked tree component has residual
weight below $R$ and at most two neighboring
marked nodes. Take $S$ to be $S_0$ and all
marked bags, so
\begin{equation}\label{mk:eq:separatorcount}
 |S|\le 2w(n/R+1)+a_0 .
\end{equation}
A component $K$ of the projection off $S$
has its connected trace in one unmarked tree
component. Every neighbor in the marked bags
also occurs in one of the adjacent marked bags
by trace connectedness. Hence $K$ has at most
$2w+a_0$ neighbors, and has fewer than $R$
tokens with scope meeting it. Any scope
meeting it lies in $K\cup N(K)$, and cannot
meet a second component.

We bound the remaining counts without using $R$.
\begin{enumerate}
\item There are $O(|S|+1)$ charges wholly on
$S$. This follows from the bounded loads
at a fixed vertex or pair, the planar simple
edge count and the planar bipartite count
for the stars of triples on $S$. A split
of a vertex retains the multiplicity bound
at any given scope.
\item At most $O(|S|+1)$ components have
three or more neighbors, by contracting
them and using the simple planar bipartite
bound. There are $O(|S|+1)$ distinct one-
or two-element neighborhoods by suppressing
degree two and ignoring multiplicity.
For a fixed such neighborhood of ordinary
vertices take all its components together
with their incident groups. There is no
society position inside, since it would
have an incident hub spoke. No relocated
token is charged there. Use the bounded
comparison or count at most a constant
number of tokens. The outside centre can
never be a neighbor of a component off $S$.
\item The sole-hub case was dealt with above.
For each pair with at least one hub, suppose
there are many components with assigned
tokens seeing exactly that pair. Through
each of them take a path between the two
neighbors with nonempty internal portion.
It uses the end spokes at any hubs. Off
the ends these paths are disjoint true
ordinary paths after expanding the groups.
Their sectors carry the sites of skipped
components. In fact a projected path through
another component cannot traverse a private
cell incident to this one. Two nonpole roots
of the cell are adjacent, and the chosen
path does not use a direct edge between the
poles. For a charge from a gap at a hub the
recipient is a society vertex in the component.
The ignored component cannot itself contain
the other pole when that pole is an ordinary
neighbor, since both recipient and pole are
connected off the hub in a principal component.
Thus the same adjacent-sector argument as
in Lemma~\ref{mk:lem:principal} applies. Discard
the sector toward infinity and use
Lemma~\ref{mk:lem:layers}. This bounds the
multiplicity with tokens per pair by a polynomial
in $a$ or gives a safe omission.
\end{enumerate}

Consequently for a fixed polynomial $B_0(a)$
the number of charges wholly on $S$ or on
components with fewer than $T_1$ tokens is
at most
\[
     B_0(a)(|S|+1)(T_1+1)
\]
unless an omission is found. Take
$R\ge 16 B_0(a)w(T_1+1)+T_1+1$, then take
$n\ge 8B_0(a)(2w+a_0+1)(T_1+1)$.
By~\eqref{mk:eq:separatorcount} at least $n/2$
charges belong to components with at least
$T_1$ charges, and there are at least
$n/(2R)$ of those components. We can request
any polynomial number of them by a polynomial
increase of $n$. The neighbor bound $2w+a_0$
is independent of $T_1$.

\subsection{Contours of these components}

\begin{lemma}[Outer frontier]\label{mk:lem:frontier}
For each of these components $K_i$ there is a
simple incidence cycle $C_i$ of length at most
$p_0=2(2w+a_0)$ enclosing the open polygons
incident to it. On the sphere first discard
any component incident to the face designated
as exterior. The disks are nested or have
disjoint open interiors. In the nested case
their contours have at most one common vertex,
and the incident open polygons of the outer
component are outside the inner disk.
\end{lemma}
\begin{proof}
Erase all incidences at the red vertices of
$K_i$ and remove these vertices. The incident
open polygons merge into a connected open
face $\Omega_i$ since any two consecutive
vertices of a walk in $K_i$ have a common
polygon. The open faces so obtained are
pairwise disjoint, since the red scope of a
polygon is a clique including the spoke edge
where appropriate. A rim stays in place.
In particular at most one component had to
be discarded at the chosen exterior.

Use the edges with $\Omega_i$ on exactly
one side. They give an even subgraph and
by parity between $\Omega_i$ and the outside
one of its simple cycles encloses $\Omega_i$.
Every red on it belongs to $N(K_i)$, proving
the length bound. Each open edge of $C_i$
has $\Omega_i$ on its inner side. Its entire
boundary lies in $\overline{\Omega_i}$ and
misses each other open face. If $\Omega_i$
is inside another contour, so is its closure
in the closed disk and therefore also the
whole disk of $C_i$. If both open faces lie
outside the other contour, their closures
miss the other's open disk and the interiors
are disjoint. Equality is impossible at the
inner sector of any edge.

For nested disks no edge can be shared, again
by the inner-sector condition. Two common
vertices would give a crosscut of the outer
disk along the inner contour between successive
common vertices. It would separate inner open
edge sectors of the outer contour. These are
all in the same connected open $\Omega_i$
for the outer component, disjoint from that
crosscut. This is impossible. The same connected
face also misses the whole inner disk, since
it misses its boundary and has points outside.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mk:prop:occupied}]
A true token at a vertex of $K_i$ or in a group
incident to it lies in $\Omega_i$, as does a
token at a spoke of $K_i$. Return the reassigned
tokens to their real positions. A recipient
in $K_i$ has its spoke polygon in $\Omega_i$.
At its hub the inside of a simple contour
can change only twice around the rotation.
So at most two gaps per hub have ambiguous
status. All other gap spokes stay on the
side of the recipient. No $C_j$ can pass
through an ordinary vertex of an ignored
component. Indeed $K_j$ has an assigned
token and cannot lie in such a component.
Its ordinary neighbors are outside it as
well, since the only way out is at the hub.
A connected ignored component thus stays
on the indicated side with its incident
polygons. This loses at most a fixed number
of charges per bounding contour, since
each reassigned gap had bounded load.
End bags cost at most a further constant,
and any ordinary contacts at most $p_0$
per contour. These statements also hold
for a layer between two nested contours.

Choose $T_1$ exceeding $T+2p_0$ by a sufficiently
large constant. Every disk has the required
number of tokens, and every intervening
layer in a chain has a token from the outer
component by Lemma~\ref{mk:lem:frontier}.
A polynomially long chain gives a safe
omission by Lemma~\ref{mk:lem:layers} with $s=1$.
Otherwise take a largest depth level in the
inclusion order. Its open disks are disjoint.
Discard the disks with an interior landmark,
at most one per landmark. Requesting sufficiently
many initial components gives $m$ remaining
disks. All increases were polynomial, with
$p_0$ fixed before the requested counts.
\end{proof}
\closingpiece{150pt}
\section{One interval and the tests of a disk}\label{mk:sec:native}

We use two kinds of disk inside the sphere drawing.
In both cases all outside interactions go through
the rim, the fixed extras, and the crossing names
at the two ends of a possible vortex interval.
Every public occurrence of an ordinary vertex in
the disk is on the rim. We call ordinary rim
vertices \emph{ports}, using occurrences before
the identification of names.

\begin{description}[leftmargin=2.6em]
\item[Circular.] The disk contains no vortex. Use
the cyclic order of its ports.
\item[Linear.] There is a fixed point $v$ on the
rim, an incidence vertex. It can be blue, a real
red, or the artificial red hub of one vortex.
Only the last case carries a vortex. The spoke
polygons on the inside at $v$ give one interval
of its society, without any marked break. Use
the order of ports starting at $v$ and skipping
it. In both the tests and the ordinary linkages
$v$ is unavailable. Every offered token has a
path in $\Lambda$ from its polygon centre to
$v$, and these paths are disjoint except at
$v$. They are evidence of location only.
\end{description}

Orient the disk once. All subdisks inherit
the orientation. For the linear case subdisks
will retain $v$ on their rim and use the same
cut of the order. The outside can have arbitrary
edges and can rejoin duplicated names. In
testing a disk on its own ordinary boundary
copies are distinct.

\begin{lemma}[At most one vortex interval]\label{mk:lem:onehub}
To prove Proposition~\ref{mk:prop:surface} it suffices
to obtain a safe omission for either kind of disk
with a sufficiently large polynomial number of
tokens in $k+b+w+2$, where $2b$ is its perimeter.
\end{lemma}
\begin{proof}
Use Proposition~\ref{mk:prop:occupied} on the sphere.
If too many disks contain two given hubs, they
lie on their boundaries. Use
Lemma~\ref{mk:lem:twoends}. Thus after polynomial
loss we can use a disk $D_1$ with at most one
hub and with as many private tokens as required.
All old public positions and marked breaks are
excluded from its open interior. An old public
vortex use not homed there is in its end bags.
In particular the only possible vortex occurs
in one interval at one hub on the rim. If there
is none we have the circular case.

Otherwise apply Proposition~\ref{mk:prop:occupied}
within $D_1$, with its rim marked. A disk
avoiding the hub again suffices for the circular
case. We may therefore take many disks touching
the same hub $v$. If any second point has high
multiplicity, use Lemma~\ref{mk:lem:twoends}.
Otherwise each of these disks meets only
polynomially many others off $v$. Indeed
intersections are on their contours, so the
perimeter times the multiplicity bound
suffices. Keep many pairwise disjoint off $v$.
Choose a private token in each and use its
triangulated closed disk for a path to $v$.
This gives the linear case in $D_1$. All paths
are disjoint off the hub. The count needed
inside $D_1$ can be prescribed first, since
its perimeter and width bounds in the first
application are independent of that count.
\end{proof}

\subsection{The native graph}

The following test uses actual material, with
a precise restriction at an open interval.
For a disk $J$ bounded by a contour of $\base$
retain the ordinary vertices and polygons on
its inside, with all groups at these polygons.
Drop the fixed extras and the real pole if
present, including their incident edges in
the groups. At a removed root keep the rest
of the group. A rooted clique model still
supplies the clique on the remaining roots.
Keep the \emph{ordinary role} of every remaining
society vertex, independently of its other uses.

For the vortex role take only vertices whose
whole original interval of bags is in the
selected sector. Include private groups homed
there and the actual assigned edges on these
retained roles. Thus an edge using a crossing
name in its vortex role is omitted even when
its ordinary role is kept. Test confinement
before clipping any of the earlier intervals.
In particular all previously shared end names
are omitted in their nonbase roles. A society
vertex used in the vortex is at its own position
in the selected sector. This gives the
\emph{native graph} of $J$. In a region of the
disk with no hub use just the ordinary rule.

We record two consequences for later use.
\begin{enumerate}
\item A subdisk of the same kind at the same
cut gives a subgraph of the parent's native
graph with the natural assignment of copies.
A base vertex strictly outside the subdisk
cannot be required through a confined vortex
role inside, since its own position would be
inside. A base-only exterior path using no
other rim vertex of the subdisk can therefore
coexist with its native graph, with only the
intended contact shared. This assertion is
about the drawing with distinct occurrences.
At an ordinary position duplicated by an earlier
slit the society role, if any, is assigned to
the occurrence with the actual spoke.
\item In a price comparison one can buy the
crossing names at both ends of the interval,
the extras and any real pole, in addition to
the stated ordinary boundary purchases. Then
the restored inside on its remaining vertices
is a subgraph of this native graph, up to
gluing on its ordinary contacts. Conversely
a native supply strictly inside uses only
ordinary positions there or confined vortex
roles. A society vertex of the supply used
by a vortex outside is one of the crossing
names bought in this comparison. A model in
the remaining exterior avoids that vertex.
It can still be present for the supply in the
old survivor.
\end{enumerate}
These are rules for different graphs in a
comparison. In an actual change of payments
every true edge is tested, the old pole mask
is fixed, and crossing names keep their
identities.

\subsection{A finite list of positive tests}

Choose $u$ bounding both record orders and
numbers of contacts in Corollary~\ref{mk:cor:record}
for $\cF$, for both shapes of collar. Increase
it to bound every connected component order
in $\cF$. Let $\Pi(J)$ consist of the records
on at most $u$ vertices realized as rooted
minors of the native graph of $J$ with a
free plain collar. The designated roots are
on the new outer side of this collar in
the prescribed order. Its inner side can use
any subset of the nonpole ports. The collar
is an annulus in the circular case and a
rectangle with two ordered sides in the
linear case. Allow empty sets of roots. The
graph and the collar are taken before any
payments. No orientation reversal is inferred.
Use all ordered records of the bounded orders
as the fixed universe.

\begin{lemma}[Passing a record to a larger disk]\label{mk:lem:positive}
There is a constant $d_*$ bounding the number
of old ports needed by each positive test and
the size of its required collar. The lists
can be computed in polynomial time. Suppose
a subdisk of the same kind has disjoint
ordinary paths to distinct parent ports from
any at most $d_*$ of its nonpole ports, using
only exterior polygons and with no other
visit to its own contour or to the pole.
Then its list is contained in the parent's.
It suffices to have this linkage for the
ports of each required bounded presentation.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{mk:thm:collar} to each fixed
rooted question, keeping the new root positions
as distinguished positions on the other side.
Take the maximum constant. Enumerate the
old positions and the bounded collar drawings,
and use the rooted minor test of
Section~\ref{mk:sec:interfaces}. A finite set of
combinatorial drawings suffices, since only
their graph, attachments, and the two orders
are used.

For containment use the given paths, stopping
at first visits to the parent rim. Disjoint
arcs give the same cyclic order, or the same
linear order in the disk slit at $v$. At
common positions use short parallel approaches
to read the orders. The paths in the projection
use actual rooted clique models of the outside
groups and can be joined to the inner graph
by the first consequence above. Attach the
same plain collar at the parent ports and
contract the added continuations to obtain
the old presentation as a minor, with the new
roots unchanged. A common port may use a
trivial continuation.
\end{proof}
\closingpiece{150pt}
\section{Clean linkage and short repairs}\label{mk:sec:repairs}

We work within a disk. Its exterior face is fixed.
For a contour $C$ write $R(C)$ for its red positions.
Use all ordinary positions in this section and treat a
red pole as an available drawing vertex with its incident
edges for the dual computation. An actual path will
always avoid such a pole.

\begin{lemma}[Incidence cut]\label{mk:lem:dual}
Open the inside of an incidence contour $C$ as
one face $f$. In the region from the rim to $f$
give each other bounded face connections between
every two of its red positions. For a set $Y$ of
red vertices the following are equivalent.
\begin{enumerate}
\item There is no path from a rim red to a red of
$C$ after deleting $Y$.
\item The incidence edges at $Y$ contain a simple
cycle enclosing $f$.
\end{enumerate}
More generally for the forward implication it
suffices to have connections between any two
remaining red positions of each intervening
face after the deletions.
\end{lemma}
\begin{proof}
A path avoiding $Y$ can be drawn through the
intervening open faces and around each of its red
positions. It cannot cross a cycle made of the
specified incidence edges. Conversely, if the
exterior face and $f$ are joined in the edge
dual avoiding those edges, successive crossed
red positions are joined through the intervening
faces. This gives a path, including the possibility
of one vertex. Otherwise the edge frontier of
the dual component of $f$ is an even subgraph of
the specified edges. Decompose into simple cycles.
The crossing parity to the exterior is odd, so
one encloses $f$. We will use this argument also
with an inside and an outside interchanged, or
with some reds unavailable from the start by
including them in $Y$.
\end{proof}

An exterior path from a contact of $C$ to a port
is \emph{clean} if it makes no further visit to
$C$. Stop at the first port. In particular at a
common position use the trivial path. Choose an
even constant $D\ge 2d_*+2$. Assume that $C$ and
every contour enclosing it have length strictly
greater than $2D$. An \emph{excursion} has two
distinct ends on $C$, is otherwise outside its
closed disk and uses no edge of $C$. It lies
within the ambient disk. It can replace one arc
of $C$ to give an enlargement. The replaced arc
and the excursion bound the lens added to the
old disk. Use a move when the excursion has length
at most $D$ and is strictly shorter than this arc.

\begin{lemma}[Disjoint access after repairs]\label{mk:lem:clean}
In the linear case assume that the pole $v$ lies on $C$
and is not a requested start. When no move is possible,
any set of at most $d_*$ ordinary red contacts has
disjoint clean exterior paths to distinct ports.
In the linear case these paths avoid $v$.
\end{lemma}
\begin{proof}
If $s\le d_*$ starts $S$ cannot be linked, erase
$R(C)-S$ and find by Menger a separator $Y$
of size less than $s$ from the ports. A full
linkage from $S$ automatically avoids visits to
any other start. By Lemma~\ref{mk:lem:dual} the
incidences at $Y\cup (R(C)-S)$ give an enclosing
cycle $Z$ with
\[
 |R(Z)|<|R(C)|,\qquad
 |R(Z)\setminus R(C)|\le |Y|<d_*.
\]
It meets $C$ at least twice by the lower bound
on enclosing lengths. Split $Z$ at all its
visits to $C$. Apart from common edges these
are excursions. Replacing each by the arc it
would remove preserves winding parity about a
point inside $C$. The resulting closed walk
on $C$ has odd winding and length at least
$|C|$. Hence at least one excursion is shorter
than its arc. It has fewer than $d_*$ internal
red vertices, so length at most $D$. This
contradicts termination. In the linear case
the pole is either blue or an unused red
of $C$. No actual path uses a hub spoke.
\end{proof}

\subsection{Choosing the excursions}

Among possible moves choose an excursion of
minimum length, breaking ties by minimum sum
of distinct powers of two assigned once to the
edges. This is polynomial in bit complexity and
makes shortest paths unique with given ends.
We call them geodesics. Length always means
unperturbed length unless a tie is being decided.
Use the length of the excursion itself for this
choice, without subtracting the removed length.
All moves can be enumerated since $D$ is fixed.

\begin{lemma}[A shortest exterior excursion]\label{mk:lem:geodesic}
A chosen excursion $P$ is a geodesic in the
closed exterior of the current contour.
\end{lemma}
\begin{proof}
Suppose a simple path $T$ there were better.
The closed walk of $P$ and the reverse of $T$
has length at most $2D$. It has even winding
about the open disk. Otherwise a simple
constituent encloses that disk, against the
assumption. If $T$ itself is an excursion, it
therefore replaces the same arc as $P$ and
would have been preferred.

If $T$ makes other visits to the contour, split
at all visits. Every excursion piece has length
strictly smaller than $|P|$ and hence cannot
be shorter than its own replaced arc. Substitute
these arcs and retain common edges. This
does not increase length and preserves winding
parity about the old interior. The resulting
walk along the contour, closed by the arc
retained in the move with $P$, has odd winding.
It is shorter than the old contour since
$|T|\le |P|$ is smaller than the replaced arc.
This is impossible. The argument covers also
a single common edge.
\end{proof}

\subsection{Two histories}

The trace of a history consists of the starting
contour and all added paths. A start of length
at most $p$ has a trace of at most $(D+1)p$
edges since every move decreases length. We
need control even on the arcs subsequently
removed.

\begin{lemma}[Laminar histories]\label{mk:lem:history}
Let two initial disks have disjoint open
interiors. Suppose the entire trace of each
misses the open initial disk of the other.
Any pair of prefixes gives disks nested or
with disjoint open interiors. The two final
disks cannot each contain the other's initial
disk.
\end{lemma}
\begin{proof}
First consider a disk $B$ enlarged to $B'$
by an excursion $Q$. In the complement of
the open $B$, the relative boundary of the
closed added lens is contained in $Q$.
A simple path there with both ends outside
the open $B'$ misses the open $B'$ if its
intersection with $Q$ is connected or empty.
Indeed an entry into the lens and exit would
require two separated visits to $Q$. With
both ends in the lens the same condition
keeps the path in the lens, including when
it follows part of the replaced arc.

Write the two histories as $A_0,\ldots,A_l$
and $B_0,\ldots,B_m$. If the initial contour
of $A_0$ misses the open $B_m$, the whole
trace of $A$ misses the open $B_m$. To prove
this, as long as the open interiors of $A_i$
and $B_m$ are disjoint take the next path
$P$ of $A$. Its ends miss the open $B_m$.
It misses the open $B_0$ by assumption.
Inductively compare it to the next path
$Q$ enlarging $B_j$, assuming $P$ misses
the open $B_j$. Both paths are geodesics
in the common graph omitting the two open
disks $A_i,B_j$, since $Q$ lies in $B_m$
and avoids the open $A_i$. Their intersection
is connected if nonempty by uniqueness on
subpaths. Thus $P$ misses the open $B_{j+1}$
by the lens observation. This proves the
claim for $P$. A contour missing the connected
open $B_m$ either contains it or has disjoint
open inside. After containment all further
excursions miss it automatically. This proves
the trace assertion.

If $B_m$ misses the open $A_0$ then the initial
contour of $A_0$ misses the open $B_m$, so
the trace assertion proves the desired order.
Likewise with the histories exchanged. It
remains to rule out mutual containment of
the starting disks, since every contour misses
the other's open start.

Consider the first swallowing move in each
history. Denote the pre-move disks by $A,B$,
the post-move disks by $A',B'$, and the
excursions and lenses by $P,Q$ and $L_P,L_Q$
respectively. Before the moves $A,B$ have
disjoint interiors by the previous argument
applied to the prefixes, since neither contains
the other's start. Moreover $A'$ contains $B$
and its trace misses the open $B$. Indeed
$B$ misses the open $A_0$ and $A'$ contains
$B_0$. Similarly $B'$ contains $A$ and its
trace misses the open $A$. Thus $P,Q$ are
geodesics in the common exterior of $A,B$.
Their intersection is connected if nonempty.

By closure from the interior, $B\subseteq L_P$.
The ends of $Q$ are in $L_P$ and $Q$ misses
the open $A$. The second form of the lens
observation gives $Q\subseteq L_P$. Likewise
$P\subseteq L_Q$. The boundary of $B'$ lies
in $A'$, so $B'\subseteq A'$, and the reverse
holds as well. Each edge of the common new
boundary belongs to $P$ or $Q$, for an edge
retained on both $A,B$ would have had both
interiors on the same side. The boundary has
length at most $2D$, a contradiction. The
proof holds for every pair of prefixes.
\end{proof}

\begin{lemma}[Stopped contours]\label{mk:lem:stop}
Let a family of starting disks with disjoint
open interiors have a token in each, and let
their histories satisfy Lemma~\ref{mk:lem:history}
in pairs. A polynomially long chain of final
disks in $a=k+b+w+2$ gives a safe omission.
\end{lemma}
\begin{proof}
Write $D_1,\ldots,D_t$ for a chain from the
inside out and $E_i$ for the corresponding
initial disks. There are no equal final
disks. For $i>1$ stop the history at the first
disk $J_i$ containing $E_1$. Let $H_i$ be the
disk before that move and $P_i$ its added
path. Put $J_1=D_1$. For $j<i$ the disk
$D_j$ cannot contain $E_i$ by exclusion of
mutual containment. Thus $H_i$ cannot be
inside $D_j$ and cannot contain it either
since it still excludes $E_1$. By laminarity
they have disjoint open interiors. Both
$J_i,D_j$ contain $E_1$, so $D_j\subseteq J_i$.
In particular the layer at $J_i$ contains
the token of $E_i$.

For $j<i<l$ a common point of the boundaries
of $J_j,J_l$ is on that of $J_i$ by nesting.
If it is off $P_i$, the open inside of $J_i$
near it is in the open $H_i$. But the open
$J_j$ approaches it from inside $J_i$ and
misses the open $H_i$. This is impossible.
Consequently the common vertices lie on
$P_i$ and number at most $D+1$. Use
Lemma~\ref{mk:lem:layers} with this fixed bound.
\end{proof}

\begin{proposition}[Clean disks]\label{mk:prop:clean}
In either setting of Section~\ref{mk:sec:native}
fix a constant $Q_*$ and two requested counts
$m,T$. Given $(k+b+w+m+T+2)^{O(1)}$ tokens,
one obtains a safe omission or $m$ disks with
pairwise disjoint open interiors, each with
at least $T$ private tokens and with perimeter
at most $p=(k+b+w+2)^{O(1)}$. Each satisfies
the linkage hypothesis of Lemma~\ref{mk:lem:positive}
and has $Q_*$ disjoint ordinary paths from its
contour to distinct ports. In the linear case
every new contour contains $v$, the paths
avoid $v$ and the retained token approaches
to $v$ stay in their new disks.
\end{proposition}
\begin{proof}
Start with Proposition~\ref{mk:prop:occupied}
and its uniform bound $p$. Request at least
$T+3p+C$ tokens per disk for a sufficiently
large fixed $C$. If any enclosing cycle of
a starting disk has length at most
$\max(2D,2(Q_*+1))$, use its entire inside
with the red contacts and bounded true
additional cuts. Every old public position
is a boundary contact or in the old end
bags. By~\eqref{mk:eq:local} the private cost
is bounded. Choose $C$ to exceed the
constant list and possible contact losses.
Such cycles can be enumerated.

Otherwise perform the moves above up to
termination for each disk. Put a directed
conflict when a trace enters the open
initial disk of another. There are at most
$(D+1)p$ outgoing conflicts per disk,
because an entry entails an open edge
portion inside and every open edge of the
incidence map is in at most one initial
open disk. Every induced conflict graph
has average degree at most $2(D+1)p$
after ignoring directions. Greedily retain
at least a $1/(2(D+1)p+1)$ fraction
without conflicts. Use Lemmas~\ref{mk:lem:history}
and~\ref{mk:lem:stop}, or take a largest depth
level to obtain the required count. The
starting number needed is polynomial.

In the linear case any enclosing contour
of length at most $p$ must contain $v$,
since $v$ is on the rim and paths from
the token centres to it are disjoint
except there. At most $p$ such approaches
hit the contour before reaching $v$.
Indeed a path in $\Lambda$ cannot cross
an open incidence edge without visiting
a contour vertex. The remaining approaches
stay inside. Losses at contacts and end
bags are covered by the margin. All new
contours have the clean linkage conclusion
by Lemma~\ref{mk:lem:clean}. If the $Q_*$
ordinary arms were missing, add the red
pole, if any, to a separator of order below
$Q_*$ in the punctured projection. Open
the inside of the contour and apply
Lemma~\ref{mk:lem:dual}. The resulting short
enclosure was excluded. This gives the
ordinary arms after truncating to the
portion between the contour and the rim.
\end{proof}
\closingpiece{150pt}
\section{Distance from a rim and a single new cut}\label{mk:sec:levels}

Put $a=k+b+w+2$. Fix a large constant $R$.
Use distance in $\Lambda$, deleting $v$ first in
the linear case. In that case delete $v$ also from
sets when measuring the distance between them.
A closed disk is represented for distance by all
its vertices in the refinement, including its
boundary and the centres of its polygons.

\begin{lemma}[Separated disks or a common end]\label{mk:lem:far}
From $(a+m+l)^{O(1)}$ disks of
Proposition~\ref{mk:prop:clean} one can obtain one
of the following.
\begin{enumerate}
\item A safe omission.
\item $m$ closed disks of mutual distances
greater than $R$, at distance greater than $R$
from the rim.
\item In the circular case, $l$ paths in
$\Lambda$ from distinct offered token centres
to one incidence vertex $v$, disjoint except
at $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
Multiplicity at a vertex exceeding one is
boundary multiplicity. In the linear case
large multiplicity there gives two common
points, using also $v$, and
Lemma~\ref{mk:lem:twoends} applies. In the
circular case use the same lemma if many
share a second point. Otherwise, among disks
at one high-multiplicity point, greedily
retain $l$ disjoint off that point by the
perimeter times the second multiplicity
bound. Join a token centre to the point
in each triangulated disk. This gives item 3.

Hence after a polynomial loss all closed disks
can be taken vertex-disjoint off any deleted
pole. If greedy selection does not give item 2,
many disks are close to the rim or to one of
fewer than $m$ selected disks. A shortest
path to a closed disk stops on its contour.
By the rim and perimeter bounds one vertex
$z$ of the rim or a selected contour has many
unselected disks within distance $R$. Join
$z$ to each at first hit. Discard a possible
zero-length path. A path meets at most $R+1$
other disks. As in Proposition~\ref{mk:prop:clean}
thin by the directed conflicts so each path
misses the other retained disks.

Use the bounded-size sunflower procedure of
Lemma~\ref{mk:lem:bypass} on the vertex sets of
these paths. Their common core contains $z$.
Discard paths with disk end in the core, at
most $R+1$. From each disk end stop at the
first core point, taking a largest group
with the same point $u$. The resulting
paths are disjoint except at $u$. If there
are more than six, $u$ is an incidence vertex,
since each auxiliary centre has degree at
most six. In the circular case join each
disk end to its token centre in its disk.
In the linear case join it there to $v$.
This gives the paths of Lemma~\ref{mk:lem:twoends}
for the two distinct ends $u,v$. The losses
are fixed powers since $R$ is fixed.
\end{proof}

\subsection{Actual rows from distance levels}

A \emph{circle} in the circular case is a
simple cycle in the projection. In the
linear case it contains the pole, and its
\emph{row} is the ordinary path left when the
pole is removed. For a blue pole temporarily
draw a spoke along each incidence from that
point to an ordinary red. Only the two end
approaches of a row may use such spokes.
At an auxiliary red hub use its drawn spokes.
These end approaches serve for separation.
We do not use them to join ordinary vertices.
At a real red pole the two edges lead to
that vertex, again omitted in the row.
In the circular case the row is the whole
circle.

\begin{lemma}[Levels]\label{mk:lem:levels}
Let $J$ be a closed incidence disk at distance
greater than $R$ from the rim, with the deletion
convention above, and containing $v$ in the
linear case. At integer levels from $10$ to
$R-10$ spaced by at least $50$ we can construct
nested circles enclosing $J$, disjoint off
the pole. The nonpole ends and polygon corners
of edges used for each circle are within a
constant additive distance of its level,
measured from $J$. In the circular case one
can start at one incidence vertex instead of
a disk. The statement holds also for a variable
number of levels with corresponding $R$.
\end{lemma}
\begin{proof}
Draw the projected edges and triangles in
their polygons and include the incidence
rim. Besides the central triangles the
bounded faces are the regions about blue
points, with the appropriate sectors at
the rim. This can be seen within each polygon
by drawing a side near each consecutive pair
of ordinary corners in a triple, a single
separating edge in a quadrangle, and leaving
a singleton polygon with its blue corner.
The two sides at a repeated blue are separate
occurrences. At a blue pole the temporary
spokes split the region into its wedges, one
per incident polygon corner. The extreme
spokes can follow the two rim edges.

Give a central triangle the distance label
of its polygon centre and a blue region that
of its blue vertex. Give a wedge the label
of the centre in its corresponding polygon.
Use infinity for unreachable positions.
Every label differs by at most two from the
distance of any nonpole red on that face,
using the incidence edges or the centre spokes.
The same bound applies at the sectors along
the rim. Faces there are far, since each
rim edge has a nonpole endpoint, using its
blue endpoint also when the pole is red.

At level $j$ use the faces of label at most
$j$, excluding the outside. Take the component
by edge adjacency around the starting disk
or point. All sectors at the starting set
off the possible pole are near, including
the wedges along its two approaches. In
particular this component contains its open
inside, allowing passage across edges with
near faces on both sides. For a single vertex
start with its incident sectors. The frontier
with exactly one incident face in the component
is even. A frontier edge has nonpole ends
of distance between $j-2$ and $j+3$, by the
two incident labels. No rim edge occurs.
Every nonpole corner of its polygon has
distance within five of $j$ by the refinement
spokes. This covers the closing approaches
as well.

Take a simple cycle of this frontier enclosing
an inside reference point by parity. It encloses
the connected near component. It misses the
starting set off the pole, and in the linear
case must pass through the pole since that is
a rim point in the closure of the starting
disk. At a later chosen level the previous
component persists and its closure includes
its old frontier. The new circle therefore
encloses the old one, and they are disjoint
off the pole by the distance bounds. All
choices can be made by searches in the maps.
\end{proof}

We will also want a simple incidence contour
between spaced circles. Use a middle row and
erase the incidences at its ordinary vertices,
omitting the pole. The incident open polygons
merge into a connected open face by the
consecutive projected edges. The closing
approaches lie in its closure, for a blue
pole by the incidences at the two ends.
The entire circle is therefore in this
closure. Take an enclosing simple incidence
cycle as in Lemma~\ref{mk:lem:frontier}. Its
nonpole vertices are near the middle level
by the distances to corners of the row
polygons. The cycle encloses that circle
and is enclosed by a sufficiently spaced
outer circle. Indeed the merged open face
cannot pass through the latter, nor through
the pole, and is on its inside. This gives
a contour including whole polygons, allowing
the opening of its interior as a target face.

\subsection{Exposing a common point}

\begin{lemma}[One slit]\label{mk:lem:slit}
In the circular case a family in item 3 of
Lemma~\ref{mk:lem:far} gives a linear instance
with the prescribed point $v$ on its rim,
losing only $O(a)$ tokens of the family.
The new perimeter and bag bound are $O(a)$.
An omission there lifts to the old disk.
\end{lemma}
\begin{proof}
We first obtain a disk about $v$ with incidence
rim of length $O(a)$ and an incidence path of
length $O(a)$ from $v$ to that rim. If the
old rim is close use the whole disk and a
shortest path to it, possibly trivial. Otherwise
apply Lemma~\ref{mk:lem:levels} at $v$ with
$O(w+1)$ levels. This is possible since each
passage through an auxiliary centre can be
replaced by at most three incidence edges.
All these circles strictly enclose $v$ and
their vertices have incidence distance
$O(w+1)$ from $v$.

Select two circles with $w+1$ intermediate
circles and $w+1$ spare circles on either side.
There cannot be $w+1$ disjoint projection
paths between them. Otherwise the unions
of one intermediate circle with one path
are connected and pairwise intersect. Their
bag traces have a common bag, which must
meet all the circles or all the paths, a
contradiction. Use Menger to obtain a separator
$S$ of order at most $w$ allowing terminal
deletions. Choose an intact spare circle $A$
on the inside and $B$ on the outside. They
are in different components off $S$ since
any path between them crosses both selected
circles.

Use the component of $A$ off $S$. It misses
the rim, since a route to it must meet $B$.
Merging the open polygons at its vertices
as above gives an enclosing incidence contour
with reds in $S$ and length at most $2w$.
Its closed inside contains $A$, hence $v$.
It lies within $B$, since a merged polygon
reaching a vertex of $B$ would put that
vertex in the component of $A$. A short
incidence path from $v$ to a vertex of
$B$ therefore reaches the new contour.
Stop at its first hit.

Cut open along the selected path. Use two
copies of its internal vertices and old rim
endpoint, with one sector at the tip $v$.
If $v$ is already on the rim no cutting is
needed. This gives a simple rim with length
increased by twice the path length. There is
no split polygon. Attach each corner in
its proper sector. All copies of a red are
one old name, and replacing a split position
by both copies in the decomposition at most
doubles its bag bound. Discard token approaches
meeting the chosen contour or slit off $v$.
Each loss uses a distinct incidence vertex,
including any hit on the interior of an
incidence edge via an endpoint. Also discard
tokens whose actual vertex is a new contact,
at most $O(a)$ further tokens. The remaining
paths stay in the new disk and give the
required linear data. All exposed names
are public, so lifting uses only the stated
agreement of names in the exterior.
\end{proof}
\closingpiece{150pt}
\section{Routing through a fixed number of rows}\label{mk:sec:rails}

We give the grid argument used twice in a block.
The first use installs a prescribed bounded free
collar on a smaller native graph. The second
transmits its output or a matching to selected
contacts in the graph after payments. Work in
the plane projection. A strip between nested
rows is an annulus or, at a fixed pole, the
rectangle obtained by cutting off a small
neighborhood of the pole. In the latter case
the two side boundaries have no passage to
each other around the pole. An arm from inside
to outside must meet each intervening row at
an ordinary vertex. We use no path along the
vortex.

\begin{lemma}[Grid with access on both sides]\label{mk:lem:railgrid}
Fix a requested width $r$ and a crossing order
$p\ge\max\{3,r\}$. In a sufficiently long strip of disjoint
transverse rows with $p$ disjoint crossings between the ends
there is a rectangular or cylindrical grid minor of any
prescribed fixed height with $p$ columns. They have disjoint
approaches to the inner side and disjoint approaches to the
outer side, meeting the grid only in its first and last row
respectively. We may reserve any fixed number of initial and
final spare rows outside the grid. If the original crossings
have disjoint continuations to a farther row on either side,
we may use those farther rows as the ends of the strip.
No pairing of the two sets of ends is prescribed.
\end{lemma}

\begin{proof}
Trim each crossing to its first hit of the finishing boundary
and its last preceding hit of the starting boundary. Take the
two resulting sets of $p$ ends. Inside the strip retain just
these paths and the internal row graphs. We may extend their
ends slightly in empty collars for the drawing. The closing
stubs at a slit are unavailable to the linkage.

Keep every row edge. For each other edge in turn, delete it
if vertex-capacitated flow still gives $p$ disjoint paths
between the two sets, allowing any pairing. Fix a full
linkage in the remaining graph.

Let $f$ be an edge of one of these paths, outside the row edges.
Removing $f$ now leaves a separator of at most $p-1$ vertices
between the two sets of ends. Indeed, the test for $f$ failed
even in a supergraph. This separator meets each of the other
$p-1$ paths and so misses both pieces of the broken path.

Suppose the path visits row $j$ before a return to row $i<j$.
Use the edge leaving row $j$ toward that later visit. Every row
from $i$ through $j$ meets both portions of the broken path,
since each row separates the ends of the strip. Its connected
row edges remain available. Each such row must therefore meet the
separator. The rows are disjoint, whence $j-i+1\le p-1$.

Select the desired number of transverse grid rows at index gaps
of at least $\max(1,p-1)$, leaving the same gap to the last
reserved row on either side. Along each of the $p$ paths the
ranges from first to last visit to each selected row are
disjoint and ordered, including relative to the reserved
margins. Contract each such range, keeping the intervening
path segments.

Each chosen row supplies an arc between each
two successive rails in their sector, with
interior on no rail. For clarity, restrict
to the strip where the disjoint rails go
from one end row to the other. In a rectangle
a transverse row goes from one extreme side
to the other, so between consecutive rails it
must make such a passage. In an annulus cut
between the end rows and lift to the infinite
strip. A lift of the transverse simple circle
and its translates traverse the successive
sectors, since the circle winds once. The
same passage argument applies. Use one such
arc per sector. They have disjoint interiors,
use just their selected row, and meet the
contracted ranges at their ends. This gives
the asserted grid minor. End approaches stop
on first hits of the first grid row, or in
reverse on the last one. The spacing estimate ensures that
these hits belong to the respective rail ranges and that
every approach traverses the reserved rows on its side.

\end{proof}

\paragraph{Attaching prescribed tips.}
A tip is a designated end of a lead. A stub continues it
toward the grid but stops short of the grid. To attach $r$
tips, choose $r$ of the available approaches in the reverse
direction. Both families must cross a common strip. Leave
$r+2$ spare rows in the overlap.

In a strip choose $r$ disjoint transverse rows strictly between
two reserved rows. Suppose $r$ disjoint paths from the first side
go beyond all the transverse rows towards the second side, and
$r$ disjoint paths from the second side do the reverse. We require
disjointness within each family. The two families can intersect.
Stop each path at its first visit to the opposite reserved row.
Use only these portions and the $r$ intervening rows. A cut of
fewer than $r$ vertices misses one path of each family and an entire
intervening row. Both paths meet that connected row. Hence the cut
does not separate the two sets of starting points. By Menger there
are $r$ disjoint paths between the two sets, including all their
ends. For $r=0$ there is nothing to join.

In the second use let the first set of starting points be the tips
on $C_0$, obtained by first visits of the outgoing leads from the
first grid. Retain all prefixes up to those visits, keeping the rest
of the outgoing paths as stubs. Those stubs can revisit $C_0$.
They miss all the frozen prefixes except at their own tips, by
simplicity and the original disjointness. Take both reserved rows
strictly beyond $C_0$, within the reach of the stubs and short of
the second grid. Approaches from that grid stop at the nearer
reserved row to $C_0$. They therefore miss all the prefixes.
The intervening rows do too. The union used for Menger thus meets
the frozen part only at the tips. No new link visits another tip,
since every tip is a distinct endpoint in a full linkage.

After concatenation, read the order at the outgoing boundary of
the first grid and the incoming boundary of the second. The paths
are disjoint and miss both realized interiors. This gives the linear
order in the slit strip and the cyclic order in the annulus, where
a spare column allows a cyclic shift. This argument never assumes
a last exit from $C_0$ at the same point as the first visit. The
other use, joining prescribed outer contacts to a grid, uses the
clean paths up to the first hits of the reserved row toward the
grid. All remaining visits to the outer contour are excluded by
cleanliness and by the location of the reserved rows.

\paragraph{Routing within the grid.}
In a rectangle an ordered subset of columns
can be moved to any other placement in the
same order. Slide them to the first available
columns one at a time and reverse the
corresponding slides for the new positions.
A move to a vacant adjacent column uses one
fresh row with the other columns continuing
straight. In a cylinder leave at least one
vacant column. In addition to the same slides
one can change the cyclic alignment. For
instance put the occupied positions together
and move the last one forward through the
vacancies to the position just before the
first, then slide the block back. This
permits any cyclic shift. All lengths needed
are bounded because the number of rails
is bounded. A noncrossing matching of
boundedly many ordered ends fits on the
outer side alone by successively joining
adjacent matched pairs on fresh rows and
continuing the other columns.

Finally any prescribed finite plane collar
between the two ordered sets fits as a minor
of a sufficiently large grid of the appropriate
kind. Draw small disjoint disks about its
vertices and disjoint narrow strips for its
edges off those disks, keeping separate ends
at the two boundaries. In an annulus use
a cylindrical coordinate with a seam, making
the drawing periodic there. Refine a square
mesh sufficiently to connect the designated
pieces along each strip and to join the
ports in each vertex disk. This gives the
minor with distinct incoming and outgoing
ends. A finer rectangle or cylinder of greater
width and height contains the required grid
by contractions, keeping orders. Add the
column slides first and last. There are
finitely many prescribed drawings here.
Choose width first, then the crossing order,
then the height allowing slides on the $p$
columns, then the strip length.
All these are constants.

These arguments apply to the actual graph
on any intact strip. Use the rooted clique
models in all its polygons simultaneously.
Connections in the projection that share a
vertex can use the same root branch for the
corresponding grid vertex. For a linkage of
distinct ends each polygon has only three
ordinary corners, so a used passage can be
implemented with no visit to any unused
corner. At an interface between a native
graph and a grid use only the exterior polygons
in the grid. At a chosen projected row the
construction is made in the projection
through all the intervening circles at once,
then implemented by the same root models.
This avoids any requirement of two independent
realizations inside one cell.
\closingpiece{150pt}
\section{The guarded statement and the induction}\label{mk:sec:guards}

Fix $u,d_*$ from Section~\ref{mk:sec:native}. Set
\[
       d=4u+4,\qquad D_0=2d+2 .
\]
Take $q$ larger than $2D_0+10$ and large enough
for the second use of Section~\ref{mk:sec:rails}
with at most $4u$ specified tips. Use $Q=q+3$.
Take the original arm count $Q_*$ at least $Q$,
$2D+10$ and large enough for the first use of
Section~\ref{mk:sec:rails}, including all the bounded
collars in Lemma~\ref{mk:lem:positive}. Choose all
numbers of spare rows and grid heights as in
that section. Finally take $R$ greater than
four times the largest level used below with
a further fixed margin of $100$. These choices
are independent of the number of sites per
group or per strip.

\subsection{The block data}

In a disk $D'$ of either kind, a \emph{block}
has one candidate at a private token and
the following geometry. Use the word row
also for its circle with the indicated
closing approaches when referring to an
inside.
\begin{enumerate}
\item The candidate is inside a connected
inner row $C_-$, with $Q$ disjoint ordinary
arms from that row to distinct ports, all
off the pole. These are in the original
unpaid projection. No linkage is needed
from the candidate itself. There are at
least $q+2$ spare nested rows up to a
further row $C_0$.
\item Realize each test of $\Pi(D')$ separately
using the native graph of an inner disk and the ordinary
projection inside $C_0$. The candidate may
be used. Disjoint paths start in order on
a common transverse inner boundary, meeting it and
the fixed realization only at their starts.
Their first hits of $C_0$ end the
ordered leads. Continue the stubs through
$u+2$ spare rows. With no outputs stay
strictly inside a spare guard.
\item Beyond these rows there is an incidence
contour $T$ enclosing $C_0$, with whole
polygons on its inside. Beyond $T$ there
are enough rows for the second grid of
Section~\ref{mk:sec:rails} with crossing order
$q$, including spare rows for $4u$ given
approaches and outside margins. A further
outer circle and then an incidence boundary
enclose the working material.
\end{enumerate}
All the circles of a linear block use the
same pole and the open rows omit it. Blocks
are disjoint from each other and the rim
off this possible pole, including their
closed outer disks, the margins and all
ordinary corners of the polygons needed
for their rows. Their vortex intervals are
disjoint. This last condition concerns
positions. A name can still span many
intervals. Each native supply uses only
vortex roles confined to its own inner
subdisk.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,line join=round,line cap=round]
\begin{scope}[xshift=0cm]
\foreach \r/\co/\dash in {2.20/ink/solid,1.81/teal/dashed,1.43/ink/solid,.88/teal/solid,.52/rust/dashed}{
 \draw[\co,\dash,thick] (\r,0) circle (\r);
}
\fill[rust!16] (.50,0) circle (.47);
\fill[rust] (.53,0) circle (2pt);
\fill[ink] (0,0) circle (2pt);
\node[left] at (0,0) {$v$};
\node[font=\footnotesize,align=center] at (2.15,-2.57) {Linear block};
\tikzset{leader/.style={preaction={draw=white,line width=2pt},thin}}
\draw[leader,teal] (.88,0) ++(96:.88)--(-.01,1.90) node[above] {$C_-$};
\draw[leader,ink] (1.43,0) ++(42:1.43)--(3.74,2.15) node[right] {$C_0$};
\draw[leader,teal] (1.81,0) ++(-12:1.81)--(4.83,-.89) node[right] {$T$};
\foreach \r/\co/\a in {.88/teal/96,1.43/ink/42,1.81/teal/-12}{
 \fill[\co] (\r,0) ++(\a:\r) circle(1.3pt);
}
\end{scope}
\begin{scope}[xshift=5.45cm,yshift=-1.82cm]
\fill[pale] (1.1,.52) rectangle (5.5,3.3);
\foreach \x in {1.1,2.2,3.3,4.4,5.5}{\draw[teal] (\x,.52)--(\x,3.30);}
\foreach \y in {.52,1.215,1.91,2.605,3.30}{\draw[teal] (1.1,\y)--(5.5,\y);}
\draw[rust,ultra thick] (1.1,0)--(1.1,1.215)--(2.2,1.215)--(2.2,3.85);
\draw[rust,ultra thick] (3.3,0)--(3.3,1.91)--(4.4,1.91)--(4.4,3.85);
\draw[rust,ultra thick] (5.5,0)--(5.5,3.85);
\foreach \x in {1.1,3.3,5.5}{\fill[rust] (\x,0) circle(2pt);}
\foreach \x in {2.2,4.4,5.5}{\fill[rust] (\x,3.85) circle(2pt);}
\node[font=\footnotesize] at (3.3,-.75) {Preserving the order of three leads};
\end{scope}
\end{tikzpicture}
\caption{Schematic with spare rows suppressed. The
left drawing indicates nested disks at a pole.
Every actual crossing in the strip avoids $v$.
The right drawing illustrates a change of columns
in a rectangular grid.}
\label{mk:fig:block}
\end{figure}

\begin{theorem}[Guarded marking]\label{mk:thm:guarded}
Under the standing assumptions of
Proposition~\ref{mk:prop:surface}, in either disk
setting with the above block data, more than
$(k+b+w+2)^{O(1)}$ candidates in different
blocks suffice for a safe omission of one
of those candidates in deterministic polynomial
time. Here $2b$ counts the incidence rim and
$w$ bounds the available bag sizes.
\end{theorem}
The remaining parts prove this theorem. No
token approaches to the pole are needed in
the theorem itself. We first complete the
reduction to it.

\subsection{Producing the blocks}

\begin{lemma}[Installing the guarded blocks]\label{mk:lem:install}
Given the separated disks of item 2 of
Lemma~\ref{mk:lem:far} from
Proposition~\ref{mk:prop:clean}, suppose all
have the list of the ambient disk. With
$(a+m)^{O(1)}$ such disks one can find an
omission or obtain $m$ blocks as above.
\end{lemma}
\begin{proof}
For each selected disk $J$ choose one of
its offered private tokens. Use the levels
of Lemma~\ref{mk:lem:levels} with the middle
incidence contours described there. All
nonpole vertices and corners of the used
polygons lie in the indicated distance
neighborhood. Put $C_-$ outside $J$.
The $Q_*$ original arms given by
Proposition~\ref{mk:prop:clean} cross these
rows. Truncate on last hits of $C_-$ for
the $Q$ required arms. Use sufficient spare
rows on the approach from $J$ to the first
grid between $C_-$ and $C_0$.

For any one positive test take its bounded
presentation on $J$. The clean outward
paths of at most $d_*$ specified contacts
give the precise inner leads through the
approach rows. The $Q_*$ crossings supply
the grid of Lemma~\ref{mk:lem:railgrid}. Join
the clean leads to available columns by
the overlap argument of Section~\ref{mk:sec:rails},
truncating them short of the grid. Implement
the prescribed plain collar there. Arrange
the at most $u$ outputs at columns with
outer continuations, and take those
continuations through $C_0$ and its further
spare rows. Use their first hits of $C_0$
as the designated ends. They continue as
disjoint stubs. Reserve a spare row between
the first grid and $C_0$, and take the output
leads starting on the outer boundary of the
first grid, with no further use of that grid.
When matching the stubs to a second grid we
can read their order already at that first
boundary. Even a stub that revisits $C_0$
cannot interfere with another lead. The
approaches from the second grid stop on
overlap rows strictly outside $C_0$, and
the stubs are disjoint from all the retained
prefixes except at their prescribed ends.
Concatenating the prefixes to any disjoint
links obtained in this union gives ordered
paths from grid to grid. No edge of the
fixed native graph was required to be plane. In particular
the use of its vortex is confined to $J$.
The extension used only outside groups at
$J$. Reserve $T$, the second grid region
and an outer incidence contour with the
working rows strictly inside off the pole.
The choices require just the fixed levels
allowed in $R$.

It remains to arrange disjoint closed block
disks. Off the pole the used distance
neighborhoods have disjoint closures even
with the stated margins. Outer incidence
boundaries therefore give nested disks or
disks disjoint off the pole. For a nested
pair the starting disk of the outer one lies
outside the inner one. Indeed connect a
nonpole vertex of the outer boundary to
its own starting disk by a shortest path
of the refinement. It stays in its distance
neighborhood off the pole and cannot meet
the other boundary. That starting disk off
the pole is connected and also avoids the
other boundary. Thus successive layers of
a nested chain carry their own tokens.
A long chain gives Lemma~\ref{mk:lem:layers},
since at most the pole is shared. Otherwise
a largest depth level gives the required
blocks, with disjoint sectors at the pole
in the linear case. Keeping the incidence
boundaries outside spare rows ensures the
required polygon margins.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mk:prop:surface}
assuming Theorem~\ref{mk:thm:guarded}]
Use Lemmas~\ref{mk:lem:open} and~\ref{mk:lem:onehub}.
We first prove the linear assertion by induction
on $|\Pi(D')|$. For each smaller size let a
nondecreasing polynomial bound on the required
token count already be fixed. For the empty
list the lower-size requirement is vacuous.
Request enough separated disks to obtain the
number of blocks required by the guarded theorem
using Lemma~\ref{mk:lem:install}. This costs only
a polynomial in $a=k+b+w+2$. For each disk
require enough tokens to apply the smaller-size
bound at its possible parameters, with a further
margin for any contact losses. That bound is
polynomial because the perimeter estimate in
Proposition~\ref{mk:prop:clean} is independent of
the request and restriction keeps the width
bound. Use Proposition~\ref{mk:prop:clean} and
Lemma~\ref{mk:lem:far}, which has no item 3 here.

The list of each selected disk is contained
in that of $D'$ by Lemma~\ref{mk:lem:positive}.
If any inclusion is strict, work in that one
disk by induction, inheriting its approaches
to the same pole. A solution change there
respects its true interface and hence also
the earlier decisions. Otherwise apply
Lemma~\ref{mk:lem:install} and the guarded theorem.

For the circular case use the same induction.
In Lemma~\ref{mk:lem:far} request the third-output
count larger than the full linear threshold
at the parameters of Lemma~\ref{mk:lem:slit},
allowing for all $O(a)$ losses. If this
output occurs, use that lemma and the linear
result. Otherwise stay in the circular case.
There is no transition back to a circular
induction after using the slit. There are only
constantly many possible entries in either
list. The depth and the exponents of all
the compositions are fixed. The construction
chooses one subproblem at descent, and all
thresholds and predicates can be evaluated
without seeing the optimum.
\end{proof}
\clearpage
\section{How to draw a partially paid cell}\label{mk:sec:splitmap}

We begin the proof of Theorem~\ref{mk:thm:guarded}.
Write $D$ for the disk, $C$ for its rim, $p=2b=|C|$,
and $B$ for the red positions of the rim, including
a possible unavailable red pole for counting. A
position used for a linkage must always be an
available ordinary vertex. Use one token per
candidate in its own block. In particular a
polygon carries at most one of these tokens.
Let $n$ be their number.

\subsection{Three maps}

We will use
\[
                  \base\ \subseteq\ \ch\ \subseteq\ \full .
\]
The two extreme maps are known. The middle
map will be defined using an optimum $X_0$
whose existence and current eligibility are
assumed only for the verification of an omission.
No group has been replaced or contracted in
this comparison.

For the \emph{fixed refinement} $\full$, in each
pair and triple group polygon insert a red
centre $x_0$. Draw one incidence from $x_0$
to each blue corner, and a two-edge path
$x_0y_i i$ to each red corner $i$ through its
own new blue vertex $y_i$. Draw in radial
order. Write $g_i$ for the blue corner
opposite $i$ in a triple. Leave ordinary
edges, singleton polygons and hub spokes
unchanged. Put the tokens off all refinement
edges. The clique projection of each new
quadrangle in this fixed map has a single
edge, giving doubled star edges to the
ordinary roots. They record positions for
the algorithm.

For the \emph{selected map} $\ch$, apply
only the private payments in a given ordinary
group. Temporarily keep even erased ordinary
roots and omit the extras. Form the graph
$L$ on its roots, putting an edge for each
pair connected by a path with only private
internal vertices. Each surviving private
component contributes a clique on its
neighborhood. The following table retains
specified rays from $\full$ in addition to
the old perimeter. Delete unused new positions.
In the third row the sole edge is between
the two roots other than $i$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Roots & Graph $L$ & Rays kept at $x_0$\\
\midrule
Any & Complete & None\\
Two & Empty & Both blue corners\\
Three & Sole pair avoiding $i$ & Blue corners adjacent to $i$\\
Three & Empty & All three blue corners\\
Three & Path with middle $i$ & $x_0g_i$ and $x_0 y_i i$\\
\bottomrule
\end{tabular}
\end{center}
For every retained centre there is a private
payment in its own group, since a rooted
clique model before payment gives all the
pair paths avoiding the other roots. Give
the centre its whole \emph{packet} of private
payments, and charge it just once in the
visible count. Keep other private payments
at their own polygons or home positions.

Let $X$ consist of paid ordinary occurrences,
these centres and the red pole if there is
one. The pole is unavailable regardless of
its true status. Put $x=|X|$. We count all
occurrences even when several represent one
erased name. Give each incidence at a red
in $X$ weight zero and every other incidence
weight one. Thus for a simple cycle $F$ in
$\ch$ its weight is twice
\[
                  r_F=|R(F)-X|.
\]
Write $H_0$ for the plane graph on red positions
using a clique in each bounded face of $\ch$.
It includes a possible red pole and its
spokes for counting. Put $H=H_0-X$.
The drawing used for real linkages is $H$.
It has no vertex for a paid centre or a hub.
It contains no extra edges from any vortex.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\foreach \c/\lab in {0/{Fixed refinement},4.55/{Two surviving pairs},9.1/{Surviving projection}}{
\begin{scope}[shift={(\c,0)}]
\foreach \a in {90,150,210,270,330,30}{\coordinate (p\a) at (\a:1.40);}
\draw[ink!65] (p90)--(p150)--(p210)--(p270)--(p330)--(p30)--cycle;
\ifdim\c pt<1pt
 \foreach \a in {90,210,330}{\draw[teal,thick] (0,0)--(p\a);
 \fill[teal] (\a:.72) circle(2pt);}
 \foreach \a in {150,270,30}{\draw[teal,thick] (0,0)--(p\a);}
 \fill[rust] (0,0) circle(2.7pt);
\else
 \ifdim\c pt<8pt
  \fill[pale] (p90)--(p150)--(p210)--(p270)--cycle;
  \draw[ink!65] (p90)--(p150)--(p210)--(p270);
  \draw[teal,thick] (p90)--(p270);
  \fill[teal] (0,.72) circle(2pt);
  \fill[rust] (0,0) circle(2.7pt);
  \node[right,rust] at (.08,.03) {$x_0$};
  \node[right,teal] at (.06,.78) {$y_i$};
 \else
  \draw[rust,very thick] (p210)--(p90)--(p330);
 \fi
\fi
\foreach \a/\t in {90/i,210/j,330/k}{
 \fill[ink] (p\a) circle(2.5pt);
 \node at (\a:1.67) {$\t$};
}
\foreach \a in {150,270,30}{\fill[teal] (p\a) circle(2pt);}
\node[align=center,ink] at (0,-2.02) {\lab};
\end{scope}
}
\end{tikzpicture}
\caption{Example of the last row of the table.
After the private payments, two different
components can still connect $j$ and $k$ to
$i$. A cut can divide those components.
If $i$ is also erased the other two roots
are no longer joined by the cell.}
\label{mk:fig:cell}
\end{figure}

\begin{lemma}[Division of true material]\label{mk:lem:divide}
Each bounded face of $\ch$ has at most three
distinct red positions. Off the centres
the cell connections in $H_0$ are exactly
those in $L$. In the linkage assertions below, test
disjointness on distinct occurrences in the opened disk,
before regluing copies of a rim vertex.
\begin{enumerate}
\item Linkages with ordinary ends in $H$ can
be realized after the true payments. A linkage
of ordinary ends in the original unpaid base
projection has a realization in $H_0$.
\item Each surviving private component can
be assigned to a single selected subface
whose red corners include all its ordinary
neighbors. A contour can therefore separate
a group at its retained centre by keeping the
whole packet erased. This division works
when the masks of the ordinary roots change.
\item Restoring the open inside can include
the private material of every whole inside
polygon. In a cut polygon the assigned inside
components are a subgraph of the original
group. Exterior linkages from surviving
contacts avoiding all other contour vertices
can be realized disjointly from this inside
except at their starting contacts, using just
the base.
\end{enumerate}
\end{lemma}
\begin{proof}
The split pair gives two quadrangles. The
sole-pair row cuts off $i$ in a quadrangle,
leaving the two other roots and $x_0$ in
the other face. Three blue rays give three
quadrangles. In the path row the two hexagons
have reds $x_0,i,j$ and $x_0,i,k$ respectively.
In every divided polygon the temporary
centre is adjacent to every original root
in $H_0$. This proves the local projection
statements.

Any path through a component between different
ordinary roots can avoid all other roots.
Two disjoint paths cannot both use a passage
through a polygon since there are at most
three roots. Two passages of one simple
path there must be consecutive, sharing
one root. In a complete triple shortcut
them to a single passage. In a path triple
the two pairs use different components,
since a common one would give the missing
edge. Thus linkages lift in the stated
direction. The shortcut in a full original
clique also lets an unpaid path use just
one passage via the centre of a split
cell in $H_0$.

With a missing pair every private component
touching two roots can be placed at the
corresponding sole edge or one edge of the
path. A one-root component goes to any
incident subface of that root and a component
with no root to any subface. Fix these
assignments at once. Components on opposite
sides do not interact except at common
ordinary roots on the contour or at extras.
The middle root of the path is precisely
such a common root when the two hexagons
are separated. The definition of $L$ used
all the ordinary roots. In particular restoring
one cannot create a missed attachment.
A complete triple is never divided. This
also proves the assertion about exterior
linkages, using the assigned portions for
their connections. At a hub add the true end
cuts of Section~\ref{mk:sec:locations} in any
comparison of the actual graph.
\end{proof}

\subsection{Distances in the fixed search map}

Use ordinary lengths in the next lemma. For
a union $U$ of closed bounded faces of $\ch$
write $\dist_{U,+},\dist_{U,X}$ for distances
in the indicated maps within $U$. We can
also keep boundary edges unchanged, including
any portions following the rim.

\begin{lemma}[Projecting distances to the selected map]\label{mk:lem:mapdist}
For vertices $s,t$ of $\ch$ in $U$ we have
\[
 \dist_{U,X}(s,t)\le \dist_{U,+}(s,t)
       +2[\,s\notin\base\,]+2[\,t\notin\base\,].
\]
Replacements can be made by homotopies in
the individual polygons on the indicated side.
If a cycle of $\ch$ has length at most $c$
more than every enclosing cycle in $\ch$, the
same holds with enclosing cycles in $\full$.
\end{lemma}
\begin{proof}
Split a path at all old vertices of $\base$.
Each portion using added edges lies within
one old polygon. Use the abstract closed
polygon before identifying repeated blue
corners. A visit to such an identified
corner has already split the path. The
subfaces used form a disk of perimeter at
most six. In the path row the two hexagons
share a side of length three. In the sole-pair
row the shared side has length two. In the
three-quadrangle row every two are consecutive.
The other cases follow directly. If only a
boundary edge was used one can retain it.

Between old vertices take a shorter boundary
route. Its length is at most three and has
the right parity. No new edge of length one
joins two old vertices, so there is no loss.
For an endpoint on this polygon boundary
that is a new vertex a one-edge passage may
cost two more. For an interior $x_0$ with
all faces present its distance to every
old red is at most two and to any old blue
at most three. For an interior $y_i$ use
the initial edge to $x_0$ or $i$ and the
same estimates, or observe that every old
corner has distance at most four with the
required parity. Its two incident edges
are already present in the selected polygon.
These checks include two new endpoints.
Thus the loss occurs only at the two ends
of the entire path. All replacements are
in the stated closed region.

A simple cycle of the refinement visits an
old vertex, since the subgraph on new ones
in each polygon is a forest. Start a new
enclosing cycle there and project to the
selected map in the closed exterior of the
given cycle. This costs no length. An edge
already on the rim may just be retained.
Parity at an interior point is preserved
and the resulting walk stays off the open
disk. Splitting it gives an enclosing
cycle of no greater length. This proves
the last assertion.
\end{proof}

The additive four for a path with two new
ends is attained locally. Take a six-cycle
with vertices $1,\ldots,6$ and an ordinary
vertex adjacent to all six on one side.
On the other side draw a triple at $1,2,3$
and one at $4,5,6$. Suppose just the pairs
$13$ and $46$ survive in the respective
triples. The stars have a common blue corner
$g$ between their extreme roots. Take the
union of the selected faces incident with $g$.
Its boundary contains both new centres.
In $\full$ the centres are joined via $g$
in two steps. In $\ch$ the rays to $g$ are
both missing. Each centre needs two steps to
reach a root of its own triple, and two more
steps between the disjoint sets of roots
suffice and are necessary. Thus the distance
is six in this closed region.
\closingpiece{150pt}
\section{Density and isolation}\label{mk:sec:density}

We use the threshold
\[
                         n>L b^e .
\]
Here $e$ is a sufficiently large fixed integer.
The coefficient $L$ is a sufficiently large
fixed polynomial in $k+b_{\rm top}+w_{\rm top}+2$
at the start of the guarded assertion. The
perimeter $2b$ can subsequently decrease.
We specify the order of the constants in
Section~\ref{mk:sec:end}. Only the location
and counting lemmas impose lower bounds
on $e$. All other polynomial sizes, including
the final site lists, can be absorbed in $L$.

\subsection{A preliminary descent in the known map}

Whenever a simple cycle of $\base$ of length
$2z<2b$ encloses more than
\begin{equation}\label{mk:eq:threshold}
                          Lz^e+c_1 z
\end{equation}
tokens, take a shortest cycle enclosing it,
possibly itself. Use its closed inside as
the next disk. The constant $c_1$ is fixed
large enough as follows.

A contour of length $2z'$ can touch at most
$2z'$ closed blocks off the common pole,
counting the incidence boundaries including
their corners. To enter a block from outside
and leave again it must meet such a boundary
off the pole, unless it stays within a single
block. A contour staying in one block encloses
at most one token. In particular when it
contains many tokens, every untouched block
of an enclosed token is wholly on its inside
off the pole, since the disk of a block with
one boundary point removed is connected.
The spoke polygons and the two approaches
of a linear row go to $v$, so any contour
containing an entire linear block has $v$
on it. A candidate whose name crosses a new
end is one of the boundedly many true crossing
names. The same is true for the earlier fixed
ends that are still used. Thus choosing $c_1$
larger than the sum of these fixed coefficients
leaves more than $L(z')^e$ valid candidates
when $z'\le z$ is the new half-perimeter.

All red positions of the new rim have simultaneous
outward linkage to the old rim in the unpaid projection
with a drawing pole allowed. Otherwise apply
Lemma~\ref{mk:lem:dual} after opening its inside.
A smaller enclosing contour contradicts the
choice. Truncate at first visits and use
trivial paths at common contacts. At a red
pole the trivial path reserves it, so all
other paths avoid it. Thus Lemma~\ref{mk:lem:positive}
applies. The new list is contained in the old
one, and every retained block still has the
required supplies. Its vortex uses were confined
to its own sector. Its $Q$ arms can be stopped
at first visits to the new rim. At each step
use just the true two ends of the current
interval, measured in the original path
decomposition. A vertex used both inside
and outside it crosses a current end or is
an original fixed extra. There is no accumulation
of charges for all earlier cuts. All previous
ordinary shared positions that are still used
are on the new rim.

The descent is algorithmic. Send one unit
from each token face to the exterior along a
rooted dual spanning tree. Label every directed
primal incidence edge by the signed crossing
with this flow, with opposite signs in the
two directions. A simple positively oriented
cycle sums to its enclosed count. For each
start and each exact length less than $2b$
maximize this sum for a closed walk by the
ordinary edge recurrence on lengths. Split
a violating walk into simple cycles and
backtracks. Since the bound in~\eqref{mk:eq:threshold}
is superadditive in half-length, some cycle
violates it. This finds a cycle whenever
one exists. A shortest enlargement is given
by a minimum edge cut in the incidence dual
after opening the enclosed disk, by the same
frontier parity argument as in
Lemma~\ref{mk:lem:dual}. We recurse into just
one strictly smaller perimeter, keeping the
actual graph outside as exterior.

\clearpage
\begin{lemma}[Density after descent]\label{mk:lem:dense}
Give each remaining token mass $1/n$ and
each face its enclosed mass. The exterior
$o$ has mass zero. In the edge dual of $\full$
and of every $\ch$, for a set $Y$ of faces
write $c(Y)$ for the number of edges in
its cut, with multiplicities. Then
\begin{equation}\label{mk:eq:mass}
       \mu(Y)\le 2(c(Y)/p)^e
                \qquad(o\notin Y,\ c(Y)<p).
\end{equation}
The same bound holds after merging faces
by deleting incidences and summing masses.
\end{lemma}
\begin{proof}
A simple cycle of length $2z<p$ in the fixed
refinement projects to a closed walk in
$\base$ of length at most $2z$ by the
old-polygon argument in Lemma~\ref{mk:lem:mapdist}.
Every polygon in which the walk changed uses
a new red, so at most $z$ tokens can lose
their winding information. All other interior
tokens still have odd winding. Split the
walk into simple cycles. Termination of the
descent and superadditivity bound the count
by $Lz^e+(c_1+1)z$. Take $L\ge c_1+1$.
Dividing by $n>L b^e$ gives the claim
for cycles. Split the even boundary of $Y$
into simple cycles. Every face of $Y$ is
enclosed at least once by parity from the
exterior. Summing gives~\eqref{mk:eq:mass}.
Merging faces preserves this estimate by
taking their union in the old map.
\end{proof}

\subsection{Purchases in the true graph}

Fix a compatible unrestricted optimum $X_0$
using only eligible sites, and hence $X,\ch,H_0,H$.
For a cycle $F$ of $\ch$ use the following
quantities.
\begin{itemize}
\item $m(F)$ counts actual payments at ordinary
positions strictly inside, in groups of whole
inside polygons, and at homes of vortex-only
vertices and vortex groups inside. A society
vertex is counted at its ordinary position
alone. Ignore fixed extras. Keep the entire
packet at a centre on $F$ out of $m(F)$.
\item $y(F)$ counts members of $X$ on or
inside $F$, with one unit at each visible
red, regardless of its packet size.
\end{itemize}
Every visible red strictly inside $F$ represents
a distinct true payment counted by $m(F)$.
In particular an interior centre has its
entire polygon inside, since every radial
passage in it uses that centre. A new blue
internal to one ray has degree two.
The only artificial unavailable red is on
the rim. Repeated ordinary names are on
the rim as well. A cut polygon may have
single-root components on either side as
in Lemma~\ref{mk:lem:divide}, with its packet
still paid. The number of actual payments
counted in the interior but required as
crossing names is bounded by the end bags.

Call a block \emph{intact} if none of its
ordinary nonpole positions, needed polygons
or vortex homes in its sector has a payment.
Include its guard margins for this definition.
Discard also blocks with an exceptional base
home of an old fixed crossing name. Before
any price estimate at most $k+O(1)$ blocks
are lost. Their nonpole locations are disjoint
and internal, and a payment in a single
interval crossing several blocks does not
invalidate a native supply in a different
block. Indeed a nonbase use by a supply
must be confined to its own inner subdisk.

\begin{lemma}[Isolation with copies]\label{mk:lem:isolate}
For a fixed constant $c_*$, if $F$ encloses
at least the maximum number of connected
components of one forbidden graph in whole
intact blocks, then
\begin{equation}\label{mk:eq:isolate}
             m(F)\le r_F+c_*,
 \qquad       y(F)\le |F|/2+c_* .
\end{equation}
In particular $m(C)\le r_C+c_*$ and $x\le b+c_*$.
For any fixed positive mass fraction and fixed
multiple of $b$, the hypothesis holds for
cycles of at most that length carrying at
least that fraction, on taking $L$ sufficiently
large.
\end{lemma}
\begin{proof}
Pay every surviving ordinary contact of $F$,
the fixed extras, any real pole and the
crossing names at the true end cuts. Maintain
all old exterior erasures including the
ordinary boundary mask and all cut packets.
Restore the open inside, retaining only the
specified purchases there. By
Lemmas~\ref{mk:lem:divide} and the interval rule
in Section~\ref{mk:sec:locations}, it is separated
from the exterior. The cost is at most
$|X_0|-m(F)+r_F+c_*$ for a constant covering
the extras and all required end names.
An old end payment counted in $m(F)$ can
be bought again within this allowance.
New purchases by name cost at most the
number of indicated occurrences.

Suppose the new survivor has a forbidden
minor. Keep its connected component models
outside the restored region. Each remaining
component has a model in the native graph
of the ambient disk, since the purchases
cut off every external use and the remaining
inside uses just its true material. Its
zero-root test is therefore positive.
Supply one such component per distinct
intact block inside $F$. Use the old
realizations strictly inside their guards.
They are disjoint from each other by
confinement and from all kept exterior
component models. Any name crossing the
boundary that they could use was erased
from that exterior in the comparison.
All these models thus coexist in the old
survivor, which is impossible. This handles
disconnected obstructions even when the
interior by itself contains some of their
components. Optimality gives the first
inequality. Adding $|F|/2-r_F$ boundary
charges gives the second.

The rim case follows from $n>L b^e$ with
$L$ sufficiently large in $k+2$. There are
now only $O(b+1)$ damaged blocks even in
terms of the current perimeter, by the
bound on $m(C)$. The same contact count as
in the descent applies to a cycle in $\ch$,
since an intact block has its original
polygons and its bounding incidences
are retained. At most $O(b+1)$ blocks are
hit by such a cycle of length $O(b+1)$.
This proves the mass assertion.
\end{proof}

For bounded $b$ conclude directly from
Lemma~\ref{mk:lem:cap} applied with all actual
contacts and extras fixed, using the
constant cap given by the rim estimate.
With shared copies rejoined the piece is
a subgraph of the original $K_h$-minor-free
part with boundedly many extra vertices.
It excludes a fixed clique, since deleting
the extras meets only boundedly many branch
sets in a clique model. For large enough
$L$ some candidate is outside this list.
We now assume $b$ exceeds all fixed lower
bounds used in the argument.
\closingpiece{150pt}
\section{The surviving blocks}\label{mk:sec:holes}

Use the surviving plane graph $H$ of
Section~\ref{mk:sec:splitmap}. A block is
\emph{strong} if it is intact and its $C_0$
has $q$ disjoint paths in $H$ to surviving
ports. Other intact blocks are \emph{weak}.
No simultaneous linkage of distinct blocks
is required. The \emph{seed} is the connected
row $C_-$ off the pole. We count seeds even
when there is no surviving or original
base path from the candidate to its seed.

\begin{lemma}[Weak blocks]\label{mk:lem:weak}
There are $O(b)$ pairwise disjoint connected
sets in $H$ with no port and each with fewer
than $q$ neighbors there, covering the seeds
of all weak blocks. Each weak seed is wholly
in one such set.
\end{lemma}
\begin{proof}
For one weak block take a cut of order below
$q$ from $C_0$ to the ports, including possible
endpoints. It need not go strictly inside
$C_0$, since a path from a port can stop
at its first hit there. The component of
the seed off this cut is portless. Among
connected portless sets $D$ containing the
seed minimize $|N_H(D)|$ and then $|D|$.
Write $S=N_H(D)$, so $D$ is exactly the
component of the seed after removing $S$.

No other weak seed is hit or split by $S$.
Indeed one of the more than $q$ intermediate
rows of its block is untouched by $S$. The
first seed is outside this row. If $D$ reaches
it then $D$ contains it, since it is connected
off the pole. No member of $S$ strictly inside
it is necessary. Restoring access to the
inside cannot reach any port without going
back through the same connected row, all
of which was already reachable. This would
contradict minimum order. If $D$ misses the
row, its neighborhood cannot reach strictly
inside either by separation in the punctured
drawing. This proves the assertion.

For completeness use separations with sides
$(D\cup S,V(H)-D)$. The open first side
contains the seed and has no port. The meet
of two separations intersects first sides
and unites second sides, and the join does
the reverse. Their orders sum to the original
orders by counting vertices. If the first
seed is in the second open side toward the
second seed, use meet and join for the first
and second seeds respectively. Both satisfy
their requirements. We can take the seed
component and its true neighborhood if the
new open side is disconnected. Minimal orders
and the tie break force containment of the
first open side in the second. If each seed
lies outside the other's closed first side,
meet each separation with the reverse of
the other. The two new orders again sum to
the old sum. They retain their respective
seeds, so the tie break forces disjointness
of the open sides.

Keep the distinct maximal sets. Each has
at least three neighbors in $X$ in $H_0$.
Indeed the $Q=q+3$ original disjoint seed
arms are available in $H_0$ by
Lemma~\ref{mk:lem:divide}, and fewer than $q$
surviving vertices are exits. Contract the
disjoint sets and keep simple incidences with
$X$. The plane bipartite bound and $x\le b+c_*$
give $O(b)$ sets.
\end{proof}

\subsection{Splitting toward a target}

Open the inside of the target contour $T$
of an intact block as a face when asking
for paths to that block. Each red on $T$
is then a possible destination if it survives.
No partially included triangle is used as
a target. The outer rows of the block give
a fixed amount of room beyond $T$.

\begin{lemma}[Initial holes]\label{mk:lem:initial}
Apart from $O(b)$ exceptional blocks, the
strong blocks lie in incidence disks with
pairwise disjoint open interiors, each
containing at least one retained strong
block. Write $Z$ for a boundary of one
of these disks. The following hold.
\begin{enumerate}
\item The total ordinary boundary length
is $O(b)$. After opening all these disks,
each of their boundary vertices has an
incidence walk to the rim of weight
$O(\log(p+2))$.
\item For any retained target in $Z$, any
at most $d$ surviving reds on $Z$ have
disjoint ordinary paths in the surviving
projection to that target's $T$, with no
further visits to $Z$.
\item In $Z$ one can supply each test in
$\Pi(D)$ at any ordered choice of its surviving
positions, with disjoint positive leads
and no other use of $Z$. One can also
supply any noncrossing matching on at most
$4u$ such positions by ordinary paths,
again with no other use of $Z$.
\end{enumerate}
In the linear case the disks use the same
pole and the same order cut. We call their
open interiors the \emph{initial holes}.
\end{lemma}

\begin{proof}
Start with the entire disk if there is a
strong block. Maintain active disks with one
or more working blocks strictly inside apart
from the possible pole. Use the spare outside
projected circle enclosing all the necessary
working rows of a block as its protected
boundary. Include its two closing approaches
in the linear case. A split will discard
every block touched there off the pole, so
we can drop the unused outer incidence margin.

Suppose item 2 fails in a current disk $Z$
for $s\le d$ surviving starts and a retained
target $T$. By Menger forbid all other surviving
reds of $Z$ and use a cut $Y$ of fewer than
$s$ additional surviving vertices, allowing
terminals. Apply Lemma~\ref{mk:lem:dual} from
$Z$ to $T$ with these forbidden reds, $Y$
and $X$. This gives a simple cycle $Z'$
enclosing $T$, using fewer surviving reds
than $Z$, and fewer than $d$ surviving reds
off $Z$. It has at least $q$ surviving reds,
since the $q$ arms of the strong block from
$C_0$ have to meet it. In particular there
are at least two distinct visits to $Z$.

Split at all visits of $Z'$ to $Z$. Replace
each inward excursion by the arc on $Z$
on the side away from the target. The lens
removed in this operation misses the open
target. Winding parity about that target is
preserved. The resulting closed walk of
odd winding on $Z$ has weight at least that
of $Z$. Hence some excursion has weight
$l$ strictly smaller than its replaced
arc, with $l\le D_0$ since it has fewer
than $d$ internal surviving reds. This
path is a crosscut, with distinct ends,
made of selected-map incidences outside
the open target.

Use that split. Drop every block hit on
its protected boundary off the pole, at
most $d+2$ of them. Indeed meeting a
projected edge off a pole requires a
surviving ordinary red on the intact
boundary. A blue end approach is an
incidence and a shared part off its pole
uses the red end. A split path cannot
enter and leave an entire sector just
through the pole since it is simple and
has distinct ends on the old boundary.
As the old boundary missed the protected
block off the pole, every unhit block
stays wholly on one side, with the full
order at its pole. Keep each child with
any retained block.

The target-side child is strictly lighter
than its parent. Even if the target was
just dropped, its open $T$ lies on that
side and the child has weight at least
$2q$ by the arms. Thus the opposite child
is lighter as well, since the weights of
the two sum to the old weight plus $2l$.
The potential
\[
           \sum_{\text{active disks }Z}
                      \bigl(\wt(Z)-2D_0-1\bigr)
\]
is nonnegative and decreases by at least
one at every split, also if both children
are dropped. There are at most $2b$ splits.
Termination gives item 2 and $O(b)$ lost
blocks. This count permits us to use only
a constant number of protecting rows.

\step{Access}
Keep the graph of all boundaries and splitting
paths, starting with the rim. Measure weighted
distance to the rim in this graph. Let
\[
     \alpha=\left(1+\frac1{2D_0}\right)^{1/(2D_0+2)} .
\]
For each active contour sum $\alpha^{h(e)}$
over its positive edges, where $h(e)$ is the
lesser endpoint distance. Each child has sum
at most its parent's old sum. Indeed distances
of old vertices cannot increase. If the split
has positive weight $l$ and starts at old
distance $h$, its contribution is at most
$l\alpha^{h+l}$. The first $l+1$ positive
edges of the arc it replaces contributed at
least $(l+1)\alpha^{h-l-1}$, which is larger
by the choice of $\alpha$. A split of weight
zero adds nothing. The initial sum is at most
$p$. Thus every boundary point has access
of weight at most $1+\log_\alpha p$, using
zero edges to a positive one if necessary.
Every active disk has positive weight.
All the access edges remain outside the
final open holes because children are nested
in their parents.

The sum of the weights of the final boundaries
is at most $p+2D_0 N$, where $N$ is the
number of splits, since each adds at most
$2D_0$. In particular
it is $O(b)$. There are $O(b)$ holes. The
number of paid red occurrences on their
boundaries is $O(b+x)$ by drawing a vertex
in each hole joined to its paid positions
and using the simple plane bipartite bound.
The boundaries are simple, so multiplicities
at a shared position are accounted for by
these separate edges. This gives the ordinary
length bound in item 1.

\step{Using a block}
Choose a retained block. Use the clean
paths of item 2 from the prescribed contacts
to its incidence target $T$. The $q$ surviving
paths from $C_0$ to the rim cross the whole
second grid region and the spare rows.
Take their portions in the strip of the
block with inner ends at $C_0$. They can
be stopped at first outward exits after
their last $C_0$ visits. Apply
Lemma~\ref{mk:lem:railgrid}. At the outer side
the prescribed paths toward $T$ give
continuations through all the spare rows,
and at the inner side the stubs of the test
can be joined to the inward grid approaches.
Use the two overlap arguments and column
alignments of Section~\ref{mk:sec:rails}. The
links avoid the other boundary positions
of $Z$ and use the specified order.
For a matching on at most $4u$ positions
use just the outer approaches and join
the pairs on fresh grid rows. This works
also for the linear order, by taking a
consecutive pair in the line at each step.
There is room for positive-length leads
from each prescribed contact. Different
test or matching requests need not coexist.
All ordinary passages are in the surviving
projection and can be realized by
Lemma~\ref{mk:lem:divide}. The only use of
the vortex in a test is in the confined
native supply. This proves item 3.
\end{proof}

The factor four in the matching bound will
be useful below. To inherit a matching on
$2u$ positions through a further enclosure,
we may have to send $2u$ paths through
another initial hole, using two contacts
per passage.
\closingpiece{150pt}
\section{Pricing an enclosure at its last visits}\label{mk:sec:enclose}

Take any nonempty subfamily of the initial
holes and remove their open interiors from
$\ch$, leaving a map $K$ with their simple
boundaries retained. The map is connected,
since a former passage through a deleted
interior can be replaced by a walk on its
boundary. A cycle of $K$ leaves each removed
open hole wholly to one side. Orders and
contacts still refer to the drawing before
identifications. The notation $m,y$ includes
the charges of the original disk also when
an open hole has been removed.

\subsection{Artificial linkages and bounded real linkages}

For purposes of a cut calculation we can give
the surviving contacts of an intervening hole
a clique. This uses Lemma~\ref{mk:lem:dual} with
a connection between every two remaining
contacts. These connections need not be drawn
simultaneously. In a linkage orient all paths
from the source side to the destination side.
At a clique shorten a path from its first
to its last visit, so at most one passage
per path is needed. For several cliques
minimize length with the fixed end sets, or
take shortcuts whenever a path uses more
than one edge to get between two vertices
of one clique. Label a chosen edge by the
face furnishing it. This procedure also
allows a surviving position to be shared
by two consecutive face passages, one
incoming and one outgoing.

In each intervening hole re-pair the entrances
with the exits by disjoint plane arcs. There
are equally many of each. Pair consecutive
unlike symbols and continue after their removal,
using the linear order when there is a cut.
Every position retains its directed in-degree
and out-degree in the system. There result
disjoint paths with the same two end sets
and possibly cycles, which can be discarded.
No new boundary position needs to be visited.
Thus even a large artificial linkage with
free end correspondence can be drawn in
the plane, respecting the orders between its
end contours. At common positions separate
the end contours slightly with short leads.
Trivial paths can be kept fixed. At a pole
none of the new connections passes around
the cut.

\begin{lemma}[Realizing a bounded number of paths]\label{mk:lem:boundedlink}
For a linkage of at most $2u$ paths between
two contours in $K$ using the intervening
holes, the same sets of ends can be linked
in the genuine surviving projection. Avoidance
of unused contacts on the end contours is
preserved. The statement applies also to
a selected subfamily of a larger linkage.
\end{lemma}
\begin{proof}
Use the noncrossing matching of at most
$4u$ positions in each intervening initial
hole. Lemma~\ref{mk:lem:initial} realizes it by
ordinary paths avoiding all its other
boundary positions. The open interiors
used are disjoint from the remaining
portions of the linkage. A shared boundary
red retains its two assigned incidences.
Discard cycles as above. The paths respect
the two orders by planarity. For a bounded
subfamily take just its paths before doing
the shortcuts and pairings. No prescribed
permutation is required.
\end{proof}

\subsection{A comparison in the original graph}

We isolate the restoration argument. It is
important here that the exterior can itself
be an arbitrary graph.

\begin{lemma}[Restoration]\label{mk:lem:restore}
Let $Z$ be a simple cycle of $\ch$ with
$S=R(Z)-X$, and let $U\subseteq S$. In the
linear case suppose $Z$ uses the fixed pole.
Assume both properties below.
\begin{enumerate}
\item Any at most $u$ members of $S$ have
disjoint genuine surviving ordinary paths
outward to distinct ports of $D$, with no
other visit to $Z$.
\item Inside $Z$ in the old survivor every
record of $\Pi(D)$ can be supplied on each
ordered selection of its required number
of contacts from $U$. The supply has positive
leads, misses all other boundary positions,
uses only the assigned inside portions in
cut groups, and any vortex role it uses is
confined to the inside.
\end{enumerate}
Then, increasing the fixed allowance $c_*$
once for all comparisons if needed,
\begin{equation}\label{mk:eq:restore}
                      m(Z)\le |S|-|U|+c_* .
\end{equation}
\end{lemma}

\begin{proof}
Pay $S-U$, the extras, a real pole and the
crossing names at the ends of the interval.
Other old exterior decisions and boundary
erasures, including entire packets of cut
groups, remain. Restore the open inside
with the division of Lemma~\ref{mk:lem:divide}.
Each new erasure of an actual name can erase
more occurrences. Restrict $U$ to the
remaining ones for any subsequent use,
with cost of all the new purchases still
bounded by $|S|-|U|+c_*$ using its original
size. The proposed inside graph $J$ with
separate contact occurrences is a subgraph
of the native graph, and after the end
purchases meets its true exterior only at
ordinary contact names.

Suppose there is a violation. Call the
remaining exterior $T'$, with a separate
pendant leaf at each available contact
occurrence joined to its actual name.
We can use this convention even with one
occurrence per name. Insert separate edges
from these leaves to the corresponding
contacts of $J$ in a thin plain collar.
Contracting the leads gives the alleged
violation. Use Corollary~\ref{mk:cor:record}
with its convention about pendant leaves.
It gives a bounded record $M$ in $J$ at
at most $u$ inner contacts and a bounded
record $N$ from $M$ with a free collar,
sufficient at at most $u$ outer leaves
to produce a violation with $T'$. These
two sets of contacts can differ.

First, $N\in\Pi(D)$. Indeed extend the
positions of $M$ in $J$ to the rim by
item 1. The actual ordinary routes can
be realized on the assigned exterior
portions of divided cells, with no contact
with the interior graph beyond their
starts. They need no vortex role. A position
in $J$ using a vertex privately through
the vortex cannot occur as an ordinary
vertex strictly outside, since any such
shared name was erased in the restoration.
The inner graph and these routes are
therefore available in the unglued native
graph of $D$. A common port can have a
trivial route. Fit the free collar on the
resulting ordered positions. Contracting
the extensions preserves the required
outer rooted minor.

Second, by item 2 realize $N$ in the old
survivor inside $Z$ at its specified outer
positions. Retain its leaf branches strictly
before the actual exterior names, using
the positive leads. This implements the
separate leaves even under identification.
The rest of the required exterior is a
subgraph of the old exterior after further
erasures. It misses the internal realization,
including at any vertex whose base position
is inside and whose vortex support crosses
an end, since those identities were erased
in the exterior. All cut components used
on opposite sides are disjoint. Thus the
old survivor already had a violation.
There was no assumption on the order of
paths through the proposed graph $J$.

This is the one-piece application of Lemma~\ref{mk:lem:manycollars}
and Corollary~\ref{mk:cor:oldrecords}. The two ordered sets in the
free collar serve different purposes. Its inner contacts certify
a record in the unglued native graph. Its outer contacts prescribe
where to realize that record in the old graph.

The restoration is feasible. Only the real
purchases stated above were made. Comparing
its cost with the unrestricted optimum gives
\eqref{mk:eq:restore}.
\end{proof}

\subsection{The two distinct saturations}

\begin{proposition}[One minimum enclosure]\label{mk:prop:enclosure}
For an initial hole $f$ opened in $K$, let $F$
be a minimum-weight cycle of $K$ enclosing
$f$. Put $r=r_F$. Then $r\ge q$ and, for
every cycle $Q$ of $K$ enclosing $F$,
\begin{equation}\label{mk:eq:price}
    m(Q)\le r_Q-r+c_*,
    \qquad y(Q)+r\le |Q|/2+c_* .
\end{equation}
In particular
\begin{equation}\label{mk:eq:tight}
 m(F)\le c_*,\qquad x+r\le b+c_*,
 \qquad |X\setminus V(F)|\le b+c_*-|F|/2 .
\end{equation}
The contacts of $F$ surviving in $H$ have
a simultaneous outward linkage to the rim,
allowing artificial interiors in other opened
holes. The closed disk of $F$ in the true
survivor supplies all the ordered tests on
any appropriate subset of its surviving
contacts, and any noncrossing matching on
at most $2u$ of them, with the boundary
avoidance of Lemma~\ref{mk:lem:initial}.
\end{proposition}

\begin{proof}
In the projection with intervening cliques,
$r$ disjoint paths go from the surviving
ports to the surviving contacts of $f$.
Indeed a smaller cut together with $X$
would yield an enclosing cycle with fewer
surviving reds by Lemma~\ref{mk:lem:dual}.
Every enclosing cycle must meet the $q$
surviving arms of a retained strong block.
This last fact uses the actual original
paths in $H$, independently of the cliques.
The $r$ paths meet $F$ at its $r$ surviving
positions, one per path with no other
visit. Here and below truncate at first
destination hits and last rim visits.

Take $Q$ as stated. Choose a minimum-weight
cycle $Z$ in $K$ enclosing $Q$. Its surviving
order $s$ satisfies $r\le s\le r_Q$.
We use two path systems.
\begin{enumerate}
\item Take the suffixes of the $r$ paths
to $f$ from their \emph{last} visits to
$Z$. Their starts form a set $U$ of
$r$ surviving contacts of $Z$. Apart
from their starts they stay inside $Z$.
They stop on first visits to $f$.
\item Independently open the entire
inside of $Z$. By its outer minimality
Lemma~\ref{mk:lem:dual} gives a linkage
of all $s$ surviving contacts to the
rim, using just the exterior. It has
no further visits to $Z$, including
after passing to any subset.
\end{enumerate}
Use Lemma~\ref{mk:lem:boundedlink} for bounded
subfamilies in both directions. The first
system may change its correspondence, but
it links the selected starts in order to
$f$. Use Lemma~\ref{mk:lem:initial} there
and extend its leads back to $U$. The
second system supplies all the outward
links needed for Lemma~\ref{mk:lem:restore}.
In the linear case the open hole at $f$
approaches the common pole. Every enclosing
cycle within the disk therefore visits
that pole and all orders use the same cut.
The inside use of the vortex remains confined
to a selected block. Boundary avoidance at
a common position follows also for a trivial
suffix by using the positive lead in $f$.
This verifies both hypotheses of restoration.

We obtain
\[
             m(Q)\le m(Z)\le s-r+c_*
                                \le r_Q-r+c_* .
\]
Monotonicity here follows by inclusion of
open interiors, including whole original
polygons. Adding $|Q|/2-r_Q$ bounds the
visible count. Use $Q=F,C$ to obtain
\eqref{mk:eq:tight}. At $F$ itself the first
set of $r$ paths gives the simultaneous
saturation. For the matching assertion
send at most $2u$ paths inward to $f$
and use its prescribed noncrossing pairs.
This is exactly the further use for which
Lemma~\ref{mk:lem:boundedlink} allowed $4u$
ends in an intervening hole.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=.99,>=Latex,font=\small,line cap=round]
\draw[ink,thick] (0,0) ellipse (3.55 and 1.70);
\draw[teal,thick] (.06,0) ellipse (2.44 and 1.16);
\draw[rust,thick,fill=rust!7] (.2,0) ellipse (1.02 and .5);
\foreach \t in {15,65,130,174,234,291,325}{
 \draw[->,ink] ({.06+2.44*cos(\t)},{1.16*sin(\t)}) --
   ({3.55*cos(\t+4)},{1.70*sin(\t+4)});
 \fill[ink] ({3.55*cos(\t+4)},{1.70*sin(\t+4)}) circle(1.6pt);
 \fill[teal] ({.06+2.44*cos(\t)},{1.16*sin(\t)}) circle(1.8pt);
}
\foreach \t in {15,130,234,291}{
 \draw[->,rust,thick] ({.06+2.44*cos(\t)},{1.16*sin(\t)}) --
   ({.2+1.02*cos(\t-3)},{.5*sin(\t-3)});
 \fill[rust] ({.2+1.02*cos(\t-3)},{.5*sin(\t-3)}) circle(1.7pt);
}
\node[ink] at (.2,0) {$f$};
\node[teal,fill=white,inner sep=1pt] at (.05,1.16) {$Z$};
\node[ink,fill=white,inner sep=1pt] at (.05,1.70) {$C$};
\draw[->,ink] (4,.65)--(4.7,.65);
\node[anchor=west] at (4.75,.65) {All $s$ contacts outward};
\draw[->,rust,thick] (4,-.1)--(4.7,-.1);
\node[anchor=west] at (4.75,-.1) {Last $r$ hits inward};
\node[anchor=west,align=left,font=\footnotesize] at (4,-1.04)
 {Only bounded subfamilies need\\actual routes through other holes.};
\end{tikzpicture}
\caption{Two path systems at $Z$. Last visits give
the retained contacts. Outer minimality gives
independent paths to the rim avoiding all the
other contacts of $Z$.}
\label{mk:fig:last}
\end{figure}
\closingpiece{150pt}
\section{A simultaneous family of faces}\label{mk:sec:family}

For each opened initial hole $f$ in $K$ take
a minimum-weight enclosing cycle with one
common additive perturbation to break ties.
For instance use the sum of distinct powers
of two on edges as a strictly positive
secondary capacity. All weight estimates
below concern the primary weights. Retain
the inclusion-maximal disks, once each.
Delete their open interiors to give $K^*$.
Since all selected initial holes are inside
these disks, $K^*$ is just the selected map
$\ch$ with the maximal open interiors removed.

\begin{proposition}[Maximal minimum enclosures]\label{mk:prop:family}
The maximal disks have pairwise disjoint
open interiors. Their boundaries are simple
and any two are disjoint, meet at a single
vertex, or share one path with no other
intersection. For each boundary $F$ the
following hold.
\begin{enumerate}
\item $F$ has minimum weight about its face
in $K^*$, and~\eqref{mk:eq:price} holds for
every enclosing cycle of $K^*$.
\item Every surviving red of $F$ has an
incidence walk of weight at most
$H=K_0\log_2(p+2)$ to the rim in $K^*$,
for an absolute constant once the previous
bounds are fixed.
\item Its surviving contacts have simultaneous
outward paths to the surviving rim with
other maximal disks allowed as artificial
interiors. The supplies and matchings of
Proposition~\ref{mk:prop:enclosure} hold in
the actual old disk of $F$.
\end{enumerate}
This assertion permits a price comparison
at any one boundary. It does not require
doing the restorations simultaneously.
\end{proposition}

\begin{proof}
Minimum cycles are the boundaries of minimum
cuts separating the indicated face from the
exterior in the edge dual. With positive
tie weights the two shores are connected.
A component containing neither the required
source on its side nor the sink on its
side could be moved to decrease the cut.
The edge cut is therefore a bond, whose
primal edges form a simple cycle. One can
also see this by splitting the even frontier
and selecting an enclosing constituent.
Positive tie weights would forbid a proper
nonempty remainder. A cut edge set fixes
the shore at the source, so the tie rule
gives uniqueness.

Let $A,B$ be the two minimum inner face
sets for $f,g$ respectively. If $f\in B$,
use $A\cap B,A\cup B$ for $f,g$ respectively.
Submodularity of cut capacity and uniqueness
give $A\subseteq B$. The reverse case is
symmetric. Otherwise neither source is
in the other set and the two differences
are feasible. Their cut capacities sum
to at most the old sum, by counting edges.
Uniqueness now forces disjointness. This
proves the open-interior assertion.

Suppose two maximal boundaries $F,G$ have
several components of intersection. In the
closed sphere disk complementary to the
open inside of $F$, the open arcs of $G$
between successive common portions are
crosscuts. Each bounds, on the side missing
the open inside of $G$, a lens with one
arc of $F$. The inside of the latter arc
cannot meet $G$, since points of the open
$G$ would have to approach it in this lens.
These lenses have disjoint interiors.
There are at least two, hence one missing
the designated outside. Replacing either
of its two arcs by the other enlarges the
corresponding disk in $K$. The two strict
minimum comparisons using the same perturbation
would require each arc to have smaller
capacity than the other. This is impossible.

Every enclosing cycle left in $K^*$ was
already in $K$. Hence minimum weight and
\eqref{mk:eq:price} hold, and the genuine
supplies were proved inside $F$ in
Proposition~\ref{mk:prop:enclosure}. Its exterior
paths can use each of the other maximal
holes as an artificial region, since an
entry or exit there uses a surviving contact.
There is no remaining artificial hole outside
their union.

\step{Access after the enlargement}
For two vertices on a minimum boundary,
a lighter path than both boundary arcs in
$K$ is impossible. Closing it by the two
arcs gives two walks, at least one with odd
winding about its target, and both lighter
than the boundary. Thus after removing all
the maximal interiors any walk in $K$ with
ends still present can be rerouted at no
greater weight, replacing each excursion
inside a maximal disk by a lighter or
equal boundary route. Boundaries do not
enter each other's open interiors.

Fix $F$ and an initial hole $f$ that gave
it. Take the $r_F$ suffixes to $f$ in the
artificial linkage of
Proposition~\ref{mk:prop:enclosure}. Use
noncrossing pairings in intervening holes
to draw these suffixes disjointly with
the required end sets. Only for this
argument we may draw an unbounded number
of such pairings on the plane. Extend
the suffixes to a small circle in $f$ in
the cyclic order of their ends. This
gives disjoint crosscuts of the annulus
between that circle and $F$, also at
a contact where a suffix was trivial.
Each surviving red $z$ on $F$ is the end
of one crosscut.

From the corresponding end on the boundary
of $f$ take an old access walk of weight
at most $H_0'=O(\log(p+2))$ from
Lemma~\ref{mk:lem:initial}. Stop at its first
visit to $F$. The walk stays on the
incidences in $K$. It can meet a crosscut
only at a surviving red of the suffix,
since every other open portion lies in
a polygon or an artificial open hole.
A simple walk of this weight visits at
most $H_0'+1$ surviving reds. Starting in
one of the two sectors at the specified
crosscut, it can thus change sector only
$H_0'+1$ times. On $F$ the only surviving
reds are the ends of these crosscuts.
So the first hit of $F$ can be joined
to $z$ along $F$ at weight at most
$2H_0'+10$, including endpoint conventions.
At a shared point already on $F$ the
trivial suffix gives this directly. Follow
the remaining access walk, rerouted off all
the open interiors as above. The total weight
is at most $3H_0'+10$ as required.
\end{proof}
\closingpiece{150pt}
\section{Concentration of the tokens}\label{mk:sec:concentration}

Fix any sufficiently small constant $\eps>0$.
In Section~\ref{mk:sec:location} it will be
chosen from a single-cycle location result.
None of the fixed additive price errors in
the next argument depends on $\eps$. We
will take $e$ sufficiently large after this
choice. A useful single-cycle conclusion
is a contour $F$ in $\ch$ satisfying
\begin{equation}\label{mk:eq:single}
 \mu(\inter F)\ge1-\eps,\qquad m(F)\le c_*+q,
 \qquad |F|\le |Q|+2(c_*+q)
       \quad\text{for every enclosing cycle $Q$ in $\ch$}.
\end{equation}
Here and below $\inter F$ denotes the open
disk, and the cycle itself is allowed as an
enclosure.

\begin{proposition}[One contour or several large regions]\label{mk:prop:concentration}
For sufficiently large $e,L,b$ the following
alternatives suffice for every compatible
optimum.
\begin{enumerate}
\item There is a contour satisfying~\eqref{mk:eq:single}.
\item There is a choice of initial holes for
Proposition~\ref{mk:prop:family} giving at least
two maximal disks, each of mass at least
$\beta$, and their union has mass at least
$1-\eps$. Here $\beta>0$ is fixed after
$\eps$ and before $e$.
\end{enumerate}
\end{proposition}

\subsection{Counting components and their original cuts}

In $H_0$ remove a set $S$ consisting of
$B$, $X$, the neighborhoods in $H$ of
the maximal weak sets from Lemma~\ref{mk:lem:weak},
and all red contacts of the initial holes
of Lemma~\ref{mk:lem:initial}. These have
total order $O(b)$ by the two lemmas.
Discard from this count any remaining blocks
whose seed meets $S$. Together with earlier
losses these are $O(b)$ exceptions, since
the seeds are mutually disjoint. Assign
each other token to the component $K$ of
$H_0-S$ containing its seed. Such a component
is called counted if there is at least one
assignment. We will allow one further
enlargement of $S$ by $O(b)$ positions,
discarding seeds hit and assigning all
remaining ones afresh.

Each counted component has at least three
neighbors, by the $Q$ disjoint original
arms from its entire seed to $B$, valid in
$H_0$. Contract the components and retain
simple incidences with $S$. The plane
bipartite bound gives both $O(b)$ components
and
\begin{equation}\label{mk:eq:degrees}
                  \sum_K |N_{H_0}(K)|\le C_1 b
\end{equation}
for a fixed $C_1$, allowing the stated
enlargement. Also each component has a
\emph{surviving separator}, a set disjoint
from the component in $H$ cutting it from
all surviving ports.
\begin{itemize}
\item With a weak seed use the boundary
of its maximal weak set. Its order is below
$q$ and the component lies inside that set.
\item With a retained strong seed the
component is strictly inside the initial
hole of the seed, since its red boundary
was removed. Open just that one hole in
Proposition~\ref{mk:prop:enclosure} and use
the surviving reds of its minimum cycle
$F$. This cycle contains the initial hole.
The order is at most $b-x+c_*$ by
\eqref{mk:eq:tight}. Every enclosing cycle
of $F$ in $\ch$ is allowed for
\eqref{mk:eq:price}, since it avoids the
only removed open hole.
\end{itemize}
One separator per component suffices.
The sets counted in~\eqref{mk:eq:degrees}
are not assumed to be full components off
their individual separators.

Suppose a counted $K$ is separated from
$B$ by a cut of order $z<b$ in $H_0$,
disjoint from $K$ but allowing ports.
Use the connected component containing
$K$ after the cut. Erase its red incidences
in $\ch$ and use the frontier construction
of Lemma~\ref{mk:lem:frontier}. It gives a
simple enclosing contour of length at most
$2z$. Each assigned seed row is strictly
inside off the pole. Its entire separating
circle is in the closed disk, since its
edges lie in incident polygons and the
closing approaches are in their closures.
Therefore the token enclosed by that circle
is inside as well. This applies even to a
token with no path to the seed. Thus the
assigned mass is at most $2(z/b)^e$ by
\eqref{mk:eq:mass}. For a family with cuts
of order at most $\gamma b$, $\gamma<1$,
use the smaller of each such order and
its original neighborhood in~\eqref{mk:eq:degrees}.
The total mass of the family is at most
\begin{equation}\label{mk:eq:smallmass}
                 2C_1\gamma^{e-1}.
\end{equation}
The enclosures used for different components
can overlap.

\subsection{Many visible payments}

At a vortex a joint linkage of \emph{all}
visible payments to the ports is not assumed.
We use the following plane argument.

\begin{lemma}[Common paid neighbors and a small cut]\label{mk:lem:common}
Let $D_0,D_1$ be nonadjacent disjoint
connected sets of $H$ missing the ports,
with at most $s,2s$ surviving neighbors
respectively. Suppose no cut of order at
most $.99b$ disjoint from $D_0$ separates
it from $B$ in $H_0$. Then
\[
             |N_{H_0}(D_1)|\le .02b+2c_*+6s+2 .
\]
\end{lemma}
\begin{proof}
Let $I$ be their common neighbors in $X$.
Off the two sets there cannot be three
disjoint paths from $I$ to $B$, allowing
trivial paths. Contract both sets and
the three paths, and add an outside vertex
adjacent to the port occurrences. This
would give a plane $K_{3,3}$ minor.
Menger gives a blocking set of size at
most two off both sets. This set, $X-I$
and all surviving neighbors of both sets
together separate $D_0$ from $B$ in $H_0$.
Indeed a path leaving their union for
the last time must now leave through $I$
and would encounter the blocking set.
Thus
\[
                |I|<x+3s+2-.99b .
\]
The first set has more than $.99b-s$
neighbors in $X$ by its own neighborhood
cut. The second has at most
$x-(.99b-s)+|I|$ such neighbors and at
most $2s$ others. Use $x\le b+c_*$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mk:prop:concentration}]
First suppose $x\ge .99b$ and put
$s=b-x+c_*+q+4$. Every surviving separator
above has size at most $s$. Some counted
component has no cut to the ports in $H_0$
of order at most $.99b$ disjoint from
the component. Otherwise~\eqref{mk:eq:smallmass}
and the $O(b)$ exceptional tokens give total
mass less than one. Here $e$ and $L$ are
taken large enough for the two estimates
respectively.

Fix such a component and its surviving
separator $S_0$. Let $D_0$ be its component
in $H-S_0$. It misses all ports, has at
most $s$ surviving neighbors and has no
cut of the stated kind since any such cut
would also work for the smaller set.
Now \emph{include $S_0$ in $S$} and count
again. This permits~\eqref{mk:eq:degrees}
and~\eqref{mk:eq:smallmass} to be used for
components wholly outside $D_0$. In
particular no counted component straddles
the cut. A component outside $D_0$ inherits
a surviving separator $S_1$ of order at
most $s$ from its original component.
Take $D_1$ to be its component in
$H-(S_0\cup S_1)$. It avoids the ports,
is disjoint from and nonadjacent to $D_0$,
and has at most $2s$ surviving neighbors.
Lemma~\ref{mk:lem:common} gives an original
neighborhood of order below $.09b$ for
large $b$, since $s\le .01b+O(1)$.
This cuts off the counted component.
By~\eqref{mk:eq:smallmass}, taking $e$ and
the coefficient $L$ sufficiently large,
mass at least $1-\eps$ is assigned to
seeds in $D_0$.

If $S_0$ came from a weak set, the frontier
of $D_0$ with $X\cup S_0$ removed gives a
contour $F$ enclosing this mass, with at
most $q$ surviving reds and length at most
$2(x+q)$. Use Lemma~\ref{mk:lem:isolate}
at $F$ and every enclosing cycle $Q$ no
longer than $F$. They all enclose the
same required mass. We have
\[
 m(F)\le c_*+q,\qquad
 |F|/2-q\le y(Q)\le |Q|/2+c_* .
\]
If $S_0$ instead came from the minimum cycle
of one initial hole, $D_0$ stays inside
that cycle $F$ since every exit needs a
surviving red on it. Its seed circles
and hence their tokens are enclosed as
before. By Proposition~\ref{mk:prop:enclosure}
we have $m(F)\le c_*$ and
$|F|/2\le y(Q)+r_F\le |Q|/2+c_*$
for every enclosing cycle. This proves
\eqref{mk:eq:single} in both cases.

\step{Fewer visible payments}
Suppose $x<.99b$. Every counted component
with a weak seed has a cut in $H_0$ of
order at most $x+q<.995b$ for large $b$.
Use~\eqref{mk:eq:smallmass} for these and the
exception count, at total mass cost less
than $\eps/3$. The other tokens lie inside
initial holes. Their total perimeter is
at most $C_2 p$ by Lemma~\ref{mk:lem:initial}.
By~\eqref{mk:eq:mass} the mass in holes of
perimeter at most $p/2$ is bounded by
$2C_2(1/2)^{e-1}<\eps/3$ for sufficiently
large $e$. Of the remaining at most
$\lceil2C_2\rceil$ holes discard those
of mass below
\[
                 \beta=\frac{\eps}{4\lceil2C_2\rceil}.
\]
Apply Proposition~\ref{mk:prop:family} with
just the retained holes. Each maximal
disk has mass at least $\beta$ and their
union has mass at least $1-\eps$.
If there is only one, \eqref{mk:eq:price}
is valid for all its enclosing cycles in
$\ch$ since all removed interiors are
inside it. This gives~\eqref{mk:eq:single}
as above. Otherwise the second alternative
holds.
\end{proof}
\closingpiece{150pt}
\section{Joining the two regions or shortening their path}
\label{mk:sec:join}

We will prove in Theorem~\ref{mk:thm:two} that
in the second alternative of
Proposition~\ref{mk:prop:concentration} there
are exactly two maximal disks and their
common boundary is a long path $P$. That
plane argument uses~\eqref{mk:eq:price},
minimum weight and access but none of the
results of this section. Here we use the
two-face description to obtain a \emph{constant}
error bound for the length of $P$ and the
number of exceptional payments.

Write $F,G$ for the boundaries, also using
their names for the closed disks. Let
$A,B'$ be their respective complementary
arms and $W=A\cup B'$ their simple outside
circuit, of mass at least $1-\eps$ inside.
Let $z,z'$ be the ends of $P$. In the
linear case the pole is one of these ends.
Indeed it lies on both boundaries, and
every internal point of $P$ is strictly
inside $W$, off the rim. Throughout this
section \emph{contacts} mean surviving red
occurrences. All paths in the plane avoid
the pole. We may use the supplies of
Proposition~\ref{mk:prop:enclosure} in each
disk. Every opened initial hole is inside
$W$. Thus the outward saturation of $F$
may have artificial passages in $G$ but
uses genuine ordinary routes outside $W$,
and conversely.

\subsection{What two separate linkages imply}

A simultaneous exterior linkage for the two arms would be
more than we are given. The following cut argument specifies
how much can be recovered. Its notation is local to the lemma.

\begin{lemma}[A cut calculation for the two arms]\label{mk:lem:outsidearms}
In a finite graph $E$ take disjoint sets $A,B,D$ and another set
$S$ which may meet them. Write $W_0=A\cup B\cup D$. Let $I$ be a
set of new isolated vertices. For a graph $L$ let $\rho_L(U,V)$
denote the largest size of a vertex-disjoint family of paths from
$U$ to $V$. Endpoints count, and a common endpoint can give a
trivial path. Write $E_B$ for $E$ with $I$ added and $B\cup D\cup I$
made a clique, and define $E_A$ symmetrically. Suppose
\[
 \rho_E(S,W_0)=|S|,\qquad
 \rho_{E_B}(A\cup D\cup I,S)=|A\cup D\cup I|,\qquad
 \rho_{E_A}(B\cup D\cup I,S)=|B\cup D\cup I|.
\]
Put $\nu=\rho_{E-(D\cup S)}(A\setminus S,B\setminus S)$.
Then
\[
 |A|-\rho_E(A,S)\le\nu,\qquad
 |B|-\rho_E(B,S)\le\nu .
\]
For each $V\subseteq S$ with $|V|\le \nu+|I|$,
\[
 \rho_{E_B-(S\setminus V)}(V,A\cup D\cup I)=|V| .
\]
The symmetric assertion holds as well.
\end{lemma}
\begin{proof}
Orient the second linkage from $A\cup D\cup I$ toward $S$ and
stop at first visits to $S$. A path starting in $A$ cannot visit
any other vertex of $A\cup D\cup I$ because every one is a start.
If such a path reaches $B$ strictly before $S$, its prefix to the
first such visit uses only genuine edges of $E$ and avoids $D\cup S$.
The disjoint prefixes number at most $\nu$. Every other path from
$A$ stays in $E$ up to and including its first hit of $S$. This
permits a last vertex in $B\cap S$. Interchange $A$ and $B$ for
the other inequality.

For the subset assertion take $\nu$ disjoint paths in $E-(D\cup S)$
and trim them to have no internal visit to either arm. Add the $|I|$
trivial connections at $I$. Given fewer than $|V|$ vertex failures,
at least one of these connections survives. Also at least one path
from $V$ to $W_0$ in the first linkage survives. It avoids $S\setminus V$
by saturation. A hit in $A\cup D$ suffices. From a hit in $B$ the
clique reaches the $B$-end of the surviving connection, or its sole
vertex in $I$. Follow the connection to the target and erase loops.
Menger's theorem gives the assertion, with the empty request immediate.
\end{proof}

\subsection{A common outer cut}

Open the whole inside of $W$ as one face in
$\ch$. Let $Z$ be a minimum-weight enclosing
cycle and $S$ its $s$ contacts. There are
$s$ disjoint paths from surviving ports
to $W$ by Lemma~\ref{mk:lem:dual}. They visit
every contact of $Z$ once in total, one
per path. Their prefixes and suffixes
give clean outward and inward linkages
there, including trivial paths.

We apply Lemma~\ref{mk:lem:outsidearms} in the following way.
In the closed part between $W$ and $Z$, take the genuine
surviving projection $E$. The two arm sets of that lemma
are the surviving contacts of the \emph{open} arms $A,B'$.
Its set $D$ consists of the surviving junctions, and $I$ of
the surviving red positions strictly internal to $P$, taken as
isolated positions for the cut calculation. A passage through
the opposite disk is represented by a clique on its surviving
contacts. In particular $I$ belongs to either such clique.

\begin{lemma}[Supply or separate access]\label{mk:lem:merge}
At least one of the following holds.
\begin{enumerate}
\item The old inside of $Z$ supplies every
test of $\Pi(D)$ on each ordered selection
of the required contacts of $S$, with
positive leads and no other boundary use.
\item Fewer than $u$ internal reds of $P$
survive. Apart from at most $u+2$ contacts
on each arm, all its contacts have simultaneous
disjoint paths to surviving ports in the
closed exterior of $W$, with no other visit
to their own arm. The two systems are
separate.
\end{enumerate}
\end{lemma}
\begin{proof}
The inward paths from $S$ supply the first saturation in
Lemma~\ref{mk:lem:outsidearms}. For the second, take the outward
linkage from $F$ in Proposition~\ref{mk:prop:family}, stopping
each path on its first hit of $Z$. It cannot revisit a contact
of $F$ since all such contacts are starts. Until that first
hit the only artificial passages needed are through $G$.
Replace these by edges of its clique. A start already on $Z$
gives a trivial path. Interchanging $F,G$ gives the third
saturation.

Let $\nu$ have the meaning in Lemma~\ref{mk:lem:outsidearms}.
If $\nu+|I|\ge u$, any subset of at most $u$ surviving contacts
of $Z$ can be linked inward to $F$ without another visit to $Z$,
using the clique of $G$. Stop on first reaching $F$.
Shorten repeated passages through the clique and pair
entrances with exits noncrossingly as in Lemma~\ref{mk:lem:boundedlink}.
At most $2u$ positions of $G$ are needed, so the genuine matching
of Proposition~\ref{mk:prop:enclosure} suffices. It avoids all other
boundary positions of $G$. No new visit to $Z$ or $F$ occurs. The resulting paths
meet the two boundaries in order, cyclically or in the slit strip. Extend a
supply in $F$ along these paths. A trivial path needs no extension
as the supply already has a positive lead. This gives item~1.

Otherwise $|I|<u$ and at most $\nu<u$ open contacts of each
arm are lost in passing to genuine paths in $E$. Use the
prefixes in the proof of Lemma~\ref{mk:lem:outsidearms}. They
stop on first visits to $Z$ and have no other hit on their
own arm. Discard the two junction starts if present.
Continue from $S$ by its clean outward linkage. A position
of $W$ outside the open $Z$ lies on $Z$, so saturation
precludes any further visit there. A hit on the opposite arm
at the joining point is harmless. This is item~2.
\end{proof}

\paragraph{A small example of the second alternative.}
For the routing issue alone let $F,G$ be
two triangular holes with red contacts
$\{a,a',x\}$ and $\{b,b',x\}$ sharing
the two incidences at $x$. Use ordinary
edges $ab,a'z,za$ and take $a',b'$ as
the two outer ports. To see the sphere
presentation, draw three internally disjoint
paths $sxt$, $sabt$ and $sa'b't$ with the
first between the other two. In the face
away from $x$ draw $aza'$ and use $s,t$
as the two star centres. Take the polygon
of the ordinary edge $a'b'$ as outside.
Erase $x,z$. With the second
hole available as a clique, $a$ reaches
$b'$ via $b$, while $a'$ is already a port.
The symmetric routing works with the first
hole available. With both interiors removed
the edge $ab$ is isolated. Thus we cannot
just combine the two separate saturations
and assert full exterior access. In this
example $ab$ itself is a connection.
This illustrates the local routing question,
without any mass or optimality assumption.

\begin{lemma}[Returning to one contour]\label{mk:lem:merged}
Item 1 of Lemma~\ref{mk:lem:merge} gives
\eqref{mk:eq:single}.
\end{lemma}
\begin{proof}
Use $Z$ itself. For any $Q$ enclosing $Z$
take a minimum-weight cycle $Z'$ enclosing
$Q$ with $s'$ contacts, so $s\le s'\le r_Q$.
Take the suffixes of the $s$ genuine
rim-to-$Z$ paths from their last visits
to $Z'$. They retain $s$ designated
contacts there. The bounded selections
from these can be continued to the supplied
tests in $Z$. Independently all contacts
of $Z'$ have clean outward linkage. Use
Lemma~\ref{mk:lem:restore} to get
\[
           m(Q)\le s'-s+c_*,
       \qquad y(Q)+s\le |Q|/2+c_* .
\]
With $Z'=Q=Z$ this bounds $m(Z)$ by $c_*$.
Counting the charged red positions of $Z$, $|Z|/2-s\le y(Q)$ for every
enlargement. The mass bound follows from
that of $W$.
\end{proof}

\subsection{Moving the common path}

\begin{lemma}[Bounded excess]\label{mk:lem:excess}
In item 2 of Lemma~\ref{mk:lem:merge} there is
a fixed $c_2$ such that in the closed disk
of $W$ in the known refinement
\begin{equation}\label{mk:eq:excess}
 |P|\le \dist_{W,+}(z,z')+c_2,\qquad
 m(W)\le |P|/2+c_2 .
\end{equation}
Every internal red of $P$ except at most
$u$ can be matched to a distinct true payment
strictly inside $W$. At an ordinary position
use itself, and at a charged centre one
payment from its own packet. All but constantly
many of the payments counted by $m(W)$ are
matched.
\end{lemma}
\begin{proof}
Take a shortest path of $\full$ between
$z,z'$ in the closed $W$. By
Lemma~\ref{mk:lem:mapdist} obtain a path of
$\ch$ at cost at most four more. In each
old polygon wholly inside $W$ replace any
interior passage between old corners by
a no longer perimeter route as in that
lemma. There is no new endpoint strictly
inside such a polygon, since the ends of
the path are on $W$. In polygons cut by
$W$ retain only the selected rays. Their
centres are on $W$. Erase loops. The new
simple path $Q$ is in the closed $W$,
has no strictly interior auxiliary red and
satisfies
\[
                   |Q|\le \dist_{W,+}(z,z')+4.
\]

Pay every ordinary red on $Q$ including
ordinary ends, at cost at most $|Q|/2+1$.
Pay also the exceptional arm contacts of
Lemma~\ref{mk:lem:merge} and keep every boundary
packet and old exterior erasure. Pay the
extras and a real pole. In the vortex case
buy the crossing names at both ends of the
sector of $W$, and at the old and the new
division of its order. There are just two
such additional breaks. The simple path
begins at the hub in that case and can
never revisit it. A path following an arm
at the pole may give an empty sector on
one side. All purchases other than those
on $Q$ cost a fixed amount.

Restore the open inside of $W$ with these
purchases. We detail the resulting two
parts because the new path may have many
contacts with the old arms. Give each open
selected face in $W$ its winding parity
with respect to the closed walk on $A$
and the reverse of $Q$, treating the
exterior as zero. Across an internal edge
the color changes just at the edges of
$Q$. On an arm edge away from $Q$ the
inner color is one on $A$ and zero on $B'$.
Every remaining ordinary vertex off $Q$
has just one inside color by rotation, and
a remaining arm vertex has its arm's color.
At a used ray through a centre on $W$
the private portions have already been
divided by Lemma~\ref{mk:lem:divide}. The
same assignment to subfaces works for
$Q$, since it uses no interior rays of
a whole restored polygon. In the vortex
the colors of its indices change at most
once within the sector at the hub, and
the purchased crossing names separate
the indicated portions. Thus there are
two actual inside graphs meeting the
exterior only at surviving occurrences
on their respective arms. They are separate
before gluing equal public names. Each
is a subgraph of the native graph with
the indicated erasures. Neither needs a
private vertex of the other.

\step{Two records in one old graph}
Let $T$ be the remaining actual exterior, retaining as vertices all
surviving names on the two arms, even those with no remaining exterior
edge. Write $J_A,J_{B'}$ for the two proposed inside graphs
\emph{before} identifying equal occurrences. Their contact sets
consist of the remaining occurrences on their respective arms. The
two junctions are absent. All occurrences erased by paying at any
one occurrence of a name are absent as well. Assign each surviving
arm vertex to its own side and use the map from occurrences to names
for gluing. An edge between two retained names may be assigned just
once. Additional isolated contact vertices in a proposed piece are
harmless. The gluing gives the restored graph.

We check Lemma~\ref{mk:lem:manycollars} with both lists equal to
$\Pi(D)$. Fix one arm and an inner rooted minor of its proposed piece
on a selected set of contacts. Those positions have disjoint routes
to distinct ports by item~2 of Lemma~\ref{mk:lem:merge}. The routes avoid the open $W$ and never visit another contact
of their own arm. A route can meet the opposite arm. That position
has no use by the proposed piece of the first arm in the unglued
drawing. In particular at any society vertex a use across one of
the sector cuts was removed by name. A position with a confined
vortex role has its own spoke on that same side. The assigned
portions of a cut polygon cannot be used by a route and the inside
piece simultaneously.

Thus the rooted minor and the extensions from its selected contacts
coexist in the unglued native graph of $D$. Their positions have the
prescribed order, by disjointness in the annulus or the rectangle
obtained by cutting at the pole. This uses just the projection for
the outward paths. On the outer boundary add the free collar for
the proposed output record and contract along the extensions. This
witnesses membership in $\Pi(D)$. Do the check for the second arm
separately. The two checks need not use disjoint systems of outward paths.

If restoration caused a violation, first obtain \emph{both} abstract
records by Lemma~\ref{mk:lem:manycollars}. For each one use the old
supply on its respective face at the indicated outer positions.
The two supplies, apart from their final names, are disjoint from
each other and from $T$. Here are the reasons by kind of vertex.

\begin{itemize}
\item At ordinary positions they avoid the entire common path and
all arm positions other than their designated ends. The interiors
of the two disks are disjoint. Repeated ordinary names occur only
on the original rim, which cannot enter the open interior of either
disk. At the designated ends stop the positive leads before the
names themselves.
\item The old packet at every divided polygon is still paid in the
old graph. Each surviving private component was assigned to just one
subface. This applies also to a polygon divided by the common path,
even if the proposed new graph has restored that whole polygon.
The old routes use only their assigned portions.
\item Each nonordinary vortex use by a supply is confined to its
own inner block in the \emph{original} order of bags. The two blocks
have disjoint sectors. A society vertex used in this way has its
ordinary position in that same block. Conversely an ordinary vertex
used strictly inside cannot be needed through a confined role on
the other side. An exterior use of an inside vertex through an
unconfined role crosses an end of the sector of $W$ and has been
erased in $T$. The extras are absent.
\end{itemize}

All material of $T$ survives in the old graph. Corollary~\ref{mk:cor:oldrecords}
therefore gives a violation there, a contradiction. The argument
also works when a record has no outer root, or when a forbidden
graph is disconnected.

The comparison is feasible, so optimality
gives
\[
          m(W)\le |Q|/2+O(1)
                 \le \dist_{W,+}(z,z')/2+O(1).
\]
At least $|P|/2-u-1$ of its internal
positions are charged reds by the second
alternative of Lemma~\ref{mk:lem:merge}.
Each lies strictly inside $W$, with a
whole packet there if it is a centre.
They give distinct actual payments.
Since $\dist_{W,+}(z,z')\le |P|$, the
two estimates prove all assertions.
\end{proof}

\paragraph{Why the boundary packet stays erased.}
Consider one triple with roots $i,j,k$ and
two private vertices each adjacent to all
three roots. When both private vertices
are paid, the selected map has three
quadrangles at the centre $x_0$.
For a local example with distinct blue
corners take the union of the two
quadrangles at $i$ and $j$. Its outside
cycle goes through $x_0$. The single
incidence from $x_0$ to the blue corner
between $i$ and $j$ is a dividing path
with no ordinary red on it. The two roots
can remain on different arms. Restoring
even one of the two private vertices
would join them again. This is why we
restore whole inside polygons but keep
the payments of a group divided by the
outside cycle.

In particular the estimate of Lemma~\ref{mk:lem:excess}
is a constant additive
bound, including on the number of vortex-only
payments left unmatched. The logarithmic
access estimate will be used only to find
where to run the bounded-excess calculation.
\clearpage
\section{Locating the inside of one curve}\label{mk:sec:location}

The only inputs for this plane graph result are the map,
its tokens and the constants. The intended application
is to $\full$ with the excess in~\eqref{mk:eq:single}.
The constants $d,L$ here denote a local excess and a density
factor. In the application the latter is two.

Let $\Gamma$ be a connected plane multigraph with outer face $o$ of length
$p$. The graph may have parallel edges. There are $t$ tokens in bounded
faces, with multiplicity allowed. Write $\mu(S)$ for the fraction of tokens
in a set of faces $S$. Use the edge dual $G$, retaining multiplicities, and
let $c(S)$ count the edges of its cut. A \textbf{source side} contains $o$.
For a fixed nonnegative integer $d$, call a connected source side $Y$
admissible if
\begin{equation}\label{mk:eq:admit}
 c(Y)\le c(T)+d \qquad (o\in T\subseteq Y).
\end{equation}
Condition \eqref{mk:eq:admit} says that moving its boundary out toward the rim
cannot save more than $d$ edges. The variable $T$ need not be connected.
The exterior faces of a simple enclosing cycle satisfy the connectivity
condition. In that case testing \eqref{mk:eq:admit} on enclosing simple cycles
suffices. Indeed a boundary of the smaller source set separates the
connected face set of the open disk from $o$, and splits into cycles at
least one of which encloses the disk.

Assume a density inequality
\begin{equation}\label{mk:eq:dense}
 \mu(S)\le L\left(\frac{c(S)}{p}\right)^e
        \quad\text{if }o\notin S,\quad c(S)<p,
\end{equation}
for a constant $L\ge1$. It suffices to test simple cycles. Decompose the
boundary of $S$ into cycles, use parity and superadditivity. No lower bound
on the diameter of a face or its dual distances is assumed.

\begin{theorem}[Locating the inside of a single contour]\label{mk:thm:loc}
Fix $d,L$ and a desired error $0<\eta<1$. There are constants
$\varepsilon>0$ and $e_0$ such that for $e\ge e_0$ and $p$ sufficiently
large, in deterministic polynomial time one can find a set $Z$ of faces
with
\[
                o\in Z,\qquad c(Z)\le 2^d p,\qquad \mu(Z)\le\eta
\]
which is connected in the edge dual and contains the exterior
of every simple cycle whose exterior $Y$ is
admissible and has $\mu(Y)\le\varepsilon$.

\end{theorem}
In particular no special point inside all the cycles has to be supplied,
and the cycles can be far from the rim. If an input has no need of the
density check, the algorithm can still compute and verify its output
bounds, with the guarantee above on the stated inputs.

\subsection{Unions of source sides}\label{mk:sec:union}

The following stronger form will also handle a growing
additive error in a second location algorithm. Let $G$
be a finite connected undirected multigraph with positive
integral edge capacities and distinct terminals $o,t$.
A source side contains $o$ and omits $t$. Let $\lambda$
be the minimum cut capacity between them.

\begin{lemma}\label{mk:lem:push}
For an integer $d\ge0$, a connected source side $S$
with connected complement can be found using at most
$d+1$ minimum cut computations such that
\[
 c(S)\le 2^d\lambda ,
 \qquad Y\subseteq S\quad\text{for every connected
 source side $Y$ with }c(Y)\le\lambda+d .
\]
No capacity increases by more than $d$.
\end{lemma}
\begin{proof}
Let $c_0=c$ and take the inclusion-largest minimum
side $S_0$. At step $i$ add one to the capacity
of each edge of the cut of $S_i$, giving $c_{i+1}$.
Take as $S_{i+1}$ the largest minimum source side
for $c_{i+1}$ among those containing $S_i$. Contract
the forced set and use the vertices unable to reach
the sink in the residual graph of a maximum flow.
Both shores are connected by positivity and induction,
since the forced set is connected. Then
\[
      c_{i+1}(S_{i+1})\le c_{i+1}(S_i)\le2c_i(S_i).
\]

For any connected $Y$ as in the lemma track
$g_i=c_i(S_i\cup Y)-c_i(S_i)$. This is nonnegative,
and positive unless $Y\subseteq S_i$ by largestness.
Initially $g_0\le d$ by submodularity, using
$c_0(S_0\cap Y)\ge\lambda$.
If $Y\not\subseteq S_i$, put $A=S_i\cup Y$,
$B=A\cap S_{i+1}$. For $R\supseteq S_i$ write
$m(R)$ for the number of edges from $S_i$ to
$R-S_i$, one per edge independently of capacity.
We have
\[
       c_{i+1}(R)-c_{i+1}(S_i)=c_i(R)-c_i(S_i)-m(R).
\]
Submodularity gives
\[
\begin{aligned}
 g_{i+1}&\le c_{i+1}(A)-c_{i+1}(B)\\
        &=g_i-\bigl(c_i(B)-c_i(S_i)\bigr)
              -\bigl(m(A)-m(B)\bigr).
\end{aligned}
\]
Both subtractions are nonnegative. If $B$ strictly
contains $S_i$, the first is at least one by
largestness at the preceding step. Otherwise
the second is at least one by connectedness of
$Y$. Thus $g_d=0$ and $S_d$ contains every such
$Y$. Its original capacity is at most its
final capacity, proving the statement.
\end{proof}

The exponential factor is sharp already on a
plane unit-capacity multigraph. Take a source
edge into a binary tree with $d$ successive
branchings, identifying all leaves to the sink.
Including the internal vertices of any single
root-to-leaf path costs $d+1$ edges in the cut.
Together they force all but the sink, giving
$2^d$ edges at original minimum value one.

\begin{lemma}\label{mk:lem:unions}
In a connected positive integral capacitated
multigraph with one designated source $o$, the
cut of the union of any $n\ge1$ connected
source sets satisfying~\eqref{mk:eq:admit} has
capacity at most
\[
               \min\{2^d c(\{o\}),\, c(\{o\})+nd\}.
\]
\end{lemma}
\begin{proof}
The second bound follows by adding sets one
at a time starting with $\{o\}$ and applying
submodularity with their intersections. For
the first bound let $U$ be the union and assume
it is proper. Contract the complement to a
sink. Take a connected minimum source side
$S$ of capacity $\lambda\le c(\{o\})$. For
each member $Y$, submodularity gives
\[
             c(S\cup Y)\le\lambda+c(Y)-c(S\cap Y)
                            \le\lambda+d.
\]
These unions are connected and avoid the
sink. Lemma~\ref{mk:lem:push} covers them all
by a source side of capacity at most $2^d\lambda$,
which must then be the whole $U$.
\end{proof}

\begin{lemma}[Exclusive portions]\label{mk:lem:exclusive}
Return to a map satisfying~\eqref{mk:eq:dense}.
Suppose for every subfamily of size $n\ge1$
in a finite family of face sets the cut size
of its union is bounded both by
\[
              A p + A n \log_2(p+2)
               \qquad\text{and}\qquad (p+2)^M,
\]
for fixed $A,M$. Suppose $o$ is in every member
or in none. For every $\eta>0$ there is a
$\beta>0$ such that if the mass of each member
is at most $\beta$, the union has mass at
most $\eta$ for sufficiently large $e,p$.
\end{lemma}
\begin{proof}
Keep a minimal subfamily with the same union.
With $n\ge2$ remaining members let $E_i$ be
the part in member $i$ alone. These sets are
nonempty and omit $o$. We have
\[
             \sum_i c(E_i)\le
                4\min\{Ap+An\log_2(p+2),(p+2)^M\}.
\]
Indeed include each member independently with
probability $1/2$. An edge leaving an exclusive
part crosses the random union with probability
at least $1/4$. One joining two exclusive parts
has probability $1/2$ and is counted twice.
Take expectations. Connectedness of the dual
implies $n\le4(p+2)^M$.

Remove a member with least $c(E_i)$ and continue
to a fixed $m>16A+1$ members. Each remaining
member keeps at least its original exclusive
part. At stage $n>m$ the mass lost is at most
\[
       L(8A/n)^e+L\bigl(8A\log_2(p+2)/p\bigr)^e .
\]
Indeed the least order divided by $p$ is at most
the larger base, below one. The first sum over
$n>m$ is less than $\eta/3$ for large $e$.
The second sum is $o(1)$ for $e>M+1$ by the
polynomial bound on $n$. Take $m\beta<\eta/3$.
This proves the assertion. The random choice
was only a counting argument.
\end{proof}

For fixed $d$ the families of admissible
connected source sides satisfy these two cut
bounds by Lemma~\ref{mk:lem:unions} with $c(\{o\})\le p$.
Choose $\beta$ as in Lemma~\ref{mk:lem:exclusive}.
It remains to cover all relevant exterior sides
without enumerating the sides themselves.

\subsection{Two facts about paths}

The first fact does not need the ends of a path to be on the outside face.

\begin{lemma}[Perimeter and levels on one face]\label{mk:lem:nearpaths}
In a plane graph with unit lengths take the union $P$ of a
nonempty family of simple $a$--$b$ paths of length at most
$\ell+d$, where $\ell=\dist(a,b)\ge1$ and $d$ is a nonnegative
integer. Any one face of $P$ has perimeter at most $2^{d+1}\ell$,
counting bridges twice. On that face at most
$2^{d+1}(2\lfloor d/2\rfloor+2)$ distinct vertices other than
the ends have any specified distance from $a$. Distances are
measured in the original graph.
\end{lemma}
\begin{proof}
Cut the sphere open along a shortest $a$--$b$ path $R$ in
$P$ itself. Write $m=|R|$ and $q=\ell+d-m\ge0$. The two copies
of $R$ bound a disk of perimeter $2m$. Internal vertices of
$R$ have two copies and the ends stay single. Each old face
retains its incidences. Add an outer face $o$ and work in the
edge dual. Fix the face $f$ being measured.

A segment $Q$ of a generating path between consecutive visits
to $R$, using no edge of $R$, is a crosscut. If its ends have
indices $i,j$ on $R$, then $|Q|\le |i-j|+q$, by replacing
this segment by the corresponding subpath of $R$. Take the
side missing $f$, with rim arc $I$, and let $Y$ consist of
$o$ and the faces on that side. It is connected. For every
$o\in T\subseteq Y$ the even primal frontier of $T$ contains
the complementary rim arc. Removing this arc leaves a path
between the ends of $Q$, possibly with other edges. After
gluing back this path has length at least $|i-j|$. Hence
\[
       c(Y)=2m-|I|+|Q|\le 2m-|I|+|i-j|+q\le c(T)+q .
\]
Every nonrim edge incident with $f$ is on such a crosscut.
Its opposite face is in the corresponding $Y$. For a rim
incidence the opposite face is $o$. Thus the union of all
these sides and $\{o\}$ omits $f$ and contains every neighbor
of $f$. By Lemma~\ref{mk:lem:unions} its cut has order at most
$2^q(2m)$. This counts every incidence of $f$, since the
crosscuts separate their two sides. Finally
$m\le 2^{m-\ell}\ell$ for integers $m\ge\ell\ge1$.

Fix a level $j$ with vertices to count and put $r=\lfloor d/2\rfloor$.
A witness has at most $r$ drops in distance from $a$, since each
drop costs two units of excess. In particular $j\le\ell+r$.
Take one witness through each chosen vertex. Let $A,B$ be the
unions of their initial and final segments of respective lengths
\[
           \alpha=\max(0,j-r-1),\qquad
           \beta=\max(0,\ell-j-r-1).
\]
These connected sets have levels at most $\alpha$ and at least
$\ell-\beta$ respectively, with
$1\le m_0=\ell-\alpha-\beta\le 2r+2$. Each witness visits its
chosen vertex after its last $A$ and before its first $B$.
Otherwise there are too many drops, or a repeated end when one
segment length is zero. Contract $A$ and $B$ separately and
keep the trimmed witnesses between them. Their lengths are at
most $m_0+d$ and their union has terminal distance at least
$m_0$ by the levels. The chosen vertices are still on one face,
as seen by first joining them to a new vertex in the old face
and removing it last. The perimeter argument with lower bound
$m_0$ gives at most $2^{d+1}m_0$ such vertices.
\end{proof}

For computing the undirected union of all paths under a length cap,
one can test each edge $xy$ separately. Remove that edge and find
a minimum-cost flow of two units from $\{a,b\}$ to $\{x,y\}$ in
either pairing, with unit vertex capacities including terminals
and unit edge lengths. Each source supplies one unit and each
sink receives one, allowing a trivial path at a shared terminal.
An integral minimum flow gives two disjoint paths. The edge is
usable precisely when their total length plus one fits the cap,
by cutting or joining at that edge. This works after any local
vertex and end-incidence restrictions as well.

\begin{lemma}\label{mk:lem:lens}
Let $F$ be a simple cycle with admissible exterior, and $a,b$ two of its
vertices. There is a simple path from $a$ to $b$ in the closed disk of $F$
of length at most $\operatorname{dist}_\Gamma(a,b)+d$.

\end{lemma}
\begin{proof}
Take a global shortest path. For each excursion into the exterior, use the
arc of $F$ bounding with the excursion the exterior lens which does not
contain $o$. The interiors of the lenses are nested or disjoint. Indeed the
exterior is a disk on the sphere, and the excursions are disjoint proper
arcs except for possible common endpoints. Choose the sides away from the
fixed point in $o$. Every chosen boundary arc on $F$ lies in one of the
maximal such arcs. Moving the exterior boundary past all the maximal lenses
at once gives a source subset as in \eqref{mk:eq:admit}. Its cost is at most
the length of $F$ minus the sum of the maximal arc lengths plus the sum of
the corresponding excursion lengths. The arcs have disjoint interiors, and
touching ends do not affect edge counts. Thus the sum of these arc lengths
exceeds that of the corresponding excursions by at most $d$.

Replace every exterior excursion by its boundary arc, then erase loops. The
resulting simple path uses only the original non-exterior steps and the
union of the maximal arcs. Its length is at most the original distance plus
$d$.
\end{proof}

\subsection{A polynomial family of large inner sets}\label{mk:sec:lists}

\begin{proof}[Proof of Theorem~\ref{mk:thm:loc}]
Choose $0<\gamma<1$ sufficiently small in terms of $d$. For every relevant
cycle $F$, we can pick distinct sample vertices around it so that the arcs
between them have length at most $\lfloor\gamma p\rfloor$, and their number
is at most $h=O(1/\gamma)$. Indeed $|F|\le p+d$ by \eqref{mk:eq:admit}. There
are at least three vertices to use for large $p,e$, since a short cycle
cannot carry mass at least $1-\varepsilon$ by \eqref{mk:eq:dense}. Enumerate
all ordered lists of three to $h$ distinct vertices with successive
distances at most $\gamma p$, including the closing pair.

For each list form the closed walk $Q$ from fixed shortest paths between
the successive vertices. For each such pair separately form the union $P_j$
of all simple paths of excess at most $d$. Delete from consideration the
faces of $\Gamma$ in any bounded face of any $P_j$. Of the remaining
bounded faces keep those with odd winding for $Q$, obtaining a set $T$.
Keep the list only if
\[
                                   \mu(T)\ge 1-\beta .
\]
Parity and these face sets can be found in the edge dual. Common vertices
and repeated traversals do not affect the mod-two calculation.

For a list sampled from $F$, \textbf{every face of $T$ is in $F$}. Indeed
choose by Lemma~\ref{mk:lem:lens} a path inside $F$ for each successive pair
and concatenate them to obtain $Q'$. Each replacement changes parity only
in bounded faces of its own $P_j$, since the two paths lie in that union.
The walk $Q'$ is inside $F$. This proves containment even though $Q$ need
not be inside $F$.

Moreover the list passes the mass test. The parity change from $F$ to $Q$
costs at most $hL(2\gamma)^e$ in mass by \eqref{mk:eq:dense}, since each
replaced arc and its direct path have total length at most $2\gamma p$. The
union of all bounded faces of each $P_j$ has edge boundary at most
$C_d(\gamma p+1)$ by Lemma~\ref{mk:lem:nearpaths}, with $C_d=2^{d+1}$. Hence the further loss is
at most $hL(2C_d\gamma)^e$ for sufficiently large $p$. Take $\gamma$ so
both bases are less than $1/2$, then take $e_0$ so the sum is less than
$\beta/2$, and $\varepsilon\le\beta/2$. These choices are compatible with
Section~\ref{mk:sec:union}.

\paragraph{Computing the union.}

For each retained $T$, contract its vertices in $G$ to a sink. Let
$\lambda$ be the minimum cut from $o$ to that sink. List a family of
connected source sides avoiding $T$ of order at most $\lambda+d$ which
covers \textbf{every} connected such side of that order or smaller. Here
coverage means containment in the union. For completeness, the following
enumeration suffices.

Begin with the inclusion-largest minimum source side. At a node with side
$R$, for each edge leaving $R$ with other end $v$ different from the sink,
take the inclusion-largest minimum side containing $R\cup\{v\}$, by
contraction, and keep this child only within the order cap. The sides are
connected and the minimum strictly increases at a child. There are at most
$d$ levels below the root. To follow a connected side $Y$ of order at most
$\lambda+d$, maintain $c(R\cup Y)\le\lambda+d$. This holds at the root by
submodularity. If $Y$ is not contained, use an edge of $Y$ leaving $R$. The
intersection of the new side and $R\cup Y$ contains the forced vertices and
has order at least the new minimum. Submodularity proves the invariant
again. Strict increase guarantees eventual containment. This is the
fixed-excess form of Lemma~\ref{mk:lem:push}.

Every enumerated source side satisfies \eqref{mk:eq:admit}, since its source
subsets also avoid $T$. It has mass at most $\beta$. For a relevant cycle
with this list from Section~\ref{mk:sec:lists}, let $Y$ be its exterior. It
avoids $T$. If $S$ is the root minimum source side then $c(S\cup
Y)\le\lambda+d$ as in Lemma~\ref{mk:lem:unions}, so the enumeration covers
$Y$. Take $Z$ to be the union of all enumerated sides for all retained
lists, including $\{o\}$ as well. Lemmas~\ref{mk:lem:unions}
and~\ref{mk:lem:exclusive} give both bounds of Theorem~\ref{mk:thm:loc}. All
exponents of the algorithms are constant for the chosen data.
\end{proof}
\closingpiece{150pt}
\section{Finding paths with logarithmically many exceptions}
\label{mk:sec:crest}

Here the extension from a fixed number of exceptions
to $O(\log p)$ is essential. We use the distance
labels and geometric part of the crest argument of
Koana and Kumabe~\cite[Section 6]{mc:planarkernel}, giving the
details for our setting. The search will use
weighted matching in place of enumeration of
the exceptional positions.

Let $\Gamma$ have a simple outer rim of length $p$,
and use~\eqref{mk:eq:dense} with density factor two.
Fix two distinct rim vertices $l,r$ and a rim
interval $I$ from $l$ to $r$ of length $m\le p/10$.
Copy $I$ just outside as $I^+$, retaining its length,
and similarly copy the complementary arc as $J^+$.
These copies meet the old drawing only at the two
ends. For a simple old $l,r$-path $P$ the closed
disk between $I^+$ and $P$ is its \emph{base side}.
It includes $I$. Its mass is measured on old
bounded faces only. A copied interval does not
decrease distances between old vertices.

A \emph{crest} with cap $h$ is such a path of length
at most $p/10$, with the edges labeled left, right
or exceptional. At most $h$ are exceptional.
All left edges precede all right edges. Require
each of the two functions on the successive path
positions, the number of left edges already passed
and the number of right edges still to come, to
be $1$-Lipschitz for distances in the base side.
The two total counts $L_P,R_P$ are at most $m$.

\begin{theorem}[A small union of base sides]\label{mk:thm:crest}
Suppose $h\le K\log_2(p+2)$ with fixed $K$.
One can compute in deterministic polynomial time
a union of old bounded face sets containing the
old base sides of all these crests. Its cut in
the old edge dual has size polynomial in $p$.
It is connected through the outside, meaning
that adding the exterior gives a connected set.
For any fixed $\eta>0$, the union has mass at
most $\eta$ for sufficiently large fixed $e$
and sufficiently large $p$.
\end{theorem}

\subsection{The two label facts}

We recall the proofs of~\cite[Lemmas 17--18]{mc:planarkernel}. The
geometric assertions apply separately for
every value of the cap. Number the vertices of
a boundary path in a disk by $0,\ldots,n$.
For a split position $a$ the labels
\[
             g(i)=\min_{j\ge\min(i,a)}\dist(0,j)
\]
are nondecreasing and $1$-Lipschitz for distances
in the disk. Indeed for $i<j$ with $i<a$
choose a minimizing position $z\ge i$.
If $z\ge j$ the values agree. Otherwise a
shortest path from $0$ to $z$ must meet one
from $i$ to $j$ by alternation or a common
end. Thus $g(j)\le\dist(0,j)\le g(i)+\dist(i,j)$.
The labels are constant beyond $a$.
Mark the unit increases as left edges and
use the reversed construction from $n$ for
right edges. Consequently if the distance
from each end to the opposite arm of a path,
including the split point, is at least its
own arm length minus a deficit, the sum
of the two nonnegative deficits bounds the
number of exceptions needed.

For a crest maximal by inclusion of the base
side, every excursion on the opposite side
with two distinct ends on the crest and
otherwise missing it is strictly longer than
the bypassed segment. To check this, failure
gives a shortest $l,r$-path in the closed
opposite side using old edges and different
from the crest. It visits the old path in
order by nonalternation in that side. Take
a proper excursion $Q$ of this shortest
path between $x,y$. It is shortest in the
lens it adds and no longer than the segment
bypassed, since that segment was available.

Label the old segment in the lens by $g$
from $x$ with the split at $y$. It increases
from zero to $|Q|$ by zero or unit steps.
Extend the label to $Q_j$ by its position
$j$ from $x$. This is $1$-Lipschitz on
the combined boundary in the lens metric.
Indeed $g(i)\le\dist(x,i)\le j+\dist(i,Q_j)$.
For the other direction a shortest path
from $x$ to a minimizer for $g(i)$ meets
one from $i$ to $Q_j$, giving
$j\le g(i)+\dist(i,Q_j)$. Keep the old edge
designations on the segment only at the
unit increases of $g$, transferring them
to $Q$ in order. Elsewhere keep the old
designations. On the old base side the
corresponding counts, ignoring the removed
designations, have only decreased their
absolute differences. On the lens boundary
the counts are functions of $g$ changing
by at most one per unit. They agree on
the old segment. Splitting paths between
the two regions proves the required bounds
on the new base side. No new exceptions
are needed and the path is no longer,
contrary to maximality. It follows also
that at a maximal crest the two Lipschitz
conditions hold for full graph distances.
A shortest path between two crest vertices
cannot have a proper outer excursion.

\subsection{A mass estimate for a larger cap}

We bound the union of all maximal base sides
at cap $h'=3h$. In the enlarged disk take
the edge dual crossing only old edges, with
$s,t$ the two strip faces at $I^+,J^+$.
This dual is connected by transverse arcs.
Every source set containing $s$ but missing
$t$ has cut edges containing a primal $l,r$-path.
Count the transitions of its colors around
each vertex. Only at $l,r$ do the two end
colors differ. The cut of a base side is
its path.

For maximal disks $A,B$ with the subscripts
now indicating their paths, we have
\begin{align}
 c(U)&\ge c(A) &&(U\supseteq A,\ t\notin U),\label{mk:eq:outsidecut}\\
 c(A\cap B)&\ge\min(L_A,L_B)+\min(R_A,R_B).
                    \label{mk:eq:intersectcut}
\end{align}
A transition path for $U$ cannot enter the
open $A$. Split it at visits to the boundary
path of $A$ and use the excursion inequality.
For the intersection each transition edge
is on one of the two crests. Both its ends
have full distance from $l$ at least the
left minimum, or both have distance from
$r$ at least the right minimum, by splitting
that crest between the two kinds of counted
edges. A transition path therefore has a
vertex satisfying both bounds. For a zero
minimum use the corresponding endpoint,
applying the other label to the full crest.
This proves the two inequalities as in
\cite[Section 6.2]{mc:planarkernel}.

For $R_B\le R_A$ and $U\supseteq A$ omitting
$t$, submodularity first on $U,A\cup B$
and then on $A,B$, using
\eqref{mk:eq:outsidecut}--\eqref{mk:eq:intersectcut},
gives
\[
  c(U\cup B)-c(U)\le c(A\cup B)-c(A)
                  \le (L_B-L_A)_++h',
       \qquad x_+=\max\{x,0\}.
\]
Take any $n$ maximal disks. Use one
representative per coordinatewise maximal
pair of counts, sorted by increasing left
and decreasing right count. For their union
$U_0$ the left increments telescope, giving
\[
             c(U_0)\le2m+\min(n,m+1)h'.
\]
Each remaining addition costs at most $h'$
since some representative dominates its two
counts. Hence for the whole union $U_1$ we
have $c(U_1)\le2m+nh'$.

Minimize the cut between $U_0$ and $U_1$,
contracting $U_0$ to the source and the
complement of $U_1$ to the sink. A connected
minimum side joined with any one disk is
connected and has cut at most the minimum
plus $h'$. Lemma~\ref{mk:lem:push} covers
all such sets at once. Their union is the
entire available side. Thus also
\[
                  c(U_1)\le 2^{h'}(2m+(m+1)h').
\]
Dropping the copies adds at most $p$ to
the two bounds in the old dual. They have
the required form for
Lemma~\ref{mk:lem:exclusive}. Each single old
base side has boundary of size at most
$p/5$ by closing along $I$, hence mass at
most $2(1/5)^e$. This bounds their union
mass by $\eta$ for sufficiently large $e,p$.

\subsection{Searching by two thresholds}

\begin{proof}[Proof of Theorem~\ref{mk:thm:crest}]
For each pair of integers
$0\le u,v\le\min\{m,\dist(l,r)\}$ allow
an old edge $xy$ when
\[
 \min_{z\in\{x,y\}}\dist(l,z)\ge u
            \quad\text{or}\quad
 \min_{z\in\{x,y\}}\dist(r,z)\ge v
\]
in the full old graph. Compute the union
of the base sides of all simple $l,r$-paths
on allowed edges of length at most
$\min(\lfloor p/10\rfloor,u+v+h)$.
Every maximal crest at cap $h$ passes this
test for its two counts, by the full
distance labels. Every crest is contained
in a maximal one.

Conversely, on a queried path of length
$n$ there is a position $a$ at distance at
least $u$ from $l$ and at least $v$ from
$r$ by the same transition argument, with
the endpoint convention for zero thresholds.
Thus $a-u$ and $n-a-v$ are nonnegative
and sum to at most $h$. Every position
$j\le a$ has distance at least $v-h$ from
$r$. Indeed if its distance is below $v$,
the allowed edge condition gives distance
at least $u$ from $l$, so $j\ge u$ and
it is within $h$ steps of $a$. Symmetrically
on the other arm we have distance at least
$u-h$ from $l$. The total deficit from the
two arm lengths is at most $3h$. Base-side
distances can only increase these lower
bounds. The two label facts therefore give a
crest at cap $3h$, so the mass estimate applies.

\step{Testing a face}
For each old bounded face $f$ choose an
edge-dual walk to $t$ within the enlarged
disk. Give every old edge the bit for the
parity of its crossings with that walk.
A simple $l,r$-path puts $f$ on its base
side exactly when its bit sum is odd. We
recall a matching construction for finding
the shortest simple path of a required bit
sum $q$.
\begin{itemize}
\item Give each nonterminal $x$ two copies
$(x,0),(x,1)$ joined by an edge of cost zero.
Keep only $(l,0)$ and $(r,1\oplus q)$ at
the two terminals, with $\oplus$ addition
modulo two.
\item For an allowed edge $xy$ with bit
$a_e$, add each available edge
$(x,i)(y,i\oplus1\oplus a_e)$ of cost one.
The rule is symmetric. Loops need not be
used and duplicates may be minimized.
\item Find a minimum-cost perfect matching
or certify that none exists, in polynomial
time by weighted matching~\cite{mk:edmonds}.
\end{itemize}
Every internal vertex uses its zero edge
or both copies on old edges. The latter
choices project to a simple terminal path
and possibly cycles. Passing through a
vertex flips the bit, so the terminal path
has bit sum $q$. Extra cycles can be replaced
by zero edges. Conversely every simple path
of that bit sum gives a matching by following
the bits and pairing unused copies. The
cost comparison thus decides the query.

\step{Boundary of the computed union}
In the enlarged disk dual give forbidden old
edges capacity $p+1$ and allowed ones capacity
one. Every source side omitting $t$ has cut
at least $u+v$, by its transition path or
a forbidden edge. Every queried base side
is connected, contains $s$ and omits $t$,
and has cut at most $u+v+h$. It therefore
satisfies~\eqref{mk:eq:admit} with source $s$
and error $h$. Lemma~\ref{mk:lem:unions} bounds
the capacity of their union by
$2^h p(p+1)$, since the old interval bounds
the strip at $s$. Dropping the copies adds
at most $p$ old edges. Sum this bound over
$O(p^2)$ threshold pairs. Each base side
is connected through the strip at $s$,
so the resulting old faces together with
$o$ are connected as well. This proves
the polynomial boundary and time claims
without any exponent depending on $h$.
\end{proof}
\closingpiece{150pt}
\section{The geometry of two large faces}\label{mk:sec:two}

We now give the second location procedure.
For the proof put $\Gamma=\ch$, which the
algorithm does not know. Use the density
bound~\eqref{mk:eq:mass} here and in $\full$.
Call the data of Proposition~\ref{mk:prop:family}
with its primary weights,~\eqref{mk:eq:price}
and~\eqref{mk:eq:tight} a certificate. Recall that
$K^*$ omits just the open maximal disks and
that $H=K_0\log_2(p+2)$ bounds access weight
from surviving boundary reds. Here $H$ denotes
the bound, not the surviving graph.

\begin{theorem}[The common path and a simultaneous search]\label{mk:thm:two}
Fix $K_0,c_*$ and $0<\beta<1/4$. Suppose a
certificate has at least two maximal disks,
each of mass at least $\beta$. For sufficiently
large fixed $e$ and large $p$, there are exactly
two, and their boundaries meet in a path of
length greater than $0.4978p$. The other arms
form a simple cycle $W$.

Whether or not a certificate exists, there is a
deterministic polynomial-time algorithm using just
$\full$, its rim, the tokens and the fixed constants. It returns
closed incidence disks in $\full$ with
pairwise disjoint open interiors, of total
perimeter polynomial in $p$, carrying mass
at least $9/10$. Each is contained in the
closed $W$ of \emph{every} such certificate.
In particular no end of the shared path is
strictly inside any of these disks.
\end{theorem}

\subsection{Long common path}

Let $\delta=10^{-9}$ and $\theta=1-\delta/4$.
All distances here count ordinary edges unless
weight is indicated. Take $2\theta^e<\beta$.
Then every cycle carrying mass at least
$\beta$ has length greater than $\theta p$.

For a simple cycle $D$ of length at most $2p$
all of whose vertices have distance at most
$0.249p$ from the rim in $\Gamma$, the smaller
of its inside and outside masses is at most
\[
                       2\cdot6002(0.999)^e .
\]
Split $D$ into at most $6002$ arcs of length
at most $0.0005p$ for large $p$. Choose a
shortest approach to the rim at each division
point. Close each arc with its two approaches
and a shorter rim interval, possibly empty.
Each closed walk has length at most $0.9985p$.
Split at repeated vertices and use
\eqref{mk:eq:mass}. The sum modulo two of the
walks is $D$ or $D+C$, since the approaches
cancel and the remaining rim subgraph is
even. Crossing parity proves the assertion.

For every maximal face $f$ with boundary
$F$ we have, by~\eqref{mk:eq:tight},
\begin{equation}\label{mk:eq:large}
 \theta p<|F|\le p+2c_*,
 \qquad |X\setminus V(F)|\le b+c_*-|F|/2
                                <\delta p/2 .
\end{equation}
Take $2c_*<\delta p/4$. The outside of $F$
also carries at least $\beta$. Hence a
vertex of $F$ has $\Gamma$-distance greater
than $0.249p$ from $C$. For $s,t\in C$,
\begin{equation}\label{mk:eq:almost}
                  \dist_C(s,t)\le\dist_{K^*}(s,t)+\delta p.
\end{equation}
Indeed close a path in $K^*$ by the two
rim arcs. One walk winds oddly about $f$
and gives a simple cycle enclosing it of
length greater than $\theta p$. The longer
rim arc has length $p-\dist_C(s,t)$.

Put $M_0=\lceil 200(H+2)/\delta\rceil$.
On $F$ fewer than $\delta p$ surviving reds
are at ordinary distance at least $M_0$
from the rim in $K^*$. Among such starts
take a maximal set spaced at weight strictly
greater than $2H$ in both directions on
$F$. Their simple access walks of weight at
most $H$ are disjoint. Otherwise a walk
joining two of the starts would be lighter
than both arcs between them, contrary to
minimum weight as in
Proposition~\ref{mk:prop:family}. Each access
walk has at least $M_0/3$ charged reds by
alternation and its weight bound. Since
$x\le b+c_*$, there are at most $3p/M_0$
selected starts, each covering at most
$2H+4$ surviving reds on the boundary.
This proves the estimate with $M_0$ linear
in $H+2$.

From the distant vertex of $F$ take
$\lfloor0.24899p\rfloor$ steps in each
direction on the boundary. This whole
interval is at distance greater than $M_0$
for large $p$. It contains at least
$0.24899p-\delta p-3$ paid reds. By
\eqref{mk:eq:large} all but at most
$\delta p/2$ of them occur on any second
boundary. Three faces would have at least
three common vertices, giving a plane
$K_{3,3}$ by drawing three spokes in each
of the open faces. Hence there are precisely
two faces, with boundaries $F,G$. Their
intersection is a path $P$ by
Proposition~\ref{mk:prop:family}, and the
number of its red vertices gives
\[
                         \lambda=|P|>0.4978p .
\]

Write $w,w'$ for its ends, $A,B'$ for
the complementary arms of $F,G$, and
$W=A\cup B'$. Its open inside consists
of the two faces and the open shared path.
For an arc $I$ of $F$ and an exterior
excursion $U$ in $K^*$ replacing $I$ by
enlargement, \eqref{mk:eq:price} yields
\begin{equation}\label{mk:eq:discount}
     |I|\le |U|-2|X\cap\inter_{\rm path}(U)|+2c_* .
\end{equation}
Count all the old charged reds of $F$
and the extra internal ones of $U$ on
and inside the enlarged cycle. The same
error applies \emph{in total} for simultaneous
replacements of disjoint arc interiors by
excursions bounding disjoint exterior lenses.
Touching endpoints are counted once on $F$
and never discounted on the new paths.
The same facts hold at $G$.

Using the other face to replace $P$ gives
\[
 \lambda-2c_*\le |I|-2|X\cap\inter_{\rm path}(I)|,
      \qquad |I|<0.5023p \quad (I=A,B').
\]
In particular each arm has fewer than
$0.0023p$ internal paid reds for large $p$.
Each subarc of either arm of length at least
$0.006p$ has more than $\delta p$ surviving
reds and therefore has a point at ordinary
distance at most $M_0$ from the rim in $K^*$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=1.02,>=Latex,line width=.85pt]
\draw[ink] (0,0) ellipse (4.6 and 1.97);
\fill[pale] (-3.25,0) arc[start angle=180,end angle=0,x radius=3.25,y radius=1.26] -- cycle;
\fill[rust!6] (-3.25,0) arc[start angle=180,end angle=360,x radius=3.25,y radius=1.26] -- cycle;
\draw[teal,very thick] (0,0) ellipse (3.25 and 1.26);
\draw[rust,thick] (-3.25,0) -- (3.25,0);
\foreach \x in {-2.7,-2.1,-1.5,-.9,-.3,.3,.9,1.5,2.1,2.7}{
 \fill[rust] (\x,0) circle (1.7pt);}
\node at (0,.69) {$f$};
\node at (0,-.69) {$g$};
\node[teal,anchor=south] at (0,1.36) {$A$};
\node[teal,anchor=north] at (0,-1.33) {$B'$};
\node[anchor=south,ink] at (0,2.00) {$C$};
\node[anchor=east] at (-3.35,0) {$w$};
\node[anchor=west] at (3.35,0) {$w'$};
\node[rust,anchor=south] at (1.53,.03) {$P$};
\foreach \x in {-3.25,3.25}{\fill[ink] (\x,0) circle (2.1pt);}
\end{tikzpicture}
\caption{The two large faces and their shared path. The search
uses only short paths in the exterior of $W=A\cup B'$. A token
in the open disk of $W$ must lie on one side of $P$.}
\end{figure}

\subsection{Distances across a junction}

Every path in the closed exterior of $W$
in $\Gamma$ belongs to $K^*$. A wedge
at $w$ is a Jordan disk there bounded by
prefixes $A_0=w\ldots a$, $B_0=w\ldots b'$
of the two arms and a connector $U$ between
$a,b'$, meeting $W$ exactly in the prefixes,
with no rim point internal to either prefix.
We claim, with $c_0=10H+30+2c_*$, that
\begin{equation}\label{mk:eq:wedge}
                   |U|\ge\max(|A_0|,|B_0|)-c_0 .
\end{equation}
A subarc of $B_0$ has weight at most that
of any walk in the wedge joining its ends.
Otherwise closing with the rest of $G$
and splitting would contradict minimum
weight, since the exchange in the wedge
preserves winding about the open face.

From each surviving red internal to $B_0$
take an access walk up to its first hit of
$U$ or $w$. It stays in the wedge, since
there is no passage into either open face,
and the only possible rim exits are at
$w$ or on $U$. Call a start good if it
hits $U$ without first meeting $A_0$.
Those reaching $w$ first lie in a prefix
of weight at most $H$. The other bad starts,
meeting the open $A_0$ before reaching $U$,
lie in one interval of weight at most $2H$.
For two in order, the earlier walk to $U$
meets the later walk up to its first visit
to $A_0$ by alternation on the wedge boundary.
Use the resulting walk and the preceding
subarc inequality. The prefix to the first
good start, or to $b'$ if none, thus has
weight at most $3H+8$, allowing for the
ends of the intervals since every internal
surviving red before it is covered.
Continue by the good walk when available,
then along $U$ to $a$, trimming loops.
This gives a replacement of $A_0$ in
the exterior of $F$. Its length discounted
at internal paid reds is at most $|U|+4H+10$,
counting the two end incidences in full.
Apply~\eqref{mk:eq:discount} and exchange
the two arms. This proves~\eqref{mk:eq:wedge},
also at $w'$.

If two vertices of $W$ are at $K^*$-distance
at most $2M_0$, their $W$-distance is at most
\[
                       4M_0(1+c_0+2c_*)=o(p).
\]
A shortest such path cannot traverse $P$,
whose internal vertices in $K^*$ have no
other exits. Split it at visits to $W$.
For each exterior excursion the arc bypassed
away from the open faces has length at most
$|W|-\theta p+2M_0<0.006p$, by closing with
the other arc. The bypassed arc has no
internal rim point and at most one junction.
On one arm use~\eqref{mk:eq:discount}. Across
a junction use~\eqref{mk:eq:wedge}, bounding
the sum of the prefixes by twice the larger.
Summing over at most $2M_0$ excursions proves
the assertion.

\subsection{Covering the outside by parity}

Divide $W$ into $40$ equal arcs up to rounding.
In a middle interval of length $0.014p$ of
each choose a vertex with an approach of
length at most $M_0$. Such an interval
contains an arc of one arm of length at
least $0.006p$. Stop the approach at its
first rim visit and start it at its last
visit to $W$. This moves the start by $o(p)$
along $W$ by the preceding distance estimate.
Since $|W|$ is between $0.995p$ and $1.005p$
for large $p$, the $40$ adjusted starts are
in cyclic order with separations between
$0.009p$ and $0.041p$. Their approaches
cannot meet, since this would place two
starts within $o(p)$ along $W$. Approaches
at the rim may be trivial.

Use the two approaches and the intervening
arc of $W$ to join each successive pair
of feet on the rim. These are simple
paths of length less than $0.042p$.
By~\eqref{mk:eq:almost} close each by a
shorter rim interval of length less than
$0.043p$. The sum of the closed walks
modulo two is $W$ or $W+C$, since all
approaches cancel. It cannot be $W$.
Indeed the total mass enclosed oddly by
at least one walk is at most
$80(0.085)^e<\beta$ by~\eqref{mk:eq:mass}.
Consequently every face within the rim
and exterior to $W$ is enclosed oddly by
at least one such walk.

Split each path at all its rim visits and
close each segment with its own shorter
rim interval, canceling single rim edges.
The parity sum is unchanged. In fact all
rim visits on one path are within $0.043p$
of the initial foot along the rim by
\eqref{mk:eq:almost}, so all the relevant
shorter intervals lie in a proper arc,
where the boundary of an edge set determines
it modulo two. Every remaining segment
has length below $0.042p$ and closing
interval below $0.043p$. Its ordinary open
base disk misses the closed disk of $W$.
It cannot contain either large open face
by~\eqref{mk:eq:mass}, nor enter one, nor
traverse $P$. Each point of the closed
$W$ is approached by points of those
open faces. This proves the assertion.
In fact the \emph{closed} base disk meets
$W$ just along the portion of the segment
on $W$, possibly at one end only or not
at all. At an interior point of the short
rim interval the base disk takes a whole
relative neighborhood in the ambient disk.
If $W$ went through such a point, its open
inside would enter the open base disk.
The final approaches have no return to $W$
by the choice of their starts. These
observations will let us take shortcuts
even when other portions of $W$ run along
the rim. The same parity argument covers
every refined exterior face in $\full$ since
these paths and rim intervals are retained.

\subsection{Turning the segments into computed paths}

The part of a segment along $W$, if
nontrivial, is an arc with at most one
junction, with a tail of length at most
$M_0$ at each end. Split the arc at the
junction or at an arbitrary vertex there
if no junction occurs. For this first
estimate use the entire portion of each
original arm in the segment, ignoring
any artificial split on that arm. In
the closed base disk the distance between
two points of this portion is at least
their arm distance minus $2c_*$. To verify
this, split a simple competing path at
its visits to the \emph{entire} portion,
including visits beyond the two points
being compared. Even a detour touching
the other original arm can meet the boundary
of the face for this subarm only at those
split points, since the base disk has just
the intersection with $W$ described above
and meets no interior of $P$. The excursion
intervals on the subarm with overlapping
interiors are nested by planarity. Keep
inclusion-maximal ones. Their corresponding
lenses have disjoint interiors in the base
and miss $W$ in their open interiors.
The retained intervals and the edges
followed directly cover the required
subarc, even if the visits turned back.
Use~\eqref{mk:eq:discount} for the simultaneous
replacement to bound the total deficit by
$2c_*$. The old base disk here uses the
segment and the original shorter rim
interval. The copied interval does not
shorten any distance.

For the distance from one end of the
$W$-portion to the opposite subarm take
the last visit to the starting subarm
before the first visit to the opposite
one. Use the single-arm bound up to that
last visit and~\eqref{mk:eq:wedge} between
the visits if there is a junction. A
visit to the junction itself uses just
the single-arm bound. If the two subarms
are on the same arm use that bound on the
whole arc. Hence the distance is at least
the first subarm length minus $2c_*+c_0$.
Adding the two tails increases the deficit
by at most $3M_0$ in each direction, by
the triangle inequality including the
possible endpoint on a tail. For a segment
consisting only of tails we may declare all
edges exceptional.

In the refined base in $\full$ either
of these two distances decreases by at
most four, using Lemma~\ref{mk:lem:mapdist}
on the whole competing path with its ends
on the original segment. This is a union
of closed selected faces with boundary
edges. The distance labels of
Section~\ref{mk:sec:crest} thus suffice with
\[
                      h=\lceil2c_0+6M_0+8c_*+30\rceil .
\]
This remains $O(\log(p+2))$.

\begin{proof}[Completion of Theorem~\ref{mk:thm:two}]
Take at most $202$ fixed pegs around $C$ with
gaps at most $\lfloor0.005p\rfloor$. Extend
each segment along the rim to the flanking
pegs on the two sides of its short interval.
The segment has no internal rim visit.
The padded path is simple, and both it and
its base rim interval have length below
$p/10$. Padding can be labeled on its own
side. Indeed in the padded base each added
portion attaches at its old foot, after
projecting the copied interval to the old
one at no extra length. Distances from
either new end to the opposite arm satisfy
the same deficit estimates with the length
of its own padding added on both sides.
This includes a tail-only exceptional
portion. Thus these are among the crests
covered by Theorem~\ref{mk:thm:crest}.

Use that algorithm in $\full$ on every
oriented peg interval of length at most
$p/10$, with error $1/(10\cdot202^2)$ per
call. Add the outside face $o$ to their
union. The resulting set is connected in
the dual and has polynomial cut size and
mass at most $1/10$. It covers every
exterior face of $W$ by the parity argument.
The algorithm did not need the segment
ends, $\ch$ or $W$ itself. Take the remaining
components by face adjacency. Each has
connected complement since the deleted
set is connected and each other component
has an edge to it. Hence each component's
cut is a bond and bounds a simple cycle,
with exactly its faces inside. The sum
of the perimeters is polynomial. Their
closed disks lie in every possible closed
$W$ and their mass is at least $9/10$.
Every endpoint of the shared path is on
$W$, as required.
\end{proof}
\clearpage
\section{Two lists in the fixed drawing}\label{mk:sec:twolists}

The searches in Sections~\ref{mk:sec:location} and~\ref{mk:sec:two}
use only the fixed drawing $\full$. We turn their outputs into
two lists of actual eligible vertices. The first uses the
bounded interior cost in~\eqref{mk:eq:single}. For the second,
even the number of payments in one returned disk need not
be bounded. We first list the sites needed to exchange a
\emph{single} payment on the path of Lemma~\ref{mk:lem:excess}.
Only afterwards do we add sites for a bounded remainder.

A private group can be much larger than the interface to which
it attaches. For the path table we will use a bounded graph in
its place. The price comparisons of Sections~\ref{mk:sec:splitmap}--\ref{mk:sec:join}
and the final bounded-remainder step all use the true graph.

\subsection{Reading a set of faces}

Take a subset of the bounded faces of $\full$
with $j$ incidences on its edge boundary.
Expose every ordinary position at a change
between the two parts in its rotation. Include
also the old rim names. A divided group has
some selected and some unselected faces in
its original polygon. Its centre has a
boundary incidence there. In particular
there are only $O(j)$ divided polygons.
At the vortex hub each change of membership
between successive spoke polygons uses a
boundary incidence. Include the crossing
names in adjacent retained bags, also at the
original ends. This costs $O(j+b+1)$ names
with the fixed extras included. A society
vertex with its ordinary and vortex uses in
different parts either is a shared ordinary
position or occurs in these crossing sets.
All private vertices of a group at a single
index remain together.

For an operation with a small private payment
bound assign each divided ordinary group
wholly to the exterior, exposing all its
ordinary roots as contacts. Mark every eligible
site of these groups and every eligible contact.
This still costs $O(j+b+1)$ since the eligible
list per group is bounded in
Section~\ref{mk:sec:cell}. In undivided polygons
take the group on the side of its polygon.
For an ordinary vertex or a vortex-only
site use its true occurrence or home position.
If a selected token is not private to the
indicated side, its eligible site has been
marked. Assign all true incidences to the
appropriate parts, putting edges among contacts
in the exterior if desired. Thus arbitrary
many cuts cost polynomially many interface
names whenever $j$ is polynomial. All costs
refer to different names, even when positions
are repeated.

\subsection{The single-contour list}

Use Theorem~\ref{mk:thm:loc} in $\full$ with
density factor two, error $\eta=1/10$ and
allowed excess $2(c_*+q)$. Use the resulting
$\eps$ in Proposition~\ref{mk:prop:concentration}.
We obtain an exterior set of mass at most
$1/10$ and cut size $O(b)$. In the case of
\eqref{mk:eq:single} it contains the exterior
of $F$ by Lemma~\ref{mk:lem:mapdist}. On its
complement use the above interface rule.
Every private payment there counts in $m(F)$.
An ordinary red on $F$ has an exterior
sector or is on the rim. A group cut by
$F$ has an exterior subface, so if any of
its subfaces is selected it is divided and
kept fixed. A private vortex-only vertex
has its home in a selected polygon and
all its uses on the selected side.

Rejoin actual copies and use
Lemma~\ref{mk:lem:cap} with constant private
cap $c_*+q$ on the whole selected part.
This is a subgraph of the fixed-clique-free
piece with bounded extras, as at the end
of Section~\ref{mk:sec:density}. Include all
its listed sites as well as the eligible
exposed ones. The resulting first list is
polynomial in $b+2$ and covers changes for
every possibility in~\eqref{mk:eq:single}.

\subsection{The path list and temporary groups}

Use Theorem~\ref{mk:thm:two} with the $\beta$
from Proposition~\ref{mk:prop:concentration}.
For every returned closed disk $R$, the
one possible vortex uses a single interval
at its rim, since the hub is on the original
rim and every spoke polygon has it in its
closure. Its two end cuts have boundedly
many names. A society vertex used at these
cuts may itself be an interior ordinary
position. Keep such vertices fixed as
additional named positions. Their number
is bounded per disk.

\paragraph{Edges of a temporary representative.}
Apply Lemma~\ref{mk:lem:static}(2) to every ordinary group
and every group confined to a vortex index. Preserve the type
for every mask, naming the eligible private vertices for this
purpose. Keep each nonempty group nonempty. In an ordinary
group every private component must still see every ordinary root.

Let $B_{\rm out}$ be the group's outside interface, consisting of
the extras and the actual ordinary roots or retained bag names. Assign all edges with both ends in $B_{\rm out}$ to the
rest of the graph. Require the group representative to have \emph{no}
edge with both ends in $B_{\rm out}$, using the edge condition of
Lemma~\ref{mk:lem:static}(2). Eligible vertices named for the mask tests
are still private for the edge condition. Use fresh identities for all other representative
vertices. Thus each edge of the replacement either stays within
the group or runs from it to a permitted contact. In particular
the replacement cannot add a shortcut between two ordinary roots
past the group centre.

The true group satisfies these requirements. The bound on the
representative is therefore still constant. Protect every new
vertex. Replacing one group at a time preserves all tests under
every eligible choice. We use no clique exclusion for the temporary
graph.

\paragraph{Why the condition on boundary edges is needed.}
Let the sole test be a $K_4$ minor. In a pair group at $a,b$ use
two private vertices $x,y$, each adjacent to both roots, with
just $x$ eligible. There is no edge $ab$. A three-vertex substitute
on $a,b,x$ with all three edges preserves every mask type, even
if the exterior attaches at $x$. Indeed, suppressing $y$ when
both its neighbors survive adds exactly $ab$. A $K_4$ model cannot
have a singleton branch $\{y\}$, since $y$ has degree at most two.
If used in a larger branch, contract an incident edge of that
branch. If unused, delete it and add the edge. The reverse
implication follows by taking a minor. With at most one neighbor
left, removing $y$ preserves the test by the same argument.
The group remains nonempty before masks and sees both roots.

In fact any representative on just the three named vertices
must have $ab$. Erase $x$ and add an exterior $K_4-ab$ missing
precisely that edge. The old path through $y$ completes a
$K_4$ minor. Without $ab$ the three-name replacement fails this
test. But $ab$ has no position in the two doubled spokes of
the fixed drawing. It could bypass an exposed centre. The
extra restriction above is available at constant cost since the
original group already satisfies it.

\begin{center}
\begin{tikzpicture}[line cap=round,line join=round,scale=.94,font=\small]
\foreach \x/\t in {0/Original group,5.2/Type alone,10.4/Required projection}{
  \node[ink] at (\x,1.85) {\t};
  \fill[ink] (\x-1.36,0) circle(2.6pt) node[below] {$a$};
  \fill[ink] (\x+1.36,0) circle(2.6pt) node[below] {$b$};
}
\foreach \x in {0,5.2}{
   \draw[ink,thick] (\x-1.36,0)--(\x,1.07)--(\x+1.36,0);
   \fill[teal] (\x,1.07) circle(2.7pt) node[above] {$x$};
}
\draw[ink,thick] (-1.36,0)--(0,-1.07)--(1.36,0);
\fill[ink] (0,-1.07) circle(2.7pt) node[below] {$y$};
\draw[rust,very thick] (3.84,0)--(6.56,0) node[midway,below=2pt] {New edge};
\foreach \x/\y in {9.04/10.4,10.4/11.76}{
   \draw[ink,thick] (\x,0) to[bend left=26] (\y,0);
   \draw[ink,thick] (\x,0) to[bend right=26] (\y,0);
}
\fill[teal] (10.4,0) circle(3pt) node[above=5pt] {Group};
\end{tikzpicture}
\end{center}

\paragraph{From a representative to positions.}

In $R$ each ordinary vertex is a position, and each
centre of a pair or triple is one position
holding the corresponding temporary group.
In the projection the star edges are doubled
as in Section~\ref{mk:sec:splitmap}. Two adjacent
ordinary or group positions together induce
a connected graph before masks. Indeed every
component of the private group sees every
one of its roots. We can carry a singleton
group with the ordinary vertex at its root.
Equivalently insert a leaf for its group and
a spur of the incidence map inside its digon.
The spur does not split any face or shorten
distances between old positions. It has no
role on a simple path with old endpoints.
The only match at a position carrying a
singleton together with its root will be
the root itself. Include bounded groups at
a vortex bag in that bag for the calculation.
This increases its order by a fixed amount.

At a centre on the boundary of $R$ expose
the entire temporary group and mark its
actual eligible sites. The edges to ordinary
roots inside $R$ are included there with
this shared end. In particular an ordinary
root need not be prescribed as a scattered
fixed vertex just because an adjacent centre
is on the rim. A doubled star edge from
that centre with its root strictly inside
belongs to the closed disk by its incidence
quadrangle. The same convention applies
with a shared ordinary root and an interior
centre. In a temporary graph at a boundary
position use only the masks arising from
the old decisions on the eligible vertices,
protecting all other group vertices. When
using a table below we can allow additional
masks, as long as a replacement keeps the
prescribed mask fixed.

The red vertices of the refined map therefore
represent bounded groups, except for the
possible artificial hub. A quadrangle records
an edge of the underlying plane projection
between positions, and adjacent positions
having an ordinary edge or star edge have
the connection just verified. A spoke is
a geometric edge with one artificial end.
Every true edge off the bounded extras and
vortex is within or between the indicated
groups. Names on the original rim keep their
identities when glued to the exterior.
Extra shared names at vortex ends can be
held as contacts even when they have
uses in many bags.

\begin{proposition}[Exchange at one matched payment]\label{mk:prop:path}
Fix nonnegative constants $e_0,t_0,t_1$.
Let $R$ be a disk of the preceding position
model with rim length at most $p_0$. In
deterministic polynomial time one can compute
a list $L_R$ of $(p_0+2)^{O(1)}$ eligible sites
with the following property.

Suppose in an enclosing incidence disk
there is a simple path $P$ with both ends
off the open $R$, length at most $p_0$ and
length at most the distance between its
ends in that enclosing disk plus $e_0$.
Suppose a feasible eligible choice inside
$R$ has payments matched to distinct
interior red positions of $P$ at their
own groups, at most one per position.
Allow at most $t_0$ unmatched red positions
of $P$ strictly inside $R$, apart from fixed
contacts, and at most $t_1$ unmatched
private payments, including every payment
at a vortex-only vertex. Write $X_R$ for the private payments of this choice.
For each specified matched payment $x\in X_R\setminus L_R$
there exists a feasible eligible choice $X'_R$ with the same exterior
and contact masks such that
\[
 |X'_R|\le |X_R|,\qquad
 X'_R\setminus L_R\subseteq (X_R\setminus L_R)\setminus\{x\}.
\]
Other old payments outside $L_R$ may remain.

The algorithm knows $R$, its groups and
the constants. It is not given $P$, its
ends or the enclosing disk.
\end{proposition}

We prove this proposition below. In
Lemma~\ref{mk:lem:excess} use $W$ as the
enclosing disk. The two ends of $P$ are
off the open $R$ by Theorem~\ref{mk:thm:two}.
The length bound on $P$ is $O(b+1)$
by~\eqref{mk:eq:large}. Use a polynomial
$p_0$ covering that bound and the total
output perimeter. A red strictly inside
$R$ is strictly inside $W$. At an interior
centre the original packet, if charged,
is wholly inside $W$. The corresponding
payment is an actual eligible site of
that group. The same rule matches an
ordinary charged position to itself.
Crossing names fixed as extra contacts
lose only a bounded number of matches
per disk. Thus the two constant exception
bounds follow from Lemma~\ref{mk:lem:excess}.
A token in a returned disk either represents
a private site there or is already among
the marked boundary and end names.

For every such disk construct $L_R$ without any knowledge
of a solution. Separately prepare for the case when at most
$t_1$ private payments of the disk are outside $L_R$.
Use the true groups with all eligible identities restored.
For the completion place each true group divided at the rim
wholly in the exterior and expose its at most three roots.
Include every eligible exposed site and each eligible site in
a divided group in the list. Apply Corollary~\ref{mk:cor:cap}
with $L_R$ named on the actual part and remainder cap $t_1$,
holding the contact and pool masks fixed. The true part has
the requisite clique bound after rejoining its names.
No masks on a polynomial number of contacts are enumerated.
The proof in Section~\ref{mk:sec:end} explains why there is an
optimum to which either the first list or this completion
applies.

Take the union of the results over the
returned disks for the second list. To
avoid one specified candidate we need
the replacement only in the disk of
its token.
\closingpiece{150pt}
\section{A short network and the paths between visits}\label{mk:sec:track}

We begin the proof of Proposition~\ref{mk:prop:path}.
Write $D=R$, $p=p_0$, $e=e_0$, $u=t_1$.
Use $C$ for the rim. Count length in incidence
edges. The \emph{primal} edges are the red
diagonals of the quadrangles, including the
geometric spokes at the artificial hub if
present. We use the optional spurs of
Section~\ref{mk:sec:twolists}, so that even a
singleton has its own position. Its digon
now has a facial walk of length four.
Ordinary star edges may be parallel. We
work with the fixed geometry throughout.

In the covering proof every subpath of $P$
has excess at most $e$ even against walks
in the enclosing disk. Indeed a greater
saving would contradict the length bound
on the whole path. We compare other witnesses with this original path.

\begin{lemma}[Transverse rails]\label{mk:lem:transverse}
Let $s,t$ be different positions on a simple
incidence rim, of either color. In the closed
disk take disjoint primal paths between the
red vertices of the two open rim arcs, avoiding
$s,t$. Their maximum number is the number of
internal reds on a shortest incidence path
between $s,t$ there.
\end{lemma}
\begin{proof}
Every incidence path meets every crossing
at an internal red. To see this even with
boundary visits, use the impossibility of
disjoint arcs joining alternating pairs.
Conversely let $Y$ separate the two red
sets in the primal graph off the two ends,
allowing deletion of terminals. Add one
temporary edge $st$ through the exterior.
Forbid crossing this edge and all incidence
edges at reds of $Y\cup\{s,t\}$. No dual
walk avoiding the forbidden edges joins
the faces on the two sides of $st$. Indeed
each crossing on such a walk would give a
remaining red, and successive crossings
through quadrangles would give equal or
adjacent reds, connecting the two open arcs.
Use a simple dual path here so only its
ends are exterior faces. The even frontier
of one reachable side thus contains the
temporary edge, giving on its removal an
$s$--$t$ path whose internal reds all belong
to $Y$. With colors of the ends fixed the
length is determined by the number of internal
reds, increasing by two per additional red.
Menger's theorem proves the equality.
\end{proof}

We trim primal paths so each meets the two
arcs just at its ends. They are ordered
from $s$ to $t$, and are called rails.
All statements also apply within a lens
bounded by two incidence arcs.

Write $\dist$ now for distance in the supplied closed
disk $D$, including the rim. Fix a large constant $K$
whose value will be specified later. We construct a
connected incidence subgraph $M$ containing $C$ of
size $O((p+1)^3)$. Every vertex of $M$ has a route
in $M$ to $C$ of length at most $B_0=K+10(e+2)$.

\begin{lemma}[Rails and visits]\label{mk:lem:visit}
A subpath of $P$ between consecutive visits to $M$
whose open part is in the disk off $M$
satisfies the following.
Every vertex more than $B_1=10(B_0+e+2)$ steps from
both ends of the subpath is at distance greater than
$K$ from $C$.
\end{lemma}
\begin{proof}
Use every pair of distinct rim vertices $s,t$ in
turn. The two open rim arcs have sets of red contacts,
excluding the common ends. Use Lemma~\ref{mk:lem:transverse} to obtain
$n$ disjoint rails, ordered from $s$ to $t$.
They are found by ordinary vertex flow. In particular
$n=O(p)$ by the rim route.

A simple incidence path from $s$ to $t$ of excess
at most $e$ visits every rail. At most $e$ internal
reds in total are repeat visits to rails or visits
to no rail, since the total number of red slots
increases by at most $e$. Call a rail met exactly
once good for this path. The number of internal
reds which are not on good rails is at most $2e$.
The visits to good rails occur in increasing order,
since the rails separate the ends.

For each rail take, from the first side, its last
vertex of distance at most $B_0$ from that side.
Add to $M$ a shortest route from that side to this
vertex. Here a side
includes the two common ends for distance
and for the marked routes. Do the same
from the other side. The ends
ensure that the choices exist. Together with $C$
these routes give the size and distance bounds.

Take the excursion of $P$ between two successive
rim visits containing the subpath in question.
Use its ends $s,t$. Its excess in $D$ is at most
$e$. If an internal vertex $x$ within $K$ of $C$
is farther than $B_1$ along the path from both
visits to $M$, some red $y$ on a good rail occurs
within $4e+4$ path steps of $x$. It is within
$B_0$ of a rim side. The marked route for that
side on this rail meets the excursion at a vertex
$z$, since its endpoint is at or beyond the only
crossing by the excursion. The start can itself
be on the excursion. Indeed if it is not,
the unique meeting on this rail is a crossing
between the two sides of the excursion. This uses ordinary separation
in the disk, or a parallel copy of the rim arc just
outside it.

The portion of the excursion between $z$ and $y$
has at most $B_0+2$ good red positions. Indeed the
rails of all intermediate good visits separate
$z$ from the rail of $y$ and so must be met on
the marked route of length at most $B_0$.
There are at most $2e$ other reds. The distance
along the excursion from $x$ to $z$ is thus less
than $B_1$. This contradicts the two consecutive
visits defining the subpath.
\end{proof}

\subsection{Families for a pair of ends}

Record the reds of $M$ in the marking pool. The
subpaths in Lemma~\ref{mk:lem:visit} will be called
intervals. They have distinct ends $q,q'$ and their
open parts lie in an open face of $M$. Use all
ordered pairs of boundary occurrences with distinct
underlying vertices in each such face, and work
with its opened facial disk. There
are polynomially many pairs by connectedness and
the size bound on $M$. An open edge of $M$ itself
requires no new payment. Put $D_0=\dist(q,q')$
and $d(z)=\dist(q,z)$ for this pair.

For each pair take the family $\mathcal P$ of all
simple incidence paths between the specified ends
with open parts in this face, of length at most
$D_0+e$, with the following exclusion on internal vertices.
\[
     \dist(x,C)\le K,\qquad
     d(x)>B_1,\qquad \dist(x,q')>B_1 .
\]
All three conditions must hold to forbid $x$.
By Lemma~\ref{mk:lem:visit} the actual interval is
admissible. The open face requirement also forbids
all other vertices of $M$. We use the two sides
of its region $H$ only when the family is nonempty.
To find the union use the edge test after
Lemma~\ref{mk:lem:nearpaths} with cap $D_0+e$. Keep only this open
face, the two chosen end occurrences with their specified corner
sectors, and the allowed internal vertices and edges. The flow
test uses the length cap determined before these restrictions.

The opened disk changes no distance used in the
tests, which refer to the original disk $D$.
We have $D_0\le 2B_0+p/2$ by the marked routes.

\subsection{The filled region of the family}

The union with a temporary exterior edge
$qq'$ is two-connected, allowing a digon.
Indeed every surviving vertex after deleting
one vertex can still reach at least one end
on its own witness path, and if both ends
survive they are joined. In the opened face
take the boundary paths on either side
of the temporary edge and then erase it.
They are the two simple extremes $A_1,A_2$.
Use the region $H$ filled in between them.
It is the chain of closed disks called lenses
and shared edges given by the successive
blocks of the union. Each cut vertex separates
$q$ and $q'$, and all paths of the family
use the blocks in the same order. The two
extremes themselves need not belong to the
family. As the end occurrences are specified,
$H$ meets $M$ only at its two ends, also
after mapping back to $D$. All boundary
vertices of $H$ have witnesses in the
admissible family.

\begin{lemma}[Extreme paths]\label{mk:lem:side}
For either extreme and $x$ preceding $y$
on it we have $d(x)\le d(y)+2e$. The number
of positions per level on it is bounded
in terms of $e$ alone. Thus the arc between
them has length at most a constant times
$|d(x)-d(y)|+4e+1$.
\end{lemma}
\begin{proof}
The bound per level follows from
Lemma~\ref{mk:lem:nearpaths}, applied to the
outer face of the union with distances in
$D$. The index of a visit is between its
distance and that distance plus $e$, even
when only the specified paths are drawn.
For the order bound take witnesses through
$x$ and $y$. A suffix from $x$ to $q'$ must
meet a prefix from $q$ to $y$, by alternation
in the disk between this extreme and a
temporary exterior arc containing the
family. At a meeting $z$ the two witnesses
give $d(x)\le d(z)+e\le d(y)+2e$.
The assertion includes common edges and
the end cases directly. Counting levels
between the two visits gives the length
bound.
\end{proof}

The extreme sides of $H$ have $O(D_0+1)$ vertices
by Lemma~\ref{mk:lem:side}. They have no visits to
$M$ except their ends. Except for bounded initial
and final portions they are at distance greater
than $K$ from the rim, since $\dist(x,q')\ge
D_0-d(x)$. An arbitrary vertex of $H$ need not be
on any admissible path. Every boundary vertex is.
All actual intervals have the above description
independently of the exterior.
\closingpiece{150pt}
\section{Separating an unpaid rectangle}\label{mk:sec:trace}

Consider a rectangle without any artificial
spoke or vortex in it. Its sides follow
incidence arcs and primal paths. Regard a
boundary primal edge as drawn just inside,
with its end contacts still on the boundary.
The only actual attachments off the groups
at the rim are to the bounded extra vertices.
A group is projected to its position and
an edge between groups to a primal edge.
All uses of this projection in a rectangle
are local. A component off the extras
has connected image, even if several components
have overlapping images. A curve in faces
of the primal drawing can meet that image
only at the positions it visits, or along
edges of the image if the curve follows
a primal edge.

\paragraph{Connecting the rows.}
On a simple primal cycle strictly inside
the rectangle take all the groups at its
positions. These induce a connected graph,
since every two consecutive groups together
do so. This includes a two-edge cycle.
Nested vertex-disjoint cycles thus provide
the actual rows of Section~\ref{mk:sec:bands}.
Every other group is in one intervening
region or beyond an end, and no actual edge
off the extra vertices can jump a row,
by the projection. Separate locally before
gluing rim copies. The open rectangle has
distinct positions and no masked groups in all
uses below. Edges of a group can have
arbitrary internal structure.

\begin{lemma}[A trace joining two sides]\label{mk:lem:trace}
Fix a sufficiently large constant $m$.
Suppose a simple primal path $Q$ joins
the two lateral sides, otherwise inside.
Assume every route from it through primal
faces to the rim visiting at most $m+1$
primal vertices reaches a lateral side.
An open gap at the boundary counts as
reaching that side. In deterministic
polynomial time one can construct a simple
arc $\sigma$ across the rectangle, formed
by two short approaches and a portion of
$Q$, allowing an empty middle. Each approach
visits at most $m+1$ primal vertices.
One can delete actual edges strictly inside
and set aside constantly many actual vertices
including the extras, so that every remaining
component reaching a rim group has image
missing $\sigma$. The edge deletions preserve
all minor tests in every exterior, provided
all strictly interior groups are unpaid.
Groups meeting the rim may have arbitrary masks.
The construction is independent of these masks.

Consequently for some constant $w_0$,
if $w_0$ disjoint primal paths in order join
the lateral sides, including the two other
sides as end rows, and the lateral sides
have boundedly many contacts, we obtain
a bounded actual separator between the
two end rows off the extras. This uses the
same permissions on edge deletions. The
value of $w_0$ is independent of the bound
on lateral contacts.
\end{lemma}
\begin{proof}
Work in the primal drawing. We can temporarily
omit components missing the rim. They cannot
be part of an actual component reaching the
rim off the extras. Add an exterior point
with edges to all rim positions in order.
Give each primal vertex its distance from
the point by steps through a common face.
Give each face the least level of an incident
vertex. At any threshold $j\ge 2$ the faces of
levels less than $j$ are connected in the
edge dual. Indeed around every lower vertex
one can walk between consecutive sectors,
and its distance is witnessed through
earlier such stars. Thus every component
of the remaining faces in the dual has
a simple boundary cycle by bond duality.
Every red on this cycle has level $j$,
since two positions on one face have
levels differing by at most one. The
cycle avoids rim contacts and all edges
to the exterior point.

A vertex of level at most $m$ has a route
to the rim meeting at most $m+1$ vertices,
obtained by following the cofacial steps
and stopping at first exit. For this argument
a step can be drawn using just the sector
of the face in the rectangle up to an exit.
In the closed incidence subdrawings used
below the primal drawing with the rim contacts
and outer spokes is connected. For example
in each triangular sector between a diagonal
and two incidences the two reds are joined,
and triangles adjacent across an incidence
share a red. Thus omitting components here
does not introduce a shorter cofacial route.

Label every vertex of $Q$ at level at most
$m$ by a lateral side reached by such a route,
choosing its own side for each end. Choose
consecutive labelled vertices of different
labels. Use the short approaches at them
and the intervening portion of $Q$.
If the approaches meet, take a simple
subarc joining the sides through a meeting.
Otherwise erase loops in the concatenation,
trimming the approaches at their meetings
with that portion. Retain only contacts
at the two ends with the rim. In particular
the trace can be taken simple. Set aside
all actual vertices at positions visited
on either short approach, including both
labelled positions. There are boundedly
many. Put the extras aside too.

If the intervening portion has internal
vertices, all have level greater than $m$.
For $j=2,\ldots,m-1$ all faces incident
with these internal vertices are in one
dual component of level at least $j$, by
following that path. Its boundary cycle
encloses all the internal vertices. The
cycles are nested by component containment
and disjoint by levels. Take $m$ large
enough to apply Theorem~\ref{mk:thm:band}
on their actual rows, with spare cycles
at the two ends. Include the resulting
cut among the set-aside vertices. Off this
set a component reaching the rim cannot
meet a position of the open high path.
The argument also covers a single high
vertex. When the labelled vertices are
adjacent just their two group sets block
their common primal edge. An intersection
with an open primal edge along $\sigma$
would require both its ends as well.
Thus the component images miss the trace.
This is a separator assertion before any
rim masks. The band operation itself is
valid under all allowed masks and gluings.

Finally choose $w_0>6m+12$ and apply this
argument on a middle path. To reach either
end row inside the rectangle would require
a visit to each intervening path. Add all
lateral contact groups to the separator
and use separation by $\sigma$. Only the
order of the resulting separator uses the
lateral contact bound.
\end{proof}
\closingpiece{150pt}
\section{Two strips on the fixed sides}\label{mk:sec:sides}

We specify the constants. Use $m$ of Lemma~\ref{mk:lem:trace}
for the test family and the fixed extra bound.
Put
\[
  c=100(m+e+10),\qquad J=4c(u+2),\qquad
  K=100J,\qquad b_*=10B_1,\qquad L_*=100b_* .
\]
The definitions of $B_0,B_1$ use $K$ as above.
Call an interval long if $D_0>L_*$. Otherwise its
region $H$ has a bounded number of boundary vertices
by Lemma~\ref{mk:lem:side}. This section and the next
concern long intervals except for the conventions
at a short end.

Extend either extreme side $V$ to a simple arc
between two rim vertices using the two marked
routes for its ends. They are disjoint since
$D_0>2B_0$. Truncate at the rim. Use the same routes for both extremes. The routes miss
the open $V$ and belong to $M$. Use the side of
this arc exterior to $H$. The family lies in a
single open face of $M$, in the specified sectors
at the ends, so the two exterior sides bound disjoint
open regions. This also holds along common portions.
In the opened face each extreme bounds the region
between it and its corresponding boundary arc.
Extending along $M$ can include further material
outside that face but cannot cross the opposite
extreme.

Let $V_0$ be the subarc of $V$ from the first
red of $d$-value at least $b_*$ to the last red
of value at most $D_0-b_*$. Its levels belong
to $[b_*-2e,D_0-b_*+2e]$. The two tails have
boundedly many vertices by Lemma~\ref{mk:lem:side}.
Every red of $V_0$ is farther than $K$ from the rim.
It is also farther than $K$ from the two marked
extensions, by their lengths and the distance
levels.

\begin{lemma}[Fixed pieces on the sides]\label{mk:lem:sides}
On the exterior of $V$ one can construct a closed
disk $E_V$ with one boundary arc on $V$ containing
$V_0$. Every boundary vertex of $E_V$ is within
$2J+2$ incidence steps of a vertex of $V$ whose
level lies in $[b_*-2J-4e-4,D_0-b_*+2J+4e+4]$.
The disk misses $C$ and meets $H$ only on $V$.
It contains $u+1$ disjoint closed rectangles with
the following property.

Given a choice of one such rectangle on each side
unpaid off the lateral arcs on $V$, auxiliary edge deletions
within the chosen rectangles preserve all tests.
After this, on each side we can attach a fixed
piece to $H$. The remaining attachments on that
side use a bounded interface $Z$, including the
extras. We handle the possible vortex at an
end of $H$ separately. All omitted parts can be left
unchanged during the local comparison. Each fixed
piece lies in its $E_V$. It has an ordered subdivision
into parts attaching to bounded intervals of levels
$d$ on $V$, with bounded interfaces between successive
parts apart from $Z$. Their order agrees with that
on $V$. All choices are computable in polynomial
time, independently of the actual path.
\end{lemma}

\begin{proof}
Give each red its distance $\ell$ from the reds of
$V_0$ in steps through a common blue, in the entire
supplied disk. Give each blue the smallest value
of an incident red. Values along incidence edges
and red diagonals differ by at most one. All reds
of value $j$ are within $2j$ incidence edges of
a red of $V_0$. The rim and the two extensions are
above level $J$.

\paragraph{Contours.}
For every $1\le j\le J$ we can take a simple
primal path $P_j$ of value $j$ on the exterior
side, joining the two tails of $V$ and otherwise
off $V$. Choose in decreasing order of $j$, each
between its predecessor and $V_0$. To see this,
interpolate linearly on the triangles given by
adding all red diagonals. For $j=J$ work in the
disk between the extended $V$ and the rim on its
exterior side. Subsequently work in the disk
between the previous path and $V$. The level
$j-1/2$ meets each tail an odd number of times
from the high boundary to $V_0$, and has no other
boundary ends. A component joins the two tails.
At successive edges crossed by this arc take the
upper endpoints. Each is a red of value $j$ since
the blue in a triangle is a minimum. Two consecutive
ones coincide or are joined by a primal edge.
Erase loops and trim at the last visit to one
tail before the first following visit to the
other. The result is the desired path. The
already chosen higher path is avoided, including
at the ends. This gives nested, vertex-disjoint
paths with the claimed order. Their ends are in
the two indicated tails.

Take $E_V$ between $P_J$ and $V$. This disk
is bounded away from the rim because its boundary
is, and it was chosen on the indicated side.
The boundary segment on $V$ includes tails beyond
$V_0$. Their levels are within $2J+4e+4$ of the
corresponding threshold $b_*$ or $D_0-b_*$ by
the endpoint distances and the backtracking bound.
The contour vertices have the stated
$2J$ routes to $V_0$. On the tails one can use
the vertex itself, with the stated level interval
\begin{equation}\label{mk:eq:smargin}
 [b_*-2J-4e-4,\ D_0-b_*+2J+4e+4].
\end{equation}
We use this latter interval in the separation
arguments below.

\paragraph{Trial rectangles.}
For $j=1,\ldots,u+1$, use the rectangle bounded
by $P_{4cj-3c}$ and $P_{4cj-c}$ and the corresponding
lateral subarcs of $V$. These rectangles are
disjoint. Use $P_{4cj-2c}$ as the middle path.
A route from this path meeting at most $m+1$
primal vertices cannot reach either end path.
A step across a face inside the rectangle costs
at most two original incidence edges. Indeed
cutting along incidence edges and red diagonals
leaves each sector of a face at a single old blue.
On an open boundary gap one can include its next
contact with at most two further steps. Along
a perturbed boundary primal edge there are only
its two ends. The difference $c$ in $\ell$
therefore excludes such a route.

If there is an artificial hub it is on
$C$. All the boundary positions of $E_V$ are
at distance greater than two from $C$ by the
exclusions on the family and the $2J+2$
bound. In detail, the indicated extreme
positions have distance greater than $K$
from $C$, using their levels in~\eqref{mk:eq:smargin}.
There is no spoke or society vertex in $E_V$.
Such a spoke starting at the hub would have
to cross its boundary in the open edge or
reach a society vertex of the boundary within
two steps of $C$. A society use whose home
is outside the entire supplied disk can
meet the disk only at an already shared name
and has no private base position here.

For a tried rectangle require every actual
group of it to be unpaid except on the lateral
arcs of $V$. The end paths can have erased
endpoints. Use Lemma~\ref{mk:lem:trace}. The
approaches are at opposite ends in the $d$
coordinate, by the step bound just given,
so they are disjoint. The intervening part
of the simple trace $\sigma$ stays on
$P_{4cj-2c}$. Set aside the separator,
all groups on the short approaches, the
extras and all groups on the two bounded
tails of $V$. Use both sides and include
the two end groups where present.

Off this bounded set take in the modified
graph of $E_V$ those components meeting a
group on $V_0$. Include their incidences
to the set-aside vertices. The component
images miss the trace. Indeed a route to
the open high portion would have to enter
the rectangle through a rim group and violate
the separation of Lemma~\ref{mk:lem:trace}.
These images lie between the trace and $V$
and cannot reach $P_J$. This gives the fixed
piece, computed before making any payments
outside the tried rectangle. All groups at
$V_0$ are retained or set aside, hence every
remaining exterior attachment on this side
is at the set-aside vertices. Inside a piece
we keep precisely the surviving edges. If
two vertices of one group now belong to
different components they remain distinct
actual names. Edges on common sets can be
assigned just once, keeping all their ends
available. The two side pieces meet only
through their attachments to $H$ and at
permanent names.

\paragraph{Cuts in order.}
In the original drawing the primal middle of the
trace visits every intermediate $d$-level up to
an error of two, except for a bounded range at
either end. Indeed its ends reach the two separate
tails by short approaches, and $d$ changes by at
most two along a primal edge. For any central
level $i$ choose a vertex of that middle within
two levels of $i$. Follow a route of at most
$2J$ incidence edges to $V_0$ realizing its
$\ell$-value. This route cannot hit $P_J$, which
has strictly larger value. Trim to the first hit
of $V$ and the last preceding hit of $\sigma$.
The final portion joins the trace to $V$ between
them. The trace separates the two sides of
$E_V$, and the first hit is in $V_0$ for indices
sufficiently far from the ends. Every vertex
used has $d$ within $2J+4$ of $i$.

Choose these arcs at spacings $20(J+e+2)$,
omitting $2b_*$ levels at either end. They are
disjoint by their level ranges, and in order by
Lemma~\ref{mk:lem:side} on $V$. At each red hit
expose the retained group members. Each remaining
component has a connected image missing the
short arc, so the arcs split the fixed piece
as asserted. Each interval on $V$ and each end
part contains boundedly many contacts by the
same lemma. The argument uses the old metric
throughout. In particular it does not require
the primal paths to remain intact after the
auxiliary edge deletions.
\end{proof}
\subsection{The only end with an extra interval}

\begin{lemma}[Confining the vortex to the end lens]\label{mk:lem:spokes}
At most one lens of $H$ can have an open
spoke quadrangle. Such a lens is the first
one starting from a hub end. Its included
spokes form one interval. A society position
of $H$ off those quadrangles can occur only
on a bounded extreme tail. In a system of
transverse rails in the end lens only its
first rail from the hub can meet an interior
society position.
\end{lemma}
\begin{proof}
Every closed spoke cell contains the hub
$v$ on $C$, so such a lens must have $v$
as one of the two ends of the chain.
The simple boundary cuts out one angular
interval there. At any interior society
position the whole open spoke cell is
present, since a lens is cut out by incidence
edges. A boundary society vertex is at most
two steps from $C$, hence on a bounded tail.
This also covers shared edges. Finally
a spoke from $v$ to an interior society
position on a later rail would have to meet
a previous rail. The rails avoid $v$, are
vertex-disjoint and are made of primal
edges. Such a crossing is impossible.
\end{proof}

Take as a \emph{comparison part} all of
$H$ with the two fixed pieces for the
chosen trials. If the end lens has such
a sector include the entire vortex portion
there, with all its material. In the short
case use just $H$ including this portion.
In the long case let $Z$ include the
specified fixed names of Lemma~\ref{mk:lem:sides}.
For a short interval put all groups of the
boundary of $H$ into $Z$, a bounded set by
Lemma~\ref{mk:lem:side}. For both lengths
include also the following in $Z$.
\begin{itemize}
\item Use all extras and red end groups
where present. Include the groups of all
society positions on the extremes.
\item At the at most two cuts of a sector
keep the shared vortex names as in
Section~\ref{mk:sec:locations}. Include any
already fixed vortex end names from $D$.
\end{itemize}
These sets have bounded size. A society
position in the comparison whose vortex
role is outside lies on the boundary
or has that role across one of the cuts.
Conversely a vertex with a use in the
included vortex whose society position
lies outside has its name on such a cut,
or is already a shared name. Assign edges
at their actual positions or bags and
preserve these identities, even if a name
occurs in arbitrarily many bags. Thus the
rest attaches only at $Z$. Mark its eligible
names and hold its whole mask fixed during
a comparison. At the original rim any
prescribed equalities remain in force.
All ordinary positions of $M$ are already
marked. Only the stated shared names require fixed masks.
\closingpiece{150pt}
\section{A table with bounded final size}\label{mk:sec:ptable}

We explain the long comparison for a fixed
pair of trials. Retain the side modifications
of Lemma~\ref{mk:lem:sides}. Require the groups
of the chosen trial rectangles off their
lateral arcs to remain unpaid. All statuses
on $Z$ are fixed in a given entry. Work with
the actual groups of the calculation, before
undoing the temporary substitutions of
Section~\ref{mk:sec:twolists}.

\begin{lemma}[One history per final set of data]\label{mk:lem:ptable}
Fix an integer $v_0$. Consider an admissible
path and the following descriptions of
payments off $Z$ in the comparison part.
\begin{enumerate}
\item At an internal red position of the path
one eligible vertex of its group can be
declared paid, or the position is omitted.
Count positions in fixed groups as omissions
if they supply no declaration. Allow at
most $v_0$ omissions.
\item At most $v_0$ other vertices are paid,
including every private vortex-only payment.
\end{enumerate}
In deterministic polynomial time we can
retain one realizing choice for every attainable
combination of mask at $Z$, type at $Z$,
path length and the two counts. The final
number of entries is bounded by a constant.
\end{lemma}
\begin{proof}
First enumerate the set $T$ of the other
payments, with $|T|\le v_0$. It may include
a second vertex of the group of a used red
position. A later declaration cannot use
a paid identity of $T$. All payments must
be eligible and off $Z$. These identities are needed to test
an individual history. They must disappear from the set of
indices at the end.

\paragraph{Rails in a lens.}
Work through the block chain of $H$. A shared
edge has no open plane material. For each lens
with ends $s,t$, take a maximum set of disjoint
primal rails between the open sides as in
Lemma~\ref{mk:lem:transverse}, working in the whole closed
lens. Their number is the number of internal
reds on a shortest incidence path through this
lens. Such a path is used only for counting. It
need not obey the restrictions of $\mathcal P$.
Use these shortest lengths, and one step for
each shared edge, to put a reference coordinate
on the chain from $q$. It is the step number in
the concatenation of these shortest paths. Write
$\tau_i$ for the reference position of the red
on rail $i$, including the length of the preceding
blocks.

The total reference length is at least $D_0$.
Every admissible path uses all the blocks in order
and has at most $e$ additional red positions in
total compared with the reference. Within a lens
it visits all the rails. The excess positions
account for every repeated rail visit and every
visit to an internal red on no rail. This holds
whether or not the path changes direction in
the lens. A vertex of either extreme on rail $i$
has $d$-value between $\tau_i-e$ and $\tau_i+e$.
Indeed a witnessing admissible path must have
crossed all previous rails by that visit and
must still cross all subsequent rails. Thus its
step of the visit is between $\tau_i$ and
$\tau_i+e$ and differs from $d$ by at most $e$.
The same reasoning at a block end uses the
reference position of that end. Between rail
endpoints or block ends with bounded reference
separation, both extreme sides consequently have
bounded length by Lemma~\ref{mk:lem:side}.

\paragraph{Leaving room at an end.}
Reserve a bounded number of rails at each
end of each lens. At the hub end reserve at
least the first two. Include in the reserved
ranges every rail with a society endpoint
on an extreme, with a spare rail. This only
requires fixed initial and final ranges.
Indeed the levels at those contacts are
in bounded ranges of $d$ at the ends of
the whole chain. Their reference coordinates
have the same property by the preceding
estimate and the bound $e$ on the difference
between total reference length and $D_0$.
One can simply reserve $10(L_*+e+1)$ rails
at either end, taking a whole lens when
these ranges overlap.

No strip between unreserved rails meets
a spoke cell of the included vortex. By
Lemma~\ref{mk:lem:spokes} a spoke to an interior
position in the end lens stays on the hub
side of its second rail. A contact on the
extreme has been covered by the reservations.
An open spoke cell cannot cross a separating
rail. A common red would be a society
position or $v$, and a common diagonal
would itself be a spoke. A rail in a
different lens can have society contacts
only on a tail. We put the entire included
vortex into the first transition from that
end. This includes all its private vertices
and edges at every included bag. Its other
uses will be at names of $Z$.

\paragraph{Moving windows.}
Use $w_0$ of Lemma~\ref{mk:lem:trace} and put
\[
             W_0=(e+v_0+1)(w_0+2).
\]
Group the unreserved rails in a lens in
successive blocks of $W_0$, with fewer than
$W_0$ left over. In each full block permit
one of $e+v_0+1$ disjoint windows of $w_0$
consecutive rails, with a spare rail on either
side of each. Require that every rail of the
chosen window is visited exactly once, and
that $T$ misses every group in the closed
strip of the window. Such a choice exists
in each block for any given realization.
At most $e$ repeated visits can spoil windows,
and a vertex of $T$ meets at most one of
the disjoint strips. We have excluded all
vortex uses and all rim copies there.

Enumerate the segment of the path in one such
window from its first to its last rail, including
the statuses of the visited reds. Its length
is bounded in terms of $w_0,e$. Require each rail
to be visited once. Between two successive chosen
windows enumerate the connecting segment in the
closed intervening strip. Meet the end rails only
at the prescribed contact on each. Use the same
rule from a lens end to the first window or
from the last window to an end. Each such length
is bounded by the rail count and the fixed allowances.
A lens without a full block is treated in one
step, also of bounded length. These enumerations
take polynomial time in the input size. Local
paths are simple. As a rail met once separates
the prefix from the suffix, all the enumerated
pieces concatenate to a simple path when their
contacts match. Across different lenses only
their joining ends can agree. Verify the family
restrictions on every piece, including the open
face and prohibited vertices, and require the
total length to be at most $D_0+e$. Enforce distinct payment identities,
all protections and the prescribed masks. Count shared red positions
just once. Every given realization occurs in
these local choices.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,line join=round]
\fill[ink!3] (0,0)--(2,1.45)--(10.1,1.45)--(12,0)--(10.1,-1.45)--(2,-1.45)--cycle;
\foreach \h in {4.0,7.85}{
 \fill[pale] (\h,-1.45) rectangle ++(1.52,2.9);
 \foreach \j in {0,...,4}{
  \draw[teal!70] ({\h+.38*\j},1.45)--({\h+.38*\j},-1.45);}
}
\foreach \x in {2.15,2.76,3.38,6.09,6.68,7.25,9.93}
 \draw[ink!45] (\x,1.45)--(\x,-1.45);
\draw[ink,thick] (0,0)--(2,1.45)--(10.1,1.45)--(12,0)--(10.1,-1.45)--(2,-1.45)--cycle;
\foreach \x/\y in {1.75/.95,1.55/.55,1.77/-.18,1.47/-.53,1.7/-.93}{
 \draw[rust,thin] (0,0)--(\x,\y);
 \fill[rust] (\x,\y) circle(1.7pt);
}
\draw[teal,very thick] (0,0)--(1.91,.11)--(2.69,-.32)--(4.48,.33)--(5.23,.11)--(6.47,.19)--(7.67,-.34)--(8.64,.06)--(10.34,.04)--(12,0);
\foreach \x in {4.76,8.61}{
 \draw[rust,very thick,densely dashed] (\x,1.52)--++(-.18,-.67)--++(.31,-1.66)--(\x,-1.52);
}
\fill[ink] (0,0) circle(2.2pt) (12,0) circle(2.2pt);
\node[left] at (-.04,0) {$v$};
\node[right] at (12.04,0) {$t$};
\node[teal] at (4.76,1.83) {Window};
\node[teal] at (8.61,1.83) {Window};
\node[rust,align=center] at (1.13,-1.93) {Society};
\draw[rust] (1.13,-1.66)--(1.7,-.93);
\draw[ink,decorate,decoration={brace,mirror,amplitude=4pt}]
 (4.76,-1.66)--(8.61,-1.66) node[midway,below=6pt] {One transition};
\end{tikzpicture}
\caption{A lens beginning at the hub $v$. The
teal path crosses each rail of a chosen
window once. The dashed marks represent
bounded interfaces after the two local
cuts in each window. A whole rail can be
large. Its vertices are processed within a
single transition. The first transition takes
the entire vortex portion.}
\label{mk:fig:transition}
\end{figure}

\paragraph{A bounded separator inside a window.}
The chosen path segment is simple, has
bounded length, and does not visit the end
rails except at its two prescribed hits.
On each side consider the strip up to the
corresponding extreme. If the paths touch
there, separation is already possible by
exposing the common red group, or at no
cost in the case of a common blue. Indeed
after exposing all red groups on the paths,
any primal route along that side from one
rail to the other would have to pass a
pinch between the paths. This includes a
touch at an end rail. All such red groups
are exposed in the following operation.

On a side with no touch there is a rectangle
with $w_0$ disjoint row portions from the
extreme to their unique visits on the path.
The two lateral arcs, on the path and the
extreme, have bounded length by the reference
estimates. No group strictly inside this
rectangle has a payment. The guessed set $T$
misses the window and the path cannot visit
the open rectangle, even with changes outside
the window. Nor can a permanent name have
an interior position there. Apply
Lemma~\ref{mk:lem:trace} on this side.
The changes preserve tests with any masks
on the lateral groups. Use both sides,
making only these internal changes.

Set aside the two actual separators where
needed, the groups of all reds of the chosen
segment and both extreme arcs, and $Z$.
This bounded set separates the end rails in
the modified window. A component meeting both
would have a connected image on one side
of the path, contrary to the construction.
Make the separation before masking. Assign
components off the set meeting the first rail
to that end and all others to the other end.
Keep common names at the cut. All vertices
of the first end rail are thus available on
its side, and similarly at the second. Actual
vertices in one group off this interface
may be assigned to different components.
There is no identification of different
vertices of that group.

\paragraph{Transitions.}
One transition uses
the second half of one window, the intervening
strip and the first half of the next. The joining
rail can be large, but it is used wholly within
that transition. A block end between lenses acts
as a cut of bounded size or zero according as it is
red or blue. There is no need for a window in a
short lens. The distance in reference positions
between successive transitions is bounded.
Steps at the two ends of the chain have the
same description with one half omitted.

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}Z{.211\linewidth}Z{.749\linewidth}@{}}
\toprule
\textbf{Set} & \textbf{What is fixed, and for how long}\\
\midrule
Network $M$ & Mark its eligible vertices in advance.
Their deletion bits may still vary between choices.\\
Interface $Z$ & Keep these names and their mask throughout
a comparison, including the final test.\\
Exceptions $T$ & Fix the actual additional payments during
one run. At the end only their number enters the index.\\
Moving cut & Retain the current separator and the groups
used at the window, together with the nearby contacts.
A short path need not have short transverse rails.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{A fixed order for the moving cuts.}
Use a fixed pair of trials and one fixed guess $T$ of the exceptional
paid identities throughout a run. Each lens has a reference length
defined by its shortest path. Concatenate the reference lengths and
the single steps from shared edges. As cut indices use all ends of
these blocks, counting a common end just once, and the reference
position of the first rail of each full group of $W_0$ unreserved
rails. At that index the actual dividing separator can be any one
of the allowed windows of the group. Determine its edge changes
and component assignment from the window choice alone, with a fixed
tie rule. Thus the indices are fixed before any path is selected.

The indices increase by at least one and their gaps have a fixed
upper bound $g$. Indeed red rail positions increase by two, the
two reserved ranges have bounded size and there are fewer than
$W_0$ leftover rails in a lens. The first and last step of a lens
cost at most two each beyond its rail count measured in incidence
steps. A lens with no full group has bounded reference length.
Every rail used at an index is at bounded reference distance from it.

\paragraph{Extreme positions.}
There is a constant $c$ such that every red $x$ on an extreme
whose group is used on the main chain at index $i$, apart from
the permanent names $Z$ and any early introductions, satisfies
$|d(x)-i|\le c$. For an end of rail $\ell$, use $|d(x)-\tau_\ell|\le e$ and the bounded gap from $\tau_\ell$ to the cut index $i$. For a block end use its reference position. Between
such ends on an extreme the distance level cannot be below the
earlier level by more than $2e$ or above the later by more than
$2e$, by the order bound of Lemma~\ref{mk:lem:side}. Apply this with the ends
delimiting the transition, including the two entire windows.
The constant also absorbs one adjacent transition for an edge
on a common rail. This concerns the contacts along the extremes.
It places no length bound on a whole transverse rail or on the
interior of a transition.

The short cuts of a fixed side piece have increasing prescribed
levels $j$ with constant spacing. Every extreme contact in the
part between two such cuts has level within a fixed constant of
either cut's level. This follows from the $2J+4$ ranges at the
cuts, the bounded spacing and the same $2e$ order bound. The end
parts obey the corresponding assertion with levels $0,D_0$,
using the constant tails. Assign the part to the transition
containing its left cut level in reference order, choosing the
first or last transition if necessary. A change in the order of
processing a side part is allowed because the temporary graph
and the side modifications are fixed for the two trials.

\paragraph{Keeping the names.}
Choose a fixed $c'$ larger than the preceding bounds added
together, with two extra gaps $g$. At index $i$ retain the following.
\begin{itemize}
\item Keep $Z$, the actual moving separator and all the groups
exposed at that window, or the joint end group at a block junction.
\item Keep the extreme groups with $|d(x)-i|\le c'$ and the fixed
side cut groups at prescribed levels $j$ with $|j-i|\le c'$.
\end{itemize}
Use the same convention on a common segment of the two extremes.
Each set has bounded order by the level bound of Lemma~\ref{mk:lem:side},
the spacing of the cuts and the bound on group sizes. It is harmless
to introduce an actual future boundary vertex as an isolated named
vertex early, imposing its eventual mask at once. It is identified
with that same vertex at each subsequent use. An edge is entered
only when its chosen part is processed.

The occurrence interval of each such name covers all its uses on
the fixed side and on the main chain. Off the exposed groups
and the separator, each individual vertex in the open window
is assigned to one transition. Different components of a single
unexposed group can go to different transitions. A shared
vortex use is either at a name of $Z$ or in the end
transition that takes the vortex. Every society position in that
lens off the extremes lies strictly before the second rail from the
hub if that rail exists. An end lens without two rails has no moving
window and is processed in one step.
Positions on the extremes carrying a society use are already
exposed. Thus there is no delayed private use of a forgotten
vortex name.

For example, a vertex first needed long before the part
containing its declaration can enter as an isolated name.
If its final mask erases it, every later gluing also erases it.
If it stays, the name identifies the same vertex at its next
use. Thus no edge or identification is inferred from the early
introduction alone.

At first appearance guess the final payment bit, and for a paid
identity outside $Z\cup T$ keep a bit recording whether its
declaration has occurred. Before forgetting it require exactly
one declaration. A name of $T$ can never be declared again.
The status of a payment in a shared group is a status of one
actual vertex, even if that group has several components. Two
histories with the same last window, live name data, counts and
exterior-test type have the same admissible continuations.
Indeed the window separates the old and new path portions, and
every possible future graph attachment is at a retained name.
The type comparison is made after imposing the same mask on
both sides. Forget the identity of $T$ only after the final type,
length and counts have been computed. This gives a constant number
of final entries with no table over the masks of an entire rail.

\paragraph{Computing the table.}
For each transition enumerate the bounded segment and its
declarations. At a vortex end include the entire portion of
the vortex in that transition, with all prescribed statuses and
the payments of $T$. Its graph can be large, but the path segment
is short. Keep one actual history per state. To compute a new
type attach the new part to that history and apply
Lemma~\ref{mk:lem:type}. Only a bounded number of input identities
is needed in any state apart from the witness history itself.
Step counts have polynomial range. Thus the number of states
and transitions and the work per transition are polynomial.

\paragraph{What remains at the last cut.}

At the end retain just the type at $Z$
with its prescribed mask and the advertised
counts. For every realization the moving
edge changes can be undone with its chosen
payments. This preserves the type in every
exterior at the surviving names of $Z$.
Indeed no vertex strictly inside a modified
band can be identified with an outside name
or masked. Any arbitrary extra incidences
at an extra vertex are permitted by
Theorem~\ref{mk:thm:band}. Other names of $Z$
are outside each such open band. The two fixed side
changes are still common to all choices at
this pair of trials. They will be undone
after substitution. Prune over all guesses
of $T$, forgetting its identities. There
are at most $e+1$ possible lengths and only
constantly many other final indices. For a path of length $\ell$ with fixed end
colors write $r(\ell)$ for its number of internal red positions.
If $o$ declarations were omitted, the private cost is exactly
\[
                    r(\ell)-o+|T|.
\]
The first term counts positions, whereas $|T|$ counts
\emph{vertices}. A second payment at a declared position is in
$T$ and contributes its own unit. This proves the lemma.
\end{proof}
\closingpiece{150pt}
\section{Changing one interval}\label{mk:sec:rounds}

We prove the exchange in Proposition~\ref{mk:prop:path}.
The proof uses only the original path in the given choice.
It will never have to describe the geometry after a change.
For one actual interval $I$ from $q$ to $q'$ put
\[
 U_I=H_I\cup E_{A_1(I)}\cup E_{A_2(I)}
\]
in the long case and $U_I=H_I$ otherwise. The sets refer to
the original drawing. All private positions of the comparison
part belong to $U_I$, using the society position for a society
vertex with an ordinary role. Any role using a name across a
cut has the status prescribed at the interface.

\begin{lemma}[The original path outside one interval]\label{mk:lem:oneinterval}
The prefix of $P$ up to $q$ and the suffix from $q'$ each have
at most $2e+1$ vertices in $U_I$. Both miss the two side disks
of a long interval.
\end{lemma}
\begin{proof}
Each boundary vertex $y$ of $H_I$ lies on a witnessing member
of the admissible family. Its length is at most $D_0+e\le |I|+e$.
Replace $I$ in $P$ by this witness for the calculation alone.
The result is a walk of excess at most $2e$ in the enclosing
disk. Any two positions on the walk are separated along it by
at most their distance in that disk plus $2e$, by shortcutting.

In particular if $y$ also lies on the original prefix, the
closed portion between the two copies of $y$ has length at
most $2e$. So $y$ lies within the last $2e$ steps of the
prefix. The first visit of the prefix to $H_I$ is a boundary
visit, since the initial end of $P$ is outside the open
supplied disk and $H_I$ can touch its rim only at the interval
ends. An incidence edge can enter a closed lens only at a vertex
or along a shared edge. This also covers a chain of lenses and
shared portions. Hence at most $2e+1$ vertices of the prefix
are in $H_I$. Reverse the argument for the suffix.

For a long interval a boundary vertex $x$ of a side disk
lies within $2J+2$ steps of an extreme vertex $y$ with level
in~\eqref{mk:eq:smargin}. Both lengths from $y$ to the interval
ends along its witness exceed $2J+2+2e$. Indeed the two
lower bounds are $d(y)$ and $D_0-d(y)$, and
$b_*-2J-4e-4>2J+2+2e$. If the prefix or suffix contained $x$,
the witness substitution would violate the preceding shortcut
bound between $x$ and $y$. A primal edge cannot cross an open
incidence edge, so a first meeting with the boundary is detected
at a vertex. The side disks miss the entire rim. Neither outside
portion can enter one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mk:prop:path}]
Let $z_0$ bound the number of true names at an interface $Z$ of
Section~\ref{mk:sec:sides}. This bound is fixed before choosing
any table caps. Use
\[
                 v_0=t_0+u+z_0+L_*+6e+10 .
\]
Include in $L_R$ the eligible sites at the positions of $M$,
the permanent eligible contacts and all eligible interface names
of every comparison tried. For each long interval family and
pair of trials include every payment site of the final entries
of Lemma~\ref{mk:lem:ptable} with this $v_0$. For a short interval
family use Lemma~\ref{mk:lem:static}(1) on its comparison part
at private cap $v_0$, including its entire vortex portion if
present. These lists have polynomial total size in $p_0+2$.
There are polynomially many pairs of end occurrences, a constant
number of trials per pair, and constant final entry counts.
Each entry pays at most $O(p_0+1)$ sites. Only actual eligible
identities are listed.

Consider a matched private payment $x$ outside $L_R$. Its red
position is off $M$ and lies on the open part of an actual
interval $I$. In the long case choose one fitting rectangle on
each side. Indeed the portion of $P$ in $I$ stays in $H_I$
and can meet a side disk only along the corresponding extreme.
In the tried rectangle all such contacts are on the lateral
arcs, including possible erased endpoints of the end rows.
The rest of $P$ misses the side disk by
Lemma~\ref{mk:lem:oneinterval}. The $u+1$ closed rectangles on
that side are disjoint. At most $u$ can contain an unmatched
private payment off those arcs. There are no private vortex
uses in these rectangles. Thus both sides have a fitting trial.
Rim masks are permitted in the trace argument.

Now $x$ belongs to the comparison part. Every group on the
actual interval is included or exposed at $Z$, and an eligible
exposed site is already listed. Hence $x$ is private to the
comparison. Count declarations using the actual interval.
At most $t_0+z_0$ of its internal red positions lack a private
declaration, allowing for original fixed contacts and suppressed
declarations at $Z$. Positions on the open interval have
distinct groups, and every matched payment uses its actual
identity. By Lemma~\ref{mk:lem:oneinterval} at most $4e+2$ other
matched payments come from positions outside the interval.
The remaining additional private payments number at most $u$,
including all private vortex-only payments. A society payment
matched at an ordinary position outside $U_I$ cannot enter the
comparison privately through a bag, by the end cuts in
Section~\ref{mk:sec:sides}. These bounds fit $v_0$. In a short
interval there are also at most $L_*+e+1$ positions of its own,
so its whole private cost fits the same cap.

In the long case take the entry for the old counts, mask, length
and exterior-test type. The declarations and additional payments
give the same private cost. The moving changes have already been
undone for each entry. The two fixed changes can be undone for
both old and new choices, because they satisfy the unpaid
requirements of the chosen trials. In the short case use the
finite list at the actual mask and type. Either operation
preserves feasibility in the actual exterior, keeps all
shared decisions and has no greater cost. Every new payment
is listed and $x$ is absent. Expanding temporary groups with
their respective eligible masks preserves both tests and
the identity of every payment. This proves the exchange.
\end{proof}

The conclusion concerns one designated matched payment.
In particular it imposes no condition on how the witnessing
path or the geometry of the selected map would change after
the exchange. The next argument uses exactly this conclusion.

\paragraph{Why the order of quantifiers matters.}
In the vertex cover problem on a triangle $abc$, starting from
$\{a,b\}$ either paid vertex separately can be exchanged for $c$.
There is no cover on the list $\{c\}$. Individual exchanges at a
given choice therefore need not hold simultaneously. We will use
one fixed list and select a minimum over all compatible optima
\emph{before} determining which payments are matched.
\closingpiece{200pt}
\section{Putting the bounds together}\label{mk:sec:end}

\begin{proof}[Proof of Theorem~\ref{mk:thm:guarded}]
Write $a=k+b_{\rm top}+w_{\rm top}+2$
at the start of this assertion. Choose
$L=L(a)$ as specified below. Begin with
more than $L b_{\rm top}^e$ candidates.
The descent of Section~\ref{mk:sec:density}
retains $n>L b^e$ distinct candidates in
the final disk. All solutions being followed
are unrestricted optima of the fixed graph,
with earlier public choices and eligibility
respected. A candidate made ineligible in
this last disk is an original candidate.
A change within it lifts by keeping the
whole exterior fixed.

For bounded $b$ use the last paragraph of
Section~\ref{mk:sec:density}. Otherwise compute
both lists of Section~\ref{mk:sec:twolists},
whether or not an optimum exists. Let
$S_1$ be the complement in the bounded
faces of the first exterior set, and let
$S_2$ consist of the bounded faces of the
returned disks from the second search.
Each carries at least $9/10$ of all tokens.
These size statements are algorithmic on
the known drawing with the density estimate.
For the second search this follows from
the per-interval mass guarantee of
Theorem~\ref{mk:thm:crest} even when there is
no certificate. Consequently at least
$4n/5$ tokens are in both sets. The total
number of listed sites, including all
indicated contacts eligible for omission,
is below $n/2$ for sufficiently large $L$.
Choose a token in both sets whose candidate
is on neither list.

Fix a returned disk $R$ containing the chosen token in the second
search, before considering any solution. Let $L_R$ be the list of
Proposition~\ref{mk:prop:path} for this disk, before bounded-remainder
completion. Every exposed eligible site that could carry the token
has been included in the final lists. In particular the candidate
$x$ of this token is outside $L_R$.

The algorithm has now fixed $x,R,L_R$. It has not seen any
solution. For the proof start with an arbitrary compatible
optimum and fix its true exterior and its required public
decisions at the current guarded disk.
Among the compatible optima with these decisions take one, $X_0$,
minimizing
\[
                         |X_0\setminus L_R| .
\]
Here $X_0$ is the set of true paid vertices. The red positions
$X$ in Section~\ref{mk:sec:splitmap} can repeat a name or charge
a whole packet just once, so they would give the wrong count.
The secondary choice is only in the proof. It keeps the original
cost, all earlier eligibility restrictions and the fixed decisions.
The price comparisons continue to use unrestricted optimality.
Use the selected map and all geometric conclusions for this $X_0$.
There is no need to preserve a map or a path of the starting
optimum.

Apply Proposition~\ref{mk:prop:concentration}. In the case of
\eqref{mk:eq:single} the first list gives the required change
avoiding $x$. Otherwise Theorem~\ref{mk:thm:two} supplies the two
faces. By Lemmas~\ref{mk:lem:merge} and~\ref{mk:lem:merged} we either
return to the single case or obtain Lemma~\ref{mk:lem:excess}.
In the latter case the fixed disk $R$ lies inside the resulting
$W$, since the second search works for every such certificate.
Use the matching in Section~\ref{mk:sec:twolists} for $X_0$ in $R$.

\step{One exchange}
Every matched private payment in $R$ belongs to $L_R$.
Indeed, suppose $y$ were such a payment outside $L_R$. It need
not be the candidate $x$ chosen by the algorithm.
Apply Proposition~\ref{mk:prop:path} once, to $y$. Restore the
true groups and keep all other decisions. The resulting eligible
choice $X_1$ has the same required exterior and satisfies
\[
 |X_1|\le |X_0|,\qquad
 X_1\setminus L_R\ \subseteq\
       (X_0\setminus L_R)\setminus\{y\}.
\]
A strict saving contradicts unrestricted optimality. At equality,
the inclusion contradicts the choice of $X_0$. This comparison
uses the matching for $X_0$ alone.

\step{Completion}
Return to $X_0$. At most $t_1$ of its private payments in $R$
are outside $L_R$.
Expand the true groups and use Corollary~\ref{mk:cor:cap} with
the names specified in Section~\ref{mk:sec:twolists}. The chosen $x$ is outside the completed list.
If it was paid, it is private to the part being completed,
since we included every exposed eligible site in the list.
The completion therefore avoids $x$. No change
increases cost. Thus from the starting optimum we have obtained
an eligible optimum with the same required exterior decisions
avoiding $x$. This proves the safe omission.

\end{proof}

\subsection{Order of the choices}

All bounds may be rounded up. We give
the dependence since three different uses
of a constant cost are involved.

\begin{enumerate}
\item Fix $\cF,h$, the structural bounds
in Proposition~\ref{mk:prop:split}, and the
number of extras. There are only boundedly
many local apices and at most $h-1$ surviving
neighbors in the original modulator. The
bounds on interfaces at the ends of a sector
use the original retained vortex bags.

\item The intact-band and free-collar
statements are for fixed tests and a fixed
extra bound. Choose the record bound $u$
and collar presentation bound $d_*$ of
Section~\ref{mk:sec:native}. Choose the repair
bound $D$, then the crossing orders, grid
dimensions and margins of
Section~\ref{mk:sec:guards}. In particular the
permission at an initial hole is for a
matching on $4u$ ends. It allows two ends
per passage when moving a test or a
matching on $2u$ ends past other holes.
All these constants precede any bound on
the number of eligible sites in a private
group.

\item In~\eqref{mk:eq:local} choose $d_0$
to cover the small cases of the weighted
split, the contacts of one unmodified
group, the extras with the bounded end
sets in Lemma~\ref{mk:lem:layers}, including
the $3c$ bound of Lemma~\ref{mk:lem:bypass},
the gaps and one- and two-neighbor cases
of Section~\ref{mk:sec:occupy}, and the
short enclosures at the start of
Proposition~\ref{mk:prop:clean}. For the last
case there are at most $\max(D,Q_*+1)$
red positions and the true end sets.
The case with no public vertices in
Lemma~\ref{mk:lem:open} needs just the extra
bound. All these bounds concern original
neighbors in $J$. This fixes the local
cost cap. Now obtain a constant bound on
eligible sites in any one group, the load
per position and the remaining bounds in
the small comparisons.

\item Take $c_*$ to cover the purchases
of extras, the real pole and all the
constant end and record allowances in
Sections~\ref{mk:sec:density}--\ref{mk:sec:join}.
The repair, initial-hole and family bounds
give constants $C_1,C_2,K_0$ independent
of the exponents below. The constant
$c_2$ for the common path is independent
of the access length. Apply
Theorem~\ref{mk:thm:loc} with additive error
$2(c_*+q)$, density factor two and output
loss $1/10$. Take its $\eps$, decreasing
it if needed, and then $\beta$ of
Proposition~\ref{mk:prop:concentration}.
Choose the exponent $e$ for
Lemma~\ref{mk:lem:dense} sufficiently large
for that proposition and both location
theorems. The error $e_0$ in
Proposition~\ref{mk:prop:path} is a separate
constant. It uses $c_2$, not $e$ or
the logarithmic access bound.

\item Fix the threshold on $b$ for the
large-perimeter estimates. In the calculation
of the second list use the bound on temporary
group sizes for the fixed true contact
and site bounds. The cost caps used in
Lemma~\ref{mk:lem:cap} are constants, including
for all perimeters below the threshold.
The total output lengths of both searches
are polynomial in $b+2$ alone. For instance
the number of disks from the second search
is at most their total perimeter. Per disk
the length bound needed for the common path
is at most $2b+2c_*$ by~\eqref{mk:eq:large}.
The size bound for each list after completion
is therefore at most a fixed polynomial
in $a$, with no dependence on $L$ or the
order of the true graph. Take $L$ larger
than twice the sum of those bounds, the
coefficient for bounded perimeters and all
earlier lower bounds. In particular $L$
can cover the $k+O(1)$ initially lost blocks,
the fixed mass requirements of isolation
and all $O(b)$ losses since $b\ge1$.
The guarded threshold is polynomial.

\item Use this threshold in
Lemma~\ref{mk:lem:install}. Apply the two
finite inductions of Section~\ref{mk:sec:guards}
in the stated order. The required number
of tokens for a smaller list can be evaluated
at the perimeter bound from
Proposition~\ref{mk:prop:clean} before requesting
the disks. This bound is independent of their
requested number and occupancy. Each use of
a long band, selection of many disjoint
sets or descent through a smaller list takes
at most a fixed power. No such power is
iterated once per payment or once per unit
of perimeter.
\end{enumerate}

\subsection{The kernel algorithm}

\begin{proof}[Proof of Theorem~\ref{mk:thm:main}]
Use Theorem~\ref{mk:thm:width} then
Proposition~\ref{mk:prop:pieces}. Rejection
is correct in either step. In the remaining
case use the trials of Section~\ref{mk:sec:trial},
including all their public sites. For each
trial make the structural split recursively
as in Section~\ref{mk:sec:split}. There are
polynomially many pieces with polynomially
many public sites in total, and each has
a polynomial bag bound. At small interfaces
use the constant lists. For a surface piece
with too many eligible private sites apply
Proposition~\ref{mk:prop:surface}, now proved
by Theorem~\ref{mk:thm:guarded} and
Section~\ref{mk:sec:guards}. Exclude one site
and repeat until the number of remaining
eligible sites is polynomial in $k+2$.
We may keep the original graph in every
such repetition. There are at most its
order many exclusions per trial. Public
sites for an individual internal comparison
need be held fixed only for that comparison.

Every operation is deterministic polynomial
in the input size for the fixed data. Searches
over a bounded number of positions may
depend polynomially on the input order.
No such enumeration is included in the
output unless its size has separately been
bounded in the parameter. Thresholds requiring
more vertices than are present can simply
be compared with the actual counts.
When the reduced graph admits an affordable
solution, follow a minimum one in each
consistent trial, preserving its public
decisions. The eligibility invariant and
the union argument of Section~\ref{mk:sec:trial}
give an affordable solution on the final
list. Conversely any solution on the list
is a solution of the reduced graph and
lifts to the input. Apply
Corollary~\ref{mk:thm:eligible} to this list.
It returns a single equivalent ordinary
instance with encoding length and parameter
bounded by $\budget$.
\end{proof}

\subsection{A local consequence with a variable budget}
\label{mk:sec:variable}

The same argument separates the dependence on
the number of names from the dependence on the private
budget. We state the optimality hypothesis explicitly.
Given a piece $J$ with boundary $B$, an exterior and
a fixed set $Y\subseteq B$ of initially erased names, let $G_Y$ be the
glued graph with $Y$ erased. Call a feasible private
choice $X$ \emph{minimum allowing boundary purchases}
if
\[
  G_Y-X\in\cC,\qquad
  |X|\ \le\ |Z|\quad
  \text{whenever } Z\subseteq V(J)-Y
                 \text{ and }G_Y-Z\in\cC .
\]
Here $X$ is eligible and avoids $B$. A competitor $Z$
may use protected vertices as well as additional
boundary vertices. The names in $Y$ stay erased on both sides. Restricting an unrestricted
global optimum to a private part has this property
when the other payments are fixed in the exterior
and initial mask.

\begin{corollary}[Local optimum when boundary purchases are allowed]\label{mk:cor:variable}
Fix $\cC$ and $h$. Let $J$ exclude $K_h$ as a minor,
with $b$ boundary vertices, arbitrary private
eligibility and a variable budget $r$. There is a
deterministic polynomial-time construction of one
list of
\[
                       O((b+1)(r+2)^{D})
\]
eligible private sites, for a fixed $D$, independent
of the mask and exterior. For every choice minimum
allowing boundary purchases with $|X|\le r$ there
is a feasible private choice on the list of the
same cost, with the initial mask and exterior
unchanged.
\end{corollary}

\begin{proof}
Cap $r$ at the order of the piece. First suppose
the piece has a decomposition with bag size $w$.
The surface marking argument gives a polynomial
list in $b+r+w+2$. Indeed use $B$ in place of
the excluded set in the packing proof of
Theorem~\ref{mk:thm:price} and use $r$ for its payment
bound. All packed sets avoid $B$, so the initial
discard for payments loses at most $r$ sets per
packing. There are no private incidences outside
$J$. Each comparison in that proof pays only on
$J$, including possibly on $B$, and retains the
initial mask. Edges among $B$ in the exterior
do not change any neighborhood used in the proof.
This gives~\eqref{mk:eq:local} with no external
neighbor charge. Treat the exceptional set as
public. Use Proposition~\ref{mk:prop:split} and
Proposition~\ref{mk:prop:surface} as in the proof
of the main theorem, with $r$ replacing $k$.
The extra vertices paid in a comparison now
belong to $J$ too. At an actual substitution
the old public choices are preserved. A feasible
eligible choice of the same cost again meets the
minimum condition, since its exterior and mask
are unchanged. This proves the polynomial claim
for supplied width.

Apply Lemma~\ref{mc:lem:wall} to the original piece at private
cap $r$, keeping the final splitting tree in its proof. It
gives $O(b+1)$ leaves and separator positions in total, with
the constant here independent of $r$. Each leaf has boundary
size and supplied bag size polynomial in $r+2$. Every
competitor of cost at most $r$ lifts through a removal, even
when paying extra boundary names, since these only change
the mask at the original boundary. A followed minimum cannot
pay at a removed vertex, since dropping the payment and lifting
would be a strict saving. A cheaper competitor after removal
would likewise lift to a cheaper competitor before it.

Retain every eligible separator vertex. Apply the supplied-width
assertion to each leaf, regarding the current mask of its
names as initially fixed. A cheaper competitor there, even
with additional purchases of those names, would improve the
parent while keeping all prior outside erasures. The minimum
condition thus inherits at every leaf. The lists are computed
without seeing any masks. Use them successively with shared
decisions unchanged, and lift in reverse order. Summing over
the leaves gives the claimed bound.

\end{proof}

As the example of the triangles in Section~\ref{mk:sec:road}
shows, the freedom to buy a boundary name in the comparison
matters to the price estimate. The conclusion itself keeps the
initial mask fixed. It does not give an ordinary kernel with
absolute protection.
\subsection{One list for every observation}\label{mk:lpe:section}

The kernel follows Locate, Preserve, Evaluate
(Proposition~\ref{g:three}(3)). One list contains an optimum when
affordable, and Theorem~\ref{mc:thm:onepool} encodes every listed choice. Only the decision must
survive the return to an ordinary instance in Corollary~\ref{mc:cor:onepool}.
What if a second test inspects the deletions on a given set $B$?
For $U\subseteq B$ let
\[
 p_B(U)=\min\{\,|X|:|X|\le k,\ G-X\in\cC,\ X\cap B=U\,\}.
\]
Write $\min\varnothing=\infty$ and $p_{B,L}$ for the minimum with $X\subseteq L$.

\begin{proposition}[Exact traces, conditional on local selection]\label{mk:lpe:all}
Fix a minor-closed class $\cC$. Assume Theorem~\ref{mk:thm:width}
and the reductions of Section~\ref{mk:sec:pieces} for $\cC$.
Assume also the supplied-width assertion in the proof of
Corollary~\ref{mk:cor:variable} for each fixed auxiliary minor-closed
target and fixed excluded clique.
Given $G,k$ and $B\subseteq V(G)$, with all vertices initially
eligible at unit cost, we can in deterministic polynomial time
find one list $B\subseteq L\subseteq V(G)$ with
\[
 |L|\le(k+|B|+2)^{O_{\cC}(1)},\qquad
 p_{B,L}(U)=p_B(U)\quad\text{for every }U\subseteq B .
\]
\end{proposition}

Why is the local selection hypothesis needed? A minimum at a
fixed trace can lose the local comparison.
On $t$ triangles sharing just one vertex, keeping that vertex costs
$t$ deletions to obtain a forest. Deleting it costs one.
We encode the few required survivors touching a component in
the target, leaving the ordinary boundary available for purchase.

\paragraph{Encoding a bounded set of survivors.}
Fix $h$ as in Section~\ref{mk:sec:road} and $Q\in\cC$ on a constant
number $s$ of survivors $1,\ldots,s$. Each vertex $v$ of $R$ has
a set $c(v)\subseteq[s]$. Form $R^+$ by adding $Q$ and joining $v$
to $c(v)$ in $Q$. Form $\widehat R$ instead by attaching to $v$
a fresh marker $M_i$ for each $i\in\{0\}\cup c(v)$, by one edge
to a designated vertex. Index zero gives every vertex a marker.

For $q=h+2(s+1)$ obtain $M_i$ from $K_q$ by removing the edges of a star
of $i+1$ edges and a matching of $s-i$ edges on disjoint vertices.
The complements have distinct maximum degrees. All markers have
the same order and size, with at least $h$ universal vertices,
so each is 2-connected and contains $K_h$.

\begin{lemma}[Charging a deletion to the owner]\label{mk:lpe:marker}
There is a fixed ordinary minor-closed class $\mathcal D_Q$
with the following properties. For $X\subseteq V(R)$,
\[
 \widehat R-X\in\mathcal D_Q
       \quad\Longleftrightarrow\quad R^+-X\in\cC .
\]
Map any $W\subseteq V(\widehat R)$ to $\rho(W)\subseteq V(R)$
by sending each marker vertex to its owner and each original
vertex to itself. If $\widehat R-W\in\mathcal D_Q$, then
$R^+-\rho(W)\in\cC$ and $|\rho(W)|\le |W|$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{mk:lpe:marker}]
Take the minor closure of all $\widehat T$ with $T^+\in\cC$,
allowing any number of disjoint unattached marker copies in each
generator. These account for markers left when we delete an owner.
This fixes $\mathcal D_Q$ under the convention of Theorem~\ref{mk:thm:main}.

Suppose a generator contains $\widehat R$ as a minor. Consider
the branches of one marker $M_i$ in this model. At each attachment
bridge we can restrict these branches to one side. If no branch
crosses, use of both sides would give a bridge in $M_i$.
At most one branch crosses. If one does, all others lie on one
side by 2-connectivity. Restricting the crossing branch to that
side keeps it connected and retains all required adjacencies
to the other branches. Use these restrictions only to locate
the marker within its original branches.

Since $T$ excludes $K_h$, the restriction lies in one host
marker. It uses all $q$ vertices, so equal edge counts give an
isomorphism and the index is $i$. The original branch of the
owner misses this entire marker. Its union with the original
marker model must therefore use the attachment bridge, possibly
within an extended marker branch. An unattached copy cannot serve.

For each $v\in V(R)$ unite its branch with the branches of its
markers. The resulting sets are disjoint and connected. Each
contains an owner in $T$ for every required index, including zero. Intersect them with
$V(T)$. They remain connected since a pendant part cannot join
different base vertices. Edges between sets remain too, since
two disjoint connected sets meeting $T$ cannot both enter one
pendant part or use its attachment between them. Add the vertices
of $Q$ as singleton branches. This gives $R^+\preceq T^+$,
so $R^+\in\cC$.

If $R^+-X\in\cC$, then $\widehat R-X$ is a generator. Conversely
$\widehat R-W$ contains the complete decoration of $R-\rho(W)$.
Apply the preceding implication to this subgraph. Taking an image
cannot increase size, and $\rho(X)=X$. The class is proper since
it excludes a decorated $K_h$, and has unbounded order by the
allowance for unattached markers.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mk:lpe:all}]
Take $L=B$ for universal or empty targets and on any correct
rejection. For targets of bounded order $d$, take $V(G)$ if
$|V(G)|\le k+d$ and $B$ otherwise.

\emph{Locate.}
Use Theorem~\ref{mk:thm:width} and let $H$ be its returned
induced subgraph. Put back every missing member of $B$, taking
$G_0=G[V(H)\cup B]$, and add $B$ to every bag.
For $X\subseteq V(G)$ with $|X|\le k$,
\[
 G-X\in\cC
 \quad\Longleftrightarrow\quad
 G_0-(X\cap V(G_0))\in\cC .
\]
For the reverse implication restrict to $H$, lift to $G$ by
the theorem and delete any remaining vertices of $X$.
Restriction and lifting preserve the trace and cannot increase
the minimum in either direction.

Enlarge the modulator $A$ of Lemma~\ref{mk:lem:mod} on $G_0$ by $B$.
Apply the proof of Proposition~\ref{mk:prop:pieces} to this $A$.
For each $h$-subset of $A$ pack $k+h$ disjoint connected sets
off $A$ seeing it or hit all such sets with fewer than $k+h$ bags.
A packing forbids joint survival by a $K_{h,h}$ minor. Collect
the hitting bags off $A$ in $Z$. Apply Lemma~\ref{mk:lem:discard}
with $A\cup Z$ public, keeping $B$ and lifting all affordable
solutions. In the retained graph $G_1$, $G_1-A$ excludes $K_h$.
Every component $D$ off $A\cup Z$ sees fewer than $h$ surviving
vertices of $A$ in any affordable solution, counting neighbors
before private deletions.

Include $A\cup Z$ in $L$. For each such $D$ try every
$S\subseteq N(D)\cap A$ of size less than $h$ as the surviving
neighbors there. Order $S$, take $Q=G_1[S]$ and skip $Q\notin\cC$.
Put $Z_D=N(D)\cap Z$. Use the piece on $D\cup Z_D$ with
edges within $Z_D$ assigned to the exterior. Decorate each
$v\in D$ using $c(v)=N(v)\cap S$ in this order.
The markers of $Z_D$ will belong to the exterior.
The boundary is $Z_D$, and precisely the original vertices
of $D$ are eligible private sites.

For target $\mathcal D_Q$ and budget $k$ add to $L$ the private
list from the supplied-width step of Corollary~\ref{mk:cor:variable},
before seeing any mask or exterior. The undecorated piece lies
in $G_1-A$. A clique minor of order at least three restricts
to one side of a bridge, so the piece excludes $K_{q+1}$.
Attach a bag for each marker and its owner at a bag containing
the owner. For bag size $w$ the list size is polynomial in
$|Z_D|+k+w+2$. These quantities, the component count and the
$(|A|+1)^h$ bound on trials per component are polynomial in
$k+|B|+2$. Since $s<h$, only constantly many targets occur.
We may increase the fixed excluded clique order for each.

\emph{Preserve.}
Fix a cheapest affordable $X$ in $G_1$ for a trace $U$.
For the current component take the trial
$S=(N(D)\cap A)\setminus X$. Hold the payments outside $D$
fixed and take $X\cap Z_D$ as the initial boundary erasures.
To see the exact exterior, start with
$G_1-(X\setminus(D\cup Z_D))$, set $S$ aside and decorate
all remaining vertices according to their adjacency to $S$.
This is the chosen piece glued to an exterior at $Z_D$.
Indeed all other neighbors in $A$ of $D$ are already gone.
Erase $X\cap Z_D$, leaving its markers as unattached copies.
Paying $X\cap D$ now gives a member of $\mathcal D_Q$ by
Lemma~\ref{mk:lpe:marker}, since restoring $S$ in the undecorated
graph gives precisely $G_1-X$.

Any cheaper local choice $W$, even buying marker vertices or
further boundary names, would project to a contradiction. Indeed, $(X\setminus D)\cup\rho(W)$ would work in
$G_1$ at the same trace, since $\rho(W)\subseteq D\cup Z_D$
and $B\subseteq A$. Yet
\[
 |X\setminus D|+|\rho(W)|\le |X\setminus D|+|W|<|X|.
\]
Thus $X\cap D$ meets the minimum hypothesis of
Corollary~\ref{mk:cor:variable}. Its replacement uses only listed
vertices of $D$, costs the same and keeps the boundary unchanged.
By the lemma it works in $G_1$. We again have a cheapest repair
at $U$ agreeing on $A\cup Z$, so we can proceed component by
component. The final optimum lifts unchanged to $G$. Restricting
to $L$ cannot improve a price, even an infinite one.
\end{proof}

\paragraph{Evaluate.}
Proposition~\ref{front:outside} allows any subsequent cost or
condition on $X\cap B$. Use Theorem~\ref{mc:thm:onepool} on $G$
with names $L$. For trace $U$, minimize $|U|+|Y|$ over
$Y\subseteq L\setminus B$ within budget for which decoding
$L\setminus(U\cup Y)$ returns a graph in $\cC$.
This gives a polynomial-bit description of the responses
without assuming polynomial-time minimization.

\paragraph{Shared decisions.}
For a fixed number of initially unrestricted instances, use
the proof of Theorem~\ref{g:common}(i). In instance $i$ observe
$B_i=V_i\cap(J\cup A)$ where $J$ contains all shared names and
$A$ all names inspected by the outside condition. Replacements
agree on $J$, so the correction for repeated payments is unchanged.
The union of lists has size polynomial in $k+|J\cup A|+2$.
We can include protected vertices in $A$ and require them to
survive. A bound independent of the number of initially protected
private vertices remains open here.

Why fix the number of instances? Take $2r$ observed vertices, $r\ge2$. For each
$r$-subset $S$ use a separate cycle on $S$ and a private vertex
$x_S$, with forests as the target. At budget $r+1$, deleting
exactly the observed vertices outside $S$ leaves just this cycle
intact. Its private vertex is forced. One list for all traces
therefore needs at least $\binom{2r}{r}$ private vertices.
This lower bound concerns simultaneous lists alone.
\endgroup
\endgroup

%% file: part09.tex
\articlegroup{ER}{Restrictions on deletions and counting}
\unit{actions}{Feedback Vertex Set with actions and local rules}
\section{What is charged and what is observed}
A deletion of one vertex can remove any number of incident edges.
An action in the next section can instead remove several prescribed
vertices. Two different actions may touch the same site. The
number of actions purchased, the number of sites reached by one
action, and the number of rule applications reading one site are
therefore different parameters.

For example, consider the rule allowing at most one of $x,y$.
From the empty row we may add either coordinate separately. All
intermediate rows on a chain are legal, but the two additions
cannot be made together. In the terminology of \mref{F04},
this passes the interval test and fails the cube test. An implication
$x\Rightarrow y$ already fails the interval test, since $00$ and
$11$ are legal but $10$ is not. These two examples separate the
roles of bounded occurrence and bounded arity.

Theorem~\ref{act:rules} gives the occurrence classification.
It uses the deterministic cut lists of Lemma~\ref{A:lem:net}
for the cube case. For forests and the classes in
Theorem~\ref{act:cores}, one calculation bounds how many
paths between surviving contacts need to be preserved
(Lemmas~\ref{act:rank} and~\ref{act:paths}).

\smallnote{The forest search statements in Sections~\ref{module:H06}
and~\ref{module:H04} use the forest
verifier of Corollary~\ref{num:sparse}. The structural list construction precedes that solver.
The applicable rank and closure bounds are fixed with the target.}
\section{Physical actions on a forest}\label{module:H06}

\begin{prooftext}{H06}

\bstep{H06}{1}{The general problem}

Let $\mathcal A$ be an explicit list of actions on a simple
undirected graph $G$. Action $i$ costs a positive integer $w_i$
and removes a set $S_i\subseteq V(G)$ of at most $d$ vertices.
Each action belongs to one menu. We may take at most one action
per menu and must take one in every mandatory menu. An explicit
family of conflicts forbids selecting all members of any conflict.
Each conflict has size at most $r$ and each action belongs to at
most $b$ conflicts. There is no bound on a menu size or on the
number of actions removing one particular site.

Call $I\subseteq\mathcal A$ legal if it obeys the menu and
conflict constraints. Our problem asks for a legal $I$ with
\[
      w(I)=\sum_{i\in I}w_i\le k,\qquad
      G-X(I)\text{ a forest},\qquad X(I)=\bigcup_{i\in I}S_i .
\]
In particular different actions can have overlapping effects,
and $|X(I)|\le d|I|\le dk$ for an affordable choice. To protect
a vertex discard every action that removes it. Reject an empty
conflict and discard actions forbidden by singleton conflicts or
of cost greater than $k$. Reject if more than $k$ menus are
mandatory. For $k=0$ test the empty choice.

\begin{theorem}[Forest deletion by actions]\label{act:forest}
For fixed $d,r,b$ the problem admits deterministic
$2^{o(k)}N^{O(1)}$ decision and witness recovery. Given a
feedback vertex set of size $O(k+1)$, the list construction
offers sets of $O_\epsilon(k+1)$ original actions at every
fixed rate, one containing a solution whenever one is affordable.
\end{theorem}
The input length includes the lists, conflicts and binary prices.
A polynomial factor in the numerical value of $k+1$ costs only
$2^{o(k)}$. The input exponent is uniform in the rate. The
argument works also when $G$ is a disjoint union of graph
layers and an action acts in several layers at once.

\bstep{H06}{2}{Which paths must a replacement cut?}

Obtain an ordinary feedback vertex set $A$ of size at most $dk$
by Step~5, or reject. We work with the forest $F=G-A$. The
next two lemmas also apply when a solution is allowed to leave
a bounded number of cycles per component. We use that generality
in Section~\ref{module:H04}. In the present application take
$q=0$.

For a connected graph $C$ its \emph{cycle rank} is
$\beta(C)=|E(C)|-|V(C)|+1$, the number of edges outside a
spanning tree. In a multigraph count loops and parallel edges
with their multiplicities.

\begin{lemma}[Counting contacts]\label{act:rank}
Suppose each component of a graph has cycle rank at most $q$,
and put $a=\max\{1,q\}$. Take a set $W$, $e$ edges on $W$
and pairwise vertex-disjoint connected pieces $C$ outside
$W$, each joined to $W$ by $\lambda_C\ge1$ contact edges. Then
\begin{equation}\label{act:count}
               e+\sum_C(\lambda_C+\beta(C)-1)\le a|W|.
\end{equation}
Consequently there are at most $a|W|$ paths with ends in
$W$, pairwise disjoint interiors outside $W$ and no reused
edge. The two ends of one path may coincide if it forms a cycle.
\end{lemma}
\begin{proof}
Let $J$ consist of just these vertices, pieces and edges.
Any connected subgraph has rank at most that of its component,
by extending a spanning tree. Every component of $J$ meets $W$,
so $|E(J)|-|V(J)|\le(a-1)|W|$. Expanding the left side gives
\eqref{act:count} after adding $|W|$. For the path assertion,
count direct edges separately. Each nonempty path interior
is a tree with two contact edges and contributes one.
\end{proof}

\begin{lemma}[Preserving paths through a forest]\label{act:paths}
Suppose $|A|=O(k+1)$, $F=G-A$ is a forest and $q$ is fixed.
At every fixed rate we can produce alternatives, each specifying
a set $B\supseteq A$ and a universe $U$ of requests with
$|B|+|U|=O_\epsilon(k+1)$, with the following guarantee.

Fix any affordable legal $I$ with $X=X(I)$ such that every
component of $G-X$ has cycle rank at most $q$. In some
alternative there is a subset $H\subseteq U$ with these properties.
\begin{enumerate}
\item The actions of $I$ cover $H$. Each action in the input
can serve at most $3d+1$ members of $H$.
\item Any legal replacement covering $H$ deletes all of $X\cap B$.
Its remaining graph can be obtained from a subgraph of $G-X$
by adding disjoint trees and attaching trees at single vertices.
\end{enumerate}
\end{lemma}
\begin{proof}
Throughout, a held vertex lies outside $X$. A contact is an
edge, with one exterior endpoint and one interior tip. Different
contacts can have the same exterior endpoint or the same tip.

\step{Hitting paths with two held exterior ends}
For two distinct contact edges into one tree of $F$, take the
unique path between their tips, including both tips. This is a
singleton if the tips agree. Activate the path when both exterior
ends in $A$ are held. The activation is the product of their two
held bits. In a vertex-disjoint packing of active paths, at most
$dk$ paths meet $X$. For the others adjoin the two contact edges
and apply Lemma~\ref{act:rank} in $G-X$ with $W=A\setminus X$.
The packing size is at most $dk+a|A|$.

Apply Lemma~\ref{hw:lem:pierce} with this bound, using the
Boolean held bits over a finite field. The required oracle can
enumerate the paths explicitly. Some offered $Z$ meets every
active path. In each tree add to $Z$ the vertices of degree at
least three in the minimal subtree spanning its selected sites.
There are no more such vertices than selected sites, by the
degree sum in a tree.

\step{Describing the contacts of each remaining tree}
Put $B=A\cup Z$. Each component $C$ of $F-Z$ has at most two
contacts to $Z$. Two to the same vertex would give a cycle,
and three distinct neighbors would force a branch vertex of the
spanning subtree inside $C$. On the covering alternative, $C$
has at most one contact to held $A$ even before deleting any
vertex of $C$, since otherwise $Z$ would miss an active path.

Mark $C$ if it has at least two contacts to held $B$. At most
$dk$ marked components meet $X$ and at most $a|B|$ others are
possible by~\eqref{act:count}. If $\partial C$ is the set of
contacts and $h_e$ the held bit of the exterior end of $e$,
the mark is equivalent to
\[
                 \sum_{\{e,f\}\subseteq\partial C}h_e h_f\ne0
\]
over the rationals. Lemma~\ref{S:lem:basis} gives a linear list
of components containing every mark on some branch. For each
listed $C$ order its contacts to $A$, activating each by its
exterior bit. Corollary~\ref{val:first} offers in total linearly
many candidates for the first active contact. Since there is
at most one active contact, this suffices. Include the choice
of no such contact at every listed component. A \emph{layout}
consists of this proposed choice and all contacts of $C$ to $Z$.

\step{Requests and their service}
Form the following public universe $U$.
\begin{enumerate}
\item For each $v\in B$, request deletion of $v$.
\item For each listed component and each proposed layout, request
a deletion on the path between the tips of each pair of its
contacts. Keep different identifiers for coincident paths.
\item For each mandatory menu, request a choice from the menu.
\end{enumerate}
An action serves a vertex or path request if it removes the vertex
or meets the path. It serves a menu request if it belongs to that
menu. The universe is linear because each layout gives at most
three path requests. The paths themselves may be long.

In the analysis keep in $H$ just the vertices of $X\cap B$,
all mandatory menus and the following path requests. At each
marked component use its true layout. For each pair with both
exterior ends held, keep its path request exactly when the path
meets $X$. The old actions cover $H$. Each site in $B$ can serve
one such vertex request, and any other site belongs to at most
three requested paths in its one true layout. With its own
menu an action therefore serves at most $3d+1$ requests in $H$.

\step{Exchange}
Write $Y$ for the vertices removed by a replacement covering $H$.
Then $B\setminus Y\subseteq B\setminus X$. If two surviving
contact edges are joined through $C-Y$, their unique tip path
was also present in $C-X$. Otherwise that very path had a request
in $H$ which the replacement did not meet. Keep all these paths,
their contact edges, the surviving vertices of $B$ and all direct
edges between them. This is a subgraph of $G-X$. The rest consists
of detached trees and trees attached at one vertex, as required.
\end{proof}

\bstep{H06}{3}{One packing calculation for all request sets}

\begin{lemma}[Covering the requested deletions]\label{act:packing}
Given $O(k+1)$ requests, including one for every mandatory
menu served exactly by its own actions, and the incidence of
actions with requests, one can offer
linear lists of original actions at every fixed rate. For every
$H$ containing the mandatory requests, if each action serves
at most $3d+1$ members of $H$ and some affordable legal choice
covers $H$, a list contains a cheapest such choice.
\end{lemma}
\begin{proof}
For each action make one item per subset of size at most \(3d+1\) of the
public requests it can serve. Include only nonempty subsets. The item assigns just that subset of requests to the
action. The action may in fact satisfy more. Include also one token for the action's menu. For
every incident forbidden set $F$ of size $m$ give $F$ \(m-1\) distinct
private slots. Expand the item over all choices of one of these slots for
each incident $F$, using the same slots across the actions in $F$. All tokens
for menus, requests and conflict slots are disjoint types.

Every item uses at most \(D=3d+2+b\) tokens, and the number of items is
polynomial at fixed bounds. Disjoint items select at most one action per
menu. They never select all the members of a forbidden set. Conversely any
allowed family can inject its selected members of $F$ into those slots
independently for each $F$. Assign every member of $H$ to just one selected
action covering it and omit actions assigned nothing. A mandatory menu
retains an action because its request has to be assigned. This gives at most
$k$ disjoint items of total price at most $k$.

\step{Optimizing at an unknown activation}
Write $Q_i$ for the requests assigned to item $i$ and $w_i$
for its action price. Give each request $u\in U$ a variable
$z_u$ and item $i$ the activation $p_i(z)=\prod_{u\in Q_i}z_u$.
For a fixed item count order packings $\mathcal P$ by increasing
lexicographic key
\[
 \left(-\sum_{i\in\mathcal P}|Q_i|,\quad
        \sum_{i\in\mathcal P}w_i,\quad
        \sum_{i\in\mathcal P}2^{\mathrm{id}(i)}\right).
\]
At the indicator vector of $H$ a packing is active exactly when
all its assigned requests belong to $H$. Apply the preceding
assignment argument to a cheapest cover. At the resulting
cardinality, its packing assigns $|H|$ requests, which is the
maximum possible because all request tokens are disjoint. The
first active packing at that cardinality therefore covers $H$
and costs no more.

\step{Constructing the lists}
Pad each item with private dummy tokens to size $D$. Let $T_i$
be the resulting token set, and give every token $x$ a distinct
Vandermonde column $v_x$ of height $Dk$. At level $j$ associate
to a $j$-set of items the row
\[
       \left(\bigwedge_{i\in\mathcal P}
                  \bigwedge_{x\in T_i}v_x\right)
               \otimes\prod_{i\in\mathcal P}p_i(z),
\]
using fixed orders and the coefficient vector of the product.
The wedge vanishes on a token collision. The row length is at most
\[
         \binom{Dk}{Dj}\binom{|U|+(3d+1)j}{(3d+1)j}.
\]

Use the indicated additive order for a greedy row basis. Earlier rows vanish
at the point for $H$ before the first feasible active packing. Its own row is
nonzero. The retained sets are downward closed by wedging and multiplying
dependences by additional items. Repeated items vanish by their repeated
columns. Compute levels through \(\lfloor\delta k\rfloor\) by extension,
treating bounded $k$ separately. Their log size is \(O(\delta
k\log(2/\delta))\) with constants depending on $D$ and the previous list
bounds. The argument of Lemma~\ref{lc:containers} therefore
gives the needed linear-size item pools at every fixed rate. Use the empty packing
directly when $H$ is empty. Project each item pool to its original action
identifiers. The algorithm does not guess $H$ or pay for its
bit vector.
\end{proof}

Combining Lemmas~\ref{act:paths} and~\ref{act:packing} proves
the list assertion of Theorem~\ref{act:forest}. Indeed a subgraph
of a forest with additional pendant or detached trees is a forest.
The particular assignment of requests to items is used only
in the proof of coverage.

\bstep{H06}{4}{Checking an action pool}

For a pool of $p$ actions let $L$ be the union of all their sites. Its size
is at most $dp$. Use a selection bit $z_i$ per listed action
and a deletion bit $x_v$ per $v\in L$. Impose
\[
        x_v\ \longleftrightarrow\ \bigvee_{i:v\in S_i}z_i,
            \qquad \sum_i w_i z_i\le k .
\]
At most $dp$ inputs occur in the ORs altogether.
Impose menu requirements, prohibiting two per menu, and forbid each listed
conflict whose actions are still available. A mandatory menu missing from the
pool rejects. A total of $p$ menu occurrences suffices for the positive ORs.
A budget circuit of size \(O(p+k+1)\) suffices by the digit-count
construction in \hyperref[labels:digits]{Section~\ref*{labels:s7}}. No weight
proportional to the original binary prices is expanded.

Reject if $G-L$ contains a cycle. Otherwise contract each tree
there to a vertex, keeping parallel edges. A direct edge has
both ends in $L$. Write $h_v=1-x_v$, and for a contact $e$
let $u(e)\in L$ be its exterior end. Use the following tests
for a direct edge $uv$ and a contact $e$ of tree $C$ respectively,
\[
        h_u h_v,\qquad
        h_{u(e)}\sum_{f\in\partial C\setminus\{e\}}h_{u(f)} .
\]
On a feasible assignment at most $2|L|$ of these rational
polynomials are nonzero, by~\eqref{act:count} with $q=0$.
A tree with $\lambda\ge2$ live contacts contributes
$\lambda-1\ge\lambda/2$. Apply Lemma~\ref{S:lem:basis} to
obtain a linear list containing all those links on some branch.

For each omitted direct link forbid both ends surviving. For
each omitted contact forbid it to survive together with any
other contact at that tree. Thus a contracted vertex incident
to an omitted live contact is a leaf. Test the graph on $L$
and the listed incident tree vertices using just the listed
live links. Contracting a tree preserves the cycle rank, and
omitting isolated vertices and leaves preserves acyclicity.
In particular two live parallel contacts form a cycle. One
can subdivide each listed link once to use a simple graph in
the forest test of Corollary~\ref{num:sparse}. The clauses
and budget circuit above belong to the same test. Verify every
recovered action set on the original graph.

\bstep{H06}{5}{Initialization, rates and scope}

For ordinary FVS without an initial solver, process one vertex prefix at a
time. The old solution plus the added vertex is the initial modulator of size
at most the budget plus one. Apply Steps~2--4 with singleton actions and no
conflicts. The initial modulator is supplied by the previous prefix.
A failed prefix excludes a solution on the full graph. Use this ordinary routine once to obtain $A$ at budget
$dk$, then run the full action argument. Split a fixed exponent allowance
across the constant sequence of list stages in order. Their linear size
constants depend only on earlier rates and fixed $d$,$r$,$b$. The polynomial
input degree is independent of the rates. Interleaving effective rates gives
the claim.

\textbf{Consequences.}

\bpoint{$\circ$}{For paired FVS make one action of cost two per pair. For
equality groups of bounded size use their cardinalities as costs. These
conclusions hold even when pairs or groups join unrelated parts of the
graph.}

\bpoint{$\circ$}{For a disjoint family of bounded-arity local truth tables,
take one menu per scope and one option per permitted nonempty row with cost
its weight. Require a choice if the all-zero row fails. Reject an empty
mandatory menu. Use singleton menus at unmentioned sites. Arbitrary relations
work. More generally any bounded-size connected component of the graph of
local constraints can be compiled as one truth table by enumeration.}

\bpoint{$\circ$}{For simultaneous FVS take disjoint copies of the graph
layers. Give each shared name one action removing all its occurrences at its
one common price. If each name occurs in at most $d$ layers this gives the
bound even for an unbounded total number of layers. It suffices to count only
occurrences on original cycles, since other occurrences never lie on a cycle
after deletions. This includes the standard fixed-number-of-layers problem of
Agrawal et al.~\cite{ex:AgrawalSimFVS}.}

This proof bounds the number of vertices affected per action by a fixed
constant. It does not imply the same rate from a bound only on the number of
actions chosen.

\end{prooftext}
\section{Classifying rules by their occurrence bound}\label{module:F04}

\begin{prooftext}{F04}

\bstep{F04}{1}{What is classified}

Use one undirected graph, a global deletion condition, and a fixed finite
language of Boolean relations applied to the deletion bits. Allow constants
as arguments, repeated variables within one application, and protected sites.
Count one occurrence of a site per \textbf{constraint application} in which
it appears. Pins can be processed first, outside this count. Pay one per
physical site.

The three global conditions considered are forest, bipartite and separation
of two protected terminals. Neither the orders of the components nor the
numbers of sites carrying local rules are bounded. No assumption is made on
where two sites in a rule lie.

Represent a true row by its set of one positions. For each allowed row $U$ form the family

\[
D_U=\{V-U:V\in R,\ U\subseteq V\}.
\]

This family always contains the empty set. We use three tests:

\bpoint{$\circ$}{\textbf{Interval.} \(D_U\) is downward closed for every $U$. Equivalently every row between comparable allowed rows is allowed.}

\bpoint{$\circ$}{\textbf{Cube.} \(D_U=2^{S_U}\) for some set \(S_U\) at each $U$. The positions that may increase can depend on $U$.}

\bpoint{$\circ$}{\textbf{Increase.} Whenever $i$ can increase from zero to
one between any comparable allowed rows, adding $i$ to every allowed row is
legal. This strengthens the cube test by making permission independent of the
other positions.}

Each condition is tested separately on each relation. Empty relations can be
rejected on occurrence. Substituting constants and identifying repeated
variables preserves all three conditions. For interval, comparable reduced
rows and every intermediate row lift to comparable full rows. For cube,
starting at a reduced row, the selectable variable blocks are precisely those
whose entire set of occurrences is free to increase at the full row. The
increase case follows from this same argument.

\begin{theorem}[Local rules at bounded occurrence]\label{act:rules}
In each cell of the table the stated test on every relation
suffices for deterministic $2^{o(k)}N^{O(1)}$ search. For OCT
and vertex separation the same condition gives a deterministic
polynomial kernel with budget at most $k$.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}Z{.39\linewidth}Z{.23\linewidth}Z{.32\linewidth}@{}}
\toprule
Applications per site & Feedback Vertex Set & OCT and vertex $s$--$t$ cut\\
\midrule
At most one & All relations & Cube\\
At most $c$, fixed $c\ge2$ & Interval & Cube\\
Unrestricted & Increase & Increase\\
\bottomrule
\end{tabular}
\end{center}
When the test fails, effective deterministic $2^{o(k)}N^{O(1)}$
time implies $\fastbar$. An effective bounded-error randomized
algorithm of this speed would give a bounded-error randomized
FPT algorithm for Clique. For OCT and vertex separation, failure
of the interval test already gives $\mathsf{W[1]}$-hardness
at one occurrence.
\end{theorem}

The forest column also holds for the fixed classes of
Theorem~\ref{act:cores} before imposing extra induced
obstructions. See Step~5 of \mref{H04} for this extension.
For the unrestricted row use Theorem~\ref{A:thm:main} for
cuts and odd cycles and Corollary~\ref{hw:cor:families} for
forests. In the randomized implication, compose the same
deterministic reductions with the assumed algorithm.
The remaining steps prove the two bounded-occurrence rows.

\bstep{F04}{2}{All relations in one occurrence for FVS}

After substituting pins, scopes are disjoint. Use the menu per scope in
\insideproof{module:H06}{bounded action forest repair}. The options are
precisely the nonempty permitted rows, each deleting its own set of sites at
cost its size. A choice is mandatory if zero is forbidden. Add a menu with a
single optional purchase at each unmentioned vertex. This preserves costs in
both directions.

In particular perfect equality matching costs two per selected pair, and a
matching of negative conflicts permits at most one selection in each pair.
Both are in the upper regime.

\bstep{F04}{3}{Bounded occurrences}

First charge all forced purchases, delete them from the graph
and substitute their values and all protected bits in the
constraints. Use $k$ for the residual budget. Let $c$ bound
occurrences and $d$ bound arity. Write $\mathcal B$ for the
applications whose relation excludes the empty row, and let
$A$ be the union of their scopes. In a feasible instance
\[
               |\mathcal B|\le ck,\qquad |A|\le cdk .
\]
Indeed each such application must see a purchase and each
purchase belongs to at most $c$ applications. Reject if the
first bound fails.

\step{Cube for cuts and OCT}
At a zero-valid application the cube condition with
$U=\varnothing$ gives $R=2^S$ for a set $S$ of positions.
Protect the
other positions and discard the application. All the remaining
conditions are on $A$, and there is no need to enumerate their
satisfying assignments. Use $A$ as the observed set in
Lemma~\ref{A:lem:net}. Keeping all bits on $A$ preserves
\emph{any} formula on them.

For search take the ordinary initial transversal from
Section~\ref{A:sec:search}, ignoring the rules and protections
only in this initialization. Use the two terminals for separation.
The boundary has size $O(k+1)$. Each list admits the deterministic
bounded-width test there, with the remaining relations on $A$
encoded by their forbidden patterns. For the kernel use the
polynomial transversal and the single set of
Section~\ref{A:sec:kernel}. Its vertex construction keeps $A$
and realizes the equations by edges and protected vertices.
Leave the applications on $A$ unchanged. No new application
is needed except for pins, which are outside the occurrence
count. A self-pair forcing deletion is also a pin. The output
therefore has the required occurrence bound and budget.

\step{Interval for FVS}
A zero-valid interval relation is downward closed. It can be
specified by forbidding all-selected subsets minimal outside
the relation. Each such conflict has size at most $d$ and
each site is in at most $c2^d$ conflicts. Use one optional
singleton action per site with these conflicts.

Enlarge the initial feedback set by $A$. In
Lemma~\ref{act:paths} a singleton action at an observed site
can serve only the request to delete that site, since no
interior path meets the exterior. The packing of
Lemma~\ref{act:packing} uses only items assigned a nonempty
subset of active requests. Thus for a reference deletion $X$
a covering choice $Y$ satisfies $Y\cap A=X\cap A$. Include
the available singleton actions of $A$ on each list and check
the remaining relations in the verifier. Exact agreement is
needed only for the covering choice. This proves the positive
bounded-occurrence assertions.

\bstep{F04}{4}{Failing the interval test}

Choose \(U\subset V\) allowed with a missing intermediate row. Along any
increasing single-site path in the Boolean interval that visits that missing
row, find the first failed step. Hence we can take \(U'\) allowed and \(i\in
V-U'\) with \(U'\cup\{i\}\) forbidden. Substitute $x$ at $i$ and $y$ on the
other positions of \(V-U'\), with constants of \(U'\) elsewhere. Writing $R'$
for the resulting binary relation, we have
\[
              \{00,11\}\subseteq R'\subseteq\{00,01,11\}.
\]
Thus $R'$ is equality or the implication $x\Rightarrow y$.
Both use one application, even if an argument is repeated.

For cut and OCT the \insideproof{module:Q12}{paired construction} needs only one such oriented constraint per candidate and already gives $\mathsf{W[1]}$-hardness.

For FVS, group occurrences of each Boolean option in the equality
construction in Section~\ref{R:sec:barriers}. Use a directed cycle of these
implications through its copies. This forces equality while using at most two
applications at each copy. For two copies use both directions and for one
copy omit the constraints. The remainder of that reduction has disjoint
positive clauses, implemented by disjoint cycles with fixed protected
padding. The budget stays \(O(t^2\log(n+2))\) for a $t$-clique on $n$
vertices. This gives the stated effective subexponential barrier starting at
occurrence two.

\bstep{F04}{5}{Failing cube while passing interval}

At some $U$ the family \(D_U\) is downward closed but not the full powerset
of the positions individually available. Choose a minimal missing set $L$
within those positions. It has size at least two. Partition it into two
nonempty parts, put $x$ on one and $y$ on the other, fix $U$ to one and the
rest to zero. The resulting relation is precisely NAND. It costs one
application on the pair $x,y$.

Here is a disjoint-pair construction for separation. It differs from simply
imposing all incompatible pairs of labels, since one site may have only one
local partner.

Take $t$ vertex selectors with possible values the vertices of the input
clique graph, and one edge selector per pair of positions with possible
values the oriented edges. Write vertex IDs with
\(h=\lceil\log_2(n+2)\rceil\) bits. Each edge selector must agree on its
endpoint IDs with two vertex selectors. If a domain is empty return a fixed
negative instance. Use a full binary tree per selector of height the ceiling
log of its domain size, padding by repeating values at leaves. All roots are
the single protected source $s$, and all other tree sites are protected.
Subdivide each tree edge by a deletable gate and put a NAND on the two
sibling gates at each parent.

For every endpoint comparison, bit position and side of the comparison,
create \textbf{two} output vertices, one for zero and one for one. Connect
them to the protected sink. Join each leaf to the output on its side for its
own bit value, for each comparison involving its selector. Many leaves can
share one output. Between sides impose only the two NANDs left-zero/right-one
and left-one/right-zero. Every gate and output belongs to just one local
constraint.

At every reachable tree node at least one child remains reachable. Thus there
is a reachable leaf per selector. All of that leaf's corresponding outputs
must be deleted. The two NANDs force agreement of reachable values at each
bit, giving a clique. Conversely choose the leaves of a clique solution. At
every step on a chosen branch delete the unused sibling gate. Delete the one
chosen bit output on each side of each comparison. This respects every NAND.
Before taking a first output edge a path from $s$ can reach only a chosen
leaf in its selector. All its outputs are gone. In particular the sharing of
an output among many leaves does not cause leakage.

Let $h_i$ be the height of selector $i$. Each of the
$\binom t2$ edge selectors has two endpoints, and each of
the $h$ bit comparisons at an endpoint uses one deletion
on each side. The budget is therefore
\[
                  \sum_i h_i+4h\binom t2=O(t^2\log(n+2)).
\] For OCT subdivide every graph edge once with a protected vertex and add
the edge between the two protected terminals. All original sites are on the
same shore before adding that edge. A surviving terminal path now closes to
an odd cycle, and every odd cycle arises this way. Keep the same local
matching. The budget bound and Lemma~\ref{hard:lemma} give the
time implications. This completes the proof of
Theorem~\ref{act:rules}.

\bstep{F04}{6}{Reading the distinction}

For disjoint rules, a pair asking for equal decisions already gives
$\mathsf{W[1]}$-hardness on the cut and OCT sides. FVS permits any truth
table in this regime. Increasing the incidence bound from one to two lets
equality travel arbitrarily far, creating a Clique barrier for FVS even on
disjoint cycles. Conversely boundedly many negative conflicts per site leave
the FVS packing proof intact.

These conclusions concern constraints placed externally on deletion bits.
They do not imply the same lower bounds when the constraints must be attached
to actual graph edges or the interaction graph must be planar together with
the supply.

\end{prooftext}
\section{Components with finitely many cycle cores}\label{module:H04}

\begin{prooftext}{H04}

\bstep{H04}{1}{A structural sufficient condition}

\begin{theorem}[Deletion to a class with finitely many cycle cores]
\label{act:cores}
Let $\mathcal C$ be a fixed class of finite simple graphs
containing the one-vertex graph. Assume the following properties.
\begin{enumerate}
 \item $\mathcal C$ is closed under subgraphs, disjoint unions
 and attaching a new leaf.
 \item Subdividing edges preserves membership in both directions
 whenever the unsubdivided graph is simple.
 \item Every component of a graph in $\mathcal C$ has cycle
 rank at most a fixed $q$.
\end{enumerate}
Vertex deletion to $\mathcal C$ admits deterministic
$2^{o(k)}N^{O(1)}$ decision and recovery, also in the bounded
action model of Theorem~\ref{act:forest}. Condition~2 may
instead be replaced by minor closure, or by the following
assumption. In each core shape of Step~2, membership is
determined by each path length up to a fixed threshold and
by its residue modulo a fixed positive integer thereafter.

For the algorithmic assertion one may additionally forbid
any fixed finite family of induced subgraphs.
\end{theorem}

For example, requiring cycle rank at most $q$ in every component
defines the $q$-pseudoforests. At $q=0$ we get forests and
at $q=1$ we get pseudoforests. Other examples are the bipartite
$q$-pseudoforests, using parity of the path lengths, and
$q$-pseudoforests in which no two cycles share an edge.
The class is fixed. Its finite acceptance tables are part of
the algorithm.

\begin{proof}
We first encode a core by a finite record. We next find a list
of actions preserving a valid solution without knowing the
records of its components. Only in the last step do we have
to recognize the actual records.

\bstep{H04}{2}{Finite shapes}

Repeatedly remove leaves and isolated vertices. Every tree disappears. In a
connected graph of positive cycle rank a connected minimum-degree two core
remains, with unchanged rank. Removing and restoring the pruned trees
preserves membership by condition 1.

Fix the bound $q$. For a cycle record one vertex and one loop, with length
equal to the order of the cycle. Otherwise suppress all maximal chains of
degree-two vertices in the core, keeping parallel edges and loops. The
resulting connected multigraph $P$ has minimum degree three. Since
\(\sum_v(\deg(v)-2)=2\beta-2\), it has at most \(2q-2\) vertices and \(3q-3\)
edges. Thus there are finitely many shapes. In each shape distinguish the
edges and their two incidences, even at loops. Each edge has a positive
integer length. Simple realizations require loop lengths at least three and
at most one length-one edge in a parallel class of nonloops.

Under condition 2, two simple realizations of the same shape have a common
subdivision obtained by coordinatewise maxima. Hence their answers coincide.
For a minor-closed class, rejected simple length vectors form an
upward-closed set, since shorter realizations are minors of longer ones. The
simplicity conditions also persist under increasing lengths. There are
finitely many coordinatewise minimal rejected vectors. Indeed any infinite
sequence of nonnegative integers has an infinite nondecreasing subsequence,
either constant or strictly increasing. Apply this successively in the fixed
number of coordinates to rule out an infinite antichain. A threshold above
every entry of the minimal vectors therefore suffices.

For all cases choose common constants \(h\ge3\) and \(p\ge1\). Record a length $m$ by

\[
\rho(m)=m\quad(m<h),\qquad
\rho(m)=h+((m-h)\bmod p)\quad(m\ge h).
\]

This is compatible with adding any nonnegative length. The accepted records
are finitely many shapes $P$ with one such value per edge. Membership can be
checked in polynomial time by pruning, suppressing, then checking the
finitely many labelings. Reject above rank $q$.

\bstep{H04}{3}{Finding a forest in the part that can interact}

Assume initially that $A$ is given, $|A|=O(k+1)$ and
$G-A\in\mathcal C$. We explain how to obtain $A$ after
giving the verifier. For this step $\mathcal C$ denotes the
base class before imposing additional forbidden induced graphs.
Enlarging $A$ preserves its defining property.

A tree attached by one edge to the surviving exterior may
always be restored. A cyclic component attached by one edge
may not. For example, take two triangles joined by a bridge
$ab$ and $A=\{a\}$. For $q=1$, deleting a nonbridge vertex
of the triangle containing $b$ suffices. Restoring that vertex
raises the cycle rank of the connected component to two, even
though the triangle has only one contact to $A$.

\step{Optional finite obstructions}
List the vertex sets of their induced occurrences as
bounded-size demands. An affordable repair $X$ hits them
all and $|X|\le dk$. By Lemma~\ref{S:lem:positive} there
is a list $Q$ of size $O_\epsilon(k+1)$ on some branch
such that $X\cap Q$ hits all demands. Add $Q$ to $A$.
In the verifier require at least one deletion in $Q$ from
each demand, treating sites outside the action pool as
undeleted. We need to retain the requested deletions in
$Q$. Other sites of $Q$ may also be removed. Every induced
occurrence in the survivor would be an unhit original one.
If there are no extra prohibitions use $Q=\varnothing$.

\step{Listing the components that require attention}
Fix an affordable legal collection for the coverage proof,
write $X$ for its removed sites and put $W=A\setminus X$,
$a=\max\{1,q\}$. For each component $C$ of $G-A$ let
$\lambda_C$ count the contact edges from $C$ to $W$,
\emph{before} any deletion within $C$. Mark exactly the
components satisfying
\[
 \begin{array}{ll}
      \lambda_C\ge2 &\text{if }\beta(C)=0,\\
      \lambda_C\ge1 &\text{if }\beta(C)>0 .
 \end{array}
\]
At most $dk$ marked components meet $X$. The others are
present in $G-X$ and each contributes at least one to the
left side of~\eqref{act:count}. Thus the number of marks
is at most $dk+a|A|$.

Let $h_v=[v\in W]$ for $v\in A$. For each contact $e$ of $C$
write $v(e)$ for its end in $A$. Use the polynomials
\[
 p_C(h)=
 \begin{cases}
  \displaystyle\sum_{\{e,f\}\subseteq\partial C}
                h_{v(e)}h_{v(f)},&\beta(C)=0,\\[3pt]
  \displaystyle\sum_{e\in\partial C}h_{v(e)},&\beta(C)>0 .
 \end{cases}
\]
At the hidden Boolean point their nonzero support over the
rationals is precisely the marks. Different edges at a common
exterior vertex count separately. By Lemma~\ref{S:lem:basis}
we obtain lists $\mathcal L$ of $O_\epsilon(k+1)$ components,
one containing all marks. All remaining arguments for coverage
refer to such a list.

\step{Breaking the listed cycles}
For each $C\in\mathcal L$ choose a spanning tree and take one
endpoint of every edge outside the tree. Put these endpoints
in $A'$, together with $A$. Since $C\in\mathcal C$, the number
of new endpoints from $C$ is at most $q$. Thus
\[
  G'=G\!\left[A\cup\bigcup_{C\in\mathcal L}V(C)\right],\qquad
  |A'|\le |A|+q|\mathcal L|,\qquad G'-A'\text{ is a forest}.
\]
We have put no bound on the total number of cycles of $G-A$.
The unlisted components are set aside only during discovery.
Actions keep their original identities, menus, conflicts and
prices, using just their effect in $G'$ to determine which
requests they serve. This effect may be empty.

\step{Exchange and restoration}
Use Lemma~\ref{act:paths} on $G'$ with exterior $A'$.
The path packing bound is $dk+a|A'|$. After piercing and
closing under branch vertices, the number of marked trees
at $B=A'\cup Z$ is at most $dk+a|B|$. Both are linear at
the previously fixed rates. Apply Lemma~\ref{act:packing}
to the resulting requests, charging an action once even
if it also removes vertices outside $G'$.

Let $Y$ be the effect in the full graph of a covering
replacement. We have $X\cap B\subseteq Y$. In particular
$A\setminus Y\subseteq W$. In $G'-Y$ all paths joining
surviving contacts occurred in $G'-X$, and the other parts
are trees attached at most once, by Lemma~\ref{act:paths}.
Thus $G'-Y\in\mathcal C$ by condition~1. An unlisted cyclic
component of $G-A$ has no contact to $W$, so whatever the
replacement leaves there is a detached subgraph of a member
of $\mathcal C$. An unlisted tree has at most one contact
to $W$, and its surviving subtrees can also be restored.
No new link between exterior components is introduced.
It follows that $G-Y\in\mathcal C$. The hits in $X\cap Q$
survive as paid deletions. This proves coverage, including
when actions overlap or have effects on both sides of $G'$.

\bstep{H04}{4}{Checking a linear action pool}

For one offered set of actions, let $L$ be the union
of all sites they remove in the original graph. Impose the
menu, conflict, price and site-bit tests of Step~4 of
\mref{H06} and the additional hits, if any. First require
$G-L\in\mathcal C$ by Step~2, since $G-L$ must occur as an
induced subgraph of the survivor. A vertex of $L$ is live if the selected actions leave
it present. Keep the edges inside $L$ with both ends live, all
live contacts from $L$ to cyclic components of $G-L$, and the
live contacts to each tree component with at least two such
contacts. A contact is an edge and different contacts at the same
vertex count separately.

To bound the total number $m$ of these edges, apply
Lemma~\ref{act:rank} with $W$ the live sites of $L$.
Each retained tree with $\lambda\ge2$ contacts contributes
$\lambda-1\ge\lambda/2$ to~\eqref{act:count}. A cyclic
component with $\lambda\ge1$ contributes at least $\lambda$.
Direct edges count once. Hence $m\le 2\max\{1,q\}|L|$.

The three support tests are respectively a product of two live
bits, one live bit, and a live bit times the sum of the other
contact bits at the tree. Apply Lemma~\ref{S:lem:basis} over the
rationals. For an omitted internal edge forbid both ends live.
Require an omitted cyclic contact to be inactive. For an omitted
tree contact forbid its simultaneous presence with any other
contact at that tree. These constraints cost at most two literals
apiece. Only detached components and trees attached once can
now be lost. Closure under disjoint unions and adding a leaf,
and closure under subgraphs in the other direction, justify
their omission.

\step{Shortening the fixed pieces}
For each protected component with some listed contact, retain every listed
inner tip and prune all \textbf{other} leaves repeatedly. Replace each chain
with internal degree-two vertices avoiding the tips by a path of length
\(\rho(m)\). Tips are always endpoints of chains, including in a cycle.
Retain the direct links and the listed contact edges with their usual
activation bits.

If there are $t$ marked tips, all leaves of this reduced piece are among
them. Apart from a singleton, the degree sum bounds the number of
degree-three-or-more vertices by \(t+2q\). Breaking also at the marked tips
gives \(O(t+q+1)\) chains. At fixed $q$, $h$, $p$ the total order and number
of edges are linear in the pool and link list. Discarded protected components
and omitted contacts have no effect by the same argument as before. The
shortening works simultaneously for every permitted activation. A chain
internal to a protected piece either disappears during final pruning or
remains intact in a core path, possibly as part of a longer path. Length
replacement commutes with adding those other lengths. It never changes the
branch incidences or makes a simple graph nonsimple.

\step{Certifying the core}
The following verifier acts on this linear-size graph with
variable live edges. It uses only linear space for Boolean choices,
fixed-width clauses and a fixed number of forest and positive connectivity
tests from the connectivity theorem (Theorem~\ref{active:thm}).

\begin{enumerate}
\item Mark vertices and edges of a prospective core. Every marked edge must
be live and have marked endpoints. Require every marked site to have at least
two marked incidences. Take all other live edges and join a fresh apex to
every marked site. Require this graph to be a forest. This says precisely
that the unmarked edges form trees meeting the core in at most one site each.
It also excludes an extra edge directly between core vertices.

\item Label each marked site with one accepted record. Require equality of
records across each marked edge. A site is either a vertex of the record,
with its specified role, or an internal vertex of one of the record's paths.
Require the induced marked graph on internal sites to be a forest. Thus no
extra component can be made solely of internal sites. For a pure cycle choose
one site for its single loop role.

\item Choose a spanning forest $T$ of the marked graph. Require $T$ to use
only marked edges, to be acyclic, and to connect the ends of each marked
edge. For each possible role (record, vertex) require $T$ plus an apex
adjacent to \textbf{all} sites in this role to be a forest. One test per role
is sufficient. Two such sites in the same component would give a cycle
through the apex. Therefore every role appears at most once per connected
component.

\item Orient each template edge once, including a start and end incidence for
a loop. Label and orient each marked graph edge by a template edge in its
record. A role vertex realizes exactly the required incoming and outgoing
incidences, one of each prescribed kind and no others. An internal site has
exactly one incoming and one outgoing incidence of its one edge type. Carry
the length state starting at zero, applying \(x\mapsto\rho(x+1)\) across each
edge, forwarding it at internal sites and testing the prescribed final state
at the end role.
\end{enumerate}

Local degree checks in this description need only a finite-state scan of the
incident flags at each vertex. The sum of list lengths is linear. A constant
number of states and gates per incidence suffices even at vertices with many
inactive incident edges. Use one copy of the graph per forest test, with
conditional edges specified by constant-size predicates. The number of copies
depends only on the class.

To see soundness, every nonempty marked component contains a role, since
internal sites alone would need a cycle. Following a prescribed edge through
internal sites must reach its end role. It cannot enter a cycle of internal
sites. Connectedness of the template forces all roles to occur. Item~3 gives
uniqueness, and the incidence checks then realize precisely one chain per
edge, with the required length. Any remaining marked edges would belong to an
all-internal cycle. Item~1 certifies that all other edges merely attach
trees. Conversely an actual core provides all labels and states, and any
spanning forest of it passes the apex tests.
\step{Initialization and time}
First solve ordinary deletion to the base class with cap
$K=dk$. Insert the vertices one at a time. A solution on the
preceding prefix together with the new vertex gives a set
$A$ of at most $K+1$ vertices leaving a member of $\mathcal C$.
Apply Steps~3--4 with this supplied set, budget $K$, singleton
actions and no other constraints. Begin with the empty graph
and retain one recovered solution after each successful insertion.
A failed prefix rules out the full instance by subgraph closure.
Since any affordable action collection removes at most $dk$
vertices, failure rules out such a collection too.

With the resulting ordinary modulator use Steps~3--4 once
with the actual actions and any additional finite prohibitions.
For budget zero check the empty choice directly. There are
polynomially many prefix calls. Within each call choose the
rates of the constant number of list stages in order, allowing
for the linear-size constants of the preceding stages. Since
$d,r,b,q$ and the tables are fixed, the input exponent is
independent of these rates. The verifier uses
Corollary~\ref{num:sparse}. Proposition~\ref{g:three} and
verification on the original graph give the asserted
deterministic time and recovery.
\end{proof}

\bstep{H04}{5}{An occurrence classification uniform over the class}

\begin{corollary}[Local rules for finite cycle cores]\label{act:core-rules}
The forest column of Theorem~\ref{act:rules} holds for each base
class in Theorem~\ref{act:cores}. This statement omits the
optional extra induced prohibitions.
\end{corollary}
\begin{proof}
\step{Local rules}

Use one menu per disjoint scope, or boundedly many conflicts
per singleton action for bounded occurrence, just as in
\mref{F04}. To preserve the choices at observed vertices
put them in $A$ before listing components in Step~3. A singleton
action at a site in $A$ cannot serve a path request. With no
mandatory menus for these actions, an active packing covering
the requests uses that action exactly when its site is
requested. This gives the exact trace. For unrestricted
increase languages apply~\eqref{R:eq:identity}, using the
linear lists of Lemma~\ref{S:lem:positive} and protecting
rigid sites outside the resulting observed set. The same
trace argument applies.

\step{A long demand}
For the lower bounds choose once and for all a connected member $H$ of
maximum cycle rank, which exists by the bound and inclusion of the single
vertex. Protect $H$. Realize one long positive demand by a simple cycle
through a vertex of $H$ and all the demand's variables, with fresh protected
padding to ensure length at least three. Use a fresh $H$ and disjoint
variables per demand as in the lower-bound constructions. An unhit cycle
increases the maximum rank by one. Indeed with $l$
the cycle length, the new component has rank
\[
       |E(H)|+l-(|V(H)|+l-1)+1=\beta(H)+1.
\]
After a hit, only trees attached to $H$
and detached trees remain. This realizes exactly the long demands without
changing their costs or rule occurrences. For the class of all pseudoforests one may take a
protected triangle as $H$.
\end{proof}

\end{prooftext}
\clearpage
\unit{octside}{Hereditary restrictions on an odd cycle transversal}
\begingroup
\def\U{\mathcal U}
\def\E{\mathcal E}
\def\bits{\log_2}
\def\per{\operatorname{per}}
\def\D{\mathcal D}
\def\Bip{\mathsf{Bip}}
\def\oct{\operatorname{oct}}
\def\polytime{\mathsf{P}}
\def\ind{\overline K}
\section{Which deletion sets encode Clique?}\label{octside:s1}

Fix a hereditary class $\D$ of finite simple graphs.
On input $G,k$ we ask whether some $X\subseteq V(G)$
of size at most $k$ satisfies
\[
                    G[X]\in\D,\qquad G-X\text{ is bipartite}.
\]
Call this $\D$-OCT. In the companion separator problem
we also have distinct terminals $s,t$, require
$X\subseteq V(G)-\{s,t\}$ and replace the bipartiteness
test by disconnection of $s,t$ in $G-X$. In both
questions the edges of $G[X]$ are the original edges.
There is no additional graph of conflicts.
Marx, O'Sullivan and Razgon \cite{octside:1} established fixed-parameter
tractability for every decidable hereditary $\D$. We study finer
distinctions inside this FPT family.

\begin{theorem}[Restrictions on an odd cycle transversal]\label{octside:main}
Let $\D$ be fixed, hereditary, polynomial-time recognizable, and
different from the class of all graphs.
\begin{enumerate}
\item If $\D$ omits even one edgeless graph, all feasible sets
can be listed in polynomial time.
\item If $\D$ contains every edgeless graph, $t$-Clique on $n$
vertices reduces in polynomial time to $\D$-OCT at
$k=O_{\D}(t\log(n+2))$. One may instead have bounded degeneracy
at $k=O_{\D}(t^2\log(n+2))$.
\end{enumerate}
In the second case we supply an optimal ordinary OCT of constant
size and a valid constrained solution of size $k+1$.
The feasible sets of size at most $k$ correspond
bijectively to the $t$-cliques of the input.
\end{theorem}

\paragraph{Consequences.}
The first case has a constant decision kernel and polynomial-time
optimization and counting. The second gives simultaneous conditional
barriers to polynomial compression, polynomial Turing kernels and
effective deterministic $2^{o(k)}\poly(|G|)$ time. Section~\ref{octside:s10} distinguishes
their assumptions. No fast SAT or contraction premise enters the proofs.

\begin{theorem}[Restrictions on a bipartite separator]\label{octside:cut}
On bipartite inputs, for a fixed hereditary polynomial-time
recognizable $\D$, the separator problem is polynomial
if $\D$ contains every bipartite graph or omits some
edgeless graph. Otherwise both reductions of
Theorem~\ref{octside:main} hold, with an optimal
ordinary separator of constant size supplied.
\end{theorem}

For $\D$ the class of all graphs, the first question
recovers ordinary OCT. This is why the first theorem
requires a proper class. Here are four examples.

\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}L{.38\linewidth}L{.51\linewidth}@{}}
\toprule
Condition on the deleted vertices & Outcome for $\D$-OCT\\
\midrule
Induce a clique & Polynomial, since two isolated vertices fail.\\
Form an independent set & Clique reduction with ordinary optimum two.\\
Induce a forest or a cluster graph & Clique reduction with ordinary optimum four.\\
Induce a triangle-free graph & Clique reduction with ordinary optimum three.\\
\bottomrule
\end{tabular}
\end{center}

\section{The easy case has bounded overlap}\label{octside:s2}

\begin{lemma}[Bounded intersection of the two classes]\label{octside:overlap}
Let $\mathcal A,\mathcal B$ be fixed hereditary
classes with polynomial recognition. Suppose every
member of their intersection has order at most $b$.
All sets $X$ satisfying
\[
                   G[X]\in\mathcal A,\qquad G-X\in\mathcal B
\]
can be listed in $(|V(G)|+2)^{O(b+1)}$ time. A
cardinality cap can be imposed throughout.
\end{lemma}
\begin{proof}
Given two such sets $X,Y$, the graph on $X-Y$
belongs to both classes, by restriction from $G[X]$
and $G-Y$. Therefore
\begin{equation}\label{octside:diff}
                 |X-Y|\le b,\qquad |Y-X|\le b.
\end{equation}
Assume the empty graph belongs to both classes,
since otherwise no solution exists.

\step{One prefix at a time}

Insert vertices in any order, keeping a feasible set $X$ on the old
prefix. Start with the empty set. At a new vertex $v$ try dropping
at most $b$ old members of $X$, adding at most $b$ old nonmembers,
and either including or omitting $v$. Check both graph conditions
and the budget directly. The restriction of any feasible new set
to the old prefix was feasible there, so the difference bound
guarantees success if a new solution exists. Failure rules out the
whole input by heredity. There are $|G|^{O(b+1)}$ trials in total.

\step{List all solutions}
Given a feasible set on $G$, vary it by the same two differences
and keep exactly the valid results. The enumeration is polynomial
for fixed $\mathcal A,\mathcal B$, and supports additional prices by evaluating each
set. In particular it yields the optimum and its multiplicity.
Each pair of differences determines exactly one result.
\end{proof}

\begin{proof}[Polynomial cases of Theorems~\ref{octside:main}
and~\ref{octside:cut}]
Let $\ind_a\notin\D$. For the empty class simply reject.
Otherwise take $a\ge1$. A bipartite graph in $\D$ has
at most $b=2(a-1)$ vertices, since each color class
has at most $a-1$ members. Use Lemma~\ref{octside:overlap}
for OCT. On a bipartite input enumerate the separator
directly through size $b$. If $\D$ contains all
bipartite graphs, solve the ordinary terminal cut by
vertex splitting and maximum flow, protecting both
terminals. This also detects adjacent terminals.
\end{proof}

\boxtext{\lab{The one-forbidden-graph version.}
For any fixed nonempty graph $F$, require $G[X]$ to have no induced
$F$. If $F$ has no edge, use the algorithm above.
If $F$ has even one edge, every edgeless set is permitted and the
hard construction applies. Requiring the deleted vertices to be
independent is the case $F=K_2$.}

\paragraph{How to read the test from a finite obstruction list.}
Assume the list defining $\D$ is nonempty. An edgeless graph is
excluded exactly when the list contains one. For a bipartite input
the condition on the separator is vacuous exactly when there is
no bipartite graph on the list. For arbitrary fixed classes the
dichotomy is a statement per class. It does not require a procedure
that classifies an arbitrary membership program.

\section{How a forbidden graph enforces one conflict}\label{octside:s3}

Assume all edgeless graphs belong to $\D$ but at least one graph
does not. For a graph $H$ write $H[r]$ for its blow-up with $r$
independent copies of every vertex, with complete joins across
edges of $H$. We may limit the choice of $H$ to bipartite graphs
when one of them is excluded, or to graphs of clique number at
most $c$ when one of those is excluded.

\begin{lemma}[A reusable conflict]\label{octside:conflict}
Within any one of the three graph families just specified
that contains a graph outside $\D$, there are a graph
$H$, an edge $ab$ and $r\ge1$ with
\[
               H[r]\notin\D,\qquad
               (H-ab)[u]\in\D\quad\text{for all }u\ge1 .
\]
\end{lemma}
\begin{proof}
Minimize $|E(H)|$ among graphs in the chosen family with
$H[r]\notin\D$ for some $r\ge1$. There is at least
one such graph by taking $r=1$. The minimum is
positive since every edgeless graph belongs to $\D$.
Deleting any edge $ab$ stays in the family, so
minimality gives the second assertion. Heredity
then allows parts of unequal sizes, including empty
ones, by restricting a sufficiently large blow-up.
\end{proof}

Set aside $r$ vertices for each position of $H$ outside $\{a,b\}$,
forming a set $F_0$ of size $f=r(|H|-2)$, where $|H|$ counts
vertices. Give these vertices exactly the edges of their blow-up
and force them into every affordable deletion set in Section~\ref{octside:s7}.

Each optional choice is a group of $r$ independent vertices of
type $a$ or $b$. Connect it to $F_0$ according to its type.
Between optional groups put a complete join only for a declared
conflict, always between opposite types. These are ordinary edges
of the graph being solved.

\begin{itemize}
\item If the chosen groups have no conflict, they and $F_0$ induce
a blow-up of $H-ab$, hence belong to $\D$.
\item If a conflicting pair of whole groups is chosen, those two
groups with $F_0$ induce $H[r]$. No feasible set can contain them,
even if more vertices are deleted.
\end{itemize}

\paragraph{Obtaining the constants.}
For fixed $\D$ these are fixed witnesses. For a finite forbidden
induced list, discard forbidden graphs outside the chosen family.
In each remaining graph identify vertices with identical open
neighborhoods and choose the quotient with fewest edges. Take the
largest identified class size for $r$. In any embedding into a blow-up,
different neighborhood classes need distinct positions. Choosing one
representative per class embeds the quotient into the underlying
graph. This proves minimality and supplies an effective construction
for finite lists.

\paragraph{Two examples.}
For forests use $H=K_2$, $r=2$. The two groups of a conflict
induce $K_{2,2}$, a cycle. Without conflicts the chosen groups are
edgeless. The same example works for cluster graphs since $K_{2,2}$
contains an induced three-vertex path. For triangle-free sets take
$H=K_3$, $r=1$. One forced vertex sees every optional choice.
It completes each conflicting pair to a triangle. In the absence
of conflicts the induced graph is a star.

\section{A choice among many values}\label{octside:s4}

We first describe a routing graph with ideal protected vertices.
Sections~\ref{octside:s6}--\ref{octside:s7} implement it by ordinary unweighted graphs. The optional
groups of Section~\ref{octside:s3} act as logical vertices, present until all $r$
members are deleted. The following tree modifies the independent separator construction of Section~\ref{A:sec:independent} to make minimum choices unique.

Begin with distinct protected vertices $s,t,z$. Put two parallel
routes from $s$ to $z$, each through one optional gate. Join those
two gates by a conflict edge. All selectors start at $z$ and end
at $t$ and otherwise have disjoint routes.

\paragraph{One selector.}
Take a full binary tree of height $h$ with protected tree vertices
and root $z$. Insert a gate on each tree edge. At each fork the
two sibling gates have opposite types and a conflict edge between
them. Leaf addresses are $h$-bit strings. For each genuine value
use one address. A padded or disallowed address has a protected
route straight to $t$.

At each genuine leaf $x$, add $p\ge2$ private output groups, called
ports. Each lies on its own route $x$--port--$t$. All ports in a
selector have the same type. Between selectors of opposite types
join chosen pairs of ports to forbid simultaneous values.
Every edge between optional groups is a conflict.
In particular, a \emph{selector of type $a$} specifies
the type of its ports. Its internal forks still have
one gate of each type. The two initial gates have
opposite types as well.

\begin{center}
\begin{tikzpicture}[x=.84cm,y=.68cm,
 sig/.style={circle,draw=ink,fill=white,inner sep=1.4pt,minimum size=13pt,font=\small},
 gate/.style={rectangle,draw=teal,fill=pale,inner sep=2pt,minimum size=10pt},
 off/.style={rectangle,draw=ochre,fill=white,inner sep=1.3pt,font=\small,text=ochre}]
\node[sig] (z) at (0,0) {$z$};
\node[off] (l) at (-1.6,-1) {$\times$};
\node[gate] (r) at (1.6,-1) {};
\node[sig] (u) at (-3.2,-2) {$u$};
\node[sig] (v) at (3.2,-2) {$v$};
\node[sig] (t) at (0,-4.3) {$t$};
\draw[slate] (z)--(l)--(u);
\draw[teal,very thick] (z)--(r)--(v);
\draw[ochre,dashed] (l)--(r) node[midway,below,font=\scriptsize] {conflict};
\foreach \x in {-4,-2} {
  \node[gate] (s) at (\x,-3.35) {};
  \draw[slate] (u)--(s)--(t);
}
\foreach \x in {2,4} {
  \node[off] (s) at (\x,-3.35) {$\times$};
  \draw[slate] (v)--(s)--(t);
}
\node[font=\scriptsize,text=ink] at (-3.4,-4.25) {unreached};
\node[font=\scriptsize,text=ink] at (3.45,-4.25) {chosen};
\end{tikzpicture}
\end{center}
{\small\color{slate}One fork with two ports per value. Crosses are
whole deleted groups. The right leaf is reached, so both its ports
must be deleted. Subdivisions and the initial two gates are omitted.}

\paragraph{Canonical choice.}
Follow the desired address, deleting the other gate at each fork
on its path. Delete all the chosen leaf's ports. Leave both initial
gates in place. This costs $r(h+p)$ per selector.

\section{The exact price of reaching a leaf}\label{octside:s5}

Work first with an undamaged protected routing graph. Assume no
two conflicting groups are deleted in full. At least one initial
gate survives, so $z$ is reachable from $s$. At each reachable
fork at least one child is reachable through the tree routes.
Additional edges can only give extra ways to reach vertices.

\begin{lemma}[Exact cost of a selector]\label{octside:price}
Suppose $t$ is unreachable from $s$ and no two
conflicting groups are bought in full. In a selector of height $h$ and
$p\ge2$ ports per genuine leaf, at least $h+p$ whole groups must
be deleted within the selector. Equality gives exactly the
canonical pattern of one address.
\end{lemma}
\begin{proof}

Count only complete groups. For a reached subtree
with $d$ levels remaining we claim a lower bound of
$d+p$, with equality only for a single surviving
address below its root. At a reachable leaf the padded case is impossible. All $p$ ports
of a genuine leaf must be gone. At a fork with $d\ge1$ levels
remaining, if one child gate is gone, induction costs at least
$1+(d-1+p)=d+p$ in units of groups. If neither is gone, both
children are reachable and their disjoint subtrees cost at least
\[
                  2(d-1+p)> d+p .
\]
The strict inequality holds already at $d=1$ because $p\ge2$.
Equality therefore leaves exactly one child per reached fork and
pays nothing in the other subtree. Induction down
the retained child gives the asserted uniqueness.
\end{proof}

\paragraph{The converse.}
For compatible canonical choices, the deleted groups have no pair
in conflict. Temporarily remove $t$ and
all ports. The only reachable leaves are the chosen ones. At every reached fork one sibling gate was
deleted, so its conflict edge gives no detour. There is no reachable
padded leaf. If a surviving port could be reached, the first one
on such a path would have to be entered from a reachable leaf or
from $t$. The former has lost all its ports.
Conversely a first visit to $t$ without a port must
come from a padded leaf. Thus a first visit to any
port or to $t$ is impossible.

\paragraph{The unconstrained price.}
Making $t$ unreachable still needs at least two groups in total.
Either both initial gates have been removed, or $z$ is reachable.
From $z$ choose any one selector. A positive-height tree has two
separate routes starting through different child gates, with no
common optional group. A zero-height genuine leaf needs at least
two ports, while a padded one cannot be blocked. We always use
at least one selector.

\section{Removing all protection and prices}\label{octside:s6}

Take selectors indexed by $i$. Fix an integer gap $g\ge1$.
Use the notation
\[
          L=r\sum_i(h_i+p_i),\qquad K=f+L,\qquad W=L+g .
\]
Here $f=|F_0|$ is the cost of the forced part,
$L$ is the price of canonical selector choices and
$K$ is the output budget. The gap $g$ will be one
in the parameterized reduction.

Make $W$ layers of the protected vertices. The optional groups
are shared by all layers. There is just one common copy of $F_0$.
Retain the direct conflict edges as complete joins.

\paragraph{Route lengths.}
Give tree vertices and $s,t,z$ color zero, and optional groups
colors zero and one according to type $a,b$. Replace every ordinary
routing edge by a path with new private internal vertices. Choose
length at least two, even for equal endpoint colors and odd otherwise.
Every such edge has at most one optional endpoint. There connect
the last internal vertex to all $r$ members of that group. Each
layer gets its own paths. Without $F_0$ the resulting graph is
bipartite by the given colors and path parity.

\paragraph{For the separator.}
Identify all copies of $s$, and similarly of $t$, as the two
undeletable terminals. All other layer vertices remain distinct.
For the bipartite version choose a bipartite $H$ and color its
positions consistently with $a,b$. The edges of $F_0$ and its
attachments respect these colors.

\paragraph{For OCT.}
Keep separate copies $s_j,t_j$ for each layer. Join them within
the layer by a new private path of odd length at least three.
These closing paths are also layer vertices. A surviving route
from $s_j$ to $t_j$ within the bipartite part yields an odd cycle.
If the underlying single routing graph is separated, it can be
colored with $s,t$ on opposite shores by flipping the component
of $t$. Copy this coloring across the layers, including the shared
groups, and extend along the odd paths.

\boxtext{\lab{One affordable alternative.}
The $W$ copies of $z$ are independent and receive the same
neighbors in $F_0$ as a type $a$ group. Once $F_0$ is removed these
attachments disappear. Deleting $F_0$ and all copies of $z$ is
allowed by Section~\ref{octside:s3} and gives a solution of size $K+g$.
The type-$a$ attachments ensure this even for classes that do
not permit adding isolated vertices freely.}

\section{Forcing the fixed vertices}\label{octside:s7}

Every vertex $v$ of $F_0$ gets $K+g+1$ private obstructions.
For OCT use odd cycles sharing only $v$, each otherwise fresh.
For separation use $s$--$t$ paths through $v$ sharing only
$s,v,t$, with fresh internal vertices on each arm. Choose the
lengths on each arm to respect the prescribed colors in the
bipartite case. These paths and cycles are separate from the
$W$ layers.

A solution of size at most $K+g$ must contain every such $v$.
Otherwise it must hit the private obstructions separately, at a
cost of at least $K+g+1$. Once $F_0$ is deleted, these additions
are harmless. They become paths, or stubs at a terminal.

\begin{lemma}[An intact layer]\label{octside:layer}
Every feasible solution of cost less than $K+g$
contains $F_0$. In some layer its fully deleted
optional groups alone separate $s$ and $t$ in
the ideal routing graph. The assertion holds also
without the restriction $\D$.
\end{lemma}
\begin{proof}
With $|X|<K+g$, fewer than $W$ payments remain after $F_0$.
Only layer-private vertices can damage an individual layer.
There is one layer having no such deletion. From each optional
group that was only partly deleted choose one surviving representative.
In this layer the surviving routes and direct conflicts on these
representatives are exactly those of the ideal construction with
the fully deleted groups removed.

In the separator case a route in this layer is already a forbidden
path in the graph. In the OCT case it closes with the odd path.
Thus both problems require separation. Under the
restriction $\D$, a conflicting pair of fully bought
groups would violate Lemma~\ref{octside:conflict},
so Lemma~\ref{octside:price} applies as well.
\end{proof}

\paragraph{Paths using several layers.}
After the canonical deletion, project every private copy and each
path to its original location, and each optional vertex to its
group. A surviving terminal path in the separator version would
project to a walk between separated terminals. For OCT the coloring
in Section~\ref{octside:s6} pulls back under this same projection. This proves
feasibility in the full graph.

\begin{corollary}[An explicit ordinary optimum]\label{octside:ordinary}
The minimum unconstrained price in either construction
is $f+2r$, a constant depending only on $\D$ and the
chosen family.
\end{corollary}
\begin{proof}
Ignoring $\D$, delete $F_0$ and both initial gate groups.
The remaining graph is separated, or bipartite in the OCT version.
A cheaper solution would leave an intact layer since $W>2r$,
contradicting the two-group bound at the end of
Section~\ref{octside:s5}. Here $W=L+g>2r$ since
we have at least one selector and $p_i\ge2$.
\end{proof}

\paragraph{Why the construction uses two different counts.}
Private obstructions must work even before the $f$ fixed payments
are known. Using $K+g+1$ copies guarantees this. For the routing
layers the $f$ payments have already been forced, so exactly
$W=K+g-f$ copies suffice. This choice makes the fallback cost
exactly $K+g$.

\section{What the graph represents}\label{octside:s8}

An input to the construction consists of lists of addresses with
conflict pairs between lists on opposite sides. A compatible
assignment chooses one genuine address per list with no conflict.
Every forbidden pair can be represented by joining a single port
of one address to a single port of the other. A port may participate
in several conflicts.

\begin{proposition}[Exact gap and multiplicities]\label{octside:gap}
For either graph problem let $Z$ count compatible assignments.
The construction gives
\[
  \opt_{\D}=\begin{cases}
     K & Z>0,\\ K+g & Z=0 ,
  \end{cases}
  \qquad
  |\{X\text{ feasible}: |X|\le K\}|=Z .
\]
Every compatible assignment has its own canonical deletion set.
The other direction is also unique at the budget $K$.
\end{proposition}
\begin{proof}
Any solution cheaper than $K+g$ gives an intact layer and
at least one reachable genuine leaf per selector. All ports of
each such leaf are deleted. A forbidden combination would contain
a conflicting pair, so choosing one reached leaf per selector gives
a compatible assignment. At budget $K$ the price lemma exhausts
all payments after $F_0$. There is no room for a partial group,
an initial gate, a layer vertex or an extra branch. Exactly one
canonical path in each selector remains. Different assignments
delete different ports. If no compatible assignment
exists, the explicit purchase of $F_0$ and the $W$
copies of $z$ attains the upper endpoint $K+g$.
\end{proof}

\paragraph{A structural consequence on a single graph.}
Use one height-$h$ tree, all $2^h$ addresses genuine, two ports
per leaf, and no extra conflicts. Then $K=f+r(h+2)$.
Every leaf occurs in an optimum, and any set of candidate vertices
of size $p$ can contain at most $\lfloor p/(2r)\rfloor$ of these
optima, since their leaf ports are disjoint. This concerns
simultaneous coverage of optima. Section~\ref{octside:s9} uses cross tests to get
a decision lower bound, which does not follow from the number
of optima alone.

\paragraph{Size.}
For fixed $H,r$ and constant route lengths, let $S$ count all
ideal vertices, routes and conflicts. Both output vertices and
edges number $O_{\D}(WS+K+g)$, counting all private obstructions.
The layers share optional groups. There is no complete join between
two layers. For polynomial $g$ the transformations have polynomial
size and construction time.

\section{Encoding Clique, densely or sparsely}\label{octside:s9}

\begin{proof}[Hard cases of Theorems~\ref{octside:main} and~\ref{octside:cut}]
Write $t_0$ for the clique size to distinguish it
from the terminal $t$. Take an $n$-vertex graph,
$2\le t_0\le n$, and
$h=\lceil\log_2 n\rceil$. A $t_0$-clique will be named in strictly
increasing order, so each unordered clique contributes once.

\step{Direct pair tests}
For each position take one selector of each type, both with $n$
genuine values, height $h$ and two ports per value. Between the
two copies of a position forbid every unequal pair. Between the
type $a$ copy of $i$ and type $b$ copy of $j$ for $i<j$, forbid
every pair that fails strict increase or adjacency. Compatibility
is exactly an ordered clique and
$K=f+2rt_0(h+2)$.

\step{One comparison per port}
Use $t_0h$ type $b$ selectors, one per bit of a vertex at a
position. Each has height one and two ports per value.
For each $i<j$ use one type $a$ selector of height $2h$ whose
genuine addresses are the increasing ordered edges $(u,v)$.
Give each such address $2h$ ports. For each endpoint bit join
its port to the first port of the \emph{opposite} value of the
corresponding bit selector. Every position has an incident pair,
so a padded vertex code cannot pass. The choices determine one
another and
\[
          K=f+r\bigl(3t_0h+4h\tbinom{t_0}{2}\bigr).
\]

\step{Sparsity}
In the second version all conflicts form a star forest, including
the disjoint sibling edges. The final graph has degeneracy at most
$\max\{2,r+1,f+r\}$. For independence take $H=K_2$, $r=1$.
The graph is then 2-degenerate and can have girth at least any
prescribed fixed integer.

To check the degree bound, any subgraph containing a route interior
or a private obstruction vertex outside $F_0$ has a vertex of degree
at most $r+1$. After these vertices are removed, an ordinary layer
vertex has at most $f$ neighbors. Among the remaining optional groups
choose a leaf or isolate of the represented star forest. A member
has degree at most $r+f$. The last $f$ vertices cause no issue.
For independence the direct conflicts alone contain no cycle.
Every cycle must use an entire subdivided route or closing path.
Make all these paths sufficiently long with their required parity.
For $g=1$, Proposition~\ref{octside:gap} gives the
required bijection and the supplied larger solution.
Corollary~\ref{octside:ordinary} supplies the ordinary
optimum.
\end{proof}

\section{Consequences at three different scales}\label{octside:s10}

\begin{corollary}[Three consequences of the hard cases]\label{octside:bounds}
For the second case of Theorem~\ref{octside:main}
and the hard case of Theorem~\ref{octside:cut},
even on the stated bounded-degeneracy instances,
\begin{enumerate}
\item effective deterministic $2^{o(k)}N^{O(1)}$
decision implies $\fastbar$,
\item deterministic polynomial compression implies
$\compbar$ under~\cite[Theorem~3]{fg}, and
\item a polynomial Turing kernel gives one for
Clique at parameter $t_0\lceil\log_2(n+2)\rceil$.
\end{enumerate}
\end{corollary}
\begin{proof}
With $g=1$ both budgets are at most
$O_{\D}(t_0^2\log(n+2))$. Apply
Lemma~\ref{hard:lemma} and
Corollary~\ref{hard:turing}. Membership in NP
uses direct verification of the two induced graph
conditions or the terminal cut. The ordinary
optimum is fixed, so even its optimality can be
verified by enumeration. For the classical kernel
implication to $\mathsf{NP}\subseteq\mathsf{coNP/poly}$
the cross-composition of Section~\ref{hard:common}
and~\cite{bjk} suffice.
\end{proof}

The target remains NP-hard with the constant ordinary optimum
and the larger constrained solution supplied. Parameterizing only
by that ordinary optimum, with the constrained budget in the input,
therefore gives NP-hardness at a fixed parameter value.
For independent OCT the ordinary optimum is exactly two. At ordinary
optimum one a singleton deletion is itself independent.

\begin{corollary}[An approximation gap]\label{octside:approx}
For every fixed $0<\eps<1$, a polynomial-time
$M^{1-\eps}$-approximation on $M$-vertex feasible
instances in either hard case implies
$\mathsf P=\mathsf{NP}$. A feasible solution may
be supplied.
\end{corollary}
\begin{proof} Choose $g=n^p$ for a sufficiently large fixed $p$.
By Section~\ref{octside:s8} the number $M$ of output vertices satisfies
$M\le C_\D n^a g$ with $a$ independent of $p$.
Also $K=O_\D(n^2\log(n+2))$. Thus $K M^{1-\eps}<K+g$ for large $n$
by taking $p\eps>a+4$. A polynomial-time algorithm returning a
feasible solution within factor $M^{1-\eps}$ would distinguish
the cases, even on these promised feasible instances with the
larger solution supplied. The remaining bounded
orders of the source graph are decided by enumeration.
\end{proof}
For additive classes a related general inapproximability theorem
was proved in \cite[Theorem~1]{fvsside:2}. Here we include nonadditive classes and the
additional restrictions of the construction.

\paragraph{Counting.}
Even a counter that returns just the number of sets of size
\emph{exactly} $K$ would return the number of input cliques,
including zero in no-instances. This follows directly from Section~\ref{octside:s8}.
The witness supplied at $K+1$ never contributes to this count.

\section{How far does the same graph proof go?}\label{octside:s11}

\paragraph{Bounded clique number.}
Fix $c\ge2$. On inputs with $\omega(G)\le c$ the constrained
separator problem has the same classification as on bipartite
inputs with one change. The vacuous case is now that $\D$ contains
every graph of clique number at most $c$. If $\D$ misses $\ind_a$,
a feasible separator has size below the Ramsey number $R(a,c+1)$
and can be enumerated. Otherwise choose $H$ in Section~\ref{octside:s3} from
graphs with clique number at most $c$.

Use paths of length at least three on every route and on the
arms of the private forcing paths. No triangle uses a route
interior or a forcing-path interior. Among the remaining vertices,
assign copies of $z$ type $a$. Every nontrivial adjacency respecting
the fixed positions or conflicts projects to an edge of $H$.
A clique therefore uses distinct pairwise adjacent positions.
The same bound works for OCT by making the added cycles and closing
paths long enough. When the condition on $G[X]$ is vacuous this
last problem is ordinary OCT, with no min-cut conclusion.

\paragraph{Other surviving classes.}
Let a hereditary class $\C$ contain all bipartite graphs and exclude
every induced odd cycle of length at least a fixed odd $\ell\ge5$.
Use the OCT construction with private cycles of length $\ell$
and closing paths of length at least $\ell$. If an intact layer
contains an $s$--$t$ path in the bipartite routing graph, a shortest
one is induced and even. With its private closing path it forms
an induced odd cycle of length at least $\ell$. No interior vertex
of the closing path has a chord. All yes witnesses already leave
a bipartite graph. Thus every hard-side implication extends to
requiring $G-X\in\C$. This argument makes no general FPT claim
for the new surviving class.

\boxtext{\lab{An FPT example with a symmetric classification.}
Require $G-X$ to be bipartite or co-bipartite. This is FPT by
applying \cite{octside:1} to the input and its complement, complementing $\D$
in the latter call. For proper hereditary $\D$ recognizable in
polynomial time, finite classes give bounded-size enumeration.
Every infinite such class contains all independent sets or all
cliques by Ramsey's theorem. Use the preceding reduction or its
complement. The surviving class excludes all odd holes of length
at least five, since a cycle of that length cannot be covered by
two cliques. The complementary construction preserves all costs
and counts, but can lose sparsity.}

\closingpiece{313pt}
\section{Evidence and boundaries}\label{octside:s12}

\paragraph{Finite checks.}
The checker constructs simple graphs with no role annotations on
the vertices. A separate SAT routine receives the graph, budget,
hereditary test and, for separation, the two terminals. It enforces
opposite colors on surviving edges for OCT or equal sides for
separation, forbidding common terminal sides. It rejects violations
inside the selected set and enumerates distinct deletion sets.
Colorings of one residual graph never multiply its count.

\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}L{.70\linewidth}r@{}}
\toprule
Independent comparison & Cases\\
\midrule
SAT solver against subset enumeration & 447\\
Bounded-overlap algorithm against subset enumeration & 300\\
Dense and sparse layouts against direct clique counts & 420\\
Expanded graphs solved from their edges, including 26 cuts & 57\\
Distinct affordable solutions recovered in those graphs & 103\\
\bottomrule
\end{tabular}
\end{center}
The test classes include edgeless, triangle-free, bipartite, forest,
induced-$C_4$-free, cluster, induced-$2K_2$-free and complete
multipartite graphs. These tests check small instances, including
graphs with forced vertices and false twins. They do not verify
the asymptotic or complexity-theoretic claims.

\paragraph{Boundaries.}
The easy OCT proof relies on bounded overlap. The hard proof relies
on a pair of roles that can be repeated and tested. It does not
classify constrained separation on every host when $\D$ has bounded
independence number. Nor does it justify a converse connecting all
kernel lower bounds to Clique. In particular the case where $\D$
is all graphs has no forbidden graph from which to start.
\endgroup
\clearpage
\unit{fvsside}{A forbidden pattern in a feedback vertex set}
\begingroup
\def\U{\mathcal U}
\def\E{\mathcal E}
\def\bits{\log_2}
\def\per{\operatorname{per}}
\def\D{\mathcal D}
\def\A{\mathcal A}
\def\supp{\operatorname{supp}}
\def\dist{\operatorname{dist}}
\section{Which patterns can a feedback set avoid?}\label{fvsside:s1}

Given a finite simple graph $G$ and a budget $k$, choose
at most $k$ vertices $X$ such that $G-X$ is a forest.
For a fixed nonempty graph $F$ we additionally require
$G[X]$ to have no copy of $F$. In the induced version
all nonedges, including those between components,
must be preserved in a copy. In the ordinary version
additional edges are allowed. Write $+$ for disjoint
union and $I_a$ for $a$ isolated vertices.

\begin{theorem}[One forbidden graph on a feedback vertex set]
\label{fvsside:main}
For each fixed nonempty $F$ the positive cases are
as follows. In particular $F$ may be disconnected.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}Z{.29\linewidth}Z{.62\linewidth}@{}}
\toprule
Forbidden in $G[X]$ & Positive patterns $F$\\
\midrule
Induced subgraph & Edgeless graphs, cliques,
$P_3$, $K_2+I_1$ and $P_3+I_1$\\
Ordinary subgraph & Every component is a clique
or a star $K_{1,d}$\\
\bottomrule
\end{tabular}
\end{center}
In these cases there is a deterministic polynomial
kernel and deterministic $2^{o(k)}N^{O(1)}$ search.
At each fixed rate $\eps>0$ we can produce pools
of $O_{\eps,F}(k+1)$ original vertices in time
$O_{\eps,F}(2^{\eps k}N^c)$ with $c$ independent
of the rate. Some pool contains a minimum solution
whenever one is affordable.

For all other patterns we give a polynomial reduction
from $t$-Clique on $n$ vertices. Its budget is
$k=O_F(t^2\log(n+2))$. The reduction supplies
an optimal ordinary
feedback vertex set of size $k$, and the number
of feasible sets through $k$ is exactly the number
of $t$-cliques on the nontrivial source instances.
\end{theorem}

For example, forbidding two disjoint edges as a
subgraph asks that $G[X]$ have matching number at
most one. This has the two upper bounds. Forbidding
an \emph{induced} pair of disjoint edges gives
the reduction. The distinction will be visible in
Section~\ref{fvsside:several}. For ordinary copies
each component has to avoid the positions used by
the other components. For induced copies it also
has to avoid all their neighbors.

For OCT the construction in Section~\ref{octside:s1}
uses cycles in the survivor to support many possible
paths. A forest restricts how many surviving contacts
a piece can have. This makes independence tractable
at both preprocessing scales. We first prove the
connected upper bounds and then use the same pieces
for the remaining upper bounds. The reductions
begin in Section~\ref{fvsside:s10}.

\section{Reading the classification}\label{fvsside:s2}

Write $\D$ for the class permitted on $G[X]$. Tamura, Ito and
Zhou \cite[Theorem 13]{fvsside:2} give fixed-parameter tractability for every
decidable hereditary $\D$ when the other side must be a forest.
Our aim is a finer distinction inside that family.

\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}L{.43\linewidth}L{.45\linewidth}@{}}
\toprule
Requirement on $G[X]$ & Conclusion\\
\midrule
Independent & Positive, $F=K_2$\\
Triangle-free & Positive, $F=K_3$\\
Maximum degree at most $d$ & Positive for fixed $d$, ordinary $K_{1,d+1}$\\
Disjoint union of cliques & Positive, induced $P_3$\\
Claw-free & Hard, induced $K_{1,3}$\\
Cograph & Hard, induced $P_4$\\
Forest & Hard, via the four-cycle test in Section~\ref{fvsside:s14}\\
\bottomrule
\end{tabular}
\end{center}

For example, ordinary $K_{1,3}$-avoidance bounds degree by two.
Induced $K_{1,3}$-avoidance permits a large clique, which becomes
useful in the lower construction. Independent FVS already has a
published cubic kernel \cite{fvsside:3}. The common proof below makes no claim
to improve that kernel's size.

\paragraph{Meaning of the hard cases.}
By Lemma~\ref{hard:lemma}, effective deterministic
$2^{o(k)}N^{O(1)}$ decision would imply $\fastbar$,
and deterministic polynomial compression would
imply $\compbar$ under~\cite[Theorem~3]{fg}.
Corollary~\ref{hard:turing} gives $\mathrm{WK[1]}$-hardness
and transfers a polynomial Turing kernel to Clique
at parameter $t\lceil\log_2(n+2)\rceil$. Checking
a proposed $X$ takes polynomial time at fixed $F$.
Even the version with a supplied ordinary solution
can be used by asking for a constrained solution
through the supplied budget, without needing to
verify optimality of the supplied set.

\paragraph{A distinction about counts.}
On the hard side the reductions preserve counts at the specified
tight budget. On the positive side a pool may retain only one
optimum. Even a single long cycle has as many optimal independent
feedback sets as vertices, with budget one. The upper algorithm
uses counts inside a pool only to decide feasibility there.

\section{A discovery procedure at two scales}\label{fvsside:s3}

Cap $k$ by the input order and test zero directly.
We recall the following consequence of
Lemma~\ref{hw:lem:pierce}. There are $m$ public facts
and a hidden subset of true facts. An item specifies
a subtree and a guard of at most $d$ facts, for fixed
$d$. A singleton name is represented by an isolated
tree node. The item is active if all its facts are
true. Assume at most $b$ active subtrees are disjoint.

\begin{lemma}[Covering the active subtrees]\label{fvsside:cover}
On explicitly listed items one can find in polynomial
time one set of $O_d((m+1)^d b)$ nodes meeting all
active subtrees. If $m+b=O(k)$, linear sets suffice
at each fixed rate in $k$. Some set then meets all
active subtrees of the hidden setting.
\end{lemma}
\begin{proof}
In polynomial mode group by the actual guard.
Within one group take a subtree with deepest top,
select that top and discard every subtree containing
it. Every later intersecting subtree would contain
the selected top. Thus the selected witnesses are
disjoint. If there are more than $b$ of them this
guard cannot be true, so discard that group.
Otherwise retain all its chosen nodes. For the
linear mode take one Boolean variable per fact
and its product on each guard. Apply the cited
lemma over $\mathbb F_2$ at scale $m+b+1$.
\end{proof}

\section{Reducing the forest to three contacts per tree}\label{fvsside:s4}

Fix for analysis a minimum feasible set $X$. Use the ordinary
FVS 2-approximation \cite{fvsside:7} to get $A$ with $|A|\le2k$ or reject.
A vertex is held if it is outside $X$. In the forest $G-A$
consider every pair of distinct edges from $A$ to the same tree.
Its target is the unique path between the inner endpoints, including
a singleton if they coincide. Both outside endpoints being held
is the guard.

At most $k+|A|$ active paths are disjoint. At most $k$ can hit
$X$. Contracting the remaining disjoint paths in the surviving
forest gives a forest of links on held $A$-vertices. A loop or
two parallel links would already give a cycle.
Apply Lemma~\ref{fvsside:cover} to obtain a set $Z$ hitting all active paths on a
covering branch. Close $Z$ under lowest common ancestors in each
rooted tree, at most doubling its size. Put $B=A\cup Z$.

\boxtext{\lab{What is known before deleting inside a piece.}
Each component $C$ of $G-B$ has at most two edges to $Z$ and
at most one edge to held $A$. Three distinct neighbors in $Z$
would leave a branching or lowest common ancestor inside $C$.
Two edges back to one vertex of $Z$ would form a cycle in $G-A$.
Two held $A$ contacts would give an unhit path.}

Let $L_C$ consist of all edges from $C$ to held $B$.
Call $C$ marked if $|L_C|\ge2$. At most $k+|B|$ are marked.
Indeed at most $k$ meet $X$ and contracting each untouched marked
tree gives the same forest bound. List all potential layouts
$(C,L)$ of at least two contacts using any subset of the at most
two $Z$ edges and at most one $A$ edge. Give each layout its own
singleton name, guarded by the outside endpoints being held.

At most $4(k+|B|)$ layouts are active, since a set of at most three
edges has at most four subsets of size at least two. Use Lemma~\ref{fvsside:cover}
again to list a superset of them. In particular the exact layout
of every marked piece is present. We do not need to know which
layout is correct. Both $B$ and the resulting list are polynomial
in $k+1$ in polynomial mode and linear at fixed rates in list mode.
We use the following forest decomposition with a separate discovery
step for contact layouts.

\closingpiece{108pt}
\section{Recording the effect on both sides}\label{fvsside:s5}

\begin{lemma}[The private part of a minimum]\label{fvsside:private}
Let $X$ be a minimum solution with any hereditary
condition on $G[X]$. At the true layouts only marked
components contain purchases. In each such component
at most two vertices are bought. The whole set $X-B$
is independent.
\end{lemma}
\begin{proof}
By heredity of $\D$, every $v\in X$ is essential for acyclicity:
restoring it alone creates a cycle. For $v\in C$, the segment of
this cycle through $v$ lies between two distinct contacts of $L_C$.
Its tip-to-tip path in $C$ contains $v$ and no other deleted vertex.
In particular unmarked pieces contain no deletion.

Call the endpoints in $C$ of the contact edges
their tips. The essentiality assertion concerns a
path between tips on which this purchase is the
only one.
With two contacts the unique path has at most one essential hit.
With three, the three pair paths have a common median. A deleted
median excludes any other essential hit. Otherwise each open arm
has at most one hit, and hits on all three arms would leave no
private path. Two hits on distinct open arms are nonadjacent.
This includes repeated tips by allowing empty arms.
Different components have no edge between them.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=.64cm,y=.53cm,
 tip/.style={circle,draw=ink,fill=white,inner sep=1.4pt,font=\scriptsize},
 hit/.style={rectangle,draw=ochre,fill=white,inner sep=1pt,font=\scriptsize,text=ochre}]
\foreach \shift in {0,9}{
 \draw[slate] (\shift,1.3)--(\shift,0)--({\shift-3},-1.4);
 \draw[slate] (\shift,0)--({\shift+3},-1.4);
 \node[tip] at (\shift,1.3) {$a$};
 \node[tip] at ({\shift-3},-1.4) {$b$};
 \node[tip] at ({\shift+3},-1.4) {$c$};
}
\node[hit] at (0,0) {$\times$};
\fill[teal] (9,0) circle (2pt);
\node[hit] at (7.5,-.7) {$\times$};
\node[hit] at (10.5,-.7) {$\times$};
\node[font=\scriptsize,text=ink] at (0,-2.3) {One hit at the median};
\node[font=\scriptsize,text=ink] at (9,-2.3) {Two hits on separate arms};
\end{tikzpicture}
\end{center}

\paragraph{Menus.}
For each listed $(C,L)$ try every nonempty independent set $P$
of at most two vertices of $C$. Record which pairs of contacts
have their tip path broken by $P$, skipping empty effects. Give
the item one menu token consisting of $C,L$, that record and $|P|$.
At the actual layout we know the exact neighbors of $v\in P$ on
the deleted side of the boundary. With $B_X=B\cap X$,
we have
\[
     Q_v=N_G(v)\cap B_X=(N_G(v)\cap B)-\{\text{outside ends of }L\}.
\]
Use this formula on every proposed layout. It need only be correct
on the actual ones. Add the following tests or tokens.

\begin{itemize}
\item \lab{No $K_s$, $s\ge2$.} Reject the item if any $Q_v$
contains a clique of size $s-1$. No further token is needed.
\item \lab{Maximum degree $d$.} Reject if $|Q_v|>d$.
For each $u\in Q_v$ use one of $d$ slots $(u,j)$ at $u$,
trying all choices. Require different slots even within an item.
\item \lab{Cluster graph.} Require every nonempty $Q_v$ to be a
clique and give it token $(\min Q_v,|Q_v|)$ in a fixed vertex order.
Require distinct first coordinates among these tokens.
\end{itemize}
All token types have separate namespaces. The $K_1$ case requires
$X=\varnothing$. Avoiding an ordinary $K_{1,d+1}$ is exactly
the degree bound. An induced-$P_3$-free graph is a cluster graph,
since a shortest path between nonadjacent vertices in one component
would contain an induced $P_3$.

\section{Why preserving token unions works}\label{fvsside:s6}

For the real $X$ select one item per touched component.
Menu tokens are distinct. In the degree case assign separate
slots at each boundary vertex, possible since its deleted-side
degree is at most $d$. In the cluster case each nonempty $Q_v$
is a whole component of $G[B\cap X]$. Two interior deletions
cannot join the same component, since they are nonadjacent.
The cluster tokens have distinct heads and their sizes sum to
at most $k$.

\begin{lemma}[Exchange at a fixed boundary]\label{fvsside:exchange}
For any of the three menu tests, replace the
items of $X$ by any packing of disjoint token
sets with exactly the same union. Keeping $X\cap B$
unchanged gives a solution of the same cost.
\end{lemma}
\begin{proof} The menu tokens prescribe the same
touched components, actual layouts, pair separations and costs.
The resulting graph on the surviving side is a forest. Indeed
each component of the remaining interior can be contracted to one
node. The pair record fixes all groups of at least two contact
edges at the same node. An edge in no such pair may disappear
if its tip was deleted, or end in a leaf. Neither case affects
acyclicity. Isolated interior trees are irrelevant.

On the deleted side there are no edges between the selected interior
vertices. Thus every new forbidden clique would be detected by its
one interior vertex. For degree bounds the used slots preserve every
boundary load. In the cluster case a candidate $Q'_v$ is a clique
inside $G[B\cap X]$ containing its token's head. The size in the
token forces it to be the entire old component. Distinct heads in
the old union belong to distinct components. Empty neighborhoods
add isolated vertices. Thus all replacements remain valid.
\end{proof}

\paragraph{Polynomial mode.}
Keep one realization per distinct token set, and keep $B$.
Each item uses a constant number of tokens. The lists of menus,
slots and cluster tokens are polynomial in $k+1$, so this gives a
polynomial pool. No two selected items have the same token set.
The exchange argument shows that the pool contains an optimum.

\paragraph{More generally.}
For any hereditary $\D$ of bounded maximum degree $d$, an
unconditional polynomial pool follows by recording the exact
multiset of the at most two $Q_v$ in the menu instead. Each has
size at most $d$ on the real solution. The new deleted graph is
isomorphic to the old one. This extra observation gives a kernel
by Section~\ref{fvsside:s8} if $\D$ is polynomial-time recognizable and contains
all edgeless graphs. It alone gives no linear list bound for an
arbitrary extra restriction.

\paragraph{Why a size is needed.}
If a deleted boundary clique is $\{1,3,5\}$, a replacement adjacent
only to $\{1,3\}$ has the right smallest neighbor but creates an
induced three-vertex path through 1 and 5. Recording the size
rules out exactly this kind of loss of adjacency.

\section{Linear pools without guessing the boundary}\label{fvsside:s7}

In list mode let $|B|$ and the number of layouts be $O(k)$, with
constants fixed at earlier stages. We need only one packing per
token union. Order the items, giving item $i$ distinct additive
weight $2^i$. A packing is a collection with disjoint token sets.
For cluster tokens additionally require distinct heads and total
recorded size at most $k$. Keep the least-weight packing for each
union at each cardinality, taking the empty packing at zero.

\paragraph{Downward closure.}
Any subpacking of a kept packing is kept. An earlier realization
of its union at the same cardinality could replace it, without
touching any remaining token. No item has an empty token set.
The extra cluster restrictions depend only on the union and are
hereditary. The replacement would reduce total weight.

\paragraph{Small levels.}
A $j$-packing uses $j$ menu tokens from $O(k)$ possibilities and
at most $2dj$ slots from $O(k)$ possibilities in the degree case.
For clusters first choose at most $2j$ distinct heads among
$O(k)$ names. For $a$ heads in sorted order the positive sizes
summing to at most $k$ have at most $\binom{k}{a}$ possibilities,
by taking partial sums. Thus the number of kept packings through
level $r\le k$ is
\[
                        M\le 2^{O(r\log(2k/r))}.
\]
The constants depend on the earlier fixed rates. Extend each kept
packing by each possible item and minimize per union. Downward
closure ensures this generates all required packings. Each level
uses polynomial work in its size and the input length.

\paragraph{Covering the chosen packing.}
The small-level bound and downward closure are
precisely the hypotheses of Lemma~\ref{lc:containers},
with fixed constants depending on the earlier rates.
Apply it at $r=\max(1,\lfloor\delta k\rfloor)$
for sufficiently small $\delta$. Add the at most
two vertices of each offered item to $B$. On a
covering offer this includes the canonical packing
for the true token union of Section~\ref{fvsside:s6}.
The same proof works with constantly many independent
families of degree slots or cluster tokens, since
their level bounds multiply only constantly often.

\section{Compressing and checking a pool}\label{fvsside:s8}

For a pool $P$ protect everything outside it. Reject this pool if
$G-P$ has a cycle. Contract each remaining outside tree, keeping
parallel edges to $P$. For each pair of pool vertices, possibly
equal, keep up to two trees witnessing contacts to both (two
distinct contacts for an equal pair). Retain at most two edges
per incidence. An omitted tree with two surviving contacts would
already have two retained witnesses on those endpoints, giving
a cycle. Otherwise the omission loses only leaves. This preserves
acyclicity for every subset of $P$, and $G[P]$ is unchanged.

\paragraph{Kernel.}
This is polynomial-size compression to NP in polynomial mode.
If $\D$ contains all edgeless graphs the original problem is
NP-hard: subdivide every edge of ordinary FVS once. An original
solution is now independent. Replace any selected subdivision
vertex by an endpoint in the reverse direction. Thus a polynomial
many-one translation back gives a kernel. The trivial $K_1$ case
can be decided directly.

\paragraph{Linear-pool verification.}
For $p=|P|$, a valid forest has at most $2p$ live links counting
direct held edges and contacts at contracted nodes with at least
two surviving contacts. This follows by summing degrees at those
nodes and using the forest edge bound. Use Lemma~\ref{fvsside:cover} on these
singleton link IDs. A direct edge is guarded by both ends held,
and a contact by its end and the end of any other surviving contact
at its node. Use a separate item for each witness. Forbid each
unlisted guard by a clause. Keep listed edges whenever their pool
ends survive. The discarded edges can lose only leaves.
Subdivide listed edges once to handle parallel edges.
Omit contracted nodes with no listed incidence. All surviving
edge predicates now use at most two pool bits.

The restriction on $G[X]$ gives fixed-width clauses on deletion bits.
Sparsify these and the unlisted guards at any fixed small rate \cite{fvsside:9}.
Work separately on each resulting CNF, before adding the signed
choices in Section~\ref{fvsside:s9}. The budget uses a linear gate count.

\boxtext{\lab{The numerical calculation.}
Use Theorem~\ref{ori:btc} with $\ell=1$. This is the scalar
case of the result called Hypothesis~1 by Wu and
Wang~\cite{ww}. Section~\ref{fvsside:s9} gives a network
with $O(p+1)$ wires, degree $O((p+1)^{3/4})$, polynomial-time
entries and precision $p+1$. Increasing the scale by a
constant factor puts these parameters within the theorem.}

\section{A signed forest verifier}\label{fvsside:s9}

\begin{lemma}[A signed acyclicity test]\label{fvsside:signed}
On a loopless graph with $p$ vertices and $O(p)$
possible edges, an edge being active according to
a bounded tuple of primary bits, a signed network
with $O(p+1)$ wires and degree $O((p+1)^{3/4})$
in each profile sums to the forest indicator at
every fixed primary assignment, after summing the
profiles. There are $2^{o(p)}$ profiles.
\end{lemma}
\begin{proof}
For each active edge choose a single arrow in either direction
or both arrows. A double arrow has weight $-1$. Use at most one
outgoing arrow per vertex. An inactive edge has only an empty
state. Mark any subset of the single arrows subject to equal marked
indegree and outdegree at most one. Complete the marked cycles
to a permutation $\pi$ by self-loops at every other vertex.
For $j$ marked arrows multiply by
\[
                         (-1)^j\operatorname{sgn}(\pi).
\]

Every marked cycle contributes $-1$. Cycles of single arrows
are disjoint by the outdegree bound, so the marking sum cancels
whenever one exists. In a connected component with $v$ vertices
and $e$ edges, $e>v$ is impossible, and $e=v$ gives all single
arrows and a directed cycle. In a tree there is one orientation
toward each sink vertex, or toward a single doubled edge. These
contribute $v-e=1$. The total is exactly the forest indicator.

\step{Implementing the sign}
There are $O(p)$ possible permutation arcs including loops.
Order by tail with ties broken, and separately by head.
Split each order into $g=\lceil(p+1)^{1/4}\rceil$ consecutive
bins of nearly equal sizes. Guess the number chosen in each
of the $g^2$ cells. The cost is $O(\sqrt p\log(p+2))$ bits.
Check all counts inside tail bins. The parity of inversions
between distinct bins on both axes is public from the cell counts.
Within each tail bin compute its internal inversions. Within each
head bin compute the inversions with distinct tail bins.
This counts each inversion exactly once. Each bin function reads
$O((p+1)^{3/4})$ flags. Every flag occurs in two bin functions.

\step{Closure}
The other local checks, counters and signs have linear total
incidence using bounded-fan-in gates. Use equality trees for
copies of bits, one variable node per bit and one node per factor.
This gives a bipartite network. Every selected
permutation has exactly one vector of cell counts.
Thus the sum over profiles is the stated indicator.
\end{proof}

For the pool of Section~\ref{fvsside:s8} use the
lemma on its sparse subdivision. The order there
is linear in the pool size $p$. Sum the signed results across
the unique bin profiles modulo $2^{p+1}$. The answer per sparse
CNF is a count of at most $2^p$ masks. Accept if any count is
positive. Pin successively to recover a solution. At a fixed rate
tune each of the constantly many list stages after bounding the
previous sizes. Dovetail decreasing effective rates to obtain a
single subexponential algorithm.

\section{Several components of an ordinary forbidden graph}
\label{fvsside:several}

A matching of size two is a useful example. It
would be too restrictive to forbid every edge.
Instead, for each possible edge kept as the first
one, we ask whether another edge can avoid its
two endpoints. Only constantly many first edges
need to be remembered in the argument.

\begin{lemma}[Representatives avoiding occupied vertices]\label{fvsside:represent}
For a family of sets of size at most $d$ and a
bound $b$, some subfamily of at most
$1+d+\cdots+d^b$ sets preserves existence of a
set avoiding $W$ simultaneously for every $|W|\le b$.
\end{lemma}
\begin{proof}
Start with the forbidden set empty. At each node
keep any set in the family avoiding the current
forbidden set, stopping if none exists. Below
depth $b$ recurse once per element of the chosen
set, forbidding it as well. For a particular $W$
follow a member of the intersection with $W$
whenever the selected set meets $W$. The forbidden
set grows within $W$. If some set avoids $W$ this
path must find such a set.
\end{proof}

\begin{proposition}[Disjoint unions of cliques and stars]
\label{fvsside:ordinary}
If every component of $F$ is a clique or a star,
the upper bounds of Theorem~\ref{fvsside:main}
hold for ordinary subgraph containment.
\end{proposition}
\begin{proof}
Fix an affordable minimum $X$ and the corresponding
boundary $B$ and listed layouts. Write $B_X=B\cap X$.
By Lemma~\ref{fvsside:private}, the vertices in $X-B$
are independent.

\step{Names that survive a replacement}
Use a name for each boundary vertex. For each menu
token create one or two further names according to
its recorded number of purchases. In an item give
these names to the purchased vertices in their
input order. The menu token includes the component,
its layout, the broken tip pairs and the number of
purchases. Thus every packing realizing the original
union of menu tokens uses precisely the same names,
even if they are assigned to different vertices.
Only polynomially many names in $k+1$ exist in
polynomial mode, and only linearly many per branch
in list mode.

\step{A bounded number of tests}
Let $F_1,\ldots,F_p$ be the components of $F$,
with repetitions, and $f=|V(F)|$. For each $i$
apply Lemma~\ref{fvsside:represent} to the sets of
names of copies of $F_i$ in the original $G[X]$,
with $b=d=f$. Call the resulting family $\mathcal R_i$,
and write $Z_i=\bigcup\mathcal R_i$. The number of
names used is bounded solely in terms of $F$.
Try every such family on the public names. This
costs $(k+1)^{O_F(1)}$ choices at fixed earlier rates.

For every $W\subseteq Z_i$ of size at most $f$
hitting all of $\mathcal R_i$, impose the test
\begin{equation}\label{fvsside:occupied}
      \text{the selected graph off the names of }W
                           \text{ contains no copy of }F_i .
\end{equation}
An empty family in particular requires the test
at $W=\emptyset$. The true setting passes every
one of its proposed tests, by the representative
property. The tests involve symbolic names only
during discovery.

\step{Use separate degree slots}
For one such test ignore the purchased names in
$W$. At each remaining private name of an item
use $Q_v$ with the boundary names in $W$ removed.
All possible replacement vertices of the true
layout have this neighborhood formula, since the
whole contact list is known then. For a clique of
size at least two use the clique test of
Section~\ref{fvsside:s5}. For a singleton require
no remaining vertex, a condition unchanged on
the fixed name set. For a star $K_{1,d}$ require
maximum degree at most $d-1$. Use the degree test
of that section with its own slots for this
test. The number of tokens in one item remains
bounded by a constant depending only on $F$.
The terms entirely on the deleted boundary stay
unchanged and the slot union preserves the load
from the remaining private names. Thus the exchange
of Section~\ref{fvsside:s6} preserves all the tests.

\step{Return the copies one at a time}
Suppose a replacement contained disjoint copies
of $F_1,\ldots,F_p$. For each in turn replace
its vertex set by a member of $\mathcal R_i$
disjoint from the current sets of all the other
copies. If no such member existed, the other
occupied names intersected with $Z_i$ would give
a hitting set $W$ of size at most $f$. The as yet
unreplaced copy of $F_i$ in the new graph would
violate~\eqref{fvsside:occupied}. At the end all
copies are in the old graph and disjoint, a
contradiction. For ordinary containment there is
no condition on edges between different copies.

Use the polynomial or linear packing construction
of Sections~\ref{fvsside:s6} and~\ref{fvsside:s7}.
Take the union over the guesses in polynomial
mode, and keep separate pools at fixed rates.
For the final test ignore the representative guesses
and forbid the actual $F$ on the purchased vertices,
one bounded-width clause per occurrence. If $F$
is edgeless, a solution simply has size less than
$f$ and may be found by enumeration. Otherwise
all edgeless sets satisfy the condition and the
NP return of Section~\ref{fvsside:s8} applies.
\end{proof}

\section{One isolated vertex beside a short induced path}
\label{fvsside:paw}

Here the nonedges of the forbidden graph matter.
We continue to work at a true layout, with
$B_X=B\cap X$ and $I=X-B$. The set $I$ is independent
by Lemma~\ref{fvsside:private}. If it is empty, $B$
alone suffices. Recall that every candidate $v$ for
a purchase in a given tree has the known set $Q_v$
in that layout. For a true layout this equals
$N(v)\cap B_X$ for every candidate in the tree,
even those outside $X$.

\begin{lemma}[One edge and one isolate]\label{fvsside:edgeisol}
Forbidding an induced $K_2+I_1$ gives the upper bounds
of Theorem~\ref{fvsside:main}.
\end{lemma}
\begin{proof}
The complement must have no induced $P_3$, so
$G[X]$ is complete multipartite. All of $I$ lies
in one part. If that part meets $B_X$, choose one
of its boundary members $a$ and put $S=N(a)\cap B$.
Otherwise put $S=B$. Every member of $I$ sees
exactly $S\cap B_X$ on the boundary. Try the
polynomially many choices of $a$ or its absence,
and the number $h=|S\cap B_X|$. Keep only items
in which each purchased $v$ has $Q_v\subseteq S$
and $|Q_v|=h$. In the true layout $Q_v\subseteq B_X$
as well, so this forces equality. The deleted graph
is preserved up to isomorphism. The menu tokens
and the two pool bounds apply without any further
slots.
\end{proof}

A \emph{paw} is a triangle with a fourth vertex
adjacent to exactly one triangle vertex. It is
the complement of $P_3+I_1$. We use Olariu's characterization~\cite{fvsside:paw},
including the following short proof for completeness.

\begin{lemma}[A component containing a triangle]\label{fvsside:triangle}
Every connected paw-free graph containing a
triangle is complete multipartite.
\end{lemma}
\begin{proof}
Take a maximal induced complete multipartite
subgraph with at least three nonempty parts.
An outside vertex $x$ touching it can have
nonneighbors in at most one part. Indeed, two
missed vertices from different parts and a
neighbor from a third would give a paw. If no
such third neighbor exists, all vertices of a
third part are missed, so use one of them and a
missed vertex outside a neighbor's part.
If $x$ both sees $a$ and misses $b$ in one part,
a vertex $c$ of another part completes a triangle
with $x,a$ in which $b$ sees just $c$. This too
is a paw. Thus the multipartite graph can be
enlarged, a contradiction to maximality.
Connectivity proves the assertion.
\end{proof}

\begin{proposition}[A three-vertex path and one isolate]
\label{fvsside:pathisol}
Forbidding an induced $P_3+I_1$ gives the upper
bounds of Theorem~\ref{fvsside:main}.
\end{proposition}
\begin{proof}
Let $C$ be the vertex set of the component of
$\overline{G[X]}$ containing the nonempty clique
$I$ of that complement. Put
\[
                     A'=C\cap B_X,\qquad R=B_X-A'.
\]
In $G[X]$, every member of $R$ sees all of $C$.
If the complement on $C$ contains a triangle,
Lemma~\ref{fvsside:triangle} says that $G[C]$
is a cluster graph.

\step{Two nonadjacent boundary members of a cluster graph}
Suppose $G[C]$ is a cluster graph and $u,v\in A'$
are nonadjacent. Then
\[
          S=N_G(u)\cap N_G(v)\cap B,\qquad R=S\cap B_X .
\]
Indeed no cluster contains both ends. Guess $u,v$
and $|R|$. For each private purchase $x$ require
$|Q_x\cap S|=|R|$. This forces $Q_x\cap S=R$
at a true layout. On $Q_x-S$ use the cluster
test and the head and size tokens of
Section~\ref{fvsside:s5}. The remaining neighbor
sets are precisely the contacts in $A'$. Token
equality preserves the multiset of nonempty such
sets, including the entire boundary clique at
each occupied head. The number of empty ones
is determined by the total number of purchases.
Thus the deleted graph is preserved up to
isomorphism. The extra guesses cost only a
polynomial in the boundary size.

\step{Enumerating the other boundary masks}
In every remaining case $\alpha(G[A'])\le2$.
Indeed either the complement on $C$ is triangle-free
or $A'$ is a clique of a cluster graph. Take any
tree $D$ containing a purchase, with actual layout
$L_D$. Its listed contacts determine
\[
             B_0=(N_G(D)\cap B)
                          -\{\text{outside ends of }L_D\}.
\]
We have $R\subseteq B_0\subseteq B_X$ since the
purchased vertex sees every site of $R$. Try
each listed layout. In $G[B-B_0]$ the still
unknown set $B_X-B_0$ has independence number
at most two, and its complement induces a forest.
Lemma~\ref{octside:overlap} enumerates all these
masks in polynomial time. The intersection of
the two hereditary classes has order at most
four by bipartiteness. In each trial compute all
actual contacts to $B-B_X$ and discard the trial
if some tree has more than three.

\step{Finish a fixed boundary choice}
If $|I|\le2$, try the actual vertices and test the
result. Otherwise the complement on $C$ has a triangle
on $I$, so we are in the cluster case with $A'$
a clique, possibly empty. Every member of $I$ sees
exactly $R$ on the boundary, except that at most
one may also see the whole of $A'$. This follows
since two members of $I$ cannot lie in one cluster.

Enumerate $R$ among the actual sets
$N_G(x)\cap B_X$ of vertices $x$ outside $B$.
Some ordinary member of $I$ supplies it. Try a
single exceptional purchase $z$ seeing all of
$B_X$, or no exception. Pay $B_X$ and $z$ if
present. The only remaining eligible vertices
are those outside $B$ missing $z$ when present
and seeing exactly $R$ in $B_X$.

Find a minimum feedback vertex set on this
eligible domain as follows. Repeatedly remove
vertices outside $B$ of current degree at most
one. No such vertex is needed. Every remaining
private vertex has degree at most three. In fact
each tree or subtree has at most three contact
edges. Attaching a distinct leaf for each such
edge gives a tree with at most three leaves,
since every internal private site survived the
pruning. The eligible graph is a forest. Reject
if the ineligible graph contains a cycle.
Otherwise this is Disjoint Feedback Vertex Set
with degree at most three on the deletable side,
solvable in polynomial time by Cao, Chen and
Liu~\cite[Corollary~3.5]{fvsside:cubic}.
Try increasing budgets to obtain a minimum.

The additional purchases are independent. Each
is essential at the fixed prepayments, so the
argument of Lemma~\ref{fvsside:private} applies
in the remaining trees. They also miss the
prepaid $z$. On the intended trial the minimum
uses no more sites than the original completion.
Its deleted graph is isomorphic to an induced
subgraph of the old deleted graph, by matching
the ordinary sites with neighborhood $R$. Test
both requirements directly and keep a cheapest
successful completion over these trials.

The large enumeration over original vertices in
this last step contributes only one cheapest
answer to the pool. Its size through the cap is
at most $k$. All other guesses cost a polynomial
in the number of layouts and boundary sites.
Take unions for polynomial preprocessing and
separate offers at fixed rates. The verification
and kernel return of Section~\ref{fvsside:s8}
complete the proof.
\end{proof}

For an edgeless induced forbidden graph $I_a$,
apply Lemma~\ref{octside:overlap} to the classes
of independence number below $a$ and of forests.
Their intersection has order at most $2(a-1)$.
This finishes the positive cases.

\section{The graph itself compares bits}\label{fvsside:s10}

We give a reduction using only ordinary vertices and edges.
Take $t$-Clique on an $n$-vertex simple graph, with $3\le t\le n$
and at least three edges. Trivial exceptions can be answered
directly. Put $h=\lceil\log_2 n\rceil$. Use one disjoint cycle
of options per position, with one vertex per possible ID, and
one per pair of positions, with one vertex per increasing edge.
In each cycle a minimum solution will select one vertex.

For every comparison between a position and the corresponding
endpoint of an edge option, use $h$ bit tests. A test has two
incidences, one on each option cycle. It must force the bit
values of the two selected options to agree. A table of constant
size depending only on $F$ is built at each incidence.

\paragraph{Two ways of enforcing payment.}
\begin{itemize}
\item A forced vertex gets two triangles sharing only that vertex.
Their other four vertices are fresh. At least one payment is needed
and at cost one only the forced vertex works.
\item For a bit test make two equally large nonempty groups of
control vertices, one for bit 0 and one for bit 1. Join them by
a complete bipartite graph. Put two private triangles on each edge,
each with its own third vertex. With $p$ vertices per side, at
least $p$ payments are necessary. If both sides retain $a,b\ge1$
vertices, the cost is at least
$2p-a-b+2ab>p$. At equality exactly one whole side is selected.
\end{itemize}

\boxtext{\lab{Tight budget.}
Let $K$ be the number of option cycles plus the number of forced
vertices plus the sum of one side size per bit test.
All these lower bounds concern disjoint vertex groups.
All further comparison edges in Sections~\ref{fvsside:s11}--\ref{fvsside:s13} are incident with
a forced vertex. Thus any choice of one option per cycle,
all forced vertices and one side per test leaves a forest.
The ordinary FVS optimum is exactly $K=O_F(t^2\log(n+2))$.}

On the deleted side, each incidence has two separate marker
blocks for $b=0,1$. The chosen option touches block $b$ when it
has bit $b$. The chosen control side for bit $c$ supplies the
remaining vertices of block $1-c$. Thus both touch the same block
precisely on a mismatch. The two incidences use distinct vertices
within each control side.

\section{A comparison from a nonadjacent pair}\label{fvsside:s11}

Assume $F$ is connected, noncomplete and not a star. For a vertex
$x$ write $\lambda(x)$ for the decreasing sequence of component
orders of $F-x$, padded with zeros. First suppose a vertex $x$
minimizing this sequence lexicographically has a nonneighbor $y$.
Let $C$ be the component of $F-x$ containing $y$.

\paragraph{One private part per option cycle.}
Place one forced copy of the components of $F-x$ other than $C$.
Give every option the neighbors of $x$ in this private part.
For each marker block place a fresh forced copy of $C-y$.
Options reading that block take the neighbors of $x$ there.
One control vertex for the block takes the neighbors of $y$ there.
No edge between option and control is needed. In a mismatch
the private part, the selected option, the block and its selected
control induce $F$.

\begin{center}
\begin{tikzpicture}[x=0.78cm,y=.61cm,
 dot/.style={circle,draw=ink,fill=white,inner sep=1.6pt,font=\small},
 on/.style={circle,draw=teal,fill=pale,inner sep=1.6pt,font=\small}]
\foreach \u/\s in {0/Agree,7.3/Disagree}{
 \node[anchor=west,font=\small\bfseries,text=ink] at (\u,0) {\s};
 \node[dot] (p) at (\u+.4,-1.3) {$p$};
 \node[on] (x) at (\u+1.8,-1.3) {$x$};
 \node[dot] (a) at (\u+3.3,-1.3) {$a$};
 \node[dot] (b) at (\u+3.3,-2.6) {$b$};
 \draw[ink] (p)--(x)--(a);
}
\node[on] (w) at (4.7,-2.6) {$y$};
\draw[ink] (3.54,-2.6)--(w);
\node[on] (v) at (12,-1.3) {$y$};
\draw[ink] (a)--(v);
\end{tikzpicture}
\end{center}
{\small\color{slate}Deleted-side view for $F=P_4$. Vertex $p$ is
private and $a,b$ are markers. The option reads $a$. Agreement
places the control on $b$. Disagreement creates the path $p,x,a,y$.}

\paragraph{Agreement excludes even a noninduced copy.}
With correct bits a block containing its control is just $C$,
detached from the selected option. Every other block is a copy
of $C-y$ attached to the option. A copy of $F$ in the resulting
component must contain the option, since all pieces after removing
it have fewer than $|F|$ vertices. The component-size sequence
after removing the option is strictly smaller than $\lambda(x)$:
one copy of order $|C|$ was lost and only smaller pieces were added.

If a vertex $v$ of an embedded $F$ mapped to the option, its
sequence $\lambda(v)$ could be no larger than this sequence.
Deleting vertices or edges cannot increase the decreasing sequence
lexicographically, since every split replaces a component by smaller
ones. This contradicts minimality. The proof allows arbitrarily
many bit tests on one cycle.

\section{When every minimizing vertex is universal}\label{fvsside:s12}

If $F$ has no cut vertex, all $\lambda$ are equal and Section~\ref{fvsside:s11}
applies. Otherwise a universal minimizer $z$ must be a cut vertex.
It is the unique universal vertex and the only cut vertex.
Write $C_1,\ldots,C_r$ for the components of $F-z$, where $r\ge2$,
and $s=\max_i |C_i|\ge2$ since $F$ is not a star.

\paragraph{Unequal or noncomplete parts.}
Unless all parts are cliques of size $s$, some $x\ne z$ has
degree less than $s$. Choose $y$ in a different part.
Use the construction of Section~\ref{fvsside:s11} with $C=F-x$, so the private part
is empty. A correct option is the common vertex of many copies
of $F-y$, and all detached pieces have order below $|F|$.
An embedding of $F$ must span at least two copies and contain
the option. Its preimage must be a cut vertex, hence $z$.
All other vertices of this embedded $F$ must be adjacent to the
option. The largest part requires $s$ such neighbors in one copy.
There are fewer. This rules out ordinary subgraph copies as well.

\paragraph{Equal clique parts.}
Now $F$ is $r$ cliques of size $s+1$ sharing just their center
$z$, often called a windmill. Choose $x\in C_1$, $y\in C_2$.
Use one private forced clique $C_1-x$ per option cycle, with
all its vertices joined to every option. Each block gets a
fresh copy of $z$, the other parts except $y$, and one control
for $y$. Put in all their prescribed edges. Join each block center
to the private clique, and to precisely the options reading that
block. A mismatch again induces $F$.

\boxtext{\lab{Why the private clique must be shared.}
Under agreement each block center has degree $rs-1$ on the
deleted side, and each ordinary vertex in its unshared parts has
degree at most $s$. None can be the center of a copy of $F$.
The private clique and the selected option form a clique $Q$
of size $s$. For a vertex of $Q$, its neighbors outside $Q$
are independent block centers. Each $s$-clique in its neighborhood
must therefore use at least $s-1$ of the $s-1$ other members
of $Q$. There cannot be two disjoint such cliques.}

In these constructions all comparisons use exactly one control
vertex per incidence per bit value. Control groups of different
tests have no edges between them. Thus a copy cannot pass through
the controls from one option cycle to another under agreement.

\section{Induced stars and the full reduction}\label{fvsside:s13}

Let $F=K_{1,d}$ with $d\ge3$, forbidden as an induced subgraph.
For each option cycle create one forced clique. It contains a
neutral vertex and a distinct marker per incidence and bit value.
An option is adjacent to the marker for its bit at each incidence,
and misses the neutral vertex. The control for bit $c$ has $d-2$
private vertices for this incidence, each adjacent to the marker
for bit $1-c$. These vertices are members of the chosen side in
the construction of Section~\ref{fvsside:s10} and are mutually independent.

\paragraph{Mismatch.}
At the common marker take the selected option, the $d-2$ selected
control vertices and the neutral vertex. These are $d$ pairwise
nonadjacent neighbors. They and the marker induce the forbidden star.

\paragraph{Agreement.}
An option sees only a clique. A control vertex has degree one on
the deleted side. At a marker adjacent to the selected option
there are no selected control neighbors, so an independent
neighborhood subset has size at most two. At another marker
there are at most $d-2$ control neighbors and at most one member
of the clique in an independent neighborhood subset. The neutral
vertex sees only clique vertices. Thus the star is absent.
For $d=2$ the first bound of two would already be too large.
This is precisely the cluster case handled in Sections~\ref{fvsside:s5}--\ref{fvsside:s7}.

\begin{proposition}[Connected forbidden patterns]\label{fvsside:connected}
The constructions in Sections~\ref{fvsside:s11}--\ref{fvsside:s13}
give the claimed reductions for all connected patterns
outside the positive list.
\end{proposition}
\begin{proof}
At budget $K$ all local lower bounds in Section~\ref{fvsside:s10} are tight.
The induced graph on the selected vertices is a disjoint union
of the described configurations, one per option cycle. Indeed
exactly one control side per test is selected, with no edges
inside it. A mismatch violates the restriction. Under agreement
the position and edge choices encode precisely a strictly
increasing clique, since all endpoint bits agree. Conversely each
clique determines every option and control side uniquely.
The resulting graph has exactly as many feasible sets of size
at most $K$ as there are $t$-cliques.

The sizes of the marker parts and control groups depend only on $F$.
There are $2h\binom t2$ tests. Dense edges among markers are allowed
and take polynomial space. Choosing arbitrary options and one arbitrary
side per test supplies a minimum ordinary FVS, independently of
whether a clique exists. For hardness we may assume
$t\ge3$ and at least three source edges. The smaller
cases are decidable directly. For the count claim,
order the chosen vertices increasingly so that no
permutation factor occurs.
\end{proof}

\section{Beyond one connected obstruction}\label{fvsside:s14}

\paragraph{An additive class criterion.}
Suppose the hereditary class $\D$ is closed under disjoint unions,
contains every star and excludes some bipartite graph.
Choose a smallest excluded bipartite graph $H$. It is connected by
additivity. Both shores have size at least two, since all stars
are admitted. On one shore
distinguish $x$ and use all other vertices on this shore as the
control group for an incidence and a bit value. Use a forced copy
of the other shore as its markers. Put in the prescribed edges.
The options reading this block take exactly the neighbors of $x$.

A mismatch embeds $H$ as an induced graph. Under agreement a block
with controls is a detached $H-x$, which belongs to $\D$. The
blocks read by the option together give a star plus isolates.
The whole deleted side is in $\D$ by additivity. This proves the
same Clique reduction with no finiteness requirement on the list
of forbidden graphs.

\boxtext{\lab{The two-forest problem.}
Require both $G-X$ and $G[X]$ to be forests. Take $H=C_4$.
Each bit value has two forced markers. The option and the control
each see both markers of their respective blocks. If they read
the same block they complete a four-cycle. Otherwise there are
only stars. The same argument applies to a fixed maximum cycle
rank per component by choosing a sufficiently large forbidden
complete bipartite graph and then a minimal excluded subgraph.}

\paragraph{Disconnected forbidden graphs.}
Let $F$ have a connected component $H$ on the hard side for the
specified interpretation of containment. Run the construction for
$H$ and add a disjoint copy of $F-H$ with all its vertices forced,
using the two triangles per vertex and increasing the budget by
$|V(F-H)|$. A mismatch now gives $F$.

Under agreement the original selected side is $H$-free.
Consider all components of $F$ containing $H$ in the same sense.
Every one must embed inside a component of the added copy
that itself contains $H$, since connected images cannot cross
components. Those host components have $|V(H)|$ fewer vertices
in total than required. This rules out $F$, even if several
components could share a host component. This argument covers both forms of containment.
For ordinary containment the classification now follows
from Proposition~\ref{fvsside:ordinary}.

\section{Induced copies with several components}
\label{fvsside:disconnected}

It remains to treat disconnected patterns all
of whose components are individually positive in
the induced problem. The new feature is that
edges between different marker sets are useful.
Both their ends are forced purchases, so these
edges do not affect the forest on the other side.

Use the option cycles, bit comparisons and tight
budget of Section~\ref{fvsside:s10}. Each control
side now contains one vertex per incidence of
its test. On a tight assignment all selected
options and selected control vertices together
form an independent set $I$. For each incidence
and bit $b$ make a position. Its two associated
vertices, when selected, are the option reading
$b$ at that incidence and the control vertex
for the opposite bit. Thus
\begin{equation}\label{fvsside:tworeads}
 \begin{aligned}
 \text{agreement}&\ \Longrightarrow\ 
        \text{one associated vertex at each of the two positions},\\
 \text{disagreement}&\ \Longrightarrow\
        \text{two at one position and none at the other}.
 \end{aligned}
\end{equation}
An option is associated with positions at several
incidences. Each control vertex is associated
with just one position. All additional vertices
below are forced by the two triangles. We describe
only the graph on the tight deletion set. A stated
adjacency to a selected vertex is inserted in the
input for every option or control having the stated
property.

\begin{lemma}[At least two components with edges]\label{fvsside:double}
Suppose every component of $F$ is a clique or
a $P_3$ and at least two contain edges. The
induced problem admits the reduction in
Theorem~\ref{fvsside:main}.
\end{lemma}
\begin{proof}
Among the components containing edges list the
three-vertex paths first and then the cliques
in nondecreasing order. Let the first two be
$F_1,F_2$. For each position make two anticomplete
sets $U,V$ corresponding to $F_1,F_2$. For $K_s$
use a clique of size $s-1$. For $P_3$ use two
independent vertices. Join all markers of distinct
positions completely. Within a position join the
associated option to $U$ and the associated control
to $V$, both completely and with no other contacts
there. Add a separate forced copy of every remaining
component of $F$.

A disagreement completes $F_1,F_2$ in one position
by~\eqref{fvsside:tworeads}. The separate copies
complete an induced $F$. For the converse, each
separate copy can host at most one component with
an edge in an induced embedding. Thus at least two
such components would be needed on $I$ and the
markers. Each requires a marker by independence.
Markers of two different components must lie in
one position, by the complete joins. In fact all
markers of these components are in that same
position.

Within that position the two sides have no common
neighbor in $I$. Each side can host at most one
component containing an edge. For a clique side
this follows from completeness of its markers,
and for a path side all its edges have the same
endpoint in $I$. Under agreement only one side
has an associated selected vertex.
\begin{itemize}
\item With two path sides the other side has no edge.
\item With a path and a clique, the path side must be
completed to contribute any edge. The remaining
clique is smaller than every required nonsingleton
clique and cannot induce $P_3$.
\item With two clique sides there are too few
sites for even the two smallest required cliques.
\end{itemize}
This proves the equivalence, including the case
$F=2K_2$. There the forced markers form a clique
minus a matching. A disagreement completes the
two independent edges on a missing pair.
\end{proof}

\begin{lemma}[A clique and isolated vertices]\label{fvsside:largeisol}
For $s\ge3$ and $a\ge1$, forbidding an induced
$K_s+I_a$ gives the same reduction.
\end{lemma}
\begin{proof}
Make the markers a complete $(s-1)$-partite graph.
The first part has one vertex per position. Each
other part is a singleton. Each option sees the
first-part vertices at its associated positions
and all singleton parts. Each control vertex
sees every first-part vertex except its own
associated position, and misses the singleton
parts. Add $a-1$ forced isolated vertices.

Every $K_s$ uses exactly one member of $I$ and
one marker per part. Its member of $I$ must be
an option. Under agreement every other option
sees a singleton part, every other marker sees
a different part, and every selected control
sees the chosen first-part vertex. Thus the
clique has at most $a-1$ nonneighbors outside
it. At a disagreement use the first-part vertex
and the option of the doubly occupied position.
Together with the singleton parts they form
$K_s$. The associated control is anticomplete
to it, giving the last required isolated vertex.
\end{proof}

\begin{lemma}[Two or more isolates]\label{fvsside:manyisol}
For $a\ge2$ both induced patterns $K_2+I_a$ and
$P_3+I_a$ give the same reduction.
\end{lemma}
\begin{proof}
Make one marker per position and put them all
in a clique. Each option and each control vertex
sees all markers except at its associated positions.
Use one additional helper for $K_2$ and two for
$P_3$. The helpers are mutually independent,
complete to the markers and anticomplete to $I$.
Add $a-2$ forced isolates.

Under agreement every marker misses at most
$1+(a-2)$ other selected vertices. Every edge
has a marker as an end, so there cannot be
$a$ isolates beside the required edge or path.
At a doubly occupied position the marker and
the helpers induce the required edge or path.
The two associated vertices and the $a-2$
isolates give the other component vertices.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{fvsside:main}]
The connected upper bounds use the menus in
Section~\ref{fvsside:s5}. For arbitrary ordinary
patterns with these components apply
Proposition~\ref{fvsside:ordinary}. The remaining
induced upper bounds are in Section~\ref{fvsside:paw}.

If a component is itself hard, the forced disjoint
copies in Section~\ref{fvsside:s14} suffice.
Otherwise the three lemmas above exhaust the
induced patterns beyond the positive list.
Each construction adds constantly many vertices
per position and a fixed number elsewhere. The
joins use polynomially many edges. All new edges
outside the option and control constructions
meet forced vertices, so the ordinary optimum
and the tight budget calculation are unchanged
apart from counting these vertices. Disagreement
is impossible and every agreeing assignment
works. The bijection with increasing cliques
and all three consequences of
Section~\ref{fvsside:s2} follow.
\end{proof}

\section{Checks, scope and sources}\label{fvsside:s15}

\paragraph{Independent finite checks.}
A graph-only SAT routine enforces the budget, generates cycle
constraints on the surviving vertices, and forbids copies in
the selected set. It receives no marker or cycle roles.
Tests on all connected graphs in the standard graph atlas through
seven vertices check the individual comparison constructions.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}L{.70\linewidth}r@{}}
\toprule
Experiment & Cases\\
\midrule
Connected forbidden patterns classified & 996\\
Induced comparison tests on hard patterns & 988\\
Agreement also tested for ordinary subgraphs & 984\\
Local queries on expanded graphs and full Clique queries & 33 and 6\\
Optima compared with direct enumeration & 625\\
Minimal solutions with a replacement in a pool & 2821\\
Restrictions checked after forest compression & 17966\\
Signed forest checks on all labelled graphs through order five & 1099\\
\bottomrule
\end{tabular}
\end{center}
The full Clique tests use a triangle and a four-vertex path
as inputs, with three forbidden patterns. The positive tests use small ordinary modulators.
For the additional disconnected constructions,
$114$ patterns through order nine gave $570$ agreement
and $1\,026$ disagreement checks. On $30$ expanded
graphs a graph-only calculation returned $130$ tight
sets in total, matching the compatibility counts.
These checks concern local constructions and small
instances.
\endgroup
\clearpage
\unit{restoration}{Restoring vertices to a prescribed induced subgraph}
\section{The direction of optimization}
Let $B$ be a protected vertex set already admitting an order
avoiding a fixed mask $M$. Let $X$ be a disjoint set of optional
vertices. The restoration optimum is
\[
     \rho_M(B,X)=\max\{|S|:S\subseteq X,\ G[B\cup S]
           \text{ admits an order avoiding }M\}.
\]
The core is fixed but its order can change. We ask whether $\rho_M$
is at least $K$. In unit costs the number of vertices omitted is
$|X|-\rho_M$. This identity does not transfer a running time in
the number omitted to a running time in the number restored.

\step{The extreme cases}
If $M$ is empty the answer is $|X|$. If both monochromatic triples
are forbidden, at most five vertices can survive and direct
enumeration suffices. The next argument accounts for the other
191 masks. It shows how a small core can make pairwise compatibility
of the restored vertices visible, even when each vertex may
individually be put back.
\section{A clique on the restored names}\label{module:O25}

\begin{prooftext}{O25}

\bstep{O25}{1}{Result}

\begin{theorem}[Approximation for restoration]\label{restore:gap}
For each fixed mask $M$, the following table gives
the first size of a valid protected core $B$ at
which the two lower bounds below apply. In the
fourth row the size must grow. The counts in
the first column of numbers refer to masks, with
no identification of complementary masks.

\par\begingroup\normalfont\centering\setlength{\tabcolsep}{4pt}\small\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}Z{0.420\linewidth}Z{0.102\linewidth}Z{0.394\linewidth}@{}}\toprule
\bfseries Masks & \bfseries Count & \bfseries First core size for the reduction\\\midrule
Exactly one of 0 and 7 forbidden & 128 & Empty core\\
Neither forbidden, and $M$ contains \(\{3,6\}\) or \(\{1,4\}\) & 28 & One vertex\\
Neither forbidden, previous case absent, $M$ meets \(\{1,3,4,6\}\) & 32 & Two vertices\\
Nonempty subset of \(\{2,5\}\) & 3 & Every fixed size is FPT. A path or its complement of growing order suffices\\
Both 0 and 7 forbidden & 64 & Never. At most five vertices in any valid graph\\
Empty mask & 1 & Never. Every vertex can be restored\\
\bottomrule\end{tabular}\par\endgroup

For the $191$ masks in the first four rows on unrestricted cores, both conclusions below hold, even if each candidate can be restored individually.

\bpoint{1.}{Under the deterministic $k$-Clique Hypothesis, for every
unbounded computable integer function \(1\le g(K)\le K\), no deterministic
FPT algorithm can distinguish optimum at least $K$ from optimum below
\(g(K)\). In particular no such search algorithm guarantees \(g(K)\) vertices
whenever $K$ are possible.}

\bpoint{2.}{Under FPT \(\ne\) $W$[1], the same hardness applies with \(g(K)=\lceil K^\varepsilon\rceil\) for every fixed \(0<\varepsilon<1\).}

For smaller core sizes than indicated the threshold problem is FPT. In the three-mask row the bound is FPT in \(K+|B|\).
\end{theorem}

The distinction from minimum deletion already appears
when the optimum restoration is $|X|-1$. Restoring
half the optional vertices can be a factor-two
approximation even though it omits about $|X|/2$
vertices instead of one.

\bstep{O25}{2}{The transfer}

Use Laekhanukit~\cite[Theorem~1]{gapclique} or Chen, Laekhanukit and
Zheng~\cite[Theorem~1.1]{subspaceclique}. For context, Chalermsook et
al.~\cite[Theorems~5.8--5.9]{gapeth} use the Ramsey argument for ordinary
hereditary induced subgraphs under Gap-ETH. The fixed core is important here,
especially for the 63 nonempty masks admitting both homogeneous graph
families.

\begin{proof}[Proof of Theorem~\ref{restore:gap}]
Let $H$ be the Clique input. Each construction turns a clique in $H$ into a feasible set of equal size. For a nonempty feasible set of $s$ candidates let
$h(s)=\max(1,\lfloor\sqrt s\rfloor)$. The constructions
give
\[
       \omega(H)\ge K\ \Longrightarrow\ \rho_M\ge K,
       \qquad \rho_M\ge s\ \Longrightarrow\ \omega(H)\ge h(s).
\]
In the last two constructions the second implication
holds with $s$ in place of $h(s)$. Indeed the elementary Ramsey bound
\(R(3,h)\le\binom{h+1}{2}\le h^2\) suffices in the first two. Compose the
unbounded guarantee with this square-root function in the first theorem. For
the second theorem choose a rational exponent strictly between 0 and
\(\varepsilon/2\) on the Clique side. Rounding is harmless beyond a fixed
threshold, and smaller parameters are decidable by enumeration. In the search
version one can truncate the output to the promised size and find the
required clique by exhaustive search on at most $K$ vertices.

Complementing the \textbf{whole} constructed graph replaces type $i$ by
\(7-i\). We can therefore normalize each of the following cases and transfer
back by complementation. All validity properties are hereditary.

\bsub{Empty core}

Assume 7 forbidden and 0 allowed. Use \(\overline H\) on $X$. A clique of $H$
gives an independent set, which is valid. Every feasible candidate graph is
triangle-free, so Ramsey supplies the required independent set in \(\overline
H\).

\bsub{One vertex}

Assume 0 and 7 are allowed and both 3 and 6 forbidden. Use $H$ on $X$ with
one universal core vertex. Every clique remains a clique with the core. Three
independent candidates would form a claw with the core. Two leaves must be on
the same side of its center in any order. They give type 3 or 6. Thus
feasible sets have independence number at most two. The complementary case
uses an isolated core vertex.

\bsub{Two vertices}

After complementation if necessary assume exactly one of 3 and 6 is
forbidden. Use $H$ on $X$ and two nonadjacent core vertices joined to every
candidate. Two nonadjacent candidates would induce a four-cycle with the
core. Its earliest vertex and its two neighbors witness type 3, and its
latest vertex and its neighbors witness type 6. Thus every feasible set is a
clique.

Conversely a clique with these two core vertices is complete except for the
core pair. Put that pair first when 6 is allowed and last when 3 is allowed.
Every triple is either complete or of the specified allowed type. This
preserves the optimum exactly.

One core vertex is tractable if neither pair of forbidden types is complete.
Group candidates according to adjacency to the core. In either group a clique
or an independent set of size $K$ is feasible. The resulting graph is
homogeneous, a star, or the complement of a star. The center of a star can go
first or last since at least one of 3 and 6 is allowed. The dual argument
uses 1 and 4. A group of size \(R(K,K)\) suffices. Otherwise the whole
candidate set has size bounded by a function of $K$. The empty-core case is
even simpler.

\bsub{A path for comparability, cocomparability and permutation graphs}

The three masks have IDs 32, 4 and 36. See Theorem~\ref{ord:dict}. Normalize
so 5 is forbidden. Put the candidates on \(\overline H\). For $m$ candidates
use the core path

\[
u_1,v_1,u_2,v_2,\ldots,v_{m-1},u_m
\]

and join candidate \(x_i\) only to \(u_i\) in the core. If \(x_i,x_j\) are
adjacent, they and the intervening subpath induce an odd hole of length
\(2|j-i|+3\). Avoiding type 5 would force every hole vertex to be a local
minimum or maximum relative to its two neighbors, which cannot alternate
around an odd cycle.

Conversely independent candidates give a caterpillar. Start the order with
\(u_1,x_1\), then append \(u_i,v_{i-1},x_i\) for \(i=2,\ldots,m\), omitting
absent candidates. Each \(u_i\) has all neighbors later and all other
vertices have all neighbors earlier. Thus type 5 never occurs. Between the
endpoints of any edge, every intermediate vertex is adjacent to at least one
endpoint, excluding type 2 as well. This is an exact transfer. In particular
a \textbf{path} core suffices for permutation graphs.

For the upper bound parameterized by \(h+K\), where \(h=|B|\), discard
candidates invalid on their own with $B$. Group the rest by their at most
\(2^h\) neighborhoods into $B$. A homogeneous $K$-set in one group extends
$B$. Take a witnessing order for one candidate and replace it by the
consecutive homogeneous set. Triples involving two clones and a core vertex
can have types only in \(\{0,1,3,4,6,7\}\). These are precisely the types
allowed in this substitution. If no group reaches a computable Ramsey bound,
brute force the bounded remainder, including orders.

\bsub{Remaining masks and arithmetic}

When 0 and 7 are both forbidden, \(R(3,3)=6\) bounds the total order by five.
The empty mask is immediate. For the 64 masks allowing 0 and 7, there are
\(2^6-3^2\cdot 2^2=28\) masks containing a full pair of turns,
\(3^2\cdot2^2-4=32\) containing at least one turn but no full pair, and four
subsets of \(\{2,5\}\). Consequently $128+28+32+3=191$ masks have the
lower bounds when the core is unrestricted. The other
$64+1$ have polynomial-time algorithms.
\end{proof}

\end{prooftext}
\clearpage
\unit{evaluation}{The cost of evaluating a family of partial solutions}
\noindent
So far we have usually started with a graph and asked what an
exchange allows us to forget. We now take the retained information
as input. This isolates the last question in LPE. Given tables of
partial solutions, how large a calculation is needed to combine
them? Theorem~\ref{num:regimes} gives sufficient bounds in terms
of the tables actually constructed and the connections between
them. Each application must justify its own table entries.

For example, if a tree decision asks whether to buy $a$ or $b$ at
costs one and three, and a cycle requires $b$, the cheapest common
answer costs three. Summing the separate optimum costs would pay
twice or choose inconsistent decisions. The response must remain
indexed by the status of $b$ until the tests are joined. This is
the same information that the trace in
Theorem~\ref{hw:thm:struct} retains.
\section{Two bounds that suffice for the applications}
\label{module:F11}

We record which kinds of contraction were actually used.
The first has a quantitative saving in the number of wires.
The second can accommodate larger individual degrees and must
preserve a function of the bits left outside the calculation.
Neither the number of rows in an explicit truth table nor
the number of descriptions of one solution should be confused
with the wire count.

\begin{theorem}[Two regimes for evaluation]\label{num:regimes}
Let the parameter be $s$. Polynomial factors in the full
input size $N$ are suppressed.
\begin{enumerate}
\item Consider a network over the ring in
Theorem~\ref{ori:btc} with $O(w)$ wires and a polynomial
number of vertices in $w$, where
\[
          s\le w=o(s\sqrt{\log(s+2)}).
\]
Suppose its precision and truncation length are $O(w)$,
its degree is at most $\lceil w^{9/10}\rceil$, and its
entries have the time and space bounds in that theorem.
Its contraction takes deterministic $2^{o(s)}$ time.
For an integer answer known to be nonnegative and smaller
than the modulus, this also computes the exact answer.
\item Consider a polynomial number of integer factors with
$O(s)$ wires, maximum degree $o(s)$, polynomial-bit entries
and deterministic $2^{o(s)}$ entry time. Here the bound
on bits can be polynomial in $N+s$, and we allow a
fixed input polynomial in the entry time. Their exact
signed contraction takes deterministic $2^{o(s)}$ time.
\end{enumerate}
The bounds apply uniformly when the displayed estimates
are effective and the constructions have fixed polynomial
input exponents.
\end{theorem}
\begin{proof}
Subdivide any wire by a two-port equality table to obtain
a bipartite network. The first bound follows by substituting
$w$ into Theorem~\ref{ori:btc}. Indeed
$w/\sqrt{\log(w+2)}=o(s)$. For the second bound, first
multiply isolated scalars and handle loops by local summation.
For any fixed $\delta>0$ use Lemma~\ref{hw:lem:open} with
$m=s$, a fixed upper bound on the wire ratio, no actual
boundary wires, and $\xi=\tau=\delta$. Its positive degree
threshold is met eventually, since the maximum degree is
$o(s)$. Test the threshold directly and enumerate the
original wires if it fails. Sum over the remaining at
most $\delta s$ wires in each resulting network. The
entry overhead is at most $2^{\delta s}$ times a polynomial.
The integer entries and rational coefficients still have
polynomial bit length in $N+s$ by the arithmetic in
Section~\ref{hw:sec:open}, which performs a constant number
of transformations at each fixed rate. In particular a
product uses polynomially many factors, and a sum of at
most $2^{O(s)}$ such products costs only $O(s)$ additional
bits. This gives exponent at most $2\delta s+o(s)$ at
each fixed $\delta$. Use the uniform simulation of
Proposition~\ref{g:three}, with exact summation on the
original network as fallback.
\end{proof}

\paragraph{How the two bounds are used.}
The proof of Lemma~\ref{num:digits} is of the first kind.
Its larger number of wires buys small sets of requests
for information about a path. Section~\ref{hw:sec:verify}
and Theorem~\ref{num:acyclic} require the open form of the
second calculation. In the exact-count application of
Theorem~\ref{hw:allprices}, this also permits entries
of either sign in the intermediate dictionary products.
A small group of receiving tables
can have degree a small constant times $s$. For them
we plan the final degree threshold before choosing the
number of groups. The tables on the remaining wires
are compressed with all receiver ports left free.
In Section~\ref{chap:count} this distinction allows
integer activities of either sign and polynomial bit
length even when the minimum cut is small.

\paragraph{Composition.}
For decision, distinct covering branches may overlap.
For a sum, first specify how each object contributes
across the branches and all its auxiliary descriptions.
For example, if each assignment to the visible decisions
has one auxiliary word, its weight can be added directly.
If the representation is signed, perform all the cancellations
for a given calculation before using its answer. The
two operations are made explicit in Lemma~\ref{ori:product}.
If there are $2^{o(s)}N^{O(1)}$ sequential calls, the
same total bound follows whenever each call meets one
of the two bounds uniformly, all its descriptions have
polynomial size in $N+s$ and all other work has this
same total time bound. At fixed rates the same reasoning
applies by making the sum of the rates arbitrarily small.

\subsection{What a degree profile would add}\label{num:profiles}

Here is a useful comparison of two possible charges.
We give the elementary inequality so that its scope
is clear. In particular it does not assert an algorithm
for contraction at arbitrary degree profiles.

In a closed network let $a_1,\ldots,a_m$ be the numbers
one plus the incident degrees, in nonincreasing order.
For $0<\gamma\le1/2$ put
\[
 B_\gamma=\sum_{i=1}^m\frac{a_i}{(\log(1+i))^\gamma},
 \qquad
 \Phi(R)=\sum_{i=1}^m\frac{a_i}{(\log(2+R/a_i))^\gamma}.
\]
\begin{lemma}[A comparison of two degree bounds]\label{num:sorting}
If $m\ge1$ and $R_*$ is the least $R\ge1$ with $\Phi(R)\le R$,
then
\[
          \frac{B_\gamma}{2+2^\gamma}\le R_*\le 2^\gamma B_\gamma .
\]
\end{lemma}
\begin{proof}
The least admissible $R$ exists since $\Phi$ is
continuous, decreasing and bounded at $R=1$.
Write $\ell_i=\log(1+i)$. The first $i$ entries give
$B_\gamma/a_i\ge i/\ell_i^\gamma\ge\sqrt i$. At
$R=2^\gamma B_\gamma$ this gives
$\log(2+R/a_i)\ge\ell_i/2$, and summing proves the
upper bound. Conversely, at any admissible $R$, entries
with $a_i<R/i^2$ contribute less than $2R$ to $B_\gamma$.
For every other index,
$2+R/a_i\le 2+i^2\le(1+i)^2$. Their contribution is at
most $2^\gamma\Phi(R)$.
\end{proof}

At linear total degree, after removing isolated factors,
$B_\gamma=o(s)$ is equivalent to the largest degree being
$o(s)$. For the nontrivial direction, split off a fixed
initial segment and use the denominator at the split
for the remaining sum. Let the segment length tend to
infinity after taking the upper limit in $s$. This
range is covered by Theorem~\ref{num:regimes}, part~2.

For an arbitrary mixture one could ask for bit time
$2^{O(B_\gamma)}\mathcal L^{O(1)}$ on explicit signed
integer tables of total description length $\mathcal L$.
The lemma shows how to compare such a bound with an
implicit bound using $\Phi$. The quoted Boolean
contraction theorem has additional restrictions on
degree, ring and local computation. We do not use the
more general bound in any of the graph algorithms.
\clearpage
\unit{count}{Counting minimum separators and prescribed-size deletions}
\noindent
In Section~\ref{first:exchange} the contribution of a path
whose first internal vertex was kept was two, even though the list
offered only one place to cut it. With activities $w_v$ on
the vertices, the same path contributes $w_{b_i}+w_{c_i}$.
In a general graph these choices can interact. We must sum
over the original sets, taking care that several certificates
for the same set contribute only once.

We study two different questions. The first asks for an exact sum
over \emph{minimum} separators. The second asks for the coefficient
at a \emph{specified} cardinality, which can be well above the
minimum. The parameters in the two questions are the respective
cardinalities.

\begin{theorem}[Counting minimum separators]\label{minsep:main}
Let $G$ be an undirected graph with distinct protected terminals
$s,t$, and allow any other vertices to be protected. Give each
deletable vertex a signed integer activity $w_v$ written in binary.
If a finite separator exists, write $m$ for the minimum cardinality.
One can compute
\[
        \sum_{\substack{X\text{ minimum}\\s,t\text{ separator}}}
                       \prod_{v\in X} w_v
\]
deterministically in $2^{o(m)}N^{O(1)}$ bit operations. An infeasible
instance can be detected in polynomial time.
\end{theorem}

Here the activities weight the \emph{answer}. They do not affect
which separators attain the minimum. In particular setting every
activity to one counts vertex sets, with no extra factor for the
possible choices of sides of a cut. The input can be dense, and
$m$ does not bound the number of eligible vertices.

\paragraph{Example.}
Consider two disjoint internal paths $s,a_1,a_2,a_3,t$ and
$s,b_1,b_2,b_3,t$ and one extra edge $a_2b_2$.
Each minimum separator chooses one vertex per path. The two choices
$(a_1,b_3)$ and $(a_3,b_1)$ are forbidden. Thus the desired
coefficient is
\[
      (w_{a_1}+w_{a_2}+w_{a_3})(w_{b_1}+w_{b_2}+w_{b_3})
            -w_{a_1}w_{b_3}-w_{a_3}w_{b_1}.
\]
Deleting either middle vertex makes its contact irrelevant. This is
why a test involving a vertex at the moment it is deleted needs
three states rather than two.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.4cm,y=.76cm]
 \draw[thick] (0,0)--(1,1)--(2,1)--(3,1)--(4,0)--(3,-1)--(2,-1)--(1,-1)--cycle;
 \draw[linkblue,line width=.85pt] (2,1)--(2,-1);
 \foreach \i in {1,2,3}{
   \fill[ink] (\i,1) circle(2.45pt) (\i,-1) circle(2.45pt);
   \node[above=2pt] at (\i,1) {$a_\i$};
   \node[below=2pt] at (\i,-1) {$b_\i$};}
 \fill[ink] (0,0) circle(2.7pt) (4,0) circle(2.7pt);
 \node[left=2pt] at (0,0) {$s$};
 \node[right=2pt] at (4,0) {$t$};
 \node[right=4pt,font=\small,text=linkblue] at (2,0) {contact};
\end{tikzpicture}
\caption{Seven minimum separators arise from nine pairs of positions.
The contact forbids the two pairs leaving its endpoints on opposite
sides.}\label{fig:separator-pair}
\end{figure}

\paragraph{Outline of the counting proof.}
A maximum family of disjoint paths gives $m$ ordered tracks.
A minimum separator chooses one position of each. We construct
a common time order in which each track changes state twice,
regardless of its length. A sweep using all track states would be
single-exponential. To lower the exponent, we split the sweep into
intervals and the tracks into groups. The main cost is conveying
enough information about the choices in one group to the other
groups. A vertex can be incident with arbitrarily many contacts,
so a message per contact would be too expensive.

Sections~\ref{sch:1} and~\ref{sch:2} specify the time order and
the arithmetic requirement. Sections~\ref{sch:3}--\ref{sch:5} give
the calculation for a fixed subdivision. Sections~\ref{sch:6}
and~\ref{sch:7} construct the subdivisions and their transfer
tables. Section~\ref{sch:8} proves that their costs add as required.
For the exact signed sums we use the identity proved
in Lemma~\ref{hw:lem:open}. A decision test alone would
not retain the multiplicity of these separators.
\section{Timed positions}\label{sch:1}

Call a vertex eligible if it may be deleted.
First take the torso on the eligible vertices
and the two terminals, making the neighbors
of each protected nonterminal component a
clique. A direct terminal edge certifies that
no permissible separator exists. Otherwise
compute the minimum cardinality $m$ by unit
vertex capacities. For $m=0$ the only minimum
set is empty and its weight is one.

\begin{lemma}[One position per path]\label{sch:tracks}
In polynomial time one can preserve all the
minimum separators as sets of original eligible
vertices and partition the remaining nonterminals
into the interiors of $m$ internally disjoint
$s,t$ paths. Each remaining vertex occurs in a
minimum separator.
\end{lemma}
\begin{proof}
A vertex $v$ occurs in a minimum separator if and
only if removing it lowers the minimum by one.
An optimum containing $v$ proves one direction.
For the converse add $v$ to a minimum separator
of the smaller graph. Make every vertex failing
this test protected and take the torso again.
Every old minimum remains available and every
separator lifts with the same set of vertices.
Recompute the path family by vertex Menger.
Each minimum uses one vertex from each path,
so every remaining vertex is on a path.
\end{proof}

Call the ordered interior vertices of one path
a \emph{track}. A position identifies a vertex.
A gap between times will describe its state in
the calculation.

Use positions \(1,\ldots,L_i\) on track \(i\). A choice \(x_i\) earns weight \(w_{i,x_i}\). At position \(u\) let
\[
       a_{iu}=[x_i<u],\qquad d_{iu}=[x_i\le u].
\]
Consecutive positions share a boundary bit \(d_{iu}=a_{i,u+1}\). The outer
bits are zero and one. We write \(0,*,1\) for the pairs \(00,01,11\) with
respective codes \(0,1,2\). Call an edge off the paths a \emph{contact}.
At a retained position state $0$ means the segment
at $s$ and state $1$ means the segment at $t$.
A star means deletion. A contact of \((i,u),(j,v)\)
forbids opposite retained sides. This is equivalent to the implications
\begin{equation}\label{sch:eq:1}
a_{iu}\le d_{jv},\qquad a_{jv}\le d_{iu}.
\end{equation}
For terminal adjacencies impose $a_{iu}=0$ at
a neighbor of $s$ and $d_{iu}=1$ at a neighbor
of $t$. These unary requirements are called pins. A same-track edge skipping
a position would make that skipped position impossible, so after elimination
such edges are unnecessary. Equation \eqref{sch:eq:1} and the pins are
sufficient since surviving path parts are attached to their respective
terminals. Every surviving vertex is thus forced to the side of its path
segment, so there is no free choice of a component label.

Give every contact a temporary node with arcs from both its left boundaries
to that node and from it to both right boundaries. Include all forward track
arcs. Order the strongly connected classes topologically, assigning a common
time to every member of a class. Each track's boundary times are strictly
increasing, since equal consecutive times would make a position impossible. A
pair's test time is in the intersection of the two \emph{closed} position
intervals. Assign a unary pin to the time of its boundary bit. These times
are fixed for the entire calculation. At a group of tied times test the
actual pairs \eqref{sch:eq:1} and the pins. We never count choices of values
for the temporary nodes. Nor do we require extra equalities among boundaries
in a group when restricting to a subset of the tests.

\subsection{Local trajectories}

At a gap between consecutive times the state of a track is the pair of the
position spanning the gap, with \(00\) before its first boundary and \(11\)
after its last. In order the state is \(0,*,1\), advancing by one code unit
at each end of the chosen position. Pay the weight only at the first advance.
The number of advances in a time interval is the difference of the two
endpoint codes, summed over its tracks. In particular the entire problem uses
\(2m\) advances.

A \emph{task} on a time interval and a set of tracks has prescribed endpoint
vectors. Require a locally possible trace on each track, i.e. a restriction
of some single-track choice to that interval. If the endpoints are \(0,1\),
any position wholly inside is possible before the tests. In every other case
there is at most one trace. A star at a cut identifies the purchased
position. If both endpoints are the same retained side, the choice is outside
the interval and the local trace is constant. Use a canonical representative
among the indistinguishable outside choices, with no activity charged there.
A nonexistent trace rejects. In particular no local identity entry counts
possible choices outside the task. Matching states across a time cut glue
uniquely since they refer to the same spanning position. One tied time can be
checked from its adjacent states, since there is at most one boundary per
track there. This includes all tests on ending, spanning and starting
positions.

With fixed ends and at most \(q\) tracks of unknown choice, a direct scan
costs \(2^{O(q)}\operatorname{poly}(N)\). Read the constant or uniquely
prescribed traces directly and enumerate the old and new states of the other
tracks at each group. Check the actual contacts and pins, and charge starts.
Interval restrictions on the choice cost two more pins on a track. This
version works for any induced subset of the contacts and any additional unary
restrictions.

\section{Two tools and the rate required}\label{sch:2}

Fix a small target rate \(\eta>0\), a large integer \(b\) to be chosen, and
put \(\mu=1/b,\ \rho=b^{-4}\). The scale \(m\) always refers to the original
number of tracks. Assume it is sufficiently large for fixed \(\eta,b\), using
the direct scan on bounded exceptions. We use only effective choices of the
constants.

\paragraph{Small factors and receiving tables}
A Boolean wire has two ends at factors. Fixing all the bits incident with a
factor gives one integer entry. A free port reads a bit of an external
assignment. A calculation sums the product of the entries over the internal
bits. We will use a collection of small factors on \(O_{\eta,b}(m)\) wires
with maximum degree \(o_{\eta,b}(m)\). Their outward ports go to other
factors which we call receivers. A receiver is a table on the bits it gets,
computed on demand or retrieved from a previous calculation. The necessary
bounds are
\begin{equation}\label{sch:eq:2}
\begin{split}
  \text{all receiver ports}&\le O_\eta(1+\log\log(b+3))m+o_{\eta,b}(m),\\
  \text{ports at one receiver}&\le O_\eta(\log(b+2)/b)m+o_{\eta,b}(m),\\
  \text{entry time}&\le 2^{O(m/b)+o_{\eta,b}(m)}\operatorname{poly}(N).
 \end{split}
\end{equation}

\paragraph{Why these bounds suffice}
We give the dependence on the constants in Lemma~\ref{hw:lem:open}. In the
final closed calculation with wire bound \(Cm\), \(C\ge1\), the permissible
maximum degree divided by \(m\) can be taken at least
\(2^{-(C+2)^{O_\eta(1)}}\). Indeed, plan the grid reduction backwards with
final wire bound \(\eta m\), final degree bound \(m\), entry exponent \(\eta
m\), and boundary coefficient at most one. There are
\(J=O_\eta(1+\log(C+2))\) steps before the factor \(0.95^J C\) reaches
\(\eta\). With current coefficient \(c\) between \(\eta\) and \(C\), and
target degree fraction \(\beta\), the grid side in that proof can be at most
\(O_\eta((C+2)(J+1)(1+1/\beta))\). The preceding tolerance may be a
sufficiently small fixed multiple of \(c^2/((2c+1)g^{12})\) for grid side
\(g\). The logarithm of its reciprocal satisfies an affine recurrence with
multiplier 12 and additive \(O_\eta(\log(C+2)+\log(J+1))\). Iterating gives
the claimed dependence.

Here \(C=O_\eta(1+\log\log(b+3))\) after the small factors have been
compressed. Any fixed power of \(\log\log b\) is \(o(\log b)\). Thus for
sufficiently large fixed \(b\) the second bound of \eqref{sch:eq:2} meets the
tolerance of the closed calculation. Fix this \(b\). Apply
Lemma~\ref{hw:lem:open} to the small factors with the receiver ports free,
using the larger fixed coefficient \(O_{\eta,b}(1)\), and reduce to at most
\(m\) internal wires and the chosen tolerance. The initial degree bound is
sublinear as required. Attach the receivers, compress the closed network to
\(\eta m\) wires, and sum directly. These two steps cost \(2^{O(\eta
m)+o_{\eta,b}(m)}N^{O(1)}\) with a uniform coefficient of \(\eta m\) once
\(b\) is sufficiently large. The preservation of the entire boundary function
is essential to this calculation.

Any fixed-width hard conditions on \(O_{\eta,b}(m)\) flags are permitted.
Reduce a Boolean variable to a pair of tokens, one per value, requiring
exactly one by a separate binary test. Use Corollary~\ref{sr:positive} at
budget equal to the number of variables and with sufficiently large fixed
sparsification parameter. At each branch choosing the petals, pin every
member of the heart false. The heart branch and this branch then partition
the assignments. Pins need only be retained once per token, and they do not
increase the tree size. Thus the sparse formulas give disjoint cases at an
arbitrarily small fixed rate. Replace repeated occurrences by copies joined
by equality tests. The width may depend on \(b,\eta\), so first deduplicate
on the flags. All powers depending on these constants are applied to \(m\),
separately from the input length \(N\). For integer factors we bound the
total incidences explicitly. Sums of a linear number of bits use a linear
number of gates. Every auxiliary bit has a unique accepting value when the
assignment it represents is fixed.

\subsection{Finding the first true item without double counting}\label{sch:first}
Suppose at most \(Bm\) ordered lists and \(Bm\) flags are given, \(B\ge 1\).
The items have tests of at most an absolute constant \(d\) literals in
conjunction, including an always-true last item. At cost \(2^{\zeta
m+o_{\eta,b}(m)}\operatorname{poly}(N)\) for fixed \(\zeta>0\), split
disjointly into cases with at most \((2B/\zeta)^{O_d(1)}m\) candidate answers
altogether. We use lists whose full length is polynomial in the input and the
reduced data. Conditions for each chosen item are its own test and failure of
every earlier one, conditional on its selector. Use a one-hot flag for each
candidate. A literal that is itself an earlier computed flag can be used
directly.

Here are the details behind the polynomial dependence, following the ordering
argument of Section~\ref{s:sec:first}. For each subset of \(j\) lists process
tuples in lexicographic order, retaining a greedy basis of their product
tests in the Boolean polynomial ring over the rationals. The actual first
tuple is retained by evaluation. Restricting a retained tuple to fewer lists
preserves retention, since an earlier dependence would multiply to an earlier
dependence on the larger list set. Thus the tuples, viewed as sets of labeled
occurrences, form a hereditary family with level bound
\[
                  \binom{Bm}{j}\sum_{i\le dj}\binom{Bm}{i}.
\]
Generate levels through \(\ell=\lfloor\delta m\rfloor\) by extending earlier
retained tuples and doing exact elimination. Even eliminated prefixes need no
extensions by heredity. The work is
\(2^{O_d(\delta\log(2B/\delta)m)}\operatorname{poly}(N)\), including
polynomial work in the dimensions for coefficient lengths. One may instead
use positive literal flags in complementary pairs, in which case retaining
the first occurrence of each product monomial suffices.

For completeness, enumerate the family through \(\ell\) and choose
\(h=(2B/\delta)^{O_d(1)}\) with more than \( |\mathcal
F_{\le\ell}|^{1/\ell}\) units. With accepted and rejected sets \(A,R\),
consider remaining occurrences with \(A+e\) in the family. While more than
\(h\ell\) are available, ask about a least frequent one among short members
containing \(A\) and avoiding \(R\), with fixed ties. A yes shrinks the count
by a factor greater than \(h\). There are fewer than \(\ell\) yes answers
since \(A\) itself stays a candidate. Replay on each short possible final
\(A\) alone, keeping fixed points. Require the chosen tuple to contain \(A\)
and to be contained in \(A\) plus the finally available occurrences. These
conditions reproduce every query answer, giving a disjoint cover by heredity.
This is the disjoint version of the container scan. Choose \(\delta\)
polynomially small in \(\zeta/(2B)\).

When \(Fm\) total options remain, fix the actual answer in every menu of more
than \(T\ge3\) options by a further disjoint guess. Its log cost is at most
\(Fm\log_2(T)/T\). A polynomial in \(2F/\zeta\) suffices for \(T\). The same
rule applies to any linear list of label menus. In a fixed number of such
rounds with \(B,\zeta^{-1}\) polynomial in \(b\) for fixed \(\eta\), the
resulting options per name are still \(b^{O_\eta(1)}\).

\section{What a fixed subdivision must expose}\label{sch:3}

We first give an evaluation rule and then construct its subdivisions in
Sections~\ref{sch:6}--\ref{sch:8}. A task has at most \(m\) tracks, one
interval of time, fixed end vectors, its original pair contacts and fixed
unary bounds. In building a family of tasks together, some input pins are
controlled by additional flags. In the evaluation rule all these input flags
have fixed values. The construction of cases can keep them as formal flags
until evaluation.

A subdivision may do the following.

\bpoint{1.}{Cut an interval between times. Observe the state on every track
at the cut. This marks the physical position spanning the cut if there is
one. Either end outside the track has a fixed state. A single tied time can
be kept as a direct test using the adjacent cuts.}
\bpoint{2.}{Split a track set into parts after marking positions. Every
contact between parts in this interval must have a marked end. Check it
directly if both ends are observed. Otherwise a retained observed end
supplies a unary bound at the other end, conditional on that observed state.
A deleted observed end supplies none. Enforce the statuses of the marked
positions themselves by their two boundary bits, in the appropriate
subproblems. A bit outside the current interval is read at the intervening
cut.}
\bpoint{3.}{End in an explicit piece with at most \(\mu m\) advances or at
most \(\mu m\) tracks, or in a table piece. A table has already been summed
over its internal trajectories for given end vectors and a list of
conditional unary bounds. Tables have the interfaces of Section~\ref{sch:6}.
In a table the internal choices are opaque, including the tests of lightness
that it was built to perform.}

Additional time cuts for tests of the number of advances within explicit
pieces are allowed. Require at most \(b^{O(1)}m\) track occurrences and marks
altogether, including auxiliary cuts. There are \(b^{O(1)}\) receivers,
bundling small-width leaves greedily up to \(2\mu m\) tracks per bundle. Keep
the different time occurrences in a bundle separate. The number of tracks
with an unfixed choice belonging to any explicit receiver is at most \(2\mu
m\). Every table in the subdivision uses at least \(\mu m\) advances.

For each task track with choice inside, mark all the indicated positions and
subdivide its choice list into singleton marked positions and maximal
intervening nonempty intervals. Call these the atoms. A track already
specified by its ends uses a unique trace. Its own choice, if needed, is its
canonical representative from Section~\ref{sch:1}. A coarse label specifies
only an atom, or this unique trace. There are \(b^{O(1)}m\) labels in all.
Cap long menus by Section~\ref{sch:2}. Each label determines all observed
statuses on its track and the numbers of advances between the exposed cuts.
It also determines every test at a directly exposed time, since a position
meeting such a time spans at least one adjacent gap. An unmarked position is
wholly inside a single terminal piece. Indeed it cannot cross a time cut and
follows exactly one child of each track split. Consecutive unmarked choices
in a common atom belong to the same piece, since adjacent positions share a
boundary time. If a cut separates them, it must pass through one of the two.

At a table the two end vectors and all required observations are enforced,
with the bound reduction described in Section~\ref{sch:7}. These determine
the atom for every purchase internal to that table. In detail, on an ordered
track the vector of statuses of all marked positions distinguishes every
singleton and each gap between them. A start and end strictly belonging to a
table are identified by its two cuts. An observation outside it has the side
dictated by those cuts. There is no extra test on a choice within an unmarked
gap. Thus a table does not need to be told the name or the coordinates of an
entire atom.

Here is a useful locality property. If a raw contact has both positions in
their respective unmarked choice atoms, they belong to the \emph{same}
terminal piece. They have a common time and a split separating their tracks
at that time would have marked an endpoint. In particular a contact with one
choice hidden in a table and another choice elsewhere has at most one role
undetermined by the coarse labels. Here a role means the state \(0,*,1\) of
one specified position. If that unknown role is inside the table, the table
tests it, either against the known trace there or against an inherited unary
bound. If it is outside, the known opposite role is available from its coarse
label.

For the rest of the evaluation use the \emph{original} task constraints on
all its tracks, including the table tracks. Compute the coordinate ranges of
the system of implications \eqref{sch:eq:1}, all task pins, and pins
restricting each choice to its atom. This auxiliary system ignores additional
trajectory counts such as heaviness. It does include all the original
contacts, even those later handled by a track split. All these arcs are
public before guessing the labels. The new pins to impose membership in
\([a,b']\) are \(a_{ia}=0,d_{ib'}=1\).

Propagate each one pin forwards and each zero pin backwards. An overlap
rejects by an incompatibility between its two pin sources. Otherwise the
remaining bits can all be zero or all be one. This gives two simultaneous
extreme solutions and the exact smallest and largest possible purchases
\(l_i,r_i\) on every track. One list per direction and track suffices to read
the endpoints. Each pin source, controlled by a single label or input flag,
has a fixed reachability effect on the ordered boundaries of the track. Take
the most restrictive active item. After Section~\ref{sch:2}, combine the
answers and the label in one record. There are at most \(b^{O_\eta(1)}m\)
such possible records, with at most \(b^{O_\eta(1)}\) per track. Their actual
choice is unique.

A track with \(l_i=r_i\) is fixed for the implication system. A track with
\(l_i<r_i\) whose atom belongs to an explicit piece is called active. For
every active track choose one of the three disjoint modes
\begin{equation}\label{sch:eq:3}
x_i=l_i,\qquad l_i<x_i<r_i,\qquad x_i=r_i.
\end{equation}
The eventual summation on that track enforces the mode. Use the ranges
\emph{before} imposing modes. A role at any \(u\notin(l_i,r_i)\) on this
track is known from \eqref{sch:eq:3}. When \(l_i<u<r_i\) call the role
strict, even if the chosen mode fixes its value. The activity of a start
outside a table is paid once, by the track calculation if active, and by the
fixed record otherwise. A start inside a table is paid only in its transfer,
including for a marked purchase or one that is fixed after propagation.

\subsection{The directed relation}

For each active \(i\) draw an arc to \(j\) for each contact \((i,u),(j,v)\) with \(l_i<u<r_i\). Then
\begin{equation}\label{sch:eq:4}
l_j\le v\le r_j.
\end{equation}
Indeed the role at \(u\) takes both retained sides on the two extreme
solutions. If \(v\) were outside the closed range, its fixed live side would
contradict one of those solutions. Consequently \(j\) is either active in the
same explicit piece, or fixed precisely at \(v\). To see this, a nonsingleton
opposite range containing \(v\) lies in an unmarked atom containing that
position. Apply locality. This also rules out an unknown table role at such a
contact. A contact strict at both ends gives arcs in both directions. One
strict end alone need not give a reverse arc.

\section{Naming the large parts of the directed relation}\label{sch:4}

The sender knows a record via its one-hot flags. A receiver is to learn only
a small number of bits per participating track. We give deterministic rules
so there is one description per admissible choice of records. All orderings
below, including ties of contact occurrences and breadth-first searches, are
public.

Write \(D=H=\lceil C_\eta\log_2^2(b+2)\rceil\). Scan the tracks from an empty
registered set \(P\). Whenever an active record has at least \(D\) distinct
outgoing partners still outside \(P\), publish its record and register it and
\emph{all} its outgoing partners. Count even the fixed targets of
\eqref{sch:eq:4}. Previously registered records can trigger this step. At
first registration give each partner the position \(v\) of its first
witnessing contact as seed. A triggering center without a previous seed can
use its own \(l_i\). Each seed is in the closed range of its track.

There are at most \(m/D\) triggers. Guess that subset of the \(b^{O_\eta(1)}m\) record names, at log cost
\[
                   O_\eta(m\log(b+2)/D)+o_{\eta,b}(m).
\]
Verify by replay. At each site the earlier registrations follow from the
guess, so the trigger test and agreement with the publication are conditions
on its own record. Discard any record failing this check. Every remaining
active record has fewer than \(D\) distinct outgoing partners outside the
final \(P\). The seed of a registered name determines its only possible
receiver if active. A marked seed forces a singleton choice. Otherwise the
atom containing that position, including its owner, is public. The original
task ends are fixed here.

For a known seed \(v\) of an active track use the boundary
\[
               h_i=v\ \text{if }v<r_i,\quad h_i=v-1\ \text{otherwise}.
\]
Thus \(l_i\le h_i<r_i\). Send the one bit of this choice. A root with full
record may use \(h_i=l_i\). Scan contacts to the left starting at \(u=h_i\)
in decreasing order and to the right starting at \(u=h_i+1\) in increasing
order. Within either scan ignore \(P\) as partners and count distinct
remaining names at their first contact. Any desired outgoing partner outside
\(P\) can be addressed in one direction by a rank at most \(D\). Until its
first occurrence in a direction in which it has a strict contact, all
positions passed are strict. The selected first occurrence gives a seed at
the next track by \eqref{sch:eq:4}. Take the first valid direction and rank
in a fixed order. The sender checks strictness and canonical choice. The
receiver can follow the code without knowing interval endpoints. The cost per
tree edge is \(O(\log(D+2))\) bits.

\subsection{Choosing rooted trees}

Consider only active names for discovery, while keeping all registered seeds
public. Begin with the registered active names assigned, each to its own root
address. All other active names are free.

\bpoint{$\circ$}{In name order, at a still free name search the digraph
induced by the free active names. If it reaches at least \(H\) names
including itself, claim the first \(H\) in breadth-first order as one primary
tree. Use the full root record as address. Otherwise claim none. This takes
at most \(m/H\) primary addresses. Every remaining free name now reaches
fewer than \(H\) free names, since the free set only decreases.}
\bpoint{$\circ$}{In public order of the names assigned by the previous steps,
search outwards into the still free set, taking all reachable free names and
attaching this search tree to that starting name. At most \(D H\) names are
added at a start, by its fewer than \(D\) free outgoing neighbors and the
preceding reach bound. Each root now has at most \(H(1+DH)\) names. All names
in one tree have the same receiver by \eqref{sch:eq:4}.}

Write \(S\) for the assigned active names after both scans. It is closed
under arcs to active names. Every component on the unassigned active names
formed by contacts strict at both ends has fewer than \(H\) names. The second
assertion follows by mutual reachability in the free set after the first
scan. There can still be arcs \emph{from} an unassigned name to a sent name.
This is why undirected component discovery alone would not justify the
construction.

Encode the trees by ordered parentheses and the direction and rank on each
discovery edge, with the seed bit, the mode \eqref{sch:eq:3} and two counts
from Section~\ref{sch:5} on each vertex. For example, serialize a primary
tree first, then its second-scan attachment trees in primary order. A
registered root has just its attachment tree. The word length is
\(O(\log(D+2))\) per assigned vertex. Each root address has only a bounded
number of candidate words for fixed \(b,\eta\). Decoding a candidate uses the
actual public contact lists. It never guesses a tuple of time indices.

\subsection{Enforcing the unique history on the small side}

Here are implementation details for the deterministic scans. They are useful
because the undirected graph of \emph{possible} contacts may be dense. After
the trigger replay, for each track take the union of its outgoing lists
outside \(P\) over its bounded menu of records. This public directed graph
has bounded outdegree for fixed \(b,\eta\). All its bounded-depth forward
neighborhoods have bounded size. The actual outgoing targets for one record,
their order and their witness positions are read from that record. Tests of
whether each such target is active use its own record.

Use one selector per candidate root word. Require the registered roots
exactly when active, and primary words at their indicated roots only. Check
the decoded names, actual records when specified, mode bits, seed bits and
rank choices. For each name require at most one selected claiming occurrence,
by a linear-size exact counter truncated at two. Keep flags for the claim
itself, its phase and its starting name, or for no claim. Total candidate
occurrences and these flags are \(O_{\eta,b}(m)\). Even a name with many
possible incoming claims needs only one selector per candidate occurrence.

For the primary scan at name \(i\), membership of a name in the earlier
claimed set is read from the phase and public order of its claim, with
registered names first. Compare the indicated primary tree with the
prescribed search, stopping after \(H\) discoveries. For the second scan use
the initial assigned set and the order of second-scan starts in the same way.
Reject a search exceeding \(DH\) new names. Both comparisons inspect bounded
forward neighborhoods. To implement a test with a large incoming menu, list
the forbidden tuples of \emph{selected} one-hot options on these boundedly
many names. Its arity stays bounded, and powers depending on \(b,\eta\) apply
only to the reduced size \(m\). A claim's owner and phase are already
specified by the occurrence. There is no query to an arbitrary hidden time
coordinate. Induction on the public scan order shows that the accepted claims
are precisely the deterministic ones. The recording of ranks, counts and
modes involves bounded neighborhoods as well. The hard-clause calculation of
Section~\ref{sch:2} applies. The receiver need not reconstruct the scan
order.

\section{Reconstructing the intervals from short messages}\label{sch:5}

Fix an explicit receiver. Write \(A\) for its assigned names. It knows \(P\),
their initial seeds, its own \(A\), and the open boundaries \(h_i\) on \(A\).
It knows the atom on each of these tracks because \(h_i,h_i+1\) lie in the
same unmarked atom. The public data include the marks, the original task
contacts and \emph{its input pins}. Conditional bounds created by subdivision
inside this task need no additional transmission here.

For each \(i\in A\) send two counts. In each direction from \(h_i\) count the
number of distinct partners outside \(S\cup P\) at strict positions of \(i\).
Each count is below \(D\). The same counts result using \(A\cup P\) in place
of \(S\cup P\), by \eqref{sch:eq:4}. The sender knows the strict positions
from the record and can test these counts on the bounded outgoing list
outside \(P\). The receiver scans that direction ignoring \(A\cup P\), taking
the first indicated number of distinct partners. Each first contact actually
occurs at a strict position. All strict positions in the direction form an
initial segment, possibly empty. Each indicated partner is fixed precisely at
the opposite position of this contact, by \eqref{sch:eq:4} and forward
closure. Record this position as a known deletion. Multiple strict contacts
with that same partner can only use its one deleted position.

Retain the task pins and atom bounds on \(A\), and all raw pair contacts
internal to \(A\). For each contact \((i,u),(j,v)\) with \(i\in A,j\notin A\)
and \(u\) in \(i\)'s atom, proceed as follows.

\bpoint{1.}{If \(j\in P\) and \(v\) is its public seed, skip this contact. If
\(j\notin P\) and \(v\) is the deletion recovered in this direction for
\(j\), skip it. In each case skip only at that precise position.}
\bpoint{2.}{At every other such contact impose \(x_i\ge u\) when \(u\le h_i\), and \(x_i\le u\) when \(u>h_i\).}

The first rule for \(P\) is safe. A registered partner for which the seed is
the contact position is fixed there unless active. If active, both positions
are in unmarked atoms, hence that partner would belong to this receiver and
be in \(A\). A registered trigger with a seed inherited earlier has the same
property. The argument covers a singleton choice in a table too, because the
seed lies in its propagated range. A crossing at a strictly interior position
of \(i\) is always skipped. In fact any active target would be in \(A\), so
\eqref{sch:eq:4} forces deletion of the opposite position and also identifies
it with the recovered position or public seed. At every remaining contact
\(u\) is outside the strict interior. Therefore each inequality in rule 2
holds throughout the actual interval \([l_i,r_i]\), including at its
endpoints.

\begin{lemma}[Reconstruction at one receiver]\label{sch:reconstruct}
Using the two counts per sent track and the public
data above, propagation on the smaller system gives
exactly the original \(l_i,r_i\) for all \(i\in A\).
\end{lemma}
\begin{proof}

The two original extreme solutions restrict to solutions of the smaller
system, by the preceding paragraph. To prove the reverse containment, follow
a path forcing a one forwards, or a zero backwards, from a task pin or an
atom bound to a boundary in \(A\). If the path is not internal, take its last
entry into \(A\). A forward entry through \eqref{sch:eq:1} uses a forced
\(a_{jv}=1\) and supplies \(d_{iu}=1\), i.e. \(x_i\le u\). A backward entry
uses \(d_{jv}=0\) and supplies \(a_{iu}=0\), i.e. \(x_i\ge u\). Neither can
use a position always deleted. When \(u\) is outside the atom the forced
value already follows from the atom bounds, by feasibility. Inside, the
required inequality is exactly rule 2 since it holds for both extremes and
\(l_i\le h_i<r_i\). The remaining path is internal. This proves the lemma
even for paths leaving and reentering several times.
\end{proof}

Now impose \eqref{sch:eq:3} using these precise extremes and sum on the sent
tracks with the direct scan. Reject inconsistent words, including an excess
number of sent tracks, before scanning. This costs
\(2^{O(m/b)}\operatorname{poly}(N)\). Each new crossing bound is valid for
all true solutions. Additional checks of the opposite role when the contact
has a known side are accounted for below. In particular a weak boundary
inequality alone is not used to certify a two-sided contact.

\subsection{Completing the factorization}

For clarity fix the coarse labels and input flags. The table choices must
meet their prescribed observations. For each original pair test use the
following accounting. Repeating a hard test is harmless.

\bpoint{$\circ$}{A role known at both ends is checked on the small side if
both are available there. Roles outside their coarse atoms and roles fixed by
propagation are known. Active roles at endpoints and beyond are known by
\eqref{sch:eq:3}. A test internal to a table is also checked by the table.}
\bpoint{$\circ$}{A role that can vary inside a table is checked there. Its
opposite is either a trace in the same table or a known external status
supplying a unary bound. For the latter the known status follows already from
the coarse label by locality. The table interface is proved in
Section~\ref{sch:7}. No interaction requires a second hidden table choice.}
\bpoint{$\circ$}{A strict role at a sent name sees another sent name of this
receiver or a fixed deletion by \eqref{sch:eq:4} and closure. The former is
checked in the receiver. The latter needs no test.}
\bpoint{$\circ$}{On an unsent active track, a strict role can see a known
opposite or another strict unsent role. This includes known endpoints of sent
names. Collect the unary bounds on the former contacts. For a live opposite
zero require \(x_i\ge u\), for a live opposite one require \(x_i\le u\), and
for a deletion impose nothing. Two first-item lists per track obtain the
strongest such bounds. Each item reads just the two records and the opposite
mode if needed. Use a one-hot flag for a record together with its mode. Cap
large answer menus as in Section~\ref{sch:2}. Both-strict contacts on unsent
tracks lie in a component of size less than \(H\).}

For the last calculation take the least name of each such component,
including isolated unsent names. Possible components at one root lie in its
bounded-depth forward neighborhood outside \(P\). Test membership and
completeness by the lists of actual strict outgoing targets at the members,
checking the opposite record for strictness there. Equivalently compute the
component by a bounded search on mutual strict contacts. These tests need
only bounded record menus and a Boolean indicator of being sent per name.
There are \(O_{\eta,b}(m)\) entries and incidences of the resulting bounded
local factors. At an actual least root pay the direct scan value on those
tracks with their intervals, modes, strongest unary bounds and mutual
contacts. All other roots pay one. For a component of size below \(H\) use
\(2^{O(H)}\operatorname{poly}(N)\) work, avoiding enumeration of \(H\)-tuples
of input positions.

This accounts for every test. One can also see the absence of circularity by
first fixing the observed statuses and cutting the raw problem there. A
contact with a role outside its choice atom has that role fixed by the label.
The remaining variable pairs are within one terminal piece. Bounds from
propagation are necessary for every solution of the raw problem, so imposing
them or reasoning from them loses none. The reconstructed system enforces the
exact bounds on the sent tracks. Singleton choices of explicit tracks must be
made there, and table choices are required to satisfy the original tests
involving them and all their observations. If propagation fixed a table role
using outside information, that role is already forced by those coarse
observations and its table tests whenever all other pieces are consistent.
More explicitly, a pair between pieces has a coarse-fixed end. It either
gives a bound from this fixed end to the other, or is tested directly. Thus
no implication along a variable pair is needed to infer a bound across
pieces. Within each piece the actual remaining pair tests and unary bounds
hold by the preceding rules. Products of the local sums therefore enumerate
exactly the legal trajectories. Every accepting trajectory gives one coarse
label, one propagation record, one mode when used, and one tree history. Its
start weights are paid exactly once.

\subsection{Bit bound}

Use the address cells from Section~\ref{hw:sec:send} separately per receiver.
Registered names with a possible receiver give at most \(m\) addresses in
all. Their active subset is transmitted. Primary addresses are the possible
root records, at most \(b^{O_\eta(1)}m\) in all, each with one receiver. At
most \(m/H\) are selected and at most \(2\mu m/H\) in one receiver. Each
selected root contributes its tree word. Split addresses into cells of at
most \(\lceil\sqrt m\rceil\). Guess the number selected and the total payload
length in each, enforcing these on the small side. Send the combinatorial
rank at that count and the self-delimiting payloads in address order.
Profiles and rounding cost \(o_{\eta,b}(m)\). The sending test in each cell
uses \(O_{\eta,b}(\sqrt m)\) ports, with \(O_{\eta,b}(m)\) in total. It can
check exact rank and payload by a deterministic computation of polynomial
cost. This avoids building a separate large addressing circuit.

The registered selections cost at most \(m\) bits in all, and at most \(O(\mu
m\log(2/\mu))\) per receiver by ranking at most \(2\mu m\) selections from
\(m\). The primary selections cost \(O_\eta(m\log(b+2)/H)\) in total, by the
binomial bound for the whole address universe, and \(O_\eta(\mu m\log(b+2))\)
per receiver. The product of the binomial counts across cells never exceeds
the count with the same total number of selections. The words cost
\(O(m\log(D+2))\) in all and \(O(\mu m\log(D+2))\) at any receiver. These
give \eqref{sch:eq:2} for the explicit pieces. The guesses of the trigger
records are a separate small-rate cost.

\section{A forest with distinct positions and short boundary descriptions}\label{sch:6}

We now build subdivisions meeting Section~\ref{sch:3}. Continue using the
global scale \(m\). Consider \(n>\mu m\) tracks and consecutive times within
a specified interval. We may assume \(\rho n\ge 2\).

Starting at the first time, extend a prefix one group at a time. A contact is
eligible once \emph{both positions are wholly inside} the prefix. Process
newly eligible contacts in a fixed order. Start with a forest of \(n\)
isolated names. Accept the contact if its two tracks are in different
components and neither physical position has yet been used by an accepted
contact. Join the components, marking those two positions used for this
forest. The first prefix ending with at most \(\lfloor\rho n\rfloor\)
components is a complete period. Start anew just after it. There may be a
final tail with too many components, including a tail with no eligible pair.
This construction is independent of all trajectory decisions.

\subsection{Opening a period or a tail}

Expose the last entire tied group of a complete period as a direct test. In
the remaining prefix use the greedily constructed forest just before that
group. For a tail use all its groups and the final forest. If the remaining
time is empty there is only the identity to check. Otherwise mark the two
positions of every accepted pair of this forest, and all positions crossing
either end of the remaining interval. There are at most \(4n\) marks. Every
contact tested in this interval between distinct final components has a
marked end. If both positions are internal it would have joined those
components when processed unless one of its positions was already used. A
position failing containment crosses an interval end, even when its meeting
time is earlier than the time that would have made the pair eligible. Hence
the split by forest components is legal. All child widths are bounded by
\begin{equation}\label{sch:eq:5}
n-\lfloor\rho n\rfloor\le (1-\rho/2)n.
\end{equation}
Contacts across children become unary tests as in Section~\ref{sch:3}.
Internal contacts remain as original pairs with original times. The forest
for a new child is built only on the pairs remaining there. A repeated
occurrence of one position in many pairs costs a single mark at this split.

\subsection{Light periods}\label{sch:light}

A complete period is light for a particular trajectory if the number of advances is at most \(\lfloor\rho n\rfloor\). Otherwise it is heavy. 
\begin{lemma}[The ends of a light period]\label{sch:ends}
At one complete period on $n$ tracks, the pairs
of boundary vectors of its light trajectories lie
in an enumerable family of size
$2^{O(\rho n\log(2/\rho))}$. One can determine
this family without the trajectory.
\end{lemma}
\begin{proof}
Take the \emph{complete} forest of that period. Make a chain on each track
from its left gap to its right gap through its accepted position occurrences
in order. Link paired occurrences by their contact edge. This is a forest of
at most \(4n\) vertices with at most \(\rho n\) components. Indeed
contracting the chains gives the accepted forest, and there are at most
\(2(n-1)\) internal occurrences.

Collapse a star to zero, keeping the two retained bits. Along a chain there
is at most one difference and any such chain uses an advance. A difference on
a contact edge requires a star at a wholly internal position, since opposite
live roles are forbidden. That position contributes to at most one selected
edge. Hence the binary labeling has at most \(2\rho n\) differing edges. At
either outer gap there are at most \(2\rho n\) stars. Each track with an
advance can contribute one, and a track carrying a star right through with no
advance has no wholly internal position at all. Such a track is isolated in
the forest and there are at most \(\rho n\) of them.

Thus enumerate all possible endpoint vectors for a light period by specifying
component root bits, a subset of at most \(2\rho n\) differing edges and the
two sparse sets of stars, and deleting duplicates. Reject invalid extensions
or evaluate them with value zero. This supplies lists of size
\begin{equation}\label{sch:eq:6}
2^{O(\rho n\log(2/\rho))}
\end{equation}
for the joint ends and for each end separately. Given a candidate pair with
at most \(\rho n\) advances, the direct scan of Section~\ref{sch:1} uses at
most \(\rho n\) nonconstant tracks. Fixed conditional pin inputs can be
checked at their own boundary times.
\end{proof}

To send one vector from the small layer, collapse its stars to zero and
prescribe these bits on just that end of the forest. Choose a canonical
extension minimizing differences, breaking ties deterministically. For a node
$v$ write $F_v(a)$ for the least number
of differing edges in the subtree when its bit
is $a$, using infinity for a prohibited label.
The message from $v$ to a parent with bit $x$ is
\[
               M_v(x)=\min_{a\in\{0,1\}}\{F_v(a)+[a\ne x]\}.
\]
Only $M_v(1)-M_v(0)$ matters for reconstruction.
The intervening edge clips it to $-1,0,1$. A prescribed node has fixed
preference. Sum child differences at each free node to compute the outgoing
preference and recover minimizing bits in a downward pass. At a tie favor
zero. This takes \(O(n)\) small gates by linear-size addition at each node.
Check the edge difference and star limits. Send the root bits, ranked
differing edges and ranked star subset, with the cell implementation of
Section~\ref{sch:5}. The code is a function of the end vector alone,
independent of the trajectory realizing it. A table with its first and last
periods light uses two such interfaces and at most \(\rho m\) additional
conditional-pin flags. It has \(O(\rho m\log(2/\rho))+o_{\eta,b}(m)\) input
bits. At most \(2/\mu\) such tables occur in a fixed evaluation since each is
used for at least \(\mu m\) advances. Their total
\(O((\rho/\mu)m\log(2/\rho))+o_{\eta,b}(m)\) fits \eqref{sch:eq:2}.

\section{Controlling inherited bounds in long intervals}\label{sch:7}

After a track split there may be polynomially many conditional pins. A marked
position observed as zero or one supplies one conditional inequality at each
opposite role. An assertion of the precise state of the marked position
supplies its own two pins. Conditions are individual status flags, equated to
the final labels or cut states. In particular there are only linearly many
\emph{sources} for fixed \(b\), even though there can be many more
consequences. The task's original fixed pins need no communication.

At a large exposed interval on \(n>\mu m\) tracks, collect the inherited raw
bounds whose boundary times are in it. Each has the form \(x_i\ge u\) or
\(x_i\le u\) on its original chain. A pin on an end outside a descendant's
time interval is handled at its own time or by the known cut state. For
example, a contact at the first time with a position that already started can
ask for its left bit. That bit is read at the starting gap. This convention
matters when a new conditional bound refers to a position crossing the
boundaries of the split where the bound was generated. Such a position is
already observed and the test is direct. Original shared query bits may also
control bounds.

Use the first-item procedure of Section~\ref{sch:2} on the raw conditional
bounds in this interval to select the strongest active bound of each
direction on each track. Ignore a sentinel for no active bound. Express the
choice by one flag per candidate occurrence. These lists read the original
sources, including the flags of observations above the node. Their total
number of candidates in each case is \(b^{O_\eta(1)}m\), as quantified in
Section~\ref{sch:8}. The bound tests are monotone along a track. Hence
enforcing the strongest in each direction implies all the raw tests in the
interval.

Here is the exact convention for passing constraints.

\bpoint{$\circ$}{When continuing the exposed subdivision, keep the \emph{raw}
bounds, restricted to the child's times and tracks, together with any new
observations and crossing effects. Never use the product of the menus of all
ancestors as a new source alphabet.}
\bpoint{$\circ$}{When closing a consecutive time range into a precomputed
table at this node, send only the selectors of candidate bounds at times
inside that range. When active these are the actual strongest bounds for the
current interval. Fixed unconditional tests stay in every local problem where
they occur. Exposed direct times and explicit pieces enforce the
corresponding original restrictions. In the evaluation by
Sections~\ref{sch:3}--\ref{sch:5}, the pins coming from an observation of the
variable itself are its atom constraints. Those coming from known opposite
roles are the crossing tests there.}
\bpoint{$\circ$}{If the strongest bound of a track in one direction is
outside a closed range, the weaker ones inside can be omitted. In the glued
trace the stronger one is enforced at its own time. To see this formally, for
any active raw bound take the strongest of its direction at this node. If
that bound goes into a table it has its asserted flag there. If it is exposed
directly it is checked there. Otherwise it goes as a raw bound to a smaller
child and is enforced or implied there by induction. Matching states across
cuts preserve the same monotone track. This proves all the dropped bounds
simultaneously. The argument applies to the pins asserting the observations
themselves, so there is no assumption that an unverified observation is
correct.}

Partition the current interval publicly into elementary cells by the times of
all candidate bounds. Use consecutive groups totaling at most \(\lfloor\rho
m\rfloor\) candidate occurrences, greedily maximal. A tied time with more
than this cap is one separate singleton cell. The number of cells is
\(b^{O_\eta(1)}\), by the total candidate bound and the fact that two
consecutive ordinary maximal cells together exceed the cap. An interval
without items uses one cell. These cuts are potential cuts only.

On the actual trajectory, a cell with more than \(\mu m\) advances stands
alone. Expose any such singleton time directly. A nonsingleton such cell has
at most \(\rho m\) candidate pins and is dealt with below. Group all other
cells in consecutive maximal runs greedily up to \(\mu m\) advances per
group, cutting at the large cells too. Each resulting small group is one
explicit piece. To check this unique grouping, expose just the group
boundaries and the end of the first cell of the next group when needed. Test
by endpoint differences that the small groups respect their cap and cannot
take one more cell, and that each claimed large cell exceeds it.
Nonnegativity makes the individual cells of every small group small. This
also works for singleton times with many candidate pins. No observations are
required at all the other potential cuts. The number of exposed groups is
\(O(1+q/(\mu m))\) in a call with \(q\) advances, by pairing consecutive
small groups within each run.

\subsection{The central transfer}

In each large nonsingleton cell compute the complete periods and tail of
Section~\ref{sch:6}. There are at most \(\lfloor 2/\rho\rfloor\) heavy
periods since all the \(n\) tracks together have at most \(2n\) advances. A
shape says either that all periods are heavy, or how many are heavy before
the first light period and after the last light period. Thus only boundedly
many possibilities have to be tried for fixed \(b\), independent of the
length of the schedule. Check all claimed outer heavy periods by their
endpoint differences. Open them and the tail using Section~\ref{sch:6} and
descend on their track components.

When a first and last light period exist, consider the whole range from the
first through the last, including both. If it uses at least \(\mu m\)
advances, use one precomputed table. Otherwise use one explicit piece with
the lightness of the first and last tested by the two extra cuts needed for
those periods. The same prescription works for one light period. Test the
threshold on the whole range in either case. Counts for the middle periods
have no further condition. Every trajectory has exactly one shape.

\subsection{Constructing all transfers needed at this cell}

Build the tables for the entire list of at most \(\rho m\) candidate pin
flags together. For any setting of these bits a transfer means the sum over
local trajectories with exactly the indicated input bounds enforced. It is
permissible to compute entries for flag settings later found incompatible.
They are never used by an accepting outer assignment.

For each period compute its light transfer by Section~\ref{sch:6}. For every
consecutive run of \(1\) through \(\lfloor 2/\rho\rfloor\) prescribed heavy
periods lying between two periods able to serve as light neighbors, build a
\emph{new task}. Its endpoints range over the right-vector list of the
preceding period and the left-vector list of the following one. Its contacts
are the actual remaining pairs of the cell in those times. It has the fixed
pins there and the corresponding subset of the cell's input flags. In this
task \emph{open all the specified periods immediately} by
Section~\ref{sch:6}, testing their heaviness. This starts the next large
intervals at strictly smaller width by \eqref{sch:eq:5}. A run of length zero
needs just endpoint equality.

Now use ordinary time-indexed dynamic programming. Start with any one light
period. To extend through the next light period, sum over the intervening
heavy run of bounded length and matching boundary vectors, multiplying that
completed run transfer and the new light transfer. For each fixed flag
setting this computes every interval transfer with first and last periods
light. There is exactly one ordered sequence of light periods in a
trajectory. Multiplication across matched boundaries counts the trajectory
once. No run at this level calls the partially built table at the same level.
Tables within a run come only from smaller widths.

In particular the guessed positions of many light periods are \emph{never} a
tuple of input indices enumerated by a shape. Arbitrarily long sequences of
them are handled by this dynamic program.

\section{Accounting for the complete computation}\label{sch:8}
\begin{proof}[Completion of the proof of Theorem~\ref{minsep:main}]
On the root task the incoming state is $0$ and
the outgoing state $1$ on every track. In each
time split multiply transfers agreeing at the
cut and sum over the common vectors. An entire
trajectory fixes these vectors. In a track split
it fixes the marked roles. By Lemma~\ref{sch:reconstruct}
the receiving tables then recover exactly the
intervals on which their mode tests were made.
Thus every valid global choice contributes once,
with activity paid at the first advance on each
track. Conversely, the matching states, contacts
and pins reconstruct a valid separator. It remains
to bound the work of this summation.

There are two kinds of recursion. A single fixed evaluation expands heavy
periods and tails up to terminal pieces. Its closed tables may require new
heavy-run tasks, each of which is itself a sum of fixed evaluations. We spell
out which costs recur.

\paragraph{Size of one exposed shape}
The depth of spatial splits on any track is \(O(\rho^{-1}\log(2/\mu))\) by
\eqref{sch:eq:5}. Along the depth, intervals are disjoint in track-time, so
at any one level there are at most \(2m\) advances to charge. Enforce these
caps also in speculative shapes. If \(W\) is the sum of widths of large calls
at one level, there are at most \(W/(\mu m)\) of them. The total width of
opened heavy periods is at most \(2m/\rho\). There are at most \(2/\mu\)
large cells at this level, each of width at most \(m\), hence tails
contribute at most \(2m/\mu\). For a prescribed run at the start the width
opened is at most \(2m/\rho\) as well. The small groups and the extra cuts
for testing their maximality cost \(O(W+m/\mu)\) occurrences by the grouping
bound. The central explicit pieces or tables, and their auxiliary cuts, have
total width \(O(m/\mu)\). The forest marks, direct time groups and children
have linear overhead in their parent widths. This gives at most \(b^{O(1)}m\)
occurrences and actual marked positions over the whole shape and \(b^{O(1)}\)
large calls. Use small-width leaves as in Section~\ref{sch:3}. These caps
have absolute polynomial powers even if the number of \emph{potential} cells
is larger.

Allocate one flag per actual observed status, with one-hot choices for its
three possibilities. The ancestral source flags of Section~\ref{sch:7}
therefore have total \(b^{O(1)}m\), together with the input flags and end
bits of the task. Before the final labels are made, use fresh formal flags
for observations and require their precise values from those labels at
evaluation. A call uses these raw sources, so its first-item denominator and
menu bound do not get iterated on the menu sizes of its ancestors. A new run
task has at most \(\rho m\) \emph{new formal inputs} from its cell,
forgetting the earlier sources. Apply first-item calls at rate
\(\zeta=\eta/b^c\) for a sufficiently large absolute \(c\). Their number in
one shape and the number of levels of nested run tasks on a path are both
bounded by absolute polynomials in \(b\). The terminal labeling, extent and
residual-bound calculations of Sections~\ref{sch:3}--\ref{sch:5} involve only
a fixed number of successive menu reductions. These facts justify the
\(b^{O_\eta(1)}\) menu coefficients used in the communication bound. The
sparse trigger guess and final clause calculation of a completed evaluation
are costed separately.

\paragraph{Sharing across entries}
Generate the subdivisions and the disjoint first-item cases for a task with
its externally varying pin and endpoint bits still \emph{formal}. A guess of
a temporal shape refers just to the public cells, the bounded outer run
lengths, the selected groups of cells and the small or table alternatives.
Their multiplicity for fixed menus is bounded by a function of \(\eta,b\)
only. All descendant run tables of these shapes can be constructed before
assigning the input bits of this task. In particular no ancestor endpoint
setting has to be fixed when constructing the next task. A conditional bound
is passed as one candidate port at a known time. Its meaning in terms of
ancestor choices is used only at the outer evaluation.

After all the required child tasks have been summed, loop over the task's
possible endpoint and flag settings, of total number \(2^{O(\rho
m\log(2/\rho))}\) by \eqref{sch:eq:6}, or the single root setting. At this
point the public input pins needed by the receiver in Section~\ref{sch:5} are
known. Perform the remaining label and routing calculation for each fixed
evaluation and sum over the disjoint cases. The light-period scans and
time-indexed dynamic program use only a fixed number of such vector indices
at once. The cost of enumerating settings, guessing triggers, sparsifying the
final hard clauses and contracting the final network at a node is
\emph{additive} to the cost of making its completed child tables. Only the
small-rate shape generation used to request those children can multiply along
a recursion path.

\paragraph{Uniform input exponent}
For fixed cases and a fixed exposed shape, each time group in a large cell is
in at most \(O((1+2/\rho)^2)\) candidate runs of consecutively prescribed
periods at that cell. The number of exposed large calls is \(b^{O(1)}\). Thus
the sum of time lengths of all child run tasks requested in the shape is at
most a function of \(b,\eta\) times the parent time length. We can sum this
estimate over partial shapes as well, charging the disjoint first-item case
rates just specified and a parameter-only factor for the other shape choices.
An equivalent implementation generates the lists of required child tasks for
each complete exposed shape with unknown table entries as placeholders,
builds the children, then evaluates the shape. Every child begins with at
least one spatial split on any continuing branch. Induction over the
polynomial depth bounds the total number of nonempty tasks by
\[
                   2^{O(\eta m)+o_{\eta,b}(m)}\,O_{\eta,b}(1)
                           (1+\text{original time length}).
\]
Here and below the coefficient of \(\eta m\) is absolute. For bookkeeping one
can retain the time groups of the original schedule even when they have no
tests on a child. Empty intervals need only identity checks. This bound on
the \emph{number of tasks} is separate from the fixed polynomial work in
\(N\) at each. We never pay a fresh \(N\)-power for every nested time dynamic
program. All fixed-parameter powers from the hard tests and addresses apply
to \(m\) only.

At a node the remaining work is bounded by \eqref{sch:eq:2}, the
rate-\(\eta\) case costs, \(2^{O(\rho m\log(2/\rho))}\) for short interfaces,
and the trigger costs \(2^{O_\eta(m\log(b+2)/D)+o_{\eta,b}(m)}\). Choose
\(b\) sufficiently large at the chosen \(\eta\). Every such calculation has
arbitrarily small rate with a common absolute polynomial power of \(N\).
Signed intermediate arithmetic in contraction is local. Finished transfers
are integral. A trajectory in a task uses each site activity at most once,
with at most \((N+1)^m\) choices, and the dynamic program adds actual
transfer values. Thus input weights and completed entries have polynomial bit
size. The free-index argument of Lemma~\ref{hw:lem:open} applies to the local
products and signed sums. Interleave the effective algorithms at rates
tending to zero as in Proposition~\ref{g:three}. This gives one deterministic
\(2^{o(m)}\operatorname{poly}(N)\) algorithm.
\end{proof}
\section{Counting deletion sets of a prescribed size}\label{count:section}
When we replace a solution by an equally good one we may lose
the first solution entirely. This is harmless for optimization.
A counting algorithm has to recover its contribution. For the
two classes in the next theorem this is already a substantial
requirement when the minimum solution has size one.

For a hereditary class $\mathcal C$ define
\[
    a_k^{\mathcal C}(G)=
        |\{X\subseteq V(G):|X|=k,\ G-X\in\mathcal C\}|.
\]
Write $b_k^{\mathcal C}(G)$ for the same count restricted to
inclusion-minimal sets. Thus each set contributes once, independently
of the number of possible colorings or transitive orientations.
Counting the minimum sets requires only the first nonzero coefficient.

\begin{theorem}[A permanent from prescribed-size counts]\label{count:per}
Let $\mathcal C$ be the class of bipartite graphs or the class of
comparability graphs. A deterministic $2^{o(k)}N^{O(1)}$ algorithm
for either $a_k^{\mathcal C}$ or $b_k^{\mathcal C}$ would give
a deterministic $2^{o(n)}$ algorithm for the exact permanent of
an arbitrary binary $n\times n$ matrix. This holds even for connected
triangle-free graphs obtained by adding one edge $st$ inside a part
of a bipartite graph, where the only minimum deletions are $\{s\}$
and $\{t\}$. The corresponding implication for cocomparability follows
by complementing the inputs.
\end{theorem}

This is a transfer between algorithms. It makes no assumption about
the complexity of Permanent. In particular it does not give such an
implication for counting minimum deletions. Nor does the equivalence
of the first two targets on our instances extend to permutation
graphs.

\begin{proof}
A triangle-free graph is transitively orientable if and only if
it is bipartite. A directed path of two edges in a transitive
orientation would require a triangle. Hence every nonisolated
vertex is a source or a sink. Conversely, orienting all edges
across a bipartition gives a transitive orientation. The equivalence
holds on all induced subgraphs, so it also respects minimality.

\paragraph{A choice from every list.}
Let $\mathcal L_1,\ldots,\mathcal L_p$, $p\ge2$, be nonempty
lists of subsets of $[m]$, with repetitions permitted. Let $W$
count choices of one occurrence from every list such that the
chosen sets cover $[m]$. If an element never occurs return zero.
Define
\[
      h_i=\lceil\log_2|\mathcal L_i|\rceil,\qquad
      c=m+p,\qquad D=\sum_{i=1}^p(h_i+2),\qquad K=c+D.
\]
We recover $W$ from polynomially many calls at the single
cardinality $K$. The logarithmic cost of an entire list is essential.

Start with vertices $s,t$ and a set $U$ of $c$ control vertices,
one per element and one per list. Join every control to $t$.
For list $i$ take a full binary tree of height $h_i$. Put the
occurrences at distinct leaves and call the unused leaves padding.
Join $s$ to the root by a private path of one or two edges so that
the route to every leaf has even length at least two. Every leaf
is adjacent to its list control. A real leaf is also adjacent to
the controls of the elements in the corresponding set. Add
two private paths of length two from each real leaf to $t$,
and three from each padding leaf. All internal vertices of these
paths are new.

This graph is bipartite, with $s,t$ and the leaves on the same
side. Add the edge $st$. It creates no triangle, since the
terminals have no common neighbor. A deletion set avoiding $s,t$
is an odd cycle transversal precisely when it separates them in
the graph before adding $st$. Every surviving path between them
in that graph has even length. The two singleton deletions at
the terminals work, and two different trees give internally
disjoint terminal paths using their private returns. Thus no
other singleton suffices. These properties also hold in both
modified constructions below.

Call a leaf reached if its entire route from $s$ in the tree
and stem survives. For a separator, every reached leaf must
lose all its private returns and adjacent controls. This is
also sufficient. The first exit of an $s,t$-path from its
initial tree must use one of those returns or controls.

\paragraph{The cost of a choice.}
Suppose every list has a reached leaf and every control is
adjacent to some reached leaf. All controls must be deleted.
Consider a tree with $\ell\ge1$ reached leaves. Fix one of them.
Among the $h_i$ disjoint sibling subtrees along its route,
at most $\ell-1$ contain another reached leaf. Each other subtree
needs a deletion. At least $2\ell$ private return vertices must
also be deleted. Thus the cost outside the controls in this tree
is at least
\begin{equation}\label{count:cost}
            h_i-(\ell-1)+2\ell=h_i+1+\ell .
\end{equation}
A reached padding leaf adds at least one to this bound. At total
cost $D$ outside $U$ there is exactly one reached real leaf per
tree. Each sibling subtree must lose its own root. A single
deletion strictly below that root would leave a reached leaf in
the other branch. The two return vertices of the chosen leaf
are forced. Conversely each covering choice gives exactly these
deletions. We now enforce the condition on the controls without
specifying any membership bits to the counting oracle.

\paragraph{All sets of size $K$.}
In the original bipartite network put
\[
     P(y,z)=\sum_{X\text{ separates }s,t}
                         y^{|U\setminus X|}z^{|X\setminus U|},
\]
where the terminals cannot be deleted. For fixed choices off $U$,
a surviving private return from a reached leaf makes the contribution
zero. Otherwise every control incident with a reached leaf is
forced, and every other control gives the factor $1+y$. Setting
$y=-1$ cancels the latter choices. Thus~\eqref{count:cost} implies
that $P(-1,z)$ has no terms below degree $D$ and that its coefficient
of $z^D$ is $W$.

For an even positive integer $a$, join $s$ to each control by a
new private path with $a$ internal vertices. This preserves the
bipartition. Write $Q_a(z)$ for the ordinary separator polynomial
of the enlarged network, charging $z$ per deletion. Each deleted
control gives $z(1+z)^a$, and each retained control requires at
least one deletion from its new path, giving $(1+z)^a-1$. Hence
\[
   Q_a(z)=z^c(1+z)^{ac}
       P\!\left(\frac{1-(1+z)^{-a}}{z},z\right).
\]
For fixed $K$, $[z^K]Q_a$ is a polynomial in $a$ of degree at most
$K$. Expand the factors for any fixed original choice and use that
$\binom aj$ has degree $j$. This expansion is valid as a formal
series also at $a=-1$. Interpolate at $2,4,\ldots,2(K+1)$ and
evaluate at $-1$. We obtain
\[
   [z^K]Q_{-1}=[z^D](1+z)^{-c}P(-1,z)=[z^D]P(-1,z)=W.
\]
Only the positive even arguments use graphs. If the modified graph
has $v$ vertices, the oracle after addition of $st$ also counts
sets meeting the terminals. Subtract
$\binom{v-1}{K-1}+\binom{v-2}{K-1}$ to remove them without double
counting. The graph orders and the bit cost of interpolation are
polynomial in the explicit list input.

\paragraph{Inclusion-minimal sets of size $K$.}
Start again with the original network and no extra paths to
controls. For an odd positive integer $a$, replace the incoming
edge of each tree or stem vertex by a path of $a$ edges, counting
that original vertex as its last position. Replace each private
return by a path with $a$ internal vertices. This preserves parity.
Every original nonterminal outside $U$ now corresponds to a
disjoint block of $a$ positions. Mark its original vertex if
one or more positions are deleted. Retain the actual decisions
on the controls.

Separation depends only on this projection, by the first-exit
description. In an inclusion-minimal set there is at most one
deletion per block. The projection is inclusion-minimal, and
every choice of one representative for each selected block of
a minimal projection is minimal. Since $K>1$, no minimal repair
of this size contains a terminal. If $A_j$ counts minimal size-$K$
separators of the original network using $j$ controls, the answer
on the stretched graph divided by $a^{K-c}$ is
$\sum_{j=0}^c A_j a^{c-j}$. Interpolate at $1,3,\ldots,2c+1$
and take the constant coefficient $A_c$.

If all controls are deleted in a minimal separator, each control
must be incident to a reached leaf. Otherwise its restoration does
not open a path. Thus~\eqref{count:cost} applies. Conversely the
separator of a covering choice is minimal. Restoring a control
or a deleted private return opens a path through a chosen leaf.
Restoring a sibling root opens a path through an untouched leaf
of that subtree. It follows that $A_c=W$.

\paragraph{Keeping the size parameter small.}
Partition the rows of a binary $n\times n$ matrix $M$ into $p$
groups $J_i$ of nearly equal sizes. For each group and every column
set $S$ of size $|J_i|$, form the table
$w_i(S)=\operatorname{per}(M[J_i,S])$ by the subset recurrence.
Summing $\prod_i w_i(S_i)$ over covering choices gives exactly
$\operatorname{per}(M)$, since the chosen sizes sum to $n$ and
a cover must be disjoint. The table entries have $O(n\log(n+2))$
bits. Instead of creating one occurrence per bijection, expand
each weight in binary. For a tuple of bit positions, take in each
group just the sets having that bit set and multiply the resulting
unweighted answer by two to the sum of the positions. Sum over the
$n^{O(p)}$ tuples. Empty lists contribute zero.

For fixed $p\ge2$ and sufficiently large $n$, a list has size at
most $\binom n{\lceil n/p\rceil}$. Table construction, graph sizes
and interpolation have cost at most
$2^{O(n\log(p+1)/p)}n^{O(p)}$, using $2^{O(n/p)}$ operations per
small permanent. The budget is $K=O(n\log(p+1)+p)$.
For an oracle taking time $2^{o(K)}N^d$, the limiting rate in
$n$ is at most $O((d+1)\log(p+1)/p)$ for every fixed $p$.
This tends to zero. Interleaving the runs for
$2\le p\le\lfloor\log_2(n+2)\rfloor$, with direct computation at
small orders, gives one uniform subexponential algorithm.
\end{proof}
\clearpage
\unit{countall}{Counting deletions of a prescribed size}
\section{Counting a set once}\label{ca:setup}

Theorem~\ref{count:per} leaves open what one can do
at a larger dependence on the size of the set. Even
for odd cycles the following difficulty arises. A
coloring of a few distinguished vertices may be
extended in many ways, and several such colorings
can work for the same deletion set. We will count
the set itself, with one factor per physical vertex.

\begin{theorem}[Odd cycle transversals by size]\label{ca:oct}
For an undirected graph with signed integer activities
$w_v$ on its deletable vertices, write
\[
     A_j=\sum_{\substack{|X|=j\\G-X\ {\rm bipartite}}}
                       \prod_{v\in X}w_v
\]
with the sum over eligible sets. All coefficients
through $j=k$ can be computed in $2^{O(k^3)}N^{O(1)}$
time. For the sum restricted to inclusion-minimal
odd cycle transversals the time is $2^{O(k^4)}N^{O(1)}$.
Both algorithms are deterministic.
\end{theorem}

The same calculation applies when a surviving vertex
has one private bit. In addition there are $h$ global
signal bits. A reading at $v$ is its private bit,
a signal, or a constant, possibly complemented. A test
specifies two sites, a reading at each and a required
XOR. It applies if both sites survive. The sites can
coincide. Equations on the permanent signals are also
permitted. A mask is accepted if the surviving tests
admit an assignment. Additional protected sites can
carry private bits. Write $D_0$ for the graph of
comparisons between private bits at different sites,
including all other sites as isolates.

For example, a test with readings $x_u\oplus1$
and a signal $h_i$, requiring XOR zero at $u,v$,
is the implication
\[
             u,v\notin X\quad\Longrightarrow\quad x_u=1\oplus h_i.
\]
The second endpoint matters even though its private
bit is absent. Buying $v$ switches this requirement
off. This is why the comparison graph by itself
does not describe the counting problem.

\begin{theorem}[Comparisons with two surviving ends]\label{ca:guarded}
For $k\ge1$ the ordinary weighted counts of accepted
masks through budget $k$ take deterministic time
\[
                   2^{O(k^3+kh)}N^{O(1)} .
\]
The inclusion-minimal counts take
$2^{O(k^4+k^2h)}N^{O(1)}$ time.
\end{theorem}

At $k=0$ there is just the empty mask. Propagate
the XOR equations on all private and signal bits
together, using one extra vertex for constants. Theorem~\ref{ca:oct} is the case
$h=0$ with one inequality of private bits per edge.
The proof of Theorem~\ref{ca:guarded} has three parts.
First compile the choices into a disjunction of cut
tests on the \emph{same} underlying graph. Then find
one torso in which all these tests can be run. Finally
bound the records \emph{reached} at a bag of that torso.
Bounding the number of arbitrary partitions of a bag
would be much too expensive.

\subsection{A separator list preserving reachable vertices}

We use the standard important separator bound
(see also~\cite{cuts:subsets}). The following form
is enough. For distinct protected terminals $s,t$,
in $4^c N^{O(1)}$ time we can list at most $4^c$
separators of size at most $c$ so that for any such
separator some listed one costs no more and preserves
every site reachable from $s$ after the given deletion.
All other vertices may be cut.

Here are the details. Let $\lambda$ be the minimum
price. Stop if $\lambda>c$ or if the empty set works.
Otherwise take a minimum cut $F$ with largest reachable
region $R$ as in Lemma~\ref{bl:reach}. A separator
of price $p\le c$ can be replaced at cost at most
$p$ by one whose reachable region includes both its
old region and $R$. Unite its canonical source shore
in the split network with that of $F$. The intersection
costs at least $\lambda$, and the union retains the
old reachable paths. The finite-capacity edges leaving
it give the required separator.

Take $y\in F$. Either buy $y$ and recurse with budget
$c-1$, or contract the connected set $R\cup\{y\}$
to the source and keep budget $c$. This set is connected
because $F$ is minimal. In the second case a pushed
separator avoiding $y$ retains all these vertices
and makes them reachable. A resulting cut lifts with
its reachability guarantee. The minimum price in the
first branch drops by at most one. In the second it
increases, since a same-price cut would contradict
the choice of $R$. Thus $2c-\lambda$ drops by at
least one per viable step. This proves the bound.

\subsection{Removing conditional requirements before counting}

Fix the signals. Find any feasible deletion $Z$ of
size at most $k$, or discard this signal assignment.
For example use Theorem~\ref{t:root}. Introduce two
state indicators per site. Forbid simultaneous states
by a hard clause and require at least one by one
soft clause, hard at a protected site. For every
incompatible pair of states add the corresponding
hard prohibition. Thus an unsatisfied soft clause
is exactly a purchase. Only a single reference solution
is required for this step.

Guess the statuses of $Z$ and the bits at the surviving
sites of $Z$, checking internal tests. In the body
$D=D_0-Z$ measure the private bits as flips from a
reference assignment after deleting $Z$. Every real
edge of $D$ requires equal flips on survival. Tests
with one end in the held part of $Z$ can impose a
fixed flip on the other site, with both flips demanded
to force its deletion. Among body sites two fixed
readings already agree with their required XOR. For
a private reading at $u$ compared with a fixed reading
at $v$ the only remaining condition is
\[
       \text{if both $u$ and $v$ survive, the flip at $u$ is zero}.
\]
This follows because the reference satisfied their
comparison. A loop is handled by a fixed requirement
or is vacuous. Denote the sets of fixed one and zero
demands by $P$ and $Q$, respectively. Call $v$ the
second site of the conditional pair $(u,v)$.

For body purchases $Y$ take $R$ to be the set reachable
from $P-Y$ in $D-Y$. Assigning flip one exactly to $R$
gives the least assignment satisfying the one demands
and component equalities. Hence the exact remaining test is
\begin{equation}\label{ca:least}
   R\cap Q=\varnothing,\qquad
   u\in R\ \Longrightarrow\ v\in Y\quad\text{for each pair }(u,v).
\end{equation}

\begin{lemma}\label{ca:second}
In $2^{O(k)}N^{O(1)}$ time one can offer $2^{O(k)}$
sets $A$ of at most $k$ second sites each. For every
$|Y|\le k$, condition~\eqref{ca:least} holds precisely
when some offer satisfies
\[
 A\subseteq Y,\qquad
 Y\text{ separates }P\text{ from }
 Q_A=Q\cup\{u:(u,v)\text{ is a pair with }v\notin A\}
 \text{ in }D .
\]
Demand vertices may be bought. A surviving vertex
in both demand sets violates separation.
\end{lemma}
\begin{proof}
Join a source to $P$ and a sink to $Q$. For each
second site $v$ create one fresh site $z_v$ adjacent
to the sink and to each $u$ naming $v$. Keep the
original $v$ as well. Make the separator list through
price $2k$ in this graph. For each listed separator
offer every subset of at most $k$ names whose fresh
sites occur in it.

Given a passing $Y$, let $A_0$ consist of the second
sites of the conditional pairs from $R$. Then
$A_0\subseteq Y$. Removing $Y$ and the fresh sites
of $A_0$ separates. No first fresh site can be reached
from $R$. A listed cut retaining reach of all of $R$
must cut each $z_v$ for $v\in A_0$, since it sees
the sink. Thus $A_0$ is offered and works for the
original mask. Conversely, any passing offer puts
the second site of each reached pair in $A$, hence
in $Y$. In particular we have used a separator to
list names without changing the mask we count.
\end{proof}

We obtain $q\le 2^{O(k+h)}$ terms. A term tests some
prescribed statuses and one separation in $D_0-Z_i$
for its own omitted set $Z_i$. Skip any term prescribing
an illegal status. Different terms can accept the same
mask. The remainder of the proof works with any
disjunction of such terms on one graph.
\section{One torso for all masks}\label{ca:cover}

The torso of $D$ on $C$ retains $D[C]$ and completes
the neighborhood of every component of $D-C$ to a
clique. Equivalently, eliminate the sites outside $C$
in any order, joining the remaining neighbors of a
site when it is removed. The edges obtained correspond
to paths with interior outside $C$. We bound the
maximum bag size, counting a site together with all
its remaining neighbors at elimination.

\begin{lemma}[A common order]\label{ca:union}
Given covers $C_1,C_2$ in one graph, with torso orders
of bag sizes at most $w_1,w_2$, their union has a
torso order of bag size at most $w_1+w_2$.
\end{lemma}
\begin{proof}
Eliminate $C_2-C_1$ in the second order restricted
to these sites. Later neighbors among them are a
subset of the ones in the second elimination, since
sites of $C_1$ cannot be internal on a fill path.
Later neighbors in $C_1$ belong to the boundary of
one original component off $C_1$, a clique of size
at most $w_1$. After these eliminations the first
torso remains. Use its given order.
\end{proof}

\begin{lemma}[Covering minimal separators]\label{ca:all}
For any two vertex sets in a graph we can in
$2^{O(k^2)}N^{O(1)}$ time cover all vertices of all
inclusion-minimal separators of size at most $k$ and
give an order of the torso on the cover with bag
size at most $2^{O(k^2)}$. The sets can meet and
their members can be bought.
\end{lemma}

\begin{proof}
We spell out the parameter dependence of treewidth
reduction due to Marx, O'Sullivan and Razgon
\cite[Lemma~2.11]{octside:1}. Attach a fresh protected
source and sink to the two sets. Use an absolute cap
$k$ and excess cap $e$ over the local minimum $p$.
Initially $e=k-p$. We can stop with the empty cover
when $p=0$ or $p>k$. In a recursive call reduce $e$
to $\min(e,k-p)$.

Take the exact union $C_0$ of the minimum separators
by testing a drop of the minimum after deleting each
site. Its torso with the two terminals has bag size
at most $2p+2$. Indeed use the position intervals
of Section~\ref{sch:1} after eliminating all other
sites. There are $p$ disjoint tracks. Every remaining
position is purchasable in some minimum, so the
boundary times strictly increase along each track.
Torso neighbors other than terminals have intersecting
closed intervals. At most two intervals per track
cover any one point. Sorting by right ends therefore
gives the desired order, keeping the two terminals
to the end. In particular each component off $C_0$
and the terminals has at most $2p+2$ boundary sites.

If $e>0$, for each such component $R$ try every
assignment to its boundary of the statuses deleted,
reachable and other, respecting the terminals.
Inside $R$ use the neighbors of reachable sites
as the first demand set and the neighbors of other
surviving sites as the second. Recurse with excess
cap $e-1$ and the same absolute cap, using fresh
terminals locally.

To prove coverage let $X$ be a minimal separator of
size at most $p+e$ meeting $R$. Take the actual
boundary statuses after buying $X$. Then $X\cap R$
is a nonempty minimal local separator. Restoring
any one member gives a source-to-sink path in the
original graph. Its segment in $R$ containing the
restored site has a predecessor reachable without
the restoration and a successor connected to the
sink without the restoration. They have the two
specified boundary statuses. Replacing the local
part of $X$ by a local minimum still separates,
since the two old exterior sides cannot be joined
through $R$. This replacement still meets $R$ by
local minimality, so by definition of $C_0$ it
costs at least $p+1$. Thus the local excess was
at most $e-1$.

Unite the local covers for each $R$ by
Lemma~\ref{ca:union}, dropping the fresh terminals.
Deleting these terminals from a torso order is safe
because they were kept in the torso. Prepend the
order inside $R$ to the order on $C_0$ and the
original terminals. The only additional neighbors
in that elimination belong to the boundary of $R$,
already a clique. Different components require no
joint eliminations. There are at most $3^{2k+2}$
status choices at one component and recursion depth
at most $k$. Bag sizes add over the choices and
take a maximum over components, giving the claimed
bound. For the time bound the components at each
call have disjoint vertex sets and all flow and order
calculations have absolute polynomial costs. The total
order over calls at a level increases by at most a
factor $O(3^{2k+2})$. This proves the time bound too.
Finally omit the two original terminals from the torso.
\end{proof}

\paragraph{Compiling on one graph.}
In each term apply Lemma~\ref{ca:all} to its separation
in $D_0-Z_i$. Discard the term if its minimum exceeds
$k$. The cover can allow even protected sites to be
cut at this stage, since inclusion-minimality of a
particular separator tests only its subsets. Add $Z_i$
to its cover as the last sites of the order. In $D_0$
the old torso does not acquire internal routes through
$Z_i$, since these sites are now retained. Include
every site with an explicit status requirement as well,
using Lemma~\ref{ca:union} for the addition. Take the
union $C$ of the resulting covers in $D_0$ by the
same lemma.

Write $B$ for the union of all omitted sets and
all sites tested explicitly, and $b=|B|$. Thus
$B\subseteq C$. The common torso has an order
with bag size
\[
                  w\le q\bigl(2^{O(k^2)}+2b\bigr)+1 .
\]
Any mask $X$ of size at most $k$ gives the same
truth value in each term as $X\cap C$. Indeed a
successful separation has a minimal subseparator
covered for this term. The reverse implication is
by monotonicity of separation, and explicit statuses
are unchanged.

Work now on this one torso. For a term leave out
$Z_i$, even if some of those sites are prescribed
held. Their effect has already been put into the
demands. Retain demands on the other torso sites.
For every component off $C$ move its demands to
all its neighbors in $C-Z_i$. If it has both kinds,
the term fails permanently on masks in $C$. The
test is exact by expanding the torso edges and the
initial and final paths to demands. All terms now
differ only by omitted sites, demands and status
tests on the common graph.

\section{How many records can a small deletion create?}\label{ca:states}

\begin{lemma}[Reachability records after a small purchase]\label{ca:reached}
Fix a graph and $s$ specified vertex sets. Over all
deletions of at most $k\ge1$ sites, record for each
pair of sets whether some surviving member of one
reaches some surviving member of the other. Paths
of length zero count. At most
$2^{O(k(k+\log(s+2)))}$ distinct answer tables occur.
\end{lemma}

\begin{proof}
First fix $t$ labeled terminals. We bound the number
of records of the lost terminals and the connectivity
partition on survivors by $(2+t+k)^{O(k)}$.
In each component with terminals take a canonical
spanning tree, prune leaves without terminals and
suppress degree-two nonterminals. In total there
are at most $2t$ terminals and branching vertices.
If a deletion contains one of these vertices record
the first such position, delete it, and repeat with
fresh trees. This costs at most $k$ choices from
lists of length at most $2t$ and takes care even of
a deleted articulation of unbounded degree.

When no such position is lost, record the at most
$k$ compressed tree edges whose paths are interrupted.
Unbroken edges force connectivity. A tree losing
$j>0$ edges gives $j+1\le2j$ parts, so there are
at most $2k$ parts in the affected trees altogether.
Record their actual coarsening into connected classes,
ignoring parts with no terminals. Unaffected trees
need no further information and distinct current
components cannot join. This proves the bound.

For two specified sets $U,V$ choose an inclusion-minimal
$V'\subseteq V$ sufficient for reachability from $U$
under all the deletions. For each $v\in V'$ some
deletion reaches precisely $v$ among the members
of $V'$, by minimality. Attach a source to $U$ and
give each $u\in V'$ a private site $z_u$ between $u$
and a new sink. Adding $z_v$ to its witnessing deletion
separates the terminals. A separator preserving that
reach must still take $z_v$. The separator list at
price $k+1$ therefore implies
\[
                 |V'|\le (k+1)4^{k+1}=b_1 .
\]
For each $v\in V'$ repeat with source set $\{v\}$
and target $U$. Thus $b_1+b_1^2$ labeled terminals
suffice per pair. These sets only witness a cardinality
bound. We need not find them. Apply the terminal
record estimate to their union over all pairs.
\end{proof}

\paragraph{Counting on the torso.}
Use a rooted tree decomposition of bag size at most
$w$ from the order, with an empty root and operations
introducing a site or edge, forgetting a site and
joining two subtrees at a common bag. Such a decomposition
is obtained by taking each site with its later neighbors
as a bag, attaching it to the earliest such neighbor's
bag if one exists, and subdividing transitions into
single changes. Use a binary tree of identical bags
where children meet. Assign each edge once at a bag
containing its ends.

For an actual partial mask keep its statuses on the
bag. For each term store any failed status requirement
and whether a connection of opposite demands has
occurred. On the surviving bag sites used by this term
keep the connectivity partition in the processed graph,
with two bits per part for meeting the two demand sets.
Introducing an edge joins parts and unions the bits.
At a join match the bag statuses, take transitive
closure of the two equivalences and unite the demand
flags. A part with both flags causes permanent failure.
At forgetting a site restrict the partition, keeping
the flags on the remaining part. A part lost altogether
cannot gain a future connection. These rules determine
one record per partial mask. At the root a mask passes
if any term passes, independently of how many do.

At an introduction try each legal status, evaluating
the associated status tests. The two children of a
join must agree on shared sites. Multiply by $zw_v$
for each purchased site $v$ when forgotten, and by
one otherwise. Multiply polynomials at joins and
add contributions reaching the same state. Retain
degrees through $k$, discarding also partial masks
whose forgotten purchases together with the bought
bag sites exceed $k$. The unique highest occurrence
of each site makes the charge unique. More explicitly,
if $F_{i,r}(z)$ is the polynomial for record $r$
at child $i$, the join contribution to record $u$ is
\[
          \sum_{\substack{r,s\text{ agree on the bag}\\
                          \operatorname{join}(r,s)=u}}
                          F_{1,r}(z)F_{2,s}(z)\pmod{z^{k+1}} .
\]
There is no division by a bag weight. The weight
of each bought bag vertex is still pending.

\paragraph{The joint record bound.}
At a fixed step write $J$ for the processed graph
before omitting or buying any sites. Describe the
purchases in the bag and on processed sites of $B$
by up to $k$ positions. In $J-B$ apply
Lemma~\ref{ca:reached} to the following sets.
\begin{itemize}
\item A singleton for each ordinary bag site outside $B$.
\item The neighborhood in $J-B$ of each processed
member of $B$.
\item Both processed demand sets of each term restricted
to $J-B$.
\end{itemize}
There are $O(w+b+q)$ sets. To reconstruct one term
put back the surviving processed sites of $B-Z_i$.
Keep these and the surviving ordinary bag vertices
as displayed sites. Connect two displayed sites when
their corresponding sets reach one another in $J-B$
after the ordinary purchases. Add the direct processed
edges between restored members of $B$. Take components.
Demand flags follow from the same set queries and the
known demands at restored sites. A conflict entirely
off $B$ is detected by the two demand sets themselves.
Every other conflict goes through a displayed site.
The purchased positions in $B$ determine all explicit
status failures.

Thus the number of ordinary records at any step is at most
\begin{equation}\label{ca:scale}
              2^{O(k(k+\log(w+b+q+2)))}.
\end{equation}
The logarithm of the number of terms is essential here.
A separate count of partitions per term followed by
multiplication of the bounds would lose this estimate.
Keep a dictionary of reached records only. Squaring
the bound at joins changes just the constant in the
exponent.

\paragraph{Restoring one purchase.}
For inclusion-minimal counts also keep the set of
records obtained by restoring exactly one purchase
in the processed graph. Mark the restored site if in
the bag and use a single symbol for a forgotten
restoration. On introducing a purchased vertex add
the alternative keeping it and extend all older
alternatives at its purchased status. Apply every edge
test to each record with its own statuses. At a join
a restored bag site must be the same on both sides.
A forgotten restoration in either child combines with
the ordinary record of the other. On forgetting a
marked site change its marker to the forgotten symbol.
Thus these are deterministic sets of alternatives,
with no multiplicity assigned to restoration witnesses.
There are at most $k$ alternatives for an actual mask.
At the root require ordinary acceptance and no accepted
restoration. Since buying more sites only removes
constraints, this tests inclusion-minimality.

For ordinary counts multiply at the end by
\[
            \prod_{v\notin C,\ v\ {\rm eligible}}(1+w_vz)
                        \pmod {z^{k+1}}.
\]
For minimal counts no purchase off $C$ contributes,
since it can always be restored. In the comparison
system $q\le2^{O(k+h)}$, $b=O(kq)$ and
$\log(w+2)=O(k^2+h)$. The exponent
in~\eqref{ca:scale} is $O(k^3+kh)$ and including
the marked alternatives costs at most a further
factor $O(k)$ in the exponent. Coefficient lengths
are polynomial in the input by the bound
$\prod_v(1+|w_v|)$ on absolute sums. This proves
Theorems~\ref{ca:guarded} and~\ref{ca:oct}.
\section{When a comparison describes every repair}\label{ca:comparability}

A list preserving some optimum gives no guarantee about
how many repairs it misses. We describe a class on
which the preceding counting algorithm can be used
directly for comparability, then give the exact condition
for a more general transfer.

\begin{theorem}[A supplied triangle transversal]\label{ca:triangle}
Given a set of $d$ vertices meeting every triangle,
the ordinary and inclusion-minimal counts of deletions
to a comparability graph through size $k\ge1$ take,
respectively,
\[
         2^{O(k^3+kd^2)}N^{O(1)}
    \quad\text{and}\quad
         2^{O(k^4+k^2d^2)}N^{O(1)}
\]
deterministic time. Eligibility and signed integer
activities are allowed. For cocomparability use a
triangle transversal of the complement.
\end{theorem}

\begin{proof}
Write $D$ for the transversal and $U$ for its complement
in the vertex set. We use Ghouila-Houri's characterization
of comparability, recalled in~\cite{ca:orient}.
It suffices to have an orientation without a directed
induced path on three vertices. We only use existence.
In such an orientation at the center of every induced
three-vertex path the two directions agree when read
outward from that center.

In $G[U]$ all surviving edges at a site therefore point
the same way relative to it, since its neighbors in
$U$ are independent. Use a single private bit per
site recording this direction, immaterial at an
isolate. Edges inside $U$ require opposite bits.

Fix an order of the exterior neighbors of each core
vertex $x\in D$. Mark the first $k+1$, or all when
there are fewer. Enumerate the statuses on $D$ and
the at most $d(k+1)$ marked names, retaining these
requirements as tests. For each held $x$ having a
surviving neighbor in $U$, its first such neighbor
$y$ is now known. Every surviving spoke $xv$ to
$v\in U$ nonadjacent to $y$ has the direction of
$xy$ at $x$. The remaining possibilities, the neighbors
of $y$ in $U$, form an independent set and their spokes
at $x$ also have one common direction. This takes
at most two signals per core vertex. Use a further
signal for each held core edge.

The turn conditions are exactly comparisons with two
surviving ends. At a core center and two exterior ends
compare the two spoke signals, guarded by the ends.
At an exterior center with two core ends compare the
spoke signals there. With exterior center $u$, exterior
end $v$ and one core end, compare the private bit of
$u$ with the spoke reading at $u$ supplied as a signal
at $v$. This last placement imposes both survival
conditions. With two core vertices and one exterior
end at a core center the comparison is guarded by
that exterior site alone. Core tests use just signals.
Include the appropriate complement when a direction
is read from its other end. All turns inside $U$
are already correct. This describes every orientation
needed for the existence test and enforces every
required turn.

The graph of private comparisons is always $G[U]$,
with $D$ represented by isolated sites. All choices
can therefore be combined into the one disjunction
of Section~\ref{ca:cover}. Explicit requirements on
core and marked names are added to the tests and
to the cover. They need not be satisfied by the
reference used to take flips. The number of terms
has logarithm $O(k+d^2+d(k+1))$ including the signal
choices. Using $kd\le(k^2+d^2)/2$ gives the stated
bounds. A restoration can change the first surviving
neighbor, which is why the disjunction is evaluated
anew in each restoration record.
\end{proof}

For $d=0$ the claim also follows immediately because
a triangle-free graph is comparable precisely when
bipartite. A maximal packing of vertex-disjoint triangles
gives a transversal of size at most three times the
minimum by taking all their vertices.

\subsection{An explicit condition for unrestricted inputs}

We give the transfer as a separate implication. It
is useful to specify \emph{which} property of a structural
decomposition is needed, since a search algorithm for
unrestricted comparability, even one recovering an
optimum, does not supply it.

Consider a representation with the following properties,
constructed in $2^{O(k)}N^{O(1)}$ time at budget $k$.
\begin{enumerate}
\item There are $2^{O(k)}$ cases. A physical mask
of size at most $k$ is accepted in at most one case,
and their union is the desired family of repairs.
Each case fixes some purchases and retentions, leaving
the remaining choices on the original sites. In a
branch that chooses a purchase from an ordered list,
uniqueness can be enforced by fixing all earlier
members retained, provided the argument covers the
very same mask with those retentions.
\item Within one case there are ordered lists of
observations with at most $O(k)$ positions altogether.
A report partitions each list into intervals and
offers an upper bound on which positions may be
connected. The actual partitions for a surviving
mask are interval partitions. Given a list of
acceptable reports, the mask passes the case precisely
when it satisfies the positive requirements and its
actual partitions refine some acceptable report.
The positive requirements are independent of which
upper bound is offered.
\item For \emph{every} report, including refinements,
the positive requirements together with refinement
of that report have an exact comparison system as
above, with $O(k)$ signals, on the same physical
mask. Different reports may use different comparison
graphs. Uniformly construct the systems within the
same time bound.
\end{enumerate}

Here is one way to check the last property in an
application. In an ordered region suppose the observed
sites are protected and each component is an interval
of the restricted order. For a proposed report give
each terminal its proposed group and every other
site the menu of groups of its nearest observations
on the two sides, ignoring missing sides and repetitions.
Use a common dummy group in a region without observations.
Require the same group across each surviving edge.
A component with observations in one report group
can take this group, since at every site a nearest
observation towards one of its own has that group.
A component without observations lies in one gap
and has a common menu. Conversely equality on edges
forces refinement. If at most one free bit per
physical site suffices across all its readings,
including positive signed readings, this construction
is a comparison system. In detail, two injective
menus of size two have zero, one or two common
answers. The test is respectively a prohibition,
two gated pins or an XOR. A singleton or prescribed
reading reduces these choices further. For this
argument the free coordinate and its offsets must
work on the fixed surviving mask. Moving to a
different solution of the same price would lose
the multiplicity.

\begin{proposition}[Counting transfer]\label{ca:transfer}
If arbitrary instances of Comparability Vertex Deletion
admit the preceding representation, their ordinary
counts through size $k$ take deterministic
$2^{O(k^3)}N^{O(1)}$ time. The same implication
holds for cocomparability.
\end{proposition}
\begin{proof}
Within one case, intersection of two report tests
is the test for the common refinement, obtained by
taking the union of all their interval boundaries.
There are at most $2^{O(k)}$ reports. Maintain a
signed sum of report tests for the union processed
so far. To add a test keep the old sum, add the new
test, then subtract the old sum with each report
replaced by its common refinement with the new one.
This is inclusion-exclusion on indicators of physical
masks. Use the old coefficients throughout one update
and combine equal reports. The coefficients have at
most $2^{O(k)}$ bits even before cancellation. For
each nonzero final coefficient apply
Theorem~\ref{ca:guarded}, multiply by the activity
monomial of fixed purchases and add over disjoint
cases. Complementation preserves physical sets.
\end{proof}

Proposition~\ref{ca:transfer} makes no assertion
that the representation exists on every graph.
In particular it uses stronger information than a
prescribed-domain verifier. Nor does summing minimal
counts in those cases test minimality, since restoring
one vertex can change the case. The unconditional
Theorem~\ref{ca:triangle} avoids both issues by a
single graph of private comparisons.
\section{Counting purchases that admit an elimination order}
\label{ch:order}

A certificate for a purchase can have many orders. Even
counting ordered partitions instead would give the wrong
multiplicities. We will use ordered partitions only to
identify a small part of a Boolean function that can
contribute to its count.

Let $E$ be the eligible names. Give $v\in E$ a positive
integer price $p_v$ and a signed integer activity $a_v$.
Write $p(X)=\sum_{v\in X}p_v$ and
$a(X)=\prod_{v\in X}a_v$. The input contains bounded
positive hits and $q$ order symbols. Each further record
has a bounded guard $J\subseteq E$, a bounded tuple $T$
of distinct symbols and a specified $i\in T$. It forbids
$i$ first in $T$ if $X$ misses $J$. A symbol that is
irrelevant on a purchase may be left in the order. Orders
on disjoint alphabets may be interleaved freely. Denote
by $F(X)$ the zero-one answer to the question whether all
hits hold and \emph{some} order satisfies the records.

\begin{theorem}[Counting without order multiplicities]\label{ch:count}
The polynomial
\[
                      \sum_{X\subseteq E} F(X)a(X) z^{p(X)}
                                    \pmod {z^{k+1}}
\]
can be computed deterministically in
$2^{O(k+q+1)}N^{O(1)}$ time. In particular one need not
enumerate the $q!$ possible orders. All order records
here forbid a first position. Reversing a whole alphabet
is allowed. Mixing first and last tests within one
alphabet is outside the statement.
\end{theorem}

\subsection{Which coefficients can be nonzero?}

For any function $f$ on subsets use its expansion
\begin{equation}\label{ch:mu}
 \widehat f(U)=\sum_{X\subseteq U}(-1)^{|U-X|}f(X),
             \qquad f(X)=\sum_{U\subseteq X}\widehat f(U).
\end{equation}
The second identity follows by cancellation in each
Boolean interval. If $f$ is the predicate of hitting
every edge of a hypergraph, intersect each edge with
$U$, retaining empty edges. Then $\widehat f(U)$ is
the alternating sum of independent sets of this
hypergraph on $U$, by taking $I=U-X$. Independence
means that $I$ contains no whole edge.

\begin{lemma}[Covering the support]\label{ch:cover}
Suppose every edge of a hypergraph on $U$ has size at
most $b$ and
\[
                   \sum_{I\ \mathrm{independent}}(-1)^{|I|}\ne0 .
\]
Then $U$ is a union of at most $b$ inclusion-minimal
hitting sets.
\end{lemma}
\begin{proof}
Induct on $b$. An empty edge makes the sum zero.
With no edges the hypothesis requires $U=\varnothing$,
which also handles $b=0$. Take a maximal independent
set $I$. Its complement $C$ is a minimal hitting set.
Group the terms by their intersection $J$ with $C$.
For some $J\subseteq C$ the sum
\[
        \sum_{\substack{L\subseteq I\\ J\cup L\ \mathrm{independent}}}
                    (-1)^{|L|}
\]
is nonzero. This is the same sum on $I$ with edges
$e-J$ for the original edges $e\subseteq I\cup J$.
Every such edge $e$ meets $J$ by independence of $I$.
Thus the new width is at most $b-1$.

By induction at most $b-1$ minimal hitting sets of
this smaller hypergraph cover $I$. Each such set $R$
extends to a minimal hitting set of the original
hypergraph. Start with $R\cup(C-J)$ and shrink it.
For each $v\in R$ an edge with $(e-J)\cap R=\{v\}$
lies inside $I\cup J$, so $v$ cannot be lost.
Add the original $C$ to finish the cover.
\end{proof}

A single edge on all $b$ names needs $b$ minimal hitting
sets. In applications to~\eqref{ch:mu}, a minimal hitter
on $U$ after intersecting the edges is also a minimal
hitter of the original hypergraph. Only the permitted
names changed.

\paragraph{A signed identity.}
For an ordered partition $\pi=(B_1,\ldots,B_s)$ of the
symbols into nonempty blocks, keep the original hits and
require a hit on $J$ for each record in which $i$ belongs
to the \emph{earliest block meeting $T$}. A tie for
earliest counts. Write $F_\pi$ for this hitting predicate.
Then
\begin{equation}\label{ch:ordered}
               F(X)=\sum_{\pi}(-1)^{q-s}F_\pi(X).
\end{equation}
To see this, fix a purchase meeting the original hits.
At a given stage call a symbol available if no active
record whose tuple is wholly present forbids that symbol
first. A block can be removed precisely when it is a
nonempty subset of the available set $A$. Removing
any such block from a feasible order leaves a feasible
order on the rest. Conversely any ordering of the block
can precede a feasible remainder. The sum on the empty
alphabet is one. Inductively, when the order exists
the contributions for the first block sum to
\[
                    \sum_{\varnothing\ne B\subseteq A}
                             (-1)^{|B|-1}=1.
\]
When it does not exist there is no full sequence.
This proves~\eqref{ch:ordered}. The same reasoning
tests $F(X)$ in polynomial time by removing available
symbols one by one.

\paragraph{Two symbols.}
Require $i$ before $j$ unless $x$ is bought, and $j$
before $i$ unless $y$ is bought. The two strict orders
contribute $[y\in X]$ and $[x\in X]$. The tied block
requires both purchases and has negative sign. Thus
\[
       F(X)=[x\in X]+[y\in X]-[x\in X][y\in X].
\]
Buying both names admits two orders but contributes
only once. The coefficient of $\{x,y\}$ is nonzero
although this purchase is not minimal. This explains
why we need unions in Lemma~\ref{ch:cover}.

\subsection{One list construction for all ordered partitions}
\label{ch:support}
Let $b\ge1$ bound the sizes of the guards and the
positive hits, and let $a$ bound the tuple size.
We construct at every fixed rate in $k+q+1$ linear
lists covering each $U$ of price at most $k$ with
$\widehat F(U)\ne0$. By linearity in~\eqref{ch:ordered}
there is some $\pi$ with $\widehat F_\pi(U)\ne0$.
Lemma~\ref{ch:cover} shows that at most $b$ minimal
hitters for this $\pi$ have union $U$.

For a minimal hitter $R\subseteq U$ give its names
as roots of $g_R$, with distinct identifiers and
degree bounded by $\min(k,|E|)$. As in
Lemma~\ref{lm:two}, use its coefficients as hidden
controls. Use the two controls of Corollary~\ref{ib:extreme-bit}
for each order symbol. Write $s_i$ for the corresponding
weight and use $u$ as the valuation variable. We need
the version of~\eqref{ib:extreme-monomial} with $c=a$,
namely
\[
                     u^{-a s_i}\prod_{j\in T-\{i\}}u^{s_j}.
\]
This includes ties at the earliest block meeting $T$.
Using $c=1$ would lose these occurrences.

For each $v\in J$ multiply this monomial by
$\prod_{w\in J-\{v\}}g_R(w)$. For ordinary hits
use $u^{-1}$ in place of the monomial. The names with
some negative test are exactly $R$. No nonmember can
be a sole hit, and minimality supplies such a hit
for each member. The negative-valuation proof of
Lemma~\ref{ib:valuation} applies with bounded degree
in $O(k+q+1)$ controls, exactly as for the order
symbols of Lemma~\ref{lm:two}. Its procedure uses no
knowledge of $\pi$. Take unions of at most $b$
resulting lists, including the empty union, running
the initial procedure at a correspondingly smaller
rate. This proves the asserted support guarantee.

\begin{proof}[Proof of Theorem~\ref{ch:count}]
At one fixed rate enumerate the subsets of these lists
through price $k$, removing duplicates. On each $U$
evaluate $\widehat F(U)$ directly by~\eqref{ch:mu}
using the greedy test on its subsets. Every other
coefficient through the cap is zero. By the inverse
identity in~\eqref{ch:mu}, sum
\begin{equation}\label{ch:extension}
      \widehat F(U)a(U)z^{p(U)}
                  \prod_{v\notin U}(1+a_v z^{p_v})
                       \pmod {z^{k+1}}
\end{equation}
over the enumerated sets. For a given $X$ the terms
contributing to its activity have total multiplier
$F(X)$. Positivity ensures that no required subset
was discarded by the price bound. The two subset
enumerations together still cost $2^{O(k+q+1)}$ up
to input polynomials. Truncated products take a
polynomial in $k+1$ per set. The absolute values of
the coefficients in~\eqref{ch:mu} are at most
$2^{|E|}$ and the total number of distinct sets is
at most $2^{|E|}$. The activity bit lengths add along
a product. Thus polynomial bit lengths suffice even
with signed activities.
\end{proof}
\section{Counting when long paths have landmarks}\label{lc:countintro}

The structural parameter of Section~\ref{chap:landmarks}
gives an alternative to the representation hypothesis of
Proposition~\ref{ca:transfer}.
We can select the needed references by \emph{disjoint}
cases. Even after this selection, counting one extension
per possible pattern of signs would generally give the
wrong answer.

Use the prices, activities and truncated count of
Theorem~\ref{ch:count}, with the path assumptions
of Theorem~\ref{lm:main}. The $h$ landmarks are
counted with their layer multiplicities.

\begin{theorem}[Counting the physical sets]\label{lc:allcounts}
For arbitrary mixtures of the $256$ masks, including
the extra tests of Corollary~\ref{lm:incidence}, all ordinary
counts through price $k$ take deterministic
$2^{O(k+h+1)}N^{O(1)}$ time. The same bound holds for
inclusion-minimal sets and for minimum sets. In all
three cases count each physical purchase with its
activity exactly once.
\end{theorem}

\begin{proof}
For the inclusion-minimal count fix one rate in Theorem~\ref{lm:main}.
Enumerate every subset of each list, check membership and
all one-site restorations directly, and remove duplicates
by sorting the sets of names. Heredity makes this test
exact for inclusion-minimality. Prices are positive, so
we can identify the minimum price among these sets, if
any, before summing activities. A coefficient may vanish
by cancellation.

For the ordinary count we reduce the orientation tests
by disjoint cases. Chordality and incidence
layers will be handled at the end.
Certain names will have a fixed status
in a branch. To test survival of a bounded guard, either
keep all its undecided members or take its first bought
member in a fixed order and keep all preceding ones.
If a status already decides the test, use it without
branching. This operation partitions all continuations.
Once a guard is required to fail we can also defer
it as a bounded positive hit.

\paragraph{Selecting a set of references.}
Fix the statuses of every distinct landmark name,
at cost at most $2^h$. These statuses are shared
between layers. Put the surviving landmarks of each
orientation layer into $S$ in Lemma~\ref{lm:converse}.
In the vectors of Section~\ref{lm:normal} take exactly
their survival bits. The vectors are now fixed.

Scan the references in order in each layer. Skip
a vector already in the span of the selected ones.
Otherwise test survival of the guard by the disjoint
rule. On survival add the reference to the basis.
Every addition increases rank, so there are at most
$h$ across all layers. Every skipped reference $P$
that is active at the end has nonzero squared norm.
Thus $v_Pv_R^{\mathsf T}\ne0$ for some selected $R$.
Lemma~\ref{lm:copies} links them in the union of their
guards and $S$.

There is a small difference from the sample of
Section~\ref{ls:links}. The guard of $R$ need not
lie in that of $P$ together with the landmarks.
Enlarge $S$ once more by \emph{all} selected guards
in this layer. They were forced held. For a skipped
active $P$, the bits on the landmarks in the enlarged
context are unchanged, so the link persists. The
hypothesis of Lemma~\ref{lm:converse} now holds with
this $S$. The local tests enumerate at most $C+1$
eligible vertices \emph{in addition} to the fixed
part. There is no factor $N^{|S|}$.

\paragraph{Determining the signs.}
Forbid each context failing transitive orientability
by a hit on its remaining guard. In each other context
every linked pair of selected references requires a
relation $s_Q=\sigma s_P$ for a known
$\sigma\in\{-1,1\}$. These are exactly the local sign
tests by Section~\ref{lm:tests}. Process the relations
in a fixed order. Maintain a forest on the references
with signed edges from guards known to survive. If the
two endpoints are in different trees, test the guard
and join them with this edge on survival. Inside one
tree the signs already have a prescribed ratio. A
disagreement requires a hit, and agreement costs
nothing. This uses at most $h$ joins.

Root each final tree by a fixed rule and make the
root positive. All feasible sign assignments on this
branch are obtained by reversing arbitrary trees.
Each active difference in~\eqref{lm:diff} comes with
a sign test on the same endpoints. They therefore
belong to the same tree on every continuation meeting
the required hits. Reversing the tree negates the
right sides of all its differences, and negating
all its unknown rows preserves the equations.
Consequently the canonical signs work whenever any
signs do. We do not sum over root signs.

\paragraph{Integrating the differences.}
Start another forest, this time using only the
difference records, with the chosen signs. For a
record joining different trees make the same
disjoint guard test and on survival install the
prescribed vector difference on the joining edge.
Keep the full coordinate arrays, including columns
that may later disappear. On each tree one may take
the root row zero and obtain all rows by integrating
along its edges. Only differences matter.

For a record inside one tree compare the array it
requires with the difference given by the unique
tree path. For every discrepant column $w$ require
a purchase in the union of the record guard and
$\{w\}$, omitting protected positions. This is
necessary because the path edges are forced held.
It also suffices. Restrict the integrated rows to
the final held columns. Each surviving record agrees
there. Later tree joins cannot change any earlier
path difference. Again there are at most $h$ joins.

\paragraph{Finishing a branch.}
Each nontrivial branch either buys a new name,
increases a basis rank or joins two trees. The sum
of these numbers is $O(k+h+1)$ on every branch,
and the guards have bounded size. The branching
factor is therefore bounded as well. Each physical
choice has just one history through this calculation.
Every possible guard error has been turned into a
positive hit. Conversely, for any remaining assignment
meeting these hits, the selected signs and integrated
rows supply the tests of Lemma~\ref{lm:converse}
for all the orientation layers.

Use the order records of Lemma~\ref{lm:turn}
and the remaining bounded hits on the same names.
Drop records whose guard has been hit, remove fixed retentions from
the remaining guards and subtract the fixed price.
Apply Theorem~\ref{ch:count} with at most $h$ symbols.
Multiply by the activity monomial of the fixed
purchases and sum across the disjoint cases. This
gives the ordinary count within the stated time.
\end{proof}

In particular the counting bounds for comparability
here require no representation beyond the supplied
path landmarks. On unrestricted graphs the parameters
are different. Even at deletion price one, a long
odd hole may require arbitrarily many landmarks.
\clearpage
\unit{countopt}{Counting minimum sets with many certificates}
\section{Odd cycle transversals at the minimum}\label{ca:minsec}

In Lemma~\ref{A:lem:net} one cheapest extension per boundary
coloring sufficed. To count minimum odd cycle transversals
we must retain all cheapest sets and account for sets admitting
several colorings. We count a separator with the connectivity
it induces on a set of anchors.

\begin{theorem}[Minimum odd cycle transversals]\label{ca:minoct}
One can compute the minimum size $\tau$ of an odd
cycle transversal and the sum of $\prod_{v\in X}w_v$
over all minimum transversals $X$ in deterministic
$2^{O(\tau)}N^{O(1)}$ bit operations, for signed binary
integer activities. Through a supplied budget $k$ the
time to do this or report $\tau>k$ is $2^{O(k)}N^{O(1)}$.
\end{theorem}

\begin{proof}
Use the iterative compression approach of Reed, Smith
and Vetta~\cite{reed}. Given a transversal $Z$ and a
proper coloring $\gamma$ of $H=G-Z$, choose for each
site of $Z$ either deletion or one of the two colors.
Write $B$ for the deletions, $A=Z-B$ for the anchors,
and $\sigma$ for the proposed proper coloring on $A$.
An anchor edge $au$ to $u\in H$ prescribes the flip
\[
                       1\oplus\sigma(a)\oplus\gamma(u)
\]
of the color at $u$ relative to $\gamma$ if $u$ is
retained. Join a fresh source and sink to sites with
zero and one demands, respectively. A separator of
price $p$ permits an extension, since each surviving
component has consistent demands, and conversely.
Thus a minimum in the branch costs $|B|+p$ for
minimum separator price $p$. Inserting vertices one
at a time, a previous optimum and the new vertex
supply $Z$ at the next step, so $3^{\tau+1}$ choices
per step suffice. Stop when the price exceeds the
budget if one is given.

For counting take one minimum $Z$ in the entire graph,
put $z=|Z|$, and use only branches with $|B|+p=\tau$.
For a fixed optimum $X$, let $c_X$ count the components
of $G-X$ meeting $Z-X$. Exactly $2^{c_X}$ choices of
anchor colors extend, since either color is possible at
one anchor of each such component and determines the
rest. Components without anchors make no contribution
to this multiplicity. Every counted extension uses
a minimum separator in its branch. Writing
$\mathcal B$ for the minimum branches and
$\mathcal X_b$ for their physical transversals, we want
\begin{equation}\label{ca:multiplicity}
     \sum_{b\in\mathcal B}\sum_{X\in\mathcal X_b}
                   2^{-c_X}\prod_{v\in X}w_v
        =\sum_{X\text{ minimum}}\prod_{v\in X}w_v .
\end{equation}
For example, two anchors in different components
contribute four colorings. Joining their components
leaves two. Counting connected pairs one at a time
would miss the change in this factor.

\paragraph{Connecting anchors during a sweep.}
Use Section~\ref{sch:1} on this cut instance, eliminating
all sites that occur in no minimum separator. Write
$C$ for the remaining nonterminals. Keep, for each
demand, the anchor that caused it. For a component
of $H-C$ its demanding anchors are permanently connected
through it, and its demands are passed to all its
neighbors in $C$. Opposite demands on this component
would contradict the existence of a minimum supported
on $C$. Keep also the direct demands. This is precisely
the torso operation with the two artificial terminals
retained.

Fix the $p$ disjoint tracks. For each track take as
its zero tag an anchor witnessing the zero demand at
its first position, possibly through an eliminated
component. Take its one tag at the last position
symmetrically. Each nonempty surviving prefix is
connected in the original survivor to its zero tag,
and each nonempty suffix to its one tag. An empty
part does not use its tag.

Start a partition of $A$ by joining adjacent anchors
and those demanding at the same eliminated component.
At each retained position join the tag of its side to
every anchor demanding there. On a torso edge between
surviving positions join their tags. These operations
give exactly connectivity on $A$. All merges are
witnessed by real paths. Conversely, contracting the
eliminated components and replacing each nonempty
track part by its tag accounts for every path between
anchors. No merge uses the artificial terminals. This
also works with no tracks.

Sweep the boundary times of Section~\ref{sch:1}
directly, storing the three-state description on each
track and the current anchor partition. At each group
of equal times, try all consistent before and after
states. A position is visible throughout its closed
interval, including both ends. Use a fixed time in
the intersection for each torso edge and any one
visible time for a demand. Test agreement before
making its merge. Charge a deleted position at its
start, once. For fixed purchases the trajectory is
unique. It remains to bound the number of partitions
that occur.

\paragraph{Describing a partition without listing its blocks.}
Fix a prefix of complete time groups. Consider the
merges on the zero side alone in forward time, then
separately those on the one side in reverse time
within this prefix. Each potential merge is a pair of
known tags or anchors. A tag contributes when its
position is retained on this side. An anchor in a
demand contributes unconditionally on the required
side. Put the potential pairs in a fixed order within
a time group. The partition stored by the sweep is
the join of the two relations and the initial partition.

In the zero-side scan a track contributes at a position
exactly when its right boundary bit is zero. After
a first inactive occurrence no later time can have an
active occurrence on this track. At the same time
either all occurrences are inactive or only those at
the outgoing position are inactive. Indeed if a track
boundary is present with value zero, the incoming
position contributes and the outgoing position might
be deleted. At value one neither can contribute.
Without a boundary there is just one current position.
For the one-side scan use left bits in reverse order,
interchanging incoming and outgoing.

A word over five symbols describes the final relation
of either scan. Start with separate anchors. Skip
a pair already joined, or one with an endpoint known
to be inactive by an earlier record. If both endpoints
contribute, write a merge and perform it. Otherwise
write the identity of an inactive endpoint within
this pair and one bit for the two within-group
possibilities. This records a previously unrecorded
track. All subsequent skips are recognizable from
the partial word, the public pair list and the current
partition. Thus at most $p$ retirements and $|A|$
merges are written. The combined number of partitions
is bounded by $5^{2(p+|A|+1)}$. This argument applies
to the prefixes reached by the sweep, even if they
cannot be completed.

Keep a dictionary of these reached states. At the end,
for a partition with $c$ blocks multiply by $2^{z-c}$
and the activities of $B$. Add over branches and divide
once by $2^z$. Equation~\eqref{ca:multiplicity} proves
exact divisibility and counts every optimum once.
An optimum is found separately, so cancellation of
signed contributions does not affect its size.
There are $3^z$ branches, $p\le z$, and at most
$3^{2p}$ pairs of adjacent track states per partition
per step. All intermediate sums have polynomial bit
length, by bounding trajectory choices by $(N+2)^{O(p)}$
and charging each activity at most once. This proves
the theorem.
\end{proof}
\section{Minimum sets in Boolean systems}\label{ca:boolean}

There is a second reason why a single cut count may
overcount a deletion set. Several different choices
of a few Boolean variables can lead to different
directed networks with the very same optimal purchases.
Here we keep the networks, but intersect their descriptions
on the purchased sites. We will later use the common
first step for a faster count in the parity case.

A site has up to two possible states when held. A
unary or binary table constrains the states when
all sites mentioned in it are held. Some sites may
be protected. Repeating a site in a table simply gives
a unary table. Write $\tau$ for the minimum number
of purchases, independent of their signed integer
activities.

\closingpiece{208pt}
\begin{theorem}[Minimum sets in binary relations]\label{ca:boolmin}
The sum of activity products over distinct minimum
purchase sets in such a system can be computed in
deterministic $2^{2^{O(\tau)}}N^{O(1)}$ time. This
includes counting distinct minimum variable deletions
and minimum clause deletions for \prob{Almost 2-SAT}.
A budget can be given instead, with failure reported
if the optimum exceeds it.
\end{theorem}

For variable deletion a clause is imposed on its
surviving scope. For clause deletion keep the variables
protected and give each removable clause a site choosing
one of its literals as a true witness, with the two
possible implications to the protected variables.
Unit and empty clauses use one and zero states.
Hard clauses stay as tables on the variables. A
clause with two true literals must still contribute
only once for a fixed purchase set.

\subsection{The directed cut description}\label{ca:leaves}

Use first a feasible modulator $Z$ of size at most
the working cap. One can find such a modulator using
the hard and soft clauses of Section~\ref{ca:setup}
for the two state indicators, with unary exclusions
for missing states. Alternatively, the following step
itself gives iterative compression. Begin with the
protected subsystem, solved by 2-SAT, and insert
eligible sites one at a time, adding the new site
to a previous minimum modulator. Its size is then
at most the cap plus one.

Fix a reference assignment after deleting $Z$. Write
zero for the reference state at each remaining site,
called a body site. Choose the deleted subset $B$
of $Z$ and the states of $Z-B$, checking internal
tables. The remaining unary conditions and comparisons
to held members of $Z$ become demands for one or zero
on survival, possibly both. Each internal binary
relation in the body accepts $00$. A missing $10$
gives an implication from the first to the second,
a missing $01$ the reverse, and a missing $11$ a
prohibition against both sites taking one. The
directed body graph of implications is fixed across
all choices on $Z$.

Use a protected source with arcs to the one demands
and a protected sink with arcs from the zero demands.
A proposed body mask works precisely when it separates
source from sink and no prohibited pair lies within
source reach. Indeed the reachable set is the least
set which must be assigned one. Giving it value one
and every other surviving site zero suffices when
the two tests pass.

For the moment ignore prohibitions and find a minimum
separator of inclusionwise least reach. In the split
network use the source-reachable residual shore after
a maximum flow. No minimum shore has a residual arc
leaving it, so this shore is contained in all minimum
shores. Its separator has actual reach contained in
the reach after each other minimum cut, by comparison
with canonical shores. If a prohibited pair $u,v$
is reached, add a zero demand at $u$ in one child
and at $v$ in another. Any feasible mask makes at
least one of them unreachable, including by deletion.
Both children increase the relaxed cost strictly
since every old minimum reached both. We may also
take the child imposing both, with a minus sign, to
obtain the union indicator as a signed sum. These are
additional demands only for locating the correct masks.

Stop at costs above the cap and at a least-reach cut
with no violation. The latter cut is feasible and
attains the relaxed lower bound. Thus optimization
and recovery through a cap $k$ take $2^{O(k)}N^{O(1)}$
time. For counting at the optimum take a minimum $Z$.
At a successful leaf of total cost at most $\tau$,
its relaxed price must be $p=\tau-|B|$. Keep as
the leaf family all its minimum separators satisfying
the full tables, including prohibitions and added
demands. For a fixed $B$ the unsigned two-child
construction gives a union of at most $4^\tau$
families over all states on $Z-B$. Each physical
optimum with this intersection belongs to the union.
We will sum it by inclusion-exclusion. Different
$B$ are disjoint cases.

\subsection{A leaf as a system on ordered positions}

Decompose a unit vertex flow of value $p$ into simple
directed paths. They are disjoint on eligible sites
but may share protected sites. A minimum separator
buys exactly one eligible position $x_i$ on each path
and nothing else. At an eligible site at position $u$
on track $i$, retention with value one is exactly
$[x_i>u]$, and retention with value zero exactly
$[x_i<u]$. These are forced by the remaining prefix
from the source and suffix to the sink.

Use the monotone Boolean thresholds $[x_i\le u]$
with the two endpoint constants, and one ordinary
variable for every body site off the eligible lists.
The latter sites all survive. Forbid each disallowed
unary or pair of retained states, including the added
demands. This gives a 2-CNF in the thresholds and
ordinary variables. Eliminate ordinary variables by
binary resolution. In eliminating $z$, replace all
$z\lor a_i$ and $\neg z\lor b_j$ by the clauses
$a_i\lor b_j$, with a missing literal interpreted
as false. This is exact existential projection since
the only failure is to require both values of $z$.
Removing duplicates and tautologies keeps the calculation
polynomial.

Restrictions within one track are unary masks on
its positions. Between two tracks, clauses are
summarized by a constant number of comparisons
\[
                     f(x_i)\le x_j,\qquad x_j\le g(x_i)
\]
with monotone maps of either direction. Indeed write
one threshold literal as an antecedent and the other
as a consequent. For a fixed sign of the antecedent
the sets of active bounds are nested as $x_i$ grows.
Take the largest lower or smallest upper bound
separately for the two signs, with sentinels.

\begin{lemma}[Alignment of paths]\label{ca:align}
In the intersection of $q$ nonempty leaf families
for fixed $B$, after at most $(p!)^{q-1}$ disjoint
choices we can use $p$ physical domains, one per
reference path. On each domain every other leaf order
is a concatenation of increasing consecutive blocks
of the reference order, taken in reverse block order.
\end{lemma}
\begin{proof}
Use one leaf as reference. Match the others' paths
bijectively to its paths by the common purchased site.
The match is unique for a common solution. Intersect
the eligible lists of the matched paths to form the
physical domains, disjoint by the reference family.

If three sites $u<v<w$ in the reference order occur
in another leaf with $u$ before $w$ and $v$ outside
that segment, we may exclude the purchase of $v$.
Otherwise $u$ and $w$ would be held with reference-leaf
values one and zero. The other leaf's directed subpath
from $u$ to $w$ avoids all purchases, since its only
purchase on that track is $v$. It consists entirely
of the common body implications, forcing a contradiction
even in the reference leaf.

After excluding all such middle sites the order avoids
$132$ and $213$ relative to the reference. In any
remaining order the part before its largest element
is increasing, since a descent there would give $213$.
Each such entry is larger than every entry after
the maximum, by avoidance of $132$. The initial
block through the maximum is therefore the final
consecutive segment of the reference listed increasingly.
Repeat on the rest. The inverse permutation has the
same form.
\end{proof}

\subsection{Summing comparisons of reordered positions}

\begin{lemma}[Summing the aligned comparisons]\label{ca:orderedsum}
On $p$ finite ordered domains with arbitrary unary
integer weights, consider $s$ comparisons of the form
$F(x_i)\le G(x_j)$. Each side is a composition of
at most $d$ tabulated maps, each monotone in either
direction or a block permutation of Lemma~\ref{ca:align}.
The sum of products of weights takes time
\[
                2^{(s+1)(d+1)2^{O(p)}} N^{O(1)} .
\]
\end{lemma}
\begin{proof}
Absorb unary comparisons into the weights as masks.
To sum out $x$, write each incident comparison as
$F(x)\le t$ with $t$ depending on at most one
other variable, negating both sides if needed.
Pull this threshold back through the outermost map
of $F$. A monotone map gives a prefix or a suffix,
with endpoint monotone in $t$. A suffix is one minus
a prefix indicator. For a permutation $\pi$ of
$[a]$ of the specified kind and $1\le t\le a$,
let $u=\pi^{-1}(t)$ and $[l(u),r(u)]$ be its input
block. Then
\[
     [\pi(v)\le t]=1-[v\le r(u)]+[v\le u]-[v\le l(u)-1].
\]
The whole blocks after $u$'s block in the input
come first in the image. The endpoint maps $l,r$
are monotone. For thresholds outside the range
use constant answers and masks on the threshold
argument, extending maps by clamping if needed.

Iterate towards $x$. Each resulting summand has
at most one prefix test on $x$ per original comparison,
with the other factors unary or scalar. There are
$2^{O((d+1)s)}$ summands in the product, and the
new threshold expressions have length $O(d+1)$.
Include a constant upper bound equal to the domain
size. Clamp all other bounds to the index interval
including zero for the empty prefix. Partition by
the first bound attaining the minimum, comparing
strictly to earlier bounds and weakly to later ones.
Strict integer comparisons use a unit shift.
With $a'$ actual bounds this gives at most $a'$
comparisons on the remaining positions, even with
the constant competitor.

The sum over $x$ is now the prefix sum of its current
weight table up to the winning threshold. This is a
single unary table or a scalar. Multiply it into just
one weight, keeping signs and scalar factors separately.
The number of comparisons never increases, the maximum
expression length grows by at most a constant times
its old length plus a constant, and there are $p$
eliminations. This gives the stated time. Each
node uses only compositions, scans and comparisons
of unary tables. Weight products use disjoint groups
of original factors. Each summation adds at most
the logarithm of a domain size to the bit bound,
and the signed expansion adds at most the logarithm
of its number of terms, within the time bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ca:boolmin}]
Within an intersection, compose the map from reference
index to restricted leaf index from Lemma~\ref{ca:align}
with the increasing inclusion into the original path
order. Pull back all leaf comparisons along these
maps. There are $O(qp^2)$ comparisons of constant
initial length, and a single activity per reference
position. If $p=0$ test the empty body set directly.
Otherwise apply Lemma~\ref{ca:orderedsum} and add
across the disjoint alignments. Inclusion-exclusion
over the at most $4^\tau$ families, multiplication
by the activities of $B$, and addition over $B$
now count each physical optimum once. All the costs
including alignments and coefficient lengths fit the
claimed bound. The common directed body was essential
in the alignment step.
\end{proof}
\section{When the surviving constraints are parity equations}\label{ca:single}

The directed cut description also explains why the
comparison system of Theorem~\ref{ca:guarded} admits
a faster count at its minimum. For fixed decisions
the surviving equations are parity equations. The
number of assignments on a set of distinguished
variables is then a power of two, determined by
connectivity alone. We will compute the exponent
while sweeping the cut positions.

\begin{theorem}[Minimum and near-minimum parity repairs]\label{ca:leastcount}
For the comparisons of Section~\ref{ca:setup} with
$h$ signals and optimum $\tau$, the weighted count
of distinct minimum sets takes deterministic
$2^{O(\tau+h)}N^{O(1)}$ time. Given a lower bound
$k$ on the optimum, the coefficient at $k+r$ can
be computed in $2^{O(k+r+h)}N^{O(r+1)}$ time.
\end{theorem}

\begin{proof}
We give the argument with a lower bound, using cap
$k+r$. Compute the optimum first if desired by
enumerating signals and using the Boolean optimization
step. A prescribed purchase can be paid in advance,
subtracting it from the budget and from the lower
bound. Prescribed retentions use protection.

Fix the primary values of the signals. Find a reference
deletion $Z$ within the cap and an assignment when
it is deleted, using fixed deterministic tie breaking.
Discard failure. Choose deleted sites $B\subseteq Z$
and the primary bits of $Z'=Z-B$. Use the normalized
flips and the \emph{signed} three-child branching of
Section~\ref{ca:leaves}. For a fixed mask the two
unreachability conditions cover a reached prohibition
in every feasible solution. The child adding both
subtracts their intersection. Thus every extendible
primary choice has net coefficient one. At a successful
leaf of relaxed price $p$ the true cost $|B|+p$
is at least $k$. Write $e=k+r-|B|-p$ and skip a
negative value.

\paragraph{Choosing the moving positions.}
Fix the $p$ directed flow paths. Enumerate the
purchases off them and every purchase on a path with
more than one purchase. If $b$ paths are multiply hit
this enumerated set has size $e+b\le 2r$, since each
such path uses at least one extra purchase. Check
these multiplicities and allow just one further
purchase on each untouched path and none elsewhere.
The exception set is unique for the given mask at
this leaf. Each untouched path has flip one on its
surviving prefix and zero on its suffix, also at
protected vertices.

Call a comparison of two actual private body bits
a real edge. It forces equal flips in the body.
If a directed implication arc between body sites
is not backed by a real edge, $11$ is forbidden
on that pair. Indeed a comparison using at most
one private bit and allowing $00$ and $11$ cannot
forbid $10$. On each untouched path take the first
such arc if present. A purchase strictly after its
head is impossible, since then both ends have flip
one. Split off buying the head as one case if eligible.
In the other case keep only eligible positions before
that head. Without such an arc keep the whole list.
An empty choice list rejects.

Split off buying the first or last remaining position
as disjoint fixed cases, considering a coincident
position just once. In the interior case the two
extremes are held \emph{observations}. Buy exactly
one of the intervening eligible positions, called the
moving sites of that track. Every other body purchase
is fixed. All arcs between the two observations are
backed by real edges. A surviving moving site is
therefore connected by actual parity equations to
the observation on its side, even if the values of
the primary bits are later forgotten. Write $x_i$
for the chosen moving index. At position $u$ the
conditions for retention with flips one and zero
are $x_i>u$ and $x_i<u$, respectively.

Let $T$ consist of a constant reference, all signals,
the sites of $Z'$ and the two observations $t_{i,1},t_{i,0}$
per moving track. Thus $|T|=O(k+r+h+1)$. The
primary values of the observations are known, using
the appropriate original bit offsets. They represent
real sites and are not pinned to the constant in the
original system by our choice of a primary assignment.

\paragraph{Forgetting values but keeping connections.}
For a fixed mask consider the undirected graph of
the original surviving parity equations on variables,
including all signals and the constant reference.
Represent an equation to a constant by an edge to
this reference. The signs matter for feasibility.
Once consistency is known, connectivity determines
which variables can be flipped together. We will
test feasibility at the primary values and compute
the restriction of this graph's connectivity to $T$.

Remove fixed purchases and their tests. A reading
is now a private body bit or a name in $T$ with
an offset. Keep the following records.
\begin{enumerate}
\item A real edge between moving sites is an ordinary
contact requiring equal flips on joint survival.
It joins the observations of the surviving ends
on that common side.
\item For two named readings their primary values
are fixed. If incorrect, require purchase of at least
one of the moving sites in their guard, rejecting
an empty guard. If correct, join their names conditional
on survival of that guard. It has size at most two.
Include equations between permanent signals here.
\item A private reading at $u$ against a named reading
gives a flip demand $s$ at $u$ conditional on survival
of $u$ and possibly one other moving site $v$.
For moving $u$, forbid the opposite retained flip
when the other site survives. This is a unary restriction
or an implication
\begin{equation}\label{ca:threshold}
   [x_i>j]\ \Longrightarrow\ [x_l=m]
     \quad\text{or}\quad
   [x_i<j]\ \Longrightarrow\ [x_l=m].
\end{equation}
On joint survival join the named reading to $t_{i,s}$.
Treat an artificial zero demand from cut branching
as a demand without another site and without a named
reading. It gives no join.
\end{enumerate}

In the held body outside the moving positions take
components of real edges. In each such static component
$C$ all flips agree. Collect its demands from the
last rule, with their possible single-site guards.
Include the primary flip at each observation in $C$
as a permanent demand carrying the observation name.
This represents the site itself. Let $I_C$ be the
set of moving neighbors by real edges. Enforce agreement
of all contributors as follows.
\begin{itemize}
\item Make $I_C$ one ordinary contact, joining the
tags of all live members.
\item For demands of different values require a
purchase among the union of their guards. For equal
values join their names, when both exist, on survival
of both guards.
\item Between a demand and a member of $I_C$ forbid
the opposite live flip when the guard holds, again
using a unary condition or~\eqref{ca:threshold}.
On joint survival join its demand name, when present,
to the observation for the demanded flip.
\end{itemize}
This suffices for feasibility, since a static component
with no contributors can have either flip. Its choice
is not counted. For connectivity contract each intact
real track part to its observation and each static
component to its connected piece. Exactly the listed
joins remain, even when several contacts use the
same piece. Conversely every join has a real witness.
Artificial demands, source and sink contribute no
connections. This proves the two assertions about
the records.

\paragraph{How many physical case distinctions?}
Maintain the allowed indices of each track, pinning
a purchase to a singleton and excluding an index on
retention. Absorb same-track conditions as unary
restrictions. Process every positive purchase clause
by splitting on its first bought member, keeping all
earlier ones. Every genuine split fixes a track.

For~\eqref{ca:threshold} simplify a fixed or impossible
consequent and a fixed antecedent directly. For all
remaining right-facing conditions of one source
take the smallest threshold $j$. The case $x_i\le j$
finishes that direction of this source. The case
$x_i>j$ fixes a target purchase. For left-facing
conditions take the largest threshold. As all tests
were fixed in advance, at most three times the number
of tracks of these steps are needed.

For conditional joins maintain a partition initially
discrete on $T$. Ignore disabled joins and those
already implied. Otherwise split into full survival,
performing the join, or the first lost member of
the guard, keeping its predecessors. Forced cases
are immediate. Each genuine split decreases the number
of classes or fixes another track. No feasibility
test was discarded on the basis of this partition.
There are $2^{O(k+r+h)}$ disjoint physical cases per
signed leaf, after the exception enumeration.

\paragraph{Sweeping the remaining contacts.}
Only unary domains, ordinary contacts and the initial
partition on $T$ remain. Use the three states on a
track as in Theorem~\ref{ca:minoct}, with source
side now representing flip one. Keep excluded positions
as sites which cannot switch. To place a contact of
arbitrary arity give it a temporary node with arcs
from the left boundary of each incident position
and to its right boundary. With boundary bits
$[x_i\le j]$ these are valid implications for every
feasible choice, since the retained positions of
the contact agree. Order the strongly connected
classes of the implication graph, including forward
arcs on each track. Every contact occurs within the
closed interval of each incident position.

Several consecutive boundaries of a track may now
occur at the same time. They all have equal bit,
so a position wholly inside the group cannot be
bought. At that time the common bit is given by the
incoming and outgoing states, using endpoint bits
at the extremes. Require agreement and test every
actual contact, with one choice of no extra value
even when all its sites were bought. Use the surviving
tags at that contact for the merges. The partition
bound of Theorem~\ref{ca:minoct} still holds. On the
prefix side in forward time, if the common bit is
one all occurrences at this time are inactive. If
zero only the outgoing position can be inactive.
On the suffix side reverse the scan. Thus the same
five symbols give a bound $5^{2(p+|T|+1)}$ on the
partitions, starting from any fixed joins. Every
trajectory charges each purchase just once.

\paragraph{Correcting the multiplicity.}
The correction of~\eqref{ca:multiplicity} now
has two stages. For a consistent parity system the number of assignments
on specified variables equals two raised to the number
of components meeting them and avoiding the constant
reference. Each such component flips freely. Hence
the signal assignments number $2^{c_H}$, and given
the chosen signals the possible states on $Z'$
number $2^{c_Z}$, where $c_Z$ counts components
meeting $Z'$ and avoiding both the signals and the
reference. Read
\[
    c_H+c_Z=\#\{\text{parts meeting signals or $Z'$ and
                      avoiding the reference}\}
\]
from the computed partition. Multiply by $2^{-(c_H+c_Z)}$.

For each fixed signal assignment the reference modulator
is determined. A physical mask fixes $B$ and has
net contribution one through the signed cuts for
each extendible choice on $Z'$. The further cases
and trajectory are unique there. Summation over
choices on $Z'$ cancels $2^{-c_Z}$. Summing over
signals cancels $2^{-c_H}$ even when the modulator
changes with the signals, since the original parity
graph at this mask is unchanged. Unused signals
are included as isolates. The common factor $2^{h+k+r}$
clears denominators. All products and signed sums
have polynomial bit length after counting the
number of branches and trajectories in bits.
The only nonconstant power of the input size is
from the at most $2r$ enumerated exceptions.
\end{proof}

\closingpiece{220pt}

\noindent
The next application illustrates why the preservation guarantee
has to be stated before the running time. Theorem~\ref{ori:lists}
can replace an optimum by a different one. For the count we
need the additional representation in Proposition~\ref{ca:transfer},
so that the calculation refers to the original deletion sets.

\begin{corollary}[Minimum count from an exact representation]\label{ca:project}
Under the representation hypothesis of
Proposition~\ref{ca:transfer}, minimum comparability
deletions of size $\tau$ can be counted in deterministic
$2^{O(\tau)}N^{O(1)}$ time. The same holds for
cocomparability.
\end{corollary}
\begin{proof}
Compute the optimum by the search algorithm, or by
successive caps in the representation. Use the
same signed refinement calculation as in
Proposition~\ref{ca:transfer} at that optimum.
Each report with nonzero coefficient refines an
acceptable report, so any accepted mask of size
at most $\tau$ is a genuine repair. Consequently
$\tau$ is a lower bound in each term, counting
the fixed purchases. Apply Theorem~\ref{ca:leastcount}
with $r=0$ separately to the signed terms. There
is no assertion here that counting optima follows
from the unrestricted search theorem alone.
\end{proof}

%% file: part10.tex
\articlegroup{F}{Rules, objectives and parameters}
\unit{boolean}{A dichotomy for Boolean Min Ones}
\noindent
The increase test in Section~\ref{chap:rules} applies when a graph
can impose disjoint demands of unbounded size. Without the graph,
the criterion changes. Equality is the simplest example. All its
variables may remain zero in an ordinary unpinned instance. The
same equality can be a consistency check linking choices on long
cycles. This section states the intrinsic Boolean criterion. Pins
are available here only if represented in the actual language.
For an application with free pins include the unary relations in
that language before using the test.
\section{The Boolean dichotomy}\label{module:F03}

\begin{prooftext}{F03}

\bstep{F03}{1}{Statement and context}

Fix a finite collection \(\Gamma\) of Boolean relations. Constraints use
variables, possibly repeated. Constants are not assumed unless their
singleton relations are in the language. The input asks for a satisfying
assignment with at most $k$ \textbf{distinct variables} set to one. An
occurrence of an empty relation immediately rejects, so ignore empty
relations in the language tests below. $N$ denotes input length.

Represent a tuple as its set of 1-positions. Following Kratsch and
Wahlstr\"om~\cite[Definition~1 and Proposition~1]{labels:1}, call a relation
mergeable if for every partition of its positions into $C$ and $P$,
membership of

\[
(a,U),\quad(a,\varnothing),\quad
(b,V),\quad(b,\varnothing)
\]

implies membership of \((a,U\cap V)\). Here $a,b$ are patterns on $C$ and
$U$,$V$ are sets of positions in $P$. This is a finite truth-table test.
Equivalently the four tuples \(\alpha,\beta,\gamma,\delta\) must produce
\(\alpha\cap(\beta\cup\gamma)\) whenever
\(\alpha\cap\delta\subseteq\beta\subseteq\alpha\) and
\(\beta\cap\gamma\subseteq\delta\subseteq\gamma\).

\begin{theorem}[Boolean Min Ones]\label{bo:main}
The following alternatives cover every fixed language.

\bpoint{1.}{If all relations are zero-valid, or all are closed under intersection (Horn), Min Ones is polynomial-time solvable.}

\bpoint{2.}{If every relation is mergeable, Theorem~\ref{hyp:sat} gives a
deterministic \(2^{o(k)}N^{O(1)}\) decision and search algorithm. For every
fixed \(\varepsilon>0\) there is a deterministic
\(O_\varepsilon(2^{\varepsilon k}N^{O(1)})\)-time family of
\(O_\varepsilon(k+1)\)-variable pools covering \emph{every} inclusion-minimal
solution of size at most $k$.}

\bpoint{3.}{Otherwise an effective deterministic \(2^{o(k)}N^{O(1)}\)
algorithm would imply \(\mathrm{FPT}=\mathrm{W[1]}\). A bounded-error
randomized algorithm of that speed would give a bounded-error randomized FPT
algorithm for Clique.}

\end{theorem}

The first two alternatives can overlap. Width-two affine languages need no
additional case since equality, disequality and constant assignments are
mergeable, as are their conjunctions. In the Horn case use the least
satisfying assignment, rejecting an inconsistent Horn formula. In the
zero-valid case use the empty assignment.

This gives the same sufficient language condition as the polynomial kernel
dichotomy~\cite{labels:1}. It does not use a general implication from
polynomial kernels to subexponential time. The positive direction uses the
local merge law to bound the number of rounds of discovery. The negative
direction uses the selection trees of that paper with a direct Clique
encoding. Compare the specific Min-Weight 3-SAT lower bound in
\cite[Theorem~12.4]{after}.

\bstep{F03}{2}{The local fact that prevents cascades of choices}

For one constraint with partition $C$,$P$ put

\[
{\cal F}_a=\{U:(a,U)\in R\}.
\]

Use every implication \(u\to v\) on $P$ that holds in all \({\cal F}_b\) with
\(\varnothing\in{\cal F}_b\). These implications are \textbf{independent of
the actual core assignment}.

Call $Y$ closed if $u\in Y$ implies $v\in Y$ on
every recorded arc $u\to v$. The following property
is the part of the sunflower restriction argument
of~\cite[Lemma~3]{labels:1} needed here.

\begin{lemma}[Implication closure]\label{bo:closure}
A relation is mergeable if and only if on every
partition and every core word $a$ the following holds.
If $\emptyset,X\in{\cal F}_a$ and $Y\subseteq X$ is
closed under the common implications, then
$Y\in{\cal F}_a$.
\end{lemma}
\begin{proof}
Assume mergeability.

For \(u\in Y\) and \(v\in P-Y\), the implication \(u\to v\) is absent. Take a
witnessing \(V\in{\cal F}_b\) containing $u$ and omitting $v$, with the empty
set allowed at $b$. Intersect $X$ with this $V$ while keeping $a$, using
mergeability. Repeat for every $v$ outside $Y$. This gives a set
\(Z_u\in{\cal F}_a\) with \(u\in Z_u\subseteq Y\). Empty intersections of the
list of requirements simply leave $X$.

Inside $X$ the family is closed under unions too. For feasible \(D,E\subseteq
X\), first get \(D\cap E\) using mergeability. Then use the four feasible
tuples with $P$ parts \(X,D,E,D\cap E\) and common $C$ part $a$ in the
equivalent four-tuple form. Their merge is \(D\cup E\). Taking the union of
the \(Z_u\) proves the claim, including the empty case.

\step{Converse}
Suppose $U$ and $V$ are feasible in two fibers allowing zero. Each is closed
under the common implications, so their intersection is too. The property in
the first fiber, with $X=U$ and \(Y=U\cap V\), is exactly the required merge.
\end{proof}

This identifies what the truth-table test means algorithmically. Once an
all-zero completion is available, shrinking a current completion requires
only the common unary consequences.

Identified variables present no complication. Pull each relation back to the
distinct variables of the constraint before the proof. In the four-tuple
formulation the merge is coordinatewise, so identification preserves it.

\bstep{F03}{3}{A deterministic guarded hitting lemma}

Consider an explicit family of sets of size at most $d$. Each has a
fixed-degree polynomial test on \(O(k+1)\) common field variables. An item is
active when its test is nonzero at the hidden point. For every point where
the packing number of active sets is at most $k$, we seek an output hitting
all active sets.

For every fixed positive rate we can enumerate linear-size outputs at that
rate times a fixed polynomial in the input. The batching argument selects
whole sets when several tests are simultaneously active. Handle empty sets
separately as immediate inconsistency when active. The application below only
uses nonempty sets.

The dimension argument is the same as in
Lemma~\ref{hw:lem:pierce}, with one change. The
intersection of two arbitrary sets need not contain
a designated vertex of either set. We therefore
keep the entire selected set of at most $d$ names.
For use in the quantitative bound we give the
parameters explicitly.

Let $D$ bound the test degree, take \(l=\lfloor\delta k\rfloor\) and start
with the full dual $W$ of polynomials of degree \(r=Dl\). Increase $D$ to at
least one. Its dimension $M$ has logarithm \(O(\delta k\log(2/\delta))\),
treating bounded $k$ separately. For a test $f$ put \(M_f(u)(g)=u(fg)\) on
arguments of degree at most \(r-D\). Maintain coverage of the evaluation at
the hidden point. Discard hit items from consideration and ignore zero-rank
tests. At a positive rank at most \(\rho\dim W\), branch to the kernel or
image of this map. In the image child decrease $r$ by $D$ and take every
element of the item. Evaluation is preserved up to a nonzero scalar.
Dimensions add, and choosing fixed \(\rho>0\) with \(M\rho^l<1\) permits
fewer than $l$ such image moves.

When all remaining tests have high rank, greedily pack disjoint sets until
exhausted or \(H=\lceil 2s/\rho\rceil\) have been chosen, for a large fixed
integer $s$. At exhaustion take their union and finish. For a full batch use
two alternatives.

\bpoint{$\circ$}{Take their union. Allow at most \(\lfloor k/s\rfloor\) such
moves. Follow this child when at least $s$ chosen items are active. Later
unhit sets are disjoint from all of them.}

\bpoint{$\circ$}{Replace $W$ by the span of all intersections of the kernels
of all but fewer than $s$ of the $H$ tests. This contains every evaluation
with fewer than $s$ active items in the batch. A basis drawn from the
summands contributes to fewer than $s$ images per basis vector. Thus some
test has restricted rank at most \(s\dim W/H\), with $W$ here denoting the
old space. The codimension is at least \(\rho\dim W/2\).}

The second move occurs at most \(O(1+\log M/\rho)\) times. For a fixed word
of batch choices, low-rank branching has at most $M$ leaves by dimension
additivity. The log of the number of batch words is \(O((k/s)\log(2+s\log
M/(\rho k))+\log(k+2))\) up to fixed constants. Linear algebra is polynomial
in $M$ and the input with an absolute exponent. Choose \(\delta\) small, then
\(\rho\), then $s$ large. The total cost fits the desired rate and the output
has at most \(d(l+H(1+k/s))\) elements. Small $k$ can instead start with
\(l=1\) and smaller fixed \(\rho\). In particular this lemma needs no random
sample.

\bstep{F03}{4}{The positive algorithm}

Fix for analysis a minimal solution $X$ with \(|X|\le k\). Maintain a public
set $A$, initially empty. Each live constraint splits into its positions $C$
already in $A$ and all remaining positions $P$. Initially all constraints are
live. Store a directed implication graph on the original variables.

If $P$ is empty, keep the constraint for final verification and remove it
from the live family. For every other constraint form one item $P$, activated
when \(R(X\cap C,\varnothing)\) fails. This is a fixed-degree predicate on
the hidden Boolean flags of $A$ (expand its constant truth table). Every
active item must meet \(X-A\). Hence at most $k$ are disjoint. Run Step~3 to
get a set $B$ hitting all active items on some branch.

For every constraint whose $P$ misses $B$, store the implications from Step~2
using this round's split. Retire the constraint from further rounds. On the
correct branch its empty completion is permitted. Every other live constraint
has gained at least one position in \(A\leftarrow A\cup B\). Thus at most $d$
rounds are required, where $d$ is the maximum input arity. No implication
closure is expanded into the next public core.

Let \(A_*\) be the final set and let $Y$ be the closure of \(X\cap A_*\) in
the stored implication graph. Every implication holds on $X$, so \(Y\subseteq
X\). Each retired constraint keeps its original core, and on its petals it
sees an implication-closed subset of its old assignment. Step~2 says it still
holds. Every remaining constraint has all positions in \(A_*\). Thus $Y$ is
satisfying. Minimality implies \(X=Y\).

This proves the strong structural assertion that every minimal solution is
the closure of a subset of a linear core on a covering branch. In particular
long chains of consequences cost no further branching rounds. To expose the
actual variables use the singleton items \(\{v\}\) with tests

\[
\sum_{u\in A_*:\,u\leadsto v} x_u .
\]

Allow paths of length zero. Use a prime field of characteristic
$p>k$ throughout. Cap $k$ at the variable count. For $k\ge2$ find
$p\le2k$ by trial division, and otherwise use $p=2$. The Boolean
tests retain their truth tables, and at the hidden point each
displayed sum counts at most $k$ selected variables. Thus its
support is exactly $X$, with $O(\log(k+2))$ bits per field element.
Step~3 gives linear pools covering $X$.

Set all variables outside a pool to zero, expand the original constraints
into fixed-width clauses, and add a linear-size cardinality circuit.
Theorem~\ref{hyp:sat} for fixed width gives
\(2^{o(k)}\operatorname{poly}(N)\) on this branch at fixed outer rates. Split
the desired exponent over $d+1$ rounds in order after fixing earlier
constants. Interleave effective rates to obtain one deterministic algorithm.
Search uses the same SAT solver with successively fixed bits. Every yes
instance has a minimal solution of affordable weight.

\paragraph{Quantitative version.} In fact the exponent can be taken to be
\(O_\Gamma(k/\log^{c_\Gamma}(k+2))\) for a positive constant \(c_\Gamma\). To
see uniformity, take \(l=\lfloor k/J\rfloor\) and the batch threshold \(s=J\)
in every round for a slowly growing integer $J$. If the current core is at
most \(kJ^b\), the initial binomial dimension has \(\log M=O_{b,d}((k/J)\log
J)\). Thus one can take \(\rho=J^{-C(b,d)}\), so $H$ is polynomial in $J$.
The new core is still at most \(kJ^{b'}\) for some fixed exponent \(b'\)
depending on $b$ and $d$. The log of the batch-word count is
\(O_{b,d}((k/J)\log J+\log(k+2))\). Explicitly enumerating all intersections
for a batch costs \(2^{J^{O_{b,d}(1)}}\) times a fixed polynomial in $M$ and
the input. There are only $d+1$ rounds. Hence the final list size is at most
\(kJ^{B}\) for a fixed computable $B$. With \(J=\lfloor\log^\xi(k+2)\rfloor\)
for sufficiently small \(\xi>0\), \(J^B\le\log^{1/4}(k+2)\). The fixed-width
SAT bound from Theorem~\ref{hyp:sat}, part~1, then costs at most
\(2^{O_\Gamma(k\log\log(k+4)/\log^{1/4}(k+2))}\) times a polynomial. Take a
smaller positive exponent in the displayed quantitative claim to absorb the
logarithms. Finite small scales use direct search.

\bstep{F03}{5}{The negative algorithmic implication}

Assume some relation is not zero-valid, some relation is not Horn, and some
relation fails mergeability. They may differ. We give the details on
constants so the parameter bound counts all true auxiliary variables. The
construction adapts \cite[Lemmas~5--7]{labels:1}.

\step{Constants and equality} A nonempty non-zero-valid relation can force a
shared true bit \(z_1\). If all ones is allowed, identify all its positions.
Otherwise identify positions according to one accepted nonconstant tuple to
obtain a relation allowing 10 and forbidding 00 and 11. It either forces 10
or is disequality. In the latter case put \(z_1\) in the first position
against \(K+1\) fresh bits, with $K$ the final budget. In an affordable
assignment \(z_1=1\) and all fresh bits are zero.

Take a failed merge with \(\alpha,\beta,\gamma,\delta\) and
\(\sigma=\alpha\cap(\beta\cup\gamma)\) forbidden. Then
\(\beta\subsetneq\sigma\subsetneq\alpha\). Put \(z_1\) on \(\beta\), $x$ on
\(\sigma-\beta\), $y$ on the remaining positions. The resulting binary test
accepts 00 and forbids 10. Conjoin its transpose. The result allows either
just 00 or equality. Repeating it with \(K+1\) fresh partners forces a shared
zero bit \(z_0\) and costs no true bits. With positions outside \(\alpha\)
now fixed at \(z_0\), the same construction allows 11 too, giving equality
without private auxiliaries.

\step{Selectors} Use the core/petal form of a failed merge. Write
\(R'(v,w,x,y,z)\) by substituting \(v,w\) at the core positions of respective
patterns 10 and 01 under $a,b$ and fix the constant core coordinates. On the
petals substitute $x$ for \(U\cap V\), $y$ for \(U-V\), $z$ for \(V-U\), and
zero elsewhere. Some arguments may be ignored. It accepts

\[
10110,\quad 10000,\quad 01101,\quad 01000
\]

and forbids \(10100\).

If \(11101\) is accepted, the ternary test \(R'(1,z,x,y,z)\) on \(x,y,z\)
permits 000, 110, 101 and forbids 100. This implements a binary tree with the
first bit a parent, the others its children. A true parent forces some child
true, and either unique continuation works.

Otherwise the union of the accepted patterns 10000 and 01101 is forbidden. By
identifying the differing coordinates of this union witness one obtains a
binary test allowing 01 and 10 and forbidding 11. A non-Horn intersection
witness likewise gives a binary test allowing 01 and 10 and forbidding 00.
Their conjunction is disequality. Use two complementary direction bits
$v$,$w$ per tree level and at each branching use

\[
R'(v,w,x,y,z)\ \wedge\ R'(w,v,x,z,y).
\]

For either direction an inactive node and two inactive children are allowed,
and a true node needs a true child. Each prescribed unique continuation is
possible by choosing the corresponding direction. The same direction is
shared by all nodes on the level of this tree, so only one extra true bit per
level is necessary. No new bit is needed per relation application.

\step{Clique} Let $G$ be a simple graph on $n$ vertices. Set
$h=\lceil\log_2\max(2,n)\rceil$ and add isolated vertices to bring its order
to $2^h$. For a clique of size $t\ge2$ construct a binary tree of depth $2h$
for each ordered pair of distinct positions $i,j$. The variables in different
trees are distinct, even at roots that are forced to equal $z_1$. A leaf has
an address $(u,v)$ consisting of two vertex identifiers. Set its variable to
zero whenever $uv$ is a nonedge, including when $u=v$. The following
equalities synchronize separate variables. Each variable still contributes to
the cost.

\bpoint{$\circ$}{In trees \((i,j)\) and \((j,i)\) equate the leaves labeled \((u,v)\) and \((v,u)\) for every pair.}

\bpoint{$\circ$}{At depth $h$ the nodes are indexed by just the first ID. For all trees with first position $i$ equate corresponding depth-$h$ bits, for every ID.}

The budget separates the price of the root constant,
the levels and the direction bits,
\[
K=1+t(t-1)\bigl((2h+1)+2h\eta\bigr),
\]

where \(\eta=0\) for the ternary selector and 1 for the direction version.
The first unit pays for the shared true bit. Every tree requires one true
node at every level and, when applicable, one true direction per branching
level. Thus every affordable solution has exactly one root-to-leaf path per
tree. The middle levels agree on the choice for $i$, and the transposed
leaves ensure the second ID really is the choice for $j$. All these pairs are
edges. The converse sets precisely the paths and directions for a clique. The
size is polynomial in \(t+n\) and \(K=O(t^2\log(n+2))\). Using binary
addresses for both IDs inside the same tree avoids an extra logarithmic
factor for consistency.

An effective exponent \(g(K)=o(K)\) has a computable threshold above which
\(g(K)\le K/(C t^2)\) for an adequate constant $C$. The exponential factor
then costs only a fixed polynomial in $n$. Below that threshold its cost is
bounded by a computable function of $t$ only. Thus either version of the
posited algorithm gives the corresponding FPT algorithm for Clique.

\end{prooftext}
\clearpage
\unit{labels}{Minimum support over a finite alphabet}
\begingroup
\def\U{\mathcal U}
\def\E{\mathcal E}
\def\bits{\log_2}
\def\per{\operatorname{per}}
\def\supp{\operatorname{supp}}
\def\er{\mathbin{\triangleleft}}
\def\ov{\mathbin{\triangleright}}
\def\zer{\mathbf 0}
\def\dom{D}
\def\cx{\mathcal C}
\def\cla{\mathcal A}
\section{Small supports and logarithmic choices}\label{labels:s1}

Suppose a variable can stay off or take one of several paid labels.
When do local constraints force the possible locations of a small
solution into one polynomial-size set? We give two finite tests.
Failure of both tests constructs binary trees in which a single
path costs only its length. These trees encode arbitrary adjacency
tests between choices.

\begin{theorem}[A support dichotomy with labels]\label{labels:main}
Fix a finite alphabet and constraint language. Allow lists and
independent recoding of active labels at each occurrence, preserving
the off state as in Section~\ref{labels:s2}. For the minimum-support problem exactly
one of the following structural alternatives holds.
\begin{enumerate}
\item In polynomial time one can find a polynomial-size set containing
the support of every affordable solution minimal under erasing labels,
or certify infeasibility. At each fixed rate $\eps>0$ there are also
disjoint cases with $O_\eps(k+1)$ candidate variables per case,
generated in $O_\eps(2^{\eps k}N^c)$ time.
\item For every $h$ a unit-cost instance of optimum $O(h+1)$ has
$2^h$ distinct designated leaves, each occurring in some optimum.
Every optimum activates a single leaf. Moreover $t$-Clique on $n$
vertices reduces in polynomial time with budget
$O(t^2\log(n+2))$.
\end{enumerate}
Here $k$ is the cost budget, $N$ the input length and $c$ independent
of the rate. The first alternative holds if all tables
pass test E or all tables pass test M in
Section~\ref{labels:s3}. In every other case the
second holds. Neither structural construction
requires a fast SAT solver.
\end{theorem}

\paragraph{Algorithmic consequences.}
The first case gives a polynomial kernel preserving the optimum and
its multiplicity within budget. Theorem~\ref{hyp:sat} then gives
subexponential search and counting of optima. The second gives conditional lower bounds for
compression, Turing kernels and subexponential decision. The assumptions
are different and appear in Section~\ref{labels:s11}.

\paragraph{Graph applications.}
The same construction gives a classification for labelled vertex
deletion to every fixed proper infinite hereditary class specified
by finitely many forbidden induced graphs. Disjoint positive demands
of arbitrary lengths have a different boundary. They include deletion
to a forest on disjoint cycles. The last three sections develop the
demand result and explain the scope of the comparison.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}L{.57\linewidth}L{.34\linewidth}@{}}
\toprule
Problem family & Positive criterion\\
\midrule
Local constraints alone & All E or all M\\
Finite forbidden induced graphs & All M\\
Disjoint demands of arbitrary lengths & All pass increase\\
\bottomrule
\end{tabular}
\end{center}

\section{What the variables and constraints mean}\label{labels:s2}

Fix $D=\{0,1,\ldots,q\}$, $q\ge1$. A label is active if it is nonzero.
Each variable has a list of allowed values. Cost is zero for 0 and
a positive integer for any active label. Unit costs suffice throughout
the lower construction. Binary costs can vary by variable and label.
The question asks whether a satisfying assignment has total cost
at most $k$. An optimum within budget is a least-cost assignment
if one is affordable.

Fix a finite family $\Gamma$ of relations over $D$ of bounded arity.
Use arbitrary conjunctions, constants and repeated variables.
Each occurrence of a variable may read it through a map
$\pi:D\to D$ with $\pi(0)=0$ and $\pi(j)\ne0$ for every $j\ne0$.
Different occurrences may use different maps. A test may therefore
read the label, permute the active labels, or read just activity.

\boxtext{\lab{Which relations are allowed.}
This is an ordinary finite language after including all these
coordinate substitutions and unary lists. The classification is for
this expansion. The upper bounds apply even if substitutions are
restricted. The selector constructions use the freedom to recode.
Section~\ref{labels:s15} gives an example where this distinction matters.}

\paragraph{Notation.}
Write $\supp x$ for the nonzero positions of a word $x$ and
$x[S]$ for the full word setting all positions outside $S$ to zero.
Define
\[
    x\er y=x[\supp y],\qquad
    (x\ov y)_i=\begin{cases}x_i&x_i\ne0,\\y_i&x_i=0.\end{cases}
\]
Both operations keep the first word's label on a common active
position. The first keeps the intersection of supports, the second
the union. A solution is minimal under erasure if no proper subset
of its active positions gives a solution by keeping exactly those
labels and erasing the rest. Positive costs make every optimum minimal.

\paragraph{All cases are FPT.}
Start with no decisions fixed active and complete the rest by zero.
If a constraint or list fails, some still zero variable in it must
be active in any extending solution. Branch on that variable and
its allowed active label. The branching factor is fixed and every
step costs at least one. This also finds a least affordable solution
by retaining the best branch. It explains why the finer time scale
is of interest.

\section{Two tests on the original tables}\label{labels:s3}

Each test is imposed on every $R\in\Gamma$. Empty relations cause
no difficulty. An occurrence immediately rejects.

\paragraph{E. Erasure.}
For all $x,y\in R$ require $x\er y\in R$.

\paragraph{M. Merging.}
For any partition of the coordinates into a core and a remainder,
and words on the respective positions, require
\begin{equation}\label{labels:merge}
(a,U),(a,\zer),(b,V),(b,\zer)\in R
          \quad\Longrightarrow\quad (a,U\er V)\in R .
\end{equation}
Here $U\er V$ keeps the \emph{labels of $U$} on common active
coordinates even when $V$ uses different labels there.
For two symbols E is Horn closure and M is Boolean mergeability
in the core formulation of \cite{labels:1}. With lists, zero validity alone
does not trivialize an instance.

\boxtext{\lab{Decision rule.}
Use the positive side if all tables pass E or all tables pass M.
Otherwise apply the selector construction. One table can fail E
and a different table fail M. The failures need not coincide.}

A constraint can first be converted into a table on its distinct
variables. E and M are preserved. For M take all positions belonging
to a core variable, as well as constant positions, in the old core.
Erasing a variable erases all of its occurrences. A nonzero label
stays nonzero under every permitted map. This also proves preservation
of E. Unary lists pass both tests.

\paragraph{Examples.}
With alphabet $\{0,1,2\}$ take $R=\{00,11,12\}$. It passes E and M.
A Boolean encoding using one bit per nonzero value can lose this
property. The encodings of $11$ and $12$ intersect in the first
label alone, which is forbidden, and the empty word is allowed.
The classification concerns the original positions.

In contrast, the binary relation allowing every pair except $20$
fails both tests. Use $21$ and $10$ with empty core and obtain
the forbidden $20$. Choice of a label can force a second variable
to activate. For a mixed Boolean example take
$\{000,100,010,111\}$ and the binary OR relation. The first passes E
and fails M, the second passes M and fails E.

\section{Shrinking an assignment without changing labels}\label{labels:s4}

\paragraph{When all tables pass E.}
The feasible supports of each table are closed under intersection.
Start with no required variables. At a constraint, consider the
allowed rows whose supports contain the already required positions.
Reject if the list is empty. Add every position in the intersection
of their supports to the required set. Repeat until stable, also
processing unary lists. Reject if more than $k$ names are required.

The final set $A$ lies in the support of every solution. On each
constraint some allowed row has support exactly the required
positions there, by intersection closure and stability. Given any
solution $x$, erasing outside $A$ preserves its row by E applied
with that local row. Thus all minimal solutions already live on
$A$. Label consistency inside $A$ is checked later.

\paragraph{When all tables pass M.}
Fix a split into core $C$ and remainder $P$. For $i,j\in P$ record
$i\to j$ if in every row $(b,V)$ for which $(b,\zer)$ is allowed,
activity of $i$ implies activity of $j$. The implication uses neither
the actual core word nor the active labels.

\begin{lemma}[Shrinking with labels fixed]\label{labels:closed}
Suppose $(a,X),(a,\zer)$ are allowed and
$Y\subseteq\supp X$ is closed under these implications.
Then $(a,X[Y])$ is allowed.
\end{lemma}
\begin{proof}
For each $i\in Y$ and $j\in P-Y$, absence of $i\to j$ supplies
a witness $(b,V),(b,\zer)$ with $i$ active and $j$ off.
Starting from $(a,X)$, apply~\eqref{labels:merge} with these witnesses successively.
The resulting row on the remainder keeps $i$, has support inside
$Y$ and still uses the labels of $X$.

It remains to unite these surviving parts. Suppose the restrictions
of $X$ to $D_1,D_2$ are allowed at $a$. Their intersection is
allowed by~\eqref{labels:merge}. Enlarge the core by $D_1$. Apply~\eqref{labels:merge} to the rows
$(a,X)$ and $(a,X[D_2])$, using $(a,X[D_1])$ and
$(a,X[D_1\cap D_2])$ for their respective empty completions.
This gives exactly $D_1\cup D_2$ with the old labels. Repeated
union proves the claim. Conversely the claim implies~\eqref{labels:merge}, since
the intersection of two implication-closed supports is closed.
\end{proof}

\section{A small hitting set under hidden conditions}\label{labels:s5}

We give a finite-set argument that partitions the possible witnesses into disjoint cases.
A fact is an assertion about the label of a known variable. A word
specifies its set $T$ of true facts among $m$ possibilities.
Each item consists of a guard $g$ of at most $d$ facts and
a nonempty set $P$ of at most $d$ names, where $d\ge1$ is fixed.
The item is active if $g\subseteq T$. Assume at most $k$ active
sets $P$ are pairwise disjoint. Take $k\ge1$.

Choose an integer $r\ge1$. Begin with the family of all subsets of
at most $dr$ facts, including inconsistent subsets. Its size is $M$.
Set $s=2\lceil M^{1/r}\rceil$. At a node work with its remaining
family $\mathcal B$. Empty families are discarded. A guard is
eligible if it is contained in a member of $\mathcal B$.

\begin{enumerate}
\item If an eligible guard occurs in a fraction at most $1/s$
of the members, split on its actual truth. Record each answer and
retain exactly those members giving that answer in the child.
\item Otherwise greedily pack disjoint $P$ of eligible items.
If a maximal packing has at most $sk$ members, return the union
of its sets. It hits every eligible item and has size at most $dsk$.
\item If packing reaches $sk+1$, remove every member of $\mathcal B$
containing the guards of more than $k$ packed items. Count repeated
guards with their items. At least one member is removed by averaging.
Repeat.
\end{enumerate}

\paragraph{Why no relevant item is missed.}
Follow the answers given by a promised word. If $A$ is the union
of the guards answered yes, every initial member between $A$ and
$T$ survives. No negative answer excludes it. Every packed item it
activates is also active at $T$. A first $r$th yes is impossible,
since $|A|\le dr$ would still give a member, but at most
$M/s^r<1$ members could remain. Thus $A\cup g$ fits for every
actually active guard, proving eligibility. Distinct output paths
are separated by their recorded answers.

\paragraph{Two scales.}
For $r=1$ there is at most one output of polynomial size. No positive
frequency is small enough for step 1. For $m=O(k)$ and
$r=\max(1,\lfloor\delta k\rfloor)$, $s=O_\delta(1)$ and
$\log_2 M=O(\delta k\log(2/\delta)+1)$ with constants depending on
$d$ and the bound on $m/k$. Work is polynomial in $M$ and input
length with fixed degree, since all splits partition the members
and every pruning removes at least one.

For the estimate, if $dr\le m/2$ use
$M\le(em/(dr))^{dr}$, where $e$ is Euler's number.
Otherwise use $M\le2^m\le2^{2dr}$.
In either case $M^{1/r}$ stays bounded for fixed $\delta$.
All thresholds can be obtained by integer comparisons.

\section{From local implications to global pools}\label{labels:s6}

Assume M throughout. For the proof fix a minimal affordable
assignment $x$, unknown to the algorithm. Start with an empty
set $A$ and keep constraints live until retired. For a live constraint
take as core its positions already in $A$. If there is no remainder,
set it aside for final verification. Otherwise create an item on its
remaining names $P$ for each core word $a$ with $(a,\zer)$ forbidden.
The guard consists of the equalities to $a$ on the core.

Every active item must meet $\supp x-A$. Apply Section~\ref{labels:s5} to obtain a
hitting set $B$ on the branch of $x$. Retire each constraint whose
remainder misses $B$, storing the implications of Section~\ref{labels:s4} at the current
split. Its actual core word permits the empty remainder. Add $B$
to $A$. Each live constraint has gained a core position, so there
are at most $d$ rounds, where $d$ bounds arity including lists.

\begin{lemma}[The closure determines the support]\label{labels:forced}
Let $A_*$ be the final core. In the directed graph of stored
implications take $Y$ to be the vertices reachable from
$A_*\cap\supp x$, including zero-length paths. Then $Y=\supp x$.
\end{lemma}
\begin{proof}

All stored implications hold for $x$, so $Y\subseteq\supp x$.
Restrict $x$ to $Y$. Each retired constraint keeps its core word
and retains an implication-closed subset of the old remainder.
It is still satisfied by Section~\ref{labels:s4}. All other constraints have their
entire scope in $A_*$. Minimality gives equality.
\end{proof}

\paragraph{Expose the actual variables.}
For every $u\in A_*$ and reachable $v$, create a singleton item
$\{v\}$ for each possible active label at $u$, guarded by that
label. At most $k$ distinct singleton names are active. Apply Section~\ref{labels:s5}
once more. The returned set contains the whole support of $x$.
Keep all guard answers from every round for verification. They are
bounded-arity conditions, even when some names now lie outside
the returned set and will be set to zero.

\paragraph{Rates.}
Polynomial mode keeps each $A$ polynomial in $k+1$ by induction
over the fixed number of rounds. At fixed list rate choose
$\delta$ for each round after bounding the preceding core size.
The number of possible facts is at most $(q+1)|A|$. The new core
is still linear at that rate. Assign a sufficiently small fraction
of $\eps$ to each round to cover all work and leaves. This yields
the time in Section~\ref{labels:s1}. Zero budget is checked directly.

\section{Kernels, optimization and counting}\label{labels:s7}

\paragraph{A single kernel.}
Keep the polynomial pool and set everything else to zero. Reject
if the discovery procedure has no surviving case. In polynomial
mode there are no recorded split answers. Substitute constants,
deduplicate identical applications and cap label costs at $k+1$.
For $p$ remaining variables there are $O_\Gamma((p+1)^d)$ distinct
applications, with the constant also depending on the alphabet.
Encode any rejection by a fixed impossible unary list.
Extension by zero is unique, and every affordable optimum is minimal.
The kernel therefore preserves the optimum within budget and the
number of distinct labelled optima. Its size is polynomial in $k+1$.

\paragraph{One verification per case.}
For a linear pool use one Boolean bit per active label of each
remaining variable. All zero encodes inactivity. Enforce at most
one label per variable. Each local relation, list or recorded guard
answer is a fixed-size truth table, compiled by forbidding invalid
words. Every original assignment passes the answers on at most one
path. Every affordable minimum appears on exactly one. This last
conclusion is stronger than merely finding a pool for one witness.

\phantomsection\label{labels:digits}\lab{Binary prices.}
At unit cost a linear number of Boolean gates can add the bits
with a balanced tree of adders. With positive prices cap at $k+1$.
Write each in a constant number of digits to a power-of-two base
of order $\sqrt{k+2}$. Separately for each digit position group
the bits by their digit and count each group. These counters together
use linear gate count. There are $O(\sqrt{k+2})$ groups per position.
Multiply the counters by their fixed contributions and sum in
$O(\sqrt{k+2}\log^2(k+2))=O(k+1)$ further gates. The implicit
constants may depend on the list rate. Encode every gate by its
truth table for a unique extension. Compare with a prescribed cost.

\boxtext{\lab{Counting the assignments.}
Use exact fixed-width counting from Theorem~\ref{hyp:sat},
part~1. This supplies the bound in~\cite[Assumption~4.5]{after}.
Deduplicate clauses first. The solver then sees $O_\eps(k+1)$ bits
and polynomially many clauses in $k+1$. Try costs through $k$
and add counts at the first feasible value. Pin bits successively
to recover a witness. Running decreasing effective rates in parallel
by dovetailing gives $2^{o(k)}N^{O(1)}$ time.}

The polynomial kernel does not call the counting algorithm.
The argument makes no claim about counting all nonminimal solutions
or requiring exactly $k$ active variables.

\section{Turning failures into binary choices}\label{labels:s8}

Assume E fails in some relation and M fails in a possibly different
relation. All labels in the construction have unit cost.
A flag has list $\{0,1\}$. A compulsory choice of mode has list
$\{1,2\}$ and is used only when two different active labels exist.
A coordinate controlled by a flag reads 0 when off and any designated
nonzero symbol when on. A mode can supply any prescribed pair of
nonzero symbols by a coordinate map. All other positive inputs of
that map may be sent to its first positive output.

\paragraph{Forcing at least one of two flags.}
Let $x,y$ witness failure of E. Split their supports into common
positions $I$ and the two exclusive parts $J,H$. Common positions
read either the common part of $x$ or that of $y$ using one mode,
or constants when equal. Exclusive parts read their original
positive entries controlled by flags $v,w$. Other coordinates
are zero. We need acceptance of $10,01$ and rejection of $00$.

If both $x[I],y[I]$ are forbidden, this application already works.
Otherwise $x[I]$ is forbidden and $y[I]$ is allowed. Keep $H$ zero.
Use $v$ on $J$ and repeat with $w$ on $J$ and the two mode readings
interchanged. Both flags off would try $x[I]$ once. With a single
flag on, make its copy read $x$ and the other read $y[I]$.
The same compulsory mode is shared by the two applications.

\paragraph{Forbidding both flags.}
Whenever $x,y$ are allowed and $x\ov y$ is forbidden, use the
same split. We need acceptance of $10,01$ and rejection of $11$.
If $y\ov x$ is also forbidden, use the first construction with the
two exclusive parts controlled by $v,w$. Otherwise fix $J$ on and
use $v$ on $H$. Repeat with $w$ on $H$ and the mode readings
interchanged. Two flags on would try the forbidden union once.
One on can use $y\ov x$ there and $x$ on the other copy.
Each construction uses at most one compulsory mode.

\boxtext{\lab{Paying for control.}
Together the two tests force exactly one of $v,w$. They use
independent compulsory modes. Their total cost is a fixed constant
in either orientation. We use this device at most once per level
of a tree. No helper is paid separately at every node.}

\section{The selector at a single node}\label{labels:s9}

Take a failure of M in~\eqref{labels:merge}. Denote the four allowed rows by
$\alpha=(a,U)$, $\beta=(a,\zer)$, $\gamma=(b,V)$ and
$\delta=(b,\zer)$. Partition the active remainder into
\[
 I=\supp U\cap\supp V,\quad J=\supp U-\supp V,\quad
 H=\supp V-\supp U.
\]
Both $I$ and $J$ are nonempty since the forbidden row
$(a,U[I])$ differs from $\beta$ and $\alpha$. Keep all other
remainder coordinates at zero.

\paragraph{Activity equality for free.}
Fix the core to $a$. Let one variable on $I$ read the labels of $U$
when active and another on $J$ do the same. Leave $H$ off.
This accepts statuses $00,11$ and forbids $10$. Conjoin the reverse
test to equate activities without equating labels or adding variables.

\paragraph{The three node cases.}
The parent $p$ may choose either of two active labels. On $I$ read
$U[I]$ in the first mode and $V[I]$ in the second. Inactivity gives
zero. If these words agree one active input suffices. The left and
right children control $J$ and $H$ through activity only, with labels
from $U$ and $V$, respectively.

\begin{enumerate}
\item If $(a,V[I])$ is allowed, use core $a$ and leave $H$ off.
Use one copy with the left child on $J$ and a second copy with
the right child on $J$, swapping the parent's two label readings.
An active parent with no active child tries the forbidden row once.
Either single continuation uses $\alpha$ and $(a,V[I])$.
\item Otherwise both common-only rows at $a$ are forbidden.
If $\beta\ov\gamma$ is allowed, use one copy. Keep the nonzero
positions of $a$ fixed and control the extra core positions of $b$
by the right child. The left continuation uses $\alpha$, the right
uses $\beta\ov\gamma$. Neither common-only row works.
\item In the remaining case $\beta\ov\gamma$ is forbidden.
Apply Section~\ref{labels:s8} to $\beta,\gamma$ for the second flag test and
the failed E witness for the first. Use the resulting direction
at the entire level as described next.
\end{enumerate}

In cases 1 and 2 the all-off node is always legal. Both constructions
allow the chosen child to choose its own active label at the next step.

\boxtext{\lab{A binary table that branches.}
For the relation forbidding just $20$, use the parent in the first
position of two copies. Keep its labels in the first copy and swap
1 with 2 in the second. Use separate children in the second
positions. An active parent forces the left child if labelled 2,
the right child if labelled 1. An inactive parent permits both
children to stay off. This is case 1 in two coordinates.}

\section{Sharing a direction across a level}\label{labels:s10}

In case 3 one flag pair chooses between two core words. A coordinate
active in just one core can be controlled by the corresponding flag.
Common active positions need attention when the two labels differ.
Let $b'$ agree with $b$ except that every position active in both
uses the label of $a$.

\paragraph{Synchronizing support and label.}
If both $(b',\zer)$ and $(b',V)$ are allowed, use $a,b'$ for the
two directions. Common labels are now constants. Otherwise choose
$y$ from $\delta,\gamma$ whose corresponding modified row is
forbidden. Apply the original relation to a switch between $\beta$
and $y$. Positions exclusive to either row use the corresponding
flag. Common active positions use a compulsory mode $z$, reading
their labels from $\beta,y$ in that order. The two matched settings
are allowed. Choosing the support of $y$ with the labels of $\beta$
on the intersection is forbidden. Repeat the test swapping the
two flags and both readings of $z$. This excludes the other mismatch.
Thus the level can now supply $a,b$ exactly and can reverse their roles.
Write $\widetilde b$ for the available second word in either case.

\paragraph{Two copies per node.}
In the first copy use $J$ for the left child, $H$ for the right.
In the other copy swap the children and reverse the parent's label
readings. The level controls the two cores in opposite orders.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}llll@{}}
\toprule
Direction & Parent reading & First copy & Second copy\\
\midrule
Left & First & $(a,U)$ & $(\widetilde b,V)$\\
Right & Second & $(\widetilde b,V)$ & $(a,U)$\\
Either, all off & Off & \multicolumn{2}{l}{Empty remainder at both cores}\\
\bottomrule
\end{tabular}
\end{center}
With no active child, an active parent must fail at the $a$ copy.
Every intended path can be realized. Only the active node of each
level needs its direction, while all other nodes use the all-off row.

\boxtext{\lab{Cost.}
Use a full binary tree of depth $h$ with root required active.
Let $c$ count the compulsory payments per internal level, including
one for the flag pair when used. Here $0\le c\le4$.
Every solution costs at least $h+1+ch$. Every chosen leaf attains
this cost. Equality forces exactly one active path.}

\begin{center}
\begin{tikzpicture}[x=.56cm,y=.54cm,
  site/.style={circle,inner sep=0pt,minimum size=6pt,fill=white,draw=slate},
  on/.style={site,draw=teal,fill=teal}]
\foreach \a/\b/\c in {0/-2/2,-2/-3/-1,2/1/3}
  {\pgfmathtruncatemacro{\k}{ifthenelse(\a==0,0,1)}
   \draw[ruleblue] (\a,-\k)--(\b,{-\k-1}) (\a,-\k)--(\c,{-\k-1});}
\draw[teal,very thick] (0,0)--(-2,-1)--(-1,-2);
\foreach \x/\y in {2/-1,-3/-2,1/-2,3/-2} \node[site] at (\x,\y) {};
\foreach \x/\y in {0/0,-2/-1,-1/-2} \node[on] at (\x,\y) {};
\node[anchor=west,text=ink,font=\small] at (4,0) {First direction selects left};
\node[anchor=west,text=ink,font=\small] at (4,-1) {Second direction selects right};
\node[anchor=west,text=teal,font=\small] at (4,-2) {One active leaf among four};
\end{tikzpicture}
\end{center}

\section{What one reduction buys}\label{labels:s11}

For $t$-Clique on a simple $n$-vertex graph take $2\le t\le n$.
Set $h=\lceil\log_2 n\rceil$, padding by isolated vertices.
For each ordered pair of positions $i\ne j$ use a separate
depth-$2h$ tree. A leaf address $(u,v)$ specifies two $h$-bit
vertex names. Forbid leaves whose ordered pair is a nonedge, including
equal endpoints. Keep every tree variable physically distinct.

Use equality of activities from Section~\ref{labels:s9} to synchronize the middle
nodes with the same address in all trees starting at $i$.
Tie the leaf $(u,v)$ in tree $(i,j)$ to $(v,u)$ in tree $(j,i)$.
Use budget
\[
                       k=t(t-1)(2h+1+2hc).
\]
The lower bound in every tree must be tight. The middle levels
select one vertex per position. The transposed leaves force the
second endpoint to be the vertex selected at the other position.
Conversely a clique prescribes consistent paths at exactly the
budget. The construction is polynomial and uses unit costs.
This extends the paired-tree construction in the Boolean reduction of Section~\ref{module:F03}.

\begin{corollary}[The three implications]\label{labels:hard}
In the second case of Theorem~\ref{labels:main},
effective deterministic $2^{o(k)}N^{O(1)}$ decision
implies $\fastbar$. Deterministic polynomial
compression implies $\compbar$ under~\cite[Theorem~3]{fg}.
A polynomial Turing kernel gives one for Clique at
parameter $t\lceil\log_2(n+2)\rceil$.
\end{corollary}
\begin{proof}
The exact cost above is $O(t^2\log(n+2))$. The
construction has polynomial order, and the target
has direct NP verification by the original label
tables. Apply Lemma~\ref{hard:lemma} and
Corollary~\ref{hard:turing}.
\end{proof}

\paragraph{Unconditional separation.}
A single tree needs $2^h$ names across its optima. Pools of size
$O(k+1)$ covering all of them number at least $2^h/O(h+1)$.
This rules out the first structural alternative directly. It does
not by itself preclude an arbitrary encoding or a pool for one optimum.

\section{Labelled vertex deletion}\label{labels:s12}

Fix a proper infinite hereditary class $\cx$ with finitely many
minimal forbidden induced graphs. Give each input vertex a label
in $D$ with a list and price as in Section~\ref{labels:s2}. Delete exactly the
active vertices. Impose the same local constraints on the original
labels. No independent variables are needed. An optimum counts the
entire assignment of labels, including those at deleted vertices.

\begin{theorem}[Labelled deletion with bounded obstructions]\label{labels:graph}
If all tables pass M, there is a polynomial kernel preserving
the affordable optimum and its multiplicity, and the Section~\ref{labels:s7}
subexponential consequences. If M fails, all three consequences of
Section~\ref{labels:s11} follow. This applies for example to deletion to an edgeless
graph, to a cluster graph, to a split graph or to a cograph.
\end{theorem}

\paragraph{Positive case.}
For each occurrence of a forbidden graph require a nonzero label
at some vertex. These are bounded-arity positive clauses on activity
and pass M. Indeed an allowed empty remainder means the core already
supplies the hit. Use Sections~\ref{labels:s5}--\ref{labels:s7} with these clauses. To return a graph
kernel, keep the pool and for each distinct intersection of the pool
with a forbidden occurrence retain all vertices of one such occurrence.
Only polynomially many intersections exist. Pin retained outside
vertices to zero and substitute zero elsewhere in the local rules.
Every original obstruction still has a representative with the same
hit test. Taking an induced subgraph creates no new induced occurrence.
The extra pins have unique values.

\paragraph{A binary positive clause inside the graph.}
We prove the required two-variable implication directly. By Ramsey's theorem and
heredity, after complementation if necessary the class contains all
edgeless graphs. Among graphs outside the class choose $F$ minimizing
first its maximum component order $h$, then its number $s$ of such
largest components. We have $h\ge2$. Let $H$ be one largest component.

Keep one protected copy of $F-H$. For each needed disjoint OR pair
use a fresh copy of $H$ with the two flags at two vertices and
all other vertices protected. All remaining variables are isolates.
An unhit pair retains an induced $F$. If all are hit, at most $s-1$
components of order $h$ remain and none is larger. The graph belongs
to the class by the choice of $F$. Complement back when necessary.
This supplies the first test of Section~\ref{labels:s8} whenever required, once per level.
It removes the need for a failed E table in the graph reduction.

\paragraph{An example of the boundary.}
Ordinary equality on activity passes M, since erasing both or
neither preserves equality. Thus even arbitrary equality links
between deletion decisions preserve the upper bounds here.
Section~\ref{labels:s14} shows how these same links encode Clique once the
obstructions can be disjoint cycles of arbitrary length.

\section{Disjoint demands of arbitrary size}\label{labels:s13}

Add a list of pairwise disjoint sets of variables. Require at least
one active variable in each. Overlap with the local constraints is
unrestricted. Write $x\preceq y$ when $x$ is obtained from $y$ by
erasing positions. For a zero position $i$ write $x[i:a]$ for the
word setting it to $a\ne0$.

\begin{theorem}[Labelled deletion with disjoint demands]\label{labels:demands}
For each $R$, whenever $x\preceq y$ are allowed with $x_i=0$ and
$y_i=a\ne0$, require $w[i:a]\in R$ for every allowed $w$ with
$w_i=0$. Passing gives a polynomial decision kernel preserving
the optimum and subexponential search by Theorem~\ref{hyp:sat}.
Failure gives the reductions of Section~\ref{labels:s11}.
\end{theorem}

Call this the \emph{increase test}. To verify it
suffices to record all pairs $(i,a)$ obtainable by
such an increase and check that setting $i$ to $a$
is always permitted from a zero at $i$.

This test is preserved under the substitutions in Section~\ref{labels:s2}. A newly
active variable turns on all its positions. Each individual addition
is permitted by the original pair of rows and the additions can be
made successively. The test implies M by adding the common positions
one at a time to the allowed empty remainder.

\paragraph{Upper bound.}
Reject empty demands or more than $k$ demands. Perform the rounds
of Section~\ref{labels:s6} on the local constraints including unary lists, omitting
the final reachability step. Follow any optimum. For each retired
constraint its earlier core with the remainder off was allowed.
Every active label that the optimum uses in this remainder is
therefore freely addable to any allowed row with that position off.
Consequently the restriction to the final core $A_*$ satisfies all
local constraints. Restore the retained remainder labels successively
to see this. Every active label outside $A_*$ in the optimum is
freely addable in all of its local occurrences.

For each demand keep one cheapest freely addable outside choice of
variable and label, if one exists. For a demand unmet in $A_*$ this
replaces an outside payment at no increase in cost. Disjointness
ensures that the replacements use different names. Keep only the
core and these representatives and substitute zero elsewhere.
The remaining demands use total length at most the pool size.
They can be checked by a linear number of OR gates. This proves
the positive statements. Multiplicity can change, since one long
demand can already have an arbitrary number of cost-one optima.

\paragraph{Graph version.}
Realize a demand by a cycle with one vertex per name, adding protected
vertices to reach length at least three. Use isolates elsewhere.
This gives the same classification for deletion to a forest on a
disjoint union of cycles and isolates. For the kernel, rewrite
each surviving short demand as a new cycle, padding to length
three again. Each other retained variable is one isolate.

\section{Why a failed increase suffices}\label{labels:s14}

Take $x\preceq y$ and $w$ witnessing failure in Section~\ref{labels:s13},
with $y_i=a$. Use flags for options. We give both constructions
because label disagreements can obstruct a literal Boolean switch.

\paragraph{If $x[i:a]$ is forbidden.}
Fix the old active entries of $x$, read activity of a first flag at
$i$ as $a$, and use a second flag on all other new entries of $y$.
This gives $00,11$ and excludes $10$. With its transpose this realizes
activity equality. Construct a list of vertex options for each of $t$
positions and a list of oriented edge options for each pair. Require
a hit on each list. For each comparison of a vertex name with its
copy on an edge, and each bit, require two further positive demands
\[
 (\text{vertex bit 0 or edge bit 1}),\qquad
 (\text{vertex bit 1 or edge bit 0}).
\]
Each alternative means all options of that type. Give every occurrence
a fresh flag and equate copies of each option. Now the demands are
disjoint. With $h$-bit names each vertex option costs $1+(t-1)h$
and each edge option $1+2h$. Budget exactly the sum of one payment
per list. Each comparison now forces identical names.

\paragraph{If $x[i:a]$ is allowed.}
We need a switch with two rows, each accepting zero at $i$,
and only the first accepting $a$. Replace the common active labels
of $w$ by those of $x$ to get $w'$.
\begin{itemize}
\item If $w'$ is forbidden, synchronize the support choice between
$x,w$ with their active labels using the two tests of Section~\ref{labels:s10}.
\item If $w'$ is allowed but $w'[i:a]$ is forbidden, switch between
$x,w'$ with a pair of complementary flags and fixed common labels.
\item Otherwise switch between $w',w$ by one compulsory label mode.
Their supports agree.
\end{itemize}

For each vertex position and bit use a separate switch. Each flag
pair has its own two-element demand. For each pair of positions
make a disjoint demand on its oriented edge options. At each option
require permission at all $2h$ endpoint bits by the above switch,
reversing its readings for the other bit. Budget one payment per
demand and one per compulsory mode. Tightness forces complementary
flags and a single edge per pair. The switches agree exactly on
cliques. Both reductions have cost $O(t^2\log(n+2))$. Empty lists
can be handled by a fixed impossible instance.

\closingpiece{295pt}
\section{Scope, checks and sources}\label{labels:s15}

\paragraph{Why the reading convention matters.}
Over $\{0,1,2\}$ forbid just $20$ on two variables. Without recodings
and at unit cost, replace 2 by 1 anywhere the list allows both.
This preserves every constraint, since only 2 can trigger a requirement
and either active value satisfies one. What remains is implication
closure on active sites, starting with the forced ones. The recoded
problem can swap 1 and 2 in a second occurrence and forces a choice
between children. Thus a failure in the expanded language does not
establish hardness for every sublanguage. The exact-cardinality
question of \cite{labels:10} is separate.

\paragraph{Finite checks.}
The companion programs enumerate the permitted settings of every
compiled node and controller. They check equality, cost, an all-off
node and both directed continuations, with either active child label.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrrr@{}}
\toprule
Single tables & Pass E & Pass M only & Fail both\\
\midrule
Boolean, arity three & 122 & 96 & 38\\
Three symbols, arity two & 168 & 192 & 152\\
Boolean, arity four & 4960 & 12238 & 48338\\
\bottomrule
\end{tabular}
\end{center}
Also checked were 4000 sampled tables, 1120 comparisons with direct
weighted search on 560 instances, a forced rare-guard split,
4368 tests of the increase criterion, 640 replacement comparisons
and 840 comparisons of synchronized paths with ordered clique counts.
These checks do not verify asymptotic claims. No priority claim is made.
\endgroup
\clearpage
\unit{degreeside}{Feedback vertex sets of bounded induced degree}
\begingroup
\def\U{\mathcal U}
\def\E{\mathcal E}
\def\bits{\log_2}
\def\per{\operatorname{per}}
\def\D{\mathcal D}
\def\A{\mathcal A}
\def\reg{\mathsf{Reg}}
\def\homc{\operatorname{hom}}
\def\supp{\operatorname{supp}}
\def\ind{\operatorname{ind}}
\def\occ{\operatorname{occ}}
\section{Feedback sets of bounded degree}\label{degreeside:s1}

Let $\D$ be a fixed hereditary graph class of bounded maximum
degree, recognizable in polynomial time. On a simple graph $G$
with budget $k$, find a set $X$ such that
\[
          |X|\le k,\qquad G-X\text{ is a forest},\qquad G[X]\in\D.
\]
The bound is on the graph induced by deleted vertices. The input
graph may be arbitrarily dense. All vertices cost one.
The pool construction of Sections~\ref{fvsside:s3}--\ref{fvsside:s8} gives a polynomial kernel whenever
$\D$ contains all edgeless graphs. Otherwise bounded degree bounds
the size of every member by greedy independent set selection,
so direct enumeration is polynomial. We ask when one can obtain
$2^{o(k)}\poly(N)$ time, where $N$ is the full input length.

\begin{theorem}[Feedback sets with a degree bound]\label{deg:positive}
There are deterministic linear-size candidate pools at arbitrarily
small fixed exponential rates, and subexponential
decision and search, in each of the following cases.
\begin{itemize}
\item Maximum degree at most a fixed $d$ and the deleted graph
must be a forest. Fixed finite-state tests on rooted trees
are allowed if the resulting graph class is hereditary.
\item Maximum degree at most two and any fixed finite list of
forbidden induced subgraphs, including disconnected patterns.
\item The certificate conditions in Section~\ref{degreeside:s4}, including every
hereditary polynomial-time test at maximum degree one.
\end{itemize}
Only the final verification in Section~\ref{degreeside:s6}
uses Boolean contraction.
\end{theorem}

\paragraph{The general question.}
We give two equivalences. For finite forbidden lists, it suffices
to solve one fixed six-vertex induced obstruction together with
a constant degree cap, for every fixed cap. For arbitrary
polynomial-time recognizable restrictions, one additional
polynomial-time test on a word of integers suffices.
Neither equivalence supplies the missing general algorithm.

\paragraph{A concrete test at degree three.}
Already a fixed finite forbidden family at maximum degree three
captures spanning subgraph isomorphism with subcubic patterns.
The reduction has linear budget and preserves the number of
embeddings. This implication is independent of any running-time
conjecture. Section~\ref{degreeside:s15} describes the graphs.

\section{Two equivalent selection problems}\label{degreeside:s2}

\paragraph{Records.}
Take $n\ge2$ names, letters in $\{0,\ldots,n-1\}$, and at most $n$
lists of records. Each record specifies one letter at each of
at most $w$ distinct names. Choose exactly one record per list.
Each name may occur in at most $b$ chosen records and all these
records must give it the same letter. Here $w,b\ge1$ are fixed.
Unused names can take any letter. Empty records are allowed.
One can pad with unused names. There are only polynomially many
distinct records for fixed $w$. This is related to exact covering
with colors \cite{degreeside:2}, with an explicit bound on the number of uses.

\paragraph{An additional test.}
In the second version a fixed polynomial-time predicate $R$ must
accept the entire word of $n$ letters, including the completion of
unused names. In symbols, if $\mathcal L_i$
are the lists and a record is a partial map, the
second problem asks for $r_i\in\mathcal L_i$ and
$z\in\{0,\ldots,n-1\}^n$ satisfying
\[
        r_i\subseteq z\quad\text{for all }i,\qquad
        \sum_i [v\in\operatorname{dom}(r_i)]\le b
                   \quad\text{for every }v,\qquad R(z)=1 .
\]
For the first problem omit the last test. The
predicate is part of the problem definition.
It is the same at every input length.

\begin{theorem}[Selecting records at bounded load]\label{deg:equiv}
Consider effective deterministic subexponential decision, with
scale $k$ for feedback sets and $n$ for records. Use fixed
polynomial factors in the input length.
\begin{enumerate}
\item These three assertions are equivalent.
\begin{itemize}
\item Every fixed bounded-degree hereditary restriction given
by finitely many forbidden induced subgraphs admits this rate.
\item For each fixed $\Delta\ge4$ it holds for maximum degree
$\Delta$ with the single additional pattern in Section~\ref{degreeside:s11} forbidden.
\item It holds for records at every fixed $w,b$.
\end{itemize}
\item The assertion for \emph{all} fixed polynomial-time recognizable
bounded-degree hereditary restrictions is equivalent to the record
assertion for every fixed $w,b,R$ in the second version.
\end{enumerate}
These equivalences use no tensor contraction premise.
\end{theorem}

The maximum degree condition itself is a finite forbidden induced
list. Forbid all graphs of order $\Delta+2$ with a universal vertex.
The degrees in the record-to-graph reduction may depend on $w,b$.
In particular the first equivalence does not assert completeness of
the degree-four case alone. Sections~\ref{degreeside:s8}--\ref{degreeside:s10} give the graph-to-record
direction and Sections~\ref{degreeside:s11}--\ref{degreeside:s14} give the converse.

\paragraph{A small example.}
One list offers the two records $(x=0,y=1)$ and $(x=1,y=0)$.
A second requires $(y=0)$. With load bound two there is one
consistent selection. With load bound one there is none. Both the
names mentioned and the letters written can vary between records.

\section{What a forest allows us to expose}\label{degreeside:s3}

Use the preparation of Sections~\ref{fvsside:s3}
and~\ref{fvsside:s4}. At $k\ge1$ start with the
ordinary feedback vertex set $A$ of size at most
$2k$ obtained by~\cite{fvsside:7}, rejecting an
overrun. For a fixed minimal solution $X$ a site
is held if outside $X$. Let $Z$ be the selected
forest vertices after closing under lowest common
ancestors, and put $B=A\cup Z$. Here is the
precise information we use from that preparation.
\begin{enumerate}
\item Each tree $C$ of $G-B$ has at most two
contact edges to $Z$ and at most one to held
members of $A$. Count edges even when their tips
coincide.
\item There are at most $k+|B|$ trees with two
or more held contacts. An edge in one of these
trees' contact lists has a second held contact
as witness. Use the two outside survival bits
as a guard on its identifier. At most
$3(k+|B|)$ distinct identifiers are active.
\end{enumerate}
Apply Lemma~\ref{fvsside:cover} to the singletons
in the second step. At every fixed rate the boundary
and the list of possible identifiers are linear
on the covering branch. There is also one polynomial
set of identifiers at the preprocessing scale.
Zero budget is handled by recognition.

\section{The positive theorem and its certificates}\label{degreeside:s4}

Fix the degree bound $d$. The following is a sufficient description
of $\D$ among graphs of degree at most $d$. Each accepted graph
has a certificate of this form, and a graph with such a certificate
must belong to $\D$.

\begin{enumerate}
\item One may remove whole connected components of at most a fixed
size $a$, recording their isomorphism types with multiplicity.
Allow only specified types for this step.
\item On the remaining graph put a finite state at each vertex and
a pair of finite labels on the ends of each edge, with fixed
allowed edge combinations. Check at each vertex its state and
the multiset of incident labels. An edge may additionally be
marked for any subset of a fixed number of forest tests. The
marked edges of each test must form a forest.
\item Allow a fixed polynomial-time predicate on the counts of
the removed types, vertex states and edge types. The number of
counters is fixed. Endpoint information needed to check an edge,
including vertex states, can be copied into its labels.
\end{enumerate}

\paragraph{Examples.}
Mark every edge for one forest test to require a forest.
For rooted tree tests direct every edge toward the root and allow
at most one outgoing edge at each vertex. A tree then has exactly
one sink. Bottom-up finite-state transitions can be checked by
sending the child state on its outgoing edge. Without the acyclicity
test this same orientation condition characterizes at most one
cycle per component. Proper coloring with a fixed number of colors
can be checked directly. At maximum degree one the numbers of
vertices and edges determine the graph up to isomorphism.

\paragraph{Independent positions in one tree.}
By Lemma~\ref{fvsside:private} an essential
purchase has a path between two held contacts
on which it is the only purchase. Two purchases
in the same tree then lie on distinct open arms
of a three-tip tree. In particular they are
nonadjacent.

For each listed component and each proposed set $L$ of two or three
held contacts, use separate slots for the median and open arms,
or one slot for the two-contact path. On the true layout, changing
the position inside an occupied slot preserves every pair separation.
If the tips repeat, omit empty arms. Section~\ref{degreeside:s5} limits the number of
layouts considered.

\section{Keeping a representative selection}\label{degreeside:s5}

Apply Lemma~\ref{fvsside:cover} to layout singletons as in
Section~\ref{fvsside:s4}. Each $L$ has at most one edge to $A$
and two to $Z$. Its guard requires the outside ends to be held,
at most three facts. At most four layouts per marked tree pass.
Apply the lemma also to boundary edges, each guarded by deletion
of both ends. At most $dk/2$ are active. In both calls the
number of facts and the packing bound are $O(k)$.

\paragraph{Objects to be selected.}
The public identifiers are boundary vertices, exposed boundary
edges, and slots. Each occurs at most once in a real selection.
A chosen slot supplies one actual vertex $v$ and the whole star
from it to
\[
                     Q_v=(N(v)\cap B)-\{\text{ends in }B\text{ of }L\}.
\]
Ignore options with $|Q_v|>d$. On the true layout these are exactly
its deleted boundary neighbors. Include one object for each
chosen boundary vertex and one for each present boundary edge.
Use the abstract slot name for its chosen vertex in the graph
of forest tests. The slot order and all edge endpoints are public.

\paragraph{Items and signatures.}
For the large part of the certificate take one item per object
and possible decoration. Record its identifier, vertex state if
applicable, and its contributions to incident label counts at
each endpoint and global counts. Include the marked edges in
the appropriate test graphs. For a removed small component,
bundle \emph{all} its objects into one item. Enumerate these
items of bounded size with both ends of each edge present.
Slots and boundary vertices in an item must name distinct
physical vertices. For their set $W$ require the claimed
edges to equal $E(G[W])$. Check and count the type of
$G[W]$, mark the identifiers small and omit the forest tests.

Each item contributes a bounded nonnegative vector on $O(k)$
coordinates, of bounded total sum. Include an item-count coordinate.
Preserve the exact sum, with disjoint identifiers, and independence
in all marked forests. This preserves the decorated boundary
incidences, the set of boundary edges, and which vertices belong
to removed components. Large items cannot attach to small vertices:
their recorded large incidences there are zero.

On the true selection the same slots remain occupied and the
boundary deletion set stays fixed. Each slot's star is real at the
new position. Distinct chosen slots within one tree are independent
by Section~\ref{degreeside:s4}. Thus the new certificate describes the actual deleted
graph. The surviving forest is preserved by the unchanged contact
pairs, up to irrelevant leaves.

\section{Small levels and verification}\label{degreeside:s6}

We prove the required selection property simultaneously in the forests. Work over
$\mathbb F_2$ in the exterior algebra on the disjoint union of
the vertices of the test graphs. Represent an edge $uv$ by
$e_u+e_v$. For an item use the wedge of its marked edge vectors,
taking 1 for an empty product. A product is nonzero precisely
for simultaneous forests, by the independence of forest incidence
columns. Use the same abstract endpoints for all choices at a slot.

Order item sets by the sum of distinct powers of two. Within each
signature keep a greedy basis of products in this order, requiring
disjoint identifiers. The first feasible realization of a signature
survives. If a subproduct was discarded, express it as a linear
combination of earlier ones and multiply by the complement.
The old identifier counts ensure disjointness under replacement.
Order is preserved. Thus every subset of a retained set is retained.

At level $j$ there are at most $\binom{O(k)+O(j)}{O(j)}$
possible signatures by bounded total sum, and the full space
through degree $O(j)$ on $O(k)$ basis names has the same form
of bound. Extend retained sets one item at a time, sort, and
eliminate. The heredity just proved ensures that every set needed
for the greedy bases occurs. For $r=\max(1,\lfloor\delta k\rfloor)$
the levels through $r$ thus take
$2^{O(\delta k\log(2/\delta)+1)}\poly(N)$ work. The level
bounds give~\eqref{lc:levels} for $K$ a sufficiently large
constant multiple of $k$ bounding the number of identifiers.
Lemma~\ref{lc:containers} at level $r$ now covers every retained
realization by linear lists at the same rate.

\paragraph{Final check.}
Use the linear item lists, retaining the original vertices they
mention. A bit per item selects it. Require disjoint identifiers.
Each physical vertex and edge may be claimed by at most one item,
using its item flags, and presence is their OR. This also handles
different proposed layouts that refer to the same physical site.
Require at most $k$ vertices and the degree bound on the claimed graph.
Each claimed edge must have both endpoints claimed. For every
input edge inside the pool require both endpoints claimed to imply
its edge claim, with unlisted claims false. Check the certificate's
incidence conditions, disallow large edge incidences at small
vertices, and try all polynomially many global totals. Gates
for counts and flags have linear total size. Dense clauses remain
of bounded width. Check $G-X$ and each marked forest by Section~\ref{fvsside:s9}, applying the signed forest test separately with disjoint
auxiliary bits. Given the primary choices the forest indicators
multiply. Sparsify before introducing signs.

\paragraph{Evaluation.}
Apply Theorem~\ref{ori:btc} with $\ell=1$, scale $O(k+1)$,
linear wire count, maximum degree $O((k+1)^{3/4})$ and
arithmetic modulo a power of two of $O(k+1)$ bits.
The local checks take polynomial time. Combine decreasing
fixed rates for subexponential decision and recover
witnesses by pinning.

The forest checks contribute zero or one after summation.
Choose the modulus larger than the number of primary assignments.
Thus cancellations are completed before testing any count for
positivity. The constants may depend on the chosen pool rate.

\section{Degree two and arbitrary finite patterns}\label{degreeside:s7}

A graph of maximum degree two is a union of paths and cycles.
Let $h\ge1$ bound the orders of the fixed forbidden induced
graphs. Put $M=2h+1$. Record the number of each component type
of order below $M$, the total number of vertices in the remaining
components and the number of remaining paths.
These statistics suffice even for disconnected forbidden graphs.

\paragraph{Proof by small homomorphism counts.}
For a connected graph $J$ of order at most $h$, fix a root.
All images of a homomorphism lie in the radius-$(h-1)$ ball
of the root image. At a vertex of a long cycle, or at least
$h-1$ steps from either endpoint of a long path, this ball
is the same rooted path. The exceptional vertices contribute
a fixed correction for each end of a long path. The number of
homomorphisms therefore follows from the recorded statistics
and the explicit small types.

For disconnected $J$ multiply over connected components.
For injectivity use inclusion-exclusion over pairs whose images
coincide. Each term is a homomorphism count of a quotient graph,
with loops giving zero. Finally use inclusion-exclusion on unwanted
edges at nonedges of a pattern. The number of induced embeddings
is zero exactly when the pattern is absent. All arithmetic involves
fixed pattern sizes.

\boxtext{\lab{Certifying the cutoff.}
Remove the small components as whole items in Section~\ref{degreeside:s5}.
Orient each remaining path or cycle with at most one incoming
and one outgoing edge per vertex. Use states $1,\ldots,2M-1$.
A step increases the state by one within the range, or resets to
1 from any state at least $M$. A source must start at 1 and a
sink must end at a state at least $M$. A path or cycle accepts
exactly the orders at least $M$. Every run between resets has
length in $[M,2M-1]$, and every length at least $M$ is a sum of
such lengths. Count sources to count long paths.}

Consequently Section~\ref{degreeside:s4} applies. This proof also works whenever
membership depends only on these statistics for a fixed cutoff.
It does not classify arbitrary hereditary classes of maximum
degree two. For instance one can specify an arbitrary efficiently
recognizable set of allowed cycle lengths and allow all paths.
The large-cycle count argument alone would lose that information.

\section{Reducing a graph to records}\label{degreeside:s8}

Return to a fixed hereditary $\D$ of maximum degree $d$.
For this direction we use only the combinatorial discovery on
Section~\ref{degreeside:s3}. Work on one branch with boundary $B$ and the listed
contact IDs. Also use Section~\ref{degreeside:s3} on edges inside $B$ with equal
deletion bits, using one guard per possible common bit.
There are $O(k)$ such edges in a solution: the held side is a
forest and the deleted side has degree at most $d$.

\paragraph{Eliminate all unlisted interactions.}
Use a deletion bit for each boundary vertex. On every unlisted
boundary edge force the bits to differ. For every unlisted contact
forbid its being held with any other contact of the same tree.
These are width-two clauses, including unit clauses when the
boundary name repeats. Apply the sparsification lemma \cite{fvsside:9}
at a sufficiently small rate on $O(k)$ bits. This gives a disjunction
of formulas with $O(k)$ literal incidences at that rate. Directly,
branch on a literal paired with at least $a$ different free variables.
The false branch forces all $a$, so paths on $m$ bits have at most
$m/a$ such branches and at most $m$ steps. For large fixed $a$
this costs $2^{O(m\log(a)/a)}$. Retain the pins at each leaf.
All direct costs below are polynomial per resulting formula.

For each tree with listed contacts introduce one variable with
a polynomial-size domain. Its value lists the exact subset $L$
of held listed contacts, of size at most three. Use one binary
constraint per listed contact to check this against its boundary
bit. When $|L|\le1$ require no internal deletion. Any unlisted
held edge can only occur in a tree with one held contact in total.
Trees without listed contacts need no variable.

\paragraph{Local data for $|L|\ge2$.}
In this case all held contacts are listed. Enumerate zero, one
or two independent interior deletions as in Section~\ref{degreeside:s4}. For each
deletion record its exact deleted neighborhood in $B$ by Section~\ref{degreeside:s5},
discarding degrees above $d$. Record which contact tips are deleted
and the partition of the other contacts by residual tree components.
Keep one realization per such description in a fixed order.
There are polynomially many distinct values in $k+1$, since
all lists, including $L$, are of fixed length over $O(k)$ names.
The enumeration over original vertices takes polynomial time
in $N$. Use two potential interior names per tree, including
unused names with an absent flag.

A minimal actual solution is expressible on a covering branch.
Conversely a consistent realization fixes the whole deleted graph,
even for an arbitrary global recognition test. No edge between two
selected interior names is possible. Section~\ref{degreeside:s9} verifies the survivor
and the consistency of the records.

\section{Verifying the two graphs with linear data}\label{degreeside:s9}

\paragraph{Surviving forest.}
Use one site for each held boundary vertex and at most three
connector sites per listed tree. Each named contact has three
possible links, to the connector for the class of its surviving
tip, or none if inactive. The local variable in Section~\ref{degreeside:s8} determines
these flags. Components with only one contact can be ignored.
Listed held boundary edges are added directly. All choices total
$O(k)$ possible links. Parallel links keep their separate identities.
Contracting surviving interior trees shows that acyclicity is
equivalent in both graphs.

Orient active edges, at most one outward per vertex, and strictly
increase an integer rank along each arrow. Integers through the
number of sites suffice. Orienting toward roots proves completeness.
In a cycle the outward restriction forces a directed cycle, which
the ranks exclude. Prefix counts enforce the outward bounds and
the original deletion budget. These are ordinary constraints of
constant arity on polynomial-size domains with $O(k)$ total
incidences, including constraints setting the activation flags.

\paragraph{Deleted graph.}
For each potential name $i$ guess its descriptor, an absent flag
or a sorted list of at most $d$ distinct other names.
Tie the presence flags and the interior descriptors to Section~\ref{degreeside:s8}.
A boundary descriptor may list another boundary name only along
a listed input edge. For every such input edge require adjacency
exactly when both ends are deleted. Forbid interior-to-interior
adjacency. We also need the following test for every declared
neighbor $j$:
\[
                  j\in R_i \quad\Longrightarrow\quad
                  j\text{ present and } i\in R_j .
\]
Here $R_i$ denotes the neighborhood in the descriptor. This
reciprocity excludes spurious boundary-to-interior edges.
There may be many choices for $j$, but each successful name
appears as a neighbor at most $d$ times.

\boxtext{\lab{Addressed queries.}
Give each descriptor a name with its own value and a record list
that writes the value. In a record for $i$, guess and write the
descriptors at each of its neighbors and check reciprocity
locally. Writing a neighbor means mentioning its name with
that guessed value. Agreement with its own list enforces the
answer. Repeated references within one record must coincide
and are written only once.}

\section{What information does the class need?}\label{degreeside:s10}

\paragraph{Finite forbidden lists.}
Take $h$ at least two and at least the largest forbidden order.
In each descriptor record, guess the descriptors in the radius-$h$
ball by following all adjacencies through depth $h-1$, deduplicating
names. Check that expansion is complete and write every guessed
descriptor. There are at most $1+d+\cdots+d^h$ such names.
The same bound applies to the number of lists reading any one
descriptor on a consistent solution, by reciprocity.

Compute the rooted homomorphism contributions of Section~\ref{degreeside:s7} locally
on these balls. Add them by chains of counters for the fixed
list of auxiliary graphs. The totals are polynomially bounded
and a final fixed-arity table evaluates the inclusion-exclusions.
An absent name contributes zero. All these tables are explicit.

\paragraph{Converting ordinary constraints.}
Use one list per relation, with an allowed tuple per record.
For a variable of high static occurrence use a copy per occurrence
and a chain of binary equalities. Connect the descriptor's own
list by one such link, keeping addressed reads on the original
names. Thus width and successful load are bounded by fixed
constants. The number of lists and names is $O_\eps(k+1)$.
Polynomial-size domains can be split into a constant number of
base-$n$ digits, preserving agreement by writing every digit
at each use. Use padding to take $n\ge k+2$ and large enough
for the lists and names. Fixed arities and digit counts can
be taken independent of the rates by using the actual number
of sites as a lower bound on $n$.

\paragraph{General polynomial-time restrictions.}
Keep just the reciprocity test of Section~\ref{degreeside:s9}. Write the ordered
array of adjacency descriptors in an initial segment of the
global word. Reserve its first letter for the number of potential
sites and $d+1$ letters per site for presence and neighbor IDs,
with zero padding. Use separate codes for absent and isolated.
Increase $n$ by a constant factor if needed. Each position has
a list that copies the corresponding value. A fixed predicate
reconstructs the graph, removes absent sites and calls the
recognizer of $\D$. It ignores the remaining letters.
Malformed descriptions are rejected.

For any fixed outer rate the calls have linear scale, so a
subexponential record algorithm suffices by interleaving rates.
Only existence is needed. Different branches may describe the
same solution.

\section{One pattern for checking equality}\label{degreeside:s11}

Let $H$ be the graph below, a triangle with two pendant paths
of lengths one and two at the same vertex. The additional graph
condition is that $G[X]$ is induced-$H$-free and has maximum
degree at most a fixed $\Delta\ge4$.

\begin{center}
\begin{tikzpicture}[x=.83cm,y=.68cm,
 dot/.style={circle,draw=ink,fill=white,minimum size=16pt,inner sep=1pt,font=\small},
 act/.style={circle,draw=teal,fill=pale,minimum size=16pt,inner sep=1pt,font=\small}]
\node[dot] (u) at (-1,1) {$u$};
\node[dot] (v) at (-1,-1) {$v$};
\node[act] (a) at (.65,0) {$A$};
\node[act] (p) at (2.5,1) {$P$};
\node[act] (q) at (2.5,-1) {$V$};
\node[dot] (z) at (4.35,1) {$B$};
\draw[ink] (u)--(a)--(v)--(u) (p)--(a)--(q) (p)--(z);
\draw[ochre,densely dashed] (q)--(z);
\node[anchor=west,align=left,font=\small,text=ink] at (5.3,0)
 {Solid edges give $H$.\\Adding the dashed edge\\restores agreement.};
\end{tikzpicture}
\end{center}

\paragraph{Enforcing the budget in an ordinary graph.}
Force a vertex by attaching two triangles with four private other
vertices. Make exactly one choice from a list of alternatives
by placing those vertices on a cycle. For a singleton use the
forcing construction. For two alternatives use two triangles
sharing their edge with distinct third vertices. Each such group
has minimum cost one. Use as budget $K$ the number of groups,
including the forced vertices. Our other edges are always incident
to at least one forced vertex. Hence a tight ordinary feedback set
takes all forced vertices and one real alternative per list, and
every such selection leaves a forest. There are no edges among
selected alternatives. Empty lists give direct negative answers.

\paragraph{One collection of positions and values.}
Take forced vertices $P_i$ for positions and $V_j$ for values.
For each $i$ choose one $A_{ij}$, adjacent to $P_i,V_j$ and to
two private forced vertices $u_i,v_i$ joined by an edge. These
last two vertices are common to the alternatives of $i$.
All other record choices use some position and value vertices
as neighbors. They have no edges to $A_{ij},u_i,v_i$, and the
position and value vertices are independent.

\boxtext{\lab{Equality test.}
If $A_{ij}$ is selected, $P_i$ and $V_j$ must have exactly the
same selected neighbors. Any different neighbor supplies $B$
in the figure, with the two arms interchangeable. In particular
different positions must take distinct values. Conversely equal
neighborhoods exclude $H$ centered at $A_{ij}$, since $u_i,v_i$
have degree two. The construction in Section~\ref{degreeside:s12} has no other triangles.}

\section{Fitting the values into linear space}\label{degreeside:s12}

There may be $n$ different letters at each of $n$ names.
Using separate markers per name and letter would cost $n^2$.
Instead represent a letter $c_i$ by two numbers
\[
       0\le a_i,b_i<2n,\qquad a_i+b_i\equiv c_i\pmod{2n}.
\]
For every word one can choose the $a_i$ all distinct and the $b_i$
all distinct. Greedily choose $a_i$ and compute $b_i$. At step $i$,
numbering from one, the previous pairs forbid at most $2(i-1)$
of the $2n$ possibilities. This works for repeated letters.

\paragraph{Separate positions inside a record.}
Order the entries of each record arbitrarily. For every entry
number $j\in[w]$ and each of the two summands take a separate
collection as in Section~\ref{degreeside:s11}, with $n$ positions and $2n$ values.
An alternative \emph{uses a pair} if it is adjacent to its position
and value in that collection. Put
$\Delta=\max(5w,b+3)$, with $b$ the load cap of the record problem.

\begin{enumerate}
\item For each name $i$ choose one synchronization alternative.
Its options are all pairs $(a_i,b_i)$ whose sum modulo $2n$
lies in $[0,n-1]$. It uses the corresponding pair in each of
the $2w$ collections, reading the first or second number there.
It has degree $4w$ on the deleted side.
\item For each source list make one option per record and per
representation of its letters as sums. At position $j$ the option
uses one pair in each of the two corresponding collections.
It also touches a forced vertex $C_i$ for each name $i$ in that
record. There are at most $5w$ such neighbors altogether.
\item Put $\Delta-b$ forced leaves at each $C_i$.
The degree bound at $C_i$ now enforces the load limit exactly.
\end{enumerate}

Each collection contributes $O(n)$ forced vertices and groups.
There are $O(n)$ further groups and forced vertices at fixed $w,b$.
The number of alternatives is polynomial, since
each record has at most $(2n)^w$ representations.
Every extra edge touches a forced vertex. The selected graph
away from the private triangles is bipartite: record and
synchronization alternatives and leaves see only the independent
position, value and capacity vertices.

\section{Checking both directions}\label{degreeside:s13}

\paragraph{Soundness.}
Every feasible deletion at the budget has the tight form in Section~\ref{degreeside:s11}.
The selected synchronization alternative at $i$ must use the values
assigned by the $A$ choices, since it sees one position and exactly
one value in each collection. It therefore makes both numbers
consistent across entry positions. Each selected record alternative
likewise sees exactly one position and one value in each collection
it uses. Thus it reads the assigned numbers of each mentioned name.
Its letters match their sums. The $C_i$ check capacity.

\paragraph{Completeness.}
Given a consistent word, choose the two injections from Section~\ref{degreeside:s12}.
Use these addresses at every occurrence and in the synchronization
alternatives. A used value marker sees precisely the same choices
as its assigned position marker. Unused value markers have no
neighbors. The markers have degree at most $b+2$, leaving one
further incidence available. The other degree bounds follow from
Section~\ref{degreeside:s12}. Hence the selected graph is allowed.

Together with Sections~\ref{degreeside:s8}--\ref{degreeside:s10} this proves the finite-list equivalence.
The conversion in this direction has $K=O_{w,b}(n)$ and needs a
single graph. It is a decision reduction. The representations of
a word as sums need not be unique.

\boxtext{\lab{Why this does not give a Clique lower bound of the earlier kind.}
The alphabet here has size $n$ at scale $n$. The construction pays
for the value markers. Nothing bounds that cost by a logarithm of
an arbitrary Clique host size. The graph problems still have
polynomial kernels.}

\paragraph{One direction for unrestricted polynomial-time tests.}
For a fixed word predicate $R$ we next add an ordered readout of
the two injections, using $O(n)$ more forced vertices and groups.
The rule on the selected graph must be hereditary, recognizable
on \emph{all} input graphs, and independent of their vertex names.
In particular we cannot assume that an incomplete code will be
read as a different word when vertices are deleted.

\paragraph{Why the readout size matters.}
The $n$ letters have $n^n$ possible words. Their information can
be of order $n\log n$ even in a graph with a linear number of
bounded-degree vertices. The following construction uses the
choice of adjacencies to store that information. It is an explicit
class for the equivalence, with a global membership test.

\section{A hereditary global test}\label{degreeside:s14}

Force a ring of $6n+5$ disjoint four-cliques, numbered from zero,
with one edge between consecutive cliques including the closing
edge. Use different vertices for the two incident links.
A \emph{wedge} here is a vertex outside these cliques adjacent to
one vertex of each of two specified cliques. Force wedges for
positions $0,1$ and $2,4$. After the first five cliques reserve
two successive blocks of $n$ source positions followed by two
blocks of $2n$ address positions, one block pair per summand.

For each name and summand make a choice over its $2n$ addresses.
The chosen vertex uses the corresponding pair in the first entry
collection of Section~\ref{degreeside:s12} and makes a wedge between its source and
address on the ring. Reserve a third clique vertex for that wedge.
A valid assignment uses each address at most once per block.
The new choice has degree four. The markers use their one spare
incidence. The cliques have degree at most four per vertex.
No new triangle exists outside the four-cliques. A triangle in such
a clique cannot be the triangle of $H$ since its center has at most
one neighbor outside that clique. Section~\ref{degreeside:s11} still enforces the reading.

\paragraph{Definition on arbitrary graphs.}
Impose the degree bound and forbid $H$. Require all four-cliques
to be vertex-disjoint. Link two if an edge joins them, and require
the resulting graph to have maximum degree two. Test each cycle
of four-cliques of length $6m+5$, $m\ge1$, in both directions and
at all starts. Use only numberings having both anchor wedges.
For each source collect its possible addresses by wedges outside
the cycle. Reject a source with multiple addresses. If any source
is missing, impose no further test on that numbering. Otherwise
require every decoded sum modulo $2m$ below $m$ and apply $R$
to the word. All complete readings must pass.

\boxtext{\lab{Correctness.}
These tests take polynomial time. In any supergraph still satisfying
the structural conditions every old cycle persists, since its link
degrees are saturated. The old anchor and address witnesses remain.
An old rejection therefore persists or a structural violation is
created. This proves heredity. In a constructed graph the only
adjacent wedge is $0,1$. Reversing it would require a wedge between
two address positions at the end, which does not exist. Thus only
the intended numbering is tested.}

This proves the second equivalence. The recognizer depends on the
fixed $R$, never on the particular source lists.

\section{A degree-three embedding reduction}\label{degreeside:s15}

\begin{proposition}[Encoding spanning embeddings]\label{deg:embed}
There is a fixed finite family of forbidden induced
subgraphs for which the feedback set problem at
maximum deleted-side degree three encodes the
following counting problem at budget $O(n)$. For
a subcubic graph $P$ and an arbitrary graph $T$
of order $n$ each, count the bijections
$\pi:V(P)\to V(T)$ with $\pi(i)\pi(j)\in E(T)$
for every $ij\in E(P)$.
\end{proposition}
\begin{proof}
When $P$ has no edges the answer is $n!$. When
$P$ has an edge and $T$ has none it is zero.
We describe the graph reduction in the remaining
case, where each required edge list is nonempty.

\step{Three kinds of markers}
Make a ring of $j$ disjoint triangles by joining consecutive
triangles with one edge, including the closing edge. Use two
different triangle vertices for the two links. The third vertex
is a free port. Number the ports from $0$ to $j-1$
in cyclic order. Force every marker vertex using Section~\ref{degreeside:s11}.
Make a four-ring $P_i$ per pattern vertex, a six-ring $V_x$ per
host vertex, and a three-ring $E_e$ per pattern edge.

\begin{itemize}
\item Each pattern vertex chooses one host vertex, by a new
alternative adjacent to port zero of $P_i$ and of $V_x$.
A degree bound of three at $V_x$ enforces injectivity.
\item At each end $i$ of $e$, force one connector between a
distinct nonzero port of $P_i$ and one of two dedicated ports
of $E_e$. Greedily edge-color $P$ with colors 1 through 5.
At most four colors are blocked at an edge.
\item Each pattern edge of color $c$ chooses an unordered host
edge $xy$. Its alternative sees the remaining port of $E_e$ and
port $c$ of both $V_x$ and $V_y$.
\end{itemize}

\boxtext{\lab{Fixed forbidden family.}
Forbid five disjoint rings $P_i,E_e,V_z,V_x,V_y$ of the displayed
orders with three distinct additional vertices. One links $P_i$
to $E_e$, one links $P_i$ to $V_z$, and one sees $E_e,V_x,V_y$.
Forbid these as ordinary subgraphs for every attachment position,
equivalently by a finite list of induced graphs. Also bound the
degree by three. The forbidden configurations are connected.}

At tight cost the only triangles are marker triangles.
The only links between them are the ring links, so every ring
in a forbidden configuration is a whole marker of the indicated
kind. The three connectors then witness a pattern edge whose
chosen host edge misses a required image. Conversely any such
failure gives the configuration. Valid embeddings respect every
port capacity by the edge coloring. The choices are unique once
the embedding is fixed. There are $n$ vertex
lists, $|E(P)|\le3n/2$ edge lists and a bounded
number of forced vertices per pattern vertex,
pattern edge and host vertex. Thus the price is
linear in $n$ even for a dense host.
\end{proof}

\section{What the degree cap still allows}\label{degreeside:s16}

\paragraph{The six-vertex test at degree four.}
There is a shorter encoding of the same embedding problem using
only the extra induced pattern $H$ from Section~\ref{degreeside:s11}. Use a main
collection of position and value markers for all vertices.
For each incidence $(i,e)$ create an additional position for $i$.
Its collection is indexed by the end of the edge in increasing
order and a local incidence number in $\{1,2,3\}$. Within a
collection no pattern vertex is repeated. Give it a value marker
for every host vertex.

For every incidence choose a copy alternative for a host name $x$.
It uses the pair for $(i,x)$ in the main collection and in the
incidence collection. For each pattern edge $ij$, choose an
ordered adjacent pair $(x,y)$ in the host, using the corresponding
pairs in the two incidence collections. They are different
collections because of the end index. The equality test in Section~\ref{degreeside:s11}
forces agreement throughout. Main markers have at most three
copy uses besides their $A$ neighbor. Incidence markers have at
most two uses besides it. All alternatives have degree at most four.
Again every embedding gives exactly one tight solution.

\paragraph{A limit on simultaneous replacement.}
Even one collection on $n$ positions and $n$ values admits
$n!$ possible assignments to its $A$ choices. For any permutation
$\pi$ append one compulsory choice per position touching just
$P_i,V_{\pi(i)}$. The budget stays $O(n)$ and only the permutation
$\pi$ passes. All of these completions share the same initial
collection of $A$ choices.

\boxtext{A pool containing at most $Cn$ of the original $A$ options
can serve at most $C^n$ of these completions. If $d_i$ options
remain at position $i$, their product is at most $C^n$ by
arithmetic--geometric mean. Thus a family of pools fixed
\emph{before seeing the completion} must have at least
$n!/C^n=2^{\Omega(n\log n)}$ members.}

A procedure using the actual input constraints can tailor a pool
to them. For this example it can read the requested permutation
directly. The bound concerns simultaneous preservation only.
The degree-three and degree-four embeddings give reductions,
with no claim that the embedding problem lacks a subexponential
algorithm.

\section{Checks, dependencies and open questions}\label{degreeside:s17}

\paragraph{Finite tests.}
The original programs test the reductions at their natural
intermediate steps. In the degree-four and record tests the SAT
routine receives only the graph, budget and degree bound, and
forbids $H$ on the deleted side. It has no construction metadata.
The degree-three checker instead enumerates tight choices and
recovers the rings from their induced graphs.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}L{.68\linewidth}r@{}}
\toprule
Experiment & Cases\\
\midrule
Finite-state path and cycle length checks & 343\\
Graphs of degree at most two for summary checks & 756\\
Exterior products with a fixed forest extension & 474\\
Six-vertex detector versus induced isomorphism & 1252\\
All words of lengths one through six for the two injections & 50069\\
Graph-only SAT comparisons & 11\\
Degree-three tight choices & 571\\
Renamed complete readings and partial subgraphs & 58 and 174\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{What remains open.}
A general subexponential solver for records, even without the
word predicate, would extend the finite-list result by Section~\ref{degreeside:s2}.
The restriction to degree two with arbitrary permitted cycle lengths
is another case left open here. The equivalence does not
give a computational lower bound. The code does not implement a
fast tensor contraction or a general parameterized solver.
The forest calculation is given in Section~\ref{fvsside:s9}.
\endgroup
\clearpage
\unit{paths}{Long Path and Long Cycle under three parameterizations}
\section{Two parameters for a long path}
The feedback vertex number $f$ measures the size of a smallest
set whose deletion leaves a forest. The first argument below gives
a polynomial compression for Long Path and Long Cycle in $f$ alone,
even when the requested length is unrestricted. Its size counts
the bits used to represent long distances. A fixed NP reduction
then gives an ordinary kernel. One may prescribe both ends of a
path, or one vertex or one edge on a cycle. These are simple
undirected threshold problems.

The second argument uses a different parameter
$s=k+d_{\mathcal C}(G)$ where $d_{\mathcal C}$ is the fewest
vertices whose removal leaves a graph in a fixed nonempty class
$\mathcal C$. Here $k$ counts vertices of a free path, and edges
of a cycle or of a path with two specified ends. For classes closed
under topological minors, bounded treewidth gives the positive side.
For vertex-minor-closed classes the corresponding condition is
bounded rank-width. The reverse implications for deterministic
compression use $\mathsf{NP}\ne\mathsf{coNP}$ and the reductions
in \mref{H11}. These statements concern the combined parameter.
In short, the three parameter choices have the
following guarantees.
\begin{center}\small\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lll@{}}
\toprule
Parameter & Reduction & Reference\\
\midrule
Feedback vertex number $f$ & Polynomial kernel & Theorem~\ref{path:forest}\\
Length $k$ & Polynomial Turing kernel & Theorem~\ref{path:tk}\\
$k+d_{\mathcal C}(G)$ & Width dichotomies & Theorem~\ref{path:closure}\\
\bottomrule
\end{tabular}
\end{center}
\section{Compressing long paths and cycles by distance to a forest}\label{module:H09}

\begin{theorem}[Distance to a forest without a length charge]
\label{path:forest}
For the five threshold problems of
Theorem~\ref{path:tk} there is a deterministic
polynomial kernel in the feedback vertex number
$f$ alone. The intermediate decision record preserves
the optimum length and permits solution recovery
with the construction data.
\end{theorem}

\paragraph{Strategy.}
A cycle meets the private forest in at most $b$ runs,
where $b$ is the size of the chosen feedback set with
the specified vertices included. A run may be very
long. Instead of retaining all its vertices, we mark
positions so that each remaining region is visited
at most seven times by a fixed optimum. A constant
number of simultaneous visits admits an explicit
table of maximum lengths.

\begin{prooftext}{H09}

\bstep{H09}{1}{Exterior and skeleton}

It suffices to work with a cycle, with any required vertices or edges outside
a private forest. For a path, add a vertex \(z\), require it on the cycle and
make it adjacent to every old vertex, or just to the two specified ends.
Increase a threshold given in vertices by one. For specified ends a threshold
in edges first increases by one to count vertices. Handle trivial thresholds
of less than two path vertices directly. Deleting \(z\) is the inverse
operation. We only seek cycles of at least three vertices.

Compute a feedback set by the polynomial-time factor-two
algorithm~\cite{fvsside:7} or use the supplied set. Add all required
vertices, including \(z\) when used, and endpoints of required edges. Call
the result \(B\), its size \(b=O(f+1)\), and the remaining forest \(T\). Use
\(n\) for the resulting graph order. For a supplied set the size bound can
use that set instead of \(f\). If \(b=0\) there is no cycle. It suffices to
treat the range

\begin{equation}\label{path:lengthbits}
\log_2(n+1)\le (b+1)^2.
\end{equation}

Otherwise put \(B\) in all bags of the edge decomposition of the forest. The
path dynamic program with degrees and partitions on a bag solves the problem
in \(2^{O((b+1)\log(b+2))}n^{O(1)}\) time, polynomial in this regime. One can
try each closing edge and test a longest path between its ends with the edge
removed. For a required vertex choose an incident closing edge. In these
tests degrees are at most two, partial components are paths with ends on the
bag, and completed components may not disappear. All numerical thresholds can
first be capped or rejected using \(n\).

Choose, for the proof, a cycle \(P\) of maximum length satisfying the
requirements, if one exists. Break ties by preferring larger edge incidence
vectors in a fixed lexicographic order. For comparing changes use the
additive vector

\[
\Phi(F)=(|F|,\mathbf 1_F)
\]

on edge sets \(F\), with the size first. Comparisons are invariant under
adding the same vector. Restriction to the forest leaves at most \(b\)
nonempty runs, each a simple path, possibly a singleton. We will find
polynomially many marked forest vertices so that between successive marks
only a constant number of runs need ever be recorded.

\paragraph{Locating a small number of chains.} Root each tree arbitrarily.
For each ordered pair of contacts \(x,y\in B\), and each rooted subtree
\(T_v\), compute the best score of a path inside \(T_v\) with incident edges
to \(x,y\) at its two ends, including the two contact edges in the
comparison. Use distinct edges. Allow \(x=y\) for a cycle with just one
boundary vertex. A path in a tree is determined by its ends, so this is
polynomial. Discard infeasible subtrees for this type.

Call \(v\) a candidate for this type unless there are \(2b+1\) pairwise
incomparable vertices also incomparable with \(v\), all with strictly better
subtree scores. This test is polynomial by a bottom-up maximum antichain
computation, or simply by counting the deepest eligible vertices. A real
run's shallowest vertex \(v\) is a candidate. Indeed every rooted subtree in
an antichain has only one possible forest edge leading out. A path in \(T\)
meets at most two such disjoint subtrees, since a meeting requires at least
one endpoint there. Thus at least one of the \(2b+1\) better subtrees would
be entirely unused by \(P\). Its path could replace the run and improve
\(P\). With a repeated contact at the same vertex the whole cycle is that one
run and its two incident edges, so the same argument applies.

Among candidates for one type every antichain has size at most \(2b+1\).
Otherwise a worst one has \(2b+1\) better incomparable subtrees. Scores of
disjoint feasible subtrees are distinct because their edge supports differ.
Hence all candidates are on at most \(2b+1\) root-to-vertex chains for this
type. Take their ancestor closure for all types, denoted by \(S\). This
rooted subforest has \(O((b+1)^3)\) leaves and as many branching vertices and
roots. Every run of \(P\) meets \(S\). Mark the roots, leaves and vertices
with at least two children in \(S\). The unmarked part of \(S\) splits into
\(O((b+1)^3)\) \textbf{chains} of arbitrary length. Each component of \(T-S\)
is a whole tree without a run or hangs from a single vertex of \(S\). No run
can lie entirely in such a component.

\bstep{H09}{2}{Decorated intervals and gaps}

Work on one chain at a time, numbering its vertices consecutively on a line.
The intersection of a forest run with the chain, when nonempty, is an
interval, since paths in a tree are unique. There are at most \(b\)
intervals. Except for leaving through the chain ends, a run beginning or
ending on the chain attaches to a vertex of \(B\) either directly or through
an \textbf{arm}. An arm at position \(u\) is a path from that base vertex to
a contact in \(B\), with all its internal vertices in components hanging at
\(u\). Its size is its number of internal vertices, zero for a direct edge.
Thus an arm of size \(a\) has \(a+1\) edges. The complete arm remembers these
edges. There are polynomially many possibilities, determined by the base,
last forest vertex and contact.

A gap consists of a right end of one interval and a left end of the next,
with bases \(p<q\) and their two arms. Its type is the ordered pair of
contacts in \(B\). It can have arbitrarily many skipped vertices. Its
\textbf{gain} is

\begin{equation}\label{path:gain}
\Phi(\text{two arms})-\Phi(\text{chain edges from }p\text{ to }q).
\end{equation}

Opening the gap on an uninterrupted, fully traversed stretch gives exactly
this vector of changes, if the two exterior incidences are made available.
Filling the original gap and removing its arms gives the negative vector. At
consecutive gaps the intermediate run can meet the chain at a singleton. Its
two arms then have no common internal vertex or edge. Gaps have disjoint edge
intervals, and these vectors still add.

A \textbf{window} for the algorithm is a possible sequence of five consecutive gaps, with

\[
p_1<q_1\le p_2<q_2\le\cdots\le p_5<q_5 .
\]

It includes the ten arms at the displayed positions. Require local
disjointness of their internal vertices and distinct edges. Contacts may
repeat. Its base interval is \([p_1,q_5]\), including both endpoints. Its
signature is the ordered list of ten contacts and one bit indicating whether
the distinguished run defined below meets the chain at a singleton. There are
at most \(2b^{10}\) signatures and all windows can be listed in polynomial
time by trying the twenty endpoint data and contacts. No assumption that they
extend to a cycle is needed. In particular every actual such sequence in
\(P\) occurs in the list. The internal run singled out below may be any one
fixed run between adjacent gaps, initially the first. Its left and right
bases are denoted \(x\le y\), its arm sizes \(A,C\), and its number of
private vertices is

\begin{equation}\label{path:size}
s=A+C+y-x+1.
\end{equation}

All windows compared together have the same signature. Corresponding arms therefore meet the same named contacts.

\paragraph{Clean stretches in a proposed optimum.} Remove from the chain the
two extreme base vertices of every nonempty run intersection, removing a
singleton just once. There are at most \(2b\) removed vertices. The remaining
stretches are of two sorts. At most \(b\) stretches are covered, wholly
traversed along the chain without any arm in use at their vertices. At most
\(b+1\) stretches are unused. No hanging vertex at a base of either sort is
used, since no run lies wholly off \(S\) and any run passing from such a
hanging part to \(S\) has to use that base. In any family of disjoint window
intervals at most \(2b\) contain a removed vertex. A window interval missing
them is wholly in one stretch. These categories are only for the proof.

\bstep{H09}{3}{A finite reconnection lemma}

Cut out disjoint intervals of the traversed cycle, keeping two labeled
half-edge tokens per interval. For each such interval we remember just the
connection of its ends. The rest of the cycle supplies a perfect matching on
the tokens, including a possible pairing through just one exterior vertex. A
replacement yields one cycle exactly when its matching and the exterior
matching are connected together. Positions that belong to the same long run
can be separated by cutting the run at an intermediate used edge and treating
the continuation as part of the exterior. In particular an available stretch
need not be a different connected component of the forest intersection.

\begin{lemma}[Moving gaps without disconnecting the cycle]\label{path:gaps}
Consider five consecutive gaps and two other covered stretches. Number the
gaps $0,1,2,3,4$ locally. Each is assigned to a favorable one of the two
stretches. Suppose one may move any subcollection to its assigned
destinations, in any order within each, using disjoint occurrences and
retaining the contacts. A move fills the old gap, dropping both its old arms,
and opens the new one using its own arms and the very same two exterior
incidences. There is a nonempty choice giving one cycle.
\end{lemma}
\begin{proof}

\step{Two families of matchings}
For $j$ source gaps use the $2j+2$ end tokens $0,\ldots,2j+1$.
Each receiving stretch contributes two more tokens. Gap $i$
has incidences $2i+1,2i+2$. For a list $D=(i_1,\ldots,i_q)$
let $P(a,b;D)$ pair the two rows in order,
\[
 (a,2i_1+2,\ldots,2i_q+2)
       \quad\text{with}\quad
 (2i_1+1,\ldots,2i_q+1,b).
\] For an empty list this is just $ab$.
Use $P(0,2j+1;D)$ on the old stretch with the unmoved gaps in
increasing order. Use the same operation on a receiving stretch
with the ordered gaps moved to it.

If consecutive gaps have the same favorable destination, use just
these two gaps, numbered $0,1$, and one receiving stretch $(6,7)$.
Allow the four subwords of $(1,0)$ including the empty subword.
Otherwise destinations alternate. Use five gaps and two receiving
stretches $(12,13)$ and $(14,15)$. Allow the subwords of $(4,0)$
on the first and of $(1,3)$ on the second. Thus gap 2 need never
move in this case. The independent choices of two subwords give $4\cdot4=16$
placements. The original position occurs once in each family.

For matchings $M,E$ on $2a$ tokens write $c(M,E)=1$ if their
union is connected, zero otherwise. By the matching connectivity
factorization of Cygan, Kratsch and Nederlof~\cite[Theorem~3.4]{matchbasis}
the columns indexed by the following $2^{a-1}$ matchings span the
whole connectivity matrix over $\mathbb F_2$. Group the tokens as
\[
      0\ \mid\ 1,2\ \mid\ 3,4\ \mid\ \cdots\
             \mid\ 2a-3,2a-2\ \mid\ 2a-1 .
\]
Starting at 0, match the pending token to either member of the next
pair and carry the other member forward. At the end match the pending
token to the last singleton. For each such column $E$ count the
placements $M$ with $c(M,E)=1$. The histogram is
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Successful placements & 0 & 2 & 4 & 6 & 8 & 10 & 12 & 14 & 16\\
\midrule
Eight-token columns &2&6&0&0&0&0&0&0&0\\
Sixteen-token columns &6&58&46&14&2&0&2&0&0\\
\bottomrule
\end{tabular}
\end{center}
Here is a complete finite prescription for the table. Enumerate
the $a-1$ independent bits selecting the next member in the displayed
chain. For each choice enumerate the two or four independent bits
selecting the receiving subwords. Make the pairs by $P$, starting
from the two empty subwords. Beginning at token zero, repeatedly
apply its placement mate and then its exterior mate. Count the
placement if the first return to zero takes $a$ steps. This is
equivalent to one alternating cycle. The companion checker uses a
graph traversal for the same test. For example, with
two source gaps there are four placements and eight
basis columns. Exactly six of the columns admit two
placements and the other two admit none.

Every count is even. Hence the sum of the placement rows vanishes
on a spanning family, so it vanishes on every exterior column.
If the original placement is connected, at least one \emph{other}
placement must be connected. This proves both fixed-size assertions.
\end{proof}

\paragraph{Realizing the tokens.} In a move, all filled chain segments
connect their neighbors in physical order. An unchanged gap still separates
consecutive pieces, including a possible singleton base shared by its two
adjacent runs. Removing one arm at such a vertex releases exactly the
incidence needed for the new chain edge. At a covered receiving stretch
choose distinct disjoint windows for different new gaps. A cut of an internal
edge leaves a vertex on either side. A stretch and a source piece that belong
to the same old run can be separated by a fixed used edge between them. One
may leave a margin by using fewer of the available windows or take the
joining edge itself as a virtual exterior connection. Formerly unused hanging
parts are free. Thus the half-edge calculation really describes a 2-regular
multigraph on the new visited vertices. The outside remains fixed except for
the prescribed reattachments. Whenever the matching test gives one component
this is an ordinary simple cycle, since any parallel pair in a loopless
2-regular graph would be a full two-vertex component. Five source gaps
already supply at least six runs. All required vertices and edges within
\(B\) are preserved. By~\eqref{path:gain}, if each moved gap goes to a
position with strictly greater gain, the resulting cycle strictly improves
the canonical score.

\bstep{H09}{4}{A monotone sequence of possible windows}

For one signature on one chain, suppose the current list contains many
windows with pairwise disjoint base intervals. Read these in physical order.
Pass to a subsequence on which each of the five individual
gains~\eqref{path:gain} and the integer \(s\) in~\eqref{path:size} are
separately monotone. The five gain directions need not agree. Corresponding
gaps of disjoint windows have distinct gains since the negative chain-edge
sets differ. Use the elementary monotone subsequence bound six times. A
sequence of length \(m^{64}\) suffices to extract length \(m\), in polynomial
time. Indeed at each step the lengths of a longest increasing and a longest
decreasing subsequence ending at a position give distinct pairs after
tie-breaking. A monotone subsequence of the refined order is weakly monotone
for \(s\).

Orient the chain from now on so \(s\) is nondecreasing, reflecting the
positions, reversing all type lists and interchanging left and right arms if
needed. The distinguished internal run remains the same one after reflection.
Denote the windows by \(W_1,\ldots,W_m\). An actual window means that these
exact five gaps, arms included, occur consecutively in the indicated order on
the chain for a canonical optimum. The next statements are necessary for each
such possibility, even if different possible windows would require different
optima.

\paragraph{Both sides covered.} Suppose \(W_j\) is actual. If a covered
stretch to the left contains five earlier windows and a covered stretch to
the right contains five later windows,~\eqref{path:gain} supplies a strict
improvement direction for every gap, according to its monotonicity. Each side
can furnish the desired gaps in any specified order by taking one occurrence
from each of distinct windows in increasing order. Step~3 gives an improving
move. Thus both stretches cannot exist.

\paragraph{Unused stretches.} If two disjoint windows \(W_i,W_l\), \(i<l\),
are in one unused stretch, we can realize the distinguished run's two
contacts there in either orientation. With notation~\eqref{path:size}, the
possible private orders include

\[
U_{il}=A_i+C_l+y_l-x_i+1,\qquad
V_{il}=C_i+A_l+x_l-y_i+1 .
\]

Their sum is

\begin{equation}\label{path:splice}
U_{il}+V_{il}=s_i+s_l+2(x_l-y_i).
\end{equation}

Here \(x_l>y_i\). Replacing the distinguished run in \(W_j\) by a longer one
between the same exterior contacts preserves the rest of the cycle. Therefore
if \(W_j\) is actual, no two later windows can be in the same unused stretch.
Otherwise~\eqref{path:splice} exceeds \(2s_j\).

\paragraph{Consequences.} If at least \(7b+2\) later windows exist, some
covered stretch to the right must contain five. Indeed at most \(2b\) windows
meet endpoints, at most \(b+1\) later windows are in unused stretches, and
\(b\) covered stretches holding at most four each would account for at most
another \(4b\). Therefore no covered stretch to the left contains five
earlier windows. The following two bounds will be used together.

\bpoint{$\circ$}{at most \(b+1\) later windows are wholly in unused stretches,}

\bpoint{$\circ$}{at most \(4b\) earlier windows are wholly in covered stretches.}

For disjoint \textbf{groups of consecutive windows}, take each group's full
interval from its first to its last window, including the intervening chain.
At most \(2b\) such intervals meet removed endpoints. Hence at most \(3b+1\)
groups strictly to the right fail to be in a single covered stretch, and at
most \(6b\) groups strictly to the left fail to be in a single unused
stretch. We use these bounds only for targets with the stipulated later
windows.

\bstep{H09}{5}{A deletion rule for the mixed case}

Here the discovery algorithm itself must decide which windows to eliminate. The proof does not ask for the category of a stretch in an unknown optimum.

Take \(a=1\) as a target index in the monotone sequence. Reserve the last
\(7b+2\) windows. Bucket all other indices after \(a\) by their integer
differences \(s_j-s_a\). Give zero its own bucket and use

\[
[\Delta,4\Delta/3),\qquad
\Delta=(4/3)^h,\quad h=0,1,2,\ldots
\]

for positive differences. There are \(O(\log(n+1))\) buckets. Take \(m\)
large enough that one bucket contains \(3(9b+2)+1\) indices. For example, if
\(J\) is one plus the number of powers \((4/3)^h\le n\), use

\[
m=1+(7b+2)+J\big(3(9b+2)+1\big).
\]

All comparisons can be made over rationals of polynomial bit length.

Let \(z\) be the last chosen index in this bucket. Divide the preceding
\(3(9b+2)\) chosen indices in order into \(9b+2\) disjoint triples
\((i,j,l)\). They need not be consecutive in the full sequence. Their full
spans are disjoint, with \(a<i<j<l<z\). Each triple gives a computable
objection to one of \(W_a,W_z\).

\bpoint{$\circ$}{If \(U_{il}>s_z\) or \(V_{il}>s_z\), charge \(W_z\). This
triple cannot lie in one unused stretch of an optimum realizing \(W_z\), by
ordinary run replacement.}

\bpoint{$\circ$}{Otherwise charge \(W_a\). We show that the triple cannot lie in one covered stretch of an optimum realizing \(W_a\).}

For the latter assertion, in the zero bucket the second case is impossible by~\eqref{path:splice}. In a positive bucket we have

\[
s_i,s_j,s_l\ge s_a+\Delta,\qquad
s_z<s_a+4\Delta/3,\qquad
U_{il},V_{il}\le s_z .
\]

Suppose the full span of the triple is covered. Orient the global cycle so
its distinguished run at \(W_a\) goes from the left arm to the right arm.
Remove that entire run, keeping its two exterior contacts. We can open a gap
on the covered stretch and attach these contacts there. In the direction of
the traversed stretch, the first new contact must be the old run's
\textbf{first} exterior contact and the second its \textbf{second}. Indeed
the two remaining exterior portions then concatenate into one cycle, with one
reversed. This is a two-interval reconnection. Its net length change is the
new arms' internal sizes minus the skipped interior vertices, less \(s_a\).

\bpoint{1.}{If the covered stretch is traversed \textbf{right to left}, use
the right arm of \(W_i\) at \(y_i\) and the left arm of \(W_l\) at \(x_l\).
In traversal order the left contact occurs first, as required. The
contribution replacing \(s_a\) is}

\[
C_i+A_l-(x_l-y_i)+1=s_i+s_l-U_{il}
\ge 2(s_a+\Delta)-s_z>s_a .
\]

\bpoint{2.}{If the stretch is traversed \textbf{left to right} and the base
interval is nonsingleton, use the two arms in \(W_j\) at \(x_j,y_j\).
From~\eqref{path:splice},}

\[
x_l-y_i\le s_z-(s_i+s_l)/2 <\Delta/3 .
\]

Since the intervals are disjoint, \(0\le y_j-x_j<x_l-y_i\). For distinct bases the contribution is

\[
A_j+C_j-(y_j-x_j)+1=s_j-2(y_j-x_j)>s_a .
\]

\bpoint{3.}{If the stretch is traversed \textbf{left to right} and the
signature specifies a singleton, use the left arm of \(W_i\) and the right
arm of \(W_l\). We must use two different bases to open a genuine gap. Since
\(x_i=y_i\) and \(x_l=y_l\), the contribution is}

\[
A_i+C_l-(y_l-x_i)+1=s_i+s_l-V_{il}>s_a .
\]

All these moves use only formerly unused arms in the covered stretch and fill
no other gap there. The old distinguished run is completely removed,
including its arm interiors and chain bases. Thus a strict increase
contradicts optimality.

Step~4 allows \(W_z\) at most \(6b\) charged triples to its left and \(W_a\)
at most \(3b+1\) to its right if they are actual. There are \(9b+2\) triples.
Delete from the list one of the two targets exceeding its allowance. It
cannot be actual. This uses only the data of the windows themselves. The
comparison windows may be used in the argument regardless of whether their
own patterns are ever globally feasible.

\paragraph{Running the rule.} For each chain and signature compute a maximum
disjoint family of base intervals by the usual greedy earliest-end scan. If
it has at least \(m^{64}\) members, extract the monotone sequence and delete
an impossible window as above. Recompute and repeat. The initial list has
polynomial size in \(n\) and every iteration removes at least one entry. All
such deletions are from the list of candidates, not from the graph. The
original canonical cycle and the comparisons of~\eqref{path:gain} have never
changed.

When fewer than \(m^{64}\) disjoint intervals remain, mark a hitting set of
at most that many \textbf{base vertices} using their greedy right endpoints.
After the selected interval ending first, every remaining interval starting
at or before this endpoint contains it, which proves the hitting claim by
induction. Combining the chains and signatures gives at most

\[
O\left((b+1)^3(1+b^{10}m^{64})\right)
\]

marks, polynomial in \(b+1\) by~\eqref{path:lengthbits}. These exponents are
conservative. It is the logarithm of the original input order, not the
numerical threshold itself, that enters the bucketing.

\bstep{H09}{6}{A polynomial-size decision record}

Let \(M\) contain \(B\) and all marked skeleton vertices. The following is a
partition of the remaining private vertices into polynomially many regions,
apart from wholly detached trees which have no canonical run.

\bpoint{$\circ$}{For every open chain stretch between marks take all its bases together with all their hanging components.}

\bpoint{$\circ$}{At each marked skeleton vertex take together all components hanging there from outside the skeleton.}

There are no edges between these regions. In a hanging group at a marked
vertex any visit not touching that marked vertex by a cycle edge would be a
whole forest run off the skeleton. Thus at most two visits occur in such a
group. In an open stretch every visit meets its base chain, since a visit
avoiding the bases would similarly be a whole run off the skeleton. Each
projected interval is contiguous. At most two visits touch a mark by a chain
edge, and these occur at the two extreme positions if present. If there were
at least eight visits, at least six consecutive full runs between contacts in
\(B\) would remain. Their five gaps form an actual window wholly in this
unmarked stretch. This contradicts the hitting set. Thus \emph{seven visits
suffice} in every region.
This is the only bound on visits needed by the table.
The length of one visit can be arbitrarily large.

For every region tabulate the maximum number of private vertices realizable
by each ordered list of at most seven contact pairs from \(M\). A realization
is a list of vertex-disjoint nonempty paths with the indicated incident
contact edges. Allow coincident contacts of one path only with distinct
incident edges. Include the empty choice. The value for an infeasible list is
a separate symbol. For a forest, enumerating the two ends of each path, using
the unique connecting path if present and checking disjointness suffices in
polynomial time. Store only the values. Each needs \(O(\log(n+1))\) bits. The
number of lists is at most \(O((|M|+1)^{14})\) per region.

Keep \(G[M]\), required labels, the target and these tables, with local
consecutive names. A certificate specifies a nonempty circular order of
distinct used labels from \(M\) and for each successive pair either a direct
edge or a region visit. Check all requirements, the visit cap per region,
distinctness of direct edges even for a two-label circle, and the tables in
visit order for each region. A single label uses a nonempty return visit with
distinct incident edges. Add the number of used labels and all chosen maxima.
Require at least the threshold and at least three vertices.

The canonical optimum supplies a feasible certificate whenever the instance
is positive. Conversely a feasible certificate expands to one simple cycle.
The paths within a region are disjoint by construction, different regions
have disjoint private vertices, and the circular order of distinct labels
supplies connectivity and the required degrees. The explicit edge checks rule
out the exceptional one- and two-label degeneracies. The bit length is
polynomial in \(b+1\). This is a compression into a fixed NP language,
independent of \(b\). A polynomial many-one reduction back to the relevant
NP-complete decision problem gives a kernel, since the feedback number of any
output graph is bounded by its order. For paths one can use Hamiltonian Path
as the return and for cycles Hamiltonian Cycle, with the standard endpoint
and root gadgets as needed. For a version supplied with a feedback set, the
whole output vertex set works.

The compression also allows computing the true maximum on the original
instance, by replacing the threshold test with optimization of the
certificate value. With the construction data available, recover realizing
private paths by polynomial-time enumeration in each region. A general NP
return need not preserve objective values, solution identities or counts.

\end{prooftext}
\section{Long paths with length and deletion distance combined}\label{module:H11}

\begin{theorem}[Two closure conditions]\label{path:closure}
For the five path and cycle problems in Section~\ref{path:queries},
let $\mathcal C$ be a fixed nonempty class. Write
\[
     d_{\mathcal C}(G)=
             \min\{|X|:X\subseteq V(G),\ G-X\in\mathcal C\}.
\]
The parameter is $k+d_{\mathcal C}(G)$.
A modulator realizing this minimum need not be supplied. For a topological-minor-closed class,
bounded treewidth gives a deterministic polynomial kernel.
For a vertex-minor-closed class the analogous condition is bounded
rank-width. In either case unbounded width of the indicated kind
precludes a deterministic polynomial compression unless
$\mathsf{NP}=\mathsf{coNP}$. There is also a deterministic polynomial
kernel for the parameter
\begin{equation}\label{path:combined}
 k+\min_{X\subseteq V(G)}\bigl(|X|+2^{\operatorname{tw}(G-X)}\bigr),
\end{equation}
using width zero for the empty graph.
\end{theorem}

\subsection{Which path computations are required?}\label{visits:local}

We make explicit the summary theorem used for the combined
parameter below. Take a set $A$ of private vertices inducing no
path of order $K$ and at most $K$ exterior vertices with
neighbors in $A$. The summary of Koana and
Kumabe~\cite[Lemma~2]{freepath} retains $O(K^{794})$ private
vertices with their original adjacencies, preserving the maximum
path order in every exterior. To get an ordinary kernel we must
construct the summary in polynomial time without a path oracle.
We use the structural construction of that lemma and replace
only its local optimization calls.

By Lemma~5 and Sections~3--6 of~\cite{freepath}, the required
optimizations, on induced restrictions and the indicated auxiliary
torsos, are the following.
\begin{enumerate}
\item A visit is a nonempty path with its ends adjacent to the
specified predecessor and successor outside the private graph.
A free end imposes no condition. For at most twelve specified
visits, find disjoint realizations maximizing their total order
with ties broken by the incidence vector of their joint support.
\item Find a longest cycle, possibly required to contain one
or two specified vertices.
\end{enumerate}
The same procedure must work with specified allowed vertices.
The number twelve comes from six possible contacts used at most
twice each in the last table in Section~6.2 of~\cite{freepath}.
The use of a common tie order in different parts of the graph is
important. We use the lexicographically least incidence vector
among the largest supports, in the same ordering of the original
vertices throughout. The substitution comparisons of
\cite[Lemmas~3--4]{freepath} require a strict order on different
supports preserved by adjoining a common disjoint set. This
choice has both properties.

\begin{lemma}\label{visits:tools}
The visit and cycle computations above take deterministic
$2^{O(w)}n^{O(1)}$ time on a supplied decomposition of treewidth
$w$, and polynomial time on a supplied decomposition of fixed
rank-width. The latter polynomial can depend on the rank-width.
\end{lemma}
\begin{proof}
For each visit give its two ends distinct new ports. The neighbors
of a port are precisely the allowed private endpoints, or the
whole private part at a free end. There are no port--port edges.
Even two occurrences of the same contact have different ports.
Use a distinct color for each requested visit. Ask for disjoint
paths, one per color, joining the two ports of that color.
A path using just one private vertex is permitted. For the cycle
test guess a closing edge, incident to a required vertex if there
is one, and find a path of at least two edges between its ends
without this edge. Insist also on a second required vertex when
present. The endpoints of the changed edge and all ports are a
constant number of extra vertices. A vertex required on a path
can be forced to be used.

\paragraph{Tree decompositions.}
Add all ports to all bags and use a nice decomposition, introducing
each edge once. At a vertex record nonuse or its color. For a used
vertex record the degree already chosen, at most two, with target
degree two internally and one at a port. Allow edges only between
used vertices of the same color. For each color record the
partition of its bag vertices into connected components in the
partial edge set. An introduced vertex starts in a singleton
class. A chosen edge joins its classes. At a join add degrees
and take the equivalence closure of the two partitions. On
forgetting enforce the final degree and disallow the disappearance
of a component. Keeping the ports in the bags makes this last
test sound. At the root the two ports of each color must be
connected, and all degrees must be final. A connected graph
with those degrees is exactly the desired path.

For completeness we give the compression of these partitions,
following the rank method of Bodlaender et al.~\cite{path:rankdp}.
Fix the use, color and degree data. Index columns by the choices
of one bipartition in each color, allowing an empty side and
putting the first port on the first side. The row of a partition
tuple is the binary indicator that no class is split. Two rows
have scalar product one over $\mathbb F_2$ precisely when the
join of the two partitions is connected in every color. Indeed
if that join in one color has $b$ classes, there are $2^{b-1}$
compatible bipartitions for it. The choices multiply over colors.

Keep a greedy row basis in order of decreasing objective value.
Any row discarded is a sum of earlier rows. Whenever an
outside completion pairs to one with it, that same completion
pairs to one with an earlier retained row. Degrees and colors
agree, so this substitution preserves an optimum for every
completion. Charge vertex weights on forgetting and use the
same additive tie breaker in both children. For instance,
multiply the primary objective by $2^n$ and subtract the
binary support value in the fixed order. The weights have
polynomial bit length. There are $2^{O(w)}$ columns, as well
as $2^{O(w)}$ assignments of the other bag data, so the
transitions and the basis computations fit the bound.

\paragraph{Rank decompositions.}
Root the decomposition by subdividing an edge. At a node label the
vertices below it by their neighborhoods outside. For cut-rank
$w$ there are at most $2^w$ distinct labels. Keep the identities
of the ports separate. For each color keep a linear forest and
record, for each unordered pair of endpoint labels, how many
path components have that pair. A selected isolated vertex
has two slots at the same vertex. A port can be used only once,
so it has one available slot and one permanently closed slot
bearing its identity. At the root a color must have exactly
one path, with just its two closed port slots.

At a binary join add the counts keeping child labels separate.
Between a pair of opposite-child labels all or no cross edges
exist, since equal rows and equal columns give a constant
rectangle. Repeatedly allow addition of any such edge on two
available slots of the same color in different components.
Replace the two components by one having their other slots.
For two identical component types require multiplicity at least
two. Each addition decreases the number of components. After
any number of additions, including zero, merge labels according
to their new exterior neighborhoods. Leaf choices permit
suitable colors or nonuse. Enforce all prescriptions at these
choices. Maximize the same additive score for each table entry.

Every transition is realizable by actual components. Conversely,
remove the cross edges of the desired paths. Reinserting them
in any order gives a valid sequence of transitions, because
a subset of the desired edges cannot contain a cycle. At fixed
rank-width and with a constant number of ports and colors the
number of counts is constant and their values are at most $n$.
This gives a polynomial algorithm. At either width traceback
recovers the required vertices.
\end{proof}

For the cycle calculation one can attach a fresh port to each
of the two ends of the removed edge, fixing their use in the
single color. After removal of this edge from a simple graph
there is no one-edge path between the two ends. Thus the test
cannot mistake an edge traversed twice for a cycle.

\begin{prooftext}{H11}

\bstep{H11}{1}{A local-to-global kernel criterion}

We isolate the two properties of a private graph
needed in the proof. This also specifies where the
algorithm uses the closure assumption. A private graph has a polynomial-time
\textbf{certificate test}. On every graph in a benchmark class the test
succeeds. On failure the algorithm is entitled to conclude that at least one
vertex of any valid deletion set lies in this graph. Use a hereditary
benchmark.

A successful test must support all of the following in polynomial time.

\bpoint{1.}{Test a private path at a given length or a private cycle at a given length. Induced restrictions are allowed.}

\bpoint{2.}{For a private graph with no path on \(K\) vertices and at most
\(K\) outside labels, answer the local probes of the summary in
Section~\ref{visits:local}. This includes the auxiliary torso tests. One may
instead give a direct induced summary of order polynomial in \(K\).}

\bpoint{3.}{Support a disjoint union of successes, with any necessary
certificates retained. For solving blocks directly also support a successful
graph with a bounded number of arbitrary extra vertices, including all root
conditions.}

The benchmark can be a superclass of \(\mathcal C\). No test need distinguish
membership in \(\mathcal C\). The coefficient of its polynomial is allowed to
depend on the fixed class. The conclusion is an ordinary kernel at
\(k+d_{\mathcal C}\). Here is the proof, including how to locate the private
graph.

\bsub{Step 1.1. Reduce the number of relevant blocks}

Use the free Path instance intact. For the other problems work in 2-connected
blocks. For given distinct ends \(s,t\), first check the direct candidate and
add \(st\) as an excluded placeholder if necessary. Any nondirect \(s,t\)
path lies in its block since it closes with the placeholder. A bridge gives
no nondirect answer. For a cycle required to use an edge there is just its
block. For a specified vertex consider the blocks containing it. For ordinary
Long Cycle consider all nontrivial blocks. Use \(k\ge3\) below, treating
smaller thresholds directly.

For multiple blocks try a direct solver whenever the block, possibly after
removal of one vertex, passes the test. If needed, put that exceptional
vertex back for the direct test. Prescribe the required vertex when there is
one. In both width applications the bounded-addition test is available. A yes
answer settles the entire decision. Discard solved negative blocks.

Fix a minimum deletion set \(X^*\) for the analysis. Every remaining block
contains at least two of its vertices. The block--cut forest, with noncut
vertices attached as leaves to their unique block, is a forest in which each
such block node is adjacent to at least two members of \(X^*\). Restrict to
the incidences of these blocks with \(X^*\). In a forest the number of block
nodes of degree at least two on this side is at most \(|X^*|\). Hence at most
\(d_{\mathcal C}(G)\) blocks require compression. This argument does not need
to find \(X^*\). The single placeholder case uses just one block and can add
both poles to the analysis modulator.

\bsub{Step 1.2. Find a modulator with a polynomial loss}

In free Path, a DFS stack of \(k\) vertices gives a positive answer. In a
2-connected block use a stack with \(2k^2+1\) vertices as a positive
certificate. Indeed Dirac's circumference
estimate~\cite[Theorem~A]{diracbound} gives a cycle of length greater than
\(2k\) from a path of length \(2k^2\). This suffices also for the rooted
questions by two disjoint links and the heavier cycle arc, or by removing the
placeholder when it belongs to the cycle. See Theorem~\ref{path:tk} below for
the full argument. Hence the chosen DFS has height at most \(H=2k^2+1\)
unless we are done. Use the forest restricted to the current vertices
throughout the following procedure.

Process the DFS forest bottom up. Collect the as yet unassigned vertices of
each subtree, excluding previously removed vertices and previously finalized
regions. Test their induced graph. If the test succeeds, pass the region
upwards. On failure, place the subtree root and \textbf{all remaining
ancestors} into the modulator. Finalize its child regions separately, using
the successful certificates they already have. At a vertex already removed by
a previous failure finalize its other arriving child regions separately as
well. At a successful root finalize its region. Equivalently, test all rooted
subtrees in postorder until finding a lowest failure. Delete its ancestor
chain, set aside the successful children and recurse on the other pieces of
the original forest. A failed test concerns a subtree disjoint from all
earlier failed ones. Different finalized regions have no edges between them
since distinct DFS branches are anticomplete and each separating ancestor was
removed.

Each failure must contain a vertex of the analysis modulator, by heredity of
the benchmark. There are at most \(d_{\mathcal C}(G)+2\) failures per block,
allowing the two poles. This puts at most \(H(d_{\mathcal C}(G)+2)\) vertices
in the computed modulator. Include the required vertices or poles there too.
If the latter step shrinks successful regions, restrict their certificates.
No monotonicity is assumed for the choices of an approximation algorithm.

\bsub{Step 1.3. Solve the private probes}

Let \(X\) be the resulting modulator. Test the private graph \(G-X\) for a
path of order \(H+1\), accepting if found by the same circumference argument
in a block. In free Path already accept at order \(k\). Also solve cycles
contained entirely in the private part when relevant. Apply the summary to
this one private part with

\[
K=\max(5,H+1,2|X|+2).
\]

Attach the labels \(X\), keeping all exterior edges. Prescribed outside ends
can be forced in a hypothetical exterior by two tails longer than the
combined graph order. For cycles meeting \(X\), choose \(x\in X\) on the
cycle, duplicate that label and preserve the longest path between the copies.
A qualifying path has at least three edges, so its first and last neighbors
are distinct and identifying the copies is safe. For a required vertex split
that vertex. For a required edge remove it and use its two ends instead. In
ordinary Long Cycle take the union of the supports from the \(|X|\) possible
split choices. All are induced restrictions and so this union is safe. No
hypothetical tail or duplicate remains in the actual output.

Combine the reduced direct-summand cycle questions by disjoint union, or by
identifying their copies of the one required vertex. A simple cycle cannot
traverse different pieces of this one-vertex sum. Return a single graph at
the old threshold. The number of blocks, labels and retained vertices are
polynomial in the original parameter, and the new deletion distance is at
most the output order. If a modulator must be supplied with the output, all
its vertices suffice. This proves the criterion.

\bstep{H11}{2}{Width certificates and their local algorithms}

\bsub{Step 2.1. Why the torso construction is safe}

The private hierarchy first takes induced restrictions and then forms torsos
as in \cite[Lemma~6]{freepath}. For each missing edge \(uv\) being added in a
torso, choose a shortest \(u,v\) path with interior in the corresponding
branch of the decomposition with the torso bag removed. Such a path exists by
the two-pole construction in that lemma. Distinct added edges use different
branches since an incident adhesion has size at most two. The interiors are
mutually anticomplete and have no neighbors in the bag except their own
poles. Within a branch a shortest path is induced.

Thus the graph induced by the bag and the chosen interiors is an induced
subdivision of the torso. The torso is an ordinary minor. It is also a
\textbf{vertex-minor}. Successively complement the neighborhood of a
degree-two internal vertex and delete that vertex. Its two neighbors were
nonadjacent, so this suppresses the vertex. Distinct missing edges never add
the same pole pair. Repeating along the hierarchy preserves this assertion.
This induced-subdivision justification is stronger than merely knowing that
torso paths lift. Arbitrarily adding fill edges to a graph would require a
different width argument.

All visit rankings are on induced private subsets with allowed contact sets.
The port tests of Lemma~\ref{visits:tools} add constantly many ports with
arbitrary neighborhoods, plus paths between them or hanging from them. For
the cycle probes only constantly many edges have to be removed or subdivided
and tails added. Thus on deleting a constant number of special vertices
(including endpoints of changed edges) the probe is an induced subgraph of a
permissible torso or of the original private graph, together with disjoint
paths. This also holds for the exclusion tests. Exterior labels are
\textbf{not} all included as vertices of the probe.

\bsub{Step 2.2. Treewidth}

Use the single-exponential treewidth approximation~\cite{twapprox}. For
\(w\ge1\) it certifies width greater than \(w\) or gives a decomposition of
width at most \(5w+4\) in \(2^{O(w)}n^{O(1)}\) time. Take graphs of treewidth
at most \(w\) as the hereditary benchmark. A minor of a success has width at
most \(5w+4\). Adding a bounded number of arbitrary vertices increases this
by a constant, since they can go in every bag. Disjoint union takes the
maximum. One can therefore use the approximation again at this known upper
bound in any probe to obtain width \(O(w)\).

The dynamic program in Lemma~\ref{visits:tools} for two fixed ends works on
any tree decomposition, taking \(2^{O(w)}n^{O(1)}\) time at width \(O(w)\).
Try all ends for a free path or all closing edges for a cycle, checking the
required vertex by the choice of closing edge. This proves the criterion for
fixed treewidth.

\textbf{The stronger parameter \eqref{path:combined}.} Try all \(1\le
w\le\lceil\log_2(n+1)\rceil+1\) and take the smallest equivalent output. All
trials are correct since a failure only puts more vertices into \(X\). Every
trial takes polynomial time including all repeated probes. For a set
minimizing \eqref{path:combined} the corresponding width, raised to at least
one, occurs in this list because deleting the whole graph costs \(n+1\) in
the minimum. In that trial the size analysis uses this set to pay for
failures. All the resulting sizes are polynomial in \eqref{path:combined}
with an exponent independent of \(w\).

\textbf{Direct alternative for fixed \(w\).} Here one may avoid the hierarchy
in KK Lemmas 6--17 for the actual summary. This also clarifies the role of
the requested length. With no private path of order \(K\) and at most \(K\)
labels, any path meets at most \(M=(K+1)(K-1)\) private vertices. For each
ordered pair of outside contacts or free ends, successively find a best
single run, then exclude its vertices, until none exists or \(M+1\) are
chosen. Compare first by order then by the fixed zero-first support rule.
Their union of \(O(K^5)\) vertices hits every private run of any canonical
maximum path. Otherwise all choices for a missed run's type would be strictly
better, and one of the disjoint choices would miss the entire path. This is
KK Lemma 4.

In a fixed-width decomposition designate the root and a bag for every mark,
then close under least common ancestors. The number of selected bags at most
doubles. Keep them. Each unselected component of bags has at most two
selected neighbors. Group its exclusive vertices together. Its private
neighbors in the selected bags are in at most two adhesions of total size
\(O_w(1)\). For each possible set of one or two selected neighboring bags,
rank the corresponding disjoint groups by a best single visit for each
possible contact pair, now allowing the selected bags and outside labels.
Retain the first \(M+1\) feasible groups per pair. Every occupied group
survives by the unused-alternative argument. There are polynomially many
retained groups.

Every visit in an exclusive group has at least one contact in its incident
adhesions. Otherwise it would be an entire private run missing the marks.
Hence at most \(O_w(1)\) visits are possible in one group. In it enumerate
all lists of this many types or fewer. For each list keep one best disjoint
realization, breaking ties by private support. It can be found by the
constant-port probe, or by an ordinary fixed-width DP tracking the constantly
many path identities. For the latter, guess the order of each path up to
\(K\) and use distinct artificial endpoint ports. Assign each selected
original vertex to one path, require the internal path degrees, prohibit
cycles and enforce its connectivity, including singletons between two ports.
A product of a constant number of fixed-width state spaces and polynomial
length counters is polynomial. Fixed-length exclusion tests recover the
preferred support. This retains every vertex of the same canonical optimum at
once. The width-dependent exponent is why the full hierarchy is useful for
variable \(w\).

\bsub{Step 2.3. Rank-width}

The cut-rank of a vertex subset is the binary rank of its adjacency matrix to
the other side. A rank-decomposition is a subcubic tree on the vertex leaves,
with this quantity bounded across every tree edge. Its minimum possible bound
is rank-width. Local complementation preserves cut-rank. On a cut,
complementing at a vertex on the row side adds its row to the rows of its
neighbors on that side. The column case is symmetric. Deleting vertices
restricts cuts and cannot increase the bound. Thus vertex-minors preserve
every upper bound on rank-width. A bounded number of extra vertices costs a
bounded additive increase by adjoining their leaves and using at most one
extra row or column per added vertex. Disjoint union again takes the maximum,
and paths have rank-width at most one.

Use the fixed-width approximation for rank decompositions~\cite{rankapprox}
to get a decomposition of bounded width or certify that the fixed benchmark
width is exceeded. The preceding argument gives a fixed upper bound on widths
of all local probes, so we can run a decomposition algorithm on them too. We
record a direct polynomial algorithm for maximum path order at any fixed
rank-width.

Root the decomposition by subdividing one edge. In a subtree label each
vertex by its neighborhood in the complement of the subtree. At most \(2^w\)
labels occur for cut-rank \(w\). At a binary join, a pair of labels from
opposite children determines all cross adjacencies, since equal rows and
equal columns give a uniform rectangle. Retain the child identity in the
labels until after the join.

\bpoint{$\circ$}{For selected linear forests on arbitrary subsets, store the
number of components of each unordered endpoint-label pair, and the total
order used. Isolated selected vertices are paths with two equal endpoint
slots at one vertex. Leaves allow selecting or omitting their vertex.}

\bpoint{$\circ$}{At a join combine two child tables by addition with their
labels kept separate. Then allow repeated addition of an edge between
available opposite-child endpoint labels with cross adjacency, taking slots
from two \textbf{different components}. Decrease their two counters and
insert one component with the two other endpoint labels. When using the same
pair type twice require two copies. The number of components drops at every
addition. After any number of additions, including zero, forget the child
tags and relabel by the common outside neighborhoods at the parent.}

\bpoint{$\circ$}{Every such step can use actual endpoints in the two
components. A singleton uses one slot and retains the other. No internal edge
needs to be checked again. Conversely, remove the cross edges of a desired
linear forest. The restrictions are child forests and the removed edges can
be inserted in any order, since all subsets remain acyclic of maximum degree
two. At the root maximize order with one path component.}

There are \(n^{O(4^w)}\) states even with the two sets of tags. This is
polynomial for each fixed \(w\). To force endpoints add two sufficiently long
tails, and to find a cycle choose a closing edge. A bounded number of special
vertices handles all modifications as in Step~2.1. For related work see
Bergougnoux, Kant\'e and Kwon~\cite{cliquepath} on Hamiltonian Cycle with
clique-width expressions. The present count of states is sufficient without
an optimal dependence on the width.

\bstep{H11}{3}{Matching obstructions}

For both lower bounds we construct an OR of equal-order hard instances at
parameter polynomial in a single source size. Disjoint union of the special
source graphs stays inside the class for the reasons below. The possibly
unbounded number of source instances never enters the parameter. We use
\cite[Theorem~3]{fg} for the deterministic compression consequence.

\textbf{Topological minors.} If treewidth is unbounded, the excluded-grid
theorem~\cite{chekgrid} implies every fixed planar graph is a minor of some
graph in the class. Indeed every planar graph is a minor of a sufficiently
large grid, by routing a plane drawing in disjoint vertex regions and edge
strips after refinement. A subcubic minor is a topological minor. In each
branch set use a minimal tree connecting the at most three attachment points,
taking their common median as the modeled vertex. Repetitions among
attachment points are allowed. The paths from the median to the attachments
have no other point in common. Thus the class contains \textbf{all planar
subcubic graphs}, including arbitrary finite disjoint unions of them. No
closure under disjoint union for unrelated members of the class is being
assumed.

Start from Hamiltonian Circuit on planar cubic graphs~\cite{planarcubic}. For
each source graph of order \(p\) make one path instance per edge by deleting
that edge and adding one new leaf at each end. Each has order \(p+2\), is
planar and subcubic, and has a spanning path exactly when the source has a
Hamiltonian cycle through that edge. The two leaves force the ends. Take all
these instances for all sources in one disjoint union and ask for a path on
\(p+2\) vertices.

\textbf{Vertex-minors.} If rank-width is unbounded, Geelen, Kwon, McCarty and
Wollan~\cite[Theorem~1.1]{vertexgrid} imply that every circle graph belongs
to the class. This includes arbitrary disjoint unions of circle graphs, by
placing their chord diagrams on disjoint arcs. Start from the NP-complete
Hamiltonian Circuit problem on circle graphs~\cite{damaschke}. We may use
source instances with chord representations, or obtain one by circle graph
recognition~\cite{spinradcircle}.

At an arbitrary vertex replace its chord by two close, noncrossing parallel
copies, both crossing exactly the old neighbors. Add one private leaf at each
copy by a tiny chord enclosing just one of its endpoints on the circle. In
graph terms these are two independent false twins before attaching the
leaves. A Hamiltonian cycle opens to a spanning path between the leaves.
Conversely both leaves force the path endpoints. Removing them and
identifying the copies gives a Hamiltonian cycle for original order
\(p\ge3\). Thus all the path instances have order \(p+3\) and are circle
graphs. Again use disjoint union.

\textbf{Other four languages.} From a union asking for a path on \(p'\ge3\)
vertices, add two new vertices adjacent to all old vertices as the prescribed
ends and request \(p'+1\) edges. For cycles add one universal vertex and
request \(p'+1\) edges, with that vertex designated when needed. Even a cycle
avoiding it would contain a sufficient path. For a designated edge add two
vertices adjacent to every old vertex and to each other, designate their edge
and request \(p'+2\) edges. Deleting the new vertices recovers the path. The
deletion distance to the class is at most two.

Group source inputs by order and handle invalid encodings and the bounded
small cases separately. All transformations are polynomial in total input
length. This completes both dichotomies.

\bstep{H11}{4}{What carries over}

The proof distinguishes two ingredients. A cheap \textbf{failure certificate}
says that the current region must spend at least one deletion in a benchmark
solution. A cheap \textbf{success certificate} implements the local probes of
a Turing kernel. The first locates a modulator by charging disjoint failures
to an unknown optimum. The second removes the need to use an oracle. A small
number of failures would not be enough if a single positive region could
still encode an OR of hard inputs.

For the path and cycle applications the tests can be mixed. For example, a
benchmark consisting of graphs in which every connected component either has
treewidth at most \(w\) or rank-width at most a fixed \(a\) also works. Test
components separately. In \eqref{path:combined} one can allow each component
to choose between the trial treewidth bound and a fixed rank-width bound. For
a probe crossing several private components, delete its bounded set of ports
first, solve a constant list of disjoint visits in each relevant component,
and enumerate their component assignments. Each path using those ports has
only constantly many intervening intervals. In a bounded-rank-width component
the endpoint-label DP can track a constant set of prescribed path identities
by giving components a path color, adding edges within colors, and tracking
the terminal slots and final path per color. The analogous treewidth test was
described above. Alternatively sum over all ways of attaching the ports to
components with no repetition of a private vertex. A decomposition into a
fixed set of tractable certified families is enough even if their structural
parameters differ.

For \(k\) alone, unboundedly many hard components are already possible at the empty interface. With just a feedback set, this particular proof loses its
polynomial bound at the long-path cutoff and at the
number of marks. Theorem~\ref{path:forest} uses the
freedom to move several visits at once. On one long path with arbitrary
outside neighborhoods, two other visits can cover the prefix and suffix and
leave any chosen position as the only free singleton. This defeats preserving
a best visit after \textbf{every prescribed pair of blocking visits} by a
small list of explicit positions. It is not a kernel lower bound for longest
paths. A canonical optimum can change those other visits.

\end{prooftext}
\section{A Turing kernel when only the length is small}\label{path:queries}
The parameter changes the answer. A small feedback vertex set
permits the single instance in \mref{H09}, even if the requested
length is large. With the requested length alone, several small
queries are useful and a single small compression would have a
separate complexity consequence.

\begin{theorem}[Paths and cycles by length]\label{path:tk}
On simple undirected graphs, the following threshold problems have
deterministic polynomial Turing kernels in the requested length $k$.
\begin{itemize}
\item Long Path, either with free ends or with two specified distinct ends.
\item Long Cycle, including the variants requiring one specified
vertex or one specified edge.
\end{itemize}
Each procedure may query its own problem. For each problem a
deterministic polynomial compression into any fixed language
would imply $\compbar$ under~\cite[Theorem~3]{fg}.
\end{theorem}
\begin{proof}
Let $\mathrm{Path}(q)$ ask for at least $q$ \emph{vertices}
with free endpoints. Koana and Kumabe~\cite[Theorem~1]{freepath}
give a deterministic polynomial Turing kernel using queries of
order $O(q^{800})$. The following steps count lengths in edges.
Handle trivial thresholds and graphs of bounded order directly.

\step{Fixing the two ends}
For distinct $s,t$ and $k\ge2$ add the edge $st$ if missing.
Every qualifying path, closed by this edge, lies in its
biconnected block $B$. A bridge therefore rejects. Put $M=2k^2$
and ask $\mathrm{Path}(M+1)$ on $B$ using the cited procedure.
If the answer is positive, Dirac's circumference bound
$c>\sqrt{2\ell}$ for longest path length $\ell$ in a
2-connected graph~\cite[Theorem~A]{diracbound} gives a cycle
of length greater than $2k$. If it uses $st$, remove that edge.
Otherwise take vertex-disjoint connections from $s,t$ to two
different points of the cycle and stop at first contact. These
exist by 2-connectivity and Menger's theorem. A terminal already
on the cycle can use a trivial connection. If only one is on it,
route the other after removing the first. Neither connection uses
$st$. The longer arc between their ends gives a qualifying path
in the original graph.

If the answer is negative, every path of $B$ has fewer than $M$
edges. Remove $st$ and add a private pendant path of $M$ edges at
each of $s,t$. Ask for a free path of at least $2M+k$ edges.
Using at most one tail gives fewer than $2M$ edges. Using both
forces an $s,t$ middle of length at least $k$. Conversely any
qualifying middle can be extended by both tails. Both free-path
instances have parameter $O(k^2)$ even if the host itself is large.

\step{Closing a cycle}
For a desired edge $uv$, ask for a path between $u,v$ in $G-uv$
of length at least $\max\{k,3\}-1$. For a required vertex try
its incident edges. For an unrestricted cycle try every edge.
These are polynomially many calls.

\closingpiece{276pt}
\step{Returning to the original question}
Each small free-path query on $q$ requested vertices can be
answered by a specified-endpoint oracle. Add two distinct new
vertices adjacent to all old vertices, and require a path between
them of length at least $q+1$. For a cycle oracle add a single
universal vertex and require length at least $q+1$. It may be
designated as the required vertex. A cycle avoiding it also
contains a path on $q$ vertices. For a designated edge use two
new vertices adjacent to all old vertices, designate their
joining edge and ask for length at least $q+2$. Removing the
added vertices gives the reverse implications. Handle $q<2$
directly. Thus the elementary transfer uses queries on at most
$O((k+1)^{1600})$ vertices. This is a bound on each small query,
not on the input graph. The stated query bound is sufficient for polynomial Turing kernelization.

\step{Why one instance is different}
Take Hamiltonian Path inputs of the same order $q\ge3$ and form
their disjoint union. It has a path on $q$ vertices precisely
when at least one input is positive. The preceding constant-size
attachments transfer this OR to every specified-end or cycle
variant with parameter at most $q+2$. Grouping valid inputs by
order, with trivial or invalid inputs handled separately, is a
polynomial equivalence relation. This is a deterministic
OR-cross-composition. Apply~\cite[Theorem~3]{fg}.
\end{proof}
\clearpage
\unit{tournaments}{Subset Feedback Arc Set in Tournaments}
\section{Prefixes are the objects to keep}
Order the vertices of a tournament containing a set of terminals.
An ordinary vertex may sit in a gap between terminals. Arcs within
one gap are free, and every arc running backwards between distinct
positions must be deleted. This is the layout form of Subset
Feedback Arc Set. A surviving strongly connected component
containing a terminal must consist just of that terminal.
Indeed a terminal in a larger such component lies on a directed
cycle. Ordering the condensation therefore gives the desired layout.
Conversely no surviving cycle in a forward layout meets a terminal.
Deleting within gaps cannot help a minimum solution with positive
costs.

\begin{lemma}[Number of affordable prefixes]\label{tour:prefix}
For an underlying graph of order $n$ and independence number
$\alpha$, let $w_{uv},w_{vu}\ge0$ be the two directional costs on
an edge, with sum at least one. Let $\mathcal F_k$ be the sets of cost at most $k$, where $c(X)=\sum_{u\notin X,v\in X}w_{uv}$,
giving missing directions weight zero. Then
\begin{equation}\label{tour:eq:prefix}
  |\{X:c(X)\le k\}|\le
    \binom{n+\alpha}{\alpha}\exp\!\left(\pi\sqrt{2\alpha k/3}\right).
\end{equation}
For rational costs these sets can be listed with
polynomial delay. An ordering of the vertices is
not part of the input.
\end{lemma}

\begin{theorem}[Subset Feedback Arc Set in Tournaments]\label{tour:kernel}
With positive integer arc costs one can determine the
minimum through $k$, count the distinct minimum arc
sets and recover a witness in deterministic
$2^{O(\sqrt{k})}N^{O(1)}$ time. There is also a
polynomial kernel on at most $374k+1$ vertices with
no budget increase, or a fixed rejection. On a
positive instance the reduction preserves the
minimum and its multiplicity.
\end{theorem}

For tournaments $\alpha=1$. The time bound comes
from~\eqref{tour:eq:prefix} and the recurrence of
Section~\ref{module:H15}. Section~\ref{module:H14}
proves the vertex bound by a separate argument.

\section{How many prefixes can an ordering have?}\label{module:H15}

\begin{prooftext}{H15}

\bstep{H15}{1}{Orient only for the analysis}

For the proof fix the entire family \(\mathcal F_k\). Order the vertices by
decreasing number of sets in the family containing them, breaking ties
arbitrarily. Orient each underlying edge forward in this order with unit
weight. Let \(b(X)\) count incoming edges in this acyclic orientation.

For an edge with \(u\) earlier than \(v\), write \(a\) for the number of sets
containing \(v\) but not \(u\), and \(b\) for the number containing \(u\) but
not \(v\). Then \(a\le b\) by the order. The new total contribution of this
edge is \(a\), at most \(aw_{uv}+bw_{vu}\). Consequently

\begin{equation}\label{tour:mean}
\sum_{X\in\mathcal F_k} b(X)
\le \sum_{X\in\mathcal F_k}c(X)
\le k|\mathcal F_k| .
\end{equation}

Individual cuts can become more expensive. No step assumes they remain \(k\)-cuts after reorientation. The order is never needed by the algorithm.

\bstep{H15}{2}{An encoding on an arbitrary ordered graph}

Fix a set \(X\), initially leaving all vertices undecided. In pass
\(j=0,1,\ldots\), process the still undecided vertices in the chosen order.
Start with an empty list for the next pass. Repeat the following within the
current pass.

\bpoint{1.}{Record \(r_{j,i}\), the length of the initial run of vertices
belonging to \(X\) in the current remaining list. Declare those vertices
inside and remove them. A run may have length zero.}

\bpoint{2.}{If the list is empty, end the pass. Otherwise take its first
vertex as a pivot. Declare it outside and remove it. Move all its remaining
neighbors to the next pass. Continue on the remaining nonneighbors.}

The next pass uses the original relative order. All pivots of a pass are
independent, because a later pivot survived the removal of all earlier
pivots' neighbors. If a pass has \(\alpha\) pivots there can be no vertex
remaining in that pass, as such a vertex would be nonadjacent to all of them.
Thus even counting a final run without a pivot there are at most \(\alpha\)
recorded integers. Pad with zeros. The process terminates since each nonempty
pass permanently classifies at least one vertex.

\textbf{Decoding.} The graph, order and counts determine every step. After a
run, if vertices remain, the next one is a pivot and its undecided neighbors
move as specified. The end of a pass is determined by exhaustion of its
current list. Omitted trailing all-zero rows can be read as zero forever. No
list of pivot names or number of zero-length runs has to be transmitted.

Each vertex of \(X\) classified at pass \(j\) was moved exactly \(j\) times
by earlier outside pivots. Every such move identifies a different incoming
edge in the acyclic orientation. Thus the code is injective and

\[
\sum_{i=1}^{\alpha}r_{0,i}\le n,\qquad
L(X)=\sum_{j\ge1}j\sum_{i=1}^{\alpha} r_{j,i}\le b(X).
\]

The first pass costs a weak composition of at most \(n\). The other rows form an integer partition with \(\alpha\) possible colors per part.

\bstep{H15}{3}{Count and enumerate}

For any real \(t>0\), convexity of \(e^{-t x}\), the mean bound~\eqref{tour:mean} and injectivity give

\[
|\mathcal F_k|e^{-tk}
\le\sum_{X\in\mathcal F_k}e^{-tL(X)}
\le\binom{n+\alpha}{\alpha}\prod_{j\ge1}(1-e^{-tj})^{-\alpha}.
\]

Taking natural logarithms of the product gives

\[
\alpha\sum_{\ell\ge1}\frac1{\ell(e^{t\ell}-1)}
\le \frac{\alpha\pi^2}{6t}.
\]

Choose \(t=\pi\sqrt{\alpha/(6k)}\) for positive \(k\) and let \(t\) grow for \(k=0\). This proves~\eqref{tour:eq:prefix}.

Both main dependences have elementary witnesses. A disjoint union of
\(\alpha\) transitive tournaments of order \(m\) has \((m+1)^\alpha\) zero
cuts. In each tournament start with an arbitrary subset of its first \(r\le
m\) vertices and omit all later vertices. Across all tournaments each such
cut has cost at most \(\alpha r^2\). This yields \(2^{\alpha r}\) choices at
that scale. For small \(\alpha\) and large \(n/\alpha\) one can also vary a
preceding full prefix independently before the length-\(r\) interval, fixing
the first position of the interval outside to distinguish prefix lengths.

\textbf{Enumeration.} Work in the original weighted digraph. Pin vertices
inside or outside successively. A minimum directed cut with the outside
pinned to the source and inside to the sink tests whether the current pins
extend, by adding arcs of capacity greater than the total cost plus \(k\) in
the appropriate direction. Clear rational denominators if necessary. A
depth-first traversal retaining just extendible prefixes has polynomial
delay, including the end of enumeration. This is the flow test of Fomin and
Pilipczuk. On a tournament with unit directional sum one can instead
enumerate each size \(j\) using

\[
c(X)=\sum_{v\in X}d^-(v)-\binom j2 .
\]

Here $d^-(v)$ is the total incoming weight of $v$.
Each pair inside $X$ has contributed exactly one.
For prescribed size, the smallest possible indegree sum after pinning takes
the cheapest remaining entries. This is the simpler routine implemented in
the reference solver.

\bstep{H15}{4}{A prefix theorem and Subset-FAST}

An ordered list of nonempty disjoint parts builds the universe. Suppose every
admissible object of score at most \(k\) has a description in which every
prefix union has incoming cost at most \(k\). Suppose a transition from \(X\)
to \(Y\supsetneq X\) can determine its legality, added score and updated
memory from the two sets and a state with \(M\) possible values. Scores add,
and the initial and final tests are explicit. Then dynamic programming on the
listed prefix sets in order of cardinality takes time polynomial in
\(N,M,|\mathcal F_k|\) when each transition takes polynomial time. Use a
predecessor for recovery. Summing multiplicities over minimizing transitions
counts minima if each optimal object has exactly one description and memory
history. This is a concrete alternative to contracting a single global
interaction graph. Even a prefix of large order can have very few admissible
settings.

For \textbf{Subset-FAST} fix the terminal set \(S\). A feasible arc deletion
leaves no directed cycle containing a terminal. In the condensation of the
remaining graph every terminal is a singleton strong component. Topologically
order these components, and combine consecutive components containing no
terminal into one ordinary block. The resulting sequence has two kinds of
nonempty parts.

\bpoint{$\circ$}{One terminal, forming a singleton.}

\bpoint{$\circ$}{A set of nonterminals, with no two ordinary blocks consecutive.}

All original arcs going from a later part to an earlier part must be deleted.
Conversely deleting just these arcs suffices. No directed cycle can cross
parts, and a terminal has its own part. With positive costs, every optimum
deletion set is exactly this set of arcs in its sequence. Thus all its prefix
cuts are affordable. For the transition \(X\to Y\), check the type of
\(B=Y-X\) and the previous type. Charge exactly the arcs from \(B\) into
\(X\). Each backward arc is charged once, irrespective of the number of cuts
it crosses. Write $D(X,i)$ for the smallest cost on prefix
$X$ with last part of kind $i$, terminal or
ordinary. Initialize $D(\emptyset,\bot)=0$,
with $\bot$ the initial kind used only here.
For an allowed new part $B=Y-X$ of kind $j$ update
\[
 D(Y,j)\ \leftarrow\ \min\left\{D(Y,j),\
                 D(X,i)+\sum_{u\in B,\ v\in X}w_{uv}\right\}.
\]
Use infinity for missing entries. On strict
improvement copy the predecessor count, and on
equality add it. The empty state has count one.
For a nonempty prefix one bit of memory suffices.

\textbf{No multiplicity loss.} In a tournament, every pair with at least one
terminal has an arc and must be in distinct parts. Its relative order is read
from the original orientation and whether the arc was deleted. This fixes the
terminal order and the gap of every nonterminal relative to it. All
nonterminals of one gap are one ordinary block. Hence distinct optimal paths
in the dynamic program give distinct deletion sets, even if the surviving
ordinary subgraphs have many topological orders. With positive integral arc
costs use the unit orientation for enumerating cuts and the actual costs for
the recurrence. The same reasoning applies. If nonterminal pairs can be
missing in a more general digraph, decision still works. For the counting
argument here every pair incident to a terminal must have a recoverable
relative order.

For \(S=V\) this gives ordinary FAST. For a normalized weighted tournament,
require all parts to be singletons to recover the ordinary pair-cost ranking
problem including Kemeny. The cut bound uses the normalized weights and
counts orderings. The linear
reduction in Section~\ref{module:H14} uses a further property of
an optimal layout, namely the bound on the number of vertices
that can move across a reference block. For comparison see
the earlier quadratic kernel for Subset Feedback Arc Set in Tournaments~\cite{subfast}.

\end{prooftext}
\section{A weighted partition and a linear vertex kernel}\label{module:H14}

\begin{prooftext}{H14}

\bstep{H14}{1}{What the linear program has to deliver}

Let \(S\) be the set of terminals. Use the terminal layout defined at the
start of this section. Each terminal occupies one position. Ordinary vertices
belong to the gaps. Comparisons within a gap are free. Write \(c_{uv}\) for
the cost of placing \(u\) strictly before \(v\). A tournament arc \(v\to u\)
of weight \(w\) sets \(c_{uv}=w,\ c_{vu}=0\). Until Step~4 allow any
nonnegative rational entries with \(c_{uv}+c_{vu}\ge1\).

Give each strict comparison an indicator \(x_{uv}\), relaxed to the interval \([0,1]\). Minimize \(F=\sum_{u\ne v}c_{uv}x_{uv}\) subject to

\begin{equation}\label{tour:lp}
\begin{aligned}
x_{uv}+x_{vu}&\le1 &&(u\ne v),\\
x_{uv}+x_{vu}&=1 &&(u\ne v,\ \{u,v\}\cap S\ne\varnothing),\\
x_{uv}+x_{vz}&\le1+x_{uz} &&(u,v,z\text{ distinct}).
\end{aligned}
\end{equation}

Every layout gives a feasible solution, so \(F\le\mathrm{opt}\). Exact
rational linear programming suffices. Ties of ordinary vertices need no
converse constraints in this relaxation.

We will compute a partition into a sequence of nonempty blocks of three types.

\bpoint{$\circ$}{A single terminal.}

\bpoint{$\circ$}{A block of ordinary vertices. Two such blocks are never adjacent.}

\bpoint{$\circ$}{An unresolved block, possibly mixing both types. The total number of vertices in all unresolved blocks is \(M\le16F\).}

Write \(u\prec v\) when \(u\) lies in an earlier block. Charge \textbf{only} comparisons between blocks. We require

\begin{equation}\label{tour:refcost}
B=\sum_{u\prec v}c_{uv}\le9F .
\end{equation}

This is a coarse reference. The algorithm makes no promise on the cost of ordering the unresolved blocks internally.

\bstep{H14}{2}{Finding that partition}

Call a vertex reliable if its incident LP cost \(\sum_{u\ne
v}(c_{uv}x_{uv}+c_{vu}x_{vu})\) is less than \(1/8\). There are at most
\(16F\) other vertices. On any pair involving a terminal and a reliable
vertex, one of the strict comparisons has \(x>7/8\). Otherwise the pair alone
would cost at least \(1/8\) in the LP. Use this high direction wherever
indicated below.

\textbf{First separate at reliable terminals.} Their high directions form a
total order by~\eqref{tour:lp}. Every other vertex sees a prefix of them
before it and the rest after it. Indeed two successive strict comparisons of
value above \(7/8\) imply a comparison of value above \(3/4\), excluding an
opposite high direction. This argument works including nonconsecutive
reliable terminals. Place all the other vertices into the resulting gaps.
Between gaps, or incident to a separating terminal, every asserted comparison
\(u\prec v\) has \(x_{uv}>3/4\).

\textbf{Now work in one gap.} A reliable ordinary vertex \(z\) defines a set

\[
A_z=\{t\in S:x_{tz}>7/8\}.
\]

Use all terminals in this definition. The distinct sets of this kind in the
gap are nested. If \(s\in A_z-A_w,\ t\in A_w-A_z\), the two chains via
\(z,w\) would force both \(x_{st}\) and \(x_{ts}\) above \(3/4\). Form one
ordinary block for each distinct set, ordered by inclusion. Call these sets
the anchors. Initially they contain their reliable vertices.

Choose a common threshold \(a\in(1/3,2/3)\) for all gaps. For \emph{every} ordinary vertex \(v\) use

\[
P_v(a)=\{t\in S:x_{tv}\ge a\}.
\]

This agrees with \(A_v\) on reliable ordinary vertices. For any anchor
\(A=A_z\) the set \(P_v(a)\) is comparable with \(A\) by inclusion. Otherwise
take \(s\in A-P_v(a)\) and \(t\in P_v(a)-A\). The chains \(v,s,z\) and
\(z,t,v\) give

\[
x_{vz},x_{zv}>1/3-1/8>1/8 ,
\]

contrary to reliability of \(z\) since the two costs sum to at least one. The case \(v=z\) is automatic.

Place \(v\) at the equal anchor if there is one. Otherwise place it in the
interval between the smaller and larger anchors, allowing either end. For a
remaining terminal \(t\), place it before precisely the anchors containing
\(t\). These form a suffix. Vertices placed in the same open interval make a
single unresolved block. Discard empty intervals. An anchor in the gap
contains all earlier reliable terminals and none of the later reliable
terminals. Two distinct anchors in the gap differ by a terminal that lies
between them. In detail, the high comparison to each anchor vertex forces any
such separating terminal into this same gap by~\eqref{tour:lp}. Consequently
two ordinary blocks are never adjacent. Every vertex in an unresolved block
is unreliable.

\textbf{Only three positions per moving threshold.} Keep empty interval
positions for this argument. As \(a\) increases, \(P_v(a)\) only shrinks. A
vertex moves weakly left. It cannot be strictly to the right of an anchor
\(A_z\) at one tick and strictly to its left at another. The first tick gives
some \(t\notin A_z\) with \(x_{tv}>1/3\), the second some \(s\in A_z\) with
\(x_{vs}>1/3\). The same two chains as above give a contradiction. Thus an
ordinary vertex visits at most three positions in the alternating list of
open intervals and anchors. Four distinct positions would cross some anchor
strictly.

\textbf{Bounding every charge.} Choose \(a\) uniformly on the stated interval for analysis. For each ordered pair,

\begin{equation}\label{tour:prob}
\Pr[u\prec v]\ \le\ 9x_{uv}.
\end{equation}

Different reliable-terminal gaps were already handled. In one gap, terminals
placed in different positions have a separating anchor, so the assertion
follows from their two high comparisons through it. For a terminal \(t\) and
an ordinary vertex \(v\), a strict forward comparison \(t\prec v\) requires
\(t\in P_v(a)\), by the intervening or endpoint anchor. The reverse requires
nonmembership. Each event requires its corresponding comparison to exceed
\(1/3\).

For two ordinary vertices, fix one of the at most three possible positions of
\(v\). We bound the measure of thresholds with \(v\) there and \(u\) strictly
earlier.

\bpoint{$\circ$}{If \(v\) occupies anchor \(A\), then \(P_u(a)\subsetneq
A=P_v(a)\). Fix \(t\) minimizing \(x_{tu}\) over \(A\), independent of \(a\).
We have \(x_{tu}<a\le x_{tv}\). For \(A=\varnothing\) this event is empty.}

\bpoint{$\circ$}{If \(v\) occupies an open interval immediately after anchor
\(A\), then \(P_u(a)\subseteq A\subsetneq P_v(a)\). Fix \(t\) maximizing
\(x_{tv}\) outside \(A\). Again \(x_{tu}<a\le x_{tv}\). There is no event
when the interval has no preceding anchor or no such \(t\) exists.}

In each case the interval length is at most \(x_{uv}\) by~\eqref{tour:lp},
since \(x_{ut}=1-x_{tu}\). Three positions and a threshold domain of length
\(1/3\) prove~\eqref{tour:prob}. Summing after multiplication by \(c_{uv}\)
proves~\eqref{tour:refcost} in expectation. Deterministically take the best
partition found at the midpoints of the finitely many intervals cut out by
the values \(x_{tv}\) and the two domain ends. Endpoints have measure zero.
This proves the required partition bounds in polynomial time.

\bstep{H14}{3}{Resetting without resolving a block}

Treat all vertices in one reference block as tied for \textbf{comparison to
the reference}, even if the block contains terminals. A true layout \(P\)
still has singleton terminals. Call a vertex a mover if it participates in a
strict reversal between two reference blocks. All other vertices are
stationary. All incidence costs \(d_i,\rho_v\) below count only the reference
comparisons in~\eqref{tour:refcost}.

Align the partition and an optimum \(P\) by refining each tie using the other
order, breaking double ties by a common name order. The permutation
inversions are precisely strict reversals between blocks. The connected
components of their graph are common intervals in the same sequence. Every
vertex between two inverted endpoints in either permutation inverts with one
of the endpoints. No vertex inside a nonsingleton component \(C\) is tied in
\textbf{both} orders to a vertex outside \(C\). If that outsider came first,
the insider would be first or tied first in both orders on \(C\) and could
not have an inversion. Reverse the argument if the outsider came last.

\textbf{Stable reset.} In the refined \(P\) replace the interval \(C\) by its
reference refinement. This sorts the vertices in \(C\) by block,
\emph{retaining their order from \(P\) within each block}. Retie all ordinary
runs. This is legal even if there are terminals in an unresolved block. In
particular two vertices of \(C\) in the same reference block cannot lose an
old tie. No terminal in another block can be inserted between them by the
stable sort. Hence all internal costs on such pairs can only decrease.

Let \(E_R,E_P\) be the internal costs in \(C\) on pairs from distinct
reference blocks, respectively in the reference and in \(P\). Let \(J_R\) be
the crossing cost in the reference with one endpoint in \(C\). Newly paid
crossing comparisons must have lost a tie and are charged to \(J_R\) by the
no-double-tie observation. Outside pairs are unaffected. Let \(\sigma_C\)
count the actual cost saved on crossing pairs that become tied. Optimality
implies \(E_P+\sigma_C\le E_R+J_R\). Strict inversions contribute at least
one to \(E_R+E_P\), proving

\begin{equation}\label{tour:stable}
|C|-1+\sigma_C\le 2E_R+J_R
=\sum_{v\in C}\rho_v .
\end{equation}

As before let \(b_i\) count the vertices of block \(i\), and \(d_i=\sum_{v\in i}\rho_v\). Use the two scans

\[
L_1=R_m=0,\qquad L_{i+1}=d_i+(L_i-b_i)_+,\qquad
R_{i-1}=d_i+(R_i-b_i)_+,\qquad \lambda_i=L_i+d_i+R_i.
\]

Extend each scan by one last update. The identity
$\min(b_i,L_i)=L_i+d_i-L_{i+1}$ gives
$\sum_i\min(b_i,L_i)\le\sum_i d_i=2B$. Apply the same argument
to the right scan and include the $d_i$ terms. We obtain
$\sum_i\min(b_i,\lambda_i)\le 6B$. Also
\[
 L_i=\max\left(\{0\}\cup
 \left\{\sum_{h=p}^{i-1}d_h-\sum_{h=p+1}^{i-1}b_h:p<i\right\}\right).
\]
Use the symmetric expansion for $R_i$. Every block strictly inside a
nontrivial component satisfies \(b_i+1\le\lambda_i\). In a block meeting only
component ends, the number \(m_i\) of movers plus the sum of the
corresponding \(\sigma_C\) is at most \(\lambda_i\). Indeed an ending
component consumes all intervening blocks and at least one vertex in the
other endpoint. Subtract these in~\eqref{tour:stable} and bound the remainder
by \(L_i\) plus its share of \(d_i\). At a starting component use \(R_i\) and
the disjoint remaining share of \(d_i\). Thus a block of load less than one
is stationary. No structural property of the interior blocks was used here.

Apply the directional test \textbf{only to pure ordinary blocks}. Their
stationary vertices occupy one common gap, since any separating terminal
would have reversed a strict comparison with one of them. For a mover \(v\)
strictly before this stationary middle, resetting its ending component ties
it to that middle. A double tie to the middle was impossible. All its
payments against that middle were therefore saved. We obtain two bounds, one
for the old unbounded costs and one for the costs clipped at one.

\begin{equation}\label{tour:clip}
\sum_{u\text{ in stationary middle}} c_{vu}\le\sigma_C\le\lambda_i-1,
\qquad
\sum_{u\in B_i-\{v\}}\min(1,c_{vu})
\le \sigma_C+m_i-1\le\lambda_i-1 .
\end{equation}

For a later mover use the reverse costs. In a block entirely moving the
clipped sums are at most \(b_i-1\le\lambda_i-1\). The distinction
in~\eqref{tour:clip} is important. A single other mover could have
arbitrarily high cost.

\bstep{H14}{4}{The integer tournament reduction}

Retain each unresolved block in full, including all its internal arcs. Never join it to a neighboring reference block. Reduce the other blocks as follows.

\bpoint{1.}{Replace a run of \textbf{resolved} zero-load blocks by one
terminal in the run if possible, otherwise by one ordinary vertex. If the run
has no terminal it is a single ordinary block. These vertices were stationary
and all incident crossing costs were zero. Any arc to an outside block
consequently has the forward direction. Restoring a run containing terminals
puts its full sequence at the retained terminal, merging adjoining ordinary
runs. All external vertices are on the prescribed side of every restored
terminal. A single ordinary block goes into its representative's gap.}

\bpoint{2.}{Keep every other resolved terminal. In each remaining ordinary
block take \(H_i=\lambda_i-1\). Keep each vertex of positive incident
reference cost and each vertex with either internal \textbf{unweighted}
degree at most \(H_i\). The unweighted degrees are exactly the clipped sums
in~\eqref{tour:clip}. The remaining set \(W_i\) is stationary in every
optimum and clean across blocks.}

\bpoint{3.}{If \(|W_i|>r_i=2H_i+3\), replace it by a regular unit tournament
of order \(r_i\) with forward unit arcs in the reference between it and other
blocks. Otherwise keep everything. Against a retained vertex in its own
block, let \(a,b\) be the original \emph{total weights} in the two directions
to the group. Since \(a+b\ge |W_i|>r_i\), at most one total can be at most
\(H_i\). If one is, give it exactly that many unit arcs and orient the
remaining new arcs the other way. Otherwise use \(H_i+1,H_i+2\) in the two
directions. Keep all other arcs with their old weights.}

All retained incidence costs \(d_i\) are unchanged. A shortened positive
block still absorbs its entire incoming scan in either direction. In a zero
run both scans are zero. Thus the computed loads agree exactly on the
retained blocks. This reasoning applies to a coarse reference with arbitrary
unresolved blocks in the \textbf{new} instance. In particular each regular
replacement has both degrees at least \(H_i+1\) and is stationary in all
reduced optima.

Project by using each stationary group's gap and restricting zero runs. Lift
by restoring the groups and runs. Against any group in a pure block, a
retained vertex pays zero when tied. If strictly separated, its paying
directional total against that group is at most \(H_i\) by the \textbf{first}
bound in~\eqref{tour:clip}. This holds for original and reduced optima, so
the total is preserved exactly by the unit arcs. All changed cross-block
pairs remain free since there is no strict reversal with a stationary vertex.
Interactions within unresolved blocks are unaltered. Applying the two maps to
optima on their respective sides proves equality of minima. They are inverse
on optima, since a stationary group has one gap and each restored terminal
has fixed position relative to all exterior vertices. This proves the
bijection. For positive arc weights, optimal layouts and minimum deletion
sets determine each other by the terminal comparisons, just as for unit
tournaments.

\textbf{Size.} A resolved positive block contributes at most \(6\min(b_i,\lambda_i)-1+d_i\) vertices as follows. If $z$ vertices
have incoming degree at most $H_i$, then $\binom z2\le z H_i$
by counting the edges among them. The same argument for outgoing
degree shows that at most $4H_i+2$ vertices are kept by degree.
The shortened group contributes at most $2H_i+3$, and
$6H_i+5=6\lambda_i-1$. The trivial upper bound by $b_i$ and
the same bound for a positive terminal give the stated minimum. Positive
integral weights imply at most \(d_i\) vertices of positive incident cost.
There is at most one more zero run than the number of resolved positive
blocks plus the number of unresolved blocks. The latter number is at most
\(M\). Including the \(M\) vertices themselves, the order is at most

\[
38B+2M+1\le (38\cdot9+32)F+1=374F+1.
\]

\textbf{Budget.} For decision reject if \(F>k\). Otherwise cap weights at
\(k+1\), which cannot introduce a new layout of cost at most \(k\). This
gives the stated bit bound. For exact optimization without a cap, the
reduction retains the original weights on the necessary pairs. For a minimum
within the budget, use the kernel with the cap. The count and witness
transfer whenever the answer is positive. The inverse maps are auxiliary for
lifting. The decision instance alone is an ordinary weighted tournament.

\bstep{H14}{5}{Mixed rational costs}

The LP, partition and inequalities~\eqref{tour:stable}--\eqref{tour:clip} used only
$c_{uv},c_{vu}\ge0$ and $c_{uv}+c_{vu}\ge1$. With rational costs
the number of positive-load blocks need not be linear in $B$.
We now explain the additional reduction. It maintains a constant
offset in the value and a bijection on minimum layouts. Here and
below $B$ and $M$ are the total reference cost and the total
size of the unresolved blocks.

\paragraph{Short intervals of small load.}
Put $\tau=1/6$. Leave all unresolved blocks intact, breaking
the sequence at each of them. Call a resolved block light if
$\lambda_i<\tau$. At most $36B$ resolved blocks are not light,
by the bound on $\sum_i\min(b_i,\lambda_i)$. In every maximal
stretch of light blocks form consecutive chunks greedily,
keeping $\sum_i d_i\le\tau$ within each chunk. Two consecutive
chunks in one stretch have combined sum above $\tau$ and the
total of the $d_i$ is $2B$. There are therefore at most
$36B+M+1+4B/\tau=60B+M+1$ chunks.

Within a chunk containing terminals collapse the closed interval
from the first terminal through the last to one terminal. Add
the old reference cost internal to that interval to the offset.
Replace each remaining exterior ordinary block of the chunk by
one ordinary vertex. A chunk with no terminal is a single ordinary
block. Thus at most three representatives suffice. Every old
vertex of a light block is stationary. The two terminal ends of
the collapsed interval fix its position relative to all outside
vertices. Ordinary boundary blocks may share gaps with other
blocks and are therefore retained separately.

\paragraph{Larger ordinary blocks.}
Keep every remaining terminal. In a nonlight, purely ordinary
block put $H_i=\lceil\lambda_i\rceil$. Keep individually each
vertex with either directional sum of the costs clipped at one
at most $H_i$. On a set of $z$ vertices with low sum in one
direction the internal contributions are at least $\binom z2$,
so $z\le 2H_i+1$ when $z>0$. At most $4H_i+2$ vertices are
kept by these two tests. The other vertices $W_i$ are stationary
by~\eqref{tour:clip}. For $|W_i|>r_i=2H_i+3$ replace them by $r_i$ vertices
with mutual costs $1/2,1/2$.

For each retained vertex in the block let $a,b$ be its two
\emph{unclipped} totals against $W_i$. If $a\le H_i$ give the
new totals $a,r_i-a$. If $b\le H_i$ give them $r_i-b,b$.
The rules cannot both apply since $a+b\ge |W_i|>r_i$.
Otherwise use $r_i/2,r_i/2$. Distribute the totals evenly over
the new group. In each direction, if either the original or the
new total is at most $H_i$, the two totals agree.

\paragraph{Across blocks.}
Consider two groups from different resulting reference blocks
in their reference order. Retain the costs of a pair of unchanged
singletons. Otherwise, for groups $A,A'$ and their new sets
$U,U'$, give each new forward pair cost
\[
          \frac{\sum_{u\in A,\,v\in A'} c_{uv}}{|U|\,|U'|},
\]
and its reverse the complementary cost. A changed light group
has at most $\tau$ total reference cost to other groups.
A shortened nonlight group has at most $d_i\le\lambda_i<r_i$.
Thus the forward entry is in $[0,1]$. A surviving block keeps
its old incident total. A collapsed interval has new incident
total at most $\tau$.

The new left scan on entry to any block or collapsed interval
is at most the old value there plus $\tau$, by induction.
For unchanged sizes use that $x\mapsto(x-b)_+$ is increasing
and 1-Lipschitz. The size of a shortened nonlight block is at
least $r_i>\lambda_i+\tau$, so it absorbs the entire incoming
load. At a changed light group the input is at most $2\tau<1$
and the next value is at most $\tau$. The right scan has the
symmetric bound, comparing with the last block of a collapsed
interval. Hence every light representative has load at most
$5\tau<1$. In a nonlight block $\lambda_i'\le\lambda_i+2\tau$,
and a replacement vertex has both clipped directional sums at
least $(r_i-1)/2=H_i+1>\lambda_i'-1$. It too is stationary
in every reduced optimum.

\paragraph{Lifting and size.}
Project and lift stationary groups in their common gap. Across
groups in distinct blocks all changed comparisons are tied or
forward, hence pay zero or exactly the same forward total.
Within one nonlight block a paying direction against a stationary
group costs at most $\lambda_i-1$ or $\lambda_i'-1$ on the two
sides by~\eqref{tour:clip}. Both are at most $H_i$, so that total is preserved.
The terminal-ended intervals have only the fixed cost already
placed in the offset. Their expansion is forced. The two maps
are inverse on optima since the order inside an ordinary gap is
irrelevant. Each nonlight resolved block contributes at most
$6\min(b_i,\lambda_i)+11$ vertices. Including the chunks and
unresolved vertices gives at most
\[
  6\cdot6B+11\cdot36B+3(60B+M+1)+M=612B+4M+3 .
\]

\paragraph{Bit complexity.}
For a decision threshold $K$ first reject if the LP value exceeds
$K$. Subtract the offset and reject a negative balance. Write
$m'$ for the number of remaining pairs. The order
bound above is at most $5572K+3$, using $B\le9F$,
$M\le16F$ and $F\le K$. Thus $m'$ is polynomial
in the requested threshold plus one. Apply Frank--Tardos
compression in the form of~\cite[Theorem~1]{costs:ft} to the
two costs of each pair, the adjusted threshold and the number
one. Use norm bound $2m'+\lceil K\rceil+6$. This preserves the
sign of each entry and of each pair sum minus one, the comparison
of any two layout costs, and comparison with the adjusted threshold.
It also preserves the comparison of the adjusted threshold with
$\lceil K\rceil$ times the last coordinate. Divide by the positive
new last coordinate. All costs now have polynomial bit length in
$\lceil K\rceil+1$ and all optimal layouts and ties are preserved.
Recover exact original scores on lifting. If all vertices are
terminals this includes normalized pair rankings. For explicit
voter preferences this gives a compression to weighted ranking.
\end{prooftext}
\clearpage
\unit{spanning}{Degree-constrained spanning trees and forests}
\section{A different use of the downward-closed basis}
Here the objects selected are edges to \emph{keep}. A forest's
labelled degree vector records the degree at every individual
vertex. The same downward-closure argument used for positive hits
in Section~\ref{chap:support} can keep one cheapest forest per such
vector. It is insufficient for an arbitrary extra requirement on
which vertices lie in the same tree.

\begin{theorem}[Degree lists and integer costs]\label{sp:tree}
Let $G$ be an $n$-vertex graph. Give each vertex an explicit list
of permitted degrees and every edge an integer cost of magnitude
at most $n^C$ for a fixed constant $C$. There is
a deterministic algorithm for a minimum-cost spanning tree
with the required degrees in
\[
   2^{O_C(n\log\log(n+16)/\log^{1/4}(n+2))}
        N^{O(1)}
\]
time. One can also impose a lower bound on the number of
vertices of degree at least two.
\end{theorem}

\begin{lemma}[Cheapest degree vectors]\label{sp:deg}
For $1\le h\le n$ we can give a family of subgraphs with
$O(n^2/h)$ edges each, in total deterministic time
$2^{O(h\log(2+n/h))}N^{O(1)}$. For every degree vector realized
by a forest, some member contains a cheapest realizing forest.
\end{lemma}
\begin{proof}
Give $uv$ the column $e_u+e_v$ over $\mathbb F_2$. Their wedge
$z(F)$ on an edge set $F$ is nonzero exactly for forests. A
cycle gives a dependence, and repeatedly removing a leaf proves
independence for a forest. Index the edges once. Compare sets
lexicographically by
\[
            \left(\sum_{e\in F}c_e,\ 
                        \sum_{e\in F}2^{\operatorname{index}(e)}\right).
\]
Both coordinates are additive on disjoint unions,
and the second breaks every tie with only a
polynomial number of bits. For each degree vector take
the greedy linear basis of the wedges in this order.
The first nonzero entry survives.

The union of these bases is downward closed. A discarded subset
has a dependence on earlier sets of the same degrees. Multiply
by the wedge of the rest. Repeated edges give zero, and each
remaining term has the desired degrees and a smaller key.
At size $j$, a degree vector sums to $2j$ and uses at most $2j$
coordinates. All its wedges live on these coordinates, in
dimension at most $2^{2j}$. Consequently the total number retained
through size $h$ is at most
\[
            (h+1)2^{2h}\binom{n+2h}{2h}<D^h,\qquad
            D=200\lceil n/h\rceil^2 .
\]

A membership test for a given vector $a$ of sum $2j$ needs only
edges induced by its support. Scan them in fixed order and keep
a greedy basis of partial wedges at each partial degree vector
$a'\le a$. At a step either skip the edge or take it and multiply
by its column, then merge the two lists by key and eliminate.
At every key threshold the retained rows span all rows up to
that threshold. This invariant follows by linearity and by
preservation of the order on adding a common edge. There are at
most $\prod_v(a_v+1)\le2^{2j}$ states and at most $O(j^2)$
edges to scan. This costs $2^{O(j)}N^{O(1)}$. Generate the small
levels by extending only retained sets. Use the frequency
step of Lemma~\ref{lc:containers}, as in
\cite[Lemma~3.1]{containers}, with threshold $1/D$ at level $h$.
It gives the asserted time and size $O(Dh)$.
\end{proof}

\section{A sparse decision with a forest constraint}
\begin{proof}[Proof of Theorem~\ref{sp:tree}]
Let a candidate graph have $m$ edges. Put one bit per edge and
use bounded fan-in gates to require $n-1$ selected edges and all
degree tests. A binary sum of $a$ bits and a complete lookup on
its value each take $O(a+1)$ gates. Sum first by vertex and then
for the internal-vertex count. The total is $O(n+m)$.

For a cost threshold, shift costs to nonnegative values, using
the fixed edge count to adjust the threshold. For large $n$, represent each cost
in base $2^{\lfloor(\log_2 n)/2\rfloor}$. There are $O_C(1)$
digits. At each position group the edges by the value of the
digit and count the selected members of each group, in total
$O(m+\sqrt n)$ gates per position. The $O_C(\sqrt n)$ counts
then contribute with known multipliers and place values. Ordinary
binary arithmetic takes $O_C(\sqrt n\log^2(n+2))=O_C(n)$ gates
to multiply and add them. The polynomial magnitude bound enters
only at this step.

\step{Turn the circuit into a graph}
For each bit make a pair of state vertices. For each gate make
one group of vertices indexed by its legal tuples of incident
values, with an additional unary output test. Declare vertices
of one group mutually incompatible, and each tuple incompatible
with every incident bit value that disagrees with it. For every
incompatible pair add its edge and a private vertex completing
a triangle. In addition make one native vertex for each original
vertex and join the true bit of an edge to its two native endpoints.
Call the new private vertex of an incompatibility
its tip. With $\mathcal U$ the groups, including
the bit pairs, the feedback vertex budget is
\[
                     K=\sum_{U\in\mathcal U}(|U|-1).
\]
The native vertices and tips add nothing to this
budget.

Given a correct tree, keep the native vertices, one correct
value per group and all private tips. The tips are leaves or
isolates. The rest is a subdivision of the chosen tree. Conversely,
if both ends of an incompatibility survive, its tip was bought.
Buy an endpoint at that expense. After resolving all such pairs
restore the tips, which now have degree at most one. Each group
has at most one survivor, and the budget forces exactly one per
group and every native vertex to survive. The remaining bit
assignment passes the circuit. Its $n-1$ chosen edges form a
forest, hence a spanning tree. The reduction is used for decision.
There is no multiplicity assertion.

\step{Set the scale}
Put $f=\max\{2,\lceil\log^{1/4}(n+2)\rceil\}$ and
$h=\lceil n/f\rceil$. Each subgraph has $O(nf)$ edges.
The feedback vertex instance has $q=O_C(nf)$ vertices and
$O(q)$ edges, as each gate and incident tuple has bounded arity.
Apply the density-sensitive counting algorithm of Wu and
Wang~\cite[Theorem~6, Eq.~(20)]{ww}. Its Hypothesis~1 is
Theorem~\ref{ori:btc}, with both the precision and the
truncation length allowed to grow linearly. In this
application the graph has linear edge count, so the
density parameter $1+\log(1+|E|/q)$ is bounded. The exponent
is $O(q\log\log(q+16)/\sqrt{\log(q+2)})$ since the density factor
is bounded. The logarithm of the number of subgraphs is
$O(n\log(2f)/f)$. These give the stated bound. Use threshold
queries and delete input edges that are unnecessary at the
optimum until only a witness remains.
\end{proof}

\closingpiece{370pt}
\section{Changing the parameter to retained edges}
\phantomsection\label{sp:internal}\step{Internal vertices}
For unweighted Maximum Internal Spanning Tree with requested
number $k$ of internal vertices, first use the $2k$-vertex
kernel~\cite{mist}. The preceding exponent now uses $k$ in
place of $n$. Decision self-reduction can be performed on the
original graph when a witness is desired.

\begin{proposition}[A core for a bounded-degree forest]\label{sp:bounded}
Fix $b\ge1$. Given a graph $G$ and $k\ge1$, ask
whether $G$ has a forest subgraph of maximum degree
at most $b$ and at least $k$ edges. In polynomial time
one can return a witness or an equivalent induced
subgraph with fewer than $2(b+1)k$ vertices.
\end{proposition}
\begin{proof}
Take a maximal matching. If it has at least $k$ edges,
return any $k$ of them as a forest. If it has fewer than $k$ edges, its
endpoint set $X$ has size less than $2k$ and the remainder $I$
is independent. Give each $x\in X$ exactly $b$ slots. Each
$i\in I$ sees all slots of its neighbors. Take a maximum
matching to the slots and keep its matched vertices $Y\subseteq I$.

From unmatched $I$ vertices follow alternating paths, taking
unmatched edges toward slots and matched edges back. Let $R$
be the reached vertices in $I$. Every slot adjacent to $R$ is
reached and matched back into $R$, by maximality of the matching
size. Given a witness forest, remove all edges incident to $R$.
If $x$ lost an edge, all $b$ of its slots are reached. Replace
its lost incidences by distinct leaves matched to those slots.
Those leaves now have no other edge, so no cycle is created.
Every degree bound and the total edge count are preserved. The
vertices used now lie in $X\cup Y$. The reverse direction is
inclusion.
\end{proof}

Run the preceding degree-vector and feedback vertex constructions
on the core with exactly $k$ selected edges. Excess edges can be
removed from a forest. For $b=2$ there is a faster last step.
On a core of $q$ vertices, reject $k>q-1$ and handle the smallest
orders directly. Add $q-k$ pairwise adjacent universal vertices.
A Hamiltonian cycle now exists precisely when at most $q-k$
paths cover the original vertices, allowing singletons. Place
one universal vertex between successive paths cyclically, inserting
any surplus consecutively. Deleting them reverses the construction.
Such a path cover gives at least $k$ edges. Apply
\cite[Theorem~1.2]{containers} with both arcs for each edge to
obtain the exponent $O(k(\log\log(k+16))^2/\sqrt{\log(k+2)})$
for Maximum Linear Forest.
\clearpage
\unit{gain}{Edge deletion measured by the gain above a guarantee}
\noindent
For a graph with $m$ edges the optimum of \prob{Edge Bipartization}
is $m-\operatorname{MaxCut}(G)$. For a digraph with $m$ arcs the
optimum of \prob{Feedback Arc Set} is $m$ minus the maximum number
of forward arcs in a vertex order. This follows by coloring the
bipartite survivor in the first problem and by taking a topological
order of the acyclic survivor in the second. In both cases we
can measure the number of edges or arcs \emph{saved} over the
expectation $m/2$ instead of the number deleted. These parameters
can be very far apart. In a clique the deletion number is quadratic
and the gain over the mean is linear in the order of the graph.

We give a common calculation for both gains. Its relationship to
the ordering arguments earlier in the paper is particularly useful
in the directed case. We will have to guess how a few important
vertices are ordered, but only the resulting orientations of
specified pairs matter. An indegree sequence encodes those
orientations at the required cost.

\section{Pair scores above their mean}\label{gain:problem}
Take a fixed alphabet $[q]$ and a set of sites. The objective is a
sum of signed integral unary and binary tables on their labels,
with entries given in binary. A binary table may additionally
depend on which endpoint comes first in a common linear order.
Aggregate all contributions on the same pair.
Write $p_i(a)$ for the unary score and $p_{ij}^+(a,b)$,
$p_{ij}^-(a,b)$ for the scores at labels $a,b$ when
$i$ precedes $j$ and when $j$ precedes $i$, respectively,
using $i<j$ for their input indices. Our baseline is
\[
 \mu=\frac1q\sum_{i,a}p_i(a)
       +\frac1{2q^2}\sum_{i<j}\sum_{a,b}
                   (p_{ij}^+(a,b)+p_{ij}^-(a,b)).
\]
This is the expectation for independent uniform labels
and an independent uniform order. There are no hard constraints
on either choice. The question is whether a score at least
$\mu+k$ is attainable. We state bounds for integral $k>0$.
For a positive rational gain we use its ceiling as the
running-time parameter, keeping the exact threshold in comparisons.

\begin{theorem}[Gain above the mean]\label{gain:main}
For each fixed alphabet size the following hold.
\begin{enumerate}
\item For scores independent of the order, the fixed-width SAT
estimate in~\eqref{A:eq:Q} at width three gives deterministic decision
and recovery in
\[
          2^{O_q(k/(\log\log(k+16))^{1/4})}N^{O_q(1)} .
\]
\item When scores also depend on relative order, there is
a deterministic $\rateK$ decision and recovery algorithm.
\end{enumerate}
\end{theorem}

For $k\le0$ conditional expectation suffices. In this section
quantities of polynomial magnitude can be represented by
$O(\log(k+2))$ bits. We will arrange that this bound holds for
the coefficients in the last computation even though the original
score tables may contain much larger integers.

\subsection{The number of relevant labels}
For the first part take $q\ge2$, since a one-letter alphabet is
trivial. Combine all tables on the same pair and treat repeated
arguments as unary terms. Subtract the row and column means of
each table and add its grand mean, moving the resulting unary terms
to the endpoints. After centering the unary terms we have
\begin{equation}\label{gain:anova}
       P(x)-\mu=\sum_i h_i(x_i)+\sum_{i<j}C_{ij}(x_i,x_j).
\end{equation}
Each $h_i$ has mean zero and each row and column of $C_{ij}$
has mean zero. Denominators divide $q^2$. A variable is relevant
when its unary term or an incident centered pair table is nonzero.

\begin{lemma}[How many sites affect the score?]\label{gain:size}
In polynomial time one can find a labeling of gain at least $k$
or reduce to fewer than $3q^2k$ relevant variables and centered
entries of magnitude $O_q(k)$, keeping the exact score of every
remaining assignment.
\end{lemma}
\begin{proof}
Discard the irrelevant variables. On the $v$ remaining ones
take a maximal matching of size $p$ in the graph of nonzero
centered tables. Each nonzero table has a nonzero mixed difference
\[
          C(a,b)+C(a',b')-C(a,b')-C(a',b).
\]
Indeed if all such differences vanished the table would be a
sum of two unary terms and centering would annihilate it.
The difference is integral, as the removed terms cancel.
Interchange $b,b'$ if necessary to make it positive.

For each matched edge start with the independent uniform pair.
Move mass $1/q^2$ from each negative corner of the difference to
the corresponding positive corner. Both marginals stay uniform
and the gain is at least $1/q^2$. Sample different matched pairs
and the unmatched sites independently. Only the matched tables
change their expectations, so we can attain gain at least $p/q^2$
by fixing the blocks successively by conditional expectation.

Alternatively expose each matched vertex independently uniformly,
then optimize each unmatched site against its neighbors. The unmatched
sites are independent. For any such site with a neighbor, use a
mixed difference on its edge to the last neighbor to be exposed.
After fixing all other neighbors, the difference of the two
indicated label scores changes by at least one between two values
of the last neighbor. Its expected absolute value is at least
$1/q$. The maximum of $q$ numbers exceeds their mean by at least
their range divided by $q$. Thus optimizing this site gives an
expected improvement of at least $1/q^2$. An isolated relevant
variable has a nonconstant unary term with integral differences,
which gives at least the same improvement.

This second argument is constructive even for binary costs. At
an intermediate step take the expected score when unfixed labels
are uniform. For each unmatched site add $1/q^2$ until its last
neighbor is exposed, and thereafter add its actual best-minus-mean
improvement. At an isolated site use the actual improvement from
the start. The conditional expected value of this estimate cannot
decrease at any exposure. Each candidate value is computable by
evaluating individual tables. Thus we can realize an improvement
of at least $(v-2p)/q^2$ over the original mean. If neither bound
reaches $k$ then $v<3q^2k$.

Finally fix one or two labels in every possible way and average over
the others. If any conditional gain reaches $k$, complete that
assignment by conditional expectation. Otherwise the gains for
each chosen set of positions have mean zero, so every such gain
is between $-(q^2-1)k$ and $k$. For one site this is $h_i$.
For two sites it is $h_i+h_j+C_{ij}$ at the specified values.
This gives the entry bounds.
\end{proof}

\section{A short circuit for the residual score}\label{gain:spectral}
The remaining instance can have quadratically many nonzero tables.
We give the two matrix arguments needed to deal with this density.
The first uses the spectral perturbation underlying the discrepancy
bounds of Janzer, Tomon and Yip~\cite{jty}. The second adapts the
block decomposition of Beke et al.~\cite{bghjn}. We include the
construction and bit bounds because the threshold in the algorithm
is allowed to grow with $k$.

\begin{lemma}[Leaving a positive semidefinite remainder]\label{gain:cube}
Let $M$ be a symmetric integral matrix with zero diagonal, $g$
a positive integer and $B>0$ rational. In deterministic polynomial
time one can find a rational point $z\in[-1,1]^n$ with
$z^\top Mz\ge B$, or delete fewer than $B/g$ coordinates to
leave a principal submatrix with $gI-M_R$ positive semidefinite.
\end{lemma}
\begin{proof}
Start at $z=0$ and freeze coordinates at the boundary. On the free
coordinates $R$, either $gI-M_R$ is positive semidefinite or there
is a rational direction $v$ supported on $R$ with
$v^\top(M-gI)v>0$. Choose the sign of $v$ to make the linear term
$v^\top(M-gI)z$ nonnegative. Move until a new coordinate freezes.
We preserve $z^\top(M-gI)z\ge0$. As soon as $g$ times the number
of frozen coordinates reaches $B$, the first conclusion follows
from $z^\top Mz\ge g\|z\|^2$.

For the rational computation, eliminate positive diagonal pivots
by Schur complements. A negative diagonal gives the desired
direction. A zero diagonal with a nonzero off-diagonal entry also
gives such a direction on two coordinates, by adjusting the sign
and magnitude at the zero diagonal. A zero row may be removed.
Lift a negative direction through the eliminated coordinates by
minimizing at each pivot. The minor formulas give polynomial
bit lengths, since each iteration starts with an original principal
submatrix. Scale the resulting direction to an integer vector.
The common denominator of $z$ can grow by at most the absolute
value of the limiting direction coordinate in that step. There
are at most $n$ steps.
\end{proof}

A block matrix here has entries in $\{0,1\}$. Its ones are a union
of rectangles $P_i\times Q_i$ with pairwise disjoint $P_i$ and
pairwise disjoint $Q_i$. No disjointness between a row set and
a column set is required.

\begin{lemma}[Signed block decomposition]\label{gain:block}
For a positive semidefinite integral matrix $H$ of order $n$ with
constant integral diagonal $g\ge1$, one can construct
\[
                  H=\sum_{\ell=1}^L \sigma_\ell H_\ell,
              \qquad L\le 2^{O(g^4)},\qquad \sigma_\ell\in\{-1,1\},
\]
where each $H_\ell$ is a block matrix. The bit complexity is
$2^{O(g^4)}n^{O(1)}$.
\end{lemma}
\begin{proof}
Take formal column vectors $v_y$ with Gram matrix $gH$, and unit
row vectors $u_x=v_x/g$. The initial cross inner products are
exactly $H_{xy}$. Work with rational combinations of the original
columns, using the Gram matrix directly. A singular Gram matrix
causes no difficulty.

At depth $j$ keep the row vectors fixed and the current column
norms squared at most $g^2-j/16$. Each cross inner product is
within $\epsilon_j=3^{j-16g^2-1}/32$ of an integer. We seek
the rounded cross matrix. At depth $16g^2$ it is zero. First
collapse identical rounded columns. On returning from this node
duplicate each representative in its rectangle in every output
layer. This preserves both disjointness conditions.

Put
\[
       \eta=\epsilon_j/(2g+2),\qquad
       \rho=\eta/(2g+3),\qquad T=\lceil 2\rho^{-(16g^2+1)}\rceil.
\]
If some row has at least $2T$ nonzero rounded entries, take at
least $T$ columns of the same sign there. We find a subset $S$
of size at least two on which, in every listed row, one rounded
value occurs on at least a $1-\eta$ fraction of $S$.

Indeed, if a row fails this condition, two of its at most $2g+3$
rounded classes have relative size at least $\rho$. Recurse on
both classes. Let $p$ be a point closest to zero in the current
convex hull. The two child hulls are separated by at least
$1-2\epsilon_j\ge1/2$ in the failing row. One child is therefore
at distance at least $1/4$ from $p$. Every $w$ in the parent hull
satisfies $\|w\|^2\ge\|p\|^2+\|w-p\|^2$. The minimum squared norm
in that child rises by at least $1/16$. A branch chosen in this
way must stop before $16g^2+1$ splits, and all nodes searched to
that depth have size at least two by the choice of $T$. The
algorithm need only compare the rounded values.

Let $a$ be the mean of the columns in $S$. In the initial same-sign
row the projection of $a$ has absolute value at least
$1-\epsilon_j$, so $\|a\|^2\ge1/16$. Distinct columns in $S$
have distance at least $1/2$ because their rounded profiles
differ. The variance identity gives
\[
  \|a\|^2=\mathbb E_y\|v_y\|^2-
           \tfrac12\mathbb E_{y,y'}\|v_y-v_{y'}\|^2
         \le g^2-j/16-1/16.
\]
Choose $y_0$ with $\langle a,v_{y_0}-a\rangle\ge0$, which exists
by averaging. For $b=v_{y_0}-a$ we have
$\|b\|^2\le\|v_{y_0}\|^2-\|a\|^2\le g^2-j/16-1/16$.
In every row the projection of $a$ is within
$\epsilon_j+(2g+2)\eta=2\epsilon_j$ of the majority integer,
and that of $b$ is within $3\epsilon_j$ of the difference.
The two rounded columns therefore sum to the old rounded
column and both respect the next error bound.

Remove $y_0$ from consideration and save $a,b$ in two child
matrices at its index. Continue until every remaining row has
fewer than $2T$ nonzero rounded entries. In the unsplit
remainder put the first unit of each positive entry in its row
order into successive layers, repeating its column index according
to magnitude. Do this separately for the negative entries.
Each such layer has at most one one per row. Grouping rows with
the same column gives the required rectangles. The total here is
at most $4T(g+1)$ layers. Recurse once on each saved matrix, using
zero columns wherever a position did not split.

There are $2^{O(g^2)}$ recursive nodes, at most $n$ column splits
at each node, and $2^{O(g^2)}$ trials per split. Since
$\log T=O(g^4)$ the layer and time bounds follow. The common
denominator at depth $j$ divides $(n!)^j$. The coefficient
one-norm grows by at most a factor two per level. Hence exact
rational operations have bit lengths polynomial in $n,g$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gain:main}, part 1]
Use label $q$ as the reference. For $a,b<q$ and $i<j$ put
\[
    M_{ia,jb}=C_{ij}(a,b)-C_{ij}(q,b)-C_{ij}(a,q)+C_{ij}(q,q).
\]
Extend symmetrically and use zero diagonal blocks. The matrix is
integral by the mixed-difference calculation. For independent
label distributions $p_i$, put $t_{ia}=p_i(a)-1/q$. Centering
gives
\[
   \mathbb E P-\mu=
     \sum_{i,a<q}(h_i(a)-h_i(q))t_{ia}+\tfrac12 t^\top M t .
\]
The missing coordinate at label $q$ is determined by the other
deviations. With $d=q(q-1)$ both $t=z/d$ and $t=-z/d$ are valid
for any $z$ in the unit cube. Their gains average to
$z^\top Mz/(2d^2)$. Apply Lemma~\ref{gain:cube} with $B=2d^2 k$.
In the first outcome one distribution reaches the threshold in
expectation. Fix its labels by conditional expectation.

In the second outcome fix whole variables containing any deleted
coordinate. There are fewer than $2d^2k/g$ such variables. Enumerate
their labels. On the remaining coordinates $R$, $H=gI-M_R$ is
positive semidefinite. For a deterministic label put
$y_{ia}=q[x_i=a]-1$. Substituting $t=y/q$ into the expectation
identity gives the exact score. After scaling by $2q^2$ the
residual quadratic contribution is
\[
            y_R^\top M_R y_R
              =g\sum_{(i,a)\in R}y_{ia}^2-y_R^\top H y_R .
\]
Terms involving fixed labels have become constant or unary.
Differences of the $h_i$ at one site have denominator dividing
$q$, so the scaled expressions are integral. By
Lemma~\ref{gain:size} all unary entries now have magnitude
$O_q(k^2+g)$, and the total constant after subtracting the
mean is polynomially bounded in $k+g$.

For each layer in Lemma~\ref{gain:block} the calculation is
\[
         y^\top H_\ell y
           =\sum_j\left(\sum_{i\in P_j}y_i\right)
                   \left(\sum_{i\in Q_j}y_i\right).
\]
The number of row and column occurrences in a layer is $O_q(k)$.
Binary gates for the sums cost linear size. For rectangle dimensions
$p,r$ the multiplication costs
$O(\log(p+2)\log(r+2))=O(p+r)$ gates. Separate positive and
negative contributions and sum the answers by carry-save addition.
The total number of input bits to these additions is also linear
per layer.

Handle the unary terms with one-hot label indicators. For $g\le k$
the weights use a constant number of digits in radix
$2^{\lceil\log(k+2)/2\rceil}$. For each digit count indicators
with the same digit value, separating signs. These counts use
linear total size. Multiplying by the digit values and summing
the resulting $O_q(\sqrt{k+2})$ integers per digit costs
$O_q(\sqrt{k+2}\log^2(k+2))=O_q(k)$ gates.

We have obtained an exact Boolean circuit for any score threshold
on this branch with $O_q(k(1+L))$ gates. Encode the gates in both
directions by 3-CNF. For the quantitative assertion take
$g=\max(1,\lfloor c(\log\log(k+16))^{1/4}\rfloor)$ for a sufficiently
small constant $c$, so that $1+L=O(\log^{1/4}(k+2))$.
The outer cost is $2^{O_q(k/g)}$. For the SAT calls
\eqref{A:eq:Q} at width three gives an exponent
$O_q(k\log\log(k+16)/\log^{1/4}(k+2))$, which is smaller for large
$k$. To use only the qualitative part of Theorem~\ref{hyp:sat}, take $g$ a sufficiently
large \emph{fixed} constant for each desired rate. Then each
branch has only $O_{q,g}(k)$ gates. Apply Proposition~\ref{g:three}
with the same simulation of rates. Pins yield the labels.
\end{proof}

\section{Checking the chosen precedences}\label{num:precedence}

We give the order calculation needed for a gain above the
mean. The number of comparisons can be quadratic in the
number of events. We first keep just enough comparisons
to route the events that have to be checked together.
All comparisons will still be enforced.

\begin{theorem}[Strict precedences]\label{num:acyclic}
There are $n$ events with at most a fixed number of modes
each. For every pair of events and modes the input can
require either or both strict precedences when those modes
are chosen. There are also $O(n)$ Boolean variables and
polynomially many bounded-arity restrictions on modes and
bits. Deterministic decision and recovery of the modes,
bits and a common linear order take $2^{o(n)}N^{O(1)}$
time.
\end{theorem}

Give each possible mode of each event a distinct vertex
and require exactly one chosen vertex per event.
A precedence is now a fixed arc between two vertices,
active whenever both are chosen. A strict comparison
of a vertex with itself simply forbids that choice.
Write $m=O(n)$ for the total number of vertices. Parallel
copies of the same arc can be discarded.
In this graph a mode selection extends to a linear
order exactly when its active arcs form a directed
acyclic graph. For example, two required opposite
precedences are a two-cycle and rule out the joint
choice of the two modes. The following forest is
used to transmit vertex names. Omitting an arc
from the forest never removes its precedence.

\begin{lemma}[A forest of tight arcs]\label{num:tight}
Give the chosen vertices real numbers $z_v$ such that
$z_x\le z_y$ on each active arc $xy$. Call an active arc
tight when $z_x=z_y$. For every fixed rate in $m+1$ we
can offer lists of $O(m+1)$ arcs such that some list
contains a spanning forest of the undirected graph of
tight arcs. The algorithm uses neither the chosen vertices
nor the numbers.
\end{lemma}
\begin{proof}
Order all arcs once and take the greedy graphic basis
of the tight arcs on the underlying undirected graph,
allowing opposite arcs to be parallel. Deleting other
arcs cannot dislodge a retained one from the greedy
basis, since it had no earlier path between its ends.

For a set $A$ of arcs form the vector $v(A)$ of all its
tail counts and head counts, with separate coordinates.
Given $v$, let $P(v)$ consist of the arcs that occur in
at least one \emph{multiset} with counts $v$. Take as our
family all sets $A$ contained in the greedy graphic basis
on $P(v(A))$. It is downward closed. Indeed for
$B\subseteq A$ one has $P(v(B))\subseteq P(v(A))$ by
adjoining $A\setminus B$.

If $A$ is the basis of the true tight arcs, then every
multiset with counts $v(A)$ uses only chosen vertices.
Its sum of differences $z_y-z_x$ is fixed by the counts
and is zero. Since all the terms are nonnegative, each
arc in $P(v(A))$ is tight. Thus $A$ belongs to our family.

For size at most $j$ enumerate nonnegative vectors of
total at most $2j$ in $2m$ coordinates, at most
$\binom{2m+2j}{2j}$ possibilities. For a fixed vector
compute reachability from zero in its box of subvectors
by adding one arc at a time. The box has size at most
$2^{2j}$ since $\prod_i(1+v_i)\le2^{\sum_i v_i}$.
An arc is in $P(v)$ precisely when its subtraction leaves
a nonnegative reachable vector. Enumerate subsets of
at most $j$ arcs of the resulting basis of size at most
$m$ and test the prescribed counts. These bounds give
\eqref{lc:levels} and its enumeration time with absolute
constants at scale $m+1$. Apply the direct part of
Theorem~\ref{lc:theorem}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{num:acyclic}]
Fix a small rate $\eta$ and choose a large constant $b$
later. Give each chosen vertex one of $b$ ordered bins.
For coverage, take consecutive segments of a witnessing
order of length at most $\lceil m/b\rceil$. Require the
bin numbers to be nondecreasing along all active arcs.
An arc within a bin is now tight.

Apply Lemma~\ref{num:tight} at rate $\eta$. On a branch
let $H$ be the underlying graph of its entire list.
Its size is at most $am$ for some fixed $a\ge2$ independent
of $b$. For coverage, in each bin the components of the
active tight arcs in this list equal the components of
all active arcs in the bin. Call a vertex high if its
degree in $H$ exceeds the threshold of
Lemma~\ref{hw:lem:send}, with these $a,b,\eta$.

\paragraph{Local checks and transmissions.}
With $h=\lceil\log(b+2)\rceil$, handle locally each
component of fewer than $h$ vertices containing no high
vertex. More precisely, each chosen vertex declares
either transmission to its own bin or membership in a
specified connected set of fewer than $h$ low vertices
of $H$. The latter sets through each vertex have bounded
number at fixed $a,b,\eta$, by the low degree bound.
Require that all members of a declared set are chosen,
have the same bin and declare exactly that set. Disallow
sets whose induced directed graph contains a cycle.

For every original active arc inside one bin require
that both ends are transmitted or both declare the same
local set. This is a test on two labels. Use
Lemma~\ref{hw:lem:send} with destinations the bins,
sending the chosen mode vertices declared for transmission.
In the covering assignment the nonlocal components have
size at least $h$ or contain a high vertex. Adding any
further edges of $H$ between them only joins components,
so the transmission promise holds. Each receiver tests
the size cap and checks the induced digraph of \emph{all}
original arcs on its received vertices for acyclicity.

Even on a list that missed a tight arc these checks suffice.
No directed cycle can cross bins. Within a bin it would
have to lie inside one local set or entirely among the
transmitted vertices. Both cases were excluded. Conversely,
each witnessing order has a covering list and satisfies all
these tests. Checking individual induced digraphs requires
only polynomial time. No receiver has to guess a permutation.

\paragraph{Cost.}
Use a Boolean encoding of the finite local labels with a
constant depending on $a,b,\eta$. The declared-set tests,
bin inequalities and initial restrictions become a
fixed-width formula on $O_{a,b,\eta}(m)$ bits. Sparsify
it at an overall rate $\eta$ in $m$ by~\cite{ipz},
choosing its own rate after these constants are fixed.
One can also apply Lemma~\ref{s:lem:positive} to the
two literal tokens per bit with sufficiently large fixed
$\alpha$. This preserves every assignment in some branch.
The resulting formula, equality copies and routing factors
have total incidence $O_{a,b,\eta}(m)$ and maximum degree
$O_{a,b,\eta}(\sqrt m)$. The receivers have total degree
$Am$ or less and maximum degree at most
$Am\log(b+2)/b$ with $A$ independent of $b$.

Use the two applications of Lemma~\ref{hw:lem:open}
in Section~\ref{hw:sec:verify}. First plan the final
closed calculation at wire cap $(1+A)m$, with residual
wire cap $\eta m$ and extra entry exponent $\eta m$.
Choose $b$ large enough for the receiver degrees to
meet the resulting input bound. With $b$ fixed, compress
the other factors first, preserving the receiver wires
as boundary ports. Reduce to at most $m$ internal wires
and the required degree bound at additional entry exponent
$\eta m$. This is possible since their maximum degree is
sublinear. After closing with the receivers perform the
planned second reduction and sum the remaining wires.
The original contraction is positive exactly on a feasible
branch. Evaluate the signed expressions in full before
this test.

Including the list construction, routing guesses and
sparsification gives exponent $O(\eta m)+o_\eta(m)$
with an absolute leading constant. Uniform simulation
of the fixed rates gives the bound. Pin the bits and
modes successively and topologically sort the corresponding
active digraph to recover an order.
\end{proof}

\section{When the score also depends on the order}\label{gain:order}
Double the input score and write
\[
      2P(x,\pi)=F(x)+Q(x,\pi),\qquad
      Q(x,\pi)=\sum_{u\prec_\pi v}A_{uv}(x_u,x_v).
\]
Use the sum of the two possible pair scores in $F$ and their
difference in $A$. Double unary terms. Thus $A_{vu}(b,a)=-A_{uv}(a,b)$
and $\mathbb EF=2\mu$. Reversing the order negates $Q$.

For fixed labels write $A=A(x)$, with zero diagonal. For any
two sign vectors $b,y$ we can find an order with
\begin{equation}\label{gain:signs}
                   Q(x,\pi)\ge |b^\top Ay|/16 .
\end{equation}
Partition the sites into at most four classes by the two signs.
The bilinear expression has at most sixteen terms, each a signed
sum on a pair of classes. A class paired with itself contributes
zero by skew symmetry. Put the two classes with largest absolute
cross sum consecutively in a block order. Interchanging them changes
$Q$ by twice this cross sum. One order has absolute score at least
the absolute cross sum. Reverse it if necessary. In particular
choosing $b_i=\operatorname{sign}((Ay)_i)$, with either sign at
zero, gives a gain at least $\sum_i |(Ay)_i|/16$.

\begin{lemma}[Large skew contribution]\label{gain:skew}
Let $w_{ij}$ be the maximum absolute value in the skew table for
$i,j$. For a nonzero row take $r_i$ to be the smallest power of
two at least $(\sum_j w_{ij}^2)^{1/2}$, and use $r_i=0$ for a zero
row. Write $R=\sum_i r_i$. If $R\ge512q^2 k$, a labeling and an
order meeting the threshold can be found in polynomial time.
\end{lemma}
\begin{proof}
For $r_i>0$ use
$\Phi_i(t)=t^2/r_i-t^4/(4r_i^3)\le |t|$.
For independent uniform signs $y$ and fixed $x$, $Z_i=(Ay)_i$
has second moment $v_i=\sum_j A_{ij}^2$ and fourth moment at
most $3v_i^2$. As $v_i\le r_i^2$, we have
$\mathbb E_y\Phi_i(Z_i)\ge v_i/(4r_i)$.
Under uniform independent labels,
$\mathbb E_x v_i\ge \sum_j w_{ij}^2/q^2\ge r_i^2/(4q^2)$.
Consequently
\[
  \mathbb E_{x,y}\left[F(x)+\tfrac1{16}
                  \sum_{i:r_i>0}\Phi_i(Z_i)\right]
          \ge 2\mu+ R/(256q^2).
\]
Expand the fourth powers. The estimator is a polynomial number
of terms each depending on a bounded number of labels and signs,
so conditional expectations can be evaluated exactly in polynomial
bit time. Fix those choices and apply~\eqref{gain:signs}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gain:main}, part 2]
It remains to treat $R<512q^2k$. The graph $J$ with edge $ij$
when $w_{ij}>0$ has degrees $d_i$ satisfying
$\sum_i\sqrt{d_i}\le R$ by integrality. Thus $O_q(k)$ vertices
are nonisolated, and each skew entry has magnitude $O_q(k)$.

First apply Lemma~\ref{gain:size} and the cube calculation to the
ordinary score $F$ with gain $2k$, \emph{before} making any label
guesses. Any early witness for $F$ works by taking the better of
an order and its reverse. Otherwise retain the relevant variables
and those used only by the skew term. The case $q=1$ needs no
ordinary calculation. With a large fixed $g$ the spectral reduction
costs $2^{O_q(k/g)}$ branches and supplies a linear-size circuit
on each branch. We use that circuit as a predicate for each
labeling, without making a SAT call.

\step{High-degree sites}
Choose a large fixed degree threshold $D$. At sites with $d_i>D$
enumerate the labels and the indegree sequence on their induced
subgraph of $J$. The acyclic orientation, if any, is determined
by these indegrees. Remove a source of current indegree zero,
direct all its incident edges outward and decrement the prescribed
indegrees of its neighbors. Reject a negative indegree, a residual
graph without a source or a nonzero final count. In any acyclic
realization these choices are forced on the incident edges. Thus we
can prescribe the orientations without fixing the relative positions
of nonadjacent sites. The logarithm of the enumeration cost is at most
\[
       \sum_{d_i>D}\log(q(d_i+1))
         \le R\sup_{d>D}\frac{\log(q(d+1))}{\sqrt d},
\]
an arbitrarily small multiple of $k$ as $D$ increases. The skew
contribution from these edges is now known. The remaining priced
edges number at most
$\sum_{0<d_i\le D}d_i\le\sqrt D R=O_{q,D}(k)$.

\step{Representing a comparison by an event}
Use Theorem~\ref{num:acyclic} with one event per remaining
site and its chosen label as its mode. Enforce the known strict
precedences. For each remaining priced pair introduce an event
whose mode records the two endpoint labels and which comes
first. Forbid disagreements with the endpoints. Two strict
precedences put the extra event between its endpoints in
the direction it announces. Any realizing order extends by
inserting these events, possibly several in one gap. Conversely
the restriction of any valid order to the original sites realizes
the reported directions. Use ordinary bits for each gate of the
score circuit and bounded-arity tests for its truth table.

To keep an exact sum of signed scores with a bounded alphabet,
we can encode the remaining weighted choices in a Boolean circuit
instead of attaching a different letter for each price.
There are $O_{q,D}(k)$ priced events, each with a constant number
of possible letters and polynomially bounded signed weights.
The same digit grouping used for unary terms yields $O_{q,D}(k)$
gates for their joint contribution. Combine it with the ordinary
score circuit and compare to the exact threshold. This also
accounts for the known high-degree contribution. The number
of events is linear
for fixed $g,D$. Choose $g,D$ to pay an arbitrarily small rate for
the outer enumeration. Theorem~\ref{num:acyclic} and the uniform
simulation of rates give the result. Recover the choices and
insert the unused sites arbitrarily.
\end{proof}

\begin{corollary}[Cuts, satisfiability and acyclic subgraphs]\label{gain:graphs}
The label-only bound applies to signed and ordinary Max-Cut
above $m/2$, Max-$q$-Cut above $(1-1/q)m$ for fixed $q$, and
Max-2-SAT or integer pair constraints above their actual uniform
expectation. For a connected simple graph it also gives a decision
algorithm for the signed and ordinary threshold
$m/2+(n-1+k)/4$.
The order bound applies to Maximum Acyclic Subgraph above
$m/2$ on loopless digraphs, and to the decision threshold
$m/2+(n-1)/4+k$ on weakly connected oriented graphs.
\end{corollary}
\begin{proof}
A signed edge scores one for its required equality or inequality,
and a directed arc scores one when forward. These are special
cases of the two objectives. For the stronger connected baselines
apply the linear-vertex kernels of Etscheid and Mnich
\cite[Theorem~2 and Corollary~4]{emabove}. In their reductions
the gain over the mean required on the remaining instance is
$O(k+1)$, since it has $O(k+1)$ vertices and the remaining parameter
is bounded by the original one. In the undirected threshold the
units of $k$ are quarters. In the oriented threshold they are
whole arcs.
\end{proof}
\section{Why the gain parameter cannot simply be replaced by graph order}
\label{gain:lower}

The preceding algorithm can be subexponential in the graph order
when the requested gain is linear. On unrestricted instances the gain
can be quadratic. The following implication explains the significance
of extending the directed result to arbitrary gain at the same cost.

Write $\operatorname{mc}(G)$ for maximum cut size and
$\operatorname{fas}(D)$ for the minimum number of arcs to delete to
make $D$ acyclic. For an undirected graph let $\operatorname{cw}(G)$
be the minimum, over all vertex orders, of the maximum number of edges
crossing a prefix cut.

\begin{theorem}[Exact scores at graph order]\label{gain:hard}
An exact deterministic algorithm running in $2^{o(N_0)}$ time on
$N_0$ vertices for either of the following problems gives a
deterministic $2^{o(n)}$ algorithm for exact Max-Cut on arbitrary
simple $n$-vertex graphs.
\begin{enumerate}
\item Directed Feedback Arc Set on oriented graphs without parallel arcs.
\item Cutwidth on simple graphs.
\end{enumerate}
In each case a single call for the optimum value suffices, on a
graph of linear order.
\end{theorem}
\begin{proof}
We first dispose of Cutwidth. Add $3n$ isolated vertices to $G$
and complement the result. Its cutwidth equals
$4n^2-\operatorname{mc}(G)$. The prefix of size $2n$ gives the
lower bound. Put the new vertices between the two sides of a
maximum cut of $G$. While these vertices are being inserted the
number crossing in the complement is at most the claimed value.
Every outer prefix has at most $3n^2$ pairs across it, proving
equality.

\paragraph{Encoding cut choices as positions.}
For the directed construction replace each original vertex by
two independent twins, and each edge by all four cross edges.
The resulting graph $H$ on $m=2n$ vertices has even degrees and
$\operatorname{mc}(H)=4\operatorname{mc}(G)$. Indeed each twin
pair can be moved to a common better side with all other positions
fixed. Order its names arbitrarily as $1,\ldots,m$ and put
\[
 b_i=\tfrac12\bigl(|\{j>i:ij\in E(H)\}|-
                         |\{j<i:ij\in E(H)\}|\bigr),\qquad
 L=14m^2+|E(H)|+\sum_i\max(0,-b_i).
\]
All $b_i$ are integral. We construct an oriented graph $D$ with
$37m$ vertices satisfying
\begin{equation}\label{gain:fas}
             \operatorname{fas}(D)
                       =L-\tfrac12\operatorname{mc}(H).
\end{equation}

Use $5m$ blocks of seven independent vertices. Direct all edges
between blocks forward in block order. Add vertices $v_1,\ldots,v_m$
and $m$ reference vertices. Write gap $t$ for the position after
$t$ blocks, allowing both extreme gaps. The two intended gaps for
$v_i$ are $i$ and $i+4m$. All reference vertices should lie in
gap $2m$. Use the following arcs.
\begin{itemize}
\item Block $j$ sends arcs to $v_i$ if $j\le i$ or
$i+2m<j\le i+4m$. Otherwise $v_i$ sends arcs to that block.
Each reference receives arcs from the first $2m$ blocks and
sends arcs to all later blocks.
\item For each $ij\in E(H)$ with $i<j$, put $v_j\to v_i$.
For $b_i>0$ direct arcs from $v_i$ to the first $b_i$ references.
For $b_i<0$ direct arcs from the first $-b_i$ references to $v_i$.
\end{itemize}
There are no other arcs. Let $x_i=1$ denote the later intended
gap and $x_i=0$ the earlier gap. Count the backward arcs in the
intended order. The arcs incident with blocks cost $14m^2$ and
the remaining reference arcs cost
$\sum_i(\max(0,-b_i)+b_i x_i)$. An edge $ij$ with $i<j$ costs
$1-x_i(1-x_j)$. Since
\[
     \sum_{ij\in E(H),\,i<j}x_i(1-x_j)
        =\tfrac12|\delta_H(x)|+\sum_i b_i x_i,
\]
the total is $L-|\delta_H(x)|/2$. This gives the upper bound
in~\eqref{gain:fas}.

\paragraph{Rounding an arbitrary order.}
Group each block at the cheapest position occupied by one of its
members. Independent twins have identical outside arcs, so this
does not increase the cost and does not split a previously grouped
block. Let $\pi$ be the resulting block permutation and let $I$
be its inversion count. For every variable or reference vertex $u$,
write $t_u$ for the number of blocks preceding it. Round to a
nearest intended gap $r_u$ and put $d_u=|t_u-r_u|$ and
$D_0=\sum_u d_u$.

For sorted blocks, the cost for $v_i$ in gap $t$, divided by
seven, is $2m+\min(|t-i|,|t-i-4m|)$. A reference costs
$|t-2m|$ in the same units. For a permuted list define
\[
       D_b(t)=\min(t,b)-|\{\pi(1),\ldots,\pi(t)\}\cap[b]|.
\]
The change in cost for a variable relative to the sorted blocks
in the same gap, divided by seven, is
$2(D_i(t)-D_{i+2m}(t)+D_{i+4m}(t))$. This follows by counting
how many incoming block neighbors move across the gap, using
the two intervals of incoming neighbors. For a reference the
change is nonnegative. We have $D_b(t)\le D_b(b)$ and
\[
                 \sum_b D_b(b)=\sum_j(\pi(j)-j)_+\le I .
\]
Each positive displacement is bounded by the number of smaller
entries after that position. The middle indices $i+2m$ are
distinct. Permuting the blocks can therefore save at most $14I$
on these arcs, whereas the interblock arcs cost $49I$.

If the relative order of two variables changes upon rounding,
$d_u+d_v\ge |r_u-r_v|$. Charge this pair to one endpoint moving
by at least half their target separation. The variable target gaps
are distinct integers, so $u$ receives at most $4d_u$ such charges.
For a reversed variable-reference pair the target separation is
at least $m$. Charge it to an endpoint with $d_u\ge m/2$. It has
at most $m\le2d_u$ such partners. There are no arcs among references.

The old order after grouping thus costs at least the rounded cost
plus $49I-14I+7D_0-6D_0\ge0$. This proves~\eqref{gain:fas}.
\end{proof}

The theorem is an implication for exact values. It assumes neither
a lower bound for Max-Cut nor hardness of approximating its value.
It does not establish the same implication for the sum of prefix
cut sizes, the objective in Minimum Linear Arrangement.
\closingpiece{224pt}

\subsection{Directed feedback vertices by graph order}\label{gain:vertices}

A vertex purchase can disable all comparisons incident with one
event. A single binary choice therefore suffices even if the
vertex has many incoming and outgoing arcs.

\begin{corollary}[Directed Feedback Vertex Set by graph order]\label{gain:dfvs}
On a digraph with $n$ vertices one can recover a minimum directed
feedback vertex set in deterministic $2^{o(n)}N^{O(1)}$ time.
\end{corollary}
\begin{proof}
Give each vertex the two modes \emph{keep} and \emph{delete}.
For each arc $uv$ require $u$ before $v$ precisely when both are
kept. A loop forbids keeping its vertex. For a trial budget $k$
compare the sum of the deletion bits with $k$ using a balanced
binary addition tree. At height $j$ there are $O(n/2^j)$ additions
on $O(j+1)$ bits, so bounded-arity gates and $O(n)$ auxiliary bits
suffice. A feasible order restricts to a topological order of the
survivors. Conversely any such order extends by inserting the
deleted vertices arbitrarily. Apply Theorem~\ref{num:acyclic} and
minimize over the budget.
\end{proof}

The exponent here uses the input order $n$. For the deletion
budget $k$, the reduction in Section~\ref{hard:directed} gives
the implication from effective subexponential time to $\fastbar$.
\clearpage
\unit{arrangements}{The effect of summing all prefix cuts}
\section{The sum of prefix cuts}\label{la:start}

For an order $\pi$ of a simple graph $J$ put
$S_i=\{v:\pi(v)\le i\}$ and let $\delta_J(S)$ be
the set of edges with one end in $S$. Each edge
occurs in the cuts at exactly the gaps between its
two ends, so the minimum linear arrangement value is
\[
 \operatorname{mla}(J)
 =\min_\pi\sum_{uv\in E(J)}|\pi(u)-\pi(v)|
 =\min_\pi\sum_{i=1}^{|V(J)|-1}|\delta_J(S_i)|.
\]
Write $\operatorname{mc}(G)$ for the maximum cut size. The Cutwidth proof in Theorem~\ref{gain:hard}
uses one prefix. To see the effect of adding all the
others, we give two transfers. We use $n$ for the
order of the Max-Cut instance and $N_0$ for the order
in a call to the arrangement algorithm.

\begin{theorem}[Additive error at linear order]\label{la:gap}
If, for some fixed $C_0\ge0$, one can estimate
$\operatorname{mla}$ to additive error $C_0N_0^{5/2}$
in $2^{o(N_0)}$ time, then for each fixed $\epsilon>0$
one can estimate Max-Cut on arbitrary simple graphs
to additive error $\epsilon n^{3/2}$ in $2^{o(n)}$
time.
\end{theorem}

\begin{theorem}[Exact values at larger order]\label{la:exact}
A $2^{o(N_0^{2/3})}$ exact value algorithm for
$\operatorname{mla}$ on simple graphs gives a
$2^{o(n)}$ exact value algorithm for Max-Cut on
simple graphs.
\end{theorem}

Both statements hold for deterministic algorithms,
and separately for bounded-error algorithms with
worst-case time bounds. In particular the hypothesis
excluding subexponential Max-Cut approximation at
some fixed positive multiple of $n^{3/2}$ implies
the stronger time restriction on arrangements.
Hardness of exact Max-Cut by itself gives the
second implication. We prove the first using
linear-size queries and the second using polynomially
many queries of order $O(n^{3/2})$.

\subsection{A pair of vertices for each sign}

For signs $s_{ij}$ on all pairs of $m\ge2$ variables
put $q(x)=\sum_{i<j}s_{ij}x_ix_j$ and
$M=\max_{x\in\{-1,1\}^m}q(x)$. Give each variable
an adjacent pair $i^+,i^-$. Between two pairs put
a crossed matching if $s_{ij}=1$ and a parallel
matching otherwise. For a prefix of $t$ sites write
a plus on the prefix and a minus elsewhere. Let
$z_i$ be half the difference and $w_i$ half the
sum of the two signs at pair $i$. Put $u=\sum_i w_i^2$.
The cut has size
\begin{equation}\label{la:cut}
        B+q(z)-\tfrac12(t-m)^2-\tfrac12u,\qquad
        B=m+\binom m2 .
\end{equation}
Indeed the internal edges contribute $m-u$, and a
matching contributes $1-w_iw_j+s_{ij}z_i z_j$.
Use $\sum_i w_i=t-m$. We have $u\ge|t-m|$ and
$q(z)\le M$ by filling zero entries with independent
fair signs. In particular the maximum cut is $B+M$.

Add $p$ isolates. The maximum sum of edge lengths
$F_p$ equals $N_0(N_0^2-1)/6$ less the minimum
arrangement value of the complement, for $N_0=2m+p$.
Define
\[
    C_p=pB+\sum_{t=1}^{2m-1}
           \bigl(B-((t-m)^2+|t-m|)/2\bigr).
\]
We claim
\begin{equation}\label{la:squeeze}
     \left(p+\frac{2m-1}{3}\right)M
                 \le F_p-C_p\le (p+2m-1)M .
\end{equation}
For the upper bound delete the isolates from the
order. There is one cut at each proper prefix size
in the remaining order and $p$ additional cuts, each
of size at most $B+M$. For the lower bound split
all pairs according to an optimal sign vector, put
the isolates in the middle, and independently permute
the two halves uniformly. Then $u=|t-m|$. The
$a=\min(t,2m-t)$ split pairs at a given active
prefix are a uniform subset carrying their optimum
signs. Their expected score is
$a(a-1)M/(m(m-1))$. Summing the coefficients for
the proper prefixes gives $(2m-1)/3$. Each extra
middle cut adds $B+M$. Averaging proves the claim.

For $0<\eta<1$ take $p=\lceil2m/\eta\rceil$ and
return $(F_p-C_p)/(p+2m-1)$. For an exact value
this lies in $[(1-\eta)M,M]$. An allowed error in
Theorem~\ref{la:gap} adds at most $C_1m^{3/2}$
in either direction for a constant $C_1$ depending
only on $C_0,\eta$. Even with exact values, the
range in~\eqref{la:squeeze} matters when $M$ is
quadratic. We next reduce its effect.

\subsection{A bounded matrix oracle}

For a symmetric zero-diagonal rational matrix $W$
write $P(W)=\max_x x^\top W x$ on sign vectors.
It is also the maximum on the unit box by separate
linearity. Put $T=n\lceil\sqrt n\rceil$.

\begin{lemma}[A bounded matrix from arrangements]\label{la:matrix}
Under the assumption of Theorem~\ref{la:gap}, for
fixed $L\ge1$ and $0<\eta<1$, given $W$ of order
at most $2n$ with entries bounded in magnitude by $L$
and polynomial bit length, we can obtain a value $v$
with
\[
         (1-\eta)P(W)-\eta T\le v\le P(W)+\eta T .
\]
One arrangement call of order $O_{L,\eta,C_0}(n)$
and $n^{O(\log n)}$ other operations suffice.
\end{lemma}
\begin{proof}
For order zero or one return zero. Use $R$ copies
of each index, a sufficiently large constant, giving
$m\le 2Rn$ positions. On each pair of distinct
copies put a sign independently of mean $W_{ij}/L$
for their underlying indices, including mean zero
within one class. With $y_i$ the mean assigned sign
in the class, the expected objective at this choice
of signs is $R^2 y^\top W y/(2L)$. Its maximum is
$R^2 P(W)/(2L)$, attained by constant signs per class.

We can fix the random entries with absolute error
at most $16m^{3/2}$ \emph{simultaneously} on all
assigned sign vectors. Let $Z$ be the symmetric
matrix of centered signs with zero diagonal. For
a unit vector $u$, the squared ranges of the
independent summands in $u^\top Z u$ sum to at
most eight. Hoeffding's inequality gives tail
$2\exp(-t^2/4)$ at absolute value $t$. A maximal
$1/4$-separated set on the unit sphere has size
at most $9^m$ by disjoint balls and is a $1/4$-net.
Approximating a maximizing unit vector costs at
most half the operator norm. Thus
\[
 \Pr(\|Z\|_{\rm op}>t)
       \le2\cdot9^m\exp(-t^2/16)
       \le2\exp(-t^2/32)\qquad(t\ge10\sqrt m).
\]
For $a=\lceil\log_2(2m)\rceil$, integration of
this tail yields
\[
 \mathbb E\operatorname{tr}(Z^{2a})
       \le m\big((10\sqrt m)^{2a}+2\cdot32^a a!\big)
       \le m(20\sqrt m)^{2a}.
\]
Fix each entry without increasing the conditional
expectation. Expand the trace on at most $m^{2a}$
closed walks, grouping repeated uses of the same
unordered pair before taking expectations.
The common product of all entry and probability
denominators to power $2a+1$ suffices for the rational
computations. We get $\|Z\|_{\rm op}\le
20m^{1/(2a)}\sqrt m\le32\sqrt m$. The score error
is at most $m\|Z\|_{\rm op}/2$.

Apply~\eqref{la:squeeze} and rescale by $2L/R^2$.
The extra additive error is at most
$2L(16+C_1)2^{3/2}n^{3/2}/\sqrt R$. Choose $R$
large enough that this is at most $\eta T$.
\end{proof}
\section{From relative to additive accuracy}\label{la:relative}

\begin{proof}[Proof of Theorem~\ref{la:gap}]
Let $A$ be the negative adjacency matrix of the
Max-Cut instance. Since
$\operatorname{mc}(G)=|E(G)|/2+P(A)/4$, it suffices
to estimate $P(A)$ within $\epsilon T$. Fix a large
integer $d\ge4$. For $n<d^2$ use exhaustive search.
Let $x^*$ be an optimum, so $x_i^*(Ax^*)_i\ge0$ by
single-coordinate changes. We will preserve at least
one branch compatible with $x^*$, and bound the error
even on the other branches that return estimates.

\paragraph{Fixing coordinates with a strong preference.}
Enumerate a sample $S$ of size $s=\lceil n/d^2\rceil$
and its signs. Set $v=(n/s)A_{*,S}x_S$. For some
choice $\|v-Ax^*\|_1\le dT$. Indeed, under uniform
sampling without replacement with the correct signs,
each coordinate is unbiased with variance at most
$n^2/s$. Sum the expected absolute deviations.
Where $|v_i|>d^2\lceil\sqrt n\rceil$ predict
$\operatorname{sign}(v_i)$, enumerating at most
$\lfloor n/d\rfloor$ errors in all ways. Every wrong
prediction costs more than the threshold in the
deviation, so one branch fixes all these coordinates
correctly.

Write $F$ for the fixed set, $U$ for the remainder,
$B=A_{U,U}$ and $h=A_{U,F}x_F$. For $x=x^*_U$ on
the correct branch we have
\begin{equation}\label{la:fields}
               \|Bx+h\|_1\le CT,\qquad C=d^2+d .
\end{equation}
This uses the threshold on the remaining positions
and the total deviation. It persists on fixing any
further coordinates correctly.

\paragraph{Obtaining room around a fractional point.}
Put $\gamma=1/d$. Seek by linear programming some
$a$ satisfying
\begin{equation}\label{la:inside}
             \|a\|_\infty\le1-\gamma,\qquad
             \|Ba+h\|_1\le CT .
\end{equation}
If none exists, strictly separate the compact convex
set $h+B[-1+\gamma,1-\gamma]^U$ from the closed
$\ell_1$-ball of radius $CT$. A normal $u$ with
$\|u\|_\infty\le1$ and
\[
                 -u^\top h-(1-\gamma)\|B^\top u\|_1>CT
\]
can also be found by linear programming, introducing
upper bounds on the absolute values. Put $w=B^\top u$.
A correct branch has $w^\top x>(1-\gamma)\|w\|_1$
by~\eqref{la:fields}. Discard if $w=0$.
Predict $\operatorname{sign}(w_i)$, breaking ties
arbitrarily, and sort the normalized weights
$p_i=|w_i|/\|w\|_1$ in decreasing order. The total
error weight on a correct branch is less than $1/(2d)$.

If $p_1\ge1/(2d)$ fix the first sign as predicted.
Otherwise branch on every prefix length $j\ge d$
and every assignment in it with at most $\lfloor j/d\rfloor$
errors. For correctness let $e_j$ count the true
errors in the first $j$ predictions and append one
zero weight at the end. The error weight equals
$\sum_j(p_j-p_{j+1})e_j$. If every considered prefix
had more than $j/d$ errors, this would be at least
$\sum_{i\ge d}p_i/d>1/(2d)$, a contradiction.
Update $U,B,h$ and repeat. When no free position
remains evaluate the fixed assignment directly.

\paragraph{Testing the remaining variation.}
On reaching~\eqref{la:inside}, put
$Q(z)=z^\top Bz+2h^\top z$ and maximize on the
unit box, with optimum $Q^*$. On a correct branch,
\[
 0\le Q^*-Q(a)=(x-a)^\top(Bx+h+Ba+h)\le4CT .
\]
For $\|y\|_\infty\le1$ both $a\pm\gamma y$ are in
the box. Averaging their scores gives
$Q(a)+\gamma^2 y^\top By\le Q^*$, so $P(B)\le B_0 T$
where $B_0=4C/\gamma^2$. Run Lemma~\ref{la:matrix}
on $B$ with accuracy $1/4$, discarding an answer above
$(B_0+1)T$. A correct branch survives. On every branch
left, the lower guarantee of that lemma implies
\[
                       P(B)\le KT,\qquad K=2(B_0+1).
\]
This step prevents a wrong guess from producing a
large spurious value.

\paragraph{Removing a large constant.}
Write $g=Ba+h$, $D=8K/\gamma+4C(1+1/\gamma)+1$
and $c=DT-Q(a)$. For $\|z\|_\infty\le1$ and $|r|\le1$
consider
\begin{align*}
  \Phi(z,r)&=z^\top Bz+2rh^\top z+cr^2\\
        &=b^\top B b+2r g^\top b+DTr^2,\qquad b=z-ra .
\end{align*}
Its maximum is $Q^*+c$ and lies in $[DT,(D+4K+4C)T]$.
To check this, by symmetry let $r\ge0$, put $t=1-r$,
$\beta=1/(1+t/\gamma)$ and $z'=a+\beta b$.
Then $z'$ is in the box since
$(1-\beta r)(1-\gamma)+\beta\le1$.
Use $\|b\|_\infty\le2$, $b^\top B b\le4KT$ and
$|g^\top b|\le2CT$ to obtain
\begin{align*}
 \Phi(z,r)-\Phi(z',1)
 &= (1-\beta^2)b^\top B b+2(r-\beta)g^\top b-DT(1-r^2)\\
 &\le [8K/\gamma+4C(1+1/\gamma)-D]tT\le0 .
\end{align*}
Here $1-\beta^2\le2t/\gamma$ and
$|r-\beta|\le(1+1/\gamma)t$. At $r=1$ an optimum
is attained on signs. The same bounds on $b,g$
give the upper bound on the value. For the lower
bound take $z=a,r=1$.

Use $n$ reference signs with mean $r$. With
$\mathbf 1$ of length $n$, the zero-diagonal matrix
\[
       W=\begin{pmatrix}
       B&h\mathbf 1^\top/n\\
       \mathbf 1h^\top/n& c(\mathbf 1\mathbf 1^\top-I)/n^2
       \end{pmatrix}
\]
has score $\Phi(z,r)-c/n$ on signs. Therefore
$P(W)=Q^*+c-c/n$ since $r=1$ is attainable. Its entries
are bounded by $2D+3$ as $T\le2n^2$ and $|Q(a)|\le3n^2$.
Also $P(W)\le(D+4K+4C+3)T$ since $c\ge-3n^2$.
Use Lemma~\ref{la:matrix} with
$\eta\le\min(1/2,\epsilon/(D+4K+4C+4))$.
Subtract $c-c/n$, then add the fixed score
$x_F^\top A_{F,F}x_F$. We now approximate each
surviving branch optimum to within $\epsilon T$.
One branch contains a global optimum, so taking the
largest estimate works.

\paragraph{Number of branches.}
Write $H_2$ for binary entropy. The initial guesses
cost at most
\[
       2^{(H_2(1/d^2)+1/d^2+H_2(1/d)+o(1))n} .
\]
A prefix of length $j$ costs at most $2^{jH_2(1/d)}$
branches. For $\lambda=H_2(1/d)+3\log_2(d)/d$ we have
$\sum_{j\ge d}2^{j(H_2(1/d)-\lambda)}<1$ by a geometric
sum. Thus induction on the remaining length bounds
the further leaves by $2^{\lambda n}$, since the
single-coordinate steps do not branch. Depth is at
most $n$. At fixed $d,\epsilon,C_0$ the linear programs
have polynomial bit complexity and the remaining
work per branch is $2^{o(n)}$. The exponent coefficient
tends to zero with $1/d$. Interleave $4\le d\le n$
on a common clock with exhaustive search as fallback,
charging construction of the constants to each simulation.
For bounded-error algorithms amplify by independent
medians with error at most $1/(20n j^2)$ for call
$j$ of each simulation. The union bound also covers
the first completed simulation. This proves the first
arrangement implication.
\end{proof}
\section{An exact reduction using groups of neighbors}\label{la:construction}

We prove Theorem~\ref{la:exact}. Write $\mathcal L$
for the sum of edge lengths. We construct a family
of graphs and maximize $\mathcal L$ in each by
calling the minimum algorithm on the complement.
Here is the design. A group of terminals encodes
one side of a cut. A movable terminal sees a whole
block of neighbors and gains the square of a sum
of signs when it moves to its best rank. We arrange
that the unwanted cross terms in these squares involve
only pairs from the same block. Two edges per such
pair suffice to cancel them. With blocks of order
$\sqrt n$, both the movable terminals and the correction
use $O(n^{3/2})$ vertices.

\subsection{Forcing a layout around a central gap}\label{la:shape}

Start with an arbitrary simple graph on an even number
$t=2w$ of terminals. Each terminal $v$ also has an integer
$d_v$ between $65t$ and $68t$, which we specify later.
Put
\[
 H=40t,\quad B=75t,\quad D=66t,\quad p=120000t,\quad
 L=2H+2B+p,\quad \lambda=L+1.
\]
Make two indexed sets $A_0,A_1$ of size $H$ and two
indexed sets $B_0,B_1$ of size $B$. Add all edges between
$A_0$ and $A_1$. In $B_i$ join index $j$ to the first
\[
                       H-|\{v:d_v<j\}|
\]
vertices of $A_{1-i}$. Join each terminal $v$ to the
first $d_v$ vertices in each $B_i$. Add $p$ isolates
and no other edges.

\begin{lemma}[An order realizing the central gap]\label{la:outer}
Some maximum order has all isolates together, with
the remaining vertices ordered from either outer
end towards that gap as terminals, $A_i$, $B_i$
for $i=0,1$ on the two sides. The internal auxiliary
orders may be fixed independently of the terminal
sides and ranks. Write $r_v$ for the rank of terminal
$v$ on its side, starting at zero at the inside, and
$\rho_v=\lambda/2+r_v$. The contribution of terminal
$v$ to edges with the auxiliary sets is $2d_v\rho_v$.
\end{lemma}
\begin{proof}
For a fixed order of the $m_0=231t$ nonisolates,
each isolate contributes the cut at its gap. Thus
maximize the unpadded value plus $p$ times a distinguished
cut. Up to reversal let $x\le H$ be the number of
misplaced $A$ vertices with respect to the indicated
sides, and $y\le2B$ the number of misplaced $B$
vertices. At least $Hx-x^2/2\ge Hx/2$ edges between
the $A$ sets fail to cross. If $x\le H/2$, each
misplaced $B$ vertex also misses at least $H-t-x$
crossings to correctly placed $A$ vertices. Together
this loses at least $2t(x+y)$ auxiliary crossings.
For $x>H/2$ the first bound alone gives $400t^2$
or more, again sufficient. Correcting the placements
loses at most $ty$ crossings to terminals, and gains
at least $t(x+y)$ in the distinguished cut. Moving
one vertex changes the unpadded length by at most
$2m_0^2$ since only incident edges can change by
more than one. As $pt>2m_0^2$, no misplacement
is optimal.

An $A$ vertex has all neighbors across the gap and
degree at least $H+\min_v d_v$, larger than $H+t$,
the maximum $B$ degree. Swapping an inverted pair
within a side strictly improves length. Now take
the first terminal $v$ following any $B$ vertex
from the outside, if one exists. It follows a run
of $s\ge1$ such vertices, the first $B$ vertices
on this side. Moving $v$ out across the run would
gain $(2B-s)s$ on edges to the two $B$ sets if
it saw them in full. The distances to the run
itself have unchanged sum. Missing edges cost at
most $2(B-d_v)s$ of this gain. Other terminal
edges at $v$ cost at most $ts$ and the shifted
vertices at most $(H+t)s$ on other edges. This
still improves the value since $2d_v-B>H+2t$.
Moving a terminal outward across an adjacent $A$
vertex now gains at least $2d_v-t>H+B$ on its
edges, more than the possible loss at that vertex.

Order each $B_i$ by increasing index towards the gap.
For two indices the difference in their numbers of
$A$ neighbors is exactly the difference in their
nested terminal neighborhoods. Moving the lower
index farther out gains on the former at least
what it can lose on the latter. Order each $A_i$
by decreasing degree towards the gap. Finally the
two neighbors of index $j\le d_v$ on opposite
sides are symmetrically placed about the midpoint
of the gap. The sum of their distances from $v$
is $2\rho_v$.
\end{proof}

Write $C_A$ for the now fixed contribution of edges
between auxiliary vertices. Let the terminal sides
have sizes $w+h$ and $w-h$ and signs $+1,-1$.
The sum of all ranks exceeds its balanced value by
$h^2$, and the sum of their squares by $(2w-1)h^2$,
by the sums of consecutive integers and squares.

\subsection{The graph on the terminals}\label{la:terminals}

We now specify the terminal graph and its degrees.
The graph $G$ below is the original Max-Cut input.
The two copies of each vertex allow a balanced
placement without any assumption about the sizes
of the sides of a maximum cut.

For a given graph $G$ on $n$ vertices use the
logical graph $F=\overline{G\sqcup G}$. Denote by
$\iota$ the involution exchanging the copies and
call $i,\iota(i)$ mates. Put
\[
 b=\lceil\sqrt n\rceil,\quad a=\lceil n/b\rceil,\quad
 U=32a,\quad q=2Qa+1,\quad f=4nq+1,\quad t=2nq+2f .
\]
Here $Q$ is a sufficiently large absolute integer
at least $1000$. It will be chosen at the end, and
all hidden constants below are independent of $Q$.
We can assume $n\ge4$. Distribute the $n$ mate
pairs as evenly as possible among $b$ blocks,
with $a_j\le a$ pairs in block $j$. Give each
logical vertex a group of $q$ terminals. Add two
groups of $f$ terminals called fillers. Start from
a complete graph on the $t$ terminals and delete
all edges within groups. We describe three further
families of missing edges.

\paragraph{Movable terminals and zones.}
For every logical vertex $i$ and target block $j$
give group $i$ two movable terminals, one per layer.
Their set $M$ has size $2m=4nb$. In one layer the
movable terminals with the same source block and
target block form a zone. Number the first layer's
zones in any order and the second layer's in reverse
order of the corresponding pairs, continuing the
numbering up to $Z=2b^2$. In zone $z$ let $\alpha(z)$
and $\nu(z)$ be the source and target, and put
$s_z=a_{\alpha(z)}$. This zone contains $2s_z$
terminals, one per logical vertex of the source.
Remove the clique within each zone.

Give zone $z$ center $c_z=10Uz$. A mate pair of
movable terminals there has a common target rank
$r_v^*$ equal to the center plus a common offset
in $[U]$ in the first layer. Use the negative offset
in the corresponding second layer zone. Thus the
two ranks for a given row and target block sum to
$R_0=10U(Z+1)$. Movement by at most $3a$ stays
within the inner ranks $0,\ldots,f+m-1$ and preserves
zone order since $c_Z+2U<f/2$. We choose offsets
in Section~\ref{la:rounding}.

\paragraph{Contacts.}
In each logical group reserve two distinct fixed
terminals, called receivers, per source block.
From the movable terminal for $i,j$ in each layer
remove both edges to the receivers for the source
block of $i$ in each group indexed by a neighbor
of $i$ in $F$ belonging to block $j$. These missing
edges are the contacts. Each movable terminal and
each receiver has at most $4a$ contacts. The receiver
degrees in the contact graph are even by the two
layers.

\paragraph{Fixed terminals and a matching.}
Give each rank from $l=f+m$ through $w-1$ to two
fixed terminals in mate groups, one per group, using
no rank twice in a group. There are $nq-m$ ranks,
exactly half the number of fixed logical terminals.
Reserve the last $nQa$ ranks as controls. Each pair
of mate groups receives a consecutive interval of
$Qa$ control ranks, and the intervals for one block
are consecutive. In block order let $p_1<\cdots<p_b$
be the first control ranks of the successive blocks.
Controls have neither contacts nor matching edges.

For each unordered pair of distinct logical vertices
$i,j$ in one block put $c_{ij}=|N_F(i)\cap N_F(j)|$.
Remove two edges between the groups using fresh
fixed terminals different from controls and receivers.
These edges form a matching $J$. Arrange that the
two smaller endpoint ranks, one for each missing
edge of this pair, sum to
\begin{equation}\label{la:ranks}
                R_1-4c_{ij},\qquad
                R_1=2l+3V,\quad V=12na .
\end{equation}

Here is a rank allocation. Work by orbits of the
pairs under $\iota$, at most $2na$ orbits. For each
orbit choose two fresh lower ranks
\[
             l+y,\qquad l+3V-y-4c_{ij},
             \qquad 0\le y<V .
\]
The ranges are disjoint since $4c_{ij}\le8n$.
Each previously used rank in a range rules out
at most one $y$, so a choice exists. In a two-pair
orbit put the lower endpoints in one group and
its mate, and use two fresh ranks in $[l+4V,l+5V)$
for the higher endpoints in the other groups, again
paired across mates. In a one-pair orbit the groups
are mates. Use both terminals at each lower rank
for that missing edge. The number of available
noncontrol ranks $nq-m-nQa$ exceeds $5V$. A group
uses at most $4a$ matching sites, $2b$ receivers,
$2b$ movable sites and $Qa$ controls. The remaining
numbers agree across mates. Allocate the other
fixed ranks arbitrarily in mate pairs, including
the receiver positions. All three families of
missing edges are disjoint from each other and
from the within-group removals.

\paragraph{Specifying the auxiliary degrees.}
Order each logical group by increasing target rank.
Order each filler group by indices $0,\ldots,f-1$.
Let $g_v$ be the number of earlier members of its
group less the number of later ones. Set
\[
 b_v=\begin{cases}
       j & \text{for filler index }j,\\
       r_v^* & \text{for a fixed terminal},\\
       r_v^*-\sum_{y<z}s_y & \text{for a movable terminal in zone }z .
     \end{cases}
\]
Use $e_v$ equal to the contact degree at receivers
and zero elsewhere. At controls put
$l_v=|\{j:p_j\le r_v^*\}|$, using zero elsewhere.
The integer required in Lemma~\ref{la:outer} is
\[
                  d_v=D+b_v+(g_v+e_v)/2+n l_v .
\]
Group sizes are odd and $e_v$ is even. The bounds
$0\le b_v\le t/2$, $|g_v|<t$, $e_v\le4a$ and
$nb\le t/10$ give $65t\le d_v\le68t$ as required.
\section{The cost of leaving the intended ranks}\label{la:account}

Write $\sigma_v$ for the actual side sign of a terminal.
Let $P$ count the pairs on opposite sides within groups,
including the two filler groups, and let $\mathcal D$
sum $(r_v-r_v^*)^2$ over the controls. In zone $z$
write $s_z+h_z,s_z-h_z$ for the side counts. For
$v\in M$ let $k_v$ count earlier movable terminals
of the same zone on the same side, in increasing
actual rank. Write
\[
         u_v(\sigma)=\frac{\sigma_v}{2}
                  \sum_{y:\,vy\text{ a contact}}\sigma_y .
\]
Denote by $J^*(\sigma)$ the total matching length
at the actual sides and target ranks, even if two
ranks coincide. In the control suffix starting at
$p_j$ let the side counts be $w-p_j\pm\psi_j$ and
put $\Psi=\sum_j\psi_j^2$. Define the constant
\begin{align*}
 C={}& C_A+t(t^2-1)/6+Lw^2
       +\lambda\sum_v(D+b_v)+2Dw(w-1)+2\sum_{r=0}^{w-1}r^2\\
    &-\lambda\sum_z s_z^2+\sum_{v\ {\rm fixed}}(r_v^*)^2
       +n\sum_{v\ {\rm control}}l_v(\lambda+2r_v^*) .
\end{align*}

\begin{lemma}[The contribution of a rank displacement]\label{la:length}
In any order of the form in Lemma~\ref{la:outer},
writing $z=z(v)$ in sums over the movable terminals,
\begin{align}
 \mathcal L\le{}&C-[L-2D-(2w-1)-4nb]h^2-LP-\mathcal D-n\Psi
               +\lambda\sum_z h_z^2 \notag\\
             &+\lambda\sum_{v\in M}u_v(\sigma)-J^*(\sigma)+E ,
                 \label{la:formula}\\
 E={}&\sum_{v\ {\rm filler}}(2b_vr_v-r_v^2)\notag\\
   &+\sum_{v\in M}
         \big((2b_v+2u_v(\sigma)-2k_v-1+2\sigma_v h_z)r_v-r_v^2\big).
                    \notag
\end{align}
The coefficient of the loss in $h^2$ exceeds $3L/4$.
\end{lemma}
\begin{proof}
The complete terminal clique contributes
$t(t^2-1)/6+L(w^2-h^2)$ and the auxiliary neighbors
of each terminal contribute $2d_v\rho_v$. Subtract
the missing edges.
\begin{itemize}
\item Within each group the length is at least the
sum of differences of radii in the prescribed order,
plus $L$ for every cross-side pair. This gives the
lower bound $\sum_v g_v\rho_v+LP$ in total.
A contact $vy$ from a movable site to a receiver
costs at least $\rho_y-\sigma_v\sigma_y\rho_v$,
with equality when the receiver lies farther out.
The terms in $g_v,e_v$ cancel the corresponding
parts of the auxiliary degrees.
\item The missing clique in zone $z$ has exact length
\[
         \lambda(s_z^2-h_z^2)
           +\sum_{v\in z}(2k_v+1-2\sigma_v h_z)r_v .
\]
Opposite sides contribute sums of radii and same
sides contribute differences. This gives the coefficient
of $r_v$ by counting earlier and later ranks on its
side and all ranks on the other side.
\item Insert and subtract $\sum_v r_v^2$, using the
rank sums following Lemma~\ref{la:outer}. At a fixed
terminal $2r_v^*r_v-r_v^2=(r_v^*)^2-(r_v-r_v^*)^2$.
Replacing actual matching lengths by target lengths
costs at most $\sum_{v\in V(J)}|r_v-r_v^*|$.
The squared losses pay this since ranks are integers
and $J$ is a matching. No control is used by $J$.
\end{itemize}
Finally a control suffix gains at most
$2h\psi_j-\psi_j^2$ in rank sum over its target.
Take the largest $w-p_j\pm\psi_j$ ranks on the two
sides of sizes $w\pm h$ and sum the progressions.
Multiplication by $2n$ gives an upper bound
$4nh^2-n\psi_j^2$. Summing these bounds accounts
for $n l_v$ and gives~\eqref{la:formula}.
\end{proof}

\subsection{Eliminating the fillers}

Let $X_i$ be the majority sign of logical group $i$.
Let $k$ count the minority sites in the logical
groups and $k_F$ the minority sites in filler groups.
Here $k$ is a statistic of an order. We have
$P\ge(qk+fk_F)/2$. Put
\[
 \beta_j=\frac12\sum_{i\in{\rm block}\ j}X_i,\qquad
 W_j=\#\{\text{mate pairs in block $j$ with equal signs}\},
 \qquad W=\sum_j W_j .
\]
Let $k'_z$ count movable minority sites in zone $z$.
Then $|h_z-\beta_{\alpha(z)}|\le k'_z$ and
$\sum_z k'_z\le k$, so
\begin{equation}\label{la:zone}
                    \sum_z h_z^2\le4b\sum_j\beta_j^2+4ak .
\end{equation}

In a maximizing layout the filler group majorities
are opposite. Indeed suppose they agree. If $k_F<f/4$, then
$|h|\ge3f/4-nq>t/6$. Otherwise $P\ge f^2/8$.
Either loss in~\eqref{la:formula} is at least
$Lt^2/60$. To compare, put mates on opposite sides
as whole groups, put the filler groups on opposite
sides and keep fixed sites at their target ranks.
Order movable sites by zone at distinct inner ranks,
respecting the prescribed order within each group,
then fill unused inner ranks with ordered fillers.
This has no imbalance or within-group loss and
attains the bounds of Lemma~\ref{la:length} with
equality. In any order $|E|\le6t^3$ by the ranges
of its coefficients. The other terms that can
increase relative to this comparison, aside from
the losses already displayed, are $O(\lambda n^2)$
since $\sum s_z^2\le am$, $\sum|u_v(\sigma)|\le4am$
and $|J|=O(na)$. This is $o(t^3)$ and $L=120230t$.
Finitely many small orders can be handled directly.

Replace $u_v(\sigma)$ in~\eqref{la:formula} and $E$
by its value at group majorities,
\[
              u_v=X_i
                \sum_{j\in N_F(i)\cap{\rm block}\ \nu(z)}X_j
       \qquad(v\text{ in group }i\text{ and zone }z),
\]
and $J^*(\sigma)$ by $J^*(X)$. This gives error
$O(tak)$ since changing one site affects at most
$4a$ contacts and one matching edge. In bounding
$E$ alone, restore every minority filler to its
majority side by deletion and reinsertion. Relative
orders of all other terminals stay unchanged, as
do $k_v,h_z$. The moved filler changes its contribution
by at most $4t^2$, and each shifted rank changes
its contribution by at most $10t$. Thus $20t^2 k_F$
covers the loss, paid by $L f k_F/2$ in the original
bound. No other term is changed in this calculation.

For $l'\ge0$ put
\[
       \Xi(l')=\sum_{j=0}^{l'-1}(2j+1)(f+j),\qquad
       E_0=2\sum_{j=0}^{f-1}j^2-2\Xi(m).
\]
One filler of each index occurs on each side now.
For given filler positions their contribution to
$E$ is maximized by increasing index. Index $j$
at rank $r$ contributes $j^2-(r-j)^2$. The difference
$r-j$ counts preceding nonfillers, at least the
number of preceding movable sites. Expand the square
of that latter number as the sum of the first odd
integers. If $j_v$ is the zero-based index among
all movable sites of its side, at least $f+j_v-r_v$
fillers follow it, a valid bound even if negative.
The subtracted sum of squares therefore costs at
least $\sum_{v\in M}(2j_v+1)(f+j_v-r_v)$. With $m_+,m_-$
movable sites on the two sides, the modified $E$
is at most
\begin{equation}\label{la:filler}
\begin{split}
  &2\sum_{j=0}^{f-1}j^2-\Xi(m_+)-\Xi(m_-)\\
  &\qquad +\sum_{v\in M}\big(2(b_v+u_v+j_v-k_v+\sigma_vh_z)r_v-r_v^2\big).
\end{split}
\end{equation}
This is exact with increasing filler order when
all fixed sites have higher ranks than all fillers
and movable sites on their respective sides.

\subsection{Controlling all later zones}

For fixed movable positions the sum in~\eqref{la:filler}
only increases if the sites are put in zone order
on each side, retaining their order within each zone.
In a swap between successive sites of different zones
the sum of $j_v r_v$ stays fixed and neither $k_v$
changes. The coefficients $b_v+u_v-k_v+\sigma_vh_z$
increase strictly between zones. The centers have
spacing $10U$, offsets have magnitude at most $U$,
the earlier zone count subtracted in $b_v$ grows
by at most $a$ per zone and the other terms have
total magnitude at most $5a$ at a site.

Put $\Delta_z=\sum_{y\le z}h_y$, $\Delta_0=0$.
After this sorting,
$b_v+j_v-k_v+\sigma_v h_z=r_v^*+\sigma_v\Delta_z$.
Maximizing the quadratics separately bounds
\eqref{la:filler} by
\[
 2\sum_{j=0}^{f-1}j^2-\Xi(m+\Delta_Z)-\Xi(m-\Delta_Z)
             +\sum_{v\in M}(r_v^*+u_v+\sigma_v\Delta_z)^2 .
\]
To compare with $E_0+\sum_{v\in M}(r_v^*+u_v)^2$
write $A_z=\sum_{v\in z}\sigma_v(r_v^*-c_z+u_v)$.
The difference is exactly
\[
 -(2f+4m-1)\Delta_Z^2+
        \sum_z(2s_z\Delta_z^2+4c_z h_z\Delta_z+2\Delta_z A_z).
\]
Indeed $\Xi(l')=f(l')^2+(l'-1)l'(4l'+1)/6$.
Use $2h_z\Delta_z=\Delta_z^2-\Delta_{z-1}^2+h_z^2$.
The center terms telescope. By the spacing of the
centers and $c_Z+2U<f/2$ each remaining coefficient
of $\Delta_z^2$ is at most $-U$. Completing squares
leaves the upper bound
\begin{equation}\label{la:accum}
                  \sum_z(2c_z h_z^2+A_z^2/U).
\end{equation}
In particular a discrepancy in an early zone is not
charged again for every later zone.

The offsets of mates are identical in a zone.
Their signed offsets cancel except for equal-sign
mates or minority sites. In the contribution of $u_v$,
multiplication by the majority sign leaves the sum
of neighbor signs in the target block. Mate rows have
mate-related neighborhoods. Together their sums
have magnitude at most $2W_{\nu(z)}$ since every
opposite-sign target pair cancels. Using actual
rather than majority signs costs at most $4a$ per
minority site. Thus
\[
       |A_z|\le 2U(W_{\alpha(z)}+k'_z)
                   +2aW_{\nu(z)}+4ak'_z .
\]
Since $W_j\le a$, $k'_z\le2a$ and each ordered block
pair occurs twice, the sum of $A_z^2/U$ is
$O(UabW+Uak)$. Together with~\eqref{la:zone} this
controls~\eqref{la:accum}.
\section{Recovering the cut value}\label{la:decode}

For the majority signs define
\[
 S(X)=\lambda\sum_{v\in M}u_v+
       \sum_{v\in M}(r_v^*+u_v)^2-J^*(X),
 \qquad K_0=8(\lambda+R_0),\quad K_1=2\lambda+2R_1 .
\]
We first check why the missing matching edges were
assigned their particular ranks. The two targets
for each row and target block sum to $R_0$. Thus
the terms linear in $u_v$ give
$4(\lambda+R_0)\sum_{ij\in E(F)} X_iX_j$,
counting each edge once. The quadratic terms give
\[
     \sum_{v\in M}u_v^2=4|E(F)|+
       4\sum_{\{i,j\}\text{ in one block}} c_{ij}X_i X_j .
\]
Here the two layers contribute equally. For a pair
$i,j$ in the last sum the extra matching length
when their signs differ is $K_1-8c_{ij}$, since
each edge gains $\lambda$ plus twice its smaller
rank by~\eqref{la:ranks}. The matching length is
subtracted, so the common-neighbor terms cancel.
Relative to the all-positive assignment $\mathbf 1$
we obtain
\begin{equation}\label{la:identity}
 S(X)= S(\mathbf 1)-K_0|\delta_F(X)|
                   -K_1\sum_j(a_j^2-\beta_j^2).
\end{equation}
Set
\[
 S_*= S(\mathbf 1)-K_0(n^2-2\operatorname{mc}(G))
                     -K_1\sum_j a_j^2 .
\]
Taking opposite copies of a maximum cut of $G$ attains
$S_*$. In general the cut on the logical vertices
in a complete graph has size $n^2-(\sum_j\beta_j)^2$.
The two copies of $G$ deleted to make $F$ together
have cut at most $2\operatorname{mc}(G)$. Hence
\begin{equation}\label{la:maj}
            S(X)\le S_*+(K_0b+K_1)\sum_j\beta_j^2
\end{equation}
by Cauchy--Schwarz.

\begin{lemma}[An upper bound for every choice of offsets]\label{la:bound}
For every offset choice, the maximum length is at most
$C+E_0+S_*$ for sufficiently large absolute $Q$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{la:length} with the majority and filler
bounds, then~\eqref{la:accum}, \eqref{la:zone}
and~\eqref{la:maj}. After paying for the minority
fillers, this gives
\begin{align}
 \mathcal L\le{}& C+E_0+S_*-\mathcal D-n\Psi-Lqk/2\notag\\
             &+O\left(tak+tb\sum_j\beta_j^2+UabW\right).
                \label{la:errors}
\end{align}
We bound the last two errors by the control positions.
Put $s=Qa$. For mates with equal majority signs,
at least $2s-k'$ of their controls are on the same
side, where $k'$ counts their minority controls.
There are only $s$ ranks of their joint interval
on that side. If $v$ controls must be outside, their
squared displacement is at least $v^3/12$, since
each positive distance from the interval is available
at most twice. Thus either $k'\ge s/2$ or the cost
is at least $s^3/96$. Sum over equal-sign mates.

For a whole block $j$, set $\psi_{b+1}=0$. Its
control imbalance satisfies
\[
           |s\beta_j-(\psi_j-\psi_{j+1})|\le k'_j ,
\]
where here $k'_j$ counts minority controls of the
block. Use $\sum_j(\psi_j-\psi_{j+1})^2\le4\Psi$
and $\sum_j(k'_j)^2\le2ask$. As $q=2s+1$, the two
estimates yield
\[
           W=O(\mathcal D/q^3+k/q),\qquad
           \sum_j\beta_j^2=O(\Psi/q^2+ak/q).
\]
Substituting in~\eqref{la:errors}, the positive error
is bounded by
\[
 O\left(tb\Psi/q^2+Uab\mathcal D/q^3
                   +(ta+tba/q+Uab/q)k\right)
       \le O(Q^{-1})(n\Psi+\mathcal D+tqk).
\]
Indeed $a\le b\le2a$, $ab\le2n$, $t=\Theta(nq)$
and $U=32a$. The implicit constants are uniform,
so the three negative terms absorb this error.

For example, the error in~\eqref{la:errors} is
bounded by $4\cdot10^6 t a k+4\cdot10^6tb\sum_j\beta_j^2+
100UabW$. For the substitutions of majority signs
use $4ak(\lambda+2t)+(L+t)k$, for the terms in $h_z^2$
use coefficient $\lambda+t$ before~\eqref{la:zone},
and for $A_z^2/U$ use
$|A_z|\le U(2W_{\alpha(z)}+2W_{\nu(z)}+3k'_z)$.
The remaining coefficient $K_0 b+K_1$ is at most
$1.3\cdot10^6tb$. The control estimates can use
$W\le2592\mathcal D/q^3+6k/q$ and
$\sum_j\beta_j^2\le72\Psi/q^2+12ak/q$.
Thus $Q=10^{12}$ suffices.
\end{proof}

\subsection{Resolving collisions of preferred ranks}\label{la:rounding}

\begin{proof}[Proof of Theorem~\ref{la:exact}]
Use opposite maximum cuts in the copies of $G$,
one side per group, and opposite sides for the two
filler groups. Assign every fixed terminal its target
rank. All zones and control suffixes are balanced.
For a movable terminal the preferred rank is
$r_v^*+u_v$. Mates have identical preferred ranks
on opposite sides. If all ranks in each zone were
distinct on one side, we could put every movable
site at its preferred rank and fill the remaining
inner ranks in increasing filler order. Equality
would hold throughout Lemma~\ref{la:bound}. We
only need to lose less than $2K_0$, the spacing
between consecutive values of the encoded answer.

Find a prime $P_0$ between $16a$ and $32a$ by
Bertrand's postulate and trial division. Enumerate
all $P_0^9$ polynomials of degree at most eight over
this field. For each, use its values at $1,\ldots,s_z$
as offsets for the successive mate pairs in every
first-layer zone, with representatives in $[P_0]$.
Use opposite offsets in the reflected zones.
Within one zone any nine or fewer different offsets
are independent and uniform for a random polynomial,
by interpolation. Correlations between zones do not
matter.

Fix the two optimal cuts for this analysis. In each
zone, sort mate pairs by preferred rank, breaking
ties identically on the two sides. Use the preferred
rank or the first free higher rank, on both sides.
Each delay is at most $s_z-1\le a$. Since $|u_v|\le2a$
the rank ranges and the prescribed group orders
are respected. Receivers are farther out than all
the movable sites. The filler bound~\eqref{la:filler}
is exact and all $\Delta_z$ vanish. The only loss
relative to $C+E_0+S_*$ is therefore the sum of
the squared delays of the movable terminals, by
completion of the squares.

To bound this loss condition on the preferred rank
$x$ of one pair. If its delay is at least $d\ge1$,
some $l\ge d$ other pairs have preferred ranks in
$[x-l+1,x]$. Indeed for sorted preferences $x_1\le
\cdots\le x_s$ the actual rank at index $j$ is
$\max_{i\le j}(x_i+j-i)$. Take $l=j-i$ for a
maximizer, using $x_i\ge x-l+d$. Let $X_l$ count
other pairs in this interval. Its indicators are
eight-wise independent with total mean at most
$al/P_0\le l/16$, since the shifts $u_v$ are fixed.
The eighth centered moment is $O(l^4)$. Terms with
a singleton index vanish. At most four distinct
indices remain and each absolute centered Bernoulli
moment of order at least two is at most the success
probability. Summing over repeated indices gives
$O(\sum_{j=1}^4(\mathbb E X_l)^j)$.
Thus $\Pr(X_l\ge l)=O(l^{-4})$. Summing over $l\ge d$
gives tail $O(d^{-3})$ and bounded expected squared
delay by summation against $2d-1$. For explicit
bounds one can use $4\cdot8^8 l^4$ for the moment,
$2\cdot10^8 l^{-4}$ for the first probability and
$2\cdot10^9$ for the mean square.

The expected total loss is at most $8\cdot10^9 nb$,
less than $2K_0$ for the stated $Q$. Thus at least
one of the polynomials suffices without knowing the
optimal cuts. For each offset choice obtain the
maximum length $V'$ from the minimum value on the
complement, and compute
\[
          \frac{V'-C-E_0-S(\mathbf1)+K_0 n^2+
                          K_1\sum_j a_j^2}{2K_0}.
\]
All terms other than $V'$ are known from the constructed
graph and offsets. By Lemma~\ref{la:bound} no value
exceeds $\operatorname{mc}(G)$ and the largest is
strictly greater than $\operatorname{mc}(G)-1$.
Return the ceiling of the largest value. Both the
direction and the strictness are needed here. If
the optimum cut has size $c$, the largest recovered
rational belongs to $(c-1,c]$. No lower bound on
its distance from $c-1$ is needed since all these
comparisons are exact.

Each call has $N_0=120231t=O(n^{3/2})$ vertices.
The construction, number of nonadaptive queries
and decoding are polynomial in $n$. For bounded
error take independent medians with failure below
$1/(4P_0^9)$ per call. This proves the implication.
\end{proof}

The construction explains the scale of the second
theorem. For $b$ blocks it uses $4nb$ movable sites
and $4\sum_j\binom{2a_j}{2}$ matching endpoints.
Their sum is $\Omega(n^{3/2})$ by
$\sum_j a_j^2\ge n^2/b$. This explains why varying
the block size in this construction alone cannot give
the linear-order conclusion of Theorem~\ref{la:gap}
from just the exact Max-Cut premise.
\clearpage
\begingroup
\renewcommand{\thetable}{A.\arabic{table}}
\renewcommand{\theHtable}{index.\arabic{table}}
\setcounter{table}{0}
\newcommand{\invline}{\noalign{\vskip 1.75pt\begingroup\color{mist}\hrule height .3pt\endgroup\vskip 1.75pt}}
\newcommand{\invref}[2]{\hyperref[#1]{\S\,\ref*{chap:#2}, p.~\pageref*{#1}}}
\newcommand{\invshort}[2]{\hyperref[#1]{\ref*{chap:#2}}}
\newcommand{\invcredit}[2]{#1\newline{\footnotesize\color{dim}#2}}
\newcommand{\invnum}[1]{\csname invnum@#1\endcsname}
\newcommand{\invregister}[2]{\expandafter\def\csname invnum@#1\endcsname{#2}}
\newcommand{\panelref}[1]{\mbox{\hyperref[map:#1]{Table~\invnum{#1}}}}
\newcommand{\invlocator}[3]{\hyperref[map:#1]{\invnum{#1}}&
  \hyperref[map:#1]{\textbf{\color{ink}#2}}&#3&\pageref{map:#1}\\}
\newcommand{\invlocgroup}[1]{\multicolumn{4}{@{}l}{\textbf{\color{ocean}#1}}\\\noalign{\vskip 2.5pt}}
\newcommand{\invbar}{\hyperref[tbl:main]{Main results}\enspace $\cdot$\enspace
  \hyperref[first:literature]{Prior work}\enspace $\cdot$\enspace\hyperref[contents]{Contents}}
\newcommand{\invpart}[3]{%
 \renewcommand{\thetable}{A.\arabic{table}}%
 \refstepcounter{table}\label{#1}%
 \pdfbookmark[1]{Table \thetable. #2}{#3}}
\newcommand{\invgridfive}{%
 \begin{tabular}{@{}Z{.213\linewidth}Z{.276\linewidth}Z{.155\linewidth}Z{.158\linewidth}Z{.148\linewidth}@{}}}
\newcommand{\invgridtime}{%
 \begin{tabular}{@{}Z{.213\linewidth}Z{.320\linewidth}Z{.115\linewidth}Z{.154\linewidth}Z{.148\linewidth}@{}}}
\newcommand{\invgridfour}{%
 \begin{tabular}{@{}Z{.199\linewidth}Z{.290\linewidth}Z{.319\linewidth}Z{.154\linewidth}@{}}}
\newcommand{\invgrid}{\invgridfive}
\newcommand{\invcols}{}
\newcommand{\invcolcount}{5}
\newcommand{\invnotice}{A dash records no claim. Polynomial input factors are omitted.}
\newcommand{\inventorypanel}[6]{%
 \clearpage
 #1%
 \phantomsection\label{map:#2}%
 \ifnum\value{table}=1\relax
   \pdfbookmark[2]{Table \invnum{#2}. #3}{resultmap#2}%
 \fi
 \noindent{\large\bfseries Table~\invnum{#2}\quad #3\par}
 \smallskip\noindent #4\par\medskip
 \renewcommand{\invcolcount}{#5}%
 \ifnum#5=4\relax\renewcommand{\invgrid}{\invgridfour}\else\renewcommand{\invgrid}{\invgridfive}\fi
 \ifcsname invformat@#2\endcsname\csname invformat@#2\endcsname\fi
 \renewcommand{\invcols}{#6}}
\newcommand{\invwide}[1]{\expandafter\def\csname invformat@#1\endcsname{\renewcommand{\invgrid}{\invgridtime}}}
\invwide{a}\invwide{c}\invwide{d}\invwide{h}\invwide{i}
\newenvironment{inventorygrid}{%
 \par\begingroup\fontsize{9.35pt}{10.75pt}\selectfont
 \renewcommand{\arraystretch}{1.015}\setlength{\extrarowheight}{.15pt}%
 \setlength{\tabcolsep}{2.8pt}%
 \noindent\invgrid
 \toprule\invcols\\\midrule
}{\bottomrule\end{tabular}\par\endgroup}
\newcommand{\invgroup}[1]{\multicolumn{\invcolcount}{@{}l}{\textbf{\color{ocean}#1}}\\\noalign{\vskip 2.5pt}}
\newcommand{\invfirst}[3]{\leavevmode\phantomsection#1\hyperref[#2]{\textbf{\color{ink}#3}}}
\newcommand{\invrow}[7]{\invfirst{#1}{#2}{#3}&#4&#5&#6&\leavevmode #7\\}
\newcommand{\invtool}[6]{\invfirst{#1}{#2}{#3}&#4&#5&\leavevmode #6\\}
\newcommand{\invnote}[2]{\par\medskip\noindent{\fontsize{9.6pt}{11.2pt}\selectfont\textbf{#1.}\enspace #2\par}
 \par\medskip
 \noindent{\footnotesize\textcolor{dim}{\invnotice}
 \hfill\hyperref[result:index]{Index}\enspace $\cdot$\enspace\invbar\par}}
\newcommand{\invrate}{$2^{o(k)}$}
\newcommand{\invfpt}{$2^{O(k\log(k+2))}$}
\invregister{a}{A.1(a)}
\invregister{b}{A.1(b)}
\invregister{c}{A.1(c)}
\invregister{d}{A.1(d)}
\invregister{e}{A.1(e)}
\invregister{f}{A.1(f)}
\invregister{g}{A.1(g)}
\invregister{h}{A.1(h)}
\invregister{i}{A.1(i)}
\invregister{j}{A.1(j)}
\invregister{k}{A.1(k)}
\invregister{l}{A.1(l)}
\invregister{R}{A.2}
\clearpage
\phantomsection\label{result:index}\pdfbookmark[0]{Appendix A. Results by problem}{resultindex}
\noindent{\Large\bfseries Appendix A\quad Results by problem\par}
\medskip
\noindent Table~\ref{tbl:main} on p.~\pageref{tbl:main} gives the principal results. Use the panels below to compare variants. Problem names link to proofs. The last column gives the chapter and page. The searchable companion also lists specialized cases and proof tools. Time bounds omit factors polynomial in the input length $N$. The symbol (R) denotes randomization.
\par\medskip
\begingroup\fontsize{9.7pt}{11.45pt}\selectfont
\renewcommand{\arraystretch}{1.045}\setlength{\extrarowheight}{.25pt}
\setlength{\tabcolsep}{2.8pt}
\noindent\begin{tabular}{@{}Z{.096\linewidth}Z{.36\linewidth}Z{.445\linewidth}Z{.061\linewidth}@{}}
\toprule
\textbf{Panel}&\textbf{Topic}&\textbf{Selected problems and parameters}&\textbf{Page}\\
\midrule
\invlocgroup{Table A.1\quad Selected results by problem}
\invlocator{a}{Orders and graph classes}{Permutation, posets, chordal graphs}
\invline
\invlocator{b}{Excluded minors and width}{Planarization, flips, treewidth}
\invline
\invlocator{c}{Several input graphs}{Shared names, orders and landmarks}
\invline
\invlocator{d}{Chordality and total balance}{Holes, suns and matrix deletion}
\invline
\invlocator{e}{Forests and odd cycles}{Independence and forbidden patterns}
\invline
\invlocator{f}{Marked and labelled cycles}{Subset OCT, finite groups and block rules}
\invline
\invlocator{g}{Multiway Cut and Multicut}{Terminals, demands and layouts}
\invline
\invlocator{h}{Clauses and Boolean rules}{Almost 2-SAT, Min Ones, finite labels}
\invline
\invlocator{i}{Connectivity and colors}{Terminal groups, common colors, rank}
\invline
\invlocator{j}{Counting distinct repairs}{Minimum, minimal or prescribed size}
\invline
\invlocator{k}{Packing, paths and trees}{Domination, long paths and degree lists}
\invline
\invlocator{l}{Baselines and graph order}{Vertex Cover, Max-Cut and Directed FVS}
\midrule
\invlocator{R}{Reductions and lower bounds}{Clique reductions and changes of parameter}
\bottomrule
\end{tabular}
\par\endgroup
\medskip
\noindent{\large\bfseries Reading the bounds\par}
\smallskip
\noindent\textbf{Which graph?}\enspace The input can be arbitrary even if the graph left after deletion must have bounded treewidth. Input restrictions appear in the panel introduction, group heading or row. A supplied set, order or layout is part of the input.\par
\smallskip
\noindent\textbf{Which parameter?}\enspace For Directed Feedback Vertex Set, \panelref{l} gives subexponential time in the number of vertices. The reduction in \panelref{R} concerns subexponential time in the number of deletions. These are different guarantees.\par
\smallskip
\noindent\textbf{How large is the output?}\enspace A kernel returns an instance of the same problem. A compression may change the problem. A Turing kernel bounds the size of each query. A dash records no claim.\par
\smallskip
\noindent\textbf{Lower bounds.}\enspace For parameter $k$, a time barrier means that effective deterministic $2^{o(k)}N^{O(1)}$ time would imply $\fastbar$. A compression barrier means that deterministic polynomial compression would imply $\compbar$. Other implications are stated separately.\par
\medskip
\noindent{\large\bfseries Following the exchange argument\par}
\smallskip
\noindent\textbf{One repair for two orders.}\enspace Proposition~\ref{g:badunion} shows how two separately chosen optima can miss the only common repair. Section~\ref{ov:joint} explains what the exchange must preserve. Theorem~\ref{C:hit} gives the step used for the permutation approximation on p.~\pageref{C:approx}.\par
\smallskip
\noindent\textbf{Search, kernels and counts.}\enspace Section~\ref{ov:first} gives two uses of one exchange. Section~\ref{ov:multiplicity} explains why preserving one optimum can lose a count. For the proof maps see pp.~\hyperref[road:results]{\pageref*{road:results}}--\hyperref[road:rules]{\pageref*{road:rules}}.\par
\medskip\noindent{\footnotesize\invbar\hfill\hyperref[first:questions]{Open questions}\par}
\inventorypanel{\invpart{tbl:all}{Selected results by problem}{invprincipal}}{a}{Orders and graph classes}{Here $k$ counts deleted vertices or poset elements. Permutation deletion uses one set to make both $G$ and $\overline G$ transitively orientable. Corollary~\ref{C:approx} gives a polynomial-time constant-factor approximation. For mask numbers see p.~\pageref{ori:codes}.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{One input and one deletion set}
\invrow{\label{row:pvd}}{ori:consequences}{Permutation Vertex Deletion}{Any graph. No diagram is needed as input. Search recovers one.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{This paper. Question~\cite{BPVD}}{\S\,\invshort{ori:consequences}{orientation}, \invshort{C:approx}{permutation}, \invshort{pvdkernel:thm:kernel}{pvdkernel}\newline p.~\pageref{ori:consequences}}}
\invline
\invrow{\label{row:comp}}{ori:search}{Comparability or cocomparability deletion}{Either target on any graph. No order or initial deletion set is required.}{$2^{o(k)}$}{Polynomial}{\invcredit{Question~\cite{BPVD}}{\invref{ori:search}{orientation}\newline \invref{ck:kernel}{ordkernel}}}
\invline
\invrow{\label{row:poset}}{ori:consequences}{Poset dimension at most two}{Any poset. Delete elements via a budget-preserving reduction to permutation deletion.}{$2^{o(k)}$}{Compression}{\invcredit{Cf.~\cite{BPVD}}{\invref{ori:consequences}{orientation}}}
\invline
\invrow{\label{row:masks}}{ord:dict}{Any of the $256$ ordered-triple masks}{Any graph. Fix the mask. Includes interval, proper interval and bipartite permutation graphs.}{$2^{o(k)}$}{Polynomial, same mask}{\invcredit{Here. Finite~\cite{after}}{\S\,\invshort{ord:dict}{dictionary}, \invshort{ori:allbtc}{ordnumeric}, \invshort{ori:maskrule}{ordbundle}, \invshort{side:rawlsts}{observations}\newline p.~\pageref{ord:dict}}}
\invline
\invgroup{Other targets on arbitrary graphs}
\invrow{\label{row:chordal}}{B:thm:main}{Chordal Vertex Deletion}{Any graph. All induced cycles of length at least four must be hit.}{$2^{o(k)}$}{Polynomial}{\invcredit{$2^{O(k)}$~\cite{kkchordal}. Kernel~\cite{JP}}{\invref{B:thm:main}{chordal}\newline \invref{ws:lists}{cbshore}}}
\invline
\invrow{\label{row:chord-comp}}{dt:main}{Chordal comparability deletion}{The same survivor must be chordal and comparability. The orders may differ.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\invref{dt:main}{ordboth}}}
\invline
\invrow{\label{row:dh}}{dh:main}{Distance-Hereditary Vertex Deletion}{Any graph. Positive integer prices and passing rules are allowed.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{Here. Base kernel~\cite{prior:dh}}{\invref{dh:main}{distance}}}
\invline
\invrow{\label{row:cbvd}\label{row:ib-base}\label{row:cb-same}}{tu:both}{Chordal Bipartite Vertex Deletion}{Any graph. Both shores are eligible. Bipartite inputs can have bipartite outputs.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{Here. Prior FPT~\cite{prior:cbvd}}{\S\,\invshort{tu:both}{tinterval}, \invshort{tu:assemble}{tprice}, \invshort{bp:budget}{cbkernel}, \invshort{ex:cor:hh-refinements}{attachment}\newline p.~\pageref{tu:both}}}
\invline
\invrow{\label{row:scvd}}{tu:both}{Strongly Chordal Vertex Deletion}{Any graph. Delete both copies of a vertex in the closed-neighborhood matrix.}{$2^{o(k)}$}{Polynomial, $k'$ may grow}{\invcredit{This paper}{\S\,\invshort{tu:both}{tinterval}, \invshort{tu:assemble}{tprice}, \invshort{orb:strong}{orbits}\newline p.~\pageref{tu:both}}}
\invline
\invgroup{Changing the parameter or restricting the input}
\invrow{\label{row:modular}}{quot:classes}{Excess over the modular bound}{For permutation, comparability or cocomparability, $b$ counts the bad prime quotients.}{$2^{o(k-b)}$}{Poly.\ in $k-b$}{\invcredit{This paper}{\invref{quot:classes}{dictionary}}}
\invline
\invrow{\label{row:sparse}}{sparse:applications}{Exclusion of a fixed minor $H$}{Exclude $H$ on the input side specified below.}{$2^{\tilde O_H(\sqrt{k})}$}{Linear vertex count}{\invcredit{This paper}{\invref{sparse:applications}{hereditary}}}
\end{inventorygrid}
\invnote{Which side}{Use $\overline G$ for comparability and either side for permutation. Use $G$ for cocomparability and for chordal, strongly chordal or chordal bipartite deletion. For several input graphs see \panelref{c}.}

\inventorypanel{}{b}{Excluded minors, flips and treewidth}{All rows allow arbitrary input graphs. In the deletion problems the target is fixed in advance. A flip complements pairs specified by a symmetric table on a fixed number of vertex classes.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time or result}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Excluding fixed minors, possibly disconnected}
\invrow{\label{row:minor-closed}\label{row:minor-h}}{mc:mixed}{Mixed deletion}{Any fixed minor-closed class. Protect arbitrary vertices and edges. Count all deletions in $k$.}{$2^{o(k)}$}{---}{\invcredit{This paper}{\invref{mc:mixed}{minorclosed}\newline \invref{mc:thm:target}{minorclosed}}}
\invline
\invrow{\label{row:minor-unit}}{mk:thm:main}{Vertex deletion}{Any fixed minor-closed class. Unit cost, no protection. The budget may change.}{\invrate}{Polynomial}{\invcredit{This paper}{\invref{mk:thm:main}{minorclosed}}}
\invline
\invrow{\label{row:planarization}}{mc:cor:planar}{Vertex Planarization}{Delete vertices. No drawing or modulator is required.}{$2^{o(k)}$}{Polynomial}{\invcredit{Corollary. Kernel~\cite{mc:planarkernel}}{\invref{mc:cor:planar}{minorclosed}}}
\invline
\invrow{\label{row:edge-planar}}{mc:mixed}{Edge Planarization}{Only edges may be deleted. Input degrees are unrestricted.}{$2^{o(k)}$}{---}{\invcredit{Corollary}{\invref{mc:mixed}{minorclosed}}}
\invline
\invgroup{Vertex deletion to a bounded-width target, with or without a flip}
\invrow{\label{row:tw-target}\label{row:width-sparse}}{hw:thm:struct}{Bounded treewidth}{Fix a $\mathrm{CMSO}_2$ target of bounded width. Includes outerplanarity and trees.}{$2^{o(k)}$}{Polynomial for decision}{\invcredit{Search here. Cf.~\cite{hw:flms,hw:schols}}{\invref{hw:thm:struct}{hereditary}\newline \invref{hw:poly}{hereditary}}}
\invline
\invrow{\label{row:width-dense}}{hw:fliptheorem}{After a flip}{Choose a partition into a fixed number of classes before testing the flipped graph.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\invref{hw:fliptheorem}{hereditary}}}
\invline
\invrow{\label{row:width-hard}}{hw:hard}{Infinite target}{Unweighted vertex deletion to any infinite target of this group.}{NP-complete}{---}{\invcredit{This paper}{\invref{hw:hard}{hereditary}}}
\invline
\invgroup{Counting distinct deletion sets for the bounded-width and flip targets}
\invrow{\label{row:width-count}\label{row:width-one}}{hw:allprices}{Counts through $k$}{Count each set of original vertices at its total price. For a path or tree the entire survivor is connected.}{$2^{o(k)}$}{---}{\invcredit{This paper}{\invref{hw:allprices}{hereditary}}}
\invline
\invrow{\label{row:width-countflip}}{hw:recover}{Counts with a flip}{A deletion counts once even if several partitions or witnesses work.}{$2^{o(k)}$}{---}{\invcredit{This paper}{\invref{hw:recover}{hereditary}}}
\invline
\invrow{\label{row:width-min}}{hw:minimum}{Minimum count}{Allow prices or protection. Without either, require closure under disjoint union.}{$2^{o(k)}$}{Polynomial}{\invcredit{Here. FVS~\cite{hw:JS}}{\invref{hw:minimum}{hereditary}}}
\invline
\invgroup{Approximating the width of the input graph}
\invrow{\label{row:width}}{tw:result}{Treewidth at threshold $k$}{Any graph. For fixed $\epsilon>0$ find a decomposition of width at most $\lfloor(3/2+\epsilon)k\rfloor$ or certify $\operatorname{tw}(G)>k$.}{$2^{o(k)}$}{---}{\invcredit{Approximation here. Uses~\cite{tw:kl}}{\invref{tw:result}{width}}}
\end{inventorygrid}
\invnote{Two uses of width}{In the deletion rows the width bound applies to the graph left after deletion and any required flip. In the last row the algorithm constructs a decomposition of the input itself. Its polynomial exponent may depend on $\epsilon$.}

\inventorypanel{}{c}{One deletion set for several graphs}{Pay once for a deletion across all layers. Each graph chooses its own order. Its public set contains all its shared eligible names. In the first group there is no restriction on how many graphs can share a name.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Result}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Arbitrary overlap, with an additional parameter}
\invrow{\label{row:overlap}}{ori:overlap}{Orientation or permutation tests}{Any overlap. Let $\sigma$ count occurrences of eligible names beyond the first per name.}{$2^{o(k+\sigma)}$}{Poly.\ in $k+\sigma$}{\invcredit{Corollary}{\invref{ori:overlap}{ordbundle}}}
\invline
\invrow{\label{row:many-orders}}{ori:batch}{Any family of ordered-triple masks}{Use $t=k+s_a+u+1$ for $u$ designated Boolean choices. Positive prices are allowed. With fixed layer count one can also use $k+q$ for $q$ shared names.}{$2^{o(t)}$}{Poly.\ in $t$}{\invcredit{This paper}{\invref{ori:batch}{ordbundle}\newline \invref{wp:main}{tprice}}}
\invline
\invgroup{Conditions on the shared vertices}
\invrow{\label{row:shared-rank}}{ori:maskfamily}{Bounded cut rank}{Bound the length of shared induced paths on the sides specified by Theorem~\ref{ori:maskfamily}.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\invref{ori:maskfamily}{ordnumeric}\newline \invref{trace:explicit}{guide}}}
\invline
\invrow{\label{row:iv-shared}}{si:kernel}{Interval and chordal layers}{Fix a bound on the independence number of each surviving public set. Crossing edges are arbitrary.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\invref{si:kernel}{sharedgraphs}}}
\invline
\invrow{\label{row:iv-hard}}{si:lower}{Unbounded independence}{Interval or chordal layers with a hereditary public class of unbounded independence and no survivor bound.}{$\mathsf{W[2]}$-hard}{---}{\invcredit{This paper}{\invref{si:lower}{sharedgraphs}}}
\invline
\invrow{\label{row:iv-all}}{si:classification}{All $256$ masks, arbitrary crossings}{Each mask has a hereditary public family. Apply Theorem~\ref{si:classification}.}{$2^{o(k)}$ or $\mathsf{W[2]}$-hard}{Poly.\ on positive side}{\invcredit{This paper}{\invref{si:classification}{sharedgraphs}}}
\invline
\invgroup{Landmarks on induced paths}
\invrow{\label{row:path-names}}{lm:fast}{Path landmarks}{Supply $h$ landmark occurrences as below. All $256$ masks. Allow prices and protection.}{$2^{o(k+h)}$}{Poly.\ in $k+h$}{\invcredit{This paper}{\invref{lm:fast}{landmarks}\newline \invref{ls:price}{landsearch}}}
\invline
\invrow{\label{row:path-packing}}{lm:intro}{Path packing}{Without protection, sum the packing numbers of induced paths on $\ell$ vertices across the required sides in $\pi$.}{$2^{o(k+\pi)}$}{Poly.\ in $k+\pi$}{\invcredit{Corollary}{\invref{lm:intro}{landmarks}\newline \invref{ls:price}{landsearch}}}
\invline
\invgroup{Two different input graphs at the deletion budget alone}
\invrow{\label{row:unrelated}}{ord:arbitrary}{Two transitive orientations}{Two unrelated graphs on common names. Parameter $k$ alone.}{$\mathsf{W[1]}$-hard}{---}{\invcredit{Corollary of~\cite{simult}}{\invref{ord:arbitrary}{dictionary}}}
\invline
\invrow{\label{row:modules-hard}}{mx:hard}{Permutation and chordal bipartite}{Two distinct bipartite inputs. Nonisolated vertices overlap only on one shore.}{$\mathsf{W[1]}$-hard}{---}{\invcredit{Here. Cf.~\cite{simult}}{\invref{mx:hard}{tprice}}}
\end{inventorygrid}
\invnote{Two parameters}{For fixed $a$, count the eligible occurrences after the first per name in each subfamily. Subtract $a$ per graph and maximize over subfamilies, including the empty one. This gives $s_a$. For fixed $\ell$ supply landmarks meeting every induced path with at least $\ell$ eligible vertices on each required side. Count their occurrences in $h$.}

\inventorypanel{}{d}{Chordality thresholds and total balance}{In the first group the restriction concerns the survivor. In the matrix rows, total balance means that the incidence graph has no induced cycle of length at least six.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Result}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{When the target changes}
\invrow{\label{row:weak}}{ex:cor:house-domino-dichotomy}{Weakly chordal targets}{Forbid a house, or both a gem and a domino. Forbidding a gem alone gives $\mathsf{W[1]}$-hardness.}{FPT in the two cases}{---}{\invcredit{This paper}{\S\,\invshort{ex:cor:house-domino-dichotomy}{limits}, \invshort{ex:tab:weak}{localexchange}, \invshort{ex:prop:gd-uniform}{attachment}\newline p.~\pageref{ex:cor:house-domino-dichotomy}}}
\invline
\invrow{\label{row:holes}}{ex:thm:chordality-threshold}{Induced cycle bound $\ell$}{$\mathsf{W[2]}$-hard for $\ell\ge4$. Bipartite targets have both upper bounds through five and hardness from six.}{$2^{o(k)}$ at $\ell=3$}{Polynomial at $\ell=3$}{\invcredit{Here. Chordal kernel~\cite{JP}}{\invref{ex:thm:chordality-threshold}{limits}\newline \invref{ex:cor:bipartite-threshold}{limits}}}
\invline
\invrow{\label{row:suns}}{ob:sun}{Split graphs with no $j$-sun for $j>r$}{For fixed $r\ge3$ the problem is $\mathsf{W[2]}$-hard, even on split inputs.}{$2^{o(k)}$ at $r=2$}{Polynomial at $r=2$}{\invcredit{This paper}{\invref{ob:sun}{limits}\newline \invref{tu:rule-targets}{tprice}}}
\invline
\invgroup{Shared and local budgets}
\invrow{\label{row:layers}}{ex:cor:one-completion-forest-layers}{Forests and chordal bipartite graphs}{Fixed layer count. Allow at most one chordal bipartite target. Two give $\mathsf{W[1]}$-hardness.}{FPT}{---}{\invcredit{This paper}{\invref{ex:cor:one-completion-forest-layers}{attachment}\newline \invref{ex:cor:paired-cb-hardness}{limits}}}
\invline
\invrow{\label{row:blocks}}{B:cor:blocks}{Chordal or strongly chordal deletion}{Cap $b$ per original block. Two queries per block suffice. Compression barrier in $b$.}{$2^{o(b)}$}{Poly.\ Turing}{\invcredit{This paper. Uses~\cite{JP}}{\invref{B:cor:blocks}{chordal}\newline \invref{tu:both}{tinterval}}}
\invline
\invgroup{Deleting from binary matrices}
\invrow{\label{row:total}}{tu:both}{Symmetric binary matrix}{Buy an index to remove both its row and its column. Any diagonal. Allow protection and passing rules.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\S\,\invshort{tu:both}{tinterval}, \invshort{tu:language}{tprice}, \invshort{orb:trace}{orbits}\newline p.~\pageref{tu:both}}}
\invline
\invrow{\label{row:total-rect}}{tu:rule-targets}{Rectangular matrices}{Reach total balance by buying rows and columns separately. Passing rules allow $k'\le k$.}{$2^{o(k)}$}{Polynomial}{\invcredit{Corollary}{\invref{tu:rule-targets}{tprice}\newline \invref{bp:marked}{cbkernel}}}
\invline
\invrow{\label{row:supplied-order}}{pc:seven}{Given row order}{Supply the row order. Choose a column order avoiding any fixed family of binary two-by-two patterns.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{This paper}{\invref{pc:seven}{onesite}}}
\invline
\invgroup{How the two sides are related}
\invrow{\label{row:diag-same}}{diag:main}{Permutation and total balance}{Require $G-X$ permutation and the same deletion to give total balance in $A(G)+I_R$ for a fixed number of prescribed sets $R$.}{$2^{o(k)}$}{---}{\invcredit{Uses~\cite{diag:hell}}{\invref{diag:main}{tprice}\newline \invref{ori:more}{ordprice}}}
\invline
\invrow{\label{row:asym-hard}}{mx:nonsymmetric}{One asymmetric matrix}{For total balance one index removes its row and column together. Parameter $k$ alone.}{$\mathsf{W[1]}$-hard}{---}{\invcredit{Corollary}{\invref{mx:nonsymmetric}{tprice}}}
\end{inventorygrid}
\invnote{Diagonals}{$I_R$ puts ones on the diagonal positions in $R$ and zeros elsewhere. Open neighborhoods give chordal bipartite deletion and closed neighborhoods give strongly chordal deletion. For general input graphs see \panelref{a}.}

\inventorypanel{}{e}{Forests, odd cycles and the deleted set}{A feedback vertex set (FVS) leaves a forest. An odd cycle transversal (OCT) leaves a bipartite graph. A condition on $G[X]$ concerns the deleted vertices $X$. The graph $G$ may be arbitrary.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time or result}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{One input graph}
\invrow{\label{row:oct}}{A:thm:main}{OCT and Edge Bipartization}{Delete vertices for OCT or edges for Edge Bipartization. Passing local rules are allowed.}{$2^{o(k)}$}{Polynomial}{\invcredit{Kernels via OCT~\cite{cover}}{\invref{A:thm:main}{parity}\newline \invref{R:lem:core}{rules}}}
\invline
\invrow{\label{row:width-class}}{hw:thm:rules}{Forests, pathwidth one, pseudoforests and cacti}{Any graph. Includes targets of fixed cycle rank per block or per component.}{$2^{o(k)}$}{Polynomial}{\invcredit{Here. FVS~\cite{after,prior:tsur}}{\invref{hw:thm:rules}{hereditary}}}
\invline
\invgroup{One budget for several graphs}
\invrow{\label{row:fvs-simul}}{module:H06}{Simultaneous FVS}{Any number of layers. Bound the number of cyclic occurrences of each name.}{$2^{o(k)}$}{---}{\invcredit{Corollary. See~\cite{ex:AgrawalSimFVS}}{\invref{module:H06}{actions}}}
\invline
\invrow{\label{row:shared-oct}}{ori:sharedoct}{Shared OCT}{All but one graph have at most a fixed number of names in common with the others.}{$2^{o(k)}$}{Polynomial}{\invcredit{Corollary}{\invref{ori:sharedoct}{ordbundle}}}
\invline
\invgroup{Restrictions on a feedback vertex set}
\invrow{\label{row:ifvs}}{fvsside:main}{Independent FVS}{Require $G[X]$ to be edgeless. This is the case $F=K_2$ below.}{$2^{o(k)}$}{Polynomial}{\invcredit{Search here. Kernel~\cite{fvsside:3}}{\invref{fvsside:main}{fvsside}}}
\invline
\invrow{\label{row:fvs-induced}}{fvsside:main}{Forbid one $F$ on $X$}{Fix a nonempty $F$. The positive cases depend on the type of copy. See below.}{\invrate\ or time barrier}{Polynomial or compression barrier}{\invcredit{This paper}{\invref{fvsside:main}{fvsside}}}
\invline
\invrow{\label{row:fvs-degree}}{deg:positive}{Degree bound on $X$}{Hereditary test in P. Fast cases include forests of bounded degree and finite induced exclusions at degree two.}{$2^{o(k)}$ in subcases}{Polynomial}{\invcredit{This paper}{\invref{deg:positive}{degreeside}}}
\invline
\invgroup{Restrictions on an odd cycle transversal}
\invrow{\label{row:oct-class}}{octside:main}{$G[X]\in\mathcal D$}{Fixed proper hereditary class with polynomial recognition. P if it omits some edgeless graph.}{P or time barrier}{P or compression barrier}{\invcredit{This paper}{\invref{octside:main}{octside}}}
\invline
\invrow{\label{row:independent}\label{row:rule-oct-hard}}{A:sec:independent}{Independent OCT and Stable $s$--$t$ Separator}{Any graph. For OCT even a size-$(k+1)$ independent repair may be given.}{$2^{o(k)}\Rightarrow$ $\fastbar$}{Polynomial $\Rightarrow$ $\compbar$}{\invcredit{Bounds here. FPT~\cite{marx}}{\invref{A:sec:independent}{parity}}}
\invline
\invrow{\label{row:rule-oct}}{sf:sparseoct}{Independent OCT}{At most $k\log^{O(1)}(k+2)$ nonisolated vertices. Corollary~\ref{sf:sparseoct} permits a larger range.}{$2^{o(k)}$}{---}{\invcredit{Corollary}{\invref{sf:sparseoct}{subsetforest}}}
\end{inventorygrid}
\invnote{Forbidding one graph on an FVS}{For ordinary copies the positive cases are unions of cliques and stars. For induced copies they are edgeless graphs, cliques, $P_3$, $K_2+K_1$ and $P_3+K_1$. All other patterns give both lower bounds (Theorem~\ref{fvsside:main}).}

\inventorypanel{}{f}{Marked cycles and group equations}{A mark may be on a vertex or an edge. In a subset problem a cycle is targeted only when it meets a mark. There is no bound on the number of marks. The input graph is arbitrary. Search is deterministic unless marked (R).}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time or result}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Marks or a fixed finite group}
\invrow{\label{row:subset-fvs}}{sf:main}{Subset FVS}{Hit every cycle through a vertex or edge mark.}{$2^{o(k)}$}{Polynomial for vertex marks}{\invcredit{Search here. Kernel~\cite{prior:bx}}{\invref{sf:main}{subsetforest}}}
\invline
\invrow{\label{row:subset-edges}}{me:time}{Subset Feedback Edge Set}{Hit all cycles through a mark by edge deletions. Protection and positive prices are allowed.}{$2^{o(k)}$}{Polynomial}{\invcredit{Here via~\cite{em:kernel}. Cf.~\cite{me:wahl}}{\invref{me:time}{subsetforest}}}
\invline
\invrow{\label{row:group}}{grp:listed}{Group Feedback Vertex or Edge Set}{Fix a finite group. Use lists, prices and protection.}{$2^{o(k)}$}{Polynomial}{\invcredit{Vertex~\cite{cover}. Edge via~\cite{em:kernel}}{\S\,\invshort{grp:listed}{multicut}, \invshort{me:main}{subsetforest}, \invshort{grp:fixed}{multiway}\newline p.~\pageref{grp:listed}}}
\invline
\invgroup{Two requirements on the same cycle}
\invrow{\label{row:subset-oct}}{dk:th:main}{Subset OCT}{Hit every odd cycle through a marked vertex or edge.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{Here. Minor-free~\cite{block:minor}}{\invref{dk:th:main}{blockchoice}\newline \invref{bl:marked}{blockmenu}}}
\invline
\invrow{\label{row:subset-g}}{dk:th:main}{Subset Group FVS}{Hit cycles of nonidentity gain through a mark. Fix the finite group.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{Here. Blocks~\cite{block:MMNT}}{\invref{dk:th:main}{blockchoice}\newline \invref{bl:marked}{blockmenu}}}
\invline
\invrow{\label{row:block-forced}}{md:thm:main}{Hitting mixed cycles}{Two edge colors. Hit every cycle using both colors.}{$2^{o(k)}$}{Polynomial (R)}{\invcredit{Corollary}{\invref{md:thm:main}{blockchoice}}}
\invline
\invgroup{A menu of group tests for each block}
\invrow{\label{row:block-rules}}{bl:main}{One rule per block}{Choose from a fixed menu of groups. Two types suffice for deterministic search. On $p$ specified sites use $2^{o(p)}$ deterministic time.}{$2^{o(k)}$ (R)}{Polynomial (R)}{\invcredit{This paper}{\S\,\invshort{bl:main}{blockmenu}, \invshort{bl:base}{blockowners}, \invshort{bl:price}{blockrank}, \invshort{bl:round}{blockchoice}\newline p.~\pageref{bl:main}}}
\invline
\invrow{\label{row:block-price}}{bl:approx}{Block approximation}{Same menu. Deterministic approximation factor $O(\log(k+2)$ $\log\log(k+4))$.}{Polynomial time}{---}{\invcredit{This paper}{\invref{bl:approx}{blockmenu}}}
\invline
\invgroup{When the group is part of the input}
\invrow{\label{row:permgroups}}{hard:labels}{Permutation labels}{Explicit permutations of growing degree. Even a $2$-group suffices for vertex or edge deletion.}{Time barrier}{Compression barrier}{\invcredit{This paper}{\invref{hard:labels}{barriers}}}
\invline
\invrow{\label{row:cyclic}}{hard:cyclic}{Binary cyclic modulus}{Subexponential time in $k$ would give subexponential time for binary Subset Sum in the number of items.}{Subset Sum transfer}{---}{\invcredit{This paper}{\invref{hard:cyclic}{barriers}}}
\end{inventorygrid}
\invnote{Two types}{Theorem~\ref{dk:th:main} gives deterministic kernels for Subset OCT and Subset Group FVS. Solutions lift at no greater cost. For arbitrary lists on two types see Theorem~\ref{md:thm:main}. For either kind of mark, unweighted Subset FVS has a deterministic quasipolynomial kernel by Proposition~\ref{sf:plain} and~\cite{mc:9,mark:hols}.}

\inventorypanel{}{g}{Multiway Cut and Multicut}{Multiway Cut separates all terminal pairs. Multicut separates the requested pairs. The graphs are undirected. A supplied layout has fixed sim-width. The nonzeros of a fixed-rank rational matrix specify the requests where indicated.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time or result}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Multiway Cut on arbitrary graphs, with any number of terminals}
\invrow{\label{row:multi}}{multi:exact}{Edge Multiway Cut}{All terminals stay. Delete only edges.}{$2^{o(k)}$}{Polynomial}{\invcredit{Search here. Kernel~\cite{em:kernel}}{\invref{multi:exact}{multiway}}}
\invline
\invrow{\label{row:multi-v}}{multi:exact}{Vertex Multiway Cut}{Protected terminals. No degree bound.}{$2^{o(k)}$}{Quasi\-polynomial}{\invcredit{Search here. Kernel~\cite{mc:9}}{\invref{multi:exact}{multiway}}}
\invline
\invrow{\label{row:multi-d}}{multi:cor}{Vertex Multiway Cut}{Terminals are deletable. Separate all surviving terminal pairs.}{$2^{o(k)}$}{Polynomial}{\invcredit{Search here. Kernel~\cite{prior:bx}}{\invref{multi:cor}{multiway}}}
\invline
\invrow{\label{row:hyper}}{multi:cor}{Hyperedge Multiway Cut}{Arbitrary hyperedge rank. Count hyperedge deletions.}{$2^{o(k)}$}{---}{\invcredit{Corollary}{\invref{multi:cor}{multiway}}}
\invline
\invgroup{Additional assumptions on a terminal cut}
\invrow{\label{row:terminal-degree}}{tdet:th:protected}{Vertex Multiway Cut}{Protected terminals. Bound degree or local isolating price per piece by fixed $d$.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{Here, using~\cite{prior:bx,mc:9}}{\invref{tdet:th:protected}{terminaldegree}\newline \invref{tdet:local}{terminaldegree}}}
\invline
\invrow{\label{row:sim-mwc}}{rc:matrixcut}{Vertex Multiway Cut}{Supply a layout. Either terminal convention. Allow integer prices.}{$2^{o(k)}$}{Poly.\ in $k$}{\invcredit{Cf.~\cite{rc:mprs} for chordal}{\invref{rc:matrixcut}{records}}}
\invline
\invrow{\label{row:uncut}}{uncut:time}{Node Multiway Cut-Uncut}{Chordal bipartite graph. Arbitrarily many groups.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{This paper}{\invref{uncut:time}{terminal}}}
\invline
\invgroup{Multicut on arbitrary graphs}
\invrow{\label{row:multicut}}{mc:classification}{Edge and Vertex Multicut}{Any graph and arbitrary requests. The parameter is $k$ alone.}{$\mathsf{WK[1]}$-complete}{See below}{\invcredit{Classification here. See~\cite{fg,mc:1}}{\invref{mc:classification}{multicut}}}
\invline
\invrow{\label{row:structured}}{mc:fixed-cover}{Edge and Vertex Multicut}{A fixed number of bicliques covers the demands. No cover need be supplied.}{$2^{o(k)}$}{Polynomial, $k'\le k$}{\invcredit{This paper}{\invref{mc:fixed-cover}{multicut}}}
\invline
\invrow{\label{row:table-demands}}{cr:demands}{Vertex Multicut}{A fixed-rank demand matrix. No layout required.}{$2^{o(k)}$}{Quasi\-poly.}{\invcredit{Corollary}{\invref{cr:demands}{records}}}
\invline
\invgroup{Vertex Multicut with a supplied layout}
\invrow{\label{row:sim-multicut}}{rc:multicut}{Vertex Multicut}{Arbitrary demands on $p$ terminals.}{$2^{o(k+p)}$}{Poly.\ in $k+p$}{\invcredit{Cf.~\cite{rc:mprs} for chordal}{\invref{rc:multicut}{records}}}
\invline
\invrow{\label{row:sim-rank}}{rc:matrixcut}{Vertex Multicut}{Supply the fixed-rank demand representation. Return explicit pairs.}{$2^{o(k)}$}{Poly.\ compression}{\invcredit{This paper}{\invref{rc:matrixcut}{records}}}
\end{inventorygrid}
\invnote{Arbitrary demands}{For unrestricted Multicut, effective deterministic $2^{o(k)}N^{O(1)}$ time implies $\fastbar$. See Theorem~\ref{mc:classification} for the Turing kernel equivalence with Clique. A fixed terminal count gives a polynomial kernel for Vertex Multiway Cut~\cite{cover}.}

\inventorypanel{}{h}{Clauses, Boolean rules and finite labels}{In a support problem $k$ bounds the cost of the active variables. Fix the constraint language and alphabet. A passing Boolean rule satisfies the increase test in \S\ref{R:sec:rules}. Tests E and M are defined in \S\ref{labels:s3}.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Formulas, relations and directed cuts}
\invrow{\label{row:almost}}{t:root}{Almost 2-SAT}{Any 2-CNF. Delete clauses or variables. Hard clauses allowed for clause deletion.}{$2^{o(k)}$}{Polynomial for clauses}{\invcredit{Search here. Kernel~\cite{cover}}{\invref{t:root}{tuples}}}
\invline
\invrow{\label{row:xor}}{module:Q03}{Pairwise XOR and binary constraints}{A common budget pays for deleted variables and discarded constraints.}{$2^{o(k)}$}{---}{\invcredit{Corollary}{\invref{module:Q03}{tuples}\newline \invref{A:sec:repair}{parity}}}
\invline
\invrow{\label{row:horn}}{module:Q03}{Backdoors to renamable Horn}{One renaming of the remaining variables must work throughout.}{$2^{o(k)}$}{---}{\invcredit{Corollary}{\invref{module:Q03}{tuples}}}
\invline
\invrow{\label{row:tuple}}{t:root}{Directed Pair Cut and rooted $d$-Tuple Cut}{Directed graph with a root. For fixed $d$ require that no tuple is wholly reachable.}{$2^{o(k)}$}{Randomized}{\invcredit{Search here. Kernel~\cite{kw}}{\invref{t:root}{tuples}}}
\invline
\invgroup{Which languages admit the upper bounds?}
\invrow{\label{row:boole}}{bo:main}{Boolean Min Ones}{P if all relations are zero-valid or all are Horn. Otherwise the upper bounds hold for mergeable languages.}{\invrate}{Polynomial}{\invcredit{Time here. Kernels~\cite{labels:1}}{\invref{bo:main}{boolean}}}
\invline
\invrow{\label{row:labels}}{labels:main}{Minimum support}{All tables pass E or all pass M. Preserve the affordable optimum and its multiplicity.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\invref{labels:main}{labels}}}
\invline
\invrow{\label{row:labelled}}{labels:graph}{Labelled deletion}{Test M. A proper infinite hereditary target with finite obstructions, including cluster graphs and cographs.}{$2^{o(k)}$}{Polynomial}{\invcredit{Corollary. See~\cite{labels:10}}{\invref{labels:graph}{labels}}}
\invline
\invrow{\label{row:forbidden-pairs}}{ori:related}{Hitting Set with forbidden pairs}{The positive sets have fixed rank. Pairwise conflicts are allowed.}{$2^{o(k)}$}{Polynomial}{\invcredit{Corollary. Kernel~\cite{labels:1}}{\invref{ori:related}{ordbundle}\newline \invref{module:F03}{boolean}}}
\invline
\invgroup{Additional rules on a deletion set}
\invrow{\label{row:occurrences}}{act:rules}{Bounded rule occurrences}{Cube test for OCT and vertex cuts. For FVS any relation at one occurrence, then the interval test at a fixed higher bound.}{$2^{o(k)}$}{Poly.\ for OCT and cuts}{\invcredit{This paper}{\invref{act:rules}{actions}\newline \invref{R:lem:core}{rules}}}
\invline
\invrow{\label{row:one-order}}{ori:maskrule}{One ordered mask}{One of the $256$ masks with a language passing its test in Theorem~\ref{ori:maskrule}.}{$2^{o(k)}$}{Polynomial}{\invcredit{Classification here. Uses~\cite{labels:1,after}}{\invref{ori:maskrule}{ordbundle}}}
\end{inventorygrid}
\invnote{Boolean Min Ones}{For every remaining language, effective deterministic subexponential time implies $\fastbar$, and a polynomial kernel implies $\mathsf{NP}\subseteq\mathsf{coNP/poly}$~\cite{labels:1}. For the lower bounds over a finite alphabet see \S\ref{labels:s11}.}

\inventorypanel{}{i}{Terminal groups, colors and records}{For a terminal partition, vertices in the same part must remain connected and distinct parts must be separated. In a color problem each surviving component needs one color allowed by every active record. Write $m$ for the number of control bits.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Cut and connectivity requirements}
\invrow{\label{row:st}}{A:sec:kernel}{Two-terminal cut}{Delete vertices or edges. Allow passing local rules. Without rules use flow.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\invref{A:sec:kernel}{parity}\newline \invref{R:sec:rules}{rules}}}
\invline
\invrow{\label{row:shared-cuts}}{trace:cutclass}{Shared cuts}{Private terminal pairs. Bound shared independence, or cut rank and shared induced path length. Rank one is in P.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\invref{trace:cutclass}{guide}}}
\invline
\invrow{\label{row:terminal-bits}}{term:answers}{Terminal formulas}{Fixed bound on induced cycle length. Count $t$ terminals and $m$ control bits. Polynomial kernel on chordal and chordal bipartite inputs.}{$2^{o(k+t+m)}$}{Quasi\-poly.}{\invcredit{This paper}{\invref{term:answers}{terminal}}}
\invline
\invrow{\label{row:order-groups}}{ot:groups}{Terminal groups under an order test}{For chordal and permutation targets prescribe groups in $G$ and $\overline G$ simultaneously. Count $t$ protected terminal occurrences.}{$2^{o(k+t)}$}{Polynomial}{\invcredit{This paper}{\invref{ot:groups}{terminal}\newline \invref{ot:kernel}{terminal}}}
\invline
\invgroup{Common colors on arbitrary graphs}
\invrow{\label{row:veto-single}}{lv:ordinary}{Fixed palette}{Any graph. Require a common color per component. One price per vertex.}{$2^{o(k+m)}$}{Polynomial}{\invcredit{This paper}{\invref{lv:ordinary}{multicut}}}
\invline
\invrow{\label{row:short-sets}}{sl:main}{Short color lists}{Any graph. Each short list applies on survival of its bounded connected support.}{$2^{o(k+m)}$}{Quasi\-poly.}{\invcredit{This paper}{\invref{sl:main}{transport}}}
\invline
\invrow{\label{row:short-paths}}{sl:initial}{Lists meeting long paths}{Every induced path on $h$ vertices meets an unconditional point list, for fixed $h$.}{$2^{o(k+m)}$}{Polynomial}{\invcredit{This paper}{\invref{sl:initial}{transport}\newline \invref{sl:main}{transport}}}
\invline
\invrow{\label{row:short-hyper}}{sl:hyper}{Points and hyperedges}{Any hypergraph rank. Polynomial kernel if every site on one shore has an unconditional list.}{$2^{o(k+m)}$}{Quasi\-poly.}{\invcredit{Corollary}{\invref{sl:hyper}{transport}}}
\invline
\invgroup{Rank and compatibility tests on arbitrary graphs}
\invrow{\label{row:table-main}}{cr:main}{Compatibility matrix}{A rational matrix of fixed rank. Zeros permit colors. Use $m$ control bits.}{$2^{o(k+m)}$}{Quasi\-poly.}{\invcredit{This paper}{\invref{cr:main}{transport}}}
\invline
\invrow{\label{row:table-rank}}{cr:vectors}{Rank per component}{Rational vectors on bounded connected supports. Fix a rank cap per component.}{$2^{o(k+m)}$}{Quasi\-poly.}{\invcredit{This paper}{\invref{cr:vectors}{records}}}
\end{inventorygrid}
\invnote{Short lists}{Fix the maximum list length. A list on a bounded connected set applies only when the whole set survives. The palette itself may be arbitrarily large. With positive prices and protection the short-list kernels use $k+m$ and keep $k'\le k$.}

\inventorypanel{}{j}{Counting deletion sets}{A minimum set has the least size $\tau$. A minimal set has no feasible proper subset. A set of size $k$ need satisfy neither condition. Count each deletion set once, regardless of the number of certificates.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Sets counted}&\textbf{Time or result}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Minimum sets}
\invrow{\label{row:separators}}{minsep:main}{Vertex separators}{Two protected terminals. Minimum separator size $m$. Signed integer activities.}{Minimum}{$2^{o(m)}$}{\invcredit{This paper}{\invref{minsep:main}{count}}}
\invline
\invrow{\label{row:opt-oct}}{ca:minoct}{Odd Cycle Transversal}{Any graph. Count each minimum transversal once across all colorings.}{Minimum}{$2^{O(\tau)}$}{\invcredit{Count here. Search~\cite{reed}}{\invref{ca:minoct}{countopt}}}
\invline
\invrow{\label{row:opt-2sat}}{ca:boolmin}{Almost 2-SAT}{Clause or variable deletion. Hard clauses are allowed for clause deletion.}{Minimum}{$2^{2^{O(\tau)}}$}{\invcredit{Corollary}{\invref{ca:boolmin}{countopt}}}
\invline
\invrow{\label{row:tour}}{tour:kernel}{Subset Feedback Arc Set}{Tournament. Positive integer arc prices. Count through budget $k$. The kernel preserves the optimum and its multiplicity.}{Minimum}{$2^{O(\sqrt k)}$}{\invcredit{Weighted case here. Cf.~\cite{subfast}}{\invref{tour:kernel}{tournaments}}}
\invline
\invgroup{A prescribed size or a supplied set of landmarks}
\invrow{\label{row:oct-all}}{ca:oct}{Odd Cycle Transversal}{Any graph. For inclusion-minimal sets of size $k$ the time is $2^{O(k^4)}$.}{Size $k$}{$2^{O(k^3)}$}{\invcredit{Count here. Torso~\cite{octside:1}}{\invref{ca:oct}{countall}}}
\invline
\invrow{\label{row:count-hit}}{ca:triangle}{Comparability deletion}{Supply $d$ vertices hitting every triangle. Use the complement for cocomparability.}{Size $k$}{$2^{O(k^3+kd^2)}$}{\invcredit{Count here. Criterion~\cite{ca:orient}}{\invref{ca:triangle}{countall}}}
\invline
\invrow{\label{row:path-count}}{lc:allcounts}{Shared masks and matrices}{Supply $h$ landmark occurrences as in \panelref{c}. Signed activities are allowed.}{All, minimal or minimum}{$2^{O(k+h)}$}{\invcredit{This paper}{\invref{lc:allcounts}{countall}\newline \invref{lm:main}{landmarks}}}
\invline
\invgroup{Additional representation required}
\invrow{\label{row:project-count}}{ca:project}{Comparability or cocomparability}{Disjoint cases and exact reports for each original deletion mask are required.}{Minimum}{$2^{O(\tau)}$}{\invcredit{Conditional}{\invref{ca:project}{countopt}\newline \invref{ca:transfer}{countall}}}
\invline
\invrow{\label{row:project-all}}{ca:transfer}{Comparability or cocomparability}{Same representation hypothesis. The transfer covers ordinary counts only.}{Size $k$}{$2^{O(k^3)}$}{\invcredit{Conditional}{\invref{ca:transfer}{countall}}}
\invline
\invgroup{Consequences of faster counting}
\invrow{\label{row:count-oct}}{count:per}{Counting OCTs}{Even on connected triangle-free inputs with two known singleton optima. Includes minimal sets.}{Size $k$}{Permanent transfer}{\invcredit{This paper}{\invref{count:per}{count}}}
\invline
\invrow{\label{row:count-comp}}{count:per}{Comparability counts}{Also for cocomparability by complementation. Includes minimal sets.}{Size $k$}{Permanent transfer}{\invcredit{Corollary}{\invref{count:per}{count}}}
\end{inventorygrid}
\invnote{The permanent}{For either of the last two rows, $2^{o(k)}N^{O(1)}$ time would give $2^{o(n)}$ time for the permanent of a binary $n\times n$ matrix (Theorem~\ref{count:per}). The reduction can prescribe a size exceeding the minimum. For bounded-width targets and flips see \panelref{b}.}

\inventorypanel{}{k}{Packing, paths and spanning trees}{In packing and domination, $k$ counts selected objects. For Long Path and Long Cycle the graph is undirected. Path endpoints may be free or specified. A cycle may be required to contain a particular vertex or edge.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time or result}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Bounded sets}
\invrow{\label{row:packing}}{trace:pack}{Set or graph packing}{Fixed rank or fixed graph $H$. Use one set per copy. The time bound was known.}{$2^{o(k)}$}{---}{\invcredit{Known~\cite{packing}}{\invref{trace:pack}{support}}}
\invline
\invrow{\label{row:choose}}{trace:main}{Domination by sets}{Bound both set size and demand size. A set serves a demand by meeting it.}{$2^{o(k)}$}{Polynomial}{\invcredit{This paper}{\invref{trace:main}{support}}}
\invline
\invrow{\label{row:domination}}{trace:dom}{Edge and Hyperedge Dominating Set}{Fixed rank. A stronger rate is known for ordinary edges.}{$2^{o(k)}$}{Compression}{\invcredit{General case here. Edge~\cite{packing}}{\invref{trace:dom}{support}}}
\invline
\invrow{\label{row:path-dom}}{trace:dom}{$t$-Path Edge Dominating Set}{For fixed $t$ choose paths on at most $t$ vertices meeting every edge.}{$2^{o(k)}$}{Compression}{\invcredit{Corollary. See~\cite{aute}}{\invref{trace:dom}{support}}}
\invline
\invgroup{Long Path and Long Cycle}
\invrow{\label{row:path-f}}{path:forest}{Feedback vertex number $f$}{Any requested length. Includes the variants with specified endpoints, vertex or edge.}{---}{Poly.\ in $f$}{\invcredit{This paper}{\invref{path:forest}{paths}}}
\invline
\invrow{\label{row:path-k}}{path:tk}{Requested length $k$}{Queries to the same problem. A polynomial compression would imply $\compbar$.}{$2^{o(k)}$ (R)}{Poly.\ Turing}{\invcredit{Variants here. See~\cite{pathsafter,fg,freepath}}{\invref{path:tk}{paths}}}
\invline
\invrow{\label{row:path-distance}}{path:closure}{Length and distance to a class}{Add deletion distance to a fixed class to the length. No modulator need be supplied.}{---}{Dichotomy}{\invcredit{This paper}{\invref{path:closure}{paths}}}
\invline
\invgroup{Edges retained on arbitrary graphs}
\invrow{\label{row:spanning-tree}}{sp:tree}{Degree-list spanning tree}{Any graph on $n$ vertices. Integer costs of polynomial magnitude. May require a lower bound on internal vertices.}{$2^{o(n)}$}{---}{\invcredit{This paper}{\invref{sp:tree}{spanning}}}
\invline
\invrow{\label{row:internal}}{sp:internal}{Maximum Internal Spanning Tree}{Ask for at least $k$ internal vertices in a spanning tree of an arbitrary graph.}{$2^{o(k)}$}{$2k$ vertices}{\invcredit{Corollary via~\cite{mist}}{\invref{sp:internal}{spanning}}}
\invline
\invrow{\label{row:forest}}{sp:bounded}{Linear forest or degree-$b$ forest}{Any graph. Keep $k$ edges with maximum degree at most fixed $b$. For linear forests take $b=2$.}{$2^{o(k)}$}{Linear vertex count}{\invcredit{General case here. See~\cite{containers}}{\invref{sp:bounded}{spanning}}}
\end{inventorygrid}
\invnote{Length and deletion distance}{For a topological-minor-closed class use treewidth, and for a vertex-minor-closed class use rank-width. Bounded width gives a polynomial kernel. Unbounded width rules out polynomial compression unless $\compbar$ (Theorem~\ref{path:closure}).}

\inventorypanel{}{l}{Gains over a baseline and graph order}{Write $n$ for the graph order and $m$ for the number of edges or arcs unless otherwise specified. In a gain problem the parameter $k$ measures improvement over the stated baseline.}{5}{\textbf{Problem}&\textbf{Input and parameter}&\textbf{Time or result}&\textbf{Kernel}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Vertex Cover and matching}
\invrow{\label{row:vc}}{tuple:LP}{Vertex Cover above LP}{Any graph. Use the excess $h$ above the lower bound defined below.}{$2^{o(h)}$}{Randomized poly.}{\invcredit{Search here. Kernel~\cite{kratschLP}}{\invref{tuple:LP}{tuples}}}
\invline
\invrow{\label{row:vc-k}}{tuple:LP}{Vertex Cover}{Supply a K\"onig deletion set of size $p$. An OCT or an FVS also suffices.}{$2^{o(p)}$}{---}{\invcredit{Corollary. See~\cite{lp}}{\invref{tuple:LP}{tuples}}}
\invline
\invrow{\label{row:konig}}{tuple:LP}{K\"onig vertex and edge deletion}{For vertex deletion require a perfect matching. For edge deletion preserve a given maximum matching.}{$2^{o(k)}$}{---}{\invcredit{Corollary. See~\cite{lp}}{\invref{tuple:LP}{tuples}}}
\invline
\invgroup{Scores above a guarantee}
\invrow{\label{row:maxcut}}{gain:main}{Max-Cut, signed cuts and fixed $q$-way cuts}{Gain $k$ above expectation. Ordinary Max-Cut uses $m/2$.}{$2^{o(k)}$}{---}{\invcredit{This paper}{\invref{gain:main}{gain}}}
\invline
\invrow{\label{row:binary}}{gain:size}{Max-2-SAT and binary scores}{Fixed alphabet and signed integer tables. All assignments allowed. Use gain above expectation.}{$2^{o(k)}$}{---}{\invcredit{Corollary}{\invref{gain:size}{gain}}}
\invline
\invrow{\label{row:edwards}}{gain:graphs}{Max-Cut above Edwards--Erd\H{o}s}{Connected simple graph. Test $m/2+(n-1+k)/4$.}{$2^{o(k)}$}{Linear}{\invcredit{Search here. Kernel~\cite{emabove}}{\invref{gain:graphs}{gain}}}
\invline
\invrow{\label{row:mas}}{gain:order}{Maximum Acyclic Subgraph}{Above $m/2$, or above $m/2+(n-1)/4$ on weakly connected oriented inputs.}{$2^{o(k)}$}{---}{\invcredit{This paper}{\invref{gain:order}{gain}}}
\invline
\invgroup{Algorithms by graph order}
\invrow{\label{row:dfvs-order}}{gain:dfvs}{Directed FVS}{Any digraph. Here $n$ counts vertices. For the deletion budget see \panelref{R}.}{$2^{o(n)}$}{---}{\invcredit{This paper}{\invref{gain:dfvs}{gain}}}
\invline
\invrow{\label{row:connected-colors}}{active:thm}{Connected color classes}{One graph needs a proper coloring. In the other graph require connected classes or trees. Fixed palette.}{$2^{o(n)}$}{---}{\invcredit{Corollary}{\invref{active:thm}{active}}}
\invline
\invgroup{An election parameter}
\invrow{\label{row:lists}}{s:cor:lists}{Incompatible winners and Plurality}{Delete $k$ candidates. Here $m$ counts lists or voters. Bound the blocker width. Both voting conventions.}{$2^{o(k+m)}$}{---}{\invcredit{Corollary}{\invref{s:cor:lists}{support}}}
\end{inventorygrid}
\invnote{Vertex Cover}{For budget $b$, LP optimum $\lambda$ and maximum matching size $\nu$, the excess over the Lov\'asz--Plummer bound is $h=b-(2\lambda-\nu)$. Since $\nu\le\lambda$, we have $h\le b-\lambda$. A negative $h$ rejects.}

\inventorypanel{\invpart{tbl:reductions}{Reductions and lower bounds}{invlimits}}{R}{Reductions and lower bounds}{In the first group the source is $t$-Clique on $n$ vertices, $L=\lceil\log(n+2)\rceil$ and $K$ is the budget of the constructed instance. In the restoration row take any fixed $0<\epsilon<1$.}{4}{\textbf{Problem}&\textbf{Input or restriction}&\textbf{Consequence}&\textbf{Credit}}
\begin{inventorygrid}
\invgroup{Reductions from Clique with logarithmic dependence on graph order}
\invtool{\label{row:matching}}{hard:matching}{Matching Cut and fixed $d$-Cut}{Connected bipartite graph. Degree four suffices for Matching Cut.}{Budget $K=O_d(t^2 L)$. The time and compression implications below apply.}{\invcredit{Reduction here. See~\cite{fg,prior:balance}}{\invref{hard:matching}{barriers}}}
\invline
\invtool{\label{row:stable}}{hard:stable}{Stable Cutset}{Line graph of the Matching Cut construction. No prescribed terminals.}{Budget $K=O(t^2L)$ by taking line graphs of the Matching Cut construction.}{\invcredit{Corollary}{\invref{hard:stable}{barriers}}}
\invline
\invtool{\label{row:bisection}}{hard:bisection}{Minimum Bisection}{Connected unweighted bipartite inputs.}{Budget $K=O(t^2L)$, even with a supplied cut of price $K+1$.}{\invcredit{Reduction here. See~\cite{prior:bisection,prior:balance}}{\invref{hard:bisection}{barriers}}}
\invline
\invtool{\label{row:dfvs}}{hard:directed}{Directed FVS and Directed Subset FVS}{Arbitrary digraphs. Earlier reductions~\cite{prior:kkdf,dfvs} use the deletion budget.}{Budget $K=O(t^4L)$. For ordinary Directed FVS by graph order see \panelref{l}.}{\invcredit{Via~\cite{logclique,dfvs,after}.}{\invref{hard:directed}{barriers}}}
\invline
\invgroup{Other parameters and restrictions}
\invtool{\label{row:independent-supply}}{ind:supplied}{Independent OCT}{Measure a supplied ordinary OCT of size $p$ separately from the independent budget.}{$\mathsf{W[1]}$-hard in $p$. The reduction from $t$-Clique gives $p\le 4t$.}{\invcredit{This paper}{\invref{ind:supplied}{parity}}}
\invline
\invtool{\label{row:equality}}{pair:main}{Paired OCT or paired $s$--$t$ cut}{Planar and subcubic outside terminals. The cut graph is bipartite.}{$\mathsf{W[1]}$-hard in $k$. One implication per pair suffices.}{\invcredit{Restrictions here. Cf.~\cite{simult}}{\invref{pair:main}{paired}}}
\invline
\invtool{\label{row:shared-hard}}{trace:pathhard}{Shared deletions and terminal cuts}{Unbounded lengths of shared induced paths in the required polarity.}{$\mathsf{W[2]}$-hard at cut rank one for chordal and permutation tests, rank two for cuts.}{\invcredit{This paper}{\invref{trace:pathhard}{guide}}}
\invline
\invgroup{Patterns and restoration}
\invtool{\label{row:four}}{ord:four}{Four-vertex patterns}{Fixed family of ordered patterns.}{Recognition at $k=0$ is NP-hard by three-colorability.}{\invcredit{Corollary}{\invref{ord:four}{dictionary}}}
\invline
\invtool{\label{row:restore}}{restore:gap}{Restoration}{Restore vertices to a protected core. Even individual restoration of every candidate may be feasible.}{For $191$ masks, no FPT test for optimum at least $K$ versus below $\lceil K^\epsilon\rceil$ if $\mathsf{FPT}\ne\mathsf{W[1]}$. The other $65$ are direct.}{\invcredit{This paper}{\invref{restore:gap}{restoration}}}
\invline
\invgroup{Consequences for Max-Cut}
\invtool{\label{row:layout}}{gain:hard}{Directed Feedback Arc Set or Cutwidth}{Exact value on $n$ vertices. Oriented graphs for the arc problem, simple graphs for Cutwidth.}{A $2^{o(n)}$ algorithm gives an exact subexponential algorithm for Max-Cut.}{\invcredit{This paper}{\invref{gain:hard}{gain}}}
\invline
\invtool{\label{row:arrange}}{la:gap}{Minimum Linear Arrangement}{Exact value on simple graphs of order $n$.}{$2^{o(n^{2/3})}$ transfers to exact Max-Cut. At $2^{o(n)}$ the transfer gives additive approximation.}{\invcredit{This paper}{\invref{la:gap}{arrangements}\newline \invref{la:exact}{arrangements}}}
\end{inventorygrid}
\invnote{Logarithmic budgets}{By Lemma~\ref{hard:lemma}, the first group gives both lower bounds in $K$. The last group uses graph order. For the different implications of counting prescribed and minimum sizes see \panelref{j}.}
\endgroup

%% file: main.bbl
\begin{thebibliography}{999}
\small\raggedright
\setlength{\itemsep}{2.8pt plus .55pt minus .25pt}
\bibitem{prior:block2} Akanksha Agrawal, Sudeshna Kolay, Daniel Lokshtanov
and Saket Saurabh. \emph{A faster FPT Algorithm and
a smaller Kernel for Block Graph Vertex Deletion}.
\arx{1510.08154}.
\bibitem{simult} A. Agrawal, R. Krithika, D. Lokshtanov,
A. E. Mouawad and M. S. Ramanujan. \emph{On the Parameterized
Complexity of Simultaneous Deletion Problems}. FSTTCS 2017, article 9.
\href{https://doi.org/10.4230/LIPIcs.FSTTCS.2017.9}{doi:10.4230/LIPIcs.FSTTCS.2017.9}.
\bibitem{prior:cvd} Akanksha Agrawal, Daniel Lokshtanov, Pranabendu Misra,
Saket Saurabh and Meirav Zehavi.
\emph{Feedback Vertex Set Inspired Kernel for Chordal Vertex
Deletion}. \arx{1707.04917}.
\bibitem{approx} A. Agrawal, D. Lokshtanov, P. Misra, S. Saurabh,
and M. Zehavi. \emph{Polylogarithmic Approximation Algorithms for
Weighted-\(\mathcal F\)-Deletion Problems}.
\href{https://arxiv.org/abs/1707.04908}{arXiv:1707.04908}.
\bibitem{ex:AgrawalSimFVS} Akanksha Agrawal, Daniel Lokshtanov, Amer E. Mouawad, and Saket Saurabh.
\newblock Simultaneous Feedback Vertex Set: A Parameterized Perspective.
\newblock In \emph{STACS 2016}, LIPIcs 47, 7:1--7:15, 2016.
\newblock \href{https://doi.org/10.4230/LIPIcs.STACS.2016.7}{doi:10.4230/LIPIcs.STACS.2016.7}.
\newblock Extended version: \href{https://arxiv.org/abs/1510.01557}{arXiv:1510.01557}, Theorem~6.
\bibitem{cbkernel:ivd} A. Agrawal, P. Misra, S. Saurabh and M. Zehavi.
\emph{Interval Vertex Deletion Admits a Polynomial Kernel}.
SODA 2019, pp.\ 1711--1730. \href{https://doi.org/10.1137/1.9781611975482.103}{doi:10.1137/1.9781611975482.103}.
\bibitem{exclminor} N. Alon, M. Krivelevich and B. Sudakov.
\emph{Complete minors and average degree---a short proof}.
\arx{2202.08530}.
\bibitem{prior:bisection} Aditya Anand, Evangelos Kipouridis and Karol W\k{e}grzycki.
\emph{Counting over Unbreakable Decompositions: A Single-Exponential
Parameterized Algorithm for Minimum Bisection}. \arx{2611.08202}.
\bibitem{cuts:subsets} A. Anand, E. Lee, J. Li and T. Saranurak.
\emph{All-subsets important separators with applications to sample
sets, balanced separators and vertex sparsifiers in directed graphs}.
ICALP 2025, article 12.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2025.12}{Article}.
\bibitem{mc:arnon} D. Arnon.
\href{https://arxiv.org/pdf/2304.02701v1}{Fixing the Kawarabayashi--Thomas--Wollan Flat Wall}.
2023, Appendix A.
\bibitem{dk:acm} V. Arvind, A. Chatterjee and P. Mukhopadhyay.
\emph{Trading Determinism for Noncommutativity in Edmonds'
Problem}. Theorem 50. \arx{2404.07986}.
\bibitem{aute} Shubhada Aute, Fahad Panolan, Souvik Saha, Saket Saurabh and Anannya
Upasana. \emph{Parameterized complexity of generalizations of
Edge Dominating Set}.
\href{https://doi.org/10.1007/978-3-031-82670-2\_6}{Article}.
\bibitem{fvsside:7} V. Bafna, P. Berman and T. Fujito.
\emph{A 2-approximation algorithm for the undirected Feedback Vertex Set problem}.
\href{https://doi.org/10.1137/S0895480196305124}{Article}.
\bibitem{subfast} T. Bai, S. Jana, L. Kanesh, M. Kundu,
D. Lokshtanov, S. Saurabh and M. Xiao.
\emph{A quadratic vertex kernel and subexponential algorithms for
Subset-FAST}. ISAAC 2026, article 9.
\href{https://doi.org/10.4230/LIPIcs.ISAAC.2026.9}{Article}.
\bibitem{prior:bx} Tian Bai and Mingyu Xiao.
\emph{Deterministic Polynomial Kernels for Subset Feedback Vertex Set
and Vertex Multiway Cut with Deletable Terminal Vertices}.
\arx{2612.36034v1}, 2026.
\bibitem{block:minor} Sayan Bandyapadhyay, William Lochet, Daniel Lokshtanov,
D\'aniel Marx, Pranabendu Misra, Daniel Neuen, Saket Saurabh,
Prafullkumar Tale and Jie Xue.
\emph{Robust Contraction Decomposition for Minor-Free Graphs
and its Applications}. ICALP 2025, article 17. \arx{2412.04145}.
\bibitem{mc:bst} J. Baste, I. Sau and D. M. Thilikos.
\href{https://arxiv.org/pdf/1907.04442v2}{Hitting minors on bounded
treewidth graphs. IV. An optimal algorithm}. arXiv:1907.04442v2,
2021. Augmented flaps and homogeneity.
\bibitem{bazzi} L. M. Bazzi. \emph{Polylogarithmic Independence Can
Fool DNF Formulas}. SIAM Journal on Computing.
\href{https://doi.org/10.1137/070691954}{doi:10.1137/070691954}.
See also A. Razborov, \href{https://people.cs.uchicago.edu/~razborov/files/bazzi.pdf}{A simple proof of Bazzi's theorem}, Theorem~1.
\bibitem{bghjn} Csongor Beke, Marcel K. Goh, Hamed Hatami, Sean Jaffe and Daniel Naylor.
\emph{A characterization of idempotent Schur multipliers}.
\arx{2607.14316}.
\bibitem{cliquepath} B. Bergougnoux, M. M. Kant\'e and O. Kwon.
\emph{An optimal XP algorithm for Hamiltonian cycle on graphs of
bounded clique-width}. \arx{1702.06095}.
\bibitem{hw:bod} H. L. Bodlaender.
\href{https://doi.org/10.1137/S0097539793251219}{A linear-time algorithm for finding tree-decompositions of small treewidth}.
SIAM Journal on Computing, 1996.
\bibitem{path:rankdp} H. L. Bodlaender, M. Cygan, S. Kratsch and J. Nederlof.
\emph{Solving weighted and counting variants of connectivity
problems parameterized by treewidth deterministically in single
exponential time}. \arx{1211.1505}.
\bibitem{twapprox} H. L. Bodlaender, P. G. Drange, M. S. Dregi,
F. V. Fomin, D. Lokshtanov and M. Pilipczuk.
\emph{A $O(c^k n)$ 5-approximation algorithm for treewidth}.
\arx{1304.6321}.
\bibitem{bjk} H. L. Bodlaender, B. M. P. Jansen and S. Kratsch.
\emph{Kernelization Lower Bounds By Cross-Composition}. \arx{1206.5941}.
\bibitem{ex:BodlaenderKloksKratsch} Hans L. Bodlaender, Ton Kloks, and Dieter Kratsch.
\newblock Treewidth and pathwidth of permutation graphs.
\newblock \emph{SIAM Journal on Discrete Mathematics}, 8(4):606--616, 1995. \href{https://doi.org/10.1137/S089548019223992X}{Article}.
\bibitem{BPVD} \L ukasz Bo\.zyk, Jan Derbisz, Tomasz Krawczyk, Jana Novotn\'a
and Karolina Okrasa. Vertex deletion into bipartite permutation graphs.
\emph{Algorithmica} 84, 2271--2291, 2022.
\href{https://doi.org/10.1007/s00453-021-00923-7}{doi:10.1007/s00453-021-00923-7}.
\bibitem{structured} A. Brandst\"adt and F. F. Dragan.
\emph{Tree-structured graphs}. Handbook of Graph Theory, second edition,
Chapter 29.
\href{https://www.cs.kent.edu/~dragan/Book\%20Chapter\%20with\%20Andreas\%20C5955_C029final.pdf}{Authors' version}.
\bibitem{prior:braverman} Mark Braverman.
\href{https://www.cs.toronto.edu/~mbraverm/Papers/FoolAC0v7.pdf}{\emph{Poly-logarithmic independence fools $AC^0$ circuits}}.
Main Theorem.
\bibitem{labels:10} Bulatov and Marx, \href{https://arxiv.org/abs/1206.4854}{\emph{Constraint satisfaction parameterized by solution size}}.
\bibitem{fvsside:9} C. Calabro, R. Impagliazzo and R. Paturi.
\emph{On the exact complexity of evaluating quantified $k$-CNF}.
IPEC 2010, pp.\ 50--59, Lemma~1.
\href{https://cseweb.ucsd.edu/~paturi/myPapers/pubs/CalabroImpagliazzoPaturi_2010_ipec.pdf\#page=3}{Authors' version}.
\bibitem{si:cao} Yixin Cao. \emph{Linear recognition of almost interval graphs}.
\arx{1403.1515v2}, Theorem~7.4.
\bibitem{fvsside:cubic} Y. Cao, J. Chen and Y. Liu.
\emph{On Feedback Vertex Set: New Measure and New Structures}.
\arx{1004.1672}, Corollary~3.5.
\bibitem{ex:CaoMarxChordal} Yixin Cao and D\'aniel Marx.
\newblock Chordal Editing is Fixed-Parameter Tractable.
\newblock \emph{Algorithmica}, 75(1):118--137, 2016.
\newblock \href{https://arxiv.org/abs/1405.7859}{arXiv:1405.7859}.
\bibitem{prior:interval} Yixin Cao and D\'aniel Marx. \emph{Interval Deletion is
Fixed-Parameter Tractable}. Preprint version. \arx{1211.5933}.
\bibitem{CM} Yixin Cao and D\'aniel Marx. Interval Deletion is fixed-parameter tractable.
\emph{ACM Transactions on Algorithms} 11(3), Article 21, 2015.
\href{https://doi.org/10.1145/2629595}{doi:10.1145/2629595}.
\bibitem{gapeth} P. Chalermsook, M. Cygan, G. Kortsarz,
B. Laekhanukit, P. Manurangsi, D. Nanongkai and L. Trevisan.
\emph{From Gap-ETH to FPT-inapproximability: Clique, Dominating Set,
and more}. \arx{1708.04218}.
\bibitem{host:recognition} Steven Chaplick, Martin T\"opfer, Jan Voborn\'ik and Peter Zeman.
\emph{On $H$-Topological Intersection Graphs}. \arx{1608.02389v5}.
\bibitem{ca:orient} Pierre Charbit, Michel Habib and Amalia Sorondo.
\emph{Extending Ghouila-Houri's Characterization of Comparability
Graphs to Temporal Graphs}.
SAND 2026, article 7.
\href{https://doi.org/10.4230/LIPIcs.SAND.2026.7}{Article}.
\bibitem{chekgrid} C. Chekuri and J. Chuzhoy.
\emph{Polynomial bounds for the grid-minor theorem}.
\arx{1305.6577}.
\bibitem{subspaceclique} Y. Chen, B. Laekhanukit and Y. Zheng.
\emph{Subspace recovery and polynomial inapproximability of
parameterized $k$-Clique}. \arx{2612.22155v1}.
\bibitem{ex:ChepoiDraganHHD} Victor Chepoi and Feodor Dragan.
\newblock Finding a central vertex in an HHD-free graph.
\newblock \emph{Discrete Applied Mathematics}, 131:93--111, 2003.
\newblock \href{https://doi.org/10.1016/S0166-218X(02)00419-5}{doi:10.1016/S0166-218X(02)00419-5}.
\bibitem{perfect} M. Chudnovsky, N. Robertson, P. Seymour and R. Thomas.
\emph{The strong perfect graph theorem}.
Annals of Mathematics 164 (2006), 51--229.
\href{https://doi.org/10.4007/annals.2006.164.51}{Article}.
\bibitem{hw:claude} Claude (Anthropic).
\href{https://hexagonmath.org/pdf/2610.00577}{A $2^{o(n)}$ time algorithm for 3-SAT}.
Preprint, 2026. Sections 4--5, especially Lemma 2 and the grid construction.
\bibitem{courc} B. Courcelle.
\emph{The monadic second-order logic of graphs XV:
On a conjecture by D. Seese}. Journal of Applied Logic 4 (2006),
79--114. \href{https://doi.org/10.1016/j.jal.2005.08.004}{Article}.
\bibitem{pvdkernel:CP} C. Crespelle and C. Paul. Fully dynamic algorithm for recognition and modular decomposition of permutation graphs. \href{https://webusers.i3s.unice.fr/~ccrespelle/publications/C02_DynPermu.pdf}{Author manuscript}, Section 2.
\bibitem{cuts:lean} M. Cygan, P. Komosa, D. Lokshtanov,
M. Pilipczuk, M. Pilipczuk, S. Saurabh and M. Wahlstr\"om.
\emph{Randomized contractions meet lean decompositions}. \arx{1810.06864}.
\bibitem{matchbasis} M. Cygan, S. Kratsch and J. Nederlof.
\emph{Fast Hamiltonicity checking via bases of perfect matchings}.
\arx{1211.1506}.
\bibitem{mc:5} M. Cygan, S. Kratsch, M. Pilipczuk, M. Pilipczuk and M. Wahlstr\"om. \emph{Clique cover and graph separation: New incompressibility results.} Lemma 5.2 and Theorem 5.3, the cycle composition. \href{https://arxiv.org/pdf/1111.0570\#page=13}{Source}.
\bibitem{mc:10} M. Cygan, M. Pilipczuk, M. Pilipczuk and J. O. Wojtaszczyk. \emph{On Multiway Cut parameterized above lower bounds.} Lemmas 2.2--2.3 on half-integrality and persistence. \href{https://arxiv.org/pdf/1107.1585\#page=3}{Source}.
\bibitem{damaschke} P. Damaschke.
\emph{The Hamiltonian circuit problem for circle graphs is NP-complete}.
Information Processing Letters, 1989.
\href{https://doi.org/10.1016/0020-0190(89)90059-8}{Article}.
\bibitem{diag:DRW} V. G. Deineko, R. Rudolf and G. J. Woeginger.
\href{https://doi.org/10.1007/BF02276883}{\emph{A general
approach to avoiding two by two submatrices}}.
Computing 52(4), 371--388, 1994.
\bibitem{linGrid} E. D. Demaine and M. Hajiaghayi.
\emph{Linearity of grid minors in treewidth with applications
through bidimensionality}. Combinatorica 28 (2008), 19--36.
\href{https://doi.org/10.1007/s00493-008-2140-4}{Article}.
\bibitem{mc:dhk} E. D. Demaine, M. Hajiaghayi and K. Kawarabayashi.
\href{https://erikdemaine.org/papers/Decomposition_FOCS2005/paper.pdf}
{Algorithmic Graph Minor Theory. Decomposition, Approximation,
and Coloring}. FOCS 2005, Theorems 3.9--3.11.
\bibitem{prior:bpvd} Jan Derbisz. \emph{A polynomial kernel for vertex deletion into
bipartite permutation graphs}. \arx{2111.14005}.
\bibitem{mc:graph} R. Diestel.
\href{https://doi.org/10.1007/978-3-662-53622-3}{Graph Theory}.
Fifth edition, Springer, 2017. Chapter~4.
\bibitem{dom:intervals} Michael Dom.
\emph{Recognition, Generation, and Application of Binary Matrices
with the Consecutive-Ones Property}. Ph.D. dissertation,
Friedrich Schiller University Jena, 2008.
\href{https://fpt.akt.tu-berlin.de/publications/theses/dom08.pdf\#page=170}{Revised
edition, 2010}, Theorem~6.2.
\bibitem{mk:edmonds} J. Edmonds.
\href{https://nvlpubs.nist.gov/nistpubs/jres/69B/jresv69Bn1-2p125_A1b.pdf}{Maximum matching
and a polyhedron with 0,1-vertices}. Journal of Research of the
National Bureau of Standards B 69B (1965), 125--130.
\bibitem{ex:EibenEtAl} Eduard Eiben, Robert Ganian, and O-joung Kwon.
\newblock A Single-Exponential Fixed-Parameter Algorithm for Distance-Hereditary Vertex Deletion.
\newblock In \emph{MFCS 2016}, LIPIcs 58, 34:1--34:14, 2016.
\newblock \href{https://doi.org/10.4230/LIPIcs.MFCS.2016.34}{doi:10.4230/LIPIcs.MFCS.2016.34}.
\bibitem{mc:9} E. Eiben, R. Sharma and M. Wahlstr\"om. \emph{Quasi-polynomial-sized vertex multicut-mimicking networks and kernelization for Vertex Multiway Cut.} Theorem 1.3 and the degree reduction in Section 4. \href{https://arxiv.org/abs/2611.07880}{Source}.
\bibitem{pathsafter} Ajaykrishnan E S, Daniel Lokshtanov, Saket Saurabh and Jie Xue.
\emph{After ETH: Subexponential parameterized algorithms for undirected
paths and cycles}. \arx{2612.13406v1}.
\bibitem{prior:cbvd} Ajaykrishnan E S and Anikait Mundhra.
\emph{Chordal Bipartite Vertex Deletion is Fixed Parameter Tractable}.
\arx{2612.36408v1}, 2026.
\bibitem{costs:ft} M. Etscheid, S. Kratsch, M. Mnich and H. R\"oglin.
\emph{Polynomial kernels for weighted problems}. \arx{1507.03439}.
\bibitem{emabove} Michael Etscheid and Matthias Mnich.
\emph{Linear kernels and linear-time algorithms for finding large cuts}.
ISAAC 2016, article 31.
\href{https://doi.org/10.4230/LIPIcs.ISAAC.2016.31}{doi:10.4230/LIPIcs.ISAAC.2016.31}.
\bibitem{ex:Farber} Martin Farber.
\newblock Characterizations of strongly chordal graphs.
\newblock \emph{Discrete Mathematics}, 43(2--3):173--189, 1983.
\newblock \href{https://doi.org/10.1016/0012-365X(83)90154-1}{doi:10.1016/0012-365X(83)90154-1}.
\bibitem{diag:convex} Martin Farber and Robert E. Jamison.
\href{https://www.sciencedirect.com/science/article/pii/0012365X87900999}{\emph{On
local convexity in graphs}}. Discrete Mathematics 66(3),
231--247, 1987.
\bibitem{triples} L. Feuilloley and M. Habib.
\emph{Graph classes and forbidden patterns on three vertices}.
\arx{1812.05913}.
\bibitem{mc:7} T. Fluschnik, K. Heeger and D. Hermelin. \emph{Polynomial Turing Kernels for Clique with an Optimal Number of Queries.} Definitions 3--4 and Theorem 5 on total communication. \href{https://arxiv.org/pdf/2110.03279\#page=5}{Source}.
\bibitem{split} S. F\"oldes and P. L. Hammer. \emph{Split graphs}.
Proceedings of the Eighth Southeastern Conference on Combinatorics,
Graph Theory and Computing, 311--315, 1977.
\bibitem{fg} F. V. Fomin and P. A. Golovach.
\emph{Kernelization lower bounds under $\mathsf{NP}\ne\mathsf{coNP}$}.
\arx{2612.25558v1}.
\bibitem{hw:flms} F. V. Fomin, D. Lokshtanov, N. Misra and S. Saurabh.
\href{https://arxiv.org/abs/1204.4230}{Planar $\mathcal F$-Deletion: Approximation, Kernelization and Optimal FPT Algorithms}.
arXiv:1204.4230.
\bibitem{mc:glp} A. Gabizon, D. Lokshtanov and M. Pilipczuk.
\href{https://sites.cs.ucsb.edu/~daniello/papers/multisetrep.pdf}
{Fast Algorithms for Parameterized Problems with Relaxed
Disjointness Constraints}. Theorem 13 in the linked manuscript.
\bibitem{planarcubic} M. R. Garey, D. S. Johnson and R. E. Tarjan.
\emph{The planar Hamiltonian circuit problem is NP-complete}.
SIAM Journal on Computing, 1976.
\href{https://doi.org/10.1137/0205049}{Article}.
\bibitem{excess:gp} Shivam Garg and Geevarghese Philip.
\emph{Raising the Bar for Vertex Cover: Fixed-Parameter Tractability
Above a Higher Guarantee}. \arx{1509.03990}.
\bibitem{vertexgrid} J. Geelen, O. Kwon, R. McCarty and P. Wollan.
\emph{The grid theorem for vertex-minors}. \arx{1909.08113}.
\bibitem{gilmore} P. C. Gilmore and A. J. Hoffman.
\emph{A characterization of comparability graphs and of interval
graphs}. Canadian Journal of Mathematics 16, 539--548, 1964.
\href{https://doi.org/10.4153/CJM-1964-055-5}{doi:10.4153/CJM-1964-055-5}.
\bibitem{mc:gst} P. A. Golovach, G. Stamoulis and D. M. Thilikos.
\href{https://arxiv.org/pdf/2207.04798}{Combing a linkage in an annulus}.
Theorem 5, Corollary 1 and Section 4.
\bibitem{mc:price} M. Gorsky, M. T. Seweryn and S. Wiederrecht.
\href{https://arxiv.org/abs/2602.01882}
{The price of homogeneity is polynomial}. 2026, Corollary 1.3.
\bibitem{mk:gsw} M. Gorsky, M. T. Seweryn and S. Wiederrecht.
\href{https://arxiv.org/pdf/2504.02532v1}{Polynomial bounds for the
Graph Minor Structure Theorem}. Preprint, 2025. Proposition~2.5,
Sections~3.3 and~3.7, Lemma~9.6 and Theorem~15.4.
\bibitem{mk:rats} M. Gorsky, G. Stamoulis, D. M. Thilikos
and S. Wiederrecht.
\href{https://arxiv.org/pdf/2506.22857}{Catching Rats in
$H$-minor-free graphs}. Theorem~6.5 in the linked version, p.~38.
\bibitem{mc:gkmw} M. Grohe, K. Kawarabayashi, D. Marx and P. Wollan.
\href{https://arxiv.org/abs/1011.1827}
{Finding topological subgraphs is fixed-parameter tractable}.
STOC 2011. Rooted folios.
\bibitem{ex:GuoCompactFVS} Jiong Guo, Jens Gramm, Falk H\"uffner, Rolf Niedermeier, and Sebastian Wernicke.
\newblock Compression-based fixed-parameter algorithms for feedback vertex set and edge bipartization.
\newblock \emph{Journal of Computer and System Sciences}, 72(8):1386--1396, 2006.
\newblock \href{https://doi.org/10.1016/j.jcss.2006.02.001}{doi:10.1016/j.jcss.2006.02.001}.
\bibitem{hw:gupta} A. Gupta, E. Lee, J. Li, P. Manurangsi and M. W{\l}odarczyk.
\href{https://arxiv.org/pdf/1804.01366}{Losing Treewidth by Separating Subsets}.
arXiv:1804.01366, Corollary 2.
\bibitem{gammoid} R. Gurjar, D. Lokshtanov, P. Misra, F. Panolan,
S. Saurabh and M. Zehavi. \emph{Quasipolynomial-Time Deterministic
Kernelization and (Gammoid) Representation}. MFCS 2025, article 54.
\href{https://doi.org/10.4230/LIPIcs.MFCS.2025.54}{doi:10.4230/LIPIcs.MFCS.2025.54}.
\bibitem{mc:gmst} M. Hajiaghayi and M. JafariRaviz.
\href{https://arxiv.org/abs/2612.02453}
{Graph Minor Decomposition in Almost-Linear Time}.
Preprint, 2026. Algorithms 1--2 and Lemmas 5.1 and 6.1.
\bibitem{DAGcuts} Zhiyang He, Jason Li and Magnus Wahlstr\"om.
\emph{Near-linear-time, optimal vertex cut sparsifiers in directed
acyclic graphs}. ESA 2021, article 52.
\href{https://doi.org/10.4230/LIPIcs.ESA.2021.52}{doi:10.4230/LIPIcs.ESA.2021.52}.
\bibitem{ex:HeggernesEtAl} Pinar Heggernes, Pim van 't Hof, Bart M.\ P. Jansen, Stefan Kratsch, and Yngve Villanger.
\newblock Parameterized complexity of vertex deletion into perfect graph classes.
\newblock \emph{Theoretical Computer Science}, 511:172--180, 2013.
\newblock \href{https://doi.org/10.1016/j.tcs.2012.03.013}{doi:10.1016/j.tcs.2012.03.013}.
\bibitem{diag:hell} Pavol Hell, C\'esar Hern\'andez-Cruz,
Jing Huang and Jephian C.-H. Lin.
\emph{Strongly chordal digraphs and $\Gamma$-free matrices}.
\arx{1909.03597v2},
\href{https://arxiv.org/pdf/1909.03597v2\#page=5}{Theorem~1}
and \href{https://arxiv.org/pdf/1909.03597v2\#page=8}{Theorem~3
and Figures~1--3}.
\bibitem{HH} Pavol Hell and Jing Huang. Interval bigraphs and circular arc graphs.
\emph{Journal of Graph Theory} 46, 313--327, 2004.
\href{https://doi.org/10.1002/jgt.20006}{doi:10.1002/jgt.20006}.
\bibitem{mc:1} D. Hermelin, S. Kratsch, K. So\l{}tys, M. Wahlstr\"om and X. Wu. \emph{Hierarchies of Inefficient Kernelizability.} Theorem 3, Clique with logarithmic dependence on the graph order. \href{https://arxiv.org/pdf/1110.0976\#page=8}{Source}.
\bibitem{ex:HoangSritharanHH} Ch\'inh T. Ho\`ang and R. Sritharan.
\newblock Finding houses and holes in graphs.
\newblock \emph{Theoretical Computer Science}, 259:233--244, 2001.
\newblock \href{https://doi.org/10.1016/S0304-3975(00)00005-0}{doi:10.1016/S0304-3975(00)00005-0}.
\bibitem{mark:hols} Eva-Maria C. Hols and Stefan Kratsch.
\emph{A randomized polynomial kernel for Subset Feedback Vertex Set}.
\arx{1512.02510}.
\bibitem{ipz} R. Impagliazzo, R. Paturi and F. Zane.
\emph{Which problems have strongly exponential complexity?}
Journal of Computer and System Sciences 63, 512--530, 2001.
\href{https://doi.org/10.1006/jcss.2001.1774}{doi:10.1006/jcss.2001.1774}.
\bibitem{hits:lower} T. Inamdar, L. Kanesh, M. Kundu,
N. Purohit and S. Saurabh.
\emph{Fixed-parameter algorithms for fair hitting set problems}.
MFCS 2023, article 55, p.~55:4.
\href{https://doi.org/10.4230/LIPIcs.MFCS.2023.55}{Article}.
\bibitem{IQS} G\'abor Ivanyos, Youming Qiao and K.~V. Subrahmanyam.
\emph{Constructive noncommutative rank computation is in deterministic
polynomial time}. \arx{1512.03531}.
\bibitem{prior:paths} Bart M. P. Jansen. \emph{Turing Kernelization for Finding Long
Paths and Cycles in Restricted Graph Classes}. \arx{1402.4718}.
\bibitem{surveykernels} B. M. P. Jansen.
\emph{Quo vadis, kernelization?}
Computer Science Review, 2026, article 101035.
\href{https://doi.org/10.1016/j.cosrev.2026.101035}{Article}.
\bibitem{JK} Bart M.\ P. Jansen and Jari J.\ H. de Kroon. Preprocessing
vertex-deletion problems: Characterizing graph properties by low-rank
adjacencies. \emph{Journal of Computer and System Sciences} 126,
59--79, 2022.
\href{https://doi.org/10.1016/j.jcss.2021.12.003}{doi:10.1016/j.jcss.2021.12.003}.
\bibitem{mc:jls} B. M. P. Jansen, D. Lokshtanov and S. Saurabh.
\href{https://doi.org/10.1137/1.9781611973402.130}{A Near-Optimal
Planarization Algorithm}. SODA, 2014.
\bibitem{JP} Bart M.\ P. Jansen and Marcin Pilipczuk. Approximation and kernelization
for Chordal Vertex Deletion. \emph{SIAM Journal on Discrete Mathematics}
32(3), 2258--2301, 2018.
\href{https://doi.org/10.1137/17M112035X}{doi:10.1137/17M112035X}.
\arx{1605.03001}.
\bibitem{hw:JS} B. M. P. Jansen and B. van der Steenhoven.
\emph{Kernelization for Counting Problems on Graphs:
Preserving the Number of Minimum Solutions}.
\arx{2310.04303}.
\bibitem{jty} Oliver Janzer, Istv\'an Tomon and Fredy Yip.
\emph{Tight bounds for positive discrepancy via eigenvalues}.
\arx{2609.37961}.
\bibitem{mc:jw} G. Joret and D. R. Wood.
\href{https://doi.org/10.1016/j.jctb.2012.09.001}
{Complete graph minors and the graph minor structure theorem}.
JCTB 103, 2013.
\bibitem{rc:kang} Dong Yeap Kang, O-joung Kwon, Torstein J.~F. Str{\o}mme and
Jan Arne Telle. \emph{A width parameter useful for chordal and
co-comparability graphs}. \arx{1606.08087}.
\bibitem{mc:ktw} K. Kawarabayashi, R. Thomas and P. Wollan.
\href{https://arxiv.org/pdf/1207.6927v3}{A new proof of the flat wall theorem}.
Theorem 1.3, Lemma 7.4 and the corner test in the proof of Theorem 7.7.
\bibitem{mc:kwlink} K. Kawarabayashi and P. Wollan.
\href{https://research.nii.ac.jp/~k_keniti/uniquelink.pdf}{A shorter proof of the graph minor algorithm: The Unique Linkage Theorem}.
Theorem 1.
\bibitem{prior:unit} Yuping Ke, Yixin Cao, Xiating Ouyang and Jianxin Wang.
\emph{Unit Interval Vertex Deletion: Fewer Vertices are Relevant}.
\arx{1607.01162}.
\bibitem{prior:block} Eun Jung Kim and O-joung Kwon.
\emph{A polynomial kernel for Block Graph Deletion}. \arx{1506.08477}.
\bibitem{prior:dh} Eun Jung Kim and O-joung Kwon.
\emph{A Polynomial Kernel for Distance-Hereditary Vertex Deletion}.
\arx{1610.07229}.
\bibitem{topk} E. J. Kim, A. Langer, C. Paul, F. Reidl,
P. Rossmanith, I. Sau and S. Sikdar.
\emph{Linear kernels and single-exponential algorithms via
protrusion decompositions}. \arx{1207.0835}.
\bibitem{dk:kvv} I. Klep, V. Vinnikov and J. Vol\v ci\v c.
\emph{Multipartite rational functions}. Theorems 3.7 and 4.8.
\arx{1509.03316v3}.
\bibitem{ex:KloksKratsch} Ton Kloks and Dieter Kratsch.
\newblock Treewidth of chordal bipartite graphs.
\newblock \emph{Journal of Algorithms}, 19(2):266--281, 1995. \href{https://doi.org/10.1006/jagm.1995.1037}{Article}.
\bibitem{degreeside:2} D. E. Knuth.
\emph{The Art of Computer Programming, Volume 4B}.
Addison-Wesley, 2022. Section~7.2.2.1, exact covering with colors.
\href{https://www-cs-faculty.stanford.edu/~knuth/taocp.html}{Author's page}.
\bibitem{cover} T. Koana and S. Kumabe. \emph{A Deterministic
Polynomial Kernel for Odd Cycle Transversal}. \arx{2609.29141v1}.
\bibitem{logclique} T. Koana and S. Kumabe.
\emph{On Problems Exactly as Hard as FPT = W[1]}. \arx{2612.10657v1}.
\bibitem{prior:kkdf} Tomohiro Koana and Soh Kumabe.
\emph{A Polynomial Compression Lower Bound for Directed Feedback
Vertex Set}. \arx{2612.13108}.
\bibitem{mc:planarkernel} T. Koana and S. Kumabe.
\href{https://hexagonmath.org/2612.03339v1}{A polynomial kernel for
Vertex Planarization}. Hexagon 2612.03339v1, 2026.
\bibitem{freepath} T. Koana and S. Kumabe. \emph{A polynomial Turing
kernel for undirected $k$-Path}.
\href{https://hexagonmath.org/pdf/2612.03337v1}{Hexagon 2612.03337v1},
Theorem~1.
\bibitem{kkchordal} T. Koana and S. Kumabe.
\emph{A Single-Exponential Algorithm for Chordal Vertex Deletion}.
\href{https://hexagonmath.org/2612.02766v1}{Hexagon 2612.02766v1}, 2026.
\bibitem{containers} T. Koana, S. Kumabe and J. Nederlof.
\emph{Subexponential-Time Algorithms for $k$-Set Cover and Hamiltonicity
via Containers}. \arx{2612.05927v2}.
\bibitem{kmrs} S. Kolay, P. Misra, M. S. Ramanujan and S. Saurabh.
\emph{Faster graph bipartization}. Journal of Computer and System
Sciences 109, 45--55, 2020.
\href{https://doi.org/10.1016/j.jcss.2019.11.001}{doi:10.1016/j.jcss.2019.11.001}.
\bibitem{korhonen} Tuukka Korhonen. \emph{A single-exponential time 2-approximation
algorithm for Treewidth}. \arx{2104.07463}.
\bibitem{tw:kl} Tuukka Korhonen and Daniel Lokshtanov.
\emph{An Improved Parameterized Algorithm for Treewidth}.
STOC 2023. \arx{2211.07154v2}. We use the numbering of this version.
\bibitem{recognition} Dieter Kratsch, Ross M. McConnell, Kurt Mehlhorn and Jeremy P. Spinrad.
Certifying algorithms for recognizing interval graphs and permutation
graphs. \emph{SIAM Journal on Computing} 36(2), 326--353, 2006.
\href{https://doi.org/10.1137/S0097539703437855}{doi:10.1137/S0097539703437855}.
\bibitem{kratschLP} S. Kratsch. \emph{A randomized polynomial
kernelization for Vertex Cover with a smaller parameter}.
\arx{1611.06795}.
\bibitem{labels:1} Kratsch and Wahlstr\"om, \href{https://arxiv.org/abs/0910.4518}{\emph{Preprocessing of Min Ones Problems: A Dichotomy}}.
Boolean mergeability and logarithmic-cost selection.
\bibitem{kw} S. Kratsch and M. Wahlstr\"om. \emph{Representative sets and
irrelevant vertices: New tools for kernelization}. \arx{1111.2195v2}.
\bibitem{mc:seese} S. Kreutzer.
\href{https://www.cs.ox.ac.uk/stephan.kreutzer/Publications/amt-survey.pdf}{Algorithmic meta-theorems}.
Theorem 3.32, after D. Seese.
\bibitem{mk:kt} S. Kreutzer and S. Tazari.
\href{https://arxiv.org/pdf/0907.3076v1}{On brambles,
grid-like minors, and parameterized intractability of monadic
second-order logic}. Preprint, 2009. Definition~5.1,
Lemma~5.2 and Theorem~5.3(iii).
\bibitem{mk:kuf} M. Kufleitner.
\href{https://arxiv.org/pdf/0710.5130}{A proof of the
Factorization Forest Theorem}. Preprint, 2007, Section~2.
\bibitem{prior:balance} Soh Kumabe. \emph{Single-Exponential FPT Algorithms for Minimum
Bisection and Matching Cut via a New Unbreakable Decomposition}.
\arx{2611.05982}.
\bibitem{dfvs} M. Kundu, D. Lokshtanov, F. Panolan, M. S. Ramanujan,
S. Saurabh and M. Zehavi. \emph{Directed Feedback Vertex Set has No
Polynomial Kernel}. \arx{2612.15451v1}.
\bibitem{after} M. Kundu, F. Panolan, S. Saurabh, J. Xue and M. Zehavi.
\emph{After ETH: Foundations of Subexponential Parameterized Algorithms}.
\arx{2612.03668v1}.
\bibitem{packing} Madhumita Kundu, Fahad Panolan, Saket Saurabh and Meirav Zehavi.
\emph{After ETH: Canonical sparsification for set packing and covering}.
\arx{2612.10660}.
\bibitem{gapclique} B. Laekhanukit.
\emph{A note on total FPT-inapproximability of $k$-Clique from the
$k$-Clique hypothesis}. \arx{2612.26260v1}.
\bibitem{hw:ly} J. M. Lewis and M. Yannakakis.
\href{https://doi.org/10.1016/0022-0000(80)90060-4}{The node-deletion problem for hereditary properties is NP-complete}.
Journal of Computer and System Sciences, 1980.
\bibitem{mist} W. Li, J. Wang, J. Chen and Y. Cao.
\emph{A $2k$-Vertex Kernel for Maximum Internal Spanning Tree}.
\arx{1412.8296}.
\bibitem{thinHS} Daniel Lokshtanov, D\'aniel Marx and Saket Saurabh.
\emph{Slightly superexponential parameterized problems}.
\arx{1902.08723}.
\bibitem{lp} D. Lokshtanov, N. S. Narayanaswamy, V. Raman,
M. S. Ramanujan and S. Saurabh. \emph{Faster Parameterized Algorithms
using Linear Programming}. \arx{1203.0833}.
\bibitem{separators} Daniel Lokshtanov, Fahad Panolan, Saket Saurabh, Roohani Sharma and
Meirav Zehavi. Covering small independent sets and separators with
applications to parameterized algorithms. In \emph{Proceedings of the
29th Annual ACM--SIAM Symposium on Discrete Algorithms}, 2785--2800, 2018.
\href{https://doi.org/10.1137/1.9781611975031.177}{doi:10.1137/1.9781611975031.177}.
\bibitem{hw:lokshtanov} D. Lokshtanov, F. Panolan, S. Saurabh, J. Xue and M. Zehavi.
\href{https://arxiv.org/abs/2611.09071}{Vertex Deletion on $H$-Induced-Minor-Free Graphs: Subexponential FPT Algorithms and Approximation Schemes}.
arXiv:2611.09071.
\bibitem{prior:dfalg} Daniel Lokshtanov, M. S. Ramanujan and Saket Saurabh.
\emph{When Recursion is Better than Permutation: Breaking the
Factorial Barrier for Directed Feedback Vertex Set}. \arx{2612.23251v1}.
\bibitem{hw:cms} D. Lokshtanov, M. S. Ramanujan, S. Saurabh and M. Zehavi.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2018.135}{Reducing CMSO model checking to highly connected graphs}.
ICALP 2018.
\bibitem{ex:Marx} D\'aniel Marx.
\newblock Chordal deletion is fixed-parameter tractable.
\newblock \emph{Algorithmica}, 57(4):747--768, 2010.
\newblock \href{https://doi.org/10.1007/s00453-008-9233-8}{doi:10.1007/s00453-008-9233-8}.
\bibitem{block:MMNT} D\'aniel Marx, Pranabendu Misra, Daniel Neuen and Prafullkumar Tale.
\emph{A Framework for Parameterized Subexponential Algorithms for
Generalized Cycle Hitting Problems on Planar Graphs}.
\arx{2110.15098}.
\bibitem{octside:1} Marx, O'Sullivan and Razgon,
\href{https://arxiv.org/pdf/1110.4765}{\emph{Finding small separators in linear time via treewidth reduction}},
Theorems 3.1 and 4.2.
\bibitem{marx} D. Marx, B. O'Sullivan and I. Razgon. \emph{Treewidth
reduction for constrained separation and bipartization problems}.
\arx{0902.3780v3}.
\bibitem{mc:4} D\'aniel Marx and Igor Razgon.
\emph{Fixed-parameter tractability of multicut parameterized by the size of the cutset}.
\href{https://arxiv.org/abs/1010.3633}{arXiv:1010.3633}.
\bibitem{spinrad} R. M. McConnell and J. P. Spinrad.
\emph{Modular decomposition and transitive orientation}.
Discrete Mathematics 201, 189--241, 1999.
\href{https://doi.org/10.1016/S0012-365X(98)00319-7}{doi:10.1016/S0012-365X(98)00319-7}.
\bibitem{fvsside:3} N. Misra, G. Philip, V. Raman and S. Saurabh.
\emph{On Parameterized Independent Feedback Vertex Set}.
Theoretical Computer Science 461 (2012), 65--75.
\href{https://doi.org/10.1016/j.tcs.2012.02.012}{Article}.
\bibitem{connected} N. Misra, G. Philip, V. Raman, S. Saurabh and
S. Sikdar. \emph{FPT Algorithms for Connected Feedback Vertex Set}.
\arx{0909.3180}.
\bibitem{rc:mprs} Pranabendu Misra, Fahad Panolan, Ashutosh Rai, Saket Saurabh and
Roohani Sharma. \href{https://doi.org/10.4230/LIPIcs.MFCS.2020.70}%
{\emph{Quick separation in chordal and split graphs}}.
MFCS 2020, LIPIcs 170, 70:1--70:14.
\bibitem{molter} H. Molter. \emph{Running-Time Lower Bounds under
FPT $\ne$ W[1]}. \arx{2611.26080v1}.
\bibitem{mc:msst} L. Morelle, I. Sau, G. Stamoulis and D. M. Thilikos.
\href{https://arxiv.org/abs/2210.02167}{Faster parameterized algorithms
for modification problems to minor-closed classes}. TheoretiCS, 2024.
\bibitem{mrs:orient} M. M\"unch, I. Rutter and P. Stumpf.
\emph{Partial and simultaneous transitive orientations via
modular decompositions}. Algorithmica.
\href{https://doi.org/10.1007/s00453-023-01188-y}{Article},
\arx{2209.13175}.
\bibitem{diracbound} Zh. G. Nikoghosyan. \emph{On Dirac's conjecture}.
\arx{1604.00366}. Theorem~A records the circumference bound of Dirac.
\bibitem{ex:NikolopoulosPalios} Stavros D. Nikolopoulos and Leonidas Palios.
\newblock Minimal separators in \(P_4\)-sparse graphs.
\newblock \emph{Discrete Mathematics}, 306:381--392, 2006.
\newblock \href{https://doi.org/10.1016/j.disc.2005.12.008}{doi:10.1016/j.disc.2005.12.008}.
\bibitem{fvsside:paw} S. Olariu.
\href{https://www.sciencedirect.com/science/article/pii/0020019088901433}{\emph{Paw-free graphs}}.
Information Processing Letters, 1988.
\bibitem{tensor} OpenAI. \emph{The Exponential Time Hypothesis is False},
revision of October 25, 2026. Sparse-check and greedy-hashes lemmas,
and the Boolean tensor contraction theorem.
\href{https://raw.githubusercontent.com/openai/math/main/preprints/The-Exponential-Time-Hypothesis-is-False-October-25-2026/build/quantitative-reduction.tex}{Contraction theorem source}.
\href{https://github.com/openai/math/tree/main/preprints/The-Exponential-Time-Hypothesis-is-False-October-25-2026}{Manuscript and theorem source}.
\bibitem{weaksimplicial} S. Ordyniak, D. Paulusma and S. Szeider.
\emph{Satisfiability of Acyclic and Almost Acyclic CNF Formulas}.
\arx{1104.4279}.
\bibitem{rankapprox} S. Oum and P. Seymour.
\emph{Approximating clique-width and branch-width}.
Journal of Combinatorial Theory, Series B, 2006.
\href{https://doi.org/10.1016/j.jctb.2005.10.006}{Article}.
\bibitem{PLE} Amir Pnueli, Abraham Lempel and Shimon Even. Transitive orientation
of graphs and identification of permutation graphs.
\emph{Canadian Journal of Mathematics} 23(1), 160--175, 1971.
\href{https://doi.org/10.4153/CJM-1971-016-5}{doi:10.4153/CJM-1971-016-5}.
\bibitem{prior:almost} Igor Razgon and Barry O'Sullivan.
\emph{Almost 2-SAT is Fixed-Parameter Tractable}. \arx{0801.1300}.
\bibitem{reed} B. Reed, K. Smith and A. Vetta. \emph{Finding odd cycle
transversals}. Operations Research Letters, 2004.
\href{https://doi.org/10.1016/j.orl.2003.10.009}{doi:10.1016/j.orl.2003.10.009}.
\bibitem{mc:dp} N. Robertson and P. D. Seymour.
\href{https://doi.org/10.1006/jctb.1995.1006}
{Graph Minors XIII. The Disjoint Paths Problem}. JCTB 63, 1995.
\bibitem{minors} N. Robertson and P. D. Seymour.
\emph{Graph Minors. XX. Wagner's conjecture}. Journal of Combinatorial
Theory, Series B 92 (2004), 325--357.
\href{https://doi.org/10.1016/j.jctb.2004.08.001}{doi:10.1016/j.jctb.2004.08.001}.
\bibitem{mc:ult} N. Robertson and P. Seymour.
\href{https://doi.org/10.1016/j.jctb.2008.08.003}
{Graph minors XXI. Graphs with unique linkages}. JCTB 99, 2009.
\bibitem{mc:flat} I. Sau, G. Stamoulis and D. M. Thilikos.
\href{https://arxiv.org/pdf/2102.06463}
{A more accurate view of the Flat Wall Theorem}.
Wall and rendition terminology.
\bibitem{mc:sst} I. Sau, G. Stamoulis and D. M. Thilikos.
\href{https://arxiv.org/pdf/2103.00882}
{$k$-apices of minor-closed graph classes. I. Bounding the
obstructions}. JCTB 161, 2023. Wall and folio terminology in Section 2 of the linked version.
\bibitem{hw:schols} J. L. G. Schols.
\href{https://arxiv.org/abs/2203.10070}{Kernelization for Treewidth-2 Vertex Deletion}.
arXiv:2203.10070.
\bibitem{em:kernel} Z. Sheng and M. Xiao.
\href{https://arxiv.org/abs/2612.22821}{Polynomial-Size Multicut-Mimicking Networks and Polynomial Kernels for Edge Multiway Cut and Edge Multicut}, arXiv:2612.22821, Theorems 1.1--1.3.
\bibitem{spinradcircle} J. Spinrad.
\emph{Recognition of circle graphs}. Journal of Algorithms, 1994.
\href{https://doi.org/10.1006/jagm.1994.1012}{Article}.
\bibitem{fvsside:2} Tamura, Ito and Zhou,
\href{https://doi.org/10.4230/LIPIcs.ISAAC.2020.40}{\emph{Minimization and Parameterized Variants of Vertex Partition Problems on Graphs}}, Theorems 1 and 13.
\bibitem{tardos} G\'abor Tardos.
\href{https://doi.org/10.1007/BF01294464}{\emph{Transversals of
2-intervals, a topological approach}}. Combinatorica
15(1), 123--134, 1995.
\href{https://www.renyi.hu/~tardos/2int.pdf}{Author's version},
Theorem~1.2.
\bibitem{hw:flipref} S. Toru\'nczyk.
\emph{Flip-width: Cops and Robber on dense graphs}.
\arx{2302.00352v3}.
\bibitem{prior:tsur} Dekel Tsur. \emph{Subexponential parameterized algorithms for graph
modification problems}. \arx{2612.04656}.
\bibitem{me:wahl} Magnus Wahlstr\"om. \emph{Quasipolynomial multicut-mimicking
networks and kernelization of multiway cut problems}.
\arx{2002.08825}.
\bibitem{noholes} D. Wei\ss auer.
\emph{In absence of long chordless cycles, large tree-width
becomes a local phenomenon}. \arx{1803.02703}.
\bibitem{mc:8} M. W\l{}odarczyk. \emph{Designing Compact ILPs via Fast Witness Verification.} Lemma 18, membership for protected Vertex Multiway Cut. \href{https://doi.org/10.4230/LIPIcs.IPEC.2025.16}{Source}.
\bibitem{ww} M. Wu and M. Wang. \emph{Counting Feedback
Vertex Sets of All Sizes in Subexponential Time, Conditionally}.
\arx{2611.02548v1}.
\end{thebibliography}
